\def\BookRunningTitle{Gauss, Collected Works, Volume I}
\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7in,paperheight=10in,inner=0.72in,outer=0.72in,top=0.75in,bottom=0.78in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,ngerman,english]{babel}
\usepackage{amsmath,amssymb,graphicx,array,microtype,fancyhdr,needspace}
\usepackage{tabularx,pdflscape,longtable}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}
\newcommand{\DepositEntry}[3]{\par\noindent\ifnum#1<0 \medskip\textbf{\hyperlink{#3}{#2}}\else\hspace*{1.6em}\hyperlink{#3}{#2}\fi\dotfill\zref[abspage]{#3}\par}
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume I (1863): Disquisitiones Arithmeticae, original Latin text with English and modern German translations},pdfauthor={Carl Friedrich Gauss}}
\newcommand{\EdPrefix}{}
\newcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}
\newcommand{\BookRule}[1]{\par\smallskip\centerline{\rule{#1}{0.35pt}}\smallskip}
\newcommand{\Article}[1]{\par\smallskip\centerline{\textbf{#1.}}\nobreak\smallskip}
\newcommand{\GaussFourDots}{\mathinner{\ldotp\ldotp\ldotp\ldotp}}
\newcommand{\HistoricalNote}[2]{\begingroup\renewcommand{\thefootnote}{#1}\footnote{#2}\endgroup}
\newcommand{\SourceUncertain}[2]{#1}
\newcommand{\GaussGlyph}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}\raisebox{-0.0100em}{\includegraphics[height=0.7260em]{#2}}\pdfliteral page{EMC}}
\newcommand{\varbeta}{\mathord{\text{\GaussGlyph{03D0}{GaussBetaSymbol.pdf}}}}
\newcommand{\BareRoot}[2][]{\mathord{\if\relax\detokenize{#1}\relax\surd\else{}^{#1}\!\surd\fi}{#2}}
\newcommand{\HistoricalHead}[3]{%
  \par\nobreak\smallskip\noindent
  \hbox to \linewidth{\small
    \if L#2\rlap{#1}\fi\hfil{\footnotesize #3}\hfil
    \if R#2\llap{#1}\fi}\par\nobreak\smallskip}
\newcommand{\HistoricalFoot}[2]{%
  \par\nobreak\smallskip\noindent
  \hbox to \linewidth{\footnotesize #1\hfil #2}\par}
\newcommand{\HistoricalDisplayNote}[2]{\begingroup\renewcommand{\thefootnote}{#1}\footnotetext{#2}\endgroup}

\newcommand{\ContentsEntry}[1]{\par\begingroup\leftskip=1.2em\parindent=0pt\hangindent=0.8em #1\par\endgroup}
\newcommand{\ContentsHeading}[2]{\par\medskip\Needspace{4\baselineskip}\noindent\parbox[t]{\dimexpr\linewidth-3.8em\relax}{\raggedright #1\dotfill}\hfill\makebox[3.8em][r]{#2}\par\smallskip}

\begin{document}
\frontmatter
\pdfbookmark[-1]{About this deposit}{deposit-about}
% Title page and "About this deposit" for Volume I, in the form every volume of the series uses
% (hexagon_deposits/GAUSS_WERKE_HEXAGON_STANDARD.md). Text after README.md of the XeLaTeX package; fork 2 (Claude Opus 5.5 at
% effort max), 7 Dec 2026.
\begin{titlepage}
\centering
\vspace*{2.2cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\vspace{0.4em}
{\large (Werke)\par}
\vspace{1.4em}
{\LARGE Volume I\par}
\vspace{0.6em}
{\large G\"ottingen, 1863\par}
\vspace{2em}
{\large \emph{Disquisitiones Arithmeticae} (Leipzig, 1801),\\ with the volume's additions, tables, manuscript notes\\ and the editor's remarks\par}
\vspace{2.5em}
{\large \hyperlink{part-orig}{Part I. Original Latin text}\par\medskip \hyperlink{part-en}{Part II. English translation}\par\medskip \hyperlink{part-de}{Part III. Modern German translation}\par}
\vfill
{\small \textbf{AI-transcribed original; AI-translated English and modern German, under the coordination of Floris Alderliefste.}\par\medskip
Original transcription: GPT-6 Astra (6.0), OpenAI Codex, reasoning effort max. Translations: GPT-6.1 Sol, OpenAI Codex, reasoning effort max. Second-pass checks and corrections: GPT-6 Astra (OpenAI), ChatGPT Pro mode. This one-document form: Claude Opus 5.5 (Anthropic), effort max; assembled from the corrected sources by Claude Fable 5.2 (Anthropic), effort max.\par\medskip
Gauss's text and the editor's matter of 1863 are in the public domain. Where any rights exist in the AI-produced transcription, translations, corrections and typesetting, they are dedicated to the public domain under CC0~1.0.\par}
\end{titlepage}

\chapter*{Contents}
\markboth{Contents}{Contents}
\noindent\emph{Page numbers here count the pages of this PDF; each part keeps its own page numbers inside.}\par\medskip
\DepositEntry{0}{About this deposit}{deposit-about}
\DepositEntry{-1}{Part I. Original Latin text}{part-orig}
\DepositEntry{0}{Dedicatio}{orig-dedication}
\DepositEntry{0}{Praefatio}{orig-preface}
\DepositEntry{0}{Sectio prima}{orig-section-one}
\DepositEntry{0}{Sectio secunda}{orig-section-two}
\DepositEntry{0}{Sectio tertia}{orig-section-three}
\DepositEntry{0}{Sectio quarta}{orig-section-four}
\DepositEntry{0}{Sectio quinta}{orig-section-five}
\DepositEntry{0}{Sectio sexta}{orig-section-six}
\DepositEntry{0}{Sectio septima}{orig-section-seven}
\DepositEntry{0}{Additamenta}{orig-additamenta}
\DepositEntry{0}{Tabulae}{orig-tabulae}
\DepositEntry{0}{Contenta}{orig-contenta}
\DepositEntry{0}{Anhang}{orig-anhang}
\DepositEntry{0}{Schlussbemerkung zur neuen Ausgabe}{orig-closing-remarks}
\DepositEntry{-1}{Part II. English translation}{part-en}
\DepositEntry{0}{Translation sources and terminology}{en-translation-sources-I}
\DepositEntry{0}{Dedication}{en-dedication}
\DepositEntry{0}{Preface}{en-preface}
\DepositEntry{0}{First section}{en-first_section}
\DepositEntry{0}{Second section: Articles 13–44}{en-second_section_13_20}
\DepositEntry{0}{Third section: Articles 45–93}{en-third_section_45_60}
\DepositEntry{0}{Fourth section: Articles 94–152}{en-fourth_section_94_111}
\DepositEntry{0}{Section V: Quadratic forms and indeterminate equations}{en-section-five}
\DepositEntry{0}{Section VI: Various applications of the preceding investigations}{en-section-six}
\DepositEntry{0}{Seventh section: Articles 335–366}{en-seventh_section}
\DepositEntry{0}{Additions}{en-addenda}
\DepositEntry{0}{Tables I–III}{en-tables12}
\DepositEntry{0}{Historical Contents}{en-historicalcontents}
\DepositEntry{0}{Manuscript Appendix}{en-manuscriptappendix}
\DepositEntry{0}{Historical Editorial Note}{en-editorialclosing}
\DepositEntry{-1}{Part III. Modern German translation}{part-de}
\DepositEntry{0}{Quellen und Terminologie der Übersetzungen}{de-translation-sources-I}
\DepositEntry{0}{Widmung}{de-dedication}
\DepositEntry{0}{Vorrede}{de-preface}
\DepositEntry{0}{Erster Abschnitt}{de-first_section}
\DepositEntry{0}{Zweiter Abschnitt: Artikel 13–44}{de-second_section_13_20}
\DepositEntry{0}{Dritter Abschnitt: Artikel 45–93}{de-third_section_45_60}
\DepositEntry{0}{Vierter Abschnitt: Artikel 94–152}{de-fourth_section_94_111}
\DepositEntry{0}{Fünfter Abschnitt: Quadratische Formen und unbestimmte Gleichungen}{de-section-five}
\DepositEntry{0}{Sechster Abschnitt: Verschiedene Anwendungen der vorangegangenen Untersuchungen}{de-section-six}
\DepositEntry{0}{Siebenter Abschnitt: Artikel 335–366}{de-seventh_section}
\DepositEntry{0}{Nachträge}{de-addenda}
\DepositEntry{0}{Tabellen I–III}{de-tables12}
\DepositEntry{0}{Historischer Inhalt}{de-historicalcontents}
\DepositEntry{0}{Handschriftlicher Anhang}{de-manuscriptappendix}
\DepositEntry{0}{Historische Schlussbemerkung}{de-editorialclosing}

\chapter*{About this deposit}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About this deposit}{About this deposit}

\section*{This volume}
Volume~I of Gauss's collected works (\emph{Carl Friedrich Gauss Werke, Band~I}, K\"onigliche Gesellschaft der Wissenschaften zu G\"ottingen, 1863; edited by Ernst Schering) contains the \emph{Disquisitiones Arithmeticae} (Leipzig, 1801) with the volume's additions, numerical tables, notes from Gauss's manuscripts and the editor's remarks. This deposit gives the volume three times, in this order:
\begin{itemize}
\item Part I, the original Latin text, transcribed from the scan;
\item Part II, an English translation;
\item Part III, a modern German translation.
\end{itemize}
Each part keeps its own title pages and page numbers. The contents page links to each part and its sections, and the PDF opens with its bookmarks, which lead to the same places. Marks of the form \emph{native-NNN} in the source files record where a page of the 1863 printing begins.

\section*{Source}
The text follows the copy of the 1863 volume at the G\"ottinger Digitalisierungszentrum, PPN235993352 (\url{https://gdz.sub.uni-goettingen.de/id/PPN235993352}). Damaged impressions were read with the 1870 second printing as a comparative witness.

\section*{Who made it}
The transcription, the translations, the corrections and the typesetting are AI-produced:
\begin{itemize}
\item the original-language transcription and its editable figures: OpenAI Codex, GPT-6 Astra (6.0) at reasoning effort max, which made nearly the whole transcription itself after earlier, less rigorous attempts by other models (October 2026);
\item the English and modern German translations: OpenAI Codex, GPT-6.1 Sol at reasoning effort max (October--November 2026);
\item the package of the three editions (build check, PDF check, packaging): Claude Opus~5.5 (Anthropic) at effort high, 7~December 2026;
\item the second-pass checks and corrections: GPT-6 Astra (OpenAI), ChatGPT Pro mode (10--14 December 2026);
\item this one-document form for Hexagon, which accepts pdfLaTeX sources only: Claude Opus~5.5 (Anthropic) at effort max, 7~December 2026. The three editions were typeset with XeLaTeX in the same typeface, Latin Modern; here they are set with pdfLaTeX, on one page size for all three parts. The words are unchanged. It was assembled from the corrected sources by Claude Fable~5.2 (Anthropic) at effort max, 15~December 2026.
\end{itemize}

\section*{How the editions were made}
\emph{Transcription.} The Codex sessions worked in bounded, non-overlapping assignments. Their returns were spot-checked against the scan, each observed error was recorded, and the working instructions were revised and tested again on fresh pages; a transcription was accepted only after a full comparison with the source, since a clean sample says nothing about the pages not checked. Historical wording, spellings, numerical irregularities and printed references keep the source's sequence; the historical errata stay separate from the passages they correct; damaged impressions get qualified readings, with the 1870 second printing as a comparative witness.

\emph{Translations.} They were made from Gauss's original-language text, which remains the mathematical source. Terminology and usage follow named human references (listed below). Passages that Gauss or his editors wrote in German appear in modern German in the German translation, with the historical originals supplied separately; historical editorial contributions keep their authorship and signatures.

\section*{Check state}
The editions were spot-checked against the scan in October and November 2026. In December 2026 the 150 places of this volume that the first pass had marked as doubtful were checked against the scans a second time, each change with an independent second reading, and damaged print was settled from the 1870 second printing where it is clearer (GPT-6 Astra (OpenAI), ChatGPT Pro mode, 10--14 December 2026). Not every page was read a second time. Corrections are welcome.

\section*{Human work used}
The translations credit H.~Maser; James Caddall Morehead and Adam Miller Hiltebeitel; and Paul Taylor and Bernard Leak, with the other terminology references below, for their stated roles. Our translations are not attributed to them.

\section*{Rights}
Gauss's text and Schering's editorial matter are in the public domain. The AI-produced transcription, translations, corrections and typesetting are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).

\section*{The XeLaTeX editions}
The three editions as separate XeLaTeX books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

% the translation references, from translation_references.tex
{\raggedright

\selectlanguage{english}
\section*{Translation sources and terminology}
These English and German texts are translated from Gauss's original-language editions. Earlier translations are consulted to standardize mathematical terminology and usage; they are not reproduced as this edition's running text. The original mathematical formulations remain those of Gauss's source.
\begin{itemize}
\item H. Maser, German editor and translator, \emph{Carl Friedrich Gauss' Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Reference for German arithmetical terminology and corresponding passages. \url{https://archive.org/details/carlfriedrichga00gausgoog}
\item James Caddall Morehead and Adam Miller Hiltebeitel, translators, \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856. Reference for English mathematical terminology and usage. \url{https://www.gutenberg.org/ebooks/36856}
\item Paul Taylor with Bernard Leak, English translation of Gauss's second proof of the fundamental theorem of algebra, 1983. Reference for English mathematical terminology and usage. \url{https://www.paultaylor.eu/misc/gauss.html}
\item Ulrich Görtz, \emph{Algebra}, Wintersemester 2021/22, Section 3.1; \emph{Lineare Algebra II}, Sommersemester 2021, Section 18.4. References for contemporary German terminology. \url{https://math.ug/a-ws2122/sect0006.html} and \url{https://math.ug/la2-ss21/sec-quotient-ring.html}
\item Nikolay Moshchevitin, \emph{Eine Bemerkung über positiv definite quadratische Formen und rationale Punkte}, arXiv:1510.06214v3. Reference for German quadratic-form terminology. \url{https://arxiv.org/abs/1510.06214v3}
\end{itemize}
The geometrical and algebraic references are used for language in their respective subjects. They do not supply replacement text or proofs for these arithmetic papers.
\selectlanguage{ngerman}
\section*{Quellen und Terminologie der Übersetzungen}
Die englischen und deutschen Texte sind aus Gauss' originalsprachlichen Ausgaben übersetzt. Frühere Übersetzungen dienen dem Abgleich der mathematischen Terminologie und des Sprachgebrauchs; ihr Wortlaut wird nicht als fortlaufender Text dieser Ausgabe übernommen. Die mathematischen Formulierungen bleiben die der Originalvorlage. Die oben genannten Übersetzer und Autoren werden für diese terminologische Nutzung gewürdigt.

}
\selectlanguage{english}

\clearpage
\renewcommand{\EdPrefix}{orig-}
\renewcommand{\BookRunningTitle}{Disquisitiones Arithmeticae}
\selectlanguage{latin}
\pdfbookmark[-1]{Part I. Original Latin text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup   % the part's own redefinitions (the Latin redefines \Article and \SourceLeaf) end with it
% Part I. Original Latin text, from latin/ of the XeLaTeX package; only anchors and image paths changed

\frontmatter
%% ---- begin sections/source/front_titles.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{2}
\thispagestyle{empty}
\vspace*{1cm}
\begin{center}
\textsc{CARL FRIEDRICH GAUSS WERKE}

\bigskip

\textsc{BAND I.}
\end{center}
\clearpage

\SourceLeaf{4}
\thispagestyle{empty}
\vspace*{1cm}
\begin{center}
\textsc{CARL FRIEDRICH GAUSS}

\bigskip

{\Large\textsc{WERKE}}

\medskip

\textls[400]{ERSTER BAND}

\bigskip

\includegraphics[width=0.30\linewidth]{gauss_portrait.png}

\bigskip

\textls[300]{HERAUSGEGEBEN}

\smallskip

{\scriptsize VON DER}

\smallskip

\textsc{KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}

{\scriptsize ZU}

\textls[240]{GÖTTINGEN}

\bigskip

1863.
\end{center}
\clearpage

\SourceLeaf{5}
\thispagestyle{empty}
\vspace*{2cm}
\begin{center}
\small EX\\BIBLIOTHECA\\REGIA ACADEM.\\GEORGIAE\\AUG.
\end{center}
\clearpage
\SourceLeaf{6}
\thispagestyle{empty}
\vspace*{1cm}
\begin{center}
{\Large\textls[120]{DISQUISITIONES}}

\medskip

{\Large\textls[420]{ARITHMETICAE}}

\bigskip

\textls[180]{AUCTORE}

\bigskip

\textsc{D. CAROLO FRIDERICO GAUSS.}

\bigskip

\BookRule{0.45\linewidth}

\bigskip

\textls[350]{LIPSIAE}

\medskip

\textls[85]{IN COMMISSIS APUD GERH. FLEISCHER \textsc{Jun.}}

\bigskip

1801.
\end{center}
\clearpage

\pdfbookmark[0]{Dedicatio}{orig-dedication}\hypertarget{orig-dedication}{}\zlabel{orig-dedication}
%% ---- begin sections/source/dedication.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{8}
\begin{center}
\textsc{SERENISSIMO}

\smallskip

\textsc{PRINCIPI AC DOMINO}

\smallskip

{\Large\textsc{CAROLO GUILIELMO FERDINANDO}}

\smallskip

\textsc{BRUNOVICENSIUM AC LUNEBURGENSIUM DUCI.}

\smallskip

\BookRule{0.25\linewidth}

\smallskip

\textsc{PRINCEPS SERENISSIME}
\end{center}

\noindent Summae equidem felicitati mihi duco, quod Celsissimo nomini \textsc{Tuo} hoc opus inscribere mihi permittis, quod ut \textsc{Tibi} offeram sancto pietatis officio obstringor. Nisi enim \textsc{Tua} gratia. Serenissime princeps, introitum mihi ad scientias primum aperuisset, nisi perpetua \textsc{Tua} beneficia studia mea usque sustentavissent, scientiae mathematicae, ad quam vehementi semper amore delatus sum, totum me devovere non potuissem. Quin adeo eas ipsas meditationes, quarum partem hoc volumen exhibet, ut suscipere, per plures annos continuare literisque consignare liceret, \textsc{Tua} sola benignitas effecit, quae ut, ceterarum curarum expers, huic imprimis incumbere possem praestitit. Quas quum tandem in lucem emittere cuperem, \textsc{Tua} munificentia cuncta, quae editionem remorabantur, obstacula removit. Haec \textsc{Tua} tanta de me meisque conatibus merita gratissima potius mente tacitaque admiratione \SourceLeaf{9}revolvere, quam iustis dignisque laudibus celebrare possum. Namque non solum tali me muneri haud parem sentio. sed et neminem ignorare puto, solennem \textsc{Tibi} esse tam insignem liberalitatem in omnes qui ad optimas disciplinas excolendas conferre videntur, neque eas scientias, quae vulgo abstrusiores et a vitae communis utilitate remotiores creduntur, a patrocinio \textsc{Tuo} exclusas esse, quum \textsc{Tu} ipse intimum scientiarum omnium inter se et necessarium vinculum mente illa sapientissima omniumque quae ad humanae societatis prosperitatem augendam pertinent peritissima, penitus perspexeris. Quodsi \textsc{Tu}. Princeps Serenissime, hunc librum, et gratissimi in \textsc{Te} animi et laborum nobilissimae scientiae dicatorum testem, insigni illo favore, quo me tamdiu amplexus es, haud indignum iudicaveris. operam meam me non inutiliter collocasse, eiusque honoris, quem prae omnibus in votis habui, compotem me factum esse, mihi gratulabor

\begin{center}
\textsc{PRINCEPS SERENISSIME}
\end{center}

\noindent\hspace*{1.5em}Brunovici mense Julio 1801.

\smallskip
\begin{flushright}
Celsitudinis Tuae servus addictissimus

\smallskip
\textsc{C. F. Gauss.}
\end{flushright}

\clearpage
\pdfbookmark[0]{Praefatio}{orig-preface}\hypertarget{orig-preface}{}\zlabel{orig-preface}
%% ---- begin sections/source/preface.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{10}
\begin{center}
{\Large\textsc{PRAEFATIO:}}

\medskip

\BookRule{0.07\linewidth}
\end{center}

\noindent Disquisitiones in hoc opere contentae ad eam Matheseos partem pertinent, quae circa numeros integros versatur, fractis plerumque, surdis semper exclusis. Analysis indeterminata quam vocant seu Diophantaea, quae ex infinitis solutionibus problemati indeterminato satisfacientibus eas seligere docet, quae per numeros integros aut saltem rationales absolvuntur (plerumque ea quoque conditione adiecta ut sint positivi) non est illa disciplina ipsa, sed potius pars eius valde specialis, ad eamque ita fere se habet, ut ars aequationes reducendi et solvendi (Algebra) ad universam Analysin. Nimirum quemadmodum ad \emph{Analyseos} ditionem referuntur omnes quae circa quantitatum affectiones generales institui possunt disquisitiones: ita numeri integri (fractique quatenus per integros determinantur) obiectum proprium \textsc{ARITHMETICAE} constituunt. Sed quum ea, quae Arithmetices nomine vulgo traduntur, vix ultra artem numerandi et calculandi (i.~e. numeros per signa idonea e.~g. secundum systema decadicum exhibendi, operationesque arithmeticas perficiendi) extendantur, adiectis nonnullis quae vel ad Arithmeticam omnino non pertinent (ut doctrina de logarithmis) vel saltem numeris integris non sunt propria sed ad omnes quantitates patent: e re esse videtur, duas Arithmeticae partes distinguere, illaque ad Arithmeticam elementarem referre, omnes autem disquisitiones generales de numerorum integrorum affectionibus propriis \emph{Arithmeticae Sublimiori}, de qua sola hic sermo erit. vindicare.

Pertinent ad Arithmeticam Sublimiorem ea, quae Euclides in Elementis L. VII sqq. elegantia et rigore apud veteres consuetis tradidit: attamen ad prima initia huius scientiae limitantur. Diophanti opus celebre, quod totum problematis \SourceLeaf{11}indeterminatis dicatum est, multas quaestiones continet, quae propter difficultatem suam artificiorumque subtilitatem de auctoris ingenio et acumine existimationem haud mediocrem suscitant, praesertim si subsidiorum quibus illi uti licuit tenuitatem consideres. At quum haec problemata dexteritatem quandam potius scitamque tractationem, quam principia profundiora postulent, praetereaque nimis specialia sint raroque ad conclusiones generaliores deducant: hic liber ideo magis epocham in historia Matheseos constituere videtur, quod prima artis characteristicae et Algebrae vestigia sistit, quam quod Arithmeticam Sublimiorem inventis novis auxerit. Longe plurima recentioribus debentur, inter quos pauci quidem sed immortalis gloriae viri P. \textsc{de Fermat}, L. \textsc{Euler}, L. \textsc{La Grange}, A. M. \textsc{Le Gendre} (ut paucos alios praeteream) introitum ad penetralia huius divinae scientiae aperuerunt, quantisque divitiis abundent patefecerunt. Quaenam vero inventa a singulis his geometris profecta sint, hic enarrare supersedeo, quum e praefationibus Additamentorum quibus ill. La Grange Euleri Algebram ditavit operisque mox memorandi ab ill. Le Gendre nuper editi cognosci possint, insuperque pleraque locis suis in his Disquisitionibus Arithmeticis laudentur.

Propositum huius operis, ad quod edendum iam annos abhinc quinque publice fidem dederam, id fuit, ut disquisitiones ex Arithmetica Sublimiori, quas partim ante id tempus partim postea institui, divulgarem. Ne quis vero miretur, scientiam hic a primis propemodum initiis repetitam, multasque disquisitiones hic denuo resumtas esse, quibus alii operam suam iam navarunt. monendum esse duxi, me, quum primum initio a. 1795 huic disquisitionum generi animum applicavi, omnium quae quidem a recentioribus in hac arena elaborata fuerint ignarum, omniumque subsidiorum per quae de his quidpiam comperire potuissem expertem fuisse. Scilicet in alio forte labore tunc occupatus. casu incidi in eximiam quandam veritatem arithmeticam (fuit autem ni fallor theorema art. 108), quam quum et per se pulcherrimam aestimarem et cum maioribus connexam esse suspicarer. summa qua potui contentione in id incubui, ut principia quibus inniteretur perspicerem, demonstrationemque rigorosam nanciscerer. Quod postquam tandem ex voto successisset. illecebris harum quaestionum ita fui implicatus, ut eas deserere non potuerim; quo pacto, dum alia semper ad alia viam sternebant, ea quae in quatuor primis Sectionibus huius operis traduntur ad maximam partem absoluta erant, antequam de aliorum geometrarum laboribus similibus quidquam vi\SourceLeaf{12}dissem. Dein copia mihi facta, horum summorum ingeniorum scripta evolvendi, maiorem quidem partem meditationum mearum rebus dudum transactis impensam esse agnovi: sed eo alacrior, illorum vestigiis insistens, Arithmeticam ulterius excolere studui; ita variae disquisitiones institutae sunt, quarum partem Sectiones V, VI et VII tradunt. Postquam interiecto tempore consilium de fructibus vigiliarum in publicum edendis cepi: eo lubentius, quod plures optabant, mihi persuaderi passus sum, ne quid vel ex illis investigationibus prioribus supprimerem, quod tum temporis liber non habebatur, ex quo aliorum geometrarum labores de his rebus, in Academiarum Commentariis sparsi, edisci potuissent; quod multae ex illis omnino novae et pleraeque per methodos novas tractatae erant; denique quod omnes tum inter se tum cum disquisitionibus posterioribus tam \emph{arcto} nexu cohaerebant, ut ne nova quidem satis commode explicari possent, nisi reliquis ab initio repetitis.

Prodiit interea opus egregium viri iam antea de Arithmetica Sublimiori magnopere meriti, \emph{Le Gendre Essai d'une théorie des nombres, Paris a. VI,} in quo non modo omnia quae hactenus in hac scientia elaborata sunt diligenter collegit et in ordinem redegit, sed permulta insuper nova de suo adiecit. Quum hic liber serius ad manum mihi pervenerit, postquam maxima operis pars typis iam exscripta esset; nullibi, ubi rerum analogia occasionem dare potuisset, eius mentionem iniicere licuit; de paucis tantummodo locis quaedam observationes in Additamentis adiungere necessarium videbatur, quas vir humanissimus et candidissimus benigne ut spero interpretabitur.

Inter impressionem huius operis, quae pluries interrupta variisque impedimentis usque in quartum annum protracta est, non modo eas investigationes, quas quidem iam antea susceperam, sed quarum promulgationem in aliud tempus differre constitueram, ne liber nimis magnus evaderet, ulterius continuavi, sed plures etiam alias novas aggressus sum. Plures quoque, quas ex eadem ratione leviter tantum attigi, quum tractatio uberior minus necessaria videretur (e. g. eae quae in artt. 37, 82 sqq. aliisque locis traduntur), postea resumtae sunt, disquisitionibusque generalioribus quae luce perdignae videntur locum dederunt (Conf. etiam quae in Additamentis de art. 306 dicuntur). Denique quum liber praesertim propter amplitudinem Sect. V in longe maius quam exspectaveram volumen excres\SourceLeaf{13}ceret, plura quae ab initio ei destinata erant, interque ea totam Sectionem \emph{octavam} (quae passim iam in hoc volumine commemoratur, atque tractationem generalem de congruentiis algebraicis cuiusvis gradus continet) resecare oportuit. Haec omnia. quae volumen huic aequale facile explebunt, publici iuris fient, quamprimum occasio aderit.

Quod. in pluribus quaestionibus difficilibus, demonstrationibus syntheticis usus sum. analysinque per quam erutae sunt suppressi, imprimis brevitatis studio tribuendum est. cui quantum fieri poterat consulere oportebat.

Theoria divisionis circuli, sive polygonorum regularium, quae in Sect. VII tractatur, \emph{ipsa} quidem \emph{per se} ad Arithmeticam non pertinet, attamen eius \emph{principia} unice ex Arithmetica Sublimiori petenda sunt: quod forsan geometris tam inexspectatum erit, quantum veritates novas, quas ex hoc fonte haurire licuit, ipsis gratas fore spero.

Haec sunt. de quibus lectorem praemonere volui. De rebus ipsis non meum est iudicare. Nihil equidem magis opto, quam ut iis, quibus scientiarum incrementa cordi sunt, placeant, quae vel hactenus desiderata explent, vel aditum ad nova aperiunt.

\BookRule{0.16\linewidth}

\mainmatter
\pdfbookmark[0]{Sectio prima}{orig-section-one}\hypertarget{orig-section-one}{}\zlabel{orig-section-one}
%% ---- begin sections/source/physical014_018.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{14}
\begin{center}
{\Large\textls[190]{DISQUISITIONES ARITHMETICAE.}}

\BookRule{\linewidth}

\textls[100]{SECTIO PRIMA}

{\scriptsize\textsc{DE}}

\textsc{NUMERORUM CONGRUENTIA IN GENERE.}

\BookRule{0.10\linewidth}
\end{center}

\begin{center}
\emph{Numeri congrui, moduli, residua et nonresidua.}
\end{center}

\noindent\begin{minipage}{\linewidth}\setlength{\parindent}{1.2em}\renewcommand{\thempfootnote}{\thefootnote}\Article{1}

Si numerus $a$ numerorum $b, c$ differentiam metitur. $b$ et $c$ \emph{secundum $a$ congrui} dicuntur, sin minus, \emph{incongrui}: ipsum $a$ \emph{modulum} appellamus. Uterque numerorum $b, c$ priori in casu alterius \emph{residuum}, in posteriori vero \emph{nonresiduum} vocatur.

Hae notiones de omnibus numeris integris tam positivis quam negativis\HistoricalNote{*)}{Modulus manifesto semper \emph{absolute} i. e. sine omni signo est sumendus.} valent, neque vero ad fractos sunt extendendae. \emph{E. g.} $-9$ et $+16$ secundum modulum $5$ sunt congrui; $-7$ ipsius $+15$ secundum modulum $11$ residuum, secundum modulum $3$ vero nonresiduum. Ceterum quoniam cifram numerus quisque metitur, omnis numerus tamquam sibi ipsi congruus secundum modulum quemcunque est spectandus.

\Article{2}

Omnia numeri dati $a$ residua secundum modulum $m$ sub formula $a+km$ comprehenduntur, designante $k$ numerum integrum indeterminatum. Propositionum quas post trademus faciliores nullo negotio hinc demonstrari possunt: sed istarum quidem veritatem aeque facile quivis intuendo poterit perspicere.\par\end{minipage}\HistoricalFoot{}{2}\clearpage

\SourceLeaf{15}\HistoricalHead{10}{L}{DE NUMERORUM CONGRUENTIA}
Numerorum congruentiam hoc signo, $\equiv$, in posterum denotabimus, modulum ubi opus erit in clausulis adiungentes, $-16\equiv 9\ (\mathrm{mod.}\ 5)$\SourceUncertain{.}{,} $-7\equiv 15\ (\mathrm{mod.}\ 11)$\HistoricalNote{*)}{Hoc signum propter magnam analogiam quae inter aequalitatem atque congruentiam invenitur adoptavimus. Ob eandem caussam ill. Le Gendre in comment. infra saepius laudanda ipsum aequalitatis signum pro congruentia retinuit, quod nos ne ambiguitas oriatur imitari dubitavimus.}.

\Article{3}

\textsc{Theorema.} \emph{Propositis $m$ numeris integris successivis}
\[
a,\ a+1,\ a+2\ \GaussFourDots\ a+m-1
\]
\emph{alioque $A$, illorum aliquis huic secundum modulum $m$ congruus erit, et quidem unicus tantum.}

Si enim $\frac{a-A}{m}$ integer, erit $a\equiv A$, sin fractus, sit integer proxime maior, (aut quando est negativus, proxime \emph{minor}, si ad signum non respiciatur) $=k$, cadetque $A+km$ inter $a$ et $a+m$, quare erit numerus quaesitus. Et manifestum est omnes quotientes $\frac{a-A}{m}$, $\frac{a+1-A}{m}$, $\frac{a+2-A}{m}$ etc. inter $k-1$ et $k+1$ sitos esse; quare plures quam unus integri esse nequeunt.

\begin{center}\emph{Residua minima.}\end{center}
\Article{4}

Quisque igitur numerus residuum habebit tum in hac serie, $0, 1, 2,\ldots m-1$, tum in hac, $0, -1, -2,\ \GaussFourDots\ -(m-1)$, quae \emph{residua minima} dicemus, patetque, nisi $0$ fuerit residuum, bina semper dari, \emph{positivum} alterum, alterum \emph{negativum}. Quae si magnitudine sunt inaequalia, alterum erit $<\frac{m}{2}$, sin secus utrumque $=\frac{m}{2}$, signi respectu non habito. Unde patet, quemvis numerum residuum habere moduli semissem non superans quod \emph{absolute minimum} vocabitur.

\emph{E. g.} $-13$ secundum modulum $5$, habet residuum minimum positivum $2$, quod simul est absolute minimum, $-3$ vero residuum minimum negativum; $+5$ secundum modulum $7$ sui ipsius est residuum minimum positivum, $-2$ negativum, simulque absolute minimum.

\begin{center}\emph{Propositiones elementares de congruentiis.}\end{center}
\Article{5}

His notionibus stabilitis eas numerorum congruorum proprietates quae prima fronte se offerunt colligamus.

\SourceLeaf{16}\HistoricalHead{11}{R}{IN GENERE.}
\emph{Qui numeri secundum modulum compositum sunt congrui, etiam secundum quemvis eius divisorem congrui.}

\emph{Si plures numeri eidem numero secundum eundem modulum sunt congrui, inter se erunt congrui} (secundum eundem modulum).

Haec modulorum identitas etiam in sequentibus est subintelligenda.

\emph{Numeri congrui residua minima habent eadem, incongrui diversa.}

\Article{6}

\emph{Si habentur quotcunque numeri $A, B, C$ etc. totidemque alii $a, b, c$ etc. illis secundum modulum quemcunque congrui}
\[
A\equiv a,\ B\equiv b\ \text{\itshape etc.,\quad erit}\quad A+B+C+\text{\itshape etc.}\equiv a+b+c+\text{\itshape etc.}
\]

\emph{Si $A\equiv a, B\equiv b$, erit $A-B\equiv a-b$.}

\Article{7}

\emph{Si $A\equiv a$, erit quoque $kA\equiv ka$.}

Si $k$ numerus positivus, hoc est tantummodo casus particularis propos. art. praec., ponendo ibi $A=B=C$ etc., $a=b=c$ etc. Si $k$ negativus, erit $-k$ positivus, adeoque $-kA\equiv -ka$, unde $kA\equiv ka$.

\emph{Si $A\equiv a, B\equiv b$, erit $AB\equiv ab$.} Namque $AB\equiv Ab\equiv ba$.

\Article{8}

\emph{Si habentur quotcunque numeri $A, B, C$ etc. totidemque alii $a, b, c$ etc. his congrui, $A\equiv a, B\equiv b$ etc., producta ex utrisque erunt congrua, $ABC\ \text{\itshape etc.}\equiv abc\ \text{\itshape etc.}$}

Ex artic. praec. $AB\equiv ab$, et ob eandem rationem $ABC\equiv abc$; eodemque modo quotcunque alii factores accedere possunt.

Si omnes numeri $A, B, C$ etc. aequales assumuntur, nec non respondentes $a, b, c$ etc., habetur hoc theorema: \emph{Si $A\equiv a$ et $k$ integer positivus, erit $A^{k}\equiv a^{k}$.}

\Article{9}

\emph{Sit $\mathrm{X}$ functio algebraica indeterminatae $x$, huius formae}
\[
Ax^{a}+Bx^{b}+Cx^{c}+\text{\itshape etc.}
\]
\emph{designantibus $A, B, C$ etc. numeros integros quoscunque; $a, b, c$ etc. vero integros non negativos. Tum si indeterminatae $x$ valores secundum modulum quemcunque congrui tribuuntur, valores functionis $\mathrm{X}$ inde prodeuntes congrui erunt.}\HistoricalFoot{}{2*}

\SourceLeaf{17}\HistoricalHead{12}{L}{DE NUMERORUM CONGRUENTIA}
Sint $f, g$ valores congrui ipsius $x$. Tum ex art. praec. $f^{a}\equiv g^{a}$ et $Af^{a}\equiv Ag^{a}$, eodemque modo $Bf^{b}\equiv Bg^{b}$ etc. Hinc
\[
Af^{a}+Bf^{b}+Cf^{c}+\text{etc.}\equiv Ag^{a}+Bg^{b}+Cg^{c}+\text{etc.}\quad\text{\itshape Q. E. D.}
\]

Ceterum facile intelligitur, quomodo hoc theorema ad functiones plurium indeterminatarum extendi possit.

\Article{10}

Quodsi igitur pro $x$ omnes numeri integri consecutivi substituuntur, valoresque functionis $\mathrm{X}$ ad residua minima reducuntur, haec seriem constituent, in qua post intervallum $m$ terminorum (designante $m$ modulum) iidem termini iterum recurrunt; sive haec series ex \emph{periodo} $m$ terminorum infinities repetita, erit formata. Sit e. g. $\mathrm{X}=x^{3}-8x+6$ et $m=5$; tum pro $x=0, 1, 2, 3$ etc., valores ipsius $\mathrm{X}$ haec residua minima positiva suppeditant, $1, 4, 3, 4, 3, 1, 4$ etc., ubi quina priora $1, 4, 3, 4, 3$ in infinitum repetuntur; atque si series retro continuatur, i. e. ipsi $x$ valores negativi tribuuntur, eadem periodus ordine terminorum inverso prodit: unde manifestum est, terminos alios quam qui hanc periodum constituant in tota serie locum habere non posse.

\Article{11}

In hoc igitur exemplo $\mathrm{X}$ neque $\equiv 0$, neque $\equiv 2$ (mod. 5) fieri potest, multoque minus $=0$, aut $=2$. Unde sequitur, aequationes $x^{3}-8x+6=0$, et $x^{3}-8x+4=0$ per numeros integros et proin, uti notum est, per numeros rationales solvi non posse. Generaliter perspicuum est, aequationem $\mathrm{X}=0$, quando $\mathrm{X}$ functio incognitae $x$, huius formae
\[
x^{n}+Ax^{n-1}+Bx^{n-2}+\text{etc.}+N
\]
$A, B, C$ etc. integri, atque $n$ integer positivus, (ad quam formam omnes aequationes algebraicas reduci posse constat) radicem rationalem nullam habere, si congruentiae $\mathrm{X}\equiv 0$ secundum ullum modulum satisfieri nequeat. Sed hoc criterium, quod hic sponte se nobis obtulit, in Sect. VIII fusius pertractabitur. Poterit certe ex hoc specimine notiuncula qualiscunque de harum investigationum utilitate efformari.

\SourceLeaf{18}\HistoricalHead{13}{R}{IN GENERE.}
\begin{center}\emph{Quaedam applicationes.}\end{center}
\Article{12}

Theorematibus in hoc capite traditis complura quae in arithmeticis doceri solent innituntur, e. g. regulae ad explorandam divisibilitatem numeri propositi per 9, 11 aut alios numeros. \emph{Secundum modulum} 9 omnes numeri 10 potestates unitati sunt congruae: quare si numerus propositus habet formam $a+10b+100c+\text{etc.}$, idem residuum minimum secundum modulum 9 dabit, quod $a+b+c+\text{etc.}$ Hinc manifestum est, si figurae singulae numeri decadice expressi sine respectu loci quem occupant addantur, summam hanc numerumque propositum eadem residua minima praebere, adeoque hunc per 9 dividi posse, si illa per 9 sit divisibilis, et contra. Idem etiam de divisore 3 tenendum. Quoniam \emph{secundum modulum} 11, $100\equiv 1$ erit generaliter $10^{2k}\equiv 1$\SourceUncertain{.}{,} $10^{2k+1}\equiv 10\equiv -1$, et numerus formae $a+10b+100c+\text{etc.}$ secundum modulum 11 idem residuum minimum dabit quod $a-b+c$ etc.; unde regula nota protinus derivatur. Ex eodem principio omnia similia praecepta facile deducuntur.

Nec minus ex praecedentibus petenda est ratio regularum, quae ad verificationem operationum arithmeticarum vulgo commendantur. Scilicet si ex numeris datis alii per additionem, subtractionem, multiplicationem aut elevationem ad potestates sunt deducendi: substituuntur datorum loco residua ipsorum minima secundum modulum arbitrarium (vulgo 9 aut 11, quoniam in nostro systemate decadico secundum hos, uti modo ostendimus, residua tam facile possunt inveniri). Numeri hinc oriundi illis, qui ex numeris propositis deducti fuerunt, congrui esse debent; quod nisi eveniat, vitium in calculum irrepsisse concluditur.

Sed quum haec hisque similia abunde sint nota, diutius iis immorari superfluum foret.

\par\bigskip\bigskip\BookRule{0.29\linewidth}

\clearpage
\pdfbookmark[0]{Sectio secunda}{orig-section-two}\hypertarget{orig-section-two}{}\zlabel{orig-section-two}
%% ---- begin sections/source/physical019_022.tex (inlined; the line after its last line continues the line that input it)
% Physical source leaf 019; retained native image authority.
\SourceLeaf{19}
\begin{center}
{\large\bfseries\textls[120]{SECTIO SECUNDA}}\par\bigskip
{\small\bfseries DE}\par\bigskip
{\large\bfseries CONGRUENTIIS PRIMI GRADUS.}
\end{center}
\begin{center}\rule{0.09\linewidth}{0.3pt}\end{center}
\begin{center}\emph{Theoremata praeliminaria de numeris primis, factoribus etc.}\end{center}
\Article{13}
\textsc{Theorema}. \emph{Productum e duobus numeris positivis numero primo dato minoribus per hunc primum dividi nequit.}

Sit $p$ primus, et $a$ positivus $<p$: tum nullus numerus positivus $b$ ipso $p$ minor dabitur, ita ut sit $ab\equiv 0\ (\mathrm{mod.}\ p)$.

\emph{Dem.} Si quis neget, supponamus dari numeros $b, c, d$ etc. omnes $<p$, ita ut $ab\equiv 0$, $ac\equiv 0$, $ad\equiv 0$ etc. (mod. $p$). Sit omnium minimus $b$, ita ut omnes numeri ipso $b$ minores hac proprietate sint destituti. Manifesto erit $b>1$: si enim $b=1$, foret $ab=a<p$ (\emph{hyp.}), adeoque per $p$ non divisibilis. Quare $p$ tamquam primus per $b$ dividi non poterit, sed inter duo ipsius $b$ multipla proxima $mb$ et $(m+1)b$ cadet. Sit $p-mb=b^{\prime}$, eritque $b^{\prime}$ numerus positivus et $<b$. Iam quia supposuimus.\ $ab\equiv 0\ (\mathrm{mod.}\ p)$, habebitur quoque $mab\equiv 0$ (art. 7), et hinc.\ subtrahendo ab $ap\equiv 0$, erit $a(p-mb)=ab^{\prime}\equiv 0$; i. e. $b^{\prime}$ inter numeros $b, c, d$ etc. referendus, licet minimo eorum $b$ sit minor. \emph{Q.~E.~A.}

\Article{14}
\emph{Si nec $a$ nec $b$ per numerum primum $p$ dividi potest: etiam productum $ab$ per $p$ dividi non poterit.}

% Physical source leaf 020; retained native image authority.
\SourceLeaf{20}
Sint numerorum $a, b$, secundum modulum $p$ residua minima positiva $\alpha, \beta$, quorum neutrum erit $0$ (\emph{hyp.}) Iam si esset $ab\equiv 0$ (mod. $p$), foret quoque, propter $ab\equiv\alpha\beta$, $\alpha\beta\equiv 0$, quod cum theoremate praec. consistere nequit.

Huius theorematis demonstratio iam ab Euclide tradita, \emph{El.} VII. 32. Nos tamen omittere eam noluimus, tum quod recentiorum complures seu ratiocinia vaga pro demonstratione venditaverunt, seu theorema omnino praeterierunt, tum quod indoles methodi hic adhibitae, qua infra ad multo reconditiora enodanda utemur, e casu simpliciori facilius deprehendi poterit.

\Article{15}
\emph{Si nullus numerorum $a, b, c, d$ etc. per numerum primum $p$ dividi potest, etiam productum $abcd$ etc. per $p$ dividi non poterit.}

Secundum artic. praec. $ab$ per $p$ dividi nequit; ergo etiam $abc$; hinc $abcd$ etc.

\Article{16}
\textsc{Theorema}. \emph{Numerus compositus quicunque unico tantum modo in factores primos resolvi potest.}

\emph{Dem.} Quemvis numerum compositum in factores primos resolvi posse, ex elementis constat, sed pluribus modis diversis fieri hoc non posse perperam plerumque supponitur tacite. Fingamus numerum compositum $A$, qui sit $=a^\alpha b^\beta c^\gamma$ etc., designantibus $a, b, c$ etc. numeros primos inaequales, alio adhuc modo in factores primos esse resolubilem. Primo manifestum est.\ in secundum hoc factorum systema alios primos quam $a, b, c$ etc. ingredi non posse, quum quicunque alius primus numerum $A$ ex his compositum metiri nequeat. Similiter etiam in secundo hoc factorum systemate nullus primorum $a, b, c$ etc. deesse potest, quippe qui alias ipsum $A$ non metiretur (art. praec.). Quare hae binae in factores resolutiones in eo tantummodo differre possunt, quod in altera aliquis primus pluries quam in altera habeatur. Sit talis primus $p$, qui in altera resolutione $m$, in altera vero $n$ vicibus occurrat, sitque $m>n$: Iam deleatur ex utroque systemate factor $p$, $n$ vicibus, quo fiet ut in altero adhuc $m-n$ vicibus remaneat, ex altero vero omnino abierit. I. e. numeri $\frac{A}{p^n}$ duae in factores resolutiones habentur, quarum altera a factore $p$ prorsus libera, altera vero $m-n$ vicibus eum continet, contra ea quae modo demonstravimus.

% Physical source leaf 021; retained native image authority.
\SourceLeaf{21}
\Article{17}
Si itaque numerus compositus $A$ est productum ex $B, C, D$ etc., patet, inter factores primos numerorum $B, C, D$ etc. alios esse non posse, quam qui etiam sint inter factores numeri $A$, et quemvis horum factorum toties in $B, C, D$ etc. coniunctim occurrere debere, quoties in $A$. Hinc colligitur criterium, utrum numerus $B$ alium $A$ metiatur, necne. Illud eveniet, si $B$ neque alios factores primos, neque ullum pluries involvit, quam $A$; quarum conditionum si aliqua deficit, $B$ ipsum $A$ non metietur.

Facile hinc calculi combinationum auxilio derivari potest, si $A=a^\alpha b^\beta c^\gamma$ etc. designantibus ut supra $a, b, c$ etc. numeros primos diversos: $A$ habere
\[
(\alpha+1)(\beta+1)(\gamma+1)\ \mathrm{etc.}
\]
divisores diversos, inclusis etiam $1$ et $A$.

\Article{18}
Si igitur $A=a^\alpha b^\beta c^\gamma$ etc., $K=k^\kappa l^\lambda m^{\mu}$ etc., atque primi $a, b, c$ etc., $k, l, m$ etc. omnes diversi, patet $A$ et $K$ divisorem communem praeter $1$ non habere, sive inter se esse primos.

Pluribus numeris $A, B, C$ etc. propositis \emph{maxima omnibus communis mensura} ita determinatur. Resolvantur omnes in suos factores primos, atque ex his excerpantur ii, qui omnibus numeris $A, B, C$ etc. sunt communes (si tales non adsunt, nullus divisor erit omnibus communis). Tum quoties quisque horum factorum primorum in singulis $A, B, C$ etc. contineatur, sive \emph{quot dimensiones} in singulis $A, B, C$ etc. quisque habeat, adnotetur. Tandem singulis factoribus primis tribuantur dimensiones omnium quas in $A, B, C$ etc. habent minimae, componaturque productum ex iis, quod erit mensura communis quaesita.

Quando vero numerorum $A, B, C$ etc. \emph{minimus communis dividuus} desideratur, ita procedendum. Colligantur omnes numeri primi, qui numerorum $A, B, C$ etc. aliquem metiuntur, tribuatur cuivis dimensio omnium quas in numeris $A, B, C$ etc. habet maxima, sicque ex omnibus productum confletur, quod erit dividuus quaesitus.

\emph{Ex.} Sit $A=504=2^3 3^2 7$; $B=2880=2^6 3^2 5$; $C=864=2^5 3^3$. Pro inveniendo divisore communi maximo habentur factores primi $2, 3$, quibus dimensiones $3, 2$ tribuendi; unde fiet $=2^3 3^2=72$; dividuus vero communis minimus erit $2^6 3^3 5.7=60480$.

% Physical source leaf 022; retained native image authority.
\SourceLeaf{22}
Demonstrationes propter facilitatem omittimus. Ceterum quomodo haec problemata solvenda sint, quando numerorum $A, B, C$ etc. in factores resolutio non detur, ex elementis notum.

\Article{19}
\emph{Si numeri $a, b, c$ etc. ad alium $k$ sunt primi, etiam productum ex illis $abc$ etc. ad $k$ primum est.}

Quia enim nulli numerorum $a, b, c$ etc. factor primus cum $k$ est communis productumque $abc$ etc. alios factores primos habere nequit, quam qui sunt factores alicuius numerorum $a, b, c$ etc., productum $abc$ etc. etiam cum $k$ factorem primum communem non habebit. Quare ex art. praec. $k$ ad $abc$ etc. primus.

\emph{Si numeri $a, b, c$ etc. inter se sunt primi, aliumque $k$ singuli metiuntur: etiam productum ex illis numerum $k$ metietur.}

Hoc aeque facile ex artt. 17, 18 derivatur. Sit enim quicunque producti $abc$ etc. divisor primus $p$, quem contineat $\pi$ vicibus, manifestumque est, aliquem numerorum $a, b, c$ etc. eundem hunc divisorem $\pi$ vicibus continere debere. Quare etiam $k$, quem hic numerus metitur.\ $\pi$ vicibus divisorem $p$ continet. Similiter de reliquis producti $abc$ etc. divisoribus.

Hinc \emph{si duo numeri $m, n$ secundum plures modulos inter se primos $a, b, c$ etc. sunt congrui, etiam secundum productum ex his congrui erunt.} Quum enim $m-n$ per singulos $a, b, c$ etc. sit divisibilis, etiam per eorum productum dividi poterit.

Denique \emph{si $a$ ad $b$ primus et $ak$ per $b$ divisibilis, erit etiam $ak$ per $b$ divisibilis.} Namque quoniam $ak$ tam per $a$ quam per $b$ divisibilis, etiam per $ab$ dividi poterit, i. e. $\frac{ak}{ab}=\frac{k}{b}$ erit integer.

\Article{20}
\emph{Quando $A=a^\alpha b^\beta c^\gamma$ etc., designantibus $a, b, c$ etc. numeros primos inaequales, est potestas aliqua, puta $=k^n$: omnes exponentes $\alpha, \beta, \gamma$ etc. per $n$ erunt divisibiles.}

Numerus enim $k$ alios factores primos quam $a, b, c$ etc. non involvit. Contineat factorem $a$, $\alpha^{\prime}$ vicibus, continebitque $k^n$ sive $A$ hunc factorem $n\alpha^{\prime}$ vicibus; quare $n\alpha^{\prime}=\alpha$, et $\frac{\alpha}{n}$ integer. Similiter $\frac{\beta}{n}$ etc. integros esse demonstratur.

%% ---- begin sections/source/physical023_026.tex (inlined; the line after its last line continues the line that input it)
% Continuous editable transcription/translation of Volume I physical native leaves 23–26.
% Physical23 begins Article21 after completed Article20; no receiving sentence fragment.
% Physical26 ends a paragraph in Article29, which continues on physical27.
\SourceLeaf{23}

\Article{21}

\emph{Quando $a, b, c$ etc. sunt inter se primi, et productum $abc$ etc. potestas aliqua,
puta $=k^n$: singuli numeri $a, b, c$ etc. similes potestates erunt.}

Sit $a = l^\lambda m^\mu p^\pi$ etc., designantibus $l, m, p$ etc. numeros primos diversos,
quorum nullus per \emph{hyp.} est factor numerorum $b, c$ etc. Quare productum $abc$ etc.
factorem $l$ implicabit $\lambda$ vicibus, factorem $m$ vero $\mu$ vicibus etc.: hinc
(\emph{art. praec.}) $\lambda, \mu, \pi$ etc. per $n$ divisibiles adeoque
\[
{}^{n}\!\surd a = l^{\frac{\lambda}{n}} \, m^{\frac{\mu}{n}} \, p^{\frac{\pi}{n}} \text{ etc.}
\]
integer. Similiter de reliquis $b, c$ etc.

Haec de numeris primis praemittenda erant; iam ad ea quae finem nobis propositum propius
attinent convertimur.

\Article{22}

\emph{Si numeri $a, b$ per alium $k$ divisibiles secundum modulum $m$ ad $k$ primum sunt
congrui: $\frac{a}{k}$ et $\frac{b}{k}$ secundum eundem modulum congrui erunt.}

Patet enim $a-b$ per $k$ divisibilem fore, nec minus per $m$ (\emph{hyp.}); quare
(\emph{art. 19}) $\frac{a-b}{k}$ per $m$ divisibilis erit, i. e. erit
$\frac{a}{k} \equiv \frac{b}{k}$ (mod. $m$).

Si autem reliquis manentibus $m$ et $k$ habent divisorem communem maximum $e$, erit
$\frac{a}{k} \equiv \frac{b}{k}$ (mod. $\frac{m}{e}$). Namque $\frac{k}{e}$ et
$\frac{m}{e}$ inter se primi. At $a-b$ tam per $k$ quam per $m$ divisibilis adeoque etiam
$\frac{a-b}{e}$ tam per $\frac{k}{e}$ quam per $\frac{m}{e}$, hincque per $\frac{km}{ee}$
i. e. $\frac{a-b}{k}$ per $\frac{m}{e}$, sive $\frac{a}{k} \equiv \frac{b}{k}$ (mod.
$\frac{m}{e}$).

\Article{23}

\emph{Si $a$ ad $m$ primus, et $e, f$ numeri secundum modulum $m$ incongrui: erunt etiam
$ae, af$ incongrui secundum $m$.}

Hoc est tantum conversio theor. art. praec.

Hinc vero manifestum est, si $a$ per omnes numeros integros a $0$ usque ad $m-1$
multiplicetur productaque secundum modulum $m$ ad residua sua minima reducantur, haec omnia
fore inaequalia. Et quum horum residuorum, quorum nullum $> m$, numerus sit $m$, totidemque
dentur numeri a $0$ usque ad $m-1$, patet, nullum horum numerorum inter illa residua deesse
posse

\SourceLeaf{24}

\Article{24}

\emph{Expressio $ax+b$}, denotantibus $a, b$ numeros datos, $x$ numerum indeterminatum seu
variabilem, \emph{secundum modulum $m$, ad $a$ primum, cuivis numero dato congrua fieri potest.}

Sit numerus, cui congrua fieri debet, $c$, et residuum minimum positivum ipsius $c-b$
secundum modulum $m$, $e$. Ex art. praec. necessario datur valor ipsius $x < m$, talis, ut
producti $ax$ secundum modulum $m$ residuum minimum fiat $e$; esto hic valor $v$, eritque
$av \equiv e \equiv c-b$; unde $av+b \equiv c$ (mod. $m$) \emph{Q. E. F.}

\Article{25}

Expressionem duas quantitates congruas exhibentem ad instar aequationum,
\emph{congruentiam} vocamus; quae si incognitam implicat, \emph{resolvi} dicitur, quando
pro hac valor invenitur congruentiae satisfaciens (\emph{radix}). Hinc porro intelligitur,
quid sit \emph{congruentia resolubilis et congruentia irresolubilis}. Tandem facile
perspicitur similes distinctiones locum hic habere posse uti in aequationibus.
Congruentiarum \emph{transscendentium} 
infra exempla occurrent: \emph{algebraicae} vero secundum dimensionem maximam
incognitaè 
in congruentias primi, secundi altiorumque \emph{graduum} distribuuntur. Nec minus
congruentiae plures proponi possunt plures incognitas involventes, de quarum
\emph{eliminatione} disquirendum.

\begin{center}
\emph{Solutio congruentiarum primi gradus.}
\end{center}

\Article{26}

Congruentia itaque primi gradus $ax+b \equiv c$ ex art. 24 semper resolubilis, quando
modulus ad $a$ est primus. Quodsi vero $v$ fuerit valor idoneus ipsius $x$, sive radix
congruentiae, palam est, omnes numeros, ipsi $v$ secundum congruentiae propositae modulum
congruos, etiam radices fore (art. 9). Neque minus facile perspicitur, omnes radices ipsi
$v$ congruos esse debere: si enim alia radix fuerit $t$, erit $av+b \equiv at+b$, unde
$av \equiv at$, et hinc $v \equiv t$ (art. 22). Hinc colligitur congruentiam
$x \equiv v$ (mod. $m$) exhibere resolutionem completam congruentiae $ax+b \equiv c$.

Quia resolutiones congruentiae per valores ipsius $x$ congruos per se sunt obviae, atque,
hoc respectu, numeri congrui tamquam aequivalentes considerandi, tales congruentiae
resolutiones pro una eademque habebimus. Quamobrem quum
\SourceLeaf{25}
nostra congruentia $ax+b \equiv c$ alias resolutiones non admittat, pronunciabimus, unico
tantum modo eam esse resolubilem seu unam tantum radicem habere. Ita \emph{e. g.}
congruentia $6x+5 \equiv 13$ (mod. $11$) alias radices non admittit, quam quae sunt
$\equiv 5$ (mod. $11$). Haud perinde res se habet in congruentiis altiorum graduum, sive
etiam in congruentiis primi gradus, ubi incognita per numerum est multiplicata, ad quem
modulus non est primus.

\Article{27}

Superest, ut de invenienda resolutione ipsa congruentiae huiusmodi, quaedam adiiciamus.
Primo observamus, congruentiam formae $ax+t \equiv u$, cuius modulum ad $a$ primum
supponimus, ab hac $ax \equiv \pm 1$ pendere: si enim huic satisfacit $x \equiv r$, illi
satisfaciet $x \equiv \pm(u-t)r$. At congruentiae $ax \equiv \pm 1$, modulo per $b$
designato, aequivalet aequatio indeterminata $ax = by \pm 1$, quae quomodo sit solvenda
hoc quidem tempore abunde est notum; quare nobis sufficiet, calculi algorithmum huc
transscripsisse.

Si quantitates $A, B, C, D, E$ etc. ita ab his $\alpha, \beta, \gamma, \delta$ etc.
pendent, ut habeatur
\[
A = \alpha, \quad B = \beta A + 1, \quad C = \gamma B + A, \quad D = \delta C + B, \quad
E = \varepsilon D + C \text{ etc.}
\]
brevitatis gratia ita eas designamus,
\begingroup
\renewcommand{\thefootnote}{*)}
\[
A = [\alpha], \quad B = [\alpha, \beta], \quad C = [\alpha, \beta, \gamma], \quad
D = [\alpha, \beta, \gamma, \delta] \text{ etc.}\footnotemark.
\]
\footnotetext{
Multo generalius haecce relatio considerari potest, quod negotium alia forsan occasione
suscipiemus. Hic duas tantum propositiones adiicimus, quae usum suum in praesenti
investigatione habent; scilicet,

\[1^{\mathrm{o}}.\quad [\alpha,\beta,\gamma\mathinner{\ldotp\ldotp\ldotp\ldotp} \lambda,\mu].[\beta,\gamma\mathinner{\ldotp\ldotp\ldotp\ldotp} \lambda] -
[\alpha,\beta,\gamma\ldots \lambda][\beta,\gamma\ldots \lambda,\mu] = \pm 1,\]
ubi signum superius accipiendum quando numerorum $\alpha,\beta,\gamma\ldots \lambda,\mu$
multitudo par, inferius quando impar.

$2^{\mathrm{o}}$. Numerorum $\alpha,\beta,\gamma$ etc. ordo inverti potest,
$[\alpha,\beta,\gamma\ldots \lambda,\mu]=[\mu,\lambda\mathinner{\ldotp\ldotp\ldotp\ldotp}\gamma,\beta,\alpha].$

Demonstrationes quae non sunt difficiles hic supprimimus.
}
\endgroup
Iam proposita sit aequatio indeterminata $ax = by \pm 1$, ubi $a, b$ positivi. Supponamus,
id quod licet, $a$ esse non $< b$. Tum ad instar algorithmi noti, secundum quem duorum
numerorum divisor communis maximus investigatur, formentur per divisionem vulgarem
aequationes,
\[
a = \alpha b + c, \quad b = \beta c + d, \quad c = \gamma d + e \text{ etc.}
\]
ita ut $\alpha, \beta, \gamma$ etc. $c, d, e$ etc. sint integri positivi, et $b, c, d, e$
continuo decrescentes, donec perveniatur ad $m = \mu n + 1$
\SourceLeaf{26}
quod tandem evenire debere constat. Erit itaque
\[
a=[n,\mu,\mathinner{\ldotp\ldotp\ldotp\ldotp} \gamma,\beta,\alpha], \quad b=[n,\mu\mathinner{\ldotp\ldotp\ldotp\ldotp} \gamma,\beta]
\]
Tum fiat
\[
x=[\mu,\mathinner{\ldotp\ldotp\ldotp\ldotp} \gamma,\beta], \quad y=[\mu,\mathinner{\ldotp\ldotp\ldotp\ldotp} \gamma,\beta,\alpha]
\]
eritque $ax=by+1$, quando numerorum $\alpha,\beta,\gamma\mathinner{\ldotp\ldotp\ldotp\ldotp} \mu,n$ multitudo est par, aut
$ax=by-1$, quando est impar. \emph{Q. E. F.}

\Article{28}

Resolutionem generalem huiusmodi aequationum indeterminatarum ill. Euler primus docuit,
\emph{Comment. Petrop. T.} VII. \emph{p.} 46. Methodus qua usus est consistit in substitutione
aliarum incognitarum loco ipsarum $x, y$, atque hoc quidem tempore satis est nota. Ill. La
Grange paullo aliter rem aggressus est: scilicet ex theoria fractionum continuarum constat,
si fractio $\frac{b}{a}$ in fractionem continuam
\[
\cfrac{1}{\alpha + \cfrac{1}{\beta + \cfrac{1}{\gamma + \text{etc.} + \cfrac{1}{\mu + \frac{x}{n}}}}}
\]
convertatur, haecque deleta ultima sui parte $\frac{x}{n}$ in fractionem communem
$\frac{x}{y}$ restituatur, fore $ax=by\pm1$, siquidem fuerit $a$ ad $b$ primus. Ceterum ex
utraque methodo idem algorithmus derivatur. Investigationes ill. La Grange exstant
\emph{Hist. de l'Ac. de Berlin Année} 1767 \emph{p.} 175, et cum aliis in \emph{Supplementis
versioni gallicae Algebrae Eulerianae adiectis}.

\Article{29}

Congruentiae $ax+t \equiv u$ cuius modulus ad $a$ non primus, facile ad casum praecedentem
reducitur. Sit modulus $m$, maximusque numerorum $a, m$ divisor communis $\delta$. Primo
patet quemvis valorem ipsius $x$ congruentiae secundum modulum $m$ satisfacientem eidem
etiam secundum modulum $\delta$ satisfacere (art. 5). At semper $ax \equiv 0$ (mod.
$\delta$), quoniam $\delta$ ipsum $a$ metitur. Quare, nisi $t \equiv u$ (mod. $\delta$) i.
e. $t-u$ per $\delta$ divisibilis, congruentia proposita non est resolubilis.
% End of validated physical26 scope; Article29 and Section II remain open.

%% ---- begin sections/source/physical027_030.tex (inlined; the line after its last line continues the line that input it)
% Continuous editable source/English for Volume I physical native27–30.
% Native27 receives the next paragraph of Article29; native30 ends within Article35.
% This continuation is outside the existing native2–26 partial PDF masters.
\SourceLeaf{27}

Ponamus itaque $a = \delta e$, $m = \delta f$, $t - u = \delta k$, eritque $e$ ad $f$
primus. Tum vero congruentiae propositae $\delta e x + \delta k \equiv 0 \ (\mathrm{mod.}\ \delta f)$
aequivalebit haec $ex + k \equiv 0 \ (\mathrm{mod.}\ f)$, i.\,e. quicunque ipsius $x$ valor huic
satisfaciat, etiam illi satisfaciet et vice versa. Manifesto enim $ex+k$ per $f$ dividi
poterit, quando $\delta e x + \delta k$ per $\delta f$ dividi potest, et vice versa. At
congruentiam $ex+k\equiv 0\ (\mathrm{mod.}\ f)$ supra solvere docuimus; unde simul patet, si $v$ sit
unus ex valoribus ipsius $x$, $x \equiv v \ (\mathrm{mod.}\ f)$ exhibere resolutionem completam
congruentiae propositae.

\Article{30}

Quando modulus est compositus, nonnumquam praestat sequenti methodo uti.

Sit modulus $=mn$, atque congruentia proposita $ax\equiv b$. Solvatur primo congruentia
haec secundum modulum $m$, ponamusque ei satisfieri, si $x\equiv v \ (\mathrm{mod.}\ \frac{m}{\delta})$,
designante $\delta$ divisorem communem maximum numerorum $m,a$. Iam manifestum est,
quemvis valorem ipsius $x$ congruentiae $ax\equiv b$ secundum modulum $mn$ satisfacientem
eidem etiam secundum modulum $m$ satisfacere debere: adeoque in forma $v+\frac{m}{\delta}x^{\prime}$
contineri, designante $x^{\prime}$ numerum indeterminatum, quamvis non vice versa omnes numeri in
forma $v+\frac{m}{\delta}x^{\prime}$ contenti congruentiae secundum mod. $mn$ satisfaciant. Quomodo
autem $x^{\prime}$ determinari debeat, ut $v+\frac{m}{\delta}x^{\prime}$ fiat radix congruentiae
$ax\equiv b \ (\mathrm{mod.}\ mn)$, ex solutione congruentiae $\frac{am}{\delta}x^{\prime}+av\equiv b\ (\mathrm{mod.}\ mn)$
deduci potest, cui aequivalet haec $\frac{a}{\delta}x^{\prime}\equiv\frac{b-av}{m}\ (\mathrm{mod.}\ n)$. Hinc
colligitur solutionem congruentiae cuiuscunque primi gradus secundum modulum $mn$ reduci
posse ad solutionem duarum congruentiarum secundum modulum $m$ et $n$. Facile autem
perspicietur, si $n$ iterum sit productum e duobus factoribus, solutionem congruentiae
secundum modulum $n$ pendere a solutione duarum congruentiarum quarum moduli sint illi
factores. Generaliter solutio congruentiae secundum modulum compositum quemcumque pendet
a solutione aliarum congruentiarum, quarum moduli sunt factores illius numeri; hi autem,
si commodum esse videtur, ita semper accipi possunt, ut sint numeri primi.

\emph{Ex.} Si congruentia $19x\equiv 1 \ (\mathrm{mod.}\ 140)$ proponitur: solvatur primo secundum
modulum $2$, eritque $x\equiv 1\ (\mathrm{mod.}\ 2)$. Ponatur $x=1+2x^{\prime}$, fietque $38x^{\prime}\equiv -18\ (\mathrm{mod.}\ 140)$
cui aequivalet $19x^{\prime}\equiv -9\ (\mathrm{mod.}\ 70)$. Si haec
\SourceLeaf{28}
iterum secundum modulum $2$ solvitur, fit $x^{\prime}\equiv 1\ (\mathrm{mod.}\ 2)$ positoque
$x^{\prime}=1+2x^{\prime\prime}$, fit $38x^{\prime\prime}\equiv -28\ (\mathrm{mod.}\ 70)$ sive $19x^{\prime\prime}\equiv -14\ (\mathrm{mod.}\ 35)$.
Haec secundum $5$ soluta dat $x^{\prime\prime}\equiv 4\ (\mathrm{mod.}\ 5)$, substitutoque $x^{\prime\prime}=4+5x^{\prime\prime\prime}$,
fit $95x^{\prime\prime\prime}\equiv -90\ (\mathrm{mod.}\ 35)$ sive $19x^{\prime\prime\prime}\equiv -18\ (\mathrm{mod.}\ 7)$.
Ex hac tandem sequitur, $x^{\prime\prime\prime}\equiv 2\ (\mathrm{mod.}\ 7)$, positoque $x^{\prime\prime\prime}=2+7x^{\prime\prime\prime\prime}$
colligitur $x=59+140x^{\prime\prime\prime\prime}$; quare $x\equiv 59\ (\mathrm{mod.}\ 140)$ est solutio completa
congruentiae propositae.

\Article{31}

Simili modo ut aequationis $ax=b$ radix per $\frac{b}{a}$ exprimitur, etiam congruentiae
$ax\equiv b$ radicem quamcunque per $\frac{b}{a}$ designabimus, congruentiae modulum,
distinctionis gratia, apponentes. Ita e.\,g. $\frac{19}{17}\ (\mathrm{mod.}\ 12)$ denotat quemvis
numerum, qui est $\equiv 11\ (\mathrm{mod.}\ 12)$\begingroup\renewcommand{\thefootnote}{*)}\footnote{id quod ex analogia per $\frac{11}{1}\ (\mathrm{mod.}\ 12)$ designari potest.}\endgroup. Generaliter ex praecedentibus patet,
$\frac{a}{b}\ (\mathrm{mod.}\ c)$ nihil reale significare (aut si quis malit aliquid imaginarii), si
$a,c$ habeant divisorem communem, qui ipsum $b$ non metiatur. At hoc casu excepto,
expressio $\frac{b}{a}\ (\mathrm{mod.}\ c)$ semper valores reales habebit, et quidem infinitos: hi vero
omnes secundum $c$ erunt congrui quando $a$ ad $c$ primus, aut secundum $\frac{c}{\delta}$,
quando $\delta$ numerorum $c,a$ divisor communis maximus.

Hae expressiones similem fere habent algorithmum ut fractiones vulgares. Aliquot
proprietates quae facile ex praecedentibus deduci possunt hic apponimus.

\hangindent=1.7em\hangafter=1
1.\quad Si secundum modulum $c$, $a\equiv\alpha$, $b\equiv\beta$ expressiones
$\frac{a}{b}\ (\mathrm{mod.}\ c)$ et $\frac{\alpha}{\beta}\ (\mathrm{mod.}\ c)$ sunt aequivalentes.

\hangindent=1.7em\hangafter=1
2.\quad $\frac{a\delta}{b\delta}\ (\mathrm{mod.}\ c\delta)$ et $\frac{a}{b}\ (\mathrm{mod.}\ c)$ sunt aequivalentes.

\hangindent=1.7em\hangafter=1
3.\quad $\frac{ak}{bk}\ (\mathrm{mod.}\ c)$ et $\frac{a}{b}\ (\mathrm{mod.}\ c)$ sunt aequivalentes quando $k$ ad $c$ est primus.

Multae aliae similes propositiones afferri possent: at quum nulli difficultati sint
obnoxiae, neque ad sequentia adeo necessariae, ad alia properamus.

\begin{center}\small\emph{De inveniendo numero secundum modulos datos residuis datis congruo.}\end{center}

\Article{32}

Problema quod magnum in sequentibus usum habebit, \emph{invenire omnes numeros, qui
secundum modulos quotcunque datos residua data praebent}, facile ex praecedentibus
solvi potest. Sint primo duo moduli $A,B$, secundum quos numerus
\SourceLeaf{29}
quaesitus, $z$, numeris $a,b$ respective congruus esse debeat. Omnes itaque valores
ipsius $z$ sub forma $Ax+a$ continentur, ubi $x$ est indeterminatus sed talis ut fiat
$Ax+a\equiv b\ (\mathrm{mod.}\ B)$. Quodsi iam numerorum $A,B$ divisor communis maximus est $\delta$,
resolutio completa huius congruentiae hanc habebit formam: $x\equiv v\ (\mathrm{mod.}\ \frac{B}{\delta})$
sive quod eodem redit, $x=v+\frac{kB}{\delta}$, denotante $k$ numerum integrum arbitrarium.
Hinc formula $Av+a+\frac{kAB}{\delta}$ omnes ipsius $z$ valores comprehendet, i.\,e.
$z\equiv Av+a\ (\mathrm{mod.}\ \frac{AB}{\delta})$ erit resolutio completa problematis. Si ad modulos
$A,B$ tertius accedit, $C$, secundum quem numerus quaesitus $z$ debet esse $\equiv c$,
manifesto eodem modo procedendum, quum binae priores conditiones in unicam iam sint
conflatae. Scilicet si numerorum $\frac{AB}{\delta}.$
$C$ divisor communis maximus $=\varepsilon$, atque congruentiae
$\frac{AB}{\delta}x+Av+a\equiv c\ (\mathrm{mod.}\ C)$ resolutio:
$x\equiv w\ (\mathrm{mod.}\ \frac{C}{\varepsilon})$, problema per congruentiam
$z\equiv\frac{ABw}{\delta}+Av+a\ (\mathrm{mod.}\ \frac{ABC}{\delta\varepsilon})$ complete erit
resolutum. Similiter procedendum, quotcunque moduli proponantur. Observari convenit
$\frac{AB}{\delta}$, $\frac{ABC}{\delta\varepsilon}$ esse numerorum $A,B$; et $A,B,C$
respective minimos communes dividuos, facileque inde perspicitur, quotcunque habeantur
moduli $A,B,C$ etc., si eorum minimus communis dividuus sit $M$, resolutionem completam
hanc formam habere, $z\equiv r\ (\mathrm{mod.}\ M)$. Ceterum quando ulla congruentiarum auxiliarium
est irresolubilis, problema impossibilitatem involvere concludendum est. Perspicuum
vero, hoc evenire non posse, quando omnes numeri $A,B,C$ etc. inter se sint primi.

\emph{Ex.} Sint numeri $A,B,C$; $a,b,c$; $504,35,16$; $17,-4,33$; hic duae conditiones ut
$z$ sit $\equiv 17\ (\mathrm{mod.}\ 504)$ et $\equiv -4\ (\mathrm{mod.}\ 35)$ unicae. ut sit
$\equiv 521\ \mathrm{mod.}\ 2520)$ aequivalent; ex qua cum hac:
$z\equiv 33\ (\mathrm{mod.}\ 16)$ coniuncta, promanat $z\equiv 3041\ (\mathrm{mod.}\ 5040)$.

\Article{33}

Quando omnes numeri $A,B,C$ etc. inter se sunt primi, constat. productum ex ipsis esse
minimum omnibus communem dividuum. In quo casu manifestum est, omnes congruentias
$z\equiv a\ (\mathrm{mod.}\ A)$; $z\equiv b\ (\mathrm{mod.}\ B)$ etc. unicae
$z\equiv r\ (\mathrm{mod.}\ R)$ prorsus aequivalere, denotante $R$ numerorum $A,B,C$ etc.
productum. Hinc vero vicissim sequitur, unicam conditionem $z\equiv r\ (\mathrm{mod.}\ R)$
in plures dissolvi posse; scilicet si $R$ quomodocunque in factores inter se primos
$A,B,C$ etc. resolvitur, conditiones $z\equiv r\ (\mathrm{mod.}\ A)$,
$z\equiv r\ (\mathrm{mod.}\ B)$, $z\equiv r\ (\mathrm{mod.}\ C)$, etc. propositum exhaurient.
Haec observatio methodum nobis aperit
\SourceLeaf{30}
non modo impossibilitatem, si quam forte conditiones propositae implicent, statim
detegendi, sed etiam calculum commodius atque concinnius instituendi.

\Article{34}

Sint ut supra conditiones propositae, ut sit $z\equiv a\ (\mathrm{mod.}\ A)$,
$z\equiv b\ (\mathrm{mod.}\ B)$, $z\equiv c\ (\mathrm{mod.}\ C)$. Resolvantur omnes moduli in
factores inter se primos, $A$ in $A^{\prime}A^{\prime\prime}A^{\prime\prime\prime}$ etc.; $B$ in $B^{\prime}B^{\prime\prime}B^{\prime\prime\prime}$ etc. etc. et quidem
ita ut numeri $A^{\prime},A^{\prime\prime}$ etc. $B^{\prime},B^{\prime\prime}$ etc. etc. sint aut primi, aut primorum potestates.
Si vero aliquis numerorum $A,B,C$ etc. iam per se est primus, aut primi potestas, nulla
resolutione in factores pro hocce opus est. Tum vero ex praecedentibus patescit, pro
conditionibus propositis hasce substitui posse: $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$,
$z\equiv a\ (\mathrm{mod.}\ A^{\prime\prime})$, $z\equiv a\ (\mathrm{mod.}\ A^{\prime\prime\prime})$ etc.,
$z\equiv b\ (\mathrm{mod.}\ B^{\prime})$, $z\equiv b\ (\mathrm{mod.}\ B^{\prime\prime})$ etc. etc. Iam nisi omnes
numeri $A,B,C$ etc. fuerint inter se primi, ex.\,gr. si $A$ ad $B$ non primus, manifestum
est, omnes divisores primos ipsorum $A,B$ diversos esse non posse, sed inter factores
$A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ etc. unum aut alterum esse debere, qui inter $B^{\prime},B^{\prime\prime},B^{\prime\prime\prime}$ etc. aut aequalem
aut multiplum aut submultiplum habeat. Si \emph{primo} $A^{\prime}=B^{\prime}$, conditiones
$z\equiv a\ (\mathrm{mod.}\ A^{\prime})$, $z\equiv b\ (\mathrm{mod.}\ B^{\prime})$ identicae esse debent,
sive $a\equiv b\ (\mathrm{mod.}\ A^{\prime}\ \text{vel}\ B^{\prime})$, quare alterutra reiici poterit.
Si vero non $a\equiv b\ (\mathrm{mod.}\ A^{\prime})$, problema impossibilitatem implicat.
Si \emph{secundo} $B^{\prime}$ multiplum ipsius $A^{\prime}$, conditio $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$ in
hac $z\equiv b\ (\mathrm{mod.}\ B^{\prime})$ contenta esse debet, sive haec
$z\equiv b\ (\mathrm{mod.}\ A^{\prime})$ quae ex posteriori deducitur cum priori identica esse
debet. Unde sequitur conditionem $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$, nisi alteri repugnet
(in quo casu problema impossibile) reiici posse. Quando omnes conditiones superfluae
ita reiectae sunt, patet, omnes modulos ex his $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ etc., $B^{\prime},B^{\prime\prime},B^{\prime\prime\prime}$ etc. etc.
remanentes inter se primos fore: tum igitur de problematis possibilitate certi esse
et secundum praecepta ante data procedere possumus.

\Article{35}

\emph{Ex.} Si ut supra esse debet $z\equiv 17\ (\mathrm{mod.}\ 504)$,
$\equiv -4\ (\mathrm{mod.}\ 35)$, et $\equiv 33\ (\mathrm{mod.}\ 16)$; hae conditiones in
sequentes resolvi possunt, $z\equiv 17\ (\mathrm{mod.}\ 8)$, $\equiv 17\ (\mathrm{mod.}\ 9)$,
$\equiv 17\ (\mathrm{mod.}\ 7)$, $\equiv -4\ (\mathrm{mod.}\ 5)$,
$\equiv -4\ (\mathrm{mod.}\ 7)$, $\equiv 33\ (\mathrm{mod.}\ 16)$.
Ex his conditiones $z\equiv 17\ (\mathrm{mod.}\ 8)$, $z\equiv 17\ (\mathrm{mod.}\ 7)$ reiici
possunt, quum prior in conditione $z\equiv 33\ (\mathrm{mod.}\ 16)$ contineatur, posterior
vero cum hac $z\equiv -4\ (\mathrm{mod.}\ 7)$ sit identica; remanent itaque
% Native30 stops at remanent itaque; Article35 and Section II remain open.
% Native31 has not been read or inferred in this assignment.

%% ---- begin sections/source/physical031_034.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{31}\[
z\equiv\left\{\begin{array}{rl}
17 & (\mathrm{mod.}\ 9)\\
-4 & (\mathrm{mod.}\ 5)\\
-4 & (\mathrm{mod.}\ 7)\\
33 & (\mathrm{mod.}\ 16)
\end{array}\right.
\quad\text{unde colligitur}\quad z\equiv 3041\ (\mathrm{mod.}\ 5040).
\]

Ceterum palam est, plerumque commodius fore, si de conditionibus remanentibus eae quae
ex una eademque conditione evolutae erant seorsim recolligantur, quum hoc nullo negotio
fieri possit; \emph{e.g.} quando ex conditionibus $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$,
$z\equiv a\ (\mathrm{mod.}\ A^{\prime\prime})$ etc. aliquae abierunt: quae ex reliquis restituitur,
haec erit, $z\equiv a$ secundum modulum qui est productum omnium modulorum ex
$A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ etc. remanentium. Ita in nostro exemplo ex conditionibus
$z\equiv -4\ (\mathrm{mod.}\ 5)$, $z\equiv -4\ (\mathrm{mod.}\ 7)$ ea ex qua ortae erant
$z\equiv -4\ (\mathrm{mod.}\ 35)$ sponte restituitur. Porro hinc sequitur haud prorsus
perinde esse, quaenam ex conditionibus superfluis reiiciantur, quantum ad calculi
brevitatem: sed haec aliaque artificia practica, quae ex usu multo facilius quam ex
praeceptis ediscuntur hic tradere non est instituti nostri.

\Article{36}

Quando omnes moduli $A,B,C,D$ etc. inter se sunt primi, sequenti methodo saepius
praestat uti. Determinetur numerus $\alpha$ secundum $A$ unitati, secundum reliquorum
modulorum productum vero cifrae congruus, sive sit $\alpha$ valor quicunque (plerumque
praestat \emph{minimum} accipere) expressionis $\frac{1}{BCD\ \mathrm{etc.}}\ (\mathrm{mod.}\ A)$
per $BCD$ etc. multiplicatus (vid.\ art.\ 32); similiter sit
$\beta\equiv 1\ (\mathrm{mod.}\ B)$ et $\equiv 0\ (\mathrm{mod.}\ ACD\ \mathrm{etc.})$,
$\gamma\equiv 1\ (\mathrm{mod.}\ C)$ et $\equiv 0\ (\mathrm{mod.}\ ABD\ \mathrm{etc.})$, etc.
Tunc si numerus $z$ desideratur, qui secundum modulos $A,B,C,D$ etc. numeris
$a,b,c,d$ etc. respective sit congruus, poni poterit

\[
z\equiv\alpha a+\beta b+\gamma c+\delta d\ \mathrm{etc.}\ (\mathrm{mod.}\ ABCD\ \mathrm{etc.}).
\]

Manifesto enim, $\alpha a\equiv a\ (\mathrm{mod.}\ A.)$; reliqua autem membra
$\beta b,\gamma c$ etc. omnia $\equiv 0\ (\mathrm{mod.}\ A)$: quare
$z\equiv a\ (\mathrm{mod.}\ A)$. Similiter de reliquis modulis demonstratio adornatur.
Haec solutio priori praeferenda, quando plura huiusmodi problemata sunt solvenda, pro
quibus moduli $A,B,C$ etc. valores suos retinent; tunc enim numeri $\alpha,\beta,\gamma$
etc., valores constantes nanciscuntur. Hoc usu venit in problemate chronologico ubi
quaeritur, quotus in periodo Juliana sit annus, cuius indictio, numerus aureus, et
cyclus solaris dantur. Hic $A=15$, $B=19$, $C=28$; quare,
\SourceLeaf{32}quum valor expressionis $\frac{1}{19.28}\ (\mathrm{mod.}\ 15)$, sive $\frac{1}{532}\ (\mathrm{mod.}\ 15)$, sit $13$, erit $\alpha=6916$. Similiter pro $\beta$ invenitur $4200$, et pro $\gamma$ $4845$, quare numerus quaesitus erit residuum minimum numeri $6916a+4200b+4845c$, denotantibus $a$ indictionem. $b$ numerum aureum, $c$ cyclum solarem.

\begin{center}\emph{Congruentiae lineares quae plures incognitas implicant.}\end{center}

\Article{37}

Haec de congruentiis primi gradus unicam incognitam continentibus sufficiant. Superest ut de congruentiis agamus, in quibus plures incognitae sunt permixtae. At quoniam hoc caput, si omni rigore singula exponere velimus, sine prolixitate absolvi non potest, propositumque hoc loco nobis non est, omnia exhaurire, sed ea tantum tradere, quae attentione digniora videantur: hic ad paucas observationes investigationem restringimus, uberiorem huius rei expositionem ad aliam occasionem nobis reservantes.

1) Simili modo, ut in aequationibus, perspicitur, etiam hic totidem congruentias haberi debere, quot sint incognitae determinandae.

2) Propositae sint igitur congruentiae

\[
\begin{array}{l@{\qquad}c@{\qquad}r}
ax+by+cz\ldots\equiv f\ (\mathrm{mod.}\ m)&\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp&(A)\\
a^{\prime}x+b^{\prime}y+c^{\prime}z\ldots\equiv f^{\prime}&\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp&(A^{\prime})\\
a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z\ldots\equiv f^{\prime\prime}&\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp&(A^{\prime\prime})\\
\mathrm{etc.}&&
\end{array}
\]

 totidem numero, quot sunt incognitae $x,y,z$ etc.

Iam determinentur numeri $\xi,\xi^{\prime},\xi^{\prime\prime}$ etc. ita ut sit

\[\begin{array}{l}
b\xi+b^{\prime}\xi^{\prime}+b^{\prime\prime}\xi^{\prime\prime}+\mathrm{etc.}=0\\
c\xi+c^{\prime}\xi^{\prime}+c^{\prime\prime}\xi^{\prime\prime}+\mathrm{etc.}=0\\
\qquad\mathrm{etc.}
\end{array}\]

 et quidem ita ut omnes sint integri nullumque factorem communem habeant, quod fieri posse ex theoria aequationum linearium constat. Simili modo determinentur $v,v^{\prime},v^{\prime\prime}$ etc., $\zeta,\zeta^{\prime},\zeta^{\prime\prime}$ etc. etc. ita ut sit

\[
\begin{array}{l}av+a^{\prime}v^{\prime}+a^{\prime\prime}v^{\prime\prime}+\mathrm{etc.}=0\\cv+c^{\prime}v^{\prime}+c^{\prime\prime}v^{\prime\prime}+\mathrm{etc.}=0\\\qquad\mathrm{etc.}\end{array}
\]

\SourceLeaf{33}\[\begin{array}{l}
a\zeta+a^{\prime}\zeta^{\prime}+a^{\prime\prime}\zeta^{\prime\prime}+\mathrm{etc.}=0\\
b\zeta+b^{\prime}\zeta^{\prime}+b^{\prime\prime}\zeta^{\prime\prime}+\mathrm{etc.}=0\\
\qquad\mathrm{etc.}\quad\mathrm{etc.}
\end{array}\]

3) Manifestum est si congruentiae $A,A^{\prime},A^{\prime\prime}$ etc. per $\xi,\xi^{\prime},\xi^{\prime\prime}$ etc., tum per $v,v^{\prime},v^{\prime\prime},$ etc. etc. multiplicentur. tuncque addantur, has congruentias proventuras esse:

\[
\begin{array}{l}(a\xi+a^{\prime}\xi^{\prime}+a^{\prime\prime}\xi^{\prime\prime}+\mathrm{etc.})x\equiv f\xi+f^{\prime}\xi^{\prime}+f^{\prime\prime}\xi^{\prime\prime}+\mathrm{etc.}\\(bv+b^{\prime}v^{\prime}+b^{\prime\prime}v^{\prime\prime}+\mathrm{etc.})y\equiv fv+f^{\prime}v^{\prime}+f^{\prime\prime}v^{\prime\prime}+\mathrm{etc.}\\(c\zeta+c^{\prime}\zeta^{\prime}+c^{\prime\prime}\zeta^{\prime\prime}+\mathrm{etc.})z\equiv f\zeta+f^{\prime}\zeta^{\prime}+f^{\prime\prime}\zeta^{\prime\prime}+\mathrm{etc.}\\\qquad\mathrm{etc.}\end{array}
\]

 quas brevitatis gratia ita exhibemus:

\[
\Sigma(a\xi)x\equiv\Sigma(f\xi),\quad\Sigma(bv)y\equiv\Sigma(fv),\quad\Sigma(c\zeta)z\equiv\Sigma(f\zeta)\ \mathrm{etc.}
\]

4) Iam plures casus sunt distinguendi.

\emph{Primo} quando omnes incognitarum coefficientes $\Sigma(a\xi),\Sigma(av)$ etc. ad congruentiarum modulum $m$ sunt primi, hae congruentiae secundum praecepta ante tradita solvi possunt, problematisque solutio completa per congruentias formae $x\equiv p\ (\mathrm{mod.}\ m)$, $y\equiv q\ (\mathrm{mod.}\ m)$ etc. exhibebitur\begingroup\renewcommand{\thefootnote}{*)}\footnote{Observare convenit hancce conclusionem demonstratione egere, quam autem hic supprimimus. Proprie enim nihil aliud ex analysi nostra sequitur, quam quod congruentiae propositae per alios incognitarum $x,y$ etc. valores solvi nequeant: hos vero satisfacere non sequitur. Fieri enim posset ut nulla omnino solutio daretur. Similis paralogismus etiam in aequationum linearium explicatione plerumque committitur.}\endgroup. \emph{E.g.} Si proponuntur congruentiae

\[x+3y+z\equiv1,\quad4x+y+5z\equiv7,\quad2x+2y+z\equiv3\ (\mathrm{mod.}\ 8)\]

 invenietur $\xi=9$, $\xi^{\prime}=1$, $\xi^{\prime\prime}=-14$, unde fit $-15x\equiv-26$, quare $x\equiv6\ (\mathrm{mod.}\ 8)$; eodem modo invenitur $15y\equiv-4$, $15z\equiv1$, et hinc $y\equiv4$, $z\equiv7\ (\mathrm{mod.}\ 8)$.

5) \emph{Secundo} quando non omnes coefficientes $\Sigma(a\xi),\Sigma(bv)$ etc. ad modulum sunt primi, sint $\alpha,\beta,\gamma$ etc. divisores communes maximi ipsius $m$ cum $\Sigma(a\xi),\Sigma(bv),\Sigma(c\zeta)$ etc. resp., patetque problema impossibile esse, nisi illi numeros $\Sigma(f\xi),\Sigma(fv),\Sigma(f\zeta)$ etc. resp. metiantur. Quando vero hae conditiones locum habent, congruentiae in (3) complete resolventur per tales $x\equiv p\ (\mathrm{mod.}\ \frac{m}{\alpha})$, $y\equiv q\ (\mathrm{mod.}\ \frac{m}{\beta})$, $z\equiv r\ (\mathrm{mod.}\ \frac{m}{\gamma})$ etc., aut si mavis dabuntur $\alpha$ valores diversi ipsius $x$ (i. e. secundum $m$ incongrui puta $p,p+\frac{m}{\alpha}\ldots p+\frac{(\alpha-1)m}{\alpha}$),
\SourceLeaf{34}$\beta$ valores diversi ipsius $y$ etc., illis congruentiis satisfacientes: manifestoque omnes solutiones congruentiarum propositarum (si quae omnino dantur) inter illas reperientur. Attamen hanc conclusionem convertere non licet; nam plerumque non omnes combinationes omnium $\alpha$ valorum ipsius $x$ cum omnibus ipsius $y$ cum omnibus ipsius $z$ etc. problemati satisfaciunt, sed quaedam tantum, quarum nexum per unam pluresve congruentias conditionales exhibere licet. At quum completa huius problematis resolutio ad sequentia non sit necessaria, hoc argumentum fusius hoc loco non exsequimur, exemploque ideam qualemcunque de eo dedisse sat habemus.

Propositae sint congruentiae

\[3x+5y+z\equiv4,\quad2x+3y+2z\equiv7,\quad5x+y+3z\equiv6\ (\mathrm{mod.}\ 12)\]

 Hic fiunt $\xi,\xi^{\prime},\xi^{\prime\prime}$; $v,v^{\prime},v^{\prime\prime}$; $\zeta,\zeta^{\prime},\zeta^{\prime\prime}$; resp. $=1,-2,1$; $1,1,-1$; $-13,22,-1$, unde $4x\equiv-4$, $7y\equiv5$, $28z\equiv96$. Hinc prodeunt quatuor valores ipsius $x$ puta $\equiv2,5,8.\ 11$; unus valor ipsius $y$ puta $\equiv11$; quatuor valores ipsius $z$ puta $\equiv0,3,6,9\ (\mathrm{mod.}\ 12)$. Iam ut sciamus, quasnam combinationes valorum ipsius $x$ cum valoribus ipsius $z$ adhibere liceat, substituimus in congruentiis propp. pro $x,y,z$ resp. $2+3t$, $11$, $3u$, unde transeunt in has

\[57+9t+3u\equiv0,\quad30+6t+6u\equiv0,\quad15+15t+9u\equiv0\ (\mathrm{mod.}\ 12)\]

 quibus facile intelligitur aequivalere has

\[19+3t+u\equiv0,\quad10+2t+2u\equiv0,\quad5+5t+3u\equiv0\ (\mathrm{mod.}\ 4)\]

 Prima manifesto requirit ut sit $u\equiv t+1\ (\mathrm{mod.}\ 4)$, quo valore in reliquis substituto etiam his satisfieri invenitur. Hinc colligitur, valores ipsius $x$ hos $2,5,8,11$ (qui prodeunt statuendo $t\equiv0.\ 1,2,3$) necessario combinandos esse cum valoribus ipsius $z$ his $z\equiv3,6,9,0$ resp., ita ut omnino quatuor solutiones habeantur

\[\begin{array}{r@{\;}r@{,\quad}r@{,\quad}r@{,\quad}r@{\ }l}
x\equiv&2&5&8&11&(\mathrm{mod.}\ 12)\\
y\equiv&11&11&11&11&\\
z\equiv&3&6&9&0&
\end{array}\]

\begin{center}$\ast\quad\underset{\ast}{\phantom{\ast}}\quad\ast$\end{center}

%% ---- begin sections/source/physical035_038.tex (inlined; the line after its last line continues the line that input it)
% Physical source leaf 035, printed30. Complete incoming paragraph.
\SourceLeaf{35}
His disquisitionibus, per quas sectionis propositum iam absolutum est, adhuc quasdam propositiones similibus principiis innixas adiungimus, quibus in sequentibus frequenter opus erit.

\begin{center}\emph{Theoremata varia.}\end{center}

\Article{38}
\textsc{Problema.} \emph{Invenire, quot numeri positivi dentur numero positivo dato $A$ minores simulque ad ipsum primi.}

Designemus brevitatis gratia multitudinem numerorum positivorum ad numerum datum primorum ipsoque minorum per praefixum characterem $\phi$. Quaeritur itaque $\phi A$.

I. Quando $A$ est primus, manifestum est omnes numeros ab $1$ usque ad $A-1$ ad $A$ primos esse; quare in hoc casu erit
\[\phi A=A-1\]

II. Quando $A$ est numeri primi potestas puta $=p^m$, omnes numeri per $p$ divisibiles ad $A$ non erunt primi, reliqui erunt. Quamobrem de $p^m-1$ numeris hi sunt reiiciendi: $p,2p,3p....(p^{m-1}-1)p$; remanent igitur $p^m-1-(p^{m-1}-1)$ sive $p^{m-1}(p-1)$. Hinc
\[\phi p^m=p^{m-1}(p-1)\]

III. Reliqui casus facile ad hos reducuntur ope sequentis propositionis: \emph{Si $A$ in factores $M,N,P$ etc. inter se primos est resolutus, erit}
\[\phi A=\phi M.\,\phi N.\,\phi P\ \textit{etc.}\]
quae ita demonstratur. Sint numeri ad $M$ primi ipsoque $M$ minores $m,m^{\prime}.m^{\prime\prime}$ etc. quorum itaque multitudo $=\phi M$. Similiter sint numeri ad $N,P$ etc. respective primi ipsisque minores $n,n^{\prime},n^{\prime\prime}$ etc.; $p,p^{\prime},p^{\prime\prime}$ etc. etc., quorum multitudo $\phi N,\phi P$ etc. Iam constat omnes numeros ad productum $A$ primos etiam ad factores singulos $M,N,P$ etc. primos fore et vice versa (art. 19); porro omnes numeros qui horum $m,m^{\prime},m^{\prime\prime}$ etc. alicui sint congrui secundum modulum $M$ ad $M$ primos fore et vice versa, similiterque de $N,P$ etc. Quaestio itaque huc reducta est: determinare quot dentur numeri infra $A$, qui secundum modulum $M$, alicui numerorum $m,m^{\prime},m^{\prime\prime}$ etc. secundum $N$, alicui ex his $n,n^{\prime},n^{\prime\prime}$
% Physical source leaf 036, printed31; same paragraph continues.
\SourceLeaf{36}
etc. etc. sint congrui. Sed ex art. 32 sequitur, omnes numeros, secundum singulos modulos $M,N,P$ etc. residua determinata dantes, congruos secundum eorum productum $A$ fore, adeoque infra $A$ unicum tantum dari, secundum singulos $M,N,P$ etc. residuis datis congruum. Quare numerus quaesitus aequalis erit numero combinationum singulorum numerorum $m,m^{\prime},m^{\prime\prime}$ cum singulis $n,n^{\prime},n^{\prime\prime}$ atque $p,p^{\prime},p^{\prime\prime}$ etc. etc. Hunc vero esse $=\phi M.\,\phi N.\,\phi P$ etc. ex theoria combinationum constat. \emph{Q. E. D.}

IV. Iam quomodo hoc ad casum de quo agimus applicandum sit facile intelligitur. Resolvatur $A$ in factores suos primos sive reducatur ad formam $a^\alpha b^\beta c^\gamma$ etc. designantibus $a,b,c$ etc. numeros primos diversos. Tum erit
\[
\begin{aligned}
\phi A&=\phi a^\alpha.\,\phi b^\beta.\,\phi c^\gamma\ \mathrm{etc.}\\
&=a^{\alpha-1}(a-1)\,b^{\beta-1}(b-1)\,c^{\gamma-1}(c-1)\ \mathrm{etc.}
\end{aligned}
\]
seu concinnius
\[\phi A=A\,\frac{a-1}{a}.\,\frac{b-1}{b}.\,\frac{c-1}{c}\ \mathrm{etc.}\]

\emph{Exempl.} Sit $A=60=2^2.\,3.\,5$, adeoque $\phi A=\frac{1}{2}.\,\frac{2}{3}.\,\frac{4}{5}.\,60=16$. Numeri hi ad $60$ primi sunt $1,7,11,13,17,19,23,29,31,37,41,43,47,49,53.\,59.$

Solutio prima huius problematis exstat in commentatione ill. Euleri, \emph{theoremata arithmetica nova methodo demonstrata}, Comm. nov. Ac. Petrop. VIII p. 74. Demonstratio postea repetita est in alia diss. \emph{Speculationes circa quasdam insignes proprietates numerorum}, Acta Petrop. VIII p. 17.

\Article{39}
Si characteris $\phi$ significatio ita determinatur, ut $\phi A$ exprimat multitudinem numerorum ad $A$ primorum ipsoque $A$ \emph{non maiorum}. perspicuum est $\phi1$ fore non amplius $=0$, sed $=1$, in omnibus reliquis casibus nihil hinc immutari. Hancce definitionem adoptantes sequens habebimus theorema.

\emph{Si $a,a^{\prime},a^{\prime\prime}$ etc. sunt omnes divisores ipsius $A$ (unitate et ipso $A$ non exclusis), erit}
\[\phi a+\phi a^{\prime}+\phi a^{\prime\prime}+\textit{etc.}=A\]

\emph{Ex.} sit $A=30$, tum erit $\phi1+\phi2+\phi3+\phi5+\phi6+\phi10+\phi15+\phi30=1+1+2+4+2+4+8+8=30$.

\emph{Demonstr.} Multiplicentur omnes numeri ad $a$ primi ipsoque $a$ non maiores per $\frac{A}{a}$, similiter omnes ad $a^{\prime}$ primi per $\frac{A}{a^{\prime}}$ etc., habebunturque $\phi a+\phi a^{\prime}
% Physical source leaf 037, printed32; mathematical expression continues.
+\phi a^{\prime\prime}+$ etc. numeri, omnes ipso $A$ non maiores. At
\SourceLeaf{37}

1) omnes hi numeri erunt inaequales. Omnes enim eos qui ex \emph{eodem} ipsius $A$ divisore sint generati, inaequales fore, per se clarum. Si vero e divisoribus diversis $M,N$ numerisque $\mu,\nu$ ad istos respective primis aequales prodiissent, i. e. si esset $\frac{A}{M}\mu=\frac{A}{N}\nu$, sequeretur $\mu N=\nu M$. Ponatur $M>N$ (id quod licet). Quoniam $M$ ad $\mu$ est primus, atque numerum $\mu N$ metitur, etiam ipsum $N$ metietur, maior minorem. \emph{Q. E. A.}

2) inter hos numeros, omnes hi $1,2,3....A$ invenientur. Sit numerus quicunque ipsum $A$ non superans $t$, maxima numerorum $A,t$ communis mensura $\delta$ eritque $\frac{A}{\delta}$ divisor ipsius $A$ ad quem $\frac{t}{\delta}$ primus. Manifesto hinc numerus $t$ inter eos invenietur qui ex divisore $\frac{A}{\delta}$ prodierunt.

3) Hinc colligitur horum numerorum multitudinem esse $A$, quare
\[\phi a+\phi a^{\prime}+\phi a^{\prime\prime}+\mathrm{etc.}=A.\quad\emph{Q. E. D.}\]

\Article{40}
\emph{Si maximus numerorum $A,B,C,D$ etc. divisor communis $=\mu$: numeri $a,b,c,d$ etc. ita determinari possunt, ut sit}
\[aA+bB+cC+\textit{etc.}=\mu\]

\emph{Dem.} Consideremus primo duos tantum numeros $A,B$, sitque horum divisor maximus communis $=\lambda$. Tum congruentia $Ax\equiv\lambda\ (\mathrm{mod.}\ B)$ erit resolubilis (art. 30). Sit radix $\equiv\alpha$, ponaturque $\frac{\lambda-A\alpha}{B}=\beta$. Tum erit $\alpha A+\beta B=\lambda$, uti desiderabatur.

Accedente numero tertio $C$, sit maximus divisor communis numerorum $\lambda,C,=\lambda^{\prime}$, eritque hic simul maximus divisor communis numerorum $A,B,C$\HistoricalNote{*)}{Metietur enim manifesto $\lambda^{\prime}$ omnes $A,B,C$. Si vero non esset divisor communis \emph{maximus}: maximus foret maior quam $\lambda^{\prime}$. Iam quoniam hic divisor maximus metitur ipsos $A,B,C$, metietur etiam ipsum $k\alpha A+k\beta B+\gamma C$ i. e. ipsum $\lambda^{\prime}$, maior minorem \emph{Q. E. A.} --- Facilius adhuc hoc ex art. 18 deduci potest.}. Determinentur numeri $k,\gamma$ ita ut sit $k\lambda+\gamma C=\lambda^{\prime}$, eritque $k\alpha A+k\beta B+\gamma C=\lambda^{\prime}$.

Accedente numero quarto $D$, ponatur maximus divisor communis numerorum $\lambda^{\prime},D$ (quem simul esse maximum divisorem communem numerorum $A,B,C,D$ facile perspicitur) $=\lambda^{\prime\prime}$, fiatque $k^{\prime}\lambda^{\prime}+\delta D=\lambda^{\prime\prime}$. Tum erit $kk^{\prime}\alpha A+kk^{\prime}\beta B+k^{\prime}\gamma C+\delta D=\lambda^{\prime\prime}$.

% Physical source leaf 038, printed33. Article40 continues.
\SourceLeaf{38}
Simili modo procedi potest, quotcunque alii numeri accedant.

Si itaque numeri $A,B,C,D$ etc. divisorem communem non habent, patet fieri posse
\[aA+bB+cC+\mathrm{etc.}=1\]

\Article{41}
\emph{Si $p$ est numerus primus atque habentur $p$ res. inter quas quotcunque aequales esse possunt, modo non omnes sint aequales: numerus permutationum harum rerum per $p$ erit divisibilis.}

\emph{Ex.} Quinque res $A,A,A,B,B$ decem modis diversis possunt transponi.

Demonstratio huius theorematis facile quidem ex nota permutationum theoria peti potest. Si enim inter has res sunt primo $a$ aequales nempe $=A$, tum $b$ aequales nempe $=B$, tum $c$ aequales nempe $=C$ etc. (ubi numeri $a,b,c$ etc. etiam unitatem designare possunt), ita ut habeatur
\[a+b+c+\mathrm{etc.}=p\]
numerus permutationum erit
\[=\frac{1.2.3......p}{1.2.3...a.1.2..b.1.2..c\ \mathrm{etc.}}\]
Iam per se clarum est, huius fractionis numeratorem per denominatorem divisibilem esse, quoniam numerus permutationum debet esse integer: at numerator per $p$ divisibilis est, denominator vero, qui ex factoribus ipso $p$ minoribus est compositus, per $p$ non divisibilis (art. 15). Quare numerus permutationum per $p$ erit divisibilis (art. 19).

Speramus tamen fore quibus etiam sequens demonstratio haud ingrata sit futura.

Quando in duabus permutationibus rerum e quibus compositae sunt ordo in eo tantum discrepat, ut ea res quae in altera primum locum occupat, aliam sedem in altera teneat, reliquae autem eodem in utraque ordine progrediuntur, eamque quae in altera ultima est, ea quae est prima, in altera excipit; \emph{permutationes similes} vocemus\HistoricalNote{*)}{Si permutationes similes in circulum scriptae esse concipiuntur ita ut ultima res primae fiat contigua, nulla omnino erit discrepantia, quoniam nullus locus primus aut ultimus vocari poterit.}. Ita in ex. nostro permutationes $ABAAB$ et $ABABA$ similes erunt, quoniam res quae in priori primum secundum etc. locum occupant, in posteriori loco tertio quarto etc. eodem ordine sunt collocatae.
% Native38 outgoing boundary: article41 continues on excluded native39.

%% ---- begin sections/source/physical039_042.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{39}

Iam quoniam quaeque permutatio ex $p$ rebus constat, patet cuivis $p-1$ similes adinveniri posse, si ea res quae prima fuerat, ad secundum, tertium etc. locum promoveatur. Quarum si nullae identicae esse possunt manifestum est, omnium permutationum numerum per $p$ divisibilem evadere, quippe qui $p$ vicibus maior sit quam numerus omnium permutationum dissimilium. Supponamus igitur duas permutationes

\[PQ\ldots TV\ldots YZ;\qquad V\ldots YZPQ\ldots T\]

\noindent quarum altera ex altera per terminorum promotionem orta sit, identicas esse sive $P=V$ etc. Sit terminus $P$ qui in priori est primus, $n+1^{\mathrm{tus}}$ in posteriori. Erit igitur in serie posteriori terminus $n+1^{\mathrm{tus}}$ aequalis primo, $n+2^{\mathrm{tus}}$ secundo etc. unde $2n+1^{\mathrm{tus}}$ rursus primo aequalis evadet, eademque ratione $3n+1^{\mathrm{tus}}$ etc.; generaliterque terminus $kn+m^{\mathrm{tus}}$ $m^{\mathrm{to}}$ (ubi quando $kn+m$ ipsum $p$ superat, aut series $V\ldots YZPQ\ldots T$ semper ab initio repeti concipienda est, aut a $kn+m$ multiplum ipsius $p$ proxime minus rescindendum). Quamobrem si $k$ ita determinatur, ut fiat $kn\equiv1\ (\mathrm{mod.}p)$, quod fieri potest quia $p$ primus, sequitur generaliter terminum $m^{\mathrm{tum}}$ $m+1^{\mathrm{to}}$ aequalem esse, sive quemvis terminum sequenti, \emph{i. e.} omnes terminos aequales esse contra hypothesin.

\Article{42}

\emph{Si coefficientes $A,B,C\ldots.N$; $a,b,c\ldots.n$ duarum functionum formae}

\[
\begin{array}{l@{\qquad}c}
x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}+N
\quad\mathinner{\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp}&(P)\\
x^\mu+ax^{\mu-1}+bx^{\mu-2}+cx^{\mu-3}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}+n
\quad\mathinner{\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp}&(Q)
\end{array}
\]

\noindent\emph{omnes sunt rationales, neque vero omnes integri, productumque ex $(P)$ et $(Q)$}

\[=x^{m+\mu}+\mathfrak{A}x^{m+\mu-1}+\mathfrak{B}x^{m+\mu-2}+\emph{etc.}+\mathfrak{Z}\]

\noindent\emph{omnes coefficientes $\mathfrak{A},\mathfrak{B}\ldots.\mathfrak{Z}$ integri esse nequeunt.}

\emph{Demonstr.} Exprimantur omnes fractiones in coefficientibus $A,B$ etc. $a,b$ etc. per numeros quam minimos, eligaturque ad libitum numerus primus $p$, qui aliquem aut plures ex denominatoribus harum fractionum metiatur. Ponamus, id quod licet, $p$ metiri denominatorem alicuius coefficientis fracti in $(P)$, patetque si $(Q)$ per $p$ dividatur, etiam in $\frac{(Q)}{p}$ dari ad minimum unum coefficientem fractum cuius denominator implicet factorem $p$ (puta coefficientem primum $\frac{1}{p}$).

\SourceLeaf{40}

Iam facile perspicitur, in $(P)$ datum iri terminum unum, fractum, cuius denominator involvat \emph{plures} dimensiones ipsius $p$ quam denominatores omnium similium praecedentium, et \emph{non pauciores} quam denominatores omnium sequentium; sit hic terminus $=Gx^g$, et multitudo dimensionum ipsius $p$ in denominatore ipsius $G,=t$. Similis terminus dabitur in $\frac{(Q)}{p}$ qui sit $=\varGamma x^\gamma$ et multitudo dimensionum ipsius $p$ in denominatore ipsius $\varGamma,=\tau$. Manifesto hic erit $t+\tau$ ad minimum $=2$. His ita praeparatis, terminus $x^{g+\gamma}$ producti ex $(P)$ et $(Q)$ coefficientem habebit fractum, cuius denominator $t+\tau-1$ dimensiones ipsius $p$ involvet, id quod ita demonstratur.

Sint termini qui in $(P)$ terminum $Gx^g$ praecedunt, ${}^{\prime}Gx^{g+1}$, ${}^{\prime\prime}Gx^{g+2}$ etc. sequentes vero $G^{\prime}x^{g-1}$, $G^{\prime\prime}x^{g-2}$ etc.; similiterque in $\frac{(Q)}{p}$ praecedant terminum $\varGamma x^\gamma$ termini ${}^{\prime}\varGamma x^{\gamma+1}$, ${}^{\prime\prime}\varGamma x^{\gamma+2}$ etc. sequantur autem termini $\varGamma^{\prime}x^{\gamma-1}$, $\varGamma^{\prime\prime}x^{\gamma-2}$ etc. Tum constat in producto ex $(P)$, $\frac{(Q)}{p}$ coefficientem termini $x^{g+\gamma}$ fore

\[
\begin{aligned}
&=G\varGamma+{}^{\prime}G\varGamma^{\prime}+{}^{\prime\prime}G\varGamma^{\prime\prime}+\text{etc.}\\
&\phantom{=G\varGamma}\mathord{+}{}^{\prime}\varGamma G^{\prime}+{}^{\prime\prime}\varGamma G^{\prime\prime}+\text{etc.}
\end{aligned}
\]

Pars $G\varGamma$ erit fractio quae si per numeros quam minimos exprimitur in denominatore $t+\tau$ dimensiones ipsius $p$ involvit, reliquae autem partes si sunt fractae, in denominatore pauciores dimensiones numeri $p$ implicabunt, quoniam omnes sunt producta e binis factoribus quorum alter non plures quam $t$, alter vero pauciores quam $\tau$ dimensiones ipsius $p$ implicat; vel alter non plures quam $\tau$, alterque pauciores quam $t$. Hinc $G\varGamma$ erit formae $\frac{e}{fp^{t+\tau}}$ reliquarum vero summa formae $\frac{e^{\prime}}{f^{\prime}p^{t+\tau-\delta}}$ ubi $\delta$ positivus et $e,f,f^{\prime}$ a factore $p$ liberi: quare omnium summa erit $=\frac{ef^{\prime}+e^{\prime}fp^\delta}{ff^{\prime}p^{t+\tau}}$ cuius numerator per $p$ non divisibilis, adeoque denominator per nullam reductionem pauciores dimensiones quam $t+\tau$ obtinere potest. Hinc coefficiens termini $x^{g+\gamma}$ in producto ex $(P),(Q)$ erit

\[=\frac{ef^{\prime}+e^{\prime}fp^\delta}{ff^{\prime}p^{t+\tau-1}}.\]

\noindent\emph{i. e. fractio} cuius denominator $t+\tau-1$ dimensiones ipsius $p$ implicat.\par
\noindent\mbox{\emph{Q. E. D.}}

\SourceLeaf{41}

\Article{43}

\emph{Congruentia $m^{ti}$ gradus}

\[Ax^m+Bx^{m-1}+Cx^{m-2}+\emph{etc.}+Mx+N\equiv0\]

\noindent\emph{cuius modulus est numerus primus $p$, ipsum $A$ non metiens, pluribus quam $m$ modis diversis solvi non potest, sive plures quam $m$ radices secundum $p$ incongruas non habet} (Vid. artt. 25, 26).

Si quis neget, ponamus dari congruentias diversorum graduum $m,n$ etc. quae plures quam $m,n$ etc. radices habeant, sitque minimus gradus $m$, ita ut omnes similes congruentiae inferiorum graduum theoremati nostro sint consentaneae. Quod quum de primo gradu iam supra sit demonstratum (art. 26), manifestum est, $m$ fore aut $=2$ aut maiorem. Admittet itaque congruentia

\[Ax^m+Bx^{m-1}+\text{etc.}+Mx+N\equiv0\]

\noindent saltem $m+1$ radices, quae sint $x\equiv\alpha,x\equiv\beta,x\equiv\gamma$ etc., ponamusque id quod licet omnes numeros $\alpha,\beta,\gamma$ etc. esse positivos et minores quam $p$, omniumque minimum $\alpha$. Iam in congruentia proposita substituatur pro $x$, $y+\alpha$, transeatque inde in hanc

\[A^{\prime}y^m+B^{\prime}y^{m-1}+C^{\prime}y^{m-2}....+M^{\prime}y+N^{\prime}\equiv0\]

Tum manifestum est, huic congruentiae satisfieri, si ponatur $y\equiv0$, aut $\equiv\beta-\alpha$, aut $\equiv\gamma-\alpha$ etc., quae radices omnes erunt diversae, numerusque earum $=m+1$. At ex eo quod $y\equiv0$ est radix, sequitur, $N^{\prime}$ per $p$ divisibilem fore. Quare etiam haec expressio

\[y(A^{\prime}y^{m-1}+B^{\prime}y^{m-2}+\text{etc.}+M^{\prime})\text{ fiet }\equiv0\ (\mathrm{mod.}p),\]

\noindent si ipsi $y$ unus ex $m$ valoribus $\beta-\alpha,\gamma-\alpha$ etc. tribuitur, qui omnes sunt $>0$ et $<p$, adeoque in omnibus hisce casibus etiam

\[A^{\prime}y^{m-1}+B^{\prime}y^{m-2}+\text{etc.}+M^{\prime}\text{ fiet }\equiv0\ \text{(art. 22)}\]

\noindent\emph{i. e.} congruentia \qquad $A^{\prime}y^{m-1}+B^{\prime}y^{m-2}+\text{etc.}+M^{\prime}\equiv0$

\noindent quae est gradus $m-1^{\mathrm{ti}}$, $m$ radices habet et proin theoremati nostro adversatur (patet enim facile, $A^{\prime}$ fore $=A$, adeoque per $p$ non divisibilem, uti requiritur) licet supposuerimus, omnes congruentias inferioris gradus quam $m^{\mathrm{ti}}$, theoremati consentire. \mbox{\emph{Q. E. A.}}

\SourceLeaf{42}

\Article{44}

Quamvis hic supposuerimus, modulum $p$ non metiri coefficientem termini summi, tamen theorema ad hunc casum non restringitur. Si enim primus coefficiens sive etiam aliqui sequentium per $p$ divisibiles essent, hi termini tuto reiici possent, congruentiaque tandem ad inferiorem gradum deprimeretur, ubi coefficiens primus per $p$ non amplius foret divisibilis, siquidem non omnes coefficientes per $p$ dividi possunt; in quo casu congruentia foret identica atque incognita prorsus indeterminata.

Theorema hoc primum ab ill. La Grange propositum atque demonstratum est (\emph{M\'em. de l'Ac. de Berlin, Ann\'ee} 1768 \emph{p.} 192). Exstat etiam in dissert. ill. Le Gendre, \emph{Recherches d'Analyse ind\'etermin\'ee, Hist. de l'Acad. de Paris} 1785 \emph{p.} 466. Ill. Euler in \emph{Nov. Comm. Ac. Petr.} XVIII \emph{p.} 93 demonstravit congruentiam $x^n-1\equiv0$ plures quam $n$ radices diversas habere non posse. Quae quamvis sit particularis, tamen methodus qua vir summus usus est omnibus congruentiis facile adaptari potest. Casum adhuc magis limitatum iam antea absolverat, \emph{Comm. nov. Ac. Petr.} V \emph{p.} 6, sed haec methodus generaliter adhiberi nequit. Infra Sect. VIII alio adhuc modo theorema demonstrabimus; at quantumvis diversae primo aspectu omnes hae methodi videri possint, periti qui comparare eas voluerint facile certiores fient omnes eidem principio superstructas esse. Ceterum quum hoc theorema hic tantum tamquam lemma sit considerandum, neque completa expositio huc pertineat: de modulis compositis seorsim agere supersedemus.

\BookRule{0.28\linewidth}

\clearpage
\pdfbookmark[0]{Sectio tertia}{orig-section-three}\hypertarget{orig-section-three}{}\zlabel{orig-section-three}
%% ---- begin sections/source/physical043_046.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{43}\begin{center}
{\Large SECTIO TERTIA}\par\bigskip
{\small DE}\par\bigskip
{\Large RESIDUIS POTESTATUM.}
\end{center}

\begin{center}\rule{0.09\linewidth}{0.3pt}\end{center}

\begin{center}\small\emph{Residua terminorum progressionis geometricae ab unitate incipientis constituunt seriem periodicam.}\end{center}

\Article{45}

\textsc{Theorema.} \emph{In omni progressione geometrica $1,a,aa,a^3$ etc. praeter primum $1$, alius adhuc datur terminus $a^t$, secundum modulum $p$ ad $a$ primum unitati congruus, cuius exponens $t<p$.}

\emph{Demonstr.} Quoniam modulus $p$ ad $a$, adeoque ad quamvis ipsius $a$ potestatem est primus, nullus progressionis terminus erit $\equiv0\ (\mathrm{mod.}p)$, sed quivis alicui ex his numeris $1,2,3....p-1$ congruus. Quorum multitudo quum sit $p-1$, manifestum est, si plures quam $p-1$ progressionis termini considerentur, omnes residua minima diversa habere non posse. Quocirca inter terminos $1,a,aa,a^3....a^{p-1}$ bini ad minimum congrui invenientur. Sit itaque $a^m\equiv a^n$ et $m>n$, fietque dividendo per $a^n$, $a^{m-n}\equiv1$ (art. 22) ubi $m-n<p$, et $>0$.\par
\noindent\mbox{\emph{Q. E. D.}}

\emph{Ex.} In progressione $2,4,8$ etc. terminus primus qui secundum modulum $13$ unitati est congruus, invenitur $2^{12}=4096$. At secundum modulum $23$ in eadem progressione fit $2^{11}=2048\equiv1$. Similiter numeri $5$ potestas sexta, $15625$, unitati congrua secundum modulum $7$, quinta vero, $3125$, secundum $11$. In aliis igitur casibus potestas exponentis minoris quam $p-1$ unitati congrua evadit, in aliis contra usque ad potestatem $p-1^{\mathrm{tam}}$ ascendere necesse est.

\SourceLeaf{44}\Article{46}

Quando progressio ultra terminum qui unitati est congruus continuatur, eadem quae ab initio habebantur residua prodeunt iterum. Scilicet si $a^t\equiv1$, erit $a^{t+1}\equiv a,a^{t+2}\equiv aa$ etc. donec ad terminum $a^{2t}$ perveniatur, cuius residuum minimum iterum erit $\equiv1$, atque residuorum \emph{periodum} denuo inchoat. Habetur itaque periodus $t$ residua comprehendens, quae simulac finita est ab initio semper repetitur; neque alia residua quam quae in hac periodo continentur in tota progressione occurrere possunt. Generaliter erit $a^{mt}\equiv1$, et $a^{mt+n}\equiv a^n$, id quod per designationem nostram ita exhibetur:

\[\text{\emph{Si }}r\equiv\rho\ (mod.\,t),\quad\text{\emph{erit}}\quad a^r\equiv a^\rho\ (mod.\,p).\]

\Article{47}

Petitur ex hoc theoremate compendium potestatum quantumvis magno exponente affectarum residua expedite inveniendi, simulac potestas unitati congrua innotescat. Si \emph{ex. gr.} residuum e divisione potestatis $3^{1000}$ per $13$ oriundum quaeritur, erit propter $3^3\equiv1\ (\mathrm{mod.}\ 13)$, $t\equiv3$; quare quum sit $1000\equiv1\ (\mathrm{mod.}\ 3)$, erit $3^{1000}\equiv3\ (\mathrm{mod.}\ 13)$.

\Article{48}

Quando $a^t$ est \emph{infima} potestas unitati congrua (praeter $a^{0}=1$, ad quem casum hic non respicimus), illi $t$ termini, residuorum periodum constituentes omnes erunt diversi, uti ex demonstratione art. 45 nullo negotio perspicitur. Tum autem propositio art. 46 converti potest; scilicet si $a^m\equiv a^n\ (\mathrm{mod.}p)$, erit $m\equiv n\ (\mathrm{mod.}t)$. Si enim $m,n$ secundum modulum $t$ incongrui essent, residua eorum minima $\mu,\nu$ diversa forent. At $a^\mu\equiv a^m,a^\nu\equiv a^n$, quare $a^\mu\equiv a^\nu$ \emph{i. e.} non omnes potestates infra $a^t$ incongruae forent contra hypoth.

Si itaque $a^k\equiv1\ (\mathrm{mod.}p)$, erit $k\equiv0\ (\mathrm{mod.}t)$ \emph{i. e.} $k$ per $t$ divisibilis.

Hactenus de modulis quibuscunque si modo ad $a$ sint primi diximus. Iam modulos qui sunt numeri absolute primi seorsim consideremus atque huic fundamento investigationem generaliorem postea superstruamus.

\SourceLeaf{45}\begin{center}\small\emph{Considerantur primo moduli qui sunt numeri primi.}\end{center}

\Article{49}

\textsc{Theorema.} \emph{Si $p$ est numerus primus ipsum $a$ non metiens, atque $a^t$ infima ipsius $a$ potestas secundum modulum $p$ unitati congrua, exponens $t$ aut erit $=p-1$ aut pars aliquota huius numeri.}

Conferantur exempla art. 45.

\emph{Demonstr.} Quum iam ostensum sit, $t$ esse aut $=p-1$, aut $<p-1$, superest, ut in posteriori casu $t$ semper ipsius $p-1$ partem aliquotam esse evincatur.

I. Colligantur residua minima positiva omnium horum terminorum $1,a,aa....a^{t-1}$, quae per $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. designentur, ita ut sit $\alpha=1,\alpha^{\prime}\equiv a,\alpha^{\prime\prime}\equiv aa$ etc. Perspicuum est, haec omnia fore diversa, si enim duo termini $a^m,a^n$ eadem praeberent, foret (supponendo $m>n$) $a^{m-n}\equiv1$ atque $m-n<t$, \mbox{\emph{Q. E. A.}} quum nulla inferior potestas quam $a^t$ unitati sit congrua (\emph{hyp.}). Porro omnes $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. in serie numerorum $1,2,3...p-1$ continentur, quam tamen non exhaurient, quum $t<p-1$. Complexum omnium $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. per $(A)$ designabimus. Comprehendet igitur $(A)$ terminos $t$.

II. Accipiatur numerus quicunque $\beta$ ex his $1,2,3...p-1$, qui in $(A)$ desit. Multiplicetur $\beta$ per omnes $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc., sintque residua minima inde oriunda $\beta,\beta^{\prime},\beta^{\prime\prime}$ etc., quorum numerus etiam erit $t$. At haec residua tum inter se quam ab omnibus $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. erunt diversa. Si enim \emph{prior} assertio falsa esset, haberetur $\beta a^m\equiv\beta a^n$ adeoque dividendo per $\beta$, $a^m\equiv a^n$, contra ea quae modo demonstravimus: si vero \emph{posterior}, haberetur $\beta a^m\equiv a^n$, unde, quando $m<n$, $\beta\equiv a^{n-m}$ \emph{i. e.} $\beta$ alicui ex his $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. congruus contra hyp.; quando vero $m>n$, sequitur multiplicando per $a^{t-m}$, $\beta a^t\equiv a^{t+n-m}$, sive propter $a^t\equiv1$, $\beta\equiv a^{t+n-m}$, quae est eadem absurditas. Designetur complexus omnium $\beta,\beta^{\prime},\beta^{\prime\prime}$ etc. quorum multitudo $=t$, per $(B)$, habebunturque iam $2t$ numeri ex his $1,2,3...p-1$. Quodsi igitur $(A)$ et $(B)$ omnes hos numeros complectuntur, fit $\frac{p-1}{2}=t$ adeoque theorema demonstratum.

III. Si vero aliqui adhuc deficiunt, sit horum aliquis $\gamma$. Per hunc multiplicentur omnes $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc., productorumque residua minima sint $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ etc.; omnium complexus per $(C$ designetur. $(C)$ igitur comprehendet $t$ numeros ex his $1,2,3...p-1$, qui omnes tum inter se quam a numeris in $(A)$ et $(B)$
\SourceLeaf{46}contentis erunt diversi. Assertiones priores eodem modo demonstrantur ut in II, tertia ita. Si esset $\gamma a^m\equiv\beta a^n$, fieret $\gamma\equiv\beta a^{n-m}$, aut $\equiv\beta a^{t+n-m}$ prout $m<n$, aut $>n$, in utroque casu $\gamma$ alicui ex $(B)$ congrua contra hyp. Habentur igitur $3t$ numeri ex his $1,2,3...p-1$, atque si nulli amplius desunt, fiet $t=\frac{p-1}{3}$ adeoque theorema erit demonstratum.

IV. Si vero etiamnum aliqui desunt, eodem modo ad quartum numerorum complexum $(D)$ progrediendum erit etc. Patet vero quoniam numerorum $1,2,3....p-1$ multitudo est finita, tandem eam exhaustum iri, adeoque multiplum ipsius $t$ fore: quare $t$ erit pars aliquota numeri $p-1$. \mbox{\emph{Q. E. D.}}

\begin{center}\small\emph{Fermatii Theorema.}\end{center}

\Article{50}

Quum igitur $\frac{p-1}{t}$ sit integer, sequitur evehendo utramque partem congruentiae $a^t\equiv1$ ad potestatem exponentis $\frac{p-1}{t}$, $a^{p-1}\equiv1$, \emph{sive $a^{p-1}-1$ semper per $p$ divisibilis est, quando $p$ est primus ipsum $a$ non metiens.}

Theorema hoc quod tum propter elegantiam tum propter eximiam utilitatem omni attentione dignum, ab inventore \emph{theorema Fermatianum} appellari solet. Vid. \emph{Fermatii Opera Mathem. Tolosae} 1679 \emph{fol. p.} 163. Demonstrationem inventor non adiecit, quam tamen in potestate sua esse professus est. Ill. Euler primus demonstrationem publici iuris fecit, in diss. cui titulus \emph{Theorematum quorundam ad numeros primos spectantium demonstratio, Comm. Acad. Petrop. T.} VIII\begingroup\renewcommand{\thefootnote}{*)}\footnote{In comment. anteriore vir summus ad scopum nondum pervenerat. \emph{Comm. Petr. T.} VI \emph{p.} 106. --- In controversia famosa inter Maupertuis et Konig, a principio actionis minimae orta, sed mox ad res heterogeneas egressa, K\"onig in manibus se habere dixit autographum Leibnitianum, in quo demonstratio huius theorematis cum Euleriana prorsus conspirans contineatur. \emph{Appel au public. p.} $106$. Licet vero fidem huic testimonio denegare nolimus, certe Leibnitius inventum suum numquam publicavit. Conf. \emph{Hist. de l'Ac. de Prusse, A.} 1750 \emph{p.} 530.}\endgroup. Innititur ista evolutioni potestatis $(a+1)^p$, ubi ex coefficientium forma facillime deducitur $(a+1)^p-a^p-1$ semper per $p$ fore divisibilem, adeoque $(a+1)^p-(a+1)$ per $p$ divisibilem fore, quando $a^p-a$ per $p$ sit divisibilis. Iam quia $1^p-1$ semper per $p$ divisibilis est, etiam $2^p-2$ semper erit; hinc etiam $3^p-3$ etc. generaliterque $a^p-a$. Quodsi itaque $p$ ipsum $a$ non metitur, etiam $a^{p-1}-1$ per $p$ divisibilis erit. Haec sufficient ad methodi indolem declarandam. Clar. Lambert similem demonstrationem tradidit in \emph{Actis Erudit.} 1769

%% ---- begin sections/source/physical047_050.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{47}\emph{p.} 109. Quia vero evolutio potestatis binomii a theoria numerorum satis aliena esse videbatur, aliam demonstrationem ill. Euler investigavit quae exstat \emph{Comment. nov. Petr. T.} VII \emph{p.} 70, atque cum ea quam nos art. praec. exposuimus prorsus convenit. In sequentibus adhuc aliae quaedam se nobis offerent. Hoc loco unam superaddere liceat, quae similibus principiis innititur, uti prima ill. Euleri. Propositio sequens, cuius casus tantum particularis est theorema nostrum, etiam ad alias investigationes infra adhibebitur.

\Article{51}

\emph{Polynomii $a+b+c+\mathit{etc.}$ potestas $p^{ta}$ secundum modulum $p$ est}

\[\equiv a^p+b^p+c^p+\mathit{etc.}\]

\noindent\emph{siquidem $p$ est numerus primus.}

\emph{Demonstr.} Constat potestatem $p^{\mathrm{tam}}$ polynomii $a+b+c+\text{etc.}$ esse compositam e partibus formae $\varkappa a^\alpha b^\beta c^\gamma$ etc. ubi $\alpha+\beta+\gamma\text{ etc.}=p$, et $\varkappa$ designat, quot modis $p$ res, quarum $\alpha,\beta,\gamma$ etc. respective sunt $=a,b,c$ etc. permutari possint. At supra art. 41 ostendimus, hunc numerum semper esse per $p$ divisibilem, nisi omnes res sint aequales, \emph{i. e.} nisi aliquis numerorum $\alpha,\beta,\gamma$ etc. sit $=p$ reliqui vero $=0$. Unde sequitur omnes ipsius $(a+b+c+\text{etc.})^p$ partes, praeter has $a^p,b^p,c^p$ etc., per $p$ divisibiles esse; quae igitur quando de congruentia secundum modulum $p$ agitur, tuto omitti poterunt, fietque

\[(a+b+c+\mathrm{etc.})^p\equiv a^p+b^p+c^p+\mathrm{etc.}\quad\text{\emph{Q. E. D.}}\]

Quodsi iam omnes quantitates $a,b,c$ etc. $=1$ ponuntur, numerusque earum $=k$, fiet $k^p\equiv k$ uti in art. praec.

\begin{center}\emph{Quot numeris respondeant periodi, in quibus terminorum multitudo est divisor datus numeri $p-1$.}\end{center}

\Article{52}

Quoniam igitur alii numeri quam qui sunt divisores ipsius $p-1$ nequeunt esse exponentes potestatum infimarum ad quas evecti numeri aliqui unitati congrui fiunt, quaestio sese offert, num omnes ipsius $p-1$ divisores ad hoc sint idonei, atque, quando omnes numeri per $p$ non divisibiles secundum exponentem infimae suae potestatis unitati congruae classificentur, quot ad singulos exponentes sint perventuri. Ubi statim observare convenit, sufficere, si omnes numeri
\SourceLeaf{48}positivi ab $1$ usque ad $p-1$ considerentur; manifestum enim est, numeros congruos ad eandem potestatem elevari debere, quo unitati fiant congruae, adeoque numerum quemcunque ad eundem exponentem esse referendum ad quem residuum suum minimum positivum. Quocirca in id nobis erit incumbendum, ut quomodo hoc respectu numeri $1,2,3\GaussFourDots p-1$ inter singulos factores numeri $p-1$ distribuendi sint eruamus. Brevitatis gratia, si $d$ est unus e divisoribus numeri $p-1$ (ad quos etiam $1$ et $p-1$ referendi), per $\psi d$ designabimus multitudinem numerorum positivorum ipso $p$ minorum quorum potestas $d^{\mathrm{ta}}$ est infima unitati congrua.

\Article{53}

Quo facilius haec disquisitio intelligi possit, exemplum apponimus. Pro $p=19$ distribuentur numeri $1,2,3\GaussFourDots18$ inter divisores numeri $18$ hoc modo:

\[
\begin{array}{r|l}
1 & \phantom{1}1.\\
2 & 18.\\
3 & \phantom{1}7,\ 11.\\
6 & \phantom{1}8,\ 12.\\
9 & \phantom{1}4,\ 5.\ 6,\ 9,\ 16,\ 17.\\
18 & \phantom{1}2,\ 3,\ 10,\ 13.\ 14,\ 15.
\end{array}
\]

In hoc igitur casu fit $\psi1=1$, $\psi2=1$, $\psi3=2$, $\psi6=2$, $\psi9=6$, $\psi18=6$. Ubi exigua attentio docet, totidem ad quemvis exponentem pertinere, quot dentur numeri hoc non maiores ad ipsumque primi, sive esse in hoc certe casu, retento signo art. 39, $\psi d=\phi d$. Hanc autem observationem generaliter veram esse ita demonstramus.

I. Si numerus aliquis habetur, $a$, ad exponentem $d$ \emph{pertinens} (\emph{i. e.} cuius potestas $d^{\mathrm{ta}}$ unitati congrua, omnes inferiores incongruae), omnes huius potestates $aa,a^3,a^4\GaussFourDots a^d$ sive ipsarum residua minima proprietatem priorem etiam possidebunt (ut potestas ipsarum $d^{\mathrm{ta}}$ unitati sit congrua) et quum hoc ita etiam exprimi possit, residua minima numerorum $a,aa,a^3\GaussFourDots a^d$ (quae omnia sunt diversa) esse radices congruentiae $x^d\equiv1$, haec autem plures quam $d$ radices diversas habere nequeat, manifestum est, praeter numerorum $a,aa,a^3\GaussFourDots a^d$ residua minima alios numeros inter $1$ et $p-1$ incl. non dari quorum potestates ex\SourceLeaf{49}ponentis $d$ congruae sint unitati. Hinc patet omnes numeros ad exponentem $d$ pertinentes inter residua minima numerorum $a,aa,a^3\GaussFourDots a^d$ reperiri. Quales vero sint, quantaque eorum multitudo, ita definitur. Si $k$ est numerus ad $d$ primus, omnes potestates ipsius $a^k$, quarum exponentes $<d$, unitati non erunt congrui: esto enim $\frac{1}{k}\,(\operatorname{mod.}d)\equiv m$ (vid. art. 31) eritque $a^{km}\equiv a$; quare si potestas $e^{\mathrm{ta}}$ ipsius $a^k$ unitati esset congrua atque $e<d$, foret etiam $a^{kme}\equiv1$ et hinc $a^e\equiv1$ contra hyp. Hinc manifestum est, residuum minimum ipsius $a^k$ ad exponentem $d$ pertinere. Si vero $k$ divisorem aliquem, $\delta$, cum $d$ communem habet, ipsius $a^k$ residuum minimum ad exponentem $d$ non pertinet; quoniam tum potestas ${\frac{d}{\delta}}^{\mathrm{ta}}$ iam unitati fit congrua (erit enim $\frac{kd}{\delta}$ per $d$ divisibilis, sive $\equiv0\,(\operatorname{mod.}d)$ adeoque $a^{\frac{kd}{\delta}}\equiv1$). Hinc colligitur, totidem numeros ad exponentem $d$ pertinere quot numerorum $1,2,3\GaussFourDots d$ ad $d$ sint primi. At memorem esse oportet, hanc conclusionem innixam esse suppositioni, unum numerum $a$ iam haberi ad exponentem $d$ pertinentem. Quamobrem dubium remanet, fierine possit ut ad aliquem exponentem nullus omnino numerus pertineat; conclusioque eo limitatur ut $\psi d$ sit vel $=0$ vel $=\phi d$.

\Article{54}

II. Iam sint omnes divisores numeri $p-1$ hi: $d,d^{\prime},d^{\prime\prime}$ etc. eritque, quia omnes numeri $1,2,3\GaussFourDots p-1$ inter hos sunt distributi,

\[\psi d+\psi d^{\prime}+\psi d^{\prime\prime}+\text{etc.}=p-1\]

At in art. 40 demonstravimus esse

\[\phi d+\phi d^{\prime}+\phi d^{\prime\prime}+\text{etc.}=p-1\]

atque ex art. praec. sequitur $\psi d$ ipsi $\phi d$ aut aequalem aut ipso minorem esse, maiorem esse non posse, similiterque de $\psi d^{\prime}$ et $\phi d^{\prime}$, etc. Si itaque aliquis terminus ex his $\psi d,\psi d^{\prime},\psi d^{\prime\prime}$ etc. termino respondente ex his $\phi d,\phi d^{\prime},\phi d^{\prime\prime}$, esset minor (sive etiam plures) illorum summa summae horum aequalis esse non posset. Unde tandem concludimus $\psi d$ \emph{ipsi $\phi d$ semper esse aequalem}, adeoque a magnitudine ipsius $p-1$ non pendere.

\Article{55}

Maximam autem attentionem meretur casus particularis propositionis prae\SourceLeaf{50}cedentis scilicet \emph{semper dari numeros quorum nulla potestas inferior quam $p-1^{ta}$ unitati congrua}, et quidem totidem inter $1$ et $p-1$ quot infra $p-1$ sint numeri ad $p-1$ primi. Cuius theorematis demonstratio quum minime tam obvia sit quam primo aspectu videri possit, propter theorematis dignitatem liceat aliam adhuc adiicere a praecedente aliquantum diversam, quandoquidem methodorum diversitas ad res obscuriores illustrandas plurimum conferre solet. Resolvatur $p-1$ in factores suos primos fiatque $p-1=a^\alpha b^\beta c^\gamma$ etc., designantibus $a,b,c$ etc. numeros primos inaequales. Tum theorematis demonstrationem per sequentia absolvemus:

I. Semper inveniri posse numerum $A$ (aut plures) ad exponentem $a^\alpha$ pertinentem, similiterque numeros $B,C$ etc. ad exponentes $b^\beta,c^\gamma$ etc. respective pertinentes.

II. Productum ex omnibus numeris $A,B,C$ etc. (sive huius producti residuum minimum) ad exponentem $p-1$ pertinere. Haec autem ita demonstramus.

I. Sit $g$ numerus aliquis ex his $1,2,3\ldots p-1$, congruentiae $x^{\frac{p-1}{a}}\equiv1\,(\operatorname{mod.}p)$ \emph{non} satisfaciens, omnes enim hi numeri congruentiae huic, cuius gradus $<p-1$, satisfacere nequeunt. Tum dico si potestas ${\frac{p-1}{a^\alpha}}^{\mathrm{ta}}$ ipsius $g$ ponatur $\equiv h$, hunc numerum, sive eius residuum minimum ad exponentem $a^\alpha$ pertinere.

Namque patet potestatem $a^{\alpha\,\mathrm{tam}}$ ipsius $h$ congruam fore potestati $p-1^{\mathrm{tae}}$ ipsius $g$ \emph{i. e.} unitati, potestas vero $a^{\alpha-1\,\mathrm{ta}}$ ipsius $h$ congrua erit potestati ${\frac{p-1}{a}}^{\mathrm{tae}}$ ipsius $g$, \emph{i. e.} unitati erit incongrua, multoque minus potestates $a^{\alpha-2},\ a^{\alpha-3\,\mathrm{tae}}$ etc. ipsius $h$ unitati congruae esse possunt. At exponens infimae potestatis ipsius $h$, unitati congruae, sive exponens ad quam pertinet $h$, numerum $a^\alpha$ metiri debet (art. 48). Quare quum $a^\alpha$ per alios numeros divisibilis non sit quam per se ipsum, atque per inferiores ipsius $a$ potestates, necessario $a^\alpha$ erit exponens ad quem $h$ pertinet. \mbox{\emph{Q. E. D.}} Per similem methodum demonstratur, dari numeros ad exponentes $b^\beta,c^\gamma$ etc. pertinentes.

II. Si supponimus, productum ex omnibus $A,B,C$ etc. non ad exponentem $p-1$, sed ad minorem $t$ pertinere, $t$ ipsum $p-1$ metietur (art. 48), sive erit $\frac{p-1}{t}$ integer unitate maior. Facile autem perspicitur, hunc quotientem vel esse unum e numeris primis $a,b,c$ etc. vel saltem per aliquem eorum divisibilem (art. 17), \emph{ex. gr.} per $a$, de reliquis enim simile est ratiocinium.

%% ---- begin sections/source/physical051_054.tex (inlined; the line after its last line continues the line that input it)
% Physical source leaf 051, printed46; article55 proofII continuation.
\SourceLeaf{51}
Metietur itaque $t$ ipsum $\frac{p-1}{a}$; quare productum $ABC$ etc. etiam ad potestatem ${\frac{p-1}{a}}^{\mathrm{tam}}$ elevatum unitati erit congruum (art. 46). Sed perspicuum est singulos $B,C$, etc. (exemto ipso $A$) ad potestatem ${\frac{p-1}{a}}^{\mathrm{tam}}$ elevatos unitati congruos fieri, quum exponentes $b^\beta,c^\gamma$ etc. ad quos singuli pertinent ipsum $\frac{p-1}{a}$ metiantur. Hinc erit
\[A^{\frac{p-1}{a}}B^{\frac{p-1}{a}}C^{\frac{p-1}{a}}\text{ etc.}\equiv A^{\frac{p-1}{a}}\equiv1.\]
Unde sequitur exponentem ad quem $A$ pertinet ipsum $\frac{p-1}{a}$ metiri debere (art. 48), \emph{i. e.} $\frac{p-1}{a^{\alpha+1}}$ esse integrum; at $\frac{p-1}{a^{\alpha+1}}=\frac{b^\beta c^\gamma\text{ etc.}}{a}$ integer esse nequit (art 15). Unde tandem concludere oportet, suppositionem nostram consistere non posse, \emph{i. e.} productum $ABC$ etc. revera ad exponentem $p-1$ pertinere. \emph{Q. E. D.}

Demonstratio posterior priori aliquantulum prolixior esse videtur, prior contra posteriori minus directa.

\Article{56}
Hoc theorema insigne exemplum suppeditat, quanta circumspectione in theoria numerorum saepenumero opus sit, ne, quae non sunt, pro certis assumamus. Celeb. Lambert in diss. iam supra laudata \emph{Acta Erudit.} 1769 \emph{p.} 127 huius propositionis mentionem facit sed demonstrationis ne necessitatem quidem attigit. Nemo vero demonstrationem tentavit praeter summum Eulerum, \emph{Comment. nov. Ac. Petrop. T.} XVIII ad annum 1773, \emph{Demonstrationes circa residua ex divisione potestatum per numeros primos resultantia} p. 85 seqq. vid. imprimis art. 37 ubi de demonstrationis necessitate fusius locutus est. At demonstratio quam Vir sagacissimus exhibuit duos defectus habet. Alterum quod art. 31 et sqq. tacite supponit, congruentiam $x^n\equiv1$ (translatis ratiociniis illic adhibitis in nostra signa) revera $n$ radices diversas habere, quamquam ante nihil aliud fuerit demonstratum quam quod \emph{plures} habere nequeat; alterum, quod formulam art. 34 per inductionem tantummodo deduxit.

\begin{center}\emph{Radices primitivae, bases, indices.}\end{center}

\Article{57}
Numeros ad exponentem $p-1$ pertinentes \emph{radices primitivas} cum ill. Eulero vocabimus. Si igitur $a$ est radix primitiva, potestatum $a,aa,a^3\ldots a^{p-1}$
% Physical source leaf 052, printed47; same sentence continues.
\SourceLeaf{52}
residua minima omnia erunt diversa; unde facile deducitur, inter haec omnes numeros $1,2,3,\ldots p-1$, qui totidem sunt multitudine quot illa residua minima, reperiri debere, i. e. quemvis numerum per $p$ non divisibilem potestati alicui ipsius $a$ congruum esse. Insignis haec proprietas permagnae est utilitatis, operationesque arithmeticas, ad congruentias pertinentes, haud parum sublevare potest, simili fere modo, ut logarithmorum introductio operationes arithmeticae vulgaris. Radicem aliquam primitivam, $a$, ad lubitum pro \emph{basi} adoptabimus, ad quam omnes numeros per $p$ non divisibiles referemus, et si fuerit $a^e\equiv b\,(\operatorname{mod.}p)$, $e$ ipsius $b$ \emph{indicem} vocabimus. \emph{Ex. gr.} si pro modulo $19$, radix primitiva $2$ pro basi assumatur respondebunt

\begin{center}
\begingroup\small\setlength{\tabcolsep}{1.5pt}
\begin{tabular}{@{}l*{18}{r}@{}}
numeris & 1. & 2. & 3. & 4. & 5. & 6. & 7. & 8. & 9. & 10. & 11. & 12. & 13. & 14. & 15. & 16. & 17. & 18.\\
indices & 0. & 1. & 13. & 2. & 16. & 14. & 6. & 3. & 8. & 17. & 12. & 15. & 5. & 7. & 11. & 4. & 10. & 9.
\end{tabular}
\endgroup
\end{center}

Ceterum patet, manente basi, cuique numero plures indices convenire, sed hos omnes secundum modulum $p-1$ fore congruos; quamobrem quoties de indicibus sermo erit, qui secundum modulum $p-1$ sunt congrui pro aequivalentibus habebuntur, simili modo uti numeri ipsi, quando secundum modulum $p$ sunt congrui, tamquam aequivalentes spectantur.

\begin{center}\emph{Algorithmus indicum.}\end{center}

\Article{58}
Theoremata ad indices pertinentia prorsus analoga sunt iis quae ad logarithmos spectant.

\emph{Index producti e quotcunque factoribus conflati congruus est summae indicum singulorum factorum secundum modulum $p-1$.}

\emph{Index potestatis numeri alicuius congruus est producto ex indice numeri dati in exponentem potestatis, secundum mod. $p-1$.}

Demonstrationes propter facilitatem omittimus.

Hinc perspicitur si tabulam construere velimus ex qua omnium numerorum indices pro modulis diversis desumi possint, ex hac tum omnes numeros modulo maiores, tum omnes compositos omitti posse. Specimen huius modi tabulae ad calcem operis huius adiectum est, \emph{Tab.} I, ubi in prima columna verticali positi sunt numeri primi primorumque potestates a $3$ usque ad $97$, qui tamquam moduli sunt spectandi, iuxta hos singulos numeri pro basi assumti; tum sequuntur indices numerorum primorum successivorum, quorum quini semper per parvulum
% Physical source seam052--053: outgoing in- / incoming tervallum.
intervallum\SourceLeaf{53} sunt disiuncti, eodemque ordine supra dispositi sunt numeri primi; ita ut quis index numero primo dato secundum modulum datum respondeat, facile tutoque inveniri possit.

Ita \emph{ex. gr.} si $p=67$ index numeri $60$, assumto $12$ pro basi erit
\[\equiv2\operatorname{Ind.}2+\operatorname{Ind.}3+\operatorname{Ind.}5\ (\operatorname{mod.}66)\equiv58+9+39\equiv40\]

\Article{59}
\emph{Index valoris cuiuscunque expressionis $\frac{a}{b}(\mathit{mod.}p.),$ (art. 31) congruus est secundum modulum $p-1$ differentiae indicum numeratoris $a$ et denominatoris $b$, siquidem numeri $a,b$ per $p$ non sunt divisibiles.}

Sit enim valor quicunque $c$: eritque $bc\equiv a\,(\operatorname{mod.}p)$; hinc
\[\operatorname{Ind.}b+\operatorname{Ind.}c\equiv\operatorname{Ind.}a\,(\operatorname{mod.}p-1)\]
adeoque
\[\operatorname{Ind.}c\equiv\operatorname{Ind.}a-\operatorname{Ind.}b\]

Si itaque tabula habetur, ex qua index cuique numero respondens pro quovis modulo primo, aliaque ex qua numerus ad indicem datum pertinens derivari possit, omnes congruentiae primi gradus facillimo negotio solvi poterunt, quoniam omnes reduci possunt ad tales, quarum modulus est numerus primus (art. 30).

\emph{E. g.} proposita congruentia
\[29x+7\equiv0\,(\operatorname{mod.}47)\quad\text{erit}\quad x\equiv\frac{-7}{29}(\operatorname{mod.}47)\]
Hinc
\[\operatorname{Ind.}x\equiv\operatorname{Ind.}-7-\operatorname{Ind.}29\equiv\operatorname{Ind.}40-\operatorname{Ind.}29\equiv15-43\equiv18(\operatorname{mod.}46)\]
At numerus cuius index $18$ invenitur $3$. Quare $x\equiv3\,(\operatorname{mod.}47)$. --- Tabulam secundam quidem non adiecimus: at huius vice alia defungi poterit uti Sect. VI ostendemus.

\begin{center}\emph{De radicibus congruentiae $x^n\equiv A$.}\end{center}

\Article{60}
Simili modo ut art. 31 radices congruentiarum primi gradus designavimus. in sequentibus etiam congruentiarum purarum altiorum graduum radices per signum exhibebimus. Uti scilicet ${}^{n}\!\surd A$ nihil aliud significat quam radicem aequationis $x^n=A$, ita apposito modulo per ${}^{n}\!\surd A\,(\operatorname{mod.}p)$ denotabitur radix quaecunque congruentiae $x^n\equiv A\,(\operatorname{mod.}p)$. Hanc expressionem ${}^{n}\!\surd A\,(\operatorname{mod.}p)$ tot valores habere dicemus, quot habet secundum $p$ incongruos, omnes enim qui secundum $p$
% Physical source leaf054, printed49; same sentence continues.
\SourceLeaf{54}
sunt congrui tamquam aequivalentes spectandi (art. 26). Ceterum patet, si $A,B$ secundum $p$ fuerint congrui, expressiones ${}^{n}\!\surd A,{}^{n}\!\surd B\,(\operatorname{mod.}p)$ aequivalentes fore.

Iam si ponitur ${}^{n}\!\surd A\equiv x\,(\operatorname{mod.}p)$, erit $n\operatorname{Ind.}x\equiv\operatorname{Ind.}A\,(\operatorname{mod.}p-1)$. Ex hac congruentia deducuntur ad praecepta sectionis praec. valores ipsius $\operatorname{Ind.}x$ atque ex his valores respondentes ipsius $x$. Facile vero perspicitur $x$ habere totidem valores, quot radices congruentia $n\operatorname{Ind.}x\equiv\operatorname{Ind.}A\,(\operatorname{mod.}p-1)$. Manifesto igitur ${}^{n}\!\surd A$ unum tantummodo valorem habebit quando $n$ ad $p-1$ est primus; quando vero numeri $n,p-1$ divisorem communem habent $\delta$, atque hic est maximus, $\operatorname{Ind.}x$ habebit $\delta$ valores incongruos secundum $p-1$, adeoque ${}^{n}\!\surd A$ totidem valores incongruos secundum $p$, siquidem $\operatorname{Ind.}A$ per $\delta$ est divisibilis. Qua conditione deficiente ${}^{n}\!\surd A$ nullum valorem realem habebit.

\emph{Exemplum.} Quaeruntur valores expressionis ${}^{15}\!\surd11\,(\operatorname{mod.}19)$. Solvi itaque debet congruentia $15\operatorname{Ind.}x\equiv\operatorname{Ind.}11\equiv6\,(\operatorname{mod.}18)$, invenienturque tres valores ipsius $\operatorname{Ind.}x\equiv4,10,16\,(\operatorname{mod.}18)$. His vero respondent valores ipsius $x$, $6,9,4$.

\Article{61}
Quantumvis expedita sit methodus haec quando tabulae necessariae adsunt, debemus tamen non oblivisci, indirectam eam esse. Operae igitur pretium erit inquirere quantum methodi directae polleant: trademusque hic ea quae ex praecedentibus hauriri possunt: alia, quae considerationes reconditiores postulant, ad sectionem VIII reservantes. Initium facimus a casu simplicissimo, ubi $A=1$, sive ubi radices congruentiae $x^n\equiv1\,(\operatorname{mod.}p)$ quaeruntur. Hic itaque, assumta radice quacunque primitiva pro basi, debet esse $n\operatorname{Ind.}x\equiv0\,(\operatorname{mod.}p-1)$. Quae congruentia, quando $n$ ad $p-1$ est primus, unam tantummodo radicem habebit, scilicet $\operatorname{Ind.}x\equiv0\,(\operatorname{mod.}p-1)$: quare \emph{in hocce casu} ${}^{n}\!\surd1\,(\operatorname{mod.}p)$ unicum valorem habet, scilicet $\equiv1$. Quando autem numeri $n,p-1$ habent divisorem communem (maximum) $\delta$, congruentiae $n\operatorname{Ind.}x\equiv0\,(\operatorname{mod.}p-1)$ solutio completa erit $\operatorname{Ind.}x\equiv0\,(\operatorname{mod.}\frac{p-1}{\delta})$ (V. art. 29), \emph{i. e.} $\operatorname{Ind.}x$ secundum modulum $p-1$ alicui ex his numeris
\[0,\frac{p-1}{\delta}.\ \frac{2(p-1)}{\delta},\frac{3(p-1)}{\delta},\GaussFourDots\frac{(\delta-1)(p-1)}{\delta}\]
congruus esse debebit, sive $\delta$ valores secundum modulum $p-1$ incongruos habebit; quare etiam $x$ in hocce casu $\delta$ valores diversos (secundum modulum

%% ---- begin sections/source/physical055_058.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{55}$p$ incongruos) habebit. Hinc perspicitur, expressionem ${}^{\delta}\!\surd {1}$ etiam $\delta$ valores diversos habere, quorum indices cum ante allatis prorsus conveniant. Quocirca expressio ${}^{\delta}\!\surd {1}\,(\operatorname{mod.}p)$ huic ${}^{n}\!\surd {1}\,(\operatorname{mod.}p)$ omnino aequivalet, i. e. congruentia $x^\delta\equiv1\,(\operatorname{mod.}p)$ easdem radices habet quas haec, $x^n\equiv1\,(\operatorname{mod.}p)$. Prior autem inferioris erit gradus siquidem $\delta$ et $n$ sunt inaequales.

\emph{Ex.} ${}^{15}\!\surd {1}\,(\operatorname{mod.}19)$ tres habet valores, quia $3$ maxima numerorum $15,18$ mensura communis, hique simul erunt valores expressionis ${}^{3}\!\surd {1}\,(\operatorname{mod.}19)$. Sunt autem hi $1,7,11$.

\Article{62}

Per hanc igitur reductionem id lucramur ut alias congruentias formae $x^n\equiv1$ solvere non sit opus, quam ubi $n$ numeri $p-1$ est divisor. Infra vero ostendemus, congruentias huius formae semper ulterius adhuc deprimi posse, licet praecedentia ad hoc non sufficiant. Unum tamen casum iam hic absolvere possumus scilicet ubi $n=2$. Manifesto enim valores expressionis ${}^{2}\!\surd {1}$ erunt $+1$ et $-1$ quia plures quam duos habere nequit, hique $+1$ et $-1$ semper sunt incongrui nisi modulus sit $=2$, in quo casu ${}^{2}\!\surd {1}$ unum tantum valorem habere posse, per se clarum. Hinc sequitur, $+1$ et $-1$ etiam fore valores expressionis ${}^{2m}\!\surd {1}$ quando $m$ ad $\frac{p-1}{2}$ sit primus. Hoc semper eveniet, quoties modulus est eius indolis ut $\frac{p-1}{2}$ fiat numerus absolute primus (nisi forte $p-1=2m$ in quo casu omnes numeri $1,2,3\GaussFourDots p-1$ sunt radices) \emph{ex. gr.} quando $p=3,5,7,11,23,47,59,83,107$ etc. Tamquam corollarium hic annotetur, indicem ipsius $-1$ semper esse $\equiv\frac{p-1}{2}\,(\operatorname{mod.}p-1)$, quaecunque radix primitiva pro basi accipiatur. Namque $2\operatorname{Ind.}(-1)\equiv0\,(\operatorname{mod.}p-1)$. Quare $\operatorname{Ind.}(-1)$ erit vel $\equiv0$, vel $\equiv\frac{p-1}{2}\,(\operatorname{mod.}p-1)$: $0$ vero semper index ipsius $+1$, atque $+1$ et $-1$ semper indices diversos habere debent (praeter casum $p=2$ ad quem hic respicere operae non est pretium).

\Article{63}

Ostendimus art. 60 expressionem ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ habere $\delta$ valores diversos, aut omnino nullum, si fuerit $\delta$ divisor communis maximus numerorum $n,p-1$. Iam uti modo docuimus ${}^{n}\!\surd {A}$ et ${}^{\delta}\!\surd {A}$ aequivalentes esse, si fuerit $A\equiv1$, generalius probabimus, expressionem ${}^{n}\!\surd {A}$ semper ad aliam ${}^{\delta}\!\surd {B}$ reduci posse cui aequivaleat. Illius enim valore quocunque denotato per $x$ erit $x^n\equiv A$; iam
\SourceLeaf{56}sit $t$ valor quicunque expressionis $\frac{\delta}{n}\,(\operatorname{mod.}p-1)$, quam valores reales habere ex art. 31 perspicuum; eritque $x^{tn}\equiv A^t$ at $x^{tn}\equiv x^\delta$ propter $tn\equiv\delta\,(\operatorname{mod.}p-1)$. Quare $x^\delta\equiv A^t$ adeoque quicunque ipsius ${}^{n}\!\surd {A}$ valor erit etiam valor ipsius ${}^{\delta}\!\surd {A^t}$. Quoties igitur ${}^{n}\!\surd {A}$ valores reales habet, expressioni ${}^{\delta}\!\surd {A^t}$ prorsus aequivalens erit, quoniam illa neque alios habet quam haec neque pauciores, licet quando ${}^{n}\!\surd {A}$ nullum valorem realem habet, fieri tamen possit ut ${}^{\delta}\!\surd {A^t}$ valores reales habeat.

\emph{Ex.} Si valores expressionis ${}^{21}\!\surd {2}\,(\operatorname{mod.}31)$ quaeruntur, erit numerorum $21$ et $30$ divisor communis maximus $3$, expressionisque $\frac{3}{21}\,(\operatorname{mod.}30)$ valor aliquis $3$, quare si ${}^{21}\!\surd {2}$ valores reales habet, huic expressioni ${}^{3}\!\surd {2^3}$ sive ${}^{3}\!\surd {8}$ aequivalebit, invenieturque revera, posterioris expressionis valores qui sunt $2,10.19$ etiam priori satisfacere.

\Article{64}

Ne autem hanc operationem incassum suscepisse periclitemur, regulam investigare oportet, per quam statim diiudicari possit utrum ${}^{n}\!\surd {A}$ valores reales admittat necne. Quodsi tabula indicum habetur, res in promtu est; namque ex art. 60 manifestum est, valores reales dari, si ipsius $A$ index, radice quacunque primitiva pro basi accepta. per $\delta$ sit divisibilis, sin vero minus, non dari. Attamen hoc etiam absque tali tabula inveniri potest. Posito enim indice ipsius $A=k$, si hic fuerit per $\delta$ divisibilis, erit $\frac{k(p-1)}{\delta}$ per $p-1$ divisibilis et vice versa. Atqui numeri $A^{\frac{p-1}{\delta}}$ index erit $\frac{k(p-1)}{\delta}$. Quare si ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ habet valores reales, $A^{\frac{p-1}{\delta}}$ unitati congruus erit, sin minus, incongruus. Ita in exemplo art. praec. habetur $2^{10}=1024\equiv1\,(\operatorname{mod.}31)$, unde concluditur ${}^{21}\!\surd {2}\,(\operatorname{mod.}31)$ valores reales habere.
Similiter certiores hinc fimus, ${}^{2}\!\surd {-1}\,(\operatorname{mod.}p)$ semper valores binos reales habere, quando $p$ sit formae $4m+1$, nullum vero, quando $p$ sit formae $4m+3$; propter $(-1)^{2m}=1$ et $(-1)^{2m+1}=-1$. Elegans hoc theorema, quod vulgo ita profertur: \emph{Si $p$ est numerus primus formae $4m+1$, inveniri potest quadratum $aa$, ita ut $aa+1$ per $p$ fiat divisibilis; si vero $p$ est formae $4m-1$, tale quadratum non datur}, hoc modo demonstratum est ab ill. Eulero, \emph{Comm. nov. Acad. Petrop. T.} XVIII \emph{p.} 112 ad annum 1773. Demonstrationem aliam iam multo ante dederat, \emph{Comm. nov. T.} V \emph{p.} 5 qui prodiit a. 1760. In dissert. priori, \emph{Comm. nov. T.} IV \emph{p.} 25, rem nondum
\SourceLeaf{57}perfecerat. Postea etiam ill. La Grange theorematis demonstrationem tradidit, \emph{Nouveaux Mém. de l'Ac. de Berlin A.} 1775 \emph{p.} 342. Aliam adhuc demonstrationem in sectione sequenti ubi proprie de hoc argumento agendum erit, dabimus.

\Article{65}

Postquam omnes expressiones ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ ad tales reducere docuimus, ubi $n$ divisor numeri $p-1$, criteriumque nacti sumus utrum valores reales admittat, necne, tales expressiones ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ ubi $n$ ipsius $p-1$ est divisor accuratius considerabimus. Primo ostendemus, quam relationem valores singuli expressionis inter se habeant, tum artificia quaedam trademus, quorum auxilio unus valor expressionis saepenumero inveniri possit.

\emph{Primo,} quando $A\equiv1$, atque $r$ aliquis ex $n$ valoribus expressionis ${}^{n}\!\surd {1}\,(\operatorname{mod.}p)$, sive $r^n\equiv1\,(\operatorname{mod.}p)$, omnes etiam ipsius $r$ potestates erunt valores istius expressionis; horum autem totidem erunt diversi quot unitates habet exponens ad quem $r$ pertinet (art. 48). Quodsi igitur $r$ est valor ad exponentem $n$ pertinens, potestates ipsius $r$ hae $r,r^2,r^3\GaussFourDots r^n$ (ubi loco ultimae \emph{unitas} substitui potest) omnes expressionis ${}^{n}\!\surd {1}\,(\operatorname{mod.}p)$ valores involvent. Qualia autem subsidia exstent ad tales valores inveniendos qui ad exponentem $n$ pertineant, in Sect. VIII fusius explicabimus.

\emph{Secundo.} Quando $A$ unitati est incongruus, unusque valor expressionis ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ notus, qui sit $z$, reliqui hoc modo inde deducuntur. Sint valores expressionis ${}^{n}\!\surd {1}$ hi

\[1,\ r,\ r^2\ldots r^{n-1}\]

(uti modo ostendimus), eruntque omnes expr. ${}^{n}\!\surd {A}$ valores hi

\[z,\ zr,\ zr^2\GaussFourDots zr^{n-1}\]

namque omnes hos congruentiae $x^n\equiv A$ satisfacere inde manifestum quod, posito quocunque eorum $\equiv zr^k$, potestas ipsius $n^{\mathrm{ta}}$, $z^n r^{nk}$, propter $r^n\equiv1$ et $z^n\equiv A$, ipsi $A$ fit congrua: omnes diversos esse ex art. 23 facile intelligitur; plures autem valores quam hos quorum numerus est $n$, expressio ${}^{n}\!\surd {A}$ habere nequit. Ita \emph{ex. gr.} si alter expressionis ${}^{2}\!\surd {A}$ valor est $z$, alter erit $-z$. Deni\SourceLeaf{58}que hinc concludendum omnes valores expr. ${}^{n}\!\surd {A}$ inveniri non posse, nisi simul omnes valores expr. ${}^{n}\!\surd {1}$ constent.

\Article{66}

Secundum quod nobis proposueramus fuit docere, in quo casu unus expressionis ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ valor (ubi $n$ supponitur esse divisor ipsius $p-1$) directe inveniri possit. Hoc evenit quando aliquis valor potestati alicui ipsius $A$ congruus evadit, qui casus quum haud raro occurrat, aliquantum huic rei immorari non superfluum erit. Sit talis valor, \emph{si quis datur} $z$, sive $z\equiv A^k$ et $A\equiv z^n\,(\operatorname{mod.}p)$. Hinc colligitur $A\equiv A^{kn}$; quare si numerus $k$ habetur, ita ut sit $A\equiv A^{kn}$, $A^k$ erit valor quaesitus. At huic conditioni aequivalet ista, ut sit $1\equiv kn\,(\operatorname{mod.}t)$, designante $t$ exponentem ad quem pertinet $A$ (art. 46, 48). Ut vero haec congruentia possibilis sit, requiritur, ut sit $n$ ad $t$ primus. Hoc in casu erit $k\equiv\frac{1}{n}\,(\operatorname{mod.}t)$; si vero $t$ et $n$ divisorem communem habent, nullus valor $z$ potestati ipsius $A$ congruus esse potest.

\Article{67}

Quum autem ad hanc solutionem ipsum $t$ novisse oporteat, videamus quomodo procedere possimus, si hunc numerum ignoremus. Primo facile intelligitur, $t$ ipsum $\frac{p-1}{n}$ metiri debere, siquidem ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ valores reales habeat, uti hic semper supponimus. Sit enim quicunque valor $y$, eritque tum $y^{p-1}\equiv1$, tum $y^n\equiv A\,(\operatorname{mod.}p)$; quare elevando partes posterioris congruentiae ad potestatem $\frac{p-1}{n}^{\mathrm{tam}}$, fiet $A^{\frac{p-1}{n}}\equiv1$; adeoque $\frac{p-1}{n}$ per $t$ divisibilis (art. 48). Iam si $\frac{p-1}{n}$ ad $n$ est primus, congruentia art. praec. $kn\equiv1$ etiam secundum modulum $\frac{p-1}{n}$ solvi poterit, manifestoque valor ipsius $k$ congruentiae secundum modulum hunc satisfaciens eidem etiam secundum modulum $t$, qui ipsum $\frac{p-1}{n}$ metitur, satisfaciet (art. 5). Tum igitur quod quaerebatur inventum. Si vero $\frac{p-1}{n}$ ad $n$ non est primus, omnes ipsius $\frac{p-1}{n}$ factores primi qui simul ipsum $n$ metiuntur ex $\frac{p-1}{n}$ eiiciantur. Hinc nanciscemur numerum $\frac{p-1}{nq}$, ad $n$ primum, designante $q$ productum ex omnibus illis factoribus primis, quos eiecimus. Quodsi iam conditio ad quam in artic. praec. pervenimus ut $t$ ad $n$ sit primus locum habet, $t$ etiam ad $q$ erit primus adeoque etiam ipsum $\frac{p-1}{nq}$ metietur. Quare si congruentia $kn\equiv1\,(\operatorname{mod.}\frac{p-1}{nq})$ solvitur (quod fieri potest quia $n$ ad $\frac{p-1}{nq}$ primus), valor ipsius $k$ etiam secundum modulum

%% ---- begin sections/source/physical059_062.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{59}$t$ congruentiae satisfaciet, id quod quaerebatur. Totum hoc artificium in eo versatur, ut numerus eruatur qui ipsius $t$, quem ignoramus, vice fungi possit. Attamen probe meminisse oportet, nos quando $\frac{p-1}{n}$ ad $n$ non est primus, supposuisse conditionem art. praec. locum habere, quae si deficit omnes conclusiones erroneae erunt; atque si regulas datas temere sequendo pro $z$ valor invenitur, cuius potestas $n^{\mathrm{ta}}$ ipsi $A$ non sit congrua. indicio hoc est, conditionem deficere adeoque methodum hanc omnino adhiberi non posse.

\Article{68}

Sed in hocce etiam casu saepe prodesse potest, hunc laborem suscepisse; operaeque pretium est, quomodo hic valor falsus ad veros sese habeat investigare. Supponamus itaque numeros $k,z$ rite esse determinatos sed $z^n$ non esse $\equiv A\,(\operatorname{mod.}p)$. Tum si modo valores expressionis ${}^{n}\!\surd{\frac{A}{z^n}}\,(\operatorname{mod.}p)$ determinari possint, hos singulos per $z$ multiplicando valores ipsius ${}^{n}\!\surd{A}$ obtinebimus. Si enim $v$ est valor aliquis ipsius ${}^{n}\!\surd{\frac{A}{z^n}}$: erit $(vz)^n\equiv A$. Sed expressio ${}^{n}\!\surd{\frac{A}{z^n}}$ eatenus hac ${}^{n}\!\surd{A}$ simplicior, quod $\frac{A}{z^n}\,(\operatorname{mod.}p)$ ad exponentem minorem plerumque pertinet quam $A$. Scilicet si numerorum $t,q$ divisor communis maximus est $d$, $\frac{A}{z^n}\,(\operatorname{mod.}p)$ ad exponentem $d$ pertinebit, id quod ita demonstratur. Substituto pro $z$ valore, fit $\frac{A}{z^n}\equiv\frac{1}{A^{kn-1}}\,(\operatorname{mod.}p)$. At $kn-1$ per $\frac{p-1}{nq}$ divisibilis (art. praec.), $\frac{p-1}{n}$ vero per $t$ (ibid.) sive $\frac{p-1}{nd}$ per $\frac{t}{d}$. Atqui $\frac{t}{d}$ ad $\frac{q}{d}$ est primus (\emph{hyp.}), quare etiam $\frac{p-1}{nd}$ per $\frac{tq}{dd}$ sive $\frac{p-1}{nq}$ per $\frac{t}{d}$, adeoque etiam $kn-1{}^{\prime}$ per $\frac{t}{d}$ et $(kn-1)d$ per $t$ erit divisibilis. Hinc $A^{(kn-1)d}\equiv1\,(\operatorname{mod.}p)$. Unde facile deducitur. $\frac{A}{z^n}$ ad potestatem $d^{\mathrm{tam}}$ evectum unitati congruum fieri. Quod vero $\frac{A}{z^n}$ ad exponentem minorem quam $d$ pertinere non possit facile quidem demonstrari potest, sed quoniam ad finem nostrum non requiritur, huic rei non immoramur. Certi igitur esse possumus, $\frac{A}{z^n}\,(\operatorname{mod.}p)$ semper ad minorem exponentem pertinere quam $A$, unico excepto casu, scilicet quando $t$ ipsum $q$ metitur, adeoque $d=t$

Sed quid iuvat, quod $\frac{A}{z^n}$ ad minorem exponentem pertinet quam $A$? Plures numeri dantur qui possunt esse $A$ quam qui possunt esse $\frac{A}{z^n}$, et quando secundum eundem modulum plures huiusmodi expressiones ${}^{n}\!\surd{A}$ evolvere occasio est, id lucramur ut plures ex eodem fonte haurire possimus. Ita \emph{ex. gr.} semper unicum saltem valorem expressionis ${}^{2}\!\surd{A}\,(\operatorname{mod.}29)$ determinare in potestate erit,
\SourceLeaf{60}si modo expressionis ${}^{2}\!\surd{-1}\,(\operatorname{mod.}29)$ valores (qui sunt $\pm12$) innotuerint. Facile enim ex art. praec. perspicitur, huiusmodi expressionum unum valorem semper directe determinari posse, quando $t$ impar, et $d$ fieri $=2$ quando $t$ par; praeter $-1$ autem nullus numerus ad exponentem $2$ pertinet.

\emph{Exempla.} Quaeritur ${}^{3}\!\surd{31}\,(\operatorname{mod.}37)$. Hic $p-1=36$, $n=3$, $\frac{p-1}{3}=12$, adeoque $q=3$: debet igitur esse $3k\equiv1\,(\operatorname{mod.}4)$ quod obtinetur ponendo $k=3$. Hinc $z\equiv31^3\,(\operatorname{mod.}37)\equiv6$, inveniturque revera $6^3\equiv31\,(\operatorname{mod.}37)$. Si valores expressionis ${}^{3}\!\surd{1}\,(\operatorname{mod.}37)$ sunt noti, etiam reliqui expr. ${}^{3}\!\surd{6}$ valores determinari possunt. Sunt vero illi $1,10,26$, per quos multiplicando ipsum $6$, prodeunt reliqui $\equiv23$ et $8$.

Si autem quaeritur valor expr. ${}^{2}\!\surd{3}\,(\operatorname{mod.}37)$, erit $n=2$, $\frac{p-1}{n}=18$; adeoque $q=2$. Hinc debet esse $2k\equiv1\,(\operatorname{mod.}9)$, unde fit $k\equiv5\,(\operatorname{mod.}9)$. Quare $z\equiv3^5\equiv21\,(\operatorname{mod.}37)$; at $21^2$ non $\equiv3$, sed $\equiv34$; est autem $\frac{3}{34}\,(\operatorname{mod.}37)\equiv-1$, atque ${}^{2}\!\surd{-1}\,(\operatorname{mod.}37)\equiv\pm6$; unde obtinentur valores veri $\pm6\,.\,21\equiv\pm15$.

Haec fere sunt, quae hic de talium expressionum evolutione tradere licuit. Palam est methodos directas satis prolixas saepe evasuras: at hoc incommodum tantum non omnibus methodis directis in numerorum theoria incumbit: neque ideo negligendum censuimus, quantum hic praestare valeant ostendere. Etiam hic observare convenit, artificia particularia quae exercitato haud raro se offerunt sigillatim explicare, non esse instituti nostri.

\begin{center}\emph{Nexus indicum in systematibus diversis.}\end{center}

\Article{69}

Revertimur nunc ad radices quas diximus primitivas. Ostendimus, radice primitiva quacunque pro basi assumta omnes numeros, quorum indices ad $p-1$ primi, etiam fore radices primitivas, nullosque praeter hos: unde simul radicum primitivarum multitudo sponte innotescit. V. art. 53. Quamnam autem radicem primitivam pro basi adoptare velimus, in genere arbitrio nostro relinquitur; unde intelligitur, etiam hic, ut in calculo logarithmico, plura quasi systemata dari posse\begingroup\renewcommand{\thefootnote}{*)}\footnote{In eo autem differunt, quod in logarithmis systematum numerus est infinitus, hic vero tantus, quantus numerus radicum primitivarum. Manifesto enim bases congruae idem systema generant.}\endgroup,
\SourceLeaf{61}quae quo vinculo connexa sint videamus. Sint $a,b$ duae radices primitivae, aliusque numerus $m$, atque, quando $a$ pro basi assumitur, index numeri $b$ $\equiv\beta$, numeri $m$ vero index $\equiv\mu\,(\operatorname{mod.}p-1)$; quando autem $b$ pro basi assumitur. index numeri $a\equiv\alpha$, numeri $m$ vero $\equiv\nu\,(\operatorname{mod.}p-1)$. Tum erit $\alpha\beta\equiv1\,(\operatorname{mod.}p-1)$; namque $a^\beta\equiv b$, quare $a^{\alpha\beta}\equiv b^\alpha\equiv a\,(\operatorname{mod.}p)$, (\emph{hyp.}), hinc $\alpha\beta\equiv1\,(\operatorname{mod.}p-1)$. Per simile ratiocinium invenitur $\nu\equiv\alpha\mu$, atque $\mu\equiv\beta\nu\,(\operatorname{mod.}p-1)$. Si igitur tabula indicum pro basi $a$ constructa habetur, facile in aliam converti potest, ubi $b$ basis. Si enim pro basi $a$ ipsius $b$ index est $\equiv\beta$, pro basi $b$ ipsius $a$ index erit $\equiv\frac{1}{\beta}\,(\operatorname{mod.}p-1)$, multiplicandoque per hunc numerum omnes tabellae indices, habebuntur omnes indices pro basi $b$.

\Article{70}

Quamvis autem plures indices numero dato contingere possint. aliis aliisque radicibus primitivis pro basi acceptis, omnes tamen in eo convenient, quod omnes eundem divisorem maximum cum $p-1$ communem habebunt. Si enim pro basi $a$, index numeri dati est $m$, pro basi $b$ vero $n$, atque divisores maximi his cum $p-1$ communes $\mu,\nu$ supponuntur esse inaequales, alter erit maior, \emph{ex. gr.} $\mu>\nu$, adeoque $\mu$ ipsum $n$ non metietur. At designato indice ipsius $a$, quando $b$ pro basi assumitur, per $\alpha$, erit (art. praec.) $n\equiv\alpha m\,(\operatorname{mod.}p-1)$ adeoque $\mu$ etiam ipsum $n$ metietur. \emph{Q. E. A.}

Hunc divisorem maximum indicibus numeri dati, ipsique $p-1$ communem, a basi non pendere, etiam inde perspicuum, quod aequalis est ipsi $\frac{p-1}{t}$, designante $t$ exponentem ad quem numerus. de cuius indicibus agitur, pertinet. Si enim index pro basi quacunque est $k$, erit $t$ minimus numerus per quem $k$ multiplicatus ipsius $p-1$ multiplum evadit (excepta cifra) vid. artt. 48, 58, sive minimus valor expressionis $\frac{0}{k}\,(\operatorname{mod.}p-1)$ praeter cifram; hunc autem aequalem esse divisori maximo communi numerorum $k$ et $p-1$ ex art. 29 nullo negotio derivatur.

\Article{71}

Porro facile demonstratur, basin ita semper accipere licere, ut numerus ad exponentem $t$ pertinens indicem quemlibet datum nansiscatur, cuius quidem maximus divisor cum $p-1$ communis $=\frac{p-1}{t}$. Designemus hunc brevitatis gratia per $d$, sitque index propositus $\equiv dm$, numerique propositi. quando quaelibet
\SourceLeaf{62}radix primitiva $a$ pro basi accipitur, index $\equiv dn$, eruntque $m,n$ ad $\frac{p-1}{d}$ sive ad $t$ primi. Tum si $\varepsilon$ est valor expressionis $\frac{dn}{dm}\,(\operatorname{mod.}p-1)$, simulque ad $p-1$ primus, erit $a^\varepsilon$ radix primitiva, qua pro basi accepta numerus propositus indicem $dm$ adipiscetur (erit enim $a^{\varepsilon dm}\equiv a^{dn}\equiv$ numero proposito), id quod desiderabatur. Sed expressionem $\frac{dn}{dm}\,(\operatorname{mod.}p-1)$ valores ad $p-1$ primos admittere, ita probatur. Aequivalet illa expressio huic: $\frac{n}{m}\,(\operatorname{mod.}\frac{p-1}{d})$ sive $\frac{n}{m}\,(\operatorname{mod.}t)$ vid. art. 31, 2, eruntque omnes eius valores ad $t$ primi; si enim aliquis valor $e$ divisorem cum $t$ communem haberet, hic divisor etiam ipsum $me$ metiri deberet, adeoque etiam ipsum $n$, cui $me$ secundum $t$ congruus, contra hypoth., ex qua $n$ ad $t$ primus. Quando igitur omnes divisores primi ipsius $p-1$ etiam ipsum $t$ metiuntur, \emph{omnes} expr. $\frac{n}{m}\,(\operatorname{mod.}t)$ valores ad $p-1$ primi erunt multitudoque eorum $=d$; quando autem $p-1$ alios adhuc divisores primos, $f,g,h$ etc. implicat, ipsum $t$ non metientes, ponatur valor quicunque expr. $\frac{n}{m}\,(\operatorname{mod.}t)\equiv e$. Tum autem quia omnes $t,f,g,h$ etc. inter se primi, inveniri potest numerus $\varepsilon$, qui secundum $t$ ipsi $e$, secundum $f,g,h$ etc. vero numeris quibuscunque ad hos respective primis fiat congruus (art. 32). Talis itaque numerus per nullum factorem primum ipsius $p-1$ divisibilis adeoque ad $p-1$ primus erit, uti desiderabatur. Tandem haud difficile ex combinationum theoria deducitur, talium valorum multitudinem fore $=\frac{p-1\,.\,f-1\,.\,g-1\,.\,h-1.\ \mathrm{etc.}}{t\,.\,f\,.\,g\,.\,h\,.\,\mathrm{etc.}}$; sed ne digressio haec in nimiam molem excrescat, demonstrationem, quum ad institutum nostrum non sit adeo necessaria, omittimus.

\begin{center}\emph{Bases usibus peculiaribus accommodatae.}\end{center}

\Article{72}

Quamvis in genere prorsus arbitrarium sit, quaenam radix primitiva pro basi adoptetur, interdum tamen bases aliae prae aliis commoda quaedam peculiaria praebere possunt. In tabula I semper numerum $10$ pro basi assumsimus, quando fuit radix primitiva; alioquin basin ita semper determinavimus ut numeri $10$ index evaserit quam minimus, \emph{i. e.} $=\frac{p-1}{t}$ denotante $t$ exponentem ad quem $10$ pertinuit. Quid vero hinc lucremur, in Sect. VI ostendemus ubi eadem tabula ad alios adhuc usus adhibebitur. Sed quoniam etiam hic aliquid arbitrarii remanere potest, ut ex art. praec. apparet: ut aliquid certi statueremus, ex omnibus radicibus primitivis quaesitum praestantibus \emph{minimam} semper pro basi elegimus. Ita pro $p=73$, ubi $t=8$ atque $d=9$, $a^\varepsilon$ habet $\frac{72\,.\,2}{8\,.\,3}$ \emph{i. e.} $6$ valores, qui sunt $5,14,20,28,39,40$. Assumsimus itaque minimum $5$ pro basi.

%% ---- begin sections/source/physical063_066.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{63}
\begin{center}\emph{Methodus radices primitivas assignandi.}\end{center}

\Article{73}

Methodi radices primitivas inveniendi maximam partem tentando innituntur. Si quis ea quae art. 55 docuimus cum iis quae infra de solutione congruentiae $x^n\equiv1$ trademus confert, omnia fere, quae per methodos directas effici possunt, habebit. Ill. Euler confitetur, \emph{Opusc. Analyt. T.} I. \emph{p.} 152, maxime difficile videri, hos numeros assignare, eorumque indolem ad profundissima numerorum mysteria esse referendam. At tentando satis expedite sequenti modo determinari possunt. Exercitatus operationis prolixitati per multifaria artificia particularia succurrere sciet: haec vero per usum multo citius quam per praecepta ediscuntur.

$1^{0}$. Assumatur ad libitum numerus ad $p$ (ita semper modulum designamus) primus, $a$, (plerumque ad calculi brevitatem conducit, si quam minimum accipimus, \emph{ex. gr.} numerum $2$) determineturque eius periodus (art. 46), \emph{i. e.} residua minima ipsius potestatum, donec ad potestatem $a^t$ perveniatur, cuius residuum minimum sit $1$\HistoricalNote{*)}{Quisquis sponte perspiciet, non opus esse has potestates ipsas novisse, quum cuiusvis residuum minimum facile ex residuo minimo potestatis praecedentis obtineri possit.}. Iam si fuerit $t=p-1$, $a$ est radix primitiva.

$2^{0}$. Si vero $t<p-1$, accipiatur alius numerus $b$ in periodo ipsius $a$ non contentus, investigeturque simili modo huius periodus. Designato exponente ad quem $b$ pertinet per $u$, facile perspicitur $u$ neque ipsi $t$ aequalem neque ipsius partem aliquotam esse posse, in utroque enim casu fieret $b^t\equiv1$, quod esse nequit, quum periodus ipsius $a$ omnes numeros amplectatur, quorum potestas exponentis $t$ unitati congrua (art. 53). Quodsi $u$ fuerit $=p-1$, erit $b$ radix primitiva; si vero $u$ non quidem $=p-1$, sed tamen multiplum ipsius $t$, id lucrati sumus, ut numerus constet ad exponentem maiorem pertinens, adeoque scopo nostro, qui est invenire numerum ad exponentem \emph{maximum} pertinentem, propiores iam simus. Si vero $u$ neque $=p-1$, neque ipsius $t$ multiplum, tamen numerum invenire possumus ad exponentem ipsis $t,u$ maiorem pertinentem, nempe ad exponentem minimo dividuo communi numerorum $t,u$ aequalem. Sit hic $=y$, resolvaturque $y$ ita in duos factores inter se primos, $m,n$, ut alter ipsum $t$, alter ipsum $u$ metiatur\HistoricalNote{\ensuremath{\dagger})}{Quomodo hoc fieri possit ex art. 18 haud difficulter derivatur. Resolvatur $y$ in factores tales, qui sint aut numeri primi diversi aut numerorum primorum diversorum potestates. Horum quisque alterutrum numerorum $t,u$ metietur (sive etiam utrumque). Adscribantur singuli aut numero $t$ aut numero $u$, prout illum aut hunc metiuntur: quando aliquis utrumque metitur, arbitrarium est, cui adscribatur: productum ex iis qui ipsi $t$ adscripti sunt, sit $=m$, productum e reliquis $=n$, facileque perspicietur $m$ ipsum $t$, $n$ ipsum $u$ metiri, atque esse $mn=y$.}. Tum fiat potestas $\frac{t}{m}^{\mathrm{ta}}$ ipsius $a$, $\equiv A$, pote\SourceLeaf{64}stas $\frac{u}{n}^{\mathrm{ta}}$ ipsius $b$, $\equiv B\,(\operatorname{mod.}p)$, eritque productum $AB$ numerus ad exponentem $n$ pertinens; facile enim intelligitur, $A$ ad exponentem $m$, $B$ ad exponentem $n$ pertinere; adeoque productum $AB$ ad $mn$ pertinebit, quia $m,n$ inter se sunt primi, id quod prorsus eodem modo uti in art. 55, II processimus probari poterit.

$3^{0}$. Iam si $y=p-1$, $AB$ erit radix primitiva; sin minus, simili modo ut antea alius numerus adhibendus erit, in periodo ipsius $AB$ non occurrens; eritque hic aut radix primitiva, aut pertinebit ad exponentem ipso $y$ maiorem. aut certe ipsius auxilio (uti ante) numerus ad exponentem ipso $y$ maiorem pertinens inveniri poterit. Quum igitur numeri qui per repetitionem huius operationis prodeunt, ad exponentes continuo crescentes pertineant, manifestum est tandem numerum inventum iri, qui ad exponentem \emph{maximum} pertineat, \emph{i. e.} radicem primam, \emph{q. e. f.}

\Article{74}

Per exemplum praecepta haec clariora fient. Sit $p=73$, pro quo radix primitiva quaeratur. Tentemus primo numerum $2$, cuius periodus prodit haec:

\[\setlength{\arraycolsep}{2.5pt}\begin{array}{@{}rrrrrrrrrrl@{}}
1.&2.&4.&8.&16.&32.&64.&55.&37.&1&\text{etc.}\\
0.&1.&2.&3.&4.&5.&6.&7.&8.&9&\text{etc.}
\end{array}\]

Quum igitur iam potestas exponentis $9$ unitati congrua fiat, $2$ non est radix primitiva. Tentetur alius numerus in periodo ipsius $2$ non occurrens \emph{ex. gr.} $3$, cuius periodus est haec:

\[\setlength{\arraycolsep}{2.5pt}\begin{array}{@{}rrrrrrrrrrrrrl@{}}
1.&3.&9.&27.&8.&24.&72.&70.&64.&46.&65.&49.&1&\text{etc.}\\
0.&1.&2.&3.&4.&5.&6.&7.&8.&9.&10.&11.&12&\text{etc.}
\end{array}\]

Quare neque $3$ est radix primitiva. Exponentium autem ad quos $2,3$ pertinent, (\emph{i. e.} numerorum $9,12$) dividuus communis minimus est $36$, qui in factores $9$ et $4$ ad praecepta art. praec. resolvitur. Evehendus itaque $2$ ad potestatem exponentis $\frac{9}{9}$, \emph{i. e.} numerus $2$ ipse retinendus; $3$ autem ad potestatem exponentis $3$: productum ex his est $54$, quod itaque ad exponentem $36$ pertinebit. Si denique ipsius $54$ periodus computatur numerusque in hac non contentus \emph{ex. gr.} $5$ denuo tentatur, hunc esse radicem primitivam, reperietur.

\SourceLeaf{65}
\begin{center}\emph{Theoremata varia de periodis et radicibus primitivis.}\end{center}

\Article{75}

Antequam hoc argumentum deseramus, propositiones quasdam trademus, quae ob simplicitatem suam attentione haud indignae videntur.

\emph{Productum ex omnibus terminis periodi numeri cuiusvis est $\equiv1$, quando ipsorum multitudo, sive exponens ad quem numerus pertinet, est impar, et $\equiv-1$, quando ille exponens est par.}

\emph{Ex.} Pro modulo $13$ periodus numeri $5$ constat ex his terminis $1,5,12,8$ quorum productum $480\equiv-1\,(\operatorname{mod.}13)$.

Secundum eundem modulum periodus numeri $3$ constat e terminis $1,3,9$ quorum productum $27\equiv1\,(\operatorname{mod.}13)$.

\emph{Demonstr.} Sit exponens, ad quem numerus pertinet, $t$, atque index numeri, $\frac{p-1}{t}$, id quod si basis rite determinatur semper fieri potest (art. 71). Tum index producti ex omnibus periodi terminis erit

\[\equiv(1+2+3+\text{etc.}+t-1)\frac{p-1}{t}=\frac{(t-1)(p-1)}{2}\]

\emph{i. e.} $\equiv0\,(\operatorname{mod.}p-1)$, quando $t$ impar, et $\equiv\frac{p-1}{2}$, quando $t$ par; hinc in priori casu productum illud $\equiv1\,(\operatorname{mod.}p)$; in posteriori vero $\equiv-1\,(\operatorname{mod.}p)$, (art. 62). \emph{Q. E. D.}

\Article{76}

Si numerus iste in theor. praecedente est radix primitiva, eius periodus omnes numeros $1,2,3\mathpunct{.\,.\,.\,.\,.\,.}\,p-1$ comprehendet, quorum productum itaque semper $\equiv-1$ (namque $p-1$ semper par, unico casu $p=2$ excepto in quo $-1$ et $+1$ aequivalent). Theorema hoc elegans quod ita enunciari solet: \emph{productum ex omnibus numeris numero primo dato minoribus, unitate auctum per hunc primum est divisibile}, primum a cel. Waring est prolatum armigeroque Wilson adscriptum, \emph{Meditt. algebr. Ed.} 3. \emph{p.} 380. Sed neuter demonstrare potuit, et cel. Waring fatetur demonstrationem eo difficiliorem videri, quod nulla \emph{notatio} fingi possit, quae numerum primum exprimat. --- At nostro quidem iudicio huiusmodi veritates ex notionibus potius quam ex notationibus hauriri debebant. Postea ill. La Grange demonstrationem dedit, \emph{Nouv. M\'em. de l'Ac. de Berlin,} 1771. Innititur ea consi\SourceLeaf{66}derationi coefficientium ex evolutione producti

\[x+1.\,x+2.\,x+3\mathpunct{.\,.\,.\,.}\,x+p-1\]

\noindent oriundorum. Scilicet posito hoc producto

\[\equiv x^{p-1}+Ax^{p-2}+Bx^{p-3}+\text{etc.}+Mx+N\]

\noindent coefficientes $A,B$ etc. $M$ per $p$ erunt divisibiles, $N$ vero erit $=1.2.3\mathpunct{.\,.\,.\,.}\,p-1$. Iam pro $x=1$, productum per $p$ divisibile; tunc autem erit $\equiv1+N\,(\operatorname{mod.}p)$; quare necessario $1+N$ per $p$ dividi poterit.

Denique ill. Euler in \emph{Opusc. analyt. T.} I. \emph{p.} 329 demonstrationem dedit, cum ea quam nos hic exposuimus conspirantem. Quodsi tales viri theorema hoc meditationibus suis non indignum censuerunt, non improbatum iri speramus, si aliam adhuc demonstrationem apponimus.

\Article{77}

Quando secundum modulum $p$, productum duorum numerorum $a,b$ unitati est congruum, numeros $a,b$ cum ill. Euler \emph{socios} vocemus. Tum secundum sect. praec. quivis numerus positivus ipso $p$ minor socium habebit positivum ipso $p$ minorem et quidem unicum. Facile autem probari potest ex numeris $1,2,3\mathpunct{.\,.\,.\,.}\,p-1$; $1$ et $p-1$ esse unicos qui sibi ipsis sint socii: numeri enim sibi ipsis socii, radices erunt congruentiae $xx\equiv1$; quae quoniam est secundi gradus plures quam duas radices, \emph{i. e.} alias quam $1$ et $p-1$ habere nequit. Abiectis itaque his numerorum reliquorum $2.3\mathpunct{.\,.\,.\,.}\,p-2$ bini semper erunt associati; quare productum ex ipsis erit $\equiv1$ adeoque productum ex omnibus $1,2,3\mathpunct{.\,.\,.}\,p-1$, $\equiv p-1$ sive $\equiv-1$. \emph{Q. E. D.}

\emph{Ex. gr.} pro $p=13$ numeri $2,3,4\mathpunct{.\,.\,.\,.}\,11$ ita associantur: $2$ cum $7$; $3$ cum $9$; $4$ cum $10$; $5$ cum $8$; $6$ cum $11$; scilicet $2.7\equiv1$; $3.9\equiv1$ etc. Hinc $2.3.4\mathpunct{.\,.\,.\,.}\,11\equiv1$; adeoque $1.2.3\mathpunct{.\,.\,.\,.}\,12\equiv-1$.

\Article{78}

Potest autem theorema Wilsonianum generalius sic proponi. \emph{Productum ex omnibus numeris, numero quocunque dato $A$ minoribus simulque ad ipsum primis, congruum est secundum $A$, unitati vel negative vel positive sumtae.} Negative sumenda est unitas, quando $A$ est formae $p^m$. aut huiusce $2p^m$, designante $p$ nume%
%
%% ---- begin sections/source/physical067_070.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{67}rum primum a $2$ diversum, insuperque quando $A=4$; positive autem in omnibus casibus reliquis. Theorema, quale a cel. Wilson est prolatum, sub casu priori continetur. --- \emph{Ex. gr.} pro $A=15$ productum e numeris $1,2,4,7,8,11,13,14$ est $\equiv1\,(\operatorname{mod.}15)$. Demonstrationem brevitatis gratia non adiungimus: observamus tantum, eam simili modo perfici posse ut in art. praec., excepto quod congruentia $xx\equiv1$ plures quam duas radices habere potest, quae considerationes quasdam peculiares postulant. Posset etiam demonstratio ex consideratione indicum peti, similiter ut in art. 75, si ea quae mox de modulis non primis trademus conferantur.

\Article{79}
Revertimur ad enumerationem aliarum propositionum (art. 75).

\emph{Summa omnium terminorum periodi numeri cuiusvis est $\equiv0$}, uti in ex. art. 75, $1+5+12+8=26\equiv0\,(\operatorname{mod.}13)$.

\emph{Dem.} Numerus de cuius periodo agitur, sit $=a$, atque exponens ad quem pertinet, $=t$, eritque summa terminorum omnium periodi,
\[\equiv1+a+aa+a^3+\text{etc.}+a^{t-1}\equiv\frac{a^t-1}{a-1}\,(\operatorname{mod.}p)\]
At $a^t-1\equiv0$: quare summa haec semper erit $\equiv0$ (art. 22), nisi forte $a-1$ per $p$ sit divisibilis, sive $a\equiv1$; hunc igitur casum excipere oportet, si vel unum terminum \emph{periodum} vocare velimus.

\Article{80}
\emph{Productum ex omnibus radicibus primitivis est $\equiv1$}, excepto unico casu. $p=3$; tum enim una tantum datur radix primitiva, $2$.

\emph{Demonstr.} Si radix primitiva quaecunque pro basi assumitur, indices radicum omnium primitivarum erunt numeri ad $p-1$ primi simulque ipso minores. At horum numerorum summa, \emph{i. e.} index producti ex omnibus radicibus primitivis, est $\equiv0\,(\operatorname{mod.}p-1)$ adeoque productum $\equiv1\,(\operatorname{mod.}p)$; facile enim perspicitur. si $k$ fuerit numerus ad $p-1$ primus, etiam $p-1-k$ ad $p-1$ primum fore adeoque binos numeros ad $p-1$ primos summam constituere per $p-1$ divisibilem; ($k$ autem ipsi $p-1-k$ numquam aequalis esse potest, praeter casum, $p-1=2$, sive $p=3$, quem excepimus; manifesto enim $\frac{p-1}{2}$ in omnibus reliquis casibus ad $p-1$ non est primus).

\SourceLeaf{68}
\Article{81}
\emph{Summa omnium radicum primitivarum est aut} $\equiv0$ (quando $p-1$ per \emph{quadratum} aliquod est divisibilis), \emph{aut $\equiv\pm1\,(\mathit{mod.}p)$}, (quando $p-1$ est productum e numeris primis inaequalibus; quorum multitudo si est par signum positivum, si vero impar, negativum sumendum).

\emph{Ex.} $1^{0}$ pro $p=13$, habentur radices primitivae $2,6,7,11$, quarum summa $26\equiv0\,(\operatorname{mod.}13)$.

$2^{0}$ pro $p=11$, radices primitivae sunt $2,6,7,8$ quarum summa $23\equiv+1\,(\operatorname{mod.}11)$.

$3^{0}$ pro $p=31$, radices primitivae sunt $3,11,12,13,17.\,21,22,24$, quarum summa, $123\equiv-1\,(\operatorname{mod.}31)$.

\emph{Demonstr.} Supra demonstravimus (art. 55, II), si $p-1$ fuerit $=a^{\alpha}b^{\beta}c^{\gamma}$ etc. (designantibus $a,b,c$ etc. numeros primos inaequales) atque $A,B,C$ etc. numeri quicunque ad exponentes $a^{\alpha},b^{\beta},c^{\gamma}$ etc. respective pertinentes, omnia producta $ABC$ etc. exhibere radices primitivas. Facile vero etiam demonstrari potest, quamvis radicem primitivam per huiusmodi productum exhiberi posse et quidem unico tantum modo\HistoricalNote{*)}{Determinentur scilicet numeri $\mathfrak{a},\mathfrak{b},\mathfrak{c}$ etc. ita, ut sit $\mathfrak{a}\equiv1\,(\operatorname{mod.}a^{\alpha})$ et $\equiv0\,(\operatorname{mod.}b^{\beta}c^{\gamma}\text{etc.})$; $\mathfrak{b}\equiv1\,(\operatorname{mod.}b^{\beta})$ et $\equiv0\,(\operatorname{mod.}a^{\alpha}c^{\gamma}\text{etc.})$ etc. (vid. art. 32), unde fiet $\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\text{etc.}\equiv1\,(\operatorname{mod.}p-1)$, (art. 19). Iam si radix primitiva quaecunque, $r$, per productum $ABC$ etc. exhiberi debet accipiatur $A\equiv r^{\mathfrak{a}},B\equiv r^{\mathfrak{b}},C\equiv r^{\mathfrak{c}}$ etc., atque pertinebunt $A$ ad exponentem $a^{\alpha}$, $B$ ad exponentem $b^{\beta}$ etc.; productumque ex omnibus $A,B,C$ etc. erit $\equiv r\,(\operatorname{mod.}p)$; denique facile perspicitur $A,B,C$ etc. alio modo determinari non posse.}.

Unde sequitur haec producta loco ipsarum radicum primitivarum accipi posse. At quoniam in his productis omnes valores ipsius $A$ cum omnibus ipsius $B$ etc. combinari oportet, omnium horum productorum summa aequalis est producto ex summa omnium valorum ipsius $A$, in summam omnium valorum ipsius $B$, in summam omnium valorum ipsius $C$ etc. uti ex doctrina combinationum notum est. Designentur omnes valores ipsorum $A$; $B$ etc., per $A,A^{\prime},A^{\prime\prime}$ etc.: $B,B^{\prime},B^{\prime\prime}$ etc. etc., eritque summa omnium radicum primitivarum
\[\equiv(A+A^{\prime}+\text{etc.})(B+B^{\prime}+\text{etc.})\text{etc.}\]
Iam dico, si exponens $\alpha$ fuerit $=1$, summam $A+A^{\prime}+A^{\prime\prime}+\text{etc.}$ fore $\equiv-1\,(\operatorname{mod.}p)$, si vero $\alpha$ fuerit $>1$, summam hanc fore $\equiv0$, similiterque de reliquis $\beta,\gamma$ etc. Simulac haec erunt demonstrata, theorematis nostri veritas
mani\SourceLeaf{69}festa erit. Quando enim $p-1$ per quadratum aliquod divisibilis est, aliquis exponentium $\alpha,\beta,\gamma$ etc. unitatem superabit, adeoque aliquis factorum, quorum producto congrua est summa omnium radicum primitivarum, erit $\equiv0$, et proin etiam productum ipsum: quando vero $p-1$ per nullum quadratum dividi potest, omnes exponentes $\alpha,\beta,\gamma$ etc. erunt $=1$, unde summa omnium radicum primitivarum congrua erit producto ex tot factoribus. quorum quisque $\equiv-1$, quot habentur numeri $a,b,c$ etc., adeoque erit $\equiv\pm1$, prout horum numerorum multitudo par vel impar. Illa autem ita probantur.

$1^{0}$. Quando $\alpha=1$ atque $A$ numerus ad exponentem $a$ pertinens, reliqui numeri ad hunc exponentem pertinentes erunt $A^2,A^3\GaussFourDots A^{a-1}$. At
\[1+A+A^2+A^3\GaussFourDots+A^{a-1}\]
est summa periodi completae, adeoque $\equiv0$ (art. 79), quare
\[A+A^2+A^3\GaussFourDots+A^{a-1}\equiv-1\]

$2^{0}$. Quando autem $\alpha>1$, atque $A$ numerus ad exponentem $a^{\alpha}$ pertinens. reliqui numeri ad hunc exponentem pertinentes habebuntur, si ex his $A^2,A^3,A^4\GaussFourDots A^{a^{\alpha}-1}$ reiiciuntur $A^a,A^{2a},A^{3a}$ etc., vid. art. 53; quare summa eorum erit
\[\equiv1+A+A^2\GaussFourDots+A^{a^{\alpha}-1}-(1+A^a+A^{2a}\GaussFourDots+A^{a^{\alpha}-a})\]
\emph{i. e.} congrua differentiae duarum periodorum, adeoque $\equiv0$. \emph{Q. E. D.}

\begin{center}\emph{De modulis qui sunt numerorum primorum potestates.}\end{center}

\Article{82}
Omnia quae hactenus exposuimus innituntur suppositioni, modulum esse numerum primum. Superest ut eum quoque casum consideremus, ubi pro modulo assumitur numerus compositus. Attamen quum hic neque proprietates tam elegantes eniteant, quam in casu priori, neque ad eas inveniendas artificiis subtilibus sit opus, sed potius omnia fere per solam principiorum praecedentium applicationem erui possint. omnes minutias hic exhaurire superfluum atque taediosum foret. Breviter itaque quae huic casui cum priori sint communia quaeque propria exponemus.

\SourceLeaf{70}
\Article{83}
Propositiones artt. 45---48 generaliter iam sunt demonstratae. At prop. art. 49 ita immutari debet:

\emph{Si $f$ designat, quot numeri dentur ad $m$ primi simul ipso $m$ minores, i. e. si $f=\phi m$ (art. 38): exponens $t$ infimae potestatis numeri dati $a$ ad $m$ primi, quae secundum modulum $m$ unitati est congrua, vel erit $=f$ vel pars aliquota huius numeri.}

Demonstratio prop. art. 49 etiam pro hoc casu valere potest, si modo ubique loco ipsius $p$, $m$, loco ipsius $p-1$, $f$, et loco numerorum $1,2,3,\GaussFourDots p-1$, numeri ad $m$ primi simulque ipso $m$ minores substituantur. Huc itaque lectorem ablegamus. Ceterum demonstrationes reliquae de quibus illic locuti sumus (artt. 50, 51) non sine multis ambagibus ad hunc casum applicari possunt. --- At respectu propositionum sequentium, art. 52 sqq. magna differentia incipit inter modulos, qui numerorum primorum sunt potestates, eosque, qui per plures numeros primos dividi possunt. Seorsim itaque modulos prioris generis contemplabimur.

\Article{84}
Si modulus $m=p^n$, designante $p$ numerum primum, erit $f=p^{n-1}(p-1)$ (art. 38). Iam si disquisitiones in artt. 53, 54 contentae ad hunc casum applicantur, mutatis mutandis uti in art. praec. praescripsimus, invenietur, omnia quae ibi demonstrata sunt etiam pro hoc casu locum habere, si modo ante probatum esset, congruentiam formae $x^t-1\equiv0\,(\operatorname{mod.}p^n)$ plures quam $t$ radices diversas habere non posse. Pro modulo primo hanc veritatem ex propositione generaliori art. 43 deduximus, quae autem in omni sua extensione de modulis primis tantummodo valet, neque adeo ad hunc casum applicanda. Attamen propositionem pro hoc casu particulari veram esse per methodum singularem demonstrabimus. Infra (sect. VIII) idem facilius invenire docebimus.

\Article{85}
Demonstrandum proponimus nobis hoc theorema:

\emph{Si numerorum $t$ et $p^{n-1}(p-1)$ divisor communis maximus est $e$, congruentia $x^t\equiv1\,(\mathit{mod.}p^n)$ habebit $e$ radices diversas.}

Sit $e=kp^{\nu}$ ita ut $k$ factorem $p$ non involvat, adeoque numerum $p-1$

%% ---- begin sections/source/physical071_074.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{71}metiatur. Tum congruentia $x^t\equiv1$ secundum modulum $p$ habebit $k$ radices diversas, quibus per $A,B,C$ etc. designatis, radix quaecunque eiusdem congruentiae secundum modulum $p^n$, congrua esse debet secundum modulum $p$ alicui numerorum $A,B,C$ etc. Iam demonstrabimus, congruentiam $x^t\equiv1.\,(\operatorname{mod.}p^n)$ habere $p^{\nu}$ radices ipsi $A$, totidem ipsi $B$ etc. congruas secundum modulum $p$. Quo facto omnium radicum numerus erit $kp^{\nu}$ sive $e$, uti diximus. Illam vero demonstrationem ita adornabimus, ut \emph{primo} ostendamus, si $\alpha$ fuerit radix ipsi $A$ secundum modulum $p$ congrua, etiam

\[\alpha+p^{n-\nu},\ \alpha+2p^{n-\nu},\ \alpha+3p^{n-\nu},\mathinner{.\,.\,.\,.}\alpha+(p^{\nu}-1)p^{n-\nu}\]

fore radices; \emph{secundo,} numeros ipsi $A$ secundum modulum $p$ congruos alios quam qui in forma $\alpha+hp^{n-\nu}$ sint comprehensi (denotante $h$ integrum quemcunque), radices esse non posse: unde manifesto $p^{\nu}$ radices diversae habebuntur, et non plures: atque idem etiam de radicibus, quae singulis $B,C$ etc. sunt congruae, locum habebit: \emph{tertio} docebimus, quomodo semper radix, ipsi $A$ secundum $p$ congrua, inveniri possit.

\Article{86}

\textsc{Theorema.} \emph{Si uti in art. praec. $t$ est numerus per $p^{\nu}$, neque vero per $p^{\nu+1}$ divisibilis, erit}

\[\begin{aligned}
(\alpha+hp^{\mu})^t-\alpha^t&\equiv0\,(mod.p^{\mu+\nu}),\\
&\textit{at}\ \equiv\alpha^{t-1}hp^{\mu}t\,(mod.p^{\mu+\nu+1})
\end{aligned}\]

Theorematis pars posterior locum non habet, quando $p=2$ simulque $\mu=1$.

Demonstratio huius theorematis ex evolutione potestatis binomii peti posset, si ostenderetur omnes terminos post secundum per $p^{\mu+\nu+1}$ divisibiles esse. Sed quoniam consideratio denominatorum coefficientium in aliquot ambages deducit, methodum sequentem praeferimus.

Ponamus \emph{primo} $\mu>1$ atque $\nu=1$, eritque propter

\[x^t-y^t=(x-y)(x^{t-1}+x^{t-2}y+x^{t-3}y^2+\text{etc.}+y^{t-1})\]

\[\begin{aligned}
(\alpha+hp^{\mu})^t-\alpha^t={}&hp^{\mu}((\alpha+hp^{\mu})^{t-1}\\
&+(\alpha+hp^{\mu})^{t-2}\alpha+\text{etc.}+\alpha^{t-1})
\end{aligned}\]

At est $\alpha+hp^{\mu}\equiv\alpha\,(\operatorname{mod.}p^2)$
\SourceLeaf{72}quare quisque terminus $(\alpha+hp^{\mu})^{t-1}$, $(\alpha+hp^{\mu})^{t-2}\alpha$ etc. erit $\equiv\alpha^{t-1}(\operatorname{mod.}p^2)$, adeoque omnium summa $\equiv t\alpha^{t-1}(\operatorname{mod.}p^2)$ sive formae $t\alpha^{t-1}+Vp^2$ denotante $V$ numerum quemcunque. Hinc $(\alpha+hp^{\mu})^t-\alpha^t$ erit formae

\[\begin{aligned}
&\alpha^{t-1}hp^{\mu}t+Vhp^{\mu+2},\\
&\textit{i. e.}\ \equiv\alpha^{t-1}hp^{\mu}t(\operatorname{mod.}p^{\mu+2})\quad\text{et}\ \equiv0\,(\operatorname{mod.}p^{\mu+1}).
\end{aligned}\]

\noindent Pro hoc itaque casu theorema est demonstratum.

Iam si theorema pro aliis ipsius $\nu$ valoribus verum non esset, manente etiamnum $\mu>1$, limes aliquis necessario daretur, usque ad quem theorema semper verum foret, ultra vero falsum. Sit minimus valor ipsius $\nu$, pro quo falsum est $=\varphi$, unde facile perspicitur, si $t$ per $p^{\varphi-1}$ non autem per $p^{\varphi}$ fuerit divisibilis, theorema adhuc verum esse, at si loco ipsius $t$ substituatur $tp$, falsum. Habemus itaque

\[\begin{aligned}
(\alpha+hp^{\mu})^t&\equiv\alpha^t+\alpha^{t-1}hp^{\mu}t(\operatorname{mod.}p^{\mu+\varphi})\\
&\text{sive}\ =\alpha^t+\alpha^{t-1}hp^{\mu}t+up^{\mu+\varphi}
\end{aligned}\]

\noindent denotante $u$ numerum integrum. At quia pro $\nu=1$ theorema iam est demonstratum, erit

\[\begin{aligned}
(\alpha^t+\alpha^{t-1}hp^{\mu}t+up^{\mu+\varphi})^p\equiv{}&\alpha^{tp}+\alpha^{tp-1}hp^{\mu+1}t\\
&+\alpha^{tp-t}up^{\mu+\varphi+1}\,(\operatorname{mod.}p^{\mu+\varphi+1})
\end{aligned}\]

\noindent adeoque etiam

\[(\alpha+hp^{\mu})^{tp}\equiv\alpha^{tp}+\alpha^{tp-1}hp^{\mu}tp\,(\operatorname{mod.}p^{\mu+\varphi+1})\]

\noindent \emph{i. e.} theorema etiam verum, si loco ipsius $t$ substituitur $tp$, \emph{i. e.} etiam pro $\nu=\varphi$, contra hypothesin. Unde manifestum pro omnibus ipsius $\nu$ valoribus theorema verum esse.

\Article{87}

Superest casus ubi $\mu=1$. Per methodum prorsus similem ei qua in art. praec. usi sumus, sine adiumento theorematis binomialis demonstrari potest, esse

\[\begin{aligned}
(\alpha+hp)^{t-1}&\equiv\alpha^{t-1}+\alpha^{t-2}(t-1)hp\quad(\operatorname{mod.}p^2)\\
\alpha(\alpha+hp)^{t-2}&\equiv\alpha^{t-1}+\alpha^{t-2}(t-2)hp\\
\alpha\alpha(\alpha+hp)^{t-3}&\equiv\alpha^{t-1}+\alpha^{t-2}(t-3)hp\\
\text{etc.}\quad&
\end{aligned}\]

\noindent unde aggregatum erit (quia partium multitudo $=t$)

\SourceLeaf{73}
\[\equiv t\alpha^{t-1}+\tfrac{(t-1)t}{2}\alpha^{t-2}hp(\operatorname{mod.}p^2)\]

At quoniam $t$ per $p$ divisibilis, etiam $\dfrac{(t-1)t}{2}$ per $p$ divisibilis erit in omnibus casibus excepto eo ubi $p=2$ de quo iam in art. praec. monuimus. In reliquis autem casibus erit $\tfrac{(t-1)t}{2}\alpha^{t-2}hp\equiv0\,(\operatorname{mod.}p^2)$, adeoque etiam illud aggregatum $\equiv t\alpha^{t-1}(\operatorname{mod.}p^2)$ ut in art. praec. In reliquis demonstratio hic eodem modo procedit ut istic.

Colligimus igitur generaliter unico casu $p=2$ excepto, esse

\[(\alpha+hp^{\mu})^t\equiv\alpha^t(\operatorname{mod.}p^{\mu+\nu})\]

\noindent et $(\alpha+hp^{\mu})^t\ \textit{non}\equiv\alpha^t$ pro quovis modulo qui sit altior potestas ipsius $p$, quam haec $p^{\mu+\nu}$, quoties quidem $h$ per $p$ non est divisibilis, atque $p^{\nu}$ potestas suprema ipsius $p$ quae numerum $t$ dividit.

Hinc protinus derivantur propositiones 1. et 2. quas art. 85 demonstrandas nobis proposueramus: scilicet

\emph{primo,} si $\alpha^t\equiv1$, erit etiam $(\alpha+hp^{n-\nu})^t\equiv1\,(\operatorname{mod.}p^n)$;

\emph{secundo} si numerus aliquis $\alpha^{\prime}$ ipsi $A$ adeoque etiam ipsi $\alpha$ secundum modulum $p$ congruus, neque vero huic secundum modulum $p^{n-\nu}$, congruentiae $x^t\equiv1\,(\operatorname{mod.}p^n)$ satisfaceret, ponamus $\alpha^{\prime}$ esse $=\alpha+lp^{\lambda}$, ita ut $l$ per $p$ non sit divisibilis, eritque $\lambda<n-\nu$, tunc autem $(\alpha+lp^{\lambda})^t$ secundum modulum $p^{\lambda+\nu}$ ipsi $\alpha^t$ congruus erit, non autem secundum modulum $p^n$, quae est altior potestas, quare $\alpha^{\prime}$ radix congruentiae $x^t\equiv1$ esse nequit.

\Article{88}

\emph{Tertium} vero fuit radicem aliquam congruentiae $x^t\equiv1\,(\operatorname{mod.}p^n)$, ipsi $A$ congruam, invenire. Ostendemus hic tantummodo quomodo hoc fieri possit, si iam radix eiusdem congruentiae secundum modulum $p^{n-1}$ innotuerit; manifesto hoc sufficit, quum a modulo $p$ pro quo $A$ est radix, ad modulum $p^2$, sicque deinceps ad omnes potestates consecutivas progredi possimus.

Esto itaque $\alpha$ radix congruentiae $x^t\equiv1\,(\operatorname{mod.}p^{n-1})$ quaeriturque radix eiusdem congruentiae secundum modulum $p^n$, ponatur haec $=\alpha+hp^{n-\nu-1}$, quam formam eam habere debere ex art. praec. sequitur (casum ubi $\nu=n-1$
\SourceLeaf{74}postea seorsim considerabimus: maior vero quam $n-1$, $\nu$ esse nequit). Debet itaque esse

\[(\alpha+hp^{n-\nu-1})^t\equiv1(\operatorname{mod.}p^{n-1})\]

\noindent At\hfill $(\alpha+hp^{n-\nu-1})^t\equiv\alpha^t+\alpha^{t-1}htp^{n-\nu-1}\,(\operatorname{mod.}p^n)$\hfill\mbox{}

\noindent Si itaque $h$ ita determinatur, ut fiat $1\equiv\alpha^t+\alpha^{t-1}htp^{n-\nu-1}\,(\operatorname{mod.}p^n)$; sive (quia per hyp. $1\equiv\alpha^t(\operatorname{mod.}p^{n-1})$ atque $t$ per $p^{\nu}$ divisibilis) ita ut fiat $\dfrac{\alpha^t-1}{p^{n-1}}+\alpha^{t-1}h\dfrac{t}{p^{\nu}}$ per $p$ divisibilis, quaesito satisfactum erit. Hoc autem semper fieri posse ex Sect. praec. manifestum, quum $t$ per altiorem ipsius $p$ potestatem quam $p^{\nu}$ dividi non posse hic supponamus, adeoque $\alpha^{t-1}\dfrac{t}{p^{\nu}}$ ad $p$ sit primus.

Si vero $\nu=n-1$ \emph{i. e} $t$ per $p^{n-1}$ sive etiam per altiorem ipsius $p$ potestatem divisibilis, quivis valor $A$ congruentiae $x^t\equiv1$ secundum modulum $p$ satisfaciens eidem etiam secundum modulum $p^n$ satisfaciet. Sit enim $t=p^{n-1}\tau$, eritque $t\equiv\tau(\operatorname{mod.}p-1)$: quare quoniam $A^t\equiv1\,(\operatorname{mod.}p)$ erit etiam $A^{\tau}\equiv1\,(\operatorname{mod.}p)$. Ponatur itaque $A^{\tau}=1+hp$ eritque $A^t=(1+hp)^{p^{n-1}}\equiv1(\operatorname{mod.}p^n)$ art. 87.

\Article{89}

Omnia quae art. 57 sqq. adiumento theorematis, congruentiam $x^t\equiv1$ plures quam $t$ radices diversas non habere eruimus, etiam pro modulo qui est numeri primi potestas locum habent, et si \emph{radices primitivae} vocantur numeri, qui ad exponentem $p^{n-1}(p-1)$ pertinent, sive in quorum periodis omnes numeri per $p$ non divisibiles inveniuntur, etiam hic radices primitivae exstabunt. Omnia autem quae supra de indicibus eorumque usu tradidimus, necnon de solutione congruentiae $x^t\equiv1$, ad hunc quoque casum applicari possunt. Quae quum nulli difficultati obnoxia sint omnia ex integro repetere superfluum foret. Praeterea radices congruentiae $x^t\equiv1$ secundum modulum $p^n$ e radicibus eiusdem congruentiae secundum $p$ deducere docuimus. Sed de eo casu ubi potestas aliqua numeri 2 est modulus, quia supra exceptus fuit, aliqua adhuc sunt adiicienda.

\begin{center}\emph{Moduli qui sunt potestates binarii.}\end{center}

\Article{90}

\emph{Si potestas aliqua numeri 2, altior quam secunda, puta $2^n$ pro modulo accipitur, numeri cuiusvis imparis potestas exponentis $2^{n-2}$, unitati est congrua.}

%% ---- begin sections/source/physical075_078.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{75}\emph{Ex. gr.} $3^8=6561\equiv1\,(\operatorname{mod.}32)$.

Quivis enim numerus impar vel sub forma $1+4h$, vel sub hac $-1+4h$ comprehenditur: unde propositio protinus sequitur (theor. art. 86).

Quoniam igitur exponens ad quem quicunque numerus impar secundum modulum $2^n$ pertinet, divisor ipsius $2^{n-2}$ esse debet, quivis ad aliquem horum numerum pertinebit $1,2,4,8\mathinner{.\,.\,.\,.}2^{2n-2}$, ad quemnam vero pertineat ita facile diiudicatur. Sit numerus propositus $=4h\pm1$, atque exponens maximae potestatis numeri 2, quae ipsum $h$ metitur, $=m$ (qui etiam $=0$ esse potest, quando scilicet $h$ est impar); tum exponens ad quem numerus propositus pertinet, erit $=2^{n-m-2}$, siquidem $n>m+2$; si autem $n=$ vel $<m+2$, numerus propositus est $\equiv\pm1$ adeoque vel ad exponentem 1 vel ad exponentem 2 pertinebit. Numerum enim formae $\pm1+2^{m+2}k$, (quae huic aequivalet, $4h\pm1$) ad potestatem exponentis $2^{n-m-2}$ elevatum unitati secundum modulum $2^n$ congruum fieri, ad potestatem autem exponentis, qui est inferior numeri 2 potestas, incongruum, ex art. 86 nullo negotio deducitur. Numerus itaque quicunque formae $8k+3$ vel $8k+5$ ad exponentem $2^{n-2}$ pertinebit.

\Article{91}

Hinc patet eo sensu quo supra expressionem accepimus, \emph{radices primitivas} hic non dari, nullos scilicet numeros, quorum periodus omnes numeros modulo minores ad ipsumque primos amplectatur. Attamen facile perspicitur, analogon hic haberi. Invenitur enim, numeri formae $8k+3$ potestatem exponentis imparis semper esse formae $8k+3$, potestatem autem exponentis paris, semper formae $8k+1$; nulla igitur potestas formae $8k+5$ aut $8k+7$ esse potest. Quare quum periodus numeri formae $8k+3$, ex $2^{n-2}$ terminis diversis constet, quorum quisque aut formae $8k+3$ aut huius $8k+1$, neque plures huiusmodi numeri modulo minores dentur quam $2^{n-2}$, manifesto quivis numerus formae $8k+1$ vel $8k+3$ congruus est secundum modulum $2^n$ potestati alicui numeri cujuscunque formae $8k+3$. Simili modo ostendi potest periodum numeri formae $8k+5$ comprehendere omnes numeros formarum $8k+1$ et $8k+5$. Si igitur numerus formae $8k+5$ pro basi assumitur, omnes numeri formae $8k+1$ et $8k+5$, positive, omnesque formae $8k+3$ et $8k+7$, negative sumti, indices reales nanciscentur, et quidem hic indices secundum $2^{n-2}$ congrui pro aequivalentibus sunt habendi. Hoc modo tabula nostra I intelligenda, ubi pro modulis 16, 32 et 64
\SourceLeaf{76}(namque pro modulo $8$ nulla tabula necessaria erit) semper numerum $5$ pro basi accepimus. \emph{Ex. gr.} numero $19$ qui est formae $8n+3$ adeoque \emph{negative} sumendus, respondet pro modulo $64$ index $7$, id quod significat esse $5^7\equiv-19\,(\operatorname{mod.}64)$.

Numeris autem formarum $8n+1$, $8n+5$ negative, atque numeris formarum $8n+3$, $8n+7$ positive acceptis, indices quasi imaginarii tribuendi forent. Quos introducendo calculus indicum ad algorithmum perquam simplicem reduci potest. Sed quoniam, si haec ad omnem rigorem exponere vellemus, nimis longe evagari oporteret, hoc negotium ad aliam occasionem nobis reservamus, quando forsan fusius quantitatum imaginarium theoriam, quae nostro quidem iudicio a nemiue hactenus ad notiones claras est reducta, pertractare suscipiemus. Periti hunc algorithmum facile ipsi eruent: qui minus sunt exercitati, perinde tamen tabula hac uti poterunt, ut ii qui recentiorum commenta de \emph{logarithmis} imaginariis ignorant. logarithmis utuntur, si quidem principia supra stabilita probe tenuerint.

\begin{center}\small\emph{Moduli e pluribus primis compositi.}\end{center}

\Article{92}

Secundum modulum e pluribus primis compositum tantum non omnia quae ad residua potestatum pertinent ex theoria congruentiarum generali deduci possunt; quia vero infra congruentias quascunque secundum modulum e pluribus primis compositum ad congruentias, quarum modulus est primus aut primi potestas, reducere fusius docebimus, non est quod huic rei multum hic immoremur. Observamus tantum, bellissimam proprietatem, quae pro reliquis modulis locum habeat, quod scilicet semper exstent numeri quorum periodus omnes numeros ad modulum primos complectatur, hic deficere, excepto unico casu, quando scilicet modulus est duplum numeri primi, aut potestatis numeri primi.
Si enim modulus $m$ redigitur ad formam $A^aB^bC^c$ etc. designantibus $A,B,C$ etc. numeros primos diversos, praeterea $A^{a-1}(A-1)$ designatur per $\alpha$, $B^{b-1}(B-1)$ per $\beta$ etc. denique $z$ est numerus ad $m$ primus; erit $z^{\alpha}\equiv1\,(\operatorname{mod.}A^a)$. $z^{\beta}\equiv1\,(\operatorname{mod.}B^b)$ etc. Quodsi igitur $\mu$ est minimus numerorum $\alpha,\beta,\gamma$ etc. dividuus communis, erit $z^{\mu}\equiv1$ secundum omnes modulos $A^a,B^b$ etc. adeoque etiam secundum $m$, cui illorum productum est aequale. At excepto casu ubi $m$ est duplum numeri primi aut potestatis numeri primi, numerorum $\alpha,\beta,\gamma$ etc. dividuus communis minimus, ipsorum producto est minor (quoniam numeri $\alpha,\beta,\gamma$ etc. inter se primi esse nequeunt sed certe divisorem $2$ communem habent). Nullius itaque numeri
\SourceLeaf{77}periodus tot terminos comprehendere potest, quot dantur numeri ad modulum primi ipsoque minores, quia horum numerus producto ex $\alpha,\beta,\gamma$ etc. est aequalis. Ita \emph{ex. gr.} pro $m=1001$ cuiusvis numeri ad $m$ primi potestas exponentis $60$ unitati est congrua, quia $60$ est dividuus communis numerorum $6,10,12$. --- Casus autem ubi modulus est duplum numeri primi aut duplum potestatis numeri primi illi ubi est primus aut primi potestas prorsus est similis.

\Article{93}

Scriptorum in quibus alii geometrae de argumento in hac sectione pertractato egerunt, iam passim mentio est facta. Eos tamen qui quaedam fusius, quam nobis brevitas permisit, explicata desiderant, ablegamus imprimis ad sequentes ill. Euleri commentationes, ob perspicuitatem qua vir summus prae omnibus semper excelluit, maxime commendabiles.

\emph{Theoremata circa residua ex divisione potestatum relicta Comm. nov. Petr. T.} VII \emph{p.} 49 sqq.

\emph{Demonstrationes circa residua ex divisione potestatum per numeros primos resultantia.}\par
\hspace*{\parindent}\emph{Ibid. T.} XVIII \emph{p.} 85 sqq.

Adiungi his possunt \emph{Opusculorum analyt. T.} I, \emph{dissertt.} 5 et 8.

\begin{center}\rule{.28\linewidth}{.25pt}\end{center}

\clearpage
\pdfbookmark[0]{Sectio quarta}{orig-section-four}\hypertarget{orig-section-four}{}\zlabel{orig-section-four}
\SourceLeaf{78}\begin{center}
{\Large SECTIO QUARTA}\par\bigskip
{\small DE}\par\bigskip
{\Large CONGRUENTIIS SECUNDI GRADUS.}
\end{center}

\begin{center}\rule{.09\linewidth}{.25pt}\end{center}

\begin{center}\small\emph{Residua et non-residua quadratica.}\end{center}

\Article{94}

\textsc{Theorema.} \emph{Numero quocunque $m$ pro modulo accepto, ex numeris $0,1,2,3....m-1$, plures quam $\tfrac12m+1$ quando $m$ est par, sive plures quam $\tfrac12m+\tfrac12$, quando $m$ est impar quadrato congrui fieri non possunt.}

\emph{Dem.} Quoniam numerorum congruorum quadrata sunt congrua: quivis numerus, qui ulli quadrato congruus fieri potest, etiam quadrato alicui cuius radix $<m$ congruus erit. Sufficit itaque residua minima quadratorum $0,1,4,9....(m-1)^2$ considerare. At facile perspicitur, esse $(m-1)^2\equiv1$, $(m-2)^2\equiv2^2$, $(m-3)^2\equiv3^2$
etc. Hinc etiam, quando $m$ est par, quadratorum $(\tfrac12m-1)^2$ et $(\tfrac12m+1)^2$, $(\tfrac12m-2)^2$ et $(\tfrac12m+2)^2$ etc. residua minima eadem erunt: quando vero $m$ est impar, quadrata $(\tfrac12m-\tfrac12)^2$ et $(\tfrac12m+\tfrac12)^2$, $(\tfrac12m-\tfrac32)^2$ et $(\tfrac12m+\tfrac32)^2$ etc. erunt congrua. Unde
palam est, alios numeros, quam qui alicui ex quadratis $0,1,4,9....(\tfrac12m)^2$ congrui sint, quadrato congruos fieri non posse, quando $m$ par; quando vero impar, quemvis numerum, qui ulli quadrato sit congruus, alicui ex his $0,1,4,9....(\tfrac12m-\tfrac12)^2$ necessario congruum esse. Quare dabuntur ad summum in priori casu $\tfrac12m+1$ residua minima diversa, in posteriori $\tfrac12m+\tfrac12$. \emph{Q. E. D.}

\emph{Exemplum.} Secundum modulum $13$ quadratorum numerorum $0,1,2,3...6$ residua minima inveniuntur $0,1,4,9,3,12,10$, post haec vero eadem

%% ---- begin sections/source/physical079_082.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{79}
ordine inverso recurrunt $10,12,3$ etc. Quare numerus quisque, nulli ex istis residuis congruus, sive qui alicui ex his est congruus, $2,5,6,7.\ 8,11$, nulli quadrato congruus esse potest.

Secundum modulum $15$ haec inveniuntur residua $0,1,4,9,1,10,6,4$ post quae eadem ordine inverso recurrunt. Hic igitur numerus residuorum, quae quadrato congrua fieri possunt, minor adhuc est quam $\tfrac12m+\tfrac12$, quum sint $0,1,4,6,9,10$. Numeri autem $2,3,5,7,8,11,12,13,14$ et qui horum alicui sunt congrui, nulli quadrato secundum mod. $15$ congrui fieri possunt.

\Article{95}
Hinc colligitur, pro quovis modulo omnes numeros in duas classes distingui posse, quarum altera contineat numeros, qui quadrato alicui congrui fieri possint, altera eos qui non possint. Illos appellabimus \emph{residua quadratica numeri istius quem pro modulo accepimus}\HistoricalNote{*)}{Proprie quidem hic casu secundo alio sensu utimur, quam hucusque fecimus. Dicere scilicet oporteret, $r$ esse residuum quadrati $aa$ secundum modulum $m$ quando $r\equiv aa\,(\operatorname{mod.}m)$; at brevitatis gratia in hac sectione semper \emph{$r$ ipsius $m$} residuum quadraticum vocamus neque hinc ulla ambiguitas metuenda. Expressionem enim, \emph{residuum}, quando idem significat quod numerus congruus, abhinc non adhibebimus, nisi forte de residuis \emph{minimis} sermo sit, ubi nullum dubium esse potest.}, hos vero \emph{ipsius non-residua quadratica}, sive etiam, quoties ambiguitas nulla inde oriri potest, simpliciter \emph{residua} et \emph{non-residua}. Ceterum palam est sufficere, si omnes numeri $0,1,2\ldots m-1$ in classes redacti sint: numeri enim congrui ad eandem classem erunt referendi.

Etiam in hac disquisitione a modulis primis initium faciemus, quod itaque subintelligendum erit, etiamsi expressis verbis non moneatur. Numerus primus $2$ autem excludendus, sive numeri primi \emph{impares} tantum considerandi.

\begin{center}\small\emph{Quoties modulus est numerus primus, multitudo residuorum ipso minorum multitudini non-residuorum aequalis.}\end{center}

\Article{96}
\emph{Numero primo $p$ pro modulo accepto, numerorum $1,2,3\GaussFourDots p-1$ semissis erunt residua quadratica, reliqui non-residua, i. e. dabuntur $\tfrac12(p-1)$ residua totidemque non-residua.}

Facile enim probatur, omnia quadrata $1,4,9\ldots\tfrac14(p-1)^2$ esse incongrua. Scilicet si fieri posset $rr\equiv r^{\prime}r^{\prime}(\operatorname{mod.}p)$ atque numeri $r,r^{\prime}$ inaequales et non maiores quam $\tfrac12(p-1)$ posito $r>r^{\prime}$ i. q. licet, fieret $(r-r^{\prime})(r+r^{\prime})$ positivus et
\SourceLeaf{80}
per $p$ divisibilis. At uterque factor $r-r^{\prime}$, et $r+r^{\prime}$ ipso $p$ est minor, quare suppositio consistere nequit (art. 13). Habentur itaque $\tfrac12(p-1)$ residua quadratica inter hos numeros $1,2,3\GaussFourDots p-1$ contenta; plura vero inter ipsos esse nequeunt quia accedente residuo $0$ prodeunt $\tfrac12(p+1)$, quem numerum omnium residuorum multitudo superare nequit. Quare reliqui numeri erunt non-residua horumque multitudo $=\tfrac12(p-1)$.

Quum cifra semper sit residuum, hanc numerosque per modulum divisibiles ab investigationibus his excludimus, quia hic casus per se est clarus, theorematumque concinnitatem tantum turbaret. Ex eadem caussa etiam modulum $2$ exclusimus.

\Article{97}
Quum plura quae in hac Sect. exponemus etiam ex principiis Sect. praec. derivari possint, neque inutile sit, eandem veritatem per methodos diversas perscrutari, hunc nexum ostendemus. Facile vero intelligitur, omnes numeros quadrato congruos, indices \emph{pares} habere, eos contra, qui quadrato nullo modo congrui fieri possint, impares. Quia vero $p-1$ est numerus par, tot indices pares erunt quot impares, scilicet $\tfrac12(p-1)$, totidemque tum residua tum non-residua dabuntur.

\emph{Exempla.}\quad Pro modulis sunt residua
\begin{center}
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
$3$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1.$\\
$5$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1,4.$\\
$7$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1,2,4.$\\
$11$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1,3,4,5,9.$\\
$13$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1.3.4,9,10,12.$\\
$17$ & $\GaussFourDots,$ & $1,2,4,8,9,13,15,16.$\\
\multicolumn{3}{c}{etc.}
\end{tabular}
\end{center}
reliqui vero numeri his modulis minores, non-residua.

\begin{center}\small\emph{Quaestio, utrum numerus compositus residuum numeri primi dati sit an non-residuum, ab indole factorum pendet.}\end{center}

\Article{98}
\textsc{Theorema.}\quad \emph{Productum e duobus residuis quadraticis numeri primi $p$, est residuum; productum e residuo in non-residuum, est non-residuum; denique productum e duobus non-residuis, residuum.}

\SourceLeaf{81}
\emph{Demonstr.}\quad I.\quad Sint $A,B$ residua e quadratis $aa,bb$ oriunda sive $A\equiv aa$, $B\equiv bb$, eritque productum $AB$ quadrato numeri $ab$ congruum i. e. residuum.

II.\quad Quando $A$ est residuum, puta $\equiv aa$, $B$ vero non-residuum, $AB$ erit non-residuum. Ponatur enim si fieri potest $AB\equiv kk$, sitque valor expressionis $\frac{k}{a}\,(\mathrm{mod.}\,p)\equiv b$; erit itaque $aaB\equiv aabb$, unde $B\equiv bb$, i. e. $B$ residuum contra hyp.

\emph{Aliter.}\quad Multiplicentur omnes numeri qui inter hos $1,2,3\GaussFourDots p-1$ sunt residua (quorum multitudo $=\tfrac12(p-1)$), per $A$ omniaque producta erunt residua quadratica, et quidem erunt omnia incongrua. Iam si non-residuum $B$ per $A$ multiplicatur, productum nulli productorum quae iam habentur congruum erit; quare si residuum esset, haberentur $\tfrac12(p+1)$ residua incongrua inter quae nondum est residuum $0$, contra art. 96.

III.\quad Sint $A,B$ non-residua. Multiplicentur omnes numeri qui inter hos $1,2,3\GaussFourDots p-1$ sunt residua per $A$, habebunturque $\tfrac12(p-1)$ non-residua inter se incongrua (II); iam productum $AB$ nulli illorum congruum esse potest; quodsi igitur esset non-residuum, haberentur $\tfrac12(p+1)$ non-residua inter se incongrua, contra art. 96. Quare productum etc. \emph{Q. E. D.}

Facilius adhuc haec theoremata e principiis sect. praec. derivantur. Quia enim residuorum indices semper sunt pares, non-residuorum vero impares, index producti e duobus residuis vel non-residuis erit par, adeoque productum ipsum, residuum. Contra index producti e residuo in non-residuum erit impar adeoque productum ipsum non-residuum.

Utraque demonstrandi methodus etiam pro his theorematibus adhiberi potest: \emph{Expressionis $\frac{a}{b}\,(\mathit{mod.}\,p)$ valor erit residuum, quando numeri $a,b$ simul sunt residua, vel simul non-residua; contra autem erit non-residuum, quando numerorum $a,b$ alter est residuum alter non-residuum.} Possunt etiam ex conversione theorr. praecc. obtineri.

\Article{99}
Generaliter, productum ex quotcunque factoribus est residuum tum quando omnes sunt residua, tum quando non-residuorum, quae inter eos occurrunt, multitudo est par; quando vero multitudo non-residuorum quae inter factores reperiuntur est impar, productum erit non-residuum. Facile itaque diiudicari potest,
\SourceLeaf{82}
utrum numerus compositus sit residuum necne, si modo quid sint singuli ipsius factores constet. Quamobrem in tabula II numeros primos tantummodo recepimus. Oeconomia huius tabulae haec est. In margine positi sunt moduli\HistoricalNote{*)}{Quomodo etiam modulis compositis carere possimus mox docebimus.}, in facie vero numeri primi successivi; quando ex his aliquis fuit residuum moduli alicuius, in spatio utrique respondente lineola collocata est, quando vero numerus primus fuit non-residuum moduli, spatium respondens vacuum mansit.

\begin{center}\small\emph{De modulis, qui sunt numeri compositi.}\end{center}

\Article{100}
Antequam ad difficiliora progrediamur, quaedam de modulis non primis adiicienda sunt.

Si numeri primi $p$, potestas aliqua $p^n$ pro modulo assumitur (ubi $p$ non esse $2$ supponimus), omnium numerorum per $p$ non divisibilium moduloque minorum altera semissis erunt residua, altera non-residua, i. e. utrorumque multitudo $=\tfrac12(p-1)p^{n-1}$.

Si enim $r$ est residuum: quadrato alicui congruus erit, cuius radix moduli dimidium non superat, vid. art. 94. Iam facile perspicitur, dari $\tfrac12(p-1)p^{n-1}$ numeros per $p$ non divisibiles moduloque semisse minoribus; superest itaque ut demonstretur, omnium horum numerorum quadrata incongrua esse, sive residua quadratica diversa suppeditare. Quodsi duorum numerorum $a,b$ per $p$ non divisibilium moduloque semisse minorum quadrata essent congrua, foret $aa-bb$ sive $(a-b)(a+b)$ per $p^n$ divisibilis (posito i. q. licet $a>b$). Hoc vero fieri non potest, nisi \emph{vel} alter numerorum $a-b.\ a+b$ per $p^n$ fuerit divisibilis, quod fieri nequit, quoniam uterque $<p^n$, \emph{vel} alter per $p^m$ alter vero per $p^{n-m}$, i. e. uterque per $p$. Sed etiam hoc fieri nequit. Manifesto enim etiam summa et differentia $2a$ et $2b$ per $p$ foret divisibilis adeoque etiam $a$ et $b$ contra hyp. --- Hinc tandem colligitur inter numeros per $p$ non divisibiles moduloque minores $\tfrac12(p-1)p^{n-1}$ residua dari, reliquos quorum multitudo aeque magna, esse non-residua \emph{Q. E. D.} --- Potest etiam theorema hoc ex consideratione indicum derivari simili modo ut art. 97.

\Article{101}
\emph{Quivis numerus per $p$ non divisibilis, qui ipsius $p$ est residuum, erit residuum}

%% ---- begin sections/source/physical083_086.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{83}\emph{etiam ipsius $p^n$; qui vero ipsius $p$ est non-residuum, etiam ipsius $p^n$ non-residuum erit.}

Pars posterior huius propositionis per se est manifesta. Si itaque prior falsa esset, inter numeros ipso $p^n$ minores simulque per $p$ non divisibiles plures forent residua ipsius $p$ quam ipsius $p^n$, i. e. plures quam $\frac{1}{2}p^{n-1}(p-1)$. Nullo vero negotio perspici poterit, multitudinem residuorum numeri $p$ inter illos numeros esse praecise $=\frac{1}{2}p^{n-1}(p-1)$.

Aeque facile est, quadratum reipsa invenire, quod secundum modulum $p^n$ residuo dato sit congruum, si quadratum huic residuo secundum modulum $p$ congruum habetur.

Scilicet si quadratum habetur, $aa$, quod residuo dato $A$ secundum modulum $p^\mu$ est congruum, deducitur inde quadratum ipsi $A$ secundum modulum $p^\nu$ congruum (ubi $\nu>\mu$ et $=$ vel $<2\mu$ supponitur) sequenti modo. Ponatur radix quadrati quaesiti $=\pm a+xp^\mu$, quam formam eam habere debere facile perspicitur; debetque esse $aa\pm2axp^\mu+xxp^{2\mu}\equiv A\,(\mathrm{mod.}\,p^\nu)$ sive propter $2\mu\geq\nu$. $A-aa\equiv\pm2axp^\mu\,(\mathrm{mod.}\,p^\nu)$. Sit $A-aa=p^{\mu}d$, eritque $x$ valor expressionis $\pm\frac{d}{2a}\,(\mathrm{mod.}\,p^{\nu-\mu})$, quae huic $\pm\frac{A-aa}{2ap^\mu}\,(\mathrm{mod.}\,p^\nu)$ aequivalet.

Dato igitur quadrato ipsi $A$ secundum $p$ congruo, deducitur inde quadratum ipsi $A$ secundum modulum $p^2$ congruum; hinc ad modulum $p^4$, hinc ad $p^8$ etc. ascendi poterit.

\emph{Ex.} Proposito residuo $6$, quod secundum modulum $5$ quadrato $1$ congruum, invenitur quadratum $9^2$ cui secundum $25$ est congruum, $16^2$ cui secundum $125$. congruum etc.

\Article{102}

Quod vero attinet ad numeros per $p$ divisibiles, patet, eorum quadrata per $pp$ fore divisibilia, adeoque omnes numeros per $p$ quidem divisibiles, neque vero per $pp$, ipsius $p^n$ fore non residua. Generaliter vero, si proponitur numerus $p^k A$ ubi $A$ per $p$ non est divisibilis, hi casus erunt distinguendi:

1) Quando $k=$ vel $>n$, erit $p^k A\equiv0\,(\mathrm{mod.}\,p^n)$, i. e. residuum.

2) Quando $k<n$ atque impar. erit $p^k A$ non-residuum.

Si enim esset $p^k A=p^{2\kappa+1}A\equiv ss\,(\mathrm{mod.}\,p^n)$, $ss$ per $p^{2\kappa+1}$ divisibilis esset, id quod aliter fieri nequit, quam si fuerit $s$ per $p^{\kappa+1}$ divisibilis. Tunc vero $ss$
\SourceLeaf{84}etiam per $p^{2\kappa+2}$ divisibilis, adeoque etiam (quia $2\kappa+2$ certo non maior quam $n$) $p^k A$ \emph{i. e.} $p^{2\kappa+1}A$; sive $A$ per $p$, contra hyp.

3) Quando $k<n$ atque par. Tum $p^k A$ erit residuum vel non-residuum ipsius $p^n$, prout $A$ est residuum vel non-residuum ipsius $p$. Quando enim $A$ est residuum ipsius $p$, erit etiam residuum ipsius $p^{n-k}$. Posito autem $A\equiv aa (\mathrm{mod.}\,p^{n-k})$ erit $Ap^k\equiv aap^k\,(\mathrm{mod.}\,p^n)$, $aap^k$ vero est quadratum. Quando autem $A$ est non-residuum ipsius $p$, $p^k A$ residuum ipsius $p^n$ esse nequit. Ponatur enim $p^k A\equiv aa\,(\mathrm{mod.}\,p^n)$, eritque necessario $aa$ per $p^k$ divisibilis. Quotiens erit quadratum cui $A$ secundum modulum $p^{n-k}$ adeoque etiam secundum modulum $p$ congruus, \emph{i. e.} $A$ erit residuum ipsius $p$ contra hyp.

\Article{103}

Quoniam casum $p=2$ exclusimus, de hoc adhuc quaedam dicenda. Quando numerus $2$ est modulus, numerus quicunque erit residuum, non-residua nulla erunt. Quando vero $4$ est modulus, omnes numeri impares formae $4k+1$ erunt residua, omnes vero formae $4k+3$ non-residua. Tandem quando $8$ aut altior potestas numeri $2$ est modulus, omnes numeri impares formae $8k+1$ erunt residua, reliqui vero, seu ii qui sunt formarum $8k+3,\ 8k+5,\ 8k+7$, erunt non-residua. Pars posterior huius propositionis inde clara, quod quadratum cuiusvis numeri imparis, sive sit formae $4k+1$, sive formae $4k-1$, fit formae $8k+1$. Priorem ita probamus.

1) Si duorum numerorum vel summa vel differentia per $2^{n-1}$ est divisibilis, numerorum quadrata erunt congrua secundum modulum $2^n$. Si enim alter ponitur $=a$, erit alter formae $2^{n-1}h\pm a$, cuius quadratum invenitur $\equiv aa\,(\mathrm{mod.}\,2^n)$.

2) Quivis numerus impar, qui ipsius $2^n$ est residuum quadraticum, congruus erit quadrato alicui, cuius radix est numerus impar et $<2^{n-2}$. Sit enim quadratum quodcunque, cui numerus ille congruus, $aa$ atque numerus $a\equiv\pm\alpha (\mathrm{mod.}\,2^{n-1})$ ita ut $\alpha$ moduli semissem non superet (art. 4), eritque $aa\equiv\alpha\alpha$. Quare etiam numerus propositus erit $\equiv\alpha\alpha$. Manifesto vero tum $a$ tum $\alpha$ erunt impares atque $\alpha<2^{n-2}$.

3) Omnium numerorum imparium ipso $2^{n-2}$ minorum quadrata secundum $2^n$ incongrua erunt. Sint enim duo tales numeri $r$ et $s$, quorum quadrata si secundum $2^n$ essent congrua, foret $(r-s)(r+s)$ per $2^n$ divisibilis (posito $r>s$). Facile vero perspicitur numeros $r-s,\ r+s$ simul per $4$ divisibiles esse non
\SourceLeaf{85}posse, quare si alter tantummodo per $2$ est divisibilis, alter, ut productum per $2^n$ divisibilis fieret, per $2^{n-1}$ divisibilis esse deberet. \emph{Q. E. A.} quoniam uterque $<2^{n-2}$.

4) Quodsi denique haec quadrata ad \emph{residua} sua \emph{minima positiva} reducuntur, habebuntur $2^{n-3}$ residua quadratica diversa modulo minora\HistoricalNote{*)}{Puta quoniam multitudo numerorum imparium infra $2^{n-2}$ est $2^{n-3}$.}, quorum quodvis erit formae $8k+1$. Sed quum praecise $2^{n-3}$ numeri formae $8k+1$ modulo minores exstent, necessario hi omnes inter illa residua reperientur. \emph{Q. E. D.}

Ut quadratum numero dato formae $8k+1$ secundum modulum $2^n$ congruum inveniatur, methodus similis adhiberi potest, ut in art. 101; vid. etiam art. 88. --- Denique de numeris paribus eadem valent, quae art. 102 generaliter exposuimus.

\Article{104}

Circa multitudinem valorum diversorum (\emph{i. e.} secundum modulum incongruorum), quos expressio talis $V=\surd A\,(\mathrm{mod.}\,p^n)$ admittit, siquidem $A$ est residuum ipsius $p^n$, facile e praecc. colliguntur haec. (Numerum $p$ supponimus esse primum, ut ante, et brevitatis caussa casum $n=1$ statim includimus). I. Si $A$ per $p$ non est divisibilis, $V$ \emph{unum} valorem habet pro $p=2,\ n=1$, puta $V \equiv1$; \emph{duos}, quando $p$ est impar, nec non pro $p=2,\ n=2$, puta ponendo unum $\equiv v$, alter erit $\equiv-v$; \emph{quatuor} pro $p=2,\ n>2$. scilicet ponendo unum $\equiv v$, reliqui erunt $\equiv-v,\ 2^{n-1}+v,\ 2^{n-1}-v$. II. Si $A$ per $p$ divisibilis est, neque vero per $p^n$, sit potestas altissima ipsius $p$ ipsum $A$ metiens $p^{2\mu}$ (manifesto enim ipsius exponens par esse debebit) atque $A=ap^{2\mu}$. Tunc patet, omnes valores ipsius $V$ per $p^\mu$ divisibiles esse, et quotientes e divisione ortos fieri valores expr. $V^{\prime}=\surd a\,(\mathrm{mod.}\,p^{n-2\mu})$; hinc omnes valores diversi ipsius $V$ prodibunt, multiplicando omnes valores expr. $V^{\prime}$ inter $0$ et $p^{n-\mu}$ sitos per $p^\mu$; quare illi exhibebuntur per

\[
vp^\mu,\quad
vp^\mu+p^{n-\mu},\quad
vp^\mu+2p^{n-\mu}\ldots vp^\mu+(p^\mu-1)p^{n-\mu}
\]

si $v$ indefinite omnes valores \emph{diversos} expr. $V^{\prime}$ exprimit, ita ut illorum multitudo fiat $p^\mu,\ 2p^\mu$ vel $4p^\mu$, prout multitudo horum (per casum I) est $1,\ 2$ vel $4$. III. Si $A$ per $p^n$ divisibilis est, facile perspicitur, statuendo $n=2m$ vel $=2m-1$, prout par est vel impar, omnes numeros per $p^m$ divisibiles, neque ullos alios, esse valores ipsius $V$; quare omnes valores diversi hi erunt $0,p^m,2p^m\ldots(p^{n-m}-1)p^m$, quorum multitudo $p^{n-m}$.

\SourceLeaf{86}\Article{105}

Superest casus. ubi modulus $m$ e pluribus numeris primis compositus est. Sit $m=abc\ldots$, designantibus $a,b,c$ etc. numeros primos diversos aut primorum diversorum potestates, patetque statim, si $n$ sit residuum ipsius $m$, fore etiam $n$ residuum singulorum $a,b,c$ etc., adeoque $n$ certo non-residuum ipsius $m$ esse, si fuerit NR. ullius e numeris $a,b,c$ etc. Vice versa autem, si $n$ singulorum $a,b,c$ etc. residuum est, etiam residuum producti $m$ erit. Supponendo enim, $n\equiv A^2$, $B^2,C^2$ etc. sec. mod. $a,b,c$ etc. resp., patet, si numerus $N$ ipsis $A,B,C$ etc. sec. mod. $a,b,c$ etc. resp. congruus eruatur (art. 32), fore $n\equiv NN$ secundum omnes hos modulos adeoque etiam secundum productum $m$. --- Quum facile perspiciatur, hoc modo e combinatione \emph{cuiusvis} valoris ipsius $A$ sive expr. $\surd n\,(\mathrm{mod.}\,a)$ cum \emph{quovis} valore ipsius $B$ cum \emph{quovis} valore ipsius $C$ etc. oriri valorem ipsius $N$ sive expr. $\surd n\,(\mathrm{mod.}\,m)$, nec non e combinationibus diversis produci diversos $N$, et e cunctis cunctos: multitudo omnium valorum diversorum ipsius $N$ aequalis erit producto e multitudinibus valorum ipsorum $A,B,C$ etc. quas determinare in art. praec. docuimus. --- Porro manifestum est, si unus valor expressionis $\surd n\,(\mathrm{mod.}\,m)$ sive ipsius $N$ fuerit notus, hunc simul fore valorem omnium $A,B,C$ etc.; et quum hinc per art. praec. omnes reliqui valores harum quantitatum deduci possint, facile sequitur, ex uno valore ipsius $N$ omnes reliquos obtineri posse.

\emph{Ex.} Sit modulus $315$ cuius residuum an non-residuum sit $46$, quaeritur. Divisores primi numeri $315$ sunt $3,5,7$, atque numerus $46$ residuum cuiusvis eorum quare etiam ipsius $315$ erit residuum. Porro. quia $46\equiv1$, et $\equiv64 (\mathrm{mod.}\,9)$; $\equiv1$ et $\equiv16\,(\mathrm{mod.}\,5)$; $\equiv4$ et $\equiv25\,(\mathrm{mod.}\,7)$, inveniuntur radices quadratorum, quibus $46$ secundum modulum $315$ congruus. $19,26,44,89,226$, $271,289,296$.

\begin{center}
\small\itshape
Criterium generale, utrum numerus datus numeri primi dati residuum sit an non-residuum.
\end{center}

\Article{106}

Ex praecedentibus colligitur, si tantummodo semper dignosci possit utrum \emph{numerus primus} datus numeri \emph{primi dati} residuum sit an non-residuum, omnes reliquos casus ad hunc reduci posse. Pro illo itaque casu criteria certa omni studio nobis erunt indaganda. Antequam autem hanc perquisitionem aggrediamur, criterium quoddam exhibemus ex Sect. praec. petitum, quod quamvis in praxi nul%
%
%% ---- begin sections/source/physical087_090.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{87}lum fere usum habeat, tamen propter simplicitatem atque generalitatem memoratu dignum est.

\emph{Numerus quicunque $A$ per numerum primum $2m+1$ non divisibilis, huius primi residuum est vel non-residuum, prout $A^m\equiv+1$ vel $\equiv-1\,(\operatorname{mod.}2m+1)$.}

Sit enim pro modulo $2m+1$ in systemate quocunque numeri $A$ index $a$, eritque $a$ par quando $A$ est residuum ipsius $2m+1$, impar vero quando $A$ non-residuum. At numeri $A^m$ index erit $ma$, \emph{i. e.} $\equiv0$ vel $\equiv m\,(\operatorname{mod.}2m)$, prout $a$ par vel impar. Hinc denique $A^m$ in priori casu erit $\equiv+1$, in posteriori vero $\equiv-1\,(\operatorname{mod.}2m+1)$. V. artt. 57, 62.

\emph{Ex.}\quad $3$ ipsius $13$ est residuum quia $3^6\equiv1\,(\operatorname{mod.}13)$, $2$ vero ipsius $13$ non-residuum, quoniam $2^6\equiv-1\,(\operatorname{mod.}13)$.

At quoties numeri examinandi mediocriter sunt magni, hoc criterium ob calculi immensitatem prorsus inutile erit.

\begin{center}\emph{Disquisitiones de numeris primis quorum residua aut non-residua sint numeri dati.}\end{center}

\Article{107}
Facillimum quidem est, proposito modulo, omnes assignare numeros, qui ipsius residua sunt vel non-residua. Scilicet si ille numerus ponitur $=m$, determinari debent quadrata, quorum radices semissem ipsius $m$ non superant, sive etiam numeri his quadratis secundum $m$ congrui (ad praxin methodi adhuc expeditiores dantur), tuncque omnes numeri horum alicui secundum $m$ congrui, erunt residua ipsius $m$, omnes autem numeri nulli istorum congrui erunt non-residua. --- At quaestio inversa, \emph{proposito numero aliquo, assignare omnes numeros quorum ille sit residuum vel non-residuum}, multo altioris est indaginis. Hoc itaque problema, a cuius solutione illud quod in art. praec. nobis proposuimus pendet, in sequentibus perscrutabimur, a casibus simplicissimis inchoantes.

\begin{center}\emph{Residuum $-1$.}\end{center}

\Article{108}
\textsc{Theorema.}\quad \emph{Omnium numerorum primorum formae $4n+1$, $-1$ est residuum quadraticum, omnium vero numerorum primorum formae $4n+3$, non-residuum.}

\emph{Ex.}\quad $-1$ est residuum numerorum $5,\allowbreak 13,\allowbreak 17,\allowbreak 29,\allowbreak 37,\allowbreak 41,\allowbreak 53,\allowbreak 61.73,\allowbreak 89,\allowbreak 97$ etc., e quadratis numerorum $2,\allowbreak 5,\allowbreak 4,\allowbreak 12,\allowbreak 6,\allowbreak 9,\allowbreak 23,\allowbreak 11,\allowbreak 27,\allowbreak 34,\allowbreak 22$ etc. respective ori\SourceLeaf{88}undum; contra non-residuum est numerorum $3,\allowbreak 7,\allowbreak 11,\allowbreak 19,\allowbreak 23,\allowbreak 31,\allowbreak 43,\allowbreak 47,\allowbreak 59,\allowbreak 67,\allowbreak 71,\allowbreak 79,\allowbreak 83$ etc.

Mentionem huius theor. iam in art. 64 fecimus. Demonstratio vero facile ex art. 106 petitur. Etenim pro numero primo formae $4n+1$ est $(-1)^{2n}\equiv1$, pro numero autem formae $4n+3$ habetur $(-1)^{2n+1}\equiv-1$. Convenit haec demonstratio cum ea quam l. c. tradidimus. Sed propter theorematis elegantiam atque utilitatem non superfluum erit, alio adhuc modo idem ostendisse.

\Article{109}
Designemus complexum omnium residuorum numeri primi $p$, quae ipso $p$ sunt minora, excluso residuo $0$, per literam $C$, et quoniam horum residuorum multitudo semper $=\frac{p-1}{2}$, manifestum est, eam fore parem, quoties $p$ sit formae $4n+1$, imparem vero, quoties $p$ sit formae $4n+3$. Dicantur, ad instar art. 77, ubi de numeris in genere agebatur, \emph{residua socia} talia, quorum productum $\equiv1$ (mod.$p$); manifesto enim si $r$ est residuum, etiam $\frac{1}{r}$(mod.$p$) residuum erit. Et quoniam idem residuum plura socia inter residua $C$ habere nequit, patet omnia residua $C$ in classes distribui posse, quarum quaevis bina residua socia contineat. Iam perspicuum est, si nullum residuum daretur, quod sibi ipsi esset socium, \emph{i. e.} si quaevis classis bina residua \emph{inaequalia} contineret, omnium residuorum numerum fore duplum numeri omnium classium; quodsi vero aliqua dantur residua sibi ipsis socia \emph{i. e.} aliquae classes quae unicum tantum residuum aut, si quis malit, idem residuum bis continent, posita harum classium multitudine $=a$, reliquarumque multitudine $=b$; erit omnium residuorum $C$ numerus $=a+2b$. Quare quando $p$ est formae $4n+1$, erit $a$ numerus par; quando autem $p$ est formae $4n+3$, erit $a$ impar. At numeri ipso $p$ minores alii, quam $1$ et $p-1$, sibi ipsis socii esse nequeunt (vid. art. 77); priorque $1$ certo inter residua occurrit; unde in priori casu $p-1$ (seu quod hic idem valet, $-1$) debet esse residuum, in posteriori vero non-residuum; alias enim in illo casu foret $a=1$, in hoc autem $=2$, quod fieri nequit.

\Article{110}
Etiam haec demonstratio ill. Eulero debetur, qui et priorem primus invenit V. \emph{Opusc. Anal. T. I. p. 135.} --- Facile quisquis videbit eam similibus principiis innixam esse, ut demonstratio nostra secunda theor. Wilsoniani art. 77. Si \SourceLeaf{89}vero hoc theorema supponere velimus, facilius adhuc demonstratio exhiberi poterit. Scilicet inter numeros $1,2,3\ldots p-1$ erunt $\frac{p-1}{2}$ residua quadratica ipsius $p$ totidemque non-residua; quare non-residuorum multitudo erit par, quando $p$ est formae $4n+1$; impar quando $p$ est formae $4n+3$. Hinc productum ex omnibus numeris $1,2,3\ldots p-1$ in priori casu erit residuum, in posteriori non-residuum (art. 99). At productum hoc semper $\equiv-1$(mod.$p$); adeoque etiam $-1$ in priori casu residuum, in posteriori non-residuum erit.

\Article{111}
Si itaque $r$ est residuum numeri alicuius primi formae $4n+1$, etiam $-r$ huius primi residuum erit, omnia autem talis numeri non-residua, etiam signo contrario sumta non-residua manebunt\HistoricalNote{*)}{Quando igitur de numero quocunque loquemur quatenus numeri formae $4n+1$ residuum vel non-residuum est, ipsius signum omnino negligere sive etiam signum anceps $\pm$ ipsi tribuere poterimus.}. Contrarium evenit pro numeris primis formae $4n+3$, quorum residua quando signum mutatur, non-residua fiunt et vice versa. vid. art. 98.

Ceterum facile ex praecedentibus derivatur regula generalis: $-1$ \emph{est residuum omnium numerorum qui neque per $4$ neque per ullum numerum primum formae $4n+3$ dividi possunt; omnium reliquorum non-residuum.} V. artt. 103 et 105.

\begin{center}\emph{Residua $+2$ et $-2$.}\end{center}

\Article{112}
Progredimur ad residua $+2$ et $-2$.

Si ex tabula II colligimus omnes numeros primos quorum residuum est $+2$, hos habebimus: $7,17,23,31,41,47,71,73,79.89,97$. Facile autem animadvertitur, inter hos numeros nullos inveniri formarum $8n+3$ et $8n+5$.

Videamus itaque, num haec inductio ad certitudinem evehi possit.

Primum observamus quemvis numerum compositum formae $8n+3$ vel $8n+5$ necessario factorem primum alterutrius formae $8n+3$ vel $8n+5$, involvere; manifesto enim e solis numeris primis formarum $8n+1$, $8n+7$, alii numeri quam qui sunt formae $8n+1$ vel $8n+7$, componi nequeunt. Quodsi itaque inductio nostra generaliter est vera, nullus omnino numerus formae \SourceLeaf{90}$8n+3$, $8n+5$ dabitur, cuius residuum $+2$; sicque nullus certe numerus huius formae infra $100$ exstat, cuius residuum sit $+2$. Si autem ultra hunc limitem tales numeri reperirentur, ponamus minimum omnium $=t$. Erit itaque $t$ vel formae $8n+3$ vel $8n+5$; $+2$ ipsius residuum erit, omnium autem numerorum similium minorum non-residuum. Ponatur $2\equiv aa$(mod.$t$) poteritque $a$ ita semper accipi ut sit impar simulque $<t$, (habebit enim $a$ ad minimum duos valores positivos ipso $t$ minores quorum summa $=t$, quorumque adeo alter par alter impar v. artt. 104. 105). Quo facto sit $aa=2+tu$, sive $tu=aa-2$, eritque $aa$ formae $8n+1$, $tu$ igitur formae $8n-1$, adeoque $u$ formae $8n+3$ vel $8n+5$, prout $t$ est formae posterioris vel prioris. At ex aequatione $aa=2+tu$ sequitur, etiam $2\equiv aa$(mod.$u$) \emph{i. e.} $2$ etiam ipsius $u$ residuum fore. Facile vero perspicitur, esse $u<t$, quare $t$ non est minimus numerus inductioni nostrae contrarius contra hyp. Unde manifesto sequitur id quod per inductionem inveneramus generaliter verum esse.

Combinando haec cum prop. art. 111 sequentia theoremata nanciscimur.

I. \emph{Numerorum omnium primorum formae $8n+3$, $+2$ erit non-residuum, $-2$ vero residuum.}

II. \emph{Numerorum omnium primorum formae $8n+5$ tum $+2$ tum $-2$ erunt non-residua.}

\Article{113}
Per similem inductionem ex tab. II inveniuntur numeri primi quorum residuum est $-2$ hi: $3,11,17,19,41,43,59,67,73,83,89,97$\HistoricalNote{*)}{Considerando scilicet $-2$ tamquam productum ex $+2$ et $-1$ V. art. 111.}. Inter quos quum nulli inveniantur formarum $8n+5$, $8n+7$, num etiam haec inductio theorematis generalis vim adipisci possit investigemus. Ostenditur simili modo ut in art. praec. quemvis numerum compositum formae $8n+5$ vel $8n+7$, factorem primum involvere formae $8n+5$ vel formae $8n+7$, ita ut, si inductio nostra generaliter vera, $-2$ nullius omnino numeri formae $8n+5$ vel $8n+7$ residuum esse possit. Si autem tales numeri darentur, ponatur omnium minimus $=t$, fiatque $-2=aa-tu$. Ubi si uti supra $a$ impar ipsoque $t$ minor accipitur, $u$ erit formae $8n+5$ vel $8n+7$, prout $t$ formae $8n+7$ vel $8n+5$. At ex eo quod $aa+2=tu$ atque $a<t$, quisquis facile derivare poterit, etiam

%% ---- begin sections/source/physical091_094.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{91}
$u$ ipso $t$ minorem fore. Denique $-2$ etiam ipsius $u$ residuum erit, \emph{i. e.} $t$ non erit minimus numerus qui inductioni nostrae adversatur, contra hyp. Quare necessario $-2$ omnium numerorum formarum $8n+5$, $8n+7$ non-residuum.

Combinando haec cum prop. art. 111, prodeunt theoremata haec:

I.\quad \emph{Omnium numerorum primorum $8n+5$, tum $-2$ tum $+2$ sunt non-residua,} uti iam in art. praec. invenimus.

II.\quad \emph{Omnium numerorum primorum formae $8n+7$, $-2$ est non-residuum, $+2$ vero residuum.}

Ceterum in utraque demonstratione pro $a$ etiam valorem parem accipere potuissemus; tunc autem casum ubi $a$ fuisset formae $4n+2$, ab eo distinguere oportuisset, ubi $a$ formae $4n$. Evolutio autem perinde procedit uti supra, nullique difficultati est obnoxia.

\Article{114}
Unus adhuc superest casus, scilicet ubi numerus primus est formae $8n+1$
Hic vero methodum praecedentem eludit, artificiaque prorsus peculiaria postulat.

Sit pro modulo primo $8n+1$, radix quaecunque primitiva $a$, eritque (art. 62) $a^{4n}\equiv-1\,(\operatorname{mod.}8n+1)$, quae congruentia ita etiam exhiberi potest, $(a^{2n}+1)^2\equiv2a^{2n}\,(\operatorname{mod.}8n+1)$, sive etiam ita, $(a^{2n}-1)^2\equiv-2a^{2n}$. Unde sequitur tum $2a^{2n}$ tum $-2a^{2n}$ ipsius $8n+1$ esse residuum: at quia $a^{2n}$ est quadratum per modulum non divisibile, manifesto etiam tum $+2$ tum $-2$ residua erunt (art. 98).

\Article{115}
Haud inutile erit, adhuc aliam huius theorematis demonstrationem adiicere, quae similem relationem ad praecedentem habet, ut theorematis art. 108 demonstratio secunda (art. 109) ad primam (art. 108). Periti facilius tunc perspicient, binas demonstrationes tam illas quam has non adeo heterogeneas esse, quam primo forsan aspectu videantur.

I.\quad Pro modulo quocunque primo formae $4m+1$, inter numeros ipso minores $1,2,3\ldots4m$, reperientur $m$ qui biquadrato congrui esse possunt. reliqui vero $3m$ non poterunt.

Facile quidem hoc ex principiis Sect. praec. derivatur, sed etiam absque his demonstratio haud difficilis. Demonstravimus enim pro tali modulo $-1$ sem\SourceLeaf{92}per esse residuum quadraticum. Sit itaque $ff\equiv-1$ patetque, si $z$ fuerit numerus quicunque per modulum non divisibilis, quaternorum numerorum $+z,-z,+fz,-fz$ (quos incongruos esse facile perspicitur) biquadrata inter se congrua fore; porro manifestum est biquadratum numeri cuiuscunque, qui nulli ex his quatuor congruus. illorum biquadratis congruum fieri non posse, (alias enim congruentia $x^4\equiv z^4$ quae est quarti gradus plures quam $4$ radices haberet, contra art. 43). Hinc facile colligitur, omnes numeros $1,2,3,\ldots4m$, tantummodo $m$ biquadrata incongrua praebere, quibus inter eosdem numeros $m$ congrui reperientur, reliqui autem nulli biquadrato congrui esse poterunt.

II.\quad Secundum modulum primum formae $8n+1$, $-1$ biquadrato congruus fieri poterit ($-1$ erit \emph{residuum biquadraticum} huius numeri primi).

Omnium enim residuorum biquadraticorum ipso $8n+1$ minorum (cifra exclusa) multitudo erit $=2n$ \emph{i. e.} par. Porro facile probatur, si $r$ fuerit residuum biquadraticum ipsius $8n+1$, etiam valorem expr. $\frac{1}{r}\,(\operatorname{mod.}8n+1)$ fore tale residuum. Hinc omnia residua biquadratica in classes simili modo distribui poterunt, uti in art. 109 residua quadratica distribuimus: nec non reliqua demonstrationis pars prorsus eodem modo procedit ut illic.

III.\quad Iam sit $g^4\equiv-1$, et $h$ valor expr. $\frac{1}{g}\,(\operatorname{mod.}8n+1)$. Tunc erit
\[
(g\pm h)^2=g^2+h^2\pm2gh\equiv g^2+h^2\pm2
\]
(propter $gh\equiv1$). At $g^4\equiv-1$, adeoque $-h^2\equiv g^4h^2\equiv g^2$, unde tandem $g^2+h^2\equiv0$, atque $(g\pm h)^2\equiv\pm2$ \emph{i. e.} tum $+2$ tum $-2$ residuum quadraticum ipsius $8n+1$. \emph{Q. E. D.}

\Article{116}
Ceterum ex praecc. facile regula sequens generalis deducitur: $+2$ \emph{est residuum numeri cuiusvis, qui neque per $4$, neque per ullum primum formae $8n+3$ vel $8n+5$ dividi potest, reliquorum autem} (\emph{ex. gr.} omnium numerorum formarum $8n+3$, $8n+5$, sive sint primi, sive compositi) \emph{non-residuum.}

$-2$ \emph{est residuum numeri cuiusvis, qui neque per $4$, neque per ullum primum formae $8n+5$ vel $8n+7$ dividi potest, omnium autem reliquorum non-residuum.}

Theoremata haec elegantia iam sagaci Fermatio innotuerunt, \emph{Op. Mathem. p.} 168. Demonstrationem vero quam se habere professus est, nusquam commu\SourceLeaf{93}nicavit. Postea ab ill. Eulero frustra semper est investigata: at ill. La Grange primus demonstrationem rigorosam reperit, \emph{Nouv. M\'em. de l'Ac. de Berlin} 1775. \emph{p.} 349, 351. Quod ill. Eulerum adhuc latuisse videtur, quando scripsit diss. in \emph{Opusc. Analyt.} conservatam, T. I. p. 259.

\begin{center}\emph{Residua $+3$ et $-3$.}\end{center}

\Article{117}
Pergimus ad residua $+3$ et $-3$. A posteriori initium faciamus.

Reperiuntur ex tab. II. numeri primi quorum residuum est $-3$ hi: 3, 7. 13, 19, 31, 37, 43, 61, 67, 73, 79, 97, inter quos nullus invenitur formae $6n+5$. Quod vero etiam ultra tabulae limites nulli primi huius formae dantur quorum residuum $-3$, ita demonstramus: Primo patet quemvis numerum compositum formae $6n+5$ necessario factorem primum aliquem eiusdem formae involvere. Quousque igitur nulli numeri primi formae $6n+5$ dantur, quorum residuum $-3$, eousque tales etiam compositi non dabuntur. Quodsi vero ultra tabulae nostrae limites tales numeri darentur, sit omnium minimus $=t$, ponaturque $-3=aa-tu$. Tunc erit, si acceperis $a$ parem ipsoque $t$ minorem, $u<t$, atque $-3$ residuum ipsius $u$. Sed quando $a$ formae $6n\pm2$, $tu$ erit formae $6n+1$, adeoque $u$ formae $6n+5$. \emph{Q. E. A.} quia $t$ minimum esse numerum inductioni nostrae adversantem supposuimus. Quando vero $a$ formae $6n$, erit $tu$ formae $36n+3$ adeoque $\frac{1}{3}tu$ formae $12n+1$, quare $\frac{1}{3}u$ erit formae $6n+5$; patet autem $-3$ etiam ipsius $\frac{1}{3}u$ residuum fore, atque esse $\frac{1}{3}u<t$, \emph{Q. E. A.} Manifestum itaque, $-3$ nullius numeri formae $6n+5$ residuum esse posse.

Quoniam quisque numerus formae $6n+5$ necessario vel sub forma $12n+5$. vel sub hac $12n+11$ continetur, prior autem forma sub hac $4n+1$, posterior sub hac $4n+3$, haec habentur theoremata:

I.\quad \emph{Cuiusvis numeri primi formae $12n+5$, tum $-3$ tum $+3$ non-residuum est.}

II.\quad \emph{Cuiusvis numeri primi formae $12n+11$, $-3$ est non-residuum, $+3$ vero residuum.}

\SourceLeaf{94}
\Article{118}
Numeri quorum residuum est $+3$ ex tabula II. inveniuntur hi: 3, 11, 13, 23, 37, 47, 59, 61, 71, 73, 83, 97, inter quos nulli sunt formae $12n+5$ vel $12n+7$. Nullos autem omnino numeros formarum $12n+5$, $12n+7$ dari quorum $+3$ sit residuum, eodem prorsus modo, ut in artt. 112, 113, 117, comprobari potest, quare hoc negotio supersedemus. Habemus itaque collato art. 111 theoremata:

I.\quad \emph{Numeri cuiusvis primi formae $12n+5$ non-residua sunt tum $+3$ tum $-3$} (uti iam in art praec. invenimus).

II.\quad \emph{Numeri cuiusvis primi formae $12n+7$ non-residuum est $+3$, $-3$ vero residuum.}

\Article{119}
Nihil autem per hanc methodum pro numeris formae $12n+1$ inveniri potest, qui proin artificia singularia requirunt. Ex inductione quidem facile colligitur, omnium numerorum primorum huius formae residua esse $+3$ et $-3$. Manifesto autem demonstrari tantummodo debet, numerorum talium residuum esse $-3$, quia tunc necessario etiam $+3$ residuum esse debet (art. 111). Ostendemus autem generalius, $-3$ esse residuum numeri cuiusvis primi formae $3n+1$.

Sit $p$ huiusmodi primus atque $a$ numerus pro modulo $p$ ad exponentem $3$ pertinens (quales dari ex art. 54 manifestum, quia $3$ submultiplum ipsius $p-1$). Erit itaque $a^3\equiv1\,(\operatorname{mod.}p)$ \emph{i. e.} $a^3-1$ sive $(a^2+a+1)(a-1)$ per $p$ divisibilis. Sed patet $a$ esse non posse $\equiv1\,(\operatorname{mod.}p)$, quia $1$ ad exponentem $1$ pertinet, quare $a-1$ per $p$ divisibilis non erit, sed $a^2+a+1$ erit, hincque etiam $4aa+4a+4$, \emph{i. e.} erit $(2a+1)^2\equiv-3\,(\operatorname{mod.}p)$ sive $-3$ residuum ipsius $p$. \emph{Q. E. D.}

Ceterum patet, hanc demonstrationem (quae a praecedentibus est independens) etiam numeros primos formae $12n+7$ complecti quos iam in art. praec. absolvimus.

Observare adhuc convenit, hanc analysin ad instar methodi in artt. 109, 115 usitatae exhiberi posse, at brevitatis gratia huic rei non immoramur.

%% ---- begin sections/source/physical095_101.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{95}
\Article{120}

Colliguntur facile ex praecc. theoremata haec (vid. artt. 102, 103, 105).

I. $-3$ \emph{est residuum omnium numerorum, qui neque per $8$, neque per $9$, neque per ullum numerum primum formae $6n+5$ dividi possunt, non-residuum autem omnium reliquorum.}

II. $+3$ \emph{est residuum omnium numerorum, qui neque per $4$, neque per $9$, neque per ullum primum formae $12n+5$ vel $12n+7$ dividi possunt, omnium reliquorum non-residuum.}

Teneatur imprimis casus particularis hic:

$-3$ est \emph{residuum} omnium numerorum primorum formae $3n+1$, seu quod idem est \emph{omnium, qui ipsius $3$ sunt residua, non-residuum} vero omnium numerorum primorum formae $6n+5$, seu, excluso numero $2$, omnium formae $3n+2$, \emph{i. e. omnium qui ipsius $3$ sunt non-residua.} Facile vero perspicitur omnes reliquos casus ex hoc sponte sequi.

Propositiones ad residua $+3$ et $-3$ pertinentes iam Fermatio notae fuerunt, \emph{Opera Wallisii T.} II. \emph{p.} 857. At ill. Euler primus demonstrationes tradidit, \emph{Comm. nov. Petr. T.} VIII. \emph{p.} 105 sqq. Eo magis est mirandum, demonstrationes propositionum ad residua $+2$ et $-2$ pertinentium, prorsus similibus artificiis innixas, semper ipsius sagacitatem fugisse. Vid. etiam comment. ill. La Grange, \emph{Nouv. M\'em. de l'Ac. de Berlin}, 1775 \emph{p.} 352.

\begin{center}\emph{Residua $+5$ et $-5$.}\end{center}

\Article{121}

Per inductionem deprehenditur, $+5$ nullius numeri imparis formae $5n+2$ vel $5n+3$ residuum esse, \emph{i. e.} nullius numeri imparis qui ipsius $5$ non-residuum sit. Hanc vero regulam nullam exceptionem pati, ita demonstratur. Sit numerus minimus, si quis datur, ab hac regula excipiendus $=t$, qui itaque numeri $5$ est non-residuum, $5$ autem ipsius $t$ residuum. Sit $aa=5+tu$, ita ut $a$ sit par ipsoque $t$ minor. Erit igitur $u$ impar ipsoque $t$ minor, $+5$ autem ipsius $u$ residuum erit. Quodsi iam $a$ per $5$ non est divisibilis, etiam $u$ non erit; manifesto autem $tu$ ipsius $5$ est residuum, quare quum $t$ ipsius $5$ sit non-residuum, etiam $u$ non-residuum erit; \emph{i. e.} datur non-residuum impar numeri $5$, cuius residuum est $+5$, ipso $t$ minus, contra hyp. Si vero $a$ per $5$ est divisi\SourceLeaf{96}bilis, ponatur $a=5b$, atque $u=5v$, unde $tv\equiv -1\equiv 4\,(\operatorname{mod.}5)$, \emph{i. e.} $tv$ erit residuum numeri 5. In reliquis demonstratio perinde procedit ut in casu priori.

\Article{122}

Omnium igitur numerorum primorum, qui simul sunt ipsius 5 non-residua simulque formae $4n+1$, \emph{i. e.} omnium numerorum primorum formae $20n+13$ vel $20n+17$, tum $+5$ quam $-5$ non-residua erunt; omnium autem numerorum primorum formae $20n+3$ vel $20n+7$, non-residuum erit $+5$, $-5$ residuum.

Potest vero prorsus simili modo demonstrari, $-5$ esse non-residuum omnium numerorum primorum formarum $20n+11$, $20n+13$, $20n+17$, $20n+19$, facileque perspicitur hinc sequi, $+5$ esse residuum omnium numerorum primorum formae $20n+11$ vel $20n+19$, non-residuum autem omnium formae $20n+13$ vel $20n+17$. Et quoniam quivis numerus primus, praeter 2 et 5 (quorum residuum $\pm 5$), in aliqua harum formarum continetur $20n+1,3,7,9,11,13,17,19$, patet, de omnibus iam iudicium ferri posse, exceptis iis qui sint formae $20n+1$ vel formae $20n+9$.

\Article{123}

Ex inductione facile deprehenditur, $+5$ et $-5$ esse residua omnium numerorum primorum formae $20n+1$ vel $20n+9$. Quodsi hoc generaliter verum est, lex elegans habebitur, \emph{$+5$ esse residuum omnium numerorum primorum qui ipsius 5 sint residua} (hi enim in alterutra formarum $5n+1$ vel $5n+4$ sive in aliqua harum, $20n+1,9,11,19$, continentur, de quarum tertia et quarta illud iam ostensum est), \emph{non-residuum vero omnium numerorum imparium qui ipsius 5 sint non-residua}, ut iam supra demonstravimus. Clarum autem est, hoc theorema sufficere ad diiudicandum, utrum $+5$ (eoque ipso, $-5$, si tamquam productum ex $+5$ et $-1$ consideretur) numeri cuiuscunque dati residuum sit an non-residuum. Denique observetur huius theorematis cum illo quod art.\,120 de residuo $-3$ exposuimus analogia.

At verificatio illius inductionis non adeo facilis. Quando numerus primus formae $20n+1$, sive generalius formae $5n+1$ proponitur, res simili modo absolvi potest, ut in artt.\,114, 119. Sit scilicet numerus quicunque pro modulo $5n+1$ ad exponentem 5 pertinens $a$, quales dari ex Sect.\,praec. manifestum, \SourceLeaf{97}eritque $a^5\equiv1$, sive $(a-1)(a^4+a^3+a^2+a+1)\equiv0\ (\mathrm{mod.}\,5n+1)$. At quia nequit esse $a\equiv1$, neque adeo $a-1\equiv0$; necessario erit $a^4+a^3+a^2+a+1$ $\equiv0$. Quare etiam $4(a^4+a^3+a^2+a+1)=(2aa+a+2)^2-5a^2$ erit $\equiv0$ \textit{i.\ e.} $5a^2$ erit residuum ipsius $5n+1$, adeoque etiam $5$, quia $a^2$ est residuum per $5n+1$ non divisibile ($a$ enim per $5n+1$ non divisibilis propter $a^5\equiv1)$. \textit{Q.\ E.\ D.}

At casus, ubi numerus primus formae $5n+4$ proponitur, subtiliora artificia postulat. Quoniam vero propositiones quarum ope negotium absolvitur in sequentibus generalius tractabuntur, hic breviter tantum eas attingimus.

I. Si $p$ est numerus primus atque $b$ non-residuum quadraticum datum ipsius $p$, valor expressionis

\[
(A)\ldots\quad\frac{(x+\surd b)^{p+1}-(x-\surd b)^{p+1}}{\surd b}
\]

(ex qua evoluta irrationalitatem abire facile perspicitur), semper per $p$ divisibilis erit, quicunque numerus pro $x$ assumatur. Patet enim ex inspectione coefficientium qui ex evolutione ipsius $A$ obtinentur, omnes terminos a secundo usque ad penultimum (incl.) per $p$ divisibiles fore, adeoque esse $A\equiv2(p+1)(x^p+xb^{\frac{p-1}{2}})$ $(\mathrm{mod.}\,p)$. At quoniam $b$ ipsius $p$ non-residuum est, erit $b^{\frac{p-1}{2}}\equiv-1\ (\mathrm{mod.}\,p)$, (art.\ $106$); $x^p$ autem semper est $\equiv x$ (Sect.\ praec.), unde fit $A\equiv0$. \textit{Q.\ E.\ D.}

II. In congruentia $A\equiv0\ (\mathrm{mod.}\,p)$, indeterminata $x$ habet $p$ dimensiones omnesque numeri $0,1,2....p-1$ illius radices erunt. Iam ponatur $e$ esse divisorem ipsius $p+1$ eritque expressio

\[
\frac{(x+\surd b)^e-(x-\surd b)^e}{\surd b}
\]

(quam per $B$ designamus) si evolvitur, ab irrationalitate libera, indeterminata $x$ in ipsa $e-1$ dimensiones habebit. constatque ex analyseos primis elementis, $A$ per $B$ (indefinite) esse divisibilem. Iam dico $e-1$ valores ipsius $x$ dari, quibus in $B$ substitutis, $B$ per $p$ divisibilis evadat. Ponatur enim $A\equiv BC$, habebitque $x$ in $C$ dimensiones $p-e+1$, adeoque congruentia $C\equiv0\ (\mathrm{mod.}\,p)$ non plures quam $p-e+1$ radices. Unde facile patet, omnes reliquos numeros ex his $0,1,2,3....p-1$, quorum multitudo $=e-1$, congruentiae $B\equiv0$ radices fore.

III. Iam ponatur $p$ esse formae $5n+4$, $e=5$, $b$ non-residuum ipsius $p$, atque numerum $a$ ita determinatum. ut sit

\SourceLeaf{98}\[
\frac{(a+\surd b)^5-(a-\surd b)^5}{\surd b}
\]

per $p$ divisibilis. At illa expressio fit

\[
=10a^4+20aab+2bb=2((b+5aa)^2-20a^4)
\]

Erit igitur etiam $(b+5aa)^2-20a^4$ per $p$ divisibilis \textit{i.\ e.} $20a^4$ residuum ipsius $p$; at quoniam $4a^4$ residuum est per $p$ non divisibile (facile enim intelligitur, $a$ per $p$ dividi non posse), etiam $5$ residuum ipsius $p$ erit. \textit{Q.\ E.\ D.}

Hinc patet theorema in initio huius articuli prolatum generaliter verum esse. ---

Observamus adhuc, demonstrationes pro utroque casu ill.\ La Grange deberi, \textit{M\'em. de l'Ac. de Berlin} $1775$, \textit{p.}\ $352$ sqq.

\begin{center}\textit{De $\pm7$.}\end{center}

\Article{124}

Per similem methodum demonstratur,

$-7$ \textit{esse non-residuum cuiusvis numeri qui ipsius $7$ sit non-residuum.}

Ex inductione vero concludi potest,

$-7$ \textit{esse residuum cuiusvis numeri primi qui ipsius $7$ sit residuum.}

At hoc a nemine hactenus rigorose demonstratum. Pro iis quidem residuis ipsius $7$, quae sunt formae $4n-1$, facilis est demonstratio; etenim per methodum ex praecc.\ abunde notam ostendi potest, $+7$ semper esse talium numerorum primorum non-residuum, adeoque $-7$ residuum. Sed parum hinc lucramur: reliqui enim casus per hanc methodum tractari nequeunt. Unum quidem adhuc casum simili modo ut artt.\ $119$, $123$ absolvere possumus. Scilicet si $p$ est numerus primus formae $7n+1$, atque $a$ pro modulo $p$ ad exponentem $7$ pertinens. facile perspicitur

\[
\frac{4(a^7-1)}{a-1}=(2a^3+a^2-a-2)^2+7(a^2+a)^2
\]

per $p$ divisibilem, adeoque $-7(a^2+a)^2$ ipsius $p$ residuum fore. At $(a^2+a)^2$. tamquam quadratum, ipsius $p$ residuum est, insuperque per $p$ non divisibile; quum enim $a$ ad exponentem $7$ pertinere supponatur, neque $\equiv0$, neque $\equiv-1\ (\mathrm{mod.}\,p)$ esse potest, \textit{i.\ e.} neque $a$ neque $a+1$ per $p$ divisibilis erit, adeoque etiam quadratum $(a+1)^2a^2$. Unde manifesto etiam $7$ ipsius $p$ residuum \SourceLeaf{99}erit. \textit{Q.\ E.\ D} --- At primi numeri formae $7n+2$ vel $7n+4$ omnes methodos hucusque traditas eludunt. Ceterum etiam haec demonstratio ab ill.\ La Grange primum est detecta l.\ c.\ --- Infra Sect.\ VII.\ docebimus generaliter, expressionem $\frac{4(x^p-1)}{x-1}$ semper ad formam $X^2\mp pY^2$ reduci posse, (ubi signum superius est accipiendum quando $p$ est numerus primus formae $4n+1$, inferius quando est formae $4n+3$), denotantibus $X,Y$ functiones rationales ipsius $x$, a fractionibus liberas. Hanc discerptionem ill.\ La Grange ultra casum $p=7$ non perfecit v.\ l.\ c.\ p.\ $352$.

\begin{center}\textit{Praeparatio ad disquisitionem generalem.}\end{center}

\Article{125}

Quoniam igitur methodi praecedentes ad demonstrationes generales stabiliendas non sufficiunt, iam tempus est, aliam ab hoc defectu liberam exponere. Initium facimus a theoremate, cuius demonstratio satis diu operam nostram elusit, quamvis primo aspectu tam obvium videatur, ut quidam ne necessitatem quidem demonstrationis intellexerint. Est vero hoc: \textit{Quemvis numerum, praeter quadrata positive sumta, aliquorum numerorum primorum non-residuum esse.} Quia vero hoc theoremate tantummodo tamquam auxiliari ad alia demonstranda usuri sumus, alios casus hic non explicamus quam quibus ad hunc finem indigemus. De reliquis casibus postea sponte idem constabit. Ostendemus itaque, \textit{quemvis numerum primum formae $4n+1$, sive positive sive negative accipiatur}\HistoricalNote{*)}{$+1$ autem excipi oportere per se manifestum est.}, \textit{non-residuum esse aliquorum numerorum primorum}, et (si $>5$) quidem talium qui ipso sint minores.

\textit{Primo}, quando numerus primus $p$, formae $4n+1$ ($>17$; sed $-13\,N3$, $-17\,N5$), \textit{negative} sumendus proponitur, sit $2a$ numerus par proxime maior quam $\surd p$; tum facile perspicitur, $4aa$ semper fore $<2p$ sive $4aa-p<p$. At $4aa-p$ est formae $4n+3$, $+p$ autem residuum quadraticum ipsius $4aa-p$, (quoniam $p\equiv4aa\ (\mathrm{mod.}\,4aa-p)$); quodsi igitur $4aa-p$ est numerus primus, $-p$ ipsius non-residuum erit; sin minus, necessario factor aliquis ipsius $4aa-p$ formae $4n+3$ erit; et quum $+p$ etiam huius residuum esse debeat, $-p$ ipsius non-residuum erit. \textit{Q.\ E.\ D.}

Pro numeris primis \textit{positive} sumendis duos casus distinguimus. \textit{Primo} sit $p$ numerus primus formae $8n+5$. Sit $a$ numerus quicunque positivus $<\surd\!\frac12 p$. Tum $8n+5-2aa$ erit numerus positivus formae $8n+5$ vel $8n+3$ (prout $a$ \SourceLeaf{100}par vel impar), adeoque necessario per numerum aliquem primum formae $8n+3$ vel $8n+5$ divisibilis, productum enim ex quotcunque numeris formae $8n+1$ et $8n+7$ neque formam $8n+3$ neque hanc $8n+5$ habere potest. Sit hic $q$, eritque $8n+5\equiv2a^2\ (\mathrm{mod.}\,q)$. At $2$ ipsius $q$ non-residuum erit (art. $112$), adeoque etiam $2a^2$\HistoricalNote{*)}{Art. $98$. Patet enim $a^2$ esse residuum ipsius $q$ per $q$ non divisibile, nam alias etiam numerus primus $p$ per $q$ foret divisibilis. \textit{Q. E. A.}} et $8n+5$. \textit{Q.\ E.\ D.}

\Article{126}

Sed numerum quemvis primum formae $8n+1$ positive acceptum semper alicuius numeri primi ipso minoris non residuum esse, per artificia tam obvia demonstrari nequit. Quum autem haec veritas maximi sit momenti, demonstrationem rigorosam, quamvis aliquantum prolixa sit, praeterire non possumus. Praemittimus sequens

\textsc{Lemma.} \textit{Si habentur duae series numerorum}

\[
A,B,C\ \textit{etc.}\ ....\ (\mathrm{I}),\quad A^{\prime},B^{\prime},C^{\prime}\ \textit{etc.}\ ....\ (\mathrm{II})
\]

(utrum terminorum multitudo in utraque eadem sit necne nihil interest) \textit{ita comparatae, ut, denotante $p$ numerum quemcunque primum aut numeri primi potestatem, terminum aliquem secundae seriei (sive etiam plures) metientem, totidem ad minimum termini in serie prima sint per $p$ divisibiles, quot sunt in secunda: tum dico productum ex omnibus numeris} (I) \textit{divisibile fore per productum ex omnibus numeris} (II).

\textit{Exempl.} Constet (I) e numeris $12,18,45$; (II) ex his $3,4,5,6,9$. Tum divisibiles erunt per $2,4,3,9,5$ in (I) $2,1,3,2,1$ termini, in (II) $2,1,3,1,1$ termini, respective; productum autem omnium terminorum (I) $=9720$ divisibile est per productum omnium terminorum (II), $3240$.

\textit{Demonstr.} Sit productum ex omnibus terminis (I), $=Q$, productum omnium terminorum seriei (II), $=Q^{\prime}$. Patet quemvis numerum primum qui sit divisor ipsius $Q^{\prime}$ etiam ipsius $Q$ divisorem fore. Iam ostendemus quemvis factorem primum ipsius $Q^{\prime}$, in $Q$ totidem ad minimum dimensiones habere quot habeat in $Q^{\prime}$. Esto talis divisor $p$, ponaturque, in serie (I) $a$ terminos esse per $p$ divisibiles. $b$ terminos per $p^2$ divisibiles, $c$ terminos per $p^3$ divisibiles etc., similia denotent literae $a^{\prime},b^{\prime},c^{\prime}$ etc. pro serie (II), perspicieturque facile, $p$ in $Q$ habere \SourceLeaf{101}$a+b+c+$ etc. dimensiones, in $Q^{\prime}$ vero $a^{\prime}+b^{\prime}+c^{\prime}+$ etc. At $a^{\prime}$ certe non maior quam $a$. $b^{\prime}$ non maior quam $b$ etc. (hyp.); quare $a^{\prime}+b^{\prime}+c^{\prime}$ etc. certo non erit $>a+b+c$ etc. --- Quum itaque nullus numerus primus in $Q^{\prime}$ plures dimensiones habere possit, quam in $Q$, $Q$ per $Q^{\prime}$ divisibilis erit (art. $17$). \textit{Q.\ E.\ D.}

\Article{127}

\textsc{Lemma.} \textit{In progressione $1,2,3,4,....n$, plures termini esse nequeunt per numerum quemcunque $h$ divisibiles, quam in hac $a,a+1,a+2.....a+n-1$ ex totidem terminis constante.}

Nullo enim negotio perspicitur si $n$ fuerit multiplum ipsius $h$, in utraque progressione $\frac nh$ terminos fore per $h$ divisibiles; sin minus, ponatur $n=eh+f$, ita ut $f$ sit $<h$, eruntque in priori serie $e$ termini per $h$ divisibiles, in posteriori autem vel totidem vel $e+1$.

Hinc tamquam Coroll. sequitur propositio ex numerorum figuratorum theoria nota, sed a nemine, ni fallimur, hactenus directe demonstrata,

\[
\frac{a.a+1.a+2....a+n-1}{1\ .\ 2\ .\ 3\ ....\ n}
\]

semper esse numerum integrum.

Denique Lemma hoc generalius ita proponi potuisset:

In progressione $a,a+1,a+2,....a+n-1$ totidem ad minimum dantur termini secundum modulum $h$ numero cuicunque dato, $r$, congrui, quot in hac $1,2,3....n$ termini per $h$ divisibiles.

\Article{128}

\textsc{Theorema.} \textit{Sit $a$ numerus quicunque formae $8n+1$, $p$ numerus quicunque ad $a$ primus, cuius residuum $+a$, tandem $m$ numerus arbitrarius: tum dico, in progressione}

\[
\begin{gathered}a,\ \tfrac12(a-1),\ 2(a-4),\ \tfrac12(a-9),\ 2(a-16),\\ ....\ 2(a-m^2),\quad\textit{vel}\quad\tfrac12(a-m^2)\end{gathered}
\]

\textit{prout $m$ par vel impar, totidem ad minimum dari terminos per $p$ divisibiles quot dentur in hac}

\[
1,\ 2,\ 3,\ ....\ 2m+1
\]

Priorem progressionem designamus per (I), posteriorem per (II).

%% ---- begin sections/source/physical102_111.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{102}
\textit{Demonstr.} I. Quando $p=2$, in (I) omnes termini praeter primum, \textit{i.\ e.} $m$ termini divisibiles erunt; totidem autem erunt in (II).

II. Sit $p$ numerus impar vel numeri imparis duplum vel quadruplum, atque $a\equiv rr\ (\mathrm{mod.}\,p)$. Tum in progressione, $-m,-(m-1),-(m-2),.....+m$ (quae terminorum multitudine cum $(\mathrm{II})$ convenit et per (III) designabitur) totidem ad minimum termini erunt secundum modulum $p$ ipsi $r$ congrui, quot in serie (II) per $p$ divisibiles (art. praec.). Inter illos autem bini, qui signo tantum, non magnitudine, discrepent, occurrere nequeunt\HistoricalNote{*)}{Si enim esset $r\equiv-f\equiv+f\,(\operatorname{mod.}p)$, fieret $2f$ per $p$ divisibilis, adeoque etiam $2a$ (propter $ff\equiv a\,(\operatorname{mod.}p)$). Hoc autem aliter fieri nequit, quam si $p=2$, quum per hyp. $a$ ad $p$ sit primus. Sed de hoc casu iam seorsim diximus.}. Tandem quisque eorum correspondentem habebit in serie (I), qui per $p$ erit divisibilis. Scilicet si fuerit $\pm b$ aliquis terminus seriei (III) ipsi $r$ secundum $p$ congruus, erit $a-bb$ per $p$ divisibilis. Quodsi igitur $b$ est par, terminus seriei (I), $2(a-bb)$, per $p$ divisibilis erit. Si vero $b$ impar, terminus $\frac12(a-bb)$ per $p$ divisibilis erit: namque manifesto $\frac{a-bb}{p}$ erit integer \textit{par}, quoniam $a-bb$ per $8$, $p$ autem ad summum per $4$ divisibilis ($a$ enim per hyp. est formae $8n+1$, $bb$ autem ideo quod est numeri imparis quadratum eiusdem formae erit, quare differentia erit formae $8n$). Hinc tandem concluditur, in serie (I) totidem terminos esse per $p$ divisibiles, quot in (III) sint ipsi $r$ secundum $p$ congrui \textit{i.\ e.} totidem aut plures quam in (II) sint per $p$ divisibiles. \textit{Q.\ E.\ D.}

III. Sit $p$ formae $8n$, atque $a\equiv rr\ (\mathrm{mod.}\,2p)$. Facile enim perspicitur, $a$, quum ex hyp. ipsius $p$ sit residuum, etiam ipsius $2p$ residuum fore. Tum in serie (III) totidem ad minimum termini erunt ipsi $r$ secundum $p$ congrui, quot in (II) sunt per $p$ divisibiles, illique omnes magnitudine erunt inaequales. At cuique eorum respondebit aliquis in (I) per $p$ divisibilis. Si enim $+b$ vel $-b\equiv r\ (\mathrm{mod.}\,p)$, erit $bb\equiv rr\ (\mathrm{mod.}\,2p)$\HistoricalNote{\(\dagger\))}{Erit scilicet $bb-rr=(b-r)(b+r)$ e duobus factoribus compositus, quorum alter per $p$ divisibilis (hyp.), alter per $2$ (quia tum $b$ tum $r$ sunt impares); adeoque $bb-rr$ per $2p$ divisibilis.}, adeoque terminus $\frac12(a-bb)$ per $p$ divisibilis. Quare in (I) totidem ad minimum termini erunt per $p$ divisibiles quam in (II). \textit{Q.\ E.\ D.}

\Article{129}

\textsc{Theorema.} \textit{Si $a$ est numerus primus formae $8n+1$, necessario infra $2\surd a+1$ dabitur aliquis numerus primus cuius non-residuum sit $a$.}

\SourceLeaf{103}
\textit{Demonstr.} Esto, si fieri potest, $a$ residuum omnium primorum ipso $2\surd a+1$ minorum. Tum facile perspicietur, $a$ etiam omnium numerorum compositorum ipso $2\surd a+1$ minorum residuum fore (conferantur praecepta per quae diiudicare docuimus, utrum numerus propositus sit numeri compositi residuum necne; art. $105$). Sit numerus proxime minor quam $\surd a$, $=m$. Tum in serie

\[
\begin{gathered}(\mathrm I)......a,\tfrac12(a-1),2(a-4),\tfrac12(a-9)....2(a-mm)\\ \text{vel}\quad\tfrac12(a-mm)\end{gathered}
\]

totidem aut plures termini erunt per numerum quemcunque ipso $2\surd a+1$ minorem divisibiles, quam in hac

\[
(\mathrm{II}).....1,2,3,4....2m+1\quad\text{(art. praec.)}
\]

Hinc vero sequitur, productum ex omnibus terminis (I) per productum omnium terminorum (II) divisibile esse, (art. $126$). At illud est aut \mbox{$=a(a-1)(a-4)....(a-mm)$} aut semissis huius producti (prout $m$ aut par aut impar). Quare productum $a(a-1)(a-4)....(a-mm)$ certo per productum omnium terminorum $(\mathrm{II})$ dividi poterit, et, quia omnes hi termini ad $a$ sunt primi, etiam productum illud omisso factore $a$. Sed productum ex omnibus terminis $(\mathrm{II})$ ita etiam exhiberi potest,

\[
(m+1).((m+1)^2-1).((m+1)^2-4)....((m+1)^2-m^2)
\]

Fiet igitur

\[
\frac1{m+1}.\frac{a-1}{(m+1)^2-1}.\frac{a-4}{(m+1)^2-4}....\frac{a-m^2}{(m+1)^2-m^2}
\]

numerus integer, quamquam sit productum ex fractionibus unitate minoribus: quia enim necessario $\surd a$ irrationalis esse debet, erit $m+1>\surd a$, adeoque $(m+1)^2>a.$ Hinc tandem concluditur suppositionem nostram locum habere non posse. \textit{Q.\ E.\ D.}

Iam quia $a$ certo $>9$, erit $2\surd a+1<a$, dabiturque adeo aliquis primus $<a$ cuius non-residuum $a$.

\begin{center}\textit{Per inductionem theorema generale (fundamentale) stabilitur, conclusionesque inde deducuntur.}\end{center}

\Article{130}

Postquam rigorose demonstravimus quemvis numerum primum formae $4n+1$, et positive et negative acceptum, alicuius numeri primi ipso minoris non-\SourceLeaf{104}residuum esse, ad comparationem exactiorem et generaliorem numerorum primorum, quatenus unus alterius residuum vel non-residuum est, statim transimus.

Omni rigore supra demonstravimus, $-3$ et $+5$ esse residua vel non-residua omnium numerorum primorum, qui ipsorum $3, 5$ respective sint residua vel non-residua.

Per inductionem autem circa numeros sequentes institutam invenitur: $-7$, $-11$, $+13$, $+17$, $-19$, $-23$, $+29$, $-31$, $+37$, $+41$, $-43$, $-47$, $+53$, $-59$ etc. esse residua vel non-residua omnium numerorum primorum, qui, positive sumti, illorum primorum respective sint residua vel non-residua. Inductio haec perfacile adiumento tabulae II confici potest.

Quivis autem levi attentione adhibita observabit, ex his numeris primis signo positivo affectos esse eos, qui sint formae $4n+1$, negativo autem eos, qui sint formae $4n+3$.

\Article{131}

Quod hic per inductionem deteximus, generaliter locum habere mox demonstrabimus. Antequam autem hoc negotium adeamus, necesse erit, omnia quae ex theoremate, si verum esse supponitur, sequuntur, eruere. Theorema ipsum ita enunciamus.

\emph{Si $p$ est numerus primus formae $4n+1$, erit $+p$, si vero $p$ formae $4n+3$, erit $-p$ residuum vel non-residuum cuiusvis numeri primi qui positive acceptus ipsius $p$ est residuum vel non-residuum.}

Quia omnia fere quae de residuis quadraticis dici possunt, huic theoremati innituntur, denominatio \emph{theorematis fundamentalis}, qua in sequentibus utemur, haud absona erit.

Ut ratiocinia nostra quam brevissime exhiberi possint, per $a, a^{\prime}, a^{\prime\prime}$ etc. numeros primos formae $4n+1$, per $b, b^{\prime}, b^{\prime\prime}$ etc. numeros primos formae $4n+3$ denotabimus; per $A, A^{\prime}, A^{\prime\prime}$ etc. numeros quoscunque formae $4n+1$, per $B, B^{\prime}, B^{\prime\prime}$ etc. autem numeros quoscunque formae $4n+3$; tandem litera $R$ duabus quantitatibus interposita indicabit, priorem sequentis esse residuum, sicuti litera $N$ significationem contrariam habebit. \emph{Ex. gr.} $+5R11$, $\pm 2N5$, indicabit $+5$ ipsius $11$ esse residuum, $+2$ vel $-2$ esse ipsius $5$ non-residuum. Iam col\SourceLeaf{105}lato theoremate fundamentali cum theorematibus art. $111$, sequentes propositiones facile deducentur.

\[
\begin{array}{rccc}&\text{Si}&&\text{erit}\\[5pt]
1.&\pm aRa^{\prime}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm a^{\prime} Ra\\[4pt]
2.&\pm aNa^{\prime}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm a^{\prime} Na\\[4pt]
3.&\left\{\begin{array}{l}+aRb\\-aNb\end{array}\right\}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm bRa\\[4pt]
4.&\left\{\begin{array}{l}+aNb\\-aRb\end{array}\right\}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm bNa\\[4pt]
5.&\pm bRa&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+aRb\\-aNb\end{array}\right.\\[4pt]
6.&\pm bNa&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+aNb\\-aRb\end{array}\right.\\[4pt]
7.&\left\{\begin{array}{l}+bRb^{\prime}\\-bNb^{\prime}\end{array}\right\}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+b^{\prime} Nb\\-b^{\prime} Rb\end{array}\right.\\[4pt]
8.&\left\{\begin{array}{l}+bNb^{\prime}\\-bRb^{\prime}\end{array}\right\}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+b^{\prime} Rb\\-b^{\prime} Nb\end{array}\right.\\[4pt]
\end{array}
\]

\Article{132}

In his omnes casus, qui, duos numeros primos comparando. occurrere possunt, continentur: quae sequuntur, ad numeros quoscunque pertinent: sed harum demonstrationes minus sunt obviae.

\[
\begin{array}{rccc}&\text{Si}&&\text{erit}\\[5pt]
9.&\pm aRA&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm ARa\\[4pt]
10.&\pm bRA&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+ARb\\-ANb\end{array}\right.\\[4pt]
11.&+aRB&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm BRa\\[4pt]
12.&-aRB&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm BNa\\[4pt]
13.&+bRB&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}-BRb\\+BNb\end{array}\right.\\[4pt]
14.&-bRB&\mathinner{.\ .\ .\ \phantom{.\ .\ .}\ .}&\left\{\begin{array}{l}+BRb\\-BNb\end{array}\right.\\[4pt]
\end{array}
\]

\SourceLeaf{106}
Quum omnium harum propositionum demonstrationes ex iisdem principiis sint petendae, necesse non erit omnes evolvere: demonstratio prop. $9$, quam apponimus tamquam exemplum inservire potest. Ante omnia autem observetur, quemvis numerum formae $4n+1$ aut nullum factorem formae $4n+3$ habere, aut duos, aut quatuor etc., \emph{i. e.} multitudinem talium factorum (inter quos etiam aequales esse possunt) semper fore parem: quemvis vero formae $4n+3$ multitudinem imparem factorum formae $4n+3$ (\emph{i. e.} aut unum aut tres aut quinque etc.) implicare. Multitudo factorum formae $4n+1$ indeterminata manet.

\emph{Prop.} $9$ ita demonstratur. Sit $A$ productum e factoribus primis $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ etc., $b,b^{\prime},b^{\prime\prime}$ etc.; eritque factorum $b,b^{\prime},b^{\prime\prime}$ etc. multitudo par (possunt etiam nulli adesse, quod eodem redit). Iam si $a$ est residuum ipsius $A$, erit residuum etiam omnium factorum $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ etc. $b,b^{\prime},b^{\prime\prime}$ etc. quare per propp. $1,3$ art. praec. singuli hi factores erunt residua ipsius $a$, adeoque etiam productum $A$. $-A$ vero idem esse debet. --- Quodsi vero $-a$ est residuum ipsius $A$, eoque ipso omnium factorum $a^{\prime},a^{\prime\prime}$ etc. $b,b^{\prime}$ etc.; singuli $a^{\prime},a^{\prime\prime}$ etc. erunt ipsius $a$ residua, singuli $b,b^{\prime}$ etc. autem non-residua. Sed quum posteriorum multitudo sit par, productum ex omnibus, \emph{i. e.} $A$, ipsius $a$ residuum erit, hincque etiam $-A$.

\Article{133}

Investigationem adhuc generalius instituamus. Contemplemur duos numeros quoscunque impares inter se primos, signis quibuscunque affectos, $P$ et $Q$. Concipiatur $P$ sine respectu signi sui in factores suos primos resolutus, designeturque per $p$, quot inter hos reperiantur quorum non-residuum sit $Q$. Si vero aliquis numerus primus, cuius non-residuum est $Q$, pluries inter factores ipsius $P$ occurrit, pluries etiam numerandus erit. Similiter sit $q$ multitudo factorum primorum ipsius $Q$, quorum non-residuum est $P$. Tum numeri $p,q$ certam relationem mutuam habebunt ab indole numerorum $P,Q$ pendentem. Scilicet si alter numerorum $p,q$ est par vel impar, numerorum $P,Q$ forma docebit, utrum alter par sit vel impar. Haec relatio in sequenti tabula exhibetur.

Erunt $p,q$ simul pares vel simul impares, quando numeri $P,Q$ habent formas:

\[
\begin{array}{rl}1.&+A,\quad+A^{\prime}\\2.&+A,\quad-A^{\prime}\\\SourceLeaf{107}3.&+A,\quad+B\\4.&+A,\quad-B\\5.&-A,\quad-A^{\prime}\\6.&+B,\quad-B^{\prime}\end{array}
\]

Contra numerorum $p,q$ alter erit par, alter impar, quando numeri $P,Q$ habent formas:

\[
\begin{array}{rl}7.&-A,\quad+B\\8.&-A,\quad-B\\9.&+B,\quad+B^{\prime}\\10.&-B,\quad-B^{\prime}{}^{*)}\end{array}
\]

\HistoricalDisplayNote{*)}{\begin{tabular}{@{}ll@{}}Sit &$l=1$ si uterque $P,Q\equiv3\,(\operatorname{mod.}4)$, alioquin $l=0$\\&$m=1$ si uterque $P,Q$ negativus, alioquin $m=0$\end{tabular}\par tunc relatio pendet ab $l+m$.}

\emph{Ex.} Sint numeri propositi $-55$ et $+1197$, qui ad casum quartum erunt referendi. Est autem $1197$ non-residuum unius factoris primi ipsius $55$. scilicet numeri $5$, $-55$ autem non-residuum trium factorum primorum ipsius $1197$, scilicet numerorum $3,3,19$.

Si $P$ et $Q$ numeros primos designant, propositiones hae abeunt in eas quas art. $131$ tradidimus. Hic scilicet $p$ et $q$ maiores quam $1$ fieri nequeunt, quare quando $p$ ponitur esse par necessario erit $=0$ \emph{i. e.} $Q$ erit residuum ipsius $P$, quando vero $p$ est impar, $Q$ ipsius $P$ non-residuum erit. Et vice versa. Ita scriptis $a,b$ loco ipsorum $A,B$, ex $8$ sequitur, si $-a$ fuerit residuum vel non-residuum ipsius $b$, fore $-b$ non-residuum vel residuum ipsius $a$, quod cum $3$ et $4$ art. $131$ convenit.

Generaliter vero patet, $Q$ residuum ipsius $P$ esse non posse nisi fuerit $p=0$; si igitur $p$ impar, $Q$ certo ipsius $P$ non-residuum erit.

Hinc etiam propp. art. praec. sine difficultate derivari possunt.

Ceterum mox patebit, hanc repraesentationem generalem plus esse quam speculationem sterilem, quum theorematis fundamentalis demonstratio completa absque ea vix perfici possit.

\SourceLeaf{108}
\Article{134}

Aggrediamur nunc deductionem harum propositionum.

I.\quad Concipiatur, ut ante, $P$ in factores suos primos resolutus, signis neglectis, insuperque etiam $Q$ in factores quomodocunque resolvatur, ita tamen ut signi ipsius $Q$ ratio habeatur. Combinentur illi singuli cum singulis his. Tum si $s$ designat multitudinem omnium combinationum, in quibus factor ipsius $Q$ est non-residuum factoris ipsius $P$, $p$ et $s$ vel simul pares vel simul impares erunt. Sint enim factores primi ipsius $P$, hi $f,f^{\prime},f^{\prime\prime}$ etc. et inter factores in quibus $Q$ est resolutus, sint $m$ qui ipsius $f$ sint non-residua, $m^{\prime}$ non-residua ipsius $f^{\prime}$ $m^{\prime\prime}$ non-residua ipsius $f^{\prime\prime}$ etc. Tum facile quisquis perspiciet, fore

\[
s=m+m^{\prime}+m^{\prime\prime}+\text{etc.}
\]

$p$ autem exprimere quot numeri inter ipsos $m,m^{\prime},m^{\prime\prime}$ etc. sint impares. Unde sponte patet, $s$ fore parem quando $p$ sit par, imparem quando $p$ sit impar.

II.\quad Haec generaliter valent, quomodocunque $Q$ in factores sit resolutus. Descendamus ad casus particulares. Contemplemur primo casus, ubi alter numerorum, $P$, est positivus, alter vero, $Q$, vel formae $+A$ vel formae $-B$. Resolvantur $P,Q$ in factores suos primos, attribuatur singulis factoribus ipsius $P$ signum positivum, singulis autem factoribus ipsius $Q$ signum positivum vel negativum, prout sunt formae $a$ vel $b$; tunc autem manifesto $Q$ fiet vel formae $+A$ vel $-B$ uti requiritur. Combinentur factores singuli ipsius $P$ cum singulis factoribus ipsius $Q$, designetque ut ante $s$ multitudinem combinationum in quibus factor ipsius $Q$ est non-residuum factoris ipsius $P$, similiterque $t$ multitudinem combinationum in quibus factor ipsius $P$ est non-residuum factoris ipsius $Q$. At ex theoremate fundamentali sequitur illas combinationes identicas fore cum his adeoque $s=t$. Tandem ex iis quae modo demonstravimus sequitur esse $p\equiv s\, (\mathrm{mod.}\ 2)$, $q\equiv t\, (\mathrm{mod.}\ 2)$, unde fit $p\equiv q\, (\mathrm{mod.}\ 2)$.

Habentur itaque propp. $1,3,4$ et $6$ art. $133$.

Propositiones reliquae per methodum similem directe erui possunt, sed una consideratione nova indigent; facilius autem ex praecedentibus sequenti modo derivantur.

III.\quad Denotent rursus $P,Q$, numeros quoscunque impares inter se primos, $p,q$ multitudinem factorum primorum ipsorum $P,Q$, quorum non-residua $Q$, $P$ respective. Tandem sit $p^{\prime}$ multitudo factorum primorum ipsius $P$, quorum \SourceLeaf{109}non-residuum est $-Q$ (quando $Q$ per se est negativus, manifesto $-Q$ numerum positivum indicabit). Iam omnes factores primi ipsius $P$ in quatuor classes distribuantur.

1) in factores formae $a$, quorum residuum est $Q$.

2) factores formae $b$, quorum residuum $Q$. Horum multitudo sit $\chi$.

3) factores formae $a$, quorum non-residuum est $Q$. Horum multitudo sit $\psi$.

4) factores formae $b$, quorum non-residuum $Q$. Quorum multitudo $=\omega$.

Tum facile perspicitur fore $p=\psi+\omega$, $p^{\prime}=\chi+\psi$.

Iam quando $P$ est formae $\pm A$, erit $\chi+\omega$ adeoque etiam $\chi-\omega$ numerus par: quare fiet $p^{\prime}=p+\chi-\omega\equiv p\, (\mathrm{mod.}\ 2)$; quando vero $P$ est formae $\pm B$, per simile ratiocinium invenitur, numeros $p,p^{\prime}$ sec. mod. $2$ incongruos fore.

IV.\quad Applicemus haec ad casus singulos. Sit primo tum $P$ tum $Q$ formae $+A$, eritque ex prop. $1$ $p\equiv q\, (\mathrm{mod.}\ 2)$; at erit $p^{\prime}\equiv p\, (\mathrm{mod.}\ 2)$; quare etiam $p^{\prime}\equiv q\ (\mathrm{mod.}\ 2)$. Quod convenit cum prop. $2$. --- Simili modo si $P$ est formae $-A$. $Q$ formae $+A$, erit $p\equiv q\, (\mathrm{mod.}\ 2)$ ex prop. $2$ quam modo demonstravimus; hinc. ob $p^{\prime}\equiv p$, erit $p^{\prime}\equiv q$. Est itaque etiam prop. $5$ demonstrata.

Eodem modo prop. $7$ ex $3$; prop. $8$ vel ex $4$ vel ex $7$; prop. $9$ ex $6$; ex eademque prop. $10$ derivantur.

\begin{center}\emph{Demonstratio rigorosa theorematis fundamentalis.}\end{center}

\Article{135}

Per art. praec. propositiones art. $133$ non quidem sunt demonstratae, sed tamen earum veritas a veritate theorematis fundamentalis quam aliquantisper supposuimus pendere ostensa est. At ex ipsa deductionis methodo manifestum est. illas valere pro numeris $P,Q$, si modo theorema fundamentale pro omnibus factoribus primis horum numerorum inter se comparatis locum habeat, etiamsi generaliter verum non sit. Nunc igitur ipsius theorematis fundamentalis demonstrationem aggrediamur. Cui praemittimus sequentem explicationem.

\emph{Theorema fundamentale usque ad numerum aliquem $M$ verum esse dicemus, si valet pro duobus numeris primis quibuscunque, quorum neuter ipsum $M$ superat.}

Simili modo intelligi debet, si theoremata artt. $131,132,133$ usque ad aliquem terminum vera esse dicemus. Facile vero perspicitur, si de veritate theorematis fundamentalis usque ad aliquem terminum constet. has propositiones usque ad eundem terminum locum esse habituras.

\SourceLeaf{110}
\Article{136}

Theorema fundamentale pro numeris parvis verum esse, per inductionem facile confirmari, atque sic limes determinari potest usque ad quem certo locum teneat. Hanc inductionem institutam esse postulamus: prorsus autem indifferens est quousque eam persecuti simus; sufficeret adeo, si tantummodo usque ad numerum $5$ eam confirmavissemus, hoc autem per unicam observationem absolvitur, quod est $+5N3$, $\pm3N5$.

Iam si theorema fundamentale generaliter verum non est, dabitur limes aliquis, $T$, vsque ad quem valebit, ita tamen ut usque ad numerum proxime maiorem, $T+1$, non amplius valeat. Hoc autem idem est ac si dicamus, dari duos numeros primos quorum maior sit $T+1$, et qui inter se comparati theoremati fundamentali repugnent, binos autem alios numeros primos quoscunque, si modo ambo ipso $T+1$ sint minores, huic theoremati esse consentaneos. Unde sequitur, propositiones artt. $131,132,133$ usque ad $T$ etiam locum habituras. Hanc vero suppositionem consistere non posse nunc ostendemus. Erunt autem secundum formas diversas, quas tum $T+1$, tum numerus primus ipso $T+1$ minor, quem cum $T+1$ comparatum theoremati repugnare supposuimus. habere possunt, casus sequentes distinguendi. Numerum istum primum per $p$ designamus.

Quando tum $T+1$ tum $p$ sunt formae $4n+1$, theorema fundamentale duobus modis falsum esse posset, scilicet si simul esset, \emph{vel}

\[
\begin{array}{ll}&\pm pR(T+1)\quad\text{et}\quad\pm(T+1)Np\\\textit{vel simul}&\pm pN(T+1)\quad\text{et}\quad\pm(T+1)Rp\end{array}
\]

Quando tum $T+1$ tum $p$ sunt formae $4n+3$, theor. fund. falsum erit. si simul fuerit \emph{vel}

\[
\begin{array}{ll}&+pR(T+1)\quad\text{et}\quad-(T+1)Np\\\text{(sive quod eodem redit}&-pN(T+1)\quad\text{et}\quad+(T+1)Rp)\\\textit{vel}&+pN(T+1)\quad\text{et}\quad-(T+1)Rp\\\text{(sive}&-pR(T+1)\quad\text{et}\quad+(T+1)Np)\end{array}
\]

Quando $T+1$ est formae $4n+1$, $p$ vero formae $4n+3$; theor. fund. falsum erit, si fuerit \emph{vel}

\[
\begin{array}{ll}&\pm pR(T+1)\ \text{et}\ +(T+1)Np\ (\text{sive}\ -(T+1)Rp)\\\textit{vel}&\pm pN(T+1)\ \text{et}\ -(T+1)Np\ (\text{sive}\ +(T+1)Rp)\end{array}
\]

\SourceLeaf{111}
Quando $T+1$ est formae $4n+3$, $p$ vero formae $4n+1$, theor. fund. falsum erit, si fuerit \emph{vel}

\[
\begin{array}{ll}&+pR(T+1)\ (\text{sive}\ -pN(T+1))\ \text{et}\ \pm(T+1)Np\\\textit{vel}&+pN(T+1)\ (\text{sive}\ -pR(T+1))\ \text{et}\ \pm(T+1)Rp\end{array}
\]

Si demonstrari poterit, nullum horum octo casuum locum habere posse, simul certum erit, theorematis fundamentalis veritatem nullis limitibus circumscriptam esse. Hoc itaque negotium nunc aggredimur: at quoniam alii horum casuum ab aliis sunt dependentes, eundem ordinem, quo eos hic enumeravimus, servare non licebit.

\Article{137}

\emph{Casus primus. Quando $T+1$ est formae $4n+1$ $(=a)$, atque $p$ eiusdem formae; insuper vero $\pm pRa$, non potest esse $\pm aNp$.} Hic casus supra fuit primus.

Sit $+p\equiv e^2(\mathrm{mod.}\ a)$, atque $e$ par et $<a$ (quod semper obtineri potest). Iam duo casus sunt distinguendi.

I.\quad Quando $e$ per $p$ non est divisibilis. Ponatur $e^2=p+af$, eritque $f$ positivus, formae $4n+3$ (sive formae $B$), $<a$, et per $p$ non divisibilis. Porro erit $e^2\equiv p(\mathrm{mod.}\ f)$, \emph{i. e.} $pRf$ adeoque ex prop. $11$ art. $132$ $\pm fRp$ (quia enim $p,f<a$, pro his propositiones istae valebunt). At est etiam $afRp$, quare fiet quoque $\pm aRp$.

II.\quad Quando $e$ per $p$ est divisibilis, ponatur $e=gp$, atque $e^2=p+aph$, sive $pg^2=1+ah$. Tum erit $h$ formae $4n+3$ ($B$), atque ad $p$ et $g^2$ primus. Porro erit $pg^2Rh$, adeoque etiam $pRh$, hinc (prop. $11$ art. $132$) $\pm hRp$. At est etiam $-ahRp$, quia $-ah\equiv1(\mathrm{mod.}\ p)$; quare fiet etiam $\mp aRp$.

\Article{138}

\emph{Casus secundus. Quando $T+1$ est formae $4n+1$ $(=a)$. $p$ formae $4n+3$, atque $\pm pR(T+1)$, non potest esse $+(T+1)Np$ sive $-(T+1)Rp$.} Hic casus supra fuit quintus.

Sit ut supra $e^2=p+fa$ atque $e$ par et $<a$.

I.\quad Quando $e$ per $p$ non est divisibilis, erit etiam $f$ per $p$ non divisibilis. Praeterea autem erit $f$ positivus, formae $4n+1$ (sive $A$), atque $<a$; $+pRf$,%

%% ---- begin sections/source/physical112_121.tex (inlined; the line after its last line continues the line that input it)
\begingroup
\widowpenalty=10000
\SourceLeaf{112}
adeoque (prop. 10 art. 132) $+fRp$. Sed est etiam $+faRp$, quare fiet $+aRp$, sive $-aNp$.

II. Quando $e$ per $p$ est divisibilis, sit $e=pg$, atque $f=ph$. Erit itaque $g^2p=1+ha$. Tum $h$ erit positivus, formae $4n+3$ $(B)$, et ad $p$ et $g^2$ primus. Porro $+g^2pRh$, adeoque $+pRh$; hinc fit (prop. 13 art. 132) $-hRp$. At est $-haRp$, unde fit $+aRp$ atque $-aNp$.

\Article{139}

\textit{Casus tertius. Quando $T+1$ est formae $4n+1$ $(=a)$, $p$ eiusdem formae, atque $\pm pNa$: non potest esse $\pm aRp$.} (Supra casus secundus).

Capiatur aliquis numerus primus ipso $a$ minor, cuius non-residuum sit $+a$, quales dari supra demonstravimus (artt. 125, 129). Sed hic duos casus seorsim considerare oportet, prout hic numerus primus fuerit formae $4n+1$ vel $4n+3$, non enim demonstratum fuit, dari tales numeros primos \textit{utriusque} formae.

I. Sit iste numerus primus formae $4n+1$ et $=a^{\prime}$. Tum erit $\pm a^{\prime}Na$ (art. 131) adeoque $\pm a^{\prime}pRa$. Sit igitur $e^2\equiv a^{\prime}p\ (\mathrm{mod.}\ a)$ atque $e$ par, $<a$. Tunc iterum quatuor casus erunt distinguendi.

1) Quando $e$ neque per $p$ neque per $a^{\prime}$ est divisibilis. Ponatur $e^2=a^{\prime}p\pm af$, signis ita acceptis ut $f$ fiat positivus. Tum erit $f<a$, ad $a^{\prime}$ et $p$ primus atque pro signo superiori formae $4n+3$, pro inferiori formae $4n+1$. Designemus brevitatis gratia per $[x,y]$ multitudinem factorum primorum numeri $y$ quorum non-residuum est $x$. Tum erit $a^{\prime}pRf$ adeoque $[a^{\prime}p,f]=0$. Hinc erit $[f,a^{\prime}p]$ numerus par (propp. 1, 3, art. 133), \textit{i. e.} aut $=0$ aut $=2$. Quare erit $f$ aut residuum utriusque numerorum $a^{\prime},p$, aut neutrius. Illud autem est impossibile, quum $\pm af$ sit residuum ipsius $a^{\prime}$, atque $\pm aNa^{\prime}$ (hyp.); unde fit $\pm fNa^{\prime}$. Hinc $f$ debet esse utriusque numerorum $a^{\prime},p$ non-residuum. At propter $\pm afRp$ erit $\pm aNp$. \textit{Q.~E.~D.}

2) Quando $e$ per $p$, neque vero per $a^{\prime}$ est divisibilis, sit $e=gp$, atque $g^2p=a^{\prime}\pm ah$, signo ita determinato, ut $h$ fiat positivus. Tum erit $h<a$, ad $a^{\prime},g$ et $p$ primus. atque pro signo superiori formae $4n+3$, pro inferiori vero formae $4n+1$. Ex aequatione $g^2p=a^{\prime}\pm ah$ si per $p$ et $a^{\prime}$ multiplicatur, nullo negotio deduci potest, $pa^{\prime}Rh\,.\,.\,.\,.\,.(\alpha)$; $\pm ahpRa^{\prime}\,.\,.\,.\,.(\beta)$; $aa^{\prime}hRp\,.\,.\,.\,.\,.(\gamma)$. Ex $(\alpha)$ sequitur $[pa^{\prime},h]=0$, adeoque (propp. 1, 3, art. 133) $[h,pa^{\prime}]$ par, \textit{i. e.}
\SourceLeaf{113}
erit $h$ non-residuum vel utriusque $p,a^{\prime}$, vel neutrius. \textit{Priori in casu} ex $(\beta)$ sequitur $\pm apNa^{\prime}$, et quum per hyp. sit $\pm aNa^{\prime}$, erit $\pm pRa^{\prime}$. Hinc per theor. fundam. quod pro numeris $p,a^{\prime}$ ipso $T+1$ minoribus valet, $\pm a^{\prime}Rp$. Hinc et ex eo quod $hNp$, fit per $(\gamma)$ $\pm aNp$. \textit{Q.~E.~D.} \textit{Posteriori casu} ex $(\beta)$ sequitur $\pm apRa^{\prime}$, hinc $\pm pNa^{\prime}$, $\pm a^{\prime}Np$, hincque tandem et ex $hRp$ fit ex $(\gamma)$ $\pm aNp$. \textit{Q.~E.~D.}

3) Quando $e$ per $a^{\prime}$ non autem per $p$ est divisibilis. Pro hoc casu demonstratio tantum non eodem modo procedit ut in praec., neminemque qui hanc penetravit poterit morari.

4) Quando $e$ tum per $a^{\prime}$ tum per $p$ est divisibilis adeoque etiam per productum $a^{\prime}p$ (numeros $a^{\prime},p$ enim \textit{inaequales} esse supponimus, quia alias id quod demonstrare operam damus, esse $aNp$ iam in hypothesi $aNa^{\prime}$ contentum foret), sit $e=ga^{\prime}p$ atque $g^2a^{\prime}p=1\pm ah$. Tum erit $h<a$, ad $a^{\prime}$ et $p$ primus atque pro signo superiori formae $4n+3$, pro inferiori formae $4n+1$. Facile vero perspicitur, ex ista aequatione deduci posse haec $a^{\prime}pRh\,.\,.\,.\,.(\alpha)$; $\pm ahRa^{\prime}\,.\,.\,.\,.(\beta)$; $\pm ahRp\,.\,.\,.\,.(\gamma)$. Ex $(\alpha)$ quod convenit cum $(\alpha)$ in (2) sequitur perinde ut illic, esse vel simul $hRp$, $hRa^{\prime}$, vel $hNp$, $hNa^{\prime}$. Sed in casu priori foret per $(\beta)$, $aRa^{\prime}$, contra hyp.; quare erit $hNp$, adeoque per $(\gamma)$ etiam $aNp$.

II. Quando iste numerus primus est formae $4n+3$, demonstratio praecedenti tam similis est, ut eam apponere superfluum nobis visum sit. In eorum gratiam qui per se eam evolvere gestiunt (quod maxime commendamus), id tantum observamus, postquam ad talem aequationem $e^2=bp\pm af$ (designante $b$ illum numerum primum) perventum fuerit, ad perspicuitatem profuturum, si utrumque signum seorsim consideretur.

\Article{140}

\textit{Casus quartus. Quando $T+1$ est formae $4n+1$ $(=a)$, $p$ formae $4n+3$, atque $\pm pNa$, non poterit esse $+aRp$ sive $-aNp$.} (Casus sextus supra).

Etiam huius casus demonstrationem, quum prorsus similis sit demonstrationi casus tertii, brevitatis gratia omittimus.

\SourceLeaf{114}
\Article{141}

\textit{Casus quintus. Quando $T+1$ est formae $4n+3$ $(=b)$, $p$ eiusdem formae, atque $+pRb$ sive $-pNb$, nequit esse $+bRp$ sive $-bNp$.} (Casus tertius supra).

Sit $p\equiv e^2\ (\mathrm{mod.}\ b)$, atque $e$ par et $<b$.

I. Quando $e$ per $p$ non est divisibilis. Ponatur $e^2=p+bf$, eritque $f$ positivus, formae $4n+3$, $<b$ atque ad $p$ primus. Porro erit $pRf$ adeoque per prop. 13 art. 132, $-fRp$. Hinc et ex $+bfRp$ fit $-bRp$ adeoque $+bNp$. \textit{Q.~E.~D.}

II. Quando $e$ per $p$ est divisibilis, sit $e=pg$, atque $ggp=1+bh$. Tum erit $h$ formae $4n+1$ atque ad $p$ primus, $p\equiv g^2p^2\ (\mathrm{mod.}\ h)$, adeoque $pRh$; hinc fit $+hRp$ (prop. 10 art. 132), unde et ex $-bhRp$ sequitur $-bRp$, sive $+bNp$. \textit{Q.~E.~D.}

\Article{142}

\textit{Casus sextus. Quando $T+1$ est formae $4n+3$ $(=b)$, $p$ formae $4n+1$, atque $pRb$, non poterit esse $\pm bNp$.} (Supra casus septimus).

Demonstrationem praecedenti omnino similem omittimus.

\Article{143}

\textit{Casus septimus. Quando $T+1$ est formae $4n+3$ $(=b)$, $p$ eiusdem formae, atque $+pNb$ sive $-pRb$, non poterit esse $+bNp$ sive $-bRp$.} (Casus quartus supra).

Sit $-p\equiv e^2\ (\mathrm{mod.}\ b)$, atque $e$ par et $<b$.

I. Quando $e$ per $p$ non divisibilis. Sit $-p=e^2-bf$ eritque $f$ positivus, formae $4n+1$, ad $p$ primus ipsoque $b$ minor (etenim $e$ certo non maior quam $b-1$, $p<b-1$, quare erit $bf=e^2+p<b^2-b$, \textit{i. e.} $f<b-1$). Porro erit $-pRf$, hinc (prop. 10 art. 132) $+fRp$, unde et ex $+bfRp$ fit $+bRp$, sive $-bNp$.

II. Quando $e$ per $p$ est divisibilis, sit $e=pg$, atque $g^2p=-1+bh$. Tum erit $h$ positivus, formae $4n+3$, ad $p$ primus et $<b$. Porro erit $-pRh$, unde fit (prop. 14 art. 132) $+hRp$. Hinc et ex $bhRp$ sequitur $+bRp$ sive $-bNp$. \textit{Q.~E.~D.}

\SourceLeaf{115}
\Article{144}

\textit{Casus octavus. Quando $T+1$ est formae $4n+3$ $(=b)$, $p$ formae $4n+1$, atque $+pNb$ sive $-pRb$, non poterit esse $\pm bRp$.} (Casus ultimus supra).

Demonstratio perinde procedit ut in casu praecedenti.

\begin{center}
\textit{Methodus analoga, theorema art. 114 demonstrandi.}
\end{center}

\Article{145}

In demonstratt. praecc. semper pro $e$ valorem parem accepimus (artt. 137\,..\,144); observare convenit, etiam valorem imparem adhiberi potuisse, sed tum plures adhuc distinctiones introducendae fuissent. Qui his disquisitionibus delectantur, haud inutile facient, si vires suas in evolutione horum casuum exercitent. Praeterea theoremata ad residua $+2$ et $-2$ pertinentia tunc supponi debuissent; quum vero nostra demonstratio absque his theorematibus sit perfecta, novam hinc methodum nanciscimur, illa demonstrandi. Quae minime est contemnenda, quum methodi, quibus supra pro demonstratione theorematis, $\pm2$ esse residuum cuiusvis numeri primi formae $8n+1$, usi sumus, minus directae videri possint. Reliquos casus (qui ad numeros primos formarum $8n+3$, $8n+5$, $8n+7$ spectant) per methodos supra traditas demonstratos, illudque theorema tantummodo per inductionem inventum esse supponemus; hanc autem inductionem per sequentes reflexiones ad certitudinis gradum evehemus.

Si $\pm2$ omnium numerorum primorum formae $8n+1$ residuum non esset, ponatur minimus primus huius formae, cuius non-residuum $\pm2$, $=a$, ita ut pro omnibus primis ipso $a$ minoribus theorema valeat. Tum accipiatur numerus aliquis primus $<\frac{1}{2}a$, cuius non-residuum $a$ (qualem dari ex art. 129 facile deducitur). Sit hic $=p$ eritque per theor. fund. $pNa$. Hinc fit $\pm2pRa$. --- Sit itaque $e^2\equiv2p\ (\mathrm{mod.}\ a)$ ita ut $e$ sit impar atque $<a$. Tum duo casus erunt distinguendi.

I. Quando $e$ per $p$ non est divisibilis. Sit $e^2=2p+aq$ eritque $q$ positivus, formae $8n+7$ vel formae $8n+3$ (prout $p$ est formae $4n+1$ vel $4n+3$), $<a$, atque per $p$ non divisibilis. Iam omnes factores primi ipsius $q$ in quatuor classes distribuantur, sint scilicet $e$ formae $8n+1$, $f$ formae $8n+3$, $g$ formae $8n+5$, $h$ formae $8n+7$; productum e factoribus primae classis sit $E$, producta e factoribus secundae, tertiae, quartae classis respective, $F,G.H$\HistoricalNote{*)}{Si ex aliqua classe nulli factores adessent, loco producti ex his $1$ scribere oporteret.}.

\SourceLeaf{116}
His ita factis, consideremus \textit{primo} casum ubi $p$ est formae $4n+1$, sive $q$ formae $8n+7$. Tum facile perspicitur fore $2RE$, $2RH$, unde $pRE$, $pRH$, hincque tandem $ERp$, $HRp$. Porro erit $2$ non-residuum cuiusvis factoris formae $8n+3$ aut $8n+5$, adeoque etiam $p$; hinc quivis talis factor non-residuum ipsius $p$; unde facile concluditur $FG$ fore ipsius $p$ residuum si $f+g$ fuerit par, non-residuum si $f+g$ fuerit impar. At $f+g$ impar esse non potest; facile enim perspicietur omnes casus enumerando, $EFGH$ sive $q$ fieri vel formae $8n+3$ vel $8n+5$, si fuerit $f+g$ impar, quidquid sint singuli $e,f,g,h$, contra hyp. Erit igitur $FGRp$, $EFGHRp$, sive $qRp$, hincque tandem, propter $aqRp$, $aRp$ contra hyp. \textit{Secundo} quando $p$ est formae $4n+3$, simili modo ostendi potest, fore $pRE$ adeoque $ERp$, $-pRF$ adeoque $FRp$, tandem $g+h$ parem hincque $GHRp$, unde tandem sequitur $qRp$, $aRp$ contra hyp.

II. Quando $e$ per $p$ divisibilis, demonstratio simili modo adornari, et a peritis (quibus solis hic articulus est scriptus) haud difficulter evolvi poterit. Nos brevitatis gratia eam omittimus.

\begin{center}
\textit{Solutio problematis generalis.}
\end{center}

\Article{146}

Per theorema fundamentale atque propositiones ad residua $-1$ et $\pm2$ pertinentes semper determinari potest utrum numerus quicunque datus numeri primi dati residuum sit an non-residuum. At haud inutile erit, reliqua etiam quae supra tradidimus hic iterum in conspectum producere, ut omnia coniuncta habeantur quae sunt necessaria ad solutionem

\textsc{Problematis:} \textit{Propositis duobus numeris quibuscunque $P$, $Q$, invenire, utrum alter $Q$, alterius $P$ residuum sit an non-residuum.}

\textit{Sol.} I. Sit $P=a^{\alpha}b^{\beta}c^{\gamma}$ etc. designantibus $a,b,c$ etc. numeros primos inaequales positive acceptos (nam $P$ manifesto absolute est sumendus). Brevitatis gratia in hoc art. \textit{relationem} duorum numerorum $x,y$ simpliciter dicemus eam quatenus prior $x$ posterioris $y$ residuum est vel non-residuum. Pendet igitur relatio ipsorum $Q,P$ a relationibus ipsorum $Q,a^{\alpha}$; $Q,b^{\beta}$ etc. (art. 105).

II. Ut relatio ipsorum $Q,a^{\alpha}$ (de reliquis enim $Q,b^{\beta}$ etc. idem valet) innotescat, duo casus distinguendi.

\SourceLeaf{117}
1. Quando $Q$ per $a$ est divisibilis. Ponatur $Q=Q^{\prime}a^e$, ita ut $Q^{\prime}$ per $a$ non sit divisibilis. Tunc si $e=\alpha$ vel $e>\alpha$, erit $QRa^{\alpha}$; si vero $e<\alpha$ atque impar, erit $QNa^{\alpha}$: tandem si $e<\alpha$ atque par, habebit $Q$ ad $a^{\alpha}$ eandem relationem quam habet $Q^{\prime}$ ad $a^{\alpha-e}$. Reductus est itaque hic casus ad

2. Quando $Q$ per $a$ non est divisibilis. Hic denuo duos casus distinguimus.

$(A)$ Quando $a=2$. Tunc semper erit $QRa^{\alpha}$, quando $\alpha=1$; quando vero $\alpha=2$, requiritur, ut sit $Q$ formae $4n+1$: denique quando $\alpha=3$ vel $>3$, $Q$ debet esse formae $8n+1$. Quae conditio si locum habet, erit $QRa^{\alpha}$.

$(B)$ Quando $a$ est alius numerus primus. Tunc $Q$ ad $a^{\alpha}$ eandem relationem habebit quam habet ad $a$ (V. art. 101).

III. Relatio numeri cuiuscunque $Q$ ad numerum primum $a$ (imparem) ita investigatur. Quando $Q>a$, substituatur loco ipsius $Q$ ipsius residuum minimum positivum secundum modulum $a$\HistoricalNote{*)}{\textit{Residuum} in signific. art. 4. --- Plerumque praestat residuum \textit{absolute} minimum accipere.}. Hoc ad $a$ eandem relationem habebit quam habet $Q$.

Porro resolvatur $Q$, sive numerus ipsius loco assumtus, in factores suos primos $p,p^{\prime},p^{\prime\prime}$ etc., quibus adiungendus factor $-1$, quando $Q$ est negativus. Tum constat relationem ipsius $Q$ ad $a$ pendere a relationibus singulorum $p,p^{\prime},p^{\prime\prime}$ etc. ad $a$. Scilicet si inter illos factores sunt $2m$ non-residua ipsius $a$, erit $QRa$, si vera $2m+1$, erit $QNa$. Facile autem perspicitur, si inter factores $p,p^{\prime},p^{\prime\prime}$ etc., bini aut quaterni aut seni aut generaliter $2k$ aequales occurrant, hos tuto eiici posse.

IV. Si inter factores $p.p^{\prime},p^{\prime\prime}$ reperiuntur $-1$ et $2$, horum relatio ad $a$ ex artt. 108, 112, 113, 114 inveniri potest. Reliquorum autem relatio ad $a$ pendet a relatione ipsius $a$ ad ipsos (theor. fund., atque propp. art. 131). Sit $p$ unus ex ipsis, invenieturque, (tractando numeros $a,p$ eodem modo ut antea $Q$ et $a$ illis respective maiores) relationem ipsius $a$ ad $p$ aut per artt. 108---114 determinari posse (si scilicet residuum minimum ipsius $a$ $(\mathrm{mod.}\ p)$ nullos factores primos impares habeat), aut insuper a relatione ipsius $p$ ad numeros quosdam primos ipso $p$ minores pendere. Idem valet de reliquis factoribus $p^{\prime},p^{\prime\prime}$ etc. Facile iam \SourceLeaf{118}perspicitur per continuationem huius operationis tandem ad numeros perventum iri quorum relationes per propp. artt. 108---114 determinari possint. Per exemplum haec clariora fient.

\textit{Ex.} Quaeritur relatio numeri $+453$ ad $1236$. Est $1236=4.3.103$; $+453R4$ per II. 2 $(A)$; $+453R3$ per II. 1. Superest igitur ut relatio ipsius $+453$ ad $103$ exploretur. Eadem autem erit quam habet $+41$ $(\equiv453,\ \mathrm{mod.}\ 103)$ ad $103$; eadem ipsius $+103$ ad $41$ (theor. fund.), sive ipsius $-20$ ad $41$. At est $-20R41$; namque $-20=-1.2.2.5$; $-1R41$ (art. 108); atque $+5R41$ ideo quod $41\equiv1$ adeoque ipsius $5$ residuum est (theor. fund.). Hinc sequitur $+453R103$, hincque tandem $+453R1236$. Est autem revera $453\equiv297^2\ (\mathrm{mod.}\ 1236)$.

\begin{center}
\textit{De formis linearibus omnes numeros primos continentibus, quorum vel residuum vel non-residuum est numerus quicunque datus.}
\end{center}

\Article{147}

Proposito numero quocunque $A$, \textit{formulae} certae exhiberi possunt, sub quibus omnes numeri ad $A$ primi quorum residuum est $A$ continentur, sive omnes qui esse possunt \textit{divisores} numerorum formae $xx-A$ (designante $xx$ quadratum indeterminatum)\HistoricalNote{*)}{Huiusmodi numeros simpliciter \textit{divisores ipsius $xx-A$} dicemus unde sponte patet quid sint \textit{non-divisores}.}. Sed brevitatis gratia ad eos tantum divisores respiciemus, qui sunt impares atque ad $A$ primi, quum ad hos casus reliqui facile reduci possint.

Sit primo $A$ aut numerus primus positivus formae $4n+1$, aut negativus formae $4n-1$. Tum secundum theorema fundamentale omnes numeri primi, qui, positive sumti, sunt residua ipsius $A$, erunt divisores ipsius $xx-A$: omnes autem numeri primi (excepto numero $2$ qui semper est divisor) qui ipsius $A$ sunt non-residua erunt non-divisores ipsius $xx-A$. Sint omnia residua ipsius $A$ ipso $A$ minora (exclusa cifra) $r,r^{\prime},r^{\prime\prime}$ etc. omnia non-residua vero $n,n^{\prime},n^{\prime\prime}$ etc. Tum quivis numerus primus, in aliqua formarum $Ak+r$, $Ak+r^{\prime}$, $Ak+r^{\prime\prime}$ etc. contentus, erit divisor ipsius $xx-A$, quivis autem primus in aliqua formarum $Ak+n$, $Ak+n^{\prime}$ etc. contentus non-divisor erit, designante $k$ numerum integrum indeterminatum. Illas formas dicimus \textit{formas divisorum ipsius $xx-A$}, has vero \textit{formas non-divisorum}. Utrorumque multitudo erit $\frac{1}{2}(A-1)$. Porro si $B$ est numerus compositus impar atque $ARB$, omnes factores primi ipsius $B$ in aliqua for\SourceLeaf{119}marum priorum continentur adeoque etiam $B$. Quare \textit{quivis} numerus impar in forma non-divisorum contentus, erit non-divisor formae $xx-A$. Sed hoc theorema convertere non licet; nam si $B$ est non-divisor compositus impar formae $xx-A$, inter factores primos ipsius $B$ aliqui non-divisores erunt, quorum multitudo si est \textit{par}, $B$ nihilominus in aliqua forma divisorum reperietur. V. art. 99.

\textit{Ex.} Hoc modo pro $A=-11$ formae divisorum ipsius $xx+11$ inveniuntur hae: $11k+\nobreak{}1,\allowbreak{}3,\allowbreak{}4,\allowbreak{}5,\allowbreak{}9$; formae non-divisorum autem erunt $11k+\nobreak{}2,\allowbreak{}6,\allowbreak{}7,\allowbreak{}8,\allowbreak{}10$. Erit itaque $-11$ non-residuum omnium numerorum imparium, qui in aliqua posteriorum formarum continentur, residuum autem omnium primorum ad aliquam priorum pertinentium.

Similes formae dantur pro divisoribus atque non-divisoribus ipsius $xx-A$, quemcunque numerum designet $A$. Sed facile perspicitur, eos ipsius $A$ valores tantummodo considerari oportere, qui per nullum quadratum sint divisibiles; patet enim si fuerit $A=a^2A^{\prime}$, omnes divisores\HistoricalNote{*)}{Nempe qui sint primi ad $A$.} ipsius $xx-A$ etiam fore divisores ipsius $xx-A^{\prime}$, similiterque non-divisores. --- Distinguemus autem tres casus, 1) quando $A$ est formae $+(4n+1)$ vel $-(4n-1)$. 2) quando $A$ est formae $-(4n+1)$ vel $+(4n-1)$. 3) quando $A$ est par sive formae $\pm(4n+2)$.

\Article{148}

\textit{Casus primus}, quando $A$ est formae $+(4n+1)$ vel $-(4n-1)$. Resolvatur $A$ in factores suos primos, tribuaturque iis qui sunt formae $4n+1$ signum positivum, iis vero qui sunt formae $4n-1$ signum negativum (unde fiet productum ex ipsis $=A$). Sint hi factores $a,b,c,d$ etc. Distribuantur omnes numeri ipso $A$ minores et ad $A$ primi in duas classes, et quidem in primam classem omnes numeri qui sunt nullius ex numeris $a,b,c,d$ etc. non-residua, aut duorum, aut quatuor aut generaliter multitudinis paris; in secundam vero ii, qui sunt non-residua unius ex numeris $a,b,c$ etc. aut trium etc. aut generaliter multitudinis imparis. Designentur priores per $r,r^{\prime},r^{\prime\prime}$ etc., posteriores per $n,n^{\prime},n^{\prime\prime}$ etc. Tum formae $Ak+r$, $Ak+r^{\prime}$, $Ak+r^{\prime\prime}$ etc. erunt formae divisorum ipsius $xx-A$, formae vero $Ak+n$, $Ak+n^{\prime}$ etc. erunt formae non-divisorum ipsius $xx-A$ (\textit{i. e. numerus quicunque primus, praeter $2$, erit divisor aut non-divisor ipsius $xx-A$, prout in aliqua formarum priorum aut posteriorum continetur}). Si enim $p$ est nume\SourceLeaf{120}rus primus positivus atque alicuius ex numeris $a,b,c$ etc. residuum vel non-residuum, hic ipse numerus ipsius $p$ residuum vel non-residuum erit (theor. fund.). Quare si inter numeros $a,b,c$ etc. sunt $m$, quorum non-residuum est $p$, totidem erunt non-residua ipsius $p$, adeoque si $p$ in aliqua formarum priorum continetur, erit $m$ par et $ARp$, si vero in aliqua posteriorum, erit $m$ impar atque $ANp$.

\textit{Ex.} Sit $A=+105=-3\times+5\times-7$. Tum numeri $r,r^{\prime},r^{\prime\prime}$ etc. erunt hi: $1,\allowbreak{}4,\allowbreak{}16,\allowbreak{}46,\allowbreak{}64,\allowbreak{}79$ (qui sunt non-residua nullius numerorum $3,\allowbreak{}5,\allowbreak{}7$); $2,\allowbreak{}8,\allowbreak{}23,\allowbreak{}32,\allowbreak{}53,\allowbreak{}92$ (qui sunt non-residua numerorum $3,\allowbreak{}5$); $26,\allowbreak{}41,\allowbreak{}59,\allowbreak{}89,\allowbreak{}101,\allowbreak{}104$ (qui sunt non-residua numerorum $3,\allowbreak{}7$); $13,\allowbreak{}52,\allowbreak{}73,\allowbreak{}82,\allowbreak{}97,\allowbreak{}103$ (qui sunt non-residua numerorum $5,\allowbreak{}7$). --- Numeri autem $n,n^{\prime},n^{\prime\prime}$ etc. erunt hi: $11,\allowbreak{}29,\allowbreak{}44,\allowbreak{}71,\allowbreak{}74,\allowbreak{}86$; $22,\allowbreak{}37,\allowbreak{}43,\allowbreak{}58,\allowbreak{}67,\allowbreak{}88$; $19,\allowbreak{}31,\allowbreak{}34,\allowbreak{}61,\allowbreak{}76,\allowbreak{}94$; $17,\allowbreak{}38.47,\allowbreak{}62,\allowbreak{}68,\allowbreak{}83$. Seni primi sunt non-residua ipsius $3$, seni posteriores non-residua ipsius $5$, tum sequuntur non-residua ipsius $7$, tandem ii qui sunt non-residua omnium trium simul.

Facile ex combinationum theoria atque artt. 32, 96 deducitur, numerorum $r,r^{\prime},r^{\prime\prime}$ etc. multitudinem fore
\[
=t\left(1+\frac{l\, .\, l-1}{1\, .\, 2}+\frac{l\, .\, l-1\, .\, l-2\, .\, l-3}{1\, .\, 2\, .\, 3\, .\, 4}+ .\, .\, .\, .\, .\right)
\]
numerorum $n,n^{\prime},n^{\prime\prime}$ etc. multitudinem
\[
=t\left(l+\frac{l\, .\, l-1\, .\, l-2}{1\, .\, 2\, .\, 3}+\frac{l\, .\, l-1\, .\, .\, .\, .\, l-4}{1\, .\, 2\, .\, .\, .\, .\, 5}+ .\, .\, .\right)
\]
ubi $l$ designat multitudinem numerorum $a,b,c$ etc.;
\[
t=2^{-l}(a-1)(b-1)(c-1)\text{ etc.}
\]
et utraque series continuanda donec abrumpatur. (Dabuntur scilicet $t$ numeri qui sunt residua omnium $a,b,c$ etc., $\frac{t\, .\, l\, .\, l-1}{1\, .\, 2}$ qui sunt non-residua duorum, etc. sed demonstrationem hanc fusius explicare brevitas non permittit). Utriusque autem seriei summa\HistoricalNote{*)}{Neglecto factor\'e $t$.} est $=2^{l-1}$. Scilicet prior prodit ex hac
\[
1+(l-1)+\frac{l-1\, .\, l-2}{1\, .\, 2}+ .\, .\, .
\]
iungendo terminum secundum et tertium, quartum et quintum etc., posterior vero ex eadem iungendo terminum primum atque secundum, tertium et quartum etc. Dabuntur itaque tot formae divisorum ipsius $xx-A$, quot dantur formae non-divisorum, scilicet $\frac{1}{2}(a-1)(b-1)(c-1)$ etc.

\SourceLeaf{121}
\Article{149}

\textit{Casum secundum et tertium} hic simul contemplari possumus. Poterit scilicet $A$ semper hic poni $=(-1)Q$, aut $=(+2)Q$, aut $=(-2)Q$, designante $Q$ numerum formae $+(4n+1)$, aut $-(4n-1)$, quales in art. praec. consideravimus. Sit generaliter $A=\alpha Q$, ita ut sit $\alpha$ aut $=-1$, aut $=\pm2$. Tum erit $A$ residuum omnium numerorum, quorum residuum est aut uterque $\alpha$ et $Q$, aut neuter; non-residuum autem omnium, quorum non-residuum alteruter tantum numerorum $\alpha,Q$. Hinc formae divisorum ac non-divisorum ipsius $xx-A$ facile derivantur. Si $\alpha=-1$, distribuantur omnes numeri ipso $4A$ minores ad ipsumque primi in duas classes, in priorem ii, qui sunt in aliqua forma divisorum ipsius $xx-Q$ simulque in forma $4n+1$, iique, qui sunt in aliqua forma non-divisorum ipsius $xx-Q$ simulque in forma $4n+3$; in posteriorem reliqui. Sint priores $r,r^{\prime},r^{\prime\prime}$ etc., posteriores $n,n^{\prime},n^{\prime\prime}$ etc., eritque $A$ residuum omnium numerorum primorum in aliqua formarum $4Ak+r$, $4Ak+r^{\prime}$, $4Ak+r^{\prime\prime}$ etc. contentorum, non-residuum autem omnium primorum in aliqua formarum $4Ak+n$, $4Ak+n^{\prime}$ etc. contentorum. --- Si $\alpha=\pm2$, distribuantur omnes numeri ipso $8Q$ minores ad ipsumque primi in duas classes, in primam ii, qui continentur in aliqua forma divisorum ipsius $xx-Q$ simulque in aliqua formarum $8n+1$, $8n+7$ pro signo superiori, vel formarum $8n+1$, $8n+3$ pro inferiori, iique qui contenti sunt in aliqua forma non-divisorum ipsius $xx-Q$ simulque in aliqua harum $8n+3$, $8n+5$ pro signo superiori, vel harum $8n+5$, $8n+7$ pro inferiori, --- in secundam reliqui. Tum designatis numeris classis prioris per $r,r^{\prime},r^{\prime\prime}$ etc., numerisque classis posterioris per $n,n^{\prime},n^{\prime\prime}$ etc., $\pm2Q$ erit residuum omnium numerorum primorum in aliqua formarum $8Qk+r$, $8Qk+r^{\prime}$, $8Qk+r^{\prime\prime}$ etc. contentorum, omnium autem primorum in aliqua formarum $8Qk+n$, $8Qk+n^{\prime}$, $8Qk+n^{\prime\prime}$ etc. non-residuum. Ceterum facile demonstrari potest, etiam hic totidem formas divisorum ipsius $xx-A$ datum iri ac non-divisorum.

\textit{Ex.} Hoc modo invenitur $+10$ esse residuum omnium numerorum primorum in aliqua formarum $40k+\nobreak{}1,\allowbreak{}3,\allowbreak{}9,\allowbreak{}13,\allowbreak{}27,\allowbreak{}31,\allowbreak{}37,\allowbreak{}39$ contentorum, non-residuum vero omnium primorum, qui sub aliqua formarum $40k+\nobreak{}7,\allowbreak{}11,\allowbreak{}17,\allowbreak{}19,\allowbreak{}21,\allowbreak{}23,\allowbreak{}29,\allowbreak{}33$ continentur.
\par\endgroup

%% ---- begin sections/source/physical122_131.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{122}
\Article{150}
Formae hae plures habent proprietates satis memorabiles, quarum tamen unam tantummodo apponimus. Si $B$ est numerus compositus ad $A$ primus, inter cuius factores primos occurrunt $2m$, qui in aliqua forma non-divisorum ipsius $xx-A$ continentur, $B$ in aliqua forma divisorum ipsius $xx-A$ contentus erit; si vero multitudo factorum primorum ipsius $B$ in aliqua forma non-divisorum ipsius $xx-A$ contentorum impar est, $B$ quoque in forma non-divisorum contentus erit. Demonstrationem quae non est difficilis omittimus. Hinc vero sequitur, non modo quemvis numerum primum sed etiam quemvis compositum imparem ad $A$ primum, qui in aliqua forma non-divisorum contineatur, non-divisorem fore: necessario enim aliquis factor primus talis numeri debet esse non-divisor.

\begin{center}
\textit{De aliorum laboribus circa has investigationes.}
\end{center}

\Article{151}
Theorema fundamentale. quod sane inter elegantissima in hoc genere est referendum, in eadem forma simplici, in qua supra propositum est, a nemine hucusque fuit prolatum Quod eo magis est mirandum. quum aliae quaedam propositiones illi superstruendae, ex quibus ad illud facile reveniri potuisset, ill. Eulero iam innotuerint. Formas certas dari, in quibus omnes divisores primi numerorum formae $xx-A$ contineantur, aliasque in quibus omnes non-divisores primi numerorum eiusdem formae sint comprehensi, ita ut hae illas excludant, noverat methodumque illas formas inveniendi eruerat: sed omnes ipsius conatus ad demonstrationem perveniendi semper irriti fuerunt, veritatique illi per inductionem inventae maiorem tantummodo verisimilitudinem conciliaverunt. In aliqua quidem tractatione, \textit{Novae demonstrationes circa divisores numerorum formae $xx+nyy$}, quae in Acad. Petrop. recitata est 1775 Nov. 20, et post mortem viri summi in \textit{T.} I. \textit{Nov. Act.} huius Ac. p. 47 sqq. est conservata, voti se compotem credidisse videtur: sed hic error irrepsit, scilicet p. 65 \textit{tacite} supposuit, formas tales divisorum et non-divisorum exstare\HistoricalNote{*}{Nempe dari numeros $r,r^{\prime},r^{\prime\prime}$ etc.; $n,n^{\prime},n^{\prime\prime}$ etc. omnes diversos et $<4A$ tales ut omnes divisores primi ipsius $xx-A$ sub aliqua formarum $4Ak+r$, $4Ak+r^{\prime}$ etc. contineantur. omnesque non-divisores primi sub aliqua harum $4Ak+n$, $4Ak+n^{\prime}$ etc (designante $k$ numerum indeterminatum).}, unde non difficile erat \textit{quales} esse debeant derivare: methodus autem qua usus est ad comprobationem illius suppositionis haud
\SourceLeaf{123}
idonea videtur. In alio schediasmate, \textit{De criteriis aequationis $fxx+gyy=hzz$ utrumque resolutionem admittat necne}, Opusc. Anal. T. I. (ubi $f,g,h$ sunt dati, $x,y,z$ indeterminati) per inductionem invenit, si aequatio pro aliquo valore ipsius $h=s$ solubilis sit, eandem pro quovis alio valore ipsi $s$ secundum mod. $4fg$ congruo, siquidem sit numerus primus, solubilem fore, ex qua propositione suppositio de qua diximus haud difficile demonstrari potest. Sed etiam huius theorematis demonstratio omnes ipsius labores elusit\HistoricalNote{*)}{Uti ipse fatetur, l. c. p. 216: ,,Huius elegantissimi theorematis demonstratio adhuc desideratur, postquam a pluribus iamdudum frustra est investigata.\,\ldots\ Quocirca plurimum is praestitisse censendus erit, cui successerit demonstrationem huius theorematis invenire.`` --- Quanto ardore vir immortalis demonstrationem huius theorematis aliorumque, quae tantummodo casus speciales theor. fundam. sunt. desideraverit, videre licet ex multis aliis locis Opusc. Anall. Conf. \textit{Additamentum ad diss.} VIII, T. I. et \textit{diss.} XIII, T. II. pluresque diss. in Comment. Petrop., iam passim laudatae.}, quod non est mirandum, quia nostro iudicio a theoremate fundamentali erat proficiscendum. Ceterum veritas huius propositionis ex iis quae in Sect. sequenti docebimus sponte demanabit.

Post Eulerum, clar. Le Gendre eidem argumento operam navavit, in egregia tract. \textit{Recherches d'analyse indéterminée}, Hist. de l'Ac. des Sc. 1785 p. 465 sqq., ubi pervenit ad theorema, quod si rem ipsam spectas cum th. fund. idem est, scilicet designantibus $p,q$ duos numeros primos positivos, fore residua absolute minima potestatum $p^{\frac{q-1}{2}}$, $q^{\frac{p-1}{2}}$ sec. mod. $q,p$ resp. aut ambo $+1$, aut ambo $-1$. quando aut $p$ aut $q$ sit formae $4n+1$; quando vero tum $p$ tum $q$ sit formae $4n+3$, alterum res. min. fore $+1$, alterum $-1$, p. 516. ex quo sec. art. 106 derivatur, \textit{relationem} (in signif. art. 146 acceptam) ipsius $p$ ad $q$ ipsiusque $q$ ad $p$ \textit{eandem} esse, quando aut $p$ aut $q$ sit formae $4n+1$, \textit{oppositam}, quando tum $p$ tum $q$ sit formae $4n+3$. Propos. haec inter propp. art. 131 est contenta, sequitur etiam ex 1, 3, 9, art. 133; vicissim autem theor. fund. ex ipsa derivari potest. Clar. Le Gendre etiam demonstrationem tentavit, de qua quum perquam ingeniosa sit in Sect. seq. fusius loquemur. Sed quoniam in ea plura sine demonstratione supposuit (uti ipse fatetur p. 520 \textit{Nous avons supposé seulement} etc.), quae partim a nemine hucusque sunt demonstrata, partim nostro quidem iudicio sine theor. fund. ipso demonstrari nequeunt: via quam ingressus est, ad scopum deducere non posse videtur, nostraque demonstratio pro prima erit habenda. --- Ceterum infra \textit{duas alias demonstrationes} eiusdem gravissimi theorematis trademus, a praec. et inter se toto coelo diversas.

\SourceLeaf{124}
\begin{center}
\textit{De congruentiis secundi gradus non puris.}
\end{center}

\Article{152}
Hactenus congruentiam puram $xx\equiv A\ (\mathrm{mod.}\,m)$ tractavimus, ipsiusque resolubilitatem dignoscere docuimus. \textit{Radicum ipsarum} investigatio per art. 105 ad eum casum est reducta, ubi $m$ est aut primus aut primi potestas, posterior vero per art. 101 ad eum, ubi $m$ est primus. Pro hoc autem casu ea quae in art. 61 sqq. tradidimus una cum iis quae in Sectt. V et VIII docebimus, omnia fere complectuntur quae per methodos directas erui possunt. Sed hae ubi sunt applicabiles plerumque infinities prolixiores sunt quam indirectae quas in Sect. VI docebimus, adeoque non tam propter utilitatem suam in praxi quam propter pulcritudinem memorabiles. --- \textit{Congruentiae secundi gradus non purae} ad puras facile reduci possunt. Proposita congruentia
\[
axx+bx+c\equiv 0
\]
secundum mod. $m$ solvenda, huic aequivalebit congruentia
\[
4aaxx+4abx+4ac\equiv 0\ (\mathrm{mod.}\,4am)
\]
\textit{i. e.} quivis numerus alteri satisfaciens etiam alteri satisfaciet. Haec vero ita exhiberi potest
\[
(2ax+b)^2\equiv bb-4ac\ (\mathrm{mod.}\,4am)
\]
unde omnes valores ipsius $2ax+b$ minores quam $4am$ si qui dantur inveniri possunt. Quibus per $r,r^{\prime},r^{\prime\prime}$ etc. designatis, omnes solutiones congr. prop. deducentur ex solutionibus congruentiarum
\[
2ax\equiv r-b,\quad 2ax\equiv r^{\prime}-b\text{ etc.}\ (\mathrm{mod.}\,4am)
\]
quas in Sect. II invenire docuimus. Ceterum observamus, solutionem plerumque per varia artificia contrahi posse, \textit{ex. gr.} loco congr. prop. aliam inveniri posse
\[
a^{\prime}xx+2b^{\prime}x+c^{\prime}\equiv 0
\]
illi aequipollentem, et in qua $a^{\prime}$ ipsum $m$ metiatur; haec vero de quibus Sect. ultima conferri potest, hic explicare brevitas non permittit.

\BookRule{.35\linewidth}
\clearpage
\pdfbookmark[0]{Sectio quinta}{orig-section-five}\hypertarget{orig-section-five}{}\zlabel{orig-section-five}
\SourceLeaf{125}
\begin{center}
SECTIO QUINTA

DE

FORMIS AEQUATIONIBUSQUE INDETERMINATIS

SECUNDI GRADUS.
\end{center}
\BookRule{.35\linewidth}

\begin{center}
\textit{Disquisitionis propositum; formarum definitio et signum.}
\end{center}

\Article{153}
In hac sectione imprimis de functionibus duarum indeterminatarum $x,y$, huius formae
\[
axx+2bxy+cyy
\]
ubi $a,b,c$ sunt integri dati, tractabimus, quas \textit{formas secundi gradus} sive simpliciter \textit{formas} dicemus. Huic disquisitioni superstruetur solutio problematis famosi. invenire omnes solutiones aequationis cuiuscunque indeterminatae secundi gradus duas incognitas implicantis, sive hae incognitae valores integros sive rationales tantum nancisci debeant. Problema hoc quidem iam ab ill. La Grange in omni generalitate est solutum, multaque insuper ad naturam \textit{formarum} pertinentia tum ab hoc ipso magno geometra tum ab ill. Eulero partim primum inventa, partim, a Fermatio olim inventa, demonstrationibus munita. Sed nobis acriter formarum perquisitioni insistentibus tam multa nova se obtulerunt, ut totum argumentum ab integro resumere operae pretium duxerimus, eo magis, quod Virorum illorum inventa, multis locis sparsa, paucis innotuisse experti sumus; porro quod methodus per quam haec tractabimus nobis ad maximam partem est propria; tandem
\SourceLeaf{126}
quod nostra sine nova illorum expositione ne intelligi quidem possent. Nullum vero dubium nobis esse videtur, quin multa eaque egregia in hoc genere adhuc lateant. in quibus alii vires suas exercere possint. Ceterum quae ad veritatum insignium historiam pertinent, loco suo semper trademus.

Formam $axx+2bxy+cyy$, quando de indeterminatis $x,y$ non agitur, ita designabimus, $(a,b,c)$. Haec itaque expressio denotabit indefinite summam trium partium, producti numeri dati $a$ in quadratum indeterminatae cuiuscunque; producti duplicati numeri $b$ in hanc indeterminatam in aliam indeterminatam; producti numeri $c$ in quadratum huius secundae indeterminatae. \textit{Ex. gr.} $(1,0,2)$ exprimet summam quadrati et quadrati duplicati. Ceterum, quamvis formae $(a,b,c)$ et $(c,b,a)$ idem designent, si ad \textit{partes ipsas} tantum respicimus, tamen different si insuper ad partium \textit{ordinem} attendimus: quare sedulo eas in posterum distinguemus; quid vero inde lucremur in sequentibus sufficienter patebit.

\Needspace{8\baselineskip}
\begin{center}
\textit{Numerorum repraesentatio; determinans.}
\end{center}

\Article{154}
Numerum aliquem datum per formam datam \textit{repraesentari} dicemus, si formae indeterminatis tales valores integri tribuuntur, ut ipsius valor numero dato fiat aequalis. Hic habebimus sequens

\textsc{Theorema.} \textit{Si numerus $M$ ita per formam $(a,b,c)$ repraesentari potest, ut indeterminatarum valores, per quos hoc efficitur, inter se sint primi: erit $bb-ac$ residuum quadraticum numeri $M$.}

\textit{Dem.} Sint valores indeterminatarum $m,n$, scilicet
\[
amm+2bmn+cnn=M
\]
accipianturque numeri $\mu,\nu$ ita ut sit $\mu m+\nu n=1$ (art. 40). Tum per evolutionem facile probatur esse
\[
\begin{aligned}
&amm+2bmn+cnn)(a\nu\nu-2b\mu\nu+c\mu\mu\\
&\qquad={}(\mu(mb+nc)-\nu(ma+nb))^2-(bb-ac)(m\mu+n\nu)^2
\end{aligned}
\]
sive
\[
M(a\nu\nu-2b\mu\nu+c\mu\mu)=(\mu(mb+nc)-\nu(ma+nb))^2-(bb-ac)
\]
Quare erit
\SourceLeaf{127}\HistoricalHead{122}{L}{DE FORMIS SECUNDI GRADUS.}
\[
bb-ac\equiv(\mu(mb+nc)-\nu(ma+nb))^2\ (\mathrm{mod.}\,M)
\]
\textit{i. e.} $bb-ac$ residuum quadraticum ipsius $M$.

Numerum $bb-ac$, a cuius indole proprietates formae $(a,b,c)$ imprimis pendere in sequentibus docebimus, \textit{determinantem} huius formae vocabimus.

\begin{center}
\textit{Valores expr. $\BareRoot{(bb-ac)}(\mathit{mod.}\,M)$ ad quos repraesentatio numeri $M$ par formam $(a,b,c)$ pertinet.}
\end{center}

\Article{155}
Erit itaque
\[
\mu(mb+nc)-\nu(ma+nb)
\]
valor expressionis
\[
\BareRoot{(bb-ac)}\ (\mathrm{mod.}\,M)
\]
Constat autem, numeros $\mu,\nu$ infinitis modis ita determinari posse ut sit $\mu m+\nu n=1$, unde alii aliique valores illius expressionis prodibunt, qui quem nexum inter se habeant videamus. Sit non modo $\mu m+\nu n=1$, sed etiam $\mu^{\prime}m+\nu^{\prime}n=1$, ponaturque
\[
\mu(mb+nc)-\nu(ma+nb)=v,\quad
\mu^{\prime}(mb+nc)-\nu^{\prime}(ma+nb)=v^{\prime}
\]
Multiplicando aequationem $\mu m+\nu n=1$ per $\mu^{\prime}$, alteram $\mu^{\prime}m+\nu^{\prime}n=1$ per $\mu$, et subtrahendo fit $\mu^{\prime}-\mu=n(\mu^{\prime}\nu-\mu\nu^{\prime})$ similiterque multiplicando illam per $\nu^{\prime}$, hanc per $\nu$, fit subtrahendo $\nu^{\prime}-\nu=m(\mu\nu^{\prime}-\mu^{\prime}\nu)$. Hinc statim prodit
\[
v^{\prime}-v=(\mu^{\prime}\nu-\mu\nu^{\prime})(amm+2bmn+cnn)=(\mu^{\prime}\nu-\mu\nu^{\prime})M
\]
sive $v^{\prime}\equiv v\ (\mathrm{mod.}\,M)$. Quomodocunque igitur $\mu,\nu$ determinentur, formula $\mu(mb+nc)-\nu(ma+nb)$ valores \textit{diversos} (\textit{i. e.} incongruos) expressionis $\BareRoot{(bb-ac)}\ (\mathrm{mod.}\,M)$ dare nequit. Si itaque $v$ est valor quicunque illius formulae: repraesentationem numeri $M$ per formam $axx+2bxy+cyy$ eam ubi $x=m$, $y=n$, \textit{pertinere} dicemus \textit{ad valorem $v$ expressionis $\BareRoot{(bb-ac)}(\mathit{mod.}\,M)$}. Ceterum facile ostendi potest, si valor formulae illius aliquis sit $v$ atque $v^{\prime}\equiv v\ (\mathrm{mod.}\,M)$, loco numerorum $\mu,\nu$, qui dant $v$, alios $\mu^{\prime},\nu^{\prime}$ accipi posse, qui dent $v^{\prime}$. Scilicet faciendo
\[
\mu^{\prime}=\mu+\frac{n(v^{\prime}-v)}{M},\quad
\nu^{\prime}=\nu-\frac{m(v^{\prime}-v)}{M}
\]
fiet
\[
\mu^{\prime}m+\nu^{\prime}n=\mu m+\nu n=1
\]
\SourceLeaf{128}
valor autem formulae ex $\mu^{\prime},\nu^{\prime}$ prodiens superabit valorem ex $\mu,\nu$ prodeuntem quantitate $(\mu^{\prime}\nu-\mu\nu^{\prime})M$, quae fit $=(\mu m+\nu n)(v^{\prime}-v)=v^{\prime}-v$, sive valor ille erit $=v^{\prime}$.

\Article{156}
Si duae repraesentationes eiusdem numeri $M$ per eandem formam $(a,b,c)$ habentur, in quibus indeterminatae valores inter se primos habent: hae vel ad eundem valorem expr. $\surd(bb-ac)\ (\mathrm{mod.}\,M)$ pertinere possunt vel ad diversos. Sit
\[
M=amm+2bmn+cnn=am^{\prime}m^{\prime}+2bm^{\prime}n^{\prime}+cn^{\prime}n^{\prime}
\]
atque
\[
\mu m+\nu n=1,\quad \mu^{\prime}m^{\prime}+\nu^{\prime}n^{\prime}=1
\]
patetque si fuerit
\[
\mu(mb+nc)-\nu(ma+nb)\equiv\mu^{\prime}(m^{\prime}b+n^{\prime}c)-\nu^{\prime}(m^{\prime}a+n^{\prime}b)\ (\mathrm{mod.}\,M)
\]
congruentiam semper manere, quicunque alii valores idonei pro $\mu,\nu$; $\mu^{\prime},\nu^{\prime}$ accipiantur, in quo casu utramque repraesentationem ad \textit{eundem} valorem expr. $\surd(bb-ac)\ (\mathrm{mod.}\,M)$ pertinere dicemus; si vero congruentia pro ullis valoribus ipsorum $\mu,\nu$; $\mu^{\prime},\nu^{\prime}$ locum non habet, pro nullis locum habebit, repraesentationesque ad valores \textit{diversos} pertinebunt. Si vero
\[
\mu(mb+nc)-\nu(ma+nb)\equiv-(\mu^{\prime}(m^{\prime}b+n^{\prime}c)-\nu^{\prime}(m^{\prime}a+n^{\prime}b))
\]
repraesentationes ad valores \textit{oppositos} expr. $\surd(bb-ac)$ pertinere dicentur. Omnibus hisce denominationibus etiam utemur, quando de pluribus repraesentationibus eiusdem numeri per formas \textit{diversas}, sed quae eundem determinantem habent, agitur.

\textit{Ex.} Sit forma proposita haec $(3,7,-8)$ cuius determinans $=73$. Per hanc formam habentur repraesentationes numeri $57$ hae
\[
3\mathbin{.}13^2+14\mathbin{.}13\mathbin{.}25-8\mathbin{.}25^2;\quad
3\mathbin{.}5^2+14\mathbin{.}5\mathbin{.}9-8\mathbin{.}9^2
\]
Pro prima poni potest $\mu=2$, $\nu=-1$, unde prodit valor expr. $\surd73\ (\mathrm{mod.}\,57)$ ad quam repr. pertinet
\[
{}=2(13\mathbin{.}7-25\mathbin{.}8)+(13\mathbin{.}3+25\mathbin{.}7)=-4
\]
\SourceLeaf{129}
Simili modo repraesentatio secunda pertinere invenitur, faciendo $\mu=2$, $\nu=-1$, ad valorem $+4$. Quare ambae repraesentationes ad valores oppositos pertinent.

Antequam ulterius progredimur, observamus, formas quarum determinans $=0$ ab investigationibus sequentibus prorsus exclusas esse, quippe quae theorematum concinnitatem tantummodo turbarent, adeoque tractationem peculiarem postulent.

\begin{center}
\textit{Forma aliam implicans, sive sub alia contenta; transformatio, propria et impropria.}
\end{center}

\Article{157}
Si forma $F$, cuius indeterminatae sunt $x,y$, in aliam $F^{\prime}$, cuius indeterminatae sunt $x^{\prime},y^{\prime}$, per substitutiones tales
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
transmutari potest, ita ut $\alpha,\beta,\gamma,\delta$ sint integri: priorem \textit{implicare} posteriorem, sive posteriorem \textit{sub priori contentam esse} dicemus. Sit forma $F$ haec
\[
axx+2bxy+cyy
\]
forma $F^{\prime}$ vero haec
\[
a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}
\]
habebunturque sequentes tres aequationes:
\[
\begin{aligned}
a^{\prime}&=a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma\\
b^{\prime}&=a\alpha\beta+b(\alpha\delta+\beta\gamma)+c\gamma\delta\\
c^{\prime}&=a\beta\beta+2b\beta\delta+c\delta\delta
\end{aligned}
\]
Multiplicando aequationem secundam per se ipsam, primam per tertiam, et subtrahendo fit deletis partibus se destruentibus
\[
b^{\prime}b^{\prime}-a^{\prime}c^{\prime}=(bb-ac)(\alpha\delta-\beta\gamma)^2
\]
Unde sequitur determinantem formae $F^{\prime}$ per determinantem formae $F$ divisibilem et quotientem esse quadratum; manifesto igitur hi determinantes \textit{eadem signa} habebunt. Quodsi itaque insuper forma $F^{\prime}$ per similem substitutionem in formam $F$ transmutari potest, \textit{i. e.} si tum $F^{\prime}$ sub $F$, tum $F$ sub $F^{\prime}$ contenta est,
\SourceLeaf{130}
formarum determinantes erunt aequales\HistoricalNote{*)}{Manifestum est ex analysi praecedente hanc propositionem etiam ad formas quarum determinans $=0$, patere. Sed aequatio $(\alpha\delta-\beta\gamma)^2=1$ ad hunc casum non est extendenda.} atque $(\alpha\delta-\beta\gamma)^2=1$. In hoc casu formas \textit{aequivalentes} dicemus. Quare ad formarum aequivalentiam aequalitas determinantium est conditio necessaria. licet illa ex hac sola minime sequatur. --- Substitutionem $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$ vocabimus \textit{transformationem propriam}, si $\alpha\delta-\beta\gamma$ est numerus positivus, \textit{impropriam}, si $\alpha\delta-\beta\gamma$ est negativus; formam $F^{\prime}$ \textit{proprie} aut \textit{improprie} sub forma $F$ contentam esse dicemus, si $F$ per transformationem propriam aut impropriam in formam $F^{\prime}$ transmutari potest. Si itaque formae $F,F^{\prime}$ sunt aequivalentes, erit $(\alpha\delta-\beta\gamma)^2=1$, adeoque si transformatio est propria, $\alpha\delta-\beta\gamma=+1$, si est impropria, $=-1$. --- Si plures transformationes simul sunt propriae, aut simul impropriae, \textit{similes} eas dicemus; propriam contra et impropriam \textit{dissimiles}.

\begin{center}
\textit{Aequivalentia, propria et impropria.}
\end{center}

\Article{158}
\textit{Si formarum $F,F^{\prime}$ determinantes sunt aequales atque $F^{\prime}$ sub $F$ contenta: etiam $F$ sub $F^{\prime}$ contenta erit et quidem proprie vel improprie prout $F^{\prime}$ sub $F$ proprie vel improprie continetur.} Transeat $F$ in $F^{\prime}$ ponendo
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
transibitque $F^{\prime}$ in $F$ ponendo
\[
x^{\prime}=\delta x-\beta y,\quad y^{\prime}=-\gamma x+\alpha y
\]
Patet enim per hanc substitutionem ex $F^{\prime}$ fieri idem, quod fiat ex $F$ ponendo
\[
x=\alpha(\delta x-\beta y)+\beta(-\gamma x+\alpha y),\quad
y=\gamma(\delta x-\beta y)+\delta(-\gamma x+\alpha y)
\]
sive
\[
x=(\alpha\delta-\beta\gamma)x,\quad y=(\alpha\delta-\beta\gamma)y
\]
Hinc vero manifesto ex $F$ fit $(\alpha\delta-\beta\gamma)^2F$ \textit{i. e.} rursus $F$ (art. praec.). Perspicuum autem est, transformationem posteriorem esse propriam vel impropriam, prout prior sit propria vel impropria.

Si tum $F^{\prime}$ sub $F$, tum $F$ sub $F^{\prime}$ \textit{proprie} continentur, formas \textit{proprie aequi\SourceLeaf{131}valentes}, si illae sub invicem improprie, vocabimus \textit{improprie aequivalentes}. --- Ceterum usus harum distinctionum mox innotescet.

\textit{Exempl.} Forma $2xx-8xy+3yy$ per substitutiones $x=2x^{\prime}+y^{\prime}$, $y=3x^{\prime}+2y^{\prime}$ transit in formam $-13x^{\prime}x^{\prime}-12x^{\prime}y^{\prime}-2y^{\prime}y^{\prime}$, haec vero in illam factis $x^{\prime}=2x-y$, $y^{\prime}=-3x+2y$. Quare formae $(2,-4,3)$, $(-13,-6,-2)$ erunt \textit{proprie aequivalentes}.

Problemata quae tractare iam aggrediemur sunt haec: I. Propositis duabus formis quibuscunque eundem determinantem habentibus. investigare utrum sint aequivalentes necne, utrum proprie aut improprie aut utroque modo, nam etiam hoc fieri potest. Quando vero determinantes inaequales habent, annon saltem altera alteram implicet, proprie vel improprie vel utroque modo. Denique invenire omnes transformationes alterius in alteram, tam proprias quam improprias. II. Proposita forma quacunque, invenire utrum numerus datus per eam repraesentari possit omnesque repraesentationes assignare. Sed quoniam formae determinantis negativi hic aliam methodum requirunt quam formae determinantis positivi, primo trademus ea quae utrisque sunt communia, tum vero formas cuiusvis generis seorsim considerabimus.

\begin{center}
\textit{Formae oppositae.}
\end{center}

\Article{159}
\textit{Si forma $F$ formam $F^{\prime}$ implicat, haec vero formam $F^{\prime\prime}$, forma $F$ etiam formam $F^{\prime\prime}$ implicabit.}

Sint indeterminatae formarum $F,F^{\prime},F^{\prime\prime}$ respective $x,y$; $x^{\prime},y^{\prime}$; $x^{\prime\prime},y^{\prime\prime}$ transeatque $F$ in $F^{\prime}$ ponendo
\[
x=\alpha x^{\prime}+\beta y^{\prime}.\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
$F^{\prime}$ in $F^{\prime\prime}$ ponendo
\[
x^{\prime}=\alpha^{\prime}x^{\prime\prime}+\beta^{\prime}y^{\prime\prime},\quad y^{\prime}=\gamma^{\prime}x^{\prime\prime}+\delta^{\prime}y^{\prime\prime}
\]
patetque, $F$ in $F^{\prime\prime}$ transmutatum iri ponendo
\[
x=\alpha(\alpha^{\prime}x^{\prime\prime}+\beta^{\prime}y^{\prime\prime})+\beta(\gamma^{\prime}x^{\prime\prime}+\delta^{\prime}y^{\prime\prime}),\quad
y=\gamma(\alpha^{\prime}x^{\prime\prime}+\beta^{\prime}y^{\prime\prime})+\delta(\gamma^{\prime}x^{\prime\prime}+\delta^{\prime}y^{\prime\prime})
\]
sive
\[
x=(\alpha\alpha^{\prime}+\beta\gamma^{\prime})x^{\prime\prime}+(\alpha\beta^{\prime}+\beta\delta^{\prime})y^{\prime\prime},\quad
y=(\gamma\alpha^{\prime}+\delta\gamma^{\prime})x^{\prime\prime}+(\gamma\beta^{\prime}+\delta\delta^{\prime})y^{\prime\prime}
\]
Quare $F$ ipsam $F^{\prime\prime}$ implicabit.

%% ---- begin sections/source/physical132_141.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{132}
Quia
\[
(\alpha\alpha^{\prime}+\beta\gamma^{\prime})(\gamma\beta^{\prime}+\delta\delta^{\prime})
 -(\alpha\beta^{\prime}+\beta\delta^{\prime})(\gamma\alpha^{\prime}+\delta\gamma^{\prime})
 =(\alpha\delta-\beta\gamma)(\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime})
\]
adeoque positivus, si tum \(\alpha\delta-\beta\gamma\) tum \(\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}\) positivus aut uterque negativus, negativus vero si alter horum numerorum positivus alter negativus: forma \(F\) formam \(F^{\prime\prime}\) \textit{proprie} implicabit, si \(F\) ipsam \(F^{\prime}\) et \(F^{\prime}\) ipsam \(F^{\prime\prime}\) eodem modo implicant, \textit{improprie} si diverso.

Hinc sequitur, si quotcunque formae habeantur \(F,F^{\prime},F^{\prime\prime},F^{\prime\prime\prime}\) etc., quarum quaevis sequentem implicet, primam implicaturam esse ultimam, et quidem \textit{proprie}, si multitudo formarum, quae sequentem suam improprie implicant, fuerit par, \textit{improprie} si multitudo haec impar.

\textit{Si forma \(F\) formae \(F^{\prime}\) est aequivalens, formaque \(F^{\prime}\) formae \(F^{\prime\prime}\): forma \(F\) formae \(F^{\prime\prime}\) aequivalens erit, et quidem proprie, si forma \(F\) formae \(F^{\prime}\) eodem modo aequivalet ut forma \(F^{\prime}\) formae \(F^{\prime\prime}\), improprie, si diverso.}

Quia enim formae \(F,F^{\prime}\), his \(F^{\prime},F^{\prime\prime}\), respective sunt aequivalentes, tum illae has resp. implicabunt, adeoque \(F\) ipsam \(F^{\prime\prime}\), tum hae illas. Quare \(F,F^{\prime\prime}\) aequivalentes erunt. Ex praec. vero sequitur, \(F\) ipsam \(F^{\prime\prime}\) proprie vel improprie implicare, prout \(F\) ipsi \(F^{\prime}\) et \(F^{\prime}\) ipsi \(F^{\prime\prime}\) eodem modo vel diverso sint aequivalentes, ut et \(F^{\prime\prime}\) ipsam \(F\): quare in priori casu \(F,F^{\prime\prime}\) proprie, in posteriori improprie aequivalentes erunt.

\textit{Formae \((a,-b,c)\), \((c,b,a)\), \((c,-b,a)\) formae \((a,b,c)\) aequivalent, et quidem duae priores improprie, ultima proprie.}

Nam \(axx+2bxy+cyy\) transit in \(ax^{\prime}x^{\prime}-2bx^{\prime}y^{\prime}+cy^{\prime}y^{\prime}\), ponendo \(x=x^{\prime}+0.y^{\prime}\), \(y=0.x^{\prime}-y^{\prime}\), quae transformatio est impropria propter \(1\times-1-0.0=-1\); in formam \(cx^{\prime}x^{\prime}+2bx^{\prime}y^{\prime}+ay^{\prime}y^{\prime}\) vero per transformationem impropriam \(x=0.x^{\prime}+y^{\prime}\), \(y=x^{\prime}+0.y^{\prime}\); et in formam \(cx^{\prime}x^{\prime}-2bx^{\prime}y^{\prime}+ay^{\prime}y^{\prime}\) per propriam \(x=0.x^{\prime}-y^{\prime}\), \(y=x^{\prime}+0.y^{\prime}\).

Hinc manifestum est, quamvis formam, formae \((a,b,c)\) aequivalentem, vel ipsi, vel formae \((a,-b,c)\) \textit{proprie} aequivalere; similiterque, si quae forma formam \((a,b,c)\) implicet aut sub ipsa contineatur, eam vel formam \((a,b,c)\) vel formam \((a,-b,c)\) \textit{proprie} implicare, aut sub alterutra \textit{proprie} contineri. Formas \((a,b,c)\), \((a,-b,c)\) \textit{oppositas} vocabimus.

\SourceLeaf{133}
\begin{center}
\textit{Formae contiguae.}
\end{center}
\Article{160}
Si formae \((a,b,c)\), \((a^{\prime},b^{\prime},c^{\prime})\) eundem determinantem habent, insuperque est \(c=a^{\prime}\) et \(b\equiv-b^{\prime}\; (\mathrm{mod.}\,c)\), sive \(b+b^{\prime}\equiv0\; (\mathrm{mod.}\,c)\), formas has \textit{contiguas} dicemus, et quidem, quando determinatione accuratiori opus est, priorem posteriori \textit{a parte prima}, posteriorem priori \textit{a parte ultima} contiguam dicemus.

Ita \textit{ex. gr.} forma \((7,3,2)\) formae \((3,4,7)\) a parte ultima contigua, forma \((3.1.3)\) oppositae suae \((3,-1,3)\) ab utraque parte.

\textit{Formae contiguae semper sunt proprie aequivalentes.} Nam forma \(axx+2bxy+cyy\) transit in formam contiguam \(cx^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}\) per substitutionem \(x=-y^{\prime}\), \(y=x^{\prime}+\frac{b+b^{\prime}}{c}y^{\prime}\) (quae est propria ob \(0\times\frac{b+b^{\prime}}{c}-1\times-1=1\)), uti per evolutionem adiumento aequationis \(bb-ac=b^{\prime}b^{\prime}-cc^{\prime}\) facile probatur; \(\frac{b+b^{\prime}}{c}\) vero per hyp. est integer. --- Ceterum hae definitiones et conclusiones locum non habent. si \(c=a^{\prime}=0\). Hic vero casus occurrere nequit, nisi in formis quarum determinans est numerus quadratus.

Formae \((a,b,c)\), \((a^{\prime},b^{\prime},c^{\prime})\) proprie aequivalentes sunt, si \(a=a^{\prime}.\ b\equiv b^{\prime}\; (\mathrm{mod.}\,a)\). Forma enim \((a,b,c)\) formae \((c,-b,a)\) proprie aequivalet (art. praec.), haec vero formae \((a^{\prime},b^{\prime},c^{\prime})\) a parte prima contigua erit.

\begin{center}
\textit{Divisores communes co\"efficientium formarum.}
\end{center}
\Article{161}
\textit{Si forma \((a,b,c)\) formam \((a^{\prime},b^{\prime},c^{\prime})\) implicat, quivis divisor communis numerorum \(a,b,c\) etiam numeros \(a^{\prime},b^{\prime},c^{\prime}\) metietur, et quivis divisor communis numerorum \(a,2b,c\) ipsos \(a^{\prime},2b^{\prime},c^{\prime}\).}

Si enim forma \(axx+2bxy+cyy\) per substitutiones \(x=\alpha x^{\prime}+\beta y^{\prime}\), \(y=\gamma x^{\prime}+\delta y^{\prime}\) in formam \(a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}\) transit: habebuntur hae aequationes
\[
\begin{aligned}
a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma&=a^{\prime}\\
a\alpha\beta+b(\alpha\delta+\beta\gamma)+c\gamma\delta&=b^{\prime}\\
a\beta\beta+2b\beta\delta+c\delta\delta&=c^{\prime}
\end{aligned}
\]
unde propositio statim sequitur (pro parte secunda propos. loco aequationis secundae hanc adhibendo \(2a\alpha\beta+2b(\alpha\delta+\beta\gamma)+2c\gamma\delta=2b^{\prime}\)).

\SourceLeaf{134}
Hinc sequitur maximum divisorem communem numerorum \(a,b(2b),c\) simul metiri divisorem communem maximum numerorum \(a^{\prime},b^{\prime}(2b^{\prime}),c^{\prime}\). Quodsi igitur insuper forma \((a^{\prime},b^{\prime},c^{\prime})\) formam \((a,b,c)\) implicat, \textit{i. e.} formae sunt aequivalentes, divisor communis maximus numerorum \(a,b(2b),c\), divisori communi maximo numerorum \(a^{\prime},b^{\prime}(2b^{\prime}),c^{\prime}\) aequalis erit, quoniam tum ille hunc metiri debet, tum hic illum. Si itaque in hoc casu \(a,b(2b),c\) divisorem communem non habent, \textit{i. e.} si maximus \(=1\), etiam \(a^{\prime},b^{\prime}(2b^{\prime}),c^{\prime}\) divisorem communem non habebunt.

\Needspace{18\baselineskip}
\begin{center}
\textit{Nexus omnium transformationum similium formae datae in formam datam.}
\end{center}
\Article{162}
\textsc{Problema.} \textit{Si forma}
\[
AXX+2BXY+CYY\quad\mathinner{.\,.\,.}\quad F
\]
\textit{formam}
\[
axx+2bxy+cyy\quad\mathinner{.\,.\,.\,.\,.}\quad f
\]
\textit{implicat, atque transformatio aliqua illius in hanc est data: ex hac omnes reliquas transformationes ipsi similes deducere.}

\textit{Solutio.} Sit transformatio data haec \(X=\alpha x+\beta y\), \(Y=\gamma x+\delta y\), ponamusque primo aliam huic similem datam esse \(X=\alpha^{\prime}x+\beta^{\prime}y\), \(Y=\gamma^{\prime}x+\delta^{\prime}y\), ut quid inde sequatur investigemus. Tum positis determinantibus formarum \(F,f,\ =D,d\), atque \(\alpha\delta-\beta\gamma=e\), \(\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}=e^{\prime}\), erit (art. 157), \(d=Dee=De^{\prime}e^{\prime}\), et quum ex hyp. \(e,e^{\prime}\) eadem signa habeant, \(e=e^{\prime}\). Habebuntur autem sequentes sex aequationes:
\[
\begin{aligned}
A\alpha\alpha+2B\alpha\gamma+C\gamma\gamma&=a&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[1]\\
A\alpha^{\prime}\alpha^{\prime}+2B\alpha^{\prime}\gamma^{\prime}+C\gamma^{\prime}\gamma^{\prime}&=a&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[2]\\
A\alpha\beta+B(\alpha\delta+\beta\gamma)+C\gamma\delta&=b&\quad\mathinner{.\,.\,.\,.\,.\,.}\quad&[3]\\
A\alpha^{\prime}\beta^{\prime}+B(\alpha^{\prime}\delta^{\prime}+\beta^{\prime}\gamma^{\prime})+C\gamma^{\prime}\delta^{\prime}&=b&\quad\mathinner{.\,.\,.\,.\,.\,.}\quad&[4]\\
A\beta\beta+2B\beta\delta+C\delta\delta&=c&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[5]\\
A\beta^{\prime}\beta^{\prime}+2B\beta^{\prime}\delta^{\prime}+C\delta^{\prime}\delta^{\prime}&=c&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[6]
\end{aligned}
\]
Si brevitatis gratia numeros
\[
\begin{gathered}
A\alpha\alpha^{\prime}+B(\alpha\gamma^{\prime}+\gamma\alpha^{\prime})+C\gamma\gamma^{\prime}\\
A(\alpha\beta^{\prime}+\beta\alpha^{\prime})+B(\alpha\delta^{\prime}+\beta\gamma^{\prime}+\gamma\beta^{\prime}+\delta\alpha^{\prime})+C(\gamma\delta^{\prime}+\delta\gamma^{\prime})\\
A\beta\beta^{\prime}+B(\beta\delta^{\prime}+\delta\beta^{\prime})+C\delta\delta^{\prime}
\end{gathered}
\]
\SourceLeaf{135}
per \(a^{\prime},2b^{\prime},c^{\prime}\) designamus, ex aequ. praec. sequentes novas deducemus\HistoricalNote{*)}{Origo harum aequationum haec est: \(7\) fit ex \(1.2\) (\textit{i. e.} si aequatio (1) in aequationem (2) multiplicatur, sive potius, si illius pars prior in partem priorem huius multiplicatur, illiusque pars posterior in posteriorem huius, productaque aequalia ponuntur); \(8\) ex \(1.4+2.3\); sequens quae non est numerata ex \(1.6+2.5+3.4+3.4\); sequens non numerata ex \(3.4\); \(11\) ex \(3.6+4.5\); \(12\) ex \(5.6\). Simili designatione etiam in sequentibus semper utemur. Evolutionem vero lectoribus relinquere debemus.}:
\[
\begin{aligned}
a^{\prime}a^{\prime}-D(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})^2&=aa&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad&[7]\\
2a^{\prime}b^{\prime}-D(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})&=2ab&\quad\mathinner{.\,.}\quad&[8]\\
4b^{\prime}b^{\prime}-D\bigl((\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})^2+2ee^{\prime}\bigr)&=2bb+2ac
\end{aligned}
\]
unde fit, addendo \(2Dee^{\prime}=2d=2bb-2ac\),
\[
\begin{aligned}
4b^{\prime}b^{\prime}-D(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})^2&=4bb&\quad\mathinner{.\,.\,.\,.\,.}\quad&[9]\\
a^{\prime}c^{\prime}-D(\alpha\delta^{\prime}-\gamma\beta^{\prime})(\beta\gamma^{\prime}-\delta\alpha^{\prime})&=bb
\end{aligned}
\]
unde subtrahendo \(D(\alpha\delta-\beta\gamma)(\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime})=bb-ac\) fit
\[
\begin{aligned}
a^{\prime}c^{\prime}-D(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})(\beta\delta^{\prime}-\delta\beta^{\prime})&=ac&\quad\mathinner{.\,.\,.\,.\,.\,.}\quad&[10]\\
2b^{\prime}c^{\prime}-D(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})(\beta\delta^{\prime}-\delta\beta^{\prime})&=2bc&\quad\mathinner{.\,.}\quad&[11]\\
c^{\prime}c^{\prime}-D(\beta\delta^{\prime}-\delta\beta^{\prime})^2&=cc&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad&[12]
\end{aligned}
\]
Ponamus iam, divisorem communem maximum numerorum \(a,2b,c\) esse \(m\) numerosque \(\mathfrak{A},\mathfrak{B},\mathfrak{C}\) ita determinatos, ut fiat
\[
\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c=m
\]
(art. 40); multiplicentur aequationes \(7,8,9,10,11,12\) resp. per \(\mathfrak{A}\mathfrak{A},\allowbreak 2\mathfrak{A}\mathfrak{B},\allowbreak \mathfrak{B}\mathfrak{B},\allowbreak 2\mathfrak{A}\mathfrak{C},\allowbreak 2\mathfrak{B}\mathfrak{C},\allowbreak \mathfrak{C}\mathfrak{C}\) summenturque producta. Quodsi iam brevitatis caussa ponimus
\[
\begin{aligned}
\mathfrak{A}a^{\prime}+2\mathfrak{B}b^{\prime}+\mathfrak{C}c^{\prime}&=T&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad&[13]\\
\mathfrak{A}(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})&+\mathfrak{B}(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})&&\\
{}+\mathfrak{C}(\beta\delta^{\prime}-\delta\beta^{\prime})&=U&\quad\mathinner{.\,.}\quad&[14]
\end{aligned}
\]
ubi \(T,U\) manifesto erunt integri, prodibit
\[
TT-DUU=mm
\]
Deducti itaque sumus ad hanc conclusionem elegantem, \textit{ex binis quibuscunque transformationibus similibus formae \(F\) in \(f\) sequi solutionem aequationis indeterminatae \(tt-Duu=mm\), in integris}, scilicet \(t=T,\ u=U\). Ceterum quum in
\SourceLeaf{136}
ratiociniis nostris non supposuerimus, transformationes esse \textit{diversas}: \textit{una} adeo transformatio bis considerata solutionem praebere debet. Tum vero fit propter \(\alpha^{\prime}=\alpha,\ \beta^{\prime}=\beta\) etc. \(a^{\prime}=a,\ b^{\prime}=b,\ c^{\prime}=c\), adeoque \(T=m,\ U=0\), quae solutio per se est obvia.

Iam primam transformationem solutionemque aequationis indeterminatae tamquam cognitas consideremus, et quomodo hinc altera transformatio deduci possit, sive quomodo \(\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}\), ab his \(\alpha,\beta,\gamma,\delta,\ T,U\) pendeant, investigemus. Ad hunc finem multiplicamus primo aequationem \([1]\) per \(\delta\alpha^{\prime}-\beta\gamma^{\prime}\), \([2]\) per \(\alpha\delta^{\prime}-\gamma\beta^{\prime}\), \([3]\) per \(\alpha\gamma^{\prime}-\gamma\alpha^{\prime}\), \([4]\) per \(\gamma\alpha^{\prime}-\alpha\gamma^{\prime}\), addimusque producta, unde prodibit
\[
(e+e^{\prime})a^{\prime}=(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})a\quad\mathinner{.\,.\,.\,.\,.\,.}\quad[15]
\]
Simili modo fit ex
\[
(\delta\beta^{\prime}-\beta\delta^{\prime})([1]-[2])+(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})([3]+[4])+(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})([5]-[6])
\]
\[
2(e+e^{\prime})b^{\prime}=2(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})b\quad\mathinner{.\,.\,.\,.\,.}\quad[16]
\]
Denique ex \((\delta\beta^{\prime}-\beta\delta^{\prime})([3]-[4])+(\alpha\delta^{\prime}-\gamma\beta^{\prime})[5]+(\delta\alpha^{\prime}-\beta\gamma^{\prime})[6]\) prodit:
\[
(e+e^{\prime})c^{\prime}=(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})c\quad\mathinner{.\,.\,.\,.\,.\,.}\quad[17]
\]
Substituendo hos valores \((15,16,17)\) in \(13\) fit
\[
(e+e^{\prime})T=(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})(\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c)
\]
sive
\[
2eT=(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})m\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad[18]
\]
unde \(T\) multo facilius deduci potest, quam ex \([13]\). --- Combinando hanc aequationem cum \(15,16,17\) obtinetur \(ma^{\prime}=Ta,\ 2mb^{\prime}=2Tb,\ mc^{\prime}=Tc\). Quos valores ipsorum \(a^{\prime},2b^{\prime},c^{\prime}\) in aequ. \(7\text{---}12\) substituendo et loco ipsius \(TT\) scribendo \(mm+DUU\), transeunt illae post mutationes debitas in has
\[
\begin{aligned}
(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})^2mm&=aaUU\\
(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})mm&=2abUU
\end{aligned}
\]
\SourceLeaf{137}
\[
\begin{aligned}
(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})^2mm&=4bbUU\\
(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})(\beta\delta^{\prime}-\delta\beta^{\prime})mm&=acUU\\
(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})(\beta\delta^{\prime}-\delta\beta^{\prime})mm&=2bcUU\\
(\beta\delta^{\prime}-\delta\beta^{\prime})^2mm&=ccUU
\end{aligned}
\]
Hinc adiumento aequationis \([14]\) et huius \(\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c=m\), facile deducitur (multiplicando primam, secundam, quartam; secundam, tertiam, quintam; quartam, quintam, sextam, resp. per \(\mathfrak{A},\mathfrak{B},\mathfrak{C}\) addendoque producta):
\[
\begin{aligned}
(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})Umm&=maUU\\
(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})Umm&=2mbUU\\
(\beta\delta^{\prime}-\delta\beta^{\prime})Umm&=mcUU
\end{aligned}
\]
atque hinc, dividendo per \(mU\)\HistoricalNote{*)}{Hoc non liceret, si esset \(U=0\): tunc vero aequationum \(19,20,21\) veritas statim ex prima, tertia et sexta praecedentium sequeretur.}
\[
\begin{aligned}
aU&=(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})m&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.}\quad&[19]\\
2bU&=(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})m&\quad\mathinner{.\,.\,.\,.\,.}\quad&[20]\\
cU&=(\beta\delta^{\prime}-\delta\beta^{\prime})m&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.}\quad&[21]
\end{aligned}
\]
ex quarum aequationum aliqua \(U\) multo facilius quam ex \([14]\) deduci potest. --- Simul hinc colligitur, quomodocunque \(\mathfrak{A},\mathfrak{B},\mathfrak{C}\) determinentur (quod infinitis modis diversis fieri potest), tum \(T\) tum \(U\) eundem valorem adipisci.

Iam si aequatio \(18\) multiplicatur per \(\alpha\), \(19\) per \(2\beta\), \(20\) per \(-\alpha\), fit per additionem
\[
2\alpha eT+2(\beta a-\alpha b)U=2(\alpha\delta-\beta\gamma)\alpha^{\prime}m=2e\alpha^{\prime}m
\]
Simili modo fit ex \(\beta[18]+\beta[20]-2\alpha[21]\)
\[
2\beta eT+2(\beta b-\alpha c)U=2(\alpha\delta-\beta\gamma)\beta^{\prime}m=2e\beta^{\prime}m
\]
Porro ex \(\gamma[18]+2\delta[19]-\gamma[20]\) fit
\[
2\gamma eT+2(\delta a-\gamma b)U=2(\alpha\delta-\beta\gamma)\gamma^{\prime}m=2e\gamma^{\prime}m
\]
Tandem ex \(\delta[18]+\delta[20]-2\gamma[21]\) prodit
\[
2\delta eT+2(\delta b-\gamma c)U=2(\alpha\delta-\beta\gamma)\delta^{\prime}m=2e\delta^{\prime}m
\]

\SourceLeaf{138}
In quibus formulis, si pro \(a,b,c\) valores ex \(1,3,5\) substituantur, fit
\[
\begin{aligned}
\alpha^{\prime}m&=\alpha T-(\alpha B+\gamma C)U\\
\beta^{\prime}m&=\beta T-(\beta B+\delta C)U\\
\gamma^{\prime}m&=\gamma T+(\alpha A+\gamma B)U\\
\delta^{\prime}m&=\delta T+(\beta A+\delta B)U\text{\textsuperscript{*)}}
\end{aligned}
\]
\HistoricalDisplayNote{*)}{Hinc facile deducitur
\[
\begin{aligned}
AeU&=(\delta\gamma^{\prime}-\gamma\delta^{\prime})m\\
2BeU&=(\alpha\delta^{\prime}-\delta\alpha^{\prime}+\gamma\beta^{\prime}-\beta\gamma^{\prime})m\\
CeU&=(\beta\alpha^{\prime}-\alpha\beta^{\prime})m
\end{aligned}
\]}

Ex analysi praec. sequitur, nullam transformationem formae \(F\) in \(f\) propositae similem dari, quae non sit contenta sub formula
\[
\begin{aligned}
X&=\tfrac{1}{m}(\alpha t-(\alpha B+\gamma C)u)x+\tfrac{1}{m}(\beta t-(\beta B+\delta C)u)y\\
Y&=\tfrac{1}{m}(\gamma t+(\alpha A+\gamma B)u)x+\tfrac{1}{m}(\delta t+(\beta A+\delta B)u)y\quad\mathinner{.\,.\,.}\quad(\mathrm{I})
\end{aligned}
\]
designantibus \(t,u\) indefinite omnes numeros integros aequationi \(tt-Duu=mm\) satisfacientes. Hinc vero concludere nondum possumus, omnes valores ipsorum \(t,u\), aequationi illi satisfacientes, in formula \((\mathrm{I})\) substitutos, transformationes idoneas praebere. At

1. Formam \(F\) per substitutionem, e quibusvis ipsorum \(t,u\) valoribus ortam, semper in formam \(f\) transmutari, per evolutionem confirmari facile potest adiumento aequationum \(1,3,5\) et huius \(tt-Duu=mm\). Calculum prolixiorem quam difficiliorem brevitatis gratia supprimimus.

2. Quaevis transformatio ex formula deducta propositae erit similis. Namque
\[
\begin{aligned}
&\tfrac{1}{m}(\alpha t-(\alpha B+\gamma C)u)\times\tfrac{1}{m}(\delta t+(\beta A+\delta B)u)\\
&\quad-\tfrac{1}{m}(\beta t-(\beta B+\delta C)u)\times\tfrac{1}{m}(\gamma t+(\alpha A+\gamma B)u)\\
&\qquad=\tfrac{1}{mm}(\alpha\delta-\beta\gamma)(tt-Duu)=\alpha\delta-\beta\gamma
\end{aligned}
\]
3. Si formae \(F,f\) determinantes inaequales habent, fieri potest, ut formula \((\mathrm{I})\) pro quibusdam valoribus ipsorum \(t,u\) praebeat substitutiones, quae \textit{fractiones} implicent. adeoque reiici debeant. Omnes vero reliquae erunt transformationes idoneae, aliaeque praeter ipsas non dabuntur.

4. Si vero formae \(F,f\) eundem determinantem habent adeoque sunt \textit{aequivalentes}, formula \((\mathrm{I})\) nullas transformationes quae fractiones implicent praebe\SourceLeaf{139}bit, adeoque in hoc casu solutionem completam problematis exhibebit. Illud vero ita demonstramus.

Ex theoremate art. praec. sequitur in hocce casu, \(m\) simul fore divisorem communem numerorum \(A,2B,C\). Quoniam \(tt-Duu=mm\), fit \(tt-BBuu=mm-ACuu\), quare \(tt-BBuu\) per \(mm\) divisibilis erit: hinc etiam a potiori \(4tt-4BBuu\) adeoque (quia \(2B\) per \(m\) divisibilis) etiam \(4tt\) per \(mm\) et proin \(2t\) per \(m\). Hinc \(\frac{2}{m}(t+Bu),\ \frac{2}{m}(t-Bu)\) erunt integri, et quidem (quoniam differentia inter ipsos \(\frac{4}{m}Bu\) est par) aut uterque par aut uterque impar. Si uterque impar esset. etiam productum impar foret, quod tamquam quadruplum numeri \(\frac{1}{mm}(tt-BBuu)\), quem integrum esse modo ostendimus, necessario par: quare hic casus est impossibilis, adeoque \(\frac{2}{m}(t+Bu),\ \frac{2}{m}(t-Bu)\) semper pares, unde \(\frac{1}{m}(t+Bu),\ \frac{1}{m}(t-Bu)\) erunt integri. Hinc vero nullo negotio deducitur, omnes quatuor coefficientes in \((\mathrm{I})\) semper esse integros. \mbox{\textit{Q. E. D.}}

Ex praecedentibus colligitur, si omnes solutiones aequationis \(tt-Duu=mm\) habeantur, omnes transformationes formae \((A,B,C)\) in \((a,b,c)\) transf. datae similes inde derivari. Illas vero in sequentibus invenire docebimus. Hic tantummodo observamus multitudinem solutionum semper esse finitam, quando \(D\) sit negativus. aut positivus simulque quadratus: quando vero \(D\) positivus non quadratus, infinitam. Quando hic casus locum habet, simulque \(D\) non \(=d\) (supra \(3^{0}\)), disquiri insuper deberet, quomodo ii valores ipsorum \(t,u\), qui substitutiones a fractionibus liberas, ab iis, qui fractas producunt, a priori dignosci possint. Sed pro hocce casu infra aliam methodum ab hoc incommodo liberam exponemus (art. 214).

\textit{Exempl.} Forma \(xx+2yy\) per substitutionem propriam \(x=2x^{\prime}+7y^{\prime}\), \(y=x^{\prime}+5y^{\prime}\) transit in formam \((6,24,99)\): desiderantur \textit{omnes} transformationes propriae formae illius in hanc. Hic \(D=-2,\ m=3\), adeoque aequatio solvenda haec: \(tt+2uu=9\). Huic sex modis diversis satisfit ponendo scilicet \(t=3,-3,1,-1,1,-1;\ u=0,0,2,2,-2,-2\) resp. Solutio tertia et sexta dant substitutiones in fractis, adeoque sunt reiiciendae; ex reliquis sequuntur quatuor substitutiones:
\[
x=\left\{\begin{aligned}
&2x^{\prime}+7y^{\prime}\\
&-2x^{\prime}-7y^{\prime}\\
&-2x^{\prime}-9y^{\prime}\\
&2x^{\prime}+9y^{\prime}
\end{aligned}\right.
\qquad
y=\left\{\begin{aligned}
&x^{\prime}+5y^{\prime}\\
&-x^{\prime}-5y^{\prime}\\
&x^{\prime}+3y^{\prime}\\
&-x^{\prime}-3y^{\prime}
\end{aligned}\right.
\]
(quarum prima est proposita).

\SourceLeaf{140}
\Needspace{8\baselineskip}
\begin{center}
\textit{Formae ancipites.}
\end{center}
\Article{163}
Iam supra obiter diximus fieri posse ut forma aliqua, \(F\), aliam, \(F^{\prime}\), tam proprie quam improprie implicet. Perspicuum est hoc evenire, si inter formas \(F,F^{\prime}\) alia \(G\) interponi possit, ita ut \(F\) ipsam \(G\), \(G\) ipsam \(F^{\prime}\) implicet, formaque \(G\) ita sit comparata, ut sibi ipsa sit improprie aequivalens. Si enim \(F\) ipsam \(G\) proprie vel improprie implicare supponitur: quum \(G\) ipsam \(G\) improprie implicet, \(F\) ipsam \(G\) improprie vel proprie (resp.) implicabit, adeoque, in utroque casu, tam proprie quam improprie (art. 159). Eodem modo hinc deducitur, quomodocunque \(G\) ipsam \(F^{\prime}\) implicare supponatur, \(F\) semper ipsam \(F^{\prime}\) tum proprie tum improprie implicare debere. --- Tales vero formas dari, quae sibi ipsae sint improprie aequivalentes, videtur in casu maxime obvio, ubi formae terminus medius \(=0\). Talis enim forma sibi ipsa erit opposita (art. 159) adeoque improprie aequivalens. Generalius quaevis forma \((a,b,c)\) hac proprietate est praedita, in qua \(2b\) per \(a\) est divisibilis. Huic enim forma \((c,b,a)\) a parte prima erit contigua (art. 160) adeoque proprie aequivalens: sed \((c,b,a)\) per art. 159 formae \((a,b,c)\) improprie aequivalet: quare \((a,b,c)\) sibi ipsa improprie aequivalebit. Tales formas \((a,b,c)\) in quibus \(2b\) per \(a\) est divisibilis, \textit{ancipites} vocabimus. Habebimus itaque theorema hoc:

\textit{Forma \(F\), aliam formam \(F^{\prime}\) tum proprie tum improprie implicabit, si forma anceps inveniri potest sub \(F\) contenta ipsam \(F^{\prime}\) vero implicans.} Sed haec propositio etiam converti potest: scilicet

\Needspace{18\baselineskip}
\begin{center}
\textit{Theorema circa casum ubi forma sub alia simul proprie et improprie contenta est.}
\end{center}
\Article{164}
\textsc{Theorema.} \textit{Si forma}
\[
Axx+2Bxy+Cyy\quad\mathinner{.\,.\,.\,.\,.}\quad(F)
\]
\textit{formam}
\[
A^{\prime}x^{\prime}x^{\prime}+2B^{\prime}x^{\prime}y^{\prime}+C^{\prime}y^{\prime}y^{\prime}\quad\mathinner{.\,.\,.\,.}\quad(F^{\prime})
\]
\textit{tum proprie tum improprie implicat: forma anceps inveniri potest, sub \(F\) contenta formamque \(F^{\prime}\) implicans.}

Ponamus, formam \(F\) transire in formam \(F^{\prime}\) tum per substitutionem
\[
x=\alpha x^{\prime}+\beta y^{\prime},\qquad y=\gamma x^{\prime}+\delta y^{\prime}
\]
\SourceLeaf{141}
tum per hanc illi dissimilem
\[
x=\alpha^{\prime}x^{\prime}+\beta^{\prime}x^{\prime},\qquad y=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime}
\]
Tum designatis numeris \(\alpha\delta-\beta\gamma,\ \alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}\) per \(e,e^{\prime}\), erit \(B^{\prime}B^{\prime}-A^{\prime}C^{\prime}=ee(BB-AC)=e^{\prime}e^{\prime}(BB-AC)\); hinc \(ee=e^{\prime}e^{\prime}\), et, quia per hyp. \(e,e^{\prime}\) signa opposita habent, \(e=-e^{\prime}\) sive \(e+e^{\prime}=0\). Iam patet si in \(F^{\prime}\) pro \(x^{\prime}\) substituatur \(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime}\), et pro \(y^{\prime},-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime}\), eandem formam esse prodituram ac si in \(F\) scribatur
\[
\begin{aligned}
\text{\textit{aut} 1) pro }x\quad&\alpha(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime})+\beta(-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime})\\
\text{\textit{i. e.}}\quad&(\alpha\delta^{\prime}-\beta\gamma^{\prime})x^{\prime\prime}+(\beta\alpha^{\prime}-\alpha\beta^{\prime})y^{\prime\prime}\\
\text{et pro }y\quad&\gamma(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime})+\delta(-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime})\\
\text{\textit{i. e.}}\quad&(\gamma\delta^{\prime}-\delta\gamma^{\prime})x^{\prime\prime}+(\delta\alpha^{\prime}-\gamma\beta^{\prime})y^{\prime\prime}\\
\text{\textit{aut} 2) pro }x\quad&\alpha^{\prime}(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime})+\beta^{\prime}(-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime})\quad\text{\textit{i. e.}}\quad e^{\prime}x^{\prime\prime}\\
\text{et pro }y\quad&\gamma^{\prime}(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime})+\delta^{\prime}(-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime})\quad\text{\textit{i. e.}}\quad e^{\prime}y^{\prime\prime}
\end{aligned}
\]
Designatis itaque numeris \(\alpha\delta^{\prime}-\beta\gamma^{\prime},\ \beta\alpha^{\prime}-\alpha\beta^{\prime},\ \gamma\delta^{\prime}-\delta\gamma^{\prime},\ \delta\alpha^{\prime}-\gamma\beta^{\prime}\) per \(a,b,c,d\): forma \(F\) per duas substitutiones
\[
x=ax^{\prime\prime}+by^{\prime\prime},\quad y=cx^{\prime\prime}+dy^{\prime\prime};\qquad x=e^{\prime}x^{\prime\prime},\quad y=e^{\prime}y^{\prime\prime}
\]
in eandem formam transmutabitur, unde obtinemus tres aequationes sequentes:
\[
\begin{aligned}
Aaa+2Bac+Ccc&=Ae^{\prime}e^{\prime}&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[1]\\
Aab+B(ad+bc)+Ccd&=Be^{\prime}e^{\prime}&\quad\mathinner{.\,.\,.\,.\,.}\quad&[2]\\
Abb+2Bbd+Cdd&=Ce^{\prime}e^{\prime}&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[3]
\end{aligned}
\]
Ex valoribus ipsorum \(a,b,c,d\) autem invenitur
\[
ad-bc=ee^{\prime}=-ee=-e^{\prime}e^{\prime}\quad\mathinner{.\,.\,.\,.\,.\,.}\quad[4]
\]
Hinc fit ex \(d[1]-c[2]\)
\[
(Aa+Bc)(ad-bc)=(Ad-Bc)e^{\prime}e^{\prime}
\]
adeoque
\[
A(a+d)=0
\]
Porro ex \((a+d)[2]-b[1]-c[3]\) fit

%% ---- begin sections/source/physical142_151.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{142}

\[
(Ab+B(a+d)+Cc)(ad-bc)=(-Ab+B(a+d)-Cc)e^{\prime}e^{\prime}
\]

adeoque

\[
B(a+d)=0
\]

Denique ex $a[3]-b[2]$ fit

\[
(Bb+Cd)(ad-bc)=(-Bb+Ca)e^{\prime}e^{\prime}
\]

adeoque

\[
C(a+d)=0
\]

Quare quum omnes $A,B,C$ nequeant esse $=0$, necessario erit $a+d=0$ sive $a=-d$.

Ex $a[2]-b[1]$ fit

\[
(Ba+Cc)(ad-bc)=(Ba-Ab)e^{\prime}e^{\prime}
\]

unde

\[
Ab-2Ba-Cc=0\quad\mathinner{.\ .\ .\ .\ .\ .\ .\ .}\quad[5]
\]

Ex aequationibus $e+e^{\prime}=0$, $a+d=0$ sive

\[
\alpha\delta-\beta\gamma+\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}=0,\quad\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime}=0
\]

sequitur\quad $(\alpha+\alpha^{\prime})(\delta+\delta^{\prime})=(\beta+\beta^{\prime})(\gamma+\gamma^{\prime})$\quad sive

\[
(\alpha+\alpha^{\prime}):(\gamma+\gamma^{\prime})=(\beta+\beta^{\prime}):(\delta+\delta^{\prime})
\]

Sit rationi huic\HistoricalNote{*)}{Si omnes $\alpha+\alpha^{\prime}$, $\gamma+\gamma^{\prime}$, $\beta+\beta^{\prime}$, $\delta+\delta^{\prime}$ essent $=0$, ratio indeterminata foret, adeoque methodus non applicabilis. Sed exigua attentio docet, hoc cum suppositionibus nostris consistere non posse. Foret enim $\alpha\delta-\beta\gamma=\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}$ \emph{i. e.} $e=e^{\prime}$ adeoque, quia $e=-e^{\prime}$, $e=e^{\prime}=0$. Hinc vero etiam $B^{\prime}B^{\prime}-A^{\prime}C^{\prime}$ \emph{i. e.} determinans formae $F^{\prime}$ fieret $=0$, quales formas omnino exclusimus.} in numeris minimis aequalis ratio $m:n$, ita ut $m,n$ inter se primi sint, accipianturque $\mu,\nu$ ita ut fiat $\mu m+\nu n=1$. Porro sit $r$ div. comm. max. numerorum $a,b,c$; cuius quadratum propterea metietur ipsum $aa+bc$ sive $bc-ad$ sive $ee$; quare $r$ etiam ipsum $e$ metietur. His ita factis, si forma $F$ per substitutionem

\[
x=mt+\frac{\nu e}{r}u,\qquad y=nt-\frac{\mu e}{r}u
\]

in formam\quad $Mtt+2Ntu+Puu$\quad $(G)$ transire supponitur, haec anceps erit formamque $F^{\prime}$ implicabit.

\SourceLeaf{143}

\emph{Dem.} I. Quo pateat, formam $G$ esse ancipitem, ostendemus esse

\[
M(b\mu\mu-2a\mu\nu-c\nu\nu)=2Nr
\]

unde quia $r$ ipsos $a,b,c$ metitur $\frac{1}{r}(b\mu\mu-2a\mu\nu-c\nu\nu)$ integer erit, adeoque $2N$ multiplum ipsius $M$. Erit autem

\[
\begin{gathered}M=Amm+2Bmn+Cnn,\\Nr=(Am\nu-B(m\mu-n\nu)-Cn\mu)e\quad\mathinner{.\ .}\quad[6]\end{gathered}
\]

Porro per evolutionem facile confirmatur esse

\[
\begin{aligned}2e+2a&=e-e^{\prime}+a-d\\&=(\alpha-\alpha^{\prime})(\delta+\delta^{\prime})-(\beta-\beta^{\prime})(\gamma+\gamma^{\prime})\end{aligned}
\]

\[
2b=(\alpha+\alpha^{\prime})(\beta-\beta^{\prime})-(\alpha-\alpha^{\prime})(\beta+\beta^{\prime})
\]

Hinc quoniam $m(\gamma+\gamma^{\prime})=n(\alpha+\alpha^{\prime})$, $m(\delta+\delta^{\prime})=n(\beta+\beta^{\prime})$ erit

\[
m(2e+2a)=-2nb\quad\text{sive}
\]

\[
me+ma+nb=0\quad\mathinner{.\ .\ .\ .\ .\ .\ .\ .\ .}\quad[7]
\]

Eodem modo erit

\[
\begin{aligned}2e-2a&=e-e^{\prime}-a+d\\&=(\alpha+\alpha^{\prime})(\delta-\delta^{\prime})-(\beta+\beta^{\prime})(\gamma-\gamma^{\prime})\end{aligned}
\]

\[
2c=(\gamma-\gamma^{\prime})(\delta+\delta^{\prime})-(\gamma+\gamma^{\prime})(\delta-\delta^{\prime})
\]

atque hinc $n(2e-2a)=-2mc$ sive

\[
ne-na+mc=0\quad\mathinner{.\ .\ .\ .\ .\ .\ .\ .\ .}\quad[8]
\]

Iam si ad $mm(b\mu\mu-2a\mu\nu-c\nu\nu)$ additur

\[
\begin{gathered}(1-m\mu-n\nu)(m\nu(e-a)+(m\mu+1)b)\\+(me+ma+nb)(m\mu\nu+\nu)+(ne-na+mc)m\nu\nu\end{gathered}
\]

quod manifesto $=0$, propter

\[
1-\mu m-\nu u=0,\quad me+ma+nb=0,\quad ne-na+mc=0
\]

prodit productis rite evolutis partibusque se destruentibus deletis, $2m\nu e+b$. Quare erit

\[
mm(b\mu\mu-2a\mu\nu-c\nu\nu)=2m\nu e+b\quad\mathinner{.\ .\ .\ .\ .}\quad[9]
\]

Eodem modo addendo ad $mn(b\mu\mu-2a\mu\nu-c\nu\nu)$ haec:

\SourceLeaf{144}

\[
\begin{gathered}(1-m\mu-n\nu)((n\nu-m\mu)e-(1+m\mu+n\nu)a)\\-(me+ma+nb)m\mu\mu+(ne-na+mc)n\nu\nu\end{gathered}
\]

invenitur

\[
mn(b\mu\mu-2a\mu\nu-c\nu\nu)=(n\nu-m\mu)e-a\quad .\ .\ .\ .\ [10]
\]

Denique addendo ad $nn(b\mu\mu-2a\mu\nu-c\nu\nu)$ haec:

\[
\begin{gathered}(m\mu+n\nu-1)(n\mu(e+a)+(n\nu+1)c)\\-(me+ma+nb)n\mu\mu-(ne-na+mc)(n\mu\nu+\mu)\end{gathered}
\]

fit

\[
nn(b\mu\mu-2a\mu\nu-c\nu\nu)=-2n\mu e-c\quad .\ .\ .\ .\ [11]
\]

Iam ex $9$, $10$. $11$, deducitur

\[
\begin{gathered}(Amm+2Bmn+Cnn)(b\mu\mu-2a\mu\nu-c\nu\nu)\\=2e(Am\nu+B(n\nu-m\mu)-Cn\mu)+Ab-2Ba-Cc\end{gathered}
\]

sive propter $[6],$

\[
M(b\mu\mu-2a\mu\nu-c\nu\nu)=2Nr.\quad Q.\ E.\ D.
\]

II.\quad Ut probetur, formam $G$ implicare formam $F^{\prime}$, demonstrabimus, \emph{primo} $G$ transire in $F^{\prime}$ ponendo

\[
\begin{gathered}t=(\mu\alpha+\nu\gamma)x^{\prime}+(\mu\beta+\nu\delta)y^{\prime},\\u=\frac re(n\alpha-m\gamma)x^{\prime}+\frac re(n\beta-m\delta)y^{\prime}\ .\ .\ .\ (S)\end{gathered}
\]

\emph{secundo} $\frac{r}{e}(n\alpha-m\gamma)$, $\frac{r}{e}(n\beta-m\delta)$ esse integros.

1.\quad Quoniam $F$ transit in $G$ ponendo

\[
x=mt+\frac{\nu e}{r}u,\quad y=nt-\frac{\mu e}{r}u
\]

forma $G$ per substitutionem $(S)$ transmutabitur in eandem formam in quam $F$ transformatur ponendo

\[
\begin{aligned}x={}&m((\mu\alpha+\nu\gamma)x^{\prime}+(\mu\beta+\nu\delta)y^{\prime})\\&+\nu((n\alpha-m\gamma)x^{\prime}+(n\beta-m\delta)y^{\prime})\end{aligned}
\]

\emph{i. e.}\qquad $=\alpha(m\mu+n\nu)x^{\prime}+\beta(m\mu+n\nu)y^{\prime}$\quad sive\quad $=\alpha x^{\prime}+\beta y^{\prime}$

et

\[
\begin{aligned}y={}&n((\mu\alpha+\nu\gamma)x^{\prime}+(\mu\beta+\nu\delta)y^{\prime})\\&-\mu((n\alpha-m\gamma)x^{\prime}+(n\beta-m\delta)y^{\prime})\end{aligned}
\]

\emph{i. e.}\qquad $=\gamma(n\nu+m\mu)x^{\prime}+\delta(n\nu+m\mu)y^{\prime}$\quad sive\quad $=\gamma x^{\prime}+\delta y^{\prime}$

\SourceLeaf{145}

Per hanc vero substitutionem $F$ transit in $F^{\prime}$: quare per substitutionem $(S)$ etiam $G$ transibit in $F^{\prime}$.

2.\quad Ex valoribus ipsorum $e,b,d$ invenitur $\alpha^{\prime}e+\gamma b-\alpha d=0$, sive propter $d=-a$, $n\alpha^{\prime}e+n\alpha a+n\gamma b=0$; hinc ex $[7]$, $n\alpha^{\prime}e+n\alpha a=m\gamma e+m\gamma a$ sive

\[
(n\alpha-m\gamma)a=(m\gamma-n\alpha^{\prime})e\quad .\ .\ .\ .\ .\ .\ .\ [12]
\]

Porro fit $\alpha nb=-\alpha m(e+a)$, $\gamma mb=-m(\alpha^{\prime}e+\alpha a)$ adeoque

\[
(n\alpha-m\gamma)b=(\alpha^{\prime}-\alpha)me\quad .\ .\ .\ .\ .\ .\ .\ [13]
\]

Denique fit $\gamma^{\prime}e-\gamma a+\alpha c=0$: hinc multiplicando per $n$, et pro $na$ substituendo valorem ex $[8]$ fit

\[
(n\alpha-m\gamma)c=(\gamma-\gamma^{\prime})ne\quad .\ .\ .\ .\ .\ .\ .\ [14]
\]

Simili modo eruitur $\beta^{\prime}e+\delta b-\beta d=0$, sive $n\beta^{\prime}e+n\delta b+n\beta a=0$, adeoque per $[7],$ $n\beta^{\prime}e+n\beta a=m\delta e+m\delta a$ sive

\[
(n\beta-m\delta)a=(m\delta-n\beta^{\prime})e\quad .\ .\ .\ .\ .\ .\ .\ [15]
\]

Porro fit $\beta nb=-\beta m(e+a)$, $\delta mb=-m(\beta^{\prime}e+\beta a)$ adeoque

\[
(n\beta-m\delta)b=(\beta^{\prime}-\beta)me\quad .\ .\ .\ .\ .\ .\ .\ [16]
\]

Tandem $\delta e-\delta a+\beta c=0$: hinc multiplicando per $n$ et substituendo pro $na$ valorem ex $[8]$ fit

\[
(n\beta-m\delta)c=(\delta-\delta^{\prime})ne\quad .\ .\ .\ .\ .\ .\ .\ [17]
\]

Iam quum divisor communis maximus numerorum $a,b,c$ sit $r$, integri $\mathfrak{A},\mathfrak{B},\mathfrak{C}$ ita accipi possunt, ut fiat

\[
\mathfrak{A}a+\mathfrak{B}b+\mathfrak{C}c=r
\]

Quo facto erit ex $12$, $13$, $14$; $15$, $16$, $17$

\[
\begin{aligned}&\mathfrak A(m\gamma-n\alpha^{\prime})+\mathfrak B(\alpha^{\prime}-\alpha)m+\mathfrak C(\gamma-\gamma^{\prime})n\\&\qquad=\frac re(n\alpha-m\gamma)\\&\mathfrak A(m\delta-n\beta^{\prime})+\mathfrak B(\beta^{\prime}-\beta)m+\mathfrak C(\delta-\delta^{\prime})n\\&\qquad=\frac re(n\beta-m\delta)\end{aligned}
\]

adeoque $\frac{r}{e}(n\alpha-n\gamma),\quad\frac{r}{e}(n\beta-m\delta)$ integri.\quad $Q.\ E.\ D.$

\SourceLeaf{146}

\Article{165}

\emph{Ex.}\quad Forma $3xx+14xy-4yy$ in formam $-12x^{\prime}x^{\prime}-18x^{\prime}y^{\prime}+39y^{\prime}y^{\prime}$ transmutatur, tum proprie, ponendo

\[
x=4x^{\prime}+11y^{\prime},\quad y=-x^{\prime}-2y^{\prime}
\]

tum improprie, ponendo

\[
x=-74x^{\prime}+89y^{\prime},\quad y=15x^{\prime}-18y^{\prime}
\]

Hic igitur $\alpha+\alpha^{\prime}$, $\beta+\beta^{\prime}$, $\gamma+\gamma^{\prime}$, $\delta+\delta^{\prime}$ sunt $-70$, $100$, $14$, $-20$; est autem $-70:14=100:-20=5:-1$.\quad Faciemus itaque $m=5$, $n=-1$, $\mu=0$, $\nu=-1$.\quad Numeri autem $a,b,c$ inveniuntur $-237$, $-1170$, $48$, quorum divisor communis maximus $=3=r$; denique fit $e=3$.\quad Hinc transformatio $(S)$ haec erit, $x=5t-u$, $y=-t$.\quad Per quam forma $(3,7,-4)$ transit in formam ancipitem $tt-16tu+3uu$.

Si formae $F,F^{\prime}$ sunt aequivalentes: forma $G$, sub $F$ contenta, etiam sub $F^{\prime}$ contenta erit.\quad Sed quoniam eandem formam etiam implicat, ipsi aequivalens erit, et proin etiam formae $F$.\quad In hoc igitur casu theorema ita enunciabitur:

\emph{Si $F,F^{\prime}$ tam proprie, quam improprie sunt aequivalentes: forma anceps utrique aequivalens inveniri poterit.} ---\quad Ceterum in hoc casu $e=\pm1$, adeoque etiam $r.$ ipsum $e$ metiens, $=1$ erit.

Haec de formarum transformatione in genere sufficiant: transimus itaque ad considerationem \emph{repraesentationum}.

\begin{center}\emph{Generalia de repraesentationibus numerorum per formas, earumque nexu cum transformationibus.}\end{center}

\Article{166}

\emph{Si forma $F$ formam $F^{\prime}$ implicat: quicunque numerus per $F^{\prime}$ repraesentari potest, etiam per $F$ poterit.}

Sint indeterminatae formarum $F,F^{\prime}$ respective $x,y;x^{\prime},y^{\prime}$, ponamusque numerum $M$ per $F^{\prime}$ repraesentari faciendo $x^{\prime}=m$, $y^{\prime}=n$, formam $F$ vero in $F^{\prime}$ transire per substitutionem

\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]

\SourceLeaf{147}

Tum manifestum est, si ponatur

\[
x=\alpha m+\beta n,\quad y=\gamma m+\delta n
\]

$F$ transire in $M$.

Si $M$ pluribus modis per formam $F^{\prime}$ repraesentari potest, e. g. etiam faciendo $x^{\prime}=m^{\prime}$, $y^{\prime}=n^{\prime}$: plures repraesentationes ipsius $M$ per $F$ inde sequentur. Si enim esset tum

\[
\alpha m+\beta n=\alpha m^{\prime}+\beta n^{\prime}\quad\text{tum}\quad\gamma m+\delta n=\gamma m^{\prime}+\delta n^{\prime}
\]

foret aut $\alpha\delta-\beta\gamma=0$, adeoque etiam determinans formae $F=0$ contra hyp., aut $m=m^{\prime}$, $n=n^{\prime}$.\quad Hinc sequitur $M$ ad minimum totidem modis diversis per $F$ repraesentari posse quot per $F^{\prime}$.

Si igitur tum $F$ ipsam $F^{\prime}$, tum $F^{\prime}$ ipsam $F$ implicat \emph{i. e.} si $F,F^{\prime}$ sunt aequivalentes, numerusque $M$ per alterutram repraesentari potest: etiam per alteram repraesentari poterit, et quidem totidem modis diversis per alteram, quot per alteram.

Denique observamus, in hocce casu divisorem communem maximum numerorum $m,n$ aequalem esse divisori comm. max. numerorum $\alpha m+\beta n$, $\gamma m+\delta n$. Sit ille $=\Delta$, numerique $\mu,\nu$ ita accepti, ut fiat $\mu m+\nu n=\Delta$.\quad Tum erit

\[
\begin{gathered}(\delta\mu-\gamma\nu)(\alpha m+\beta n)-(\beta\mu-\alpha\nu)(\gamma m+\delta n)\\=(\alpha\delta-\beta\gamma)(\mu m+\nu n)=\pm\Delta\end{gathered}
\]

Hinc div. comm. max. numerorum $\alpha m+\beta n$, $\gamma m+\delta n$ metietur ipsum $\Delta$, $\Delta$ vero etiam illum metietur, quia manifesto ipsos $\alpha m+\beta n$, $\gamma m+\delta n$ metitur.\quad Quare necessario ille erit $=\Delta.$ ---\quad Quando igitur $m,n$ inter se primi sunt, etiam $\alpha m+\beta n.\quad\gamma m+\delta n$ inter se primi erunt.

\Needspace{12\baselineskip}
\Article{167}

\textsc{Theorema.}\quad \emph{Si formae}

\[
axx+2bxy+cyy\quad .\ .\ .\ .\ .\ .\ (F)
\]

\[
a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}\quad .\ .\ .\ .\ .\ .\ (F^{\prime})
\]

\emph{sunt aequivalentes, ipsarum determinans $=D$, posteriorque in priorem transit ponendo}

\[
x^{\prime}=\alpha x+\beta y,\quad y^{\prime}=\gamma x+\delta y
\]

\SourceLeaf{148}

\emph{porro numerus $M$ per $F$ repraesentatur, faciendo $x=m$, $y=n$, adeoque per $F^{\prime}$ faciendo}

\[
x^{\prime}=\alpha m+\beta n=m^{\prime},\quad y^{\prime}=\gamma m+\delta n=n^{\prime}
\]

\emph{et quidem ita ut $m$ ad $n$ eoque ipso etiam $m^{\prime}$ ad $n^{\prime}$ sit primus: ambae repraesentationes aut ad eundem valorem expressionis $\surd D(\operatorname{mod.}M)$ pertinebunt, aut ad oppositos, prout transformatio formae $F^{\prime}$ in $F$ propria est vel impropria.}

\emph{Dem.}\quad Determinentur numeri $\mu,\nu$ ita ut fiat $\mu m+\nu n=1$, ponaturque

\[
\frac{\delta\mu-\gamma\nu}{\alpha\delta-\beta\gamma}=\mu^{\prime},\quad \frac{-\beta\mu+\alpha\nu}{\alpha\delta-\beta\gamma}=\nu^{\prime}
\]

(qui erunt integri propter\quad $\alpha\delta-\gamma\beta=\pm1$).\quad Tum erit

\[
\mu^{\prime}m^{\prime}+\nu^{\prime}n^{\prime}=1.\quad\text{(Cf. art. praec. fin.)}
\]

Porro sit

\[
\begin{gathered}\mu(bm+cn)-\nu(am+bn)=V,\\\mu^{\prime}(b^{\prime}m^{\prime}+c^{\prime}n^{\prime})-\nu^{\prime}(a^{\prime}m^{\prime}+b^{\prime}n^{\prime})=V^{\prime}\end{gathered}
\]

eruntque $V,V^{\prime}$ valores expr. $\surd D(\operatorname{mod.}M)$ ad quos repraesentatio prima et secunda pertinent.\quad Si in $V^{\prime}$ pro $\mu^{\prime},\nu^{\prime},m^{\prime},n^{\prime}$ valores ipsorum substituuntur, in $V$ vero

\[
\begin{array}{lll}\text{pro}&a,&a^{\prime}\alpha\alpha+2b^{\prime}\alpha\gamma+c^{\prime}\gamma\gamma\\\text{pro}&b,&a^{\prime}a\beta+b^{\prime}(\alpha\delta+\beta\gamma)+c^{\prime}\gamma\delta\\\text{pro}&c,&a^{\prime}\beta\beta+2b^{\prime}\beta\delta+c^{\prime}\delta\delta\end{array}
\]

invenietur evolutione facta\quad $V=V^{\prime}(\alpha\delta-\beta\gamma).$

Quare erit aut $V=V^{\prime}$, aut $V=-V^{\prime}$, prout $\alpha\delta-\beta\gamma=+1$ aut $=-1$, \emph{i. e.} repraesentationes pertinebunt ad eundem valorem expr. $\surd D(\operatorname{mod.}M)$ vel ad oppositos, prout transformatio formae $F^{\prime}$ in $F$ est propria vel impropria.\quad $Q.\ E.\ D.$

Si itaque plures repraesentationes numeri $M$ per formam $(a,b,c)$, ope valorum inter se primorum indeterminatarum $x,y$, habentur ad valores \emph{diversos} expr. $\surd D(\operatorname{mod.}M)$ pertinentes: repraesentationes respodentes per formam $(a^{\prime},b^{\prime},c^{\prime})$ ad eosdem resp. valores pertinebunt, et si nulla repraesentatio numeri $M$ per formam aliquam ad valorem quendam determinatum pertinens datur, nulla quoque dabitur ad hunc valorem pertinens per formam illi aequivalentem.

\SourceLeaf{149}

\Article{168}

\textsc{Theorema.}\quad \emph{Si numerus $M$ per formam $axx+2bxy+cyy$ repraesentatur tribuendo ipsis $x,y$, valores inter se primos $m,n$, valorque expressionis $\surd D(\operatorname{mod.}M)$, ad quem haec repraesentatio pertinet, est $N$: formae $(a,b,c)$, $(M,N,\frac{NN-D}{M})$ proprie aequivalentes erunt.}

\emph{Demonstr.}\quad Ex art. $155$ patet, numeros integros $\mu,\nu$ inveniri posse ita ut sit

\[
m\mu+n\nu=1,\quad \mu(bm+cn)-\nu(am+bn)=N
\]

Quo facto forma $(a,b,c)$ per substitutionem $x=mx^{\prime}-\nu y^{\prime}$, $y=nx^{\prime}+\mu y^{\prime}$, quae manifesto est propria, transit in formam cuius determinans $=$ $D(m\mu+n\nu)^2$ \emph{i. e.} $=D$, sive in formam aequivalentem: quae forma si ponitur $=(M^{\prime},N^{\prime},\frac{N^{\prime}N^{\prime}-D}{M^{\prime}})$, erit

\[
\begin{gathered}M^{\prime}=amm+2bmn+cnn=M,\\N^{\prime}=-m\nu a+(m\mu-n\nu)b+n\mu c=N\end{gathered}
\]

Quare forma in quam $(a,b,c)$ per transformationem illam mutatur, erit $(M,N,\frac{NN-D}{M})$.\quad $Q.\ E.\ D.$

Ceterum ex aequationibus

\[
m\mu+n\nu=1,\quad \mu(mb+nc)-\nu(ma+nb)=N
\]

deducitur

\[
\begin{gathered}\mu=\frac{nN+ma+nb}{amm+2bmn+cnn}=\frac{nN+ma+nb}{M},\\\nu=\frac{mb+nc-mN}{M}\end{gathered}
\]

qui numeri itaque erunt integri.

Porro observandum, hanc propositionem locum non habere, si $M=0$; tum enim terminus $\frac{NN-D}{M}$ fit indeterminatus\HistoricalNote{*)}{In hoc enim casu, si ad ipsum phrasin extendere volumus, haec: $N$ esse valorem expr. $\surd D(\operatorname{mod.}M)$, sive $NN\equiv D(\operatorname{mod.}M)$ significabit, $NN-D$ esse multiplum ipsius $M$, adeoque $=0$.}.

\Article{169}

Si plures repraesentationes numeri $M$, per $(a,b,c)$ habentur. ad eundem valorem expr. $\surd D(\operatorname{mod.}M)$, $N$, pertinentes (ubi valores ipsorum $x,y$ semper inter se primos supponimus): plures etiam transformationes propriae formae $(a,b,c)..(F)$, in $(M.\ N,\frac{NN-D}{M})..(G)$ inde deducentur.\quad Scilicet si etiam per hos valores $x=m^{\prime}$, $y=n^{\prime}$ talis repraesentatio provenit, $(F)$ etiam per substitutionem

\SourceLeaf{150}

\[
\begin{gathered}x=m^{\prime}x^{\prime}+\frac{m^{\prime}N-m^{\prime}b-n^{\prime}c}{M}y^{\prime},\\y=n^{\prime}x^{\prime}+\frac{n^{\prime}N+m^{\prime}a+n^{\prime}b}{M}y^{\prime}\end{gathered}
\]

in $(G)$ transit.\quad Vice versa, ex quavis transformatione propria formae $(F)$ in $(G)$ sequetur repraesentatio numeri $M$ per formam $(F)$, ad valorem $N$ pertinens. Scilicet si $(F)$ transit in $(G)$ positis $x=mx^{\prime}-\nu y^{\prime}$, $y=nx^{\prime}+\mu y^{\prime}$, $M$ repraesentatur per $(F)$ ponendo $x=m$, $y=n$, et quoniam hic $m\mu+n\nu=1$, valor expr. $\surd D(\operatorname{mod.}M)$ ad quem repraesentatio pertinet erit $\mu(bm+cn)-\nu(am+bn)$ \emph{i. e.} $N$.\quad Ex pluribus vero transformationibus propriis diversis, sequentur totidem repraesentationes diversae ad $N$ pertinentes\HistoricalNote{*)}{Si ex duabus transformationibus propriis diversis eadem repraesentatio defluere supponitur, illae ita se habere debebunt:
\[
\begin{aligned}
1)\quad &x=mx^{\prime}-\nu y^{\prime},\quad y=nx^{\prime}+\mu y^{\prime};\\
2)\quad &x=mx^{\prime}-\nu^{\prime}y^{\prime},\quad y=nx^{\prime}+\mu^{\prime}x^{\prime}.
\end{aligned}
\]
Sed ex duabus aequationibus
\[
\begin{gathered}
m\mu+n\nu=m\mu^{\prime}+n\nu^{\prime},\\
\mu(mb+nc)-\nu(ma+nb)=\mu^{\prime}(mb+nc)-\nu^{\prime}(ma+nb),
\end{gathered}
\]
facile deducitur esse aut $M=0$ aut $\mu=\mu^{\prime}$, $\nu=\nu^{\prime}$. At $M=0$ iam exclusimus.}. ---\quad Hinc facile colligitur, si omnes transformationes propriae formae $(F)$ in $(G)$ habeantur, ex his omnes repraesentationes ipsius $M$ per $(F)$ ad valorem $N$ pertinentes sequi.\quad Unde quaestio de repraesentationibus numeri dati per formam datam (in quibus indeterminatae valores inter se primos nanciscuntur) investigandis, reducta est ad quaestionem de inveniendis omnibus transformationibus propriis formae illius in datam aequivalentem.

Applicando iam ad haec ea quae in art. $162$ docuimus, facile concluditur: Si repraesentatio aliqua numeri $M$ per formam $(F)$ ad valorem $N$ pertinens sit haec: $x=\alpha$, $y=\gamma$: formulam generalem omnes repraesentationes eiusdem numeri per formam $(F)$, ad valorem $N$ pertinentes, comprehendentem fore hanc:

\[
x=\frac{\alpha t-(\alpha b+\gamma c)u}{m},\quad y=\frac{\gamma t+(\alpha a+\gamma b)u}{m}
\]

ubi $m$ divisor communis maximus numerorum $a,2b,c$; et $t,u$ omnes numeri, indefinite, aequationi $tt-Duu=mm$ satisfacientes.

\Article{170}

Si forma $(a,b,c)$ ancipiti alicui aequivalens, adeoque formae $(M,N,\frac{NN-D}{M})$ tam proprie, quam improprie, sive tam formae $(M,N,\frac{NN-D}{M})$, quam huic $(M,-N,\frac{NN-D}{M})$\quad proprie: repraesentationes numeri $M$ habebuntur per formam \SourceLeaf{151}$(F)$, tam ad valorem $N$, quam ad valorem $-N$, pertinentes.\quad Et vice versa si plures repraesentationes numeri $M$ per eandem formam $(F)$, ad valores \emph{oppositos} expr. $\surd D(\operatorname{mod.}M)$, $N,-N$, pertinentes habentur: forma $(F)$ formae $(G)$ tam proprie quam improprie aequivalens erit, formaque anceps assignari poterit, cui $(F)$ aequivaleat.

Haec generalia de repraesentationibus hic sufficiant: de repraesentationibus, in quibus indeterminatae valores inter se non primos habent, infra dicemus.\quad Respectu aliarum proprietatum, formae quarum determinans est negativus prorsus alio modo sunt tractandae, quam formae determinantis positivi: quare iam utrasque seorsim considerabimus.\quad Ab illis tamquam facilioribus initium facimus.

\begin{center}\emph{De formis determinantis negativi.}\end{center}

\Article{171}

\textsc{Problema.}\quad \emph{Proposita forma quacunque, $(a,b,a^{\prime})$, cuius determinans negativus, $=-D$, designante $D$ numerum positivum, invenire formam huic proprie aequivalentem, $(A,B,C)$, in qua $A$ nec maior quam $\surd\tfrac43D,$ $C$, nec minor quam $2B$.}

\emph{Solutio.}\quad Supponimus in forma proposita non omnes tres conditiones simul locum habere: alioquin enim aliam formam quaerere opus non esset.\quad Sit $b^{\prime}$ residuum abs. min. numeri $-b$ secundum modulum $a^{\prime}$\HistoricalNote{*)}{Observare convenit, si formae alicuius $(a,b,a^{\prime})$ terminus primus vel ultimus $a$ vel $a^{\prime}$ sit $=0$, ipsius determinantem esse quadratum positivum: quare illud in casu praesenti evenire nequit. --- Ex simili ratione termini exteri $a,a^{\prime}$ formae determinantis negativi, signa opposita habere non possunt.}, atque $a^{\prime\prime}=\frac{b^{\prime}b^{\prime}+D}{a^{\prime}}$, qui erit integer quia $b^{\prime}b^{\prime}\equiv bb$, $b^{\prime}b^{\prime}+D\equiv bb+D\equiv aa^{\prime}\equiv$ $0(\operatorname{mod.}a^{\prime}).$\quad Iam si $a^{\prime\prime}<a^{\prime}$, fiat denuo $b^{\prime\prime}$ resid. abs. min. ipsius $-b^{\prime}$ secundum mod. $a^{\prime\prime}$. atque $a^{\prime\prime\prime}=\frac{b^{\prime\prime}b^{\prime\prime}+D}{a^{\prime\prime}}$. Si hic iterum $a^{\prime\prime\prime}<a^{\prime\prime}$, sit rursus $b^{\prime\prime\prime}$ res. abs. min. ipsius $-b^{\prime\prime}$ secundum mod. $a^{\prime\prime\prime}$ atque $a^{\prime\prime\prime\prime}=\frac{b^{\prime\prime\prime}b^{\prime\prime\prime}+D}{a^{\prime\prime\prime}}$.\quad Haec operatio continuetur donec in progressione $a^{\prime},a^{\prime\prime}$, $a^{\prime\prime\prime},a^{\prime\prime\prime\prime}$ etc. ad terminum $a^{m+1}$ perveniatur, qui praecedente suo $a^m$ non sit minor, quod tandem evenire debet, quia alias progressio infinita numerorum integrorum continuo decrescentium haberetur.\quad Tum forma $(a^m,b^m,a^{m+1})$ omnibus conditionibus satisfaciet.

\emph{Dem.}\quad I.\quad In progressione formarum $(a,b,a^{\prime}),\ (a^{\prime},b^{\prime},a^{\prime\prime}),\ (a^{\prime\prime},b^{\prime\prime},a^{\prime\prime\prime})$ etc. quaevis praecedenti est contigua, quare ultima primae proprie aequivalens erit (artt. $159$, $160).$

%% ---- begin sections/source/physical152_161.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{152}\HistoricalHead{147}{R}{DETERMINANTES NEGATIVI.}
II. Quum $b^m$ sit residuum absolute minimum ipsius $-b^{m-1}$ secundum mod.\ $a^m$, maior quam $\frac12 a^m$ non erit (art.\ 4).

III. Quia $a^m a^{m+1}=D+b^m b^m$, atque $a^{m+1}$ non $<a^m$, $a^m a^m$ non erit $>D+b^m b^m$, et quum $b^m$ non $>\frac12 a^m$, $a^m a^m$ non erit $>D+\frac14 a^m a^m$ et $\frac34 a^m a^m$ non $>D$, tandemque $a^m$ \emph{non} $>\BareRoot{\frac43 D}$.

\emph{Exempl.} Proposita sit forma $(304,217,155)$, cuius determinans $=-31$. Hic invenitur progressio formarum:
\[
(304,217,155),\ (155,-62,25),\ (25,12,7),\ (7,2,5),\ (5,-2,7).
\]
Ultima est quaesita. --- Eodem modo formae $(121,49,20)$, cuius determinans $=-19$, aequivalentes inveniuntur: $(20,-9,5)$, $(5,-1,4)$, $(4,1,5)$: quare $(4,1,5)$ erit forma quaesita.

Tales formas $(A,B,C)$, quarum determinans est negativus et in quibus $A$ nec maior quam $\BareRoot{\frac43 D},C$, nec minor quam $2B$, \emph{formas reductas} vocabimus. Quare cuivis formae determinantis negativi, forma reducta proprie aequivalens inveniri poterit.

\Needspace{8\baselineskip}
\Article{172}
\textsc{Problema.} \emph{Invenire conditiones, sub quibus duae formae reductae non identicae, eiusdem determinantis $-D$, $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ proprie aequivalentes esse possint.}

\emph{Solutio.} Supponamus, id quod licet, $a^{\prime}$ esse non $>a$, formamque $axx+2bxy+cyy$ transire in $a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}$ per substitutionem propriam $x=\alpha x^{\prime}+\varbeta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$. Tum habebuntur aequationes
\[
\begin{aligned}
a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma&=a^{\prime}&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad&[1]\\
a\alpha\varbeta+b(\alpha\delta+\varbeta\gamma)+c\gamma\delta&=b^{\prime}&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[2]\\
\alpha\delta-\varbeta\gamma&=1&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad&[3]
\end{aligned}
\]
Ex [1] sequitur $aa^{\prime}=(a\alpha+b\gamma)^2+D\gamma\gamma$; quare $aa^{\prime}$ erit positivus; et quum $ac=D+bb$, $a^{\prime}c^{\prime}=D+b^{\prime}b^{\prime}$, etiam $ac$, $a^{\prime}c^{\prime}$ positivi erunt: quare $a,a^{\prime},c,c^{\prime}$ omnes eadem signa habebunt. Sed tum $a$ tum $a^{\prime}$ non $>\BareRoot{\frac43 D}$, adeoque $aa^{\prime}$ non $>\BareRoot{\frac43 D}$; quare multo minus $D\gamma\gamma\ (=aa^{\prime}-(a\alpha+b\gamma)^2)$ maior quam $\frac43 D$ esse poterit. Hinc $\gamma$ erit aut $=0$, aut $=\pm1$.

I. Si $\gamma=0$, ex [3] sequitur esse aut $\alpha=1,\delta=1$, aut $\alpha=-1$, $\delta=-1$.\HistoricalFoot{}{19*}
\SourceLeaf{153}
In utroque casu fit ex [1] $a^{\prime}=a$, et ex [2] $b^{\prime}-b=\pm\beta a$. Sed $b$ non $>\frac12 a$, et $b^{\prime}$ non $>\frac12 a^{\prime}$, proin etiam non $>\frac12 a$. Quare aequatio $b^{\prime}-b=\pm\beta a$ consistere nequit, nisi fuerit

\emph{aut} $b=b^{\prime}$; unde sequeretur $c^{\prime}=\frac{b^{\prime}b^{\prime}+D}{a^{\prime}}=\frac{bb+D}{a}=c$, quare formae $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ identicae essent contra hyp.

\emph{aut} $b=-b^{\prime}=\pm\frac12 a$. In hoc etiam casu erit $c^{\prime}=c$ formaque $(a^{\prime},b^{\prime},c^{\prime})$ erit $(a,-b,c)$ \emph{i.\ e.} formae $(a,b,c)$ opposita. Simul patet formas has esse ancipites propter $2b=\pm a$.

II. Si $\gamma=\pm1$, fit ex [1] $a\alpha\alpha+c-a^{\prime}=\pm2b\alpha$. Sed $c$ non minor quam $a$, adeoque non minor quam $a^{\prime}$: hinc $a\alpha\alpha+c-a^{\prime}$ sive $2b\alpha$ certo non minor quam $a\alpha\alpha$. Quare quum $2b$ non sit maior quam $a$, erit $\alpha$ non minor quam $\alpha\alpha$; unde necessario aut $\alpha=0$, aut $=\pm1$.

1) Si $\alpha=0$, fit ex [1] $a^{\prime}=c$, et quoniam $a$ neque maior quam $c$, neque minor quam $a^{\prime}$, erit necessario $a^{\prime}=a=c$. Porro ex [3] fit $\beta\gamma=-1$, unde ex [2] $b+b^{\prime}=\pm\delta c=\pm\delta a$. Hinc simili modo ut in (I) sequitur esse

\emph{aut} $b=b^{\prime}$, in quo casu formae $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ forent identicae, contra hyp.

\emph{aut} $b=-b^{\prime}$, in quo casu formae $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ erunt oppositae.

2) Si $\alpha=\pm1$, ex [1] sequitur $\pm2b=a+c-a^{\prime}$. Quare quum neque $a$. neque $c<a^{\prime}$, erit $2b$ non $<a$, et non $<c$. Sed $2b$ etiam non $>a$. neque $>c$, unde necessario $\pm2b=a=c$, et hinc ex aequ.\ $\pm2b=a+c-a^{\prime}$, etiam $=a^{\prime}$. Fit igitur ex [2]
\[
b^{\prime}=a(\alpha\beta+\gamma\delta)+b(\alpha\delta+\beta\gamma)
\]
sive, propter $\alpha\delta-\beta\gamma=1$,
\[
b^{\prime}-b=a(\alpha\beta+\gamma\delta)+2b\beta\gamma=a(\alpha\beta+\gamma\delta\pm\beta\gamma)
\]
quare necessario, ut ante

\emph{aut} $b=b^{\prime}$, unde formae $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ identicae, contra hyp.

\emph{aut} $b=-b^{\prime}$, adeoque formae illae oppositae. Simul in hoc casu propter $a=\pm2b$, formae erunt ancipites.

Ex his omnibus colligitur, formas $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ proprie aequivalentes esse non posse nisi fuerint oppositae, simulque \emph{aut} ancipites, \emph{aut} $a=c=a^{\prime}=c^{\prime}$.
\SourceLeaf{154}
In hisce casibus formas $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ proprie aequivalere, vel a priori facile praevideri potuit; si enim formae sunt oppositae, improprie, et si insuper ancipites, etiam proprie aequivalentes esse debent; si vero $a=c$, forma $(\frac{D+(a-b)^2}{a},a-b,a)$ formae $(a,b,c)$ contigua et proin aequivalens erit; sed propter $D+bb=ac=aa$ fit $\frac{D+(a-b)^2}{a}=2a-2b$, forma vero $(2a-2b,a-b,a)$ est anceps; quare $(a,b,c)$ oppositae suae etiam proprie aequivalebit.

Aeque facile iam diiudicari potest, quando duae formae reductae $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ non oppositae improprie aequivalentes esse possint. Erunt enim impr.\ aequivalentes, si $(a,b,c)$, $(a^{\prime},-b^{\prime},c^{\prime})$, quae non identicae erunt, proprie sunt aequivalentes, et contra. Hinc patet, conditionem, sub qua \emph{illae} improprie sint aequivalentes, esse, ut sint identicae, insuperque aut ancipites aut $a=c$. --- Formae vero reductae quae neque identicae sunt neque oppositae, neque proprie neque improprie aequivalentes esse possunt.

\Needspace{8\baselineskip}
\Article{173}
\textsc{Problema.} \emph{Propositis duabus formis eiusdem determinantis negativi, $F$ et $F^{\prime}$, investigare utrum sint aequivalentes.}

\emph{Solutio.} Quaerantur duae formae reductae $f$, $f^{\prime}$ formis $F$, $F^{\prime}$ resp.\ proprie aequivalentes: si formae $f$, $f^{\prime}$ sunt proprie, vel improprie vel utroque modo aequivalentes, etiam $F$, $F^{\prime}$ erunt; si vero $f$, $f^{\prime}$ nullo modo aequivalentes sunt, etiam $F$, $F^{\prime}$ non erunt.

Ex art.\ praec.\ dari possunt quatuor casus:

1) Si $f$, $f^{\prime}$ neque identicae neque oppositae, $F$, $F^{\prime}$ nullo modo aequivalentes erunt.

2) Si $f$, $f^{\prime}$ sunt \emph{primo} vel identicae vel oppositae, et \emph{secundo} vel ancipites, vel terminos suos extremos aequales habent: $F$, $F^{\prime}$ tum proprie, tum improprie aequivalentes erunt.

3) Si $f$, $f^{\prime}$ sunt identicae, neque vero ancipites neque terminos extremos aequales habent: $F,F^{\prime}$ proprie tantum aequivalebunt.

4) Si $f$, $f^{\prime}$ sunt oppositae, neque vero ancipites, neque terminos extremos aequales habent: $F,F^{\prime}$ improprie tantum aequivalentes erunt.

\emph{Ex.} Formis $(41,35,30)$, $(7,18,47)$ quarum determinans $=-5$, reductae $(1,0,5)$, $(2,1,3)$ aequivalentes inveniuntur, quare illae nullo modo aequivalentes erunt. --- Formis vero $(23,38,63)$, $(15,20,27)$ aequivalet eadem
\SourceLeaf{155}
reducta $(2,1,3)$, quae quum simul sit anceps, formae $(23,38,63)$, $(15,20,27)$ tum proprie tum improprie aequivalebunt. --- Formis $(37,53,78)$, $(53,73,102)$, aequivalent reductae $(9,2,9)$, $(9,-2,9)$ quae quum sint oppositae, ipsarumque termini extremi aequales: formae propositae tam proprie quam improprie erunt aequivalentes.

\Needspace{8\baselineskip}
\Article{174}
Multitudo omnium formarum reductarum, determinantem datum $-D$ habentium, semper est finita, et, respectu numeri $D$, satis modica: formae hae ipsae vero duplici modo inveniri possunt. Designemus formas reductas determinantis $-D$ indefinite per $(a,b,c)$, ubi itaque omnes valores ipsorum $a,b,c$ determinari debent.

\emph{Methodus prima.} Accipiantur pro $a$ omnes numeri. tum positivi tum negativi non maiores quam $\surd{\frac43 D}$, quorum residuum quadraticum $-D$, et pro singulis $a$, fiat $b$ successive aequalis omnibus valoribus expr.\ $\surd{-D}\ (\mathrm{mod.}\ a)$, non maioribus quam $\frac12 a$, tum positive tum negative acceptis; $c$ vero pro singulis valoribus determinatis ipsorum $a,b$, ponatur $=\frac{D+bb}{a}$. Si quae formae hoc modo oriuntur in quibus $c<a$, hae erunt reiiciendae, reliquae autem manifesto erunt reductae.

\emph{Methodus secunda.} Accipiantur pro $b$ omnes numeri, tum positivi tum negativi, non maiores quam $\frac12\surd{\frac43 D}$, sive $\surd{\frac13 D}$; pro singulis $b$ resolvatur $bb+D$ omnibus quibus fieri potest modis in binos factores (etiam signorum diversitatis ratione habita) ambos ipso $2b$ non minores ponaturque alter factor, et quidem, quando factores sunt inaequales, minor $=a$, alter $=c$. Quum $a$ non erit $>\surd{\frac43 D}$, omnes formae quae hoc modo prodeunt, manifesto erunt reductae. --- Denique patet, nullam formam reductam dari posse quae non per utramque methodum inveniatur.

\emph{Ex.} Sit $D=85$. Hic limes valorum ipsius $a$ est $\surd{\frac{340}{3}}$ qui iacet inter $10$ et $11$. Numeri vero inter $1$ et $10$ (incl.) quorum residuum $-85$, sunt $1,2,5,10$. Unde habentur formae duodecim:
\[
\begin{gathered}
(1,0,85),\ (2,1,43),\ (2,-1,43),\ (5,0,17),\\
(10,5,11),\ (10.\,-5,11);\ (-1,0,-85),\ (-2,1,-43),\\
(-2,-1,-43).\ (-5,0,-17),\ (-10,5,-11,\ (-10,-5,-11).
\end{gathered}
\]
Per methodum alteram limes valorum ipsius $b$ habetur $\surd{\frac{85}{3}}$, qui situs est inter $5$ et $6$. Pro $b=0$, prodeunt formae
\SourceLeaf{156}\HistoricalHead{151}{R}{DETERMINANTES NEGATIVI.}
\[
(1,0,85),\ (-1,0,-85),\ (5,0,17),\ (-5,0,-17),
\]
pro $b=\pm1$ hae $(2,\pm1,43)$, $(-2,\pm1,-43)$.

Pro $b=\pm2$ nullae habentur, quia $89$ in duos factores, qui ambo non $<4$, resolvi nequit. Idem valet de $\pm3$, $\pm4$. Tandem pro $b=\pm5$, proveniunt
\[
(10,\pm5,11),\ (-10,\pm5.\,-11).
\]

\Needspace{8\baselineskip}
\Article{175}
Si ex omnibus formis reductis determinantis dati, formarum binarum, quae, licet non identicae, tamen proprie sunt aequivalentes, alterutra reiicitur: formae remanentes hac insigni proprietate erunt praeditae, ut, quaevis forma eiusdem determinantis alicui ex ipsis proprie sit aequivalens, et quidem unicae tantum (alias enim inter ipsas aliquae proprie aequivalentes forent). Unde patet, \emph{omnes formas eiusdem determinantis in totidem classes distribui posse quot formae remanserint}, referendo scilicet formas eidem reductae proprie aequivalentes in eandem classem. Ita pro $D=85$, remanent formae
\[
\begin{gathered}
(1,0,85),\ (2,1,43),\ (5,0,17),\ (10,5,11),\\
(-1,0.\,-84),\ (-2,1,-43).\ (-5,0,-17),\ (-10,5,-11)
\end{gathered}
\]
quare omnes formae determinantis $-85$ in octo classes distribui poterunt, prout formae primae, aut secundae etc.\ proprie aequivalent. Perspicuum vero est, formas in eadem classe locatas proprie aequivalentes fore, formas ex diversis classibus proprie aequivalentes esse non posse. Sed hoc argumentum de classificatione formarum infra multo fusius exsequemur. Hic unicam observationem adiicimus. Iam supra ostendimus, si determinans formae $(a,b,c)$ fuerit negativus $=-D$, $a$ et $c$ eadem signa habere (quia scilicet $ac=bb+D$ adeoque positivus); eadem ratione facile perspicitur, si formae $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ sint aequivalentes, omnes $a,c,a^{\prime},c^{\prime}$ eadem signa habituros. Si enim prior in posteriorem per substitut.\ $x=\alpha x^{\prime}+\varbeta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$ transit: erit $a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma=a^{\prime}$, hinc $aa^{\prime}=(a\alpha+b\varbeta)^2+D\gamma\gamma$, adeoque certo non negativus; quoniam vero neque $a$ neque $a^{\prime}=0$ esse potest, erit $aa^{\prime}$ positivus et proin signa ipsorum $a,a^{\prime}$ eadem.

Hinc manifestum est; formas quarum termini exteri sint positivi, ab iis quarum termini exteri sint negativi, prorsus esse separatas, sufficitque ex formis reductis eas tantum considerare quae terminos suos exteros positivos habent, nam
\SourceLeaf{157}
reliquae totidem sunt multitudine et ex illis oriuntur, tribuendo terminis exteris signa opposita; idemque valet de formis ex reductis reiiciendis et remanentibus.

\Needspace{8\baselineskip}
\Article{176}
Ecce itaque pro determinantibus quibusdam negativis tabulam formarum, secundum quas omnes reliquae eiusdem determinantis in classes distingui possunt; apponimus autem, ad annotat.\ art.\ praec., semissem tantum, scilicet eas quarum termini exteri positivi.
\[
\begin{array}{r|l}
\multicolumn{1}{r}{D}&\\
1&(1,0,1).\\
2&(1,0,2).\\
3&(1,0,3),\ (2,1,2).\\
4&(1,0,4),\ (2,0,2).\\
5&(1,0,5),\ (2,1,3).\\
6&(1,0,6),\ (2,0,3).\\
7&(1,0,7),\ (2,1,4).\\
8&(1,0,8),\ (2,0,4),\ (3,1,3).\\
9&(1,0,9),\ (2,1,5),\ (3.\,0,3).\\
10&(1,0,10),\ (2,0,5).\\
11&(1,0,11),\ (2,1,6),\ (3,1,4),\ (3,-1,4).\\
12&(1,0,12),\ (2,0,6),\ (3,0,4),\ (4,2,4).
\end{array}
\]
Superfluum foret hanc tabulam hic ulterius continuare. quippe quam infra multo aptius disponere docebimus.

Patet itaque, quamvis formam determinantis $-1$, formae $xx+yy$ proprie aequivalere, si ipsius termini exteri sint positivi, vel huic $-xx-yy$. si sint negativi; quamvis formam determinantis $-2$, cuius termini exteri positivi, formae $xx+2yy$ etc.; quamvis formam determinantis $-11$, cuius termini exteri positivi, alicui ex his $xx+11yy$, $2xx+2xy+6yy$, $3xx+2xy+4yy$, $3xx-2xy+4yy$ etc.

\Needspace{8\baselineskip}
\Article{177}
\textsc{Problema.} \emph{Habetur series formarum, quarum quaevis praecedenti a parte posteriori contigua: desideratur transformatio aliqua propria primae in formam quamcunque seriei.}

\SourceLeaf{158}
\emph{Solutio.} Sint formae $(a,b,a^{\prime})=F$; $(a^{\prime},b^{\prime},a^{\prime\prime})=F^{\prime}$; $(a^{\prime\prime},b^{\prime\prime},a^{\prime\prime\prime})=F^{\prime\prime}$; $(a^{\prime\prime\prime},b^{\prime\prime\prime},a^{\prime\prime\prime\prime})=F^{\prime\prime\prime}$ etc.\ Designentur $\frac{b+b^{\prime}}{a^{\prime}}$, $\frac{b^{\prime}+b^{\prime\prime}}{a^{\prime\prime}}$, $\frac{b^{\prime\prime}+b^{\prime\prime\prime}}{a^{\prime\prime\prime}}$ etc.\ respective per $h^{\prime},h^{\prime\prime},h^{\prime\prime\prime}$ etc.\ Sint indeterminatae formarum $F,F^{\prime},F^{\prime\prime}$ etc.\ $x,y$; $x^{\prime},y^{\prime}$; $x^{\prime\prime},y^{\prime\prime}$ etc.\ Ponatur $F$ transmutari
\[
\begin{array}{ll@{\qquad}l@{\qquad}l}
\text{in }F^{\prime}&\text{positis}&x=\alpha^{\prime}x^{\prime}+\beta^{\prime}y^{\prime},&y=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime}\\
F^{\prime\prime}&\ldots&x=\alpha^{\prime\prime}x^{\prime\prime}+\beta^{\prime\prime}y^{\prime\prime},&y=\gamma^{\prime\prime}x^{\prime\prime}+\delta^{\prime\prime}y^{\prime\prime}\\
F^{\prime\prime\prime}&\ldots&x=\alpha^{\prime\prime\prime}x^{\prime\prime\prime}+\beta^{\prime\prime\prime}y^{\prime\prime\prime},&y=\gamma^{\prime\prime\prime}x^{\prime\prime\prime}+\delta^{\prime\prime\prime}y^{\prime\prime\prime}\\
&&\text{etc.}&
\end{array}
\]
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{l@{\enspace}l@{\enspace}l}
\text{Tum quia }F\text{ transit in }F^{\prime}\text{ positis}&x=-y^{\prime},&y=x^{\prime}+h^{\prime}y^{\prime}\\
\hfill F^{\prime}\text{ in }F^{\prime\prime}\text{ positis}&x^{\prime}=-y^{\prime\prime},&y^{\prime}=x^{\prime\prime}+h^{\prime\prime}y^{\prime\prime}\\
\hfill F^{\prime\prime}\text{ in }F^{\prime\prime\prime}\text{ positis}&x^{\prime\prime}=-y^{\prime\prime\prime},&y^{\prime\prime}=x^{\prime\prime\prime}+h^{\prime\prime\prime}y^{\prime\prime\prime}\text{ etc. (art.\ 160)}
\end{array}
\]
}
facile eruetur sequens algorithmus (art.\ 159):
\[
\begin{array}{ll@{\qquad}ll}
\alpha^{\prime}=0&\beta^{\prime}=-1&\gamma^{\prime}=1&\delta^{\prime}=h^{\prime}\\
\alpha^{\prime\prime}=\beta^{\prime}&\beta^{\prime\prime}=h^{\prime\prime}\beta^{\prime}-\alpha^{\prime}&\gamma^{\prime\prime}=\delta^{\prime}&\delta^{\prime\prime}=h^{\prime\prime}\delta^{\prime}-\gamma^{\prime}\\
\alpha^{\prime\prime\prime}=\beta^{\prime\prime}&\beta^{\prime\prime\prime}=h^{\prime\prime\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}&\gamma^{\prime\prime\prime}=\delta^{\prime\prime}&\delta^{\prime\prime\prime}=h^{\prime\prime\prime}\delta^{\prime\prime}-\gamma^{\prime\prime}\\
\alpha^{\prime\prime\prime\prime}=\beta^{\prime\prime\prime}&\beta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\beta^{\prime\prime\prime}-\alpha^{\prime\prime\prime}&\gamma^{\prime\prime\prime\prime}=\delta^{\prime\prime\prime}&\delta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\delta^{\prime\prime\prime}-\gamma^{\prime\prime\prime}\\
&\text{etc.}&&
\end{array}
\]
sive
\[
\begin{array}{ll@{\qquad}ll}
\alpha^{\prime}=0&\beta^{\prime}=-1&\gamma^{\prime}=1&\delta^{\prime}=h^{\prime}\\
\alpha^{\prime\prime}=\beta^{\prime}&\beta^{\prime\prime}=h^{\prime\prime}\beta^{\prime}&\gamma^{\prime\prime}=\delta^{\prime}&\delta^{\prime\prime}=h^{\prime\prime}\delta^{\prime}-1\\
\alpha^{\prime\prime\prime}=\beta^{\prime\prime}&\beta^{\prime\prime\prime}=h^{\prime\prime\prime}\beta^{\prime\prime}-\beta^{\prime}&\gamma^{\prime\prime\prime}=\delta^{\prime\prime}&\delta^{\prime\prime\prime}=h^{\prime\prime\prime}\delta^{\prime\prime}-\delta^{\prime}\\
\alpha^{\prime\prime\prime\prime}=\beta^{\prime\prime\prime}&\beta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\beta^{\prime\prime\prime}-\beta^{\prime\prime}&\gamma^{\prime\prime\prime\prime}=\delta^{\prime\prime\prime}&\delta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\delta^{\prime\prime\prime}-\delta^{\prime\prime}\\
&\text{etc.}&&
\end{array}
\]

Omnes has transformationes esse proprias tum ex ipsarum formatione tum ex art.\ 159 nullo negotio deduci potest.

Algorithmus hic perquam simplex et ad calculum expeditus, algorithmo in art.\ 27 exposito est analogus, ad quem etiam reduci potest\HistoricalNote{*)}{Erit scilicet in signis art.\ 27, $\beta^n=\pm[-h^{\prime\prime},h^{\prime\prime\prime},-h^{\prime\prime\prime\prime}\ldots\pm h^n]$ ubi signa ambigue posita, esse debent $-\,-$; $-\,+$; $+\,-$; $+\,+$; prout $n$ formae $4k+0$; $1$; $2$; $3$, et
\[
\delta^n=\pm[h^{\prime},-h^{\prime\prime},h^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp\ldotp\pm h^n]
\]
ubi signa ambigua esse debent $+\,-$; $+\,+$; $-\,-$; $-\,+$, prout $n$ formae $4k+0$; $1$; $2$; $3$. Sed hoc, quod quivis facile ipse confirmare poterit, fusius exsequi, nobis brevitas non permittit.}. Ceterum solutio
\SourceLeaf{159}
haec ad formas determinantis negativi non est restricta, sed ad omnes casus patet, si modo nullus numerorum $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ etc.\ $=0$.

\Needspace{8\baselineskip}
\Article{178}
\textsc{Problema.} \emph{Propositis duabus formis $F$, $f$, eiusdem determinantis negativi, proprie aequivalentibus: invenire transformationem aliquam propriam alterius in alteram.}

\emph{Sol.} Supponamus formam $F$ esse $(A,B,A^{\prime})$ et per methodum art.\ 171 inventam esse progressionem formarum $(A^{\prime},B^{\prime},A^{\prime\prime})$, $(A^{\prime\prime},B^{\prime\prime},A^{\prime\prime\prime})$ etc.\ usque ad $(A^m,B^m,A^{m+1})$, quae sit reducta: similiterque $f$ esse $(a,b,a^{\prime})$ et per eandem methodum inventam seriem $(a^{\prime},b^{\prime},a^{\prime\prime})$, $(a^{\prime\prime},b^{\prime\prime},a^{\prime\prime\prime})$ usque ad $(a^n,b^n,a^{n+1})$, quae sit reducta. Tum duo casus locum habere possunt.

I. Si formae $(A^m,B^m,A^{m+1})$, $(a^n,b^n,a^{n+1})$ sunt aut identicae, aut oppositae simulque ancipites. Tum formae $(A^{m-1},B^{m-1},A^m)$, $(a^n,-b^{n-1},a^{n-1})$ erunt contiguae (designante $A^{m-1}$ terminum progressionis $A,A^{\prime},A^{\prime\prime}\ldots A^m$ penultimum, similiaque $B^{m-1}$, $a^{n-1}$, $b^{n-1}$). Nam $A^m=a^n$, $B^{m-1}\equiv-B^m\ (\mathrm{mod.}\ A^m)$, $b^{n-1}\equiv-b^n\ (\mathrm{mod.}\ a^n\text{ sive }A^m)$, unde $B^{m-1}-b^{n-1}\equiv b^n-B^m$ adeoque $\equiv0$, si formae $(A^m,B^m,A^{m+1})$, $(a^n,b^n,a^{n+1})$ sunt identicae, et $\equiv2b^n$ adeoque $\equiv0$, si sunt oppositae et ancipites. Quare in progressione formarum
\[
\begin{gathered}
(A,B,A^{\prime}),\ (A^{\prime},B^{\prime},A^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(A^{m-1},B^{m-1},A^m),\\
(a^n,-b^{n-1},a^{n-1}),\ (a^{n-1},-b^{n-2},a^{n-2})\ldots(a^{\prime},-b,a),\ (a,b,a^{\prime})
\end{gathered}
\]
quaevis forma praecedenti contigua erit, adeoque per art.\ praec.\ transformatio propria primae $F$ in ultimam $f$ inveniri poterit.

II. Si formae $(A^m,B^m,A^{m+1})$, $(a^n,b^n,a^{n+1})$ non identicae, sed oppositae simulque $A^m=A^{m+1}=a^n=a^{n+1}$. Tum progressio formarum
\[
\begin{gathered}
(A,B,A^{\prime}),\ (A^{\prime},B^{\prime},A^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(A^m,B^m,A^{m+1}),\\
(a^n,-b^{n-1},a^{n-1}),\ (a^{n-1},-b^{n-2},a^{n-2})\ldotp\ldotp\ldotp\ldotp(a^{\prime},-b,a),\ (a,b,a^{\prime})
\end{gathered}
\]
eadem proprietate erit praedita. Nam $A^{m+1}=a^n$, et $B^m-b^{n-1}=-(b^n+b^{n-1})$ per $a^n$ divisibilis. Unde per art.\ praec.\ invenietur transformatio propria formae primae $F$ in ultimam $f$.

\SourceLeaf{160}
\emph{Ex.} Ita pro formis $(23.\,38,63)$, $(15,20,27)$ habetur progressio
\[
\begin{gathered}
(23,38,63).\ (63,25,10),\ (10,5,3),\ (3,1.\,2),\\
(2.\,-7,27),\ (27,-20,15),\ (15,20,27)
\end{gathered}
\]
quare
\[
h^{\prime}=1,\quad h^{\prime\prime}=3,\quad h^{\prime\prime\prime}=2,\quad h^{\prime\prime\prime\prime}=-3,\quad h^{\prime\prime\prime\prime\prime}=-1,\quad h^{\prime\prime\prime\prime\prime\prime}=0.
\]
Hinc deducitur transformatio formae $23xx+76xy+63yy$ in $15tt+40tu+27uu$ haec: $x=-13t-18u$, $y=8t+11u$.

Ex solutione hac nullo negotio sequitur solutio problematis: \emph{Si formae $F,f$ improprie sunt aequivalentes, invenire transformationem impropriam formae $F$ in $f$.} Sit enim $f=att+2btu+a^{\prime}uu$ eritque forma opposita $app-2bpq+a^{\prime}qq$ formae $F$ proprie aequivalens. Quaeratur transformatio propria formae $F$ in illam, $x=\alpha p+\beta q$, $y=\gamma p+\delta q$, patetque $F$ transire in $f$ positis $x=\alpha t-\beta u$, $y=\gamma t-\delta u$, hancque transformationem fore impropriam.

Quodsi igitur formae $F,f$ tam proprie quam improprie sunt aequivalentes: inveniri poterit tam transformatio propria aliqua quam impropria.

\Needspace{8\baselineskip}
\Article{179}
\textsc{Problema.} \emph{Si formae $F$, $f$ sunt aequivalentes: invenire omnes transformationes formae $F$ in $f$.}

\emph{Sol.} Si formae $F$, $f$ unico tantum modo sunt aequivalentes \emph{i.\ e.} proprie tantum vel improprie tantum: quaeratur per art.\ praec.\ transformatio una formae $F$ in $f$, patetque alias quam quae huic sint similes dari non posse. Si vero formae $F$, $f$ tam proprie quam improprie aequivalent, quaerantur duae transformationes, altera propria, altera impropria. Iam sit forma $F=(A,B,C)$, $BB-AC=-D$, numerorumque $A,2B,C$ divisor communis maximus $=m$. Tum ex art.\ 162 patet, in priori casu omnes transformationes formae $F$ in $f$ ex una transformatione, in posteriori omnes proprias ex propria omnesque improprias ex impropria deduci posse, si modo omnes solutiones aequationis $tt+Duu=mm$ habeantur. His igitur inventis problema erit solutum.

Habetur autem $D=AC-BB$, $4D=4AC-4BB$, quare $\frac{4D}{mm}=4\frac{AC}{mm}-(\frac{2B}{m})^2$ erit integer. Iam si

1) $\frac{4D}{mm}>4$, erit $D>mm$: quare in $tt+Duu=mm$, $u$ necessario debebit esse $=0$, adeoque $t$ alios valores quam $+m$, et $-m$ habere nequit. Hinc
\SourceLeaf{161}
si $F$, $f$ unico tantum modo aequivalentes sunt et transformatio aliqua
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
praeter hanc ipsam quae prodit ex $t=m$ (art.\ 162), et hanc
\[
x=-\alpha x^{\prime}-\beta y^{\prime},\quad y=-\gamma x^{\prime}-\delta y^{\prime}
\]
aliae locum habere non possunt. Si vero $F$, $f$ tum proprie tum improprie aequivalent, atque propria aliqua transformatio habetur
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
impropriaque
\[
x=\alpha^{\prime}x^{\prime}+\beta^{\prime}y^{\prime},\quad y=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime}
\]
praeter illam (ex $t=m$) et hancce
\[
x=-\alpha x^{\prime}-\beta y^{\prime},\ y=-\gamma x^{\prime}-\delta y^{\prime}\ (\text{ex }t=-m)
\]
alia propria non dabitur; similiterque nulla impropria praeter
\[
\begin{gathered}
x=\alpha^{\prime}x^{\prime}+\beta^{\prime}y^{\prime},\quad y=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime};\\
\text{et }x=-\alpha^{\prime}x^{\prime}-\beta^{\prime}y^{\prime},\quad y^{\prime}=-\gamma^{\prime}x^{\prime}-\delta^{\prime}y^{\prime}
\end{gathered}
\]

2) Si $\frac{4D}{mm}=4$, sive $D=mm$, aequatio $tt+Duu=mm$ quatuor solutiones admittet $t,u;=m,0;\ -m,0;\ 0,1;\ 0,-1$. Hinc si $F$, $f$ unico tantum modo aequivalentes et transformatio aliqua
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
\emph{quatuor} omnino transformationes dabuntur,
\[
x=\pm\alpha x^{\prime}\pm\beta y^{\prime},\quad y=\pm\gamma x^{\prime}\pm\delta y^{\prime}
\]
\[
\begin{aligned}
x&=\mp\frac{\alpha B+\gamma C}{m}x^{\prime}\mp\frac{\beta B+\delta C}{m}y^{\prime},\\
y&=\pm\frac{\alpha A+\gamma B}{m}x^{\prime}\pm\frac{\beta A+\delta B}{m}y^{\prime}
\end{aligned}
\]

Si vero $F$, $f$ duobus modis aequivalent, sive praeter transformationem illam datam alia ipsi dissimilis habetur: haec quoque suppeditabit quatuor illis dissimiles, ita ut \emph{octo} transformationes habeantur. --- Ceterum facile demonstrari potest in hoc casu $F$, $f$ semper revera duobus modis aequivalere. Nam quum $D=mm=AC-BB$, $m$ etiam ipsum $B$ metietur. Formae $(\frac{A}{m},\frac{B}{m},\frac{C}{m})$ determinans erit $=-1$, quare formae $(1,0,1)$ vel huic $(-1,0,-1)$ erit aequivalens,

%% ---- begin sections/source/physical162_171.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{162}
Facile vero perspicitur, per eandem transformationem, per quam $(\frac{A}{m},\frac{B}{m},\frac{C}{m})$ transeat in $(\pm1,0,\pm1)$, formam $(A,B,C)$ transire in $(\pm m,0,\pm m)$, ancipitem. Quare forma $(A,B,C)$. ancipiti aequivalens, cuivis formae, cui aequivalet, tum proprie tum improprie aequivalebit.

3) Si $\frac{4D}{mm}=3$, sive $4D=3mm$. Tum $m$ erit par omnesque solutiones aequationis $tt+Duu=mm$ erunt sex,
\[
t,u;=m,0;\;-m,0;\;\tfrac12m,1;\;-\tfrac12m,-1;\;\tfrac12m,-1;\;-\tfrac12m,1
\]
Si itaque duae transformationes dissimiles formae $F$ in $f$ habentur,
\[
\begin{aligned}
x&=\alpha x^{\prime}+\beta y^{\prime},& y&=\gamma x^{\prime}+\delta y^{\prime}\\
x&=\alpha^{\prime}x^{\prime}+\beta^{\prime}y^{\prime},& y&=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime}
\end{aligned}
\]
habebuntur duodecim transformationes, scilicet sex priori similes
\[
x=\pm\alpha x^{\prime}\pm\beta y^{\prime},\quad y=\pm\gamma x^{\prime}\pm\delta y^{\prime}
\]
\[
\begin{aligned}
x&=\pm(\tfrac12\alpha-\tfrac{\alpha B+\gamma C}{m})x^{\prime}\pm(\tfrac12\beta-\tfrac{\beta B+\delta C}{m})y^{\prime}\\
y&=\pm(\tfrac12\gamma+\tfrac{\alpha A+\gamma B}{m})x^{\prime}\pm(\tfrac12\delta+\tfrac{\beta A+\delta B}{m})y^{\prime}
\end{aligned}
\]
\[
\begin{aligned}
x&=\pm(\tfrac12\alpha+\tfrac{\alpha B+\gamma C}{m})x^{\prime}\pm(\tfrac12\beta+\tfrac{\beta B+\delta C}{m})y^{\prime}\\
y&=\pm(\tfrac12\gamma-\tfrac{\alpha A+\gamma B}{m})x^{\prime}\pm(\tfrac12\delta-\tfrac{\beta A+\delta B}{m})y^{\prime}
\end{aligned}
\]
et sex posteriori similes, quae ex his nascuntur ponendo pro $\alpha$, $\beta$, $\gamma$, $\delta$ hos $\alpha^{\prime}$, $\beta^{\prime}$, $\gamma^{\prime}$, $\delta^{\prime}$.

Quod vero in hoc casu semper $F,f$ utroque modo aequivalent, ita demonstramus. Formae $(\frac{2A}{m},\frac{2B}{m},\frac{2C}{m})$ determinans erit $=-\frac{4D}{mm}=-3$. adeoque haec forma (art. 176) aut formae $(\pm1,0,\pm3)$ aut huic $(\pm2,\pm1,\pm2)$ aequivalens. Unde facile perspicitur, formam $(A,B,C)$ aut formae $(\pm\tfrac12m,0,\pm\tfrac32m)$ aut huic $(\pm m,\tfrac12m,\pm m)$\HistoricalNote{*)}{Demonstrari potest, formam $(A,B,C)$ necessario posteriori aequivalere: sed hoc hic non necessarium.} quae ambae sunt ancipites, aequivalere adeoque, cuivis aequivalenti, utroque modo.

4) Si supponitur $\frac{4D}{mm}=2$, fit $(\frac{2B}{m})^2=4\frac{AC}{mm}-2$, adeoque $\equiv2\ (\mathrm{mod.}\ 4)$.
\SourceLeaf{163}
Sed quum nullum quadratum esse possit $\equiv2\ (\mathrm{mod.}\ 4)$, hic casus locum habere nequit.

5) Supponendo $\frac{4D}{mm}=1$, fit $(\frac{2B}{m})^2=4\frac{AC}{mm}-1\equiv-1\ (\mathrm{mod.}\ 4)$. Quod quum impossibile sit, etiam hic casus nequit locum habere.

Ceterum quum $D$ neque $=0$, neque negativus sit, alii casus praeter enumeratos dari non possunt.

\Needspace{8\baselineskip}
\Article{180}
\textsc{Problema.} \textit{Invenire omnes repraesentationes numeri dati $M$ per formam $axx+2bxy+cyy\ldots F$, determinantis negativi $-D$, in quibus $x,y$ valores inter se primos nanciscantur.}

\textit{Sol.} Ex art. 154 patet, $M$ eo quo requiritur modo repraesentari non posse, nisi $-D$ sit resid. quadr. ipsius $M$. Investigentur itaque primo omnes valores diversi (\textit{i. e.} incongrui) expr. $\surd-D\ (\mathrm{mod.}\ M)$, qui sint $N,-N,N^{\prime},-N^{\prime},N^{\prime\prime},-N^{\prime\prime}$ etc.; quo simplicior evadat calculus, omnes $N,N^{\prime}$ etc. ita determinari possunt, ut non sint $>\tfrac12M$. Iam quoniam quaevis repraesentatio ad aliquem horum valorum pertinere debet, singuli seorsim considerentur.

Si formae $F,(M,N,\frac{D+NN}{M})$ non sunt proprie aequivalentes, nulla repraesentatio ipsius $M$ ad valorem $N$ pertinens dari potest (art. 168). Si vero sunt, investigetur transformatio propria formae $F$ in
\[
Mx^{\prime}x^{\prime}+2Nx^{\prime}y^{\prime}+\frac{D+NN}{M}y^{\prime}y^{\prime}
\]
quae sit
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
eritque $x=\alpha,y=\gamma$ repraesentatio numeri $M$ per $F$ ad $N$ pertinens. Sit div. comm. max. numerorum $A,2B,C,=m$ distinguanturque tres casus (art. praec.):

1) Si $\frac{4D}{mm}>4$, aliae repraesentationes ad $N$ pertinentes quam hae \textit{duae} $x=\alpha,y=\gamma$; $x=-\alpha,y=-\gamma$ non dabuntur (artt. 169, 179).

2) Si $\frac{4D}{mm}=4$, habebuntur \textit{quatuor} repraesentationes
\[
x=\pm\alpha,\quad y=\pm\gamma;\quad x=\mp\frac{\alpha B+\gamma C}{m},\quad y=\pm\frac{\alpha A+\gamma B}{m}
\]
3) Si $\frac{4D}{mm}=3$, habebuntur \textit{sex} repraesentationes
\SourceLeaf{164}
\[
\begin{aligned}
x&=\pm\alpha,&y&=\pm\gamma;\\
x&=\pm(\tfrac12\alpha-\tfrac{\alpha B+\gamma C}{m}),&y&=\pm(\tfrac12\gamma+\tfrac{\alpha A+\gamma B}{m})\\
x&=\pm(\tfrac12\alpha+\tfrac{\alpha B+\gamma C}{m}),&y&=\pm(\tfrac12\gamma-\tfrac{\alpha A+\gamma B}{m})
\end{aligned}
\]
Eodem modo quaerendae sunt repraesentationes ad valores $-N.N^{\prime},-N^{\prime}$ etc. pertinentes.

\Needspace{8\baselineskip}
\Article{181}
Investigatio repraesentationum numeri $M$ per formam $F$, in quibus $x,y$ valores inter se non primos habent, ad casum iam consideratum facile reduci potest. Fiat talis repraesentatio ponendo $x=\mu e,y=\mu f$, ita ut $\mu$ sit div. comm. max. ipsorum $\mu e,\mu f$, sive $e,f$ inter se primi. Tum erit $M=\mu\mu(Aee+2Bef+Cff)$ adeoque per $\mu\mu$ divisibilis; substitutio vero $x=e,y=f$ erit repraesentatio numeri $\frac{M}{\mu\mu}$ per formam $F$, in qua $x,y$ valores inter se primos habent. Si itaque $M$ per nullum quadratum (praeter 1) divisibilis est, \textit{e. g.} si est numerus primus: tales repraesentationes ipsius $M$ non dabuntur. Si vero $M$ divisores quadraticos implicat, sint hi $\mu\mu,\nu\nu,\pi\pi$, etc. Quaerantur primo omnes repraesentationes numeri $\frac{M}{\mu\mu}$ per formam $(A,B,C)$, in quibus $x,y$ valores inter se primos habent, qui valores si per $\mu$ multiplicantur, praebebunt omnes repraesentationes ipsius $M$, in quibus div. comm. max. numerorum $x,y$ est $\mu$. Simili modo omnes repraesentationes ipsius $\frac{M}{\nu\nu}$, in quibus valores ipsorum $x,y$ inter se primi sunt, praebebunt omnes repraesentationes ipsius $M$, in quibus div. comm. max. valorum ipsorum $x,y$ est $\nu$ etc.

Palam igitur est, per praecepta praecedentia omnes repraesentationes numeri dati per formam datam determinantis negativi inveniri posse.

\Needspace{12\baselineskip}
\begin{center}
\textit{Applicationes speciales ad discerptionem numerorum in quadrata duo, in quadratum simplex et duplex, in simplex et triplex.}
\end{center}

\Needspace{8\baselineskip}
\Article{182}
Descendimus ad quosdam casus particulares, tum propter insignem ipsorum elegantiam tum propter assiduam operam ab ill. Eulero ipsis impensam, unde classicam quasi dignitatem sunt nacti.

I. Per formam $xx+yy$ ita repraesentari ut $x$ ad $y$ sit primus (sive in
\SourceLeaf{165}
duo quadrata inter se prima discerpi) nullus numerus potest nisi cuius residuum quadraticum est $-1$, tales vero numeri, positive accepti, omnes poterunt. Sit $M$ talis numerus, omnesque valores expr. $\surd-1\ (\mathrm{mod.}\ M)$ hi: $N,-N,N^{\prime},-N^{\prime},N^{\prime\prime},-N^{\prime\prime}$ etc. Tum per art. 176 forma $(M,N,\frac{NN+1}{M})$ formae $(1,0,1)$ proprie aequivalens erit. Sit transformatio aliqua propria huius in illam, $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$, eruntque repraesentationes numeri $M$ per formam $xx+yy$ ad $N$ pertinentes hae quatuor\HistoricalNote{*)}{Patet enim, hunc casum sub (2) art. {180} contentum esse.}: $x=\pm\alpha,y=\pm\gamma$; $x=\mp\gamma,y=\pm\alpha$.

Quum forma $(1,0,1)$ sit anceps, patet, etiam formam $(M,-N,\frac{NN+1}{M})$ ipsi proprie aequivalentem fore, illamque proprie in hanc transmutari positis $x=\alpha x^{\prime}-\beta y^{\prime}$, $y=-\gamma x^{\prime}+\delta y^{\prime}$. Hinc derivantur quatuor repraesentationes ipsius $M$ ad $-N$ pertinentes, $x=\pm\alpha,y=\mp\gamma$; $x=\pm\gamma,y=\pm\alpha$. Manifestum itaque est, octo repraesentationes ipsius $M$ dari, quarum semissis altera ad $N$, altera ad $-N$ pertineat; sed hae omnes \textit{unicam} tantummodo discerptionem numeri $M$ in duo quadrata exhibent, $M=\alpha\alpha+\gamma\gamma$, siquidem ad quadrata ipsa tantum, neque vero ad ordinem radicumve signa spectamus.

Quodsi itaque alii valores expr. $\surd-1\ (\mathrm{mod.}\ M)$ praeter $N$ et $-N$ non dantur, quod \textit{e. g.} evenit, quando $M$ est numerus primus, $M$ unico tantum modo in duo quadrata inter se prima resolvi poterit Iam quum $-1$ sit residuum quadraticum cuiusvis numeri primi formae $4n+1$ (art. 108), manifestoque numerus primus in duo quadrata inter se non prima discerpi nequeat, habemus theorema:

\textit{Quivis numerus primus formae $4n+1$ in duo quadrata decomponi potest, et quidem unico tantum modo.}
\[
\begin{gathered}
1=0+1,\quad5=1+4,\quad13=4+9,\quad17=1+16,\\
29=4+25,\quad37=1+36,\quad41=16+25,\quad53=4+49,\\
61=25+36,\quad73=9+64,\quad89=25+64,\quad97=16+81\quad\text{etc.}
\end{gathered}
\]
Theorema hoc elegantissimum iam Fermatio notum fuit. sed ab ill. Eulero primo demonstratum est, \textit{Comm. nov. Petr. T.}\ V, \textit{ad annos} 1754, 1755, \textit{p.}\ 3 sqq. In \textit{T.}\ IV, diss. exstat ad idem argumentum pertinens, \textit{p.}\ 3 sqq., sed tum rem penitus nondum absolverat, vid. imprimis art. 27.

\SourceLeaf{166}
Si igitur numerus aliquis formae $4n+1$ aut pluribus modis aut nullo modo in duo quadrata resolvi potest, certo non erit primus.

Vice versa autem, si expr. $\surd-1\ (\mathrm{mod.}\ M)$ praeter $N$ et $-N$ alios adhuc valores habet, aliae adhuc repraesentationes ipsius $M$ dabuntur, ad hos pertinentes. In hoc itaque casu $M$ pluribus modis in duo quadrata resolvi poterit \textit{e. g.} $65=1+64=16+49$, $221=25+196=100+121$.

Repraesentationes reliquae, in quibus $x,y$ valores obtinent non primos inter se, per methodum nostram generalem facile inveniri possunt. Observamus tantummodo, si numerus aliquis factores formae $4n+3$ involvens, per nullam divisionem per quadratum ab his liberari possit (quod fiet, si aliquis aut plures talium factorum \textit{dimensionem imparem} habet), hunc nullo modo in duo quadrata resolvi posse\HistoricalNote{*)}{Si numerus $M=2^{\mu}Sa^{\alpha}b^{\beta}c^{{\gamma}}\ldots$ ita ut $a,b,c$ etc. sint numeri primi inaequales formae $4n+1$, atque $S$ productum ex omnibus factoribus primis ipsius $M$ formae $4n+3$ (ad quam formam quivis numerus positivus reduci potest, faciendo $\mu=0$ quando $M$ est impar, et $S=1$ quando $M$ nullos factores formae $4n+3$ implicat): $M$ \textit{nullo modo} in duo quadrata resolvi poterit, si $S$ est non-quadratus; si vero $S$ est quadratus, dabuntur $\tfrac12(\alpha+1)(\beta+1)(\gamma+1)$ etc. discerptiones ipsius $M$, quando aliquis numerorum $\alpha,\beta,\gamma$ etc. est impar, aut $\tfrac12(\alpha+1)(\beta+1)(\gamma+1)\text{ etc.}+\tfrac12$, quando omnes $\alpha,\beta,\gamma$ etc. sunt pares (siquidem ad quadrata ipsa tantum respicitur). Qui in calculo combinationum aliquantum sunt versati, demonstrationem huius theorematis (cui, perinde ut aliis \textit{particularibus}. immorari nobis non licet) ex theoria nostra generali haud difficulter eruere poterunt. Cf. art. 105.}.

II. Per formam $xx+2yy$ nullus numerus, cuius non-residuum $-2$. ita repraesentari potest, ut $x$ ad $y$ sit primus, reliqui omnes poterunt. Sit $-2$ residuum numeri $M$, atque $N$ valor aliquis expr. $\surd-2\ (\mathrm{mod.}\ M)$. Tum per art. 176 formae $(1,0,2)$, $(M,N,\frac{NN+2}{M})$ proprie aequivalentes erunt. Transeat illa proprie in hanc ponendo $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$, eritque $x=\alpha,y=\gamma$ repraesentatio numeri $M$ ad $N$ pertinens. Praeter quam et hanc $x=-\alpha,y=-\gamma$ aliae ad $N$ non pertinebunt (art. 180).

Simili modo, ut supra, perspicitur, repraesentationes $x=\pm\alpha,y=\mp\gamma$ ad valorem $-N$ pertinere. Omnes vero hae quatuor repraesentationes unicam tantum discerptionem ipsius $M$ in quadratum et quadratum duplex exhibent, et si praeter $N$ et $-N$ alii valores expr. $\surd-2\ (\mathrm{mod.}\ M)$ non dantur, aliae discerptiones non dabuntur. Hinc adiumento proposs. art. 116 facile deducitur theorema:

\SourceLeaf{167}
\textit{Quivis numerus primus formae $8n+1$ vel $8n+3$ in quadratum et quadratum duplex decomponi potest et quidem unico tantum modo.}
\[
\begin{gathered}
1=1+0,\quad3=1+2,\quad11=9+2,\quad17=9+8,\\
19=1+18,\quad41=9+32.\quad43=25+18,\quad59=9+50,\\
67=49+18,\quad73=1+72,\quad83=81+2,\\
89=81+8,\quad97=25+72\quad\text{etc.}
\end{gathered}
\]
Etiam hoc theorema, uti plura similia, Fermatio innotuit: sed ill. La Grange primus demonstrationem dedit, \textit{Suite des recherches d'Arithmétique}, Nouv. Mém. de l'Ac. de Berlin 1775, p. 323 sqq. Multa ad idem argumentum pertinentia iam ill. Euler absolverat, \textit{Specimen de usu observationum in mathesi pura} Comm. nov. Petr. T. VI p. 185 sqq. Sed demonstratio completa theorematis semper ipsius industriam elusit, p. 220. Conf. etiam diss. in T. VIII (ad annos 1760, 1761), \textit{Supplementum quorundam theorematum arithmeticorum}, sub fin.

III. Per methodum similem demonstratur, quemvis numerum, cuius residuum quadr. sit $-3$, repraesentari posse aut per formam $xx+3yy$, aut per hanc $2xx+2xy+2yy$, ita ut valor ipsius $x$ ad valorem ipsius $y$ sit primus. Quare quum $-3$ sit residuum omnium numerorum primorum formae $3n+1$ (art. 119) manifestoque per formam $2xx+2xy+2yy$ numeri \textit{pares} tantum repraesentari possint: eodem modo ut supra habetur theorema:

\textit{Quivis numerus primus formae $3n+1$ in quadratum et quadratum triplex decomponi potest, et quidem unico tantum modo.}
\[
\begin{gathered}
1=1+0,\quad7=4+3,\quad13=1+12,\quad19=16+3,\\
31=4+27,\quad37=25+12,\quad43=16+27,\quad61=49+12,\\
67=64+3,\quad73=25+48\quad\text{etc.}
\end{gathered}
\]
Demonstrationem huius theorematis ill. Euler primus tradidit in commentatione modo laudata, \textit{Comm. nov. Petr. T.}\ VIII, \textit{p.}\ 105 sqq.

Simili modo ulterius progredi et \textit{e. g.} ostendere possemus, quemvis numerum primum formae $20n+1$, vel $20n+3$, vel $20n+7$, vel $20n+9$ (quippe quorum residuum $-5$) per alterutram formam $xx+5yy$, $2xx+2xy+3yy$ repraesentari posse, et quidem numeros primos formae $20n+1$ et $20n+9$ per priorem, primos formae $20n+3,20n+7$ per posteriorem, nec non dupla primorum formae $20n+1,20n+9$ per formam $2xx+2xy+3yy$, dupla primorum formae $20n+3,20n+7$ per formam $xx+5yy$: sed hanc propositionem infinitasque alias particulares quivis proprio marte ex praecedentibus et infra
\SourceLeaf{168}
tradendis derivare poterit. --- Transimus itaque ad \textit{formas determinantis positivi}, et quum harum indoles prorsus alia sit, quando determinans est quadratus, alia, quando non-quadratus: formas determinantis quadrati hic primo excludimus posteaque seorsim considerabimus.

\Needspace{12\baselineskip}
\begin{center}
\textit{De formis determinantis positivi non-quadrati.}
\end{center}

\Needspace{8\baselineskip}
\Article{183}
\textsc{Problema.} \textit{Proposita forma quacunque $(a,b,a^{\prime})$, cuius determinans positivus non-quadratus $=D$: invenire formam huic proprie aequivalentem, $(A,B,C)$, in qua $B$ sit positivus et $<\surd D$; $A$ vero si est positivus, vel $-A$, si $A$ negativus, inter $\surd D+B$ et $\surd D-B$ situs.}

\textit{Sol.} Supponimus in forma proposita utramque conditionem nondum locum habere; alioquin enim aliam formam quaerere opus non esset. Porro observamus, in forma determinantis \textit{non-quadrati} terminum primum vel ultimum $=0$ esse non posse (art. 171 ann.). Sit $b^{\prime}\equiv-b\ (\mathrm{mod.}\ a^{\prime})$ atque intra limites $\surd D$ et $\surd D\mp a^{\prime}$ situs (accepto signo superiori quando $a^{\prime}$ positivus, inferiori quando est negativus) quod fieri posse simili ratione ut art. 3, facile demonstratur, ponaturque $\frac{b^{\prime}b^{\prime}-D}{a^{\prime}}=a^{\prime\prime}$, qui erit integer, quia $b^{\prime}b^{\prime}-D\equiv bb-D\equiv aa^{\prime}\equiv0\ (\mathrm{mod.}\ a^{\prime})$. Iam si $a^{\prime\prime}<a^{\prime}$, fiat denuo $b^{\prime\prime}\equiv-b^{\prime}\ (\mathrm{mod.}\ a^{\prime\prime})$ et inter $\surd D$ et $\surd D\mp a^{\prime\prime}$ situs (prout $a^{\prime\prime}$ positivus vel negativus) et $\frac{b^{\prime\prime}b^{\prime\prime}-D}{{a^{\prime\prime}}}=a^{\prime\prime\prime}$. Si hic iterum $a^{\prime\prime\prime}<a^{\prime\prime}$, sit rursus $b^{\prime\prime\prime}\equiv-b^{\prime\prime}\ (\mathrm{mod.}\ a^{\prime\prime\prime})$, et inter $\surd D$ et $\surd D\mp a^{\prime\prime\prime}$ situs atque $\frac{b^{\prime\prime\prime}b^{\prime\prime\prime}-D}{a^{\prime\prime\prime}}=a^{\prime\prime\prime\prime}$. Haec operatio continuetur, donec in progressione $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime},a^{\prime\prime\prime\prime}$ etc. ad terminum $a^{m+1}$ perveniatur, praecedente $a^m$ non minorem, quod tandem evenire debet, quia alioquin progressio infinita numerorum integrorum continuo decrescentium haberetur. Tum positis $a^m=A$, $b^m=B$, $a^{m+1}=C$, forma $(A,B,C)$ omnibus conditionibus satisfaciet.

\textit{Dem.} I. Quoniam in progressione formarum $(a,b,a^{\prime})$, $(a^{\prime},b^{\prime},a^{\prime\prime})$, $(a^{\prime\prime},b^{\prime\prime},a^{\prime\prime\prime})$ etc. quaevis praecedenti est contigua: ultima $(A,B,C)$ primae $(a,b,a^{\prime})$ proprie aequivalens erit.

II. Quia $B$ inter $\surd D$ et $\surd D\mp A$ situs est (accipiendo semper signum superius quando $A$ est positivus, inferius quando $A$ est negativus): patet, si ponatur $\surd D-B=p$, $B-(\surd D\mp A)=q$. hos $p,q$ fore positivos. Iam facile confirmatur, fore $qq+2pq+2p\surd D=D+AA-BB$; quare $D+AA-BB$ erit numerus positivus. quem ponemus $=r$. Hinc propter $D=BB-AC$,
\SourceLeaf{169}
fit $r=AA-AC$, adeoque $AA-AC$ numerus positivus: quia vero per hyp. $A$ non est maior quam $C$, manifesto illud aliter fieri nequit, quam si $AC$ est negativus, adeoque signa ipsorum $A,C$ opposita. Hinc $BB=D+AC<D$ adeoque $B<\surd D$.

III. Porro quia $-AC=D-BB$, erit $AC<D$, et hinc (quia $A$ non $>C$), $A<\surd D$. Quare $\surd D\mp A$ erit positivus, adeoque etiam $B$, qui inter limites $\surd D$ et $\surd D\mp A$ est situs.

IV. Hinc a potiori $\surd D+B\mp A$ positivus, et quia $\surd D-B\mp A=-q$. est negativus, $\pm A$ situs erit inter $\surd D+B$ et $\surd D-B$. \textit{Q. E. D.}

\textit{Ex.} Proposita sit forma $(67,97,140)$, cuius determinans $=29$. Hic invenitur progressio formarum $(67,97,140)$, $(140,-97,67)$, $(67,-37,20)$. $(20,-3,-1)$, $(-1,5,4)$. Ultima erit quaesita.

Tales formas $(A,B,C)$ determinantis positivi non-quadrati $D$, in quibus $A$ positive acceptus iacet inter $\surd D+B$ et $\surd D-B$, $B$ vero positivus est atque $<\surd D$, \textit{formas reductas} vocabimus. Formae itaque reductae determinantis positivi non-quadrati aliquantum differunt a formis reductis determinantis negativi; sed propter magnam analogiam inter has et illas, denominationes diversas introducere noluimus.

\Needspace{8\baselineskip}
\Article{184}
Si aequivalentia duarum formarum \textit{reductarum} determinantis positivi aeque facile dignosci posset, ut in formis determinantis negativi (art. 172), aequivalentiam duarum formarum \textit{quarumcunque} eiusdem determinantis positivi nullo negotio diiudicare possemus. Sed hic res longe aliter se habet, fierique potest ut permultae formae reductae inter se aequivalentes sint. Antequam itaque problema hoc aggrediamur, profundius in naturam formarum reductarum (determinantis positivi non-quadrati, quod semper hic subintelligendum) inquirere necesse erit.

1) Si $(a,b,c)$ est forma reducta, $a$ et $c$ signa opposita habebunt. Nam posito determinante formae $=D$, erit $ac=bb-D$, adeoque, propter $b<\surd D$. negativus.

2) Numerus $c$ perinde ut $a$, positive acceptus, inter $\surd D+b$ et $\surd D-b$ situs erit. Nam $-c=\frac{D-bb}{a}$; quare, abstractione facta a signo, $c$ iacebit inter $\frac{D-bb}{\surd D+b}$ et $\frac{D-bb}{\surd D-b}$ \textit{i. e.} inter $\surd D-b$ et $\surd D+b$.

3) Hinc patet, etiam $(c,b,a)$ fore formam reductam.

\SourceLeaf{170}
4) Tum $a$ tum $c$ erunt $<2\surd D$. Uterque enim est $<\surd D+b$, adeoque a potiori $<2\surd D$.

5) Numerus $b$ situs erit inter $\surd D$ et $\surd D\mp a$ (accepto signo superiori quando $a$ positivus, inferiori quando est negativus). Quia enim $\pm a$ iacet inter $\surd D+b$ et $\surd D-b$, erit $\pm a-(\surd D-b)$, sive $b-(\surd D\mp a)$ positivus; $b-\surd D$ autem est negativus; quamobrem $b$ inter $\surd D$ et $\surd D\mp a$ erit situs. --- Prorsus eodem modo demonstratur, $b$ inter $\surd D$ et $\surd D\mp c$ iacere (prout $c$ pos. vel neg.).

6) \textit{Cuivis formae reductae $(a,b,c)$ ab utraque parte contigua est reducta una, et non plures.}

Fiat $a^{\prime}=c$, $b^{\prime}\equiv-b\ (\mathrm{mod.}\ a^{\prime})$ et inter $\surd D$ et $\surd D\mp a^{\prime}$ situs\HistoricalNote{*)}{Ubi signa ambigua sunt, superiora semper valent quando $a^{\prime}$ est positivus, inferiora quando $a^{\prime}$ negativus.}, $c^{\prime}=\frac{b^{\prime}b^{\prime}-D}{a^{\prime}}$, eritque forma $(a^{\prime},b^{\prime},c^{\prime})$ formae $(a,b,c)$ ab ultima parte contigua, simulque manifestum est, si ulla forma reducta formae $(a,b,c)$ ab ultima parte contigua detur, eam ab hac $(a^{\prime},b^{\prime},c^{\prime})$ diversam esse non posse. Hanc vero revera esse reductam, ita demonstramus.

A) Si ponitur
\[
\surd D+b\mp a^{\prime}=p,\quad\pm a^{\prime}-(\surd D-b)=q,\quad\surd D-b=r
\]
hi $p,q,r$ ex (2) supra et defin. formae reductae erunt positivi. Porro ponatur
\[
b^{\prime}-(\surd D\mp a)=q^{\prime},\quad\surd D-b^{\prime}=r^{\prime}
\]
eruntque $q^{\prime},r^{\prime}$ positivi, quia $b^{\prime}$ iacet inter $\surd D$ et $\surd D\mp a^{\prime}$. Denique sit $b+b^{\prime}=\pm ma$ eritque $m$ integer. Iam patet esse $p+q^{\prime}=b+b^{\prime}$, adeoque $b+b^{\prime}$ sive $\pm ma^{\prime}$ positivum, et proin etiam $m$; unde sequitur $m-1$ certe non esse negativum. Porro fit
\[
r+q^{\prime}\pm ma^{\prime}=2b^{\prime}\pm a^{\prime},\quad\text{sive}\quad2b^{\prime}=r+q^{\prime}\pm(m-1)a^{\prime}
\]
unde $2b^{\prime}$ et $b^{\prime}$ necessario erunt positivi. Et quoniam $b^{\prime}+r^{\prime}=\surd D$, erit $b^{\prime}<\surd D$.

B) Porro fit
\[
r\pm ma^{\prime}=\surd D+b^{\prime},\quad\text{sive}\quad r\pm(m-1)a^{\prime}=\surd D+b^{\prime}\mp a^{\prime}
\]
quare $\surd D+b^{\prime}\mp a^{\prime}$ erit positivus. Hinc et quoniam $\pm a^{\prime}-(\surd D-b^{\prime})=q^{\prime}$,
\SourceLeaf{171}
adeoque positivus, $\pm a^{\prime}$ iacebit inter $\surd D+b^{\prime}$ et $\surd D-b^{\prime}$. --- Quocirca $(a^{\prime},b^{\prime},c^{\prime})$ erit forma reducta.

Eodem modo demonstratur, si fiat ${}^{\prime}c=a$, ${}^{\prime}b\equiv-b\ (\mathrm{mod.}\ {}^{\prime}c)$ et inter $\surd D$ et $\surd D\pm{}^{\prime}c$ situs, ${}^{\prime}a=\frac{{}^{\prime}b{}^{\prime}b-D}{{}^{\prime}c}$, formam $({}^{\prime}a,{}^{\prime}b,{}^{\prime}c)$ fore reductam. Manifesto autem forma haec formae $(a,b,c)$ a parte prima est contigua, aliaque reducta praeter $({}^{\prime}a,{}^{\prime}b,{}^{\prime}c)$ hac proprietate praedita esse non poterit.

\textit{Ex.} Formae reductae $(5,11,-14)$, cuius determinans $=191$, a parte ultima contigua reducta $(-14,3,13)$, a parte prima vero haec $(-22,9,5)$.

7) Si formae reductae $(a,b,c)$ a parte ultima contigua est reducta $(a^{\prime},b^{\prime},c^{\prime})$: reductae $(c,b,a)$ contigua erit a prima parte forma $(c^{\prime},b^{\prime},a^{\prime})$; et si reductae $(a,b,c)$ a prima parte contigua est forma $({}^{\prime}a,{}^{\prime}b,{}^{\prime}c)$; reductae $(c,b,a)$ reducta $({}^{\prime}c,{}^{\prime}b,{}^{\prime}a)$ contigua erit ab ultima parte. Porro etiam formae $(-{}^{\prime}a,{}^{\prime}b,-{}^{\prime}c)$, $(-a,b,-c)$, $(-a^{\prime},b^{\prime},-c^{\prime})$ reductae erunt, et secunda primae, tertia secundae ab ultima parte contiguae, sive prima secundae, secundaque tertiae a parte prima; similiterque tres formae $(-c^{\prime},b^{\prime},-a^{\prime})$, $(-c,b,-a)$, $(-{}^{\prime}c,{}^{\prime}b,-{}^{\prime}a)$. Haec tam obvia sunt ut explicatione non egeant.

\Needspace{8\baselineskip}
\Article{185}
Multitudo omnium formarum reductarum determinantis dati $D$ semper est finita, ipsae vero duplici modo inveniri possunt. Designemus indefinite omnes formas reductas determinantis $D$ per $(a,b,c)$, ita ut omnes valores ipsorum $a,b,c$ determinare oporteat.

\textit{Methodus prima.} Accipiantur pro $a$ omnes numeri (tum positive, tum negative) minores quam $2\surd D$, quorum residuum quadraticum $D$, et pro singulis $a$, ponatur $b$ aequalis omnibus valoribus positivis expr. $\surd D\ (\mathrm{mod.}\ a)$ inter $\surd D$ et $\surd D\mp a$ iacentibus, $c$ vero pro singulis valoribus determinatis ipsorum $a,b$, ponatur $=\frac{bb-D}{a}$. Si quae formae hoc modo oriuntur, in quibus $\pm a$ extra $\surd D+b$ et $\surd D-b$ situs est, reiiciendae sunt.

\textit{Methodus secunda.} Accipiantur pro $b$ omnes numeri positivi minores quam $\surd D$, pro singulis $b$ resolvatur $bb-D$ omnibus quibus fieri potest modis in binos factores, qui neglecto signo inter $\surd D+b$ et $\surd D-b$ iaceant, ponaturque alter $=a$, alter $=c$. Manifestum est, singulas resolutiones in factores praebere binas formas, quia uterque factor tum $=a$, tum $=c$ poni debet.

%% ---- begin sections/source/physical172_181.tex (inlined; the line after its last line continues the line that input it)
\par
\SourceLeaf{172}
\textit{Ex.} Sit $D=79$ eruntque valores ipsius $a$ viginti duo ${\mp1}$, $2$, $3$, $5$, $6$, $7$, $9$, $10$, $13$, $14$, $15$. Unde inveniuntur formae undeviginti:
\[
\begin{gathered}
(1,8,-15),\quad (2,7,-15),\quad {(3,8,-5)},\quad (3,7,-10),\\
(5,8,-3),\quad (5,7,-6),\quad (6,7,-5),\quad (6,5,-9),\\
(7,4,-9),\quad (7,3,-10),\quad (9,5,-6),\quad (9,4,-7),\\
(10,7,-3),\quad (10,3,-7),\quad (13,1,-6),\quad (14,3,-5),\\
(15,8,-1),\quad (15,7,-2),\quad (15,2,-5)
\end{gathered}
\]
totidemque aliae quae fiunt ex his, si terminorum exterorum signa {commutantur. puta} $(-1,8,15)$, $(-2,7,15)$ etc., ita ut omnes triginta octo sint. Sed ex his reiiciendae sex $(\pm13,1,\mp6)$, $(\pm14,3,\mp5)$, $(\pm15,2,\mp5)$, reliquae triginta duae omnes reductas amplectuntur. Per methodum secundam eaedem formae prodeunt sequenti ordine\HistoricalNote{*)}{Pro $b=1$, ${-78}$ in duos factores, qui neglecto signo inter $\surd79+1$ et $\surd79-1$ iaceant, resolvi nequit; quare hic valor est praetereundus, ex eademque ratione valores $2$ et $6$.}:
\[
\begin{gathered}
(\pm7,3,\mp10),\quad (\pm10,3,\mp7),\quad {\pm7,4,\mp9)},\quad (\pm9,4,\mp7),\\
(\pm6,5,\mp9),\quad (\pm9,5,\mp6),\quad (\pm2,7,\mp15),\quad (\pm3,7,\mp10),\\
(\pm5,7,\mp6),\quad (\pm6,7,\mp5),\quad (\pm10,7,\mp3),\quad (\pm15,7,\mp2),\\
(\pm1,8,\mp15),\quad (\pm3,8,\mp5),\quad (\pm5,8,\mp3),\quad (\pm15,8,\mp1).
\end{gathered}
\]

\Needspace{8\baselineskip}
\Article{186}
Sit $F$ forma reducta determinantis $D$, ipsique ab ultima parte contigua forma reducta $F^{\prime}$; huic iterum ab ultima parte contigua reducta $F^{\prime\prime}$; reducta $F^{\prime\prime\prime}$ ipsi $F^{\prime\prime}$ contigua ab ultima parte etc. Tum patet, omnes formas $F^{\prime},F^{\prime\prime},F^{\prime\prime\prime}$ etc. esse prorsus determinatas, et tum inter se tum formae $F$ proprie aequivalentes. Quoniam vero multitudo omnium formarum reductarum determinantis dati est finita, manifestum est, omnes formas in progressione infinita $F,F^{\prime},F^{\prime\prime}$ etc. diversas esse non posse. Ponamus $F^m$ et $F^{m+n}$ esse identicas, eruntque $F^{m-1}$, $F^{m+n-1}$ reductae, eidem formae reductae a parte prima contiguae, adeoque identicae; hinc eodem modo $F^{m-2}$ et $F^{m+n-2}$ etc. tandemque $F$ et $F^n$ identicae erunt. Quare in progressione $F,F^{\prime},F^{\prime\prime}$ etc., si modo satis longe continuatur, necessario tandem forma prima $F$ recurret; et si supponimus $F^n$ esse primam identicam cum $F$, sive omnes $F^{\prime},F^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$ a forma $F$ diversas: facile perspicitur, omnes formas $F,F^{\prime},F^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$ diversas fore. Complexum harum for%
\SourceLeaf{173}%
marum vocabimus \textit{periodum formae} $F$. Si igitur progressio ultra ultimam periodi formam producitur, eaedem formae $F,F^{\prime},F^{\prime\prime}$ etc. iterum prodibunt, progressioque tota infinita $F,F^{\prime},F^{\prime\prime}$ etc. constituta erit ex hac periodo formae $F$ infinities repetita.

Progressio $F,F^{\prime},F^{\prime\prime}$ etc. etiam retro continuari potest, praeponendo formae $F$ reductam ${}^{\prime}F$, quae ipsi a parte prima est contigua; huic iterum reductam ${}^{\prime\prime}F$, quae ipsi a prima parte contigua etc. Hoc modo habebitur progressio formarum \textit{utrimque} infinita
\[
\mathinner{\ldotp\ldotp\ldotp\ldotp} {}^{\prime\prime\prime}F,\ {}^{\prime\prime}F,\ {}^{\prime}F,\ F,\ F^{\prime},\ F^{\prime\prime},\ F^{\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp}
\]
perspicieturque facile, ${}^{\prime}F$ identicam fore cum $F^{n-1}$, ${}^{\prime\prime}F$ cum $F^{n-2}$ etc. adeoque progressionem etiam a laeva parte e periodo formae $F$, infinities repetita, esse constitutam.

Si formis $F,F^{\prime},F^{\prime\prime}$ etc. ${}^{\prime}F$, ${}^{\prime\prime}F$ etc. tribuuntur indices $0$, $1$, $2$ etc. $-1$, $-2$ etc. generaliterque formae $F^m$ index $m$, formae ${}^mF$ index $-m$, patet, \textit{formas quascunque seriei identicas fore vel diversas, prout ipsarum indices congrui sint vel incongrui secundum modulum $n$.}

\textit{Ex.} Periodus formae $(3,8,-5)$, cuius determinans $=79$, invenitur haec: ${3,8,-5)}$, $(-5,7,6)$, $(6,5,-9)$, $(-9,4,7)$, $(7,3,-10)$, $(-10,7,3)$. Post ultimam iterum prodit $(3,8,-5)$. Hic itaque $n=6$.

\Needspace{8\baselineskip}
\Article{187}
Ecce quasdam observationes generales circa has periodos.

1) Si formae $F,F^{\prime},F^{\prime\prime}$ etc.; ${}^{\prime}F,{}^{\prime\prime}F,{}^{\prime\prime\prime}F$ etc. ita exhibentur:
\[
\begin{gathered}
{a,b,-a^{\prime})},\quad (-a^{\prime},b^{\prime},a^{\prime\prime}),\quad (a^{\prime\prime},b^{\prime\prime},-a^{\prime\prime\prime})\text{ etc.};\\
(-{}^{\prime}a,{}^{\prime}b,a),\quad ({}^{\prime\prime}a,{}^{\prime\prime}b,-{}^{\prime}a),\quad (-{}^{\prime\prime\prime}a,{}^{\prime\prime\prime}b,{}^{\prime\prime}a)
\end{gathered}
\]
omnes $a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ etc. ${}^{\prime}a,{}^{\prime\prime}a,{}^{\prime\prime\prime}a$ etc. \textit{eadem signa} habebunt (art.~184,~1), omnes vero $b,b^{\prime},b^{\prime\prime}$ etc. ${}^{\prime}b,{}^{\prime\prime}b$ etc. erunt positivi.

2) Hinc manifestum est, numerum $n$ (multitudinem formarum ex quibus periodus formae $F$ constat) semper esse \textit{parem}. Etenim terminus primus formae cuiusvis $F^m$ ex hac periodo manifesto idem signum habebit uti terminus primus $a$ formae $F$, si $m$ est par, oppositum, si $m$ est impar. Quare quum $F^n$ et $F$ identicae sint, $n$ necessario erit par.
\SourceLeaf{174}

\Needspace{14\baselineskip}
3) Algorithmus, per quem numeri $b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}$ etc., $a^{\prime\prime},a^{\prime\prime\prime}$ etc. inveniuntur, ex art.~184,~6 est hic:
\[
\begin{array}{lll}
b^{\prime}\equiv-b\ (\mathrm{mod.}\ a^{\prime})&\text{inter limites }\surd D\text{ et }\surd D\mp a^{\prime};&a^{\prime\prime}=\dfrac{D-b^{\prime}b^{\prime}}{a^{\prime}}\\[6pt]
b^{\prime\prime}\equiv-b^{\prime}\ (\mathrm{mod.}\ a^{\prime\prime})&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\quad\surd D\mp a^{\prime\prime};&a^{\prime\prime\prime}=\dfrac{D-b^{\prime\prime}b^{\prime\prime}}{a^{\prime\prime}}\\[6pt]
b^{\prime\prime\prime}\equiv-b^{\prime\prime}\ (\mathrm{mod.}\ a^{\prime\prime\prime})&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\quad\surd D\mp a^{\prime\prime\prime};&a^{\prime\prime\prime\prime}=\dfrac{D-b^{\prime\prime\prime}b^{\prime\prime\prime}}{a^{\prime\prime\prime}}
\end{array}
\]
\centerline{etc.}
ubi in columna secunda signa superiora vel inferiora sunt accipienda, prout $a,a^{\prime},a^{\prime\prime}$ etc. sunt positivi vel negativi. Loco formularum in columna tertia etiam sequentes adhiberi possunt, quae commodiores evadunt, quando $D$ est numerus magnus:
\[
\begin{aligned}
a^{\prime\prime}&=\frac{b+b^{\prime}}{a^{\prime}}(b-b^{\prime})+a\\
a^{\prime\prime\prime}&=\frac{b^{\prime}+b^{\prime\prime}}{a^{\prime\prime}}(b^{\prime}-b^{\prime\prime})+a^{\prime}\\
a^{\prime\prime\prime\prime}&=\frac{b^{\prime\prime}+b^{\prime\prime\prime}}{a^{\prime\prime\prime}}({b^{\prime\prime}}-b^{\prime\prime\prime})+a^{\prime\prime}
\end{aligned}
\]
\centerline{etc.}

4) Forma quaecunque $F^m$, in periodo formae $F$ contenta, proprie eandem periodum habet ut $F$. Scilicet periodus illa erit $F^m$, $F^{m+1}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$, $F,F^{\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{m-1}$, in qua eaedem formae eodemque ordine occurrunt, ut in periodo formae $F$, et quae ab hac tantummodo respectu initii et finis discrepat.

5) Hinc patet, omnes formas reductas eiusdem determinantis $D$ in periodos \textit{distribui} posse. Accipiatur aliqua harum formarum, $F$, ad libitum investigeturque ipsius periodus, $F,F^{\prime},F^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$, quam designemus per $P$. Si haec omnes formas reductas determinantis $D$ nondum amplectitur, sit aliqua in ipsa non contenta $G$ huiusque periodus $Q$. Tum patet $P$ et $Q$ nullam formam communem habere posse; alioquin enim etiam $G$ in $P$ contenta esse deberet periodique omnino coinciderent. Si $P$ et $Q$ omnes formas reductas nondum exhauriunt, aliqua ex deficientibus, $H$, periodum tertiam, $R$, suppeditabit, quae neque cum $P$ neque cum $Q$ formam communem habebit. Hoc modo continuare possumus, usquedum omnes formae reductae sint exhaustae. Ita \textit{e. g.} omnes formae reductae determinantis $79$ in sex periodos distribuuntur:
\SourceLeaf{175}
\[
\begin{array}{rl}
\mathrm{I.}&(1,8,-15),\quad (-15,7,2),\quad (2,7,-15),\quad (-15,8,1).\\
\mathrm{II.}&(-1,8,15),\quad (15,7,-2),\quad (-2,7,15),\quad (15,8,-1).\\
\mathrm{III.}&(3,8,-5),\quad (-5,7,6),\quad (6,5,-9),\\
&(-9,4,7),\quad (7,3,-10),\quad (-10,7,3).\\
\mathrm{IV.}&(-3,8,5),\quad (5,7,-6),\quad (-6,5,9),\\
&(9,4,-7),\quad (-7,3,10),\quad (10,7,-3).\\
\mathrm{V.}&(5,8,-3),\quad (-3,7,10),\quad (10,3,-7),\\
&(-7,4,9),\quad (9,5,-6),\quad (-6,7,5).\\
\mathrm{VI.}&(-5,8,3),\quad (3,7,-10),\quad (-10,3,7),\\
&(7,4,-9),\quad (-9,5,6),\quad (6,7,-5).
\end{array}
\]

6) Vocemus \textit{formas socias}, quae ex iisdem terminis constant, sed ordine inverso positis, ut $(a,b,-a^{\prime})$, $(-a^{\prime},b,a)$. Tum facile perspicitur ex art.~184,~7, si periodus formae reductae $F$ sit $F,F^{\prime},F^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$, formae $F$ socia $f$ formisque $F^{n-1},F^{n-2}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{\prime\prime},F^{\prime}$ resp. sociae sint formae $f^{\prime},f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} f^{n-2},f^{n-1}$: periodum formae $f$ fore $f,f^{\prime},f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} f^{n-2},f^{n-1}$, adeoque ex totidem formis constare, ut periodum formae $F$. Periodos formarum sociarum vocabimus \textit{periodos socias}. Ita in exemplo nostro sociae sunt periodi III et VI; IV et V.

7) Sed fieri etiam potest, ut forma $f$ ipsa in periodo sociae suae $F$ occurrat, uti in ex. nostro in periodo I et II, adeoque periodus formae $F$ cum periodo formae $f$ conveniat, sive ut \textit{periodus formae $F$ sibi ipsi sit socia}. Quoties hoc evenit, in hac periodo duae formae ancipites invenientur. Ponamus enim periodum formae $F$ constare e $2n$ formis sive $F$ et $F^{2n}$ esse identicas; porro sit $2m+1$ index formae $f$ in periodo formae $F$\HistoricalNote{*)}{Index hic necessario erit impar, quia manifesto termini primi formarum ${F},f$ signa opposita habent (\textit{vid. supra}, $2$).}, sive $F^{2m+1}$ et $F$ sociae. Tum patet etiam $F^{\prime}$ et $F^{2m}$ fore socias nec non $F^{\prime\prime}$ et $F^{2m-1}$ etc., adeoque etiam $F^m$ et $F^{m+1}$. Sit $F^m=(a^m,b^m,-a^{m+1})$, $F^{m+1}=(-a^{m+1},b^{m+1},a^{m+2})$. Tum erit $b^m+b^{m+1}\equiv0\ (\mathrm{mod.}\ a^{m+1})$; ex defin. formarum sociarum vero erit $b^m=b^{m+1}$ atque hinc $2b^{m+1}\equiv0\ (\mathrm{mod}\ a^{m+1})$, sive forma $F^{m+1}$ anceps. --- Eodem modo $F^{2m+1}$ et $F^{2n}$ erunt sociae; hinc $F^{2m+2}$ et $F^{2n-1}$; $F^{2m+3}$ et $F^{2n-2}$ etc. tandemque $F^{m+n}$ et $F^{m+n+1}$, quarum posterior erit anceps, uti per simile ratiocinium facile probatur. Quia vero $m+1$ et $m+n+1$ secundum mod.~$2n$ sunt incongrui, formae $F^{m+1}$ et $F^{m+n+1}$ identicae non erunt (art.~186, ubi $n$ idem denotat, quod hic $2n$). Ita in I sunt formae ancipites $(1,8,-15)$, $(2,7,-15)$, in II vero $(-1,8,15)$, $(-2,7,15)$.
\SourceLeaf{176}

8) Vice versa, \textit{quaevis periodus, in qua forma anceps occurrit, sibi ipsi socia est.} Facile enim perspicitur, si $F^m$ sit forma reducta anceps: formam ipsi sociam (quae etiam est reducta) simul ipsi a parte prima contiguam esse, \textit{i. e.} $F^{m-1}$ et $F^m$ socias. Tum vero tota periodus sibi ipsi socia erit. --- {Hinc patet.} \textit{fieri non posse, ut unica tantum forma anceps in periodo aliqua contenta sit.}

9) Sed etiam \textit{plures quam duae in eadem periodo esse nequeunt.} Ponamus enim in periodo formae $F$, ex $2n$ formis constante, tres formas ancipites dari $F^\lambda,F^\mu,F^\nu$, ad indices $\lambda,\mu,\nu$ respective pertinentes, ita ut $\lambda,\mu,\nu$ sint numeri inaequales inter limites $0$ et $2n-1$ (incl.) siti. Tum formae $F^{\lambda-1}$ et $F^\lambda$ erunt sociae; similiterque $F^{\lambda-2}$ et $F^{\lambda+1}$ etc. tandemque $F$ et $F^{2\lambda-1}$. Ex eadem ratione $F$ et $F^{2\mu-1}$ sociae erunt, nec non $F$ et $F^{2\nu-1}$; quare $F^{2\lambda-1}$, $F^{2\mu-1}$, $F^{2\nu-1}$ identicae, indicesque $2\lambda-1$, $2\mu-1$, $2\nu-1$ secundum modulum $2n$ congrui erunt, et proin etiam $\lambda\equiv\mu\equiv\nu\ (\mathrm{mod.}\ n)$. \textit{Q. E. A.} quia manifesto inter limites $0$ et $2n-1$ tres numeri diversi secundum modulum $n$ congrui iacere nequeunt.

\Needspace{8\baselineskip}
\Article{188}
Quum omnes formae ex eadem periodo proprie sint aequivalentes, quaestio oritur, annon etiam formae e periodis diversis proprie aequivalentes esse possint. Sed antequam ostendamus, \textit{hoc esse impossibile}, quaedam de transformatione formarum reductarum sunt exponenda.

Quoniam in sequentibus de formarum transformationibus persaepe agendum erit: ut prolixitatem quantum fieri potest evitemus, sequenti scribendi compendio abhinc semper utemur. Si forma aliqua $LXX+2MXY+NYY$ per substitutionem $X=\alpha x+\beta y$, $Y=\gamma x+\delta y$ in formam $lxx+2mxy+nyy$ transformatur: simpliciter dicemus, $(L,M,N)$ transformari in $(l,m,n)$ per substitutionem $\alpha,\beta,\gamma,\delta$. Hoc modo opus non erit, indeterminatas formarum singularum, de quibus agitur, per signa propria denotare. --- Palam vero est, indeterminatam \textit{primam} a \textit{secunda} in quavis forma probe distingui debere.

Proposita sit forma reducta $(a,b,-a^{\prime})\mathinner{\ldotp\ldotp\ldotp} f$, determinantis $D$. Formetur simili modo ut in art.~186 progressio formarum reductarum utrimque infinita, $\mathinner{\ldotp\ldotp\ldotp\ldotp} {}^{\prime\prime}f,{}^{\prime}f,f,f^{\prime},f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp}$, et quidem sit
\SourceLeaf{177}
\[
\begin{aligned}
f^{\prime}&=(-a^{\prime},b^{\prime},a^{\prime\prime}),& f^{\prime\prime}&=(a^{\prime\prime},b^{\prime\prime},-a^{\prime\prime\prime})\quad\text{etc.}\\
{}^{\prime}f&=(-{}^{\prime}a,{}^{\prime}b,a),& {}^{\prime\prime}f&=({}^{\prime\prime}a,{}^{\prime\prime}b,-{}^{\prime}a)\quad\text{etc.}
\end{aligned}
\]
Ponatur
\[
\begin{array}{llll}
\dfrac{b+b^{\prime}}{-a^{\prime}}=h^{\prime},&\dfrac{b^{\prime}+b^{\prime\prime}}{a^{\prime\prime}}=h^{\prime\prime},&\dfrac{b^{\prime\prime}+b^{\prime\prime\prime}}{-a^{\prime\prime\prime}}=h^{\prime\prime\prime}&\text{etc.}\\[6pt]
\dfrac{{}^{\prime}b+b}{a}=h,&\dfrac{{}^{\prime\prime}b+{}^{\prime}b}{-{}^{\prime}a}={}^{\prime}h,&\dfrac{{}^{\prime\prime\prime}b+{}^{\prime\prime}b}{{}^{\prime\prime}a}={}^{\prime\prime}h&\text{etc.}
\end{array}
\]
Tum patet, si (ut in art.~177) numeri $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ etc. $\beta^{\prime},\beta^{\prime\prime},\beta^{\prime\prime\prime}$ etc. etc. formentur secundum algorithmum sequentem
{\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{llll}
\alpha^{\prime}=0&\beta^{\prime}=-1&\gamma^{\prime}=1&\delta^{\prime}=h^{\prime}\\
\alpha^{\prime\prime}=\beta^{\prime}&\beta^{\prime\prime}=h^{\prime\prime}\beta^{\prime}&\gamma^{\prime\prime}=\delta&\delta^{\prime\prime}=h^{\prime\prime}\delta^{\prime}-1\\
\alpha^{\prime\prime\prime}=\beta^{\prime\prime}&\beta^{\prime\prime\prime}=h^{\prime\prime\prime}\beta^{\prime\prime}-\beta^{\prime}&\gamma^{\prime\prime\prime}=\delta^{\prime\prime}&\delta^{\prime\prime\prime}=h^{\prime\prime\prime}\delta^{\prime\prime}-\delta^{\prime}\\
\alpha^{\prime\prime\prime\prime}=\beta^{\prime\prime\prime}&\beta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\beta^{\prime\prime\prime}-\beta^{\prime\prime}&\gamma^{\prime\prime\prime\prime}=\delta^{\prime\prime\prime}&\delta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\delta^{\prime\prime\prime}-\delta^{\prime\prime}
\\
\multicolumn{4}{c}{\text{etc.}}
\end{array}
\]
}
$f$ transformatum iri
\[
\begin{array}{@{}rlll@{}}
\text{in}&f^{\prime}&\text{per substitutionem}&\alpha^{\prime},\ \beta^{\prime},\ \gamma^{\prime},\ \delta^{\prime}\\
&f^{\prime\prime}&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}&\alpha^{\prime\prime},\ \beta^{\prime\prime},\ \gamma^{\prime\prime},\ \delta^{\prime\prime}\\
&f^{\prime\prime\prime}&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}&\alpha^{\prime\prime\prime},\ \beta^{\prime\prime\prime},\ \gamma^{\prime\prime\prime},\ \delta^{\prime\prime\prime}
\end{array}
\]
\centerline{etc.}
omnesque has transformationes fore proprias.

Quum ${}^{\prime}f$ transeat in $f$ per substitutionem propriam $0,-1,1,h$ (art.~158): $f$ transibit in ${}^{\prime}f$ per subst. prop. $h,1,-1,0$. Ex simili ratione ${}^{\prime}f$ transibit in ${}^{\prime\prime}f$ per subst propr. ${}^{\prime}h,1,-1,0$; ${}^{\prime\prime}f$ in ${}^{\prime\prime\prime}f$ per subst. pr. ${}^{\prime\prime}h,1,-1,0$ etc. Hinc per art.~159 eodem modo ut art.~177 colligitur, si numeri ${}^{\prime}\alpha,{}^{\prime\prime}\alpha,{}^{\prime\prime\prime}\alpha$ etc. ${}^{\prime}\beta,{}^{\prime\prime}\beta,{}^{\prime\prime\prime}\beta$ etc. etc. formentur secundum algorithmum sequentem
{\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{llll}
{}^{\prime}\alpha=h&{}^{\prime}\beta=1&{}^{\prime}\gamma=-1&{}^{\prime}\delta=0\\
{}^{\prime\prime}\alpha={}^{\prime}h\,{}^{\prime}\alpha-1&{}^{\prime\prime}\beta={}^{\prime}\alpha&{}^{\prime\prime}\gamma={}^{\prime}h\,{}^{\prime}\gamma&{}^{\prime\prime}\delta={}^{\prime}\gamma\\
{}^{\prime\prime\prime}\alpha={}^{\prime\prime}h\,{}^{\prime\prime}\alpha-{}^{\prime}\alpha&{}^{\prime\prime\prime}\beta={}^{\prime\prime}\alpha&{}^{\prime\prime\prime}\gamma={}^{\prime\prime}h\,{}^{\prime\prime}\gamma-{}^{\prime}\gamma&{}^{\prime\prime\prime}\delta={}^{\prime\prime}\gamma\\
{}^{\prime\prime\prime\prime}\alpha={}^{\prime\prime\prime}h\,{}^{\prime\prime\prime}\alpha-{}^{\prime\prime}\alpha&{}^{\prime\prime\prime\prime}\beta={}^{\prime\prime\prime}\alpha&{}^{\prime\prime\prime\prime}\gamma={}^{\prime\prime\prime}h\,{}^{\prime\prime\prime}\gamma-{}^{\prime\prime}\gamma&{}^{\prime\prime\prime\prime}\delta={}^{\prime\prime\prime}\gamma
\\
\multicolumn{4}{c}{\text{etc.}}
\end{array}
\]
}
$f$ transformatum iri
\SourceLeaf{178}
\[
\begin{array}{@{}rlll@{}}
\text{in}&{}^{\prime}f&\text{per substitutionem}&{}^{\prime}\alpha,\ {}^{\prime}\beta,\ {}^{\prime}\gamma,\ {}^{\prime}\delta\\
&{}^{\prime\prime}f&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}&{}^{\prime\prime}\alpha,\ {}^{\prime\prime}\beta,\ {}^{\prime\prime}\gamma,\ {}^{\prime\prime}\delta\\
&{}^{\prime\prime\prime}f&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}&{}^{\prime\prime\prime}\alpha,\ {}^{\prime\prime\prime}\beta,\ {}^{\prime\prime\prime}\gamma,\ {}^{\prime\prime\prime}\delta
\end{array}
\]
\centerline{etc.}
omnesque has transformationes fore proprias.

Si ponitur $\alpha=1$, $\beta=0$, $\gamma=0$, $\delta=1$: hi numeri eandem relationem habebunt ad formam $f$, quam habent $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$ ad $f^{\prime}$; $\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ ad $f^{\prime\prime}$ etc.; ${}^{\prime}\alpha,{}^{\prime}\beta,{}^{\prime}\gamma,{}^{\prime}\delta$ ad ${}^{\prime}f$ etc. Scilicet per substitutionem $\alpha,\beta,\gamma,\delta$ forma $f$ transibit in $f$. Tum vero progressiones infinitae $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ etc., ${}^{\prime}\alpha,{}^{\prime\prime}\alpha,{}^{\prime\prime\prime}\alpha$ etc., per intercalationem termini $\alpha$, concinne iungentur ita ut unam continuam utrimque infinitam constituere concipi possint secundum eandem legem ubique progredientem $\mathinner{\ldotp\ldotp\ldotp} {}^{\prime\prime\prime}\alpha,{}^{\prime\prime}\alpha,{}^{\prime}\alpha,\alpha,\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp}$ Lex progressionis haec est:
\[
\begin{gathered}
{}^{\prime\prime\prime}\alpha+{}^{\prime}\alpha={}^{\prime\prime}h\,{}^{\prime\prime}\alpha,\quad {}^{\prime\prime}\alpha+\alpha={}^{\prime}h\,{}^{\prime}\alpha,\quad {}^{\prime}\alpha+\alpha^{\prime}=h\alpha,\\
\alpha+\alpha^{\prime\prime}=h^{\prime}\alpha^{\prime},\quad \alpha^{\prime}+\alpha^{\prime\prime\prime}=h^{\prime\prime}\alpha^{\prime\prime}\text{ etc.}
\end{gathered}
\]
sive generaliter (si indicem negativum a dextra scriptum idem designare supponimus, ac positivum a laeva)
\[
\alpha^{m-1}+\alpha^{m+1}=h^m{\alpha^m}
\]
Simili modo progressio $\mathinner{\ldotp\ldotp\ldotp} {}^{\prime\prime}\beta,{}^{\prime}\beta,\beta,\beta^{\prime},\beta^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}$ continua erit, cuius lex
\[
\beta^{m-1}+\beta^{m+1}=h^{m+1}\beta^m
\]
et proprie cum praecedente identica, omnibus terminis uno loco promotis, ${}^{\prime\prime}\beta={}^{\prime}\alpha$, ${}^{\prime}\beta=\alpha$, $\beta=\alpha^{\prime}$ etc. Lex progressionis continuae $\mathinner{\ldotp\ldotp\ldotp\ldotp} {}^{\prime\prime}\gamma,\allowbreak {}^{\prime}\gamma,\allowbreak \gamma,\allowbreak \gamma^{\prime},\allowbreak \gamma^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ erit haec
\[
\gamma^{m-1}+\gamma^{m+1}=h^m{\gamma^m}
\]
et lex huius $\mathinner{\ldotp\ldotp\ldotp} {}^{\prime\prime}\delta,{}^{\prime}\delta,\delta,\delta^{\prime},\delta^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}$ erit
\[
\delta^{m-1}+\delta^{m+1}=h^{m+1}\delta^m
\]
insuperque generaliter $\delta^m=\gamma^{m+1}$.

\textit{Ex.} Sit forma proposita $f$ haec $(3,8,-5)$, quae transformabitur
\SourceLeaf{179}
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{@{}lll@{}}
\multicolumn{2}{l}{\text{in formam}}&\text{per substitutionem}\\
{}^{\prime\prime\prime\prime\prime\prime\prime}f&(-10,7,3)&-805,\ -152,\ +143,\ +27\\
{}^{\prime\prime\prime\prime\prime\prime}f&(3,8,-5)&-152,\ +45,\ +27,\ -8\\
{}^{\prime\prime\prime\prime\prime}f&(-5,7,6)&+45,\ +17,\ -8,\ -3\\
{}^{\prime\prime\prime\prime}f&(6,5,-9)&+17,\ -11,\ -3,\ +2\\
{}^{\prime\prime\prime}f&(-9,4,7)&-11,\ -6,\ +2,\ +1\\
{}^{\prime\prime}f&(7,3,-10)&-6,\ +5,\ +1,\ -1\\
{}^{\prime}f&(-10,7,3)&+5,\ +1,\ -1,\ 0\\
f&(3,8,-5)&+1,\ 0,\ 0,\ +1\\
f^{\prime}&(-5,7,6)&0,\ -1,\ +1,\ -3\\
f^{\prime\prime}&(6,5,-9)&-1,\ -2,\ -3,\ -7\\
f^{\prime\prime\prime}&(-9,4,7)&-2,\ +3,\ -7,\ +10\\
f^{\prime\prime\prime\prime}&(7,3,-10)&+3,\ +5,\ +10,\ +17\\
f^{\prime\prime\prime\prime\prime}&(-10,7,3)&+5,\ -8,\ +17,\ -27\\
f^{\prime\prime\prime\prime\prime\prime}&(3,8,-5)&-8,\ -45,\ -27,\ -152\\
f^{\prime\prime\prime\prime\prime\prime\prime}&(-5,7,6)&-45,\ +143,\ -152,\ +483
\end{array}
\]
\centerline{etc.}

\Needspace{8\baselineskip}
\Article{189}

Circa hunc algorithmum sequentia sunt annotanda:

1) Omnes $a,a^{\prime},a^{\prime\prime}$ etc., ${}^{\prime}a,{}^{\prime\prime}a$ etc. eadem signa habebunt; omnes $b,b^{\prime},b^{\prime\prime}$ etc. ${}^{\prime}b,{}^{\prime\prime}b$ etc. erunt positivi; in progressione $\mathinner{\ldotp\ldotp\ldotp} {}^{\prime\prime}h,{}^{\prime}h,h,h^{\prime},h^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp}$ signa alternabunt, scilicet si omnes $a,a^{\prime}$ etc. sunt positivi, $h^m$ vel ${}^m h$ erit positivus quando $m$ est par, negativus quando $m$ impar; si vero $a,a^{\prime}$ etc. sunt negativi, $h^m$ vel ${}^m h$ pro $m$ pari erit negativus, pro impari positivus.

2) Si $a$ est positivus adeoque $h^{\prime}$ negativus, $h^{\prime\prime}$ positivus etc., erit $\alpha^{\prime\prime}=-1$ neg., $\alpha^{\prime\prime\prime}=h^{\prime\prime}\alpha^{\prime\prime}$ neg. et $>\alpha^{\prime\prime}$ (vel $=\alpha^{\prime\prime}$ si $h^{\prime\prime}=1$); $\alpha^{\prime\prime\prime\prime}=h^{\prime\prime\prime}\alpha^{\prime\prime\prime}-\alpha^{\prime\prime}$ pos. et $>\alpha^{\prime\prime\prime}$ (quia $h^{\prime\prime\prime}\alpha^{\prime\prime\prime}$ pos., $\alpha^{\prime\prime}$ neg.); $\alpha^{\prime\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\alpha^{\prime\prime\prime\prime}-\alpha^{\prime\prime\prime}$ pos. et $>\alpha^{\prime\prime\prime\prime}$ (quia $h^{\prime\prime\prime\prime}\alpha^{\prime\prime\prime\prime}$ pos.) etc. Hinc facile concluditur, progressionem $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ etc. in infinitum crescere duoque signa positiva semper duo negativa excipere ita ut $\alpha^m$ habeat signum $+,+,-,-$, prout $m\equiv0,1,2,3\ (\mathrm{mod.}\ 4)$. Si $a$ est negativus, per simile ratiocinium invenitur $\alpha^{\prime\prime}$ neg., $\alpha^{\prime\prime\prime}$ pos. et vel $>$ vel $=\alpha^{\prime\prime}$; $\alpha^{\prime\prime\prime\prime}$ pos. $>\alpha^{\prime\prime\prime}$; $\alpha^{\prime\prime\prime\prime\prime}$ neg. $>\alpha^{\prime\prime\prime\prime}$ etc.,
\SourceLeaf{180}
ita ut progressio $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ etc. continuo crescat, signumque termini $\alpha^m$ sit $+,-,-,+$, prout $m\equiv0,1,2,3\ (\mathrm{mod.}\ 4)$.

3) Hoc modo invenitur, omnes quatuor progressiones infinitas $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ etc. $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ etc.; $\alpha^{\prime},\alpha,{}^{\prime}\alpha,{}^{\prime\prime}\alpha$ etc.; $\gamma,{}^{\prime}\gamma,{}^{\prime\prime}\gamma$ etc. continuo crescere, adeoque etiam sequentes cum illis identicas: $\beta,\beta^{\prime},\beta^{\prime\prime}$ etc.; ${}^{\prime}\delta,\delta,\delta^{\prime},\delta^{\prime\prime}$ etc.; $\beta,{}^{\prime}\beta,{}^{\prime\prime}\beta$ etc.; ${}^{\prime}\delta,{}^{\prime\prime}\delta$ etc.; et, prout $m\equiv0,1,2,3\ (\mathrm{mod.}\ 4)$, signum
\[
\begin{array}{ll}
\text{ipsius }\alpha^m,\quad +\ \pm\ -\ \mp;&\text{ipsius }\beta^m,\quad \pm\ -\ \mp\ +\\[6pt]
\text{ipsius }\gamma^m,\quad \pm\ +\ \mp\ -;&\text{ipsius }\delta^m,\quad +\ \mp\ -\ \pm\\[6pt]
\text{ipsius }{}^m\alpha,\quad +\ \pm\ -\ \mp;&\text{ipsius }{}^m\beta,\quad \mp\ +\ \pm\ -\\[6pt]
\text{ipsius }{}^m\gamma,\quad \mp\ -\ \pm\ +;&\text{ipsius }{}^m\delta,\quad +\ \mp\ -\ \pm
\end{array}
\]
valentibus superioribus quando $a$ est positivus, inferioribus quando $a$ negativus. Teneatur imprimis haec proprietas: Designante $m$ indicem quemcunque positivum, $\alpha^m$ et $\gamma^m$ habebunt eadem signa quando $a$ {positivus. opposita} quando $a$ negativus, similiterque $\beta^m$ et $\delta^m$; contra ${}^m\alpha$ et ${}^m\gamma$, vel ${}^m\beta$ et ${}^m\delta$ habebunt eadem signa quando $a$ negativus, opposita quando $a$ positivus.

4) In signis art. 27 magnitudo ipsorum $\alpha^m$ etc. concinne ita exhiberi potest, ponendo
\[
\begin{gathered}
\mp h^{\prime}=k^{\prime},\quad \pm h^{\prime\prime}=k^{\prime\prime},\quad \mp h^{\prime\prime\prime}=k^{\prime\prime\prime}\text{ etc.}\\
\pm h=k,\quad \mp{}^{\prime}h={}^{\prime}k,\quad \pm{}^{\prime\prime}h={}^{\prime\prime}k\text{ etc.}
\end{gathered}
\]
ita ut omnes $k^{\prime},k^{\prime\prime}$ etc. $k,{}^{\prime}k$ etc. sint numeri positivi:
{\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{ll}
\alpha^m=\pm[k^{\prime\prime},k^{\prime\prime\prime},k^{\prime\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} k^{m-1}];&\beta^m=\pm[k^{\prime\prime},k^{\prime\prime\prime},k^{\prime\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp} {k^m]}\\[6pt]
\gamma^m=\pm[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp} k^{m-1}];&\delta^m=\pm[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} k^m]\\[6pt]
{}^m\alpha=\pm[k,{}^{\prime}k,{}^{\prime\prime}k\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}{}^{m-1}k];&{}^m\beta=\pm[k,{}^{\prime}k,{}^{\prime\prime}k\mathinner{\ldotp\ldotp\ldotp\ldotp}{}^{m-2}k]\\[6pt]
{}^m\gamma=\pm[{}^{\prime}k,{}^{\prime\prime}k\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}{}^{m-1}k];&{}^m\delta=\pm[{}^{\prime}k,{}^{\prime\prime}k\mathinner{\ldotp\ldotp\ldotp\ldotp}{}^{m-2}k]
\end{array}
\]
}
\textit{signa} vero ad praecepta modo tradita determinari debent. Secundum has formulas, quarum demonstrationem propter facilitatem omittimus, calculus semper expeditissime absolvi poterit.
\SourceLeaf{181}

\Needspace{8\baselineskip}
\Article{190}

\textsc{Lemma.} \textit{Designantibus $m,\mu,m^{\prime},n,\nu,n^{\prime}$ numeros integros quoscunque, ita tamen ut trium posteriorum nullus sit $=0$: dico, si $\frac{\mu}{\nu}$ iaceat inter limites $\frac{m}{n}$ et $\frac{m^{\prime}}{n^{\prime}}$ exclusive, atque sit $mn^{\prime}-nm^{\prime}={\mp1}$, denominatorem $\nu$ fore maiorem quam $n$ et $n^{\prime}$.}

\textit{Dem.} Manifesto $\mu nn^{\prime}$ iacebit inter $\nu mn^{\prime}$ et $\nu nm^{\prime}$, adeoque ab utroque limite minus differet quam limes alter ab altero, \textit{i. e.} erit $\nu mn^{\prime}-\nu nm^{\prime}>\mu nn^{\prime}-\nu mn^{\prime}$ et $>\mu nn^{\prime}-\nu nm^{\prime}$, sive $\nu>n^{\prime}(\mu n-\nu m)$ et $>n(\mu n^{\prime}-\nu m^{\prime})$. Hinc sequitur, quoniam $\mu n-\nu m$ certe non $=0$ (alioquin enim foret $\frac{\mu}{\nu}=\frac{m}{n}$ contra hyp.), neque $\mu n^{\prime}-\nu m^{\prime}=0$ (ex simili ratione), sed uterque ad minimum $=1$, fore $\nu>n^{\prime}$ et $>n$. \textit{Q. E. D.}

Perspicuum itaque est, $\nu$ non posse esse $=1$, \textit{i. e.} si fuerit $mn^{\prime}-nm^{\prime}=\pm1$, inter fractiones $\frac{m}{n}$, $\frac{m^{\prime}}{n^{\prime}}$ nullum numerum integrum iacere posse. Quare etiam cifra inter ipsas iacere nequit, \textit{i. e.} fractiones istae signa opposita habere nequeunt.

\Needspace{8\baselineskip}
\Article{191}

\textsc{Theorema.} \textit{Si forma reducta $(a,b,-a^{\prime})$ determinantis $D$ per substitutionem $\alpha,\beta,\gamma,\delta$ transit in reductam $(A,B,-A^{\prime})$ eiusdem determinantis: iacebit,} primo, \textit{$\frac{\pm\surd D-b}{a}$ inter $\frac{\alpha}{\gamma}$ et $\frac{\beta}{\delta}$ (siquidem neque $\gamma$ neque $\delta=0$, i. e. si uterque limes est finitus), accepto signo superiori, quando neuter horum limitum habet signum signo ipsius $a$ oppositum (sive clarius, quando aut uterque idem habet, aut alter idem, alter est $=0$), inferiori quando neuter habet idem ut $a$;} secundo \textit{$\frac{\pm\surd D+b}{a^{\prime}}$ inter $\frac{\gamma}{\alpha}$ et $\frac{\delta}{\beta}$ (siquidem neque $\alpha$ neque $\beta=0$), signo superiori accepto quando limes neuter signum signo ipsius $a^{\prime}$ (vel $a$) oppositum habet, inferiori quando neuter habet idem ut $a^{\prime}$}\HistoricalNote{*)}{Manifestum est, alios casus locum habere non posse, quum ex art. praec. propter $\alpha\delta-\beta\gamma=\pm1$, limites bini neque signa opposita {habere;} neque simul $=0$ esse possint.}.

\textit{Dem.} Habentur aequationes
\[
\begin{array}{rcll}
a\alpha\alpha+2b\alpha\gamma-a^{\prime}\gamma\gamma&=&A&\qquad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\qquad[1]\\[4pt]
a\beta\beta+2b\beta\delta-a^{\prime}\delta\delta&=&-A^{\prime}&\qquad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\qquad[2]
\end{array}
\]
Unde deducitur
\[
\begin{array}{rcll}
\dfrac{\alpha}{\gamma}&=&\dfrac{\pm\surd\bigl(D+\frac{aA}{\gamma\gamma}\bigr)-b}{{a}}&\qquad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\qquad[3]\\[12pt]
\dfrac{\beta}{\delta}&=&\dfrac{\pm\surd\bigl(D-\frac{aA^{\prime}}{\delta\delta}\bigr)-b}{a}&\qquad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\qquad[4]
\end{array}
\]

%% ---- begin sections/source/physical182_191.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{182}
\begin{equation*}
\frac{\gamma}{\alpha}=\frac{\pm\surd\bigl(D-\frac{a^{\prime}A}{\alpha\alpha}\bigr)+b}{a^{\prime}}
\quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[5]}
\end{equation*}
\begin{equation*}
\frac{\delta}{\beta}=\frac{\pm\surd\bigl(D+\frac{a^{\prime}A^{\prime}}{\beta\beta}\bigr)+b}{a^{\prime}}
\quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[6]}
\end{equation*}
Aequatio 3, 4. 5, 6 reiicienda erit, si $\gamma,\delta,\alpha,\beta$ resp. $=0$. --- Sed dubium hic manet, quae \textit{signa} quantitatibus radicalibus tribui debeant; hoc sequenti modo decidemus.

Statim patet in [3] et [4] necessario signa superiora accipi debere, quando neque $\frac{\alpha}{\gamma}$ neque $\frac{\beta}{\delta}$ signum habeat signo ipsius $a$ oppositum; quoniam accepto signo inferiori $\frac{a\alpha}{\gamma}$ et $\frac{a\beta}{\delta}$ fierent quantitates negativae. Quia vero $A$ et $A^{\prime}$ signa eadem habent, $\surd D$ cadet inter $\surd\bigl(D+\frac{aA}{\gamma\gamma}\bigr)$ et $\surd\bigl(D-\frac{aA^{\prime}}{\delta\delta}\bigr)$ adeoque in hocce casu $\frac{\surd D-b}{a}$ inter $\frac{\alpha}{\gamma}$ et $\frac{\beta}{\delta}$. Quare pars prima theorematis pro casu priori est demonstrata.

Eodem modo perspicitur, in [5] et [6] necessario signa inferiora accipi debere, quando neque $\frac{\gamma}{\alpha}$ neque $\frac{\delta}{\beta}$ signum idem habeat ut $a^{\prime}$ sive $a$, quia accepto superiori $\frac{a^{\prime}\gamma}{\alpha}$, $\frac{a^{\prime}\delta}{\beta}$ necessario fierent quantitates positivae. Unde protinus sequitur, $\frac{-\surd D+b}{a^{\prime}}$ pro hocce casu iacere inter $\frac{\gamma}{\alpha}$ et $\frac{\delta}{\beta}$. Demonstrata est itaque etiam pars secunda theorematis pro casu posteriori. Quodsi aeque facile ostendi posset, in [3] et [4] signa inferiora accipi debere, quando neutra quantitatum $\frac{\alpha}{\gamma}$, $\frac{\beta}{\delta}$ signum idem habeat ut $a$, et in [5] et [6] superiora, quando neque $\frac{\gamma}{\alpha}$ neque $\frac{\delta}{\beta}$ signum oppositum habeat: hinc simili modo sequeretur, pro illo casu $\frac{-\surd D-b}{a}$ iacere inter $\frac{\alpha}{\gamma}$ et $\frac{\beta}{\delta}$, pro hoc $\frac{\surd D+b}{a^{\prime}}$ inter $\frac{\gamma}{\alpha}$ et $\frac{\delta}{\beta}$, sive pars prima theorematis etiam pro casu posteriori, et secunda pro casu priori demonstratae forent. Sed quum illud difficile quidem non sit, attamen sine quibusdam ambagibus fieri nequeat. methodum sequentem praeferimus.

Quando nullus numerorum $\alpha,\beta.\gamma,\delta=0$, $\frac{\alpha}{\gamma}$ et $\frac{\beta}{\delta}$ eadem signa habebunt ut $\frac{\gamma}{\alpha}$, $\frac{\delta}{\beta}$. Quando itaque neutra harum quantitatum signum idem habet ut $a^{\prime}$ sive $a$, adeoque $\frac{-\surd D+b}{a^{\prime}}$ inter $\frac{\gamma}{\alpha}$ et $\frac{\delta}{\beta}$ cadit: neutra quantitatum $\frac{\alpha}{\gamma}$, $\frac{\beta}{\delta}$ signum idem ut $a$ habebit, cadetque $\frac{a^{\prime}}{-\surd D+b}=\frac{-\surd D-b}{a}$ (propter $aa^{\prime}=D-bb$) inter $\frac{\alpha}{\gamma}$ et $\frac{\beta}{\delta}$. Quare pro eo casu ubi neque $\alpha$ neque $\beta=0$, pars prima theor. etiam pro casu secundo est demonstrata (nam conditio ut neque $\gamma$ neque $\delta=0$, iam in theor. ipso est adiecta). Simili modo, quando nullus numerorum $\alpha,\beta,\gamma,\delta=0$,
\SourceLeaf{183}
et neque $\frac{\alpha}{\gamma}$ neque $\frac{\beta}{\delta}$ signum signo ipsius $a$ vel $a^{\prime}$ oppositum habet, adeoque ${\frac{\surd D-b}{a^{\prime}}}$ inter $\frac{\alpha}{\gamma}$ et $\frac{\beta}{\delta}$ iacet: etiam $\frac{\gamma}{\alpha}$ et $\frac{\delta}{\beta}$ signum oppositum signo ipsius $a^{\prime}$ non habebit, cadetque $\frac{a}{\surd D-b}=\frac{\surd D+b}{a^{\prime}}$ inter $\frac{\gamma}{\alpha}$ et $\frac{\delta}{\beta}$. In eo igitur casu ubi neque $\gamma$ neque $\delta=0$ pars secunda theor. etiam pro casu {secundo} est demonstrata.

Nihil itaque superesset quam ut demonstretur, partem primam theor. etiam pro casu secundo locum habere si alteruter numerorum $\alpha,\beta$ sit $=0$, et partem secundam pro casu primo si aut $\gamma$ aut $\delta=0$. At \textit{omnes hi casus sunt impossibiles}. Supponamus enim, pro parte \textit{prima} theor., esse neque $\gamma$ neque $\delta=0$; $\frac{\alpha}{\gamma}$, $\frac{\beta}{\delta}$ non habere signum idem ut $a$ atque esse 1) $\alpha=0$. Tum ex aequ. $\alpha\delta-\beta\gamma=\pm1$ fit $\beta=\pm1$, $\gamma=\pm1$. Hinc ex [1] $A=-a^{\prime}$, quare $A$ et $a^{\prime}$, adeoque etiam $a$ et $A^{\prime}$ signa opposita habent, unde fit $\surd\bigl(D-\frac{aA^{\prime}}{\delta\delta}\bigr)>\surd D>b$. Hinc patet in [4] necessario signum inferius accipi debere, quia accepto superiori $\frac{\beta}{\delta}$ manifesto signum idem obtineret ut $a$. Fit itaque $\frac{\beta}{\delta}>\frac{-\surd D-b}{a}>1$ (propter $a<\surd D+b$ ex def. formae reductae), \textit{Q. E. A.} quum $\beta=\pm1$, et $\delta$ non $=0$. --- 2) Sit $\beta=0$. Tum ex aequ. $\alpha\delta-\beta\gamma=\pm1$ fit $\alpha=\pm1$, $\delta=\pm1$. Hinc ex [2] $-A^{\prime}=-a^{\prime}$, quare $a^{\prime}$ et $a$ et $A$ signa eadem habebunt, unde fit ${\surd\bigl(D+\frac{aA}{\alpha\alpha}\bigr)}>\surd D>b$. Hinc patet in [3] signum inferius accipi debere, quia accepto superiori $\frac{\alpha}{\gamma}$ signum idem obtineret ut $a$. Fit itaque $\frac{\alpha}{\gamma}>\frac{-\surd D-b}{a}>1$, \textit{Q. E. A.} eadem ratione ut ante. --- Pro parte \textit{secunda} si supponimus neque $\alpha$ neque $\beta=0$; $\frac{\gamma}{\alpha}$, $\frac{\delta}{\beta}$ non habere signum signo ipsius $a^{\prime}$ oppositum atque 1) $\gamma=0$: ex aequ. $\alpha\delta-\beta\gamma=\pm1$ fit $\alpha=\pm1$, $\delta=\pm1$. Hinc ex [1] $A=a$, quare $a^{\prime}$ et $A^{\prime}$ signa eadem habebunt, unde fit $\surd\bigl(D+\frac{a^{\prime}A^{\prime}}{\beta\beta}\bigr)>\surd D>b$. Quocirca in [6] signum superius erit accipiendum, quia accepto inferiori, $\frac{\delta}{\beta}$ obtineret signum oppositum signo ipsius $a^{\prime}$. Fit igitur $\frac{\delta}{\beta}>\frac{\surd D+b}{a^{\prime}}>1$, \textit{Q. E. A.}, quia $\delta=\pm1$ et $\beta$ non $=0$. Tandem 2) si esset $\delta=0$, ex $\alpha\delta-\beta\gamma=\pm1$ fit $\beta=\pm1$, $\gamma=\pm1$, adeoque ex [2] $-A^{\prime}=a$. Hinc $\surd\bigl(D-\frac{a^{\prime}A}{\alpha\alpha}\bigr)>\surd D>b$, quare in [5] signum superius accipiendum. Hinc $\frac{\gamma}{\alpha}>\frac{\surd D+b}{a^{\prime}}>1$, \textit{Q. E. A.} --- Quare theorema in omni sua extensione est demonstratum.

Quum differentia inter $\frac{\alpha}{\gamma}$ et $\frac{\beta}{\delta}$ sit $=\frac{1}{\gamma\delta}$: differentia inter $\frac{\pm\surd D-b}{a}$ et $\frac{\alpha}{\gamma}$ vel $\frac{\beta}{\delta}$ erit $<\frac{1}{\gamma\delta}$; inter $\frac{\pm\surd D-b}{a}$ autem et $\frac{\alpha}{\gamma}$, vel inter illam quantitatem et $\frac{\beta}{\delta}$ nulla fractio iacere poterit, cuius denominator non sit maior quam $\gamma$ aut $\delta$ (\textit{lemma praec.}). --- Eodem modo differentia quantitatis ${\frac{\pm\surd D+b}{a}}$ a fractione $\frac{\gamma}{\alpha}$ vel hac $\frac{\delta}{\beta}$
\SourceLeaf{184}
erit minor quam $\frac{1}{\alpha\beta}$, et inter illam quantitatem et neutram harum fractionum iacere potest fractio cuius denominator non sit maior quam $\alpha$ et $\beta$.

\Needspace{8\baselineskip}
\Article{192}
Ex applicatione theor. praec. ad algorithmum art. 188 sequitur, quantitatem $\frac{\surd D-b}{a}$ quam per $L$ designabimus, iacere inter $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ et $\frac{\beta^{\prime}}{\delta^{\prime}}$; inter $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ et $\frac{\beta^{\prime\prime}}{\delta^{\prime\prime}}$; inter $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ et $\frac{\beta^{\prime\prime\prime}}{\delta^{\prime\prime\prime}}$ etc. (facile enim ex art. 189, 3 fin. deducitur, nullum horum limitum habere signum oppositum signo ipsius $a$; quare quantitati radicali $\surd D$ signum positivum tribui debet) sive inter $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ et $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$; inter $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ et $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ etc. Omnes itaque fractiones $\frac{\alpha^{\prime}}{\gamma^{\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime}}$ etc. ipsi $L$ ab eadem parte iacebunt, omnesque $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime\prime}}$ etc. a parte altera. Quoniam vero $\gamma^{\prime}<\gamma^{\prime\prime\prime}$, $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ iacebit \textit{extra} $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ et $L$, similique ratione $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ extra $L$ et $\frac{\alpha^{\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime}}$; $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ extra $L$ et $\frac{\alpha^{\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime}}$ etc. Unde manifestum est, has quantitates iacere sequenti ordine:
\[
\frac{\alpha^{\prime}}{\gamma^{\prime}},\ \frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}},\ \frac{\alpha^{\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime}}\mathinner{\ldotp\ldotp\ldotp} L\mathinner{\ldotp\ldotp\ldotp}\frac{\alpha^{\prime\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime\prime}},\ \frac{\alpha^{\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime}},\ \frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}
\]
Differentia autem inter $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ et $L$ erit minor quam differentia inter $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ et $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ \textit{i. e.} $<\frac{1}{\gamma^{\prime}\gamma^{\prime\prime}}$, similique ratione differentia inter $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ et $L$ erit $<\frac{1}{\gamma^{\prime\prime}\gamma^{\prime\prime\prime}}$ etc. Quamobrem fractiones $\frac{\alpha^{\prime}}{\gamma^{\prime}}$, $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ etc. continuo propius ad limitem $L$ accedunt, et quoniam $\gamma^{\prime},\gamma^{\prime\prime},\gamma^{\prime\prime\prime}$ continuo in infinitum crescunt, differentia fractionum a limite quavis quantitate data minor fieri potest.

Ex art. 189 nulla quantitatum $\frac{\gamma}{\alpha}$, $\frac{{}^{\prime}\gamma}{{}^{\prime}\alpha}$, $\frac{{}^{\prime\prime}\gamma}{{}^{\prime\prime}\alpha}$ etc. signum idem habebit ut $a$; hinc per ratiocinia praecedentibus omnino similia sequitur, illas et hanc $\frac{-\surd D+b}{a^{\prime}}$, quam per $L^{\prime}$ designabimus, iacere sequenti ordine:
\[
\frac{\gamma}{\alpha},\ \frac{{}^{\prime\prime}\gamma}{{}^{\prime\prime}\alpha},\ \frac{{}^{\prime\prime\prime\prime}\gamma}{{}^{\prime\prime\prime\prime}\alpha}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp} L^{\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}\frac{{}^{\prime\prime\prime\prime\prime}\gamma}{{}^{\prime\prime\prime\prime\prime}\alpha},\ \frac{{}^{\prime\prime\prime}\gamma}{{}^{\prime\prime\prime}\alpha},\ \frac{{}^{\prime}\gamma}{{}^{\prime}\alpha}
\]
Differentia autem inter $\frac{\gamma}{\alpha}$ et $L^{\prime}$ minor erit quam $\frac{1}{{}^{\prime}\alpha\alpha}$, differentia inter $\frac{{}^{\prime}\gamma}{{}^{\prime}\alpha}$ et $L^{\prime}$ minor quam $\frac{1}{{}^{\prime\prime}\alpha{}^{\prime}\alpha}$ etc. Quare fractiones $\frac{\gamma}{\alpha}$, $\frac{{}^{\prime}\gamma}{{}^{\prime}\alpha}$ etc. continuo propius ad $L^{\prime}$ accedent, et differentia quavis quantitate data minor fieri poterit.

In \textit{ex.} art. 188 fit $L=\frac{\surd79-{8}}{3}=0{,}2960648$ et fractiones appropinquantes $\frac{0}{1}$, $\frac{1}{3}$, $\frac{2}{7}$, $\frac{3}{10}$, $\frac{5}{17}$, $\frac{8}{27}$, $\frac{45}{152}$, $\frac{143}{483}$, etc. Est autem $\frac{143}{483}=0{,}2960662$. --- Ibidem fit $L^{\prime}=\frac{-\surd79+{8}}{5}=-0{,}1776388$, fractionesque approximantes $\frac{0}{1}$, $-\frac{1}{5}$, $-\frac{1}{6}$, $-\frac{2}{11}$, $-\frac{3}{17}$, $-\frac{8}{45}$, $-\frac{27}{152}$, $-\frac{143}{805}$ etc. Est vero $\frac{143}{805}=0{,}1776397$.
\SourceLeaf{185}
\Needspace{8\baselineskip}
\Article{193}
\textsc{Theorema.} \textit{Si formae reductae $f$, $F$ proprie aequivalentes sunt: altera in alterius periodo contenta erit.}

Sit $f=(a,b,-a^{\prime})$, $F=(A,B,-A^{\prime})$, determinans harum formarum $D$, transeatque illa in hanc per substitutionem propriam $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{D}$. Tum dico, si periodus formae $f$ quaeratur progressioque utrinque infinita formarum reductarum atque transformationum formae $f$ in ipsas eruatur, eodem modo ut art. 188: \textit{vel} $+\mathfrak{A}$ fore aequalem termino alicui progressionis $\mathinner{\ldotp\ldotp\ldotp}{}^{\prime\prime}\alpha,{}^{\prime}\alpha,\alpha,\alpha^{\prime},\alpha^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}$, hocque posito $=\alpha^m$, $+\mathfrak{B}$ fore $=\beta^m$, $+\mathfrak{C}=\gamma^m$, $+\mathfrak{D}=\delta^m$; \textit{vel} $-\mathfrak{A}$ fore aequalem termino alicui $\alpha^m$, et $-\mathfrak{B},-\mathfrak{C},-\mathfrak{D}$ resp. $=\beta^m,\gamma^m,\delta^m$ (ubi $m$ etiam indicem negativum designare potest). In utroque casu $F$ manifesto identica erit cum $f^m$.

\textit{Dem.} I. Habentur quatuor aequationes,
\begin{align*}
a\mathfrak{A}\mathfrak{A}+2b\mathfrak{A}\mathfrak{C}-a^{\prime}\mathfrak{C}\mathfrak{C}&=A \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[1]}\\
a\mathfrak{A}\mathfrak{B}+b(\mathfrak{A}\mathfrak{D}+\mathfrak{B}\mathfrak{C})-a^{\prime}\mathfrak{C}\mathfrak{D}&=B \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[2]}\\
a\mathfrak{B}\mathfrak{B}+2b\mathfrak{B}\mathfrak{D}-a^{\prime}\mathfrak{D}\mathfrak{D}&=-A^{\prime} \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[3]}\\
\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}&=1 \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[4]}
\end{align*}
Consideramus autem \textit{primo} casum, ubi aliquis numerorum $\mathfrak{A}\ \mathfrak{B},\mathfrak{C},\mathfrak{D}=0$.

$1^{\circ}$ Si $\mathfrak{A}=0$, fit ex [4] $\mathfrak{B}\mathfrak{C}=-1$, adeoque $\mathfrak{B}=\pm1$, $\mathfrak{C}=\mp1$. Hinc ex [1], $-a^{\prime}=A$; ex [2], $-b\pm a^{\prime}\mathfrak{D}=B$ sive $B\equiv-b\ (\mathrm{mod.}\ a^{\prime}\text{ vel }A)$; unde sequitur formam $(A,B,-A^{\prime})$ formae $(a,b,-a^{\prime})$ ab ultima parte contiguam esse. Quoniam vero illa est reducta, necessario cum $f^{\prime}$ identica erit. Ergo $B=b^{\prime}$, adeoque ex [2] $b+b^{\prime}=-a^{\prime}\mathfrak{C}\mathfrak{D}=\pm a^{\prime}\mathfrak{D}$; hinc propter $\frac{b+b^{\prime}}{-a^{\prime}}=h^{\prime}$, fit $\mathfrak{D}=\mp h^{\prime}$. Unde colligitur, $\mp\mathfrak{A},\mp\mathfrak{B},\mp\mathfrak{C},\mp\mathfrak{D}$ esse resp. $=0,-1,+1,h^{\prime}$ sive $=\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$.

$2^{\circ}$ Si $\mathfrak{B}=0$, fit ex [4] $\mathfrak{A}=\pm1$, $\mathfrak{D}=\pm1$; ex [3] $a^{\prime}=A^{\prime}$; ex [2] $b\mp a^{\prime}\mathfrak{C}=B$, sive $b\equiv B\ (\mathrm{mod.}\ a^{\prime})$. Quoniam vero tum $f$ tum $F$ sunt formae reductae: tum $b$ tum $B$ iacebunt inter $\surd D$ et $\surd D\mp a^{\prime}$ (prout $a^{\prime}$ pos. vel neg., art. 185, 5). Quare erit necessario $b=B$, et $\mathfrak{C}=0$. Hinc formae $f$, $F$ sunt identicae atque $\pm\mathfrak{A},\pm\mathfrak{B},\pm\mathfrak{C},\pm\mathfrak{D}=1,0,0,1=\alpha,\beta,\gamma\ \delta$ (resp.).

$3^{\circ}$ Si $\mathfrak{C}=0$, fit ex [4] $\mathfrak{A}=\pm1$, $\mathfrak{D}=\pm1$; ex [1] $a=A$; ex [2] $\pm a\mathfrak{B}+b=B$ sive $b\equiv B\ (\mathrm{mod.}\ a)$. Quia vero tum $b$ tum $B$ iacent inter $\surd D$
\SourceLeaf{186}
et $\surd D\mp a$: erit necessario $B=b$ et $\mathfrak{B}=0$. Quare casus hic a praecedente non differt.

$4^{\circ}$ Si $\mathfrak{D}=0$, fit ex [4] $\mathfrak{B}=\pm1$, $\mathfrak{C}=\mp1$; ex [3] $a=-A^{\prime}$; ex [2] $\pm a\mathfrak{A}-b=B$ sive $B\equiv-b\ (\mathrm{mod.}\ a)$. Hinc forma $F$ formae $f$ a parte prima contigua erit, et proin cum forma ${}^{\prime}f$ identica. Quare propter $\frac{{}^{\prime}b+b}{a}=h$, et $B={}^{\prime}b$, erit $\pm\mathfrak{A}=h$. Unde colligitur $\pm\mathfrak{A},\pm\mathfrak{B},\pm\mathfrak{C},\pm\mathfrak{D}$ resp. esse $=h,1,-1,0$, $={}^{\prime}\alpha,{}^{\prime}\beta,{}^{\prime}\gamma,{}^{\prime}\delta$.

Superest itaque casus ubi nullus numerorum $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{D}=0$. Hic per Lemma art. 190 quantitates $\frac{\mathfrak{A}}{\mathfrak{C}}$, $\frac{\mathfrak{B}}{\mathfrak{D}}$, $\frac{\mathfrak{C}}{\mathfrak{A}}$, $\frac{\mathfrak{D}}{\mathfrak{B}}$ idem signum habebunt, oriunturque inde duo casus, quum signum hoc vel cum signo ipsorum $a$, $a^{\prime}$ convenire vel ipsi oppositum esse possit.

II. Si $\frac{\mathfrak{A}}{\mathfrak{C}}$, $\frac{\mathfrak{B}}{\mathfrak{D}}$ idem signum habent ut $a$: quantitas $\frac{\surd D-b}{a}$ (quam designabimus per $L$) inter has fractiones sita erit (art. 191). Demonstrabimus iam, $\frac{\mathfrak{A}}{\mathfrak{C}}$ aequalem fore alicui fractionum $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime}}$ etc., atque $\frac{\mathfrak{B}}{\mathfrak{D}}$ proxime sequenti, scilicet si $\frac{\mathfrak{A}}{\mathfrak{C}}$ fuerit $=\frac{\alpha^m}{\gamma^m}$, $\frac{\mathfrak{B}}{\mathfrak{D}}$ fore $=\frac{\alpha^{m+1}}{\gamma^{m+1}}$. In art. praec. ostendimus, quantitates $\frac{\alpha^{\prime}}{\gamma^{\prime}}$, $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ etc. (quas brevitatis gratia per (1), (2), (3) etc. denotabimus), atque $L$, hunc ordinem (I) observare: $(1),(3),(5)\mathinner{\ldotp\ldotp\ldotp} L\mathinner{\ldotp\ldotp\ldotp}(6),(4),(2)$; prima harum quantitatum est $=0$ (propter $\alpha^{\prime}=0$), reliquae omnes idem signum habent ut $L$ sive $a$. Quoniam vero per hyp. $\frac{\mathfrak{A}}{\mathfrak{C}}$, $\frac{\mathfrak{B}}{\mathfrak{D}}$ (pro quibus scribemus $\mathfrak{M},\mathfrak{N}$) idem signum habent: patet has quantitates ipsi (1) a dextra iacere (aut si mavis ab eadem parte a qua $L$), et quidem, quum $L$ iaceat inter ipsas, alteram ipsi $L$ a dextra, alteram a laeva. Facile vero ostendi potest, $\mathfrak{M}$ ipsi (2) a dextra iacere non posse, alioquin enim $\mathfrak{N}$ iaceret inter (1) et $L$, unde sequeretur \textit{primo} (2) iacere inter $\mathfrak{M}$ et $\mathfrak{N}$, adeoque denominatorem fractionis (2) maiorem esse denominatore fractionis $\mathfrak{N}$ (art. 190), \textit{secundo} $\mathfrak{N}$ iacere inter (1) et (2), adeoque denom. fractionis $\mathfrak{N}$ esse maiorem quam denom. fractionis (2), \textit{Q. E. A.}

Supponamus $\mathfrak{M}$ nulli fractionum (2), (3), (4) etc. aequalem esse, ut, quid inde sequatur, videamus. Tum manifestum est, si fractio $\mathfrak{M}$ ipsi $L$ a laeva iaceat, necessario eam sitam esse aut inter (1) et (3), aut inter (3) et (5), aut inter (5) et (7) etc. (quoniam $L$ est irrationalis, adeoque ipsi $\mathfrak{M}$ certo inaequalis, fractionesque (1), (3), (5) etc. quavis quantitate data, ipsi $L$ inaequali, propius ad $L$ accedere possunt). Si vero $\mathfrak{M}$ ipsi $L$ a dextra iacet: necessario iacebit aut inter (2) et (4), aut inter (4) et (6) aut inter (6) et (8) etc. Ponamus itaque $\mathfrak{M}$ iacere inter
\SourceLeaf{187}
$(m)$ et $(m+2)$, patetque quantitates $\mathfrak{M},(m),(m+1),(m+2),L$ iacere sequenti ordine,
\begin{center}
(II)\HistoricalNote{*)}{Nihil hic refert, sive ordo in (II) idem sit ut in (I), sive huic oppositus, \textit{i. e.} sive $(m)$ etiam in (I) ipsi $L$ a laeva iaceat sive a dextra.}:\qquad $(m),\ (\mathfrak{M}),\ (m+2),\ L,\ (m+1)$
\end{center}
Tum erit necessario $\mathfrak{N}=(m+1)$. Iacebit enim $\mathfrak{N}$ ipsi $L$ a dextra; si vero etiam ipsi $(m+1)$ a dextra iaceret, $(m+1)$ iaceret inter $\mathfrak{M}$ et $\mathfrak{N}$, unde $\gamma^{m+1}>\mathfrak{C}$, $\mathfrak{M}$ vero inter $(m)$ et $(m+1)$ unde $\mathfrak{C}>\gamma^{m+1}$ (art. 190), \textit{Q. E. A.}; si vero $\mathfrak{N}$ ipsi $(m+1)$ a laeva iaceret, sive inter $(m+2)$ et $(m+1)$, foret $\mathfrak{D}>\gamma^{m+2}$, et quia $(m+2)$ inter $\mathfrak{M}$ et $\mathfrak{N}$, foret $\gamma^{m+2}>\mathfrak{D}$, \textit{Q. E. A.} Erit itaque $\mathfrak{N}=(m+1)$, sive $\frac{\mathfrak{B}}{\mathfrak{D}}=\frac{\alpha^{m+1}}{\gamma^{m+1}}=\frac{\beta^m}{\delta^m}$.

Quia $\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}=1$, $\mathfrak{B}$ erit primus ad $\mathfrak{D}$ et ex simili ratione $\beta^m$ primus ad $\delta^m$. Unde facile perspicitur aequationem $\frac{\mathfrak{B}}{\mathfrak{D}}=\frac{\beta^m}{\delta^m}$ consistere non posse, nisi fuerit aut $\mathfrak{B}=\beta^m$, $\mathfrak{D}=\delta^m$, aut $\mathfrak{B}=-\beta^m$, $\mathfrak{D}=-\delta^m$. Iam quum forma $f$ per substitutionem propriam $\alpha^m,\beta^m,\gamma^m,\delta^m$ in formam $f^m$ transmutetur, quae est $(\pm a^m,b^m,\mp a^{m+1})$: habebuntur aequationes
\begin{align*}
a\alpha^m\alpha^m+2b\alpha^m\gamma^m-a^{\prime}\gamma^m\gamma^m&=\pm a^m \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[5]}\\
a\alpha^m\beta^m+b(\alpha^m\delta^m+\beta^m\gamma^m)-a^{\prime}\gamma^m\delta^m&=b^m \quad \mathinner{\ldotp\ldotp\ldotp\ldotp} \tag*{[6]}\\
a\beta^m\beta^m+2b\beta^m\delta^m-a^{\prime}\delta^m\delta^m&=\mp a^{m+1} \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[7]}\\
\alpha^m\delta^m-\beta^m\gamma^m&=1 \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[8]}
\end{align*}
Hinc fit: (ex aequ. 7 et 3), $\mp a^{m+1}=-A^{\prime}$. Porro multiplicando aequationem [2] per $\alpha^m\delta^m-\beta^m\gamma^m$, aequationem [6] per $\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}$ et subtrahendo facile per evolutionem confirmatur esse
\begin{equation*}
\begin{aligned}
B-b^m={}&(\mathfrak{C}\alpha^m-\mathfrak{A}\gamma^m)\bigl(a\mathfrak{B}\beta^m\\
&\qquad+b(\mathfrak{D}\beta^m+\mathfrak{B}\delta^m)-a^{\prime}\mathfrak{D}\delta^m\bigr)\\
&+(\mathfrak{B}\delta^m-\mathfrak{D}\beta^m)\bigl(a\mathfrak{A}\alpha^m\\
&\qquad+b(\mathfrak{C}\alpha^m+\mathfrak{A}\gamma^m)-a^{\prime}\mathfrak{C}\gamma^m\bigr)
\quad \mathinner{\ldotp\ldotp}
\end{aligned}
\tag*{[9]}
\end{equation*}
sive quoniam vel $\beta^m=\mathfrak{B}$, $\delta^m=\mathfrak{D}$ vel $\beta^m=-\mathfrak{B}$, $\delta^m=-\mathfrak{D}$,
\[
\begin{aligned}
B-b^m&=\pm(\mathfrak{C}\alpha^m-\mathfrak{A}\gamma^m)(a\mathfrak{B}\mathfrak{B}+2b\mathfrak{B}\mathfrak{D}-a^{\prime}\mathfrak{D}\mathfrak{D})\\
&=\mp(\mathfrak{C}\alpha^m-\mathfrak{A}\gamma^m)A^{\prime}
\end{aligned}
\]
Hinc $B\equiv b^m\ (\mathrm{mod.}\ A^{\prime})$; quia vero tum $B$ tum $b^m$, inter $\surd D$ et $\surd D\mp A^{\prime}$ iacent, necessario erit $B=b^m$ adeoque $\mathfrak{C}\alpha^m-\mathfrak{A}\gamma^m=0$, sive $\frac{\mathfrak{A}}{\mathfrak{C}}=\frac{\alpha^m}{\gamma^m}$, \textit{i. e.} $\mathfrak{M}=(m)$.

Hoc modo itaque ex suppositione, $\mathfrak{M}$ nulli quantitatum (2), (3), (4) etc. aequalem esse, deduximus, eam revera alicui aequalem esse. Quodsi vero ab
\SourceLeaf{188}
initio supponimus, esse $\mathfrak{M}=(m)$, manifesto erit vel $\mathfrak{A}=\alpha^m$, $\mathfrak{C}=\gamma^m$, vel $-\mathfrak{A}=\alpha^m$, $-\mathfrak{C}=\gamma^m$. In utroque casu fit ex [1] et [5] $A=\pm a^m$, et ex [9] $B-b^m=\pm(\mathfrak{B}\delta^m-\mathfrak{D}\beta^m)A$, sive $B\equiv b^m\ (\mathrm{mod.}\ A)$. Hinc simili modo ut supra concluditur $B=b^m$, et hinc $\mathfrak{B}\delta^m=\mathfrak{D}\beta^m$; quare quum $\mathfrak{B}$ ad $\mathfrak{D}$ primus sit et $\beta^m$ ad $\delta^m$: erit aut $\mathfrak{B}=\beta^m$, $\mathfrak{D}=\delta^m$ aut $-\mathfrak{B}=\beta^m$, $-\mathfrak{D}=\delta^m$, et proin ex [7] $-A^{\prime}=\mp a^{m+1}$. Quamobrem formae $F$, $f^m$ identicae erunt. Adiumento aequationis $\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}=\alpha^m\delta^m-\beta^m\gamma^m$ autem nullo negotio probatur, poni debere $+\mathfrak{B}=\beta^m$, $+\mathfrak{D}=\delta^m$, quando $+\mathfrak{A}=\alpha^m$, $+\mathfrak{C}=\gamma^m$; contra $-\mathfrak{B}=\beta^m$, ${-\mathfrak{D}=-\delta^m}$, quando $-\mathfrak{A}=\alpha^m$, $-\mathfrak{C}=\gamma^m$. \textit{Q. E. D.}

III. Si signum quantitatum $\frac{\mathfrak{A}}{\mathfrak{C}}$ etc. signo ipsius $a$ oppositum: demonstratio praecedenti tam similis est, ut praecipua tantum momenta addigitavisse sufficiat. Iacebit $\frac{-\surd D+b}{a^{\prime}}$ inter $\frac{\mathfrak{C}}{\mathfrak{A}}$ et $\frac{\mathfrak{D}}{\mathfrak{B}}$. Fractio $\frac{\mathfrak{D}}{\mathfrak{B}}$ alicui fractionum
\begin{equation*}
\frac{{}^{\prime}\delta}{{}^{\prime}\beta},\ \frac{{}^{\prime\prime}\delta}{{}^{\prime\prime}\beta},\ \frac{{}^{\prime\prime\prime}\delta}{{}^{\prime\prime\prime}\beta}\text{ etc. aequalis erit}
\quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{(I)}
\end{equation*}
\begin{equation*}
\text{qua posita }=\frac{{}^m\delta}{{}^m\beta},\qquad \frac{\mathfrak{C}}{\mathfrak{A}}\text{ erit }=\frac{{}^m\gamma}{{}^m\alpha}
\quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{(II)}
\end{equation*}
Demonstratur autem (I) ita: Si $\frac{\mathfrak{D}}{\mathfrak{B}}$ nulli illarum fractionum aequalis esse supponitur: inter duas tales $\frac{{}^m\delta}{{}^m\beta}$ et $\frac{{}^{m+2}\delta}{{}^{m+2}\beta}$ iacere debebit. Hinc vero eodem modo ut supra deducitur, necessario esse
\[
\frac{\mathfrak{C}}{\mathfrak{A}}=\frac{{}^{m+1}\delta}{{}^{m+1}\beta}=\frac{{}^m\gamma}{{}^m\alpha}
\]
atque vel $\mathfrak{A}={}^m\alpha$, $\mathfrak{C}={}^m\gamma$, vel $-\mathfrak{A}={}^m\alpha$, $-\mathfrak{C}={}^m\gamma$. Quoniam vero $f$ per substitutionem propriam ${}^m\alpha,{}^m\beta,{}^m\gamma,{}^m\delta$ in formam
\[
{}^m f=(\pm{}^m a,{}^m b,\mp{}^{m-1}a)
\]
transit: hinc emergunt tres aequationes, ex quibus coniunctis cum aequ. 1, 2, 3, 4 atque hac, ${}^m\alpha{}^m\delta-{}^m\beta{}^m\gamma=1$ deducitur eodem modo ut supra, terminum primum $A$ formae $F$ termino primo formae ${}^m f$ aequalem esse, illiusque terminum medium medio huius congruum secundum modulum $A$, unde sequitur, quia utraque forma est reducta, adeoque utriusque terminus medius inter $\surd D$ et $\surd D\mp A$ situs, hos terminos medios aequales esse: hinc vero deducitur $\frac{{}^m\delta}{{}^m\beta}=\frac{\mathfrak{D}}{\mathfrak{B}}$. Veritas itaque assertionis (I) derivata hic est ex suppositione illam esse falsam.

Supponendo autem $\frac{{}^m\delta}{{}^m\beta}=\frac{\mathfrak{D}}{\mathfrak{B}}$, prorsus simili modo et per easdem aequatio%
\SourceLeaf{189}%
nes demonstratur, esse etiam ${\frac{{}^m\gamma}{{}^m\beta}}=\frac{\mathfrak{C}}{\mathfrak{A}}$, quod erat secundum (II). Hinc vero adiumento aequationum $\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}=1$, ${}^m\alpha{}^m\delta-{}^m\beta{}^m\gamma=1$ deducitur esse vel
\[
\mathfrak{A}={}^m\alpha,\ \mathfrak{B}={}^m\beta,\ \mathfrak{C}={}^m\gamma,\ \mathfrak{D}={}^m\delta
\]
vel
\[
-\mathfrak{A}={}^m\alpha,\ -\mathfrak{B}={}^m\beta,\ -\mathfrak{C}={}^m\gamma,\ -\mathfrak{D}={}^m\delta
\]
formasque $F$, ${}^m f$ identicas. \textit{Q. E. D.}

\Needspace{8\baselineskip}
\Article{194}
Quum formae quas supra socias vocavimus (art. 187, 6) semper sint improprie aequivalentes (art. 159), perspicuum est, si formae reductae $F$, $f$ improprie aequivalentes sint, formaeque $F$ socia forma $G$, formas $f$, $G$ proprie aequivalentes fore adeoque formam $G$ in periodo formae $f$ contentam. Quodsi itaque formae $F$, $f$ tum proprie tum improprie aequivalentes sunt, patet, tum $F$ tum $G$ in periodo formae $f$ reperiri debere. Quare periodus haec sibi ipsi socia erit, duasque formas ancipites continebit (art. 187, 7). Vnde theorema art. 165 egregie confirmatur, ex quo iam poteramus esse certi, formam aliquam ancipitem dari formis $F$, $f$ aequivalentem.

\Needspace{8\baselineskip}
\Article{195}
\textsc{Problema.} \textit{Propositis duabus formis quibuscunque $\Phi$, $\varphi$ eiusdem determinantis: diiudicare utrum aequivalentes sint, annon.}

\textit{Sol.} Quaerantur duae formae reductae $F$, $f$ propositis $\Phi$, $\varphi$ resp. proprie aequivalentes (art. 183). Quae prout aut proprie tantum aequivalent, aut improprie tantum, aut utroque modo, aut neutro; etiam propositae aut proprie tantum aequivalentes erunt, aut improprie tantum, aut utroque aut neutro modo. Evolvatur periodus alterutrius formae reductae \textit{e. g.} periodus formae $f$. Si forma $F$ in hac periodo occurrit neque vero simul forma ipsi $F$ socia, manifesto casus \textit{primus} locum habebit; contra si socia haec adest neque vero $F$ ipsa, \textit{secundus}; si utraque, \textit{tertius}; si neutra, \textit{quartus}.

\textit{Ex.} Propositae sint formae $(129,92,65)$, $(42,59,81)$ determinantis 79. His proprie aequivalentes inveniuntur reductae $(10,7,-3)$, $(5,8,-3)$. Periodus formae prioris haec est: $(10,7,-3)$, $(-3,8,5)$, $(5,7,-6)$, $(-6,5,9)$, $(9,4.\,-7)$, $(-7,3,10)$. In qua quum forma $(5,8,-3)$ ipsa non reperiatur,
\SourceLeaf{190}
sed tamen socia $(-3,8,5)$: formas propositas improprie tantum aequivalere concludimus.

Si omnes formae reductae determinantis dati eodem modo ut supra (art. 187, 5) in periodos $P$, $Q$, $R$ etc. distribuuntur, atque e quavis periodo forma aliqua ad libitum eligitur, ex $P$, $F$; ex $Q$, $G$; ex $R$, $H$ etc.: inter has formas $F,G,H$ etc. duae quae proprie aequivaleant esse non poterunt. Quaevis autem alia forma eiusdem determinantis alicui ex istis proprie aequivalens erit et quidem \textit{unicae} tantum. Hinc manifestum est, \textit{omnes formas huius determinantis in totidem classes distribui posse, quot habeantur periodi}, scilicet referendo eas quae formae $F$ proprie aequivalent in primam classem, eas quae formae $G$ proprie aequivalent in secundam etc. Hoc modo omnes formae in eadem classe contentae proprie aequivalentes erunt, formae vero e classibus diversis non poterunt proprie aequivalere. Sed hic huic argumento infra fusius explicando non immoramur.

\Needspace{8\baselineskip}
\Article{196}
\textsc{Problema.} \textit{Propositis duabus formis proprie aequivalentibus $\Phi$, $\varphi$: invenire transformationem propriam alterius in alteram.}

\textit{Sol.} Per methodum art. 183 inveniri poterunt duae series formarum
\[
\Phi,\Phi^{\prime},\Phi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}\Phi^n\quad\text{et}\quad\varphi,\varphi^{\prime},\varphi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}\varphi^\nu
\]
tales ut quaevis forma sequens praecedenti proprie aequivaleat, ultimaeque $\Phi^n$, $\varphi^\nu$ sint formae reductae; et quum $\Phi$, $\varphi$ proprie aequivalentes esse supponantur, necessario $\Phi^n$ in periodo formae $\varphi^\nu$ contenta erit. Sit $\varphi^\nu=f$ ipsiusque periodus usque ad formam $\Phi^n$ haec
\[
f,\ f^{\prime},\ f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp} f^{m-1},\ \Phi^n
\]
ita ut in hac periodo index formae $\Phi^n$ sit $m$; designenturque formae quae oppositae sunt sociis formarum
\begin{center}
$\Phi,\ \Phi^{\prime},\ \Phi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}\Phi^n$\quad per $\Psi,\ \Psi^{\prime},\ \Psi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}\Psi^n$ resp.\HistoricalNote{*)}{Ita ut $\Psi$ oriatur ex $\Phi$ commutando terminum primum et ultimum tribuendoque medio signum oppositum, similiterque de reliquis.}.
\end{center}
Tum in progressione
\SourceLeaf{191}
\[
\varphi,\ \varphi^{\prime},\ \varphi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp} f,\ f^{\prime},\ f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp} f^{m-1},\ \Psi^{n-1},\ \Psi^{n-2}\mathinner{\ldotp\ldotp\ldotp}\Psi,\ \Phi
\]
quaevis forma praecedenti ab ultima parte contigua erit, unde per art. 177 inveniri poterit transformatio propria primae $\varphi$ in ultimam $\Phi$. Illud autem de formis reliquis progressionis nullo negotio perspicitur; de his $f^{m-1}$, $\Psi^{n-1}$ sic probatur: Sit
\[
\begin{gathered}f^{m-1}=(g,h,i);\quad f^m\text{ sive }\Phi^n=(g^{\prime},h^{\prime},i^{\prime});\\ \Phi^{n-1}=(g^{\prime\prime},h^{\prime\prime},i^{\prime\prime})\end{gathered}
\]
Forma $(g^{\prime},h^{\prime},i^{\prime})$ tum formae $(g,h,i)$ tum formae $(g^{\prime\prime},h^{\prime\prime},i^{\prime\prime})$ ab ultima parte contigua erit; hinc $i=g^{\prime}=i^{\prime\prime}$, et $-h\equiv h^{\prime}\equiv-h^{\prime\prime}\ (\mathrm{mod.}\ i\text{ vel }g^{\prime}\text{ vel }i^{\prime\prime})$. Unde manifestum est, formam $(i^{\prime\prime},-h^{\prime\prime},g^{\prime\prime})$, \textit{i. e.} formam $\Psi^{n-1}$ formae $(g,h,i)$, \textit{i. e.} formae $f^{m-1}$ ab ultima parte contiguam esse.

Si formae $\Phi$, $\varphi$ improprie aequivalentes sunt: forma $\varphi$ proprie aequivalebit formae cui opposita est $\Phi$. Inveniri poterit itaque transformatio propria formae $\varphi$ in formam cui $\Phi$ est opposita; quae si supponitur fieri per substitutionem $\alpha,\beta,\gamma,\delta$, facile perspicitur, $\varphi$ improprie transformari in ipsam $\Phi$ per substitutionem $\alpha,-\beta,\gamma,-\delta$.

Hinc etiam perspicuum est, si formae $\Phi$, $\varphi$ tum proprie tum improprie aequivalentes sint, inveniri posse \textit{duas} transformationes, propriam et impropriam.

\textit{Ex.} Quaeritur transformatio impropria formae $(129,92,65)$ in formam $(42,59,81)$, quam illi improprie aequivalere in art. praec. invenimus. Investiganda erit itaque primo transformatio propria formae $(129,92,65)$ in formam $(42,-59,81)$. Ad hunc finem evolvitur progressio formarum haec: $(129,92,65)$, $(65,-27,10)$, $(10,7,-3)$, $(-3,8,5)$, $(5,22,81)$, $(81,59,42)$, $(42,-59,81)$. Hinc deducitur transformatio propria $-47,56,73,-87$, per quam $(129,92,65)$ transit in $(42,-59,81)$; quare per impropriam $-47,\allowbreak-56,\allowbreak73,\allowbreak87$ transibit in $(42,59,81)$.

\Needspace{8\baselineskip}
\Article{197}
Si transformatio una formae alicuius $(a,b,c)\mathinner{\ldotp\ldotp\ldotp}\varphi$ in aequivalentem $\Phi$ habetur: ex hac \textit{omnes} transformationes similes formae $\varphi$ in $\Phi$ deduci poterunt, si modo omnes solutiones aequationis indeterminatae $tt-Duu=mm$ assignari

%% ---- begin sections/source/physical192_201.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{192}
possunt, designante \(D\) determinantem formarum \(\Phi,\varphi\); \(m\) divisorem communem maximum numerorum \(a,2b,c\) (art.~162). Hoc igitur problema, quod pro valore negativo ipsius \(D\) iam supra solvimus, nunc pro positivo aggrediemur. Quia vero manifesto quivis valor ipsius \(t\) aequationi satisfaciens etiamnum mutato signo satisfacit, similiterque quivis valor ipsius \(u\): sufficiet si omnes valores \textit{positivos} ipsorum \(t,u\) assignare possimus, fungeturque quaelibet solutio per valores positivos, quatuor solutionum vice. Hoc negotium ita absolvemus, ut \textit{primo} valores \textit{minimos} ipsorum \(t,u\) (praeter hos per se obvios \(t=m,\ u=0\)) invenire, \textit{tum} ex his omnes reliquos derivare doceamus.

\Needspace{8\baselineskip}
\Article{198}
\textsc{Problema.} \textit{Invenire numeros minimos \(t,u\) aequationi indeterminatae \(tt-Duu=mm\) satisfacientes, siquidem forma aliqua \((M,N,P)\) datur, cuius determinans est \(D\), numerorumque \(M,2N,P\) divisor communis maximus \(n\).}

\textit{Sol.} Accipiatur ad lubitum forma reducta \((a,b,-a^{\prime})\ldots f\), determinantis \(D\), ubi divisor communis maximus numerorum \(a,2b,a^{\prime}\) sit \(m\), qualem dari vel inde manifestum est, quod forma reducta formae \((M,N,P)\) aequivalens inveniri potest, quae per art.~161 hac proprietate erit praedita: sed ad propositum praesens quaevis forma reducta in qua conditio haec locum habet poterit adhiberi. Evolvatur periodus formae \(f\), quam ex \(n\) formis constare supponemus. Retentis omnibus signis quibus in art.~188 usi sumus, \(f^n\) erit \((+a^n,b^n,-a^{n+1})\), quia \(n\) par, et in hanc formam transit \(f\) per substitutionem propriam \(\alpha^n,\beta^n,\gamma^n,\delta^n\). Quia vero \(f\) et \(f^n\) sunt identicae: \(f\) transit in \(f^n\) etiam per substitutionem propriam \(1,0,0,1\). Ex his duabus transformationibus similibus formae \(f\) in \(f^n\) per art.~162 deduci poterit solutio aequationis \(tt-Duu=mm\) \textit{in integris}, scilicet \(t=\frac12(\alpha^n+\delta^n)m\) (aequ.~18 art.~162), \(u=\frac{\gamma^n m}{a}\) (aequ.~19)\HistoricalNote{*)}{\begin{tabular}[t]{@{}l@{}}\(\begin{array}{@{}rll@{}}
\text{Quae in art. 162 erant}&\alpha,\beta,\gamma,\delta;&\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime};\\
\text{hic sunt}&1,0,0,1;&\alpha^n,\beta^n,\gamma^n,\delta^n;\end{array}\)
\\[0.6ex]\(\begin{array}{@{}lll@{}}A,B,C;&a,b,c;&e,\\a,b,-a^{\prime};&a,b,-a^{\prime};&1.\end{array}\)\end{tabular}}. Designentur hi valores positive accepti si forte nondum sunt per \(T,U\), eruntque hi \(T,U\) valores minimi ipsorum \(t,u\), praeter hos \(t=m,\ u=0\) (a quibus necessario erunt diversi. quia manifesto \(\gamma^n\) non poterit esse \(=0\)).

Supponamus enim dari adhuc minores valores ipsorum \(t,u\) puta \(\mathfrak{t},\mathfrak{u}\) qui sint positivi et \(\mathfrak{u}\) non \(=0\). Tum per art.~162 forma \(f\) per substitutionem propriam \(\frac1m(\mathfrak{t}-b\mathfrak{u}),\ \frac1m a^{\prime}\mathfrak{u},\ \frac1m a\mathfrak{u},\ \frac1m(\mathfrak{t}+b\mathfrak{u})\) transformabitur in formam cum ipsa
\SourceLeaf{193}
identicam. Iam ex art.~193, II sequitur, \textit{aut} \(\frac1m(\mathfrak{t}-b\mathfrak{u})\) \textit{aut} \(-\frac1m(\mathfrak{t}-b\mathfrak{u})\) alicui numerorum \(\alpha^{\prime\prime},\alpha^{\prime\prime\prime},\alpha^{\prime\prime\prime\prime}\) etc. aequalem esse debere, puta \(=\alpha^\mu\) (quia enim \(\mathfrak{tt}=D\mathfrak{uu}+mm=bb\mathfrak{uu}+aa^{\prime}\mathfrak{uu}+mm\), erit \(\mathfrak{tt}>bb\mathfrak{uu}\), adeoque \(\mathfrak{t}-b\mathfrak{u}\) positivus; hinc fractio \(\frac{\mathfrak{t}-b\mathfrak{u}}{a\mathfrak{u}}\), quae respondet fractioni \(\frac{\mathfrak{A}}{\mathfrak{C}}\) in art.~193, idem signum habebit ut \(a\) vel \(a^{\prime}\)); atque in casu priori \(\frac1m a^{\prime}\mathfrak{u},\ \frac1m a\mathfrak{u},\ \frac1m(\mathfrak{t}+b\mathfrak{u})\), in posteriori easdem quantitates mutatis signis, resp. \(=\beta^\mu,\gamma^\mu,\delta^\mu\). Sed quum sit \(\mathfrak{u}<U\) \textit{i.~e.} \(\mathfrak{u}<\frac{\gamma^n m}{a}\) et \(>0\): erit \(\gamma^\mu<\gamma^n\) et \(>0\); quocirca quum progressio \(\gamma,\gamma^{\prime},\gamma^{\prime\prime}\) etc. continuo crescat, necessario \(\mu\) iacebit inter \(0\) et \(n\) excl. Forma vero respondens, \(f^\mu\), identica erit cum forma \(f\), \textit{Q.~E.~A.}, quum omnes formae \(f,f^{\prime},f^{\prime\prime}\) etc. usque ad \(f^{n-1}\) diversae esse supponantur. Ex his colligitur, minimos valores ipsorum \(t,u\) (exceptis valoribus \(m,0\)) esse \(T,U\).

\textit{Ex.} Si \(D=79,\ m=1\): adhiberi poterit forma \((3,8,-5)\), pro qua \(n=6\), atque \(\alpha^n=-8,\ \gamma^n=-27,\ \delta^n=-152\) (art.~188). Hinc \(T=80,\ U=9\), qui sunt valores minimi numerorum \(t,u\), aequationi \(tt-79uu=1\) satisfacientes.

\Needspace{8\baselineskip}
\Article{199}
Ad praxin formulae adhuc commodiores erui possunt. Erit nimirum \(2b\gamma^n=-a(\alpha^n-\delta^n)\), quod facile ex art.~162 deducitur, multiplicando aequ.~\([19]\) per \(2b\), \([20]\) per \(a\) et mutando characteres illic adhibitos in praesentes. Hinc fit \(\alpha^n+\delta^n=2\delta^n-\frac{2b}{a}\gamma^n\), adeoque
\[
\pm T=m\left(\delta^n-\frac{b}{a}\gamma^n\right),\quad \pm U=\frac{\gamma^n m}{a}
\]
Per similem methodum hos valores obtinemus
\[
\pm T=m\left(\alpha^n+\frac{b}{a^{\prime}}\beta^n\right),\quad \pm U=\frac{\beta^n m}{a^{\prime}}
\]
Tum hae tum illae formulae perquam commodae evadunt, propter \(\gamma^n=\delta^{n-1}\), \(\alpha^n=\beta^{n-1}\), ita ut si his uteris, solam progressionem \(\beta^{\prime},\beta^{\prime\prime},\beta^{\prime\prime\prime}\ldots\beta^n\); si illis uti mavis, solam hanc \(\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}\) etc. supputavisse sufficiat. Praeterea ex art.~189, 3 facile deducitur, quum \(n\) necessario sit par, \(\alpha^n\) et \(\frac{b}{a^{\prime}}\beta^n\) eadem signa habere; neque minus \(\delta^n\) et \(\frac{b}{a}\gamma^n\), ita ut in formula priori pro \(T\) differentia absoluta, in posteriori summa absoluta accipi debeat, neque adeo ad signa respicere omnino opus sit. Receptis signis in art.~189, 4 adhibitis erit ex formula priori
\[
\begin{aligned}T&=m[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^n]-\frac{mb}{a}[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^{n-1}],\\U&=\frac{m}{a}[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^{n-1}]\end{aligned}
\]
\SourceLeaf{194}
ex posteriori
\[
\begin{aligned}T&=m[k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^{n-1}]+\frac{mb}{a^{\prime}}[k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^n],\\U&=\frac{m}{a^{\prime}}[k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^n]\end{aligned}
\]
ubi pro valore ipsius \(T\) etiam \(m\left[k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^n,\frac{b}{a^{\prime}}\right]\) scribi poterit.

\textit{Ex.} Pro \(D=61,\ m=2\) adhiberi potest forma \((2,7,-6)\), pro qua eruitur \(n=6\); \(k^{\prime},k^{\prime\prime},k^{\prime\prime\prime},k^{\prime\prime\prime\prime},k^{\prime\prime\prime\prime\prime},k^{\prime\prime\prime\prime\prime\prime}\) resp. \(=2,2,7,2,2,7\). Hinc fit
\[
\begin{aligned}T&=2[2,2,7,2,2,7]-7[2,2,7,2,2]\\&=2888-1365=1523\end{aligned}
\]
ex formula prima; idem provenit ex secunda
\[
T=2[2,7,2,2]+\tfrac73[2,7,2,2.7]
\]
\[
U\text{ vero fit }=[2,2,7,2,2]=\tfrac13[2,7,2,2,7]=195.
\]
Ceterum plura artificia adhuc dantur, per quae calculus contrahi potest, sed de his fusius hic loqui brevitas non permittit.

\Needspace{8\baselineskip}
\Article{200}
Ut ex valoribus minimis ipsorum \(t,u\) \textit{omnes} obtineamus, aequationem \(TT-DUU=mm\) ita exhibemus
\[
\left(\frac{T}{m}+\frac{U}{m}\surd D\right)\left(\frac{T}{m}-\frac{U}{m}\surd D\right)=1
\]
unde etiam erit
\[
\left(\frac{T}{m}+\frac{U}{m}\surd D\right)^e\left(\frac{T}{m}-\frac{U}{m}\surd D\right)^e=1\quad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\tag*{[1]}
\]
denotante \(e\) numerum quemcunque. Iam designabimus brevitatis caussa valores quantitatum
\begingroup\postdisplaypenalty=10000
\[
\begin{gathered}\frac{m}{2}\left(\frac{T}{m}+\frac{U}{m}\surd D\right)^e+\frac{m}{2}\left(\frac{T}{m}-\frac{U}{m}\surd D\right)^e,\\
\frac{m}{2\surd D}\left(\frac{T}{m}+\frac{U}{m}\surd D\right)^e-\frac{m}{2\surd D}\left(\frac{T}{m}-\frac{U}{m}\surd D\right)^e\text{\textsuperscript{*)}}\end{gathered}
\]
\HistoricalDisplayNote{*)}{In his solis quatuor expressionibus et in aequ.~\([1]\) \(e\) denotat \textit{exponentem} potestatis: in reliquis literae apici adscriptae semper \textit{indicem} designant.}\endgroup
generaliter per \(t^e,u^e\) resp. \textit{i.~e.} illarum valores pro \(e=0\), per \(t^{0},u^{0}\) (qui erunt \(m,0\)); pro \(e=1\) per \(t^{\prime},u^{\prime}\) (qui fiunt \(T,U\)); pro \(e=2\) per \(t^{\prime\prime},u^{\prime\prime}\); pro \(t=3\) per \(t^{\prime\prime\prime},u^{\prime\prime\prime}\) etc. --- demonstrabimusque, si pro \(e\) accipiantur omnes numeri integri non negativi \textit{i.~e.} \(0\), omnesque positivi ab \(1\) usque ad \(\infty\), expressiones illas exhibere omnes valores positivos ipsorum \(t,u\): scilicet I) omnes valores illarum expressio%
\SourceLeaf{195}%
num esse revera valores ipsorum \(t,u\); II) omnes valores illos esse numeros integros; III) nullos valores positivos ipsorum \(t,u\) dari qui sub formulis illis non contineantur.

I. Substitutis pro \(t^e,u^e\) valoribus suis nullo negotio adiumento aequ.~\([1]\) confirmatur, esse
\[
(t^e+u^e\surd D)(t^e-u^e\surd D)=mm,\quad \textit{i.~e.}\quad t^e t^e-Du^e u^e=mm
\]

II. Eodem modo facile confirmatur, esse generaliter
\[
t^{e+1}+t^{e-1}=\frac{2T}{m}t^e,\quad u^{e+1}+u^{e-1}=\frac{2T}{m}u^e
\]
Hinc manifestum est, duas progressiones \(t^{0},t^{\prime},t^{\prime\prime},t^{\prime\prime\prime}\) etc., \(u^{0},u^{\prime},u^{\prime\prime},u^{\prime\prime\prime}\) etc. esse recurrentes, et utriusque scalam relationis \(\frac{2T}{m},-1\), scilicet
\[
t^{\prime\prime}=\frac{2T}{m}t^{\prime}-t^{0},\quad t^{\prime\prime\prime}=\frac{2T}{m}t^{\prime\prime}-t^{\prime}\text{ etc.,}\quad u^{\prime\prime}=\frac{2T}{m}u^{\prime}\text{ etc.}
\]
Iam quoniam per hyp. forma aliqua datur, \((M,N,P)\), determinantis \(D\), in qua \(M,2N,P\) per \(m\) sunt divisibiles: habebitur
\[
TT=(NN-MP)UU+mm
\]
eritque adeo manifesto \(4TT\) per \(mm\) divisibilis. Hinc \(\frac{2T}{m}\) erit numerus integer et quidem positivus. Quia vero \(t^{0}=m,\ t^{\prime}=T,\ u^{0}=0,\ u^{\prime}=U\), adeoque integri: omnes \(t^{\prime\prime},t^{\prime\prime\prime}\) etc. \(u^{\prime\prime},u^{\prime\prime\prime}\) etc. etiam integri erunt. Porro perspicuum est, quia \(TT>mm\), omnes \(t^{0},t^{\prime},t^{\prime\prime},t^{\prime\prime\prime}\) etc. positivos et continuo in infinitum crescentes esse, nec non omnes \(u^{0},u^{\prime},u^{\prime\prime},u^{\prime\prime\prime}\) etc.

III. Supponamus, dari adhuc alios valores positivos ipsorum \(t,u\) qui in progressione \(t^{0},t^{\prime},t^{\prime\prime}\) etc. \(u^{0},u^{\prime},u^{\prime\prime}\) etc. non contenti sint, puta \(\mathfrak{T},\mathfrak{U}\). Manifestum est. quum progressio \(u^{0},u^{\prime}\) etc. a \(0\) in infinitum crescat, \(\mathfrak{U}\) necessario inter duos terminos proximos, \(u^n\) et \(u^{n+1}\) situm fore, ita ut sit \(\mathfrak{U}>u^n\) et \(\mathfrak{U}<u^{n+1}\). Ut absurditatem, huius suppositionis demonstremus, observamus

\(1^{\circ}\) Aequationi \(tt-Duu=mm\) satisfactum iri etiam ponendo
\[
t=\frac1m(\mathfrak{T}t^n-D\mathfrak{U}u^n),\quad u=\frac1m(\mathfrak{U}t^n-\mathfrak{T}u^n).
\]
\SourceLeaf{196}
Hoc quidem nullo negotio per substitutionem confirmatur: quod vero hi valores quos ponemus brevitatis gratia \(=\tau,\upsilon\), semper sunt numeri \textit{integri}, ita ostendimus. Si \((M,N,P)\) est forma determinantis \(D\), atque \(m\) divisor communis numerorum \(M,2N,P\): erit tum \(\mathfrak{T}+N\mathfrak{U}\) tum \(t^n+Nu^n\) per \(m\) divisibilis adeoque etiam \(\mathfrak{U}(t^n+Nu^n)-u^n(\mathfrak{T}+N\mathfrak{U})\) sive \(\mathfrak{U}t^n-\mathfrak{T}u^n\). Quare \(\upsilon\) erit integer et proin etiam \(\tau\), quia \(\tau\tau=D\upsilon\upsilon+mm\).

\(2^{\circ}\) Patet \(\upsilon\) non posse esse \(=0\); hinc enim sequeretur
\[
\mathfrak{UU}t^n t^n=\mathfrak{TT}u^n u^n
\]
sive
\[
\mathfrak{UU}(Du^n u^n+mm)=u^n u^n(D\mathfrak{UU}+mm)
\]
sive \(\mathfrak{UU}=u^n u^n\), contra hyp. ex qua \(\mathfrak{U}>u^n\). Quum igitur praeter valorem \(0\), minimus valor ipsius \(u\) sit \(U\), erit \(\upsilon\) certe non minor quam \(U\).

\(3^{\circ}\) Facile ex valoribus ipsorum \(t^n,t^{n+1},u^n,u^{n+1}\) confirmari potest, esse
\[
mU=u^{n+1}t^n-t^{n+1}u^n.
\]
Quare \(\mathfrak{U}t^n-\mathfrak{T}u^n\) certe non erit minor quam \(u^{n+1}t^n-t^{n+1}u^n\).

\(4^{\circ}\) Iam ex aequatione \(\mathfrak{TT}-D\mathfrak{UU}=mm\) habetur
\[
\frac{\mathfrak{T}}{\mathfrak{U}}=\surd\left(D+\frac{mm}{\mathfrak{UU}}\right)
\]
et similiter
\[
\frac{t^{n+1}}{u^{n+1}}=\surd\left(D+\frac{mm}{u^{n+1}u^{n+1}}\right)
\]
unde facile deducitur esse \(\frac{\mathfrak{T}}{\mathfrak{U}}>\frac{t^{n+1}}{u^{n+1}}\). Hinc vero et ex conclusione in \(3^{\circ}\) sequitur
\[
\begin{aligned}&(\mathfrak{U}t^n-\mathfrak{T}u^n)\left(t^n+u^n\frac{\mathfrak{T}}{\mathfrak{U}}\right)\\&\qquad>(u^{n+1}t^n-t^{n+1}u^n)\left(t^n+u^n\frac{t^{n+1}}{u^{n+1}}\right)\end{aligned}
\]
sive, evolutione facta, et loco ipsorum \(\mathfrak{TT},\ t^n t^n,\ t^{n+1}t^{n+1}\) substitutis valoribus suis \(D\mathfrak{UU}+mm,\ Du^n u^n+mm,\ Du^{n+1}u^{n+1}+mm\),
\[
\frac1{\mathfrak{U}}(\mathfrak{UU}-u^n u^n)>\frac1{u^{n+1}}(u^{n+1}u^{n+1}-u^n u^n)
\]
unde, quoniam utraque quantitas manifesto positiva, fit transponendo \(\mathfrak{U}+\frac{u^n u^n}{u^{n+1}}>u^{n+1}+\frac{u^n u^n}{\mathfrak{U}}\), \textit{Q.~E.~A.}, quia quantitatis prioris pars prima \textit{minor} est
\SourceLeaf{197}
quam pars prima quantitatis secundae, nec non illius secunda minor quam secunda huius. Quamobrem suppositio consistere nequit et progressiones \(t^{0},t^{\prime},t^{\prime\prime}\) etc. \(u^{0},u^{\prime},u^{\prime\prime}\) etc. omnes valores positivos ipsorum \(t,u\) exhibebunt.

\textit{Ex.} Pro \(D=61,\ m=2\) valores minimos positivos ipsorum \(t,u\) invenimus \(1523,195\): quare \textit{omnes} valores positivi exhibebuntur per has formulas
\[
\begin{aligned}
t&=\left(\frac{1523}{2}+\frac{195}{2}\surd61\right)^e+\left(\frac{1523}{2}-\frac{195}{2}\surd61\right)^e\\
u&=\frac1{\surd61}\left(\left(\frac{1523}{2}+\frac{195}{2}\surd61\right)^e-\left(\frac{1523}{2}-\frac{195}{2}\surd61\right)^e\right)
\end{aligned}
\]
Invenitur autem
\[
\begin{aligned}
t^{0}&=2,\quad t^{\prime}=1523,\\
t^{\prime\prime}&=1523t^{\prime}-t^{0}=2319527,\\
t^{\prime\prime\prime}&=1523t^{\prime\prime}-t^{\prime}=3532618098\text{ etc.}\\
u^{0}&=0,\quad u^{\prime}=195,\\
u^{\prime\prime}&=1523u^{\prime}-u^{0}=296985,\\
u^{\prime\prime\prime}&=1523u^{\prime\prime}-u^{\prime}=452307960\text{ etc.}
\end{aligned}
\]

\Needspace{8\baselineskip}
\Article{201}
Circa problema in artt. praecc. tractatum sequentes observationes adhuc adiicimus.

1) Quum aequationem \(tt-Duu=mm\) pro omnibus casibus solvere docuerimus, ubi \(m\) est divisor communis maximus trium numerorum \(M,2N,P\), talium ut \(NN-MP=D\): operae pretium est omnes numeros qui tales divisores esse possunt sive omnes valores ipsius \(m\) pro valore dato ipsius \(D\) assignare. Ponatur \(D=nnD^{\prime}\), ita ut \(D^{\prime}\) a factoribus quadraticis omnino sit liber, quod obtinetur si pro \(nn\) assumitur maximum quadratum ipsum \(D\) metiens: sin vero \(D\) iam per se nullum factorem quadraticum implicaret, fieri deberet \(n=1\). Tum dico

\textit{Primo}, si \(D^{\prime}\) fuerit formae \(4k+1\), quemvis divisorem ipsius \(2n\) fore valorem ipsius \(m\), et vice versa. Si enim \(g\) est divisor ipsius \(2n\), habebitur forma \(\left(g,n,\frac{nn(1-D^{\prime})}{g}\right)\), cuius determinans est \(D\), et in qua manifesto divisor communis maximus numerorum \(g,2n,\frac{nn(D^{\prime}-1)}{g}\) erit \(g\) (patet enim \(\frac{nn(D^{\prime}-1)}{gg}=\frac{4nn}{gg}\cdot\frac{D^{\prime}-1}{4}\) esse numerum integrum). Si vero, vice versa, \(g\) supponitur esse valor ipsius \(m\), scilicet divisor communis maximus numerorum \(M,2N,P\), atque \(NN-MP=D\): manifesto \(4D\) sive \(4nnD^{\prime}\) divisibilis erit per \(gg\). Hinc vero sequitur, \(2n\) necessario per \(g\) divisibilem esse. Si enim \(g\) ipsum \(2n\) non metiretur, \(g\) et \(2n\) haberent divisorem communem maximum minorem quam \(g\), quo posito \(=\delta\), at%
\SourceLeaf{198}%
que \(2n=\delta n^{\prime},\ g=\delta g^{\prime}\), foret \(n^{\prime}n^{\prime}D^{\prime}\) per \(g^{\prime}g^{\prime}\) divisibilis, \(n^{\prime}\) ad \(g^{\prime}\) adeoque etiam \(n^{\prime}n^{\prime}\) ad \(g^{\prime}g^{\prime}\) primus et proin etiam \(D^{\prime}\) per \(g^{\prime}g^{\prime}\) divisibilis, contra hyp. secundum quam \(D^{\prime}\) ab omni factore quadratico est liberatus.

\textit{Secundo}, si \(D^{\prime}\) fuerit formae \(4k+2\) vel \(4k+3\). quemvis divisorem ipsius \(n\) fore valorem ipsius \(m\), et vice versa quemvis valorem ipsius \(m\) metiri ipsum \(n\). Si enim \(g\) est divisor ipsius \(n\), habebitur forma \(\left(g,0,-\frac{nnD^{\prime}}{g}\right)\), cuius determinans \(=D\), et ubi manifesto numerorum \(g,0,\frac{nnD^{\prime}}{g}\) divisor communis maximus erit \(g\). --- Si vero \(g\) supponitur esse valor ipsius \(m\), puta divisor communis maximus numerorum \(M,2N,P\), atque \(NN-MP=D\): eodem modo ut supra \(g\) metietur ipsum \(2n\), sive \(\frac{2n}{g}\) erit integer. Si quotiens hic esset impar: quadratum \(\frac{4nn}{gg}\) foret \(\equiv1\ (\mathrm{mod.}\ 4)\), adeoque \(\frac{4nnD^{\prime}}{gg}\) aut \(\equiv2\) aut \(\equiv3\ (\mathrm{mod.}\ 4)\). At \(\frac{4nnD^{\prime}}{gg}=\frac{4D}{gg}=\frac{4NN}{gg}-\frac{4MP}{gg}\equiv\frac{4NN}{gg}(\mathrm{mod.}\ 4)\), et proin \(\frac{4NN}{gg}\) aut \(\equiv2\) aut \(\equiv3\ (\mathrm{mod.}\ 4)\), \textit{Q.~E.~A.}, quia omne quadratum aut cifrae aut unitati secundum modulum \(4\) congruum esse debet. Quare quotiens \(\frac{2n}{g}\) necessario erit par, adeoque \(\frac{n}{g}\) integer, sive \(g\) divisor ipsius \(n\).

Patet itaque, \(1\) semper esse valorem ipsius \(m\), sive aequationem \(tt-Duu=1\) pro quovis valore positivo non quadrato ipsius \(D\) per praecedentia resolubilem esse; \(2\) tunc tantummodo esse valorem ipsius \(m\), si \(D\) fuerit aut formae \(4k\), aut formae \(4k+1\).

2) Si \(m\) est maior quam \(2\), attamen numerus idoneus, solutio aequationis \(tt-Duu=mm\) reduci potest ad solutionem similis aequationis, ubi \(m\) est aut \(1\) aut \(2\). Scilicet posito ut ante \(D=nnD^{\prime}\), si \(m\) ipsum \(n\) metitur, metietur \(mm\) ipsum \(D\). Tum si valores minimi ipsorum \(p,q\) in aequatione \(pp-\frac{D}{mm}qq=1\) supponuntur esse \(p=P,\ q=Q\), valores minimi ipsorum \(t,u\) in aequatione \(tt-Duu=mm\) erunt \(t=mP,\ u=Q\). --- Si vero \(m\) ipsum \(n\) non metitur, metietur saltem ipsum \(2n\) eritque certo par; \(\frac{4D}{mm}\) autem integer. Et si tunc valores minimi ipsorum \(p,q\) in aequatione \(pp-\frac{4D}{mm}qq=4\) inventi sunt \(p=P,\ q=Q\): valores minimi ipsorum \(t,u\) in aequatione \(tt-Duu=mm\) erunt \(t=\frac{m}{2}P,\ u=Q\). --- In utroque autem casu non solum ex valoribus minimis ipsorum \(p,q\) valores minimi ipsorum \(t,u\), sed ex \textit{omnibus} valoribus illorum \textit{omnes} valores horum per hanc methodum manifesto deduci poterunt.

3) Designantibus \(t^{0},u^{0};\ t^{\prime},u^{\prime};\ t^{\prime\prime},u^{\prime\prime}\) etc. omnes valores positivos ipsorum
\SourceLeaf{199}
\(t,u\) in aequatione \(tt-Duu=mm\) (ut in art. praec.), si contingit ut valores quidam ex serie illa, valoribus primis in eadem secundum modulum quemcunque datum \(r\), congrui sint, puta \(t^\rho\equiv t\) (sive \(\equiv m\)), \(u^\rho\equiv u^{0}\) sive \(\equiv0\ (\mathrm{mod.}\ r)\); simulque valores proxime sequentes valoribus secundis, puta
\[
t^{\rho+1}\equiv t^{\prime},\quad u^{\rho+1}\equiv u^{\prime}\quad(\mathrm{mod.}\ r)
\]
erit etiam
\[
t^{\rho+2}\equiv t^{\prime\prime},\quad u^{\rho+2}\equiv u^{\prime\prime};\quad t^{\rho+3}\equiv t^{\prime\prime\prime},\quad u^{\rho+3}\equiv u^{\prime\prime\prime}\text{ etc.}
\]
Hoc facile inde deducitur, quod utraque series \(t^{0},t^{\prime},t^{\prime\prime}\) etc., \(u^{0},u^{\prime},u^{\prime\prime}\) etc. est ex recurrentium genere, scilicet quoniam
\[
t^{\prime\prime}=\frac{2T}{m}t^{\prime}-t^{0},\quad t^{\rho+2}=\frac{2T}{m}t^{\rho+1}-t^\rho
\]
erit
\[
t^{\prime\prime}\equiv t^{\rho+2}
\]
similiterque de reliquis. --- Hinc autem sequitur, fore generaliter
\[
t^{h+\rho}\equiv t^h,\quad u^{h+\rho}\equiv u^h(\mathrm{mod.}\ r)
\]
denotante \(h\) numerum quemcunque, nec non adhuc generalius, si fuerit
\[
\mu\equiv\nu\ (\mathrm{mod.}\ \rho),\quad\text{fore }t^\mu\equiv t^\nu,\quad u^\mu\equiv u^\nu(\mathrm{mod.}\ r).
\]

4) Conditionibus autem in observ. praec. requisitis semper satisfieri potest, scilicet semper inveniri potest index \(\rho\) (pro modulo quocunque dato \(r\)), pro quo sit
\[
t^\rho\equiv t^{0},\quad t^{\rho+1}\equiv t^{\prime},\quad u^\rho\equiv u^{0},\quad u^{\rho+1}\equiv u^{\prime}
\]
Ad quod demonstrandum observamus

\textit{primo}, conditioni tertiae semper satisfieri posse. Nullo enim negotio per criteria in (1) tradita perspicietur, etiam aequationem \(pp-rrDqq=mm\) solubilem fore; et si valores minimi positivi ipsorum \(p,q\) (praeter hos \(m,0\)) supponuntur esse \(P,Q\): inter valores ipsorum \(t,u\) manifesto erunt etiam \(t=P,\ u=rQ\). Quare \(P,rQ\) in progressionibus \(t^{0},t^{\prime}\) etc., \(u^{0},u^{\prime}\) etc. contenti erunt, et si \(P=t^\lambda,\ rQ=u^\lambda\), erit \(u^\lambda\equiv0\equiv u^{0}(\mathrm{mod.}\ r)\). Praeterea facile perspicietur, inter \(u^{0}\) et \(u^\lambda\) nullum terminum fore ipsi \(u^{0}\) secundum modulum \(r\) congruum.

\textit{Secundo} patet, si hic insuper tres reliquae conditiones adimpletae sint, puta si etiam \(u^{\lambda+1}\equiv u^{\prime},\ t^\lambda\equiv t^{0},\ t^{\lambda+1}\equiv t^{\prime}\), poni tantummodo debere \(\rho=\lambda\). Si
\SourceLeaf{200}
vero una aut altera illarum conditionum locum non habet, dico certe statui posse \(\rho=2\lambda\). Nam ex aequat.~\([1]\) formulisque generalibus pro \(t^e,u^e\) in art.~praec. deducitur
\[
t^{2\lambda}=\frac1m(t^\lambda t^\lambda+Du^\lambda u^\lambda)=\frac1m(mm+2Du^\lambda u^\lambda)
\]
adeoque
\[
\frac{t^{2\lambda}-t^{0}}{r}=\frac{2Du^\lambda u^\lambda}{mr}
\]
quae quantitas erit numerus integer, quia per hyp. \(r\) ipsum \(u^\lambda\) metitur, nec non \(mm\) ipsum \(4D\), adeoque a potiori \(m\) ipsum \(2D\). --- Porro erit \(u^{2\lambda}=\frac2m t^\lambda u^\lambda\), et quoniam
\[
4t^\lambda t^\lambda=4Du^\lambda u^\lambda+4mm
\]
adeoque per \(mm\) divisibilis, \(2t^\lambda\) erit divisibilis per \(m\), et proin \(u^{2\lambda}\) per \(r\), sive
\[
u^{2\lambda}\equiv u^{0}\ (\mathrm{mod.}\ r)
\]
Tertio invenitur
\[
t^{2\lambda+1}=t^{\prime}+\frac{2Du^\lambda u^{\lambda+1}}{m}
\]
et quoniam ex simili ratione \(\frac{2Du^\lambda}{mr}\) est integer, erit
\[
t^{2\lambda+1}\equiv t^{\prime}\ (\mathrm{mod.}\ r)
\]
Tandem reperitur
\[
u^{2\lambda+1}=u^{\prime}+\frac{2t^{\lambda+1}u^\lambda}{m}
\]
et quoniam \(2t^{\lambda+1}\) per \(m\) divisibilis est, \(u^\lambda\) per \(r\): erit
\[
u^{2\lambda+1}\equiv u^{\prime}\ (\mathrm{mod.}\ r).\quad \textit{Q.~E.~D.}
\]

Ceterum usus posteriorum duarum observationum in sequentibus apparebit.

\Needspace{8\baselineskip}
\Article{202}
Casus particularis problematis, nempe solvere aequationem \(tt-Duu=1\), iam a geometris seculi praecedentis fuit agitatus. Sagacissimus Fermatius problema hoc analystis Anglis proposuit, Wallisiusque Brounkerum tamquam inventorem solutionis, quam in \textit{Alg. Cap.}~98, \textit{Opp. T.}~II \textit{p.}~418 sqq. tradit, nominat; Ozanam Fermatium; denique ill. Euler, qui de illo egit in \textit{Comm. Petr.}~VI \textit{p.}~175, \textit{Comm. nov.}~XI \textit{p.}~28\HistoricalNote{*)}{In hac comm. algorithmus quem art.~27 exposuimus, per similia signa exhibetur, quod nos illic annotare negleximus.}, \textit{Algebra P.}~II \textit{p.}~226, \textit{Opusc. An.}~I \textit{p.}~310, Pellium. unde
\SourceLeaf{201}
problema illud a quibusdam auctoribus \textit{Pellianum} vocatum est. Omnes hae solutiones, si essentiam spectas, conveniunt cum ea quam obtinemus, si in art.~198 formam reductam eam adoptamus in qua \(a=1\); attamen operationem quam praescribunt tandem necessario \textit{finiri}, sive problema semper \textit{revera solubile} esse, nemo ante ill. La Grange rigorose\HistoricalNote{*)}{Quae Wallisius ad hunc finem protulit l.~c.~p.~427, 428 nihil ponderis habent. Paralogismus in eo consistit, quod p.~428 l.~4, supponit, proposita quantitate \(p\) inveniri posse numeros integros \(a,z\) tales ut \(\frac{z}{a}\) minor sit quam \(p\), defectus vero \textit{assignato} minor. Hoc utique verum est, quando defectus \textit{assignatus} est \textit{quantitas data}, neque vero, quando ab \(a\) et \(z\) pendet adeoque variabilis est, uti in casu praesenti evenit.} demonstravit, \textit{Mélanges de la Soc. de Turin T.}~IV \textit{p.}~19, et concinnius \textit{Hist. de l'Ac. de Berlin}, 1767, \textit{p.}~237. Exstat haec disquisitio etiam in \textit{supplementis ad Euleri Algebram} iam saepius laudatis. Ceterum methodus nostra (ex principiis omnino diversis petita, neque ad casum \(m=1\) restricta) plerumque plures vias ad solutionem perveniendi suppeditat, quoniam in art.~198 a quavis alia forma reducta \((a,b,-a^{\prime})\) proficisci possumus.

\Needspace{8\baselineskip}
\Article{203}
\textsc{Problema.} \textit{Si formae \(\Phi,\varphi\) sunt aequivalentes, omnes transformationes alterius in alteram exhibere.}

\textit{Sol.} Quando formae hae unico tantum modo aequivalentes sunt (\textit{i.~e.} aut proprie tantum aut improprie tantum) quaeratur per art.~196 transformatio una formae \(\varphi\) in \(\Phi\), quae sit \(\alpha,\beta,\gamma,\delta\), patetque alias quam quae huic sint similes, dari non posse. Quando vero \(\varphi,\Phi\) tum proprie tum improprie aequivalent, quaerantur duae transformationes dissimiles. \textit{i.~e.} altera propria altera impropria, puta \(\alpha,\beta,\gamma,\delta\) et \(\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}\), eritque quaevis alia transformatio aut huic aut illi similis. Si itaque forma \(\varphi\) est \((a,b,c)\), ipsius determinans \(=D\), divisor communis maximus numerorum \(a,2b,c\) (uti semper in praec.) \(m\), atque \(t,u\) indefinite omnes numeri aequationi \(tt-Duu=mm\) satisfacientes: in casu priori omnes transformationes formae \(\varphi\) in \(\Phi\) contentae erunt sub prima formularum sequentium I, in posteriori vel sub prima I vel sub secunda II.
\[
\begin{array}{@{}lll@{}}
\mathrm{I}\;\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&\frac1m(\alpha t-(\alpha b+\gamma c)u),&\frac1m(\beta t-(\beta b+\delta c)u)\\[1ex]
&\frac1m(\gamma t+(\alpha a+\gamma b)u),&\frac1m(\delta t+(\beta a+\delta b)u)\\[1.5ex]
\mathrm{II}\;\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&\frac1m(\alpha^{\prime}t-(\alpha^{\prime}b+\gamma^{\prime}c)u),&\frac1m(\beta^{\prime}t-(\beta^{\prime}b+\delta^{\prime}c)u)\\[1ex]
&\frac1m(\gamma^{\prime}t+(\alpha^{\prime}a+\gamma^{\prime}b)u),&\frac1m(\delta^{\prime}t+(\beta^{\prime}a+\delta^{\prime}b)u)
\end{array}
\]

%% ---- begin sections/source/physical202_211.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{202}
\textit{Ex.} - Desiderantur omnes transformationes formae $(129,92,65)$ in formam $(42,59,81)$. Has improprie tantum aequivalentes esse in art.~195 invenimus et in art. seq. transformationem impropriam illius in hanc eruimus $-47,-56,73,87$. Quamobrem omnes transformationes formae $(129,92,65)$ in $(42,59,81)$ exhibebuntur per formulam
\[
-(47t+421u),\quad -(56t+503u).\quad 73t+653u,\quad 87t+780u
\]
ubi $t$, $u$ sunt indefinite omnes numeri aequationi $tt-79uu=1$ satisfacientes; hi vero exhibentur per formulas
\[
\begin{aligned}
\pm t&=\tfrac12\bigl((80+9\sqrt{79})^e+(80-9\sqrt{79})^e\bigr)\\
\pm u&=\tfrac{1}{2\sqrt{79}}\bigl((80+9\sqrt{79})^e-(80-9\sqrt{79})^e\bigr)
\end{aligned}
\]
ubi pro $e$ omnes numeri integri non negativi sunt accipiendi.

\Needspace{8\baselineskip}
\Article{204}
Perspicuum est, formulam generalem omnes transformationes exhibentem eo \textit{simpliciorem} evadere, quo simplicior fuerit transformatio initialis ex qua formula est deducta. Iam quum arbitrarium sit, a qua transformatione proficiscamur, saepenumero formula generalis simplicior reddi potest, si ex formula primo inventa transformatio simplicior deducitur tribuendo ipsis $t$, $u$ valores determinatos, et tunc ex hac alia formula componitur. Ita \textit{e.~g.} positis in formula in ex. art. praec. inventa, $t=80$, $u=-9$, prodit transformatio simplicior quam ea a qua profecti eramus, scilicet $29,47,-37,-60$, unde deducitur formula generalis $29t-263u$, $47t-424u$, $-37t+337u$, $-60t+543u$. Quando itaque per praecepta praecedentia formula generalis eruta est, tentari poterit, annon, tribuendo ipsis $t$, $u$ valores determinatos $\pm t^{\prime},\pm u^{\prime};\ \pm t^{\prime\prime},\pm u^{\prime\prime}$ etc. transformatio obtineatur simplicior quam ea ex qua formula deducta fuit, in quo casu ex illa transformatione formula simplicior derivari poterit. --- Ceterum in diiudicanda simplicitate aliquid arbitrarii remanet, quod si operae pretium esset ad normam fixam revocare, nec non in progressione $t^{\prime},u^{\prime};\ t^{\prime\prime},u^{\prime\prime}$ etc. \textit{limites} assignare possemus, ultra quos transformationes continuo minus simplices prodeant, ita ut ultra progredi opus non sit sed intra illos tentamen instituisse sufficiat: attamen quum plerumque per methodos a nobis praescriptas transformatio simplicissima vel sta%
\SourceLeaf{203}%
tim vel adhibitis pro $t$, $u$ valoribus $\pm t^{\prime},\pm u^{\prime}$ prodire soleat, hanc disquisitionem brevitatis gratia supprimimus.

\Needspace{8\baselineskip}
\Article{205}
\textsc{Problema.} \textit{Invenire omnes repraesentationes numeri dati $M$ per formulam datam $axx+2bxy+cyy$, cuius determinans positivus non-quadratus $=D$.}

\textit{Sol.} Primo observamus, investigationem repraesentationum per valores ipsorum $x$, $y$ inter se non primos, hic prorsus eodem modo, ut supra (art.~181) pro formis determinantis negativi, ad eum casum reduci posse, ubi repraesentationes per valores indeterminatarum inter se primos quaeruntur, quod igitur hic repetere superfluum foret. Ad possibilitatem repraesentationum per valores ipsorum $x,y$ inter se primos autem requiritur, ut $D$ sit residuum quadraticum ipsius $M$, et si omnes valores expressionis $\sqrt D\;(\mathrm{mod.}\,M)$ sunt $N,-N,N^{\prime},-N^{\prime},N^{\prime\prime},-N^{\prime\prime}$ etc. (quos ita accipere licet ut nullus sit $>\tfrac12M$), quaevis repraesentatio numeri $M$ per formam propositam ad aliquem horum valorum pertinebit. Ante omnia itaque valores illi erui debebunt; tunc repraesentationes ad singulos pertinentes deinceps investigari. Repraesentationes ad valorem $N$ pertinentes non dabuntur, nisi formae $(a,b,c)$ et $(M,N,\frac{NN-D}{M})$ proprie aequivalentes sunt; si vero sunt, quaeratur transformatio aliqua propria prioris in posteriorem, quae sit $\alpha,\beta,\gamma,\delta$. Tum habebitur repraesentatio numeri $M$ per formam $(a,b,c)$ ad valorem $N$ pertinens haec: $x=\alpha$, $y=\gamma$, omnesque repraesentationes ad hunc valorem pertinentes exhibebuntur per formulam
\[
x=\tfrac1m\bigl(\alpha t-(\alpha b+\gamma c)u\bigr),\qquad
y=\tfrac1m\bigl(\gamma t+(\alpha a+\gamma b)u\bigr)
\]
designante $m$ divisorem communem maximum numerorum $a,2b,c$; et $t$, $u$ indefinite omnes numeros aequationi $tt-Duu=mm$ satisfacientes. --- Ceterum manifestum est, formulam hanc generalem eo simpliciorem evadere, quo simplicior sit transformatio $\alpha,\beta,\gamma,\delta$ ex qua deducta est; quare haud inutile erit, transformationem simplicissimam formae $(a,b,c)$ in $(M,N,\frac{NN-D}{M})$ secundum art. praec. antea eruere, et ex hac formulam deducere. --- Prorsus eodem modo repraesentationes ad valores reliquos $-N,N^{\prime},-N^{\prime}$ etc. pertinentes (si quae dantur) per formulas generales exhiberi possunt.

\textit{Ex.} Quaerantur omnes repraesentationes numeri $585$ per formulam
\SourceLeaf{204}
$42xx+62xy+21yy$. Quod ad repraesentationes per valores ipsorum $x$, $y$ inter se non primos pertinet, statim patet alias huius generis dari non posse, quam in quibus divisor communis maximus ipsorum $x$, $y$ sit $3$: quum $585$ per unicum quadratum $9$ divisibilis sit. Quando itaque omnes repraesentationes numeri $\frac{585}{9}$ \textit{i.~e.} $65$ per formam $42x^{\prime}x^{\prime}+62x^{\prime}y^{\prime}+21y^{\prime}y^{\prime}$ inventae sunt, in quibus $x^{\prime}$ ad $y^{\prime}$ primus; omnes repraesentationes numeri $585$ per formam $42xx+62xy+21yy$, in quibus $x$ ad $y$ non primus, ex illis derivabuntur ponendo $x=3x^{\prime}$, $y=3y^{\prime}$. Valores expressionis $\sqrt{79}\;(\mathrm{mod.}\,65)$ sunt $\pm12,\pm27$. Repraesentatio numeri $65$ ad valorem $-12$ pertinens invenitur $x^{\prime}=2$, $y^{\prime}=-1$; quocirca omnes repraesentationes ipsius $65$ ad hunc valorem pertinentes exhibebuntur per formulam $x^{\prime}=2t-41u$, $y^{\prime}=-t+53u$, adeoque omnes repraesentationes ipsius $585$ \textit{hinc} oriundae per formulam $x=6t-123u$, $y=-3t+159u$. Simili modo invenitur formula generalis omnes repraesentationes numeri $65$ ad valorem $+12$ pertinentes exhibens $x^{\prime}=22t-199u$, $y^{\prime}=-23t+211u$; et formula omnes repraesentationes numeri $585$ hinc oriundas complectens $x=66t-597u$, $y^{\prime}=-69t+633u$. Ad valores $+27$ et $-27$ autem nulla repraesentatio numeri $65$ pertinet. --- Ut repraesentationes numeri $585$ per valores ipsorum $x$, $y$ inter se primos inveniantur, primo valores expressionis $\sqrt{79}\;(\mathrm{mod.}\,585)$ eruere oportet, qui sunt $\pm77,\pm103,\pm157,\pm248$. Ad valores $\pm77,\pm103,\pm248$ invenitur nullam repraesentationem pertinere; ad valorem $-157$ autem pertinet repraesentatio $x=3$, $y=1$, unde deducitur formula generalis omnes repraesentationes ad hunc valorem pertinentes exhibens $x=3t-114u$, $y=t+157u$; similiterque invenitur repraesentatio ad $+157$ pertinens $x=83$, $y=-87$, et formula in qua omnes similes sunt contentae $x=83t-746u$, $y=-87t+789u$. Habentur itaque quatuor formulae generales, sub quibus omnes repraesentationes numeri $585$ per formam $42xx+62xy+21yy$ contentae sunt
\[
\begin{aligned}
x&=6t-123u&\qquad y&=-3t+159u\\
x&=66t-597u& y&=-69t+633u\\
x&=3t-114u& y&=t+157u\\
x&=83t-746u& y&=-87t+789u
\end{aligned}
\]
ubi $t,u$ indefinite omnes numeros integros denotant, qui aequationi $tt-79uu=1$ satisfaciunt.

Applicationibus specialibus disquisitionum praecedentium de formis deter%
\SourceLeaf{205}%
minantis positivi non-quadrati brevitatis gratia non immoramur, quippe quas simili modo ut artt.~176, 182 quisque, sine negotio, proprio marte instituere poterit, statimque ad formas determinantis positivi quadrati, quae solae adhuc supersunt, properamus.

\Needspace{12\baselineskip}
\begin{center}
\textit{De formis determinantis quadrati.}
\end{center}

\Needspace{8\baselineskip}
\Article{206}
\textsc{Problema.} \textit{Proposita forma $(a,b,c)$ determinantis quadrati $hh$, designante $h$ ipsius radicem positivam, invenire formam $(A,B,C)$ illi proprie aequivalentem, in qua $A$ iaceat inter limites $0$ et $2h-1$ incl., $B$ sit $=h$, $C=0$.}

\textit{Sol.} I. Quoniam $hh=bb-ac$, erit $(h-b):a=c:-(h+b)$. Sit huic rationi aequalis ratio $\beta:\delta$, ita ut $\beta$ ad $\delta$ sit primus, determinenturque $\alpha$, $\gamma$ ita ut sit $\alpha\delta-\beta\gamma=1$, quae fieri poterunt. Per substitutionem $\alpha,\beta,\gamma,\delta$ transeat forma $(a,b,c)$ in $(a^{\prime},b^{\prime},c^{\prime})$, quae igitur illi proprie aequivalens erit. Habebitur autem
\[
\begin{aligned}
b^{\prime}&=a\alpha\beta+b(\alpha\delta+\beta\gamma)+c\gamma\delta\\
&=(h-b)\alpha\delta+b(\alpha\delta+\beta\gamma)-(h+b)\beta\gamma\\
&=h(\alpha\delta-\beta\gamma)=h\\
c^{\prime}&=a\beta\beta+2b\beta\delta+c\delta\delta\\
&=(h-b)\beta\delta+2b\beta\delta-(h+b)\beta\delta=0
\end{aligned}
\]
Quodsi itaque insuper $a^{\prime}$ inter limites $0$ et $2h-1$ iam est situs, forma $(a^{\prime},b^{\prime},c^{\prime})$ omnibus conditionibus satisfaciet.

II. Si vero $a^{\prime}$ extra limites $0$ et $2h-1$ iacet, sit $A$ residuum minimum positivum ipsius $a^{\prime}$ secundum modulum $2h$, quod manifesto inter hos limites situm erit, ponaturque $A-a^{\prime}=2hk$. Tum forma $(a^{\prime},b^{\prime},c^{\prime})$ \textit{i.~e.} $(a^{\prime},h,0)$ per substitutionem $1,0,k,1$ transibit in formam $(A,h,0)$, quae formis $(a^{\prime},b^{\prime},c^{\prime})$, $(a,b,c)$ proprie aequivalens erit omnibusque conditionibus satisfaciet. --- Ceterum perspicuum est, formam $(a,b,c)$ transire in formam $(A,h,0)$ per substitutionem $\alpha+\beta k,\beta,\gamma+\delta k,\delta$.

\textit{Ex.} Proposita sit forma $(27,15,8)$ cuius determinans $=9$. Hic $h=3$; rationibus $-12:27=8:-18$ in numeris minimis aequalis est ratio $4:-9$. Positis itaque $\beta=4$, $\delta=-9$, $\alpha=-1$, $\gamma=2$, forma $(a^{\prime},b^{\prime},c^{\prime})$ fit $(-1,3,0)$. quae transit in formam $(5,3,0)$ per substitutionem $1,0,1,1$. Haec igitur est
\SourceLeaf{206}
forma quaesita, transitque in eam proposita per substitutionem propriam $3,4,-7,-9$.

Tales formas $(A,B,C)$, in quibus $C=0$, $B=h$, $A$ inter limites $0$ et $2h-1$ situs, \textit{formas reductas} vocabimus, quae igitur a formis reductis determinantis negativi, vel positivi non-quadrati, probe sunt distinguendae.

\Needspace{8\baselineskip}
\Article{207}
\textsc{Theorema.} \textit{Duae formae reductae $(a,h,0)$, $(a^{\prime},h,0)$, non identicae proprie aequivalentes esse non possunt.}

\textit{Dem.} Si enim proprie aequivalere supponuntur, transeat prior in posteriorem per substitutionem propriam $\alpha,\beta,\gamma,\delta$, habebunturque quatuor aequationes:
\begin{align*}
a\alpha\alpha+2h\alpha\gamma&=a^{\prime}\tag*{. . . . . . . . . [1]}\\
a\alpha\beta+h(\alpha\delta+\beta\gamma)&=h\tag*{. . . . . . . [2]}\\
a\beta\beta+2h\beta\delta&=0\tag*{. . . . . . . . . . [3]}\\
\alpha\delta-\beta\gamma&=1\tag*{. . . . . . . . . . . [4]}
\end{align*}
Multiplicando aequationem secundam per $\beta$, tertiam per $\alpha$ et subtrahendo fit $-h(\alpha\delta-\beta\gamma)\beta=\beta h$, sive, propter [4], $-\beta h=\beta h$, unde necessario $\beta=0$. Quare ex [4], $\alpha\delta=1$, et $\alpha=\pm1$. Hinc ex [1], $a\pm2\gamma h=a^{\prime}$. quae aequatio consistere nequit, nisi $\gamma=0$ (quoniam tum $a$ tum $a^{\prime}$ per hyp. inter $0$ et $2h-1$ iacent) \textit{i.~e.} nisi $a=a^{\prime}$, sive formae $(a,h,0)$, $(a^{\prime},h,0)$ identicae, contra hyp.

Hinc sequentia problemata, quae pro determinantibus non-quadratis multo maiorem difficultatem facessebant, nullo negotio solvi poterunt.

I. \textit{Propositis duabus formis $F$, $F^{\prime}$ eiusdem determinantis quadrati, investigare an proprie aequivaleant.} Quaerantur duae formae reductae formis $F$, $F^{\prime}$ resp. proprie aequivalentes; quae si identicae sunt, propositae proprie aequivalentes erunt, sin minus, non erunt.

II. \textit{Iisdem positis investigare an improprie aequivaleant.} Sit forma alterutri propositarum \textit{e.~g.} formae $F$ opposita, $G$; quae si formae $F^{\prime}$ proprie aequivalet, $F$ et $F^{\prime}$ improprie aequivalebunt, et contra.

\Needspace{8\baselineskip}
\Article{208}
\textsc{Problema.} \textit{Propositis duabus formis $F$, $F^{\prime}$ determinantis $hh$ proprie aequivalentibus: invenire transformationem propriam alterius in alteram.}

\SourceLeaf{207}
\textit{Sol.} Formae $F$ proprie aequivaleat forma reducta $\Phi$, quae itaque per hyp. etiam formae $F^{\prime}$ proprie aequivalebit. Quaeratur per art.~206 transformatio propria formae $F$ in $\Phi$, quae sit $\alpha,\beta,\gamma,\delta$; nec non transformatio propria formae $F^{\prime}$ in $\Phi$, quae sit $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$. Tunc $\Phi$ transformabitur in $F^{\prime}$ per substitutionem propriam $\delta^{\prime},-\beta^{\prime},-\gamma^{\prime},\alpha^{\prime}$ et hinc $F$ in $F^{\prime}$ per substitutionem propriam
\[
\alpha\delta^{\prime}-\beta\gamma^{\prime},\quad\beta\alpha^{\prime}-\alpha\beta^{\prime},\quad
\gamma\delta^{\prime}-\delta\gamma^{\prime},\quad\delta\alpha^{\prime}-\gamma\beta^{\prime}
\]

Operae pretium est, aliam formulam pro hac transformatione formae $F$ in $F^{\prime}$ evolvere, ad quam formam reductam $\Phi$ ipsam novisse ne opus quidem sit. Ponamus formam
\[
F\text{ esse }(a,b,c),\quad F^{\prime}=(a^{\prime},b^{\prime},c^{\prime}),\quad\Phi=(A,h,0)
\]
Quoniam rationibus $h-b:a$ vel $c:-(h+b)$ in numeris minimis aequalis est ratio $\beta:\delta$, facile perspicitur $\frac{h-b}{\beta}=\frac a\delta$ fore \textit{integrum}, qui sit $f$; nec non $\frac c\beta=\frac{-h-b}{\delta}$ integrum fore qui ponatur $=g$. Habebitur autem
\[
\begin{gathered}A=a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma\quad\text{adeoque}\\
\beta A=a\alpha\alpha\beta+2b\alpha\beta\gamma+c\beta\gamma\gamma\end{gathered}
\]
sive (substitutis pro $a\beta$, $\delta(h-b)$, pro $c$, $\beta g$)
\[
\beta A=\alpha\alpha\delta h+b(2\beta\gamma-\alpha\delta)\alpha+\beta\beta\gamma\gamma g
\]
sive (propter $b=-h-\delta g$)
\[
\beta A=2\alpha(\alpha\delta-\beta\gamma)h+(\alpha\delta-\beta\gamma)^2g=2\alpha h+g
\]
Simili modo
\[
\begin{aligned}
\delta A&=a\alpha\alpha\delta+2b\alpha\gamma\delta+c\gamma\gamma\delta\\
&=\alpha\alpha\delta\delta f+b(2\alpha\delta-\beta\gamma)\gamma-\beta\gamma\gamma h\\
&=(\alpha\delta-\beta\gamma)^2f+2\gamma(\alpha\delta-\beta\gamma)h=2\gamma h+f
\end{aligned}
\]
Quare
\[
\alpha=\tfrac{\beta A-g}{2h},\qquad\gamma=\tfrac{\delta A-f}{2h}
\]
Prorsus eodem modo positis
\[
\frac{h-b^{\prime}}{\beta^{\prime}}=\frac{a^{\prime}}{\delta^{\prime}}=f^{\prime},\qquad
\frac{c^{\prime}}{\beta^{\prime}}=\frac{-h-b^{\prime}}{\delta^{\prime}}=g^{\prime}
\]
fit
\[
\alpha^{\prime}=\tfrac{\beta^{\prime} A-g^{\prime}}{2h},\qquad\gamma^{\prime}=\tfrac{\delta^{\prime} A-f^{\prime}}{2h}
\]
\SourceLeaf{208}
Quibus valoribus ipsorum $\alpha,\gamma,\alpha^{\prime},\gamma^{\prime}$ in formula modo tradita pro transformatione formae $F$ in $F^{\prime}$ substitutis, transit in hanc:
\[
\tfrac{\beta f^{\prime}-\delta^{\prime}g}{2h},\quad
\tfrac{\beta^{\prime}g-\beta g^{\prime}}{2h},\quad
\tfrac{\delta f^{\prime}-\delta^{\prime}f}{2h},\quad
\tfrac{\beta^{\prime}f-\delta g^{\prime}}{2h}
\]
ex qua $A$ omnino abiit.

Si duae formae $F$, $F^{\prime}$ improprie aequivalentes proponuntur, et transformatio impropria alterius in alteram quaeritur, sit forma $G$ opposita formae $F$, et transformatio propria formae $G$ in $F^{\prime}$ haec $\alpha,\beta,\gamma.\ \delta$. Tunc manifestum est, $\alpha,\beta,-\gamma,-\delta$ fore transformationem impropriam formae $F$ in $F^{\prime}$.

Denique patet, si formae propositae et proprie et improprie aequivalentes sint, hoc modo inveniri posse transformationes duas alteram propriam alteram impropriam.

\Needspace{8\baselineskip}
\Article{209}
Nihil itaque iam superest quam ut ex una transformatione omnes reliquas similes deducere doceamus. Hoc vero pendet a solutione aequationis indeterminatae $tt-hhuu=mm$, designante $m$ divisorem communem maximum numerorum $a,2b,c$, si $(a,b,c)$ est alterutra formarum aequivalentium. Sed haec aequatio semper duobus tantum modis solvi potest, nempe ponendo aut $t=m$, $u=0$, aut $t=-m$, $u=0$. Ponamus enim dari adhuc aliam solutionem $t=T$, $u=U$, ita ut $U$ non $=0$. Quia $mm$ ipsum $4hh$ certo metitur, erit $\frac{4TT}{mm}=\frac{4hhUU}{mm}+4$, atque tum $\frac{4TT}{mm}$ tum $\frac{4hhUU}{mm}$ quadrata integra. Sed nullo negotio perspicitur, numerum $4$ duorum quadratorum integrorum differentiam esse non posse, nisi quadratum minus sit $0$ \textit{i.~e.} $U=0$, contra hyp. --- Si itaque forma $F$ in formam $F^{\prime}$ per substitutionem $\alpha,\beta,\gamma,\delta$ transit, alia transformatio huic similis non dabitur praeter transformationem $-\alpha,-\beta,-\gamma,-\delta$. Quare si duae formae aut proprie tantum, aut improprie tantum aequivalent, \textit{duae} tantum transformationes dabuntur; si vero tum proprie tum improprie, \textit{quatuor}, nempe duae propriae duaeque impropriae.

\Needspace{8\baselineskip}
\Article{210}
\textsc{Theorema.} \textit{Si duae formae reductae $(a,h,0)$, $(a^{\prime},h,0)$ improprie sunt aequivalentes, erit $aa^{\prime}\equiv mm\;(\mathit{mod.}\,2mh)$, designante $m$ divisorem communem maximum numerorum $a,2h$, vel $a^{\prime},2h$; et vice versa, si $a,2h;\ a^{\prime},2h$ eundem divisorem}
\SourceLeaf{209}
\textit{communem maximum $m$ habent, atque est $aa^{\prime}\equiv mm\;(\mathit{mod.}\,2mh)$, formae $(a,h,0)$, $(a^{\prime},h,0)$ improprie aequivalentes erunt.}

\textit{Dem.} I. Transeat forma $(a,h,0)$ in formam $(a^{\prime},h,0)$ per substitutionem impropriam $\alpha,\beta,\gamma,\delta$ ita ut habeantur quatuor aequationes
\begin{align*}
a\alpha\alpha+2h\alpha\gamma&=a^{\prime}\tag*{. . . . . . . . . . . . [1]}\\
a\alpha\beta+h(\alpha\delta+\beta\gamma)&=h\tag*{. . . . . . . . . . [2]}\\
a\beta\beta+2h\beta\delta&=0\tag*{. . . . . . . . . . . . [3]}\\
\alpha\delta-\beta\gamma&=-1\tag*{. . . . . . . . . . . . . [4]}
\end{align*}
Hinc sequitur, multiplicando [4] per $h$ et subtrahendo a [2], quod ita exprimimus $[2]-h[4]$,
\begin{equation*}
(a\alpha+2h\gamma)\beta=2h\tag*{. . . . . . . . . . . . [5]}
\end{equation*}
similiter ex $\gamma\delta[2]-\gamma\gamma[3]-(a+a\beta\gamma+h\gamma\delta)[4]$ deletis quae sese destruunt
\begin{equation*}
-a\alpha\delta=a+2h\gamma\delta,\quad\text{sive}\quad -(a\alpha+2h\gamma)\delta=a\tag*{. . [6]}
\end{equation*}
denique ex $a[1]\ldots a\alpha(a\alpha+2h\gamma)=aa^{\prime}$, sive
\[
(a\alpha+2h\gamma)^2-aa^{\prime}=2h\gamma(a\alpha+2h\gamma)
\]
sive
\begin{equation*}
(a\alpha+2h\gamma)^2\equiv aa^{\prime}\;(\mathrm{mod.}\,2h(a\alpha+2h\gamma))\tag*{. . . . . [7]}
\end{equation*}
Iam ex [5] et [6] sequitur $a\alpha+2h\gamma$ metiri ipsos $2h$ et $a$, adeoque etiam ipsum $m$, qui est divisor communis maximus ipsorum $a,2h$; manifesto autem $m$ metietur etiam ipsum $a\alpha+2h\gamma$; quare necessario $a\alpha+2h\gamma$ erit aut $=+m$ aut $=-m$. Hinc statim sequitur ex [7], $mm\equiv aa^{\prime}\;(\mathrm{mod.}\,2mh)$ \textit{Q.~E.~P.}

II. Si $a,2h;\ a^{\prime},2h$ eundem divisorem communem maximum $m$ habent, insuperque est $aa^{\prime}\equiv mm\;(\mathrm{mod.}\,2mh)$, $\frac a m$, $\frac{2h}{m}$, $\frac{a^{\prime}}{m}$, $\frac{aa^{\prime}-mm}{2mh}$ erunt integri. Facile vero confirmatur, formam $(a,h,0)$ transire in $(a^{\prime},h,0)$ per substitutionem $-\frac{a^{\prime}}{m},-\frac{2h}{m},\frac{aa^{\prime}-mm}{2mh},\frac a m$; nec non hanc transformationem esse impropriam. Quare formae illae erunt improprie aequivalentes. \textit{Q.~E.~S.}

Hinc etiam statim diiudicari potest, an forma aliqua reducta data $(a,h,0)$ sibi ipsi improprie aequivalens sit. Scilicet designato divisore communi maximo numerorum $a,2h$ per $m$, esse debebit $aa\equiv mm\;(\mathrm{mod.}\,2mh)$.

\SourceLeaf{210}
\Needspace{8\baselineskip}
\Article{211}
Omnes formae reductae determinantis dati $hh$ obtinentur, si in forma indefinita $(A,h,0)$ pro $A$ omnes numeri a $0$ usque ad $2h-1$ incl substituuntur, quarum itaque multitudo erit $2h$. Perspicuum est, omnes formas determinantis $hh$ in totidem \textit{classes} distribui posse, hasque iisdem proprietatibus praeditas fore quas supra (artt.~175, 195) pro classibus formarum determinantis negativi, et positivi non-quadrati attigimus. Ita omnes formae determinantis $25$ in decem classes distribuentur, quae per formas reductas in singulis contentas distingui poterunt. Hae formae reductae sunt: $(0,5,0)$, $(1,5,0)$, $(2,5,0)$, $(5,5,0)$, $(8,5,0)$, $(9,5,0)$, quae sibi ipsae simul improprie aequivalent; $(3,5,0)$ cui improprie aequivalet $(7,5,0)$; $(4,5,0)$ cui improprie aequivalet $(6,5,0)$.

\Needspace{8\baselineskip}
\Article{212}
\textsc{Problema.} \textit{Invenire omnes repraesentationes numeri dati $M$ per formam datam $axx+2bxy+cyy$ determinantis $hh$.}

Solutio huius problematis ex principiis art.~168 prorsus eodem modo peti potest, ut supra (artt.~180, 181, 205) pro formis determinantis negativi et positivi non-quadrati ostendimus; quod, quum nulli difficultati sit obnoxium, hic repetere superfluum esset. Contra haud abs re erit, solutionem ex alio principio quod casui praesenti proprium est deducere.

Positis ut artt.~206, 208
\[
\begin{gathered}
h-b:a=c:-(h+b)=\beta:\delta\\
\frac{h-b}{\beta}=\frac a\delta=f;\quad
\frac c\beta=\frac{-h-b}{\delta}=g
\end{gathered}
\]
nullo negotio probatur, formam propositam esse productum ex factoribus $\delta x-\beta y$ et $fx-gy$. Unde manifestum est, quamvis repraesentationem numeri $M$ per formam propositam praebere resolutionem numeri $M$ in binos factores. Si itaque omnes divisores numeri $M$ sunt $d,d^{\prime},d^{\prime\prime}$ etc. (inclusis etiam $1$, et $M$, et singulis \textit{bis} sumtis puta tum positive tum negative), patet omnes repraesentationes numeri $M$ obtineri, si successive ponatur
\[
\begin{aligned}
\delta x-\beta y&=d,&\quad fx-gy&=\frac M d\\
\delta x-\beta y&=d^{\prime},& fx-gy&=\frac M{d^{\prime}}\quad\text{etc.}
\end{aligned}
\]
valores ipsorum $x$, $y$ hinc evolvantur, eaeque repraesentationes eiiciantur ubi $x$
\SourceLeaf{211}
aut $y$ valores fractos obtinent. Manifesto vero ex duabus primis aequationibus sequitur
\[
x=\tfrac{\beta M-gdd}{(\beta f-\delta g)d}\quad\text{et}\quad
y=\tfrac{\delta M-fdd}{(\beta f-\delta g)d}
\]
quos valores semper \textit{determinatos} fore inde manifestum quod $\beta f-\delta g=2h$, adeoque numerator certo non $=0$. --- Ceterum ex eodem principio, puta resolubilitate cuiusvis formae determinantis quadrati in binos factores, etiam reliqua problemata solvi potuissent: sed methodo ei quam supra pro formis determinantis non-quadrati tradidimus analoga etiam hic uti maluimus.

\textit{Ex.} Quaeruntur omnes repraesentationes numeri $12$ per formam $3xx+4xy-7yy$. Haec resolvitur in factores $x-y$ et $3x+7y$. Omnes divisores numeri $12$ sunt $\pm1,2,3,4,6,12$. Positis $x-y=1$, $3x+7y=12$ fit $x=\frac{19}{10}$, $y=\frac9{10}$, qui valores tamquam fracti sunt reiiciendi. Eodem modo ex divisoribus $-1,\pm3,\pm4,\pm6,\pm12$ valores inutiles obtinentur; ex divisore $+2$ vero obtinentur valores $x=2,y=0$, et ex divisore $-2$ hi $x=-2$, $y=0$; praeter has duas repraesentationes igitur aliae non dantur.

Methodus haec adhiberi nequit, si $M=0$. In hoc casu manifestum est omnes valores ipsorum $x,y$ aut aequationi $\delta x-\beta y=0$, aut huic $fx-gy=0$ satisfacere debere. Omnes autem solutiones aequationis prioris continentur in formula $x=\beta z$, $y=\delta z$, designante $z$ indefinite numerum integrum quemcunque (siquidem uti supponitur $\beta$, $\delta$ inter se primi sunt); similiterque ponendo divisorem communem maximum numerorum $f,g$, $=m$, omnes solutiones aequationis posterioris exhibebuntur per formulam $x=\frac{gz}{m},y=\frac{hz}{m}$. Quare hae duae formulae generales omnes repraesentationes numeri $M$ in hoc casu complectentur.

\begin{center}
\(\begin{matrix} *&\qquad&*\\[-0.8ex]&*&\end{matrix}\)
\end{center}

In praecedentibus omnia quae ad cognoscendam aequivalentiam et ad inveniendas omnes transformationes formarum nec non ad repraesentationes omnes numerorum datorum per formas datas indagandas pertinent, ita sunt explicata, ut nihil amplius desiderari posse videatur. Superest itaque tantummodo, ut propositis duabus formis quae propter \textit{determinantium inaequalitatem} aequivalentes esse nequeunt, diiudicare doceamus, annon altera sub altera contenta sit. et in hoc casu omnes transformationes illius in hanc invenire.

%% ---- begin sections/source/physical212_221.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{212}
\Needspace{12\baselineskip}
\begin{center}
\textit{Formae sub aliis contentae quibus tamen non aequivalent.}
\end{center}

\Needspace{8\baselineskip}
\Article{213}
Supra artt. 157, 158 ostendimus, si forma $f$ determinantis $D$ formam $F$ determinantis $E$ implicet atque in ipsam transeat per substitutionem $\alpha,\beta,\gamma,\delta$, fore $E=(\alpha\delta-\beta\gamma)^2D$; si fuerit $\alpha\delta-\beta\gamma=\pm1$, formam $f$ non modo implicare formam $F$ sed ipsi aequivalentem esse et proin si $f$ ipsam $F$ implicet neque vero eidem aequivaleat, quotientem $\frac{E}{D}$ esse integrum maiorem quam 1. Problema itaque hic solvendum erit, \textit{diiudicare an forma data $f$ determinantis $D$ formam datam $F$ determinantis $Dee$ implicet}, ubi $e$ supponitur esse numerus positivus maior quam 1. Hoc negotium ita absolvemus, ut multitudinem finitam formarum sub $f$ contentarum assignare doceamus quae ita sint comparatae, ut $F$ si sub $f$ contenta est necessario alicui ex illis aequivalere debeat.

I. Ponamus omnes divisores (positivos) numeri $e$ (inclusis etiam 1 et $e$) esse $m,m^{\prime},m^{\prime\prime}$ etc., atque $e=mn=m^{\prime}n^{\prime}=m^{\prime\prime}n^{\prime\prime}$ etc. Designemus brevitatis gratia formam in quam $f$ transit per substitutionem propriam $m.\,0,0,n$ ita $(m;0)$, formam in quam $f$ transit per substitutionem propriam $m,1,0,n$ per $(m;1)$ etc. generaliterque formam in quam $f$ per subst. propriam, $m,k,0,n$ transmutatur per $(m;k)$. Simili modo transeat $f$ per subst. propriam $m^{\prime},0,0,n^{\prime}$ in $(m^{\prime};0)$; per hanc $m^{\prime},1,0,n^{\prime}$ in $(m^{\prime};1)$ etc., per $m^{\prime\prime},0,0,n^{\prime\prime}$ in $(m^{\prime\prime};0)$ etc. etc. Omnes hae formae sub $f$ proprie contentae erunt, et cuiusvis determinans $=Dee$. Complexum omnium formarum $(m;0)$, $(m;1)$, $(m;2)\ldotp\ldotp\ldotp\ldotp(m;m-1)$, $(m^{\prime};0)$, $(m^{\prime};1)\ldots(m^{\prime};m^{\prime}-1)$; $(m^{\prime\prime};0)$ etc. quarum multitudo erit $m+m^{\prime}+m^{\prime\prime}+\text{etc.}$ et quas omnes inter se diversas fore facile perspicitur, designemus per $\Omega$.

Si \textit{e. g.} forma $f$ est haec $(2,5,7)$ atque $e=5$, $\Omega$ comprehendet sequentes sex formas $(1;0)$, $(5;0)$, $(5;1)$, $(5;2)$, $(5;3)$, $(5;4)$ quae si evolvuntur sunt $(2,25,175)$, $(50,25,7)$, $(50,35,19)$, $(50,45,35)$, $(50,55,55)$, $(50,65,79)$.

II. Iam dico, si forma $F$ determinantis $Dee$ sub $f$ proprie contenta sit, necessario eandem alicui formarum $\Omega$ proprie aequivalentem fore. Ponamus formam $f$ transformari in $F$ per substitutionem propriam $\alpha,\beta,\gamma,\delta$, eritque $\alpha\delta-\beta\gamma=e$. Sit numerorum $\gamma,\delta$ (qui ambo simul 0 esse nequeunt) divisor communis maximus positive acceptus $=n$, atque $\frac{e}{n}=m$, qui manifesto erit in%
\SourceLeaf{213}%
teger. Accipiantur $g,h$ ita ut sit $\gamma g+\delta h=n$, denique sit $k$ residuum minimum positivum numeri $\alpha g+\beta h$ secundum modulum $m$. Tum forma $(m;k)$ quae manifesto erit inter formas $\Omega$, formae $F$ proprie aequivalebit, et quidem in ipsam transformabitur per substitutionem propriam
\[
\frac{\gamma}{n}\cdot\frac{\alpha g+\beta h-k}{m}+h,\quad
\frac{\delta}{n}\cdot\frac{\alpha g+\beta h-k}{m}-g,\quad
\frac{\gamma}{n},\quad\frac{\delta}{n}
\]
Nam \textit{primo} perspicuum est hos quatuor numeros esse integros; \textit{secundo} facile confirmatur substitutionem esse propriam; \textit{tertio} patet, formam in quam $(m;k)$ per substitutionem illam transeat eandem esse in quam $f$\HistoricalNote{*)}{Quippe quae per substitutionem $m,k,0,n$ in $(m;k)$ transit V. art. 159.} transeat per substitutionem
\[
m\left(\frac{\gamma}{n}\cdot\frac{\alpha g+\beta h-k}{m}+h\right)+\frac{k\gamma}{n},\quad
m\left(\frac{\delta}{n}\cdot\frac{\alpha g+\beta h-k}{m}-g\right)+\frac{k\delta}{n},\quad\gamma,\quad\delta
\]
sive quoniam $mn=e=\alpha\delta-\beta\gamma$, adeoque $\beta\gamma+mn=\alpha\delta$, $\alpha\delta-mn=\beta\gamma$, per hanc
\[
\frac{1}{n}(\alpha\gamma g+\alpha\delta h),\quad
\frac{1}{n}(\beta\gamma g+\beta\delta h),\quad\gamma,\quad\delta
\]
sive denique quoniam $\gamma g+\delta h=n$, per hanc $\alpha,\beta,\gamma,\delta$ \textit{i. e.} per hyp., in $F$. Quare $(m;k)$ et $F$ proprie aequivalentes erunt. \textit{Q. E. D.}

Ex his igitur semper diiudicari potest, an forma aliqua data $f$ determinantis $D$ formam $F$ determinantis $Dee$ proprie implicet. Si vero quaeritur an $f$ ipsam $F$ improprie implicet, investigari tantummodo debet an forma ipsi $F$ opposita sub $f$ proprie contenta sit, art. 159.

\Needspace{8\baselineskip}
\Article{214}
\textsc{Problema.} \textit{Propositis duabus formis, $f$ determinantis $D$, et $F$ determinantis $Dee$, quarum prior posteriorem proprie implicat: exhibere omnes transformationes proprias formae $f$ in $F$.}

\textit{Sol.} Designante $\Omega$ eundem formarum complexum ut in art. praec., excerpantur ex hoc complexu omnes formae quibus $F$ proprie aequivalet, quae sint $\Phi,\Phi^{\prime},\Phi^{\prime\prime}$ etc. Quaevis harum formarum sequenti modo suppeditabit transformationes proprias formae $f$ in $F$, et quidem aliae alias (\textit{i. e.} singulae diversas), cunctae vero cunctas (\textit{i. e.} nulla transformatio propria formae $f$ in $F$ erit quam non una ex formis $\Phi,\Phi^{\prime}$ etc. praebeat). Quoniam methodus pro omnibus formis $\Phi,\Phi^{\prime}$ etc. eadem est, de una tantum loquemur.

\SourceLeaf{214}
Ponamus $\Phi$ esse $(M;K)$, atque $e=MN$ ita ut $f$ in $\Phi$ per substitutionem propriam $M,K,0,N$ transeat. Porro designentur omnes transformationes propriae formae $\Phi$ in $F$ indefinite per $\mathfrak{a},\mathfrak{b},\mathfrak{c},\mathfrak{d}$. Tum manifesto $f$ transibit in $\Phi$ per substitutionem propriam $M\mathfrak{a}+K\mathfrak{c},M\mathfrak{b}+K\mathfrak{d},N\mathfrak{c},N\mathfrak{d}$, et hoc modo ex quavis transformatione propria formae $\Phi$ in $F$ sequetur transformatio propria formae $f$ in $F$. --- Eodem modo tractandae sunt formae reliquae $\Phi^{\prime},\Phi^{\prime\prime}$ etc., quarum singulae transformationes propriae in $F$ transformationem propriam formae $f$ in $F$ praebebunt.

Ut appareat, hanc solutionem ex omni parte completam esse, ostendendum erit

I. \textit{Hoc modo omnes transformationes proprias possibiles formae $f$ in $F$ obtineri.} Sit transformatio quaecunque propria formae $f$ in $F$ haec $\alpha,\beta,\gamma,\delta$ atque ut in art. praec. II, $n$ divisor communis maximus numerorum $\gamma,\delta$; numeri $m,g,h,k$ autem eodem modo ut illic determinati. Tunc forma $(m;k)$ erit inter formas $\Phi,\Phi^{\prime}$ etc., et
\[
\frac{\gamma}{n}\cdot\frac{\alpha g+\beta h-k}{m}+h,\quad
\frac{\delta}{n}\cdot\frac{\alpha g+\beta h-k}{m}-g,\quad
\frac{\gamma}{n},\quad\frac{\delta}{n}
\]
aliqua ex transformationibus propriis huius formae in $F$; ex hac vero per regulam modo traditam obtinetur transformatio $\alpha,\beta,\gamma,\delta$; haec omnia in art. praec. sunt demonstrata.

II. \textit{Omnes transformationes hoc modo prodeuntes inter se diversas esse, seu nullam bis obtineri.} Nullo quidem negotio perspicitur, plures transformationes diversas eiusdem formae $\Phi$ vel $\Phi^{\prime}$ etc. in $F$ eandem transformationem formae $f$ in $F$ producere non posse; quod vero etiam formae diversae e. g. $\Phi$ et $\Phi^{\prime}$ eandem transformationem suppeditare nequeant, ita demonstratur. Supponamus, transformationem propriam $\alpha,\beta,\gamma,\delta$ formae $f$ in $F$ obtineri \textit{tum} ex transformatione propria $\mathfrak{a},\mathfrak{b},\mathfrak{c},\mathfrak{d}$ formae $\Phi$ in $F$, \textit{tum} ex transformatione propria $\mathfrak{a}^{\prime},\mathfrak{b}^{\prime},\mathfrak{c}^{\prime},\mathfrak{d}^{\prime}$ formae $\Phi^{\prime}$ in $F$. Sit $\Phi=(M;K)$, $\Phi^{\prime}=(M^{\prime};K^{\prime})$, $e=MN=M^{\prime}N^{\prime}$. Habebuntur itaque aequationes
\begin{align*}
\alpha&=M\mathfrak{a}+K\mathfrak{c}=M^{\prime}\mathfrak{a}^{\prime}+K^{\prime}\mathfrak{c}^{\prime} \tag*{. . . . . . . [1]}\\
\beta&=M\mathfrak{b}+K\mathfrak{d}=M^{\prime}\mathfrak{b}^{\prime}+K^{\prime}\mathfrak{d}^{\prime} \tag*{. . . . . . . [2]}\\
\gamma&=N\mathfrak{c}=N^{\prime}\mathfrak{c}^{\prime} \tag*{. . . . . . . . . . . . . [3]}
\\
\SourceLeaf{215}\delta&=N\mathfrak{d}=N^{\prime}\mathfrak{d}^{\prime} \tag*{. . . . . . . . . . . . . [4]}\\
\mathfrak{a}\mathfrak{d}-\mathfrak{b}\mathfrak{c}&=\mathfrak{a}^{\prime}\mathfrak{d}^{\prime}-\mathfrak{b}^{\prime}\mathfrak{c}^{\prime}=1 \tag*{. . . . . . . . . [5]}
\end{align*}
Ex $\mathfrak{a}[4]-\mathfrak{b}[3]$ sequitur adiumento aequ. [5], $N=N^{\prime}(\mathfrak{a}\mathfrak{d}^{\prime}-\mathfrak{b}\mathfrak{c}^{\prime})$, quare $N^{\prime}$ metietur ipsum $N$; similiter ex $\mathfrak{a}^{\prime}[4]-\mathfrak{b}^{\prime}[3]$ fit $N(\mathfrak{a}^{\prime}\mathfrak{d}-\mathfrak{b}^{\prime}\mathfrak{c})=N^{\prime}$, quare $N$ metietur ipsum $N^{\prime}$, unde, quia tum $N$ tum $N^{\prime}$ supponuntur esse positivi, erit necessario $N=N^{\prime}$, et $M=M^{\prime}$, et hinc ex 3 et 4, $\mathfrak{c}=\mathfrak{c}^{\prime}$, $\mathfrak{d}=\mathfrak{d}^{\prime}$. Porro fit ex $\mathfrak{a}[2]-\mathfrak{b}[1]$,
\[
K=M^{\prime}(\mathfrak{a}\mathfrak{b}^{\prime}-\mathfrak{b}\mathfrak{a}^{\prime})+K^{\prime}(\mathfrak{a}\mathfrak{d}^{\prime}-\mathfrak{b}\mathfrak{c}^{\prime})=M(\mathfrak{a}\mathfrak{b}^{\prime}-\mathfrak{b}\mathfrak{a}^{\prime})+K^{\prime}
\]
hinc $K\equiv K^{\prime}\;(\mathrm{mod.}\,M)$ quod fieri nequit nisi $K=K^{\prime}$, quia tum $K$ tum $K^{\prime}$ iacent inter limites 0 et $M-1$. Quamobrem formae $\Phi,\Phi^{\prime}$ non sunt diversae, contra hyp.

Ceterum patet, si $D$ fuerit negativus vel positivus quadratus, per methodum hanc omnes transformationes proprias formae $f$ in $F$ revera inveniri posse; si vero $D$ positivus non-quadratus; formulae certae generales assignari poterunt, in quibus omnes transformationes propriae (quarum multitudo infinita) contentae erunt.

Denique, si forma $F$ improprie sub forma $f$ contenta est, omnes transformationes impropriae illius in hanc per methodum traditam facile exhiberi poterunt. Scilicet si $\alpha,\beta,\gamma,\delta$ indefinite omnes transformationes proprias formae $f$ in formam quae formae $F$ opposita est, designare supponitur: omnes transf. impropriae formae $f$ in $F$ exhibebuntur per $\alpha,-\beta,\gamma,-\delta$.

\textit{Ex.} Desiderantur omnes transformationes formae $(2,5,7)$ in $(275,0,-1)$, quae sub illa tum proprie tum improprie contenta est. Complexum formarum $\Omega$ pro hoc casu iam in art. praec. tradidimus; examine instituto invenitur, tum $(5;1)$ tum $(5;4)$ formae $(275,0,-1)$ proprie aequivalere. Omnes transformationes propriae formae $(5;1)$ \textit{i. e.} $(50,35,19)$ in $(275,0,-1)$ per theoriam nostram supra explicatam inveniuntur contineri sub formula generali
\[
16t-275u,\quad -t+16u,\quad -15t+275u,\quad t-15u
\]
ubi $t,u$ designant indefinite omnes numeros integros aequationi $tt-275uu=1$
\SourceLeaf{216}
satisfacientes; quare omnes transformationes propriae formae $(2,5,7)$ in $(275,0,-1)$ hinc oriundae contentae erunt sub formula generali
\[
65t-1100u,\quad -4t+65u,\quad -15t+275u,\quad t-15u
\]
Simili modo omnes transformationes propriae formae $(5,4)$ \textit{i. e.} $(50,65,79)$ in $(275,0,-1)$ continentur sub formula generali
\[
14t+275u,\quad t+14u,\quad -15t-275u,\quad -t-15u
\]
adeoque omnes transformationes propriae formae $(2,5,7)$ in $(275,0,-1)$ hinc oriundae sub hac
\[
10t+275u,\quad t+10u,\quad -15t-275u,\quad -t-15u
\]
Hae duae formulae igitur omnes transformationes proprias quaesitas amplectuntur\HistoricalNote{*)}{Concinnius omnes transformationes propriae exhibentur per formulam
\[
10t+55u,\quad t+2u,\quad -15t-55u,\quad -t-3u
\]
denotantibus $t,u$ indefinite omnes integros aequationi $tt-11uu=1$ satisfacientes.}. --- Eodem vero modo invenitur, omnes transformationes improprias formae $(2,5,7)$ in $(275,0,-1)$ sub sequentibus duabus formulis contentas esse:
\[
\text{(I)}\;\ldots\quad 65t-1100u,\quad 4t-65u,\quad -15t+275u,\quad -t+15u
\]
et
\[
\text{(II)}\;\ldots\quad 10t+275u,\quad -t-10u,\quad -15t-275u,\quad t+15u
\]

\Needspace{12\baselineskip}
\begin{center}
\textit{Formae determinantis 0.}
\end{center}

\Needspace{8\baselineskip}
\Article{215}
Hucusque formas determinantis 0 ab omnibus disquisitionibus exclusimus; de his itaque, ut theoria nostra ab omni parte completa evadat, quaedam adhuc sunt adiicienda. Quoniam generaliter demonstratum est, si forma aliqua determinantis $D$ formam determinantis $D^{\prime}$ implicet, $D^{\prime}$ esse multiplum ipsius $D$, statim patet, formam cuius determinans $=0$ aliam formam quam cuius determinans etiam sit $=0$ implicare non posse. Quare duo tantummodo problemata solvenda restant, scilicet $1^{\mathrm{o}}$ \textit{propositis duabus formis $f,F$, quarum posterior habet determinantem 0, diiudicare utrum prior posteriorem implicet necne, et in illo casu omnes transformationes illius in hanc exhibere.} $2^{\mathrm{o}}$ \textit{Invenire omnes repraesentationes numeri dati per formam datam determinantis 0.} Problema primum aliam metho%
\SourceLeaf{217}%
dum requirit, quando determinans prioris formae $f$ etiam est 0, aliam quando non est 0. Haec omnia iam exponemus.

I. Ante omnia observamus, quamvis formam $axx+2bxy+cyy$, cuius determinans $bb-ac=0$, ita exhiberi posse $m(gx+hy)^2$, denotantibus $g,h$ numeros inter se primos, $m$ integrum. Sit enim $m$ divisor communis maximus ipsorum $a,c$ eodem signo acceptus quo hi numeri ipsi sunt affecti (hos signa opposita habere non posse facile perspicitur), eruntque $\frac{a}{m},\frac{c}{m}$ integri inter se primi non negativi, productum ex ipsis $=\frac{bb}{mm}$ \textit{i. e.} quadratum, adeoque illi ipsi quadrata (art. 21). Sit $\frac{a}{m}=gg$, $\frac{c}{m}=hh$, eruntque etiam $g,h$ inter se primi, $gghh=\frac{bb}{mm}$, et $gh=\pm\frac{b}{m}$. Hinc patet
\[
m(gx\pm hy)^2\text{ fore }=axx+2bxy+cyy
\]

Iam propositae sint duae formae $f,F$, utraque determinantis 0, et quidem sit
\[
f=m(gx+hy)^2,\quad F=M(GX+HY)^2
\]
ita ut $g$ ad $h$, $G$ ad $H$ sint primi. Tum dico, si forma $f$ implicet formam $F$, $m$ aut ipsi $M$ aequalem esse aut saltem ipsum $M$ metiri et quotientem esse quadratum; et vice versa si $\frac{M}{m}$ sit quadratum integrum, $F$ contentam esse sub $f$. Si enim $f$ per substitutionem
\[
x=\alpha X+\beta Y,\quad y=\gamma X+\delta Y
\]
in $F$ transire supponitur, erit
\[
\frac{M}{m}(GX+HY)^2=((\alpha g+\gamma h)X+(\beta g+\delta h)Y)^2
\]
unde facile sequitur $\frac{M}{m}$ esse quadratum. Ponatur $=ee$, eritque
\[
e(GX+HY)=\pm((\alpha g+\gamma h)X+(\beta g+\delta h)Y),\quad\text{\textit{i. e.}}
\]
\[
\pm eG=\alpha g+\gamma h,\quad\pm eH=\beta g+\delta h
\]
si itaque $\mathfrak{G},\mathfrak{H}$ ita determinantur ut sit $\mathfrak{G}G+\mathfrak{H}H=1$, erit
\[
\pm e=\mathfrak{G}(\alpha g+\gamma h)+\mathfrak{H}(\beta g+\delta h),\quad\text{adeoque \textit{integer.}\quad\textit{Q. E. P.}}
\]
Si vero, vice versa, supponitur, $\frac{M}{m}$ esse quadratum integrum $=ee$, forma $f$ implicabit formam $F$. Scilicet integri $\alpha,\beta,\gamma,\delta$ ita poterunt determinari ut fiat
\SourceLeaf{218}
\[
\alpha g+\gamma h=\pm eG,\quad \beta g+\delta h=\pm eH
\]
Accipiantur enim integri $\mathfrak{g},\mathfrak{h}$ ita ut fiat $\mathfrak{g}g+\mathfrak{h}h=1$, satisfietque aequationibus illis ponendo
\[
\begin{aligned}
\alpha&=\pm eG\mathfrak{g}+hz, &\quad\gamma&=\pm eG\mathfrak{h}-gz\\
\beta&=\pm eH\mathfrak{g}+hz^{\prime}, &\quad\delta&=\pm eH\mathfrak{h}-gz^{\prime}
\end{aligned}
\]
quicunque valores integri ipsis $z,z^{\prime}$ tribuantur; quare $F$ contenta erit sub $f$, \textit{Q. E. S.} Simul haud difficulter intelligitur, has formulas omnes valores quos $\alpha,\beta,\gamma,\delta$ nancisci possunt, \textit{i. e.} omnes transformationes formae $f$ in $F$ exhibere, si modo $z,z^{\prime}$ indefinite omnes numeros integros exhibere supponantur.

II. Propositis duabus formis $f=axx+2bxy+cyy$ cuius determinans non $=0$, et $F=M(GX+HY)^2$ cuius determinans $=0$ (designantibus ut ante $G,H$ numeros inter se primos), dico \textit{primo}, si $f$ implicet ipsam $F$, numerum $M$ per formam $f$ repraesentari posse; \textit{secundo}, si $M$ per $f$ repraesentari possit, $F$ sub $f$ contentam esse; \textit{tertio}, si in hoc casu omnes repraesentationes numeri $M$ per formam $f$ indefinite exhibeantur ita $x=\xi,y=\upsilon$, omnes transformationes formae $f$ in $F$ exhiberi ita $G\xi,H\zeta,G\upsilon,H\upsilon$. Quae omnia sequenti modo demonstramus.

$1^{\mathrm{o}}$ Ponamus $f$ transire in $F$ per substitutionem $\alpha,\beta,\gamma,\delta$ accipianturque numeri $\mathfrak{G},\mathfrak{H}$ ita ut sit $\mathfrak{G}G+\mathfrak{H}H=1$. Tunc manifestum est, si ponatur $x=\alpha\mathfrak{G}+\beta\mathfrak{H}$, $y=\gamma\mathfrak{G}+\delta\mathfrak{H}$, valorem formae $f$ fieri $M$, adeoque $M$ repraesentabilem esse per formam $f$.

$2^{\mathrm{o}}$ Si supponitur esse $a\xi\xi+2b\xi\upsilon+c\upsilon\upsilon=M$, manifestum est, per substitutionem $G\xi,H\xi,G\upsilon,H\upsilon$, formam $f$ transire in $F$. Quod vero

$3^{\mathrm{o}}$ in hoc casu substitutio $G\xi,H\zeta,G\upsilon,H\upsilon$ \textit{omnes} transformationes formae $f$ in $F$ exhibeat, si $\xi,\upsilon$ supponantur exhibere omnes valores ipsorum $x,y$, qui faciunt $f=M$, ita perspicitur. Sit $\alpha,\beta,\gamma,\delta$ transformatio quaecunque formae $f$ in $F$, et ut ante $\mathfrak{G}G+\mathfrak{H}H=1$. Tum inter valores ipsorum $x,y$ erunt etiam hi
\[
x=\alpha\mathfrak{G}+\beta\mathfrak{H},\quad y=\gamma\mathfrak{G}+\delta\mathfrak{H}
\]
ex quibus obtinetur substitutio
\SourceLeaf{219}
\[
G(\alpha\mathfrak{G}+\beta\mathfrak{H}),\quad H(\alpha\mathfrak{G}+\beta\mathfrak{H}),\quad G(\gamma\mathfrak{G}+\delta\mathfrak{H}),\quad H(\gamma\mathfrak{G}+\delta\mathfrak{H})
\]
sive
\[
\begin{aligned}
&\alpha+\mathfrak{H}(\beta G-\alpha H), &\quad&\beta+\mathfrak{G}(\alpha H-\beta G)\\
&\gamma+\mathfrak{H}(\delta G-\gamma H), &&\delta+\mathfrak{G}(\gamma H-\delta G)
\end{aligned}
\]
Sed quoniam
\[
\begin{aligned}a(\alpha X+\beta Y)^2+2b(\alpha X+\beta Y)(\gamma X+\delta Y)&{}\\
{}+c(\gamma X+\delta Y)^2&=M(GX+HY)^2\end{aligned}
\]
erit
\[
\begin{aligned}
a(\alpha\delta-\beta\gamma)^2&=M(\delta G-\gamma H)^2\\
c(\beta\gamma-\alpha\delta)^2&=M(\beta G-\alpha H)^2
\end{aligned}
\]
adeoque (quum determinans formae $f$ per $(\alpha\delta-\beta\gamma)^2$ multiplicatus aequalis sit determinanti formae $F$ \textit{i. e.} $=0$, adeoque etiam $\alpha\delta-\beta\gamma=0$),
\[
\delta G-\gamma H=0,\quad \beta G-\alpha H=0
\]
Hinc substitutio illa transit in hanc $\alpha,\beta,\gamma,\delta$, unde patet, formulam traditam \textit{omnes} transformationes formae $f$ in $F$ suppeditare.

III. Superest ut omnes repraesentationes numeri dati per formam datam determinantis 0 exhibere doceamus. Sit forma haec $m(gx+hy)^2$, patetque statim, numerum illum per $m$ divisibilem, et quotientem quadratum esse debere. Si itaque numerus propositus statuitur $=mee$, perspicuum est, pro quibus valoribus ipsorum $x,y$ fiat $m(gx+hy)^2=mee$, pro iisdem fieri $gx+hy$ aut $=+e$, aut $=-e$. Quare omnes repraesentationes habebuntur, si omnes solutiones aequationum linearium $gx+hy=e$, $gx+hy=-e$ in integris. sunt inventae. Has vero solubiles esse constat (siquidem $g,h$ sunt inter se primi ut supponitur). Scilicet si $\mathfrak{g},\mathfrak{h}$ ita determinantur ut sit $\mathfrak{g}g+\mathfrak{h}h=1$, aequationi priori satisfiet ponendo $x=\mathfrak{g}e+hz$, $y=\mathfrak{h}e-gz$; posteriori vero faciendo $x=-\mathfrak{g}e+hz$, $y=-\mathfrak{h}e-gz$, denotante $z$ integrum quemcunque. Simul vero formulae hae \textit{omnes} valores integros ipsorum $x,y$ exhibent, si $z$ indefinite numerum quemvis integrum designare supponitur.

\SourceLeaf{220}
\Needspace{12\baselineskip}
\begin{center}
\textit{Solutio generalis omnium aequationum indeterminatarum secundi gradus duas incognitas implicantium per numeros integros.}
\end{center}

His disquisitionibus coronidis loco apponimus

\Needspace{8\baselineskip}
\Article{216}
\textsc{Problema.} \textit{Invenire omnes solutiones aequationis generalis}\HistoricalNote{*)}{Si aequatio proponeretur in qua coefficiens secundus, quartus vel quintus non esset par, multiplicata per 2 eam formam reciperet quam hic supponimus.} \textit{indeterminatae secundi gradus duas incognitas implicantis}
\[
axx+2bxy+cyy+2dx+2ey+f=0
\]
\textit{(ubi $a,b,c$ etc. sunt integri quicunque dati) per numeros integros.}

\textit{Sol.} Introducamus loco incognitarum $x,y$ alias
\[
p=(bb-ac)x+be-cd\quad\text{et}\quad q=(bb-ac)y+bd-ae
\]
qui manifesto semper erunt integri, quando $x,y$ sunt integri. Quo facto habebitur aequatio
\[
app+2bpq+cqq+f(bb-ac)^2+(bb-ac)(aee-2bde+cdd)=0
\]
sive posito brevitatis gratia numero
\[
f(bb-ac)^2+(bb-ac)(aee-2bde+cdd)=-M
\]
haec
\[
app+2bpq+cqq=M
\]
Iam omnes solutiones huius aequationis, \textit{i. e.} omnes repraesentationes numeri $M$ per formam $(a,b,c)$ in praecedentibus invenire docuimus. Si vero ex singulis valoribus ipsorum $p,q$, valores respondentes ipsorum $x,y$ adiumento aequationum
\[
x=\frac{p+cd-be}{bb-ac},\quad y=\frac{q+ae-bd}{bb-ac}
\]
determinantur, facile perspicitur, omnes hos valores aequationi propositae satisfacere, et nullos valores integros ipsorum $x,y$ dari qui hoc modo non obtineantur. Si itaque ex omnibus valoribus ipsorum $x,y$ sic prodeuntibus valores fractos eiicimus, omnes solutiones quaesitae remanebunt.

Circa hanc solutionem sequentia sunt observanda.

\SourceLeaf{221}
$1^{\mathrm{o}}$ Si aut $M$ per formam $(a,b,c)$ repraesentari non potest, aut ex nulla repraesentatione valores \textit{integri} ipsorum $x,y$ sequuntur: aequatio in integris nullo modo solvi poterit.

$2^{\mathrm{o}}$ Quando determinans formae $(a,b,c)$, \textit{i. e.} numerus $bb-ac$ est negativus, vel positivus quadratus simulque $M$ non $=0$: multitudo repraesentationum numeri $M$ per formam $(a,b,c)$ erit finita, et proin etiam multitudo omnium solutionum aequationis propositae (si quae omnino dantur) finita erit.

$3^{\mathrm{o}}$ Quando $bb-ac$ est positivus non-quadratus, vel quadratus et simul $M=0$: numerus $M$, si ullo modo, \textit{infinitis modis diversis} per formam $(a,b,c)$ repraesentari poterit; sed quoniam impossibile est, has repraesentationes omnes \textit{ipsas} invenire et tentare utrum valores integros ipsorum $x,y$ praebeant an fractos, necessarium est regulam tradere, per quam, quando forte nulla omnino repraesentatio valores integros ipsorum $x,y$ praebere potest, de hac re \textit{certi} fieri possimus (nam quotcunque repraesentationes in hoc casu \textit{tentatae} fuerint, absque tali regula ad certitudinem nunquam perveniremus); quando vero aliae repraesentationes dant valores integros ipsorum $x,y$, aliae fractos: docendum erit quomodo hae ab illis a priori generaliter dignosci possint.

$4^{\mathrm{o}}$ Quando $bb-ac=0$: valores ipsorum $x,y$ per formulas praecedentes omnino non possunt determinari; quare pro hoc casu \textit{methodus peculiaris} investigari debebit.

\Needspace{8\baselineskip}
\Article{217}
Pro eo casu, ubi $bb-ac$ est numerus positivus non-quadratus, supra docuimus, omnes repraesentationes numeri $M$ per formam $app+2bpq+cqq$ (si quae omnino dentur) exhiberi posse, per unam vel per plures formulas tales
\[
p=\tfrac{1}{m}(\mathfrak{A}t+\mathfrak{B}u),\quad q=\tfrac{1}{m}(\mathfrak{C}t+\mathfrak{D}u)
\]
denotantibus $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{D}$ numeros integros datos, $m$ divisorem communem maximum numerorum $a,2b,c$; denique $t,u$ indefinite omnes numeros integros aequationi $tt-(bb-ac)uu=mm$ satisfacientes. Quoniam omnes valores ipsorum $t,u$ tum positive tum negative accipi possunt: pro singulis illarum formarum \textit{quaternas} alias substituere poterimus,
\[
\begin{aligned}
p&=\tfrac{1}{m}(\mathfrak{A}t+\mathfrak{B}u), &\quad q&=\tfrac{1}{m}(\mathfrak{C}t+\mathfrak{D}u)\\
p&=\tfrac{1}{m}(\mathfrak{A}t-\mathfrak{B}u), &q&=\tfrac{1}{m}(\mathfrak{C}t-\mathfrak{D}u)
\end{aligned}
\]

%% ---- begin sections/source/physical222_231.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{222}
\[
\begin{aligned}
p&=\tfrac{1}{m}(-\mathfrak{A}t+\mathfrak{B}u),&
q&=\tfrac{1}{m}(-\mathfrak{C}t+\mathfrak{D}u)\\
p&=-\tfrac{1}{m}(\mathfrak{A}t+\mathfrak{B}u),&
q&=-\tfrac{1}{m}(\mathfrak{C}t+\mathfrak{D}u)
\end{aligned}
\]
ita ut multitudo omnium formularum nunc quater maior sit quam antea, $t$ et $u$
vero non amplius omnes numeros aequationi $tt-(bb-ac)uu=mm$ satisfacientes exprimant,
sed positivos tantum. Quaevis harum formarum itaque seorsim considerari,
et qui valores ipsorum $t$, $u$ praebeant valores integros ipsorum $x$, $y$,
investigari debebit.

Ex formula
\[
p=\tfrac{1}{m}(\mathfrak{A}t+\mathfrak{B}u),\quad
q=\tfrac{1}{m}(\mathfrak{C}t+\mathfrak{D}u)\qquad .\ .\ .\ .\ [1]
\]
sequuntur valores ipsorum $x$, $y$ hi:
\[
x=\frac{\mathfrak{A}t+\mathfrak{B}u+mcd-mbe}{m(bb-ac)},\quad
y=\frac{\mathfrak{C}t+\mathfrak{D}u+mae-mbd}{m(bb-ac)}
\]
Supra vero ostendimus, omnes valores (positivos) ipsorum $t$ constituere progressionem
recurrentem $t^{0},t^{\prime},t^{\prime\prime}$ etc., similiter valores respondentes ipsius $u$ quoque
seriem recurrentem formare $u^{0},u^{\prime},u^{\prime\prime}$ etc.; praeterea assignari posse numerum $\rho$
talem, ut secundum modulum quemcunque datum fiat
\[
t^\rho\equiv t^{0},\quad t^{\rho+1}\equiv t^{\prime},\quad t^{\rho+2}\equiv t^{\prime\prime}\ \text{etc.},\quad
u^\rho\equiv u^{0},\quad u^{\rho+1}\equiv u^{\prime}\ \text{etc.}
\]
Pro hoc modulo accipiemus numerum $m(bb-ac)$, designabimusque brevitatis gratia
valores ipsorum $x$, $y$ qui prodeunt ponendo $t=t^{0}$, $u=u^{0}$, et quibus
tribuemus indicem $0$, per $x^{0},y^{0}$; similiterque eos qui prodeunt faciendo
$t=t^{\prime}$, $u=u^{\prime}$, per $x^{\prime},y^{\prime}$ quibus tribuemus indicem $1$, etc.
Tunc nullo negotio perspicietur, si $x^h,y^h$ fuerint numeri integri atque $\rho$
rite determinatus, etiam $x^{h+\rho},y^{h+\rho}$; nec non
$x^{h+2\rho},y^{h+2\rho}$ et generaliter $x^{h+k\rho},y^{h+k\rho}$,
integros fore; et contra si $x^h$ vel $y^h$ sit fractus, etiam $x^{h+k\rho}$,
vel $y^{h+k\rho}$ fractum fore. Hinc facile concluditur, si valores ipsorum
$x$, $y$, quibus indices $0,1,2\,.\,.\,.\,.\,\rho-1$ competunt, evolvantur,
et pro nullo horum indicum \textit{tum} $x$, \textit{tum} $y$ integer sit,
nullum omnino indicem dari, pro quo tum $x$, tum $y$ valores integros recipiant,
in quo casu ex formula [1] nulli valores integri ipsorum $x$, $y$ deduci poterunt.
Si vero inter illos indices aliqui sunt, puta $\mu,\mu^{\prime},\mu^{\prime\prime}$ etc. quibus valores
integri ipsorum $x$, $y$ respondent, omnes valores integri ipsorum $x$, $y$,
qui quidem ex formula [1] obtineri possunt, ii erunt, quorum indices sub aliqua
formularum $\mu+k\rho,\ \mu^{\prime}+k\rho,$
\SourceLeaf{223}
$\mu^{\prime\prime}+k\rho$ etc. sunt contenti, denotante $k$ indefinite omnes numeros integros
positivos, inclusa etiam cifra.

Formulae reliquae sub quibus valores ipsorum $p$, $q$ contenti sunt, prorsus
eodem modo sunt tractandae. Si contingeret, ut ex nulla omnium harum formularum
valores integri ipsorum $x$, $y$ obtineantur, aequatio proposita in integris
nullo prorsus modo solvi posset; quoties vero revera est solubilis, omnes solutiones
in integris per praecepta in praecc. tradita exhiberi poterunt.

\Needspace{8\baselineskip}
\Article{218}
Quando $bb-ac$ est numerus quadratus atque $M=0$, omnes valores ipsorum
$p$, $q$ comprehensi erunt sub duabus huiusmodi formulis $p=\mathfrak{A}z$,
$q=\mathfrak{B}z$; $p=\mathfrak{A}^{\prime}z$, $q=\mathfrak{B}^{\prime}z$, ubi $z$
indefinite designat quemvis numerum integrum, $\mathfrak{A},\mathfrak{B},\mathfrak{A}^{\prime},\mathfrak{B}^{\prime}$
vero sunt integri dati, quorum primus cum secundo, tertius cum quarto divisorem
communem non habent (art. 212). Omnes itaque valores integri ipsorum $x$, $y$
ex formula prima oriundi contenti erunt sub formula [1]
\[
x=\frac{\mathfrak{A}z+cd-be}{bb-ac},\quad
y=\frac{\mathfrak{B}z+ae-bd}{bb-ac}
\]
omnesque reliqui ex formula secunda oriundi sub hac [2]
\[
x=\frac{\mathfrak{A}^{\prime}z+cd-be}{bb-ac},\quad
y=\frac{\mathfrak{B}^{\prime}z+ae-bd}{bb-ac}
\]
Sed quoniam utraque formula etiam valores fractos praebere potest (nisi $bb-ac=1$),
opus est ut eos valores ipsius $z$, qui tum ipsum $x$ tum ipsum $y$ integrum
reddunt, a reliquis in utraque formula separemus; attamen sufficit primam solam
considerare, quum pro altera prorsus eadem methodus adhibenda sit.

Quoniam $\mathfrak{A}$, $\mathfrak{B}$ inter se primi sunt, duos numeros
$\mathfrak{a}$, $\mathfrak{b}$ ita determinare licebit, ut fiat
$\mathfrak{a}\mathfrak{A}+\mathfrak{b}\mathfrak{B}=1$. Quo facto habetur
\[
(\mathfrak{a}x+\mathfrak{b}y)(bb-ac)=z+\mathfrak{a}(cd-be)+\mathfrak{b}(ae-bd)
\]
unde statim patet, omnes valores ipsius $z$ qui valores integros ipsorum $x$, $y$
producere possint, necessario numero $\mathfrak{a}(be-cd)+\mathfrak{b}(bd-ae)$
sec. mod. $bb-ac$ congruos, sive sub formula
$(bb-ac)z^{\prime}+\mathfrak{a}(be-cd)+\mathfrak{b}(bd-ae)$ contentos esse debere,
designante $z^{\prime}$ indefinite numerum integrum. Hinc facile loco formulae [1]
obtinemus sequentem
\SourceLeaf{224}
\[
\begin{aligned}
x&=\mathfrak{A}z^{\prime}+\mathfrak{b}\times\frac{\mathfrak{A}(bd-ae)-\mathfrak{B}(be-cd)}{bb-ac}\\
y&=\mathfrak{B}z^{\prime}-\mathfrak{a}\times\frac{\mathfrak{A}(bd-ae)-\mathfrak{B}(be-cd)}{bb-ac}
\end{aligned}
\]
quam aut pro omnibus valoribus ipsius $z^{\prime}$ aut pro nullo valores integros ipsorum
$x,y$ praebere manifestum est, et quidem casus prior semper locum habebit, quando
$\mathfrak{A}(bd-ae)$ et $\mathfrak{B}(be-cd)$ sec. mod. $bb-ac$ sunt congrui,
posterior quando sunt incongrui. --- Prorsus eodem modo tractanda erit formula [2],
solutionesque in integris (si quas praebere potest) a reliquis separandae.

\Needspace{8\baselineskip}
\Article{219}
Quando $bb-ac=0$, forma $axx+2bxy+cyy$ exhiberi poterit ita:
$m(\alpha x+\beta y)^2$, ubi $m,\alpha,\beta$ sunt integri (art. 215).
Ponatur $\alpha x+\beta y=z$, transitque aequatio proposita in hanc:
\[
mzz+2dx+2ey+f=0
\]
unde et ex $z=\alpha x+\beta y$, deducitur
\[
x=\frac{\beta mzz+2ez+\beta f}{2\alpha e-2\beta d},\quad
y=\frac{\alpha mzz+2dz+\alpha f}{2\beta d-2\alpha e}
\]
Iam patet, nisi fuerit $\alpha e=\beta d$ (quem casum statim seorsim considerabimus),
valores ipsorum $x$, $y$, ex his formulis deductos tribuendo ipsi $z$ valorem
quemcunque, aequationi propositae satisfacere; quare nihil superest, nisi ut eos
valores ipsius $z$ determinare doceamus, ex quibus valores integri ipsorum $x$, $y$
sequantur.

Quoniam $\alpha x+\beta y=z$, necessario pro $z$ numeri \textit{integri} tantum
accipi possunt; praeterea vero manifestum est, si aliquis valor ipsius $z$ tum
ipsum $x$ tum ipsum $y$ integrum reddat, omnes valores ipsius $z$ illi secundum
modulum $2\alpha e-2\beta d$ congruos itidem valores integros producere.
Quodsi itaque pro $z$ omnes numeri integri a $0$ usque ad $2\alpha e-2\beta d-1$
(quando $\alpha e-\beta d$ est positivus) aut ad $2\beta d-2\alpha e-1$
(quando $\alpha e-\beta d$ est negativus) incl. substituuntur, et pro nullo
horum valorum tum $x$ tum $y$ integri fiunt, nullus omnino valor ipsius $z$
valores integros ipsorum $x,y$ producet, aequatioque proposita in integris nullo
modo poterit resolvi; si vero quidam ex illis valoribus ipsius $z$ ipsis $x,y$
valores integros conciliant, puta hi $\zeta,\zeta^{\prime},\zeta^{\prime\prime}$ etc. (quos etiam per
solutionem congruentiarum secundi gradus ex principiis sect. IV invenire licet);
\textit{omnes} solutiones prodi%
\SourceLeaf{225}%
bunt ponendo $z=(2\alpha e-2\beta d)v+\zeta$,
$z=(2\alpha e-2\beta d)v+\zeta^{\prime}$ etc., designante $v$ indefinite omnes numeros
integros.

\Needspace{8\baselineskip}
\Article{220}
Pro eo quem exclusimus casu, ubi $\alpha e=\beta d$, methodum peculiarem indagare
oportet. Supponamus, $\alpha$, $\beta$ inter se primos esse, quod licere ex
art. 215. I constat, eritque $\frac{d}{\alpha}=\frac{e}{\beta}$ numerus integer
(art. 19), quem statuemus $=h$. Tunc aequatio proposita hanc induit formam:
\[
(m\alpha x+m\beta y+h)^2-hh+mf=0
\]
manifestoque adeo rationaliter solvi nequit, nisi $hh-mf$ fuerit numerus quadratus.
Sit $hh-mf=kk$, patetque aequationi propositae sequentes duas aequivalere:
\[
m\alpha x+m\beta y+h+k=0,\quad\text{et}\quad
m\alpha x+m\beta y+h-k=0
\]
\textit{i. e.} quamlibet solutionem aequationis propositae etiam alterutri harum
aequationum satisfacere, et vice versa. Aequatio prior manifesto in integris solvi
nequit, nisi $h+k$ per $m$ fuerit divisibilis, similiterque posterior solutionem
in integris non admittet, nisi $h-k$ per $m$ fuerit divisibilis. Hae vero
conditiones ad resolubilitatem utriusque aequationis sufficiunt (quia $\alpha$,
$\beta$ inter se primi esse supponuntur), omnesque solutiones secundum regulas
notas exhiberi poterunt.

\Needspace{8\baselineskip}
\Article{221}
Casum in art. 217 consideratum (quia omnium difficillimus est) exemplo illustramus.
Proposita sit aequatio $xx+8xy+yy+2x-4y+1=0$. Ex hac primo per introductionem
aliarum incognitarum $p=15x-9$. $q=15y+6$ derivatur aequatio
$pp+8pq+qq=-540$. Huius autem solutiones omnes in integris, contineri inveniuntur
sub quatuor formulis sequentibus:
\[
\begin{aligned}
p&=6t,&q&=-24t-90u\\
p&=6t,&q&=-24t+90u\\
p&=-6t,&q&=24t-90u\\
p&=-6t,&q&=24t+90u
\end{aligned}
\]
denotantibus $t$, $u$ indefinite omnes numeros integros positivos aequationi
\SourceLeaf{226}
$tt-15uu=1$ satisfacientes, quos complectitur formula:
\[
\begin{aligned}
t&=\tfrac{1}{2}\bigl((4+\sqrt{15})^n+(4-\sqrt{15})^n\bigr)\\
u&=\frac{1}{2\sqrt{15}}\bigl((4+\sqrt{15})^n-(4-\sqrt{15})^n\bigr)
\end{aligned}
\]
si $n$ indefinite omnes numeros integros positivos (inclusa etiam cifra) designat.
Quamobrem omnes valores ipsorum $x,y$ contenti erunt sub formulis his:
\[
\begin{aligned}
x&=\tfrac{1}{5}(2t+3),&y&=-\tfrac{1}{5}(8t+30u+2)\\
x&=\tfrac{1}{5}(2t+3),&y&=-\tfrac{1}{5}(8t-30u+2)\\
x&=\tfrac{1}{5}(-2t+3),&y&=\tfrac{1}{5}(8t-30u-2)\\
x&=\tfrac{1}{5}(-2t+3),&y&=\tfrac{1}{5}(8t+30u-2)
\end{aligned}
\]
Praeceptis autem nostris rite applicatis, reperietur, ut valores \textit{integri}
prodeant, in formula prima et secunda eos valores ipsorum $t,u$ accipi debere,
qui proveniant ex indice $n$ \textit{pari}; in tertia quartaque vero eos,
qui ex \textit{impari} $n$ obtineantur. --- Solutiones simplicissimae habentur
hae: $x=1,-1,-1$; $y=-2,0,12$ resp.

Ceterum observare convenit, solutionem problematis in artt. praecc. explicati
plerumque per multifaria artificia abbreviari posse, praesertim quantum ad
exclusionem solutionum inutilium \textit{i. e.} fractiones implicantium pertinet;
sed haec ne nimis longi fiamus hoc loco praeterire coacti sumus.

\Needspace{12\baselineskip}
\begin{center}
\textit{Annotationes historicae.}
\end{center}

\Needspace{8\baselineskip}
\Article{222}
Quoniam complura ex iis quae hucusque pertractavimus etiam ab aliis geometris
considerata sunt, horum merita silentio praeterire non possumus. De \textit{formarum
aequivalentia} disquisitiones generales instituit ill. La Grange, \textit{Nouv.
M\'em. de l'Ac. de Berlin,} 1773 \textit{p.} 263 et 1775 \textit{p.} 323 sqq.,
ubi imprimis docuit, pro quovis determinante dato multitudinem finitam formarum
dari ita comparatarum, ut quaevis forma illius determinantis alicui ex ipsis
aequivalens sit, adeoque omnes formas determinantis dati in classes distribui posse.
Postea clar. Le Gendre plures proprietates elegantes huius classificationis ad
maximam partem per inductionem detexit, quas infra trademus demonstrationibusque
muniemus. Ceterum distinctionem aequivalentiae propriae et impropriae, cuius usus
maxime in disquisitionibus subtilioribus conspicuus est, nemo hucusque attigerat.

Problema famosum in art. 216 sqq. explicatum ill. La Grange primus com%
\SourceLeaf{227}%
plete resolvit, \textit{Hist. de l'Ac. de Berlin,} 1767 \textit{p.} 165 et
1768 \textit{p.} 181 sqq. Exstat solutio (sed minus completa) etiam in
\textit{Suppl. ad Euleri Algebram} iam saepius laudatis. Iam antea ill. Euler
idem argumentum aggressus fuerat, \textit{Comm. Petr. T.} VI \textit{p.} 175;
\textit{Comm. Nov. T.} IX \textit{p.} 3; \textit{Ibid. T.} XVIII \textit{p.} 185
sqq., sed investigationem suam eo semper restrinxit, ut ex aliqua solutione,
quam iam cognitam esse supponit, aliae deriventur; praetereaque ipsius methodi in
paucis tantummodo casibus \textit{omnes} solutiones suppeditare valent
(vid. La Grange \textit{Hist. de l'Ac. de Berlin} 1767, \textit{p.} 237).
Quum ultima harum trium commentt. recentioris dati sit quam solutio La Grangiana,
quae problema omni generalitate amplectitur nihilque hoc respectu desiderandum
relinquit: Euler tunc temporis (Tomus XVIII Commentariorum pertinet ad annum 1773,
et a. 1774 est publicatus) illam solutionem nondum novisse videtur. Ceterum solutio
nostra (perinde ut omnia reliqua quae in hac sectione hactenus tradidimus),
principiis omnino diversis est superstructa.

Quae ab aliis, Diophanto, Fermatio etc. huc pertinentia sunt tradita, casus maxime
speciales spectant; quare quum eorum quae praesertim memoratu digna visa sunt,
iam supra mentio facta sit, sigillatim omnia enarrare supersedemus.

\begin{center}
$\begin{array}{ccc}\ast&&\ast\\&\ast&\end{array}$
\end{center}

Quae hactenus de formis secundi gradus exposuimus, pro primis tantum elementis
huius doctrinae sunt habenda: innixius hanc disquisitionem persequentibus campus
se aperuit nobis vastissimus, ex quo ea quae attentione imprimis digna videntur,
in sequentibus excerpemus. Namque argumentum hoc tam fertile est, ut permulta alia,
quae iam nunc invenire nobis contigit, brevitatis gratia silentio praeterire
oporteat: multo vero plura sine dubio adhuc latent novosque conatus exspectant.
Ceterum in limine harum investigationum statim adnotare convenit, formas
determinantis $0$ inde exclusas esse, nisi contrarium moneatur.

\Needspace{12\baselineskip}
\begin{center}
\textit{DISQUISITIONES ULTERIORES DE FORMIS.}
\end{center}

\Needspace{12\baselineskip}
\begin{center}
\textit{Distributio formarum determinantis dati in classes.}
\end{center}

\Needspace{8\baselineskip}
\Article{223}
Iam supra (artt. 175, 195, 211) ostendimus, proposito numero quocunque integro
$D$ (sive positivo sive negativo) assignari posse multitudinem finitam formarum
$F,F^{\prime},F^{\prime\prime}$ etc. determinantis $D$, ita comparatarum, ut quaevis forma de%
\SourceLeaf{228}%
terminantis $D$ proprie aequivalens sit alicui ex illis et quidem unicae tantum.
Omnes igitur formae determinantis $D$ (quarum multitudo est infinita) secundum
illas formas \textit{classificari} poterunt, formando scilicet e complexu omnium
formarum formae $F$ proprie aequivalentium classem primam; e formis quae formae
$F^{\prime}$ proprie aequivalent, secundam etc.

Ex singulis classibus formarum determinantis dati $D$, forma aliqua eligi et
tamquam \textit{forma repraesentans} totius classis considerari poterit. Per se
quidem prorsus arbitrarium est, quaenam forma ex quaque classe accipiatur, attamen
ea semper praeferenda erit, quae reliquas \textit{simplicitate} superare videtur.
Simplicitas formae alicuius $(a,b,c)$ manifesto ex magnitudine numerorum
$a,b,c$ aestimanda est, meritoque forma $(a^{\prime},b^{\prime},c^{\prime})$ minus simplex dicetur
quam $(a,b,c)$ si $a^{\prime}>a$, $b^{\prime}>b$, $c^{\prime}>c$. Sed hinc res nondum
determinatur penitus, arbitrioque nostro relinquitur \textit{e. g.}, utram ex
formis $(17,0,-45)$, $(5,0,-153)$ pro simpliciori habere malimus.
Plerumque tamen e re erit, sequentem normam observare:

I. Quando determinans $D$ est negativus, adoptentur formae reductae in singulis
classibus contentae tamquam formae repraesentantes; ubi vero in eadem classe duae
formae reductae reperiuntur (quae erunt oppositae, art. 172). recipiatur ea,
cuius terminus medius positivus.

II. Quando determinans $D$ est positivus non-quadratus, evolvatur periodus formae
alicuius reductae in classe proposita contentae, in qua aut duae formae ancipites
invenientur aut nulla (art. 187).

1) In casu priori sint formae ancipites hae: $(A,B,C)$, $(A^{\prime},B^{\prime},C^{\prime})$;
residua minima numerorum $B,B^{\prime}$ secundum modulos $A,A^{\prime}$ resp. $M,M^{\prime}$
(quae positive accipi poterunt nisi sunt $=0$); denique
$\frac{D-MM}{A}=N$, $\frac{D-M^{\prime}M^{\prime}}{A^{\prime}}=N^{\prime}$.
His ita factis, ex formis $(A,M,-N)$, $(A^{\prime},M^{\prime},-N^{\prime})$ ea quae simplicissima
videtur, pro forma repraesentante accipiatur. In hoc iudicio forma cuius terminus
medius $=0$, praeferatur; quando vero terminus medius aut in utraque aut in
neutra est $0$, ea quae terminum primum minorem habet, alteri praehabenda,
et quando termini primi magnitudine sunt aequales signis diversi, signum negativum
positivo postponendum.

2) Quando vero nulla forma anceps in tota periodo habetur. eligatur ex omnibus
periodi formis ea quae terminum primum sine respectu signi minimum
\SourceLeaf{229}
habet, ita quidem, ut si duae formae in eadem periodo occurrant, in quarum altera
idem terminus primus signo positivo affectus sit in altero negativo, posterior
priori postponatur. Sit haec forma $(A,B,C)$, deducaturque ex ipsa eodem modo
ut in casu praec. forma alia $(A,M,-N)$ (puta, accipiendo pro $M$ residuum
absolute minimum ipsius $B$ secundum mod. $A$, et faciendo
$N=\frac{D-MM}{A}$): haec demum pro repraesentante adoptetur.

Quodsi vero eveniret, ut idem terminus primus minimus $A$ pluribus periodi formis
communis sit, omnes hae formae eo quo praescripsimus modo tractandae et ex formis
prodeuntibus ea cuius terminus medius quam minimus evadit tamquam forma
repraesentans assumenda erit.

Ita \textit{e. g.} pro $D=305$ habetur periodus inter alias haec:
$(17,4,-17)$, $(-17,13,8)$, $(8,11,-23)$, $(-23,12,7)$,
$(7,16,-7)$, $(-7,12,23)$, $(23,11,-8)$, $(-8,13,17)$,
ex qua primo eligitur forma $(7,16,-7)$, hincque secundo deducitur forma
repraesentans $(7,2,-43)$.

III. Quando determinans est positivus quadratus $=kk$, eruatur forma reducta
$(A,k,0)$ in classe proposita contenta et, si $A<k$ aut $=k$, pro forma
repraesentante ipsa recipiatur; si vero $A>k$, assumatur illius loco forma
$(A-2k,k,0)$, cuius terminus primus erit negativus, sed minor quam $k$.

\textit{Ex.} Hoc modo omnes formae determinantis $-235$ distribuuntur in classes
sedecim, quarum repraesentantes erunt: $(1,0,235)$, $(2,1,118)$,
$(4,1,59)$, $(4,-1,59)$, $(5,0,47)$, $(10,5,26)$,
$(13,5,20)$, $(13,-5,20)$, octoque aliae a praecedentibus in solis signis
terminorum externorum diversae $(-1,0,-235)$, $(-2,1,-118)$ etc.

Omnes formae determinantis $79$ in sex classes discedunt, quarum repraesentantes
$(1,0,-79)$, $(3.\,1,-26)$, $(3,-1,-26)$, $(-1,0.\,79)$,
$(-3,1,26)$, $-3.\,-1,26)$.

\Needspace{8\baselineskip}
\Article{224}
Per hanc itaque classificationem formae quae proprie aequivalentes sunt. a reliquis
omnino segregabuntur. Duae formae eiusdem determinantis $D$, si ex eadem classe
sunt, proprie aequivalentes erunt; quivis numerus per unam repraesentabilis etiam
per alteram repraesentari poterit; et si numerus quicunque $M$ per formam priorem
ita repraesentari potest. ut indeterminatae valores inter se
\SourceLeaf{230}
primos habeant, idem numerus per alteram formam eodem modo repraesentari poterit,
et quidem ita, ut utraque repraesentatio ad eundem valorem expressionis
$\sqrt{D}\ (\mathrm{mod.}\ M)$ pertineat. Si vero duae formae ad classes diversas
pertinent, proprie aequivalentes non erunt; a repraesentabilitate numeri alicuius
dati per unam ad repraesentabilitatem eiusdem numeri per alteram concludi nequit;
contra, si numerus $M$ per alteram repraesentari potest ita ut valores
indeterminatarum inter se primi sint, statim certi sumus, nullam similem
repraesentationem eiusdem numeri per formam alteram dari, quae ad eundem valorem
expr. $\sqrt{D}(\mathrm{mod.}\ M)$ pertineat (V. artt. 167, 168).

Contra utique fieri potest, ut formae duae $F,F^{\prime}$, e classibus diversis $K,K^{\prime}$
improprie aequivalentes sint, in quo casu \textit{quaevis} forma ex altera classe
\textit{cuivis} formae ex altera improprie aequivalebit; quaevis forma ex $K$
formam sibi oppositam habebit in $K^{\prime}$, classesque ipsae $K,K^{\prime}$ \textit{oppositae}
dicentur. Ita in exemplo primo art. praec. classis tertia formarum det. $-235$
quartae, septima octavae opposita est; in ex. secundo classis secunda tertiae,
quinta sextae. Propositis itaque duabus formis quibuscunque e classibus oppositis,
quivis numerus $M$ qui per alteram repraesentari potest, etiam per alteram
poterit; quod, si in altera fit per valores indeterminatarum inter se primos,
in altera perinde fieri poterit, ita tamen, ut hae duae repraesentationes ad valores
oppositos expr. $\sqrt{D}\ (\mathrm{mod.}\ M)$ pertineant. --- Ceterum regulae
supra traditae pro electione formarum repraesentantium ita sunt constitutae,
ut classes oppositae formas repraesentantes oppositas semper nanciscantur.

Denique dantur etiam classes \textit{sibi ipsis oppositae.} Scilicet si forma aliqua
simul cum forma opposita in eadem classe continetur, facile perspicitur, omnes
formas huius classis tum proprie tum improprie inter se aequivalentes esse,
oppositasque suas secum habere. Hanc indolem quaevis classis habebit, in qua forma
anceps continetur, et vice versa in quavis classe sibi ipsi opposita necessario
forma anceps reperietur (art. 163, 165), quamobrem \textit{classis anceps}
nuncupabitur. Ita inter classes formarum determinantis $-235$ octo ancipites
habentur, quarum repraesentantes sunt $(1,0,235)$, $(2,1,118)$, $(5,0,47)$,
$(10,5,26)$, $(-1,0,-235)$, $(-2,1,-118)$, $(-5,0,-47)$,
$(-10,5,-26)$; inter classes formarum determinantis $79$ duae, quarum
repraesentantes $(1,0,-79)$, $(-1,0,79)$. --- Ceterum si formae
repraesentantes secundum regulas nostras determinatae sunt, classes ancipites
nullo negotio inde cognosci poterunt. Scilicet pro determinante positivo
\SourceLeaf{231}
non-quadrato classis anceps certo formam repraesentantem ancipitem nanciscitur
(art. 194); pro determinante negativo forma repraesentans classis ancipitis aut
ipsa anceps erit, aut talis cuius termini externi sunt aequales (art. 172);
denique pro determinante positivo quadrato per art. 210 facile diiudicatur,
an forma repraesentans sibi ipsi improprie aequivalens sit adeoque classis,
quam repraesentat, anceps.

\Needspace{8\baselineskip}
\Article{225}
Iam supra (art. 175) ostendimus, in forma $(a,b,c)$ determinantis negativi
terminos externos eadem signa habere tum inter se tum cum terminis externis
cuiusvis aliae formae illi aequivalentis. Si $a,c$ sunt positivi, formam
$(a,b,c)$ \textit{positivam} vocabimus, nec non totam classem in qua $(a,b,c)$
continetur et quae e solis formis positivis constabit, \textit{classem positivam}
dicemus. Contra $(a,b,c)$ erit \textit{forma negativa,} et in \textit{classe
negativa} contenta, si $a,c$ sunt negativi. Per formam positivam numeri negativi,
per negativam positivi repraesentari nequeunt. Si forma $(a,b,c)$ est
repraesentans alicuius classis positivae, forma $(-a,b,-c)$ repraesentans classis
negativae erit, unde sequitur, multitudinem classium positivarum multitudini
negativarum aequalem esse, et, simul ac illae fuerint assignatae, etiam has haberi.
Quocirca in disquisitionibus super formis determinantis negativi plerumque sufficit
classes positivas considerare, quippe quarum proprietates ad classes negativas
facile transferuntur.

Ceterum distinctio haec unice in formis determinantis negativi locum habet;
per formas determinantis positivi sine discrimine numeri positivi et negativi
repraesentari possunt, quin adeo haud raro duae formae tales $(a,b,c)$,
$(-a,b,-c)$ in hoc casu ad eandem classem sunt referendae.

\Needspace{12\baselineskip}
\begin{center}
\textit{Distributio classium in ordines.}
\end{center}

\Needspace{8\baselineskip}
\Article{226}
Formam quamcunque $(a,b,c)$ \textit{primitivam} vocamus, si numeri $a,b,c$
divisorem communem non habent; alioquin dicitur \textit{derivata,} et quidem,
posito numerorum $a,b,c$ divisore communi maximo $=m$, forma $(a,b,c)$
erit \textit{derivata e forma primitiva} $\left(\frac{a}{m},\frac{b}{m},\frac{c}{m}\right)$.
Ex hac definitione statim liquet, omnes formas, quarum determinans per nullum
quadratum (praeter $1$) divisibilis sit, necessario primitivas esse. Porro ex
art. 161 patet, si in aliqua classe data formarum determinantis $D$ forma
primitiva inveniatur, omnes formas huius classis primitivas fore, in quo

%% ---- begin sections/source/physical232_241.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{232}
casu classis ipsa \textit{primitiva} dicetur. Porro manifestum est, si forma aliqua $F$ determinantis $D$ derivata sit ex forma primitiva $f$ determinantis $\frac{D}{mm}$, classesque in quibus formae $F$, $f$ resp. contineantur, sint $K$, $k$, omnes formas e classe $K$ derivatas fore e classe primitiva $k$; quocirca classem $K$ ipsam \textit{ex classe primitiva $k$ derivatam} in hoc casu vocabimus.

Si $(a,b,c)$ est forma primitiva, neque vero $a$, $c$ simul pares (\textit{i. e.} si aut uterque impar aut saltem alteruter), facile intelligitur, non modo $a$, $b$, $c$, sed etiam $a$, $2b$, $c$ divisorem communem habere non posse, in quo casu forma $(a,b,c)$ dicitur \textit{proprie primitiva} sive simpliciter \textit{forma propria}. Si vero $(a,b,c)$ est forma primitiva, numeri $a$, $c$ autem ambo pares, patet, numeros $a$, $2b$, $c$ divisorem communem $2$ habere (qui simul erit maximus), vocabiturque $(a,b,c)$ \textit{forma improprie primitiva}, sive simpliciter \textit{forma impropria}\HistoricalNote{*)}{Hos terminos \textit{proprie} et \textit{improprie} ideo hic elegimus, quia alii magis idonei non occurrebant, quod admonemus, ne quis inter hanc significationem eamque qua inde ab art. 157 usi sumus, nexum occultum quaerat, qui nullus adest. Ceterum ambiguitas certe hinc non est metuenda.}. In hoc casu $b$ necessario erit impar (alioquin enim $(a,b,c)$ non esset forma primitiva); quare erit $bb\equiv1\ (\mathrm{mod.}\ 4)$ adeoque quoniam $ac$ per $4$ divisibilis, determinans $bb-ac\equiv1\ (\mathrm{mod.}\ 4)$. Formae impropriae itaque tantummodo pro determinante formae $4n+1$, si est positivus, vel formae $-(4n+3)$, si est negativus, locum habent. --- Ex art. 161 autem perspicuum est, si in classe aliqua data forma proprie primitiva inveniatur, omnes formas huius classis proprie primitivas esse; contra classem quae formam improprie primitivam implicet ex solis formis improprie primitivis constare. Quamobrem classis ipsa in casu priori \textit{proprie primitiva} seu simpliciter \textit{propria}; in posteriori \textit{improprie primitiva} seu \textit{impropria} appellabitur. Ita \textit{e. g.} inter classes positivas formarum determinantis $-235$ sex sunt propriae, puta quarum repraesentantes $(1,0,235)$, $(4,1,59)$, $(4,-1,59)$, $(5,0,47)$, $(13,5,20)$, $(13,-5,20)$, totidemque inter negativas; binae vero inter utrasque impropriae. --- Classes formarum determinantis $79$ (utpote numeri formae $4n+3$) omnes sunt propriae.

Si forma $(a,b,c)$ est derivata, et quidem e primitiva $\left(\frac{a}{m},\frac{b}{m},\frac{c}{m}\right)$, haec aut proprie primitiva aut improprie esse poterit. In casu priori $m$ erit divisor communis maximus etiam numerorum $a$, $2b$, $c$; in posteriori horum numerorum div. comm. max. erit $2m$. Hinc intelligitur distinctio inter \textit{formam e forma proprie primitiva derivatam} et \textit{formam ex improprie primitiva derivatam}; nec non (quoniam propter art. 161 omnes formae eiusdem classis hoc respectu perinde se habent)
\SourceLeaf{233}
inter \textit{classem derivatam e classe proprie primitiva} et \textit{classem ex improprie primitiva derivatam}.

Per has distinctiones fundamentum primum nacti sumus, cui distributionem omnium classium formarum determinantis dati in varios \textit{ordines} superstruere possumus. Classes duas, quarum repraesentantes sunt formae $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ in \textit{eundem ordinem} coniiciemus, si \textit{tum} numeri $a$, $b$, $c$ eundem divisorem communem maximum habent ut $a^{\prime}$, $b^{\prime}$, $c^{\prime}$, \textit{tum} $a$, $2b$, $c$ eundem ut $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$; si vero aut alterutra aut utraque harum conditionum locum non habet, classes ad \textit{ordines diversos} referentur. Hinc statim patet, omnes classes proprie primitivas unum ordinem constituere; omnes classes improprie primitivas, alium; si $mm$ est quadratum determinantem $D$ metiens, classes derivatae e classibus proprie primitivis determinantis $\frac{D}{mm}$ formabunt ordinem peculiarem, aliumque classes derivatae e classibus improprie primitivis determinantis $\frac{D}{mm}$ etc. Si forte $D$ per nullum quadratum (praeter $1$) divisibilis est, ordines classium derivatarum non aderunt adeoque aut unus tantum ordo dabitur (quando $D\equiv2$ vel $3$ secundum mod. $4$), puta ordo classium proprie primitivarum, aut duo (quando $D\equiv1\ (\mathrm{mod.}\ 4)$) scilicet O. classium proprie primitivarum et O. cl. impr. primitivarum. Per principia calculi combinationum haud difficile conditur regula sequens generalis: Si supponitur $D=D^{\prime}2^{2\mu}a^{2\alpha}b^{2\beta}c^{2\gamma}\ldots.$ ita ut $D^{\prime}$ nullum factorem quadraticum implicet, et $a$, $b$, $c$ etc. sint numeri primi impares diversi (ad quam formam quivis numerus redigi potest faciendo $\mu=0$, quando $D$ per $4$ non est divisibilis; et $\alpha$, $\beta$, $\gamma$ etc. omnes $=0$, sive quod eodem redit omittendo factores $a^{2\alpha}$, $b^{2\beta}$, $c^{2\gamma}$ etc., quando $D$ per nullum quadratum impar dividi potest): habebuntur aut ordines
\[
(\mu+1)(\alpha+1)(\beta+1)(\gamma+1)\ldots
\]
nempe quando $D^{\prime}\equiv2$ vel $3\ (\mathrm{mod.}\ 4)$; aut ordines
\[
(\mu+2)(\alpha+1)(\beta+1)(\gamma+1)\ldots
\]
quando $D^{\prime}\equiv1\ (\mathrm{mod.}\ 4)$. Sed demonstrationem huius regulae supprimimus, quoniam neque difficilis neque hic adeo necessaria est.

\textit{Ex.} 1. Pro $D=45=5.3^2$ habentur sex classes, quarum repraesentantes $(1,0,-45)$, $(-1.\,0,45)$, $(2,1,-22)$, $(-2,1,22)$, $(3.\,0,-15)$, $(6,3,-6)$. Hae distribuuntur in quatuor ordines, scilicet O. I comprehendet duas classes proprias quarum repr. $(1,0,-45)$, $(-1,0,45)$; O. II continebit duas classes im%
\SourceLeaf{234}%
proprias, quarum repr. $(2,1,-22)$, $(-2,1,22)$; O. III continebit unam classem derivatam e propria determinantis $5$, puta cuius repr. $(3,0,-15)$; O. IV constabit ex una classe derivata ex impropria det. $5$, puta cuius repr. $(6,3,-6)$.

\textit{Ex.} 2. Classes positivae determinantis $-99=-11.3^2$ inter quatuor ordines distribuentur: O. I complectetur classes proprie primitivas sequentes\HistoricalNote{*)}{Adhibendo brevitatis caussa formas repraesentantes pro classibus ipsis quarum vice funguntur.}: $(1,0,99)$, $(4,1,25)$. $(4,-1,25)$, $(5,1,20)$, $(5,-1,20)$, $(9,0,11)$; O. II continebit classes improprias $(2,1,50)$, $(10,1,10)$; O. III classes derivatas e propriis determinantis $-11$, $(3,0,33)$, $(9,3,12)$, $(9,-3,12)$; O. IV classem unicam derivatam ex impropria det. $-11$, $(6,3,18)$. --- Classes negativae huius determinantis prorsus eodem modo in ordines distribui poterunt.

Observamus, \textit{classes oppositas semper ad eundem ordinem referri}, cuius theorematis ratio nullo negotio perspicitur.

\Needspace{8\baselineskip}
\Article{227}
Ex his diversis ordinibus imprimis ordo classium proprie primitivarum maximam attentionem meretur. Nam singulae classes derivatae a certis classibus primitivis (determinantis minoris) originem trahunt, ex quarum consideratione ea quae ad illas spectant plerumque sponte sequuntur. Infra autem docebimus, quamlibet classem improprie primitivam simili modo quasi associatam esse aut unicae classi proprie primitivae aut tribus (eiusdem determinantis). Porro pro determinantibus negativis classes negativas praeterire licebit, quippe quibus singulis certae classes positivae semper respondent. Ut itaque naturam classium proprie primitivarum profundius penetremus, ante omnia differentiam certam essentialem explicabimus, secundum quam totus ordo classium propriarum in plura \textit{genera} subdividi potest. Quoniam hoc argumentum gravissimum hactenus nondum attigimus, res ab integro nobis erit repetenda.

\Needspace{12\baselineskip}
\begin{center}
\textit{Ordinum partitio in genera.}
\end{center}

\Needspace{8\baselineskip}
\Article{228}
\textsc{Theorema.} \textit{Per formam quamcunque proprie primitivam $F$ repraesentari possunt infinite multi numeri per numerum primum quemcunque datum $p$ non divisibiles.}

\textit{Dem.} Si forma $F=axx+2bxy+cyy$, manifestum est, $p$ omnes tres numeros $a$, $2b$, $c$ simul metiri non posse. Iam quando $a$ per $p$ non est divisi%
\SourceLeaf{235}%
bilis, patet. si pro $x$ assumatur numerus quicunque per $p$ non divisibilis, pro $y$ vero numerus per $p$ divisibilis, valorem formae $F$ fieri non divisibilem per $p$; quando $c$ per $p$ non est divisibilis, idem obtinetur tribuendo ipsi $x$ valorem divisibilem ipsique $y$ valorem non divisibilem; denique quando tum $a$ tum $c$ per $p$ sunt divisibiles, adeoque $2b$ non divisibilis, forma $F$ valorem per $p$ non divisibilem induet tribuendo tum ipsi $x$ tum ipsi $y$ valores quoscunque per $p$ non divisibiles. \textit{Q. E. D.}

Manifestum est, theorema etiam pro formis \textit{improprie primitivis} locum habere, si modo non fuerit $p=2$.

Quoniam plures huiusmodi conditiones simul consistere possunt, ut idem numerus per quosdam numeros primos datos divisibilis sit, per alios non divisibilis (v. art. 32): facile perspicitur, numeros $x$, $y$ infinite multis modis ita determinari posse, ut forma primitiva $axx+2bxy+cyy$ valorem per quotcunque numeros primos datos non divisibilem adipiscatur, a quibus unice excludendus est $2$, quoties forma est improprie primitiva. Hinc patet, theorema generalius ita proponi posse: \textit{Per formam quamcunque primitivam repraesentari possunt infinite multi numeri, qui ad numerum quemcunque datum (imparem, quando forma est improprie primitiva) sint primi.}

\Needspace{8\baselineskip}
\Article{229}
\textsc{Theorema.} \textit{Sit $F$ forma primitiva determinantis $D$, $p$ numerus primus ipsum $D$ metiens: tum numeri per $p$ non divisibiles qui per formam $F$ repraesentari possunt, in eo convenient, ut vel omnes sint residua quadratica ipsius $p$, vel omnes non-residua.}

\textit{Dem.} Sit $F=(a,b,c)$; $m$, $m^{\prime}$ duo numeri quicunque per $p$ non divisibiles qui per formam $F$ repraesentari possunt, scilicet
\[
m=agg+2bgh+chh,\qquad m^{\prime}=ag^{\prime}g^{\prime}+2bg^{\prime}h^{\prime}+ch^{\prime}h^{\prime}
\]
Tum erit
\[
mm^{\prime}=(agg^{\prime}+b(gh^{\prime}+hg^{\prime})+chh^{\prime})^2-D(gh^{\prime}-hg^{\prime})^2
\]
quare $mm^{\prime}$ quadrato congruus erit secundum modulum $D$, adeoque etiam secundum $p$, \textit{i. e.} $mm^{\prime}$ erit residuum quadraticum ipsius $p$. Hinc sequitur, aut utrumque $m$, $m^{\prime}$ esse residuum quadraticum ipsius $p$, aut utrumque non-residuum. \textit{Q. E. D.}

\SourceLeaf{236}
Simili modo probatur, quando determinans $D$ per $4$ sit divisibilis, omnes numeros impares per $F$ repraesentabiles vel esse $\equiv1$. vel omnes $\equiv3\ (\mathrm{mod.}\ 4)$. Scilicet productum e duobus numeris talibus in hoc casu semper erit residuum quadr. ipsius $4$, adeoque $\equiv1\ (\mathrm{mod.}\ 4)$; quare vel uterque erit $\equiv1$, vel uterque $\equiv3$.

Denique quando $D$ per $8$ est divisibilis, productum e duobus numeris quibuscunque imparibus, qui per $F$ repraesentari possunt, erit R. Q. ipsius $8$ et proin $\equiv1\ (\mathrm{mod.}\ 8)$. Quare in hoc casu omnes numeri impares per $F$ repraesentabiles vel erunt $\equiv1$, vel omnes $\equiv3$, vel omnes $\equiv5$, vel omnes $\equiv7\ (\mathrm{mod.}\ 8)$.

Ita \textit{e. g.} quum per formam $(10,3,17)$ repraesentari possit numerus $10$ qui est N. R. ipsius $7$: omnes numeri per $7$ non divisibiles, qui per formam illam repraesentari possunt, non-residua ipsius $7$ erunt. --- Quum $-3$ per formam $(-3,1,49)$ repraesentabilis et sec. mod. $4$ sit $\equiv1$, omnes numeri impares per formam hanc repraesentabiles perinde se habebunt.

Ceterum, si ad propositum praesens necessarium esset, facile demonstrare possemus, numeros per formam $F$ repraesentabiles ad nullum numerum primum qui ipsum $D$ non metiatur, talem relationem fixam habere, sed promiscue tum residua tum non-residua numeri cuiusvis primi ipsum $D$ non metientis per formam $F$ repraesentari posse. Contra respectu numerorum $4$ et $8$ analogon quoddam etiam in aliis casibus locum habet, quos praeterire non possumus.

I. \textit{Quando determinans $D$ formae primitivae $F$ est $\equiv3\ (\mathit{mod.}\ 4)$: omnes numeri impares, per formam $F$ repraesentabiles, erunt vel $\equiv1$, vel omnes $\equiv3\ (\mathit{mod.}\ 4)$.} Si enim $m$, $m^{\prime}$ sunt duo numeri per $F$ repraesentabiles, productum $mm^{\prime}$ eodem modo ut supra sub formam $pp-Dqq$ redigi poterit. Quando itaque uterque $m$, $m^{\prime}$ est impar, necessario alter numerorum $p$, $q$ par erit, alter impar adeoque alterum quadratorum $pp$, $qq$, $\equiv0$, alterum $\equiv1\ (\mathrm{mod.}\ 4)$. Unde facile deducitur, $pp-Dqq$ certo esse $\equiv1\ (\mathrm{mod.}\ 4)$, adeoque aut utrumque $m$, $m^{\prime}$, $\equiv1$, aut utrumque $\equiv3\ (\mathrm{mod.}\ 4)$. Ita \textit{e. g.} per formam $(10,3,17)$ alii numeri impares quam qui sunt formae $4n+1$ repraesentari nequeunt.

II. \textit{Quando determinans $D$ formae primitivae $F$ est $\equiv2\ (\mathit{mod.}\ 8)$: omnes numeri impares, per formam $F$ repraesentabiles, erunt vel partim $\equiv1$ partim $\equiv7$, vel partim $\equiv3$ partim $\equiv5\ (\mathit{mod.}\ 8)$.} Ponamus enim $m$, $m^{\prime}$ esse duos numeros
\SourceLeaf{237}
impares per $F$ repraesentabiles, quorum igitur productum $mm^{\prime}$ sub formam $pp-Dqq$ redigi poterit. Quando ergo uterque $m$, $m^{\prime}$ est impar, necessario $p$ impar esse debebit (quia $D$ par), adeoque $pp\equiv1\ (\mathrm{mod.}\ 8)$; $qq$ vero erit vel $\equiv0$ vel $\equiv1$ vel $\equiv4$, et proin $Dqq$ vel $\equiv0$ vel $\equiv2$. Hinc $mm^{\prime}=pp-Dqq$ fit vel $\equiv1$ vel $\equiv7\ (\mathrm{mod.}\ 8)$; si itaque $m$ est vel $\equiv1$ vel $\equiv7$, etiam $m^{\prime}$ erit vel $\equiv1$ vel $\equiv7$; si vero $m$ est vel $\equiv3$ vel $\equiv5$, etiam $m^{\prime}$ erit vel $\equiv3$ vel $\equiv5$. \textit{E. g.} omnes numeri impares per formam $(3,1,5)$ repraesentabiles sunt aut $\equiv3$ aut $\equiv5\ (\mathrm{mod.}\ 8)$, nullique numeri formae $8n+1$ aut $8n+7$ per formam illam repraesentari possunt.

III. \textit{Quando determinans $D$ formae primitivae $F$ est $\equiv6\ (\mathit{mod.}\ 8)$: per formam hanc repraesentari possunt numeri impares vel tales tantum qui sunt $\equiv1$ et $\equiv3\ (\mathit{mod.}\ 8)$, vel tales tantum qui sunt $\equiv5$ et $\equiv7\ (\mathit{mod.}\ 8)$.} Demonstrationem praecedenti (in II) omnino similem quisque nullo negotio evolvere poterit. --- Ita \textit{e. g.} per formam $(5,1,7)$ unice tales numeri impares possunt repraesentari qui sunt aut $\equiv5$ aut $\equiv7\ (\mathrm{mod.}\ 8)$.

\Needspace{8\baselineskip}
\Article{230}
Omnes igitur numeri qui per formam primitivam datam $F$ determinantis $D$ repraesentari possunt, relationem fixam habebunt ad singulos divisores primos ipsius $D$ (per quos quidem ipsi non sunt divisibiles), numeri impares vero qui per $F$ possunt repraesentari, in quibusdam casibus etiam ad numeros $4$ et $8$ relationem fixam habebunt, scilicet ad $4$, quoties $D$ aut $\equiv0$ aut $\equiv3\ (\mathrm{mod.}\ 4)$, et ad $8$, quoties $D$ aut $\equiv0$, aut $\equiv2$ aut $\equiv6\ (\mathrm{mod.}\ 8)$\HistoricalNote{*)}{Pro determinantibus per $8$ divisibilibus relatio ad numerum $4$ negligi potest, quoniam in hoc casu sub relatione ad $8$ iam est contenta.}. Talem relationem ad singulos hos numeros, \textit{characterem} seu \textit{characterem particularem} formae $F$ vocabimus sequentique modo exprimemus: Quando sola residua quadratica numeri primi $p$ per formam $F$ repraesentari possunt, tribuemus ipsi characterem $Rp$, in casu opposito characterem $Np$; similiter scribemus $1,4$, quando alii numeri impares per formam $F$ repraesentari nequeunt nisi qui sunt $\equiv1\ (\mathrm{mod.}\ 4)$, unde statim liquet quales characteres exprimantur per signa $3,4$; $1,8$; $3,8$; $5,8$; $7,8$. Denique formis per quas numeri impares tales soli repraesentari possunt qui sec.
\SourceLeaf{238}
mod. $8$ sunt vel $\equiv1$ vel $\equiv7$, tribuemus characterem $1\ \mathit{et}\ 7,8$; ex quo significatio characterum $3\ \mathit{et}\ 5,8$; $1\ \mathit{et}\ 3,8$; $5\ \mathit{et}\ 7,8$ sponte sequitur.

Characteres singuli formae primitivae datae $(a,b,c)$ determinantis $D$ semper ex uno saltem numerorum $a$, $c$ (qui manifesto per formam illam ambo sunt repraesentabiles) cognosci possunt. Nam quoties $p$ est divisor primus ipsius $D$, certe unus numerorum $a$, $c$ per $p$ non erit divisibilis; si enim uterque per $p$ divisibilis esset, $p$ etiam ipsum $bb(=D+ac)$ metiretur. et proin etiam ipsum $b$, \textit{i. e.} forma $(a,b,c)$ non esset primitiva. Simili modo in iis casibus, ubi forma $(a,b,c)$ ad numerum $4$ vel $8$ relationem fixam habet, certo ad minimum unus numerorum $a$, $c$ impar erit, ex quo igitur relatio illa deprehendi poterit. Ita \textit{e. g.} character formae $(7,0,23)$ respectu numeri $23$ e numero $7$ concluditur $N23$, eiusdem formae character respectu numeri $7$ habetur ex numero $23$ puta $R7$; denique character huius formae respectu numeri $4$, puta $3,4$, vel e numero $7$ vel e numero $23$ colligi potest.

Quoniam omnes numeri qui per formam aliquam $F$ in classe $K$ contentam repraesentari possunt, etiam per quamlibet aliam formam huius classis sunt repraesentabiles: manifesto singuli characteres formae $F$ omnibus reliquis formis huius classis quoque competent, quapropter illos tanquam characteres totius classis considerare licebit. Singuli itaque characteres classis cuiuslibet primitivae datae ex ipsius forma repraesentante cognoscuntur. Classes oppositae semper characteres omnes eosdem habebunt.

\Needspace{8\baselineskip}
\Article{231}
Complexus \textit{omnium} characterum particularium formae vel classis datae constituet characterem integrum huius formae vel classis. Ita \textit{e. g.} character integer formae $(10,3,17)$, vel totius classis quam repraesentat erit $1,4$; $N7$; $N23$. Simili modo character integer formae $(7,1,-17)$ erit $7,8$; $R3$; $N5$, nam character particularis $3,4$ in hoc casu omittitur quia in charactere $7,8$ iam est contentus. --- Ex hoc fonte petimus subdivisionem totius ordinis classium proprie primitivarum (positivarum quando det. est negativus) determinantis dati in plura \textit{genera} diversa, referendo omnes classes, quae eundem characterem integrum habent, ad genus idem; quarumque characteres integri diversi sunt, ad genera diversa. Singulis vero generibus eos characteres integros tribuemus, quos classes sub ipsis contentae habent. Ita \textit{e. g.} pro determinante $-161$ habentur sedecim
\SourceLeaf{239}
classes positivae proprie primitivae. quae sequenti modo in quatuor genera distribuuntur:
\begin{center}
\begin{tabular}{c|l}
Character & \multicolumn{1}{c}{Classium formae repraesentantes} \\
$1,4;\ R7;\ R23$ & $(1,0,161)$, $(2,1,81)$, $(9,1,18)$, $(9,-1,18)$ \\
$1,4;\ N7;\ N23$ & $(5,2,33)$, $(5,-2,33)$, $(10,3,17)$, $(10,-3,17)$ \\
$3,4;\ R7;\ N23$ & $(7,0,23)$, $(11,2,15)$, $(11,-2,15)$, $(14,7,15)$ \\
$3,4;\ N7;\ R23$ & $(3,1,54)$, $(3,-1,54)$, $(6,1,27)$, $(6,-1,27)$
\end{tabular}
\end{center}

De multitudine characterum integrorum diversorum, qui quidem a priori sunt possibiles, teneantur sequentia.

I. Quando determinans $D$ per $8$ est divisibilis, respectu numeri $8$ quatuor characteres particulares diversi sunt possibiles; numerus $4$ nullum characterem peculiarem suppeditat (annot. ad art. praec.). Praeterea respectu singulorum divisorum primorum imparium ipsius $D$ bini characteres dantur; quare si illorum multitudo est $m$, dabuntur omnino $2^{m+2}$ characteres integri diversi (statuendo $m=0$, quoties $D$ est potestas binaria).

II. Quando det. $D$ per $8$ non est divisibilis, sed tamen per $4$, insuperque per $m$ numeros primos impares: omnino habebuntur $2^{m+1}$ characteres integri diversi.

III. Quando det. $D$ est par neque vero per $4$ divisibilis, erit vel $\equiv2\ (\mathrm{mod.}\ 8)$ vel $\equiv6$. In casu priori dabuntur duo characteres particulares respectu numeri $8$ puta $1\ \mathit{et}\ 7,8$, atque $3\ \mathit{et}\ 5,8$; in casu posteriori totidem. Posita igitur multitudine divisorum primorum imparium ipsius $D$, $=m$: habebuntur omnino $2^{m+1}$ characteres integri diversi.

IV. Quando $D$ est impar, erit vel $\equiv1$ vel $\equiv3\ (\mathrm{mod.}\ 4)$. In casu posteriori respectu numeri $4$ duo characteres diversi dantur, qualis relatio in casu priori in characterem integrum non ingreditur. Quare designante $m$ idem ut ante, in casu priori dabuntur $2^m$, in posteriori $2^{m+1}$ characteres integri diversi.

Probe vero notandum est, hinc neutiquam sequi, totidem genera revera
\SourceLeaf{240}
dari quot characteres diversi a priori sint possibiles. In exemplo quidem nostro horum semissi tantum revera classes sive genera respondent, nullaeque classes positivae dantur, quibus characteres $1,4;\ R7;\ N23$ vel $1,4;\ N7;\ R23$; vel $3,4;\ R7;\ R23$ vel $3,4;\ N7;\ N23$ competant. De quo argumento gravissimo infra fusius agetur.

Formae $(1,0,-D)$, quae haud dubie inter omnes formas determinantis $D$ pro simplicissima habenda est, nomen \textit{formae principalis} abhinc tribuemus; classem totam in qua illa reperitur, \textit{classem principalem} vocabimus; denique genus totum in quo classis principalis contenta est, \textit{genus principale} dicetur. Probe itaque distinguendae sunt forma principalis, forma e classe principali et forma e genere principali; nec non classis principalis et classis e genere principali. His denominationibus semper utemur, etiamsi forte pro determinante aliquo aliae classes praeter principalem, vel alia genera praeter genus principale non dentur, uti \textit{e. g.} evenit plerumque, quando $D$ est numerus primus positivus formae $4n+1$.

\Needspace{8\baselineskip}
\Article{232}
Quamquam ea quae de formarum characteribus explicata sunt proxime eum in finem sunt allata, ut subdivisio ordinis \textit{positivi proprie primitivi} inde petatur: tamen nihil impedit quominus eadem etiam ad formas classesque negativas aut ad improprie primitivas applicentur, atque tum ordo improprie primitivus positivus, tum ordo proprie primitivus negativus, tum ordo improprie primitivus negativus ex eodem principio in genera subdividantur. Ita postquam \textit{e. g.} ordo proprie primitivus formarum determinantis $145$ in duo genera sequentia subdivisus est
\begin{center}
\begin{tabular}{l|l}
$R5,\ R29$ & $(1,0,-145)$, $(5,0,-29)$ \\
$N5,\ N29$ & $(3,1,-48)$, $(3,-1,-48)$
\end{tabular}
\end{center}
etiam ordo improprie primitivus perinde in duo genera subdividi potest:
\begin{center}
\begin{tabular}{l|l}
$R5,\ R29$ & $(4,1,-36)$, $(4,-1,-36)$ \\
$N5,\ N29$ & $(2,1,-72)$, $(10,5,-12)$
\end{tabular}
\end{center}
vel, sicuti classes positivae formarum determinantis $-129$ in quatuor genera distribuuntur:
\SourceLeaf{241}
\begin{center}
\begin{tabular}{l|l}
$1,4;\ R3;\ R43$ & $(1,0,129)$, $(10,1,13)$, $(10,-1,13)$ \\
$1,4;\ N3;\ N43$ & $(2,1,65)$, $(5,1,26)$, $(5,-1.\,26)$ \\
$3,4;\ R3;\ N43$ & $(3,0,43)$, $(7,2,19)$, $(7,-2,19)$ \\
$3,4;\ N3;\ R43$ & $(6,3,23)$, $(11,5,14)$, $(11,-5,14)$
\end{tabular}
\end{center}
etiam classes negativae in quatuor ordines discedunt
\begin{center}
\begin{tabular}{l|l}
$3,4;\ N3;\ N43$ & $(-1,0,-129)$, $(-10,1,-13)$, $(-10,-1,-13)$ \\
$3,4;\ R3;\ R43$ & $(-2,1,-65)$, $(-5,1,-26)$, $(-5,-1,-26)$ \\
$1,4;\ N3;\ R43$ & $(-3,0,-43)$, $(-7,2,-19)$, $(-7,-2,-19)$ \\
$1,4;\ R3;\ N43$ & $(-6,3,-23)$, $(-11,5,-14)$, $(-11,-5,-14)$
\end{tabular}
\end{center}
Attamen quum systema classium negativarum systemati positivarum semper tam simile evadat, plerumque superfluum videbitur illud seorsim construere. Ordinem improprie primitivum autem ad proprie primitivum reducere infra docebimus.

Tandem quod attinet ad ordines derivatos: pro harum subdivisione regulae novae non sunt necessariae. Quum enim quivis ordo derivatus ex aliquo ordine primitivo (determinantis minoris) originem trahat, illiusque classes singulae ad singulas huius sponte referantur: manifesto subdivisio ordinis derivati e subdivisione ordinis primitivi peti poterit.

\Needspace{8\baselineskip}
\Article{233}
Si forma (primitiva) $F=(a,b,c)$ ita est comparata, ut inveniri possint duo numeri $g$, $h$ tales ut fiat $gg\equiv a$, $gh\equiv b$, $hh\equiv c$ secundum modulum datum $m$, dicemus formam illam esse residuum quadraticum numeri $m$ atque $gx+hy$ valorem expressionis $\surd(axx+2bxy+cyy)(\mathrm{mod.}\ m)$, sive brevius $(g,h)$ valorem expr. $\surd(a,b,c)$ vel $\surd F(\mathrm{mod.}\ m)$. Generalius, si multiplicator $M$, ad modulum $m$ primus, eius est indolis ut fieri possit
\[
gg\equiv aM,\quad gh\equiv bM,\quad hh\equiv cM\quad (\mathrm{mod.}\ m)
\]
dicemus $M\times(a,b,c)$ sive $MF$ esse res. quadr. ipsius $m$, atque $(g,h)$ valorem expressionis $\surd M(a,b,c)$ vel $\surd MF(\mathrm{mod.}\ m)$. Ita \textit{e. g.} forma $(3,1,54)$ est res. quadr. ipsius $23$ atque $(7,10)$ valor expr. $\surd(3,1,54)(\mathrm{mod.}\ 23)$; similiter $(2,-4)$ valor expr. $\surd5(10,3,17)(\mathrm{mod.}\ 23)$. Usus harum definitionum infra ostendetur: hic notentur propositiones sequentes:

%% ---- begin sections/source/physical242_251.tex (inlined; the line after its last line continues the line that input it)
\par
\SourceLeaf{242}
I. Si $M(a,b,c)$ est R. Q. numeri $m$, hic determinantem formae $(a,b,c)$ metietur. Si enim $(g,h)$ est valor expressionis $\surd M(a,b,c)$ (mod.\ $m$), sive
\[
gg\equiv aM,\quad gh\equiv bM,\quad hh\equiv cM\ (\mathrm{mod.}\ m)
\]
erit $bbMM-acMM\equiv0$, sive $(bb-ac)MM$ per $m$ divisibilis. Quoniam autem $M$ ad $m$ primus esse supponitur, etiam $bb-ac$ per $m$ divisibilis erit.

II. Si $M(a,b,c)$ est R. Q. ipsius $m$, atque $m$ aut numerus primus aut potestas numeri primi, puta $=p^\mu$: character particularis formae $(a,b,c)$ respectu numeri $p$ erit vel $Rp$ vel $Np$, prout $M$ est residuum vel non-residuum ipsius $p$. Hoc statim inde sequitur, quod tum $aM$ tum $cM$ est residuum ipsius $m$ sive ipsius $p$, atque ad minimum unus numerorum $a$, $c$ per $p$ non divisibilis (art. 230).

Simili modo, si (manentibus reliquis) $m=4$, erit vel $1,4$ vel $3,4$ character part. formae $(a,b,c)$, prout $M\equiv1$ vel $\equiv3$; nec non si $m=8$ vel altior potestas numeri $2$. erit $1,8;\ 3,8;\ 5,8;\ 7,8$ char. part. formae $(a,b,c)$, prout $M\equiv1;\ 3;\ 5;\ 7\ (\mathrm{mod.}\ 8)$ resp.

III. Vice versa si $m$ est numerus primus aut numeri primi imparis potestas $=p^\mu$, determinantem $bb-ac$ metiens, atque $M$ vel residuum vel non-residuum ipsius $p$, prout character formae $(a,b,c)$ respectu ipsius $p$ est $Rp$ vel $Np$ resp., erit $M(a,b,c)$ resid. quadr. ipsius $m$. Quando enim $a$ per $p$ non est divisibilis, $aM$ erit res. ipsius $p$ adeoque etiam ipsius $m$; si itaque $g$ est valor expr. $\surd aM$ (mod.\ $m$), $h$ valor expr. $\frac{bg}{a}$ (mod.\ $m$), erit $gg\equiv aM;\ ah\equiv bg$, adeoque
\[
agh\equiv bgg\equiv abM\quad\text{et}\quad gh\equiv bM
\]
denique
\[
ahh\equiv bgh\equiv bbM\equiv bbM-(bb-ac)M\equiv acM
\]
adeoque $hh\equiv cM$, \textit{i. e.}\ $(g,h)$ valor expr. $\surd M(a,b,c)$. Quando vero $a$ per $m$ est divisibilis, certo $c$ non erit; unde facile perspicitur, eadem resultare, si pro $h$ assumatur valor expr. $\surd cM$ (mod.\ $m$). pro $g$ valor expr. $\frac{bh}{c}$ (mod.\ $m$).

Simili modo demonstratur, si $m$ fuerit $=4$ ipsumque $bb-ac$ metiatur, numerusque $M$ accipiatur vel $\equiv1$ vel $\equiv3$, prout $1,4$ vel $3,4$ fuerit char. part.
\SourceLeaf{243}
formae $(a,b,c)$: fore $M(a,b,c)$ res. qu. ipsius $m$. Nec non, si $m$ fuerit $=8$ vel altior potestas ipsius $2$, per quam $bb-ac$ divisibilis sit, atque $M$ accipiatur $\equiv1;\ 3;\ 5;\ 7\ (\mathrm{mod.}\ 8)$, prout character part. formae $(a,b,c)$ respectu numeri $8$ postulet: $M(a,b,c)$ fore res. qu. ipsius $m$.

IV. Si determinans formae $(a,b,c)$ est $=D$, atque $M(a,b,c)$ res. qu. ipsius $D$, omnes characteres particulares formae $(a,b,c)$ tum respectu singulorum divisorum primorum imparium ipsius $D$, tum respectu numeri $4$ vel numeri $8$ (si ipsum $D$ metiuntur) ex numero $M$ statim cognosci possunt. Ita \textit{e. g.}\ quum $3(20,10,27)$ sit resid. qu. ipsius $440$, scilicet $(150,9)$ valor expr. $\surd3(20,10,27)$ sec. mod.\ $440$, atque $3N5$, $3R11$: characteres formae $(20,10,27)$ sunt $3,8;\ N5;\ R11$. Soli characteres particulares respectu numerorum $4$ et $8$, quoties determinantem non metiuntur, nexum necessarium cum numero $M$ non habent

V. Vice versa, si numerus $M$ ad $D$ primus omnes characteres particulares formae $(a,b,c)$ in se complectitur (exceptis characteribus respectu numerorum $4,8$, quando ipsum $D$ non metiuntur): erit $M(a,b,c)$ res. qu. ipsius $D$. Nam ex III patet, si $D$ sub formam $\pm A^\alpha B^\beta D^\gamma\ldots$ redigatur, ita ut $A$, $B$, $C$ etc. sint numeri primi diversi, fore $M(a,b,c)$ resid. qu. singulorum $A^\alpha$, $B^\beta$, $C^\gamma$ etc. Si igitur valor expr. $\surd M(a,b,c)$ secundum mod.\ $A^\alpha$, est $(\mathfrak{A},\mathfrak{A}^{\prime})$; secundum mod.\ $B^\beta$, $(\mathfrak{B},\mathfrak{B}^{\prime})$; sec. mod.\ $C^\gamma$, $(\mathfrak{C},\mathfrak{C}^{\prime})$ etc. numerique $g$, $h$ ita determinantur ut sit $g\equiv\mathfrak{A},\mathfrak{B},\mathfrak{C}$ etc.; $h\equiv\mathfrak{A}^{\prime},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime}$ etc. secundum modulos $A^\alpha$, $B^\beta$, $C^\gamma$ etc. resp. (art. 32): facile perspicietur, fore $gg\equiv aM$, $gh\equiv bM$, $hh\equiv cM$ secundum omnes modulos $A^\alpha$, $B^\beta$, $C^\gamma$ etc. adeoque etiam secundum modulum $D$ qui illorum est productum.

VI. Propter has rationes numeri tales ut $M$ vocabuntur \textit{numeri characteristici} formae $(a,b,c)$, poteruntque per V plures huiusmodi numeri nullo negotio inveniri, simulac omnes characteres particulares huius formae sunt eruti; simplicissimi autem tentando plerumque evolvuntur facillime. Manifestum est, si $M$ sit numerus characteristicus formae primitivae datae determinantis $D$, omnes numeros, ipsi $M$ secundum mod.\ $D$ congruos, fore numeros characteristicos eiusdem formae; formas in eadem classe, sive etiam in classibus diversis ex eodem genere, contentas eosdem numeros characteristicos habere, quamobrem quivis numerus
\SourceLeaf{244}
characteristicus formae datae etiam toti classi et generi tribui potest; denique $1$ semper esse numerum characteristicum formae classis et generis principalis, sive quamlibet formam e genere principali esse residuum determinantis sui.

VII. Si $(g,h)$ est valor expr. $\surd M(a,b,c)$ (mod.\ $m$), atque $g^{\prime}\equiv g$, $h^{\prime}\equiv h$ (mod.\ $m$): erit etiam $(g^{\prime},h^{\prime})$ valor eiusdem expressionis. Tales valores pro \textit{aequivalentibus} haberi possunt; contra si $(g,h)$, $(g^{\prime},h^{\prime})$ sunt valores eiusdem expr. $\surd M(a,b,c)$, neque tamen simul $g^{\prime}\equiv g$, $h^{\prime}\equiv h$ (mod.\ $m$), \textit{diversi} sunt censendi. Manifesto quoties $(g,h)$ est valor talis expressionis, etiam $(-g,-h)$ erit, facileque demonstratur, hos valores semper esse diversos nisi $m=2$. Aeque facile demonstratur, expressionem $\surd M(a,b,c)$ (mod.\ $m$) plures valores diversos quam duos tales (oppositos) habere non posse, quando $m$ sit aut numerus primus impar aut numeri primi imparis potestas aut $=4$; quando vero $m$ sit $=8$ aut altior potestas numeri $2$, quatuor omnino dari. Hinc facile deducitur per VI, si determinans $D$ formae $(a,b,c)$ sit $=\pm2^\mu A^\alpha B^\beta\ldots$, designantibus $A$, $B$ etc. numeros primos impares diversos quorum multitudo $=n$, atque $M$ numerus characteristicus illius formae: dari omnino vel $2^n$ vel $2^{n+1}$ vel $2^{n+2}$ valores diversos expr. $\surd M(a,b,c)$ (mod.\ $D$), prout $\mu$ vel $<2$ vel $=2$ vel $>2$. Ita \textit{e. g.}\ habentur sedecim valores expr. $\surd7(12,6,-17)$ (mod.\ $240$), puta $(\pm18,\mp11)$, $(\pm18,\pm29)$, $(\pm18,\mp91)$, $(\pm18,\pm109)$, $(\pm78,\pm19)$, $(\pm78,\pm59)$, $(\pm78,\mp61)$, $(\pm78,\mp101)$. Demonstrationem ampliorem quum ad sequentia non sit adeo necessaria, brevitatis gratia non apponimus.

VIII. Denique observamus, si duarum formarum aequivalentium $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ determinans sit $D$, numerus characteristicus $M$, priorque transeat in posteriorem per substitutionem $\alpha,\beta,\gamma,\delta$: ex quovis valore expr. $\surd M(a,b,c)$ ut $(g,h)$ sequi valorem expr. $\surd M(a^{\prime},b^{\prime},c^{\prime})$, puta $(\alpha g+\gamma h,\beta g+\delta h)$. Demonstrationem quisque nullo negotio eruere poterit.

\Needspace{12\baselineskip}
\begin{center}
\textit{De compositione formarum.}
\end{center}

\Needspace{8\baselineskip}
\Article{234}
Postquam haec de formis in classes genera et ordines distribuendis praemisimus, proprietatesque generales quae ex his distinctionibus statim defluunt explicavimus, ad aliud argumentum gravissimum transimus a nemine hucusque
\SourceLeaf{245}
attactum, de formarum \textit{compositione}. In cuius disquisitionis limine, ne posthac demonstrationum seriem continuam interrumpere oporteat, statim intercalamus

\textsc{Lemma.} \textit{Habentur quatuor series numerorum integrorum}
\[
\begin{gathered}a,a^{\prime},a^{\prime\prime}\ldots a^n;\qquad b,b^{\prime},b^{\prime\prime}\ldots b^n;\\c,c^{\prime},c^{\prime\prime}\ldots c^n;\qquad d,d^{\prime},d^{\prime\prime}\ldots d^n\end{gathered}
\]
\textit{ex aeque multis (puta $n+1$) terminis constantes, atque ita comparatae, ut}
\[
cd^{\prime}-dc^{\prime},\quad cd^{\prime\prime}-dc^{\prime\prime}\ \text{\textit{etc.}},\quad c^{\prime}d^{\prime\prime}-d^{\prime}c^{\prime\prime}\ \text{\textit{etc. etc.}}
\]
\textit{respective sint}
\[
=k(ab^{\prime}-ba^{\prime}),\quad k(ab^{\prime\prime}-ba^{\prime\prime})\ \text{\textit{etc.}},\quad k(a^{\prime}b^{\prime\prime}-b^{\prime}a^{\prime\prime})\ \text{\textit{etc. etc.}}
\]
\textit{sive generaliter}
\[
c^\lambda d^\mu-d^\lambda c^\mu=k(a^\lambda b^\mu-b^\lambda a^\mu)
\]
\textit{denotante $k$ numerum integrum datum; $\lambda$, $\mu$ integros quoscunque inaequales inter $0$ et $n$ incl. quorum maior $\mu$}\HistoricalNote{*)}{Considerando $a$ tamquam $a^{0}$, $b$ tamquam $b^{0}$ etc. --- Ceterum manifesto eadem aequatio valebit quoque quando $\lambda=\mu$ aut $\lambda>\mu$.}\textit{; praeterea omnes $a^\lambda b^\mu-b^\lambda a^\mu$ divisorem communem non habent. Tunc inveniri possunt quatuor numeri integri $\alpha,\beta,\gamma,\delta$ tales, ut sit}
\[
\begin{aligned}
\alpha a+\beta b&=c, &\alpha a^{\prime}+\beta b^{\prime}&=c^{\prime}, &\alpha a^{\prime\prime}+\beta b^{\prime\prime}&=c^{\prime\prime}\ \text{\textit{etc.}}\\
\gamma a+\delta b&=d, &\gamma a^{\prime}+\delta b^{\prime}&=d^{\prime}, &\gamma a^{\prime\prime}+\delta b^{\prime\prime}&=d^{\prime\prime}\ \text{\textit{etc.}}
\end{aligned}
\]
\textit{sive generaliter}
\[
\alpha a^\nu+\beta b^\nu=c^\nu,\quad\gamma a^\nu+\delta b^\nu=a^\nu
\]
\textit{quo facto erit}
\[
\alpha\delta-\beta\gamma=k
\]

Quum per hyp. numeri $ab^{\prime}-ba^{\prime}$, $ab^{\prime\prime}-ba^{\prime\prime}$ etc. $a^{\prime}b^{\prime\prime}-b^{\prime}a^{\prime\prime}$ etc. (quorum multitudo erit $=\frac12(n+1)n$) divisorem communem non habeant, inveniri poterunt totidem alii numeri integri, per quos illis resp. multiplicatis productorum summa fiat $=1$ (art. 40). Designentur hi multiplicatores per $(0,1)$, $(0,2)$ etc. $(1,2)$ etc., sive generaliter multiplicator ipsius $a^\lambda b^\mu-b^\lambda a^\mu$ per $(\lambda,\mu)$, ita ut sit
\[
\Sigma(\lambda,\mu)(a^\lambda b^\mu-b^\lambda a^\mu)=1
\]
(Per literam $\Sigma$ denotamus aggregatum omnium valorum expressionis, cui praefixa
\SourceLeaf{246}
est, qui oriuntur tribuendo ipsis $\lambda$, $\mu$ omnes valores inaequales inter $0$ et $n$, ita ut sit $\mu>\lambda$). Quo facto si statuitur
\[
\begin{aligned}
\Sigma(\lambda,\mu)(c^\lambda b^\mu-b^\lambda c^\mu)&=\alpha, &\Sigma(\lambda,\mu)(a^\lambda c^\mu-c^\lambda a^\mu)&=\beta\\
\Sigma(\lambda,\mu)(d^\lambda b^\mu-b^\lambda d^\mu)&=\gamma, &\Sigma(\lambda,\mu)(a^\lambda d^\mu-d^\lambda a^\mu)&=\delta
\end{aligned}
\]
hi $\alpha,\beta,\gamma.\delta$ proprietatibus praescriptis erunt praediti.

\textit{Dem.} I. Denotante $\nu$ numerum quemcunque integrum inter $0$ et $n$, erit
\[
\begin{aligned}
\alpha a^\nu+\beta b^\nu
&=\Sigma(\lambda,\mu)(c^\lambda b^\mu a^\nu-b^\lambda c^\mu a^\nu+a^\lambda c^\mu b^\nu-c^\lambda a^\mu b^\nu)\\
&=\frac1k\Sigma(\lambda,\mu)(c^\lambda d^\mu c^\nu-d^\lambda c^\mu c^\nu)\\
&=\frac1k c^\nu\Sigma(\lambda,\mu)(c^\lambda d^\mu-d^\lambda c^\mu)\\
&=c^\nu\Sigma(\lambda,\mu)(a^\lambda b^\mu-b^\lambda a^\mu)=c^\nu
\end{aligned}
\]
Et per calculum similem eruitur
\[
\gamma a^\nu+\delta b^\nu=d^\nu.\qquad\text{\textit{Q. E. P.}}
\]

II. Quoniam igitur
\[
c^\lambda=\alpha a^\lambda+\beta b^\lambda,\quad c^\mu=\alpha a^\mu+\beta b^\mu
\]
fit
\[
c^\lambda b^\mu-b^\lambda c^\mu=\alpha(a^\lambda b^\mu-b^\lambda a^\mu)
\]
similique modo
\[
\begin{aligned}
a^\lambda c^\mu-c^\lambda a^\mu&=\beta(a^\lambda b^\mu-b^\lambda a^\mu)\\
d^\lambda b^\mu-b^\lambda d^\mu&=\gamma(a^\lambda b^\mu-b^\lambda a^\mu)\\
a^\lambda d^\mu-d^\lambda a^\mu&=\delta(a^\lambda b^\mu-b^\lambda a^\mu)
\end{aligned}
\]
ex quibus formulis valores ipsorum $\alpha,\beta,\gamma,\delta$ multo facilius erui possunt, si modo $\lambda$, $\mu$ ita accipiuntur, ut $a^\lambda b^\mu-b^\lambda a^\mu$ non sit $=0$, quod certo fieri poterit, quia omnes $a^\lambda b^\mu-b^\lambda a^\mu$ per hyp. divisorem communem non habent, adeoque \textit{omnes} $=0$ esse nequeunt. --- Ex iisdem aequationibus deducitur, multiplicando primam per quartam, secundam per tertiam et subtrahendo,
\[
(\alpha\delta-\beta\gamma)(a^\lambda b^\mu-b^\lambda a^\mu)^2
=(a^\lambda b^\mu-b^\lambda a^\mu)(c^\lambda d^\mu-d^\lambda c^\mu)
=k(a^\lambda b^\mu-b^\lambda a^\mu)^2
\]
unde necessario
\[
\alpha\delta-\beta\gamma=k.\qquad\text{\textit{Q. E. S.}}
\]

\Needspace{8\baselineskip}
\SourceLeaf{247}
\Article{235}
Si forma
\[
AXX+2BXY+CYY\ldots F
\]
transit in productum e duabus formis
\[
axx+2bxy+cyy\ldots f,\quad\text{et}\quad a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}\ldots f^{\prime}
\]
per substitutionem talem
\[
\begin{aligned}
X&=pxx^{\prime}+p^{\prime}xy^{\prime}+p^{\prime\prime}yx^{\prime}+p^{\prime\prime\prime}yy^{\prime}\\
Y&=qxx^{\prime}+q^{\prime}xy^{\prime}+q^{\prime\prime}yx^{\prime}+q^{\prime\prime\prime}yy^{\prime}
\end{aligned}
\]
(quod brevitatis causa in sequentibus semper ita exprimemus: Si $F$ transit in $ff^{\prime}$ per substitutionem $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$\HistoricalNote{*)}{In hac igitur designatione ad ordinem tum coefficientium $p,p^{\prime}$ etc. tum formarum $f,f^{\prime}$ probe respicere oportet. Facile autem perspicietur, si ordo formarum $f,f^{\prime}$ convertatur ut prior fiat posterior coefficientes $p^{\prime},q^{\prime}$ cum his $p^{\prime\prime},q^{\prime\prime}$ commutandos esse, reliquos suo quemlibet loco manere.}), dicemus simpliciter, formam $F$ \textit{transformabilem} esse in $ff^{\prime}$; si insuper haec transformatio ita est comparata, ut sex numeri
\[
\begin{gathered}pq^{\prime}-qp^{\prime},\quad pq^{\prime\prime}-qp^{\prime\prime},\quad pq^{\prime\prime\prime}-qp^{\prime\prime\prime},\\p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime},\quad p^{\prime}q^{\prime\prime\prime}-q^{\prime}p^{\prime\prime\prime},\quad p^{\prime\prime}q^{\prime\prime\prime}-q^{\prime\prime}p^{\prime\prime\prime}\end{gathered}
\]
divisorem communem non habeant: formam $F$ e formis $f,f^{\prime}$ \textit{compositam} vocabimus.

Inchoabimus hanc disquisitionem a suppositione generalissima, formam $F$ in $ff^{\prime}$ transire per substitutionem $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ et quae inde sequantur evolvemus. Manifesto huic suppositioni ex asse aequivalebunt sequentes novem aequationes (\textit{i. e.}\ simulac hae aequationes locum habent, $F$ per substitutionem dictam transibit in $ff^{\prime}$, et vice versa):
\begin{align*}
App+2Bpq+Cqq&=aa^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[1]}\\
Ap^{\prime}p^{\prime}+2Bp^{\prime}q^{\prime}+Cq^{\prime}q^{\prime}&=ac^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[2]}\\
Ap^{\prime\prime}p^{\prime\prime}+2Bp^{\prime\prime}q^{\prime\prime}+Cq^{\prime\prime}q^{\prime\prime}&=ca^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[3]}\\
Ap^{\prime\prime\prime}p^{\prime\prime\prime}+2Bp^{\prime\prime\prime}q^{\prime\prime\prime}+Cq^{\prime\prime\prime}q^{\prime\prime\prime}&=cc^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[4]}\\
App^{\prime}+B(pq^{\prime}+qp^{\prime})+Cqq^{\prime}&=ab^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[5]}\\
App^{\prime\prime}+B(pq^{\prime\prime}+qp^{\prime\prime})+Cqq^{\prime\prime}&=ba^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[6]}\\
Ap^{\prime}p^{\prime\prime\prime}+B(p^{\prime}q^{\prime\prime\prime}+q^{\prime}p^{\prime\prime\prime})+Cq^{\prime}q^{\prime\prime\prime}&=bc^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[7]}\\
Ap^{\prime\prime}p^{\prime\prime\prime}+B(p^{\prime\prime}q^{\prime\prime\prime}+q^{\prime\prime}p^{\prime\prime\prime})+Cq^{\prime\prime}q^{\prime\prime\prime}&=cb^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[8]}\\
\begin{aligned}A(pp^{\prime\prime\prime}+p^{\prime}p^{\prime\prime})&+B(pq^{\prime\prime\prime}+qp^{\prime\prime\prime}+p^{\prime}q^{\prime\prime}+q^{\prime}p^{\prime\prime})\\&+C(qq^{\prime\prime\prime}+q^{\prime}q^{\prime\prime})\end{aligned}&=2bb^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[9]}
\end{align*}

\SourceLeaf{248}
Sint determinantes formarum $F,f,f^{\prime}$ resp. $D,d,d^{\prime}$; divisores communes maximi numerorum $A,2B,C;\ a,2b,c;\ a^{\prime},2b^{\prime},c^{\prime}$ resp. $M,m,m^{\prime}$ (quos omnes positive acceptos supponimus). Porro determinentur sex numeri integri $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{A}^{\prime},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime}$ ita ut sit
\[
\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c=m,\qquad
\mathfrak{A}^{\prime}a^{\prime}+2\mathfrak{B}^{\prime}b^{\prime}+\mathfrak{C}^{\prime}c^{\prime}=m^{\prime}
\]
Denique designentur numeri
\[
\begin{gathered}pq^{\prime}-qp^{\prime},\quad pq^{\prime\prime}-qp^{\prime\prime},\quad pq^{\prime\prime\prime}-qp^{\prime\prime\prime},\\p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime},\quad p^{\prime}q^{\prime\prime\prime}-q^{\prime}p^{\prime\prime\prime},\quad p^{\prime\prime}q^{\prime\prime\prime}-q^{\prime\prime}p^{\prime\prime\prime}\end{gathered}
\]
resp. per $P,Q,R,S,T,U$, sitque ipsorum divisor communis maximus positive acceptus $=k$. --- Iam ponendo
\begin{align*}
App^{\prime\prime\prime}+B(pq^{\prime\prime\prime}+qp^{\prime\prime\prime})+Cqq^{\prime\prime\prime}&=bb^{\prime}+\Delta\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[10]}
\end{align*}
fit ex aequ. 9
\begin{align*}
Ap^{\prime}p^{\prime\prime}+B(p^{\prime}q^{\prime\prime}+q^{\prime}p^{\prime\prime})+Cq^{\prime}q^{\prime\prime}&=bb^{\prime}-\Delta\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[11]}
\end{align*}

Ex his undecim aequationibus $1\ldots11$, sequentes novas evolvimus\HistoricalNote{*)}{Origo harum aequationum haec est: 12 ex $5.5-1.2$; 13 ex $5.9-1.7-2.6$; 14 ex $10.11-6.7$; 15 ex $5.8+5.8+10.10+11.11-1.4-2.3-6.7-6.7$; 16 ex $8.9-3.7-4.6$; 17 ex $8.8-3.4$. Deductio sex reliquarum eodem modo adornatur, si modo aequationes. $2,5,7$ cum aequationibus $3,6,8$ resp. commutantur, et reliquae $1,4,9,10,11$ eodem loco deinceps retinentur, puta 18 ex $6.6-1.3$ etc.}:
\begin{align*}
DPP&=d^{\prime}aa\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[12]}\\
DP(R-S)&=2d^{\prime}ab\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[13]}\\
DPU&=d^{\prime}ac-(\Delta\Delta-dd^{\prime})\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[14]}\\
D(R-S)^2&=4d^{\prime}bb+2(\Delta\Delta-dd^{\prime})\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[15]}\\
D(R-S)U&=2d^{\prime}bc\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[16]}\\
DUU&=d^{\prime}cc\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[17]}\\
DQQ&=da^{\prime}a^{\prime}\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[18]}\\
DQ(R+S)&=2da^{\prime}b^{\prime}\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[19]}\\
DQT&=da^{\prime}c^{\prime}-(\Delta\Delta-dd^{\prime})\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[20]}\\
D(R+S)^2&=4db^{\prime}b^{\prime}+2(\Delta\Delta-dd^{\prime})\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[21]}\\
D(R+S)T&=2db^{\prime}c^{\prime}\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[22]}\\
DTT&=dc^{\prime}c^{\prime}\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[23]}
\end{align*}

Hinc rursus deducuntur hae duae:
\SourceLeaf{249}
\[
\begin{aligned}
0&=2d^{\prime}aa(\Delta\Delta-dd^{\prime})\\
0&=(\Delta\Delta-dd^{\prime})^2-2d^{\prime}ac(\Delta\Delta-dd^{\prime})
\end{aligned}
\]
scilicet prior ex $12.15-13.13$, posterior ex $14.14-12.17$; unde facile perspicitur, necessario esse $\Delta\Delta-dd^{\prime}=0$, sive sit $a=0$, sive non sit $=0$\HistoricalNote{*)}{Haec derivatio aequationis $\Delta\Delta=dd^{\prime}$ ad institutum praesens sufficit; alioquin analysin elegantiorem sed hic nimis prolixam tradere possemus, directe deducendo ex aequationibus $1\ldots11$ hanc $0=(\Delta\Delta-dd^{\prime})^2$.}. Supponemus itaque, in aequatt. $14,15,20,21$ ad dextram deleri $\Delta\Delta-dd^{\prime}$.

Iam statuendo
\[
\begin{aligned}
\mathfrak{A}P+\mathfrak{B}(R-S)+\mathfrak{C}U&=mn^{\prime}\\
\mathfrak{A}^{\prime}Q+\mathfrak{B}^{\prime}(R+S)+\mathfrak{C}^{\prime}T&=m^{\prime}n
\end{aligned}
\]
(ubi $n,n^{\prime}$ etiam fractiones evadere posse probe notandum, etsi $mn^{\prime},m^{\prime}n$ necessario sint integri): facile ex aequatt. $12\ldots17$ deducitur
\[
Dmmn^{\prime}n^{\prime}=d^{\prime}(\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c)^2=d^{\prime}mm
\]
similiterque ex aequ. $18\ldots23$
\[
Dm^{\prime}m^{\prime}nn=d(\mathfrak{A}^{\prime}a^{\prime}+2\mathfrak{B}^{\prime}b^{\prime}+\mathfrak{C}^{\prime}c^{\prime})^2=dm^{\prime}m^{\prime}
\]

Erit igitur $d=Dnn,\ d^{\prime}=Dn^{\prime}n^{\prime}$, unde nanciscimur \textsc{conclusionem primam}: \textit{Determinantes formarum $F,f,f^{\prime}$ necessario inter se habent rationem quadratorum;} et \textsc{secundam}: \textit{$D$ semper metitur numeros $dm^{\prime}m^{\prime},d^{\prime}mm$.} Patet itaque, $D,d,d^{\prime}$ eadem signa habere, nullamque formam in productum $ff^{\prime}$ transformabilem esse posse, cuius determinans maior sit quam divisor communis maximus numerorum $dm^{\prime}m^{\prime},d^{\prime}mm$.

Multiplicentur aequationes $12,13,14$ resp. per $\mathfrak{A},\mathfrak{B},\mathfrak{C}$; similiterque per eosdem numeros aequatt. $13,15,16$, et $14,16,17$; addantur terna producta, dividaturque summa per $Dmn^{\prime}$, scripto pro $d^{\prime}$, $Dn^{\prime}n^{\prime}$. Tunc prodit
\[
P=an^{\prime},\quad R-S=2bn^{\prime},\quad U=cn^{\prime}
\]

Simili modo multiplicatis aequationibus $18,19,20$ nec non $19,21,22$ et $20,22,23$ resp. per $\mathfrak{A}^{\prime},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime}$, obtinetur
\[
Q=a^{\prime}n,\quad R+S=2b^{\prime}n,\quad T=c^{\prime}n
\]

\SourceLeaf{250}
Hinc habetur \textsc{conclusio tertia}: \textit{Numeri $a,2b,c$ proportionales sunt numeris $P,R-S,U$, positaque illorum ratione ad hos ut 1 ad $n^{\prime}$, erit $n^{\prime}$ radix quadrata ex $\frac{d^{\prime}}{D}$; similiterque numeri $a^{\prime},2b^{\prime},c^{\prime}$ ad $Q,R+S,T$ eandem rationem habent, quae si ponitur esse ut 1 ad $n$, erit $n$ radix quadrata ex $\frac{d}{D}$.}

Ceterum quantitates $n,n^{\prime}$ radices vel positivae vel negativae ex $\frac{d}{D},\frac{d^{\prime}}{D}$ esse possunt, unde distinctionem petimus, quae primo aspectu sterilis videbitur, sed cuius usus in sequentibus sufficienter apparebit. Scilicet dicemus, in transformatione formae $F$ in $ff^{\prime}$ formam $f$ accipi \textit{directe} quando $n$ est positiva, \textit{inverse} quando $n$ negativa; similiterque $f^{\prime}$ accipi directe vel inverse, prout $n^{\prime}$ positiva vel negativa. Accedente autem conditione ut $k$ sit $=1$, forma $F$ \textit{vel} ex utraque forma $f,f^{\prime}$ directe composita, \textit{vel} ex utraque inverse \textit{vel} ex $f$ directe et ex $f^{\prime}$ inverse, \textit{vel} ex $f$ inverse et ex $f^{\prime}$ directe dicetur, prout vel $n,n^{\prime}$ ambae sunt positivae, vel ambae negativae, vel prior positiva posterior negativa, vel prior negativa posterior positiva. Ceterum quisque facile intelliget, has relationes ab ordine quo formae $f,f^{\prime}$ collocantur (vid. annot. prim. ad art. praes.) non pendere.

Porro observamus, divisorem maximum communem numerorum $P,\allowbreak Q,\allowbreak R,\allowbreak S,\allowbreak T,\allowbreak U$ puta $k$ metiri numeros $mn^{\prime},m^{\prime}n$ (uti ex valoribus supra stabilitis manifestum est) adeoque quadratum $kk$ ipsos $mmn^{\prime}n^{\prime},m^{\prime}m^{\prime}nn$, atque $Dkk$ ipsos $d^{\prime}mm,dm^{\prime}m^{\prime}$. Sed et vice versa quivis divisor communis ipsorum $mn^{\prime},m^{\prime}n$ metietur ipsum $k$. Sit enim $e$ talis divisor, qui manifesto etiam numeros $an^{\prime},2bn^{\prime},cn^{\prime},a^{\prime}n,2b^{\prime}n,c^{\prime}n$ metietur, \textit{i. e.} numeros $P,R-S,U,Q,R+S,T$ et proin etiam ipsos $2R$ et $2S$. Iam si $\frac{2R}{e}$ esset numerus impar, etiam $\frac{2S}{e}$ impar esse deberet (quoniam summa et differentia sunt pares) adeoque etiam productum impar. Hoc autem productum fit $=\frac{4}{ee}(b^{\prime}b^{\prime}nn-bbn^{\prime}n^{\prime})=\frac{4}{ee}(d^{\prime}nn+a^{\prime}c^{\prime}nn-dn^{\prime}n^{\prime}-acn^{\prime}n^{\prime})=\frac{4}{ee}(a^{\prime}c^{\prime}nn-acn^{\prime}n^{\prime})$ adeoque par, quia $e$ ipsos $a^{\prime}n,c^{\prime}n,an^{\prime},cn^{\prime}$ metitur. Quare $\frac{2R}{e}$ necessario erit par, et proin $R$ nec non $S$ per $e$ divisibilis. Quoniam igitur $e$ omnes sex $P,Q,R,S,T,U$ metitur, metietur etiam ipsorum divisorem communem maximum $k$. \textit{Q. E. D.} --- Hinc concluditur, $k$ esse divisorem communem maximum numerorum $mn^{\prime},m^{\prime}n$; unde facile perspicietur, \textit{$Dkk$ fore divisorem communem maximum numerorum $dm^{\prime}m^{\prime},d^{\prime}mm$.} Quae est \textsc{conclusio quarta}. Patet itaque, quoties $F$ ex $f$ et $f^{\prime}$ composita sit, $D$ fore divisorem communem maximum, numerorum $dm^{\prime}n^{\prime},d^{\prime}mm$, et vice versa; quae proprietas etiam tamquam definitio formae compositae adoptari potuisset. Forma igitur composita e
\SourceLeaf{251}
formis $f,f^{\prime}$ determinantem maximum possibilem inter omnes formas in productum $ff^{\prime}$ transformabiles habet.

Antequam ulterius progredi possimus, ante omnia valorem ipsius $\Delta$ accuratius definire oportet, quem quidem ostendimus esse $=\surd dd^{\prime}=\surd DDnnn^{\prime}n^{\prime}$, sed cuius \textit{signum} hinc nondum determinatur. Ad hunc finem ex aequatt. fundamentalibus 1---11 eruimus $DPQ=\Delta aa^{\prime}$ (quae aequ. obtinetur ex $5.6-1.11$), adeoque $Daa^{\prime}nn^{\prime}=\Delta aa^{\prime}$, unde, nisi aliquis numerorum $a,a^{\prime}$ est $=0$, fit $\Delta=Dnn^{\prime}$. Sed prorsus simili modo ex aequatt. fundd. octo aliae deduci possunt, in quibus ad laevam $Dnn^{\prime}$ ad dextram $\Delta$ multiplicati habeantur per $2ab^{\prime},ac^{\prime},2ba^{\prime},4bb^{\prime},2bc^{\prime},ca^{\prime},2cb^{\prime},cc^{\prime}$\HistoricalNote{*)}{Analysin quam lectores facile detegere poterunt brevitatis caussa supprimere oportet.}, unde facile concluditur propterea quod neque omnes $a,2b,c$, neque omnes $a^{\prime},2b^{\prime},c^{\prime}$ possunt esse $=0$, in omnibus casibus fieri $\Delta=Dnn^{\prime}$, adeoque $\Delta$ idem signum habere ut $D,d,d^{\prime}$ vel oppositum, prout $n,n^{\prime}$ eadem signa habeant vel diversa.

Porro observamus, numeros $aa^{\prime},2ab^{\prime},ac^{\prime},2ba^{\prime},4bb^{\prime},2bc^{\prime},ca^{\prime},2cb^{\prime},cc^{\prime},2bb^{\prime}+2\Delta,2bb^{\prime}-2\Delta$ omnes per $mm^{\prime}$ divisibiles esse. De novem prioribus hoc per se manifestum est, de duobus reliquis autem simili modo demonstrari potest ut antea ostendimus $R$ et $S$ per $e$ divisibiles esse. Scilicet patet, $4bb^{\prime}+4\Delta$ et $4bb^{\prime}-4\Delta$ per $mm^{\prime}$ divisibiles esse (quoniam $4\Delta=\surd16dd^{\prime}$ atque $4d$ per $mm$, $4d^{\prime}$ per $m^{\prime}m^{\prime}$ divisibilis, adeoque $16dd^{\prime}$ per $mmm^{\prime}m^{\prime}$ et $4\Delta$ per $mm^{\prime}$) et differentiam quotientium parem; productum ex quotientibus facile demonstratur esse par, unde uterque quotiens par, et $2bb^{\prime}+2\Delta,2bb^{\prime}-2\Delta$ per $mm^{\prime}$ divisibiles.

Iam ex undecim aequationibus fundamentalibus facile deducuntur sex sequentes:
\[
\begin{aligned}
APP&=aa^{\prime}q^{\prime}q^{\prime}-2ab^{\prime}qq^{\prime}+ac^{\prime}qq\\
AQQ&=aa^{\prime}q^{\prime\prime}q^{\prime\prime}-2ba^{\prime}qq^{\prime\prime}+ca^{\prime}qq\\
ARR&=aa^{\prime}q^{\prime\prime\prime}q^{\prime\prime\prime}-2(bb^{\prime}+\Delta)qq^{\prime\prime\prime}+cc^{\prime}qq\\
ASS&=ac^{\prime}q^{\prime\prime}q^{\prime\prime}-2(bb^{\prime}-\Delta)q^{\prime}q^{\prime\prime}+ca^{\prime}q^{\prime}q^{\prime}\\
ATT&=ac^{\prime}q^{\prime\prime\prime}q^{\prime\prime\prime}-2bc^{\prime}q^{\prime}q^{\prime\prime\prime}+cc^{\prime}q^{\prime}q^{\prime}\\
AUU&=ca^{\prime}q^{\prime\prime\prime}q^{\prime\prime\prime}-2cb^{\prime}q^{\prime\prime}q^{\prime\prime\prime}+cc^{\prime}q^{\prime\prime}q^{\prime\prime}
\end{aligned}
\]

Hinc sequitur, omnes $APP,AQQ$ etc. divisibiles esse per $mm^{\prime}$, unde facile derivatur, quoniam $kk$ divisor communis maximus numerorum $PP,QQ,$

%% ---- begin sections/source/physical252_261.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{252}
$RR$ etc., etiam $Akk$ per $mm^{\prime}$ divisibilem esse. Substitutis autem pro $a,2b,c$, $a^{\prime},2b^{\prime},c^{\prime}$ valoribus suis $\frac{P}{n^{\prime}}$ etc. sive $\frac{1}{n^{\prime}}(pq^{\prime}-qp^{\prime})$ etc., transibunt in sex alias aequationes, in quibus ad dextram habebuntur producta ex quantitate $\frac{1}{nn^{\prime}}(q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime})$ in $PP,QQ,RR$ etc. Calculum facillimum lectoribus relinquimus. Hinc sequitur (quoniam omnes $PP,QQ$ etc. esse $=0$ nequeunt) $Ann^{\prime}=q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime}$.

Simili modo ex aequationibus fundamentalibus derivantur sex aliae aequationes, a praecedentibus in eo tantummodo discrepantes, quod pro $A$ ubique habetur $C$ et pro $q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ resp. $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$, quas ipsas brevitatis caussa non adscribimus. Hinc eodem modo sequitur, $Ckk$ per $mm^{\prime}$ divisibilem esse atque $Cnn^{\prime}=p^{\prime}p^{\prime\prime}-pp^{\prime\prime\prime}$.

Denique ex eodem fonte petuntur sex aequationes hae:
\[
\begin{aligned}
BPP&=-aa^{\prime}p^{\prime}q^{\prime}+ab^{\prime}(pq^{\prime}+qp^{\prime})-ac^{\prime}pq\\
BQQ&=-aa^{\prime}p^{\prime\prime}q^{\prime\prime}+ba^{\prime}(pq^{\prime\prime}+qp^{\prime\prime})-ca^{\prime}pq\\
BRR&=-aa^{\prime}p^{\prime\prime\prime}q^{\prime\prime\prime}+(bb^{\prime}+\Delta)(pq^{\prime\prime\prime}+qp^{\prime\prime\prime})-cc^{\prime}pq\\
BSS&=-ac^{\prime}p^{\prime\prime}q^{\prime\prime}+(bb^{\prime}-\Delta)(p^{\prime}q^{\prime\prime}+q^{\prime}p^{\prime\prime})-ca^{\prime}p^{\prime}q^{\prime}\\
BTT&=-ac^{\prime}p^{\prime\prime\prime}q^{\prime\prime\prime}+bc^{\prime}(p^{\prime}q^{\prime\prime\prime}+q^{\prime}p^{\prime\prime\prime})-cc^{\prime}p^{\prime}q^{\prime}\\
BUU&=-ca^{\prime}p^{\prime\prime\prime}q^{\prime\prime\prime}+cb^{\prime}(p^{\prime\prime}q^{\prime\prime\prime}+q^{\prime\prime}p^{\prime\prime\prime})-cc^{\prime}p^{\prime\prime}q^{\prime\prime}
\end{aligned}
\]
unde perinde ut ante concluditur, $2Bkk$ divisibilem esse per $mm^{\prime}$ atque $2Bnn^{\prime}=pq^{\prime\prime\prime}+qp^{\prime\prime\prime}-p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime}$.

Quoniam itaque $Akk,2Bkk,Ckk$ per $mm^{\prime}$ sunt divisibiles, facile perspicietur, etiam $Mkk$ per $mm^{\prime}$ divisibilem esse debere. Ex aequationibus fundamentalibus autem colligitur, $M$ metiri ipsos $aa^{\prime},\allowbreak 2ab^{\prime},\allowbreak ac^{\prime},\allowbreak 2ba^{\prime},\allowbreak 4bb^{\prime},\allowbreak 2bc^{\prime},\allowbreak ca^{\prime},\allowbreak 2cb^{\prime},\allowbreak cc^{\prime}$, adeoque etiam ipsos $am^{\prime},2bm^{\prime},cm^{\prime}$ (qui sunt divisores comm. max. trium primorum mediorum et ultimorum resp.); denique etiam ipsum $mm^{\prime}$ qui est horum div. comm. max. Hinc patet, in eo casu ubi forma $F$ ex formis $f,f^{\prime}$ composita est sive $k=1$, necessario esse $M=mm^{\prime}$. Quae est \textsc{conclusio quinta}.

Si div. comm. max. numerorum $A,B,C$ est $\mathfrak{M}$, hic erit vel $=M$ (quando forma $F$ est proprie primitiva vel ex proprie primitiva derivata) vel $=\frac{1}{2}M$ (quando $F$ est forma improprie primitiva vel ex improprie prim. derivata); similiter designando divisores comm. max. numerorum $a,b,c;\ a^{\prime},b^{\prime},c^{\prime}$ resp. per $\mathfrak{m},\mathfrak{m}^{\prime}$ erit $\mathfrak{m}$ vel $=m$ vel $\frac{1}{2}m$, et $\mathfrak{m}^{\prime}$ vel $=m^{\prime}$ vel $=\frac{1}{2}m^{\prime}$. Iam patet, $\mathfrak{m}\mathfrak{m}$ metiri ipsum $d^{\prime}$, $\mathfrak{m}^{\prime}\mathfrak{m}^{\prime}$ ipsum $d^{\prime}$, adeoque $\mathfrak{m}\mathfrak{m}\mathfrak{m}^{\prime}\mathfrak{m}^{\prime}$ ipsum $dd^{\prime}$ sive $\Delta\Delta$, et $\mathfrak{m}\mathfrak{m}^{\prime}$ ipsum $\Delta$.
\SourceLeaf{253}
Hinc ex sex ultimis aequationibus pro $BPP$ etc. sequitur, $\mathfrak{m}\mathfrak{m}^{\prime}$ metiri ipsum $Bkk$, adeoque (quum etiam ipsos $Akk,Ckk$ metiatur) etiam ipsum $\mathfrak{M}kk$. Quoties igitur $F$ ex $f,f^{\prime}$ composita est, metietur $\mathfrak{m}\mathfrak{m}^{\prime}$ ipsum $\mathfrak{M}$. Quando itaque in hoc casu utraque $f,f^{\prime}$ est proprie primitiva vel ex proprie primitiva derivata sive $\mathfrak{m}\mathfrak{m}^{\prime}=mm^{\prime}=M$, erit $\mathfrak{M}=M$, sive $F$ similis forma. Quando vero, in eadem suppositione, aut utraque $f,f^{\prime}$ aut alterutra saltem est improprie primitiva vel ex improprie primitiva derivata, \textit{e. g.} forma $f$; ex aequationibus fundamentalibus sequitur, $aa^{\prime},2ab^{\prime},ac^{\prime},ba^{\prime},2bb^{\prime},bc^{\prime},ca^{\prime},2cb^{\prime},cc^{\prime}$ per $\mathfrak{M}$ divisibiles esse adeoque etiam $am^{\prime},bm^{\prime},cm^{\prime}$ et hinc quoque $\mathfrak{m}m^{\prime}=\frac{1}{2}mm^{\prime}=\frac{1}{2}M$; unde necessario in hoc casu erit $\mathfrak{M}=\frac{1}{2}M$, sive etiam forma $F$ vel impr. prim. vel ex impr. prim. derivata. Quae efficiunt \textsc{conclusionem sextam}.

Tandem observamus, si novem aequationes
\[
\begin{gathered}
an^{\prime}=P,\quad 2bn^{\prime}=R-S,\quad cn^{\prime}=U\\
a^{\prime}n=Q,\quad 2b^{\prime}n=R+S,\quad c^{\prime}n=T\\
\begin{gathered}Ann^{\prime}=q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime},\\2Bnn^{\prime}=pq^{\prime\prime\prime}+qp^{\prime\prime\prime}-p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime},\\Cnn^{\prime}=p^{\prime}p^{\prime\prime}-pp^{\prime\prime\prime}\end{gathered}
\end{gathered}
\]
(quas, quoniam in sequentibus saepius ad ipsas revenire oportebit, per $\Omega$ designabimus) locum habere \textit{supponantur}, spectatis adeo ipsis $n,n^{\prime}$ tamquam incognitis. quarum tamen neutra $=0$: per substitutionem facile confirmari, etiam aequationes fundamentales $1\ldots9$ necessario veras esse sive formam $(A,B,C)$ per substitutionem $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ in productum e formis $(a,b,c)(a^{\prime},b^{\prime},c^{\prime})$ transire; praetereaque esse
\[
bb-ac=nn(BB-AC),\quad b^{\prime}b^{\prime}-a^{\prime}c^{\prime}=n^{\prime}n^{\prime}(BB-AC)
\]
Calculum quem hic apponere nimis prolixum foret lectorum industriae committimus.

\Needspace{8\baselineskip}
\Article{236}
\textsc{Problema.} \textit{Propositis duabus formis quarum determinantes aut aequales sunt aut saltem rationem quadratorum inter se habent: invenire formam ex illis compositam.}

\textit{Sol.} Sint formae componendae $(a,b,c)\ldots f$, $(a^{\prime},b^{\prime},c^{\prime})\ldots f^{\prime}$; harum determinantes $d,d^{\prime}$; divisores communes maximi numerorum $a,2b,c;\ a^{\prime},2b^{\prime},c^{\prime}$ resp. $m,m^{\prime}$; divisor comm. maximus numerorum $dm^{\prime}m^{\prime},d^{\prime}mm$ eodem signo ut $d,d^{\prime}$
\SourceLeaf{254}
affectus $D$. Tunc $\frac{dm^{\prime}m^{\prime}}{D},\frac{d^{\prime}mm}{D}$ erunt numeri positivi inter se primi ipsorumque productum, quadratum; quare ipsi erunt quadrata (art. 21). Hinc $\sqrt{\frac{d}{D}},\sqrt{\frac{d^{\prime}}{D}}$ erunt quantitates rationales quas ponemus $=n,n^{\prime}$, et quidem accipiemus pro $n$ valorem positivum vel negativum, prout forma $f$ in compositionem vel directe vel inverse ingredi debet, similiterque signum ipsius $n^{\prime}$ ex ratione qua $f^{\prime}$ in compositionem ingredi debet, determinabimus. Erunt itaque $mn^{\prime},m^{\prime}n$ numeri integri inter se primi; $n$ et $n^{\prime}$ autem etiam fractiones esse possunt. His ita factis, observamus, $an^{\prime},cn^{\prime},a^{\prime}n,c^{\prime}n,bn^{\prime}+b^{\prime}n,bn^{\prime}-b^{\prime}n$ esse integros, quod de quatuor prioribus per se manifestum est (quum $an^{\prime}=\frac{a}{m}mn^{\prime}$ etc.); de duobus reliquis eodem modo probatur ut in art. praec. demonstratum fuit, $R$ et $S$ per $e$ divisibiles esse.

Iam accipiantur quatuor numeri integri $\mathfrak{Q},\mathfrak{Q}^{\prime},\mathfrak{Q}^{\prime\prime},\mathfrak{Q}^{\prime\prime\prime}$ ad libitum, ea sola conditione, ut quatuor quantitates in aequatione sequente (I) ad laevam positae non omnes simul $=0$ fiant, ponaturque
\[
\begin{aligned}
\mathfrak{Q}^{\prime}an^{\prime}+\mathfrak{Q}^{\prime\prime}a^{\prime}n+\mathfrak{Q}^{\prime\prime\prime}(bn^{\prime}+b^{\prime}n)&=\mu q\qquad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\qquad\text{(I)}\\
-\mathfrak{Q}an^{\prime}+\mathfrak{Q}^{\prime\prime\prime}c^{\prime}n-\mathfrak{Q}^{\prime\prime}(bn^{\prime}-b^{\prime}n)&=\mu q^{\prime}\\
\mathfrak{Q}^{\prime\prime\prime}cn^{\prime}-\mathfrak{Q}a^{\prime}n+\mathfrak{Q}^{\prime}(bn^{\prime}-b^{\prime}n)&=\mu q^{\prime\prime}\\
-\mathfrak{Q}^{\prime\prime}cn^{\prime}-\mathfrak{Q}^{\prime}c^{\prime}n-\mathfrak{Q}(bn^{\prime}+b^{\prime}n)&=\mu q^{\prime\prime\prime}
\end{aligned}
\]
ita ut $q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ fiant integri divisorem communem non habentes, quod obtinetur accipiendo pro $\mu$ divisorem communem maximum quatuor numerorum, qui in his aequationibus sunt ad laevam. Tunc igitur per art. 40 inveniri poterunt quatuor numeri integri $\mathfrak{P},\mathfrak{P}^{\prime},\mathfrak{P}^{\prime\prime},\mathfrak{P}^{\prime\prime\prime}$ tales ut fiat
\[
\mathfrak{P}q+\mathfrak{P}^{\prime}q^{\prime}+\mathfrak{P}^{\prime\prime}q^{\prime\prime}+\mathfrak{P}^{\prime\prime\prime}q^{\prime\prime\prime}=1
\]
Quo facto determinentur numeri $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$ per aequationes sequentes:
\[
\begin{aligned}
\mathfrak{P}^{\prime}an^{\prime}+\mathfrak{P}^{\prime\prime}a^{\prime}n+\mathfrak{P}^{\prime\prime\prime}(bn^{\prime}+b^{\prime}n)&=p\qquad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\qquad\text{(II)}\\
-\mathfrak{P}an^{\prime}+\mathfrak{P}^{\prime\prime\prime}c^{\prime}n-\mathfrak{P}^{\prime\prime}(bn^{\prime}-b^{\prime}n)&=p^{\prime}\\
\mathfrak{P}^{\prime\prime\prime}cn^{\prime}-\mathfrak{P}a^{\prime}n+\mathfrak{P}^{\prime}(bn^{\prime}-b^{\prime}n)&=p^{\prime\prime}\\
-\mathfrak{P}^{\prime\prime}cn^{\prime}-\mathfrak{P}^{\prime}c^{\prime}n-\mathfrak{P}(bn^{\prime}+b^{\prime}n)&=p^{\prime\prime\prime}
\end{aligned}
\]
Tandem ponatur
\[
\begin{gathered}q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime}=Ann^{\prime},\\pq^{\prime\prime\prime}+qp^{\prime\prime\prime}-p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime}=2Bnn^{\prime},\\p^{\prime}p^{\prime\prime}-pp^{\prime\prime\prime}=Cnn^{\prime}\end{gathered}
\]
\SourceLeaf{255}
Tunc $A,B,C$ erunt numeri integri formaque $(A,B,C)\ldots F$ ex formis $f,f^{\prime}$ composita.

\textit{Dem.} I. Ex aequatt. I nullo negotio confirmantur sequentes quatuor aequationes:
\[
\begin{aligned}
0&=q^{\prime}cn^{\prime}-q^{\prime\prime}c^{\prime}n-q^{\prime\prime\prime}(bn^{\prime}-b^{\prime}n)\qquad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\qquad\text{(III)}\\
0&=qcn^{\prime}+q^{\prime\prime\prime}a^{\prime}n-q^{\prime\prime}(bn^{\prime}+b^{\prime}n)\\
0&=q^{\prime\prime\prime}an^{\prime}+qc^{\prime}n-q^{\prime}(bn^{\prime}+b^{\prime}n)\\
0&=q^{\prime\prime}an^{\prime}-q^{\prime}a^{\prime}n-q(bn^{\prime}-b^{\prime}n)
\end{aligned}
\]

II. Iam ponamus, numeros integros $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{A}^{\prime},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime},\mathfrak{N},\mathfrak{N}^{\prime}$ ita determinatos esse ut fiat
\[
\begin{aligned}
\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c&=m\\
\mathfrak{A}^{\prime}a^{\prime}+2\mathfrak{B}^{\prime}b^{\prime}+\mathfrak{C}^{\prime}c^{\prime}&=m^{\prime}\\
\mathfrak{N}m^{\prime}n+\mathfrak{N}^{\prime}mn^{\prime}&=1
\end{aligned}
\]
Tunc erit
\[
\begin{aligned}\mathfrak{A}a\mathfrak{N}^{\prime}n^{\prime}&+2\mathfrak{B}b\mathfrak{N}^{\prime}n^{\prime}+\mathfrak{C}c\mathfrak{N}^{\prime}n^{\prime}\\&+\mathfrak{A}^{\prime}a^{\prime}\mathfrak{N}n+2\mathfrak{B}^{\prime}b^{\prime}\mathfrak{N}n+\mathfrak{C}^{\prime}c^{\prime}\mathfrak{N}n=1\end{aligned}
\]
Hinc atque ex aequatt. (III) facile confirmatur, si statuatur
\[
\begin{aligned}
-q^{\prime}\mathfrak{A}\mathfrak{N}^{\prime}-q^{\prime\prime}\mathfrak{A}^{\prime}\mathfrak{N}-q^{\prime\prime\prime}(\mathfrak{B}\mathfrak{N}^{\prime}+\mathfrak{B}^{\prime}\mathfrak{N})&=\mathfrak{q}\\
q\mathfrak{A}\mathfrak{N}^{\prime}-q^{\prime\prime\prime}\mathfrak{C}^{\prime}\mathfrak{N}+q^{\prime\prime}(\mathfrak{B}\mathfrak{N}^{\prime}-\mathfrak{B}^{\prime}\mathfrak{N})&=\mathfrak{q}^{\prime}\\
-q^{\prime\prime\prime}\mathfrak{C}\mathfrak{N}^{\prime}+q\mathfrak{A}^{\prime}\mathfrak{N}-q^{\prime}(\mathfrak{B}\mathfrak{N}^{\prime}-\mathfrak{B}^{\prime}\mathfrak{N})&=\mathfrak{q}^{\prime\prime}\\
q^{\prime\prime}\mathfrak{C}\mathfrak{N}^{\prime}+q^{\prime}\mathfrak{C}^{\prime}\mathfrak{N}+q(\mathfrak{B}\mathfrak{N}^{\prime}+\mathfrak{B}^{\prime}\mathfrak{N})&=\mathfrak{q}^{\prime\prime\prime}
\end{aligned}
\]
fore
\[
\begin{aligned}
\mathfrak{q}^{\prime}an^{\prime}+\mathfrak{q}^{\prime\prime}a^{\prime}n+\mathfrak{q}^{\prime\prime\prime}(bn^{\prime}+b^{\prime}n)&=q\qquad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\qquad\text{(IV)}\\
-\mathfrak{q}an^{\prime}+\mathfrak{q}^{\prime\prime\prime}c^{\prime}n-\mathfrak{q}^{\prime\prime}(bn^{\prime}-b^{\prime}n)&=q^{\prime}\\
\mathfrak{q}^{\prime\prime\prime}cn^{\prime}-\mathfrak{q}a^{\prime}n+\mathfrak{q}^{\prime}(bn^{\prime}-b^{\prime}n)&=q^{\prime\prime}\\
-\mathfrak{q}^{\prime\prime}cn^{\prime}-\mathfrak{q}^{\prime}c^{\prime}n-\mathfrak{q}(bn^{\prime}+b^{\prime}n)&=q^{\prime\prime\prime}
\end{aligned}
\]

Quoties $\mu=1$, hae aequationes non sunt necessariae, sed ipsarum loco aequationes (I), quibus omnino analogae sunt, retineri possunt. Quodsi nunc ex aequatt. II, IV valores ipsorum $Ann^{\prime},2Bnn^{\prime},Cnn^{\prime}$ (\textit{i. e.} numerorum $q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime}$ etc.) evolvuntur, et quae mutuo se destruunt delentur: invenietur, singulorum
\SourceLeaf{256}
partes esse vel producta ex integris in $nn^{\prime}$, vel ex integris in $dn^{\prime}n^{\prime}$ vel ex integris in $d^{\prime}nn$, insuperque omnes partes constituentes ipsius $2Bnn^{\prime}$ implicare factorem 2. Hinc concluditur (quoniam $dn^{\prime}n^{\prime}=d^{\prime}nn$, et proin $\frac{dn^{\prime}n^{\prime}}{nn^{\prime}}=\frac{d^{\prime}nn}{nn^{\prime}}=\sqrt{dd^{\prime}}$ sunt integri), $A,B,C$ esse numeros integros. \textit{Q. E. P.}

III. Substituendo ex aequatt. (II) valores ipsorum $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$, facile comprobatur adiumento aequatt. (III) et huius
\[
\mathfrak{P}q+\mathfrak{P}^{\prime}q^{\prime}+\mathfrak{P}^{\prime\prime}q^{\prime\prime}+\mathfrak{P}^{\prime\prime\prime}q^{\prime\prime\prime}=1
\]
esse
\[
\begin{aligned}
pq^{\prime}-qp^{\prime}&=an^{\prime},\\ pq^{\prime\prime\prime}-qp^{\prime\prime\prime}-p^{\prime}q^{\prime\prime}+q^{\prime}p^{\prime\prime}&=2bn^{\prime},\\p^{\prime\prime}q^{\prime\prime\prime}-q^{\prime\prime}p^{\prime\prime\prime}&=cn^{\prime}\\
pq^{\prime\prime}-qp^{\prime\prime}&=a^{\prime}n,\\ pq^{\prime\prime\prime}-qp^{\prime\prime\prime}+p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime}&=2b^{\prime}n,\\p^{\prime}q^{\prime\prime\prime}-q^{\prime}p^{\prime\prime\prime}&=c^{\prime}n
\end{aligned}
\]
quae aequationes identicae sunt cum sex prioribus ($\Omega$) art. praec.; tres reliquae autem iam per hyp. locum habent. Quare (\textit{ibid. sub fin.}) forma $F$ transibit in $ff^{\prime}$ per substitutionem $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime}\,q^{\prime\prime\prime}$; ipsiusque determinans erit $=D$, sive aequalis divis. comm. max. numerorum $dm^{\prime}m^{\prime},d^{\prime}mm$, quamobrem per concl. quartam art. praec. $F$ ex $f,f^{\prime}$ composita erit. \textit{Q. E. S.} Denique facile perspicietur, $F$ ex $f,f^{\prime}$ \textit{ita} compositam esse ut praescriptum sit, quum signa quantitatum $n,n^{\prime}$ iam ab initio rite sint determinata.

\Needspace{8\baselineskip}
\Article{237}
\textsc{Theorema.} \textit{Si forma $F$ in productum e duabus formis $f,f^{\prime}$ est transformabilis, atque forma $f^{\prime}$ formam $f^{\prime\prime}$ implicat: $F$ etiam in productum e formis $f,f^{\prime\prime}$ transformabilis erit.}

\textit{Dem.} Retineantur pro formis $F,f,f^{\prime}$ omnia signa art. 235; forma $f^{\prime\prime}$ sit $=(a^{\prime\prime},b^{\prime\prime},c^{\prime\prime})$, transeatque $f^{\prime}$ in $f^{\prime\prime}$ per substitutionem $\alpha.\ \beta,\gamma,\delta$. Tunc nullo negotio perspicietur, $F$ transire in $ff^{\prime\prime}$ per substitutionem
\[
\begin{array}{llll}
\alpha p+\gamma p^{\prime},&\beta p+\delta p^{\prime},&\alpha p^{\prime\prime}+\gamma p^{\prime\prime\prime},&\beta p^{\prime\prime}+\delta p^{\prime\prime\prime}\\
\alpha q+\gamma q^{\prime},&\beta q+\delta q^{\prime},&\alpha q^{\prime\prime}+\gamma q^{\prime\prime\prime},&\beta q^{\prime\prime}+\delta q^{\prime\prime\prime}
\end{array}
\qquad\text{\textit{Q. E. D.}}
\]

Positis brevitatis caussa coefficientibus
\[
\begin{gathered}\alpha p+\gamma p^{\prime},\quad\beta p+\delta p^{\prime}\ \text{etc.}\\=\mathfrak{P},\mathfrak{P}^{\prime},\mathfrak{P}^{\prime\prime},\mathfrak{P}^{\prime\prime\prime};\quad\mathfrak{Q},\mathfrak{Q}^{\prime},\mathfrak{Q}^{\prime\prime},\mathfrak{Q}^{\prime\prime\prime}\end{gathered}
\]
\SourceLeaf{257}
numeroque $\alpha\delta-\beta\gamma=e$: ex aequatt. $\Omega$ art. 235 facile confirmatur, esse
\[
\begin{aligned}
\mathfrak{P}\mathfrak{Q}^{\prime}-\mathfrak{Q}\mathfrak{P}^{\prime}&=an^{\prime}e\\
\mathfrak{P}\mathfrak{Q}^{\prime\prime\prime}-\mathfrak{Q}\mathfrak{P}^{\prime\prime\prime}-\mathfrak{P}^{\prime}\mathfrak{Q}^{\prime\prime}+\mathfrak{Q}^{\prime}\mathfrak{P}^{\prime\prime}&=2bn^{\prime}e\\
\mathfrak{P}^{\prime\prime}\mathfrak{Q}^{\prime\prime\prime}-\mathfrak{Q}^{\prime\prime}\mathfrak{P}^{\prime\prime\prime}&=cn^{\prime}e\\
\mathfrak{P}\mathfrak{Q}^{\prime\prime}-\mathfrak{Q}\mathfrak{P}^{\prime\prime}&=\alpha\alpha a^{\prime}n+2\alpha\gamma b^{\prime}n+\gamma\gamma c^{\prime}n=a^{\prime\prime}n\\
\mathfrak{P}\mathfrak{Q}^{\prime\prime\prime}-\mathfrak{Q}\mathfrak{P}^{\prime\prime\prime}+\mathfrak{P}^{\prime}\mathfrak{Q}^{\prime\prime}-\mathfrak{Q}^{\prime}\mathfrak{P}^{\prime\prime}&=2b^{\prime\prime}n\\
\mathfrak{P}^{\prime}\mathfrak{Q}^{\prime\prime\prime}-\mathfrak{Q}^{\prime}\mathfrak{P}^{\prime\prime\prime}&=c^{\prime\prime}n\\
\mathfrak{Q}^{\prime}\mathfrak{Q}^{\prime\prime}-\mathfrak{Q}\mathfrak{Q}^{\prime\prime\prime}&=Ann^{\prime}e\\
\mathfrak{P}\mathfrak{Q}^{\prime\prime\prime}+\mathfrak{Q}\mathfrak{P}^{\prime\prime\prime}-\mathfrak{P}^{\prime}\mathfrak{Q}^{\prime\prime}-\mathfrak{Q}^{\prime}\mathfrak{P}^{\prime\prime}&=2Bnn^{\prime}e\\
\mathfrak{P}^{\prime}\mathfrak{P}^{\prime\prime}-\mathfrak{P}\mathfrak{P}^{\prime\prime\prime}&=Cnn^{\prime}e
\end{aligned}
\]
Iam designato determinante formae $f^{\prime\prime}$ per $d^{\prime\prime}$, erit $e$ radix quadrata ex $\frac{d^{\prime\prime}}{d^{\prime}}$, et quidem positiva vel negativa, prout forma $f^{\prime}$ formam $f^{\prime\prime}$ vel proprie vel improprie implicat. Quare $n^{\prime}e$ erit radix quadrata ex $\frac{d^{\prime\prime}}{D}$; unde patet, novem aequationes praecedentes aequationibus $\Omega$ art. 235 prorsus analogas esse, formamque $f$ in transformatione formae $F$ in $ff^{\prime\prime}$ eodem modo accipi, ut in transformatione formae $F$ in $ff^{\prime}$; formam $f^{\prime\prime}$ vero in illa vel eodem modo ut $f^{\prime}$ in hac, vel opposito, prout $f^{\prime}$ ipsam $f^{\prime\prime}$ proprie implicet vel improprie.

\Needspace{8\baselineskip}
\Article{238}
\textsc{Theorema.} \textit{Si forma $F$ sub forma $F^{\prime}$ est contenta atque in productum e formis $f,f^{\prime}$ transformabilis: etiam forma $F^{\prime}$ in idem productum transformabilis erit.}

\textit{Dem.} Retentis pro formis $F,f,f^{\prime}$ iisdem signis ut supra et supponendo formam $F^{\prime}$ transire in $F$ per substitutionem $\alpha,\beta,\gamma,\delta$, facile perspicietur, $F^{\prime}$ per substitutionem
\[
\begin{array}{llll}
\alpha p+\beta q,&\alpha p^{\prime}+\beta q^{\prime},&\alpha p^{\prime\prime}+\beta q^{\prime\prime},&\alpha p^{\prime\prime\prime}+\beta q^{\prime\prime\prime}\\
\gamma p+\delta q,&\gamma p^{\prime}+\delta q^{\prime},&\gamma p^{\prime\prime}+\delta q^{\prime\prime},&\gamma p^{\prime\prime\prime}+\delta q^{\prime\prime\prime}
\end{array}
\]
idem fieri quod $F$ per substitutionem $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$, adeoque $F^{\prime}$ per substitutionem illam transire in $ff^{\prime}$. \textit{Q. E. D.}

Praeterea per similem calculum ut in art. praec. facile confirmatur, $F^{\prime}$ eodem modo in $ff^{\prime}$ transformabilem fore ut $F$, quando $F^{\prime}$ ipsam $F$ proprie implicet; quando vero $F$ improprie sub $F^{\prime}$ contenta sit, transformationes formae $F$ in $ff^{\prime}$ et formae $F^{\prime}$ in $ff^{\prime}$ oppositas fore respectu utriusque formae $f,f^{\prime}$, scilicet
\SourceLeaf{258}
quae ex his formis in alteram transformationem directe ingrediatur, in altera accipi inverse.

Ex combinatione theorematis praesentis cum theor. art. praec. obtinemus sequens generalius: \textit{Si forma $F$ in productum $ff^{\prime}$ est transformabilis, atque formae $f,f^{\prime}$ resp. implicant formas $g,g^{\prime}$, forma $F$ vero sub forma $G$ contenta est: $G$ in productum $gg^{\prime}$ transformabilis erit.} Nam per theor. art. praes. $G$ transformabilis erit in $ff^{\prime}$, hinc per theor. art. praec. in $fg^{\prime}$ et per idem theor. etiam in $gg^{\prime}$. Porro patet, si omnes tres formae $f,f^{\prime},G$ formas $g,g^{\prime},F$ proprie implicent, $G$ eodem modo in $gg^{\prime}$ transformabilem fore respectu formarum $g,g^{\prime}$, ut $F$ in $ff^{\prime}$ respectu formarum $f,f^{\prime}$; idem evenire, si illae tres implicationes omnes sint impropriae; denique aeque facile determinari poterit, \textit{quomodo} $G$ in $gg^{\prime}$ transformabilis sit, si ex illis implicationibus aliqua duabus reliquis sit dissimilis.

Si formae $F,f,f^{\prime}$ formis $G,g,g^{\prime}$ resp. sunt aequivalentes, hae eosdem determinantes habebunt ut illae, et quod pro formis $f,f^{\prime}$ sunt numeri $m,m^{\prime}$, idem erunt pro formis $g,g^{\prime}$ (art. 161). Hinc nullo negotio per conclus. quartam art. 235 deducitur, in hocce casu $G$ ex $g,g^{\prime}$ \textit{compositam} fore, si $F$ ex $f,f^{\prime}$ composita sit, et quidem formam $g$ in compositionem illam eodem modo ingredi, ut $f$ in hac, quando $F$ ipsi $G$ eodem modo aequivaleat, ut $f$ ipsi $g$, et contra; similiterque $g^{\prime}$ in compositione priori vel eodem modo vel opposito accipiendam ut $f^{\prime}$ in posteriori, prout aequivalentia formarum $f^{\prime},g^{\prime}$ aequivalentiae formarum $F,G$ similis sit vel dissimilis.

\Needspace{8\baselineskip}
\Article{239}
\textsc{Theorema.} \textit{Si forma $F$ ex formis $f,f^{\prime}$ composita est: quaevis alia forma in productum $ff^{\prime}$ eodem modo transformabilis ut $F$, ipsam $F$ proprie implicabit.}

\textit{Dem.} Retentis pro $F,f,f^{\prime}$ omnibus signis art. 235, aequationes $\Omega$ etiam hic locum habebunt. Ponamus formam $F^{\prime}=(A^{\prime},B^{\prime},C^{\prime})$, cuius determinans $=D^{\prime}$, transire in productum $ff^{\prime}$ per substitutionem $\mathfrak{p},\mathfrak{p}^{\prime},\mathfrak{p}^{\prime\prime},\mathfrak{p}^{\prime\prime\prime};\ \mathfrak{q},\mathfrak{q}^{\prime},\mathfrak{q}^{\prime\prime},\mathfrak{q}^{\prime\prime\prime}$ designemusque numeros
\[
\begin{gathered}\mathfrak{p}\mathfrak{q}^{\prime}-\mathfrak{q}\mathfrak{p}^{\prime},\quad
\mathfrak{p}\mathfrak{q}^{\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime},\quad
\mathfrak{p}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime\prime}.\\
\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime}-\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime},\quad
\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime\prime},\quad
\mathfrak{p}^{\prime\prime}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}^{\prime\prime}\mathfrak{p}^{\prime\prime\prime}\end{gathered}
\]
resp. per
\[
P^{\prime},Q^{\prime},R^{\prime},S^{\prime},T^{\prime},U^{\prime}
\]
\SourceLeaf{259}
Tunc habebuntur novem aequationes ipsis $\Omega$ omnino similes puta
\[
\begin{gathered}
P^{\prime}=a\mathfrak{n}^{\prime},\quad R^{\prime}-S^{\prime}=2b\mathfrak{n}^{\prime},\quad U^{\prime}=c\mathfrak{n}^{\prime}\\
Q^{\prime}=a^{\prime}\mathfrak{n},\quad R^{\prime}+S^{\prime}=2b^{\prime}\mathfrak{n},\quad T^{\prime}=c^{\prime}\mathfrak{n}\\
\mathfrak{q}^{\prime}\mathfrak{q}^{\prime\prime}-\mathfrak{q}\mathfrak{q}^{\prime\prime\prime}=A^{\prime}\mathfrak{n}\mathfrak{n}^{\prime},\\
\mathfrak{p}\mathfrak{q}^{\prime\prime\prime}+\mathfrak{q}\mathfrak{p}^{\prime\prime\prime}-\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime}-\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime}=2B^{\prime}\mathfrak{n}\mathfrak{n}^{\prime},\\
\mathfrak{p}^{\prime}\mathfrak{p}^{\prime\prime}-\mathfrak{p}\mathfrak{p}^{\prime\prime\prime}=C^{\prime}\mathfrak{n}\mathfrak{n}^{\prime}
\end{gathered}
\]
quas per $\Omega^{\prime}$ designabimus. Quantitates $\mathfrak{n},\mathfrak{n}^{\prime}$ hic erunt radices quadratae ex $\frac{d}{D^{\prime}},\frac{d^{\prime}}{D^{\prime}}$ et quidem iisdem signis resp. affectae ut $n,n^{\prime}$; si igitur radix quadrata ex $\frac{D}{D^{\prime}}$ positive accepta (quae erit numerus integer) statuitur $=k$, erit $\mathfrak{n}=kn$, $\mathfrak{n}^{\prime}=kn^{\prime}$. Hinc et ex aequatt. senis prioribus in $\Omega$ et $\Omega^{\prime}$ manifestum est, fore
\[
\begin{gathered}
P^{\prime}=kP,\quad Q^{\prime}=kQ,\quad R^{\prime}=kR\\
S^{\prime}=kS,\quad T^{\prime}=kT,\quad U^{\prime}=kU
\end{gathered}
\]
Quare per lemma art. 234 determinari poterunt quatuor numeri integri $\alpha,\beta,\gamma,\delta$ tales ut fiat
\[
\begin{aligned}
\alpha p+\beta q&=\mathfrak{p}.&\gamma p+\delta q&=\mathfrak{q}\\
\alpha p^{\prime}+\beta q^{\prime}&=\mathfrak{p}^{\prime},&\gamma p^{\prime}+\delta q^{\prime}&=\mathfrak{q}^{\prime}\ \text{etc.}
\end{aligned}
\]
atque
\[
\alpha\delta-\beta\gamma=k
\]
Substitutis his valoribus ipsorum $\mathfrak{p},\mathfrak{q},\mathfrak{p}^{\prime},\mathfrak{q}^{\prime}$ etc. in aequatt. tribus ultimis $\Omega^{\prime}$, facile confirmatur adiumento aequationum $\mathfrak{n}=kn,\ \mathfrak{n}^{\prime}=kn^{\prime}$ triumque ultimarum $\Omega$, fore
\[
\begin{aligned}
A^{\prime}\alpha\alpha+2B^{\prime}\alpha\gamma+C^{\prime}\gamma\gamma&=A\\
A^{\prime}\alpha\beta+B^{\prime}(\alpha\delta+\beta\gamma)+C^{\prime}\gamma\delta&=B\\
A^{\prime}\beta\beta+2B^{\prime}\beta\delta+C^{\prime}\delta\delta&=C
\end{aligned}
\]
quapropter forma $F^{\prime}$ per substitutionem $\alpha,\beta,\gamma,\delta$ (quae propria erit, quoniam $\alpha\delta-\beta\gamma=k$ est positivus) transibit in $F$, \textit{i. e.} formam $F$ proprie implicabit. \textit{Q. E. D.}

Si itaque $F^{\prime}$ e formis $f,f^{\prime}$ etiam composita est (eodem modo ut $F$ ex iisdem), formae $F,F^{\prime}$ eundem determinantem habebunt, eruntque adeo proprie aequivalentes. Generalius, si forma $G$ e formis $g,g^{\prime}$ eodem modo composita est ut
\SourceLeaf{260}
$F$ ex $f,f^{\prime}$ resp., formaeque $g,g^{\prime}$ ipsis $f,f^{\prime}$ proprie aequivalent: formae $F,G$ proprie aequivalebunt.

Quum is casus ubi ambae formae componendae compositionem directe ingrediuntur, simplicissimus sit, ad ipsumque reliqui facile reducantur, illum solum in sequentibus contemplabimur, ita ut si forma aliqua simpliciter dicatur e duabus aliis composita, semper subintelligere oporteat, ex utraque illam proprie esse compositam\HistoricalNote{*)}{Similiter ut in compositione rationum (quae cum compositione formarum magnam analogiam habet) subintelligi solet, rationes componendas directe accipiendas esse nisi ubi contrarium monetur.}. Eadem restrictio valebit, quoties forma in productum e duabus aliis transformabilis dicetur.

\Needspace{8\baselineskip}
\Article{240}
\textsc{Theorema.} \textit{Si e formis $f,f^{\prime}$ composita est forma $F$; ex $F$ et $f^{\prime\prime}$ forma $\mathfrak{F}$; ex $f,f^{\prime\prime}$ forma $F^{\prime}$; ex $F^{\prime}$ et $f^{\prime}$ forma $\mathfrak{F}^{\prime}$: formae $\mathfrak{F},\mathfrak{F}^{\prime}$ proprie aequivalentes erunt.}

\textit{Dem.} I. Sit
\[
\begin{aligned}
f&=axx+2bxy+cyy\\
f^{\prime}&=a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}\\
f^{\prime\prime}&=a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2b^{\prime\prime}x^{\prime\prime}y^{\prime\prime}+c^{\prime\prime}y^{\prime\prime}y^{\prime\prime}\\
F&=AXX+2BXY+CYY\\
F^{\prime}&=A^{\prime}X^{\prime}X^{\prime}+2B^{\prime}X^{\prime}Y^{\prime}+C^{\prime}Y^{\prime}Y^{\prime}\\
\mathfrak{F}&=\mathfrak{A}\mathfrak{X}\mathfrak{X}+2\mathfrak{B}\mathfrak{X}\mathfrak{Y}+\mathfrak{C}\mathfrak{Y}\mathfrak{Y}\\
\mathfrak{F}^{\prime}&=\mathfrak{A}^{\prime}\mathfrak{X}^{\prime}\mathfrak{X}^{\prime}+2\mathfrak{B}^{\prime}\mathfrak{X}^{\prime}\mathfrak{Y}^{\prime}+\mathfrak{C}^{\prime}\mathfrak{Y}^{\prime}\mathfrak{Y}^{\prime}
\end{aligned}
\]
determinantes harum septem formarum resp. $d,d^{\prime},d^{\prime\prime},D,D^{\prime},\mathfrak{D},\mathfrak{D}^{\prime}$, qui omnes eadem signa et rationem quadratorum inter se habebunt. Porro sit $m$ divisor communis maximus numerorum $a,2b,c$, similemque significationem habeant $m^{\prime},m^{\prime\prime},M$ relative ad formas $f^{\prime},f^{\prime\prime};F$. Tum ex concl. 4 art. 235, $D$ erit div. comm. max. numerorum $dm^{\prime}m^{\prime},d^{\prime}mm$ adeoque $Dm^{\prime\prime}m^{\prime\prime}$ div. comm. max. numerorum $dm^{\prime}m^{\prime}m^{\prime\prime}m^{\prime\prime},d^{\prime}mmm^{\prime\prime}m^{\prime\prime}$; $M=mm^{\prime}$; $\mathfrak{D}$ div. comm. max. num. $Dm^{\prime\prime}m^{\prime\prime}$, $d^{\prime\prime}MM$, sive numerorum $Dm^{\prime\prime}m^{\prime\prime},d^{\prime\prime}mmm^{\prime}m^{\prime}$. Hinc concluditur, $\mathfrak{D}$ esse div. comm. max. trium numerorum $dm^{\prime}m^{\prime}m^{\prime\prime}m^{\prime\prime},d^{\prime}mmm^{\prime\prime}m^{\prime\prime},d^{\prime\prime}mmm^{\prime}m^{\prime}$; ex simili autem ratione $\mathfrak{D}^{\prime}$ eorundem trium numerorum divisor communis maximus erit; quare quum $\mathfrak{D},\mathfrak{D}^{\prime}$ eadem signa habeant, erit $\mathfrak{D}=\mathfrak{D}^{\prime}$, sive formae $\mathfrak{F},\mathfrak{F}^{\prime}$ eundem determinantem habebunt.

\SourceLeaf{261}
II. Iam transeat $F$ in $ff^{\prime}$ per substitutionem
\[
\begin{aligned}
X&=pxx^{\prime}+p^{\prime}xy^{\prime}+p^{\prime\prime}yx^{\prime}+p^{\prime\prime\prime}yy^{\prime}\\
Y&=qxx^{\prime}+q^{\prime}xy^{\prime}+q^{\prime\prime}yx^{\prime}+q^{\prime\prime\prime}yy^{\prime}
\end{aligned}
\]
atque $\mathfrak{F}$ in $Ff^{\prime\prime}$ per substitutionem
\[
\begin{aligned}
\mathfrak{X}&=\mathfrak{p}Xx^{\prime\prime}+\mathfrak{p}^{\prime}Xy^{\prime\prime}+\mathfrak{p}^{\prime\prime}Yx^{\prime\prime}+\mathfrak{p}^{\prime\prime\prime}Yy^{\prime\prime}\\
\mathfrak{Y}&=\mathfrak{q}Xx^{\prime\prime}+\mathfrak{q}^{\prime}Xy^{\prime\prime}+\mathfrak{q}^{\prime\prime}Yx^{\prime\prime}+\mathfrak{q}^{\prime\prime\prime}Yy^{\prime\prime}
\end{aligned}
\]
designenturque radices quadratae positivae ex $\frac{d}{D},\frac{d^{\prime}}{D},\frac{D}{\mathfrak{D}}.\ \frac{d^{\prime\prime}}{\mathfrak{D}}$ per $n,n^{\prime},\mathfrak{N},\mathfrak{n}^{\prime\prime}$. Tunc per art. 235 habebuntur decem et octo aequationes, quarum semissis altera ad transformationem formae $F$ in $ff^{\prime}$ pertinebit, altera ad transformationem formae $\mathfrak{F}$ in $Ff^{\prime\prime}$. Prima erit $pq^{\prime}-qp^{\prime}=an^{\prime}$, ad cuius instar facile formari poterunt reliquae brevitatis gratia hic omittendae. Ceterum quantitates $n,n^{\prime},\mathfrak{N},\mathfrak{n}^{\prime\prime}$ rationales quidem erunt, sed non necessario numeri integri.

III. Si valores ipsorum $X,Y$ in valoribus ipsorum $\mathfrak{X},\mathfrak{Y}$ substituuntur. prodit substitutio talis:
\[
\begin{aligned}
\mathfrak{X}={}&(1)xx^{\prime}x^{\prime\prime}+(2)xx^{\prime}y^{\prime\prime}+(3)xy^{\prime}x^{\prime\prime}+(4)xy^{\prime}y^{\prime\prime}\\
&+(5)yx^{\prime}x^{\prime\prime}+(6)yx^{\prime}y^{\prime\prime}+(7)yy^{\prime}x^{\prime\prime}+(8)yy^{\prime}y^{\prime\prime}\\
\mathfrak{Y}={}&(9)xx^{\prime}x^{\prime\prime}+(10)xx^{\prime}y^{\prime\prime}+(11)xy^{\prime}x^{\prime\prime}+(12)xy^{\prime}y^{\prime\prime}\\
&+(13)yx^{\prime}x^{\prime\prime}+(14)yx^{\prime}y^{\prime\prime}+(15)yy^{\prime}x^{\prime\prime}+(16)yy^{\prime}y^{\prime\prime}
\end{aligned}
\]
per quam manifesto $\mathfrak{F}$ transibit in productum $ff^{\prime}f^{\prime\prime}$. Coefficiens $(1)$ erit $=p\mathfrak{p}+q\mathfrak{p}^{\prime\prime}$; valores quindecim reliquorum non apponimus, quippe quos quisque nullo negotio evolvet. Designemus numerum $(1)(10)-(2)(9)$ per $(1,2)$, numerum $(1)(11)-(3)(9)$ per $(1,3)$, et generaliter $(g)(8+h)-(h)(8+g)$ per $(g,h)$, supponendo $g,h$ esse integros inaequales inter 1 et 16, quorum maior $h$\HistoricalNote{*)}{Horum signorum significatio praesens non est confundenda cum ea, in qua in art. 234 accepta erant; nam numeri per haec signa \textit{hic} expressi apprime respondent iis, qui in art. 234 per numeros similibus signis \textit{illic} denotatos multiplicabantur.}; hoc modo omnino viginti et octo signa habebuntur. Iam denotatis radicibus quadratis positivis ex $\frac{d}{\mathfrak{D}},\frac{d^{\prime}}{\mathfrak{D}}$ per $\mathfrak{n},\mathfrak{n}^{\prime}$. (quae erunt $=n\mathfrak{N},n^{\prime}\mathfrak{N}$). eruentur sequentes 28 aequationes:

%% ---- begin sections/source/physical262_271.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{262}
\[
\begin{aligned}
(1,2)&=aa^{\prime}\mathfrak{n}^{\prime\prime}\\
(1,3)&=aa^{\prime\prime}\mathfrak{n}^{\prime}\\
(1,4)&=ab^{\prime}\mathfrak{n}^{\prime\prime}+ab^{\prime\prime}\mathfrak{n}^{\prime}\\
(1,5)&=a^{\prime}a^{\prime\prime}\mathfrak{n}\\
(1,6)&=a^{\prime}b\mathfrak{n}^{\prime\prime}+a^{\prime}b^{\prime\prime}\mathfrak{n}\\
(1,7)&=a^{\prime\prime}b\mathfrak{n}^{\prime}+a^{\prime\prime}b^{\prime}\mathfrak{n}\\
(1,8)&=bb^{\prime}\mathfrak{n}^{\prime\prime}+bb^{\prime\prime}\mathfrak{n}^{\prime}+b^{\prime}b^{\prime\prime}\mathfrak{n}+\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime},\\
(2,3)&=ab^{\prime\prime}\mathfrak{n}^{\prime}-ab^{\prime}\mathfrak{n}^{\prime\prime}\\
(2,4)&=ac^{\prime\prime}\mathfrak{n}^{\prime}\\
(2,5)&=a^{\prime}b^{\prime\prime}\mathfrak{n}-a^{\prime}b\mathfrak{n}^{\prime\prime}\\
(2,6)&=a^{\prime}c^{\prime\prime}\mathfrak{n}\\
(2,7)&=bb^{\prime\prime}\mathfrak{n}^{\prime}+b^{\prime}b^{\prime\prime}\mathfrak{n}-bb^{\prime}\mathfrak{n}^{\prime\prime}-\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime},\\
(2,8)&=bc^{\prime\prime}\mathfrak{n}^{\prime}+b^{\prime}c^{\prime\prime}\mathfrak{n}\\
(3,4)&=ac^{\prime}\mathfrak{n}^{\prime\prime}
\end{aligned}
\]
\[
\begin{aligned}
(3,5)&=a^{\prime\prime}b^{\prime}\mathfrak{n}-a^{\prime\prime}b\mathfrak{n}^{\prime}\\
(3,6)&=bb^{\prime}\mathfrak{n}^{\prime\prime}+b^{\prime}b^{\prime\prime}\mathfrak{n}-bb^{\prime\prime}\mathfrak{n}^{\prime}-\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\\
(3,7)&=a^{\prime\prime}c^{\prime}\mathfrak{n}\\
(3,8)&=bc^{\prime}\mathfrak{n}^{\prime\prime}+b^{\prime\prime}c\mathfrak{n}\\
(4,5)&=b^{\prime}b^{\prime\prime}\mathfrak{n}-bb^{\prime}\mathfrak{n}^{\prime\prime}-bb^{\prime\prime}\mathfrak{n}^{\prime}+\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\\
(4,6)&=b^{\prime}c^{\prime\prime}\mathfrak{n}-bc^{\prime\prime}\mathfrak{n}^{\prime}\\
(4,7)&=b^{\prime\prime}c^{\prime}\mathfrak{n}-bc^{\prime}\mathfrak{n}^{\prime\prime}\\
(4,8)&=c^{\prime}c^{\prime\prime}\mathfrak{n}\\
(5,6)&=ca^{\prime}\mathfrak{n}^{\prime\prime}\\
(5,7)&=ca^{\prime\prime}\mathfrak{n}^{\prime}\\
(5,8)&=b^{\prime}c\mathfrak{n}^{\prime\prime}+b^{\prime\prime}c\mathfrak{n}^{\prime}\\
(6,7)&=b^{\prime\prime}c\mathfrak{n}^{\prime}-b^{\prime}c\mathfrak{n}^{\prime\prime}\\
(6,8)&=cc^{\prime\prime}\mathfrak{n}^{\prime}\\
(7,8)&=cc^{\prime}\mathfrak{n}^{\prime\prime}
\end{aligned}
\]
quas per $\Phi$ designabimus, novemque aliae:
\[
\begin{aligned}
(10)(11)-(9)(12)&=a\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{A}\\
(1)(12)-(2)(11)-(3)(10)+(4)(9)&=2a\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{B}\\
(2)(3)-(1)(4)&=a\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{C}\\
-(9)(16)+(10)(15)+(11)(14)-(12)(13)&=2b\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{A}\\
\begin{gathered}
(1)(16)-(2)(15)-(3)(14)+(4)(13)\{\\
+(5)(12)-(6)(11)-(7)(10)+(8)(9)\}
\end{gathered}&=4b\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{B}\\
-(1)(8)+(2)(7)+(3)(6)-(4)(5)&=2b\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{C}\\
(14)(15)-(13)(16)&=c\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{A}\\
(5)(16)-(6)(15)-(7)(14)+(8)(13)&=2c\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{B}\\
(6)(7)-(5)(8)&=c\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{C}
\end{aligned}
\]
quas designabimus per $\Psi$\HistoricalNote{*)}{Observare convenit, 18 alias aequationes his $\Psi$ similes erui posse, in quibus ad dextram loco factorum $a$, $2b$, $c$ habeantur $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$; $a^{\prime\prime}$, $2b^{\prime\prime}$, $c^{\prime\prime}$: sed has quum ad institutum nostrum non sint necessariae, omittimus.}.

IV. Originem omnium harum 37 aequationum deducere nimis prolixum foret: sufficiet quasdam confirmavisse, ad quarum instar reliquae haud difficulter demonstrari poterunt.

\leavevmode\SourceLeaf{263}
1) Habetur
\[
\begin{aligned}
(1,2)&=(1)(10)-(2)(9)\\
&=(\mathfrak{p}\mathfrak{q}^{\prime}-\mathfrak{q}\mathfrak{p}^{\prime})pp\\&\quad+(\mathfrak{p}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime\prime}-\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime}+\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime})pq\\&\quad+(\mathfrak{p}^{\prime\prime}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}^{\prime\prime}\mathfrak{p}^{\prime\prime\prime})qq\\
&=\mathfrak{n}^{\prime\prime}(App+2Bpq+Cqq)=\mathfrak{n}^{\prime\prime}aa^{\prime}
\end{aligned}
\]
quae est aequ. prima.

2) Fit
\[
\begin{aligned}(1,3)&=(1)(11)-(3)(9)\\&=(\mathfrak{p}\mathfrak{q}^{\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime})(pq^{\prime}-qp^{\prime})\\&=a^{\prime\prime}\mathfrak{N}an^{\prime}=aa^{\prime\prime}\mathfrak{n}^{\prime}\end{aligned}
\]
aequ. secunda.

3) Erit
\[
\begin{aligned}
(1,8)&=(1)(16)-(8)(9)\\
&=(\mathfrak{p}\mathfrak{q}^{\prime}-\mathfrak{q}\mathfrak{p}^{\prime})pp^{\prime\prime\prime}\\&\quad+(\mathfrak{p}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime\prime})pq^{\prime\prime\prime}\\&\quad-(\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime}-\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime})qp^{\prime\prime\prime}\\&\quad+(\mathfrak{p}^{\prime\prime}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}^{\prime\prime}\mathfrak{p}^{\prime\prime\prime})qq^{\prime\prime\prime}\\
&=\mathfrak{n}^{\prime\prime}(App^{\prime\prime\prime}+B(pq^{\prime\prime\prime}+qp^{\prime\prime\prime})+Cqq^{\prime\prime\prime})\\&\quad+b^{\prime\prime}\mathfrak{N}(pq^{\prime\prime\prime}-qp^{\prime\prime\prime})\\
&=\mathfrak{n}^{\prime\prime}(bb^{\prime}+\surd dd^{\prime})+b^{\prime\prime}\mathfrak{N}(b^{\prime}n+bn^{\prime})\text{\textsuperscript{*)}}\\
&=\mathfrak{n}^{\prime\prime}bb^{\prime}+\mathfrak{n}^{\prime}bb^{\prime\prime}+\mathfrak{n}b^{\prime}b^{\prime\prime}+\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}
\end{aligned}
\]
\HistoricalDisplayNote{*)}{Hoc sequitur ex aequ. 10 art. 235 et sqq. Quantitas radicalis $\surd dd^{\prime}$ fit $=Dnn^{\prime}=\mathfrak{D}nn^{\prime}\mathfrak{N}\mathfrak{N}=\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}$.}
aequatio octava in $\Phi$. Aequationes reliquas lectoribus confirmandas linquimus.

V. Ex aequatt. $\Phi$ sequitur, viginti octo numeros $(1,2)$, $(1,3)$ etc. nullum divisorem communem habere, sequenti modo. Primo observamus, viginti septem producta e ternis factoribus. quorum primus vel $\mathfrak{n}$, secundus aliquis numerorum $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$, tertiusque aliquis numerorum $a^{\prime\prime}$, $2b^{\prime\prime}$, $c^{\prime\prime}$; vel primus $\mathfrak{n}^{\prime}$, secundus aliquis e numeris $a$, $2b$, $c$, tertius aliquis numerorum $a^{\prime\prime}$, $2b^{\prime\prime}$, $c^{\prime\prime}$; vel denique primus $\mathfrak{n}^{\prime\prime}$, secundus aliquis numerorum $a$, $2b$, $c$ tertiusque aliquis e numeris $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$ --- singula haec viginti septem producta propter aequatt. $\Phi$ aequalia esse vel alicui ex viginti octo numeris $(1,2)$, $(1,3)$ etc. vel plurium summae aut differentiae (\textit{e.g.}\ $\mathfrak{n}a^{\prime}a^{\prime\prime}=(1,5)$, $2\mathfrak{n}a^{\prime}b^{\prime\prime}=(1,6)+(2,5)$, $4\mathfrak{n}b^{\prime}b^{\prime\prime}=(1,8)+(2,7)+(3,6)+(4,5)$, et sic de reliquis); quamobrem si hi numeri divisorem communem haberent, hic necessario etiam omnia illa producta metiri deberet. Hinc vero facile deducitur adiumento art. 40 et per methodum saepius in praecedentibus adhibitam, eundem divisorem etiam numeros $\mathfrak{n}m^{\prime}m^{\prime\prime}$, $\mathfrak{n}^{\prime}mm^{\prime\prime}$, $\mathfrak{n}^{\prime\prime}mm^{\prime}$ metiri debere, adeoque horum
\SourceLeaf{264}
quadrata quae sunt $\frac{dm^{\prime}m^{\prime}m^{\prime\prime}m^{\prime\prime}}{\mathfrak{D}}$, $\frac{d^{\prime}mmm^{\prime\prime}m^{\prime\prime}}{\mathfrak{D}}$, $\frac{d^{\prime\prime}mmm^{\prime}m^{\prime}}{\mathfrak{D}}$ per illius quadratum divisibilia esse, \textit{Q. E. A.}, quoniam per I trium numeratorum divisor communis maximus est $\mathfrak{D}$, adeoque quadrata ipsa divisorem communem habere nequeunt.

VI. Haec omnia pertinent ad transformationem formae $\mathfrak{F}$ in $ff^{\prime}f^{\prime\prime}$; et ex transformationibus formae $F$ in $ff^{\prime}$ formaeque $\mathfrak{F}$ in $Ff^{\prime\prime}$ deducta sunt. Sed prorsus simili modo e transformationibus formae $F^{\prime}$ in $ff^{\prime\prime}$ formaeque $\mathfrak{F}^{\prime}$ in $F^{\prime}f^{\prime}$ derivabitur transformatio formae $\mathfrak{F}^{\prime}$ in $ff^{\prime}f^{\prime\prime}$ talis:
\[
\begin{aligned}
\mathfrak{X}^{\prime}&=(1)^{\prime}xx^{\prime}x^{\prime\prime}+(2)^{\prime}xx^{\prime}y^{\prime\prime}+(3)^{\prime}xy^{\prime}x^{\prime\prime}+\text{etc.}\\
\mathfrak{Y}^{\prime}&=(9)^{\prime}xx^{\prime}x^{\prime\prime}+(10)^{\prime}xx^{\prime}y^{\prime\prime}+(11)^{\prime}xy^{\prime}x^{\prime\prime}+\text{etc.}
\end{aligned}
\]
(designando omnes coefficientes similiter ut in transformatione formae $\mathfrak{F}$ in $ff^{\prime}f^{\prime\prime}$, singulisque distinctionis caussa lineolam affigendo), ex qua perinde ut ante 28 aequationes ipsis $\Phi$ analogae deducentur, quas per $\Phi^{\prime}$ designabimus, novemque aliae ipsis $\Psi$ analogae, quas exprimemus per $\Psi^{\prime}$. Scilicet denotando
\[
(1)^{\prime}(10)^{\prime}-(2)^{\prime}(9)^{\prime}\text{ per }(1,2)^{\prime},\quad
(1)^{\prime}(11)^{\prime}-(3)^{\prime}(9)^{\prime}\text{ per }(1,3)^{\prime}
\]
aequationes $\Phi^{\prime}$ erunt
\[
(1,2)^{\prime}=aa^{\prime}\mathfrak{n}^{\prime\prime},\quad (1,3)^{\prime}=aa^{\prime\prime}\mathfrak{n}^{\prime},\quad\text{etc.}
\]
aequationes $\Psi^{\prime}$ autem
\[
(10)^{\prime}(11)^{\prime}-(9)^{\prime}(12)^{\prime}=a\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{A}^{\prime},\quad\text{etc.}
\]
(Evolutionem uberiorem brevitatis gratia lectoribus relinquimus; ceterum periti novum calculum ne necessarium quidem esse, sed analysin primam per analogiam facile huc transferri posse invenient). Quibus ita factis, ex $\Phi$ et $\Phi^{\prime}$ statim sequitur
\[
(1,2)=(1,2)^{\prime},\quad (1,3)=(1,3)^{\prime},\quad (1,4)=(1,4)^{\prime},\quad (2,3)=(2,3)^{\prime},\quad\text{etc.}
\]
hinc vero et inde quod omnes $(1,2)$, $(1,3)$, $(2,3)$ etc. divisorem communem (per V) non habent, adiumento lemmatis art. 234 concluditur, quatuor numeros integros $\alpha$, $\beta$, $\gamma$, $\delta$ ita determinari posse, ut fiat
\[
\begin{aligned}
\alpha(1)^{\prime}+\beta(9)^{\prime}&=(1),\\\alpha(2)^{\prime}+\beta(10)^{\prime}&=(2),\\\alpha(3)^{\prime}+\beta(11)^{\prime}&=(3),\quad\text{etc.}\\
\gamma(1)^{\prime}+\delta(9)^{\prime}&=(9),\\\gamma(2)^{\prime}+\delta(10)^{\prime}&=(10),\\\gamma(3)^{\prime}+\delta(11)^{\prime}&=(11),\quad\text{etc.}
\end{aligned}
\]
atque $\alpha\delta-\beta\gamma=1$.

\SourceLeaf{265}
VII. Hinc atque substituendo ex tribus aequatt. primis $\Psi$ valores ipsorum $a\mathfrak{A}$, $a\mathfrak{B}$, $a\mathfrak{C}$, et ex tribus aequ. primis $\Psi^{\prime}$ valores ipsorum $a\mathfrak{A}^{\prime}$, $a\mathfrak{B}^{\prime}$, $a\mathfrak{C}^{\prime}$ facile confirmatur fore
\[
\begin{aligned}
a(\mathfrak{A}\alpha\alpha+2\mathfrak{B}\alpha\gamma+\mathfrak{C}\gamma\gamma)&=a\mathfrak{A}^{\prime}\\
a(\mathfrak{A}\alpha\beta+\mathfrak{B}(\alpha\delta+\beta\gamma)+\mathfrak{C}\gamma\delta)&=a\mathfrak{B}^{\prime}\\
a(\mathfrak{A}\beta\beta+2\mathfrak{B}\beta\delta+\mathfrak{C}\delta\delta)&=a\mathfrak{C}^{\prime}
\end{aligned}
\]
unde, nisi $a=0$, manifesto sequitur, formam $\mathfrak{F}$ transire in $\mathfrak{F}^{\prime}$ per substitutionem propriam $\alpha$, $\beta$, $\gamma$, $\delta$. --- Adhibendo autem loco trium aequationum primarum in $\Psi$ et $\Psi^{\prime}$ tres sequentes, facile confirmabuntur tres aequationes modo traditis omnino similes, in quibus loco factoris $a$ ubique invenitur $b$; unde patet, eandem conclusionem etiamnum valere, si modo non sit $b=0$. Denique adhibendo tres ultimas aequationes $\Psi$, $\Psi^{\prime}$ invenietur eodem modo, conclusionem veram esse, nisi $c=0$. Quocirca, quum certo omnes $a$, $b$, $c$ simul $=0$ esse nequeant, necessario forma $\mathfrak{F}$ per subst. $\alpha$, $\beta$, $\gamma$, $\delta$ transibit in $\mathfrak{F}^{\prime}$, adeoque huic formae proprie aequivalebit. \textit{Q. E. D.}

\Needspace{8\baselineskip}
\Article{241}
Talem formam ut $\mathfrak{F}$ vel $\mathfrak{F}^{\prime}$, quae oritur, si una trium formarum datarum componitur cum ea quae ex compositione duarum reliquarum resultat, \textit{ex his tribus formis compositam} vocabimus. patetque ex art. praec., nihil hic interesse, quonam ordine tres formae componantur. Simili modo propositis quotcunque formis $f$, $f^{\prime}$, $f^{\prime\prime}$, $f^{\prime\prime\prime}$ etc. (quarum determinantes rationem quadratorum inter se habere debent), si forma $f$ componitur cum $f^{\prime}$, resultans cum $f^{\prime\prime}$, quae hinc oritur cum $f^{\prime\prime\prime}$ etc.: forma quae ad finem huius operationis prodit \textit{ex omnibus formis} $f$, $f^{\prime}$, $f^{\prime\prime}$, $f^{\prime\prime\prime}$ etc. composita dicetur. Facile vero demonstratur, etiam hic arbitrarium esse, quonam ordine formae componantur; \textit{i. e.}\ quocunque ordine hae formae componantur, formas ex compositione oriundas semper proprie aequivalentes esse. --- Porro manifestum est, si formis $f$, $f^{\prime}$, $f^{\prime\prime}$ etc. proprie aequivaleant formae $g$, $g^{\prime}$, $g^{\prime\prime}$ etc. resp., formam compositam ex his proprie aequivalentem fore formae ex illis compositae.

\SourceLeaf{266}
\Needspace{8\baselineskip}
\Article{242}
Propositiones praecedentes formarum compositionem maxima universalitate complectuntur; progredimur iam ad applicationes magis particulares, per quas illarum ordinem interrumpere noluimus. Ac primo quidem resumemus problema art. 236, quod per conditiones sequentes limitabimus: \textit{primo} ut formae componendae eundem determinantem habeant, sive sit $d=d^{\prime}$; \textit{secundo} ut $m$. $m^{\prime}$ sint inter se primi; \textit{tertio} ut forma quaesita directe ex utraque $f$, $f^{\prime}$ composita sit. Hinc etiam $mm$, $m^{\prime}m^{\prime}$ inter se primi erunt; quare divisor communis maximus numerorum $dm^{\prime}m^{\prime}$, $d^{\prime}mm$ \textit{i. e.}\ $D$ fiet $=d=d^{\prime}$, atque $n=n^{\prime}=1$. Quatuor quantitates $\mathfrak{Q}$, $\mathfrak{Q}^{\prime}$, $\mathfrak{Q}^{\prime\prime}$, $\mathfrak{Q}^{\prime\prime\prime}$, quae ad libitum assumi possunt, statuemus $=-1$, $0$, $0$, $0$ resp., quod semper licebit unico casu excepto, ubi $a$, $a^{\prime}$, $b+b^{\prime}$ simul sunt $=0$, ad quem igitur hic non respiciemus; manifesto autem hic casus occurrere nequit nisi in formis determinantis positivi quadrati. Tunc patet, $\mu$ fieri divisorem communem maximum numerorum $a$, $a^{\prime}$, $b+b^{\prime}$; numeros $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ ita accipi debere ut fiat
\[
\mathfrak{P}^{\prime}a+\mathfrak{P}^{\prime\prime}a^{\prime}+\mathfrak{P}^{\prime\prime\prime}(b+b^{\prime})=\mu
\]
ipsum $\mathfrak{P}$ vero omnino arbitrarium esse. Hinc provenit, substituendo l. c. pro $p$, $q$, $p^{\prime}$, $q^{\prime}$ etc. valores suos:
\[
\begin{gathered}A=\frac{aa^{\prime}}{\mu\mu},\\ B=\frac{1}{\mu}(\mathfrak{P}aa^{\prime}+\mathfrak{P}^{\prime}ab^{\prime}+\mathfrak{P}^{\prime\prime}a^{\prime}b+\mathfrak{P}^{\prime\prime\prime}(bb^{\prime}+D))\end{gathered}
\]
$C$ autem per aequationem $AC=BB-D$ poterit determinari, si modo non simul $a$ et $a^{\prime}=0$.

In hac igitur solutione valor ipsius $A$ non pendet a valoribus ipsorum $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ (qui infinitis modis diversis determinari possunt); $B$ autem alios valores obtinebit tribuendo his numeris alios valores, operaeque pretium est investigare, quomodo omnes valores ipsius $B$ inter se connexi sint. Ad hunc finem observamus

I. Quomodocunque determinentur $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$, valores ipsius $B$ inde prodeuntes omnes congruos esse secundum modulum $A$. Ponamus, si statuatur
\[
\begin{gathered}\mathfrak{P}=\mathfrak{p},\\ \mathfrak{P}^{\prime}=\mathfrak{p}^{\prime},\\ \mathfrak{P}^{\prime\prime}=\mathfrak{p}^{\prime\prime},\\ \mathfrak{P}^{\prime\prime\prime}=\mathfrak{p}^{\prime\prime\prime},\\\text{fieri } B=\mathfrak{B}\end{gathered}
\]
faciendo autem
\[
\begin{gathered}\mathfrak{P}=\mathfrak{p}+\mathfrak{d},\\ \mathfrak{P}^{\prime}=\mathfrak{p}^{\prime}+\mathfrak{d}^{\prime},\\ \mathfrak{P}^{\prime\prime}=\mathfrak{p}^{\prime\prime}+\mathfrak{d}^{\prime\prime}.\\ \mathfrak{P}^{\prime\prime\prime}=\mathfrak{p}^{\prime\prime\prime}+\mathfrak{d}^{\prime\prime\prime},\\\text{prodire } B=\mathfrak{B}+\mathfrak{D}\end{gathered}
\]
\SourceLeaf{267}
Tunc igitur erit
\[
\begin{gathered}a\mathfrak{d}^{\prime}+a^{\prime}\mathfrak{d}^{\prime\prime}+(b+b^{\prime})\mathfrak{d}^{\prime\prime\prime}=0,\\
aa^{\prime}\mathfrak{d}+ab^{\prime}\mathfrak{d}^{\prime}+a^{\prime}b\mathfrak{d}^{\prime\prime}+(bb^{\prime}+D)\mathfrak{d}^{\prime\prime\prime}=\mu\mathfrak{D}\end{gathered}
\]
Multiplicando aequationis posterioris partem primam per $a\mathfrak{p}^{\prime}+a^{\prime}\mathfrak{p}^{\prime\prime}+(b+b^{\prime})\mathfrak{p}^{\prime\prime\prime}$, secundam per $\mu$, et subtrahendo a producto primo quantitatem
\[
(ab^{\prime}\mathfrak{p}^{\prime}+a^{\prime}b\mathfrak{p}^{\prime\prime}+(bb^{\prime}+D)\mathfrak{p}^{\prime\prime\prime})(a\mathfrak{d}^{\prime}+a^{\prime}\mathfrak{d}^{\prime\prime}+(b+b^{\prime})\mathfrak{d}^{\prime\prime\prime})
\]
quae propter aequationem priorem manifesto erit $=0$, habebitur evolutione facta et sublatis quae se destruunt
\[
\begin{aligned}aa^{\prime}(&\mu\mathfrak{d}\\&+((b^{\prime}-b)\mathfrak{p}^{\prime\prime}+c^{\prime}\mathfrak{p}^{\prime\prime\prime})\mathfrak{d}^{\prime}\\&+((b-b^{\prime})\mathfrak{p}^{\prime}+c\mathfrak{p}^{\prime\prime\prime})\mathfrak{d}^{\prime\prime}\\&-(c^{\prime}\mathfrak{p}^{\prime}+c\mathfrak{p}^{\prime\prime})\mathfrak{d}^{\prime\prime\prime})=\mu\mu\mathfrak{D}\end{aligned}
\]
unde manifesto $\mu\mu\mathfrak{D}$ per $aa^{\prime}$, sive $\mathfrak{D}$ per $\frac{aa^{\prime}}{\mu\mu}$ \textit{i. e.}\ per $A$ divisibilis erit, atque
\[
\mathfrak{B}\equiv\mathfrak{B}+\mathfrak{D}\ (\mathrm{mod.}\ A)
\]

II. Si valores $\mathfrak{p}$, $\mathfrak{p}^{\prime}$, $\mathfrak{p}^{\prime\prime}$ $\mathfrak{p}^{\prime\prime\prime}$ ipsorum $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ reddant $B=\mathfrak{B}$, inveniri posse alios valores horum numerorum, ex quibus $B$ nanciscatur valorem quemcunque datum ipsi $\mathfrak{B}$ secundum mod. $A$ congruum, puta $\mathfrak{B}+kA$. Primo observamus, quatuor numeros $\mu$, $c$, $c^{\prime}$, $b-b^{\prime}$ divisorem communem habere non posse; nam si quem haberent, hic metiretur sex numeros $a$, $a^{\prime}$, $b+b^{\prime}$, $c$, $c^{\prime}$, $b-b^{\prime}$ adeoque tum ipsos $a$, $2b$, $c$, tum ipsos $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$ et proin etiam ipsos $m$, $m^{\prime}$, qui per hyp. inter se sunt primi. Quamobrem quatuor numeri integri $h$, $h^{\prime}$, $h^{\prime\prime}$, $h^{\prime\prime\prime}$ poterunt assignari tales ut fiat
\[
h\mu+h^{\prime}c+h^{\prime\prime}c^{\prime}+h^{\prime\prime\prime}(b-b^{\prime})=1
\]
Quo facto si statuitur
\[
\begin{aligned}
kh&=\mathfrak{d},\\k(h^{\prime\prime}(b+b^{\prime})-h^{\prime\prime\prime}a^{\prime})&=\mu\mathfrak{d}^{\prime}\\
k(h^{\prime}(b+b^{\prime})+h^{\prime\prime\prime}a)&=\mu\mathfrak{d}^{\prime\prime},\\-k(h^{\prime}a^{\prime}+h^{\prime\prime}a)&=\mu\mathfrak{d}^{\prime\prime\prime}
\end{aligned}
\]
patet, ipsos $\mathfrak{d}$, $\mathfrak{d}^{\prime}$, $\mathfrak{d}^{\prime\prime}$, $\mathfrak{d}^{\prime\prime\prime}$ esse integros; porro facile confirmatur, fieri
\[
a\mathfrak{d}^{\prime}+a^{\prime}\mathfrak{d}^{\prime\prime}+(b+b^{\prime})\mathfrak{d}^{\prime\prime\prime}=0
\]
\[
\begin{aligned}aa^{\prime}\mathfrak{d}+ab^{\prime}\mathfrak{d}^{\prime}+a^{\prime}b\mathfrak{d}^{\prime\prime}+(bb^{\prime}+D)\mathfrak{d}^{\prime\prime\prime}\\&=\frac{aa^{\prime}k}{\mu}(\mu h+ch^{\prime}+c^{\prime}h^{\prime\prime}+(b-b^{\prime})h^{\prime\prime\prime})\\&=\mu kA\end{aligned}
\]
Ex aequatione priori patet, etiam $\mathfrak{p}+\mathfrak{d}$, $\mathfrak{p}^{\prime}+\mathfrak{d}^{\prime}$, $\mathfrak{p}^{\prime\prime}+\mathfrak{d}^{\prime\prime}$, $\mathfrak{p}^{\prime\prime\prime}+\mathfrak{d}^{\prime\prime\prime}$ esse valores ipsorum $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$; ex posteriori, hos valores producere $B=\mathfrak{B}+kA$. \textit{Q. E. D.} ---
\SourceLeaf{268}
Hinc perspicuum est, $B$ semper ita determinari posse ut iaceat inter $0$ et $A-1$ incl., siquidem $A$ est positivus; vel inter $0$ et $-A-1$ si $A$ negativus.

\Needspace{8\baselineskip}
\Article{243}
Ex aequationibus
\[
\begin{gathered}\mathfrak{P}^{\prime}a+\mathfrak{P}^{\prime\prime}a^{\prime}+\mathfrak{P}^{\prime\prime\prime}(b+b^{\prime})=\mu,\\
B=\frac{1}{\mu}(\mathfrak{P}aa^{\prime}+\mathfrak{P}^{\prime}ab^{\prime}+\mathfrak{P}^{\prime\prime}a^{\prime}b+\mathfrak{P}^{\prime\prime\prime}(bb^{\prime}+D))\end{gathered}
\]
deducitur
\[
\begin{aligned}B&=b+\frac{a}{\mu}(\mathfrak{P}a^{\prime}+\mathfrak{P}^{\prime}(b^{\prime}-b)-\mathfrak{P}^{\prime\prime\prime}c)\\&=b^{\prime}+\frac{a^{\prime}}{\mu}(\mathfrak{P}a+\mathfrak{P}^{\prime\prime}(b-b^{\prime})-\mathfrak{P}^{\prime\prime\prime}c^{\prime})\end{aligned}
\]
quare
\[
B\equiv b\ (\mathrm{mod.}\ \tfrac{a}{\mu})\quad\text{et}\quad B\equiv b^{\prime}\ (\mathrm{mod.}\ \tfrac{a^{\prime}}{\mu})
\]
Quoties $\frac{a}{\mu}$, $\frac{a^{\prime}}{\mu}$ inter se primi sunt, inter $0$ et $A-1$ (sive inter $0$ et $-A-1$ quando $A$ est negativus) unicus tantum numerus iacebit qui secundum mod. $\frac{a}{\mu}$ sit $\equiv b$, et $\equiv b^{\prime}$ sec. mod. $\frac{a^{\prime}}{\mu}$; qui si statuitur $=B$ atque $\frac{BB-D}{A}=C$, palam est, $(A,B,C)$ e formis $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ compositam fore. In hoc itaque casu ad inventionem formae compositae ad numeros $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ non amplius oportet respicere\HistoricalNote{*)}{Quod semper efficitur adhibendo congruentias
\[
\frac{aB}{\mu}\equiv\frac{ab^{\prime}}{\mu},\quad\frac{a^{\prime}B}{\mu}\equiv\frac{a^{\prime}b}{\mu},\quad\frac{(b+b^{\prime})B}{\mu}\equiv\frac{bb^{\prime}+D}{\mu}\ (\mathrm{mod.}\ A)
\]
}. Ita \textit{e. g.}\ si quaeritur forma e formis $(10,3,11)$, $(15,2,7)$ composita, erunt $a$, $a^{\prime}$, $b+b^{\prime}$ resp. $=10,15,5$; $\mu=5$; hinc $A=6$; $B\equiv3\ (\mathrm{mod.}\ 2)$ et $\equiv2\ (\mathrm{mod.}\ 3)$, unde $B=5$ atque $(6,5,21)$ forma quaesita. --- Ceterum conditio ut $\frac{a}{\mu}$, $\frac{a^{\prime}}{\mu}$ inter se primi sint, omnino aequivalet huic, ut numeri duo $a$, $a^{\prime}$ divisorem communem maiorem non habeant quam tres $a$, $a^{\prime}$, $b+b^{\prime}$, sive, quod eodem redit, ut divisor communis maximus numerorum $a$, $a^{\prime}$ etiam numerum $b+b^{\prime}$ metiatur. Notentur imprimis sequentes casus particulares:

1) Propositis duabus formis $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ eiusdem determinantis $D$ ita comparatis ut divisor comm. max. numerorum $a$, $2b$, $c$ primus sit ad div. comm. max. num. $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$, atque $a$ primus ad $a^{\prime}$: forma ex his composita $(A,B,C)$ invenitur faciendo $A=aa^{\prime}$, $B\equiv b\ (\mathrm{mod.}\ a)$ et $\equiv b^{\prime}\ (\mathrm{mod.}\ a^{\prime})$, $C=\frac{BB-D}{A}$. Hic casus semper locum habet, quando altera formarum componendarum est forma principalis, puta $a=1$, $b=0$, $c=-D$. Tunc erit $A=a^{\prime}$, $B$ statui poterit
\SourceLeaf{269}
$=b^{\prime}$, unde fiet $C=c^{\prime}$; quare \textit{ex forma principali et quacunque alia forma eiusdem determinantis composita est haec forma ipsa.}

2) Si duae formae \textit{oppositae} proprie primitivae sunt componendae, puta $(a,b,c)$ et $(a,-b,c)$, erit $\mu=a$. Hinc facile perspicitur, formam principalem $(1,0,-D)$ ex illis esse compositam.

3) Propositis quotcunque formis proprie primitivis, $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$, $(a^{\prime\prime},b^{\prime\prime},c^{\prime\prime})$ etc. eiusdem determinantis $D$, quarum termini antecedentes $a$, $a^{\prime}$, $a^{\prime\prime}$ etc. sunt numeri inter se primi, forma $(A,B,C)$ ex illis omnibus composita invenitur. statuendo $A$ aequalem producto ex omnibus $a$, $a^{\prime}$, $a^{\prime\prime}$ etc.; $B$ congruum ipsis $b$, $b^{\prime}$, $b^{\prime\prime}$ etc. secundum modulos $a$, $a^{\prime}$, $a^{\prime\prime}$ etc. resp.; $C=\frac{BB-D}{A}$. Facile enim perspicietur, ex duabus formis $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ compositam fore formam $(aa^{\prime},B,\frac{BB-D}{aa^{\prime}})$; ex hac atque $(a^{\prime\prime},b^{\prime\prime},c^{\prime\prime})$ formam $(aa^{\prime}a^{\prime\prime},B,\frac{BB-D}{aa^{\prime}a^{\prime\prime}})$ etc. --- Vice versa

4) Proposita forma proprie primitiva $(A,B,C)$ determinantis $D$, si terminus $A$ in factores quotcunque inter se primos $a$, $a^{\prime}$, $a^{\prime\prime}$ etc. resolvitur; numeri $b$, $b^{\prime}$, $b^{\prime\prime}$ etc. ipsi $B$ vel aequales vel saltem sec. mod. $a$, $a^{\prime}$, $a^{\prime\prime}$ etc. resp. congrui accipiuntur, atque fit $ac=bb-D$, $a^{\prime}c^{\prime}=b^{\prime}b^{\prime}-D$, $a^{\prime\prime}c^{\prime\prime}=b^{\prime\prime}b^{\prime\prime}-D$ etc.: forma $(A,B,C)$ composita erit e formis $(a,b,c)$, $(a^{\prime}\ b^{\prime}\ c^{\prime})$, $(a^{\prime\prime}\ b^{\prime\prime}\ c^{\prime\prime})$, sive \textit{in has formas resolubilis}. Nullo negotio probatur, eandem propositionem adhucdum valere, etiamsi forma $(A,B,C)$ sit improprie primitiva vel derivata. Hoc itaque modo quaelibet forma in alias eiusdem determinantis resolvi potest, quarum termini antecedentes omnes sint vel numeri primi vel numerorum primorum potestates. Talis resolutio saepenumero commode applicari potest, si ex pluribus formis datis componenda est una. Ita \textit{e. g.}\ si quaeritur forma composita e formis $(3,1,134)$, $(10,3,41)$, $(15,2,27)$, resolvatur secunda in has $(2,1,201)$, $(5,-2,81)$, tertia in has $(3,-1,134)$, $(5,2,81)$, patetque, formam ex quinque formis $(3,1,134)$, $(2,1,201)$, $(5,-2,81)$, $(3,-1,134)$, $(5,2,81)$ compositam, quocunque ordine accipiantur, etiam ex tribus datis compositam fore. At ex compositione primae cum quarta oritur forma principalis $(1,0,401)$; eadem provenit ex compositione tertiae cum quinta; quare ex compositione cunctarum conflatur forma $(2,1,201)$.

\SourceLeaf{270}
5) Propter rei utilitatem operae pretium est, hanc methodum adhuc amplius explicare. Ex observatione praecedente manifestum est, problema, quotcunque formas datas proprie primitivas eiusdem determinantis componere, reduci posse ad compositionem formarum, quarum termini initiales sint potestates numerorum primorum (nam numerus primus tamquam sui ipsius potestas prima considerari potest). Quamobrem eum imprimis casum contemplari convenit, ubi duae formae proprie primitivae $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ sunt componendae, in quibus $a$ et $a^{\prime}$ sunt potestates \textit{eiusdem} numeri primi. Sit itaque $a=h^{\varkappa}$, $a^{\prime}=h^{\lambda}$ designante $h$ numerum primum, supponamusque (quod licet), $\varkappa$ non esse minorem quam $\lambda$. Erit itaque $h^{\lambda}$ div. comm. max. numerorum $a$, $a^{\prime}$, qui si insuper ipsum $b+b^{\prime}$ metitur, habebitur casus initio huius art. consideratus, eritque $(A,B,C)$ ex propositis composita si statuitur $A=h^{\varkappa-\lambda}$, $B\equiv b\ (\mathrm{mod.}\ h^{\varkappa-\lambda})$ et $\equiv b^{\prime}\ (\mathrm{mod.}\ 1)$, quae conditio posterior manifesto omitti potest; $C=\frac{BB-D}{A}$. Si vero $h^{\lambda}$ ipsum $b+b^{\prime}$ non metitur, necessario div. comm. max. horum numerorum et ipse erit potestas ipsius $h$, sit igitur $=h^{\nu}$, eritque $\nu<\lambda$ (statui debet $\nu=0$. si forte $h^{\lambda}$ et $b+b^{\prime}$ inter se primi sunt). Si itaque $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ ita determinantur, ut fiat
\[
\mathfrak{P}^{\prime}h^{\varkappa}+\mathfrak{P}^{\prime\prime}h^{\lambda}+\mathfrak{P}^{\prime\prime\prime}(b+b^{\prime})=h^{\nu}
\]
$\mathfrak{P}$ vero ad libitum assumitur, forma $(A,B,C)$ ex datis erit composita, si statuitur
\[
\begin{gathered}A=h^{\varkappa+\lambda-2\nu},\\
B=b+h^{\varkappa-\nu}(\mathfrak{P}h^{\lambda}-\mathfrak{P}^{\prime}(b-b^{\prime})-\mathfrak{P}^{\prime\prime\prime}c),\\
C=\frac{BB-D}{A}\end{gathered}
\]
Sed facile perspicitur, in hoc casu etiam $\mathfrak{P}^{\prime}$ ad libitum assumi posse, quare statuendo $\mathfrak{P}=\mathfrak{P}^{\prime}=0$, fit
\[
B=b-\mathfrak{P}^{\prime\prime\prime}ch^{\varkappa-\nu}
\]
sive generaliter
\[
B=kA+b-\mathfrak{P}^{\prime\prime\prime}ch^{\varkappa-\nu}
\]
designante $k$ numerum arbitrarium (art. praec.). In hanc formulam simplicissimam solus $\mathfrak{P}^{\prime\prime\prime}$ ingreditur, qui est valor expr. $\frac{h^{\nu}}{b+b^{\prime}}\ (\mathrm{mod.}\ h^{\lambda})$\HistoricalNote{*)}{sive expr. $\frac{1}{\frac{b+b^{\prime}}{h^{\nu}}}\ (\mathrm{mod.}\ h^{\lambda-\nu})$ unde $B\equiv b-\frac{ch^{\varkappa-\nu}}{\frac{b+b^{\prime}}{h^{\nu}}}\equiv\frac{(D+bb^{\prime}):h^{\nu}}{(b+b^{\prime}):h^{\nu}}\ (\mathrm{mod.}\ A)$}. Si \textit{e. g.}\ quaeritur forma composita ex $(16,3,19)$ et $(8,1,37)$, est $h=2$, $\varkappa=4$, $\lambda=3$, $\nu=2$.
\SourceLeaf{271}
Hinc $A=8$, $\mathfrak{P}^{\prime\prime\prime}$ valor expr. $\frac{4}{4}\ (\mathrm{mod.}\ 8)$, qualis est $1$, unde $B=8k-73$, adeoque faciendo $k=9$, $B=-1$ atque $C=37$, sive $(8,-1,37)$ forma quaesita.

Propositis itaque formis quotcunque, quarum termini initiales omnes sunt potestates numerorum primorum, circumspiciendum erit, num aliquarum termini antecedentes sint potestates \textit{eiusdem} numeri primi, atque hae inter se respective per regulam modo traditam componendae. Hac ratione prodibunt formae, quarum termini primi etiamnum erunt potestates numerorum primorum, sed omnino diversorum; forma itaque ex his composita per observ. tertiam definiri poterit. \textit{E. g.}\ propositis formis $(3,1,47)$, $(4,0,35)$, $(5,0,28)$, $(16,2,9)$, $(9,7,21)$, $(16,6,11)$, ex prima et quinta conflatur forma $(27,7,7)$; ex secunda et quarta confit $(16,-6,11)$, ex hac et sexta $(1,0,140)$, quae negligi potest. Supersunt itaque $(5,0,28)$, $(27,7,7)$, ex quibus producitur $(135,-20,4)$, cuius loco assumi potest proprie aequivalens $(4,0,35)$. Haec itaque est resultans ex compositione sex propositarum.

Ceterum ex hoc fonte plura alia artificia in applicatione utilia hauriri possunt; sed ne nimis longi fiamus, uberiorem huius rei tractationem supprimimus, ad alia difficiliora properantes.

\Needspace{8\baselineskip}
\Article{244}
Si per formam aliquam $f$ repraesentari potest numerus $a$, per formam $f^{\prime}$ numerus $a^{\prime}$, atque forma $F$ in $ff^{\prime}$ est transformabilis: nullo negotio perspicitur, productum $aa^{\prime}$ per formam $F$ repraesentabile fore. Hinc statim sequitur, quando determinantes harum formarum sint negativi, formam $F$ positivam fore, si vel utraque $f$, $f^{\prime}$ sit positiva vel utraque negativa; contra $F$ fieri negativam, si altera formarum $f$, $f^{\prime}$ sit positiva altera negativa. Subsistamus in eo imprimis casu, quem in art. praec. consideravimus, ubi $F$ ex $f$, $f^{\prime}$ composita est. atque $f$, $f^{\prime}$ et $F$ eundem determinantem $D$ habent. Supponamus insuper, repraesentationes numerorum $a$, $a^{\prime}$ per formas $f$, $f^{\prime}$ fieri per valores indeterminatarum inter se primos, atque priorem pertinere ad valorem $b$ expressionis $\surd D\ (\mathrm{mod.}\ a)$, posteriorem ad valorem $b^{\prime}$ expr. $\surd D\ (\mathrm{mod.}\ a^{\prime})$, ponaturque $bb-D=ac$, $b^{\prime}b^{\prime}-D=a^{\prime}c^{\prime}$. Tunc per art. 168 formae $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ proprie aequivalebunt formis $f$, $f^{\prime}$; quare $F$ etiam ex illis duabus formis composita erit. Sed ex iisdem formis composita erit forma $(A,B,C)$, si, posito numerorum $a$, $a^{\prime}$, $b+b^{\prime}$ divisore communi maximo $=\mu$, statuitur $A=\frac{aa^{\prime}}{\mu\mu}$, $B\equiv b$ et $b^{\prime}$ sec. modulos $\frac{a}{\mu}$, $\frac{a^{\prime}}{\mu}$. resp.,

%% ---- begin sections/source/physical272_281.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{272}
$AC=BB-D$; quare haec forma proprie aequivalebit formae $F$. Iam per formam $Axx+2Bxy+Cyy$ repraesentatur numerus $aa^{\prime}$, faciendo $x=\mu$, $y=0$, quorum valorum divisor comm. max. est $\mu$; quare $aa^{\prime}$ etiam per formam $F$ repraesentari poterit ita ut valores indeterminatarum habeant divisorem communem maximum $\mu$ (art.~166). Quoties igitur evadit $\mu=1$, $aa^{\prime}$ per formam $F$ repraesentari poterit tribuendo indeterminatis valores inter se primos, repraesentatioque haec pertinebit ad valorem $B$ expr.\ $\surd D$ (mod.\ $aa^{\prime}$), ipsis $b$, $b^{\prime}$ secundum modulos $a$, $a^{\prime}$ resp.\ congruum. Conditio $\mu=1$ semper locum habet, quando $a$, $a^{\prime}$ inter se primi sunt; generaliter autem, quando div.\ comm.\ max.\ ipsorum $a$, $a^{\prime}$ ad $b+b^{\prime}$ est primus.

\Needspace{11\baselineskip}
\begin{center}
\textit{Compositio ordinum.}
\end{center}

\Article{245}
\textsc{Theorema.} \textit{Si forma $f$ ad eundem ordinem referenda est ut $g$, similiterque $f^{\prime}$ est ex eodem ordine ut $g^{\prime}$: forma $F$ ex $f$, $f^{\prime}$ composita eundem determinantem habebit ex eodemque ordine erit ut forma $G$ ex $g$, $g^{\prime}$ composita.}

\textit{Dem.} Sint formae $f,f^{\prime},F=(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$, $(A,B,C)$ resp., ipsarumque determinantes $=d,d^{\prime},D$. Porro sit numerorum $a,2b,c$ div.\ comm.\ max.\ $=m$; numerorum $a,b,c$ div.\ comm.\ max.\ $=\mathfrak{m}$; similesque significationes habeant $m^{\prime}$, $\mathfrak{m}^{\prime}$ respectu formae $f^{\prime}$, et $M$, $\mathfrak{M}$ respectu formae $F$. Tunc ordo formae $f$ determinabitur per numeros $d,m,\mathfrak{m}$, unde iidem numeri etiam pro forma $g$ valebunt; eadem ratione numeri $d^{\prime},m^{\prime},\mathfrak{m}^{\prime}$ idem erunt pro forma $g^{\prime}$ quod sunt pro forma $f^{\prime}$. Iam per art.~235, numeri $D,M,\mathfrak{M}$ determinati sunt per $d,d^{\prime},m,m^{\prime},\mathfrak{m},\mathfrak{m}^{\prime}$; scilicet erit $D$ divisor communis maximus ipsorum $dm^{\prime}m^{\prime}$, $d^{\prime}mm$; $M=mm^{\prime}$; atque $\mathfrak{M}=\mathfrak{m}\mathfrak{m}^{\prime}$ (si simul $m=\mathfrak{m}$, $m^{\prime}=\mathfrak{m}^{\prime}$) vel $=2\mathfrak{m}\mathfrak{m}^{\prime}$ (si $m=2\mathfrak{m}$, aut $m^{\prime}=2\mathfrak{m}^{\prime}$). Quae proprietates ipsorum $D,M,\mathfrak{M}$, quum inde sequantur, quod $F$ ex $f,f^{\prime}$ composita est: facile perspicitur, $D,M$ et $\mathfrak{M}$ etiam pro forma $G$ valere, adeoque $G$ esse ex eodem ordine ut $F$. \textit{Q.~E.~D.}

Ex hac ratione ordinem in quo est forma $F$, compositum dicemus ex ordinibus in quibus sunt formae $f,f^{\prime}$. Ita \textit{e.~g.}\ ex duobus ordinibus proprie primitivis semper compositus est similis ordo; ex proprie primitivo et improprie primitivo, improprie primitivus. --- Simili modo intelligendum est, si ordo aliquis ex pluribus aliis ordinibus compositus vocabitur.
\Needspace{11\baselineskip}
\SourceLeaf{273}
\begin{center}
\textit{Compositio generum.}
\end{center}

\Article{246}
\textsc{Problema.} \textit{Propositis duabus formis primitivis quibuscunque $f,f^{\prime}$, ex quarum compositione oritur $F$: ex generibus ad quae pertinent $f,f^{\prime}$ definire genus ad quod referenda erit $F$.}

\textit{Sol.} I. Consideremus primo eum casum ubi ad minimum una formarum $f,f^{\prime}$ e.~g.\ prior est proprie primitiva, designemusque determinantes formarum $f,f^{\prime},F$ per $d,d^{\prime},D$. Tunc $D$ erit divisor communis maximus numerorum $dm^{\prime}m^{\prime}$, $d^{\prime}$, ubi $m^{\prime}$ est aut $1$ aut $2$, prout forma $f^{\prime}$ est proprie aut improprie primitiva; $F$ autem in casu illo pertinebit ad ordinem proprie primitivum, in hoc ad improprie primitivum. Iam genus formae $F$ definietur per ipsius characteres particulares, nempe tum respectu singulorum divisorum primorum imparium ipsius $D$, tum, pro quibusdam casibus, respectu numerorum $4$ aut $8$. Hos igitur singulos determinare oportebit.

$1^{\circ}$. Si $p$ est divisor quicunque primus impar ipsius $D$, necessario etiam ipsos $d,d^{\prime}$ metietur, adeoque etiam inter characteres formarum $f,f^{\prime}$ occurrent ipsarum relationes ad $p$. Iam si per $f$ repraesentari potest numerus $a$, per $f^{\prime}$ numerus $a^{\prime}$: productum $aa^{\prime}$ repraesentari poterit per $F$. Si itaque tum per $f$, tum per $f^{\prime}$ repraesentari possunt residua quadratica ipsius $p$ (per $p$ non divisibilia), etiam per $F$ residua quadratica ipsius $p$ repraesentari poterunt, \textit{i.~e.}\ si utraque $f,f^{\prime}$ habet characterem $Rp$, forma $F$ eundem characterem habebit. Simili ratione $F$ habebit characterem $Rp$, si utraque $f,f^{\prime}$ habet characterem $Np$; contra $F$ habebit char.\ $Np$, si altera formarum $f,f^{\prime}$ habet $Rp$, altera $Np$.

$2^{\circ}$. Si in characterem integrum formae $F$ ingreditur relatio ad numerum $4$, talis relatio etiam in characteres formarum $f$, $f^{\prime}$ ingredi debet. Nam illud tunc tantummodo evenit, quando $D$ est $\equiv0$ aut $\equiv3$ (mod.\ $4$). Quando $D$ per $4$ est divisibilis, etiam $dm^{\prime}m^{\prime}$ et $d^{\prime}$ per $4$ divisibiles erunt, unde statim patet, $f^{\prime}$ non posse esse improprie primitivam, adeoque esse $m^{\prime}=1$; hinc tum $d$ tum $d^{\prime}$ per $4$ divisibiles erunt, et in utriusque characterem ingredietur relatio ad $4$. Quando $D\equiv3$ (mod.\ $4$), metietur $D$ ipsos $d,d^{\prime}$; quotientes erunt quadrata, adeoque etiam $d,d^{\prime}$ necessario vel $\equiv0$ vel $\equiv3$ (mod.\ $4$), et inter cha%
\SourceLeaf{274}%
racteres ipsarum $f,f^{\prime}$ relatio ad $4$. Hinc eodem modo ut in ($1^{\circ}$) sequitur, characterem formae $F$ fore $1,4$, si vel utraque $f,f^{\prime}$ habeat $1,4$ vel utraque $3,4$; contra characterem formae $F$ fore $3,4$, si altera formarum $f,f^{\prime}$ habeat $1,4$, altera $3,4$.

$3^{\circ}$. Quando $D$ per $8$ est divisibilis, etiam $d^{\prime}$ erit; hinc $f^{\prime}$ certo proprie primitiva, $m^{\prime}=1$ atque etiam $d$ per $8$ divisibilis; quare inter characteres formae $F$ aliquis e characteribus $1,8$; $3,8$; $5,8$; $7,8$ tunc tantum locum habere potest, si etiam in charactere tum formae $f$, tum formae $f^{\prime}$ talis relatio ad $8$ adest. Facile autem confirmatur eodem modo ut ante, characterem formae $F$ fore $1,8$, si $f$ et $f^{\prime}$ respectu ipsius $8$ eundem habeant; characterem formae $F$ fore $3,8$, si altera formarum $f,f^{\prime}$ habeat $1,8$ altera $3,8$, vel altera $5,8$ altera $7,8$; $F$ habere $5,8$, si $f,f^{\prime}$ habeant $1,8$ et $5,8$ vel $3,8$ et $7,8$; $F$ habere $.7,8$, si $f$ et $f^{\prime}$ habeant vel $1,8$ et $7,8$, vel $3,8$ et $5,8$.

$4^{\circ}$. Quando est $D\equiv2$ (mod.\ $8$), erit $d^{\prime}$ vel $\equiv0$ vel $\equiv2$ (mod.\ $8$), hinc $m^{\prime}=1$, adeoque etiam $d$ vel $\equiv0$ vel $\equiv2$ (mod.\ $8$); attamen uterque $d,d^{\prime}$ per $8$ divisibilis esse nequit, quoniam $D$ est divisor communis \textit{maximus} ipsorum. Quare in eo tantum casu alteruter characterum $1\text{ \textit{et} }7,8$; $3\text{ \textit{et} }5,8$, formae $F$ tribui debebit, ubi vel vtraque forma $f,f^{\prime}$ aliquem ex illis habet, vel altera aliquem ex illis, altera aliquem horum $1,8$; $3,8$; $5,8$; $7,8$. Hinc facile deducitur, characterem formae $F$ determinari per tabulam sequentem, si character in margine positus pertineat ad alteram formarum $f,f^{\prime}$, ad alteram vero character in facie:
\[
\begin{array}{||c||c|c||}
\hline\hline
 & 1\text{ \textit{et} }7,8 & 3\text{ \textit{et} }5,8 \\
 & \text{vel }1,8 & \text{vel }3,8 \\
 & \text{vel }7,8 & \text{vel }5,8 \\
\hline\hline
1\text{ \textit{et} }7,8 & 1\text{ \textit{et} }7,8 & 3\text{ \textit{et} }5,8 \\
\hline
3\text{ \textit{et} }5,8 & 3\text{ \textit{et} }5,8 & 1\text{ \textit{et} }7.8 \\
\hline\hline
\end{array}
\]

$5^{\circ}$. Eodem modo probatur, ipsi $F$ tribui non posse alterutrum characterum $1\text{ \textit{et} }3,8$; $5\text{ \textit{et} }7,8$, nisi etiam aliquis ex iisdem saltem uni formarum $f,f^{\prime}$ competat, alterique vel aliquis ex iisdem, vel aliquis ex his $1,8$; $3,8$; $5,8$; $7,8$.
\SourceLeaf{275}
Et quidem character formae $F$ determinabitur per hanc tabulam, in cuius margine et facie sunt characteres formarum $f,f^{\prime}$
\[
\begin{array}{||c||c|c||}
\hline\hline
 & 1\text{ \textit{et} }3,8 & 5\text{ \textit{et} }7,8 \\
 & \text{vel }1,8 & \text{vel }5,8 \\
 & \text{vel }3,8 & \text{vel }7,8 \\
\hline\hline
1\text{ \textit{et} }3,8 & 1\text{ \textit{et} }3,8 & 5\text{ \textit{et} }7,8 \\
\hline
5\text{ \textit{et} }7,8 & 5\text{ \textit{et} }7,8 & 1\text{ \textit{et} }3.8 \\
\hline\hline
\end{array}
\]

II. Si utraque forma $f,f^{\prime}$ est improprie primitiva, erit $D$ divisor communis maximus numerorum $4d.\ 4d^{\prime}$, sive $\frac{1}{4}D$ div.\ comm.\ maximus numerorum $d.\ d^{\prime}$. Hinc facile sequitur, tum $d$, tum $d^{\prime}$, tum $\frac{1}{4}D$ fore $\equiv1$ (mod.\ $4$). Ponendo autem $F=(A,B,C)$, div.\ comm.\ max.\ numerorum $A,B,C$ erit $=2$. et div.\ comm.\ max.\ numerorum $A,2B,C$ erit $4$. Quare $F$ erit forma derivata ex improprie primitiva $(\frac{1}{2}A,\frac{1}{2}B,\frac{1}{2}C)$, cuius determinans erit $\frac{1}{4}D$, et cuius genus determinabit genus formae $F$. Character autem illius formae, tamquam improprie primitivae, relationes ad $4$ vel $8$ non implicabit, sed tantummodo relationes ad singulos divisores primos impares ipsius $\frac{1}{4}D$. Iam quum omnes hi divisores manifesto etiam ipsos $d,d^{\prime}$ metiantur, atque semissis cuiusvis producti duorum factorum. quorum alter per $f$ alter per $f^{\prime}$ est repraesentabilis, per formam $(\frac{1}{2}A.\ \frac{1}{2}B,\frac{1}{2}C)$ repraesentari possit: facile perspicietur, characterem huius formae respectu cuiusvis numeri primi imparis $p$ ipsum $\frac{1}{4}D$ metientis fore $Rp$, \textit{tum} si fuerit $2Rp$ atque formae $f,f^{\prime}$ respectu ipsius $p$ eundem characterem habeant. \textit{tum} si fuerit $2Np$ atque characteres formarum $f,f^{\prime}$ respectu ipsius $p$ oppositi; contra characterem illius formae fore $Np$, \textit{tum} si $f,f^{\prime}$ habeant characteres aequales respectu ipsius $p$ atque sit $2Np$, \textit{tum} si $f,f^{\prime}$ habeant oppositos atque sit $2Rp$.

\Needspace{8\baselineskip}
\Article{247}
Ex solutione problematis praec.\ manifestum est, si $g$ sit forma primitiva ex eodem ordine et genere ut $f$, nec non $g^{\prime}$ forma primitiva ex eodem ordine et genere ut $f^{\prime}$: formam ex $g$ et $g^{\prime}$ compositam ad idem genus pertinere, ad quod pertineat forma ex $f$ et $f^{\prime}$ composita. Hinc sponte sequitur significatio \textit{generis}
\SourceLeaf{276}
ex duobus aliis generibus (sive etiam pluribus) \textit{compositi}. Porro ibinde patet, si $f,f^{\prime}$ eundem determinantem habeant atque $f$ sit forma e genere principali, $F$ vero ex $f$ et $f^{\prime}$ composita: $F$ fore ex eodem genere ut $f^{\prime}$; quocirca genus principale in compositione cum aliis generibus eiusdem determinantis semper omitti poterit. Si vero reliquis manentibus $f$ non est e genere principali, $f^{\prime}$ autem forma primitiva: $F$ certo erit ex alio genere quam $f^{\prime}$. Denique si $f,f^{\prime}$ sunt formae proprie primitivae eiusdem generis, $F$ erit e genere principali; si vero $f,f^{\prime}$ sunt ambae proprie primitivae eiusdem determinantis, sed e diversis generibus, $F$ ad genus principale pertinere non poterit. Quodsi itaque forma quaecunque proprie primitiva \textit{cum se ipsa} componitur, forma inde resultans, quae etiam proprie primitiva eiusdemque determinantis erit, necessario ad genus principale pertinebit.

\Needspace{8\baselineskip}
\Article{248}
\textsc{Problema.} \textit{Propositis duabus formis quibuscunque $f,f^{\prime}$, e quibus composita est $F$: e generibus formarum $f,f^{\prime}$ definire genus formae $F$.}

\textit{Sol.} Sit $f=(a,b,c)$, $f^{\prime}=(a^{\prime},b^{\prime},c^{\prime})$, $F=(A,B,C)$, porro $\mathfrak{m}$ div.\ comm.\ max.\ numerorum $a,b,c$, atque $\mathfrak{m}^{\prime}$ div.\ comm.\ max.\ numerorum $a^{\prime},b^{\prime},c^{\prime}$, ita ut $f,f^{\prime}$ sint derivatae e primitivis $(\frac{a}{\mathfrak{m}},\allowbreak \frac{b}{\mathfrak{m}},\allowbreak \frac{c}{\mathfrak{m}})$, $(\frac{a^{\prime}}{\mathfrak{m}^{\prime}},\allowbreak \frac{b^{\prime}}{\mathfrak{m}^{\prime}},\allowbreak \frac{c^{\prime}}{\mathfrak{m}^{\prime}})$, quas denotabimus per $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ resp. Iam si saltem una formarum $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ est proprie primitiva, divisor comm.\ max.\ numerorum $A,B,C$ erit $\mathfrak{m}\mathfrak{m}^{\prime}$, adeoque $F$ derivata e forma primitiva $(\frac{A}{\mathfrak{m}\mathfrak{m}^{\prime}},\allowbreak \frac{B}{\mathfrak{m}\mathfrak{m}^{\prime}},\allowbreak \frac{C}{\mathfrak{m}\mathfrak{m}^{\prime}})\ldots\mathfrak{F}$, unde patet, genus formae $F$ pendere a genere formae $\mathfrak{F}$. Sed facile perspicietur, $\mathfrak{F}$ per eandem substitutionem transire in $\mathfrak{f}\mathfrak{f}^{\prime}$, per quam $F$ transeat in $ff^{\prime}$, adeoque $\mathfrak{F}$ ex $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ esse compositam, ipsiusque genus per problema art.~246 determinari posse. --- Si vero utraque $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ est improprie primitiva, divisor c.~m.\ numerorum $A,B,C$ erit $2\mathfrak{m}\mathfrak{m}^{\prime}$, formaque $\mathfrak{F}$ etiamnum ex $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ composita et manifesto e proprie primitiva $(\frac{A}{2\mathfrak{m}\mathfrak{m}^{\prime}},\allowbreak \frac{B}{2\mathfrak{m}\mathfrak{m}^{\prime}},\allowbreak \frac{C}{2\mathfrak{m}\mathfrak{m}^{\prime}})$ derivata. Huius itaque formae genus determinari poterit per art.~246; et quum $F$ ex eadem forma derivata sit, ipsius genus hinc sponte innotescit.

Ex hac solutione manifestum est, theorema in art.\ praec.\ pro formis primitivis explicatum, scilicet \textit{si $f^{\prime},g^{\prime}$ sint ex iisdem generibus resp.\ ut $f,g$, formam ex $f^{\prime},g^{\prime}$ compositam ex eodem genere fore, ex quo sit forma ex $f,g$ composita}, generaliter pro formis quibuscunque valere.
\Needspace{11\baselineskip}
\SourceLeaf{277}
\begin{center}
\textit{Compositio classium.}
\end{center}

\Article{249}
\textsc{Theorema.} \textit{Si formae $f,f^{\prime}$ sunt ex iisdem ordinibus generibus et classibus ut $g,g^{\prime}$ resp.: forma ex $f$ et $f^{\prime}$ composita ex eadem classe erit ut forma ex $g$ et $g^{\prime}$ composita.}

Ex hoc theoremate (cuius veritas ex art.~239 protinus sequitur) sponte patebit significatio \textit{classis e duabus classibus datis} sive etiam \textit{e pluribus compositae}.

Si classis quaecunque $K$ cum classe principali componitur, classis $K$ ipsa prodibit sive classis principalis in compositione cum aliis classibus eiusdem determinantis negligi potest. Ex compositione duarum classium oppositarum proprie primitivarum semper oritur classis principalis eiusdem determinantis (v.\ art.~243). Quum itaque quaevis classis anceps sibi ipsa opposita sit: ex compositione cuiusvis classis ancipitis proprie primitivae cum se ipsa classis principalis eiusdem determinantis provenit.

Propositio ultima etiam conversa valet: scilicet \textit{si ex compositione classis proprie primitivae $K$ cum se ipsa provenit classis principalis $H$ eiusdem determinantis, $K$ necessario erit classis anceps.} Si enim $K^{\prime}$ est classis opposita ipsi $K$, e tribus classibus $K,K,K^{\prime}$ composita erit eadem classis quae oritur ex $H$ et $K^{\prime}$; ex illis provenit $K$ (quoniam $K$ et $K^{\prime}$ producunt $H$, haec cum $K$ ipsam $K$), ex his $K^{\prime}$; quare $K$ cum $K^{\prime}$ coincidet eritque adeo classis anceps.

Porro notetur propositio haec: \textit{Si classes $K,L$ oppositae sunt classibus $K^{\prime},L^{\prime}$ resp.: classis ex $K$ et $L$ composita classi ex $K^{\prime}$ et $L^{\prime}$ compositae erit opposita.} Sint formae $f,g,f^{\prime},g^{\prime}$ resp.\ e classibus $K,L,K^{\prime},L^{\prime}$; forma $F$ composita ex $f,g$, atque $F^{\prime}$ composita ex $f^{\prime},g^{\prime}$. Quum $f^{\prime}$ ipsi $f$, atque $g^{\prime}$ ipsi $g$ improprie aequivaleant, $F$ autem composita sit ex utraque $f,g$ directe: $F$ etiam ex $f^{\prime},g^{\prime}$ composita erit, sed ex utraque inverse. Quare forma quaecunque, quae ipsi $F$ improprie aequivalet, composita erit ex $f^{\prime},g^{\prime}$ directe adeoque ipsi $F^{\prime}$ proprie aequivalebit (artt.~238.~239), unde $F,F^{\prime}$ improprie aequivalebunt, classesque ad quas pertinent, oppositae erunt.

Hinc sequitur, si classis anceps $K$ cum classe ancipite $L$ componatur. semper prodire classem ancipitem. Nam opposita erit classi, quae composita est e classibus ipsis $K,L$ oppositis, adeoque sibi ipsi, quoniam hae classes sibi ipsae sunt oppositae.

\SourceLeaf{278}
Denique observamus, si propositae sint classes duae quaecunque $K,L$ eiusdem determinantis, quarum prior sit proprie primitiva, semper inveniri posse classem $M$ eiusdem determinantis, ex qua atque $K$ composita sit $L$. Manifesto hoc obtinetur, accipiendo pro $M$ classem quae composita est ex $L$ atque classe ipsi $K$ opposita; simul perspicietur facillime, hanc classem esse unicam quae hac proprietate sit praedita, sive classes diversas eiusdem det.\ cum eadem classe pr.\ prim.\ compositas producere classes diversas.

Classium compositio commode per signum additionis, $+$, denotari potest, sicuti classium identitas per signum aequalitatis. In his signis propositio modo tradita exhiberi potest ita: Si $K^{\prime}$ est classis opposita ipsi $K$, erit $K+K^{\prime}$ classis principalis eiusdem determinantis, unde $K+K^{\prime}+L=L$; posita itaque $K^{\prime}+L=M$, erit $K+M=L$, uti desiderabatur; si vero praeter $M$ alia $M$ daretur eadem proprietate praedita, sive $K+M^{\prime}=L$, foret $K+K^{\prime}+M^{\prime}=L+K^{\prime}=M$, unde $M^{\prime}=M$. --- Si plures classes identicae componuntur, hoc (ad instar multiplicationis) denotari potest praefigendo ipsarum numerum, ita ut $2K$ idem designet ut $K+K$, $3K$ idem ut $K+K+K$ etc. Eadem signa etiam ad formas transferri possent, ita ut $(a,b,c)+(a^{\prime},b^{\prime},c^{\prime})$ designaret formam ex $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ compositam: sed ne vel species ambiguitatis oriri possit, hac abbreviatione abstinere malumus, praesertim quod tali signo $\surd M(a,b,c)$ significationem peculiarem iam tribuimus. --- Classem $2K$ ex \textit{duplicatione} classis $K$ oriri dicemus, classem $3K$ ex \textit{triplicatione} etc.

\Needspace{8\baselineskip}
\Article{250}
Si $D$ est numerus per $mm$ divisibilis (ubi ipsum $m$ positivum supponimus): dabitur ordo formarum determinantis $D$ ex ordine proprie primitivo determinantis $\frac{D}{mm}$ derivatus (sive \textit{duo}, quando $D$ est negativus, nempe positivus et negativus); manifesto forma $(m,0,-\frac{D}{m})$ ad illum ordinem pertinebit (scilicet ad positivum) meritoque tamquam \textit{forma simplicissima} in eo considerari potest (sicuti $(-m,0,\frac{D}{m})$ erit simplicissima in ordine negativo quando $D$ neg.). Si insuper est $\frac{D}{mm}\equiv1$ (mod.\ $4$), dabitur etiam ordo formarum det.\ $D$ ex improprie primitivo det.\ $\frac{D}{mm}$ derivatus, ad quem manifesto forma $(2m,m,\frac{mm-D}{2m})$ pertinebit et pro simplicissima in eodem habebitur. (Quando $D$ est neg., rursus duo ordines dabuntur et in negativo forma $(-2m,-m,\frac{D-mm}{2m})$ pro simplicissima habebitur). Ita \textit{e.~g.}, si etiam eum casum ubi $m=1$ huc referre lubet, in quatuor ordinibus
\SourceLeaf{279}
formarum det.\ $45$ sequentes erunt simplicissimae $(1,0,-45)$, $(2,1,-22)$. $(3,0,-15)$, $(6,3,-6)$. Quibus ita intellectis, offert se

\textsc{Problema.} \textit{Proposita forma quacunque $F$ ex ordine $O$, invenire formam proprie primitivam (positivam) eiusdem determinantis, ex cuius compositione cum forma in $O$ simplicissima oriatur $F$.}

\textit{Sol.} Sit forma $F=(ma,mb,mc)$ derivata e primitiva $f=(a,b,c)$ cuius determinans $=d$, supponamusque \textit{primo}, $f$ esse proprie primitivam. Primo observamus, si forte $a$ ad $2dm$ non sit primus, certo dari alias formas ipsi $(a,b,c)$ proprie aequivalentes, quarum termini primi hac proprietate sint praediti. Nam per art.~228 dantur numeri ad $2dm$ primi per formam illam repraesentabiles; sit talis numerus $a^{\prime}=a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma$, supponamusque, (quod licet), $\alpha,\gamma$ esse inter se primos; tum, acceptis $\beta,\delta$ ita ut fiat $\alpha\delta-\beta\gamma=1$, transeat $f$ per substitutionem $\alpha,\beta,\gamma,\delta$ in formam $(a^{\prime},b^{\prime},c^{\prime})$, quae illi proprie aequivalebit et proprietate praescripta erit praedita. Iam quum etiam $F$ et $(a^{\prime}m,b^{\prime}m,c^{\prime}m)$ proprie aequivaleant, facile perspicietur, sufficere eum casum considerare ubi $a$ ad $2dm$ sit primus. Tunc $(a,bm,cmm)$ erit forma proprie primitiva (si enim $a,2bm,cmm$ divisorem communem haberent, hunc etiam $2dm=2bbm-2acm$ implicaret) eiusdem determinantis ut $F$, confirmaturque facile, $F$ transmutari in productum e forma $(m,0,-dm)$, quae, nisi $F$ est forma negativa, erit simplicissima ordinis $O$, in $(a,bm,cmm)$ per substitutionem $1,0,-b,-cm;\ 0,m,a,bm$, unde per criterium in obs.~4. art.~235 concluditur, $F$ ex $(m,0,-dm)$ et $(a,bm,cmm)$ esse compositam. Quando autem $F$ est forma negativa, transibit in productum e forma simplicissima eiusdem ordinis $(-m,0,dm)$ in positivam $(-a,bm,-cmm)$ per substitutionem $1,0,b,-cm;\ 0,-m,-a,bm$, adeoque ex ipsis erit composita.

\textit{Secundo}, si $f$ est forma improprie primitiva, supponere licebit $\frac{1}{2}a$ ad $2dm$ esse primum; si enim haec proprietas in forma $f$ locum nondum habet, inveniri potest forma ipsi $f$ proprie aequivalens et hac proprietate praedita. Hinc autem sequitur facile, $(\frac{1}{2}a,bm,2cmm)$ esse formam proprie primitivam eiusdem determinantis ut $F$; aeque facile confirmatur, $F$ transire in productum e formis
\[
(\pm2m,\pm m,\pm\tfrac{1}{2}(m-dm)),\quad
(\pm\tfrac{1}{2}a,bm,\pm2cmm)
\]
per substitutionem
\SourceLeaf{280}
\[
1,0,\tfrac{1}{2}(1\mp b),-cm;\quad 0,\pm2m,\pm\tfrac{1}{2}a,(b\pm1)m
\]
ubi signa inferiora accipienda sunt quando $F$ est forma negativa, superiora in casibus reliquis, adeoque ex his duabus formis esse compositam, quarum prior erit simplicissima ordinis $O$, posterior forma proprie primitiva (positiva).

\Needspace{8\baselineskip}
\Article{251}
\textsc{Problema.} \textit{Propositis duabus formis $F,f$ eiusdem determinantis $D$ et ad eundem ordinem $O$ pertinentibus: invenire formam proprie primitivam determinantis $D$, quae cum $f$ composita producat $F$.}

\textit{Sol.} Sit $\varphi$ forma simplicissima ordinis $O$; $\mathfrak{F}$, $\mathfrak{f}$ formae proprie primitivae det.\ $D$, quae cum $\varphi$ compositae producant ipsas $F.\ f$ resp.; denique $f^{\prime}$ forma proprie primitiva, quae cum $\mathfrak{f}$ composita producat $\mathfrak{F}$. Tunc forma $F$ composita erit e tribus formis $\varphi,\mathfrak{f},f^{\prime}$, sive e duabus $f,f^{\prime}$. \textit{Q.~E.~I.}

Quaevis itaque classis ordinis dati considerari potest tamquam composita ex quacunque classe data eiusdem ordinis et aliqua classe proprie primitiva eiusdem determinantis.

\Needspace{11\baselineskip}
\begin{center}
\textit{Pro determinante dato in singulis generibus eiusdem ordinis contentae sunt classes aeque multae.}
\end{center}

\Article{252}
\textsc{Theorema.} \textit{Pro determinante dato in singulis generibus eiusdem ordinis contentae sunt classes aeque multae.}

\textit{Dem.} Pertineant genera $G$ et $H$ ad eundem ordinem, constet $G$ ex $n$ classibus $K,K^{\prime},K^{\prime\prime}\ldots K^{n-1}$, sitque $L$ classis aliqua e genere $H$. Investigetur per art.\ praec.\ classis proprie primitiva $M$ eiusdem determinantis, ex cuius compositione cum $K$ prodeat $L$, designenturque classes quae oriuntur ex compositione classis $M$ cum $K^{\prime},K^{\prime\prime}\ldots K^{n-1}$ resp.\ per $L^{\prime},L^{\prime\prime}\ldots L^{n-1}$. Tunc ex obs.\ ultima art.~249 sequitur, omnes classes $L,L^{\prime},L^{\prime\prime}\ldots L^{n-1}$ esse diversas, et per art.~248 omnes pertinebunt ad genus idem, \textit{i.~e.}\ ad genus $H$. Denique perspicietur facile, $H$ alias classes praeter has continere non posse, quum quaevis classis generis $H$ tamquam composita considerari possit ex $M$ et alia classe eiusdem determinantis, quae necessario semper erit e genere $G$. Quocirca $H$ perinde ut $G$ continet $n$ classes diversas. \textit{Q.~E.~D.}
\Needspace{11\baselineskip}
\SourceLeaf{281}
\begin{center}
\textit{Comparantur multitudines classium in singulis generibus ordinum diversorum contentarum.}
\end{center}

\Article{253}
Theorema praecedens supponit ordinis identitatem neque ad ordines diversos est extendendum. Ita \textit{e.~g.}\ pro determinante $-171$ dantur $20$ classes positivae, quae reducuntur ad quatuor ordines: in ordine proprie primitivo duo continentur genera, utrumque sex classes complectitur; in ordine impr.\ primitivo duo genera quatuor classes possident, singula binas; in ordine derivato ex O.\ proprie prim.\ det.\ $-19$ unicum est genus tres classes complectens; denique O.\ derivatus ex impr.\ prim.\ det.\ $-19$ unicum genus habet ex una classe constans; perinde se habent classes negativae. Operae itaque pretium est, in principium generale inquirere, a quo nexus inter multitudines classium in diversis ordinibus pendeat. Supponamus, $K,L$ esse duas classes ex eodem ordine (positivo) $O$ determinantis $D$, atque $M$ classem proprie primitivam eiusdem det., ex cuius compositione cum $K$ oriatur $L$, qualis per art.~251 semper potest assignari. Iam in quibusdam casibus fieri potest, ut $M$ sit \textit{unica} classis pr.\ primitiva, quae cum $K$ composita producat $L$; in aliis plures classes diversae pr.\ primitivae exstare possunt hac proprietate praeditae. Supponamus generaliter, dari $r$ huiusmodi classes pr.\ primitivas, $M,M^{\prime},M^{\prime\prime}\ldots M^{r-1}$, quae singulae cum $K$ compositae producant eandem classem $L$, designemusque illarum complexum per $W$. Porro sit $L^{\prime}$ alia classis ordinis $O$ (a classe $L$ diversa), atque $N^{\prime}$ classis pr.\ prim.\ det.\ $D$, quae cum $L$ composita efficiat $L^{\prime}$, designeturque complexus classium $N^{\prime}+M,N^{\prime}+M^{\prime},N^{\prime}+M^{\prime\prime}\ldots N^{\prime}+M^{r-1}$ (quae omnes erunt proprie primitivae et inter se diversae) per $W^{\prime}$. Tunc perspicietur facile, $K$ cum classe quacunque ex $W^{\prime}$ compositam producere $L^{\prime}$, unde concluditur, $W$ et $W^{\prime}$ nullam classem communem habere; praeterea nullo negotio comprobatur, nullam classem pr.\ primitivam in complexu $W^{\prime}$ non contentam dari, quae cum $K$ composita producat ipsam $L^{\prime}$. Eodem modo patet, si $L^{\prime\prime}$ sit alia classis ordinis $O$ a classibus $L,L^{\prime}$ diversa, dari $r$ formas pr.\ primitivas tum inter se tum a formis $W,W^{\prime}$ diversas, quae singulae cum $K$ compositae ipsam $L^{\prime\prime}$ producant, et perinde res se habebit pro omnibus reliquis classibus ordinis $O$. Quoniam vero quaevis classis pr.\ prim.\ (positiva) determinantis $D$ cum $K$ composita classem ordinis $O$ producit, facile hinc colligitur, si multitudo omnium classium ordinis $O$ sit $n$, multitudinem omnium classium proprie primitivarum (positivarum) eiusdem determinantis fore $rn$. 

%% ---- begin sections/source/physical282_291.tex (inlined; the line after its last line continues the line that input it)
Ha\SourceLeaf{282}%
bemus itaque regulam generalem: Denotantibus \(K\), \(L\) classes quascunque ordinis \(O\), atque \(r\) multitudinem classium proprie primitivarum diversarum eiusdem determinantis, quae singulae cum \(K\) compositae ipsam \(L\) producunt, multitudo omnium classium in ordine proprie primitivo (positivo) \(r\) vicibus maior erit quam multitudo classium ordinis \(O\).

Quum classes \(K\), \(L\) in ordine \(O\) omnino ad libitum assumi possint, etiam classes identicas accipere licebit, et quidem e re erit ea classe uti. in qua continetur forma huius ordinis simplicissima. Quam itaque pro \(K\) et \(L\) assumendo, res eo reducta est, ut omnes classes proprie primitivae assignentur, quae cum \(K\) compositae ipsam \(K\) reproducant. Huc via sternitur per sequens

\Needspace{8\baselineskip}
\Article{254}
\textsc{Theorema.} \textit{Si \(F=(A,B,C)\) est forma simplicissima ordinis \(O\) determinantis \(D\), atque \(f=(a,b,c)\) forma proprie primitiva eiusdem determinantis: per hanc formam \(f\) repraesentari poterit numerus \(AA\), si \(F\) oritur per compositionem formarum \(f\), \(F\); et vice versa \(F\) ex se ipsa atque \(f\) composita erit, si \(AA\) per \(f\) repraesentari potest.}

\textit{Dem.} I. Si \(F\) in productum \(fF\) transit per substitutionem \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime\prime\prime};\allowbreak \ q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime},\allowbreak q^{\prime\prime\prime}\); ex art. 235 habemus
\[
\begin{gathered}A(aq^{\prime\prime}q^{\prime\prime}-2bqq^{\prime\prime}+cqq)=A^3,\quad\text{unde}\\ AA=aq^{\prime\prime}q^{\prime\prime}-2bqq^{\prime\prime}+cqq.\quad\textit{Q. E. P.}\end{gathered}
\]

II. Si \textit{supponitur}, \(AA\) per \(f\) repraesentari posse, designentur valores indeterminatarum per quos hoc efficitur per \(q^{\prime\prime}\). \(-q\), sive sit \(AA=aq^{\prime\prime}q^{\prime\prime}-2bqq^{\prime\prime}+cqq\), ponaturque
\[
\begin{aligned}
q^{\prime\prime}a-q(b+B)&=Ap,\\ -qC&=Ap^{\prime},\\ q^{\prime\prime}(b-B)-qc&=Ap^{\prime\prime}\\ -q^{\prime\prime}C&=Ap^{\prime\prime\prime},\\ q^{\prime\prime}a-q(b-B)&=Aq^{\prime},\\ q^{\prime\prime}(b+B)-qc&=Aq^{\prime\prime\prime}
\end{aligned}
\]
Quo facto, facile confirmatur, \(F\) transire in productum \(fF\) per substitutionem \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime\prime\prime};\allowbreak \ q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime},\allowbreak q^{\prime\prime\prime}\). atque adeo ex \(f\) et \(F\) compositam esse, si modo omnes numeri \(p\), \(p^{\prime}\) etc. sint integri. Iam per descriptionem formae simplicissimae, \(B\) est vel \(0\) vel \(\frac12 A\), adeoque \(\frac{2B}{A}\) integer; indidem patet, \(\frac{C}{A}\) semper esse integrum. Hinc \(q^{\prime}-p\), \(p^{\prime}\), \(q^{\prime\prime\prime}-p^{\prime\prime}\), \(p^{\prime\prime\prime}\) erunt integri, superestque adeo tantummodo, ut probetur \(p\) et \(p^{\prime\prime}\) esse integros. Fit autem
\SourceLeaf{283}
\[
pp+\frac{2pqB}{A}=a-\frac{qqC}{A},\quad p^{\prime\prime}p^{\prime\prime}+\frac{2p^{\prime\prime}q^{\prime\prime}B}{A}=c-\frac{q^{\prime\prime}q^{\prime\prime}C}{A}
\]
quamobrem si \(B=0\), fit
\[
pp=a-\frac{qqC}{A},\quad p^{\prime\prime}p^{\prime\prime}=c-\frac{q^{\prime\prime}q^{\prime\prime}C}{A}
\]
et proin \(p,p^{\prime\prime}\) integri; si vero \(B=\frac12 A\), fit
\[
pp+pq=a-\frac{qqC}{A},\quad p^{\prime\prime}p^{\prime\prime}+p^{\prime\prime}q^{\prime\prime}=c-\frac{q^{\prime\prime}q^{\prime\prime}C}{A}
\]
unde aeque facile concluditur, \(p\) et \(p^{\prime\prime}\) in hoc quoque casu esse integros. Ex his colligitur, \(F\) ex \(f\) et \(F\) esse compositam. \textit{Q. E. S.}

\Needspace{8\baselineskip}
\Article{255}
Problema itaque eo reductum est, ut omnes classes proprie primitivas determinantis \(D\) assignare oporteat, per quarum formas repraesentari potest \(AA\). Manifesto \(AA\) repraesentari potest per quamvis formam, cuius terminus primus est vel \(AA\) vel quadratum partis aliquotae ipsius \(A\); vice versa autem, si \(AA\) repraesentari potest per formam \(f\), tribuendo ipsius indeterminatis valores \(\alpha e\), \(\gamma e\), quorum divisor communis maximus \(e\), forma \(f\) per substitutionem \(\alpha,\beta,\gamma,\delta\) transibit in formam, cuius terminus primus \(\frac{AA}{ee}\), formaque haec proprie aequivalebit formae \(f\), si \(\beta\), \(\delta\) ita accipiuntur ut fiat \(\alpha\delta-\beta\gamma=1\); unde patet, in quavis classe, per cuius formas repraesentari possit \(AA\), inveniri formas, quarum terminus primus sit \(AA\) vel quadratum partis aliquotae ipsius \(A\). Res itaque in eo versatur, ut omnes classes proprie primitivae det. \(D\) eruantur, in quibus huiusmodi formae occurrant, quod obtinetur sequenti modo: Sint \(a,a^{\prime},a^{\prime\prime}\) etc. omnes divisores (positivi) ipsius \(A\); investigentur omnes valores expr. \(\surd D\ (\mathrm{mod.}\,aa)\) inter \(0\) et \(aa-1\) incl. siti, qui sint \(b,b^{\prime},b^{\prime\prime}\) etc. statuaturque
\[
bb-D=aac,\quad b^{\prime}b^{\prime}-D=aac^{\prime},\quad b^{\prime\prime}b^{\prime\prime}-D=aac^{\prime\prime}\text{ etc.}
\]
complexus formarum \((aa,b,c)\), \((aa,b^{\prime},c^{\prime})\) etc. designetur per \(V\). Tunc facile perspicitur, in quavis classe det. \(D\), in qua occurrat forma, cuius terminus primus \(aa\), etiam aliquam formam ex \(V\) contentam esse debere. Simili modo eruantur omnes formae det. \(D\), quarum terminus primus \(a^{\prime}a^{\prime}\), medius inter \(0\) et \(a^{\prime}a^{\prime}-1\) incl. situs, designeturque ipsarum complexus per \(V^{\prime}\); eademque ratione sit \(V^{\prime\prime}\)
\SourceLeaf{284}
complexus similium formarum quarum terminus primus \(a^{\prime\prime}a^{\prime\prime}\) etc. Eiiciantur ex \(V,V^{\prime},V^{\prime\prime}\) etc. omnes formae, quae non sunt proprie primitivae, reducantur reliquae in classes, et, si forte plures adsint ad eandem classem pertinentes, in singulis classibus una tantum retineatur. Hoc modo omnes classes quaesitae habebuntur, eritque harum multitudo ad unitatem, ut multitudo omnium classium proprie primitivarum (positivarum) ad multitudinem classium in ordine \(O\).

\textit{Ex.} Sit \(D=-531\), atque \(O\) ordo positivus derivatus ex ordine improprie primitivo det. \(-59\), in quo forma simplicissima \((6,3,90)\) sive \(A=6\). Hic \(a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}\) erunt \(1,2,3,6\); \(V\) continebit formam \((1,0,531)\); \(V^{\prime}\) has \((4,1,133)\), \((4,3,135)\); \(V^{\prime\prime}\) has \((9,0,59)\), \((9,3,60)\), \((9,6,63)\); denique \(V^{\prime\prime\prime}\) has \((36,3,15)\), \((36,9,17)\), \((36,15,21)\), \((36,21,27)\), \((36,27,35)\), \((36,33,45)\): sed ex his duodecim formis sex sunt reiiciendae, puta ex \(V^{\prime\prime}\) secunda et tertia, ex \(V^{\prime\prime\prime}\) prima, tertia, quarta et sexta, quae omnes sunt formae derivatae; sex reliquae omnes ad classes diversas pertinere inveniuntur. Revera multitudo classium proprie primitivarum (positivarum) det. \(-531\) est \(18\), multitudoque classium impr. primitivarum (pos.) det. \(-59\) (sive multitudo classium det. \(-531\) ex his derivatarum) \(3\), adeoque illa ad hanc ut \(6\) ad \(1\).

\Needspace{8\baselineskip}
\Article{256}
Solutio haec per observationes sequentes generales adhuc magis illustrabitur.

I. Si ordo \(O\) est derivatus ex ordine proprie primitivo, metietur \(AA\) ipsum \(D\); si vero \(O\) est impr. primitivus vel ex impr. prim. derivatus, erit \(A\) par, \(D\) per \(\frac14 AA\) divisibilis et quotiens \(\equiv1\ (\mathrm{mod.}\,4)\). Hinc quadratum cuiusvis divisoris ipsius \(A\) metietur vel ipsum \(D\), vel saltem ipsum \(4D\), et in casu posteriori quotiens semper erit \(\equiv1\ (\mathrm{mod.}\,4)\).

II. Si \(aa\) ipsum \(D\) metitur, omnes valores expr. \(\surd D\ (\mathrm{mod.}\,aa)\), qui quidem inter \(0\) et \(aa-1\) iacent, erunt \(0,a,2a\ldots aa-a\), adeoque \(a\) multitudo formarum in \(V\); sed inter has tot tantummodo erunt proprie primitivae, quot numerorum
\[
\frac{D}{aa},\quad\frac{D}{aa}-1,\quad\frac{D}{aa}-4\ldots\frac{D}{aa}-(a-1)^2
\]
\SourceLeaf{285}
cum \(a\) divisorem communem non habent. Quando \(a=1\), \(V\) ex unica forma constabit, \((1,0,-D)\), quae semper erit proprie primitiva. Quando \(a\) est \(2\) vel potestas quaecunque ipsius \(2\), semissis illorum \(a\) numerorum par erunt, semissis impar; quare in \(V\) aderunt \(\frac12 a\) formae proprie primitivae. Quando \(a\) est alius numerus primus \(p\) vel potestas numeri primi \(p\), tres casus sunt distinguendi: scilicet, omnes illi \(a\) numeri ad \(a\) primi erunt, adeoque omnes formae in \(V\) pr. primitivae, si \(\frac{D}{aa}\) per \(p\) non est divisibilis simulque non residuum quadraticum ipsius \(p\); si vero \(p\) ipsum \(\frac{D}{aa}\) metitur, in \(V\) erunt \(\frac{(p-1)a}{p}\) formae pr. primitivae; denique si \(\frac{D}{aa}\) est res. quadr. ipsius \(p\) per \(p\) non divisibile, in \(V\) erunt \(\frac{(p-2)a}{p}\) formae pr. primitivae. Haec omnia nullo negotio demonstrantur. Generaliter autem posito \(a=2^\nu p^\pi q^\chi r^\rho\ldots\), designantibus \(p,q,r\) etc. numeros primos impares diversos, multitudo formarum pr. primitivarum in \(V\) erit \(NPQR\ldots\), ubi statui debet
\[
\begin{aligned}
N&=1\quad(\text{si }\nu=0)\text{ vel }N=2^{\nu-1}\ (\text{si }\nu>0)\\
P&=p^\pi\quad(\text{si }\tfrac{D}{aa}\text{ est non-residuum quadr. ipsius }p)\text{ vel}\\
P&=(p-1)p^{\pi-1}\quad(\text{si }\tfrac{D}{aa}\text{ per }p\text{ est divisibilis})\text{ vel}\\
P&=(p-2)p^{\pi-1}\quad(\text{si }\tfrac{D}{aa}\text{ est res. qu. ipsius }p\\ &\qquad\text{per }p\text{ non divisibile})
\end{aligned}
\]
\(Q,R\) etc. autem eodem modo ex \(q,r\) etc. sunt definiendi ut \(P\) ex \(p\).

III. Si \(aa\) ipsum \(D\) non metitur, erit \(\frac{4D}{aa}\) integer et \(\equiv1\ (\mathrm{mod.}\,4)\), valoresque expr. \(\surd D\ (\mathrm{mod.}\,aa)\) hi \(\frac12 a,\frac32 a,\frac52 a\ldots aa-\frac12 a\), unde multitudo formarum in \(V\) erit \(a\), tot autem inter ipsas erunt proprie primitivae quot ex numeris
\[
\frac{D}{aa}-\tfrac14,\quad\frac{D}{aa}-\tfrac94,\quad\frac{D}{aa}-\tfrac{25}{4}\quad\ldots\quad\frac{D}{aa}-(a-\tfrac12)^2
\]
ad \(a\) sunt primi. Quoties \(\frac{4D}{aa}\equiv1\ (\mathrm{mod.}\,8)\), omnes hi numeri erunt pares, adeoque in \(V\) nulla forma pr. primitiva; quando autem \(\frac{4D}{aa}\equiv5\ (\mathrm{mod.}\,8)\). omnes illi numeri erunt impares, adeoque omnes formae in \(V\) pr. primitivae, si \(a\) est \(2\) vel potestas ipsius \(2\), generaliter autem in hoc casu tot formae pr. primitivae in \(V\) erunt, quot illorum numerorum per nullum divisorem primum imparem ipsius \(a\) sunt divisibiles. Multitudo haec erit \(NPQR\ldots\), si \(a=2^\nu p^\pi q^\chi r^\rho\ldots\), ubi statuere oportet \(N=2^\nu\), ipsos \(P,Q,R\) etc. autem eodem modo ex \(p,q,r\) etc. derivare ut in casu praecedente.

\SourceLeaf{286}
IV. Hoc itaque modo multitudines formarum pr. primitivarum in \(V,V^{\prime},V^{\prime\prime}\) etc. definiri possunt; pro aggregato omnium harum multitudinum haud difficulter eruitur sequens regula generalis: Si \(A=2^\nu\mathfrak{A}^\alpha\mathfrak{B}^\beta\mathfrak{C}^\gamma\ldots\), designantibus \(\mathfrak A,\mathfrak B,\mathfrak C\) etc. numeros primos impares diversos, multitudo totalis omnium formarum pr. primitivarum in \(V,V^{\prime},V^{\prime\prime}\) etc. erit \(=\frac{A\mathfrak{nabc}\ldots}{2\mathfrak{ABC}\ldots}\), ubi statui debet
\[
\begin{aligned}
\mathfrak n&=1\ (\text{si }\tfrac{4D}{AA}\equiv1,\ \mathrm{mod.}\,8),\text{ vel}\\
\mathfrak n&=2\ (\text{si }\tfrac{D}{AA}\text{ integer}),\text{ vel}\\
\mathfrak n&=3\ (\text{si }\tfrac{4D}{AA}\equiv5,\ \mathrm{mod.}\,8);\text{ porro}\\
\mathfrak a&=\mathfrak A\ (\text{si }\mathfrak A\text{ ipsum }\tfrac{4D}{AA}\text{ metitur}),\text{ vel}\\
\mathfrak a&=\mathfrak A\pm1\ (\text{si }\mathfrak A\text{ ipsum }\tfrac{4D}{AA}\text{ non metitur,}\\ &\qquad\text{accipiendo signum superius}\\
&\qquad\text{vel inferius prout }\tfrac{4D}{AA}\text{ est non-residuum}\\ &\qquad\text{vel res. qu. ipsius }\mathfrak A)
\end{aligned}
\]
denique \(\mathfrak b,\mathfrak c\) etc. eodem modo ex \(\mathfrak B,\mathfrak C\) derivari ut \(\mathfrak a\) ex \(\mathfrak A\). Demonstrationem fusius hic explicare. brevitas non permittit.

V. Iam quod attinet ad multitudinem classium, quas suppeditant formae pr. primitivae in \(V,V^{\prime},V^{\prime\prime}\) etc., tres casus sequentes sunt distinguendi.

\textit{Primo}, quando \(D\) est numerus negativus, singulae formae pr. primitivae in \(V,V^{\prime}\) etc. constituent classem peculiarem, sive multitudo ipsa classium quaesitarum exprimetur per formulam in observ. praec. traditam, duobus casibus exceptis, scilicet ubi \(\frac{4D}{AA}\) vel \(=-4\) vel \(=-3\), sive ubi \(D\) vel \(=-AA\) vel \(=-\frac34 AA\). Ad demonstrationem huius theorematis manifesto ostendi tantummodo debet, fieri non posse, ut duae formae diversae ex \(V,V^{\prime},V^{\prime\prime}\) etc. sint proprie aequivalentes. Supponamus itaque, \((hh,i,k)\), \((h^{\prime}h^{\prime},i^{\prime},k^{\prime})\) esse duas formas diversas pr. primitivas ex \(V,V^{\prime},V^{\prime\prime}\) etc. ad eandem classem pertinentes, transeatque prior in posteriorem per substitutionem propriam \(\alpha,\beta,\gamma,\delta\); unde habebuntur aequationes
\[
\begin{gathered}\alpha\delta-\beta\gamma=1,\\ hh\alpha\alpha+2i\alpha\gamma+k\gamma\gamma=h^{\prime}h^{\prime},\\ hh\alpha\beta+i(\alpha\delta+\beta\gamma)+k\gamma\delta=i^{\prime}\end{gathered}
\]
Hinc facile concluditur, \textit{primo} \(\gamma\) certo non esse \(=0\) (unde sequeretur, esse \(\alpha=\pm1\), \(hh=h^{\prime}h^{\prime}\), \(i^{\prime}\equiv i\ (\mathrm{mod.}\,hh)\) adeoque formas propositas identicas, contra
\SourceLeaf{287}
hyp.); \textit{secundo}, \(\gamma\) divisibilem esse per divisorem maximum communem numerorum \(h,h^{\prime}\); (ponendo enim hunc divisorem \(=r\), hic manifesto etiam metietur ipsos \(2i,2i^{\prime}\), ad \(k\) vero erit primus; praeterea \(rr\) metitur ipsum \(hhk-h^{\prime}h^{\prime}k^{\prime}=ii-i^{\prime}i^{\prime}\); unde facile deducitur, \(r\) etiam metiri ipsum \(i-i^{\prime}\); habetur autem \(\alpha i^{\prime}-\beta h^{\prime}h^{\prime}=\alpha i+\gamma k\), unde \(\gamma k\) et proin etiam \(\gamma\) divisibilis erit per \(r\)); \textit{tertio}, esse \((\alpha hh+\gamma i)^2-D\gamma\gamma=hhh^{\prime}h^{\prime}\). Ponendo itaque \(\alpha hh+\gamma i=rp\), \(\gamma=rq\), \(p\) et \(q\) erunt integri quorum posterior non \(=0\), atque \(pp-Dqq=\frac{hhh^{\prime}h^{\prime}}{rr}\). Sed \(\frac{hhh^{\prime}h^{\prime}}{rr}\) erit numerus minimus per \(hh\) et \(h^{\prime}h^{\prime}\) simul divisibilis adeoque ipsum \(AA\) et proin etiam ipsum \(4D\) metietur, quare \(\frac{4Drr}{hhh^{\prime}h^{\prime}}\) erit integer (negativus), quem statuendo \(=-e\), erit \(pp-Dqq=-\frac{4D}{e}\) sive \(4=(\frac{2rp}{hh^{\prime}})^2+eqq\), in qua aequatione pars \((\frac{2rp}{hh^{\prime}})^2\) tamquam quadratum ipso \(4\) minus necessario erit vel \(0\) vel \(1\). In casu priori erit \(eqq=4\), et \(D=-(\frac{hh^{\prime}}{rq})^2\), unde sequitur, \(\frac{4D}{AA}\) esse quadratum signo negativo affectum adeoque certo non \(\equiv1\ (\mathrm{mod.}\,4)\), neque adeo \(O\) ordinem improprie primitivum neque ex improprie primitivo derivatum. Hinc \(\frac{D}{AA}\) erit integer, unde facile deducitur, \(e\) per \(4\) esse divisibilem, \(qq=1\), \(D=-(\frac{hh^{\prime}}{r})^2\) atque etiam \(\frac{AA}{D}\) integrum. Hinc necessario erit \(D=-AA\) sive \(\frac{D}{AA}=-1\), quae est exceptio prima. In casu posteriori erit \(eqq=3\), unde \(e=3\) et \(4D=-3(\frac{hh^{\prime}}{r})^2\); hinc \(3(\frac{hh^{\prime}}{rA})^2\) erit integer, qui, quoniam per quadratum integrum \((\frac{rA}{hh^{\prime}})^2\) multiplicatus producit \(3\), non poterit esse alius quam \(3\); hinc \(4D=-3AA\) sive \(D=-\frac34 AA\), quae est exceptio secunda. In omnibus igitur reliquis casibus omnes formae pr. primitivae in \(V,V^{\prime},V^{\prime\prime}\) etc. ad classes diversas pertinebunt. --- Pro casibus exceptis ea, quae ex disquisitione haud difficili sed hic brevitatis caussa supprimenda resultaverunt, apposuisse sufficiat. Scilicet in priori, ex formis pr. primitivis in \(V,V^{\prime},V^{\prime\prime}\) etc. binae semper ad eandem classem pertinebunt, in posteriori ternae, ita ut multitudo omnium classium quaesitarum in illo casu fiat semissis, in hoc triens valoris expressionis in obs. praec. traditae.

\textit{Secundo} quando \(D\) est numerus positivus quadratus: singulae formae pr. primitivae in \(V,V^{\prime},V^{\prime\prime}\) etc. sine exceptione classem peculiarem constituunt. Supponamus enim, \((hh,i,k)\), \((h^{\prime}h^{\prime},i^{\prime},k^{\prime})\) esse duas tales formas diversas proprie aequivalentes, transeatque prior in posteriorem per substitutionem propriam \(\alpha,\beta,\gamma,\delta\). Tum patet, omnia ratiocinia pro casu praec. adhibita, in quibus non supponatur \(D\) esse negativum, etiam hic valere. Designantibus itaque \(p,q,r\)
\SourceLeaf{288}
idem ut illic, etiam hic erit \(\frac{4Drr}{hhh^{\prime}h^{\prime}}\) integer, at non amplius negativus sed positivus insuperque quadratus, quo posito \(=gg\), erit \((\frac{2rp}{hh^{\prime}})^2-ggqq=4\), \textit{Q. E. A.}, quia differentia duorum quadratorum nequit esse \(4\), nisi quadratum minus fuerit \(0\); quamobrem suppositio consistere nequit.

Pro casu \textit{tertio} autem, ubi \(D\) est numerus positivus non quadratus, regulam generalem pro comparanda multitudine formarum pr. primitivarum in \(V,V^{\prime},V^{\prime\prime}\) etc. cum multitudine classium diversarum inde resultantium hucusque non habemus. Id quidem asserere possumus, hanc vel illi aequalem vel ipsius partem aliquotam esse; quin etiam nexum singularem inter quotientem horum numerorum et valores minimos ipsorum \(t,u\) aequationi \(tt-Duu=AA\) satisfacientes deteximus, quem hic explicare nimis prolixum foret; an vero possibile sit, illum quotientem in omnibus casibus ex sola inspectione numerorum \(D,A\) cognoscere (ut in casibus praecc.), de hac re nihil certi pronunciare possumus. Ecce quaedam exempla, quorum numerum quisque facile augere poterit. Pro \(D=13\), \(A=2\), multitudo formarum pr. prim. in \(V\) etc. est \(3\), quae omnes sunt aequivalentes sive unicam classem efficiunt; pro \(D=37\), \(A=2\), etiam tres formae pr. prim. in \(V\) etc. habentur, quae ad tres classes diversas pertinent; pro \(D=588\), \(A=7\), habentur octo formae pr. prim. in \(V\) etc. quae efficiunt quatuor classes, pro \(D=867\), \(A=17\) in \(V\) etc. sunt \(18\) formae pr. primitivae, totidem pro \(D=1445\), \(A=17\), sed quae pro illo determinante in duas classes discedunt, pro hoc in sex.

VI. Ex applicatione huius theoriae generalis ad eum casum. ubi \(O\) est ordo improprie primitivus, colligitur, multitudinem classium in hoc ordine contentarum fore ad multitudinem omnium classium in ordine proprie primitivo, ut \(1\) ad multitudinem classium proprie primitivarum diversarum, quas hae tres formae \((1,0,-D)\), \((4,1,\frac{1-D}{4})\), \((4,3,\frac{9-D}{4})\) efficiunt. Et quidem hinc resultabit unica classis, quando \(D\equiv1\ (\mathrm{mod.}\,8)\), quia in hoc casu forma secunda et tertia sunt improprie primitivae; quando vero \(D\equiv5\ (\mathrm{mod.}\,8)\), illae tres formae omnes erunt proprie primitivae totidemque classes diversas producent, si \(D\) est negativus, unico casu excepto, ubi \(D=-3\), in quo unicam classem constituunt; denique casus ubi \(D\) est positivus (formae \(8n+5\)) ad eos pertinet, pro quibus regula generalis hactenus desideratur. Id tamen asserere possumus, illas tres formas in hoc casu
\SourceLeaf{289}
vel ad tres classes diversas pertinere vel ad unicam, numquam ad duas; facile enim perspicitur, si formae \((1,0,-D)\), \((4,1,\frac{1-D}{4})\), \((4,3,\frac{9-D}{4})\) resp. pertineant ad classes \(K,K^{\prime},K^{\prime\prime}\), fore \(K+K^{\prime}=K^{\prime}\), \(K^{\prime}+K^{\prime}=K^{\prime\prime}\), adeoque, si \(K\) et \(K^{\prime}\) identicae esse supponantur, etiam \(K^{\prime}\) et \(K^{\prime\prime}\) identicas fore; simili ratione si \(K\) et \(K^{\prime\prime}\) supponuntur esse identicae, etiam \(K^{\prime}\) et \(K^{\prime\prime}\) erunt; denique quum sit \(K^{\prime}+K^{\prime\prime}=K\), ex suppositione, \(K^{\prime}\) et \(K^{\prime\prime}\) identicas esse, sequitur, etiam \(K\) et \(K^{\prime\prime}\) coincidere; unde colligitur, vel omnes tres classes \(K,K^{\prime},K^{\prime\prime}\) esse diversas, vel omnes tres identicas. \textit{E. g.} infra \(600\) dantur \(75\) numeri formae \(8n+5\), inter quos sunt \(16\) determinantes pro quibus casus prior locum habet sive multitudo classium in ordine pr. primitivo ter maior est quam in impr. primitivo, puta \(37,\allowbreak 101,\allowbreak 141,\allowbreak 189,\allowbreak 197,\allowbreak 269.\ 325,\allowbreak 333,\allowbreak 349,\allowbreak 373,\allowbreak 381,\allowbreak 389,\allowbreak 405,\allowbreak 485,\allowbreak 557,\allowbreak 573\); pro \(59\) reliquis casus posterior valet, sive multitudo classium in utroque ordine est aequalis.

VII. Vix opus erit, observare, per disquisitionem praecedentem non solum multitudines classium in ordinibus diversis eiusdem determinantis comparari posse, sed illam etiam ad quosvis determinantes diversos qui rationem quadratorum inter se teneant esse applicabilem. Scilicet designante \(O\) ordinem quemcunque det. \(dmm\), \(O^{\prime}\) ordinem det. \(dm^{\prime}m^{\prime}\), \(O\) comparari poterit cum ordine proprie primitivo det. \(dmm\), atque hic cum ordine derivato ex ordine pr. prim. det. \(d\), sive, quod respectu multitudinis classium eodem redit, cum hoc ordine ipso; et cum eodem prorsus simili ratione comparari poterit ordo \(O^{\prime}\).

\Needspace{11\baselineskip}
\begin{center}
\textit{De multitudine classium ancipitum.}
\end{center}

\Article{257}
Inter omnes classes in ordine dato determinantis dati imprimis classes ancipites disquisitionem uberiorem postulant, determinatioque multitudinis harum classium ad multa alia viam nobis aperiet. Sufficit autem, hanc multitudinem in solo ordine pr. primitivo assignare, quum casus reliqui ad hunc facile reduci possint. Hoc negotium ita absolvemus, ut primo omnes formas ancipites pr. primitivas \((A,B,C)\) determinantis propositi \(D\), in quibus vel \(B=0\) vel \(B=\frac12 A\), eruere, tunc ex harum multitudine multitudinem omnium classium ancipitum pr. primitivarum det. \(D\) invenire doceamus.

\SourceLeaf{290}
I. Omnes formae pr. primitivae \((A,0,C)\) determinantis \(D\) manifesto inveniuntur, accipiendo pro \(A\) singulos divisores ipsius \(D\) (tum positive tum negative) pro quibus \(C=-\frac{D}{A}\) fit primus ad \(A\). Quando itaque \(D=1\), duae huiusmodi formae dantur \((1,0,-1)\), \((-1,0,1)\); totidem quando \(D=-1\), puta \((1,0,1)\), \((-1,0,-1)\); quando \(D\) est numerus primus aut numeri primi potestas (sive signo positivo sive negativo), quatuor dabuntur \((1,0,-D)\), \((-1,0,D)\), \((D,0,-1)\), \((-D,0,1)\). Generaliter autem, quando \(D\) per \(n\) numeros primos diversos est divisibilis (inter quos hoc loco etiam \(2\) in computum ingredi debet): dabuntur omnino \(2^{n+1}\) huiusmodi formae; scilicet posito \(D=\pm PQR\ldots\), designantibus \(P,Q,R\) etc. numeros primos diversos aut numerorum primorum diversorum potestates, quorum multitudo \(=n\), valores ipsius \(A\) erunt \(1,P,Q,R\) etc. atque producta ex quotcunque horum numerorum; horum valorum multitudo fit per theoriam combinationum \(2^n\), sed duplicanda est, quoniam singulis valoribus tum signum positivum tum. negativum tribuere oportet.

II. Simili modo patet, omnes formas pr. primitivas \((2B,B,C)\) determinantis \(D\) obtineri, si pro \(B\) accipiantur omnes divisores ipsius \(D\) (positive et negative), pro quibus \(C=\frac12(B-\frac{D}{B})\) fit integer et ad \(2B\) primus. Quum itaque \(C\) necessario debeat esse impar, adeoque \(CC\equiv1\ (\mathrm{mod.}\,8)\), ex \(D=BB-2BC=(B-C)^2-CC\) sequitur, \(D\) esse vel \(\equiv3\ (\mathrm{mod.}\,4)\), quando \(B\) impar, vel \(\equiv0\ (\mathrm{mod.}\,8)\), quando \(B\) par; quoties itaque \(D\) alicui numerorum \(1,2,4,5,6\) sec. mod. \(8\) est congruus, nullae huiusmodi formae dabuntur. Quando \(D\equiv3\ (\mathrm{mod.}\,4)\), \(C\) fit integer et impar, quicunque divisor ipsius \(D\) pro \(B\) accipiatur; ne vero \(C\) divisorem comm. cum \(2B\) habeat, \(B\) ita accipi debebit, ut \(\frac{D}{B}\) ad \(B\) fiat primus; hinc pro \(D=-1\) duae formae habentur \((2,1,1)\), \((-2.\ -1,-1)\), generaliterque facile perspicitur, si multitudo omnium numerorum primorum ipsum \(D\) metientium sit \(n\), omnino emergere \(2^{n+1}\) formas. --- Quando \(D\) per \(8\) est divisibilis, \(C\) fit integer, accipiendo pro \(B\) divisorem quemcunque parem ipsius \(\frac12 D\); conditioni alteri autem, ut \(C=\frac12 B-\frac{D}{2B}\) ad \(2B\) sit primus, satisfit \textit{primo}, accipiendo pro \(B\) omnes divisores impariter pares ipsius \(D\), pro quibus \(\frac{D}{B}\) cum \(B\) divisorem communem non habet, quorum multitudo (habita ratione diversitatis signorum) erit \(2^{n+1}\), si \(D\) per \(n\) numeros primos impares diversos divisibilis esse supponitur; \textit{secundo}, accipiendo pro \(B\) omnes divisores pariter pares ipsius
\SourceLeaf{291}
\(\frac12 D\), pro quibus \(\frac{D}{2B}\) fit primus ad \(B\), quorum multitudo quoque erit \(2^{n+1}\), ita ut in hoc casu omnino habeantur \(2^{n+2}\) huiusmodi formae. Scilicet ponendo \(D=\pm2^\mu PQR\ldots\), designante \(\mu\) exponentem maiorem quam \(2\); \(P,Q,R\) numeros primos impares diversos aut talium numerorum primorum potestates quorum multitudo \(n\): \textit{tum} pro \(\frac12 B\), \textit{tum} pro \(\frac{D}{2B}\) accipi possunt valores \(1,P,Q,R\) etc. productaque ex quotcunque horum numerorum, signo et positivo et negativo.

Ex his omnibus colligitur, si \(D\) per \(n\) numeros primos impares diversos divisibilis supponatur (statuendo \(n=0\), quando \(D=\pm1\) aut \(\pm2\) aut potestas binarii), multitudinem omnium formarum pr. primitivarum \((A,B,C)\), in quibus \(B\) vel \(0\) vel \(\frac12 A\), fore \(2^{n+1}\) quando \(D\) aut \(\equiv1\) aut \(\equiv5\ (\mathrm{mod.}\,8)\); \(2^{n+2}\) quando \(D\equiv2,3,4,6\text{ aut }7\ (\mathrm{mod.}\,8)\); denique \(2^{n+3}\) quando \(D\equiv0\ (\mathrm{mod.}\,8)\). Quam comparando cum iis quae in art. 231 pro multitudine omnium characterum possibilium formarum primitivarum det. \(D\) tradidimus, observamus, illam in omnibus casibus praecise esse duplo hac maiorem. Ceterum manifestum est, quando \(D\) sit negativus, inter illas formas totidem positivas affore quot negativas.

\Needspace{8\baselineskip}
\Article{258}
Omnes formae in art. praec. erutae manifesto pertinent ad classes ancipites, et vice versa in quavis classe ancipite pr. primitiva det. \(D\) saltem una illarum formarum contenta esse debet; in tali enim classe certo adsunt formae ancipites et cuivis formae ancipiti pr. primitivae \((a,b,c)\) det. \(D\) aliqua formarum art. praec. aequivalet, scilicet vel
\[
(a,0,-\tfrac{D}{a})\text{ vel }(a,\tfrac12 a,\tfrac14 a-\tfrac{D}{a})
\]
prout \(b\) vel \(\equiv0\) vel \(\equiv\frac12 a\ (\mathrm{mod.}\,a)\). Problema itaque eo reductum est, ut quot classes diversas illae formae constituant, investigemus.

Si forma \((a,0,c)\) est inter formas art. praec., forma \((c,0,a)\) inter easdem occurret et ab illa semper erit diversa, unico casu excepto, ubi \(a=c=\pm1\) adeoque \(D=-1\), quem aliquantisper seponemus. Quoniam vero hae formae manifesto ad eandem classem pertinent, sufficit unam retinere, et quidem reiiciemus eam, cuius terminus primus est maior quam tertius; eum casum, ubi \(a=-c=\pm1\) sive \(D=1\) quoque seponemus. Hoc modo omnes formas

%% ---- begin sections/source/physical292_301.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{292}
$(A,0,C)$ ad semissem reducere possumus, retinendo e binis semper unam; et in
omnibus remanentibus erit $A<\sqrt{\pm D}$.

Simili modo si inter formas art. praec. occurrit forma $(2b,b,c)$, inter easdem reperietur
\[
(4c-2b,\ 2c-b,\ c)=\left(-\frac{2D}{b},\ -\frac{D}{b},\ c\right)
\]
quae illi proprie aequivalens et ab ipsa diversa erit, unico quem seponimus casu
excepto, ubi $c=b=\pm1$ sive $D=-1$. Ex his duabus formis eam retinere
sufficit, cuius terminus primus est minor quam terminus primus alterius (magnitudine
aequales, signis diversi in hoc casu esse nequeunt); unde patet, etiam
omnes formas $(2B,B,C)$ ad semissem reduci posse, e binis unam semper eiiciendo;
et in remanentibus esse $B<\frac{D}{B}$ sive $B<\sqrt{\pm D}$. Hoc modo ex omnibus
formis art. praec. semissis tantum remanet, quarum complexum per $W$ designabimus,
nihilque superest, nisi ut ostendamus, quot classes diversae ex his
formis oriantur. Ceterum manifestum est, in eo casu ubi $D$ sit negativus, totidem
formas positivas in $W$ affore quot negativas.

I. Quando $D$ est negativus, singulae formae in $W$ pertinebunt ad classes
diversas. Nam omnes formae $(A,0,C)$ erunt reductae; similiter omnes formae
$(2B,B,C)$ reductae erunt, praeter eas in quibus $C<2B$; in tali vero forma
erit $2C<2B+C$; unde (quoniam $B<\frac{D}{B}$ \textit{i. e.}\ $B<2C-B$, adeoque $2B<2C$,
sive $B<C$), $2C-2B<C$ et $C-B<\frac12 C$ et proin $(C,C-B,C)$, quae
manifesto illi aequivalet, forma reducta. Hoc modo totidem formae reductae
habentur, quot formae habentur in $W$, et quum facile perspiciatur, inter illas
neque identicas neque oppositas occurrere posse, (unico casu excepto, ubi
$C-B=0$, in quo erit $B=C=\pm1$, adeoque $D=-1$, quem iam seposuimus):
omnes ad classes diversas pertinebunt. Hinc colligitur, multitudinem
omnium classium ancipitum pr. primitivarum det. $D$ multitudini formarum in
$W$ seu semissi multitudinis formarum art. praec. aequalem esse; in casu excepto
autem $D=-1$ per compensationem idem evenit, scilicet duae classes
habentur, ad quarum alteram pertinent formae $(1,0,1)$, $(2,1,1)$, ad alteram hae
$(-1,0,-1)$, $(-2,-1,-1)$. Generaliter itaque pro determinante negativo
multitudo omnium classium ancipitum pr. prim. aequalis est multitudini omnium
\SourceLeaf{293}
characterum assignabilium formarum primitivarum huius determinantis; multitudo
classium ancipitum pr. prim. positivarum autem semissis erit.

II. Quando $D$ est positivus quadratus $=hh$, haud difficile demonstratur,
singulas formas in $W$ ad classes diversas pertinere; sed pro hoc casu ad problematis
solutionem adhuc brevius sequenti modo pervenire possumus. Quum per
art. 210 in quavis classe ancipite pr. prim. det. $hh$, neque in ulla alia, contineatur
forma reducta una $(a,h,0)$, in qua $a$ est valor expr. $\sqrt{1}\ (\mathrm{mod.}\ 2h)$ inter $0$ et
$2h-1$ incl. situs: perspicuum est, totidem classes ancipites pr. prim. det. $hh$
dari, quot valores expressio illa habeat. Ex art. 105 autem nullo negotio deducitur,
multitudinem horum valorum esse $2^n$ vel $2^{n+1}$ vel $2^{n+2}$, prout $h$ sit
impar vel impariter par vel pariter par, sive prout $D\equiv1$ vel $\equiv4$ vel $\equiv0\ (\mathrm{mod.}\ 8)$,
designante $n$ multitudinem divisorum primorum imparium ipsius $h$ sive ipsius $D$.
Hinc colligitur, multitudinem classium ancipitum pr. prim. semper esse semissem
multitudinis omnium formarum in art. praec. erutarum, sive multitudini formarum
in $W$ vel omnium characterum possibilium aequalem.

III. Quando $D$ est positivus non-quadratus, ex singulis formis $(A,B,C)$
in $W$ contentis alias deducamus $(A,B^{\prime},C^{\prime})$, accipiendo $B^{\prime}\equiv B\ (\mathrm{mod.}\ A)$ et inter
limites $\sqrt{D}$ et $\sqrt{D}\mp A$ (ubi signum superius vel inferius adhibendum, prout $A$.
est pos. vel neg.) atque $C^{\prime}=\frac{B^{\prime}B^{\prime}-D}{A}$; designemusque harum complexum per $W^{\prime}$.
Manifesto hae formae erunt proprie primitivae ancipites det. $D$, atque omnes
inter se diversae: praeterea vero omnes erunt formae reductae. Quando enim
$A<\sqrt{D}$, $B^{\prime}$ manifesto erit $<\sqrt{D}$ atque positivus; praeterea $B^{\prime}>\sqrt{D}\mp A$
adeoque $A>\sqrt{D}-B^{\prime}$ et proin $A$, positive acceptus, certo inter $\sqrt{D}+B^{\prime}$ et
$\sqrt{D}-B^{\prime}$ situs. Quando vero $A>\sqrt{D}$, non poterit esse $B=0$ (quippe quas
formas eiecimus), sed erit necessario $B=\frac12 A$; hinc $B^{\prime}$ magnitudine ipsi $\frac12 A$
aequalis, signo positivus (quoniam enim $A<2\sqrt{D}$, $\pm\frac12 A$ iacebit inter limites
ipsi $B^{\prime}$ assignatos, ipsique $B$ sec. mod. $A$ erit congruus; quare $B^{\prime}=\pm\frac12 A$),
proin $B^{\prime}<\sqrt{D}$, unde $2B^{\prime}<\sqrt{D}+B^{\prime}$ sive $A<\sqrt{D}+B^{\prime}$, quamobrem $\pm A$
necessario inter limites $\sqrt{D}+B^{\prime}$ et $\sqrt{D}-B^{\prime}$ iacebit. Denique $W^{\prime}$ omnes formas
reductas pr. prim. ancipites det. $D$ continebit; si enim $(a,b,c)$ est huiusmodi
forma, erit vel $b\equiv0$, vel $b\equiv\frac12 a\ (\mathrm{mod.}\ a)$. In casu priori manifesto non poterit
esse $b<a$ neque adeo $a>\sqrt{D}$, quapropter forma $\left(a,0,-\frac{D}{a}\right)$ certo contenta
\SourceLeaf{294}
erit in $W$, et respondens $(a,b,c)$ in $W^{\prime}$; in posteriori certo erit $a<2\sqrt{D}$,
adeoque $\left(a,\allowbreak \frac12 a,\allowbreak \frac14 a-\frac{D}{a}\right)$ in $W$ contenta, atque respondens $(a,b,c)$ in $W^{\prime}$.
Ex his colligitur, multitudinem formarum in $W$ aequalem esse multitudini
omnium formarum reductarum ancipitum pr. prim. det. $D$; quoniam vero in singulis
classibus ancipitibus \textit{binae} formae reductae ancipites continentur (artt. 187,
194), multitudo omnium classium ancipitum pr. prim. det. $D$ erit semissis multitudinis
formarum in $W$, sive semissis multitudinis omnium characterum assignabilium.

\Needspace{8\baselineskip}
\Article{259}
Multitudo classium ancipitum improprie primitivarum determinantis dati $D$
multitudini proprie primitivarum eiusdem det. semper est aequalis. Sit $K$ classis
principalis, atque $K^{\prime}$, $K^{\prime\prime}$ etc. reliquae classes ancipites pr. primitivae huius determinantis;
$L$ aliqua classis anceps improprie primitiva eiusdem det., \textit{e. g.}\ ea
in qua est forma $(2,1,\frac12-\frac12 D)$. Prodibit itaque ex compositione classis $L$ cum $K$
classis $L$ ipsa; ex compositione classis $L$ cum $K^{\prime}$, $K^{\prime\prime}$ etc. provenire supponamus
classes $L^{\prime}$, $L^{\prime\prime}$ etc. resp., quae manifesto omnes ad eundem determinantem
$D$ pertinebunt, atque improprie primitivae et ancipites erunt. Patet itaque,
theorema demonstratum fore, simulac probatum fuerit, omnes classes $L$, $L^{\prime}$, $L^{\prime\prime}$
etc. esse diversas, aliasque ancipites impr. prim. det. $D$ praeter illas non dari.
Ad hunc finem sequentes casus distinguimus:

I. Quando multitudo classium impr. primitivarum multitudini pr. primitivarum
aequalis est, quaevis illarum oritur ex compositione classis $L$ cum classe
determinata proprie primitiva, unde necessario omnes $L$, $L^{\prime}$, $L^{\prime\prime}$ etc. erunt diversae.
Designante autem $\mathfrak{L}$ classem quamcunque ancipitem impr. prim. det. $D$,
dabitur classis proprie primitiva $\mathfrak{K}$ talis ut sit $\mathfrak{K}+L=\mathfrak{L}$; si classi $\mathfrak{K}$ opposita
est classis $\mathfrak{K}^{\prime}$, erit etiam (quoniam classes $L$, $\mathfrak{L}$ sibi ipsae oppositae sunt)
$\mathfrak{K}^{\prime}+L=\mathfrak{L}$, unde necessario $\mathfrak{K}$ cum $\mathfrak{K}^{\prime}$ identica erit, adeoque classis anceps:
hinc $\mathfrak{K}$ reperietur inter classes $K$, $K^{\prime}$, $K^{\prime\prime}$ etc. atque $\mathfrak{L}$ inter has $L$, $L^{\prime}$, $L^{\prime\prime}$ etc.

II. Quando multitudo classium improprie primitivarum ter minor est quam
multitudo classium pr. primitivarum, sit $H$ classis in qua est forma $\left(4,\allowbreak 1,\allowbreak \frac{1-D}{4}\right)$,
$H^{\prime}$ ea in qua est forma $\left(4,\allowbreak 3,\allowbreak \frac{9-D}{4}\right)$, eruntque $H$, $H^{\prime}$ proprie primitivae et tum
\SourceLeaf{295}
inter se tum a classe principali $K$ diversae, atque $H+H^{\prime}=K$; $2H=H^{\prime}$,
$2H^{\prime}=H$; et si $\mathfrak{L}$ est classis quaecunque improprie primitiva det. $D$, quae oritur
ex compositione classis $L$ cum proprie primitiva $\mathfrak{K}$, erit etiam $\mathfrak{L}=L+\mathfrak{K}+H$
et $\mathfrak{L}=L+\mathfrak{K}+H^{\prime}$; praeter tres classes (pr. prim. atque diversas) $\mathfrak{K}$, $\mathfrak{K}+H$,
$\mathfrak{K}+H^{\prime}$ aliae non dabuntur, quae cum $L$ compositae ipsam $\mathfrak{L}$ producant. Quoniam
igitur, si $\mathfrak{L}$ est anceps atque $\mathfrak{K}^{\prime}$ ipsi $\mathfrak{K}$ opposita, etiam $L+\mathfrak{K}^{\prime}=\mathfrak{L}$, necessario
$\mathfrak{K}^{\prime}$ cum aliqua illarum trium classium identica erit. Si $\mathfrak{K}^{\prime}=\mathfrak{K}$, erit $\mathfrak{K}$ anceps;
si $\mathfrak{K}^{\prime}=\mathfrak{K}+H$, erit $K=\mathfrak{K}+\mathfrak{K}^{\prime}=2\mathfrak{K}+H=2(\mathfrak{K}+H^{\prime})$ adeoque $\mathfrak{K}+H^{\prime}$
anceps; similiterque si $\mathfrak{K}^{\prime}=\mathfrak{K}+H^{\prime}$ erit $\mathfrak{K}+H$ anceps, unde concluditur,
$\mathfrak{L}$ inter classes $L$, $L^{\prime}$, $L^{\prime\prime}$ etc. necessario reperiri. Facile autem perspicitur, inter
tres classes $\mathfrak{K}$, $\mathfrak{K}+H$, $\mathfrak{K}+H^{\prime}$ plures ancipites esse non posse; si enim tum $\mathfrak{K}$
tum $\mathfrak{K}+H$ ancipites essent sive cum oppositis suis $\mathfrak{K}^{\prime}$, $\mathfrak{K}^{\prime}+H^{\prime}$ resp. identicae,
foret $\mathfrak{K}+H=\mathfrak{K}+H^{\prime}$; eadem conclusio resultat ex suppositione, $\mathfrak{K}$ et $\mathfrak{K}+H^{\prime}$
esse ancipites; denique si $\mathfrak{K}+H$, $\mathfrak{K}+H^{\prime}$ ancipites sive cum oppositis suis
$\mathfrak{K}^{\prime}+H^{\prime}$, $\mathfrak{K}^{\prime}+H$ identicae essent, fieret $\mathfrak{K}+H+\mathfrak{K}^{\prime}+H=\mathfrak{K}^{\prime}+H^{\prime}+\mathfrak{K}+H^{\prime}$,
unda $2H=2H^{\prime}$, sive $H^{\prime}=H$. Quamobrem unica tantum classis anceps pr.
prim. dabitur, quae cum $L$ composita ipsam $\mathfrak{L}$ producit, adeoque omnes $L$, $L^{\prime}$, $L^{\prime\prime}$
etc. erunt diversae.

Multitudo classium ancipitum in ordine \textit{derivato} manifesto aequalis est multitudini
classium ancipitum in ordine primitivo, ex quo est derivatus, adeoque per
praecedentia semper poterit assignari.

\Needspace{8\baselineskip}
\Article{260}
\textsc{Problema.} \textit{Classis proprie primitiva $K$ determinantis $D$ oritur ex duplicatione
classis proprie primitivae $k$ eiusdem determinantis: quaeruntur o\,m\,n\,e\,s similes
classes, ex quarum duplicatione classis $K$ oritur.}

\textit{Sol.} Sit $H$ classis principalis det. $D$ atque $H^{\prime}$, $H^{\prime\prime}$, $H^{\prime\prime\prime}$ etc. reliquae
classes ancipites pr. primitivae eiusdem determinantis; classes quae ex harum
compositione cum $k$ oriuntur, $k+H^{\prime}$, $k+H^{\prime\prime}$, $k+H^{\prime\prime\prime}$ designentur per $k^{\prime}$, $k^{\prime\prime}$, $k^{\prime\prime\prime}$
etc. Tunc omnes classes $k$, $k^{\prime}$, $k^{\prime\prime}$ etc. erunt pr. primitivae det. $D$ et inter se
diversae; aeque facile perspicitur, ex singularum duplicatione oriri classem $K$.
Denotante autem $\mathfrak{K}$ classem quamcunque pr. prim. det. $D$, quae duplicata producit
classem $K$, necessario inter classes $k$, $k^{\prime}$, $k^{\prime\prime}$ etc. contenta erit. Ponatur
enim $\mathfrak{K}=k+\mathfrak{H}$, ita ut $\mathfrak{H}$ sit classis pr. prim. det. $D$ (art. 249). eritque
\SourceLeaf{296}
$2k+2\mathfrak{H}=2\mathfrak{K}=K=2k$, unde facile concluditur, $2\mathfrak{H}$ coincidere cum classe
principali, $\mathfrak{H}$ esse ancipitem sive inter $H$, $H^{\prime}$, $H^{\prime\prime}$ etc. contentam, atque $\mathfrak{K}$ inter
$k$, $k^{\prime}$, $k^{\prime\prime}$ etc.; quamobrem hae classes completam problematis solutionem exhibent.

Ceterum manifestum est, in eo casu, ubi $D$ sit negativus, e classibus
$k$, $k^{\prime}$, $k^{\prime\prime}$ etc. semissem fore classes positivas, semissem negativas.

Quum igitur quaevis classis pr. prim. det. $D$, quae ex ullius classis similis
duplicatione oriri potest, omnino ex totidem classium similium duplicatione proveniat,
quot classes ancipites pr. prim. det. $D$ dantur: perspicuum est, si multitudo
cunctarum classium pr. prim. det. $D$ sit $r$, multitudo omnium classium
ancipitum pr. prim. huius det. $n$, multitudinem omnium classium pr. prim. eiusdem
det. quae ex duplicatione similis classis produci possint, fore $\frac{r}{n}$. Eadem
formula resultat, si, pro det. negativo, characteres $r$, $n$ multitudinem classium
\textit{positivarum} designant, ille \textit{omnium} pr. prim., hic solarum ancipitum. Ita \textit{e. g.} pro
$D=-161$ multitudo omnium classium pr. prim. positivarum est $16$, multitudo
ancipitum $4$, unde multitudo omnium classium, quae per duplicationem alicuius
classis oriri possunt, debebit esse $4$. Et revera invenitur, omnes classes in genere
principali contentas hac proprietate esse praeditas; scilicet classis principalis
$(1,0,161)$ oritur ex duplicatione quatuor classium ancipitum; $(2,1,81)$ ex duplicatione
classium $(9,1,18)$, $(9,-1,18)$, $(11,2,15)$, $(11,-2,15)$; $(9,1,18)$
ex dupl. classium $(3,1,54)$, $(6,1,27)$, $(5,-2,33)$, $(10,3,17)$; denique
$(9,-1,18)$ ex duplicatione classium $(3,-1,54)$, $(6,-1,27)$, $(5,2,33)$,
$(10,-3,17)$.

\Needspace{11\baselineskip}
\begin{center}
\textit{Certe semissi omnium characterum pro determinante dato assignabilium genera proprie primitiva
(positiva pro det. neg.) respondere nequeunt.}
\end{center}

\Needspace{8\baselineskip}
\Article{261}
\textsc{Theorema.} \textit{Semissi omnium characterum assignabilium pro determinante positivo
non-quadrato nulla genera proprie primitiva respondere possunt; pro determinante
negativo autem nulla genera proprie primitiva positiva.}

\textit{Dem.} Sit $m$ multitudo omnium generum proprie primitivorum (positivorum)
determinantis $D$; $k$ multitudo classium in singulis generibus contentarum,
ita ut $km$ sit multitudo omnium classium proprie primitivarum (positivarum);
$n$ multitudo omnium characterum diversorum pro hoc det. assignabilium. Tunc
\SourceLeaf{297}
per art. 258 multitudo omnium classium ancipitum (positivarum) pr. primitivarum
erit $\frac12 n$; hinc per art. praec. multitudo omnium classium pr. prim., quae ex duplicatione
similis classis oriri possunt, erit $\frac{2km}{n}$. Sed per art. 247 hae classes omnes
pertinent ad genus principale, in quo continentur $k$ classes; si itaque omnes
classes generis principalis ex duplicatione alicuius classis provenire possunt (quod
revera semper locum habere in sequentibus demonstrabitur), erit $\frac{2km}{n}=k$, sive
$m=\frac12 n$; certo autem nequit esse $\frac{2km}{n}>k$ neque adeo $m>\frac12 n$. Quoniam itaque
multitudo omnium generum pr. prim. (positivorum) certo non est maior quam
semissis omnium characterum assignabilium: ad minimum horum semissi talia
genera respondere nequeunt. \textit{Q. E. D.} --- Ceterum probe notandum est, hinc
nondum sequi, semissi omnium characterum assignabilium revera respondere genera
pr. prim. (positiva), sed huius propositionis gravissimae veritas infra demum
e reconditissimis numerorum mysteriis enodari poterit.

Quum pro determinante negativo totidem genera negativa semper exstent
quot positiva, manifesto ex omnibus characteribus assignabilibus non plures quam
semissis generibus pr. prim. negativis competere possunt, de qua re ut et de generibus
impr. prim. infra loquemur. Denique observamus, theorema ad determinantes
positivos quadratos non extendi, pro quibus nullo negotio perspicitur
singulis characteribus assignabilibus genera revera respondere.

\Needspace{11\baselineskip}
\begin{center}
\textit{Theorematis fundamentalis et reliquorum theorematum ad residua $-1$, $+2$, $-2$ pertinentium
demonstratio secunda.}
\end{center}

\Needspace{8\baselineskip}
\Article{262}
In eo itaque casu, ubi pro determinante non-quadrato dato $D$ duo tantummodo
characteres diversi assignari possunt, unico tantum genus pr. primitivum
(positivum) respondebit, (quod non poterit esse aliud quam genus principale),
alter nulli formae pr. prim. (pos.) illius determinantis competet. Hoc evenit pro
determinantibus $-1$, $2$, $-2$, $-4$. numeris primis formae $4n+1$ positive, iisque
formae $4n+3$ negative acceptis, denique pro omnibus numerorum primorum
formae $4n+1$ potestatibus exponentis imparis positive sumtis, et pro potestatibus
numerorum primorum formae $4n+3$ positive vel negative sumtis prout
exponentes sunt pares vel impares. Ex hoc principio methodum novam haurire
possumus, non modo theorema fundamentale, sed etiam reliqua theoremata Sect.
praec. ad residua $-1$, $+2$, $-2$ pertinentia demonstrandi, quae a methodis in
\SourceLeaf{298}
Sect. praec. adhibitis omnino est diversa, elegantiaque his neutiquam inferior
aestimanda videtur. Determinantem $-4$ autem, et qui sunt numerorum primorum
potestates, quum nihil novi doceant, praeteribimus.

Pro determinante $-1$ itaque nulla forma positiva datur, cuius character sit
$3,4$; pro determinante $+2$ nulla omnino forma, cuius character sit $3\ \mathit{et}\ 5,8$;
pro determinante $-2$ nulli formae positivae competet character $5\ \mathit{et}\ 7,8$; pro
determinante $+p$, si $p$ est numerus primus formae $4n+1$, vel pro determinante
$-p$, si $p$ est numerus primus formae $4n+3$, nulli formae pr. pr. (positivae
in casu post.) competet character $Np$. Hinc theoremata Sect. praec. sequenti
modo demonstramus:

I. Est $-1$ non-residuum cuiusvis numeri (positivi) formae $4n+3$. Si
enim $-1$ residuum talis numeri $A$ esset, faciendo $-1=BB-AC$, foret
$(A,B,C)$ forma positiva det. $-1$, cuius character $3,4$.

II. Est $-1$ residuum cuiusvis numeri primi $p$ formae $4n+1$. Nam
character formae $(-1,0,p)$, sicuti omnium proprie primitivarum det. $p$. erit
$Rp$, adeoque $-1Rp$.

III. Tum $+2$ tum $-2$ est residuum cuiusvis numeri primi $p$ formae
$8n+1$. Nam vel formae $\left(8,\allowbreak 1,\allowbreak \frac{1-p}{8}\right)$, $\left(-8,\allowbreak 1,\allowbreak \frac{p-1}{8}\right)$, vel hae $\left(8,\allowbreak 3,\allowbreak \frac{9-p}{8}\right)$, $\left(-8,\allowbreak 3,\allowbreak \frac{p-9}{8}\right)$
erunt proprie primitivae (prout $n$ impar vel par), adeoque ipsarum character $Rp$;
hinc $+8Rp$ et $-8Rp$, unde etiam $2Rp$, $-2Rp$.

IV. Est $+2$ non-residuum cuiusvis numeri formae $8n+3$ aut $8n+5$.
Si enim esset residuum talis numeri $A$, daretur forma $(A,B,C)$ determinantis
$+2$, cuius character $3\ \mathit{et}\ 5,8$.

V. Simili modo $-2$ est non-residuum cuiusvis numeri formae $8n+5$
aut $8n+7$, alioquin enim daretur forma $(A,B,C)$ determinantis $-2$, cuius
character $5\ \mathit{et}\ 7,8$.

VI. Est $-2$ residuum cuiusvis numeri primi $p$ formae $8n+3$. Hanc
propositionem per methodum duplicem demonstrare licet. \textit{Primo}, quum per IV
sit $+2Np$, atque per I, $-1Np$, necessario erit $-2Rp$. Demonstratio \textit{secunda}
petitur ex consideratione determinantis $+2p$, pro quo quatuor characteres
sunt assignabiles, puta $Rp$, $1\ \mathit{et}\ 3,8$; $Rp$, $5\ \mathit{et}\ 7,8$; $Np$, $1\ \mathit{et}\ 3,8$; $Np$, $5\ \mathit{et}\ 7,8$,
ex quibus igitur saltem duobus nulla genera respondebunt. Iam formae
\SourceLeaf{299}
$(1,0,-2p)$ competit character primus; formae $(-1,0,2p)$ quartus; quare qui
reiici debent sunt secundus atque tertius. Quum itaque character formae
$(p,0,-2)$ relative ad numerum $8$ sit $1\ \mathit{et}\ 3,8$, ipsius character relative ad $p$ non
poterit esse alius quam $Rp$, unde $-2Rp$.

VII. Est $+2$ residuum cuiusvis numeri primi $p$ formae $8n+7$ quod
per methodum duplicem demonstrare licet. \textit{Primo}, quum ex I et V sit $-1Np$,
$-2Np$, erit $+2Rp$. \textit{Secundo} quum vel $\left(8,\allowbreak 1,\allowbreak \frac{1+p}{8}\right)$ vel $\left(8,\allowbreak 3,\allowbreak \frac{9+p}{8}\right)$ sit forma
proprie primitiva determinantis $-p$ (prout $n$ par vel impar), ipsius character
erit $Rp$, adeoque $8Rp$ et $2Rp$.

VIII. Quilibet numerus primus $p$ formae $4n+1$ est non-residuum cuiusvis
numeri imparis $q$, qui ipsius $p$ non-residuum est. Patet enim, si $p$ esset
residuum ipsius $q$, dari formam proprie primitivam determinantis $p$, cuius character
$Np$.

IX. Simili modo si numerus quicunque impar $q$ est non-residuum numeri
primi $p$ formae $4n+3$, erit $-p$ non-residuum ipsius $q$; alioquin enim daretur
forma positiva pr. primitiva determinantis $-p$ cuius character $Np$.

X. Quivis numerus primus $p$ formae $4n+1$ est residuum cuiusvis alius
numeri primi $q$, qui ipsius $p$ residuum est. Si etiam $q$ est formae $4n+1$, hoc
statim sequitur ex VIII; si vero $q$ est formae $4n+3$, erit etiam $-q$ residuum
ipsius $p$ (propter II) adeoque $pRq$ (ex IX).

XI. Si numerus quicunque primus $q$ est residuum alius numeri primi $p$
formae $4n+3$, erit $-p$ residuum ipsius $q$. Si enim $q$ est formae $4n+1$; ex
VIII sequitur $pRq$, adeoque (per II), $-pRq$; casus autem ubi etiam $q$ est formae
$4n+3$, huic methodo se subducit, attamen facile ex consideratione determinantis
$+pq$ absolvi potest. Scilicet quum ex quatuor characteribus pro hoc
determinante assignabilibus $Rp$. $Rq$; $Rp$, $Nq$; $Np$, $Rq$; $Np$, $Nq$ duobus nulla
genera respondere possint, atque formarum $(1,0,-pq)$, $(-1,0,pq)$ characteres
respective sint primus et quartus, character secundus et tertius nulli formae
pr. prim. det. $pq$ competere possunt. Quum itaque character formae $(q,0,-p)$
resp. numeri $p$ per hyp. sit $Rp$, eiusdem formae character respectu numeri $q$
debet esse $Rq$, adeoque $-pRq$. \textit{Q. E. D.}

Si in proposs. VIII et IX, $q$ supponitur designare numerum primum, hae
cum X et XI iunctae theorema fundamentale Sect. praec. exhibent.
\Needspace{11\baselineskip}
\SourceLeaf{300}
\begin{center}
\textit{Ea characterum semissis, quibus genera respondere nequeunt, propius determinatur.}
\end{center}

\Needspace{8\baselineskip}
\Article{263}
Postquam theorema fundamentale demonstratione nova comprobavimus, eam
characterum semissem, quibus nullae formae pr. primitivae (positivae) respondere
possunt, pro determinante quocunque non-quadrato dato discernere ostendemus,
quod negotium eo brevius absolvere licebit, quum ipsius fundamentum iam in
disquisitione artt. 147--150 sit contentum. Sit $ee$ quadratum maximum, determinantem
propositum $D$ metiens, atque $D=D^{\prime}ee$, ita ut $D^{\prime}$ nullum factorem
quadratum implicet; porro sint $a$, $b$, $c$ etc. omnes divisores primi impares ipsius
$D^{\prime}$, adeoque $D^{\prime}$ sine respectu signi sui vel productum ex his numeris vel duplum
huius producti. Designetur per $\Omega$ complexus characterum particularium $Na$, $Nb$,
$Nc$ etc., solus, quando $D^{\prime}\equiv1\ (\mathrm{mod.}\ 4)$; adiuncto charactere $3,4$, quando $D^{\prime}\equiv3$
atque $e$ impar aut impariter par; adiunctis his $3,8$ atque $7,8$, quando $D^{\prime}\equiv3$
atque $e$ pariter par; adiuncto vel charactere $3\ \mathit{et}\ 5,8$, vel duobus $3,8$ atque $5,8$,
quando $D^{\prime}\equiv2\ (\mathrm{mod.}\ 8)$ atque $e$ vel impar vel par; denique adiuncto vel charactere
$5\ \mathit{et}\ 7,8$, vel duobus $5,8$ atque $7,8$, quando $D^{\prime}\equiv6\ (\mathrm{mod.}\ 8)$ atque $e$
vel impar vel par. His ita factis, omnibus characteribus integris, in quibus
multitudo impar characterum particularium $\Omega$ continetur, nulla genera proprie
primitiva (positiva) determinantis $D$ respondere poterunt. In omnibus casibus
characteres particulares, qui exprimunt relationem ad tales divisores primos ipsius
$D$, qui ipsum $D^{\prime}$ non metiuntur, ad generum possibilitatem vel impossibilitatem
nihil conferunt. --- Ex theoria combinationum autem facillime perspicitur,
hoc modo revera semissem omnium characterum integrorum assignabilium excludi.

Demonstratio horum praeceptorum adornatur sequenti modo. E principiis
Sect. praec., sive theorematibus in art. praec. denuo demonstratis nullo negotio
deducitur, si $p$ sit numerus primus (impar positivus) ipsum $D$ non metiens, cui
aliquis e characteribus reiectis competat, $D^{\prime}$ implicare multitudinem imparem
factorum, qui sint non-residua ipsius $p$, atque adeo $D^{\prime}$, et hinc etiam $D$, esse
non-residuum ipsius $p$; porro facile perspicitur, productum e numeris quotcunque
imparibus ad $D$ primis, quorum nulli aliquis characterum reiectorum competat,
etiam cum tali charactere consentire non posse; hinc vice versa perspicuum
est, quemvis numerum imparem positivum ad $D$ primum, cui aliquis characte%
\SourceLeaf{301}%
rum reiectorum conveniat, certe aliquem factorem primum eiusdem qualitatis implicare,
adeoque $D$ ipsius non-residuum esse. Si itaque forma proprie primitiva
(positiva) determinantis $D$ daretur, alicui characterum reiectorum respondens,
$D$ foret non-residuum cuiusvis numeri positivi imparis ad ipsum primi per talem
formam repraesentabilis, quod manifesto cum theoremate art. 154 consistere
nequit.

Tamquam exempla conferantur classificationes in artt. 231, 232 traditae,
quarum numerum quisque pro lubitu augere poterit.

\Needspace{8\baselineskip}
\Article{264}
Hoc itaque modo pro quovis determinante non-quadrato dato omnes characteres
assignabiles in duas species $P$, $Q$ aequaliter distribuuntur, ita ut nulli
characterum $Q$ forma proprie primitiva (positiva) respondere possit, reliquis autem
$P$, quantum quidem hucusque novimus, nihil obstet, quominus ad tales formas
pertineant. Circa has characterum species notetur imprimis propositio sequens,
quae ex ipsarum criterio facile deducitur: Si character ex $P$ cum charactere
ex $Q$ componitur (ad normam art. 246 perinde ac si etiam huic genus
responderet) prodibit character ex $Q$; si vero duo characteres ex $P$. vel duo ex
$Q$ componuntur, character resultans ad $P$ pertinebit. Adiumento huius theorematis
etiam pro generibus negativis atque improprie primitivis semissis omnium
characterum assignabilium excludi potest sequenti modo.

I. Pro determinante negativo $D$ genera negativa positivis hoc respectu
prorsus contraria erunt, scilicet nullus characterum $P$ pertinebit ad genus proprie
primitivum negativum, sed haec genera omnia habebunt characteres ex $Q$.
Quando enim $D^{\prime}\equiv1\ (\mathrm{mod.}\ 4)$, erit $-D^{\prime}$ numerus positivus formae $4n+3$,
adeoque inter $a$, $b$, $c$ etc. multitudo impar numerorum formae $4n+3$, quorum
singulorum non-residuum erit $-1$, unde patet, in characterem integrum formae
$(-1,0,D)$ in hoc casu ingredi multitudinem imparem characterum particularium
ex $\Omega$, sive illum pertinere ad $Q$; quando $D^{\prime}\equiv3\ (\mathrm{mod.}\ 4)$, ex simili ratione
inter $a$, $b$, $c$ etc. vel nullus numerus formae $4n+3$ reperietur, vel duo, vel
quatuor etc., sed quum vel $3,4$ vel $3,8$ vel $7,8$ in hoc casu occurrat inter characteres
particulares formae $(-1,0,D)$, patet, characterem integrum huius formae
etiam hic\textperiodcentered{}pertinere ad $Q$. Eadem conclusio aeque facile in casibus reliquis

%% ---- begin sections/source/physical302_311.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{302}
obtinetur, ita ut forma negativa $(-1, 0, D)$ semper habeat characterem ex $Q$.
Sed quoniam haec forma cum quacunque alia pr.\ primitiva negativa eiusdem det.
composita similem formam positivam producit, facile perspicitur, nullam formam
pr.\ prim.\ negativam characterem ex $P$ habere posse.

II. Pro generibus improprie primitivis (positivis) simili modo probatur, rem
vel eodem modo se habere ut in proprie primitivis, vel contrario, prout $D\equiv1$
vel $\equiv5\;(\mathrm{mod.}\,8)$. Nam in casu priori erit etiam $D^{\prime}\equiv1\;(\mathrm{mod.}\,8)$, unde facile
concluditur, inter numeros $a$, $b$, $c$ etc.\ vel nullum numerum formae $8n+3$ et
$8n+5$ reperiri vel duos vel quatuor etc.\ (scilicet productum ex quotcunque
numeris imparibus, inter quos numeri formae $8n+3$ et $8n+5$ coniunctim
multitudinem imparem efficiunt, semper evadit vel $\equiv3$ vel $\equiv5\;(\mathrm{mod.}\,8)$, productum
autem ex omnibus $a$, $b$, $c$ etc.\ aequale esse debet vel ipsi $D^{\prime}$ vel ipsi $-D^{\prime}$); hinc
patet, characterem integrum formae $(2, 1, \frac{1-D}{2})$ involvere vel nullum characterem
particularem ex $\Omega$, vel duos vel quatuor etc., adeoque pertinere ad $P$. Iam
quum quaevis forma improprie primitiva (positiva) determinantis $D$ spectari possit
tamquam composita ex $(2, 1, \frac{1-D}{2})$ atque proprie primitiva (positiva) eiusdem
determinantis, perspicuum est, nullam formam improprie primitivam (positivam)
characterem ex $Q$ in hoc casu habere posse. In casu altero. $D\equiv5\;(\mathrm{mod.}\,8)$,
omnia contraria sunt, scilicet $D^{\prime}$, qui etiam erit $\equiv5$, certo multitudinem
imparem factorum formae $8n+3$ atque $8n+5$ implicabit, unde concluditur,
characterem formae $(2, 1, \frac{1-D}{2})$, atque hinc etiam characterem cuiusvis formae
improprie primitivae (pos.) det.\ $D$ pertinere ad $Q$, adeoque nulli characterum
$P$ genus impr.\ prim.\ pos.\ respondere posse.

III. Denique pro determinante negativo genera improprie primitiva
negativa rursus contraria sunt generibus improprie primitivis positivis, scilicet illa non
poterunt habere characterem ex $P$ vel ex $Q$, prout $D\equiv1$ vel $\equiv5\;(\mathrm{mod.}\,8)$,
sive prout $-D$ est formae $8n+7$ vel $8n+3$. Hoc nullo negotio deducitur
inde, quod ex compositione formae $(-1, 0, D)$, cuius character est ex $Q$, cum
formis improprie primitivis negativis eiusdem determinantis formae improprie
primitivae positivae proveniunt, adeoque, quando ab his exclusi sunt characteres $Q$,
necessario ab illis exclusi esse debent characteres $P$, et contra.

\Needspace{11\baselineskip}
\SourceLeaf{303}
\begin{center}
\textit{Methodus peculiaris, numeros primos in duo quadrata decomponendi.}
\end{center}

\Needspace{8\baselineskip}
\Article{265}
Ex disquisitionibus artt.\ 257, 258 supra multitudine classium ancipitum,
quibus omnia praecedentia sunt superstructa, multae aliae conclusiones attentione
perdignae deduci possunt, quas brevitatis caussa supprimere oportet; sequentem
tamen, elegantia sua insignem, praeterire non possumus. Pro determinante
positivo $p$, qui est numerus primus formae $4n+1$, unicam tantummodo
classem ancipitem proprie primitivam dari ostendimus; quapropter omnes formae
ancipites proprie primitivae talis determinantis proprie aequivalentes erunt. Si
itaque $b$ est numerus integer positivus proxime minor quam $\surd p$, atque $p-bb
=a^{\prime}$, formae $(1, b, -a^{\prime})$, $(-1, b, a^{\prime})$, proprie aequivalebunt, adeoque, quum utraque
manifesto sit forma reducta, altera in alterius periodo erit contenta. Tribuendo
formae priori in periodo sua indicem $0$, index posterioris necessario erit impar (quoniam
termini primi harum duarum formarum signa opposita habent); ponatur itaque
$=2m+1$. Porro facile perspicitur, si formae indicum $1, 2, 3$ etc.\ resp.\ sint
\[
(-a^{\prime}, b^{\prime}, a^{\prime\prime}),\quad (a^{\prime\prime}, b^{\prime\prime}, -a^{\prime\prime\prime}),\quad (-a^{\prime\prime\prime}, b^{\prime\prime\prime}, a^{\prime\prime\prime\prime})\text{ etc.}
\]
indicibus $2m$, $2m-1$, $2m-2$, $2m-3$ etc.\ responsuras esse formas
\[
(a^{\prime}, b, -1),\quad (-a^{\prime\prime}, b^{\prime}, a^{\prime}),\quad (a^{\prime\prime\prime}, b^{\prime\prime}, -a^{\prime\prime}),\quad (-a^{\prime\prime\prime\prime}, b^{\prime\prime\prime}, a^{\prime\prime\prime})\text{ etc.}
\]
Hinc colligitur, si forma indicis $m$ sit $(A, B, C)$, eandem fore $(-C, B, -A)$,
adeoque $C=-A$ et $p=BB+AA$. Quare quivis numerus primus formae
$4n+1$ in duo quadrata decomponi potest (quam propositionem supra, art.\ 182,
e principiis prorsus diversis deduximus), et ad talem decompositionem pervenire
possumus per methodum simplicissimam et omnino uniformem, scilicet per evolutionem
periodi formae reductae, cuius determinans est ille numerus primus et cuius
terminus primus $1$, usque ad formam, cuius termini externi magnitudine sunt
aequales, signis oppositi. Ita \textit{e.g.}\ pro $p=233$ habetur $(1, 15, -8)$, $(-8, 9, 19)$,
$(19, 10, -7)$, $(-7, 11, 16)$, $(16, 5, -13)$, $(-13, 8, 13)$, atque $233=64+169$.
Ceterum patet, $A$ necessario fieri imparem (quoniam $(A, B, -A)$ debet esse
forma proprie primitiva), et proin $B$ parem. --- Quum pro determinante positivo
$p$, qui est numerus primus formae $4n+1$, etiam in ordine improprie primitivo
unica tantum classis anceps contineatur, perspicuum est, si $g$ sit numerus
\SourceLeaf{304}
impar proxime minor quam $\surd p$, atque $p-gg=4h$, formas reductas improprie
primitivas $(2, g, -2h)$, $(-2, g, 2h)$ proprie aequivalere, adeoque alteram
in alterius periodo contentam esse. Hinc per ratiocinia praecedentibus omnino
similia concluditur, in periodo formae $(2, g, -2h)$ reperiri formam, cuius termini
externi magnitudine aequales sint, signa habeant opposita, ita ut discerptio
numeri $p$ in duo quadrata etiam hinc peti possit. Patet autem, terminos externos
huius formae fore pares, adeoque medium imparem; et quum constet, numerum
primum unico tantum modo in duo quadrata decomponi posse, forma per
hanc posteriorem methodum inventa erit vel $(B, \pm A, -B)$ vel $(-B, \pm A, B)$.
Ita in exemplo nostro pro $p=233$ habetur $(2, 15, -4)$, $(-4, 13, 16)$, $(16, 3, -14)$,
$(-14, 11, 8)$, $(8, 13, -8)$, et $233=169+64$ ut supra.

\Needspace{11\baselineskip}
\begin{center}
\textit{DIGRESSIO CONTINENS TRACTATUM DE FORMIS TERNARIIS.}
\end{center}

\Needspace{8\baselineskip}
\Article{266}
Hactenus disquisitionem nostram ad tales functiones secundi gradus restrinximus,
quae \textit{duas} indeterminatas implicant, neque opus fuit, denominationem
specialem ipsis tribuere. Sed manifesto hoc argumentum tamquam sectionem
maxime particularem disquisitionis generalissimae \textit{de functionibus algebraicis
rationalibus integris h\,o\,m\,o\,g\,e\,n\,e\,i\,s plurium indeterminatarum et plurium dimensionum}
considerare, talesque functiones secundum multitudinem dimensionum in \textit{formas
secundi, tertii, quarti gradus etc.}, secundum multitudinem indeterminatarum autem
in \textit{formas binarias, ternarias, quaternarias} etc.\ commode distinguere possumus.
Formae itaque, hactenus simpliciter sic dictae, vocabuntur \textit{formae binariae
secundi gradus}; tales autem functiones ut
\[
Axx+2Bxy+Cyy+2Dxz+2Eyz+Fzz
\]
denotantibus $A$, $B$, $C$, $D$, $E$, $F$ integros datos) dicentur \textit{formae ternariae secundi
gradus} et sic porro. Proxime quidem Sectio praesens solis formis binariis secundi
gradus est dicata; sed quoniam complures veritates ad has spectantes, eaeque pulcherrimae,
adhuc supersunt, quarum fons proprius in theoria formarum ternariarum
secundi gradus est quaerendus, brevem ad hanc theoriam digressionem hic intercalamus,
in qua ex primis eius elementis ea trademus, quae ad perfectionem
theoriae formarum binariarum sunt necessaria, quod geometris acceptius fore spe%
\SourceLeaf{305}%
ramus, quam si illas vel supprimeremus, vel per methodos minus genuinas erueremus.
Exactiorem autem de hoc argumento gravissimo disquisitionem ad aliam
occasionem nobis reservare debemus, tum quod ipsius ubertas limites huius operis
iam nunc longe egrederetur, tum quod spes est, luculentis adhuc incrementis
eam in posterum locupletatum iri. Formae vero tum quaternariae, quinariae etc.
secundi gradus, tum omnes superiorum graduum hoc quidem loco ab instituto
nostro penitus excluduntur\HistoricalNote{*)}{Propter hanc rationem formae binariae vel ternariae \textit{secundi gradus} in sequentibus semper sunt intelligendae, quoties de talibus formis simpliciter loquemur.}, sufficiatque hunc campum vastissimum geometrarum
attentioni commendavisse, in quo materiem ingentem vires suas exercendi,
Arithmeticamque sublimiorem egregiis incrementis augendi inveni\`ent.

\Needspace{8\baselineskip}
\Article{267}
Ad perspicuitatem multum proderit, inter tres indeterminatas, in formam
ternariam ingredientes, simili modo ut in formis binariis, ordinem fixum stabilire,
ita ut \textit{indeterminata prima, secunda} et \textit{tertia} ab invicem distinguantur; in disponendis
autem singulis formae partibus hunc ordinem semper observabimus, ut
primum locum obtineat ea pars quae quadratum indeterminatae primae implicat,
in sequentibus eae quae implicant quadratum indeterminatae secundae, quadratum
tertiae, productum duplum secundae in tertiam, productum duplum primae
in tertiam, productum duplum primae in secundam deinceps sequantur; denique
numeros integros determinatos per quos haec quadrata et producta dupla multiplicata
sunt, eodem ordine \textit{co\"efficientem primum, secundum, tertium, quartum, quintum,
sextum} vocabimus. Ita
\[
axx+a^{\prime}x^{\prime}x^{\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2bx^{\prime}x^{\prime\prime}+2b^{\prime}xx^{\prime\prime}+2b^{\prime\prime}xx^{\prime}
\]
erit forma ternaria rite ordinata, cuius indeterminata prima $x$, secunda $x^{\prime}$, tertia
$x^{\prime\prime}$, co\"efficiens primus $a$ etc., quartus $b$ etc.\ Sed quoniam ad brevitatem multum
conferet, si non semper necesse est, indeterminatas formae ternariae per literas
peculiares denotare, eandem formam, quatenus ad indeterminatas non respicimus,
etiam hoc modo
\[
\begin{pmatrix}
a, & a^{\prime}, & a^{\prime\prime} \\
b, & b^{\prime}, & b^{\prime\prime}
\end{pmatrix}
\]
designabimus.
\SourceLeaf{306}

Ponendo
\[
\begin{array}{lll}
bb-a^{\prime}a^{\prime\prime}=A, & b^{\prime}b^{\prime}-aa^{\prime\prime}=A^{\prime}, & b^{\prime\prime}b^{\prime\prime}-aa^{\prime}=A^{\prime\prime} \\
ab-b^{\prime}b^{\prime\prime}=B, & a^{\prime}b^{\prime}-bb^{\prime\prime}=B^{\prime}, & a^{\prime\prime}b^{\prime\prime}-bb^{\prime}=B^{\prime\prime}
\end{array}
\]
oritur alia forma
\[
\begin{pmatrix}
A, & A^{\prime}, & A^{\prime\prime} \\
B, & B^{\prime}, & B^{\prime\prime}
\end{pmatrix}\ldots F
\]
quam \textit{formae}
\[
\begin{pmatrix}
a, & a^{\prime}, & a^{\prime\prime} \\
b, & b^{\prime}, & b^{\prime\prime}
\end{pmatrix}\ldots f
\]
\textit{adiunctam} dicemus. Hinc rursus invenitur, denotando brevitatis caussa numerum
\[
abb+a^{\prime}b^{\prime}b^{\prime}+a^{\prime\prime}b^{\prime\prime}b^{\prime\prime}-aa^{\prime}a^{\prime\prime}-2bb^{\prime}b^{\prime\prime}\quad\text{per}\quad D
\]
\[
\begin{array}{lll}
BB-A^{\prime}A^{\prime\prime}=aD, & B^{\prime}B^{\prime}-AA^{\prime\prime}=a^{\prime}D, & B^{\prime\prime}B^{\prime\prime}-AA^{\prime}=a^{\prime\prime}D \\
AB-B^{\prime}B^{\prime\prime}=bD, & A^{\prime}B^{\prime}-BB^{\prime\prime}=b^{\prime}D, & A^{\prime\prime}B^{\prime\prime}-BB^{\prime}=b^{\prime\prime}D
\end{array}
\]
unde patet, formae $F$ adiunctam esse formam
\[
\begin{pmatrix}
aD, & a^{\prime}D, & a^{\prime\prime}D \\
bD, & b^{\prime}D, & b^{\prime\prime}D
\end{pmatrix}
\]
Numerum $D$, a cuius indole proprietates formae ternariae $f$ imprimis pendent,
\textit{determinantem} huius formae vocabimus; hoc modo determinans formae $F$ fit
$=DD$, sive aequalis quadrato determinantis formae $f$, cui adiuncta est.

Ita \textit{e.\ g.}\ formae ternariae $\left(\begin{smallmatrix}29,\allowbreak &13,\allowbreak &9\\7,\allowbreak &-1,\allowbreak &14\end{smallmatrix}\right)$
adiuncta est $\left(\begin{smallmatrix}-68,\allowbreak &-260,\allowbreak &-181\\217,\allowbreak &-111,\allowbreak &133\end{smallmatrix}\right)$,
utriusque determinans $=1$.

Formae ternariae determinantis $0$ ab investigatione sequente omnino excludentur,
quippe quae, ut in formarum ternariarum theoria, alia occasione uberius
tradenda, ostendetur, \textit{specie} tantum sunt ternariae, reveraque binariis aequipollentes.

\Needspace{8\baselineskip}
\Article{268}
Si forma aliqua ternaria $f$ determinantis $D$, cuius indeterminatae sunt
$x$, $x^{\prime}$, $x^{\prime\prime}$ (puta prima $=x$ etc.) in formam ternariam $g$ determinantis $E$, cuius
indeterminatae sunt $y$, $y^{\prime}$, $y^{\prime\prime}$, transmutatur per substitutionem talem
\SourceLeaf{307}
\[
\begin{aligned}
x&=\alpha y+\beta y^{\prime}+\gamma y^{\prime\prime} \\
x^{\prime}&=\alpha^{\prime}y+\beta^{\prime}y^{\prime}+\gamma^{\prime}y^{\prime\prime} \\
x^{\prime\prime}&=\alpha^{\prime\prime}y+\beta^{\prime\prime}y^{\prime}+\gamma^{\prime\prime}y^{\prime\prime}
\end{aligned}
\]
ubi novem co\"efficientes $\alpha$, $\beta$ etc.\ omnes supponuntur esse numeri integri, brevitatis
caussa neglectis indeterminatis simpliciter dicemus, $f$ transire in $g$ per substitutionem
$(S)$
\[
\begin{array}{ccc}
\alpha, & \beta, & \gamma \\
\alpha^{\prime}, & \beta^{\prime}, & \gamma^{\prime} \\
\alpha^{\prime\prime}, & \beta^{\prime\prime}, & \gamma^{\prime\prime}
\end{array}
\]
atque $f$ \textit{implicare} ipsam $g$, sive $g$ \textit{sub $f$ contentam} esse. Ex tali itaque suppositione
sponte sequuntur sex aequationes pro sex co\"efficientibus in $g$, quas apponere
non erit necessarium; hinc autem per calculum facilem sequentes conclusiones
evolvuntur:

I. Designato brevitatis caussa numero
\[
\alpha\beta^{\prime}\gamma^{\prime\prime}+\beta\gamma^{\prime}\alpha^{\prime\prime}+\gamma\alpha^{\prime}\beta^{\prime\prime}
-\gamma\beta^{\prime}\alpha^{\prime\prime}-\alpha\gamma^{\prime}\beta^{\prime\prime}-\beta\alpha^{\prime}\gamma^{\prime\prime}\quad\text{per }k
\]
invenitur post debitas reductiones $E=kkD$, unde patet, $D$ metiri ipsum $E$
et quotientem esse quadratum. Patet itaque, numerum $k$ pro transformationibus
formarum ternariarum simile quid esse, ac numerum $\alpha\delta-\beta\gamma$ in art.\ 157
pro transformationibus formarum binariarum, puta radicem quadratam ex quotiente
determinantium, unde coniectare possemus, diversitatem signi ipsius $k$
etiam hic stabilire differentiam essentialem inter transformationes atque implicationes
proprias et improprias. Sed rem propius contemplando perspicuum est. $f$
transire in $g$ etiam per hanc substitutionem
\[
\begin{array}{ccc}
-\alpha, & -\beta, & -\gamma \\
-\alpha^{\prime}, & -\beta^{\prime}, & -\gamma^{\prime} \\
-\alpha^{\prime\prime}, & -\beta^{\prime\prime}, & -\gamma^{\prime\prime}
\end{array}
\]
ponendo autem in valore ipsius $k$ pro $\alpha$, $-\alpha$, pro $\beta$, $-\beta$ etc.\ prodibit $-k$,
quare haec substitutio substitutioni $S$ dissimilis foret, et quaevis forma ternaria,
aliam uno modo implicans, eandem etiam altero modo implicaret. Talis itaque
\SourceLeaf{308}
distinctio, quoniam in formis ternariis nullum usum habet, hic omnino proscribetur.

II. Denotando per $F$, $G$ formas ipsis $f$, $g$ resp.\ adiunctas, determinantur
co\"efficientes in $F$ per co\"efficientes in $f$, co\"efficientesque in $G$ per valores
co\"efficientium formae $g$ ex aequationibus quas suppeditat substitutio $S$ notos.
Exprimendo co\"efficientes formae $f$ per literas, ex comparatione valorum co\"efficientium
formarum $F$, $G$ nullo negotio confirmatur, $F$ implicare formam $G$ atque
in eam transmutari per substitutionem $(S^{\prime})$
\[
\begin{array}{ccc}
\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime}, & \gamma^{\prime}\alpha^{\prime\prime}-\gamma^{\prime\prime}\alpha^{\prime}, & \alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime} \\
\beta^{\prime\prime}\gamma-\beta\gamma^{\prime\prime}, & \gamma^{\prime\prime}\alpha-\gamma\alpha^{\prime\prime}, & \alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime} \\
\beta\gamma^{\prime}-\beta^{\prime}\gamma, & \gamma\alpha^{\prime}-\gamma^{\prime}\alpha, & \alpha\beta^{\prime}-\alpha^{\prime}\beta
\end{array}
\]
Calculum ipsum nullis difficultatibus obnoxium non adscribimus.

III. Forma $g$ per substitutionem $(S^{\prime\prime})$
\[
\begin{array}{ccc}
\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime}, & \beta^{\prime\prime}\gamma-\beta\gamma^{\prime\prime}, & \beta\gamma^{\prime}-\beta^{\prime}\gamma \\
\gamma^{\prime}\alpha^{\prime\prime}-\gamma^{\prime\prime}\alpha^{\prime}, & \gamma^{\prime\prime}\alpha-\gamma\alpha^{\prime\prime}, & \gamma\alpha^{\prime}-\gamma^{\prime}\alpha \\
\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime}, & \alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime}, & \alpha\beta^{\prime}-\alpha^{\prime}\beta
\end{array}
\]
manifesto in eandem formam transmutatur, in quam $f$ transit per hanc
\[
\begin{array}{ccc}
k, & 0, & 0 \\
0, & k, & 0 \\
0, & 0, & k
\end{array}
\]
sive in eam, quae oritur multiplicando singulos co\"efficientes formae $f$ per $kk$.
Hanc formam designabimus per $f^{\prime}$.

IV. Prorsus simili modo probatur, formam $G$ per substitutionem $(S^{\prime\prime\prime})$
\[
\begin{array}{ccc}
\alpha, & \alpha^{\prime}, & \alpha^{\prime\prime} \\
\beta, & \beta^{\prime}, & \beta^{\prime\prime} \\
\gamma, & \gamma^{\prime}, & \gamma^{\prime\prime}
\end{array}
\]
\SourceLeaf{309}
transire in formam, quae oritur ex $F$, multiplicando singulos co\"efficientes per $kk$.
Hanc formam exprimemus per $F^{\prime}$.

Substitutionem $S^{\prime\prime\prime}$ oriri dicemus \textit{per transpositionem} substitutionis $S$;
tunc manifesto $S$ rursus prodit ex transpositione substitutionis $S^{\prime\prime\prime}$; atque $S^{\prime}$, $S^{\prime\prime}$
altera ex alterius transpositione. --- Substitutio $S^{\prime}$ commode appellari potest
substitutioni $S$ \textit{adiuncta}, unde substitutioni $S^{\prime\prime\prime}$ adiuncta erit $S^{\prime\prime}$.

\Needspace{8\baselineskip}
\Article{269}
Si non modo forma $f$ implicat ipsam $g$, sed etiam haec illam, formae $f$, $g$
\textit{aequivalentes} vocabuntur. In hoc itaque casu non modo $D$ ipsum $E$ metietur,
sed etiam $E$ ipsum $D$, unde facile concluditur, esse debere $D=E$. Vice
versa autem, si forma $f$ implicat formam $g$ eiusdem determinantis, hae duae
formae erunt aequivalentes. Erit enim (adhibendo eadem signa ut in art.\ praec.
excipiendoque casum ubi $D=0$) $k=\pm1$, adeoque forma $f^{\prime}$. in quam transit
$g$ per substitutionem $S^{\prime\prime}$, cum $f$ identica, sive $f$ sub $g$ contenta. Porro patet,
in hoc casu etiam formas $F$, $G$, ipsius $f$, $g$ adiunctas, inter se aequivalentes
fore, posterioremque in priorem transire per substitutionem $S^{\prime\prime\prime}$. Denique vice
versa, si formae $F$, $G$ aequivalentes esse \textit{supponuntur}, atque prior transit in
posteriorem per substitutionem $T$, etiam formae $f$, $g$ aequivalentes erunt, transibitque
$f$ in $g$ per substitutionem ipsi $T$ adiunctam, atque $g$ in $f$ per eam,
quae oritur ex transpositione substitutionis $T$. Nam per has duas substitutiones
resp.\ transit forma ipsi $F$ adiuncta in formam ipsi $G$ adiunctam atque haec in
illam; hae duae formae autem oriuntur ex $f$, $g$ multiplicando singulos co\"efficientes
per $D$; unde nullo negotio concluditur, per easdem substitutiones transire
$f$ in $g$. atque $g$ in $f$ resp.

\Needspace{8\baselineskip}
\Article{270}
Si forma ternaria $f$ formam ternariam $f^{\prime}$ implicat, atque haec formam $f^{\prime\prime}$:
implicabit etiam $f$ ipsam $f^{\prime\prime}$. Facillime enim perspicitur, si transeat
\[
\begin{array}{c|c}
f\text{ in }f^{\prime}\text{ per substitutionem} & f^{\prime}\text{ in }f^{\prime\prime}\text{ per substitutionem} \\[2pt]
\begin{array}{ccc}
\alpha, & \beta, & \gamma \\
\alpha^{\prime}, & \beta^{\prime}, & \gamma^{\prime} \\
\alpha^{\prime\prime}, & \beta^{\prime\prime}, & \gamma^{\prime\prime}
\end{array}
&
\begin{array}{ccc}
\delta, & \varepsilon, & \zeta \\
\delta^{\prime}, & \varepsilon^{\prime}, & \zeta^{\prime} \\
\delta^{\prime\prime}, & \varepsilon^{\prime\prime}, & \zeta^{\prime\prime}
\end{array}
\end{array}
\]
\SourceLeaf{310}
$f$ transmutatum iri per substitutionem
\[
\begin{array}{ccc}
\alpha\delta+\beta\delta^{\prime}+\gamma\delta^{\prime\prime}, & \alpha\varepsilon+\beta\varepsilon^{\prime}+\gamma\varepsilon^{\prime\prime}, & \alpha\zeta+\beta\zeta^{\prime}+\gamma\zeta^{\prime\prime} \\
\alpha^{\prime}\delta+\beta^{\prime}\delta^{\prime}+\gamma^{\prime}\delta^{\prime\prime}, & \alpha^{\prime}\varepsilon+\beta^{\prime}\varepsilon^{\prime}+\gamma^{\prime}\varepsilon^{\prime\prime}, & \alpha^{\prime}\zeta+\beta^{\prime}\zeta^{\prime}+\gamma^{\prime}\zeta^{\prime\prime} \\
\alpha^{\prime\prime}\delta+\beta^{\prime\prime}\delta^{\prime}+\gamma^{\prime\prime}\delta^{\prime\prime}, & \alpha^{\prime\prime}\varepsilon+\beta^{\prime\prime}\varepsilon^{\prime}+\gamma^{\prime\prime}\varepsilon^{\prime\prime}, & \alpha^{\prime\prime}\zeta+\beta^{\prime\prime}\zeta^{\prime}+\gamma^{\prime\prime}\zeta^{\prime\prime}
\end{array}
\]

In eo itaque casu, ubi $f$ aequivalet ipsi $f^{\prime}$, atque $f^{\prime}$ ipsi $f^{\prime\prime}$, forma $f$ etiam
formae $f^{\prime\prime}$ aequivalebit. --- Ceterum sponte manifestum est, quomodo haec theoremata
ad plures formas sint applicanda.

\Needspace{8\baselineskip}
\Article{271}
Hinc iam patet, omnes formas ternarias, perinde ac binarias, in \textit{classes}
distribui posse, referendo ad classem eandem formas aequivalentes, non-aequivalentes
ad diversas. Formae itaque determinantium diversorum certo ad classes
diversas pertinebunt, et proin classes infinite multae formarum ternariarum dabuntur;
formae autem ternariae eiusdem determinantis modo minorem modo maiorem
classium numerum efficiunt; quod vero tamquam proprietas palmaris harum
formarum est considerandum, \textit{omnes formae eiusdem determinantis dati semper constituunt
classium multitudinem f\,i\,n\,i\,t\,a\,m.} Evolutioni uberiori huius gravissimi theorematis
praemittenda est explicatio sequentis differentiae essentialis, quae inter
formas ternarias obtinet.

Quaedam formae ternariae ita sunt comparatae, ut per ipsas sine discrimine
repraesentari possint numeri positivi et negativi, \textit{e.\ g.}\ forma $xx+yy-zz$, quamobrem
\textit{formae indefinitae} vocabuntur. Contra per alias numeri negativi repraesentari
nequeunt, sed (praeter cifram quae prodit, ponendo singulas indeterminatas
$=0$) positivi tantum, ut $xx+yy+zz$, quare \textit{formae positivae} dicentur; denique
per alias numeri positivi repraesentari nequeunt, ut $-xx-yy-zz$, unde
appellabuntur \textit{formae negativae}; formae positivae et negativae nomine communi
\textit{formae definitae} dicentur. Ecce iam criteria generalia, per quae haec formarum
indoles discerni poterit.

Multiplicando formam ternariam
\[
f=axx+a^{\prime}x^{\prime}x^{\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2bx^{\prime}x^{\prime\prime}+2b^{\prime}xx^{\prime\prime}+2b^{\prime\prime}xx^{\prime}
\]
\SourceLeaf{311}
determinantis $D$ per $a$, denotandoque co\"efficientes formae ipsi $f$ adiunctae
perinde ut in art.\ 267 per $A$, $A^{\prime}$, $A^{\prime\prime}$, $B$, $B^{\prime}$, $B^{\prime\prime}$, prodit
\[
(ax+b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime})^2-A^{\prime\prime}x^{\prime}x^{\prime}+2Bx^{\prime}x^{\prime\prime}-A^{\prime}x^{\prime\prime}x^{\prime\prime}=g
\]
multiplicando denuo per $A^{\prime}$, provenit
\[
A^{\prime}(ax+b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime})^2-(A^{\prime}x^{\prime\prime}-Bx^{\prime})^2+aDx^{\prime}x^{\prime}=h
\]
Hinc statim concluditur, si tum $A^{\prime}$ tum $aD$ sint numeri negativi, omnes valores
ipsius $h$ esse negativos, unde manifesto per formam $f$ tales tantummodo numeri
repraesentari poterunt, quorum signum oppositum est signo ipsius $aA^{\prime}$, \textit{i.\ e.}\ identicum
cum signo ipsius $a$, sive oppositum signo ipsius $D$. In hoc itaque casu $f$
erit forma definita, et quidem positiva vel negativa, prout $a$ est positivus vel
negativus, sive prout $D$ est negativus vel positivus.

Si vero vel vterque $aD$, $A^{\prime}$ est positivus, vel alter positivus alter negativus
(neuter $=0$), facile perspicitur, $h$ per debitam quantitatum $x$, $x^{\prime}$, $x^{\prime\prime}$ determinationem
valores tum positivos tum negativos nancisci posse. Quare in hoc casu
$f$ valores tum eodem signo affectos ut $aA^{\prime}$ tum opposito obtinere poterit, eritque
adeo forma indefinita.

Pro eo casu, ubi $A^{\prime}=0$, neque vero $a=0$, fit
\[
g=(ax+b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime})^2-x^{\prime}(A^{\prime\prime}x^{\prime}-2Bx^{\prime\prime})
\]
Tribuendo ipsi $x^{\prime}$ valorem arbitrarium (qui tamen non $=0$), accipiendoque $x^{\prime\prime}$
ita ut $\frac{A^{\prime\prime}x^{\prime}}{2B}-x^{\prime\prime}$ signum idem obtineat ut $Bx^{\prime}$ (quod fieri posse facile perspicitur,
quum $B$ nequeat esse $=0$, hinc enim foret $BB-A^{\prime}A^{\prime\prime}=aD=0$, adeoque
etiam $D=0$, quem casum excludimus), erit $x^{\prime}(A^{\prime\prime}x^{\prime}-2Bx^{\prime\prime})$ quantitas positiva,
unde facile patet, $x$ ita determinari posse, ut $g$ obtineat valorem negativum.
Manifesto hi valores etiam ita accipi poterunt, ut, si desideretur, omnes sint
integri. Denique patet, si ipsis $x^{\prime}$, $x^{\prime\prime}$ valores quicunque tribuantur, ipsum $x$
tam magnum accipi posse, ut $g$ fiat positivus. Hinc concluditur, in hoc casu
formam $f$ esse indefinitam.

%% ---- begin sections/source/physical312_321.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{312}
Denique si \(a=0\), erit
\[
f=a^{\prime}x^{\prime}x^{\prime}+2bx^{\prime}x^{\prime\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2x(b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime})
\]
Accipiendo itaque \(x^{\prime}\), \(x^{\prime\prime}\) ad libitum, ita tamen ut \(b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime}\) non sit \(=0\) (quod manifesto fieri poterit, nisi simul \(b^{\prime}\) et \(b^{\prime\prime}\) sint \(=0\); tunc autem foret \(D=0\)), nullo negotio perspicitur, \(x\) ita determinari posse, ut \(f\) obtineat valores tum positivos, tum negativos. Quare etiam in hocce casu \(f\) erit forma indefinita.

Eodem modo, ut hic ex numeris \(aD\), \(A^{\prime}\) indolem formae \(f\) diiudicavimus, etiam \(aD\) et \(A^{\prime\prime}\) adhiberi possunt, ita ut \(f\) sit forma definita, si tum \(aD\) tum \(A^{\prime\prime}\) sit negativus; indefinita in omnibus reliquis casibus. Nec non prorsus simili modo eidem fini inservire potest consideratio numerorum \(a^{\prime}D\) et \(A\), vel horum \(a^{\prime}D\) et \(A^{\prime\prime}\), vel horum \(a^{\prime\prime}D\) et \(A\), vel denique ipsorum \(a^{\prime\prime}D\) et \(A^{\prime}\).

Ex his omnibus colligitur, in forma definita sex numeros \(A\), \(A^{\prime}\), \(A^{\prime\prime}\), \(aD\), \(a^{\prime}D\), \(a^{\prime\prime}D\) esse negativos, et quidem in forma positiva \(a\), \(a^{\prime}\), \(a^{\prime\prime}\) erunt positivi, \(D\) negativus; in negativa autem \(a\), \(a^{\prime}\), \(a^{\prime\prime}\) erunt negativi, \(D\) positivus. Hinc patet, omnes formas ternarias determinantis dati positivi distribui in negativas et indefinitas; omnes autem determinantis negativi in positivas et indefinitas; denique formas positivas determinantis positivi, seu negativas determinantis negativi omnino non dari. --- Indidem facile perspicitur, formae definitae semper adiunctam esse definitam et quidem \emph{negativam}, indefinitae indefinitam.

Quum omnes numeri per formam ternariam datam repraesentabiles manifesto etiam per omnes formas huic aequivalentes repraesentari possint: formae ternariae in eadem classe contentae vel omnes erunt indefinitae, vel omnes positivae, vel omnes negativae. Quamobrem has formarum denominationes etiam ad classes integras transferre licebit.

\Needspace{8\baselineskip}
\Article{272}
Theorema in art. praec. propositum, quod omnes formae ternariae determinantis dati in multitudinem \emph{finitam} classium distribuuntur, per methodum ei qua in formis binariis usi sumus analogam tractabimus, scilicet ostendendo, primo, quo pacto quaevis forma ternaria ad formam simpliciorem reduci possit, dein, formarum simplicissimarum (ad quas per tales reductiones perveniatur) multitudinem pro quovis determinante dato esse finitam. Supponamus generali%
\SourceLeaf{313}%
ter, propositam esse formam ternariam \(f=\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)\) determinantis \(D\) (a cifra diversi), quae per substitutionem \((S)\)
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
transeat in aequivalentem \(g=\left(\begin{smallmatrix}m,&m^{\prime},&m^{\prime\prime}\\n,&n^{\prime},&n^{\prime\prime}\end{smallmatrix}\right)\); versabiturque negotium nostrum in eo, ut \(\alpha\), \(\beta\), \(\gamma\) etc. ita definiantur, ut forma \(g\) simplicior evadat quam \(f\). Sint formae ipsis \(f\), \(g\) adiunctae resp. \(\left(\begin{smallmatrix}A,&A^{\prime},&A^{\prime\prime}\\B,&B^{\prime},&B^{\prime\prime}\end{smallmatrix}\right)\), \(\left(\begin{smallmatrix}M,&M^{\prime},&M^{\prime\prime}\\N,&N^{\prime},&N^{\prime\prime}\end{smallmatrix}\right)\). quae designentur per \(F\), \(G\). Tunc per art. 269 \(F\) transibit in \(G\) per substitutionem ipsi \(S\) adiunctam, \(G\) autem in \(F\) per substitutionem ex transpositione ipsius \(S\) oriundam. Numerum
\[
\alpha\beta^{\prime}\gamma^{\prime\prime}+\alpha^{\prime}\beta^{\prime\prime}\gamma+\alpha^{\prime\prime}\beta\gamma^{\prime}-\alpha^{\prime\prime}\beta^{\prime}\gamma-\alpha\beta^{\prime\prime}\gamma^{\prime}-\alpha^{\prime}\beta\gamma^{\prime\prime}
\]
qui esse debebit vel \(=+1\) vel \(=-1\), denotabimus per \(k\). Quibus ita factis observamus

I. Si fiat \(\gamma=0\), \(\gamma^{\prime}=0\), \(\alpha^{\prime\prime}=0\), \(\beta^{\prime\prime}=0\), \(\gamma^{\prime\prime}=1\), fore
\[
\begin{aligned}
m&=a\alpha\alpha+2b^{\prime\prime}\alpha\alpha^{\prime}+a^{\prime}\alpha^{\prime}\alpha^{\prime},\\
m^{\prime}&=a\beta\beta+2b^{\prime\prime}\beta\beta^{\prime}+a^{\prime}\beta^{\prime}\beta^{\prime},\\
m^{\prime\prime}&=a^{\prime\prime}\\
n&=b\beta^{\prime}+b^{\prime}\beta,\\
n^{\prime}&=b\alpha^{\prime}+b^{\prime}\alpha,\\
n^{\prime\prime}&=a\alpha\beta+b^{\prime\prime}(\alpha\beta^{\prime}+\beta\alpha^{\prime})+a^{\prime}\alpha^{\prime}\beta^{\prime}
\end{aligned}
\]
Praeterea esse debebit \(\alpha\beta^{\prime}-\beta\alpha^{\prime}\) vel \(=+1\) vel \(=-1\). Hinc manifestum est, formam binariam \((a,b^{\prime\prime},a^{\prime})\), cuius determinans est \(A^{\prime\prime}\), transmutari per substitutionem \(\alpha\), \(\beta\), \(\alpha^{\prime}\), \(\beta^{\prime}\) in formam binariam \((m,n^{\prime\prime},m^{\prime})\) determinantis \(M^{\prime\prime}\), et proin ipsi aequivalere propter \(\alpha\beta^{\prime}-\beta\alpha^{\prime}=\pm1\), unde erit \(M^{\prime\prime}=A^{\prime\prime}\), quod etiam directe facile confirmatur. Nisi itaque \((a,b^{\prime\prime},a^{\prime})\) iam est forma simplicissima in classe sua, ipsos \(\alpha\), \(\beta\), \(\alpha^{\prime}\), \(\beta^{\prime}\) ita determinare licebit, ut \((m,n^{\prime\prime},m^{\prime})\) sit forma simplicior; et quidem e theoria aequivalentiae formarum binariarum facile concluditur, hoc ita fieri posse, ut \(m\) non sit maior quam \(\sqrt{-\frac{4}{3}A^{\prime\prime}}\), si \(A^{\prime\prime}\) fuerit negativus, vel non maior quam \(\sqrt{A^{\prime\prime}}\), si \(A^{\prime\prime}\) fuerit positivus, vel \(m=0\), si \(A^{\prime\prime}=0\), ita ut in omnibus casibus valor (absolutus) ipsius \(m\) certe vel infra vel saltem usque ad \(\sqrt{\pm\frac{4}{3}A^{\prime\prime}}\) deprimi possit. Hoc itaque modo forma \(f\) ad aliam reducitur co\"efficientem primum, si fieri potest, minorem habentem, et cuius forma adiuncta co\"efficientem tertium eundem habet ut forma \(F\) ipsi \(f\) adiuncta. In hoc consistit \emph{reductio prima}.

\SourceLeaf{314}
II. Si vero fit \(\alpha=1\), \(\beta=0\), \(\gamma=0\), \(\alpha^{\prime}=0\), \(\alpha^{\prime\prime}=0\), erit \(k=\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime}=\pm1\); substitutio itaque ipsi \(S\) adiuncta erit
\[
\begin{array}{rrr}
\pm1,&0,&0\\
0,&\gamma^{\prime\prime},&-\beta^{\prime\prime}\\
0,&-\gamma^{\prime},&\beta^{\prime}
\end{array}
\]
per quam \(F\) transibit in \(G\). Habebitur itaque
\[
\begin{aligned}
m&=a,\quad n^{\prime}=b^{\prime}\gamma^{\prime\prime}+b^{\prime\prime}\gamma^{\prime},\quad n^{\prime\prime}=b^{\prime}\beta^{\prime\prime}+b^{\prime\prime}\beta^{\prime}\\
m^{\prime}&=a^{\prime}\beta^{\prime}\beta^{\prime}+2b\beta^{\prime}\beta^{\prime\prime}+a^{\prime\prime}\beta^{\prime\prime}\beta^{\prime\prime}\\
m^{\prime\prime}&=a^{\prime}\gamma^{\prime}\gamma^{\prime}+2b\gamma^{\prime}\gamma^{\prime\prime}+a^{\prime\prime}\gamma^{\prime\prime}\gamma^{\prime\prime}\\
n&=a^{\prime}\beta^{\prime}\gamma^{\prime}+b(\beta^{\prime}\gamma^{\prime\prime}+\gamma^{\prime}\beta^{\prime\prime})+a^{\prime\prime}\beta^{\prime\prime}\gamma^{\prime\prime}\\
M^{\prime}&=A^{\prime}\gamma^{\prime\prime}\gamma^{\prime\prime}-2B\gamma^{\prime}\gamma^{\prime\prime}+A^{\prime\prime}\gamma^{\prime}\gamma^{\prime}\\
N&=-A^{\prime}\beta^{\prime\prime}\gamma^{\prime\prime}+B(\beta^{\prime}\gamma^{\prime\prime}+\gamma^{\prime}\beta^{\prime\prime})-A^{\prime\prime}\beta^{\prime}\gamma^{\prime}\\
M^{\prime\prime}&=A^{\prime}\beta^{\prime\prime}\beta^{\prime\prime}-2B\beta^{\prime}\beta^{\prime\prime}+A^{\prime\prime}\beta^{\prime}\beta^{\prime}
\end{aligned}
\]
Hinc patet, formam binariam \((A^{\prime\prime},B,A^{\prime})\), cuius determinans est \(Da\), transire per substitutionem \(\beta^{\prime}\), \(-\gamma^{\prime}\), \(-\beta^{\prime\prime}\), \(\gamma^{\prime\prime}\) in formam \((M^{\prime\prime},N,M^{\prime})\) determinantis \(Dm\), adeoque (propter \(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime}=\pm1\), vel propter \(Da=Dm\)) ipsi aequivalere. Nisi itaque \((A^{\prime\prime},B,A^{\prime})\) iam est forma simplicissima classis suae, co\"efficientes \(\beta^{\prime}\), \(\gamma^{\prime}\), \(\beta^{\prime\prime}\), \(\gamma^{\prime\prime}\) ita determinari poterunt, ut \((M^{\prime\prime}.\,N,M^{\prime})\) sit simplicior, et quidem hoc semper poterit fieri ita, ut \(M^{\prime\prime}\) sine respectu signi non sit maior quam \(\sqrt{\pm\frac{4}{3}Da}\). Hoc itaque modo forma \(f\) reducitur ad aliam co\"efficientem primum eundem habentem, sed cuius forma adiuncta co\"efficientem tertium si fieri potest minorem habeat quam forma \(F\) ipsi \(f\) adiuncta. In hoc consistit \emph{reductio secunda}.

III. Si itaque \(f\) est forma ternaria, ad quam neque reductio prima neque secunda est applicabilis, \emph{i. e.} quae per neutram in formam simpliciorem transmutari potest: necessario erit tum \(aa<\) vel \(=\frac{4}{3}A^{\prime\prime}\), tum \(A^{\prime\prime}A^{\prime\prime}<\) vel \(=\frac{4}{3}aD\) sine respectu signi. Hinc \(a^4\) erit \(<\) vel \(=\frac{16}{9}A^{\prime\prime}A^{\prime\prime}\), adeoque \(a^4<\) vel \(=\frac{64}{27}aD\), \(a^3<\) vel \(=\frac{64}{27}D\), et \(a<\) vel \(=\frac{4}{3}\sqrt[3]{D}\); hinc rursus \(A^{\prime\prime}A^{\prime\prime}<\) vel \(=\frac{16}{9}\sqrt[3]{D^4}\) atque \(A^{\prime\prime}<\) vel \(=\frac{4}{3}\sqrt[3]{D^2}\). Quamobrem quamdiu \(a\) vel \(A^{\prime\prime}\) hos limites adhuc superant, necessario una aut altera reductionum praecedentium ad formam \(f\) applicari poterit. --- Ceterum haec conclusio non est convertenda, quum utique saepius
\SourceLeaf{315}
accidat, ut forma ternaria, cuius co\"efficiens primus, atque co\"efficiens tertius formae adiunctae iam sunt infra illos limites, nihilominus per unam alteramve reductionem adhuc simplicior reddi possit.

IV. Quodsi vero ad formam ternariam quamcunque datam determinantis \(D\) alternis vicibus reductio prima et secunda applicantur, \emph{i. e.} ad ipsam prima vel secunda, ad eam quae hinc resultat secunda vel prima, ad eam quae hinc provenit iterum prima vel secunda etc., manifestum est, tandem necessario ad formam perventum iri, ad quam neutra amplius applicari possit. Quum enim magnitudo absoluta tum co\"efficientium primorum formarum hoc modo prodeuntium, tum co\"efficientium tertiorum formarum illis adiunctarum continuo alternis vicibus eadem maneat atque decrescat, hic progressus necessario tandem alicubi finietur, quia alioquin duae series infinitae numerorum continuo decrescentium haberentur. Hinc iam nacti sumus egregium theorema: \emph{Quaevis forma ternaria determinantis \(D\) reduci potest ad aliam aequivalentem, cuius co\"efficiens primus non sit maior quam \(\frac{4}{3}\sqrt[3]{D}\), atque co\"efficiens tertius formae ipsi adiunctae non maior quam \(\frac{4}{3}\sqrt[3]{D^2}\) sine respectu signi, siquidem forma proposita his proprietatibus ipsa nondum est praedita.} --- Ceterum loco co\"efficientis primi formae \(f\) atque tertii formae ipsi \(f\) adiunctae prorsus simili modo tractare potuissemus vel co\"efficientem primum formae ipsius et secundum adiunctae; vel secundum formae ipsius et primum vel tertium adiunctae; vel tertium formae ipsius et primum vel secundum adiunctae, quibus viis perinde ad finem nobis propositum perveniremus: sed e re est, methodo uni constanter adhaerere, quo facilius operationes huc pertinentes ad algorithmum fixum reduci possint. Denique observamus, duobus co\"efficientibus, quos infra limites fixos deprimere docuimus. limites adhuc minores constitui posse, si formae definitae ab indefinitis separentur; hoc vero ad institutum praesens non est necessarium.

\Needspace{8\baselineskip}
\Article{273}
Ecce iam quaedam exempla, per quae praecepta praecedentia magis illustrabuntur.

\emph{Ex.} 1. Sit \(f=\left(\begin{smallmatrix}19,&21,&50\\15,&28,&1\end{smallmatrix}\right)\), erit \(F=\left(\begin{smallmatrix}-825,&-166,&-398\\257,&573,&-370\end{smallmatrix}\right)\), \(D=-1\). Quum \((19,1,21)\) sit forma binaria reducta, cui alia, termini primi minoris quam \(19\), non aequivalet, reductio prima hic non est applicabilis; forma binaria
\SourceLeaf{316}
\((A^{\prime\prime},B,A^{\prime})=(-398,257,-166)\) autem per theoriam aequivalentiae formarum binariarum in simpliciorem aequivalentem \((-2,1,-10)\) transmutabilis invenitur, in quam transit per substitutionem \(2,7,3,11\). Faciendo itaque \(\beta^{\prime}=2\), \(\gamma^{\prime}=-7\), \(\beta^{\prime\prime}=-3\), \(\gamma^{\prime\prime}=11\), applicanda erit ad formam \(f\) substitutio \(\left\{\begin{smallmatrix}1,&0,&0\\0,&2,&-7\\0,&-3,&11\end{smallmatrix}\right\}\) per quam invenitur transire in hanc \(\left(\begin{smallmatrix}19,&354,&4769\\-1299,&301,&-82\end{smallmatrix}\right)\ldots f^{\prime}\). Co\"efficiens tertius formae, huic adiunctae, est \(-2\), quo respectu \(f^{\prime}\) simplicior est censenda quam \(f\).

Ad formam \(f^{\prime}\) applicari potest reductio prima. Scilicet quum forma binaria \((19,-82,354)\) transmutetur in \((1,0,2)\) per substitutionem \(13,4,3,1\): applicanda erit ad formam \(f^{\prime}\) substitutio \(\left\{\begin{smallmatrix}13,&4,&0\\3,&1,&0\\0,&0,&1\end{smallmatrix}\right\}\) per quam transit in hanc \(\left(\begin{smallmatrix}1,&2,&4769\\-95,&16,&0\end{smallmatrix}\right)\ldots f^{\prime\prime}\).

Ad formam \(f^{\prime\prime}\), cui adiuncta est \(\left(\begin{smallmatrix}-513,&-4513,&-2\\-95,&32,&1520\end{smallmatrix}\right)\), denuo applicari potest reductio secunda. Scilicet \((-2,-95,-4513)\) transit per substitutionem \(47,1,-1,0\) in \((-1,1,-2)\): quamobrem ad \(f^{\prime\prime}\) applicanda erit substitutio \(\left\{\begin{smallmatrix}1,&0,&0\\0,&47,&-1\\0,&1,&0\end{smallmatrix}\right\}\) per quam transit in \(\left(\begin{smallmatrix}1,&257,&2\\1,&0,&16\end{smallmatrix}\right)\ldots f^{\prime\prime\prime}\). Huius co\"efficiens primus per reductionem primam amplius diminui non potest, neque formae, ipsi adiunctae, tertius per secundam.

\emph{Ex.} 2. Proposita sit forma \(\left(\begin{smallmatrix}10,&26,&2\\7,&0,&4\end{smallmatrix}\right)\ldots f\), cui adiuncta est \(\left(\begin{smallmatrix}-3,&-20,&-244\\70,&-28,&8\end{smallmatrix}\right)\) et cuius determinans \(=2\). Hic successive reperiuntur, applicando alternatim reductionem secundam et primam,
\[
\begin{array}{c|c|c}
\text{substitutiones}&\text{per quas transit}&\text{in}\\[3pt]
\left\{\begin{smallmatrix}1,&0,&0\\0,&-1,&0\\0,&4,&-1\end{smallmatrix}\right\}
&f&\left(\begin{smallmatrix}10,&2,&2\\-1,&0,&-4\end{smallmatrix}\right)=f^{\prime}\\[6pt]
\left\{\begin{smallmatrix}0,&-1,&0\\1,&-2,&0\\0,&0,&1\end{smallmatrix}\right\}
&f^{\prime}&\left(\begin{smallmatrix}2,&2,&2\\2,&-1,&0\end{smallmatrix}\right)=f^{\prime\prime}\\[6pt]
\left\{\begin{smallmatrix}1,&0,&0\\0,&-1,&0\\0,&2,&-1\end{smallmatrix}\right\}
&f^{\prime\prime}&\left(\begin{smallmatrix}2,&2,&2\\-2,&1,&-2\end{smallmatrix}\right)=f^{\prime\prime\prime}\\[6pt]
\left\{\begin{smallmatrix}1,&0,&0\\1,&1,&0\\0,&0,&1\end{smallmatrix}\right\}
&f^{\prime\prime\prime}&\left(\begin{smallmatrix}0,&2,&2\\-2,&-1,&0\end{smallmatrix}\right)=f^{\prime\prime\prime\prime}
\end{array}
\]
Forma \(f^{\prime\prime\prime\prime}\) per reductionem primam vel secundam ulterius deprimi nequit.

\Needspace{8\baselineskip}
\Article{274}
Quando forma ternaria habetur, cuius co\"efficiens primus, atque formae adiunctae tertius, quantum fieri potest per methodos praecedentes sunt depressi: methodus sequens reductionem ulteriorem suppeditat.

\SourceLeaf{317}
Adhibendo signa eadem ut in art. 272, et ponendo \(\alpha=1\), \(\alpha^{\prime}=0\), \(\beta^{\prime}=1\), \(\alpha^{\prime\prime}=0\), \(\beta^{\prime\prime}=0\), \(\gamma^{\prime\prime}=1\), \emph{i. e.} adhibendo substitutionem
\[
\begin{array}{ccc}
1,&\beta,&\gamma\\
0,&1,&\gamma^{\prime}\\
0,&0,&1
\end{array}
\]
erit
\[
\begin{aligned}
m&=a,\quad m^{\prime}=a^{\prime}+2b^{\prime\prime}\beta+a\beta\beta,\\
m^{\prime\prime}&=a^{\prime\prime}+2b\gamma^{\prime}+2b^{\prime}\gamma+a\gamma\gamma+2b^{\prime\prime}\gamma\gamma^{\prime}+a^{\prime}\gamma^{\prime}\gamma^{\prime}\\
n&=b+a^{\prime}\gamma^{\prime}+b^{\prime}\beta+b^{\prime\prime}(\gamma+\beta\gamma^{\prime})+a\beta\gamma,\\
n^{\prime}&=b^{\prime}+a\gamma+b^{\prime\prime}\gamma^{\prime},\quad n^{\prime\prime}=b^{\prime\prime}+a\beta
\end{aligned}
\]
praeterea
\[
M^{\prime\prime}=A^{\prime\prime},\quad N=B-A^{\prime\prime}\gamma^{\prime},\quad N^{\prime}=B^{\prime}-N\beta-A^{\prime\prime}\gamma
\]
Per talem itaque substitutionem co\"efficientes \(a\), \(A^{\prime\prime}\), qui per reductiones praecedentes diminuti sunt, non mutantur; quamobrem negotium in eo versatur, ut per idoneam determinationem ipsorum \(\beta\), \(\gamma\), \(\gamma^{\prime}\) depressiones in co\"efficientibus reliquis obtineantur. Ad hunc finem observamus primo, si fuerit \(A^{\prime\prime}=0\), supponi posse, esse etiam \(a=0\); si enim \(a\) non \(=0\), reductio prima adhuc semel applicabilis foret, quum cuivis formae binariae determinantis \(0\) aequivaleat forma talis \((0,0,h)\), sive cuius terminus primus \(=0\) (V. art. 215). Prorsus simili ratione supponere licet, esse etiam \(A^{\prime\prime}=0\), si fuerit \(a=0\), ita ut vel neuter numerorum \(a\), \(A^{\prime\prime}\) sit \(0\) vel uterque.

In casu priori manifestum est, ipsos \(\beta\), \(\gamma\), \(\gamma^{\prime}\) ita determinari posse, ut sine respectu signi \(n^{\prime\prime}\), \(N\), \(N^{\prime}\) resp. non sint maiores quam \(\frac{1}{2}a\), \(\frac{1}{2}A^{\prime\prime}\), \(\frac{1}{2}A^{\prime\prime}\). Ita in exemplo primo art. praec. transibit forma postrema \(\left(\begin{smallmatrix}1,&257,&2\\1,&0,&16\end{smallmatrix}\right)\), cui adiuncta est \(\left(\begin{smallmatrix}-513,&-2,&-1\\1,&-16,&32\end{smallmatrix}\right)\), per substitutionem \(\left\{\begin{smallmatrix}1,&-16,&16\\0,&1,&-1\\0,&0,&1\end{smallmatrix}\right\}\) in hanc \(\left(\begin{smallmatrix}1,&1,&1\\0,&0,&0\end{smallmatrix}\right)\ldots f^{\prime\prime\prime\prime}\), cui adiuncta est \(\left(\begin{smallmatrix}-1,&-1,&-1\\0,&0,&0\end{smallmatrix}\right)\).

In casu posteriori, ubi \(a=A^{\prime\prime}=0\), adeoque etiam \(b^{\prime\prime}=0\) erit
\[
\begin{aligned}
m&=0,\quad m^{\prime}=a^{\prime},\quad m^{\prime\prime}=a^{\prime\prime}+2b\gamma^{\prime}+2b^{\prime}\gamma+a^{\prime}\gamma^{\prime}\gamma^{\prime}\\
n&=b+a^{\prime}\gamma^{\prime}+b^{\prime}\beta,\quad n^{\prime}=b^{\prime},\quad n^{\prime\prime}=0
\end{aligned}
\]
Erit itaque
\[
D=a^{\prime}b^{\prime}b^{\prime}=m^{\prime}n^{\prime}n^{\prime}
\]
perspicieturque facile, \(\beta\) et \(\gamma^{\prime}\) ita determinari posse, ut \(n\) fiat aequalis residuo absolute minimo ipsius \(b\) secundum modulum, qui est divisor communis maximus
\SourceLeaf{318}
ipsorum \(a^{\prime}\), \(b^{\prime}\); i. e. ut \(n\) fiat non maior quam semissis huius divisoris sine respectu signi, adeoque \(n=0\), quoties \(a^{\prime}\), \(b^{\prime}\) inter se sunt primi. Ipsis \(\beta\), \(\gamma^{\prime}\) in hunc modum determinatis, valor ipsius \(\gamma\) ita accipi poterit, ut \(m^{\prime\prime}\) non sit maior quam \(b^{\prime}\) sine respectu signi; hoc quidem impossibile esset, quando \(b^{\prime}=0\); tunc vero foret \(D=0\), quem casum exclusimus. Ita fit pro forma postrema in \emph{ex.} 2 art. praec. \(n=-2-\beta+2\gamma^{\prime}\), unde statuendo \(\beta=-2\), \(\gamma^{\prime}=0\), fit \(n=0\), porro \(m^{\prime\prime}=2-2\gamma\), et ponendo \(\gamma=1\), \(m^{\prime\prime}=0\). Habemus itaque substitutionem \(\left\{\begin{smallmatrix}1,&-2,&1\\0,&1,&0\\0,&0,&1\end{smallmatrix}\right\}\) per quam forma illa transit in \(\left(\begin{smallmatrix}0,&2,&0\\0,&-1,&0\end{smallmatrix}\right)\ldots f^{\prime\prime\prime\prime\prime}\).

\Needspace{8\baselineskip}
\Article{275}
Si habetur series formarum ternariarum aequivalentium \(f\), \(f^{\prime}\), \(f^{\prime\prime}\), \(f^{\prime\prime\prime}\) etc., atque transformationes cuiusvis harum formarum in sequentem: ex transformationibus formae \(f\) in \(f^{\prime}\), formaeque \(f^{\prime}\) in \(f^{\prime\prime}\) per art. 270 deducitur transformatio formae \(f\) in \(f^{\prime\prime}\); ex hac atque transf. formae \(f^{\prime\prime}\) in \(f^{\prime\prime\prime}\) sequitur transf. formae \(f\) in \(f^{\prime\prime\prime}\) etc., manifestoque hoc pacto transformatio formae \(f\) in quamcunque aliam seriei inveniri poterit. Et quum ex transformatione formae \(f\) in quamcunque aliam aequivalentem \(g\) deduci possit transformatio formae \(g\) in \(f\) (\(S^{\prime\prime}\) ex \(S\) artt. 268, 269), hoc modo erui poterit transformatio cuiuslibet formae seriei \(f^{\prime}\), \(f^{\prime\prime}\) etc. in primam \(f\). --- Ita pro formis exempli primi art. praec. inveniuntur substitutiones
\[
\begin{array}{rrr|rrr|rrr}
13,&4,&0&13,&188,&-4&13,&-20,&16\\
6,&2,&-7&6,&87,&-2&6,&-9,&7\\
-9,&-3,&11&-9,&-130,&3&-9,&14,&-11
\end{array}
\]
per quas \(f\) transit in \(f^{\prime\prime}\), \(f^{\prime\prime\prime}\), \(f^{\prime\prime\prime\prime}\) resp., et ex subst. ultima haec \(\left\{\begin{smallmatrix}1,&4,&4\\3,&1,&5\\3,&-2,&3\end{smallmatrix}\right\}\) per quam \(f^{\prime\prime\prime\prime}\) transit in \(f\). Simili modo pro \emph{ex.} 2 art. praec. prodeunt substitutiones
\[
\begin{array}{rrr|rrr}
1,&-1,&1&2,&-3,&-1\\
-3,&4,&-3&3,&1,&0\\
10,&-14,&11&2,&4,&1
\end{array}
\]
per quas resp. transit forma \(\left(\begin{smallmatrix}10,&26,&2\\7,&0,&4\end{smallmatrix}\right)\) in \(\left(\begin{smallmatrix}0,&2,&0\\0,&-1,&0\end{smallmatrix}\right)\), atque haec in illam.

\Needspace{8\baselineskip}
\Article{276}
\textsc{Theorema.} \emph{Classium, in quas omnes formae ternariae determinantis dati distribuuntur, multitudo semper est finita.}

\SourceLeaf{319}
\emph{Dem.} I. Multitudo omnium formarum \(\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)\) determinantis dati \(D\), in quibus \(a=0\), \(b^{\prime\prime}=0\), \(b\) non maior quam semissis divisoris comm. max. numerorum \(a^{\prime}\), \(b^{\prime}\); \(a^{\prime\prime}\) non maior quam \(b^{\prime}\), manifesto est finita. Quoniam enim esse debet \(a^{\prime}b^{\prime}b^{\prime}=D\), pro \(b^{\prime}\) alii valores accipi nequeunt, quam \(+1\), \(-1\) atque radices quadratorum ipsum \(D\) metientium (si quae alia praeter \(1\) dantur) signo positivo et negativo affectae, quorum valorum multitudo finita est. Pro singulis autem valoribus ipsius \(b^{\prime}\) valor ipsius \(a^{\prime}\) est determinatus, ipsorumque \(b\), \(a^{\prime\prime}\) valores manifesto limitantur ad multitudinem finitam.

II. Simili modo finita est multitudo omnium formarum \(\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)\) determinantis \(D\), in quibus \(a\) non \(=0\), neque maior quam \(\frac{4}{3}\sqrt[3]{\pm D}\); \(b^{\prime\prime}b^{\prime\prime}-aa^{\prime}=A^{\prime\prime}\) non \(=0\) neque maior quam \(\frac{4}{3}\sqrt[3]{D^2}\); \(b^{\prime\prime}\) non maior quam \(\frac{1}{2}a\); \(ab-b^{\prime}b^{\prime\prime}=B\) et \(a^{\prime}b^{\prime}-bb^{\prime\prime}=B^{\prime}\) non maiores quam \(\frac{1}{2}A^{\prime\prime}\). Nam multitudo omnium combinationum valorem ipsorum \(a\), \(b^{\prime\prime}\), \(A^{\prime\prime}\), \(B\), \(B^{\prime}\) finita erit; his vero singulis determinatis, etiam formae co\"efficientes reliqui \(a^{\prime}\), \(b\), \(b^{\prime}\), \(a^{\prime\prime}\), co\"efficientesque formae adiunctae
\[
bb-a^{\prime}a^{\prime\prime}=A,\quad b^{\prime}b^{\prime}-aa^{\prime\prime}=A^{\prime},\quad a^{\prime\prime}b^{\prime\prime}-bb^{\prime}=B^{\prime\prime}
\]
determinati erunt per aequationes hasce:
\[
\begin{aligned}
a^{\prime}&=\frac{b^{\prime\prime}b^{\prime\prime}-A^{\prime\prime}}{a},\quad A^{\prime}=\frac{BB-aD}{A^{\prime\prime}},\\
A&=\frac{B^{\prime}B^{\prime}-a^{\prime}D}{A^{\prime\prime}},\quad B^{\prime\prime}=\frac{BB^{\prime}+b^{\prime\prime}D}{A^{\prime\prime}}\\
b&=\frac{AB-B^{\prime}B^{\prime\prime}}{D}=-\frac{Ba^{\prime}+B^{\prime}b^{\prime\prime}}{A^{\prime\prime}},\\
b^{\prime}&=\frac{A^{\prime}B^{\prime}-BB^{\prime\prime}}{D}=-\frac{Bb^{\prime\prime}+B^{\prime}a}{A^{\prime\prime}}\\
a^{\prime\prime}&=\frac{b^{\prime}b^{\prime}-A^{\prime}}{a}=\frac{bb-A}{a^{\prime}}=\frac{bb^{\prime}+B^{\prime\prime}}{b^{\prime\prime}}
\end{aligned}
\]
Iam quum omnes illae formae obtineantur, eligendo e cunctis combinationibus valorum ipsorum \(a\), \(b^{\prime\prime}\), \(A^{\prime\prime}\), \(B\), \(B^{\prime}\) eas, e quibus etiam \(a^{\prime}\), \(a^{\prime\prime}\), \(b\), \(b^{\prime}\) valores integros nanciscuntur, illarum multitudo manifesto erit finita.

III. Cunctae itaque formae in I et II multitudinem finitam classium constituunt, quae etiam formarum ipsarum multitudine minor esse poterit, si quae ex ipsis inter se sunt aequivalentes. Iam quum per disquisitiones praecedentes quaevis forma ternaria determinantis \(D\) alicui ex illis formis necessario aequivaleat, \emph{i. e.} ad aliquam e classibus, quas hae formae constituunt, pertineat: hae classes omnes formas det. \(D\) complectentur, \emph{i. e.} omnes formae ternariae det. \(D\) in multitudinem finitam classium distribuentur. \emph{Q. E. D.}

\Needspace{8\baselineskip}
\SourceLeaf{320}
\Needspace{8\baselineskip}
\Article{277}
Regulae, per quas omnes formae in I et II art. praec. erui possunt, ex ipsarum explicatione sponte defluunt; quare sufficiet quaedam exempla apposuisse. Pro \(D=1\), formae I hae sex (per ambiguitatem signorum) prodeunt.
\[
\left(\begin{smallmatrix}0,&1,&0\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&1,&\pm1\\0,&\pm1,&0\end{smallmatrix}\right)
\]
in formis II \(a\) et \(A^{\prime\prime}\) alios valores quam \(+1\) et \(-1\) habere nequeunt, pro singulis quatuor combinationum hinc oriundarum \(b^{\prime\prime}\), \(B\) et \(B^{\prime}\) poni debent \(=0\), unde emergunt quatuor formae
\[
\left(\begin{smallmatrix}1,&-1,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&1,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&-1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-1,&-1\\0,&0,&0\end{smallmatrix}\right)
\]
Simili modo pro \(D=-1\) sex formae I quatuorque II habentur,
\[
\begin{gathered}
\left(\begin{smallmatrix}0,&-1,&0\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&-1,&\pm1\\0,&\pm1,&0\end{smallmatrix}\right);\quad
\left(\begin{smallmatrix}1,&-1,&-1\\0,&0,&0\end{smallmatrix}\right),\\
\left(\begin{smallmatrix}-1,&1,&-1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-1,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&1\\0,&0,&0\end{smallmatrix}\right)
\end{gathered}
\]
Pro \(D=2\) sex formae I proveniunt
\[
\left(\begin{smallmatrix}0,&2,&0\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&2,&\pm1\\0,&\pm1,&0\end{smallmatrix}\right)
\]
octoque formae II
\[
\begin{gathered}
\left(\begin{smallmatrix}1,&-1,&2\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&1,&2\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&-2\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-1,&-2\\0,&0,&0\end{smallmatrix}\right)\\
\left(\begin{smallmatrix}1,&-2,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&2,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&2,&-1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-2,&-1\\0,&0,&0\end{smallmatrix}\right)
\end{gathered}
\]
Ceterum multitudo classium ex his formis in his tribus casibus prodeuntium formarum multitudine multo minor est. Scilicet facile confirmatur

I. Formam \(\left(\begin{smallmatrix}0,&1,&0\\0,&1,&0\end{smallmatrix}\right)\) transire in
\[
\left(\begin{smallmatrix}0,&1,&0\\0,&-1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&1,&1\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&1,&-1\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&-1\\0,&0,&0\end{smallmatrix}\right)
\]
resp. per substitutiones
\[
\begin{array}{rrr|rrr|rrr|rrr}
1,&0,&0&0,&0,&1&0,&0,&1&1,&0,&-1\\
0,&1,&0&0,&1,&-1&0,&1,&1&1,&1,&-1\\
0,&0,&-1&\pm1,&1,&0&\pm1,&-1,&-1&0,&-1,&1
\end{array}
\]
formam \(\left(\begin{smallmatrix}1,&1,&-1\\0,&0,&0\end{smallmatrix}\right)\) autem in \(\left(\begin{smallmatrix}1,&-1,&1\\0,&0,&0\end{smallmatrix}\right)\), \(\left(\begin{smallmatrix}-1,&1,&1\\0,&0,&0\end{smallmatrix}\right)\) per solam indeterminatarum permutationem. Quare illae decem formae ternariae det. \(1\) ad has duas reducuntur
\SourceLeaf{321}
\(\left(\begin{smallmatrix}0,&1,&0\\0,&1,&0\end{smallmatrix}\right)\), \(\left(\begin{smallmatrix}-1,&-1,&-1\\0,&0,&0\end{smallmatrix}\right)\); pro priori, si magis arridet, etiam haec \(\left(\begin{smallmatrix}1,&0,&0\\1,&0,&0\end{smallmatrix}\right)\) accipi potest. Quum forma prior indefinita sit, posterior definita, manifestum est, quamvis formam ternariam indefinitam det. \(1\) aequivalere formae \(xx+2yz\), quamvis definitam huic \(-xx-yy-zz\).

II. Prorsus simili modo invenitur, quamlibet formam ternariam indefinitam determinantis \(-1\) aequivalere formae \(-xx+2yz\), quamlibet definitam huic \(xx+yy+zz\).

III. Pro determinante \(2\) ex octo formis (II) statim reiici possunt secunda, sexta et septima, quippe quae ex prima per solam indeterminatarum permutationem oriuntur, similique ratione etiam quinta quae e tertia, et octava quae e quarta perinde proveniunt; tres reliquae cum sex formis I, tres classes constituunt; scilicet \(\left(\begin{smallmatrix}0,&2,&0\\0,&1,&0\end{smallmatrix}\right)\) transit in \(\left(\begin{smallmatrix}0,&2,&0\\0,&-1,&0\end{smallmatrix}\right)\) per substitutionem \(\left\{\begin{smallmatrix}1,&0,&0\\0,&1,&0\\0,&0,&-1\end{smallmatrix}\right\}\) formaque \(\left(\begin{smallmatrix}1,&1,&-2\\0,&0,&0\end{smallmatrix}\right)\) in
\[
\begin{gathered}
\left(\begin{smallmatrix}0,&2,&1\\0,&1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&2,&1\\0,&-1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&2,&-1\\0,&1,&0\end{smallmatrix}\right),\\
\left(\begin{smallmatrix}0,&2,&-1\\0,&-1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&-1,&2\\0,&0,&0\end{smallmatrix}\right)
\end{gathered}
\]
resp. per substitutiones
\[
\begin{array}{rrr|rrr|rrr|rrr|rrr}
1,&0,&1&1,&0,&-1&1,&0,&0&1,&0,&0&1,&0,&0\\
1,&2,&0&1,&2,&0&1,&2,&-1&1,&2,&1&0,&1,&2\\
1,&1,&0&1,&1,&0&1,&1,&-1&1,&1,&1&0,&1,&1
\end{array}
\]
Quaevis itaque forma ternaria determinantis \(2\) ad aliquam ex his tribus est reducibilis
\[
\left(\begin{smallmatrix}0,&2,&0\\0,&-1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&-2\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-1,&-2\\0,&0,&0\end{smallmatrix}\right)
\]
loco primae, si magis placet, etiam \(\left(\begin{smallmatrix}2,&0,&0\\1,&0,&0\end{smallmatrix}\right)\) accipi potest. Manifesto autem quaevis forma ternaria definita necessario aequivalebit tertiae \(-xx-yy-2zz\), quum duae priores sint indefinitae: quaevis indefinita primae vel secundae, et quidem primae \(2xx+2yz\), si ipsius co\"efficiens primus, secundus et tertius simul sunt pares (quoniam facile perspicitur, talem formam per substitutionem quamcunque in similem formam transire, adeoque formae secundae aequivalere non posse), secundae \(xx+yy-2zz\) autem, si ipsius co\"efficiens primus, secundus et tertius non simul pares sunt, sed unus, duo omnesve impares (in talem enim formam ex simili ratione forma prima \(2xx+2yz\) per nullam substitutionem transformabilis esse poterit).

%% ---- begin sections/source/physical322_331.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{322}
Quod igitur in exemplis artt.\ 273, 274 evenit, ut forma definita
$\left(\begin{smallmatrix}19,21,50\\15,28,1\end{smallmatrix}\right)$
determinantis $-1$ ad hanc $xx+yy+zz$, atque forma indefinita
$\left(\begin{smallmatrix}10,26,2\\7,0,4\end{smallmatrix}\right)$
determinantis $2$ ad $2xx-2yz$ sive (quod eodem redit) ad $2xx+2yz$ reduceretur,
per disquisitiones praecedentes a priori praevideri potuisset.

\Needspace{8\baselineskip}
\Article{278}
Per formam ternariam, cuius indeterminatae sunt $x,x^{\prime},x^{\prime\prime}$, \textit{repraesentantur}
tum numeri, tribuendo ipsis $x,x^{\prime},x^{\prime\prime}$ valores determinatos, tum formae binariae
per huiusmodi substitutiones
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u
\]
designantibus $m,n,m^{\prime}$ etc.\ numeros determinatos; $t,u$ indeterminatas formae
repraesentatae. Ad theoriam itaque completam formarum ternariarum requireretur
solutio sequentium problematum: I.\ Invenire omnes repraesentationes numeri dati
per formam ternariam datam. II.\ Invenire omnes repraesentationes formae binariae
datae per ternariam datam. III.\ Diiudicare, utrum duae formae ternariae datae
eiusdem determinantis aequivalentes sint necne, et in casu priori omnes
transformationes alterius in alteram invenire. IV.\ Diiudicare, utrum forma
ternaria data aliam datam determinantis maioris implicet, necne, et in casu
priori omnes transformationes illius in hanc assignare. De quibus problematibus
longe difficilioribus quam analoga in formis binariis alio loco pluribus agemus:
hic disquisitionem nostram restringimus ad ostendendum, quomodo problema primum
ad secundum secundumque ad tertium reduci possit; tertium vero pro casibus
quibusdam simplicissimis formarumque binariarum theoriam imprimis illustrantibus
solvere docebimus; quartum hic omnino excludemus.

\Needspace{8\baselineskip}
\Article{279}
\textsc{Lemma.} \textit{Propositis tribus numeris integris quibuscunque $a,a^{\prime},a^{\prime\prime}$
(qui tamen non omnes simul $=0$): invenire sex alios $B,B^{\prime},B^{\prime\prime},C,C^{\prime},C^{\prime\prime}$ ita
comparatos ut fiat}
\[
B^{\prime}C^{\prime\prime}-B^{\prime\prime}C^{\prime}=a,\qquad B^{\prime\prime}C-BC^{\prime\prime}=a^{\prime},\qquad BC^{\prime}-B^{\prime}C=a^{\prime\prime}
\]

\textit{Sol.} Sit $\alpha$ div.\ comm.\ max.\ ipsorum $a,a^{\prime},a^{\prime\prime}$. accipianturque
integri $A,A^{\prime},A^{\prime\prime}$ ita ut fiat
\[
Aa+A^{\prime}a^{\prime}+A^{\prime\prime}a^{\prime\prime}=\alpha
\]
\SourceLeaf{323}
Porro accipiantur tres integri $\mathfrak{C},\allowbreak \mathfrak{C}^{\prime},\allowbreak \mathfrak{C}^{\prime\prime}$ ad
lubitum ea sola conditione, ut tres numeri
$\mathfrak{C}^{\prime}A^{\prime\prime}-\mathfrak{C}^{\prime\prime}A^{\prime},\allowbreak \ \mathfrak{C}^{\prime\prime}A-\mathfrak{C}A^{\prime\prime},\allowbreak \
\mathfrak{C}A^{\prime}-\mathfrak{C}^{\prime}A$, quos resp.\ per $b,b^{\prime},b^{\prime\prime}$ ipsorumque divisorem
communem maximum per $\beta$ designabimus, non fiant simul $=0$. Tunc ponatur
\[
a^{\prime}b^{\prime\prime}-a^{\prime\prime}b^{\prime}=\alpha\beta C,\qquad
a^{\prime\prime}b-ab^{\prime\prime}=\alpha\beta C^{\prime},\qquad
ab^{\prime}-a^{\prime}b=\alpha\beta C^{\prime\prime}
\]
patetque, ipsos $C,C^{\prime},C^{\prime\prime}$ fore integros. Denique accipiendo integros
$\mathfrak{B},\allowbreak \mathfrak{B}^{\prime},\allowbreak \mathfrak{B}^{\prime\prime}$ ita ut fiat
\[
\mathfrak{B}b+\mathfrak{B}^{\prime}b^{\prime}+\mathfrak{B}^{\prime\prime}b^{\prime\prime}=\beta
\]
ponendo
\[
\mathfrak{B}a+\mathfrak{B}^{\prime}a^{\prime}+\mathfrak{B}^{\prime\prime}a^{\prime\prime}=h
\]
et statuendo
\[
B=\alpha\mathfrak{B}-hA,\qquad
B^{\prime}=\alpha\mathfrak{B}^{\prime}-hA^{\prime},\qquad
B^{\prime\prime}=\alpha\mathfrak{B}^{\prime\prime}-hA^{\prime\prime}
\]
hi valores ipsorum $B,B^{\prime},B^{\prime\prime},C,C^{\prime},C^{\prime\prime}$ aequationibus praescriptis satisfacient.

Invenitur enim
\[
\begin{gathered}
aB+a^{\prime}B^{\prime}+a^{\prime\prime}B^{\prime\prime}=0\\
bA+b^{\prime}A^{\prime}+b^{\prime\prime}A^{\prime\prime}=0\quad\text{unde}\quad bB+b^{\prime}B^{\prime}+b^{\prime\prime}B^{\prime\prime}=\alpha\beta
\end{gathered}
\]
Iam ex valoribus ipsorum $C^{\prime},C^{\prime\prime}$ fit
\[
\begin{aligned}
\alpha\beta(B^{\prime}C^{\prime\prime}-B^{\prime\prime}C^{\prime})
&=ab^{\prime}B^{\prime}-a^{\prime}bB^{\prime}-a^{\prime\prime}bB^{\prime\prime}+ab^{\prime\prime}B^{\prime\prime}\\
&=a(bB+b^{\prime}B^{\prime}+b^{\prime\prime}B^{\prime\prime})-b(aB+a^{\prime}B^{\prime}+a^{\prime\prime}B^{\prime\prime})=\alpha\beta a
\end{aligned}
\]
adeoque $B^{\prime}C^{\prime\prime}-B^{\prime\prime}C^{\prime}=a$; similique modo invenitur $B^{\prime\prime}C-BC^{\prime\prime}=a^{\prime}$, $BC^{\prime}-B^{\prime}C=a^{\prime\prime}$.
\textit{Q. E. F.} --- Ceterum analysis per quam haec solutio inventa est,
nec non methodus ex una solutione omnes inveniendi, hic sunt supprimendae.

\Needspace{8\baselineskip}
\Article{280}
Supponamus, formam binariam
\[
att+2btu+cuu\ldots\varphi
\]
\SourceLeaf{324}
cuius determinans $=D$, repraesentari per formam ternariam $f$, cuius
indeterminatae $x,x^{\prime},x^{\prime\prime}$, ponendo
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u
\]
ipsique $f$ adiunctam esse formam $F$, cuius indeterminatae $X,X^{\prime},X^{\prime\prime}$. Tunc
per calculum facile confirmatur (designando coëfficientes formarum $f,F$ per
literas peculiares) sive etiam ex art.\ 268.\ II.\ protinus deducitur, numerum
$D$ repraesentari per $F$ ponendo
\[
X=m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime},\qquad X^{\prime}=m^{\prime\prime}n-mn^{\prime\prime},\qquad X^{\prime\prime}=mn^{\prime}-m^{\prime}n
\]
quae repraesentatio numeri $D$ repraesentationi formae $\varphi$ per $f$
\textit{adiuncta} commode dici potest. Si valores ipsarum $X,X^{\prime},X^{\prime\prime}$ divisorem
communem non habent, brevitatis caussa hanc repraesentationem ipsius $D$
\textit{propriam} vocabimus, sin secus, \textit{impropriam}, easdem denominationes
etiam repraesentationi formae $\varphi$ per $f$, cui illa repraes.\ ipsius $D$
adiuncta est, tribuemus. Iam inventio omnium repraesentationum propriarum numeri
$D$ per formam $F$ sequentibus momentis innititur:

I.\ Nulla repraesentatio ipsius $D$ per $F$ datur, quae non ex aliqua
repraesentatione alicuius formae determinantis $D$ per formam $f$ deduci possit,
\textit{i. e.}\ tali repraesentationi adiuncta sit.

Sit enim repraesentatio quaecunque ipsius $D$ per $F$ haec: $X=L$, $X^{\prime}=L^{\prime}$,
$X^{\prime\prime}=L^{\prime\prime}$; accipiantur per lemma art.\ praec.\ $m,m^{\prime},m^{\prime\prime},n,n^{\prime},n^{\prime\prime}$ ita ut fiat
\[
m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime}=L,\qquad m^{\prime\prime}n-mn^{\prime\prime}=L^{\prime},\qquad mn^{\prime}-m^{\prime}n=L^{\prime\prime}
\]
transeatque $f$ per substitutionem
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u
\]
in formam binariam $\varphi=att+2btu+cuu$. Tunc facile perspicietur, $D$ fore
determinantem formae $\varphi$ ipsiusque repraesentationi per $f$ repraesentationem
propositam ipsius $D$ per $F$ adiunctam.

\textit{Ex.} Sit $f=xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}$, adeoque $F=-XX-X^{\prime}X^{\prime}-X^{\prime\prime}X^{\prime\prime}$;
$D=-209$; ipsiusque repraesentatio per $F$ haec $X=1$, $X^{\prime}=8$, $X^{\prime\prime}=12$;
\SourceLeaf{325}
hinc inveniuntur valores ipsorum $m,m^{\prime},m^{\prime\prime},n,n^{\prime},n^{\prime\prime}$ hi $-20,1,1,-12,0,1$
resp., atque $\varphi=402tt+482tu+145uu$.

II.\ Si $\varphi,\chi$ sunt formae binariae proprie aequivalentes, quaevis
repraesentatio ipsius $D$ per $F$ alicui repraesentationi formae $\varphi$ per $f$
adiuncta, etiam alicui repraesentationi formae $\chi$ per $f$ adiuncta erit.

Sint $p,q$ indeterminatae formae $\chi$; transeat $\varphi$ in $\chi$ per
substitutionem propriam $t=\alpha p+\beta q$, $u=\gamma p+\delta q$, sitque
aliqua repraesentatio formae $\varphi$ per $f$ haec
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u\ldots(R)
\]
Tunc nullo negotio perspicitur, si ponatur
\[
\begin{aligned}
\alpha m+\gamma n&=g,&\quad \alpha m^{\prime}+\gamma n^{\prime}&=g^{\prime},&\quad \alpha m^{\prime\prime}+\gamma n^{\prime\prime}&=g^{\prime\prime}\\
\beta m+\delta n&=h,&\quad \beta m^{\prime}+\delta n^{\prime}&=h^{\prime},&\quad \beta m^{\prime\prime}+\delta n^{\prime\prime}&=h^{\prime\prime}
\end{aligned}
\]
formam $\chi$ repraesentatum iri per $f$ statuendo
\[
x=gp+hq,\qquad x^{\prime}=g^{\prime}p+h^{\prime}q,\qquad x^{\prime\prime}=g^{\prime\prime}p+h^{\prime\prime}q\ldots(R^{\prime})
\]
calculoque facto invenitur (propter $\alpha\delta-\beta\gamma=1$) esse
\[
g^{\prime}h^{\prime\prime}-g^{\prime\prime}h^{\prime}=m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime},\quad
g^{\prime\prime}h-gh^{\prime\prime}=m^{\prime\prime}n-mn^{\prime\prime},\quad
gh^{\prime}-g^{\prime}h=mn^{\prime}-m^{\prime}n
\]
\textit{i. e.}\ repraesentationibus $R,R^{\prime}$ eadem repraesentatio ipsius $D$ per
$F$ adiuncta est.

Ita in ex.\ praec.\ formae $\varphi$ aequivalere invenitur
$\chi=13pp-10pq+18qq$, in quam illa transit per substitutionem propriam
$t=-3p+q$, $u=5p-2q$; hinc invenitur repraesentatio formae $\chi$ per $f$ haec
$x=4q$, $x^{\prime}=-3p+q$, $x^{\prime\prime}=2p-q$, ex qua eadem numeri $-209$ repraesentatio
deducitur, a qua profecti eramus.

III.\ Denique si duae formae binariae $\varphi,\chi$ determinantis $D$, quarum
indeterminatae sunt $t,u$; $p,q$, per $f$ repraesentari possunt, alicuique
repraesentationi unius eadem repraesentatio propria ipsius $D$ per $F$ adiuncta
est, atque alicui repraesentationi alterius, illae formae necessario erunt
proprie aequivalentes. Supponamus $\varphi$ repraesentari per $f$ ponendo
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u
\]
\SourceLeaf{326}
$\chi$ vero statuendo
\[
x=gp+hq.\qquad x^{\prime}=g^{\prime}p+h^{\prime}q,\qquad x^{\prime\prime}=g^{\prime\prime}p+h^{\prime\prime}q
\]
atque esse
\[
\begin{aligned}
m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime}&=g^{\prime}h^{\prime\prime}-g^{\prime\prime}h^{\prime}=L\\
m^{\prime\prime}n-mn^{\prime\prime}&=g^{\prime\prime}h-gh^{\prime\prime}=L^{\prime}\\
mn^{\prime}-m^{\prime}n&=gh^{\prime}-g^{\prime}h=L^{\prime\prime}
\end{aligned}
\]
Accipiantur integri $l,l^{\prime},l^{\prime\prime}$ ita ut fiat $Ll+L^{\prime}l^{\prime}+L^{\prime\prime}l^{\prime\prime}=1$, ponaturque
\[
\begin{aligned}
n^{\prime}l^{\prime\prime}-n^{\prime\prime}l^{\prime}&=M,&\quad n^{\prime\prime}l-nl^{\prime\prime}&=M^{\prime},&\quad nl^{\prime}-n^{\prime}l&=M^{\prime\prime}\\
l^{\prime}m^{\prime\prime}-l^{\prime\prime}m^{\prime}&=N,&\quad l^{\prime\prime}m-lm^{\prime\prime}&=N^{\prime},&\quad lm^{\prime}-l^{\prime}m&=N^{\prime\prime}
\end{aligned}
\]
denique statuatur
\[
\begin{aligned}
gM+g^{\prime}M^{\prime}+g^{\prime\prime}M^{\prime\prime}&=\alpha,&\quad hM+h^{\prime}M^{\prime}+h^{\prime\prime}M^{\prime\prime}&=\beta\\
gN+g^{\prime}N^{\prime}+g^{\prime\prime}N^{\prime\prime}&=\gamma,&\quad hN+h^{\prime}N^{\prime}+h^{\prime\prime}N^{\prime\prime}&=\delta
\end{aligned}
\]
Hinc facile deducitur
\[
\begin{aligned}
\alpha m+\gamma n&=g-l(gL+g^{\prime}L^{\prime}+g^{\prime\prime}L^{\prime\prime})=g\\
\beta m+\delta n&=h-l(hL+h^{\prime}L^{\prime}+h^{\prime\prime}L^{\prime\prime})=h
\end{aligned}
\]
similique modo
\[
\alpha m^{\prime}+\gamma n^{\prime}=g^{\prime},\quad \beta m^{\prime}+\delta n^{\prime}=h^{\prime},\quad
\alpha m^{\prime\prime}+\gamma n^{\prime\prime}=g^{\prime\prime},\quad \beta m^{\prime\prime}+\delta n^{\prime\prime}=h^{\prime\prime}
\]
Hinc patet. $mt+nu$, $m^{\prime}t+n^{\prime}u$, $m^{\prime\prime}t+n^{\prime\prime}u$ transire per substitutionem
\[
t=\alpha p+\beta q,\quad u=\gamma p+\delta q\ldots(S)
\]
in $gp+hq$, $g^{\prime}p+h^{\prime}q$, $g^{\prime\prime}p+h^{\prime\prime}q$ resp., unde manifestum est, $\varphi$
transire per substitutionem $S$ in eandem formam, in quam $f$ transeat ponendo
\[
x=gp+hq,\qquad x^{\prime}=g^{\prime}p+h^{\prime}q,\qquad x^{\prime\prime}=g^{\prime\prime}p+h^{\prime\prime}q
\]
adeoque in formam $\chi$, cui itaque aequivalet. Denique per substitutiones
debitas facile invenitur
\[
\alpha\delta-\beta\gamma=(Ll+L^{\prime}l^{\prime}+L^{\prime\prime}l^{\prime\prime})^2=1
\]
quocirca substitutio $S$ est propria, formaeque $\varphi,\chi$ proprie aequivalentes.
\SourceLeaf{327}

Ex his observationibus derivantur regulae sequentes ad inveniendum omnes
repraesentationes proprias ipsius $D$ per $F$: Evolvantur omnes classes formarum
binariarum determinantis $D$, et ex singulis una forma ad libitum eligatur;
quaerantur omnes repraesentationes propriae singularum harum formarum per $f$
(reiectis iis, quae forte per $f$ repraesentari nequeunt), et ex singulis hisce
repraesentationibus deducantur repraesentationes numeri $D$ per $F$. Ex I et II
manifestum est, hoc modo omnes repraesentationes proprias possibiles obtineri,
adeoque solutionem esse completam; ex III, transformationes formarum e classibus
diversis certo producere repraesentationes diversas.

\Needspace{8\baselineskip}
\Article{281}
Investigatio repraesentationum \textit{impropriarum} numeri dati $D$ per formam
$F$ ad casum praecedentem facile reducitur. Scilicet manifestum est, si $D$ per
nullum quadratum (praeter $1$) divisibilis sit, tales repraesentationes omnino non
dari; sin secus, metientibus ipsum $D$ quadratis $\lambda\lambda,\mu\mu,\nu\nu$
etc., omnes repraesentationes improprias ipsius $D$ per $F$ inveniri, si omnes
repraesentationes propriae numerorum $\frac{D}{\lambda\lambda}$,
$\frac{D}{\mu\mu}$, $\frac{D}{\nu\nu}$ etc.\ per eandem formam evolvantur,
indeterminatarumque valores per $\lambda,\mu,\nu$ etc.\ resp.\ multiplicentur.

Hoc itaque modo inventio omnium repraesentationum numeri dati per formam ternariam
datam, \textit{quae alicui formae ternariae adiuncta est}, a problemate secundo
pendet; ad hunc vero casum, qui primo aspectu minus late patere videri posset,
reliqui ita reducuntur. Sit $D$ numerus repraesentandus per formam
$\left(\begin{smallmatrix}g,g^{\prime},g^{\prime\prime}\\h,h^{\prime},h^{\prime\prime}\end{smallmatrix}\right)$,
cuius determinans $\Delta$, et cui adiuncta est forma
$\left(\begin{smallmatrix}G,G^{\prime},G^{\prime\prime}\\H,H^{\prime},H^{\prime\prime}\end{smallmatrix}\right)=f$.
Tunc huic rursus adiuncta erit
$\left(\begin{smallmatrix}\Delta g,\Delta g^{\prime},\Delta g^{\prime\prime}\\\Delta h,\Delta h^{\prime},\Delta h^{\prime\prime}\end{smallmatrix}\right)=F$,
patetque, repraesentationes numeri $\Delta D$ per $F$ (quarum investigatio a
praecc.\ pendet) omnino identicas esse cum repraesentationibus numeri $D$ per
formam propositam. --- Ceterum quando omnes coëfficientes formae $f$ divisorem
communem $\mu$ habent, perspicuum est, omnes coëfficientes formae $F$ divisibiles
esse per $\mu\mu$, quocirca etiam $\Delta D$ per $\mu\mu$ divisibilis esse
debebit (alioquin nullae repraesentationes darentur); repraesentationesque numeri
$D$ per formam propositam coincident cum repraesentationibus numeri
$\frac{\Delta D}{\mu\mu}$ per formam, quae oritur ex $F$, dividendo singulos
coëfficientes per $\mu\mu$, quae forma adiuncta erit ei, quae oritur ex $f$,
dividendo singulos coëfficientes per $\mu$.

Denique observamus, hanc problematis primi solutionem in unico casu, ubi
\SourceLeaf{328}
$D=0$, non esse applicabilem; hic enim omnes formae binariae determinantis $D$
in multitudinem finitam classium non distribuuntur; infra autem hunc casum ex
aliis principiis solvemus.

\Needspace{8\baselineskip}
\Article{282}
Investigatio repraesentationum formae binariae datae, cuius determinans non $=0$\HistoricalNote{*)}{Hunc casum per methodum aliquantum diversam tractandum hoc loco brevitatis caussa praeterimus.},
per ternariam datam pendet ab observationibus sequentibus:

I.\ Ex quavis repraesentatione propria formae binariae $(p,q,r)=\varphi$
determinantis $D$ per ternariam $f$ determinantis $\Delta$ deduci possunt integri
$B,B^{\prime}$ tales ut sit
\[
BB\equiv\Delta p,\qquad BB^{\prime}\equiv-\Delta q,\qquad
B^{\prime}B^{\prime}\equiv\Delta r\ (\mathrm{mod.}\ D)
\]
\textit{i. e.}\ valor expressionis $\surd\Delta(p,\allowbreak -q,\allowbreak r)(\mathrm{mod.}\ D)$.
Habeatur repraesentatio propria formae $\varphi$ per $f$ haec
\[
x=\alpha t+\beta u,\qquad x^{\prime}=\alpha^{\prime}t+\beta^{\prime}u,\qquad x^{\prime\prime}=\alpha^{\prime\prime}t+\beta^{\prime\prime}u
\]
(designantibus $x,x^{\prime},x^{\prime\prime}$; $t,u$ indeterminatas formarum $f,\varphi$); accipiantur
integri $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ ita ut
\[
(\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime})\gamma+
(\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime})\gamma^{\prime}+
(\alpha\beta^{\prime}-\alpha^{\prime}\beta)\gamma^{\prime\prime}
\]
$=k$ fiat vel $=+1$ vel $=-1$, transeatque $f$ per substitutionem
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
in formam
$\left(\begin{smallmatrix}a,a^{\prime},a^{\prime\prime}\\b,b^{\prime},b^{\prime\prime}\end{smallmatrix}\right)=g$,
cui adiuncta sit
$\left(\begin{smallmatrix}A,A^{\prime},A^{\prime\prime}\\B,B^{\prime},B^{\prime\prime}\end{smallmatrix}\right)=G$.
Tunc manifestum est, fore $a=p$, $b^{\prime\prime}=q$, $a^{\prime}=r$, $A^{\prime\prime}=D$, atque $\Delta$
determinantem formae $g$; unde
\[
BB=\Delta p+A^{\prime}D,\qquad BB^{\prime}=-\Delta q+B^{\prime\prime}D,\qquad B^{\prime}B^{\prime}=\Delta r+AD
\]
Ita \textit{e. g.}\ forma $19tt+6tu+41uu$ repraesentatur per $xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}$
ponendo $x=3t+5u$, $x^{\prime}=3t-4u$, $x^{\prime\prime}=t$; unde statuendo $\gamma=-1$,
$\gamma^{\prime}=1$, $\gamma^{\prime\prime}=0$,
\SourceLeaf{329}
eruitur $B=-171$, $B^{\prime}=27$, sive valor $(-171,27)$ expr.\
$\surd-1(19,\allowbreak -3,\allowbreak 41)(\mathrm{mod.}\ 770)$.

Hinc iam sequitur, si $\Delta(p,-q,r)$ non sit residuum quadraticum ipsius $D$,
$\varphi$ per nullam formam ternariam determinantis $\Delta$ proprie
repraesentabilem esse posse; in eo itaque casu, ubi $\Delta,D$ inter se primi
sunt, $\Delta$ numerus characteristicus formae $\varphi$ esse debebit.

II.\ Quum $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ infinite multis modis diversis determinari
possint, etiam alii atque alii valores ipsorum $B,B^{\prime}$ inde prodibunt, qui quem
nexum inter se habeant videamus. Ponamus, etiam $\delta,\delta^{\prime},\delta^{\prime\prime}$ ita
comparatos esse, ut
\[
(\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime})\delta+
(\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime})\delta^{\prime}+
(\alpha\beta^{\prime}-\alpha^{\prime}\beta)\delta^{\prime\prime}=\mathfrak{k}
\]
fiat vel $=+1$ vel $=-1$, formamque $f$ transire per substitutionem
\[
\begin{array}{ccc}
\alpha,&\beta,&\delta\\
\alpha^{\prime},&\beta^{\prime},&\delta^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\delta^{\prime\prime}
\end{array}
\]
in
$\left(\begin{smallmatrix}\mathfrak{a},\mathfrak{a}^{\prime},\mathfrak{a}^{\prime\prime}\\\mathfrak{b},\mathfrak{b}^{\prime},\mathfrak{b}^{\prime\prime}\end{smallmatrix}\right)=\mathfrak{g}$,
cui adiuncta
$\left(\begin{smallmatrix}\mathfrak{A},\mathfrak{A}^{\prime},\mathfrak{A}^{\prime\prime}\\\mathfrak{B},\mathfrak{B}^{\prime},\mathfrak{B}^{\prime\prime}\end{smallmatrix}\right)=\mathfrak{G}$.
Tunc $g,\mathfrak{g}$ erunt aequivalentes, adeoque etiam $G$ et $\mathfrak{G}$,
et per applicationem praeceptorum in artt.\ 269, 270 traditorum\HistoricalNote{*)}{Eruendo ex transf.\ formae $f$ in $g$, transformationem formae $g$ in $f$; ex hac atque transf.\ formae $f$ in $\mathfrak{g}$, transf.\ formae $g$ in $\mathfrak{g}$; denique ex hac, per transpositionem, transf.\ formae $\mathfrak{G}$ in $G$.}
invenitur, si statuatur
\[
\begin{aligned}
(\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime})\delta+
(\beta^{\prime\prime}\gamma-\beta\gamma^{\prime\prime})\delta^{\prime}+
(\beta\gamma^{\prime}-\beta^{\prime}\gamma)\delta^{\prime\prime}&=\zeta\\
(\gamma^{\prime}\alpha^{\prime\prime}-\gamma^{\prime\prime}\alpha^{\prime})\delta+
(\gamma^{\prime\prime}\alpha-\gamma\alpha^{\prime\prime})\delta^{\prime}+
(\gamma\alpha^{\prime}-\gamma^{\prime}\alpha)\delta^{\prime\prime}&=\eta
\end{aligned}
\]
formam $\mathfrak{G}$ transire in $G$ per substitutionem
\[
\begin{array}{ccc}
k,&0,&0\\
0,&k,&0\\
\zeta,&\eta,&\mathfrak{k}
\end{array}
\]
Hinc erit
\[
B=\eta\mathfrak{k}D+\mathfrak{k}k\mathfrak{B},\qquad
B^{\prime}=\zeta\mathfrak{k}D+\mathfrak{k}k\mathfrak{B}^{\prime}
\]
adeoque, propter $\mathfrak{k}k=\pm1$, vel $B\equiv\mathfrak{B}$,
$B^{\prime}\equiv\mathfrak{B}^{\prime}$, vel $B\equiv-\mathfrak{B}$, $B^{\prime}\equiv-\mathfrak{B}^{\prime}$
$(\mathrm{mod.}\ D)$. In casu priori valores $(B,B^{\prime})$, $(\mathfrak{B},\mathfrak{B}^{\prime})$
aequivalentes vocamus, in posteriori oppositos; repraesentationem formae
$\varphi$ autem ad quemlibet valorem
\SourceLeaf{330}
expr.\ $\surd\Delta(p,\allowbreak -q,\allowbreak r)(\mathrm{mod.}\ D)$, qui ex ipsa per methodum in I
deduci potest, \textit{pertinere} dicemus. Hinc omnes valores, ad quos eadem
repraesentatio pertinet, vel aequivalentes erunt vel oppositi.

III.\ Vice versa autem, si ut ante in I repraesentatio formae $\varphi$ per $f$
haec $x=\alpha t+\beta u$ etc.\ ad valorem $(B,B^{\prime})$ pertinet, qui inde deducitur
adiumento transformationis
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
eadem quoque ad quemvis alium valorem $(\mathfrak{B},\mathfrak{B}^{\prime})$ pertinebit.
qui illi vel aequivalens est vel oppositus; \textit{i. e.}\ loco ipsorum
$\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ alios integros $\delta,\delta^{\prime},\delta^{\prime\prime}$ accipere
licebit, pro quibus aequatio $(\Omega)$ haec
\[
(\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime})\delta+
(\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime})\delta^{\prime}+
(\alpha\beta^{\prime}-\alpha^{\prime}\beta)\delta^{\prime\prime}=\pm1
\]
locum habeat, et qui ita comparati sint, ut coëfficiens $4$ et $5$ in forma ei
adiuncta, in quam $f$ per substitutionem $(S)$
\[
\begin{array}{ccc}
\alpha,&\beta,&\delta\\
\alpha^{\prime},&\beta^{\prime},&\delta^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\delta^{\prime\prime}
\end{array}
\]
transit, resp.\ fiant $=\mathfrak{B},\mathfrak{B}^{\prime}$. Statuatur enim
\[
\pm B=\mathfrak{B}+\eta D,\qquad \pm B^{\prime}=\mathfrak{B}^{\prime}+\zeta D
\]
(accipiendo hic et postea signa superiora vel inferiora, prout valores
$(B.\ B^{\prime})$, $(\mathfrak{B},\mathfrak{B}^{\prime})$ aequivalentes sunt vel oppositi),
unde $\zeta,\eta$ erunt integri, transeatque $g$ per substitutionem
\[
\begin{array}{ccc}
1,&0,&\zeta\\
0,&1,&\eta\\
0,&0,&\pm1
\end{array}
\]
in formam $\mathfrak{g}$, cuius determinantem esse $\Delta$, in forma adiuncta
vero coëfficientes $4$ et $5$ resp.\ $=\mathfrak{B},\mathfrak{B}^{\prime}$ fieri facile
perspicietur. Faciendo autem
\[
\alpha\zeta+\beta\eta\pm\gamma=\delta,\quad
\alpha^{\prime}\zeta+\beta^{\prime}\eta\pm\gamma^{\prime}=\delta^{\prime},\quad
\alpha^{\prime\prime}\zeta+\beta^{\prime\prime}\eta\pm\gamma^{\prime\prime}=\delta^{\prime\prime}
\]
\SourceLeaf{331}
nullo negotio patebit, $f$ per substitutionem $(S)$ transire in $\mathfrak{g}$,
atque aequationi $(\Omega)$ satisfactum esse. \textit{Q. E. D.}

\Needspace{8\baselineskip}
\Article{283}
Ex his principiis deducitur methodus sequens, omnes repraesentationes proprias
formae binariae
\[
\varphi=ptt+2qtu+ruu
\]
determinantis $D$ per ternariam $f$ determinantis $\Delta$ inveniendi.

I.\ Eruantur omnes valores diversi (\textit{i. e.}\ non-aequivalentes) expressionis
$\surd\Delta(p,\allowbreak -q,\allowbreak r)(\mathrm{mod.}\ D)$. Hoc problema pro eo casu, ubi $\varphi$
est forma primitiva atque $\Delta$ ad $D$ primus, supra (art.\ 233) solutum est,
casusque reliqui ad hunc facillime reducuntur, quam tamen rem fusius hic
explicare brevitas non permittit. Observamus tantummodo, quoties $\Delta$ ad
$D$ primus sit, expressionem $\Delta(p,-q,r)$ residuum quadraticum ipsius $D$
esse non posse, nisi $\varphi$ fuerit forma primitiva. Supponendo enim
\[
\Delta p=BB-DA^{\prime},\qquad -\Delta q=BB^{\prime}-DB^{\prime\prime},\qquad \Delta r=B^{\prime}B^{\prime}-DA
\]
fit
\[
(DB^{\prime\prime}-\Delta q)^2=(DA^{\prime}+\Delta p)(DA+\Delta r)
\]
hinc, per evolutionem et substituendo $qq-pr$ pro $D$, fit
\[
(qq-pr)(B^{\prime\prime}B^{\prime\prime}-AA^{\prime})-\Delta(Ap+2B^{\prime\prime}q+A^{\prime}r)+\Delta\Delta=0
\]
unde facile concluditur, si $p,q,r$ divisorem communem haberent, hunc etiam
ipsum $\Delta\Delta$ metiri; tunc vero $\Delta$ ad $D$ primus esse non posset.
Quare $p,q,r$ divisorem communem habere nequeunt, sive $\varphi$ erit forma
primitiva.

II.\ Designemus multitudinem horum valorum per $m$, supponamusque.
inter eos reperiri $n$ valores, qui sibi ipsis oppositi sint (statuendo $n=0$,
quando tales non adsunt). Tunc manifestum est, ex $m-n$ reliquis valoribus binos
semper oppositos fore (quoniam cuncti valores complete haberi supponuntur);
reiiciatur e binis quibusque valoribus oppositis unus ad libitum, remanebuntque
omnino valores $\frac{1}{2}(m+n)$. Ita \textit{e. g.}\ ex octo valoribus expr.\
$\surd-1(19,-3,41)$

%% ---- begin sections/source/physical332_341.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{332}
$(\mathrm{mod.}\,770)$ his $(39,237)$, $(171,-27)$, $(269,-83)$, $(291,-127)$, $(-39,-237)$, $(-171,27)$, $(-269,83)$, $(-291,127)$, quatuor posteriores sunt reiiciendi, tamquam quatuor prioribus oppositi. Ceterum perspicuum est, si $(B,B^{\prime})$ sit valor sibi ipsi oppositus, $2B$, $2B^{\prime}$ et proin etiam $2\Delta p$, $2\Delta q$, $2\Delta r$ per $D$ divisibiles fore; quodsi itaque $\Delta$, $D$ inter se primi sunt, etiam $2p$, $2q$, $2r$ per $D$ divisibiles erunt. et quum, per I, in hoc casu etiam $p$, $q$, $r$ divisorem communem habere nequeant, etiam $2$ per $D$ divisibilis esse debebit, quod fieri nequit nisi $D$ vel $=\pm1$, vel $=\pm2$. Quamobrem pro omnibus valoribus ipsius $D$ maioribus quam $2$ semper erit $n=0$, si $\Delta$ ad $D$ est primus.

III. His ita factis manifestum est, quamvis repraesentationem propriam formae $\varphi$ per $f$ necessario ad aliquem e valoribus remanentibus pertinere debere, et quidem ad unicum tantum. Quare hi valores successive sunt percurrendi, repraesentationesque ad singulos pertinentes investigandae. Ut inveniantur repraesentationes ad valorem \textit{datum} $(B,B^{\prime})$ pertinentes, primo determinanda est forma ternaria $g=\left(\begin{smallmatrix}a,\,a^{\prime},\,a^{\prime\prime}\\b,\,b^{\prime},\,b^{\prime\prime}\end{smallmatrix}\right)$, cuius determinans $=\Delta$ et in qua $a=p$, $b^{\prime\prime}=q$, $a^{\prime}=r$, $ab-b^{\prime}b^{\prime\prime}=B$, $a^{\prime}b^{\prime}-bb^{\prime\prime}=B^{\prime}$; valores ipsorum $a^{\prime\prime}$, $b$, $b^{\prime}$ hinc inveniuntur adiumento aequationum in II art.~276, ex quibus facile perspicitur, in eo casu, ubi $\Delta$, $D$ inter se primi sint, $b,b^{\prime}\,a^{\prime\prime}$ necessario fieri integros (nempe quoniam hi tres numeri, multiplicati tum per $D$ tum per $\Delta$ integros producunt). Iam si vel aliquis coëfficientium $b,b^{\prime},b^{\prime\prime}$ fractus est, vel formae $f$, $g$ non sunt aequivalentes: nullae repraesentationes formae $\varphi$ per $f$ ad $(B,B^{\prime})$ pertinentes dari possunt; si vero $b,b^{\prime},a^{\prime\prime}$ sunt integri, formaeque $f$, $g$ aequivalentes, quaevis transformatio illius in hanc, ut
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
talem repraesentationem suppeditat, puta
\[
x=\alpha t+\beta u,\quad x^{\prime}=\alpha^{\prime}t+\beta^{\prime}u,\quad x^{\prime\prime}=\alpha^{\prime\prime}t+\beta^{\prime\prime}u
\]
manifestoque nulla huiusmodi repraesentatio exstare poterit, quae non ex aliqua transformatione deduci posset. Hoc itaque modo ea problematis secundi pars, quae investigat repraesentationes \textit{proprias}, ad problema tertium iam est reducta.
\SourceLeaf{333}

IV. Ceterum transformationes diversae formae $f$ in $g$ semper producunt repraesentationes diversas, eo solo casu excepto, ubi valor $(B,B^{\prime})$ sibi ipsi oppositus est, in quo binae transformationes unicam semper repraesentationem suppeditant. Supponende enim, $f$ transire in $g$ etiam per substitutionem
\[
\begin{array}{ccc}
\alpha,&\beta,&\delta\\
\alpha^{\prime},&\beta^{\prime},&\delta^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\delta^{\prime\prime}
\end{array}
\]
(quae eandem repr. praebet ut transf. praec.), denotandoque per $k$, $\mathfrak{k}$, $\zeta$, $\eta$ numeros eosdem ut in II art. praec., erit
\[
B=k\mathfrak{k}B+\eta\mathfrak{k}D,\quad B^{\prime}=k\mathfrak{k}B^{\prime}+\zeta\mathfrak{k}D
\]
si itaque vel uterque $k$, $\mathfrak{k}$ supponitur $=+1$, vel uterque $=-1$, erit (quia casum $D=0$ exclusimus) $\zeta=0$, $\eta=0$, unde facile sequitur $\delta=\gamma$, $\delta^{\prime}=\gamma^{\prime}$, $\delta^{\prime\prime}=\gamma^{\prime\prime}$; quare illae duae transformationes in eo solo casu diversae esse possunt, ubi alter numerorum $k$, $\mathfrak{k}$ est $+1$, alter $-1$; tunc erit $B\equiv-B$, $B^{\prime}\equiv-B^{\prime}$, $(\mathrm{mod.}\,D)$, sive valor $(B,B^{\prime})$ sibi ipsi oppositus.

V. Ex iis, quae supra (art.~271) de criteriis formarum definitarum et indefinitarum tradidimus, facile sequitur, si $\Delta$ sit positivus, $D$ negativus, atque $\varphi$ forma negativa, $g$ fieri formam definitam negativam; si vero $\Delta$ sit positivus, atque vel $D$ positivus, vel $D$ negativus et $\varphi$ forma positiva, $g$ evadere formam indefinitam. Iam quum $f$, $g$ certo aequivalentes esse nequeant, nisi respectu huius qualitatis similes sint, manifestum est, formas binarias determinantis positivi nec non positivas, per ternariam negativam proprie repraesentari non posse, neque formas binarias negativas per ternariam indefinitam determinantis positivi; sed per formam ternariam prioris posteriorisve speciei unice binarias posterioris priorisve resp. Simili modo concluditur, per formam ternariam determinantis negativi definitam (\textit{i.~e.} positivam) unice repraesentari binarias positivas, per indefinitam unice negativas et formas det. positivi.

\Needspace{8\baselineskip}
\Article{284}
Quum repraesentationes \textit{impropriae} formae binariae $\varphi$ determinantis $D$ per ternariam $f$, cui adiuncta est $F$, eae sint, ex quibus repraesentationes
\SourceLeaf{334}
impropriae numeri $D$ per formam $F$ sequuntur, $\varphi$ per $f$ manifesto nequit improprie repraesentari, nisi $D$ factores quadratos implicet. Ponamus, omnia quadrata ipsum $D$ metientia (praeter $1$) esse $ee$, $e^{\prime}e^{\prime}$, $e^{\prime\prime}e^{\prime\prime}$ etc. (quorum multitudo finita erit, quia supponimus, non esse $D=0$), praebebitque quaelibet repr. impr. formae $\varphi$ per $f$ repraesentationem numeri $D$ per $F$, in qua valores indeterminatarum aliquem e numeris $e$, $e^{\prime}$, $e^{\prime\prime}$ etc. pro divisore communi maximo habent; hoc respectu brevitatis caussa quamvis repr. impr. formae $\varphi$ ad divisorem quadratum $ee$ vel $e^{\prime}e^{\prime}$ vel $e^{\prime\prime}e^{\prime\prime}$ etc. \textit{pertinere} dicemus. Iam omnes repr. formae $\varphi$ ad eundem divisorem quadratum \textit{datum} $ee$ (cuius radicem $e$ positive acceptam supponimus) pertinentes per regulas sequentes inveniuntur, ex quarum demonstratione synthetica, propter brevitatem hic praeferenda, analysis per quam evolutae sunt, facile restitui poterit.

\textit{Primo} eruantur omnes formae binariae determinantis $\frac{D}{ee}$, quae in formam $\varphi$ transeunt per substitutionem propriam talem $T=\kappa t+\lambda u$, $U=\mu u$, designantibus $T$, $U$ indeterminatas talis formae; $t$, $u$ indet. formae $\varphi$; $\kappa$, $\mu$ integros positivos (quorum productum itaque $=e$); $\lambda$ integrum positivum minorem quam $\mu$ (sive etiam cifram). Hae formae, cum transformationibus respondentibus, ita inveniuntur:

Aequetur $\kappa$ successive singulis divisoribus ipsius $e$ positive acceptis (inclusis etiam $1$ et $e$), fiatque $\mu=\frac{e}{\kappa}$; pro singulis valoribus determinatis ipsorum $\kappa$, $\mu$ tribuantur ipsi $\lambda$ omnes valores integri a $0$ usque ad $\mu-1$, quo pacto omnes transformationes certo habebuntur. Iam forma, quae per quamvis substitutionem $T=\kappa t+\lambda u$, $U=\mu u$ in $\varphi$ transit, invenitur investigando formam, in quam $\varphi$ transit per hanc $t=\frac{1}{\kappa}T-\frac{\lambda}{e}U$, $u=\frac{1}{\mu}U$; sic formae singulis transformationibus respondentes obtinebuntur; sed ex omnibus his formis eae tantum retinendae sunt, in quibus omnes tres coëfficientes evadunt integri\HistoricalNote{*)}{Si de hoc problemate fusius agere hic liceret, solutionem admodum contrahere possemus. Id statim obvium est, pro $\kappa$ alios divisores ipsius $e$ accipere non esse necessarium, nisi quorum quadratum metiatur coëfficientem primum formae $\varphi$. Ceterum hoc problema, ex quo etiam solutiones simpliciores probl. artt.~213, 214 deduci possunt, alia occasione idonea resumere nobis reservamus.}.

\textit{Secundo} ponamus $\Phi$ esse aliquam ex hisce formis, quae in $\varphi$ transeat per subst. $T=\kappa t+\lambda u$, $U=\mu u$; investigentur omnes repraesentationes \textit{propriae}
\SourceLeaf{335}
formae $\Phi$ per $f$ (si quae dantur), exhibeanturque indefinite per
\[
x=\mathfrak{A}T+\mathfrak{B}U,\quad x^{\prime}=\mathfrak{A}^{\prime}T+\mathfrak{B}^{\prime}U,\quad x^{\prime\prime}=\mathfrak{A}^{\prime\prime}T+\mathfrak{B}^{\prime\prime}U\quad\ldots\quad(\mathfrak{R})
\]
denique ex singulis $(\mathfrak{R})$ deducatur repraesentatio
\[
x=\alpha t+\beta u,\quad x^{\prime}=\alpha^{\prime}t+\beta^{\prime}u,\quad x^{\prime\prime}=\alpha^{\prime\prime}t+\beta^{\prime\prime}u\quad\ldots\quad(\rho)
\]
per aequationes
\[
\begin{array}{llll}
\alpha=\kappa\mathfrak{A},&\alpha^{\prime}=\kappa\mathfrak{A}^{\prime},&\alpha^{\prime\prime}=\kappa\mathfrak{A}^{\prime\prime}&\ldots\quad(R)\\
\beta=\lambda\mathfrak{A}+\mu\mathfrak{B},&\beta^{\prime}=\lambda\mathfrak{A}^{\prime}+\mu\mathfrak{B}^{\prime},&\beta^{\prime\prime}=\lambda\mathfrak{A}^{\prime\prime}+\mu\mathfrak{B}^{\prime\prime}&
\end{array}
\]
Eodem prorsus modo, ut forma $\Phi$, tractentur formae reliquae per regulam primam inventae (si plures adsunt), ita ut ex singulis cuiusque repraesentationibus propriis aliae repraesentationes deriventur, dicoque, hoc modo prodire cunctas repraesentationes formae $\varphi$ ad divisorem $ee$ pertinentes, et quidem quamlibet semel tantum.

\textit{Dem.} I. Formam ternariam $f$ per quamvis substitutionem $(\rho)$ revera transire in $\varphi$, tam obvium est, ut explicatione ampliori non opus sit; quamlibet autem repr. $(\rho)$ esse impropriam et ad divisorem $ee$ pertinere, inde patet, quod numeri $\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime}$, $\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime}$, $\alpha\beta^{\prime}-\alpha^{\prime}\beta$ resp. fiunt $=e(\mathfrak{A}^{\prime}\mathfrak{B}^{\prime\prime}-\mathfrak{A}^{\prime\prime}\mathfrak{B}^{\prime})$, $e(\mathfrak{A}^{\prime\prime}\mathfrak{B}-\mathfrak{A}\mathfrak{B}^{\prime\prime})$, $e(\mathfrak{A}\mathfrak{B}^{\prime}-\mathfrak{A}^{\prime}\mathfrak{B})$, unde illorum divisor comm. max. manifesto erit $e$ (quoniam $(\mathfrak{R})$ est repraesentatio propria).

II. Ostendemus, ex quavis repraesentatione data $(\rho)$ formae $\varphi$, inveniri posse repraesentationem propriam formae determinantis $\frac{D}{ee}$, inter formas per regulam primam inventas contentae, sive ex valoribus datis ipsorum $\alpha,\allowbreak \alpha^{\prime},\allowbreak \alpha^{\prime\prime},\allowbreak \beta,\allowbreak \beta^{\prime},\allowbreak \beta^{\prime\prime}$ deduci posse valores integros ipsorum $\kappa$, $\lambda$, $\mu$, conditionibus praescriptis, atque valores ipsorum $\mathfrak{A}$, $\mathfrak{A}^{\prime}$, $\mathfrak{A}^{\prime\prime}$, $\mathfrak{B}$, $\mathfrak{B}^{\prime}$, $\mathfrak{B}^{\prime\prime}$, aequationibus $(R)$ satisfacientes, et quidem unico tantum modo. Primo statim patet ex tribus aequ. primis in $(R)$, pro $\kappa$ accipi debere divisorem communem maximum ipsorum $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ signo positivo (quum enim $\mathfrak{A}^{\prime}\mathfrak{B}^{\prime\prime}-\mathfrak{A}^{\prime\prime}\mathfrak{B}^{\prime}$, $\mathfrak{A}^{\prime\prime}\mathfrak{B}-\mathfrak{A}\mathfrak{B}^{\prime\prime}$, $\mathfrak{A}\mathfrak{B}^{\prime}-\mathfrak{A}^{\prime}\mathfrak{B}$ divisorem communem non habere debeant, etiam $\mathfrak{A}$, $\mathfrak{A}^{\prime}$, $\mathfrak{A}^{\prime\prime}$ div. comm. habere nequeunt); hinc etiam $\mathfrak{A}$, $\mathfrak{A}^{\prime}$, $\mathfrak{A}^{\prime\prime}$ determinati erunt, nec non $\mu=\frac{e}{\kappa}$ (quem necessario integrum fieri facile perspicitur). Ponamus, tres integros $\mathfrak{a}$, $\mathfrak{a}^{\prime}$, $\mathfrak{a}^{\prime\prime}$ ita acceptos esse, ut fiat $\mathfrak{a}\mathfrak{A}+\mathfrak{a}^{\prime}\mathfrak{A}^{\prime}+\mathfrak{a}^{\prime\prime}\mathfrak{A}^{\prime\prime}=1$, scribamusque brevitatis caussa $k$ pro $\mathfrak{a}\mathfrak{B}+\mathfrak{a}^{\prime}\mathfrak{B}^{\prime}+\mathfrak{a}^{\prime\prime}\mathfrak{B}^{\prime\prime}$.
\SourceLeaf{336}
Tunc ex tribus ultimis aeq. $(R)$ sequitur, esse debere $\mathfrak{a}\beta+\mathfrak{a}^{\prime}\beta^{\prime}+\mathfrak{a}^{\prime\prime}\beta^{\prime\prime}=\lambda+\mu k$, unde statim patet, pro $\lambda$ unicum tantummodo valorem inter limites $0$ et $\mu-1$ situm dari. Quo facto quum etiam $\mathfrak{B}$, $\mathfrak{B}^{\prime}$, $\mathfrak{B}^{\prime\prime}$ valores determinatos nanciscantur. nihil superest, nisi ut demonstremus, hos semper hinc integros evadere. Fiet autem
\[
\begin{aligned}
\mathfrak{B}=\frac{1}{\mu}(\beta-\lambda\mathfrak{A})
&=\frac{1}{\mu}(\beta(1-\mathfrak{a}\mathfrak{A})-\mathfrak{A}(\mathfrak{a}^{\prime}\beta^{\prime}+\mathfrak{a}^{\prime\prime}\beta^{\prime\prime}))+\mathfrak{A}k\\
&=\frac{1}{\mu}(\mathfrak{a}^{\prime\prime}(\mathfrak{A}^{\prime\prime}\beta-\mathfrak{A}\beta^{\prime\prime})-\mathfrak{a}^{\prime}(\mathfrak{A}\beta^{\prime}-\mathfrak{A}^{\prime}\beta))+\mathfrak{A}k\\
&=\frac{1}{e}(\mathfrak{a}^{\prime\prime}(\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime})-\mathfrak{a}^{\prime}(\alpha\beta^{\prime}-\alpha^{\prime}\beta))+\mathfrak{A}k
\end{aligned}
\]
eritque adeo manifesto integer, similiterque facile confirmatur, etiam ipsos $\mathfrak{B}^{\prime}$, $\mathfrak{B}^{\prime\prime}$ valores integros nancisci. --- Ex his ratiociniis colligitur, nullam repraesentationem impropriam formae $\varphi$ per $f$, ad divisorem $ee$ pertinentem, exstare posse, quae per methodum traditam vel non vel pluries obtineatur.

Quodsi iam eodem modo reliqui divisores quadrati ipsius $D$ tractantur, repraesentationesque ad singulos pertinentes eruuntur, cunctae repraesentationes impropriae formae $\varphi$ per $f$ habebuntur.

Ceterum ex hac solutione facile deducitur, theorema ad finem art. praec. pro repraess. propriis traditum etiam ad improprias patere, scilicet generaliter nullam formam binariam positivam det. negativi per ternariam negativam repraesentari posse etc.; patet enim, si $\varphi$ sit forma talis binaria, quae propter illud theorema per $f$ proprie repraesentari nequeat, etiam omnes formas determinantium $\frac{D}{ee}$, $\frac{D}{e^{\prime}e^{\prime}}$ etc., ipsam $\varphi$ implicantes per $f$ proprie repraesentari non posse, quum hae formae omnes determinantem eodem signo affectum habeant ut $\varphi$. et, quoties hi determinantes negativi sunt, vel omnes evadant formae positivae vel negativae, prout $\varphi$ ad illas vel ad has pertinet.

\Needspace{8\baselineskip}
\Article{285}
De quaestionibus problema tertium nobis propositum constituentibus (ad quod duo priora in praecc. sunt reducta), scilicet propositis duabus formis ternariis eiusdem determinantis, diiudicare, utrum aequivalentes sint necne, et in casu priori omnes transformationes alterius in alteram invenire, pauca tantum hoc loco inserere possumus, quum solutio completa, qualem pro problematibus analogis in formis binariis tradidimus, hic adhuc maioribus difficultatibus sit obnoxia.
\SourceLeaf{337}
Quamobrem ad quosdam casus particulares, propter quos praecipue haecce digressio instituta est, disquisitionem nostram limitabimus.

I\quad Pro determinante $+1$ supra ostensum est, omnes formas ternarias in duas classes distribui, quarum altera omnes formas indefinitas, altera omnes definitas (negativas) contineat. Hinc statim concluditur, duas formas ternarias quascunque det.~$1$ aequivalentes esse, si vel utraque sit definita vel utraque indefinita; si vero altera sit definita, altera indefinita, aequivalentiam locum non habere (propositionis pars posterior manifesto valet generaliter pro formis determinantis cuiuscunque). --- Simili modo duae formae quaecunque determinantis $-1$ certo aequivalebunt, si vel utraque definita est, vel utraque indefinita. --- Duae formae definitae determinantis $2$ semper aequivalebunt; duae indefinitae non aequivalebunt, si in altera tres coëfficientes primi omnes pares sunt, in altera vero non omnes sunt pares; in casibus reliquis (si vel utraque tres coëfficientes primos simul pares habet, vel neutra) aequivalebunt. --- Hoc modo adhuc multo plures propositiones speciales exhibere possemus, si supra (art.~277) plura exempla evoluta fuissent.

II. Pro omnibus hisce casibus poterit etiam, designantibus $f$, $f^{\prime}$ formas ternarias aequivalentes, transformatio una alterius in alteram inveniri. Nam pro omnibus casibus in quavis classe formarum ternariarum multitudo satis parva formarum supra assignata est, ad quarum aliquam per methodos uniformes quaevis forma eiusdem classis reduci possit; has omnes ad unicam reducere ibidem docuimus. Sit $F$ haec forma in ea classe, in qua sunt $f$, $f^{\prime}$, poteruntque per praecepta supra tradita inveniri transformationes formarum $f$, $f^{\prime}$ in $F$, nec non formae $F$ in $f$, $f^{\prime}$. Hinc per art.~270 deduci poterunt transformationes formae $f$ in $f^{\prime}$ formaeque $f^{\prime}$ in $f$.

III. Superesset itaque tantummodo, ostendere, quo pacto ex una transformatione formae ternariae $f$ in aliam $f^{\prime}$ omnes transformationes possibiles derivari possint. Hoc problema pendet ab alio simpliciori, scilicet invenire omnes transformationes formae ternariae $f$ in se ipsam. Nimirum si $f$ per plures substitutiones $(\tau)$, $(\tau^{\prime})$, $(\tau^{\prime\prime})$ etc. in se ipsam et per substitutionem $(t)$ in $f^{\prime}$ transit, patet si ad normam art.~270 combinetur transformatio $(t)$ cum $(\tau)$, $(\tau^{\prime})$, $(\tau^{\prime\prime})$ etc., prodire transformationes, per quas omnes $f$ in $f^{\prime}$ transeat; praeterea per calculum facile probatur, quamvis transformationem formae $f$ in $f^{\prime}$ hoc modo deduci posse e combinatione transformationis datae $(t)$ formae $f$ in $f^{\prime}$ cum aliqua (et quidem
\SourceLeaf{338}
\textit{unica}) transformatione formae $f$ in se ipsam, adeoque ex combinatione transformationis datae formae $f$ in $f^{\prime}$ cum \textit{omnibus} transformationibus formae $f$ in se ipsam oriri \textit{omnes} transformationes formae $f$ in $f^{\prime}$, et quidem singulas semel tantum.

Investigationem omnium transformationum formae $f$ in se ipsam ad eum casum hic restringimus, ubi $f$ est forma definita, cuius coëfficientes $4,5,6$ omnes $=0$\HistoricalNote{*)}{Casus reliqui ubi $f$ est forma definita, ad hunc reduci possunt; si vero $f$ est forma indefinita, methodus omnino diversa adhibenda, transformationumque multitudo infinita erit.}. Sit itaque $f=\left(\begin{smallmatrix}a,\,a^{\prime},\,a^{\prime\prime}\\0,\,0,\,0\end{smallmatrix}\right)$, exhibeanturque omnes substitutiones, per quas $f$ in se ipsam transit, indefinite per
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
ita ut satisfieri debeat aequationibus
\[
\begin{aligned}
a\alpha\alpha+a^{\prime}\alpha^{\prime}\alpha^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}\alpha^{\prime\prime}&=a&&\ldots\quad(\Omega)\\
a\beta\beta+a^{\prime}\beta^{\prime}\beta^{\prime}+a^{\prime\prime}\beta^{\prime\prime}\beta^{\prime\prime}&=a^{\prime}\\
a\gamma\gamma+a^{\prime}\gamma^{\prime}\gamma^{\prime}+a^{\prime\prime}\gamma^{\prime\prime}\gamma^{\prime\prime}&=a^{\prime\prime}\\
a\alpha\beta+a^{\prime}\alpha^{\prime}\beta^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}\beta^{\prime\prime}&=0\\
a\alpha\gamma+a^{\prime}\alpha^{\prime}\gamma^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}\gamma^{\prime\prime}&=0\\
a\beta\gamma+a^{\prime}\beta^{\prime}\gamma^{\prime}+a^{\prime\prime}\beta^{\prime\prime}\gamma^{\prime\prime}&=0
\end{aligned}
\]
Iam tres casus sunt distinguendi:

I. Quando $a$, $a^{\prime}$, $a^{\prime\prime}$ (qui idem signum habebunt) omnes sunt inaequales, supponamus $a<a^{\prime}$, $a^{\prime}<a^{\prime\prime}$ (si alius magnitudinis ordo adest, eaedem conclusiones prorsus simili modo eruentur). Tunc aequ. prima in $(\Omega)$ manifesto requirit, ut sit $\alpha^{\prime}=\alpha^{\prime\prime}=0$. adeoque $\alpha=\pm1$; hinc per aequ.~$4,5$ erit $\beta=0$. $\gamma=0$; similiter ex aequ.~$2$ erit $\beta^{\prime\prime}=0$, et proin $\beta^{\prime}=\pm1$; hinc fit, per aequ.~$6$, $\gamma^{\prime}=0$, et per $3$, $\gamma^{\prime\prime}=\pm1$, ita ut (ob signorum ambiguitatem independentem) omnino habeantur $8$ transformationes diversae.

II. Quando e numeris $a$, $a^{\prime}$, $a^{\prime\prime}$ duo sunt aequales, \textit{e.~g.} $a^{\prime}=a^{\prime\prime}$, tertius inaequalis, supponamus

\textit{primo} $a<a^{\prime}$. Tunc eodem modo ut in casu praec. erit $\alpha^{\prime}=0$, $\alpha^{\prime\prime}=0$, $\alpha=\pm1$, $\beta=0$, $\gamma=0$; ex aequ.~$2,3,6$ autem facile deducitur, esse debere
\SourceLeaf{339}
vel $\beta^{\prime}=\pm1$, $\gamma^{\prime}=0$, $\beta^{\prime\prime}=0$, $\gamma^{\prime\prime}=\pm1$, vel $\beta^{\prime}=0$, $\gamma^{\prime}=\pm1$, $\beta^{\prime\prime}=\pm1$, $\gamma^{\prime\prime}=0$.

Si vero, \textit{secundo}, $a>a^{\prime}$, eaedem conclusiones sic obtinentur: ex aequ.~$2,3$ necessario erit $\beta=0$, $\gamma=0$, et vel $\beta^{\prime}=\pm1$, $\gamma^{\prime}=0$, $\beta^{\prime\prime}=0$, $\gamma^{\prime\prime}=\pm1$, vel $\beta^{\prime}=0$, $\gamma^{\prime}=\pm1$, $\beta^{\prime\prime}=\pm1$, $\gamma^{\prime\prime}=0$; pro suppositione utraque ex aequ.~$4,5$ erit $\alpha^{\prime}=0$, $\alpha^{\prime\prime}=0$, atque ex $1$, $\alpha=\pm1$. Habentur itaque, pro utroque casu, $16$ transformationes diversae. --- Duo casus reliqui, ubi vel $a=a^{\prime\prime}$, vel $a=a^{\prime}$, prorsus simili modo absolvuntur, si modo characteres $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ in priori cum $\beta$, $\beta^{\prime}$, $\beta^{\prime\prime}$, in posteriori cum $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ resp. commutantur.

III. Quando omnes $a$, $a^{\prime}$, $a^{\prime\prime}$ aequales sunt, aequationes $1,2,3$ requirunt, ut e tribus numeris $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$, nec non ex $\beta$, $\beta^{\prime}$, $\beta^{\prime\prime}$, ut et ex $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ bini sint $=0$, tertius $=\pm1$. Per aequ.~$4,5,6$ autem facile intelligitur, e tribus numeris $\alpha$, $\beta$, $\gamma$ unum tantummodo $=\pm1$ esse posse, similiterque ex $\alpha^{\prime}$, $\beta^{\prime}$, $\gamma^{\prime}$, nec non ex $\alpha^{\prime\prime}$, $\beta^{\prime\prime}$, $\gamma^{\prime\prime}$. Quamobrem sex tantummodo combinationes dantur
\[
\begin{array}{c|c|c|c|c|c|c|}
\alpha&\alpha&\alpha^{\prime}&\alpha^{\prime}&\alpha^{\prime\prime}&\alpha^{\prime\prime}&=\pm1\\
\beta^{\prime}&\beta^{\prime\prime}&\beta&\beta^{\prime\prime}&\beta&\beta^{\prime}&=\pm1\\
\gamma^{\prime\prime}&\gamma^{\prime}&\gamma^{\prime\prime}&\gamma&\gamma^{\prime}&\gamma&=\pm1
\end{array}
\quad\text{Coëfficientes seni reliqui }=0
\]
ita ut ob signorum ambiguitatem omnino $48$ transformationes habeantur. --- Idem typus etiam casus praecedentes complectitur: sed e sex columnis primis prima sola accipi debet, quando $a$, $a^{\prime}$, $a^{\prime\prime}$ omnes sunt inaequales; columna prima et secunda, quando $a^{\prime}=a^{\prime\prime}$; prima et tertia, quando $a=a^{\prime}$; prima et sexta, quando $a=a^{\prime\prime}$.

Hinc colligitur, si forma $f=axx+a^{\prime}x^{\prime}x^{\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}$ in aliam aequivalentem $f^{\prime}$ transeat per substitutionem
\[
x=\delta y+\varepsilon y^{\prime}+\zeta y^{\prime\prime},\quad x^{\prime}=\delta^{\prime}y+\varepsilon^{\prime}y^{\prime}+\zeta^{\prime}y^{\prime\prime},\quad x^{\prime\prime}=\delta^{\prime\prime}y+\varepsilon^{\prime\prime}y^{\prime}+\zeta^{\prime\prime}y^{\prime\prime}
\]
omnes transf. formae $f$ in $f^{\prime}$ contineri sub schemate sequente:
\[
\begin{array}{c|c|c|c|c|c|l}
x&x&x^{\prime}&x^{\prime}&x^{\prime\prime}&x^{\prime\prime}&=\pm(\delta y+\varepsilon y^{\prime}+\zeta y^{\prime\prime})\\
x^{\prime}&x^{\prime\prime}&x&x^{\prime\prime}&x&x^{\prime}&=\pm(\delta^{\prime}y+\varepsilon^{\prime}y^{\prime}+\zeta^{\prime}y^{\prime\prime})\\
x^{\prime\prime}&x^{\prime}&x^{\prime\prime}&x&x^{\prime}&x&=\pm(\delta^{\prime\prime}y+\varepsilon^{\prime\prime}y^{\prime}+\zeta^{\prime\prime}y^{\prime\prime})
\end{array}
\]
eo discrimine, ut sex columnae primae omnes adhibendae sint, quando $a=a^{\prime}=a^{\prime\prime}$;
\SourceLeaf{340}
columna $1$ et $2$, quando $a^{\prime}$, $a^{\prime\prime}$ aequales, $a$ inaequalis; $1$ et $3$, quando $a=a^{\prime}$; $1$ et $6$, quando $a=a^{\prime\prime}$; denique columna prima sola, quando $a$, $a^{\prime}$, $a^{\prime\prime}$ omnes inaequales. In casu primo transformationum multitudo erit $48$, in secundo, tertio et quarto $16$, in quinto. $8$.

\Needspace{16\baselineskip}
\begin{center}
$\begin{array}{ccc}*&\quad&*\\&*&\end{array}$
\end{center}

\begin{center}
\textit{QUAEDAM APPLICATIONES AD THEORIAM FORMARUM BINARIARUM.}
\end{center}

\begin{center}
\textit{De invenienda forma, e cuius duplicatione forma binaria data generis principalis oriatur.}
\end{center}

Ab hac succincta primorum elementorum theoriae formarum ternariarum expositione ad quasdem applicationes speciales progredimur, inter quas primum locum meretur sequens

\Needspace{8\baselineskip}
\Article{286}
\textsc{Problema.} \textit{Proposita forma binaria $F=(A,B,C)$ determinantis $D$ ad genus principale pertinente: invenire formam binariam $f$, e cuius duplicatione illa oriatur.}

\textit{Sol.} I. Quaeratur repraesentatio propria formae ipsi $F$ oppositae $F^{\prime}=ATT-2BTU+CUU$ per formam. ternariam $xx-2yz$, quae sit
\[
x=\alpha T+\beta U,\quad y=\alpha^{\prime}T+\beta^{\prime}U,\quad z=\alpha^{\prime\prime}T+\beta^{\prime\prime}U
\]
quod fieri posse e theoria praec. formarum ternariarum facile colligitur. Quum enim $F$ per hyp. sit e genere principali, dabitur valor expr. $\surd(A,\allowbreak B,\allowbreak C)(\mathrm{mod.}\,\allowbreak D)$, unde inveniri poterit forma ternaria $\varphi$ determinantis $1$, in quam $(A,-B,C)$ tamquam pars ingrediatur, cuius formae coëfficientes omnes fore integros nullo negotio perspicietur. Aeque facile intelligitur, $\varphi$ fore formam indefinitam (quoniam per hyp. $F$ certo non est forma negativa); unde necessario formae $xx-2yz$ aequivalens erit. Assignari poterit itaque transformatio huius in illam, quae repraesentationem propriam formae $F^{\prime}$ per $xx-2yz$ suppeditabit. --- Tunc igitur erit
\[
A=\alpha\alpha-2\alpha^{\prime}\alpha^{\prime\prime},\quad -B=\alpha\beta-\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime},\quad C=\beta\beta-2\beta^{\prime}\beta^{\prime\prime}
\]
\SourceLeaf{341}
porro designatis numeris $\alpha\beta^{\prime}-\alpha^{\prime}\beta$, $\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime}$, $\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime}$ per $a,b,c$ resp., hi divisorem communem non habebunt, eritque $D=bb-2ac$.

II. Hinc adiumento observationis ultimae art.~235 facile concluditur, $F$ transire per substitutionem $2\beta^{\prime},\allowbreak \beta,\allowbreak \beta,\allowbreak \beta^{\prime\prime};\ 2\alpha^{\prime},\allowbreak \alpha,\allowbreak \alpha,\allowbreak \alpha^{\prime\prime}$ in productum formae $(2a,-b,c)$ in se ipsam, nec non per substitutionem $\beta^{\prime},\allowbreak \beta,\allowbreak \beta,\allowbreak 2\beta^{\prime\prime};\ \alpha^{\prime},\allowbreak \alpha,\allowbreak \alpha,\allowbreak 2\alpha^{\prime\prime}$ in productum formae $(a,-b,2c)$ in se ipsam. Iam divisor communis maximus numerorum $2a,2b,2c$ est $2$; si itaque $c$ est impar, $2a,2b,c$ divisorem communem non habebunt, sive $(2a,-b,c)$ erit forma proprie primitiva; similiter, si $a$ est impar, $(a,-b,2c)$ forma proprie primitiva erit; in casu priori $F$ oritur ex duplicatione formae $(2a,-b,c)$, in posteriori ex duplicatione formae $(a,-b,2c)$, (V. concl.~4, art.~235); unus vero horum casuum certo semper locum habebit. Si enim uterque $a,c$ esset par, $b$ necessario foret impar; iam facile confirmatur, esse $\beta^{\prime\prime}a+\beta b+\beta^{\prime}c=0$, $\alpha^{\prime\prime}a+\alpha b+\alpha^{\prime}c=0$, unde sequeretur, $\beta b$, $\alpha b$, adeoque etiam $\alpha$ et $\beta$ esse pares. Hinc autem $A$ et $C$ forent pares, quod esset contra hypothesin, secundum quam $F$ est forma e genere principali adeoque ex ordine proprie primitivo. --- Ceterum fieri etiam potest, ut tum $a$ tum $c$ impares sint, in quo itaque casu duae statim formae habebuntur, e quarum duplicatione $F$ oritur.

\textit{Ex.} Proposita sit forma $F=(5.\,2,31)$, det.~$-151$. Valor expressionis $\surd(5,2,31)$ hic invenitur $(55,22)$; hinc forma ternaria $\varphi=\left(\begin{smallmatrix}5,&31,&4\\11,&0,&-2\end{smallmatrix}\right)$; huic per praecepta art.~272 aequivalens invenitur forma $\left(\begin{smallmatrix}1,&1.&-1\\0,&0,&0\end{smallmatrix}\right)$, quae in $\varphi$ transit per substitutionem $\left\{\begin{smallmatrix}2,&2,&1\\1,&-6,&-2\\0,&3,&1\end{smallmatrix}\right\}$. Hinc adiumento transformationum in art.~277 traditarum invenitur, $\left(\begin{smallmatrix}1,&0,&0\\-1,&0,&0\end{smallmatrix}\right)$ transire in $\varphi$ per substitutionem $\left\{\begin{smallmatrix}3.&-7,&-2\\2,&-1,&0\\1,&-9,&-3\end{smallmatrix}\right\}$. Fit itaque $a=11$, $b=-17$, $c=20$; quare quum $a$ sit impar, $F$ oritur ex duplicatione formae $(11,17,40)$ transitque in productum huius formae in se ipsam per substitutionem $-1,-7,-7,-18;\ 2,3,3,2$.

\begin{center}
\textit{Omnibus characteribus, praeter eos, qui in artt.\ $263,264$ impossibiles inventi sunt, genera revera respondent.}
\end{center}

\Needspace{8\baselineskip}
\Article{287}
Circa problema in art. praec. solutum sequentes adhuc annotationes adiicimus.

I. Si forma $F$ per substitutionem $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ in productum e duabus formis $(h,i,k)$, $(h^{\prime},i^{\prime},k^{\prime})$ transformatur, (utraque uti semper suppo%
%
%% ---- begin sections/source/physical342_351.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{342}%
nimus proprie accepta), habebuntur aequationes, ex concl. 3 art. 235 facile deducendae:
\[
\begin{gathered}
p^{\prime\prime}hn^{\prime}-p^{\prime}h^{\prime}n-p(in^{\prime}-i^{\prime}n)=0\\
(p^{\prime\prime}-p^{\prime})(in^{\prime}+i^{\prime}n)-p(kn^{\prime}-k^{\prime}n)+p^{\prime\prime\prime}(hn^{\prime}-h^{\prime}n)=0\\
p^{\prime}kn^{\prime}-p^{\prime\prime}k^{\prime}n-p^{\prime\prime\prime}(in^{\prime}-i^{\prime}n)=0
\end{gathered}
\]
tresque aliae ex his per commutationem numerorum $p$, $p^{\prime}$, $p^{\prime\prime}$, $p^{\prime\prime\prime}$ cum $q$, $q^{\prime}$, $q^{\prime\prime}$, $q^{\prime\prime\prime}$ oriundae; $n$, $n^{\prime}$ sunt radices quadratae positivae e quotientibus prodeuntibus, si determinantes formarum $(h,i,k)$, $(h^{\prime},i^{\prime},k^{\prime})$ per det. formae $F$ dividuntur. Si itaque hae formae sunt identicae, sive $n=n^{\prime}$, $h=h^{\prime}$, $i=i^{\prime}$, $k=k^{\prime}$, illae aequationes transeunt in has:
\[
(p^{\prime\prime}-p^{\prime})hn=0,\quad (p^{\prime\prime}-p^{\prime})in=0,\quad (p^{\prime\prime}-p^{\prime})kn=0
\]
unde erit \textit{necessario} $p^{\prime}=p^{\prime\prime}$, prorsusque simili modo $q^{\prime}=q^{\prime\prime}$. --- Tribuendo itaque formis $(h,i,k)$, $(h^{\prime},i^{\prime},k^{\prime})$ \textit{easdem} indeterminatas $t$, $u$, designandoque indeterminatas formae $F$ per $T$, $U$, transibit $F$ per substitutionem
\[
T=ptt+2p^{\prime}tu+p^{\prime\prime\prime}uu,\quad U=qtt+2q^{\prime}tu+q^{\prime\prime\prime}uu\quad\text{in}\quad (htt+2itu+kuu)^2
\]

II. Si forma $F$ oritur e duplicatione formae $f$, orietur etiam e duplicatione cuiusvis alius formae cum $f$ in eadem classe contentae sive classis formae $F$ e duplicatione classis formae $f$ (V. art. 238). Ita in ex. art. praec. $(5,2,31)$ orietur etiam e duplicatione formae $(11,-5,16)$, ipsi $(11,17,40)$ proprie aequivalentis. Ex una classe, per cuius dupl. classis formae $F$ oritur, \textit{omnes} (si plures dantur) inveniuntur adiumento probl. 260; in exemplo nostro alia huiusmodi classis positiva non dabitur, quia una tantummodo classis anceps proprie primitiva positiva det. $-151$ exstat (puta principalis); quum e compositione classis unicae ancipitis negativae $(-1,0,-151)$, cum classe $(11,-5,16)$ oriatur classis $(-11,-5.\ -16)$, haec erit unica negativa, e cuius duplicatione classis $(5,2,31)$ oritur.

III. Quum per solutionem ipsam probl. art. praec. evictum sit, quamvis classem formarum binariarum proprie primitivam (positivam) ad genus principale pertinentem ex alicuius classis pr. prim. eiusdem det. duplicatione oriri posse: theorema art. 261, per quod certi eramus, \textit{ad minimum} semissi omnium characterum
\SourceLeaf{343}
pro determinante non-quadrato dato $D$ assignabilium genera proprie primitiva (positiva) respondere non posse, eo iam ampliatur, ut \textit{praecise} semissi omnium horum characterum talia genera revera respondeant, alterique ideo semissi nulla respondere possint (V. demonstr. illius theor.). Quare quum in art. 264 omnes illi characteres assignabiles in duas species $P$, $Q$ aequaliter distributi sint, e quibus posteriores $Q$ formis pr. prim. (positivis) respondere non posse probatum erat, de reliquis autem $P$ incertum maneret, an singulis genera semper revera responderent: nunc hoc dubium penitus est sublatum, certique sumus, in toto characterum complexu $P$ nullum adesse, cui genus non respondeat. --- Hinc facile quoque deducitur, pro determinante negativo in ordine pr. prim. \textit{negativo}, in quo omnes $P$ impossibiles \textit{solosque} $Q$ possibiles esse in art. 264, I ostensum est. \textit{omnes} $Q$ revera possibiles esse. Designante enim $K$ characterem quemcunque ex $Q$, $f$ formam arbitrariam ex ordine pr. prim. neg. formarum det. $D$, atque $K^{\prime}$ ipsius characterem, hic erit ex $Q$; unde facile perspicitur, characterem ex $K$, $K^{\prime}$ compositum (ad normam art. 246) ad $P$ pertinere, adeoque formas pr. primitivas positivas det. $D$ exstare, quae ei respondeant; ex compositione talis formae cum $f$ manifesto orietur forma pr. prim. neg. det. $D$, cuius character erit $K$. --- Prorsus simili ratione probatur, in ordine improprie primitivo eos characteres, qui per praecepta art. 264 II, III \textit{soli} possibiles inveniuntur, \textit{omnes} possibiles esse, sive sint $P$ sive $Q$. --- Haecce theoremata, ni vehementer fallimur, ad pulcherrima in theoria formarum binariarum sunt referenda, eo magis quod licet summa simplicitate gaudeant, tamen tam recondita sint ut ipsarum demonstrationem rigorosam absque tot aliarum disquisitionum subsidio condere non liceat.

\Needspace{8\baselineskip}
\begin{center}
\textit{Theoria decompositionis tum numerorum tum formarum binariarum in tria quadrata.}
\end{center}
Transimus iam ad aliam applicationem digressionis praecedentis, ad discerptionem tum numerorum tum formarum binariarum in terna quadrata, cui praemittimus sequens

\Needspace{8\baselineskip}
\Article{288}
\textsc{Problema.} \textit{Designante $M$ numerum positivum, invenire conditiones sub quibus formae binariae primitivae negativae determinantis $-M$ dari possint, quae sint residua quadratica ipsius $M$ sive pro quibus $1$ sit numerus characteristicus.}

\SourceLeaf{344}
\textit{Sol.} Designemus per $\Omega$ complexum omnium characterum particularium, quos praebent relationes numeri $1$ tum ad singulos divisores primos (impares) ipsius $M$ tum ad numerum $8$ vel $4$, quando ipsum $M$ metitur; manifesto hi characteres erunt $Rp$, $Rp^{\prime}$, $Rp^{\prime\prime}$ etc., denotantibus $p$, $p^{\prime}$, $p^{\prime\prime}$ etc. illos divisores primos, atque $1,4$ quando $4$; $1,8$ quando $8$ ipsum $M$ metitur. Praeterea utamur literis $P$, $Q$ in eadem significatione ut in art. praec. sive ut in 264. Iam distinguamus casus sequentes.

I. Quando $M$ per $4$ divisibilis est, $\Omega$ erit character integer, patetque ex art. 233 V, $1$ talium tantummodo formarum numerum characteristicum esse posse, quarum character sit $\Omega$. Sed manifestum est, $\Omega$ fore characterem formae principalis $(1,0,M)$, adeoque ad $P$ pertinere et proin formae proprie primitivae negativae competere non posse; quare quum formae improprie primitivae pro tali det. non dentur, nullae omnino formae prim. neg. in hoc casu dantur, quae sint residua ipsius $M$.

II. Quando $M\equiv3\ (\mathrm{mod.}\ 4)$, prorsus eadem ratiocinia valent ea sola exceptione ut in hoc casu ordo \textit{improprie} primitivus negativus exstet, in quo characteres $P$ vel possibiles erunt, vel impossibiles, prout $M\equiv3$ vel $\equiv7\ (\mathrm{mod.}\ 8)$, V. art. 264, III. In casu igitur priori in hoc ordine genus dabitur, cuius character sit $\Omega$, unde $1$ erit numerus characteristicus omnium formarum in ipso contentarum; in casu posteriori nullae omnino formae negativae hac proprietate praeditae dari poterunt.

III. Quando $M\equiv1\ (\mathrm{mod.}\ 4)$, $\Omega$ nondum est character completus, sed insuper accedere debet relatio ad numerum $4$; patet autem, $\Omega$ necessario in characterem formae, cuius num. char. sit $1$, ingredi debere, et vice versa, formam quamvis, cuius character sit vel $\Omega;\ 1,4$, vel $\Omega;\ 3,4$, habere numerum char. $1$. Iam $\Omega;\ 1,4$ manifesto est character generis principalis, qui ad $P$ pertinet adeoque in ordine pr. prim. negativo impossibilis est; ex eadem ratione $\Omega;\ 3,4$ ad $Q$ pertinebit (art. 263), unde ipsi in ordine pr. prim. negativo genus respondebit, cuius formae omnes habebunt num. char. $1$. Ordo improprie primitivus in hoc casu, ut in sequente, non datur.

IV. Quando $M\equiv2\ (\mathrm{mod.}\ 4)$, ad $\Omega$ accedere debet relatio ad $8$, quo fiat character completus, puta vel $1\mathbin{\textit{et}}3,8$, vel $5\mathbin{\textit{et}}7,8$, quando $M\equiv2\ (\mathrm{mod.}\ 8)$; et vel $1\mathbin{\textit{et}}7,8$, vel $3\mathbin{\textit{et}}5,8$, quando $M\equiv6\ (\mathrm{mod.}\ 8)$. Pro casu priori character $\Omega;\ 1\mathbin{\textit{et}}3,\allowbreak 8$ manifesto pertinet ad $P$, adeoque $\Omega;\ 5\mathbin{\textit{et}}7,\allowbreak 8$ ad $Q$, unde ipsi respon%
\SourceLeaf{345}%
debit genus pr. prim. neg.; similique ratione pro posteriori unum genus in ordine pr. prim. negativo dabitur, cuius formae proprietate praescripta praeditae sint, puta cuius character $\Omega;\ 3\mathbin{\textit{et}}5,\allowbreak 8$.

Ex his colligitur, formas primitivas negativas det. $-M$, quarum numerus characteristicus sit $1$, dari, quando $M$ alicui numerorum $1$, $2$, $3$, $5$, $6$ secundum modulum $8$ congruus sit et quidem in unico semper genere, quod improprium erit quando $M\equiv3$; tales formas omnino non dari, quando $M\equiv0,\allowbreak \ 4\text{ vel }7\ (\mathrm{mod.}\ 8)$. Ceterum manifestum est, si $(-a,-b,-c)$ sit forma primitiva negativa, cuius num. char. $+1$, $(a,b,c)$ esse formam primitivam positivam, cuius num. char. $-1$; hinc perspicuum est, in quinque casibus prioribus (quando $M\equiv1,2,3,5,6$) dari genus unum primitivum positivum, cuius formae habeant num. char. $-1$, et quidem pro $M\equiv3$ \textit{improprium}, in tribus reliquis vero (quando $M\equiv0,4,7$) tales formas positivas omnino dari non posse.

\Needspace{8\baselineskip}
\Article{289}
Circa repraesentationes proprias formarum binariarum per ternariam $xx+yy+zz=f$, e theoria generali in art. 282 tradita colliguntur haec:

I. Forma binaria $\varphi$ per $f$ proprie repraesentari nequit, nisi fuerit forma positiva primitiva, atque $-1$ (\textit{i. e.} det. formae $f$) ipsius numerus characteristicus. Quare pro determinante positivo, nec non pro negativo $-M$, quando $M$ est vel per $4$ divisibilis vel formae $8n+7$, nullae formae binariae per $f$ proprie repraesentabiles dantur.

II. Si vero $\varphi=(p,q,r)$ est forma positiva primitiva determinantis $-M$, atque $-1$ numerus characteristicus formae $\varphi$, adeoque etiam oppositae $(p,-q,r)$: dabuntur repraesentationes propriae formae $\varphi$ per $f$ ad quemlibet valorem datum expr. $\surd{}-(p,-q,r)$ pertinentes. Scilicet omnes coëfficientes formae ternariae $g$ det. $-1$ (art. 283) necessario fient integri, $g$ vero forma definita, adeoque ipsi $f$ certo aequivalens (art. 285, I).

III. Multitudo omnium repraesentationum ad eundem valorem expr. $\surd{}-(p,-q,r)$ pertinentium in omnibus casibus, praeter $M=1$ et $M=2$, per art. 283, III aeque magna est ac multitudo transformationum formae $f$ in $g$, adeoque, per art. 285, $=48$; ibinde patet, si una repraesentatio ad valorem datum pertinens habeatur, $47$ reliquas inde derivari, valores ipsorum $x$, $y$, $z$
\SourceLeaf{346}
omnibus quibus fieri potest modis tum inter se permutando tum signis oppositis afficiendo; quare omnes $48$ repraesentationes \textit{unicam} decompositionem formae $\varphi$ in tria quadrata producunt, si ad quadrata ipsa tantum, neque ad ipsorum ordinem radicumve signa respicitur.

IV. Posita multitudine omnium numerorum primorum imparium diversorum ipsum $M$ metientium $=\mu$, haud difficile ex art. 233 concluditur, multitudinem omnium valorum diversorum expressionis $\surd{}-(p,\allowbreak -q,\allowbreak r)(\mathrm{mod.}\ M)$ fore $=2^\mu$, e quibus per art. 283 semissem tantum considerare oportet (quando $M>2$). Quare multitudo omnium repraesentationum propriarum formae $\varphi$ per $f$ erit $=48\,\allowbreak  .\,\allowbreak  2^{\mu-1}=3\,\allowbreak  .\,\allowbreak  2^{\mu+3}$; multitudo autem discerptionum diversarum in terna quadrata $=2^{\mu-1}$.

\textit{Ex.} Sit $\varphi=19tt+6tu+41uu$, adeoque $M=770$; hic quatuor valores sequentes expr. $\surd{}-(19,\allowbreak -3,\allowbreak 41)(\mathrm{mod.}\ 770)$ considerare oportet (art. 283): $(39,237)$, $(171,-27)$, $(269,-83)$, $(291,-127)$. Ut inveniantur repraesentationes ad valorem $(39,237)$ pertinentes, primo eruitur forma ternaria $\left(\begin{smallmatrix}19,&41,&2\\3,&6,&3\end{smallmatrix}\right)=g$, in quam per praecepta artt. 272, 275 $f$ transire invenitur per substitutionem $\left\{\begin{smallmatrix}1,&-6,&-0\\-3,&-2,&-1\\-3,&-1,&-1\end{smallmatrix}\right\}$ unde habetur repraesentatio formae $\varphi$ per $f$ haec:
\[
x=t-6u,\quad y=-3t-2u.\quad z=-3t-u
\]
repraesentationes $47$ reliquas ad eundem valorem pertinentes, quae ex horum valorum permutatione signorumque conversione oriuntur, brevitatis caussa non adscribimus. Omnes vero $48$ repraesentationes eandem discerptionem formae $\varphi$ in tria quadrata
\[
tt-12tu+36uu,\quad 9tt+12tu+4uu,\quad 9tt+6tu+uu
\]
producunt.

Prorsus simili modo valor $(171,-27)$ suppeditat discerptionem in quadrata $(3t+5u)^2$, $(3t-4u)^2$, $tt$; valor $(269,-83)$ hanc $(t+6u)^2+(3t+u)^2+(3t-2u)^2$; denique valor $(291,-127)$ hanc $(t+3u)^2+(3t+4u)^2+(3t-4u)^2$; singulae hae decompositiones $48$ repraesentationibus aequipollent. --- Praeter has $192$ repraesentationes autem, sive quatuor discerptiones, aliae non dabuntur, quum $770$ per nullum quadratum divisibilis sit, adeoque repraesentationes impropriae exstare non possint.

\SourceLeaf{347}
\Needspace{8\baselineskip}
\Article{290}
De formis determinantis $-1$ et $-2$, quae quibusdam exceptionibus obnoxiae erant, paucis seorsim agemus. Praemittimus observationem generalem, si $\varphi$, $\varphi^{\prime}$ sint formae binariae aequivalentes quaecunque, $(\Theta)$ transformatio data illius in hanc, ex combinatione repraesentationis cuiusvis formae $\varphi$ per aliquam ternariam $f$ cum substitutione $(\Theta)$ prodire repraesentationem formae $\varphi^{\prime}$ per $f$; porro ex repraesentationibus propriis ipsius $\varphi$ hoc modo oriri repraesentationes proprias formae $\varphi^{\prime}$, e diversis diversas, denique e cunctis cunctas. Haec omnia per calculum facillime comprobantur. Quare una formarum $\varphi$, $\varphi^{\prime}$ totidem modis per $f$ repraesentari poterit ac altera.

I. Sit primo $\varphi=tt+uu$, atque $\varphi^{\prime}$ forma quaecunque alia binaria positiva det. $-1$, cui itaque $\varphi$ aequivalebit; transeat $\varphi$ in $\varphi^{\prime}$ per substitutionem $t=\alpha t^{\prime}+\beta u^{\prime}$, $u=\gamma t^{\prime}+\delta u^{\prime}$. Forma $\varphi$ repraesentatur per ternariam $f=zz+yy+zz$ ponendo $x=t$, $y=u$, $z=0$; permutando $x,y,z$ hinc emergunt \textit{sex} repraesentationes, et e singulis rursus quatuor mutando signa ipsorum $t$, $u$, ita ut omnino $24$ repraesentationes diversae habeantur, quibus unica discerptio in tria quadrata aequipollet et praeter quas alias dari non posse facile perspicitur. Hinc concluditur, etiam formam $\varphi^{\prime}$ unico tantum modo in tria quadrata decomponi posse, puta in $(\alpha t^{\prime}+\beta u^{\prime})^2$, $(\gamma t^{\prime}+\delta u^{\prime})^2$ et $0$, quae discerptio $24$ repraesentationibus aequivalet.

II. Sit $\varphi=tt+2uu$, $\varphi^{\prime}$ quaecunque alia forma binaria positiva det. $-2$, in quam $\varphi$ transeat per substitutionem $t=\alpha t^{\prime}+\beta u^{\prime}$, $u=\gamma t^{\prime}+\delta u^{\prime}$. Tunc simili modo ut in casu praec. concluditur, $\varphi$, et proin etiam $\varphi^{\prime}$, unico tantum modo in tria quadrata discerpi posse, puta $\varphi$ in $tt+uu+uu$, atque $\varphi^{\prime}$ in $(\alpha t^{\prime}+\beta u^{\prime})^2+(\gamma t^{\prime}+\delta u^{\prime})^2+(\gamma t^{\prime}+\delta u^{\prime})^2$; talem decompositionem $24$ repraesentationibus aequipollere facile perspici potest.

Hinc colligitur, formas binarias determinantium $-1$ et $-2$ respectu multitudinis repraesentationum per ternariam $xx+yy+zz$ cum aliis formis binariis omnino convenire; quum enim in utroque casu fiat $\mu=0$, formula in art. praec. IV, tradita utique producit $24$ repraesentationes. Ratio huius rei est, quod duae exceptiones, quibus tales formae obnoxiae erant, se mutuo compensant.

Theoriam generalem repraesentationum impropriarum in art. 284 explicatam ad formam $xx+yy+zz$ applicare, brevitatis gratia supersedemus.

\SourceLeaf{348}
\Needspace{8\baselineskip}
\Article{291}
Quaestio de inveniendis omnibus repraesentationibus propriis \textit{numeri} positivi dati $M$ per formam $xx+yy+zz$ primo per art. 281 reducitur ad investigationem repraesentationum propriarum numeri $-M$ per formam $-xx-yy-zz=f$; hae vero per praecepta art. 280 ita eruuntur:

I. Evolvantur omnes classes formarum binariarum determinantis $-M$, quarum formae per $XX+YY+ZZ=F$ (cui formae ternariae adiuncta est $f$) proprie repraesentari possunt. Quando $M\equiv0,\allowbreak \ 4\text{ vel }7\ (\mathrm{mod.}\ 8)$, tales classes per art. 288 non dantur, adeoque $M$ in tria quadrata, quae divisorem communem non habeant, discerpi nequit\HistoricalNote{*)}{Haec impossibilitas etiam inde manifesta, quod summa trium quadratorum imparium necessario fit $\equiv3\ (\mathrm{mod.}\ 8)$; summa duorum imparium cum uno pari vel $\equiv2$ vel $\equiv6$; summa unius imparis cum duobus paribus vel $\equiv1$ vel $\equiv5$; denique summa trium parium vel $\equiv0$ vel $\equiv4$; sed in casu postremo repraesentatio manifesto est impropria.}. Quando vero $M\equiv1,\ 2,\ 5\text{ vel }6$, dabitur genus positivum proprie primitivum, et quando $M\equiv3$, improprie primitivum, quod omnes illas classes complectetur: designemus multitudinem harum classium per $k$.

II. Eligantur iam ex hisce classibus $k$ formae ad lubitum, e singulis una, quae sint $\varphi$, $\varphi^{\prime}$, $\varphi^{\prime\prime}$ etc.; investigentur omnes omnium repraesentationes propriae per $F$. quarum itaque multitudo erit $3\, .\, 2^{\mu+3}k=K$, designante $\mu$ multitudinem factorum primorum (imparium) ipsius $M$; denique e quavis huiusmodi repraesentatione ut
\[
X=mt+nu,\quad Y=m^{\prime}t+n^{\prime}u,\quad Z=m^{\prime\prime}t+n^{\prime\prime}u
\]
derivetur repraesentatio ipsius $M$ per $xx+yy+zz$ haec
\[
x=m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime},\quad y=m^{\prime\prime}n-mn^{\prime\prime},\quad z=mn^{\prime}-m^{\prime}n
\]
In complexu harum $K$ repraesentationum, quem per $\Omega$ designemus, omnes repraesentationes ipsius $M$ necessario contentae erunt.

III. Superest itaque tantummodo, ut inquiramus, num in $\Omega$ repraesentationes \textit{identicae} occurrere possint; et quum ex art. 280, III iam constet, eas repraesentationes in $\Omega$, quae e formis diversis \textit{e. g.} ex $\varphi$ et $\varphi^{\prime}$ derivatae sint, ne%
\SourceLeaf{349}%
cessario diversas esse, sola disquisitio restat, an repraesentationes diversae eiusdem formae, \textit{e. g.} ipsius $\varphi$, per $F$, repraesentationes identicas numeri $M$ per $xx+yy+zz$ producere possint. Iam statim manifestum est, si inter repraesentationes ipsius $\varphi$ reperiatur haec
\[
X=mt+nu,\quad Y=m^{\prime}t+n^{\prime}u,\quad Z=m^{\prime\prime}t+n^{\prime\prime}u\quad\ldots\ (r)
\]
inter easdem fore hanc
\[
X=-mt-nu,\quad Y=-m^{\prime}t-n^{\prime}u,\quad Z=-m^{\prime\prime}t-n^{\prime\prime}u\quad\ldots\ (r^{\prime})
\]
atque ex utraque derivari eandem repraesentationem ipsius $M$, quae designetur per $(R)$; examinemus itaque, num eadem $(R)$ ex aliis adhuc repraesentationibus formae $\varphi$ sequi possit. Ex art. 280, III facile deducitur, statuendo ibi $\chi=\varphi$, si omnes transformationes propriae formae $\varphi$ in se ipsam exhibeantur per
\[
t=\alpha t+\beta u,\quad u=\gamma t+\delta u
\]
omnes eas repraesentationes formae $\varphi$, e quibus $R$ sequatur, expressum iri per
\[
\begin{aligned}
x&=(\alpha m+\gamma n)t+(\beta m+\delta n)u\\
y&=(\alpha m^{\prime}+\gamma n^{\prime})t+(\beta m^{\prime}+\delta n^{\prime})u\\
z&=(\alpha m^{\prime\prime}+\gamma n^{\prime\prime})t+(\beta m^{\prime\prime}+\delta n^{\prime\prime})u
\end{aligned}
\]
At e theoria transformationum formarum binariarum det. negativi in art. 179 explicata sequitur, in omnibus casibus praeter $M=1$ et $M=3$, duas tantummodo transformationes proprias formae $\varphi$ in se ipsam dari, puta $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta=1,\allowbreak 0,\allowbreak 0,\allowbreak 1$ et $=-1,0,0,-1$ resp. (quum enim $\varphi$ sit forma primitiva, id quod in art. 179 designabatur per $m$, erit vel $1$ vel $2$, et proin, praeter casus exceptos, certo $(1)$ locum ibi habebit). Quare $(R)$ e solis $r$, $r^{\prime}$ provenire poterit,. adeoque quaevis repraesentatio propria numeri $M$ bis et non pluries in $\Omega$ reperietur, et multitudo omnium repraess. propriarum diversarum ipsius $M$ erit $\tfrac{1}{2}K=3\,\allowbreak  .\,\allowbreak  2^{\mu+2}k$.

Quod attinet ad casus exceptos, multitudo transformationum propriarum formae $\varphi$ in se ipsam per art. 179 erit $4$ pro $M=1$, et $6$ pro $M=3$; reveraque facile confirmatur, multitudinem repraesentationum propriarum numerorum $1$, $3$ esse $\tfrac{1}{4}K$, $\tfrac{1}{6}K$ resp.; scilicet uterque numerus unico tantum modo in tria qua%
\SourceLeaf{350}%
drata discerpi potest, $1$ in $1+0+0$, $3$ in $1+1+1$, discerptio ipsius $1$ suppeditat sex, discerptio ipsius $3$ octo repraesentationes diversas; $K$ vero fit $=24$ pro $M=1$ (ubi $\mu=0$, $k=1$) et $=48$ pro $M=3$ (ubi $\mu=1$, $k=1$).

Ceterum observamus, si $h$ designet multitudinem classium in genere principali, cui multitudo classium in quovis alio genere proprie primitivo per art. 252 aequalis est, fore $k=h$ pro $M\equiv1,\allowbreak \ 2,\allowbreak \ 5\text{ vel }6\ (\mathrm{mod.}\ 8)$, sed $k=\tfrac{1}{3}h$ pro $M\equiv3\ (\mathrm{mod.}\ 8)$, unico casu $M=3$ excepto, ubi $k=h=1$. Pro numeris itaque formae $8n+3$ multitudo repraesentationum \textit{generaliter} est $=2^{\mu+2}h$, quum in numero $3$ duae exceptiones sese compensent.

\Needspace{8\baselineskip}
\Article{292}
Discerptiones numerorum (ut formarum binariarum supra) in tria quadrata a repraesentationibus per formam $xx+yy+zz$ ita distinguimus, ut in illis ad solam quadratorum magnitudinem, in his vero insuper ad ipsorum ordinem radicumque signa respiciamus, adeoque repraesentationes $x=a$, $y=b$, $z=c$, et $x=a^{\prime}$, $y=b^{\prime}$, $z=c^{\prime}$ pro diversis habeamus, nisi simul $a=a^{\prime}$, $b=b^{\prime}$, $c=c^{\prime}$; discerptiones autem in $aa+bb+cc$ et in $a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime}$ pro una, si nullo ordinis respectu habito haec quadrata illis aequalia sunt. Hinc patet,

I. Discerptionem numeri $M$ in quadrata $aa+bb+cc$ aequipollere $48$ repraesentationibus, si nullum sit $=0$ omniaque inaequalia; $24$ autem, si \textit{vel} unum $=0$ reliqua inaequalia, \textit{vel} nullum $=0$ atque duo inter se aequalia. Si vero in discerptione numeri dati in tria quadrata duo ex his sunt $=0$, \textit{aut} unum $=0$ reliqua aequalia, \textit{aut} omnia aequalia, repraesentationibus $6$, \textit{aut} $12$, \textit{aut} $8$ aequivalens erit; sed haec evenire nequeunt nisi in casibus singularibus, ubi $M=1$ aut $2$ aut $3$ resp., siquidem repraesentationes esse debent propriae. His exclusis supponamus, multitudinem omnium discerptionum numeri $M$ in terna quadrata (divisoris communis expertia) esse $E$, atque inter has reperiri $e$ in quibus unum quadratum $0$, et $e^{\prime}$ in quibus duo quadrata aequalia; illae etiam tamquam discerptiones in bina quadrata, hae tamquam discerptiones in quadratum et quadratum duplum spectari possunt. Tunc multitudo omnium repraesentationum propriarum numeri $M$ per $xx+yy+zz$ erit
\[
=24(e+e^{\prime})+48(E-e-e^{\prime})=48E-24(e+e^{\prime})
\]
\SourceLeaf{351}
At e theoria formarum binariarum facile deducitur, $e$ fore vel $=0$ vel $=2^{\mu-1}$, prout $-1$ sit non-residuum vel residuum quadraticum ipsius $M$, nec non $e^{\prime}=0$ vel $=2^{\mu-1}$, prout $-2$ non-residuum vel residuum ipsius $M$, denotante $\mu$ multitudinem factorum primorum (imparium) ipsius $M$ (v. art. 182; expositionem uberiorem hic supprimimus). Hinc facile colligitur, fore
\[
\begin{aligned}
E&=2^{\mu-2}k,&&\text{si tum $-1$ tum $-2$ sit $N.R.$ ipsius $M$;}\\
E&=2^{\mu-2}(k+2),&&\text{si uterque numerus sit residuum; denique}\\
E&=2^{\mu-2}(k+1),&&\text{si alter residuum sit alter non-residuum.}
\end{aligned}
\]
In casibus exclusis $M=1$ et $M=2$, haec formula praeberet $E=\tfrac{3}{4}$, quum esse debeat $E=1$; pro $M=3$ autem recte provenit $E=1$, exceptionibus se mutuo compensantibus.

Si itaque $M$ est numerus primus, fit $\mu=1$, adeoque $E=\tfrac{1}{2}(k+2)$ quando $M\equiv1\ (\mathrm{mod.}\ 8)$; $E=\tfrac{1}{2}(k+1)$ quando $M\equiv3$ aut $\equiv5$. Haecce theoremata specialia ab ill. Le Gendre per inductionem detecta et in commentatione egregia iam saepius laudata \textit{Hist. de l'Ac. de Paris} 1785 \textit{p.} 530 \textit{sqq.} prolata fuerunt, etsi sub forma aliquantum diversa, cuius rei ratio imprimis in eo est sita, quod aequivalentiam propriam ab impropria non distinxit, et proin classes oppositas commiscuit.

II. Ad inventionem omnium discerptionum numeri $M$ in terna quadrata (sine div. comm.) non opus est, omnes repraesentationes proprias omnium formarum $\varphi$, $\varphi^{\prime}$, $\varphi^{\prime\prime}$ eruere. Primo enim facile confirmatur, omnes $(48)$ repraesentationes formae $\varphi$ ad eundem valorem expr. $\surd{}-(p,-q,r)$ pertinentes (statuendo $\varphi=(p,q,r)$) discerptionem eandem numeri $M$ praebere, adeoque sufficere, si una ex illis habeatur, sive quod eodem redit, si tantummodo omnes diversae discerptiones\HistoricalNote{*)}{Semper subintelligendum \textit{propriae}, si hanc expressionem a repraesentationibus ad discerptiones transferre lubet.} formae $\varphi$ in terna quadrata conscriptae sint, et perinde de reliquis $\varphi^{\prime}$, $\varphi^{\prime\prime}$ etc. Dein si $\varphi$ est e classe non ancipite, eam formam, quae e classe opposita electa est, omnino praeterire licebit, sive e binis classibus oppositis unicam considerare sufficit. Quum enim prorsus arbitrarium sit, quaenam forma e singulis classibus eligatur, supponamus e classe opposita ei in qua est $\varphi$ eligi formam ipsi $\varphi$ oppositam, quae sit $=\varphi^{\prime}$. Tunc nullo negotio perspicitur, si
\renewcommand{\ContentsEntry}[1]{\par\begingroup\leftskip=1.2em\parindent=0pt\hangindent=0.8em #1\par\endgroup}%
\renewcommand{\ContentsHeading}[2]{\par\medskip\Needspace{4\baselineskip}\noindent\parbox[b]{\dimexpr\linewidth-3.8em\relax}{\raggedright #1\nobreak\cleaders\hbox to .44em{\hss.\hss}\hskip 1.5em plus 1fill\kern0pt}\hfill\makebox[3.8em][r]{#2}\par\smallskip}%
\renewcommand{\Article}[1]{\par\smallskip\pdfbookmark[1]{Art. #1}{orig-article-#1}\centerline{\textbf{#1.}}\nobreak\smallskip}%
\let\OriginalSourceLeaf\SourceLeaf%
\renewcommand{\SourceLeaf}[1]{\OriginalSourceLeaf{#1}%
\ifnum#1=417\pdfbookmark[0]{Sectio septima}{orig-section-seven}\hypertarget{orig-section-seven}{}\zlabel{orig-section-seven}\fi%
\ifnum#1=470\pdfbookmark[0]{Additamenta}{orig-additamenta}\hypertarget{orig-additamenta}{}\zlabel{orig-additamenta}\fi%
\ifnum#1=472\pdfbookmark[0]{Tabulae}{orig-tabulae}\hypertarget{orig-tabulae}{}\zlabel{orig-tabulae}\fi%
\ifnum#1=476\pdfbookmark[0]{Contenta}{orig-contenta}\hypertarget{orig-contenta}{}\zlabel{orig-contenta}\fi%
\ifnum#1=480\pdfbookmark[0]{Anhang}{orig-anhang}\hypertarget{orig-anhang}{}\zlabel{orig-anhang}\fi%
\ifnum#1=482\gdef\BookRunningTitle{Schlussbemerkung zur neuen Ausgabe}\pdfbookmark[0]{Schlussbemerkung zur neuen Ausgabe}{orig-closing-remarks}\hypertarget{orig-closing-remarks}{}\zlabel{orig-closing-remarks}\fi}%
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000%
%% ---- begin work_i352_361/body.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{352}
discerptiones propriae formae \(\varphi\) indefinite exhibeantur per
\[
(gt+hu)^2+(g^{\prime}t+h^{\prime}u)^2+(g^{\prime\prime}t+h^{\prime\prime}u)^2
\]
omnes discerptiones formae \(\varphi^{\prime}\) expressum iri per
\[
(gt-hu)^2+(g^{\prime}t-h^{\prime}u)^2+(g^{\prime\prime}t-h^{\prime\prime}u)^2
\]
nec non ex his easdem discerptiones numeri \(M\) derivari ut ex illis. Denique pro eo casu ubi \(\varphi\) est forma e classe ancipite, attamen neque e classe principali neque formae \((2,0,\frac12 M)\) aut \((2,1,\frac12(M+1))\) aequivalens (prout \(M\) par aut impar), e valoribus expr. \(\surd-(p,-q,r)\) semissem omittere licet; sed brevitatis caussa hocce compendium fusius hic non explicamus. --- Ceterum iisdem compendiis etiam uti possumus, quando omnes repraesentationes propriae ipsius \(M\) per \(xx+yy+zz\) desiderantur, quum hae e discerptionibus facillime evolvantur.

Exempli caussa investigabimus omnes discerptiones numeri \(770\) in terna quadrata, ubi \(\mu=3\), \(e=e^{\prime}=0\), adeoque \(E=2k\). Per classificationem formarum binariarum positivarum determinantis \(-770\), quam quoniam a quovis ad normam art. 231 facile condi potest brevitatis gratia non adscribimus, invenitur classium positivarum multitudo \(=32\), quae omnes sunt proprie primitivae et inter \(8\) genera distribuuntur, ita ut sit \(k=4\), et proin \(E=8\). Genus, cuius numerus characteristicus \(-1\), respectu numerorum \(5,7,11\) manifesto characteres particulares \(R5;\ N7;\ N11\) habere debet, unde per art. 263 facile concluditur, ipsius characterem respectu numeri \(8\) esse debere \(1\text{ et }3,\ 8\). Iam in eo genere, cuius character \(1\text{ et }3,\ 8;\ R5;\ N7;\ N11\), quatuor classes reperiuntur, pro quarum repraesentantibus eligimus formas \((6,2,129)\), \((6,-2,129)\), \((19,3,41)\), \(19,-3,41)\); classem secundam vero et quartam reiicimus, utpote primae et tertiae oppositas. Quatuor discerptiones formae \((19,3,41)\) iam in art. 289 tradidimus, e quibus sequuntur discerptiones numeri \(770\) in \(9+361+400\), \(16+25+729\), \(81+400+289\), \(576+169+25\). Simili ratione inveniuntur quatuor discerptiones formae \(6tt+4tu+129uu\) in
\[
\begin{gathered}
(t-8u)^2+(2t+u)^2+(t+8u)^2,\\
(t-10u)^2+(2t+5u)^2+(t+2u)^2\\
(2t-5u)^2+(t+10u)^2+(t+2u)^2,\\
(2t+7u)^2+(t-8u)^2+(t-4u)^2
\end{gathered}
\]
\SourceLeaf{353}
resp. e valoribus expressionis \(\surd-(6,-2,129)\) hisce oriundae \((48,369)\), \((62,-149)\), \((92,-159)\), \((202,61)\); unde prodeunt discerptiones numeri \(770\) in \(225+256+289\), \(1+144+625\), \(64+81+625\), \(16+225+529\). Praeter has octo discerptiones aliae non dantur.

Quae ad discerptiones numerorum in terna quadrata divisores communes habentia attinent, tam facile e theoria generali art. 281 sequuntur, ut non opus sit huic rei immorari.

\Needspace{8\baselineskip}
\begin{center}\textit{Demonstratio theorematum Fermatianorum. quemvis integrum in tres numeros trigonales vel quatuor quadrata discerpi posse.}\end{center}
\Article{293}
Disquisitiones praecedentes etiam suppeditant demonstrationem theorematis famosi, \textit{omnem numerum integrum positivum in tres numeros trigonales discerpi posse}, quod a Fermatio olim inventum est, sed cuius demonstratio rigorosa hactenus desiderabatur, Manifestum est, quamvis discerptionem numeri \(M\) in trigonales
\[
\tfrac12 x(x+1)+\tfrac12 y(y+1)+\tfrac12 z(z+1)
\]
producere discerptionem numeri \(8M+3\) in terna quadrata imparia
\[
(2x+1)^2+(2y+1)^2+(2z+1)^2
\]
et vice versa. Quivis autem numerus integer positivus \(8M+3\) per theoriam praecedentem in tria quadrata resolubilis est, quae necessaria erunt imparia (V. annot. art. 291); resolutionumque multitudo pendet tum a multitudine factorum primorum ipsius \(8M+3\), tum a multitudine classium, in quas formae binariae determinantis \(-(8M+3)\) distribuuntur. Totidem discerptiones numeri \(M\) in ternos trigonales dabuntur. Supponimus autem, \(\frac12 x(x+1)\) pro valore quocunque integro ipsius \(x\) tamquam trigonalem spectari; quodsi magis placeret cifram excludere, theorema ita immutare oporteret: Quivis integer positivus vel ipse trigonalis est, vel in duos vel in tres trigonales resolubilis. Similis mutatio in theoremate sequente facienda esset, si cifram a quadratis excludere placeret.

Ex iisdem principiis demonstratur aliud Fermatii theorema, \textit{quemvis numerum integrum positivum in quatuor quadrata decomponi posse.} Subtrahendo a numero formae \(4n+2\) quadratum arbitrarium (illo numero minus), a numero formae
\SourceLeaf{354}
\(4n+1\) quadratum par, a numero formae \(4n+3\) quadratum impar, residuum in omnibus his casibus in tria quadrata resolubile erit, adeoque numerus propositus in quatuor. Denique numerus formae \(4n\) exhiberi potest per \(4^{\mu}N\) ita ut \(N\) ad aliquam trium formarum praecedentium pertineat: resoluto autem ipso \(N\) in quatuor quadrata, etiam \(4^{\mu}N\) resolutus erit. A numero formae \(8n+3\) etiam subduci potest quadratum radicis pariter paris, a numero formae \(8n+7\) quadratum radicis impariter paris, a numero formae \(8n+4\) quadratum impar, residuumque in tria quadrata resolubile erit. Ceterum hocce theorema iam ab ill. La Grange demonstratum erat, \textit{Nouv. Mém. de l'Ac. de Berlin} 1770 \textit{p.} 123, quam demonstrationem (a nostra prorsus diversam) fusius explicavit ill. Euler in \textit{Actis Ac. Petr. Vol.} II. \textit{p.} 48. --- Alia Fermatii theoremata quae praecedentium quasi continuationem constituunt, quemvis numerum integrum in quinque numeros pentagonales, sex hexagonales, septem heptagonales \textit{etc.} resolubilem esse, demonstratione hactenus carent, altiaque principia requirere videntur.

\Needspace{9\baselineskip}
\begin{center}\textit{Solutio aequationis \(axx+byy+czz=0\).}\end{center}
\Article{294}
\textsc{Theorema.} \textit{Designantibus \(a,b,c\) numeros inter se primos, quorum nullus neque \(=0\) neque per quadratum divisibilis, aequatio}
\[
axx+byy+czz=0\ldots(\Omega)
\]
\textit{resolutionem in integris non admittet (praeter hanc \(x=y=z=0\) ad quam non respicimus) nisi \(-bc,-ac,-ab\) resp. sint residua quadratica ipsorum \(a,b,c\), atque hi numeri signis inaequalibus affecti; his vero quatuor conditionibus locum habentibus, \((\Omega)\) in integris resolubilis erit.}

\textit{Dem.} Si \((\Omega)\) per integros omnino est resolubilis, etiam per tales valores ipsorum \(x,y,z\) resolvi poterit, qui divisorem communem non habent; nam valores quicunque aequ. \(\Omega\) satisfacientes, etiamnum satisfacient, si per divisorem communem maximum dividuntur. Iam supponendo \(app+bqq+crr=0\), atque \(p,q,r\) a divisore communi liberos, etiam inter se primi erunt; si enim \(q,r\) divisorem communem \(\mu\) haberent, hic ad \(p\) primus esset, \(\mu\mu\) autem metiretur ipsum \(app\) adeoque etiam ipsum \(a\), contra hyp.; et perinde \(p,r;\ p,q\) inter se primi erunt. Repraesentatur itaque \(-app\) per formam binariam \(byy+czz\),
\SourceLeaf{355}
tribuendo ipsis \(y,z\) valores inter se primos \(q,r\); unde illius determinans \(-bc\) residuum quadraticum ipsius \(app\) adeoque etiam ipsius \(a\) erit (art. 154); eodem modo erit \(-acRb,-abRc\). Quod vero \((\Omega)\) resolutionem admittere non possit, si \(a,b,c\) idem signum habeant, tam obvium est, ut explicatione non egeat.

Demonstrationem propositionis inversae. quae theorematis partem secundam constituit, ita adornabimus, ut \textit{primo} formam ternariam ipsi \(\left(\begin{smallmatrix}a,b,c\\0,0,0\end{smallmatrix}\right)\ldots f\) aequivalentem invenire doceamus, cuius coëfficientes \(2,3,4\) per \(abc\) divisibiles sint, unde \textit{secundo} solutionem aequationis \((\Omega)\) deducemus.

I. Investigentur tres integri \(A,B,C\) a divisore communi liberi, atque ita comparati, ut \(A\) primus sit ad \(b\) et \(c\); \(B\) ad \(a\) et \(c\); \(C\) ad \(a\) et \(b\); \(aAA+bBB+cCC\) autem per \(abc\) divisibilis, quod efficietur sequenti modo. Sint \(\mathfrak A,\mathfrak B,\mathfrak C\) resp. valores expressionum \(\surd-bc\pmod a\), \(\surd-ac\pmod b\), \(\surd-ab\pmod c\), qui necessario ad \(a,b,c\) resp. primi erunt. Accipiantur tres integri \(\mathfrak a,\mathfrak b,\mathfrak c\) omnino ad lubitum, modo ita ut ad \(a,b,c\) resp. primi sint (\textit{e. g.} omnes \(=1\)), determinenturque \(A,B,C\) ita ut sit
\[
\begin{aligned}
A&\equiv\mathfrak b c\pmod b&&\text{et }\equiv\mathfrak c\mathfrak C\pmod c\\
B&\equiv\mathfrak c a\pmod c&&\text{et }\equiv\mathfrak a\mathfrak A\pmod a\\
C&\equiv\mathfrak a b\pmod a&&\text{et }\equiv\mathfrak b\mathfrak B\pmod b
\end{aligned}
\]
Tunc fiet
\[
\begin{aligned}
aAA+bBB+cCC&\equiv\mathfrak a\mathfrak a(b\mathfrak A\mathfrak A+cbb)\\
&\equiv\mathfrak a\mathfrak a(b\mathfrak A\mathfrak A-\mathfrak A\mathfrak A b)\equiv0\pmod a
\end{aligned}
\]
sive per \(a\) divisibilis, et perinde per \(b,c\), adeoque etiam per \(abc\) divisibilis erit. Praeterea patet, \(A\) necessario fieri primum ad \(b\) et \(c\); \(B\) ad \(a\) et \(c\); \(C\) ad \(a\) et \(b\). Si vero hi valores ipsorum \(A,B,C\) divisorem communem (maximum) \(\mu\) implicant, hic manifesto ad \(a,b,c\) adeoque ad \(abc\) primus erit; quare illos valores per \(\mu\) dividendo novos obtinebimus, qui divisorem communem non habebunt, valorem ipsius \(aAA+bBB+cCC\) etiamnum per \(abc\) divisibilem producent, adeoque omnibus conditionibus satisfacient.

II. Numeris \(A,B,C\), hoc modo determinatis. etiam \(Aa,Bb,Cc\) divisorem communem non habebunt. Si enim haberent div. comm. \(\mu\), hic necessario primus esset ad \(a\) (quippe qui tum ad \(Bb\) tum ad \(Cc\) primus est) et similiter ad
\SourceLeaf{356}
\(b\) et \(c\); quare \(\mu\) etiam ipsos \(A,B,C\) metiri deberet, contra hyp. Inveniri poterunt itaque integri \(\alpha,\beta,\gamma\) tales, ut sit \(\alpha Aa+\beta Bb+\gamma Cc=1\); quaerantur insuper sex integri \(\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime}\) tales, ut sit
\[
\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime}=Aa,\quad
\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime}=Bb,\quad
\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime}=Cc
\]
Iam transeat \(f\) per substitutionem.
\[
\begin{array}{ccc}
\alpha,&\alpha^{\prime},&\alpha^{\prime\prime}\\
\beta,&\beta^{\prime},&\beta^{\prime\prime}\\
\gamma,&\gamma^{\prime},&\gamma^{\prime\prime}
\end{array}
\]
in \(\left(\begin{smallmatrix}m,m^{\prime},m^{\prime\prime}\\n,n^{\prime},n^{\prime\prime}\end{smallmatrix}\right)=g\) (quae ipsi \(f\) aequivalens erit), dicoque \(m^{\prime},m^{\prime\prime},n\) per \(abc\) divisibiles fore. Ponatur enim
\[
\begin{aligned}
\beta^{\prime\prime}\gamma-\gamma^{\prime\prime}\beta&=A^{\prime},&\gamma^{\prime\prime}\alpha-\alpha^{\prime\prime}\gamma&=B^{\prime},&\alpha^{\prime\prime}\beta-\beta^{\prime\prime}\alpha&=C^{\prime}\\
\beta\gamma^{\prime}-\gamma\beta^{\prime}&=A^{\prime\prime},&\gamma\alpha^{\prime}-\alpha\gamma^{\prime}&=B^{\prime\prime},&\alpha\beta^{\prime}-\beta\alpha^{\prime}&=C^{\prime\prime}
\end{aligned}
\]
eritque
\[
\begin{aligned}
\alpha^{\prime}&=B^{\prime\prime}Cc-C^{\prime\prime}Bb,&\beta^{\prime}&=C^{\prime\prime}Aa-A^{\prime\prime}Cc,&\gamma^{\prime}&=A^{\prime\prime}Bb-B^{\prime\prime}Aa\\
\alpha^{\prime\prime}&=C^{\prime}Bb-B^{\prime}Cc,&\beta^{\prime\prime}&=A^{\prime}Cc-C^{\prime}Aa,&\gamma^{\prime\prime}&=B^{\prime}Aa-A^{\prime}Bb
\end{aligned}
\]
Quibus valoribus in aequationibus
\[
\begin{aligned}
m^{\prime}&=a\alpha^{\prime}\alpha^{\prime}+b\beta^{\prime}\beta^{\prime}+c\gamma^{\prime}\gamma^{\prime}\\
m^{\prime\prime}&=a\alpha^{\prime\prime}\alpha^{\prime\prime}+b\beta^{\prime\prime}\beta^{\prime\prime}+c\gamma^{\prime\prime}\gamma^{\prime\prime}\\
n&=a\alpha^{\prime}\alpha^{\prime\prime}+b\beta^{\prime}\beta^{\prime\prime}+c\gamma^{\prime}\gamma^{\prime\prime}
\end{aligned}
\]
substitutis, fit, secundum modulum \(a\),
\[
\begin{aligned}
m^{\prime}&\equiv bcA^{\prime\prime}A^{\prime\prime}(BBb+CCc)\equiv0\\
m^{\prime\prime}&\equiv bcA^{\prime}A^{\prime}(BBb+CCc)\equiv0\\
n&\equiv bcA^{\prime}A^{\prime\prime}(BBb+CCc)\equiv0
\end{aligned}
\]
i. e. \(m^{\prime},m^{\prime\prime},n\) per \(a\) divisibiles erunt; similique modo iidem numeri per \(b,c\) adeoque etiam per \(abc\) divisibiles inveniuntur. Q. E. P.
\SourceLeaf{357}
\par
III. Ponamus, concinnitatis caussa, determinantem formarum \(f,g\). i. e. numerum \(-abc=d\),
\[
md=M,\quad m^{\prime}=M^{\prime}d,\quad m^{\prime\prime}=M^{\prime\prime}d,\quad n=Nd,\quad n^{\prime}=N^{\prime},\quad n^{\prime\prime}=N^{\prime\prime}
\]
patetque, \(f\) transire per substitutionem \((S)\)
\[
\begin{array}{ccc}
\alpha d,&\alpha^{\prime},&\alpha^{\prime\prime}\\
\beta d,&\beta^{\prime},&\beta^{\prime\prime}\\
\gamma d,&\gamma^{\prime},&\gamma^{\prime\prime}
\end{array}
\]
in formam ternariam \(\left(\begin{smallmatrix}Md,M^{\prime}d,M^{\prime\prime}d\\Nd,N^{\prime}d,N^{\prime\prime}d\end{smallmatrix}\right)=g^{\prime}\) determinantis \(d^3\), quae itaque sub \(f\) contenta erit. Iam dico, huic formae \(g^{\prime}\) necessario aequivalere hanc \(\left(\begin{smallmatrix}d,0,0\\d,0,0\end{smallmatrix}\right)=g^{\prime\prime}\). Patet enim, \(\left(\begin{smallmatrix}M,M^{\prime},M^{\prime\prime}\\N,N^{\prime},N^{\prime\prime}\end{smallmatrix}\right)=g^{\prime\prime\prime}\) fore formam ternariam determinantis \(1\); porro quum per hyp. \(a,b,c\) eadem signa non habeant, \(f\) erit forma indefinita, unde facile concluditur, etiam \(g^{\prime}\) et \(g^{\prime\prime\prime}\) indefinitas esse debere; quare \(g^{\prime\prime\prime}\) aequivalebit formae \(\left(\begin{smallmatrix}1,0,0\\1,0,0\end{smallmatrix}\right)\) (art. 277), poteritque transformatio \((S^{\prime})\) illius in hanc inveniri; manifesto autem per \((S^{\prime})\) forma \(g^{\prime}\) transibit in \(g^{\prime\prime}\). Hinc etiam \(g^{\prime\prime}\) sub \(f\) contenta erit, et ex combinatione substitutionum \((S),(S^{\prime})\) deducetur transformatio formae \(f\) in \(g^{\prime\prime}\). Quae si fuerit
\[
\begin{array}{ccc}
\delta,&\delta^{\prime},&\delta^{\prime\prime}\\
\varepsilon,&\varepsilon^{\prime},&\varepsilon^{\prime\prime}\\
\zeta,&\zeta^{\prime},&\zeta^{\prime\prime}
\end{array}
\]
manifestum est, duplicem solutionem aequationis \((\Omega)\) haberi, puta \(x=\delta^{\prime},y=\varepsilon^{\prime},z=\zeta^{\prime}\), et \(x=\delta^{\prime\prime},y=\varepsilon^{\prime\prime},z=\zeta^{\prime\prime}\); simul patet, neutros valores simul \(=0\) evadere posse, quum necessario fiat
\[
\delta\varepsilon^{\prime}\zeta^{\prime\prime}+\delta^{\prime}\varepsilon^{\prime\prime}\zeta+\delta^{\prime\prime}\varepsilon\zeta^{\prime}-\delta\varepsilon^{\prime\prime}\zeta^{\prime}-\delta^{\prime}\varepsilon\zeta^{\prime\prime}-\delta^{\prime\prime}\varepsilon^{\prime}\zeta=d.\quad\text{Q. E. S.}
\]

\emph{Exemplum.} Sit aequatio proposita \(7xx-15yy+23zz=0\), quae resolubilis est, quia \(345\,R\,7,-161\,R\,15,105\,R\,23\). Habentur hic valores ipsorum \(\mathfrak A,\mathfrak B,\mathfrak C\) hi \(3,7,6\); faciendoque \(\mathfrak a=\mathfrak b=\mathfrak c=1\) invenitur \(A=98,B=-39,C=-8\). Hinc eruitur substitutio
\[
\left\{\begin{array}{rrr}3,&5,&22\\-1,&2,&-28\\8,&25,&-7\end{array}\right\}
\]
per quam \(f\) transit in \(\left(\begin{smallmatrix}1520,14490,-7245\\-2415,-1246,4735\end{smallmatrix}\right)=g\). Hinc fit
\[
(S)=\left\{\begin{array}{rrr}7245,&5,&22\\-2415,&2,&-28\\19320,&25,&-7\end{array}\right\},\quad
g^{\prime\prime\prime}=\left(\begin{smallmatrix}3670800,6,-3\\-1,-1246,4735\end{smallmatrix}\right).
\]
\SourceLeaf{358}
Forma \(g^{\prime\prime\prime}\) transire invenitur in \(\left(\begin{smallmatrix}1,0,0\\1,0,0\end{smallmatrix}\right)\) per substitutionem
\[
\left\{\begin{array}{rrr}3,&5,&1\\-2440,&-4066,&-813\\-433,&-722,&-144\end{array}\right\}\ldots(S^{\prime})
\]
qua cum \((S)\) combinata prodit haec: \(\left\{\begin{smallmatrix}9,11.12\\-1,9,-9\\-9,4,3\end{smallmatrix}\right\}\) per quam \(f\) transit in \(g^{\prime\prime}\). Habemus itaque duplicem aequationis propositae solutionem \(x=11,y=9,z=4\), et \(x=12,y=-9,z=3\); posterior simplicior redditur dividendo valores per divisorem communem \(3\), unde \(x=4,y=-3,z=1\).

\Article{295}
Pars posterior theorematis art. praec. etiam sequenti modo absolvi potest. Quaeratur integer \(h\) talis, ut sit \(ah\equiv\mathfrak C\pmod c\), (characteres \(\mathfrak A,\mathfrak B,\mathfrak C\) eadem significatione accipimus ut in art. praec.), fiatque \(ahh+b=ci\). Tunc facile perspicitur, \(i\) fieri integrum, numerumque \(-ab\) esse determinantem formae binariae \((ac,ah,i)\ldots\varphi\). Haec forma certo non erit positiva (quum enim per hyp. \(a,b,c\) eadem signa non habeant, \(ab\) et \(ac\) simul positivi esse nequeunt); porro habebit numerum characteristicum \(-1\), quod synthetice ita demonstramus: Determinentur integri \(e,e^{\prime}\) ita ut sit
\[
\begin{aligned}
e&\equiv0\pmod a\text{ et }\equiv\mathfrak B\pmod b;\\
ce^{\prime}&\equiv\mathfrak A\pmod a\text{ et }\equiv h\mathfrak B\pmod b
\end{aligned}
\]
eritque \((e,e^{\prime})\) valor expr. \(\surd-(ac,ah,i)\pmod{-ab}\). Nam secundum modulum \(a\) erit
\[
\begin{aligned}
ee&\equiv0\equiv-ac,\quad ee^{\prime}\equiv0\equiv-ah\\
cce^{\prime}e^{\prime}&\equiv\mathfrak A\mathfrak A\equiv-bc\equiv-cci\quad\text{adeoque }e^{\prime}e^{\prime}\equiv-i
\end{aligned}
\]
secundum modulum \(b\) autem erit
\[
\begin{aligned}
ee&\equiv\mathfrak B\mathfrak B\equiv-ac,\quad cee^{\prime}\equiv h\mathfrak B\mathfrak B\equiv-ach\quad\text{adeoque }ee^{\prime}\equiv-ah\\
cce^{\prime}e^{\prime}&\equiv hh\mathfrak B\mathfrak B\equiv-achh\equiv-cci\quad\text{adeoque }e^{\prime}e^{\prime}\equiv-i
\end{aligned}
\]
eaedem vero tres congruentiae, quae secundum utrumque modulum \(a,b\) locum habent, etiam secundum modulum \(ab\) valebunt. Hinc per theoriam formarum ternariarum facile concluditur, \(\varphi\) repraesentabilem esse per formam \(\left(\begin{smallmatrix}-1,0,0\\1,0,0\end{smallmatrix}\right)\); sit itaque
\[
actt+2ahtu+iuu=-(\alpha t+\beta u)^2+2(\gamma t+\delta u)(\varepsilon t+\zeta u)
\]
\SourceLeaf{359}
eritque, multiplicando per \(c\),
\[
a(ct+hu)^2+buu=-c(\alpha t+\beta u)^2+2c(\gamma t+\delta u)(\varepsilon t+\zeta u)
\]
Hinc patet, si ipsis \(t,u\) tales valores determinati tribuantur, ut vel \(\gamma t+\delta u\), vel \(\varepsilon t+\zeta u\) fiat \(=0\), haberi solutionem aequationis \(\Omega\), cui igitur satisfiet tum per
\[
x=\delta c-\gamma h,\quad y=\gamma,\quad z=\alpha\delta-\beta\gamma
\]
tum per
\[
x=\zeta c-\varepsilon h,\quad y=\varepsilon,\quad z=\alpha\zeta-\beta\varepsilon
\]
simul manifestum est, neque illos valores neque hos simul \(=0\) fieri posse; si enim \(\delta c-\gamma h=0,\gamma=0\), fieret etiam \(\delta=0\) atque \(\varphi=-(\alpha t+\beta u)^2\), unde \(ab=0\) contra hyp., et perinde de alteris. --- In exemplo nostro invenimus formam \(\varphi\) hanc \((161,-63,24)\), valorem expr. \(\surd-\varphi\pmod{105}=(7,-51)\), atque repraesentationem formae \(\varphi\) per \(\left(\begin{smallmatrix}-1,0,0\\1,0,0\end{smallmatrix}\right)\) hanc,
\[
\varphi=-(13t-4u)^2+2(11t-4u)(15t-5u)
\]
hinc prodeunt solutiones \(x=7,y=11,z=-8\); \(x=20,y=15,z=-5\), sive dividendo per \(5\) et negligendo signum ipsius \(z\), \(x=4,y=3,z=1\).

Ex his duabus methodis aequationem \(\Omega\) solvendi posterior eo praestat, quod plerumque per numeros minores absolvitur; prior vero, quae etiam per varia artificia hic silentio praetereunda contrahi potest, elegantior videtur ea imprimis ratione, quod numeri \(a,b,c\) prorsus eodem modo tractantur, calculusque per horum permutationem quamcunque nihil mutatur. Hoc secus se habet in methodo secunda, ubi calculus maxime commodus plerumque provenit, si pro \(a\) accipitur minimus, pro \(c\) maximus trium numerorum datorum, uti in exemplo nostro fecimus.

\begin{center}\itshape De methodo per quam ill. Le Gendre theorema fundamentale tractavit.\end{center}
\Article{296}
Elegans theorema in artt. praecc. explicatum primo inventum est ab ill. Le Gendre, \emph{Hist. de l'Ac. de Paris} 1784 p. 507, atque demonstratione pulcra (a duabus nostris omnino diversa) munitum. Simul vero hic egregius geometra hoc loco operam dedit, demonstrationem propositionum, quae cum theoremate fundamentali
\SourceLeaf{360}
Sect. praec. conveniunt. inde derivare, quam ad hunc scopum non idoneam nobis videri iam supra declaravimus, art. 151. Hic itaque locus erit, hanc demonstrationem (per se valde elegantem) breviter exponendi iudiciique nostri rationes adiungendi. Praemittitur sequens observatio: \emph{Si numeri \(a,b,c\) omnes sunt \(\equiv1\pmod4\), aequatio \(axx+byy+czz=0\ldots(\Omega)\) solubilis esse nequit.} Facillime enim perspicitur, valorem ipsius \(axx+byy+czz\) necessario in hoc casu fieri vel \(\equiv1\), vel \(\equiv2\), vel \(\equiv3\pmod4\), nisi omnes \(x,y,z\) simul pares accipiantur; si itaque \(\Omega\) solubilis esset. hoc aliter fieri non posset quam per valores pares ipsorum \(x,y,z\), \emph{Q. E. A.}, quoniam valores quicunque aequationi \(\Omega\) satisfacientes etiamnum satisfaciunt, si per divisorem communem maximum dividuntur, unde necessario ad minimum unus impar prodire debet. Iam casus diversi theorematis demonstrandi ad sequentia momenta referuntur:

I. Designantibus \(p,q\) numeros primos formae \(4n+3\) (positivos inaequales), nequit simul esse \(p\,R\,q,q\,R\,p\). Si enim possibile esset, manifestum est statuendo \(1=a,-p=b,-q=c\), omnes conditiones ad resolubilitatem aequationis \(axx+byy+czz=0\) adimpletas esse (art. 294); eadem vero per observationem praec. resolutionem non admittit; quare suppositio consistere nequit. Hinc protinus sequitur propositio 7 art. 131.

II. Si \(p\) est numerus primus formae \(4n+1\), \(q\) numerus primus formae \(4n+3\), nequit simul esse \(q\,R\,p,p\,N\,q\). Alioquin enim foret \(-p\,R\,q\), atque aequatio \(xx+pyy-qzz=0\) resolubilis, quae per obs. praec. resolutionem respuit. Hinc derivantur casus 4 et 5 art. 131.

III. Si \(p,q\) sunt numeri primi formae \(4n+1\), nequit simul esse \(p\,R\,q,q\,N\,p\). Accipiatur alius numerus primus \(r\) formae \(4n+3\), qui sit residuum ipsius \(q\) et cuius non-residuum sit \(p\). Tunc erit per casus modo (II) demonstratos \(q\,R\,r,r\,N\,p\). Si itaque esset \(p\,R\,q,q\,N\,p\), foret \(qr\,R\,p,pr\,R\,q,pq\,N\,r\) et proin \(-pq\,R\,r\). Hinc aequatio \(pxx+qyy-rzz=0\) resolubilis esset contra obs. praec.; quare suppositio consistere nequit. Hinc sequuntur casus 1 et 2 art. 131.

Concinnius hic casus sequenti modo tractatur. Designet \(r\) numerum primum formae \(4n+3\), cuius non-residuum sit \(p\). Tunc erit etiam \(r\,N\,p\), adeoque (supponendo \(p\,R\,q,q\,N\,p\)) \(qr\,R\,p\). porro \(-p\,R\,q,-p\,R\,r\) et proin etiam \(-p\,R\,qr\); quare aequatio \(xx+pyy-qrzz=0\) resolubilis esset contra obs. praec. Hinc etc.

IV. Si \(p\) est numerus primus formae \(4n+1\), \(q\) primus formae \(4n+3\),
\SourceLeaf{361}
nequit simul esse \(p\,R\,q,q\,N\,p\). Accipiatur numerus primus auxiliaris \(r\) formae \(4n+1\) qui sit non-residuum utriusque \(p,q\). Tunc erit (per II) \(q\,N\,r\) et (per III) \(p\,N\,r\); hinc \(pq\,R\,r\); si itaque esset \(p\,R\,q,q\,N\,p\), haberetur etiam \(pr\,N\,q,-pr\,R\,q,qr\,R\,p\); quare aequatio \(pxx-qyy+rzz=0\) resolubilis esset, \emph{Q. E. A.} --- Hinc derivantur casus 3 et 6 art. 131.

V. Designantibus \(p,q\) numeros primos formae \(4n+3\), nequit simul esse \(p\,N\,q,q\,N\,p\). Supponendo enim fieri posse, et accipiendo numerum primum auxiliarem \(r\) formae \(4n+1\), qui sit non-residuum utriusque \(p,q\) erit \(qr\,R\,p,pr\,R\,q\); porro (per II) \(p\,N\,r,q\,N\,r\), unde \(pq\,R\,r\) et \(-pq\,R\,r\); hinc aequatio \(-pxx-qyy+rzz=0\) possibilis, contra obs. praec. Hinc deducitur casus 8 art. 131.

\Article{297}
Demonstrationem praec. proprius contemplando quisque facile intelliget, casus I et II ita absolutos esse ut nihil obiici possit. At demonstrationes casuum reliquorum innituntur existentiae numerorum auxiliarium, qua nondum demonstrata methodus manifesto omnem vim perdit. Quae suppositiones, etsi tam speciosae sint, ut minus attendenti demonstratione ne opus quidem esse videri possit, atque certe theorema demonstrandum ad maximum \emph{probabilitatis} gradum evehant, tamen si rigor geometricus desideretur, neutiquam gratuito sunt admittendae. Quod quidem attinet ad suppositionem in IV et V, exstare numerum primum \(r\) formae \(4n+1\), qui duorum aliorum primorum datorum \(p,q\) non-residuum sit, e Sect. IV facile concluditur, omnes numeros ipso \(4pq\) minores ad ipsumque primos (quorum multitudo est \(2(p-1)(q-1)\)) in quatuor classes aequaliter distribui, quarum una contineat non-residua utriusque \(p,q\), tres reliquae residua ipsius \(p\) non-residua ipsius \(q\), non-residua ipsius \(p\) residua ipsius \(q\), residua utriusque \(p,q\); et in singulis classibus semissem fore numeros formae \(4n+1\), semissem formae \(4n+3\). Habebuntur itaque inter illos \(\frac14(p-1)(q-1)\) non-residua utriusque \(p,q\) formae \(4n+1\), qui sint \(g.g^{\prime},g^{\prime\prime}\) etc.; numeri \(\frac74(p-1)(q-1)\) reliqui sint \(h,h^{\prime},h^{\prime\prime}\) etc. Manifesto omnes numeri in formis \(4pqt+g,4pqt+g^{\prime},4pqt+g^{\prime\prime}\) etc. \((G)\) contenti quoque erunt non-residua ipsorum \(p,q\) formae \(4n+1\). Iam patet, ad suppositionem stabiliendam demonstrari tantummodo debere, sub formis \((G)\) certo contineri \emph{numeros primos}, quod sane iam per se valde plausibile videtur, quum hae formae una cum his \(4pqt+h,4pqt+h^{\prime}\) etc.

%% ---- begin continuation_native362_483/body.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{362}
\((H)\) omnes numeros ad \(4pq\) primos adeoque etiam omnes numeros absolute primos (praeter \(2,p,q\)) comprehendant, nullaque ratio adsit, quin numerorum primorum series inter illas formas aequaliter distributi sint, ita ut pars octava referantur ad \((G)\), reliqui ad \((H)\). Attamen perspicuum est, tale ratiocinium a rigore geometrico longe abesse. Ill. Le Gendre ipse fatetur, demonstrationem theorematis, sub tali forma \(kt+l\), designantibus \(k,l\) numeros inter se primos datos, \(t\) indefinitum, certo contineri numeros primos, satis difficilem videri, methodumque obiter addigitat, quae forsan illuc conducere possit; multae vero disquisitiones praeliminares necessariae nobis videntur, antequam hacce quidem via ad demonstrationem rigorosam pervenire liceat. — — Circa aliam vero suppositionem (III, meth. secunda) dari numerum primum \(r\) formae \(3n+3\), cuius nonresiduum sit alius numerus primus datus \(p\) formae \(4n+1\), ill. Le Gendre nihil omnino adiecit. Supra demonstravimus (art. 129), numeros primos quorum N. R. sit \(p\) certo dari, sed methodus nostra haud idonea videtur ad existentiam talium numerorum primorum \textit{qui simul sint formae} \(4n+3\) ostendendam (ut hic requiritur neque vero in dem. nostra prima). Ceterum veritatem quidem huius suppositionis ita facile probare possumus. Per art. 287 dabitur genus positivum formarum binariarum det. \(-p\), cuius character \(3,4;\ Np\); sit \((a,b,c)\) talis forma atque \(a\) impar (quod supponere licet). Tum \(a\) erit formae \(4n+3\) atque vel ipse primus vel saltem factorem primum \(r\) formae \(4n+3\) implicabit. Erit autem \(-pRa\), adeoque etiam \(-pRr\), unde \(pNr\). At probe notandum est, propp. artt. 263, 287 theoremati fundamentali inniti, adeoque circulum vitiosum fore, si qua huius pars illis superstruatur. — — Denique suppositio in methodo prima III adhuc multo magis gratuita est, ita ut non opus sit plura de illa hic adiicere.

Liceat observationem addere circa casum V, qui per methodum praec. quidem non satis probatur, attamen per sequentem commode absolvitur. Si illic simul esset \(pNq,qNp\), foret \(-pRq,-qRp\), unde facile derivatur, \(-1\) esse numerum characteristicum formae \((p,0,q)\), quae proin, (secundum theoriam formarum ternariarum) per formam \(xx+yy+zz\) repraesentari poterit. Sit 
\[ptt+quu=(\alpha t+\varbeta u)^2+(\alpha^{\prime}t+\varbeta^{\prime}u)^2+(\alpha^{\prime\prime}t+\varbeta^{\prime\prime}u)^2\]
 sive 
\[\begin{gathered}\alpha\alpha+\alpha^{\prime}\alpha^{\prime}+\alpha^{\prime\prime}\alpha^{\prime\prime}=p,\\\varbeta\varbeta+\varbeta^{\prime}\varbeta^{\prime}+\varbeta^{\prime\prime}\varbeta^{\prime\prime}=q,\\\alpha\varbeta+\alpha^{\prime}\varbeta^{\prime}+\alpha^{\prime\prime}\varbeta^{\prime\prime}=0\end{gathered}\]

\SourceLeaf{363}
eruntque ex aequatt. 1 et 2, omnes \(\alpha,\alpha^{\prime},\alpha^{\prime\prime},\varbeta,\varbeta^{\prime},\varbeta^{\prime\prime}\) impares; tum vero manifesto aequatio tertia consistere nequit. — Haud absimili modo etiam casus II absolvi potest.

\Needspace{7\baselineskip}\Article{298}
\textsc{Problema.} \textit{Designantibus \(a,b,c\) numeros quoscunque, quorum tamen nullus \(=0\): invenire conditiones resolubilitatis aequationis}

\[axx+byy+czz=0\ldots(\omega).\]
 \textit{Sol.} Sint \(\alpha\alpha,\beta\beta,\gamma\gamma\) quadrata maxima ipsos \(bc,ac,ab\) resp. metientia, fiatque \(\alpha a=\beta\gamma A,\ \beta b=\alpha\gamma B,\ \gamma c=\alpha\beta C\). Tum \(A,B,C\) erunt integri, inter se primi; aequatio \((\omega)\) autem resolubilis erit vel non erit, prout haec 
\[AXX+BYY+CZZ=0\ldots(\Omega)\]
 resolutionem admittit vel non admittit, quod per art. 294 diiudicari poterit.

\textit{Dem.} Ponatur \(bc=\mathfrak A\alpha\alpha,\ ac=\mathfrak B\beta\beta,\ ab=\mathfrak C\gamma\gamma\), eruntque \(\mathfrak A,\mathfrak B,\mathfrak C\) integri a factoribus quadratis liberi atque \(\mathfrak A=BC,\ \mathfrak B=AC,\ \mathfrak C=AB\); hinc \(\mathfrak A\mathfrak B\mathfrak C=(ABC)^2\), adeoque \(ABC=A\mathfrak A=B\mathfrak B=C\mathfrak C\) necessario integer. Sit numerorum \(\mathfrak A,A\mathfrak A\) divisor comm. max. \(m\), atque \(\mathfrak A=gm,\ A\mathfrak A=hm\), eritque \(g\) primus ad \(h\), nec non (quia \(\mathfrak A\) liber a fact. qu.) ad \(m\). Iam fit \(hhm=gAA\mathfrak A =g\mathfrak B\mathfrak C\), unde \(g\) metietur ipsum \(hhm\), quod manifesto impossibile est, nisi \(g=\pm1\). Hinc \(\mathfrak A=\pm m,\ A=\pm h\), et proin integer, et perinde \(B,C\) integri erunt. \textit{Q. E. P.} — Quum \(\mathfrak A=BC\) factores quadratos non implicet, necessario \(B,C\) inter se primi esse debebunt; et similiter \(A\) ad \(C\) et ad \(B\) primus erit. \textit{Q. E. S.} — Denique patet, si aequationi \((\Omega)\) satisfiat \(X=P,Y=Q\), \(Z=R\), aequationem \((\omega)\) resolvi per \(x=\alpha P,y=\beta Q,z=\gamma R\); et vice versa si huic satisfiat per \(x=p,y=q,z=r\), illi satisfieri per \(X=\beta\gamma p\), \(Y=\alpha\gamma q,Z=\alpha\beta r\), unde vel utraque resolubilis vel neutra. \textit{Q. E. T.}

\Needspace{9\baselineskip}\begin{center}Repraesentatio cifrae per formas ternarias quascunque.\end{center}

\Needspace{7\baselineskip}\Article{299}
\textsc{Problema.} \textit{Proposita forma ternaria}

\[f=axx+a^{\prime}x^{\prime}x^{\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2bx^{\prime}x^{\prime\prime}+2b^{\prime}xx^{\prime\prime}+2b^{\prime\prime}xx^{\prime}\]

\SourceLeaf{364}
\textit{invenire, an cifra per eam repraesentari possit (per valores indeterminatarum qui non simul \(=0\)).}

\textit{Sol.} I. Quando \(a=0\), valores ipsorum \(x^{\prime},x^{\prime\prime}\) ad lubitum assumi possunt, patetque ex aequatione 
\[a^{\prime} x^{\prime} x^{\prime}+2b x^{\prime} x^{\prime\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}=-2x(b^{\prime} x^{\prime\prime}+b^{\prime\prime}x^{\prime})\]
 \(x\) inde valorem determinatum rationalem nancisci; quoties pro \(x\) hoc modo fractio provenit, oportet tantummodo, valores ipsorum \(x,x^{\prime},x^{\prime\prime}\) per fractionis denominatorem multiplicare, habebunturque integri. Unice excludendi sunt tales valores ipsorum \(x^{\prime},x^{\prime\prime}\), qui reddunt \(b^{\prime} x^{\prime\prime}+b^{\prime\prime}x^{\prime}=0\), nisi simul faciant \(a^{\prime} x^{\prime} x^{\prime}+2b x^{\prime} x^{\prime\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}=0\), in quo casu \(x\) ad libitum accipi poterit. Simul patet, hoc modo omnes solutiones possibiles obtineri posse. Ceterum is casus, ubi \(b^{\prime}\) et \(b^{\prime\prime}=0\), huc non pertinet; tunc enim \(x\) in \(f\) non ingreditur, sive \(f\) est forma binaria, cifraeque repraesentabilitas per \(f\) e theoria talium formarum diiudicari debet.

II. Quando vero non est \(a=0\), aequationi \(f=0\) aequivalebit haec 
\[(ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime})^2-A^{\prime\prime}x^{\prime} x^{\prime}+2B x^{\prime} x^{\prime\prime}-A^{\prime} x^{\prime\prime}x^{\prime\prime}=0\]
 ponendo 
\[\begin{gathered}b^{\prime\prime}b^{\prime\prime}-aa^{\prime}=A^{\prime\prime},\\ ab-b^{\prime} b^{\prime\prime}=B,\\ b^{\prime} b^{\prime}-aa^{\prime\prime}=A^{\prime}\end{gathered}\]
 Iam quando hic \(A^{\prime}=0\), neque vero \(B=0\), manifestum est, si \(ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime}\) atque \(x^{\prime\prime}\) ad lubitum assumantur, \(x\) et \(x^{\prime}\) inde rationaliter determinari, et quando integri non fiant, saltem multiplicatorem idoneum integros producturum. Pro unico valore ipsius \(x^{\prime\prime}\) puta pro \(x^{\prime\prime}=0\) valor ipsius \(ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime}\) non est arbitrarius sed quoque \(=0\) poni debet; tunc vero \(x^{\prime}\) ad lubitum assumi poterit valoremque rationalem ipsius \(x\) producet. — Quando vero simul \(A^{\prime\prime}\) et \(B=0\), patet, si \(A^{\prime}\) sit quadratum \(=kk\), aequationem \(f=0\) reduci ad has duas lineares (e quibus \textit{vel} una \textit{vel} altera locum habere debet) 
\[\begin{gathered}ax+b^{\prime\prime}x^{\prime}+(b^{\prime}+k)x^{\prime\prime}=0,\\ ax+b^{\prime\prime}x^{\prime}+(b^{\prime}-k)x^{\prime\prime}=0\end{gathered}\]
 si vero (in eadem hyp.) \(A^{\prime}\) est non-quadratus, manifesto solutio aequ. propositae pendet ab his (quae \textit{simul} locum habere debent) \(x^{\prime\prime}=0\) et \(ax+b^{\prime\prime}x^{\prime}=0\).
\SourceLeaf{365}

Ceterum vix necessarium erit observare, methodum in I etiam applicari posse, quando \(a^{\prime}\) vel \(a^{\prime\prime}=0\), methodumque in II, quando \(A^{\prime}=0\).

III. Quando vero nec \(a\) nec \(A^{\prime\prime}=0\), aequationi \(f=0\) aequivalet haec 
\[A^{\prime\prime}(ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime})^2-(A^{\prime\prime}x^{\prime}-Bx^{\prime\prime})^2+Da x^{\prime\prime}x^{\prime\prime}=0\]
 designando per \(D\) determinantem formae \(f\) sive per \(Da\) numerum \(BB-A^{\prime} A^{\prime\prime}\). Quando \(D=0\), solutio simili modo se habebit ut in fine casus praec.; scilicet si \(A^{\prime\prime}\) est quadratum \(=kk\), aequ. prop. reducitur ad has 
\[\begin{gathered}kax+(kb^{\prime\prime}-A^{\prime\prime})x^{\prime}+(kb^{\prime}+B)x^{\prime\prime}=0,\\ kax+(kb^{\prime\prime}+A^{\prime\prime})x^{\prime}+(kb^{\prime\prime}-B)x^{\prime\prime}=0\end{gathered}\]
 si vero \(A^{\prime\prime}\) est non-quadratus, fieri debet 
\[\begin{gathered}ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime}=0,\\ A^{\prime\prime}x^{\prime}-Bx^{\prime\prime}=0\end{gathered}\]
 Quando autem \(D\) non \(=0\), reducti sumus ad aequationem 
\[A^{\prime\prime}tt-uu+Davv=0\]
 cuius possibilitas per art. praec. diiudicari potest. Quodsi haec aliter resolvi nequit, quam per \(t=0,\ u=0,\ v=0\), manifesto etiam proposita aliam solutionem non admittet, quam hanc \(x=0,\ x^{\prime}=0,\ x^{\prime\prime}=0\); si vero illa aliter solubilis est, e valoribus integris quibusvis ipsorum \(t,u,v\) derivabuntur per aequationes 
\[\begin{gathered}ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime}=t,\\ A^{\prime\prime}x^{\prime}-Bx^{\prime\prime}=u,\\ x^{\prime\prime}=v\end{gathered}\]
 saltem valores rationales ipsorum \(x,x^{\prime},x^{\prime\prime}\), e quibus, si fractiones involvunt, per idoneum multiplicatorem integri elici poterunt.

Quamprimum autem \textit{una} solutio aequationis \(f=0\) in integris inventa est, problema ad casum I reduci, et perinde ac illic solutiones omnes exhiberi poterunt sequenti modo. Satisfaciant aequationi \(f=0\) valores ipsorum \(x,x^{\prime},x^{\prime\prime}\) hi \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\), quos a factoribus communibus liberos supponimus, accipiantur (per artt. 40, 279) integri \(\beta,\beta^{\prime},\beta^{\prime\prime},\ \gamma,\gamma^{\prime},\gamma^{\prime\prime}\) tales, ut sit 
\[\alpha(\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime})+\alpha^{\prime}(\beta^{\prime\prime}\gamma-\beta\gamma^{\prime\prime})+\alpha^{\prime\prime}(\beta\gamma^{\prime}-\beta^{\prime}\gamma)=1\]

\SourceLeaf{366}
transeatque \(f\) per substitutionem 
\[\begin{gathered}x=\alpha y+\beta y^{\prime}+\gamma y^{\prime\prime}.\\ x^{\prime}=\alpha^{\prime} y+\beta^{\prime} y^{\prime}+\gamma^{\prime} y^{\prime\prime},\\ x^{\prime\prime}=\alpha^{\prime\prime}y+\beta^{\prime\prime}y^{\prime}+\gamma^{\prime\prime}y^{\prime\prime}\ldots(S)\end{gathered}\]
 in 
\[g=cyy+c^{\prime} y^{\prime} y^{\prime}+c^{\prime\prime}y^{\prime\prime}y^{\prime\prime}+2dy^{\prime} y^{\prime\prime}+2d^{\prime} yy^{\prime\prime}+2d^{\prime\prime}yy^{\prime}\]
 Tunc manifesto erit \(c=0\), atque \(g\) ipsi \(f\) aequivalens, unde facile concluditur, ex omnibus solutionibus aequationis \(g=0\) derivari (per \(S\)) omnes solutiones aequationis \(f=0\) in integris. Iam ex I sequitur, omnes solutiones aequ. \(g=0\) contineri sub formulis 
\[\begin{gathered}y=-z(c^{\prime} pp+2dpq+c^{\prime\prime}qq),\\ y^{\prime}=2z(d^{\prime\prime}pp+d^{\prime} pq),\\ y^{\prime\prime}=2z(d^{\prime\prime}pq+d^{\prime} qq)\end{gathered}\]
 designantibus \(p,q\) integros indefinitos, \(z\) numerum indefinitum, pro quo etiam fractiones accipi possunt, modo ita ut \(y,y^{\prime},y^{\prime\prime}\) integri maneant. His valoribus ipsorum \(y,y^{\prime},y^{\prime\prime}\) in \((S)\) substitutis, omnes solutiones aequ. \(f=0\) in integris habebuntur. — Ita \textit{e. g.} si 
\[f=xx+x^{\prime} x^{\prime}+x^{\prime\prime}x^{\prime\prime}-4x^{\prime} x^{\prime\prime}+2xx^{\prime\prime}+8xx^{\prime}\]
 atque una solutio aequationis \(f=0\) habetur \(x=1,\ x^{\prime}=-2,\ x^{\prime\prime}=1\): faciendo \(\beta,\beta^{\prime},\beta^{\prime\prime},\ \gamma,\gamma^{\prime},\gamma^{\prime\prime}=0,1,0,0,0,1\) prodit 
\[g=y^{\prime} y^{\prime}+y^{\prime\prime}y^{\prime\prime}-4y^{\prime} y^{\prime\prime}+12yy^{\prime\prime}\]
 Hinc omnes solutiones aequ. \(g=0\) in integris contentae erunt sub formula 
\[\begin{gathered}y=-z(pp-4pq+qq),\\ y^{\prime}=12zpq,\\ y^{\prime\prime}=12zqq\end{gathered}\]
 et proin omnes solutiones aequ. \(f=0\) sub hac 
\[\begin{gathered}x=-z(pp-4pq+qq)\\x^{\prime}=2z(pp+2pq+qq)\\x^{\prime\prime}=-z(pp-4pq-11qq)\end{gathered}\]

\Needspace{9\baselineskip}\begin{center}Solutio generalis aequationum indeterminatarum secundi gradus duas incognitas implicantium per quantitates rationales.\end{center}

\Needspace{7\baselineskip}\Article{300}
E problemata art. praec. sponte defluit solutio aequationis indeterminatae 
\[axx+2bxy+cyy+2dx+2ey+f=0\]

\SourceLeaf{367}
si valores tantummodo rationales desiderantur, quam, si integri postulantur, supra (art. 216 sqq.) iam absolvimus. Nam omnes valores rationales ipsorum \(x,y\) exhiberi possunt per \(\frac{t}{v},\frac{u}{v}\), ita ut \(t,u,v\) sint integri, unde patet, solutionem illius aequationis per numeros rationales identicam esse cum solutione aequationis 
\[att+2btu+cuu+2dtv+2euv+fvv=0\]
 per numeros integros; haec vero convenit cum aequ. in art. praec. tractata. Excludi debent eae solae solutiones ubi \(v=0\); tales autem provenire nequeunt, quando \(bb-ac\) est numerus non-quadratus. Ita \textit{e. g.} omnes solutiones aequationis (in art. 221 per integros generaliter solutae) 
\[xx+8xy+yy+2x-4y+1=0\]
 per numeros rationales contentae erunt sub formula 
\[\begin{gathered}x=\frac{pp-4pq+qq}{pp-4pq-11qq},\\ y=-\frac{2pp+4pq+2qq}{pp-4pq-11qq}\end{gathered}\]
 designantibus \(p,q\) integros quoscunque. — Ceterum de his duobus problematibus arctissimo nexu coniunctis breviter tantummodo hic egimus, multasque observationes huc pertinentes suppressimus, tum ne nimis prolixi fieremus, tum quod solutionem aliam probl. art. praec. habemus, principiis generalioribus innixam, cuius expositionem, quia penitiorem formarum ternariarum disquisitionem postulat, ad aliam occasionem nobis reservare debemus.

\Needspace{9\baselineskip}\begin{center}De multitudine mediocri generum.\end{center}

\Needspace{7\baselineskip}\Article{301}
Revertimus ad formas binarias, de quibus adhuc plures proprietates singulares recensere oportet. Et primo quasdam observationes circa multitudinem generum et classium in ordine proprie primitivo (positivo pro det. neg.) adiiciemus, ad quem brevitatis caussa disquisitionem restringimus.

\textit{Multitudo generum}, in quae omnes formae (pr. prim. pos.) determinantis dati positivi vel negativi \(\pm D\) distribuuntur, semper est \(1,2,4\) vel altior potestas numeri \(2\), cuius exponens pendet a factoribus ipsius \(D\), et per disquisitiones praec. omnino a priori inveniri potest. Iam quum in serie numerorum naturali numeri primi cum magis minusque compositis permixti sint, evenit, ut pro pluri\SourceLeaf{368}%
bus determinantibus successivis \(\pm D,\pm(D+1),\pm(D+2)\) etc. multitudo generum nunc crescat nunc decrescat, nullusque in hac serie perturbata ordo adesse videatur. Nihilominus si multitudines generum multis dett. successivis 
\[\pm D,\quad\pm(D+1)\;\ldots\;\pm(D+m)\]
 respondentes adduntur, summaque per determinantium multitudinem dividitur, \textit{multitudo generum mediocris} provenit, quae circa medium determinantium \(\pm(D+\frac12m)\) locum habere censeri poterit, progressionemque valde regularem constituit. Supponimus autem, non modo \(m\) esse satis magnum, sed etiam \(D\) multo maiorem, ut ratio determinantium extremorum \(D,D+m\) non nimis a ratione aequalitatis discrepet. Regularitas illius progressionis ita intelligenda est: si \(D^{\prime}\) est numerus multo maior quam \(D\), multitudo generum mediocris circa determinantem \(\pm D^{\prime}\) sensibiliter maior erit quam circa \(D\); si vero \(D,D^{\prime}\) non nimis differunt, etiam generum multitudines mediocres circa \(D\) et \(D^{\prime}\) fere aequales erunt. Ceterum multitudo mediocris generum circa determinantem positivum \(+D\) semper fere aequalis invenitur multitudini mediocri circa negativum. eoque exactius quo maior est \(D\), quum pro valore parvo prior paululum maior evadat quam posterior. Hae observationes magis illustrabuntur per exempla sequentia, e tabula classificationis formarum binariarum plures quam \(4000\) determinantes complectente excerpta. Inter centum determinantes a \(801\) usque ad \(900\) reperiuntur \(7\) quibus unicum genus respondet; \(32,52,8,1\) quibus resp. \(2,4,8.\ 16\) genera respondent; hinc omnino emergunt genera \(359\), unde multitudo mediocris \(=3{,}59\). Centum determinantes negativi a \(-801\) usque ad \(900\) producunt genera \(360\). Exempla sequentia omnia desumuntur a determinantibus negativis. In centade \(16\) (a \(-1501\) usque ad \(-1600\)) mult. med. generum invenitur \(3{,}89\); in centade \(25\) est \(4{,}03\); in centade \(51\) prodit \(4{,}24\); e sexcentis dett. \(-9401\;\ldots -10000\) computatur \(4{,}59\). Ex his exemplis patet, multitudinem generum mediocrem multo lentius crescere, quam determinantes ipsos; sed quaeritur, quaenam sit lex huius progressionis? — Per disquisitionem theoreticam satis difficilem, quam hic explicare nimis prolixum foret, inventum est, multitudinem generum mediocrem circa determinantem \(+D\) vel \(-D\) quam proxime exhiberi per formulam 
\[\alpha\log D+\beta\]

\SourceLeaf{369}
ubi \(\alpha,\beta\) sunt quantitates constantes, et quidem 
\[\alpha=\frac{4}{\pi\pi}=0{,}4052847346\]
 (designante \(\pi\) semiperipheriam circuli cuius radius \(1\)), 
\[\beta=2\alpha g+3\alpha\alpha h-\frac16\alpha\log2=0{,}8830460462\]
 ubi \(g\) est summa seriei 
\[\begin{aligned}&1-\log(1+1)+\frac12-\log(1+\frac12)\\&\quad+\frac13-\log(1+\frac13)+\text{etc.}=0{,}5772156649\end{aligned}\]
 (V. Euler Inst. Calc. Diff. p. 444); \(h\) vero summa seriei 
\[\frac14\log2+\frac19\log3+\frac1{16}\log4+\text{etc.}\]
 quae per approximationem inventa est \(=0{,}9375482543\). Ex hac formula patet, multitudinem mediocrem generum crescere in progressione arithmetica, si determinantes augeantur in geometrica. Valores huius formulae pro \(D=850\frac12\), \(1550\frac12,2450\frac12,5050\frac12,9700\frac12\) inveniuntur \(3{,}617;3{,}86;4{,}046;4{,}339;4{,}604\), qui a multitudinibus mediocribus supra datis parum discrepant. Quo maior fuerit determinans medius, et e quo pluribus multitudo mediocris computetur, eo minus a valore formulae differet. Adiumento huius formulae etiam aggregatum multitudinum generum determinantibus successivis \(\pm D,\pm(D+1)\ldots\pm(D+m)\) respondentium quam proxime erui potest, si multitudines mediocres singulis respondentes computantur et in summam colliguntur, quantumvis diversi sint extremi \(D,D+m\). Haec summa erit 
\[=\alpha(\log D+\log(D+1)+\text{etc.}+\log(D+m))+\beta(m+1)\]
 sive satis exacte 
\[\begin{aligned}={}&\alpha((D+m)\log(D+m)-(D-1)\log(D-1))\\&+(\beta-\alpha)(m+1)\end{aligned}\]
 Hoc modo summa mult. gen. pro dett. \(-1\) usque ad \(-100\) invenitur \(=234{,}4\), quum revera sit \(233\); similiter, a \(-1\) usque ad \(-2000\), \(=7116{,}6\), quum sit \(7112\); a \(-9001\) usque ad \(-10000\) ubi est \(4595\) formula praebet \(4594{,}9\), qualis consensus vix exspectari potuisset.
\SourceLeaf{370}

\Needspace{9\baselineskip}\begin{center}De multitudine mediocri classium.\end{center}

\Needspace{7\baselineskip}\Article{302}
Respectu \textit{multitudinis classium} (pr. primit. posit., quod semper subintelligendum) determinantes positivi prorsus aliter se habent quam negativi; quamobrem utrosque seorsim considerabimus. In eo hi cum illis conveniunt, quod pro determinante dato in singulis generibus classes aeque multae continentur, adeoque multitudo omnium classium aequalis est producto e multitudine generum in multitudinem classium in singulis generibus contentarum.

Quod primo attinet ad determinantes negativos, multitudo classium pluribus dett. successivis \(-D,-(D+1),-(D+2)\) etc. respondentium progressionem aeque perturbatam constituit, ac multitudo generum. Multitudo classium mediocris autem (cui definitione opus non erit) valde regulariter crescit, ut ex exemplis sequentibus apparebit. Centum determinantes a \(-500\) usque ad \(-600\) suppeditant classes \(1729\), unde multitudo mediocris \(=17{,}29\). Similiter in centade \(15\) multitudo classium mediocris invenitur \(28{,}26\); e centadibus duabus \(24\) et \(25\) computatur \(36{,}28\); e tribus \(61,62\) et \(63\) prodit \(58{,}50\) e quinque \(91\ldots95\), fit \(71{,}56\); denique e quinque \(96\ldots100\) fit \(73{,}54\). Haec exempla ostendunt, classium multitudinem mediocrem lentius quidem crescere, quam determinantes, multo tamen citius, quam multitudinem mediocrem generum; levi autem attentione cognoscetur, illam satis exacte crescere in ratione radicum quadratarum e determinantibus mediis. Revera per disquisitionem theoreticam invenimus, classium multitudinem mediocrem circa determinantem \(-D\) proxime exprimi per: 
\[\gamma\surd D-\delta\]
 ubi 
\[\gamma=0{,}7467183115=\frac{2\pi}{7e}\]
 denotante \(e\) summam seriei 
\[1+\frac18+\frac1{27}+\frac1{64}+\frac1{125}\;\text{etc.}\]
 
\[\delta=0{,}2026423673=\frac2{\pi\pi}\]
 valores mediocres secundum hanc formulam computati ab iis, quos supra e tabula classificationum exscripsimus, parum differunt. Adiumento huius formulae etiam aggregatum multitudinum omnium classium (pr. pr. pos.) determinantibus suc\SourceLeaf{371}%
cessivis \(-D,-(D+1),-(D+2)\ldots-(D+m-1)\) respondentium quam proxime assignari potest, quantumvis extremi sint diversi, summando multitudines mediocres illis determinantibus secundum formulam respondentes, unde erit 
\[=\gamma(\surd D+\surd(D+1)+\text{etc.}+\surd(D+m-1))-\delta m\]
 sive quam proxime 
\[=\frac23\gamma((D+m-\frac12)^{\frac32}-(D-\frac12)^{\frac32})-\delta m\]
 Ita \textit{e. g.} illud aggregatum pro centum dett. \(-1\ldots-100\) ex formula computatur \(=481{,}1\), quum revera sit \(477\); mille determinantes \(-1\ldots-1000\) secundum tabulam suppeditant \(15533\) classes, formula dat \(15551{,}4\); millias secunda sistit classes \(28595\) secundum tabulam, formula praebet \(28585{,}7\); similiter millias tertia revera suggerit \(37092\) classes, formula dat \(37074{,}3\); millias decima dat \(72549\) per tabulam, formula \(72572\).

\Needspace{7\baselineskip}\Article{303}
Tabula determinantium negativorum secundum diversitatem classificationum ipsis respondentium digesta multas alias observationes singulares offert. Pro determinantibus formae \(-(8n+3)\) multitudo classium (tum earum quae in omnibus, tum earum quae in singulis generibus pr. primitivis contentae sunt) semper divisibilis est per \(3\), unico determinante \(-3\) excepto, cuius rei ratio ex art. 256, VI sponte sequitur. Pro iis determinantibus, quorum formae unicum genus conficiunt, multitudo classium semper impar est; quum enim pro tali determinante unica tantum classis anceps detur, puta principalis, multitudo classium reliquarum, e quibus binae semper oppositae erunt, necessario erit par, adeoque multitudo omnium impar; ceterum haec posterior proprietas etiam pro determinantibus positivis valet. — Porro series determinantium, quibus eadem classificatio data (i. e. multitudo data tum generum tum classium) respondet, semper abrumpi videtur, quam observationem satis miram per aliquot exempla illustramus. (Numerus primus, romanus, indicat multitudinem generum pr. prim. pos.; sequens multitudinem classium in singulis generibus contentarum; tunc sequitur series determinantium, quibus illa classificatio respondet, et quorum signum negativum brevitatis caussa omittitur).

\SourceLeaf{372}

\begin{center}\begin{tabularx}{\textwidth}{@{}r@{\quad}X@{}}
I. 1\;\ldots & 1, 2, 3, 4, 7\\[2pt]
I. 3\;\ldots & 11, 19, 23, 27, 31, 43, 67, 163\\[2pt]
I. 5\;\ldots & 47, 79, 103. 127\\[2pt]
I. 7\;\ldots & 71, 151, 223, 343, 463, 487\\[2pt]
II. 1\;\ldots & 5, 6, 8, 9, 10, 12, 13, 15, 16, 18, 22, 25, 28, 37, 58\\[2pt]
II. 2\;\ldots & 14, 17, 20, 32, 34, 36, 39, 46, 49, 52, 55, 63, 64, 73, 82, 97, 100, 142, 148, 193\\[2pt]
IV. 1\;\ldots & 21, 24, 30, 33, 40, 42, 45, 48, 57, 60, 70, 72, 78, 85, 88, 93, 102, 112, 130, 133, 177, 190, 232, 253\\[2pt]
VIII. 1\;\ldots & 105, 120, 165, 168, 210, 240, 273, 280, 312, 330, 345. 357, 385, 408, 462, 520, 760\\[2pt]
XVI. 1\;\ldots & 840, 1320, 1365, 1848\\[2pt]
\end{tabularx}\end{center}
Similiter \(20\) determinantes reperiuntur (maximus \(=-1423\)), quibus classificatio I.~9 respondet; \(4\) (maximus \(=-1303\)), quibus respondet classificatio I.~11 etc.; classificationes II.~3; II.~4; II.~5; IV.~2 respondent determinantibus non pluribus quam \(48,31,44,69\) resp., e quibus maximi \(-652,-862,-1318\), \(-1012\). Quum tabula, ex qua haec exempla sumsimus, longe ultra maximos determinantes hic occurrentes producta sit\HistoricalNote{\ensuremath{\ast})}{Dum haec imprimuntur, usque ad \(-3000\) \textit{uno tractu}, nec non per totam milliadem decimam, pluresque alias centades dispersas, quibus accedunt permulti determinantes singulares sedulo electi.}, nec ulli amplius prodierint ad illas classificationes pertinentes: nullum dubium esse videtur, quin series adscriptae revera abruptae sint, et per analogiam conclusionem eandem ad quasvis alias classificationes extendere licebit. \textit{E.\,g.} quum in tota milliade decima determinantium nullus se obtulerit, cui multitudo classium infra \(24\) responderet: maxime est verisimile, classificationes I.~23; I.~21 etc.; II.~11; II.~10 etc. IV.~5; IV.~4; IV.~3; VIII.~2 iam ante \(-9000\) desiisse, aut saltem perpaucis determinantibus ultra \(-10000\) competere. Demonstrationes autem \textit{rigorosae} harum observationum perdifficiles esse videntur. — Non minus admiratione dignum est, quod omnes determinantes, quorum formae in \(32\) aut plura genera distribuantur, ad minimum binas classes in singulis generibus habeant, adeoque classificationes XXXII.~1, LXIV. 1 etc. omnino excidant (minimo ex huiusmodi dett., \(-9240\), respondet XXXII.~2); satisque probabile videtur, multitudine generum crescente continuo plures classificationes excidere. Hoc respectu \(65\) determinantes supra traditi.
\SourceLeaf{373}
quibus classificationes I.~1; II.~1; IV.~1; VIII.~1; XVI.~1 respondent, valde sunt memorabiles, perspiciturque facile, illos omnes ac solos his duabus proprietatibus insignibus gaudere, ut omnes classes formarum ad ipsos pertinentes ancipites sint, et formae quaecunque in eodem genere contentae necessario tum proprie tum improprie aequivaleant. Ceterum iidem \(65\) numeri (sub aspectu paullum diverso cuius mentio infra fiet et cum criterio demonstratu facili) iam ab ill. Eulero traditi sunt \textit{Nouv. Mém. de l’Ac. de Berlin} 1776 \textit{p.} 338.

\Needspace{7\baselineskip}\Article{304}
Multitudo classium pr. primitivarum, quas formae binariae det. positivi \textit{quadrati} \(kk\) constituunt, omnino a priori assignari potest, multitudinique numerorum ad \(2k\) primorum ipsoque minorum aequalis est; unde per ratiocinia non difficilia sed hic supprimenda deducitur, multitudinem mediocrem classium ad tales determinantes circa \(kk\) pertinentium proxime exprimi per \(\frac{8k}{\pi\pi}\). — Determinantes positivi non-quadrati autem hoc respectu phaenomena prorsus singularia offerunt. Scilicet quum classium multitudo parva, \textit{e.~g.} classificatio I.~1 aut I.~3 aut II.~1 etc. pro determinantibus negativis et quadratis parvis tantum et mox omnino cessantibus locum habeat: contra e determinantibus positivis non-quadratis, saltem non permagnis, pars longe maxima tales classificationes praebent, ubi unica classis in quovis genere continetur, ita ut hae I.~3; I.~5; II.~2; II.~3; IV.~2 etc. sint rarissimae. Ita \textit{e.~g.} inter \(90\) dett. non-qu. infra \(100\) reperiuntur \(11,48,27\), quibus respondent classificationes I.~1, II.~1, IV.~1 resp.; unicus tantum \((37)\) habet I.~3; duo \((34\text{ et }82)\) habent II.~2; unus \((79)\) II.~3. Attamen, determinantibus crescentibus, classium multitudines maiores sensim frequentiores fiunt; ita inter \(96\) dett. non-qu. a \(101\) usque ad \(200\) duo \((101,197)\) habent I.~3; quatuor \((145,146,178,194)\) II.~2; tres \((141,148,189)\) II.~3. Ex \(197\) dett. a \(801\) usque ad \(1000\) tres habent I.~3; quatuor II.~2; quatuordecim II.~3; duo II.~5; duo II.~6; quindecim IV.~2; sex IV.~3; duo IV.~4; quatuor VIII.~2; reliqui \(145\) unam classem in quovis genere. — Quaestio curiosa foret, nec geometrarum sagacitate indigna, secundum quam legem determinantes unam classem in quovis genere habentes continuo rariores fiant, investigare; hactenus nec per theoriam decidere possumus, nec per observationem satis certo coniectare, utrum tandem omnino abrumpantur (quod tamen parum probabile videtur), aut saltem \textit{infinite rari} evadant, an ipsorum frequentia ad limitem fixum continuo magis acce\SourceLeaf{374}%
dat. Multitudo classium mediocris in ratione parum maiori increscit, quam multitudo generum, longeque lentius quam radices quadratae e determinantibus; inter \(800\) et \(1000\) illa invenitur \(=5,01\). Liceat his observationibus aliam adiicere, quae analogiam inter determinantes positivos et negativos quodammodo. restituit. Scilicet invenimus, pro determinante positivo \(D\) non tam multitudinem classium ipsam, quam potius hanc multitudinem per logarithmum quantitatis \(t+u\surd D\) multiplicatam (designantibus \(t,u\) numeros minimos, praeter \(1,0\), aequationi \(tt-Duu=1\) satisfacientes) multitudini classium pro determinante negativo pluribus rationibus hic fusius non explicandis analogam esse. atque valorem mediocrem illius producti aeque exacte exprimi per formulam talem \(m\surd D-n\); sed valores quantitatum constantium \(m,n\) hactenus per theoriam determinare non licuit; si quid ex aliquot centadibus determinantium inter se comparatis concludere permissum est, \(m\) parum a \(2\frac13\) differre videtur. — Ceterum de principiis disquisitionum praecedentium circa valores mediocres quantitatum lege analytica non progredientium, sed ad talem legem asymptotice continuo magis approximantium alia occasione fusius agere nobis reservamus. Transimus iam ad aliam disquisitionem, qua classes diversae pr. prim. eiusdem det. inter se comparabuntur, finisque huic longae sectioni imponetur.

\Needspace{10\baselineskip}\begin{center}\textit{Algorithmus singularis classium proprie primitivarum: determinantes regulares et irregulares etc.}\end{center}

\Needspace{7\baselineskip}\Article{305}
\textsc{Theorema.} \textit{Designante \(K\) classem principalem formarum determinantis dati \(D\), \(C\) classem quamcunque aliam e genere principali formarum eiusdem det.; \(2C,3C, 4C\) etc. classes resp. e duplicatione, triplicatione, quadruplicatione etc. classis \(C\) ortas (ut in art. \(249\)): in progressione \(C,2C,3C\) etc. satis continuata tandem ad classem cum \(K\) identicam pervenitur; supponendoque, \(mC\) esse primam cum \(K\) identicam, atque multitudinem omnium classium in genere principali \(=n\), erit vel \(m=n\), vel \(m\) pars aliquota ipsius \(n\).}

\textit{Dem.} I. Quum omnes classes \(K,C,2C,3C\) etc. necessario ad genus principale pertineant (art. \(247\)), classes \(n+1\) priores huius seriei \(K,C,2C\ldots nC\) manifesto omnes diversae esse nequeunt. Erit itaque vel \(K\) cum aliqua classium \(C,2C,3C\ldots nC\) identica, vel saltem duae ex his classibus inter se identicae.
\SourceLeaf{375}
Sit \(rC=sC\) atque \(r>s\), eritque etiam
\[\begin{gathered}(r-1)C=(s-1)C,\quad(r-2)C=(s-2)C\\\text{etc. et }(r+1-s)C=C\end{gathered}\]
unde \((r-s)C=K\). \textit{Q. E. P.}

II. Hinc etiam protinus sequitur, esse vel \(m=n\) vel \(m<n\), superestque tantummodo, ut ostendamus, in casu posteriori \(m\) esse partem aliquotam ipsius \(n\). Quum classes
\[K,C,2C\ldots(m-1)C,\text{ quarum complexum per }\mathfrak C\]
designabimus, totum genus principale in hoc casu nondum exhauriant, sit \(C^{\prime}\) aliqua classis huius generis in \(\mathfrak C\) non contenta, designeturque complexus classium, quae ex compositione ipsius \(C^{\prime}\) cum singulis classibus in \(\mathfrak C\) oriuntur, puta
\[C^{\prime},C^{\prime}+C,C^{\prime}+2C\ldots C^{\prime}+(m-1)C\text{ per }\mathfrak C^{\prime}\]
Iam facile perspicitur, omnes classes in \(\mathfrak C^{\prime}\) tum inter se tum ab omnibus in \(\mathfrak C\) diversas esse et ad genus principale pertinere; quodsi itaque \(\mathfrak C\) et \(\mathfrak C^{\prime}\) hoc genus omnino exhauriunt, habebimus \(n=2m\); sin minus, erit \(2m<n\). Sit in casu posteriori \(C^{\prime\prime}\) aliqua classis generis principalis nec in \(\mathfrak C\) nec in \(\mathfrak C^{\prime}\) contenta, designeturque complexus classium ex compositione ipsius \(C^{\prime\prime}\) cum singulis classibus in \(\mathfrak C\) prodeuntium \textit{i.~e.} harum
\[C^{\prime\prime},C^{\prime\prime}+C,C^{\prime\prime}+2C\ldots C^{\prime\prime}+(m-1)C\text{ per }\mathfrak C^{\prime\prime}\]
patetque facile, has omnes inter se et ab omnibus in \(\mathfrak C\) et \(\mathfrak C^{\prime}\) diversas esse, et ad genus principale pertinere. Quare si \(\mathfrak C,\mathfrak C^{\prime},\mathfrak C^{\prime\prime}\) hoc genus exhauriunt, erit \(n=3m\): sin minus, \(n>3m\), in quo casu classis alia \(C^{\prime\prime\prime}\) in genere principali contenta, neque vero in \(\mathfrak C,\mathfrak C^{\prime}\) vel \(\mathfrak C^{\prime\prime}\), simili modo tractata docebit, esse vel \(n=4m\) vel \(n>4m\), et sic porro. Iam quum \(n\) et \(m\) sint numeri finiti, genus principale necessario tandem exhaurietur, eritque \(n\) multiplum ipsius \(m\), sive \(m\) pars aliquota ipsius \(n\). \textit{Q. E. S.}

\textit{Ex.} Sit \(D=-356,\ C=(5,2,72)\)\HistoricalNote{\ensuremath{\ast})}{Classes hic semper per \textit{formas} (simplicissimas) in ipsis contentas exprimuntur.}, invenieturque \(2C=(20,8,21), 3C=(4,0,89),\ 4C=(20,-8,21),\ 5C=(5,-2,72),\ 6C=(1,0,356).\) Hic
\SourceLeaf{376}
itaque est \(m=6\), \(n\) vero pro hoc determinante est \(12\). Accipiendo pro \(C^{\prime}\) classem \((8,2,45)\), classes quinque reliquae in \(\mathfrak C^{\prime}\) erunt \((9,-2,40)\), \((9,2,40)\), \((8,-2,45)\), \((17,1,21)\), \((17,-1,21)\).

\Needspace{7\baselineskip}\Article{306}
Demonstratio theor. praec. omnino analoga invenietur demonstrationibus in artt. \(45,49\), reveraque theoria multiplicationis classium cum argumento in Sect. III. tractato permagnam undique affinitatem habet. At limites huius operis non permittunt, illam theoriam ea qua digna est ubertate hic persequi; quocirca paucas tantummodo observationes hic adiiciemus, eas quoque demonstrationes, quae apparatum prolixiorem requirerent, supprimemus, disquisitionemque ampliorem ad aliam occasionem nobis reservabimus.

I. Si series \(K,C,2C,3C\) etc. ultra \((m-1)C\) producitur, eaedem classes iterum comparent,
\[mC=K,\quad(m+1)C=C,\quad(m+2)C=2C\text{ etc.}\]
generaliterque (spectando concinnitatis caussa \(K\) tamquam \(0C\)) classes \(gC,g^{\prime}C\) identicae erunt vel diversae, prout \(g\) et \(g^{\prime}\) secundum modulum \(m\) congrui sunt vel incongrui. Classis itaque \(nC\) semper identica est cum principali \(K\).

II. Complexum classium \(K,C,2C\ldots(m-1)C\), quem supra per \(\mathfrak C\) designavimus, vocabimus \textit{periodum} classis \(C\), quae expressio non est confundenda cum \textit{periodis formarum} reductarum det. positivi non-quadrati in art. \(186\) sqq. tractatis. Patet itaque, e compositione classium quotcunque in eadem periodo contentarum oriri classem in ea periodo quoque contentam
\[gC+g^{\prime}C+g^{\prime\prime}C\text{ etc.}=(g+g^{\prime}+g^{\prime\prime}+\text{etc.})C\]

III. Quum \(C+(m-1)C=K\), classes \(C\) et \((m-1)C\) oppositae erunt, et perinde \(2C\) et \((m-2)C\), \(3C\) et \((m-3)C\) etc. Si itaque \(m\) est par, classis \(\tfrac12mC\) sibi ipsa opposita erit adeoque \textit{anceps}; vice versa, si in \(\mathfrak C\) praeter \(K\) adhuc alia classis anceps occurrit, puta \(gC\), erit \(gC=(m-g)C\) adeoque \(g=m-g=\tfrac12m\). Hinc sequitur, si \(m\) sit par, praeter duas \(K\) et \(\tfrac12mC\);
\SourceLeaf{377}
si vero \(m\) sit impar, praeter unam \(K\), aliam classem ancipitem in \(\mathfrak C\) contentam esse non posse.

IV. Si periodus alicuius classis \(hC\) in \(\mathfrak C\) contentae supponitur esse
\[K,hC,2hC,3hC\ldots(m^{\prime}-1)hC\]
manifestum est, \(m^{\prime}h\) esse multiplum minimum ipsius \(h\) per \(m\) divisibile. Si itaque \(m\) et \(h\) inter se primi sunt, erit \(m^{\prime}=m\), duaeque periodi easdem classes sed ordine diverso dispositas continebunt; generaliter autem designante \(\mu\) divisorem comm. max. ipsorum \(m,h\), erit \(m^{\prime}=\frac m\mu\). Hinc patet, multitudinem classium in periodo cuiusvis classis ex \(\mathfrak C\) contentarum esse vel \(m\) vel partem aliquotam ipsius \(m\); et quidem tot classes in \(\mathfrak C\) habebunt periodos \(m\) terminorum, quot numeri ex his \(0,1,2\ldots m-1\) ad \(m\) primi sunt, sive \(\varphi m\), utendo signo art. \(39\); generaliter vero tot classes in \(\mathfrak C\) habebunt periodos \(\frac m\mu\) terminorum, quot numeri ex his \(0,1,2\ldots m-1\) divisorem maximum \(\mu\) cum \(m\) communem habent, quorum multitudinem esse \(\varphi\frac m\mu\) facile perspicitur. Si itaque \(m=n\), sive \textit{totum} genus principale sub \(\mathfrak C\) contentum, dabuntur in hoc genere omnino \(\varphi n\) classes, quarum periodi idem genus totum includunt, et \(\varphi e\) classes, quarum periodi ex \(e\) terminis constant, denotante \(e\) divisorem quemcunque ipsius \(n\). Haec conclusio generaliter valet, quando in genere principali ulla classis datur. cuius periodus ex \(n\) terminis constat.

V. Sub eadem suppositione, systema classium generis principalis aptius disponi nequit, quam aliquam classem, periodum \(n\) terminorum habentem, quasi pro \textit{basi} adoptando, generisque principalis classes eodem ordine collocando, quo in illius periodo progrediuntur. Quodsi tunc classi principali \textit{index} \(0\) adscribitur. classi, quae pro basi accepta est, index \(1\) et sic porro: per solam indicum additionem inveniri poterit, quaenam classis e compositione classium quarumcunque generis principalis oriatur. Ecce exemplum pro determinante \(-356\), ubi classam \((9,2,40)\) pro basi accepimus:
\begin{center}\begin{tabular}{rl|rl|rl}
\(0\) & \((1,0,356)\) & \(4\) & \((20,8,21)\) & \(8\) & \((20,-8,21)\)\\[2pt]
\(1\) & \((9,2,40)\) & \(5\) & \((17,1,21)\) & \(9\) & \((8,2,45)\)\\[2pt]
\(2\) & \((5,2,72)\) & \(6\) & \((4,0,89)\) & \(10\) & \((5,-2,72)\)\\[2pt]
\(3\) & \((8,-2,45)\) & \(7\) & \((17,-1,21)\) & \(11\) & \((9,-2,40)\)\\[2pt]
\end{tabular}\end{center}

\SourceLeaf{378}

VI. Quamquam vero tum analogia cum Sect. III, tum inductio circa plures quam \(200\) determinantes negativos, longeque adhuc plures positivos non-quadratos instituta maximam probabilitatem afferre videantur, illam suppositionem pro \textit{omnibus} determinantibus locum habere: talis conclusio nihilominus falsa foret, et per tabulae classificationum continuationem refelleretur. Liceat, brevitatis caussa, eos determinantes, pro quibus totum genus principale unicae periodo includi potest, \textit{regulares} vocare, reliquos vero, pro quibus hoc fieri nequit, \textit{irregulares}. Hoc argumentum, quod ad arithmeticae sublimioris mysteria maxime recondita pertinere, disquisitionibusque difficillimis locum relinquere videtur, paucis tantum observationibus hic illustrare possumus, quibus sequentem generalem praemittimus.

VII. Si in genere principali classes \(C,C^{\prime}\) occurrunt, quarum periodi ex \(m,m^{\prime}\) classibus constant, atque \(M\) est numerus minimus per \(m\) et \(m^{\prime}\) divisibilis: in eodem genere etiam classes dabuntur, quarum periodi \(M\) terminos contineant. Resolvatur \(M\) in duos factores \(r,r^{\prime}\) inter se primos, quorum alter \((r)\) metiatur ipsum \(m\), alter \((r^{\prime})\) ipsum \(m^{\prime}\) (v. art. \(73\)), habebitque classis \(\frac mrC+\frac{m^{\prime}}{r^{\prime}}C^{\prime}=C^{\prime\prime}\) proprietatem praescriptam. Supponamus enim, periodum classis \(C^{\prime\prime}\) constare ex \(g\) terminis, eritque
\[\begin{aligned}K=grC^{\prime\prime}&=gmC+\frac{grm^{\prime}}{r^{\prime}}C^{\prime}\\&=K+\frac{grm^{\prime}}{r^{\prime}}C^{\prime}=\frac{grm^{\prime}}{r^{\prime}}C^{\prime}\end{aligned}\]
unde \(\frac{grm^{\prime}}{r^{\prime}}\) per \(m^{\prime}\) divisibilis esse debebit sive \(gr\) per \(r^{\prime}\), adeoque etiam \(g\) per \(r^{\prime}\). Prorsus simili modo \(g\) per \(r\) divisibilis invenitur, unde etiam per \(rr^{\prime}=M\) divisibilis erit. Sed quum manifesto sit \(MC^{\prime\prime}=K\), erit etiam \(M\) per \(g\) divisibilis; quare necessario \(M=g\). Hinc nullo negotio sequitur, multitudinem \textit{maximam} classium, in ulla periodo contentarum (pro det. dato), divisibilem esse per multitudinem classium in quavis alia periodo (classis ex eodem genere principali). Simul ibinde methodus derivari potest, talem classem cuius periodus sit quam maxima (adeoque pro det. regulari totum genus principale complectatur) eruendi, methodo artt. \(73,74\) prorsus analoga, etsi in praxi laborem per plura artificia contrahere liceat. Quotiens e divisione numeri \(n\) per multitudinem classium in periodo maxima, qui pro determinantibus regularibus est \(1\), pro irregularibus semper fit integer maior quam \(1\), et pro his imprimis commodus est ad diversas irregularitatis species exprimendas; quamobrem \textit{exponens irregularitatis} dici poterit.
\SourceLeaf{379}

VIII. Hactenus regula generalis non habetur, per quam determinantes regulares ab irregularibus a priori distingui possent, praesertim quum inter posteriores numeri tum primi tum compositi reperiantur; sufficiat itaque quasdam observationes particulares hic adiunxisse. Quando in genere principali plures quam duae classes ancipites continentur, determinans certo est irregularis atque exponens irregularitatis par; quando vero una tantum aut duae in illo genere adsunt, det. aut regularis erit aut saltem exp. irr. impar. Omnes determinantes negativi formae \(-(216k+27)\), unico \(-27\) excepto, irregulares sunt, et exp. irr. per \(3\) divisibilis; idem valet de dett. negg. formae \(-(1000k+75)\) et \(-(1000k+675)\), unico \(-75\) excepto, infinitisque aliis. Si exp. irr. est numerus primus \(p\), aut saltem per \(p\) divisibilis, \(n\) per \(pp\) divisibilis erit, unde sequitur, si \(n\) nullum divisorem quadratum implicet, determinantem certo esse regularem. Pro solis determinantibus \textit{quadratis} positivis \(ee\) a priori semper dignosci potest, utrum regulares sint an irregulares; scilicet illud evenit, quando \(e\) est \(1\) aut \(2\) aut numerus primus impar aut potestas numeri primi imparis; hoc in omnibus reliquis casibus. Pro dett. negg., irregulares continuo frequentiores evadunt, quo maiores fiunt determinantes; \textit{e.~g.} in tota milliade prima tredecim irregulares reperiuntur, (signo negativo omisso) \(576,580,820,884,900\), quorum exp. irr. est \(2\), atque \(243,307,339,459,675,755,891,974\), quorum exp. irr. \(3\); in milliade secunda reperti sunt \(13\), quorum exp. irr. \(2\), atque \(15\), quorum exp. irr. \(3\); in milliade decima \(31\) cum exp. irr. \(2\) atque \(32\) cum exp. irr. \(3\). Num determinantes cum exp. irr. maiori quam \(3\) infra \(-10000\) occurrant, decidere nondum licet; ultra hunc limitem exponentes quicunque dati provenire possunt. Frequentiam determinantium negativorum irregularium ad frequentiam regularium continuo magis, dett. crescentibus, ad rationem constantem appropinquare valde probabile est, cuius determinatio geometrarum sagacitate magnopere digna foret. — Pro determinantibus positivis non-quadratis irregulares multo rariores sunt; tales, quorum exp. irr. par sit, infinite multi certo dantur (\textit{e.~g.} \(3026\) pro quo est \(2\)); nullum quoque dubium videtur, quin tales exstent, quorum exp. irr. sit impar, etsi fateri oporteat, nullum se hactenus nobis obtulisse.

IX. De adornatione maxime commoda systematis classium, in genere principali pro determinante irregulari contentarum, hic agere propter brevitatem non licet; observamus tantummodo, quum unica basis hic non sufficiat, duas
\SourceLeaf{380}
vel adeo plures adhuc classes hic esse accipiendas, e quarum multiplicatione et compositione omnes producantur. Hinc \textit{indices duplices aut multiplices} emergent, qui eundem fere usum praestabunt ac simplices pro regularibus. Sed hanc rem alio tempore fusius tractabimus.

X. Denique observamus, quum omnes proprietates in hoc art. et praec. consideratae imprimis a numero \(n\) pendeant, qui simile quid est ac \(p-1\) in Sect. III, hunc numerum summa attentione dignum esse; quamobrem quam maxime optandum esset, ut inter ipsum atque determinantem, ad quem pertinet, nexus generalis detegatur. De qua re gravissima eo minus desperandum censemus, quoniam iam successit, valorem mediocrem producti ex \(n\) in multitudinem generum (quae a priori assignari potest) saltem pro determinantibus negativis formulae analyticae subiicere (art. \(302\)).

\Needspace{7\baselineskip}\Article{307}
Disquisitiones artt. praecc. solas classes generis principales complectuntur, adeoque sufficiunt tum pro det. poss., ubi unicum omnino genus datur, tum pro negativis, ubi unicum genus positivum adest, si ad genus negativum respicere nolumus. Superest, ut de reliquis quoque generibus (pr. primitivis) quaedam adiiciamus.

I. Quando in genere \(G^{\prime}\) a principali \(G\) (eiusdem det.) diverso ulla classis anceps datur, totidem in ipso aderunt ac in \(G\). Sint in \(G\) classes ancipites \(L\), \(M,N\) etc. (inter quas etiam erit classis principalis \(K\)), in \(G^{\prime}\) vero hae \(L^{\prime},M^{\prime},N^{\prime}\) etc., designeturque illarum complexus per \(A\), complexus harum per \(A^{\prime}\). Quum manifesto omnes classes \(L+L^{\prime},\ M+L^{\prime},\ N+L^{\prime}\) etc. ancipites diversaeque sint, et ad \(G^{\prime}\) pertineant, adeoque sub \(A^{\prime}\) contentae esse debeant: multitudo classium in \(A^{\prime}\) certo nequit esse minor quam in \(A\); similiter quum classes \(L^{\prime}+L^{\prime}\), \(M^{\prime}+L^{\prime},\ N^{\prime}+L^{\prime}\) etc. diversae ancipitesque sint et ad \(G\) pertineant, adeoque sub \(A\) contineantur, multitudo classium in \(A\) nequit esse minor quam in \(A^{\prime}\); quare multitudines classium in \(A\) et \(A^{\prime}\) necessario aequales erunt.

II. Quum multitudo omnium classium ancipitum multitudini generum aequalis sit (artt. \(261,287\) III): manifestum est, si in \(G\) una tantum classis anceps
\SourceLeaf{381}
detur, in \textit{quovis} genere unam classem ancipitem contentam esse debere; si in \(G\) duae ancipites exstent, in semissi omnium generum binas dari, in reliquis nullas: denique si in \(G\) plures ancipites contineantur, puta \(a\)\HistoricalNote{\ensuremath{\ast})}{Hoc pro solis determinantibus irregularibus evenire potest, eritque \(a\) semper potestas binarii.}, partem \(a^{\mathrm{tam}}\) omnium generum \(a\) classes ancipites continere, reliqua nullas.

III. Sint, pro eo casu, ubi \(G\) duas classes ancipites continet, \(G,G^{\prime},G^{\prime\prime}\) etc. ea genera, quae binas, atque \(H,H^{\prime},H^{\prime\prime}\) etc. ea quae nullas continent, designeturque complexus illorum per \(\mathfrak G\), complexus horum per \(\mathfrak H\). Quum e compositione duarum classium ancipitum semper proveniat classis anceps (art. \(249\)), nullo negotio perspicietur, e compositione duorum generum ex \(\mathfrak G\) semper prodire genus ex \(\mathfrak G\). Hinc porro sequitur, e compositione generis ex \(\mathfrak G\) cum genere ex \(\mathfrak H\) prodire genus ex \(\mathfrak H\); si enim \textit{e.~g.} \(G^{\prime}+H\) non ad \(\mathfrak H\) sed ad \(\mathfrak G\) pertineret. etiam \(G^{\prime}+H+G^{\prime}\) ad \(\mathfrak G\) referendum esset. \textit{Q. E. A.}, quoniam \(G^{\prime}+G^{\prime}=G\) adeoque \(G^{\prime}+H+G^{\prime}=H\). Denique facillime intelligitur, genera \(G+H\), \(G^{\prime}+H,\ G^{\prime\prime}+H\) etc., una cum his \(H+H,\ H^{\prime}+H,\ H^{\prime\prime}+H\) etc. omnia diversa fore adeoque cum \(\mathfrak G\) et \(\mathfrak H\) simul sumtis identica; sed, per ea quae modo demonstrata sunt, genera \(G+H,\ G^{\prime}+H,\ G^{\prime\prime}+H\) etc. omnia pertinent ad \(\mathfrak H\) adeoque hunc complexum exhauriunt; quare necessario reliqua \(H+H,\ H^{\prime}+H\), \(H^{\prime\prime}+H\) etc. omnia ad \(\mathfrak G\) pertinebunt, \textit{i.~e.} e compositione duorum generum ex \(\mathfrak H\) semper oritur genus ex \(\mathfrak G\).

IV. Si \(E\) est classis generis \(V\), a principali \(G\) diversi, patet, \(2E,4E\), \(6E\) etc. omnes pertinere ad \(G\); has vero \(3E,5E,7E\) etc. ad \(V\). Si itaque periodus classis \(2E\) ex \(m\) terminis constat: manifesto in serie \(E,2E,3E\) etc. classis \(2mE\), nec ulla prior, cum \(K\) identica erit, sive periodus classis \(E\) ex \(2m\) terminis constabit. Hinc multitudo terminorum in periodo classis cuiuscunque, ex alio genere quam principali, erit vel \(2n\) vel pars aliquota ipsius \(2n\), designante \(n\) multitudinem classium in singulis generibus.

V. Sit \(C\) classis data generis principalis \(G\); \(E\) classis generis \(V\), e cuius duplicatione \(C\) oriatur (qualis semper dabitur, art. \(286\)), atque omnes classes ancipites (pr. prim. eiusdem det.) \(K,K^{\prime},K^{\prime\prime}\) etc., eruntque \textit{omnes} classes, e quarum
\SourceLeaf{382}
duplicatione \(C\) oritur, hae: \(E\ (=E+K),\ E+K^{\prime},\ E+K^{\prime\prime}\) etc., quarum complexus exprimatur per \(\mathfrak Q\); multitudo harum classium aequalis erit multitudini classium ancipitum sive multitudini generum. Manifestum est, e classibus in \(\mathfrak Q\) tot ad genus \(V\) pertinere, quot ancipites dentur in \(G\); designando itaque harum multitudinem per \(a\), patet, in quovis genere vel \(a\) classes ex \(\mathfrak Q\) dari vel nullas. Hinc facile colligitur, quando sit \(a=1\), in quovis genere contineri unam classem ex \(\mathfrak Q\); quando \(a=2\), semissem omnium generum binas classes ex \(\mathfrak Q\) continere, reliqua nullas, et quidem semissem priorem vel totam cum \(\mathfrak G\) coincidere (in eadem significatione ut supra III), posteriorem cum \(\mathfrak H\), vel hanc cum \(\mathfrak G\), illam cum \(\mathfrak H\). — Quando \(a\) adhuc maior est, semper pars \(a^{\mathrm{ta}}\) omnium generum classes \(\mathfrak Q\) includent (singula \(a\) classes).

VI. Supponamus iam, \(C\) esse talem classem, cuius periodus ex \(n\) terminis constet, perspicieturque facile, in eo casu, ubi \(a=2\) adeoque \(n\) par, nullam ex \(\mathfrak Q\) ad \(G\) pertinere posse (tunc enim talis classis in periodo classis \(C\) contenta foret; si itaque esset \(=rC\), sive \(2rC=C\), foret \(2r\equiv1\; (\mathrm{mod}.\ n)\). \textit{Q. E. A.}); quamobrem quum \(G\) ad \(\mathfrak G\) pertineat, necessario omnes classes \(\mathfrak Q\) inter genera \(\mathfrak H\) distributae erunt. Hinc colligitur, quoniam (pro det. reg.) in \(G\) omnino dantur \(\varphi n\) classes periodos \(n\) terminorum habentes, pro eo casu ubi \(a=2\) inveniri in quovis genere \(\mathfrak H\) omnino \(2\varphi n\) classes, quarum periodi \(2n\) terminos, adeoque tum genus suum tum principale, complectantur; quando vero \(a=1\), in quovis genere a principali diverso \(\varphi n\) huiusmodi classes dabuntur.

VII. His observationibus methodum sequentem superstruimus, systema \textit{omnium} classium pr. prim. pro quolibet determinante regulari dato (irregulares enim omnino seponimus) quam aptissime construendi. Eligatur ad lubitum classis \(E\), cuius periodus \(2n\) terminos, adeoque tum genus suum quod sit \(V\) tum principale \(G\) complectatur; classes horum duorum generum ita disponantur, ut in illa periodo progrediuntur. Hoc modo res iam absoluta erit, quando plura genera quam haec duo omnino non adsunt, sive reliqua adiicere non necesse videtur (\textit{e. g.} pro tali det. neg., ubi duo tantum genera positiva dantur). Quando vero quatuor aut plura genera construenda sunt, reliqua hoc modo tractentur. Sit \(V^{\prime}\) aliquod e reliquis atque \(V+V^{\prime}=V^{\prime\prime}\), dabunturque in \(V^{\prime}\) et \(V^{\prime\prime}\) duae classes ancipites (puta vel in utroque una, vel in altero duae, in altero nulla); ex his eli\SourceLeaf{383}%
gatur una \(A\) ad lubitum, patetque facile, si \(A\) cum singulis classibus in \(G\) et \(V\) componatur, prodire \(2n\) classes diversas ad \(V^{\prime}\) et \(V^{\prime\prime}\) pertinentes, adeoque haec genera omnino exhaurientes; ita haec quoque genera ordinari poterunt. — Si praeter haec quatuor genera alia adhuc supersunt, sit \(V^{\prime\prime\prime}\) unum e reliquis, atque \(V^{\prime\prime\prime\prime},V^{\prime\prime\prime\prime\prime},V^{\prime\prime\prime\prime\prime\prime}\) genera ea, quae prodeunt e compositione generis \(V^{\prime\prime\prime}\) cum \(V,V^{\prime}\) et \(V^{\prime\prime}\). Haec quatuor genera \(V^{\prime\prime\prime}\ldots V^{\prime\prime\prime\prime\prime\prime}\) quatuor classes ancipites continebunt, patetque, si ex his una \(A^{\prime}\) eligatur atque cum singulis classibus in \(G,V,V^{\prime},V^{\prime\prime}\) componatur, omnes classes in \(V^{\prime\prime\prime}\ldots V^{\prime\prime\prime\prime\prime\prime}\) prodire. — Si adhuc plura genera supersunt, simili modo continuetur, donec omnia exhausta sint. Patet, si multitudo omnium generum construendorum sit \(2^\mu\), omnino opus fore \(\mu-1\) classibus ancipitibus, et quamvis classem horum generum produci posse vel e multiplicatione classis \(E\), vel e compositione classis, e tali multiplicatione ortae, cum una pluribusve ancipitibus. Ecce duo exempla, per quae haec praecepta illustrantur; plura de usu talis constructionis vel de artificiis, per quae labor sublevari potest, hic adiicere non licet.

\Needspace{12\baselineskip}\begin{center}I. Determinans \(-161\).\par\smallskip Quatuor genera positiva; in singulis quaternae classes.\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(G\)\par\smallskip
{\small \(1,4;\ R7;\ R23\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((1,0,161)=K\)\\\((9,1,18)=2E\)\\\((2,1,81)=4E\)\\\((9,-1,18)=6E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V\)\par\smallskip
{\small \(3,4;\ N7;\ R23\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((3,1,54)=E\)\\\((6,-1,27)=3E\)\\\((6,1,27)=5E\)\\\((3,-1,54)=7E\)
\end{tabular}
\end{minipage}
\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime}\)\par\smallskip
{\small \(3,4;\ R7;\ N23\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((7,0,23)=A\)\\\((11,-2,15)=A+2E\)\\\((14,7,15)=A+4E\)\\\((11,2,15)=A+6E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime}\)\par\smallskip
{\small \(1,4;\ N7;\ N23\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((10,3,17)=A+E\)\\\((5,2,33)=A+3E\)\\\((5,-2,33)=A+5E\)\\\((10,-3,17)=A+7E\)
\end{tabular}
\end{minipage}
\end{center}
\SourceLeaf{384}
\Needspace{12\baselineskip}\begin{center}II. Determinans \(-546\).\par\smallskip Octo genera positiva; in singulis ternae classes.\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(G\)\par\smallskip
{\small \(1\text{ et }3, 8; R3; R7; R13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((1,0,546)=K\)\\\((22,-2,25)=2E\)\\\((22,2,25)=4E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V\)\par\smallskip
{\small \(5\text{ et }7, 8; N3; N7; N13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((5,2,110)=E\)\\\((21,0,26)=3E\)\\\((5,-2,110)=5E\)
\end{tabular}
\end{minipage}
\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime}\)\par\smallskip
{\small \(1\text{ et }3, 8; N3; R7; N13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((2,0,273)=A\)\\\((11,-2,50)=A+2E\)\\\((11,2,50)=A+4E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime}\)\par\smallskip
{\small \(5\text{ et }7, 8; R3; N7; R13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((10,2,55)=A+E\)\\\((13,0,42)=A+3E\)\\\((10,-2,55)=A+5E\)
\end{tabular}
\end{minipage}
\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime\prime}\)\par\smallskip
{\small \(1\text{ et }3, 8; N3; N7; R13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((3,0,182)=A^{\prime}\)\\\((17,7,35)=A^{\prime}+2E\)\\\((17,-7,35)=A^{\prime}+4E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime\prime\prime}\)\par\smallskip
{\small \(5\text{ et }7, 8; R3; R7; N13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((15,-3,37)=A^{\prime}+E\)\\\((7,0,78)=A^{\prime}+3E\)\\\((15,3,37)=A^{\prime}+5E\)
\end{tabular}
\end{minipage}
\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime\prime\prime\prime}\)\par\smallskip
{\small \(1\text{ et }3, 8; R3; N7; N13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((6,0,91)=A+A^{\prime}\)\\\((19,9,33)=A+A^{\prime}+2E\)\\\((19,-9,33)=A+A^{\prime}+4E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime\prime\prime\prime\prime}\)\par\smallskip
{\small \(5\text{ et }7, 8; N3; R7; R13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((23,11,29)=A+A^{\prime}+E\)\\\((14,0,39)=A+A^{\prime}+3E\)\\\((23,-11,29)=A+A^{\prime}+5E\)
\end{tabular}
\end{minipage}
\end{center}\BookRule{0.2\linewidth}
\clearpage\SourceLeaf{385}
\pdfbookmark[0]{Sectio sexta}{orig-section-six}\hypertarget{orig-section-six}{}\zlabel{orig-section-six}
\begin{center}\Large SECTIO SEXTA.\par\medskip\normalsize VARIAE DISQUISITIONUM PRAECEDENTIUM APPLICATIONES.\end{center}\BookRule{0.16\linewidth}

\Needspace{7\baselineskip}
\Article{308}
Quam fertilis sit arithmetica sublimior veritatibus, quae in aliis quoque matheseos partibus usum praestent, pluribus iam passim locis addigitavimus; quasdam vero applicationes, quae expositionem ampliorem merentur, seorsim tractare non inutile duximus, non tam ut hoc argumentum, quo plura volumina facile impleri possent, exhauriatur, quam potius ut per aliqua specimina illustretur. In hacce quidem Sectione primo de resolutione fractionum in simpliciores agemus; dein de conversione fractionum communium in decimales; tum methodum novam exclusionis explicabimus, solutioni aequationum indeterminatarum secundi gradus inservientem; tandem methodos novas expeditas trademus, numeros primos a compositis dignoscendi, horumque factores explorandi. In Sectione sequente autem theoriam generalem generis peculiaris functionum, per totam analysin latissime patentis, quatenus cum arithmetica sublimiori arctissime connexa est, stabiliemus, imprimisque theoriam sectionis circuli, cuius prima tantum elementa hactenus innotuerunt, novis incrementis amplificare studebimus.

\Needspace{9\baselineskip}\begin{center}\textit{Resolutio fractionum in simpliciores.}\end{center}

\Needspace{7\baselineskip}
\Article{309}
\textsc{Problema.} \textit{Fractionem \(\frac mn\), cuius denominator \(n\) est productum e duobus numeris inter se primis \(a,b\), in duas alias discerpere, quarum denominatores sint \(a,b\).}

\SourceLeaf{386}
\textit{Sol.} Sint fractiones quaesitae \(\frac xa,\frac yb\), fierique debebit \(bx+ay=m\); hinc \(x\) erit radix congruentiae \(bx\equiv m\; (\mathrm{mod}.\ a)\), quae per Sect. II erui poterit, \(y\) vero fiet \(=\frac{m-bx}{a}\).

Ceterum constat, congruentiam \(bx\equiv m\) radices infinite multas, sed secundum \(a\) congruas, habere, unica vero tantum positiva minorque quam \(a\) dabitur; fieri autem potest etiam, ut \(y\) evadat negativus. Vix necesse erit monere, \(y\) etiam per congruentiam \(ay\equiv m\; (\mathrm{mod}.\ b)\), atque \(x\) per aequationem \(x=\frac{m-ay}{b}\) inveniri posse. — \textit{E. g.} proposita fractione \(\frac{58}{77}\), erit \(4\) valor expr. \(\frac{58}{11}\; (\mathrm{mod}.\ 7)\), unde \(\frac{58}{77}\) resolvitur in \(\frac47+\frac2{11}\).

\Needspace{7\baselineskip}
\Article{310}
Si fractio \(\frac mn\) proponitur, cuius denominator \(n\) est productum e factoribus quotcunque inter se primis \(a,b,c,d\) etc.: per art. praec. primo in duas resolvi potest, quarum denominatores sint \(a\) et \(bcd\) etc.; secunda iterum in duas denominatorum \(b\) et \(cd\) etc.; posterior rursus in duas et sic porro, unde tandem fractio proposita sub hanc formam redigetur \[\frac mn=\frac\alpha a+\frac\beta b+\frac\gamma c+\frac\delta d+\text{etc.}\]
Numeratores \(\alpha,\beta,\gamma,\delta\) etc. manifesto positivos ac denominatoribus suis minores accipere licebit, praeter ultimum, qui reliquis determinatis non amplius est arbitrarius, atque etiam negativus aut denominatore maior fieri potest (siquidem non supponimus \(m<n\)). Tum plerumque e re erit, ipsum sub formam \(\frac\varepsilon e\mp k\) redigere, ita ut \(\varepsilon\) sit positivus ac minor quam \(e\), \(k\) vero integer. Denique patet, \(a,b,c\) etc. ita accipi posse, ut sint vel numeri primi vel numerorum primorum potestates.

\textit{Ex.} Fractio \(\frac{391}{924}\), cuius denominator \(=4.3.7.11\) hoc modo resolvitur in \(\frac14+\frac{40}{231}\); \(\frac{40}{231}\) in \(\frac23-\frac{38}{77}\); \(-\frac{38}{77}\) in \(\frac17-\frac7{11}\); unde, scribendo \(\frac4{11}-1\) pro \(-\frac7{11}\) fit \(\frac{391}{924}=\frac14+\frac23+\frac17+\frac4{11}-1\).

\Needspace{7\baselineskip}
\Article{311}
Fractio \(\frac mn\) \textit{unico tantum modo} sub formam \(\frac\alpha a+\frac\beta b+\text{etc.}\mp k\) reduci potest, ita ut \(\alpha,\beta\) etc. sint positivi ac minores quam \(a,b\) etc.: scilicet supponendo \[\frac mn=\frac\alpha a+\frac\beta b+\frac\gamma c+\text{etc.}\mp k=\frac{\alpha^{\prime}}a+\frac{\beta^{\prime}}b+\frac{\gamma^{\prime}}c+\text{etc.}\mp k^{\prime}\]
\SourceLeaf{387}
atque etiam \(\alpha^{\prime},\beta^{\prime}\) etc. positivos ac minores quam \(a,b\) etc., necessario erit \(\alpha=\alpha^{\prime},\ \beta=\beta^{\prime},\ \gamma=\gamma^{\prime}\) etc., \(k=k^{\prime}\). Multiplicando enim per \(n=abc\) etc., patet fieri \(m\equiv\alpha bcd\text{ etc.}\equiv\alpha^{\prime}bcd\text{ etc.}\; (\mathrm{mod}.\ a)\), unde, quoniam \(bcd\) etc. ad \(a\) primus est, necessario \(\alpha\equiv\alpha^{\prime}\) adeoque \(\alpha=\alpha^{\prime}\), et perinde \(\beta=\beta^{\prime}\) etc., unde etiam sponte \(k=k^{\prime}\). Iam quum prorsus arbitrarium sit, cuiusnam denominatoris numerator primus supputetur, manifestum est, \textit{omnes} numeratores ita investigari posse ut \(\alpha\) in art. praec., puta \(\beta\) per congruentiam \(\beta acd\text{ etc.}\equiv m\; (\mathrm{mod}.\ b)\), \(\gamma\) per hanc \(\gamma abd\text{ etc.}\equiv m\; (\mathrm{mod}.\ c)\) etc.; summa omnium fractionum sic inventarum vel propositae \(\frac mn\) aequalis erit, vel differentia numerus integer \(=k\), qua via simul confirmationem calculi nanciscimur. Ita in ex. art. praec. valores expr. \(\frac{391}{231}\; (\mathrm{mod}.\ 4)\), \(\frac{391}{308}\; (\mathrm{mod}.\ 3)\), \(\frac{391}{132}\; (\mathrm{mod}.\ 7)\), \(\frac{391}{84}\; (\mathrm{mod}.\ 11)\) statim suppeditant numeratores \(1,2,1,4\) denominatoribus \(4,3,7,11\) respondentes, summaque harum fractionum propositam unitate superare invenitur.

\Needspace{9\baselineskip}\begin{center}\textit{Conversio fractionum communium in decimales.}\end{center}

\Needspace{7\baselineskip}
\Article{312}
\textsc{Definitio.} Si fractio communis in decimalem convertitur, seriem figurarum decimalium \HistoricalNote{*)}{Brevitatis caussa disquisitionem sequentem ad systema vulgare decadicum restringimus, quum facile ad quodvis aliud extendi possit.} (excluso si quis adest numero integro), sive finita sit, sive in infinitum excurrat, fractionis \textit{mantissam} vocamus, expressionem, alias tantummodo apud logarithmos usitatam, in significatione latiori accipientes. Ita \textit{e. g.} fractionis \(\frac18\) mantissa est \(125\), mantissa fractionis \(\frac{35}{16}\) \(1875\), fractionis \(\frac2{37}\) mantissa \(054054\ldots\) in inf.

Ex hac definitione statim patet, fractiones eiusdem denominatoris \(\frac ln,\frac mn\) easdem vel diversas mantissas habere, prout numeratores \(l,m\) secundum \(n\) congrui sint vel incongrui. Mantissa finita non mutatur, si ad dextram cifrae quotcunque apponantur. Mantissa fractionis \(\frac{10m}{n}\) obtinetur, rescindendo a mantissa fractionis \(\frac mn\) figuram primam et generaliter mantissa fractionis \(\frac{10^\nu m}{n}\) invenitur rescindendo \(\nu\) figuras primas mantissae ipsius \(\frac mn\). Mantissa fractionis \(\frac1n\) statim figura significativa (\textit{i. e.} a cifra diversa) incipit, si \(n\) non \(>10\); si vero \(n>10\) ac nulli potestati ipsius \(10\) aequalis, multitudoque figurarum e quibus constat est \(k\), primae \(k-1\) figurae mantissae ipsius \(\frac1n\) erunt cifrae atque demum sequens \(k^{\mathrm{ta}}\) erit significativa. Hinc facile deducitur, si \(\frac ln,\frac mn\) mantissas diversas habeant (\textit{i. e.}
\SourceLeaf{388}
si \(l,m\) sec. \(n\) incongrui), has certo in primis \(k\) figuris convenire non posse, sed saltem in \(k^{\mathrm{ta}}\) discrepare debere.

\Needspace{7\baselineskip}
\Article{313}
\textsc{Problema.} \textit{Dato denominatore fractionis \(\frac mn\) atque primis \(k\) figuris ex ipsius mantissa, invenire numeratorem \(m\), quem ipso \(n\) minorem supponimus.}

\textit{Sol.} Considerentur illae \(k\) figurae tamquam numerus integer, qui per \(n\) multiplicetur, productumque per \(.10^k\) dividatur (sive \(k\) ultimae figurae resecentur). Si quotiens est integer (sive figurae resectae cifrae), ipse manifesto erit numerator quaesitus atque mantissa data completa; sin minus, numerator quaesitus erit integer proxime maior, sive ille quotiens unitate auctus, postquam figurae decimales sequentes reiectae sunt. Ratio huius regulae tam facile ex iis, quae ad finem art. praec. observavimus, cognoscitur, ut explicatione uberiori opus non sit.

\textit{Ex.} Si constat, duas figuras primas mantissae fractionis, cuius denominator \(23\), esse \(69\), habemus productum \(23.69=1587\), a quo duas ultimas figuras abiiciendo, unitatemque addendo, numerator quaesitus prodit \(=16\).

\Needspace{7\baselineskip}
\Article{314}
Inchoamus a consideratione talium fractionum, quarum denominatores sunt numeri primi vel numerorum primorum potestates, posteaque reliquas ad has reducere ostendemus. Et primo statim observamus, mantissam fractionis \(\frac a{p^\mu}\) (cuius numeratorem \(a\) per numerum primum \(p\) non divisibilem esse semper supponimus) finitam esse, atque ex \(\mu\) figuris constare, si \(p=2\) aut \(=5\); in casu priori haec mantissa, tamquam numerus integer considerata, erit \(=5^\mu a\), in posteriori \(=2^\mu a\). Haec tam obvia sunt, ut expositione non egeant.

Si vero \(p\) est alius numerus primus, \(10^r a\) per \(p^\mu\) numquam divisibilis erit, quantumvis magnus accipiatur \(r\), unde sponte sequitur, mantissam fractionis \(F=\frac a{p^\mu}\) necessario in infinitum progredi. Supponamus, \(10^e\) esse potestatem infimam numeri \(10\), quae unitati secundum modulum \(p^\mu\) congrua sit (Conf. Sectio III, ubi ostendimus. \(e\) vel numero \((p-1)p^{\mu-1}\) aequalem vel ipsius partem aliquotam esse), perspicieturque facile, etiam \(10^e a\) fore numerum, in serie \(10a,100a\) \(1000a\) etc. primum, qui ipsi \(a\) secundum eundem modulum sit congruus. Iam quum per art. \(312\) mantissae fractionum \(\frac{10a}{p^\mu},\frac{100a}{p^\mu}\ldots\frac{10^e a}{p^\mu}\) oriantur, demendo man\SourceLeaf{389}%
tissae fractionis \(F\) figuram primam, duas \(\ldots e\) figuras primas resp., manifestum est, in hac mantissa post primas \(e\) figuras, neque prius, easdem iterum repeti. Has primas \(e\) figuras, e quibus infinities repetitis mantissa formata est, \textit{periodum} huius mantissae sive fractionis \(F\) vocare possumus, patetque, magnitudinem periodi, \textit{i. e.} multitudinem figurarum, e quibus constat, quae est \(=e\), a numeratore \(a\) omnino independentem esse, et per solum denominatorem determinari. Ita \textit{e. g.} periodus fractionis \(\frac1{11}\) est \(09\), fractionis \(\frac37\) periodus \(428571\)\HistoricalNote{*)}{Cel. Robertson periodi initium et finem duobus punctis figurae primae et ultimae suprascriptis indicat (\textit{Theory of circulating fractions, Philos. Trans.} \(1769\) \textit{p.} \(207\)), quod hic non necessarium putamus.}.

\Needspace{7\baselineskip}
\Article{315}
Simulac igitur fractionis alicuius periodus habetur, mantissa ad figuras quotcunque produci poterit. Porro patet, si fuerit \(b\equiv10^\lambda a\; (\mathrm{mod}.\ p^\mu)\), periodum fractionis \(\frac b{p^\mu}\) oriri, si primae \(\lambda\) figurae periodi fractionis \(F\) (supponendo \(\lambda<e\) quod licet) reliquis \(e-\lambda\) postscribantur, adeoque cum periodo fractionis \(F\) simul periodos omnium fractionum haberi, quarum numeratores ipsis \(10a,100a,1000a\) etc. secundum denominatorem \(p^\mu\) sint congrui. Ita \textit{e. g.} quum \(6\equiv3.10^2\; (\mathrm{mod}.\ 7)\), periodus fractionis \(\frac67\) statim e periodo fractionis \(\frac37\) fit \(857142\).

Quoties itaque pro modulo \(p^\mu\) numerus \(10\) est radix primitiva (artt. \(57,89\)), e periodo fractionis \(\frac1{p^\mu}\) protinus deduci poterit periodus cuiusvis alius fractionis \(\frac m{p^\mu}\) (cuius numerator \(m\) per \(p\) non divisibilis), tot figuras ab illa a laeva resecando et ad dextram restituendo, quot unitates habet index ipsius \(m\), numero \(10\) pro basi accepto. Hinc perspicuum est, quamobrem in hocce casu numerus \(10\) in tabula I semper pro basi acceptus sit (v. art. \(72\)).

Quando vero \(10\) non est radix primitiva, e periodo fractionis \(\frac1{p^\mu}\) earum tantummodo fractionum periodi exscindi possunt, quarum numeratores alicui potestati ipsius \(10\) secundum \(p^\mu\) sunt congrui. Sit \(10^e\) potestas infima ipsius \(10\) unitati secundum \(p^\mu\) congrua, \((p-1)p^{\mu-1}=ef\), atque talis radix primitiva \(r\) pro basi accepta, ut index numeri \(10\) fiat \(f\) (art. \(71\)). In hoc itaque systemate numeratores fractionum, quarum periodi e periodo fractionis \(\frac1{p^\mu}\) exscindi possunt, habebunt indices \(f,2f,3f\ldots ef-f\); simili modo e periodo fractionis \(\frac r{p^\mu}\) deduci possunt periodi fractionum, quarum numeratores \(10r,100r,1000r\) etc. indicibus \(f+1,2f+1,3f+1\) etc. respondentes; e periodo fractionis cum numeratore \(rr\) (cuius index \(2\)) deducentur periodi fractionum cum numeratoribus \SourceLeaf{390}\HistoricalHead{385}{R}{CONVERSIO FRACTIONUM COMMUNIUM IN DECIMALES.}\noindent quo%
rum indices \(f+2,2f+2,3f+2\) etc.; generaliterque e periodo fractionis cum numeratore \(r^i\) derivari poterunt periodi fractionum cum numeratoribus, quorum indices \(f+i,2f+i,3f+i\) etc. Hinc facile colligitur, si tantummodo periodi fractionum cum numeratoribus \(1,r,rr,r^3\GaussFourDots r^{f-1}\) habeantur, omnes reliquas inde per solam transpositionem deduci posse adiumento regulae sequentis: Sit index numeratoris \(m\) fractionis propositae \(\frac m{p^\mu}\), in systemate ubi \(r\) pro basi acceptus est, \(=i\) (quem supponimus minorem quam \((p-1)p^{\mu-1}\)); fiat (dividendo per \(f\)) \(i=\alpha f+\varbeta\), ita ut \(\alpha,\varbeta\) sint integri positivi (sive etiam \(0\)) atque \(\varbeta<f\); quo facto orietur periodus fractionis \(\frac m{p^\mu}\) e periodo fractionis, cuius numerator \(r^{\varbeta}\) (adeoque \(1\), quando \(\varbeta=0\)), collocando huius \(\alpha\) primas figuras post reliquas (adeoque hanc ipsam periodum retinendo, quando \(\alpha=0\)). Haec sufficienter declarabunt, cur in condenda tabula I normam in art. \(72\) explicatam sequuti simus.

\Needspace{7\baselineskip}
\Article{316}
Secundum haec principia pro omnibus denominatoribus formae \(p^\mu\) infra \(1000\) tabulam periodorum necessariarum construximus, quam integram sive etiam ulterius continuatam occasione data publici iuris faciemus. Hoc loco tabula III usque ad \(100\) tantum producta tamquam specimen sufficiat, cui explicatione vix opus erit. Pro iis denominatoribus, ubi \(10\) est radix primitiva, periodos fractionum cum numeratore \(1\) exhibet (puta pro \(7,17,19,23\SourceUncertain{,}{.}29,47,59,61,97\)); pro reliquis, \(f\) periodos numeratoribus \(1,r,rr,\ldots r^{f-1}\) respondentes, quae per numeros adscriptos \((0),(1),(2)\) etc. sunt distinctae; pro basi \(r\) semper eadem radix primitiva adoptata est ut in tabula I. Hinc igitur periodus fractionis cuiusvis, cuius denominator in hac tabula continetur, adiumento praeceptorum art. praec. erui poterit, postquam numeratoris index per tabulam I est computatus. Ceterum pro denominatoribus tam parvis negotium aeque facile absque tabula I absolvere poterimus, si per divisionem vulgarem tot figuras initiales mantissae quaesitae computamus, quot per art. \(313\) necessariae sunt, ut ab omnibus aliis eiusdem denominatoris distingui possit (pro tabula III non plures quam \(2\)), omnesque periodos denominatori dato respondentes perlustramus, usquedum ad illas figuras initiales perveniamus, quae periodi initium haud dubie indicabunt; monere tamen oportet, illas figuras etiam separatas esse posse, ita ut prima (vel plures) finem alicuius periodi constituant, reliqua vel reliquae eiusdem initium.

\textit{Ex.} Quaeritur periodus fractionis \(\frac{12}{19}\). Hic pro modulo \(19\) per tab. I\HistoricalFoot{}{49}
\SourceLeaf{391}
habetur \(\operatorname{ind.}12=2\operatorname{ind.}2+\operatorname{ind.}3=39\equiv3\; (\mathrm{mod}.\ 18)\) (art. \(57\)); quare quum pro hoc casu unica tantum periodus numeratori \(1\) respondens habeatur, huius tres primas figuras ad finem translocare oportet, unde fit periodus quaesita \(631578947368421052\). — Aeque facile periodi initium e duabus primis figuris \(63\) inventum fuisset.

Si periodus fractionis \(\frac{45}{53}\) desideratur, fit pro modulo \(53\), \(\operatorname{ind.}45=2\operatorname{ind.}3 +\operatorname{ind.}5=49\); multitudo periodorum hic est \(4=f\), atque \(49=12f+1\), quare a periodo cum \((1)\) signata \(12\) primae figurae postponendae erunt ultimae. periodusque quaesita fit \(8490566037735\). Figurae initiales \(84\) in hoc casu separatae sunt in tabula.

Observabimus adhuc, adiumento tabulae III etiam numerum inveniri posse, qui pro modulo dato (in ipsa sub denominatoris titulo contento) indici dato respondeat, ut in art. \(59\) polliciti sumus. Patet enim per praecc., inveniri posse periodum fractionis, cuius numeratori (licet incognitus sit) index datus respondeat; sufficit autem, tot figuras initiales huius periodi excerpere, quot figuras habet denominator; ex illis per art. \(313\) eruetur numerator sive numerus quaesitus indici dato respondens.

\Needspace{7\baselineskip}
\Article{317}
Per praecedentia mantissa fractionis cuiuscunque, cuius denominator est numerus primus aut numeri primi potestas intra limites tabulae, ad figuras quotcunque sine computo erui potest; sed adiumento disquisitionum in initio huius Sectionis tabulae ambitus multo latius patet, omnesque fractiones, quarum denominatores sunt producta e numeris primis aut primorum potestatibus intra ipsius limitem, complectitur. Quum enim talis fractio in alias decomponi possit, quarum denominatores sint hi factores, atque has in fractiones decimales ad figuras quotcunque convertere liceat, restat tantummodo, ut hae in summam uniantur. Ceterum vix opus erit monere, summae sic prodeuntis figuram ultimam iusto minorem evadere posse; manifesto autem defectus ad tot unitates adscendere nequit, quot fractiones particulares adduntur, unde hae ad aliquot figuras ulterius computare conveniet, quam fractio proposita iusta desideratur. Exempli causa considerabimus fractionem \(\frac{6099380351}{1271808720}=F\)\HistoricalNote{*)}{Haec fractio est una ex iis, quae ad radicem quadratam ex \(23\) quam proxime appropinquant, et quidem excessus est minor quam septem unitates in loco figurae decimalis vigesimae.}, cuius denominator est productum e nume\SourceLeaf{392}%
ris \(16,\allowbreak 9,\allowbreak 5,\allowbreak 49,\allowbreak 13,\allowbreak 47,\allowbreak 59\). Per praecepta supra data invenitur \(F=1+\frac{11}{16}+\frac49+\frac45+\frac{22}{49}+\frac5{13}+\frac7{47}+\frac{52}{59}\), quae fractiones particulares, ita ut sequitur, in decimales convertuntur:
\[\renewcommand{\arraystretch}{1.25}\begin{array}{r@{\;}c@{\;}l@{\quad}l@{\quad}l}
1&{}={}&1&&\\
\frac{11}{16}&{}={}&0,6875&&\\
\frac45&{}={}&0,8&&\\
\frac49&{}={}&0,4444444444&4444444444&44\\
\frac{22}{49}&{}={}&0,4489795918&3673469387&75\\
\frac5{13}&{}={}&0,3846153846&1538461538&46\\
\frac7{47}&{}={}&0,1489361702&1276595744&68\\
\frac{52}{59}&{}={}&0,8813559322&0338983050&84\\\hline
F&{}={}&4,7958315233&1271954166&17
\end{array}\]
Defectus huius summae a iusto certo minor est quinque unitatibus in figura ultima vigesima secunda, quare viginti primae inde mutari nequeunt. Calculum ad plures figuras producendo, pro duabus figuris ultimis \(17\) prodit \(1893936\ldots\) — Ceterum vel nobis non monentibus quisque videbit, hanc methodum, fractiones communes in decimales convertendi, ei potissimum casui accommodatam esse, ubi multae figurae decimales desiderentur; quando enim paucae sufficiunt, divisio vulgaris sive logarithmi aeque expedite plerumque adhiberi poterunt.

\Needspace{6\baselineskip}
\Article{318}
Quum itaque resolutio talium fractionum. quarum denominatores e pluribus numeris primis diversis compositi sunt, ad eum casum iam reducta sit, ubi denominator est primus aut primi potestas: de illarum mantissis pauca tantum adiiciemus. Si denominator factorem \(2\) et \(5\) non continet, mantissa etiam hic e periodis constabit, quoniam pro hoc quoque casu in serie \(10,\allowbreak 100,\allowbreak 1000\) ad terminum, unitati secundum denominatorem congruum, tandem pervenitur, simulque huius termini exponens, qui per art. \(92\) facile determinari poterit, periodi magnitudinem a numeratore independentem, indicabit, siquidem hic ad denominatorem primus fuerit. — Si vero denominator est formae \(2^\alpha5^\beta N\), designante \(N\) numerum ad \(10\) primum, \(\alpha\) et \(\beta\) numeros, quorum unus saltem non est \(0\), fractionis mantissa post primas \(\alpha\) vel \(\beta\) figuras (prout \(\alpha\) vel \(\beta\) maior) e periodis constare incipiet, cum periodis fractionum cum denominatore \(N\) respectu longitudinis convenienti\SourceLeaf{393}%
bus; hoc facillime inde derivatur, quod illa fractio in duas alias cum denominatoribus \(2^\alpha5^\beta\) et \(N\) resolubilis est, quarum prior post primas \(\alpha\) vel \(\beta\) figuras abrumpetur. — Ceterum de hoc argumento multas alias observationes adiicere possemus, praesertim circa artificia, talem tabulam ut III quam citissime construendi, quas brevitatis caussa eo lubentius hoc loco supprimimus, quum plura huc pertinentia tum a cel. Robertson l. c., tum a cel. Bernoulli (\textit{Nouv. Mém. de l'Ac. de Berlin} \(1771\ p.\ 273\)) iam sint tradita.

\Needspace{9\baselineskip}\begin{center}\textit{Solutio congruentiae \(xx\equiv A\) per methodum exclusionis.}\end{center}

\Needspace{6\baselineskip}
\Article{319}
Congruentiae \(xx\equiv A\; (\mathrm{mod}.\ m)\), quae convenit cum aequatione indeterminata \(xx=A+my\), \textit{possibilitatem} in Sect. IV (art. \(146\)) ita tractavimus, ut nihil amplius desiderari posse videatur; respectu investigationis incognitae ipsius autem, iam supra (art. \(152\)) observavimus, methodos indirectas directis longe esse praeferendas. Si \(m\) est numerus primus (ad quem casum reliqui facile reducuntur), tabulam indicum I (cum III secundum obs. art. \(316\) combinatam) ad hunc finem adhibere possemus, ut in art. \(60\) generalius ostendimus: haec vero methodus intra tabulae limites restricta foret. Propter has rationes methodum sequentem generalem ac expeditam arithmeticae amatoribus haud ingratam fore speramus.

Ante omnia observamus, sufficere, si ii tantummodo valores ipsius \(x\) habeantur, qui sint positivi atque non maiores quam \(\frac12m\), quum quivis alius horum alicui vel ipsi vel negative sumto secundum modulum \(m\) congruus sit; pro tali vero valore ipsius \(x\) valor ipsius \(y\) necessario inter limites \(-\frac Am\) et \(\frac14m-\frac Am\) contentus erit. Methodus itaque, quae statim se offert, in eo consisteret, ut pro singulis valoribus ipsius \(y\) intra hos limites contentis, quorum complexum exprimemus per \(\Omega\), valor ipsius \(A+my\), quem per \(V\) denotabimus, computetur, iique soli retineantur, pro quibus \(V\) fit quadratum. Quando \(m\) est numerus parvus (\textit{e. g.} infra \(40\)), hoc tentamen tam breve est, ut contractione vix opus sit; quando autem \(m\) est magnus, labor per \textit{methodum exclusionis} sequentem, quantum lubet, abbreviari poterit.

\Needspace{6\baselineskip}
\Article{320}
Sit \(E\) numerus arbitrarius integer ad \(m\) primus ac maior quam \(2\); omnia eius non-residua quadratica diversa (\textit{i. e.} secundum \(E\) incongrua) haec \(a,\allowbreak b,\allowbreak c\) etc.;
\SourceLeaf{394}
denique radices congruentiarum
\[A+my\equiv a,\quad A+my\equiv b,\quad A+my\equiv c\quad\text{etc. sec. mod. }E\]
hae \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc., quas omnes positivas ac minores quam \(E\) accipere licebit. Si itaque ipsi \(y\) valor alicui ex his numeris \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. secundum \(E\) congruus tribuitur, valor ipsius \(V=A+my\) inde oriundus alicui ex his \(a,\allowbreak b,\allowbreak c\) etc. congruus et proin non-residuum ipsius \(E\) erit, neque adeo quadratum esse poterit. Hinc patet, ex \(\Omega\) omnes statim numeros tamquam inutiles excludi posse, qui sub formis \(Et+\alpha,\allowbreak Et+\beta,\allowbreak Et+\gamma\) etc. contenti sint, sufficietque, tentamen de reliquis, quorum complexus sit \(\Omega^{\prime}\), instituisse. In illa operatione numero \(E\) nomen \textit{excludentis} tribui potest.

Accipiendo autem pro excludente numerum idoneum alium \(E^{\prime}\), prorsus simili modo invenientur tot numeri \(\alpha^{\prime},\allowbreak \beta^{\prime},\allowbreak \gamma^{\prime}\) etc., quot non-residua diversa quadratica habet, quibus \(y\) secundum modulum \(E^{\prime}\) congruus esse nequit. Quare denuo ex \(\Omega^{\prime}\) eiicere licebit omnes numeros sub formis \(E^{\prime}t+\alpha^{\prime},\allowbreak E^{\prime}t+\beta^{\prime},\allowbreak E^{\prime}t+\gamma^{\prime}\) etc. contentos. Hoc modo continuari poterit, alios aliosque semper excludentes adhibendo, donec multitudo numerorum ex \(\Omega\) tantum deminuta fuerit, ut non difficilius videatur, omnes superstites tentamini revera subiicere, quam exclusiones novas instituere.

\textit{Ex.} Proposita aequatione \(xx=22+97y\), limites valorum ipsius \(y\) erunt \(-\frac{22}{97}\) et \(24\frac14-\frac{22}{97}\), unde (quoniam inutilitas valoris \(0\) per se est obvia) \(\Omega\) comprehendet numeros \(1,\allowbreak 2,\allowbreak 3\ldots24\). Pro \(E=3\) habetur unicum non-residuum \(a=2\); unde fit \(\alpha=1\); excludendi sunt itaque ex \(\Omega\) omnes numeri formae \(3t+1\); multitudo remanentium \(\Omega^{\prime}\) erit \(16\). Simili modo pro \(E=4\) habetur \(a=2,\allowbreak b=3\), unde \(\alpha=0,\allowbreak \beta=1\); quare reiici debent numeri formae \(4t\) et \(4t+1\) restantque hi octo \(2,\allowbreak 3,\allowbreak 6,\allowbreak 11,\allowbreak 14,\allowbreak 15,\allowbreak 18,\allowbreak 23\). Perinde pro \(E=5\) reiiciendi inveniuntur numeri formarum \(5t\) et \(5t+3\); remanentque hi \(2,\allowbreak 6,\allowbreak 11,\allowbreak 14\). Excludens \(6\) removeret numeros formarum \(6t+1\) et \(6t+4\), hi vero (qui cum numeris formae \(3t+1\) conveniunt) iam absunt. Excludens \(7\) eiicit numeros formarum \(7t+2,\allowbreak 7t+3,\allowbreak 7t+5\), ac relinquit hos \(6,\allowbreak 11,\allowbreak 14\). Hi pro \(y\) substituti producunt resp. \(V=604,\allowbreak 1089,\allowbreak 1380\), e quibus valor secundus solus est quadratus, unde \(x=\mp33\).
\SourceLeaf{395}

\Needspace{6\baselineskip}
\Article{321}
Quum operatio cum excludente \(E\) instituta e valoribus ipsius \(V\), valoribus ipsius \(y\) in \(\Omega\) respondentibus, omnes eos releget, qui sunt non-residua quadratica ipsius \(E\), residua vero eiusdem numeri non attingat; facile intelligitur, usum excludentium \(E\) et \(2E\) nihil differre, si \(E\) sit impar, quum in hoc casu \(E\) et \(2E\) eadem residua et non-residua habeant. Hinc patet, si successive numeri \(3,\allowbreak 4,\allowbreak 5\) etc. tamquam excludentes adhibeantur, numeros impariter pares \(6,\allowbreak 10,\allowbreak 14\) etc. tamquam superfluos praetereundos esse. Porro perspicuum est, operationem duplicem, cum excludentibus \(E,\allowbreak E^{\prime}\) institutam, omnes eos valores ipsius \(V\) removere, qui vel utriusque \(E,\allowbreak E^{\prime}\) vel unius non-residua sint, eosque qui sint utriusque residua, remanere. Iam quum in eo casu, ubi \(E\) et \(E^{\prime}\) divisorem communem non habent, illi numeri eiecti omnes sint non-residua, atque hi superstites residua producti \(EE^{\prime}\), manifestum est, usum excludentis \(EE^{\prime}\) in hoc casu omnino tantundem efficere, ac usum duorum \(E,\allowbreak E^{\prime}\), adeoque illum, post hunc, superfluum fieri. Quare eos quoque excludentes omnes praeterire licebit, qui in duos factores inter se primos resolvi possunt, sufficietque iis uti, qui sunt vel numeri primi (ipsum \(m\) non metientes) vel primorum potestates. Denique manifestum est, post usum excludentis \(p^\mu\), qui sit potestas numeri primi \(p\), excludentem \(p\) seu \(p^\nu\), quando \(\nu<\mu\), superfluum fieri; quum enim \(p^\mu\) inter valores ipsius \(V\) sola sui residua reliquerit, a potiori non-residua ipsius \(p\) aut potestatis cuiusvis inferioris \(p^\nu\) non amplius aderunt. Si vero \(p\) aut \(p^\nu\) iam ante \(p^\mu\) adhibitus est, hic manifesto tales tantum valores ipsius \(V\) eiicere potest, qui simul sunt residua ipsius \(p\) (aut \(p^\nu\)) atque nonresidua ipsius \(p^\mu\); quare huiusmodi tantum non-residua ipsius \(p^\mu\) pro \(a,\allowbreak b,\allowbreak c\) etc. accipere sufficiet.

\Needspace{6\baselineskip}
\Article{322}
Computus numerorum \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. cuivis excludenti dato \(E\) respondentium multum contrahitur per observationes sequentes. Sint \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) etc. radices congruentiarum \(my\equiv a,\allowbreak my\equiv b,\allowbreak my\equiv c\) etc. \((\mathrm{mod.}\ E)\) atque \(k\) radix huius \(my\equiv-A\), patebitque fieri \(\alpha\equiv\mathfrak A+k,\allowbreak \beta\equiv\mathfrak B+k,\allowbreak \gamma\equiv\mathfrak C+k\) etc. Iam si ipsos \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) etc. revera per solutionem illarum congruentiarum eruere oporteret, haec via ipsos \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. inveniendi nihilo utique brevior foret, quam ea quam supra ostendimus: sed illud neutiquam est necessarium. Si enim, primo, \(E\) est numerus primus, atque \(m\) residuum qu. ipsius \(E\), patet per art. \(98\), ipsos \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) etc.
\SourceLeaf{396}
qui sunt valores expr. \(\frac am,\allowbreak \frac bm,\allowbreak \frac cm\) etc. \((\mathrm{mod.}\ E)\), fieri non-residua diversa ipsius \(E\), adeoque cum ipsis \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. omnino convenire, abstrahendo ab ipsorum ordine, cuius nihil hic refert; si vero in eadem suppositione \(m\) est non-residuum ipsius \(E\), numeri \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) etc. cum omnibus residuis quadraticis, abiecto \(0\), convenient. Si \(E\) est quadratum numeri primi (imparis), \(=pp\), atque \(p\) iam tamquam excludens applicatus, sufficit per art. praec., pro \(a,\allowbreak b,\allowbreak c\) etc. ea non-residua ipsius \(pp\) assumere quae sunt residua ipsius \(p\), \textit{i. e.} numeros \(p,\allowbreak 2p,\allowbreak 3p\ldots pp-p\) (scilicet omnes numeros infra \(pp\) praeter \(0\), qui per \(p\) sunt divisibiles); hinc vero facile perspicitur, pro \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) etc. omnino eosdem numeros provenire debere, aliter tantum dispositos. Similiter si post applicationem excludentium \(p\) et \(pp\) ponitur \(E=p^3\), sufficiet pro \(a,\allowbreak b,\allowbreak c\) etc. accipere producta singulorum non-residuorum ipsius \(p\) in \(pp\), unde pro \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) etc. provenient vel iidem numeri, vel producta ipsius \(pp\) in singula residua ipsius \(p\) praeter \(0\), prout \(m\) est residuum vel non-residuum ipsius \(p\). Generaliter accipiendo pro \(E\) potestatem quamcunque numeri primi puta \(p^\mu\), omnibus inferioribus iam applicatis, pro \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) etc. prodibunt producta ipsius \(p^{\mu-1}\) vel in omnes numeros ipso \(p\) minores, \(0\) semper excepto, quando \(\mu\) par, vel in omnia non-residua ipsius \(p\) minora quam \(p\), quando \(\mu\) impar atque \(mRp\), vel in omnia residua, quando \(mNp\). — Si \(E=4\), adeoque \(a=2,\allowbreak b=3\), pro \(\mathfrak A,\allowbreak \mathfrak B\) habemus vel \(2\) et \(3\) vel \(2\) et \(1\), prout \(m\equiv1\) aut \(\equiv3\; (\mathrm{mod}.\ 4)\). Si post usum excl. \(4\) statuitur \(E=8\), habemus \(\alpha=5\), unde \(\mathfrak A\) fit \(5,\allowbreak 7,\allowbreak 1,\allowbreak 3\), prout \(m\equiv1,\allowbreak 3,\allowbreak 5,\allowbreak 7\; (\mathrm{mod}.\ 8)\). Generaliter autem si \(E\) est potestas altior quaecunque binarii puta \(2^\mu\), inferioribus iam applicatis, poni debet \(a=2^{\mu-1},\allowbreak b=3.2^{\mu-2}\), quando \(\mu\) est par, unde fit \(\mathfrak A=2^{\mu-1},\allowbreak \mathfrak B=3.2^{\mu-2}\) vel \(=2^{\mu-2}\) prout \(m\equiv1\) vel \(\equiv3\), quando vero \(\mu\) est impar, ponendum est \(a=5.2^{\mu-3}\), unde \(\mathfrak A\) aequalis fit producto numeri \(2^{\mu-3}\) in \(5,\allowbreak 7,\allowbreak 1\), vel \(3\), prout \(m\equiv1,\allowbreak 3,\allowbreak 5\) vel \(7\; (\mathrm{mod}.\ 8)\).

Ceterum periti facile comminiscentur apparatum, per quem valores inutiles ipsius \(y\) \textit{mechanice} ex \(\Omega\) eiici possint, postquam pro tot excludentibus quot necessarii videntur numeri \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. sunt computati; sed de hac re sicut de aliis artificiis laborem contrahendi hic agere non licet.

\Needspace{9\baselineskip}\begin{center}\textit{Solutio aequationis indeterminatae \(mxx+nyy=A\) per exclusiones.}\end{center}

\Needspace{6\baselineskip}
\Article{323}
Omnes repraesentationes numeri dati \(A\) per formam binariam \(mxx+nyy\),
\SourceLeaf{397}
sive solutiones aequationis indeterminatae \(mxx+nyy=A\), in Sectione V methodo generali invenire docuimus, cuius brevitas quoque nihil desiderandum relinquere videtur, si omnes valores expr. \(\surd{-mn}\) secundum modulum \(A\) ipsum, et per suos factores quadratos divisum, iam habentur: hic autem pro eo casu, ubi \(mn\) est positivus, solutionem explicabimus, directa multo expeditiorem, si ad hanc illos valores antea computare oportet. Supponemus autem, numeros \(m\), \(n\) et \(A\) esse positivos atque inter se primos, quum casus reliqui ad hunc facile possint reduci. Manifesto quoque sufficit, valores positivos ipsorum \(x,\allowbreak y\) eruere, quum reliqui inde per solam signorum mutationem deducantur.

Perspicuum est, \(x\) ita comparatum esse debere, ut \(\frac{A-mxx}{n}\), pro quo scribemus \(V\), positivus, integer, et quadratus evadat. Conditio prima requirit, ut \(x\) non sit maior quam \(\surd{\frac Am}\); secunda iam per se locum habet, quando \(n=1\), alioquin requirit, ut valor expr. \(\frac Am\; (\mathrm{mod}.\ n)\) sit residuum quadraticum ipsius \(n\), designandoque omnes valores diversos expr. \(\surd{\frac Am}\; (\mathrm{mod}.\ n)\) per \(\pm r,\allowbreak \pm r^{\prime}\) etc., \(x\) sub aliqua formarum \(nt+r,\allowbreak nt-r,\allowbreak nt+r^{\prime}\) etc. contentus esse debebit. Simplicissimum itaque foret, omnes numeros harum formarum infra limitem \(\surd{\frac Am}\), quorum complexum per \(\Omega\) exprimemus, pro \(x\) substituere, eosque solos retinere, pro quibus \(V\) fit quadratum. Hoc tentamen, quantum lubeat, contrahere, in art. sq. docebimus.

\Needspace{6\baselineskip}
\Article{324}
Methodus exclusionum, per quam hoc efficiemus, perinde ac in disqu. praec. in eo consistit, ut plures numeros, etiam hic \textit{excludentes} vocandos, ad lubitum accipiamus, pro quibusnam valoribus ipsius \(x\) valor ipsius \(V\) fiat non-residuum qu. horum excludentium, investigemus, talesque \(x\) ex \(\Omega\) eiiciamus. Per ratiocinia iis quae in art. \(321\) exposuimus omnino analoga apparet, tales tantum excludentes adhibendos esse, qui sint numeri primi aut numerorum primorum potestates; et pro excludente posterioris generis ea tantum ipsius non-residua a valoribus ipsius \(V\) arcenda, quae sint residua omnium potestatum inferiorum eiusdem numeri primi, siquidem exclusio cum his iam est instituta.

Si itaque excludens \(E=p^\mu\) (includendo etiam eum casum ubi \(\mu=1\)), ubi \(p\) est numerus primus ipsum \(m\) non metiens, supponamusque\HistoricalNote{*)}{Brevitatis caussa duos casus, in quibus \(n\) per \(p\) est divisibilis ac non divisibilis, simul complectimur; in posteriori \(\nu=0\) ponere oportet.} \(p^\nu\) esse sum\SourceLeaf{398}%
mam potestatem eiusdem numeri primi per quam \(n\) sit divisibilis. Sint \(a,\allowbreak b,\allowbreak c\) etc. non-residua quadratica ipsius \(E\) (omnia, quando \(\mu=1\); necessaria sive ea quae sunt residua potestatum inferiorum, quando \(\mu>1\)). Computentur radices congruentiarum \(mz\equiv A-na,\allowbreak mz\equiv A-nb,\allowbreak mz\equiv A-nc\) etc. \((\mathrm{mod.}\ Ep^\nu=p^{\mu+\nu})\), quae sint \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc., patetque facile, si pro quo valore ipsius \(x\) fiat \(xx\equiv\alpha\) \((\mathrm{mod.}\ Ep^\nu)\), valorem respondentem ipsius \(V\) fieri \(\equiv a\; (\mathrm{mod}.\ E)\) sive non-residuum ipsius \(E\), similiterque de numeris reliquis \(\beta,\allowbreak \gamma\) etc.; aeque facile vice versa perspicitur, si quis valor ipsius \(x\) producat \(V\equiv a\; (\mathrm{mod}.\ E)\), pro eodem fieri \(xx\equiv\alpha\; (\mathrm{mod}.\ Ep^\nu)\), adeoque omnes valores ipsius \(x\), pro quibus \(xx\) nulli numerorum \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. sec. mod. \(Ep^\nu\) congruus sit, tales valores ipsius \(V\) producere, qui nulli numerorum \(a,\allowbreak b,\allowbreak c\) etc. sec. mod. \(E\) sint congrui. Eligantur iam e numeris \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. omnia residua quadratica ipsius \(Ep^\nu\), quae sint \(g,\allowbreak g^{\prime},\allowbreak g^{\prime\prime}\) etc., computentur valores expressionum \(\surd g,\allowbreak \surd{g^{\prime}}.\surd{g^{\prime\prime}}\) etc. \((\mathrm{mod.}\ Ep^\nu)\), ponamusque hinc prodire \(\pm h,\allowbreak \pm h^{\prime},\allowbreak \pm h^{\prime\prime}\) etc. His ita factis manifestum est, omnes numeros formarum \(Ep^\nu t\pm h,\allowbreak Ep^\nu t\pm h^{\prime},\allowbreak Ep^\nu t\pm h^{\prime\prime}\) etc. ex \(\Omega\) tuto eiici posse, nullique valori ipsius \(x\) in \(\Omega\) post hanc exclusionem remanenti valorem ipsius \(V\) sub formis \(Eu+a,\allowbreak Eu+b,\allowbreak Eu+c\) etc. contentum respondere posse. Ceterum manifestum est, tales valores ipsius \(V\) iam per se e nullo valore ipsius \(x\) prodire posse, quando inter numeros \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. nulla residua qu. ipsius \(Ep^\nu\) inveniantur, adeoque in hoc casu numerum \(E\) tamquam excludentem applicari non posse. — Huiusmodi excludentes, quot placet, adhiberi, atque sic numeri in \(\Omega\) ad lubitum diminui possunt.

Videamus iam, annon etiam numeros primos ipsum \(m\) metientes, taliumve numerorum potestates tamquam excludentes adhibere liceat. Sit \(B\) valor expr. \(\frac An\; (\mathrm{mod}.\ m)\), patetque, \(V\) semper ipsi \(B\) secundum mod. \(m\) congruum fieri, quicunque valor pro \(x\) accipiatur, adeoque ad possibilitatem aequ. prop. necessario requiri, ut \(B\) sit residuum quadraticum ipsius \(m\). Designante itaque \(p\) divisorem quemcunque primum imparem ipsius \(m\), qui per hyp. ipsos \(n\) et \(A\), adeoque etiam ipsum \(B\) non metietur, pro valore quocunque ipsius \(x\) erit \(V\) residuum ipsius \(p\) adeoque etiam cuiuscunque potestatis ipsius \(p\); quamobrem \(p\) ipsiusque potestates nequeunt excludentium loco haberi. Prorsus simili ratione, quando \(m\) per \(8\) est divisibilis, ad aequ. prop. possibilitatem necessario requiritur, ut sit \(B\equiv1\; (\mathrm{mod}.\ 8)\), unde etiam \(V\) pro valore quocunque ipsius \(x\) fiet \(\equiv1\) \((\mathrm{mod.}\ 8)\), et proin binarii potestates ad exclusionem non idoneae. — Quando au\SourceLeaf{399}%
tem \(m\) per \(4\) neque vero per \(8\) est divisibilis, ex simili ratione esse debebit \(B\equiv1\) \((\mathrm{mod.}\ 4)\), adeoque valor expr. \(\frac An\; (\mathrm{mod}.\ 8)\) vel \(1\) vel \(5\), designetur per \(C\). Nullo negotio perspicietur, pro valore pari ipsius \(x\) hic fieri \(V\equiv C\); pro impari, \(V\equiv C+4\; (\mathrm{mod}.\ 8)\); unde patet, valores pares reiiciendos esse, quando \(C=5\); impares, quando \(C=1\). — Denique quando \(m\) per \(2\), neque vero per \(4\) est divisibilis, sit ut ante \(C\) valor expr. \(\frac An\; (\mathrm{mod}.\ 8)\), qui erit \(1,\allowbreak 3,\allowbreak 5\) vel \(7\); atque \(D\) valor huius \(\frac{\frac12m}{n}\; (\mathrm{mod}.\ 4)\), qui erit \(1\) vel \(3\). Iam quum valor ipsius \(V\) manifesto semper fiat \(\equiv C-2Dxx\; (\mathrm{mod}.\ 8)\), adeoque pro \(x\) pari \(\equiv C\), pro impari \(\equiv C-2D\), facile hinc colligitur. reiiciendos. esse omnes valores impares ipsius \(x\), quando \(C=1\); omnes pares, quando \(C=3\) et \(D=1\), aut \(C=7\) et \(D=3\), atque valores remanentes omnes producere \(V\equiv1\; (\mathrm{mod}.\ 8)\) sive residuum cuiusvis potestatis binarii; in casibus reliquis autem puta quando \(C=5\), aut \(C=3\) et \(D=3\), aut \(C=7\) et \(D=1\), fiet \(V\equiv3,\allowbreak 5\) vel \(7\; (\mathrm{mod}.\ 8)\), sive \(x\) accipiatur par sive impar, unde liquet, in his casibus aequationem prop. solutionem omnino non admittere.

Ceterum quum prorsus simili modo, ut hic valorem ipsius \(x\) per exclusiones invenire docuimus, etiam, mutatis mutandis, valorem ipsius \(y\) elicere possimus, methodum exclusionis ad problematis propositi solutionem duobus semper modis applicare licebit (nisi \(m=n=1\), ubi coincidunt), e quibus is plerumque est praeferendus, pro quo \(\Omega\) terminorum multitudinem minorem continet, quod facile a priori aestimari poterit. — Denique vix necesse erit observare, si post aliquot exclusiones \textit{omnes} numeri ex \(\Omega\) abierint, hoc ut certum indicium impossibilitatis aequationis propositae esse considerandum.

\Needspace{6\baselineskip}
\Article{325}
\textit{Ex.} Proposita sit aequatio \(3xx+455yy=10857362\), quam duplici modo solvemus, \textit{primo} investigando valores ipsius \(x\), dein valores ipsius \(y\). Limes illorum in hoc casu est \(\surd{3619120\frac23}\), qui cadit inter \(1902\) et \(1903\); valor expr. \(\frac A3\; (\mathrm{mod}.\ 455)\) est \(354\) atque valores expr. \(\surd{354}\; (\mathrm{mod}.\ 455)\) hi \(\pm82,\allowbreak \pm152\), \(\pm173,\allowbreak \pm212\). Hinc \(\Omega\) constat e \(33\) numeris sequentibus: \(82,\allowbreak 152,\allowbreak 173,\allowbreak 212,\allowbreak \) \(243,\allowbreak 282,\allowbreak 303,\allowbreak 373,\allowbreak 537,\allowbreak 607,\allowbreak 628,\allowbreak 667,\allowbreak 698,\allowbreak 737,\allowbreak 758,\allowbreak 828,\allowbreak 992,\allowbreak 1062,\allowbreak 1083,\allowbreak \) \(1122,\allowbreak 1153,\allowbreak 1192,\allowbreak 1213,\allowbreak 1283,\allowbreak 1447,\allowbreak 1517,\allowbreak 1538,\allowbreak 1577,\allowbreak 1608,\allowbreak 1647,\allowbreak 1668,\allowbreak 1738,\allowbreak \) \(1902\). Numerus \(3\) in hoc casu ad exclusionem adhiberi nequit, quia ipsum \(m\) metitur. Pro excludente \(4\) habemus \(a=2,\allowbreak b=3\), unde \(\alpha=0,\allowbreak \beta=3\);
\SourceLeaf{400}
\(g=0\), atque valores expr. \(\surd{g}\ (\mathrm{mod.}\ 4)\) hos \(0\) et \(2\); hinc sequitur, omnes numeros formarum \(4t\) et \(4t+2\), \textit{i. e.} omnes pares ex \(\Omega\) eiiciendos esse; designentur (sedecim) reliqui per \(\Omega^{\prime}\). Pro \(E=5\), qui etiam ipsum \(n\) metitur, habemus radices congruentiarum \(mz\equiv A-2n\) et \(mz\equiv A-3n\ (\mathrm{mod.}\ 25)\) has \(9\) et \(24\), quae ambae sunt residua ipsius \(25\), valoresque expressionum \(\surd9\) et \(\surd{24}\ (\mathrm{mod.}\ 25)\) fiunt \(\pm3,\allowbreak \ \pm7\); eiectis ex \(\Omega^{\prime}\) omnibus numeris formarum \(25t\pm3,\allowbreak \ 25t\pm7\) restant hi decem \((\Omega^{\prime\prime})\): \(173,\allowbreak 373,\allowbreak 537,\allowbreak 667,\allowbreak 737,\allowbreak 1083,\allowbreak 1213,\allowbreak 1283,\allowbreak 1517,\allowbreak 1577\). Pro \(E=7\), habemus congruentiarum \(mz\equiv A-3n,\allowbreak \ mz\equiv A-5n,\allowbreak \ mz\equiv A-6n\) \((\mathrm{mod.}\ 49)\) radices \(32,\allowbreak 39,\allowbreak 18\), quae omnes sunt residua ipsius \(49\), atque valores expr. \(\surd{32},\allowbreak \surd{39},\allowbreak \surd{18}\ (\mathrm{mod.}\ 49)\) hos \(\pm9,\allowbreak \pm23,\allowbreak \pm19\); eiectis ex \(\Omega^{\prime\prime}\) numeris formarum \(49t\pm9,\allowbreak \ 49t\pm19,\allowbreak \ 49t\pm23\) remanent hi quinque \((\Omega^{\prime\prime\prime})\): \(537,\allowbreak 737\), \(1083,\allowbreak 1213,\allowbreak 1517\). Pro \(E=8\) habemus \(a=5\), unde \(\alpha=5\), qui est nonresiduum ipsius \(8\); quare excludens \(8\) non potest adhiberi. Numerus \(9\) ex eadem ratione praetereundus est ut \(3\). Pro \(E=11\) numeri \(a,\allowbreak b\) etc. fiunt \(2,\allowbreak 6\), \(7,\allowbreak 8,\allowbreak 10\); \(\nu=0\); unde numeri \(\alpha,\allowbreak \beta\) etc. \(=8,\allowbreak 10,\allowbreak 5,\allowbreak 0,\allowbreak 1\), e quibus tres sunt residua ipsius \(11\) puta \(0,\allowbreak 1,\allowbreak 5\); hinc deducitur, ex \(\Omega^{\prime\prime\prime}\) reiiciendos esse numeros formarum \(11t,\allowbreak \ 11t\pm1,\allowbreak \ 11t\pm4\), quo facto remanent \(537,\allowbreak 1083,\allowbreak 1213\). Quos tentando prodeunt pro \(V\) resp. valores \(21961,\allowbreak 16129,\allowbreak 14161\), e quibus secundus ac tertius soli sunt quadrata. Quare aequ. prop. duas solutiones per valores positivos ipsorum \(x,\allowbreak y\) admittit, \(x=1083,\allowbreak y=127\), et \(x=1213,\allowbreak y=119\).

\textit{Secundo.} Si alteram eiusdem aequationis incognitam per exclusiones indagare placet, ponatur haec sub formam \(455xx+3yy=10857362\), commutando \(x\) cum \(y\), ut omnia signa artt. \(323,\allowbreak 324\) retinere liceat. Limes valorum ipsius \(x\) hic cadit inter \(154\) et \(155\); valor expr. \(\frac Am\ (\mathrm{mod.}\ n)\) est \(1\); valores huius \(\surd1\ (\mathrm{mod.}\ 3)\) sunt \(+1\) et \(-1\). Quare \(\Omega\) continet omnes numeros formarum \(3t+1\) et \(3t-1\), \textit{i. e.} omnes per \(3\) non divisibiles usque ad \(154\) incl., quorum multitudo est \(103\); applicando autem praecepta supra data invenitur, pro excl. \(3;\allowbreak \ 4;\allowbreak \ 9;\allowbreak \ 11;\allowbreak \) \(17;\allowbreak \ 19;\allowbreak \ 23\) reiiciendos esse numeros formarum \(9t\pm4;\allowbreak \ 4t,\allowbreak \ 4t\pm2\) sive omnes pares; \(27t\pm1,\allowbreak \ 27t\pm10;\allowbreak \ 11t,\allowbreak \ 11t\pm1,\allowbreak \ 11t\pm3;\allowbreak \ 17t\pm3,\allowbreak \ 17t\pm4,\allowbreak \ 17t\pm5\), \(17t\pm7;\allowbreak \ 19t\pm2,\allowbreak \ 19t\pm3,\allowbreak \ 19t\pm8,\allowbreak \ 19t\pm9;\allowbreak \ 23t,\allowbreak \ 23t\pm1,\allowbreak \ 23t\pm5,\allowbreak \ 23t\pm7\), \(23t\pm9,\allowbreak \ 23t\pm10\). His deletis superstites inveniuntur \(119,\allowbreak 127\), qui duo soli ipsi \(V\) valorem quadratum conciliant, easdemque solutiones suggerunt, ad quas supra pervenimus.
\SourceLeaf{401}

\Needspace{6\baselineskip}
\Article{326}
Methodus praecedens iam per se tam expedita est, ut vix quidquam optandum relinquat; attamen per multifaria artificia magnopere adhuc contrahi potest, e quibus hic pauca tantum attingere licet. Restringemus itaque disquisitionem ad eum casum, ubi excludens est numerus primus impar ipsum \(A\) non metiens, sive talis primi potestas, praesertim quoniam casus reliqui vel ad hunc reduci vel methodo analoga tractari possunt. Supponendo \textit{primo}, excludentem \(E=p\) esse numerum primum ipsos \(m,\allowbreak n\) non metientem, atque valores expr. \(\frac Am,\allowbreak -\frac{na}m,\allowbreak -\frac{nb}m\), \(-\frac{nc}m\) etc. \((\mathrm{mod.}\ p)\) resp. \(k,\allowbreak \mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) etc.: numeri \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. invenientur per congruentias \(\alpha\equiv k+\mathfrak A,\allowbreak \ \beta\equiv k+\mathfrak B,\allowbreak \ \gamma\equiv k+\mathfrak C\) etc. \((\mathrm{mod.}\ p)\). Numeri \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) etc. autem per artificium ei prorsus simile, quo in art. \(322\) usi sumus, sine congruentiarum computatione erui possunt, et vel cum omnibus non-residuis, vel cum omnibus residuis ipsius \(p\) (praeter \(0\)) convenient, prout valor expr. \(-\frac mn\ (\mathrm{mod.}\ p)\), sive (quod hic eodem redit) numerus \(-mn\) est residuum vel non-residuum ipsius \(p\). Ita in \textit{ex.} II art. praec. pro \(E=17\) fit \(k=7\); \(-mn=-1365\equiv12\) est non-residuum ipsius \(17\); hinc numeri \(\mathfrak A,\allowbreak \mathfrak B\) etc. erunt \(1,\allowbreak 2,\allowbreak 4,\allowbreak 8,\allowbreak 9,\allowbreak 13,\allowbreak 15,\allowbreak 16\) adeoque numeri \(\alpha,\allowbreak \beta\) etc. \(8,\allowbreak 9,\allowbreak 11,\allowbreak 15,\allowbreak 16,\allowbreak 3,\allowbreak 5,\allowbreak 6\); ex his residua sunt \(8,\allowbreak 9,\allowbreak 15,\allowbreak 16\), unde \(\pm h,\allowbreak h^{\prime}\) etc. fiunt \(\pm5,\allowbreak 3,\allowbreak 7,\allowbreak 4\). — Quibus saepius occasio est huiusmodi problemata solvendi, commoditati suae eximie consulent, si pro pluribus numeris primis \(p\), valores ipsorum \(h,\allowbreak h^{\prime}\) etc. singulis valoribus ipsorum \(k\ (1,\allowbreak 2,\allowbreak 3\ldots p-1)\) respondentes, in duplici suppositione (puta ubi \(-mn\) est residuum et ubi nonresiduum ipsius \(p\)) computent. Ceterum observamus adhuc, multitudinem numerorum \(h,\allowbreak -h,\allowbreak h^{\prime}\) etc. semper esse \(\frac12(p-1)\), quando uterque numerus \(k\) et \(-mn\) sit residuum vel uterque non-residuum ipsius \(p\); \(\frac12(p-3)\), quando prior \(R.\), posterior \(NR.\); \(\frac12(p+1)\), quando prior \(NR.\), posterior \(R.\); sed demonstrationem huius theorematis, ne nimis prolixi fiamus, supprimere debemus.

Quod autem, \textit{secundo}, eos casus attinet, ubi \(E\) est numerus primus ipsum \(n\) metiens, aut potestas numeri primi (imparis) ipsum \(n\) metientis seu non metientis, hi adhuc expeditius tractari possunt. Omnes hos casus simul complectemur, omnibusque art. \(324\) signis retentis ponemus \(n=n^{\prime}p^\nu\), ita ut \(n^{\prime}\) per \(p\) non sit divisibilis. Numeri \(a,\allowbreak b,\allowbreak c\) etc. erunt producta numeri \(p^{\mu-1}\) vel in omnes numeros ipso \(p\) minores (praeter \(0\)), vel in omnia non-residua ipsius \(p\) infra \(p\), prout \(\mu\) est par vel impar: exprimantur indefinite per \(up^{\mu-1}\). Sit \(k\) valor expr. \(\frac Am\ (\mathrm{mod.}\ p^{\mu+\nu})\), eritque per \(p\) non divisibilis, quia eadem proprietas in \(A\) suppo\SourceLeaf{402}%
nitur; porro patet, omnes \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. ipsi \(k\) sec. mod. \(p\) congruos fieri, adeoque \(p^\mu\) nihil ex \(\Omega\) excludere, si \(kNp\); si vero \(kRp\) adeoque etiam \(kRp^{\mu+\nu}\), sit \(r\) valor expr. \(\surd k\ (\mathrm{mod.}\ p^{\mu+\nu})\), qui per \(p\) non erit divisibilis, atque \(e\) valor huius \(-\frac{n^{\prime}}{2mr}\ (\mathrm{mod.}\ p)\), eritque \(\alpha\equiv rr+2era p^\nu\ (\mathrm{mod.}\ p^{\mu+\nu})\), unde facile colligitur, \(\alpha\) esse residuum ipsius \(p^{\mu+\nu}\), atque valores expr. \(\surd\alpha\ (\mathrm{mod.}\ p^{\mu+\nu})\) fieri \(\pm(r+ea p^\nu)\); hinc omnes \(h,\allowbreak h^{\prime},\allowbreak h^{\prime\prime}\) etc. exprimentur per \(r+uep^{\mu+\nu-1}\). Denique nullo negotio hinc concluditur, numeros \(h,\allowbreak h^{\prime},\allowbreak h^{\prime\prime}\) etc. oriri ex additione numeri \(r\) cum productis numeri \(p^{\mu+\nu-1}\) vel in omnes numeros infra \(p\) (praeter \(0\)), puta quando \(\mu\) par; vel in omnia non-residua ipsius \(p\) infra hunc limitem, quando \(\mu\) impar atque \(eRp\) sive, quod hic eodem redit, quando \(-2mrn^{\prime}Rp\); vel in omnia residua (praeter \(0\)), quando \(\mu\) impar atque \(-2mrn^{\prime}Np\).

Ceterum simulac pro singulis excludentibus, quos applicare placet, numeri \(h,\allowbreak h^{\prime}\) etc. sunt eruti, exclusionem ipsam etiam per operationes mechanicas perficere licebit, quales quisque harum rerum peritus facile proprio marte excogitare poterit, si operae pretium esse videbitur.

Tandem observare debemus, quamvis aequationem \(axx+2bxy+cyy=M\), in qua \(bb-ac\) negativus \(=-D\), facile ad eam formam, quam in praecc. consideravimus, reduci posse. Designando enim divisorem communem maximum numerorum \(a,\allowbreak b\) per \(m\), et ponendo \[ a=ma^{\prime}.\quad b=mb^{\prime},\quad \frac Dm=a^{\prime}c-mb^{\prime}b^{\prime}=n,\quad a^{\prime}x+b^{\prime}y=x^{\prime} \] aequ. illa manifesto aequivalet huic \(mx^{\prime}x^{\prime}+nyy=a^{\prime}M\), quae per praecepta supra tradita solvi poterit. Ex huius autem solutionibus eae tantum erunt retinendae, in quibus \(x^{\prime}-b^{\prime}y\) per \(a^{\prime}\) fit divisibilis, sive unde \(x\) valores integros nanciscitur.

\Needspace{9\baselineskip}\begin{center}\textit{Alia methodus congruentiam \(xx\equiv A\) solvendi pro eo casu, ubi \(A\) est negativus.}\end{center}

\Needspace{6\baselineskip}\Article{327}
Quemadmodum solutio directa aequationis \(axx+2bxy+cyy=M\) in Sect. V contenta valores expr. \(\surd{(bb-ac)}\ (\mathrm{mod.}\ M)\) notos supponit: ita vice versa pro eo casu, ubi \(bb-ac\) est negativus, solutio indirecta in praecc. exposita methodum expeditissimam subministrat, illos valores eruendi, quae, praesertim pro valore permagno ipsius \(M\), methodo art. \(322\) sqq. longe est praeferenda. Supponemus autem, \(M\) esse numerum primum, aut saltem ipsius factores, si compo\SourceLeaf{403}%
situs esset, adhuc incognitos; si enim constaret, numerum primum \(p\) ipsum \(M\) metiri, atque esse \(M=p^\mu M^{\prime}\), ita ut \(M^{\prime}\) factorem \(p\) non amplius implicet, longe commodius foret, valores expr. \(\surd{(bb-ac)}\) pro modulis \(p^\mu\) et \(M^{\prime}\) sigillatim explorare (priores ex valoribus secundum modulum \(p\), art. \(101\)), valoresque sec. mod. \(M\) ex horum combinatione deducere (art. \(105\)).

Quaerendi sint itaque omnes valores expr. \(\surd{-D}\ (\mathrm{mod.}\ M)\), ubi \(D\) et \(M\) positivi supponuntur, atque \(M\) sub forma divisorum ipsius \(xx+D\) contentus (art. \(147\) sqq.), alioquin enim a priori constaret, nullos numeros expressioni propositae satisfacere posse. Sint valores quaesiti, e quibus bini semper oppositi erunt, \(\pm r,\allowbreak \pm r^{\prime},\allowbreak \pm r^{\prime\prime}\) etc., atque \(D+rr=Mh,\allowbreak \ D+r^{\prime}r^{\prime}=Mh^{\prime},\allowbreak \ D+r^{\prime\prime}r^{\prime\prime}=Mh^{\prime\prime}\) etc.; porro designentur classes, ad quas formae \((M,\allowbreak r,\allowbreak h),\allowbreak \ (M,\allowbreak -r,\allowbreak h),\allowbreak \ (M,\allowbreak r^{\prime},\allowbreak h^{\prime})\), \((M,\allowbreak -r^{\prime},\allowbreak h^{\prime}),\allowbreak \ (M,\allowbreak r^{\prime\prime},\allowbreak h^{\prime\prime}).\ (M,\allowbreak -r^{\prime\prime},\allowbreak h^{\prime\prime})\) etc. pertinent, resp. per \(\mathfrak C,\allowbreak -\mathfrak C,\allowbreak \mathfrak C^{\prime},\allowbreak -\mathfrak C^{\prime}\). \(\mathfrak C^{\prime\prime},\allowbreak -\mathfrak C^{\prime\prime}\) etc., ipsarumque complexus per \(\mathfrak G\). Hae classes quidem. generaliter loquendo, tamquam incognitae sunt spectandae; attamen perspicuum est, \textit{primo}, omnes esse positivas atque proprie primitivas, \textit{secundo}, omnes ad idem genus pertinere, cuius \textit{character} ex indole numeri \(M\), \textit{i. e.} ex ipsius relationibus ad singulos divisores primos ipsius \(D\) (insuperque ad \(4\) aut \(8\) quando hae sunt necessariae) facile cognosci possit (art. \(230\)). Quum suppositum sit, \(M\) contineri sub forma divisorum ipsius \(xx+D\), a priori certi esse possumus, huic characteri necessario genus pos. pr. pr. formarum determ. \(-D\) respondere, etiamsi forsan expressioni \(\surd{-D}\ (\mathrm{mod.}\ M)\) satisfieri nequeat; quum itaque hoc genus sit notum, omnes classes in ipso contentae erui poterunt, quae sint \(C,\allowbreak C^{\prime},\allowbreak C^{\prime\prime}\) etc., atque ipsarum complexus \(G\).

Patet igitur, singulas classes \(\mathfrak C,\allowbreak -\mathfrak C\) etc. cum aliqua classe in \(G\) identicas esse debere; fieri potest quoque, ut plures classes in \(\mathfrak G\) inter se, adeoque cum eadem in \(G\) identicae sint, et quando \(G\) unicam classem continet, certo omnes in \(\mathfrak G\) cum hac convenient. Quare si e classibus \(C,\allowbreak C^{\prime},\allowbreak C^{\prime\prime}\) etc. formae (simplicissimae) \(f,\allowbreak f^{\prime},\allowbreak f^{\prime\prime}\) etc. eliguntur (una e singulis): e singulis classibus in \(\mathfrak G\) una forma inter has reperietur. Iam si \(axx+2bxy+cyy\) est forma in classe \(\mathfrak C\) contenta, dabuntur duae repraesentationes numeri \(M\) per ipsam ad valorem \(r\) pertinentes, et si una est \(x=m,\allowbreak y=n\), altera erit \(x=-m,\allowbreak y=-n\); unicus casus excipi debet, ubi \(D=1\), in quo quatuor repraesentationes dabuntur (v. art. \(180\)).

Ex his colligitur, si omnes repraesentationes numeri \(M\) per singulas formas \(f,\allowbreak f^{\prime},\allowbreak f^{\prime\prime}\) etc. investigentur (per methodum indirectam in praecc. traditam), atque
\SourceLeaf{404}
hinc valores expr. \(\surd{-D}\ (\mathrm{mod.}\ M)\), ad quos singulae pertinent deducantur (art. 154 sqq.), \textit{omnes} valores huius expressionis inde obtineri, et quidem singulos bis, aut, si \(D=1\), quater. \textit{Q. E. F.} Si quae formae inter \(f,\allowbreak f^{\prime}\) etc. reperiuntur, per quas \(M\) repraesentari nequit, hoc est indicium, ipsas ad nullam classem in \(\mathfrak G\) pertinere, adeoque negligendas esse: si vero \(M\) per nullam illarum formarum repraesentari potest, necessario \(-D\) debebit esse non-residuum quadraticum ipsius \(M\). --- Circa has operationes teneantur adhuc observationes sequentes.

I. Repraesentationes numeri \(M\) per formas \(f,\allowbreak f^{\prime}\) etc., quas hic adhibemus, subintelliguntur esse tales, in quibus indeterminatarum valores inter se primi sunt; si quae aliae se offerunt, in quibus hi valores divisorem communem \(\mu\) habent (quod tunc tantummodo accidere potest, ubi \(\mu\mu\) metitur ipsum \(M\), certoque accidet, quando \(-D\,\mathrm R\,\frac{M}{\mu\mu}\)): hae ad institutum praesens omnino negligi debent, etsi alio respectu utiles esse possint.

II. Ceteris paribus labor manifesto eo facilior erit, quo minor est multitudo classium \(f,\allowbreak f^{\prime},\allowbreak f^{\prime\prime}\) etc., adeoque brevissimus, quando \(D\) est unus e 65 numeris in art. 303 traditis, pro quibus in singulis generibus unica tantum classis datur.

III. Quum binae semper huiusmodi repraesentationes \(x=m,\allowbreak y=n\); \(x=-m,\allowbreak y=-n\) ad eundem valorem pertineant, perspicuum est, sufficere, si eae tantummodo repraesentationes considerentur, in quibus \(y\) positivus. \textit{Tales} itaque repraesentationes diversae semper valoribus diversis expr. \(\surd{-D}\ (\mathrm{mod.}\ M)\) respondent, unde multitudo omnium valorum diversorum multitudini omnium talium repraesentationum prodeuntium aequalis erit (semper excipiendo casum \(D=1\), ubi illa huius semissis erit).

IV. Quoniam, simulac alter duorum valorum oppositorum \(+r,\allowbreak -r\), cognitus est, alter sponte innotescit, operationes adhuc aliquantum abbreviari possunt. Si valor \(r\) obtinetur e repraesentatione numeri \(M\) per formam in classe \(C\) contentam, \textit{i. e.} si \(\mathfrak C=C\); valor oppositus \(-r\) manifesto emerget e repraesentatione per formam, in classe ipsi \(C\) opposita contentam, quae differens erit a classe \(C\), nisi haec est anceps. Hinc sequitur, quando non omnes classes in \(G\) ancipites sint, e reliquis semissem tantum considerare oportere. puta e binis oppositis quibusque unam, alteram negligendo, e qua valores iis, quos prior suppeditavit, oppositos resultare iam absque calculo praevidere licet. Quando autem \(C\) est anceps, ambo valores \(r\) et \(-r\) simul inde emergent; puta, si ex \(C\) forma anceps
\SourceLeaf{405}
\(axx+2bxy+cyy\) electa est, atque valor \(r\) prodiit e repr. \(x=m,\allowbreak y=n\), valor \(-r\) prodibit ex hac \(x=-m-\frac{2bn}{a},\allowbreak \ y=n\).

V. Pro eo casu, ubi \(D=1\), una tantum classis omnino datur, e qua formam \(xx+yy\) electam esse supponere licebit. Quodsi valor \(r\) ex repraesentatione \(x=m,\allowbreak y=n\) provenit, idem ex his prodibit \(x=-m,\allowbreak y=-n;\allowbreak \ x=n,\allowbreak y=-m;\allowbreak \ x=-n,\allowbreak y=m\), oppositusque \(-r\) ex his \(x=m,\allowbreak y=-n;\allowbreak x=-m,\allowbreak y=n;\allowbreak \ x=n,\allowbreak y=m;\allowbreak \ x=-n,\allowbreak y=-m\); quare ex his octo reprr., quae unicam discerptionem constituunt, una sufficit, si modo valori inde resultanti oppositum associeamus.

VI. Valor expr. \(\surd{-D}\ (\mathrm{mod.}\ M)\), ad quem repr. haec \(M=amm+2bmn+cnn\) pertinet, per art. 155 est \(\mu(mb+nc)-\nu(ma+nb)\) sive numerus quicunque huic secundum \(M\) congruus, ipsis \(\mu,\allowbreak \nu\) ita acceptis, ut fiat \(\mu m+\nu n=1\). Designando itaque talem valorem per \(v\), erit \[\begin{aligned}
mv&\equiv\mu m(mb+nc)-\nu(M-mnb-nnc)\\
&\equiv(\mu m+\nu n)(mb+nc)\equiv mb+nc\ (\mathrm{mod.}\ M)
\end{aligned}\] Hinc patet, \(v\) esse valorem expr. \(\frac{mb+nc}{m}\ (\mathrm{mod.}\ M)\); similique modo invenitur, \(v\) esse valorem expr. \(-\frac{ma+nb}{n}\ (\mathrm{mod.}\ M)\). Hae formulae saepenumero ei, ex qua deductae fuerunt praeferendae sunt.

\Needspace{6\baselineskip}\Article{328}
\textit{Exempla.} I. Quaeruntur omnes valores expr. \(\surd{-1365}\ (\mathrm{mod.}\ 5428681=M)\); numerus \(M\) hic est \(\equiv1,\allowbreak 1,\allowbreak 1,\allowbreak 6,\allowbreak 11\ (\mathrm{mod.}\ 4,\allowbreak 3,\allowbreak 5,\allowbreak 7,\allowbreak 13)\) adeoque sub forma divisorum ipsorum \(xx+1,\allowbreak \ xx+3,\allowbreak \ xx-5\), et sub forma non-divisorum ipsorum \(xx+7,\allowbreak \ xx-13\), et proin sub forma divisorum ipsius \(xx+1365\) contentus; characterque generis, in quo classes \(\mathfrak G\) reperientur, erit \(1,\allowbreak 4;\allowbreak \ R3;\allowbreak \ R5;\allowbreak \ N7;\allowbreak \ N13\). In hoc genere unica classis continetur, e qua eligimus formam \(6xx+6xy+229yy\); ut omnes repraesentationes numeri \(M\) per hanc inveniantur, ponemus \(2x+y=x^{\prime}\), unde fieri debebit \(3x^{\prime}x^{\prime}+455yy=2M\). Haec aequatio quatuor solutiones admittit, in quibus \(y\) est positivus, puta \(y=127,\allowbreak \ x^{\prime}=\pm1083,\allowbreak \ y=119,\allowbreak \ x^{\prime}=\pm1213\). Hinc prodeunt quatuor solutiones aequ. \(6xx+6xy+229yy=M\), in quibus \(y\) positivus, \[\renewcommand{\arraystretch}{1.25}\begin{array}{c|r|r|r|r}x&478&-605&547&-666\\y&127&127&119&119\end{array}\] Solutio prima dat pro \(v\) valorem expr. \(\frac{30517}{478}\) sive \(-\frac{3249}{127}\ (\mathrm{mod.}\ M)\), unde inveni\SourceLeaf{406}%
tur \(2350978\); secunda producit valorem oppositum \(-2350978\); tertia hunc \(2600262\), quarta oppositum \(-2600262\).

II. Si quaerendi sunt valores expr. \(\surd{-286}\ (\mathrm{mod.}\ 4272943=M)\), character generis, in quo classes \(\mathfrak G\) contentae sunt, invenietur \(1\text{ et }7,\allowbreak 8;\allowbreak \ R11;\allowbreak \ R13\); quare erit genus principale, in quo tres classes continentur, per formas \((1,\allowbreak 0,\allowbreak 286)\), \((14,\allowbreak 6,\allowbreak 23),\allowbreak \ (14,\allowbreak -6,\allowbreak 23)\) exhibitae; ex his tertiam, utpote secundae oppositam negligere licet. Per formam \(xx+286yy\) duae repraesentationes numeri \(M\) inveniuntur, in quibus \(y\) positivus, puta \(y=103,\allowbreak \ x=\pm1113\), unde prodeunt valores expr. propositae hi \(1493445,\allowbreak \ -1493445\). Per formam \((14,\allowbreak 6,\allowbreak 23)\) autem \(M\) non repraesentabilis invenitur, unde concluditur, praeter duos valores inventos alios non dari.

III. Proposita expr. \(\surd{-70}\ (\mathrm{mod.}\ 997331)\), classes \(\mathfrak G\) contentae esse debebunt in genere, cuius character \(3\text{ et }5,\allowbreak 8;\allowbreak \ R5;\allowbreak \ N7\); in hoc unica classis reperitur, cuius forma repraesentans haec \((5,\allowbreak 0,\allowbreak 14)\). At calculo instituto invenitur, numerum \(997331\) per formam \((5,\allowbreak 0,\allowbreak 14)\) non esse repraesentabilem, quamobrem \(-70\) necessario erit non-residuum qu. illius numeri.

\Needspace{9\baselineskip}\begin{center}\textit{Duae methodi, numeros compositos a primis dignoscendi, illorumque factores investigandi.}\end{center}

\Needspace{6\baselineskip}\Article{329}
Problema, numeros primos a compositis dignoscendi, hosque in factores suos primos resolvendi, ad gravissima ac utilissima totius arithmeticae pertinere, et geometrarum tum veterum tum recentiorum industriam ac sagacitatem occupavisse, tam notum est, ut de hac re copiose loqui superfluum foret. Nihilominus fateri oportet, omnes methodos hucusque prolatas vel ad casus valde speciales restrictas esse, vel tam operosas et prolixas, ut iam pro numeris talibus, qui tabularum a viris meritis constructarum limites non excedunt, i. e. pro quibus methodi artificiales supervacuae sunt, calculatoris etiam exercitati patientiam fatigent, ad maiores autem plerumque vix applicari possint. Etsi vero illae tabulae, quae in omnium manibus versantur, et quas subinde adhuc ulterius continuatum iri sperare licet, in plerisque casibus vulgo occurrentibus utique sufficiant: tamen calculatori perito occasio haud raro se offert, e numerorum magnorum resolutione in factores magna emolumenta capiendi, quae temporis dispendium mediocre largiter compensent; praetereaque scientiae dignitas requirere videtur, ut omnia subsidia ad solutionem problematis tam elegantis ac celebris sedulo excolantur. Propter has rationes non
\SourceLeaf{407}
dubitamus, quin duae methodi sequentes, quarum efficaciam ac brevitatem longa experientia confirmare possumus, arithmeticae amatoribus haud ingratae sint futurae. Ceterum in problematis natura fundatum est, ut methodi \textit{quaecunque} continuo prolixiores evadant, quo maiores sunt numeri, ad quos applicantur; attamen pro methodis sequentibus difficultates perlente increscunt, numerique e septem, octo vel adeo adhuc pluribus figuris constantes praesertim per secundam felici semper successu tractati fuerunt, omnique celeritate, quam pro tantis numeris exspectare aequum est, qui secundum omnes methodos hactenus notas laborem, etiam calculatori indefatigabili intolerabilem, requirerent.

Antequam methodi sequentes in usum vocentur, semper utilissimum est, divisionem numeri cuiusque propositi per aliquot numeros primos minimos tentare, puta per \(2,\allowbreak 3,\allowbreak 5,\allowbreak 7\) etc. usque ad \(19\) aut adhuc ulterius, non solum, ne poeniteat, talem numerum, quando divisor est, per methodos subtiles ac artificiosas eruisse, qui multo facilius per solam divisionem inveniri potuisset\HistoricalNote{*)}{Eo magis, quod inter sex numeros, generaliter loquendo, vix unus per omnes \(2,\allowbreak 3,\allowbreak 5\ldots19\) non divisibilis reperitur.}, sed etiam, quod tunc, ubi nulla divisio successit, applicatio methodi secundae \textit{residuis} ex illis divisionibus ortis magno cum fructu utitur. Ita e. g. si numerus \(314159265\) in factores suos resolvendus est, divisio per \(3\) bis succedit, posteaque etiam divisiones per \(5\) et \(7\), unde habetur \(314159265=9.5.7.997331\), sufficitque numerum \(997331\), qui per \(11,\allowbreak 13,\allowbreak 17,\allowbreak 19\) non divisibilis invenitur, examini subtiliori subiicere. Similiter proposito numero \(43429448\), factorem \(8\) auferemus, methodosque magis artificiales ad quotientem \(5428681\) applicabimus.

\Needspace{6\baselineskip}\Article{330}
Fundamentum \textsc{methodi primae} est theorema, \textit{quemvis numerum positivum seu} \textit{negativum, qui alius numeri} \(M\) \textit{residuum quadraticum sit, etiam residuum cuiusvis} \textit{divisoris ipsius} \(M\) \textit{esse.} Vulgo notum est, si \(M\) per nullum numerum primum infra \(\surd M\) divisibilis sit, certo \(M\) esse primum; si vero omnes numeri primi infra hunc limitem, ipsum \(M\) metientes sint \(p,\allowbreak q\) etc. numerum \(M\) vel ex his \textit{solis} (ipsorumve potestatibus) compositum esse, vel \textit{unum} tantum alium factorem primum maiorem quam \(\surd M\) implicare posse, qui invenitur, dividendo ipsum \(M\) per \(p,\allowbreak q\) etc., quoties licet. Designando itaque complexum omnium numerorum primorum infra \(\surd M\) (exclusis iis, per quos divisio frustra iam tentata est) per \(\Omega\), manifesto
\SourceLeaf{408}
sufficit, si omnes divisores primi ipsius \(M\), in \(\Omega\) contenti, habeantur. Iam si alicunde constat, numerum aliquem \(r\) (non-quadratum) esse residuum quadraticum ipsius \(M\), nullus certo numerus primus cuius \(NR.\) est \(r\) divisor ipsius \(M\) esse poterit; quare ex \(\Omega\) omnes huiusmodi numeros primos (qui plerumque omnium semissem fere efficient) eiicere licebit. Si insuper de alio numero non-quadrato, \(r^{\prime}\), constat, ipsum esse residuum ipsius \(M\), e numeris primis in \(\Omega\) post primam exclusionem relictis iterum eos excludere poterimus, quorum \(NR.\) est \(r^{\prime}\), qui rursus illorum semissem fere conficient, siquidem residua \(r\) et \(r^{\prime}\) sunt independentia, (\textit{i. e.} nisi alterum necessario per se est residuum omnium numerorum, quorum residuum est alterum, quod eveniret, quando \(rr^{\prime}\) esset quadratum). Si adhuc alia residua ipsius \(M\) noti sunt, \(r^{\prime\prime},\allowbreak r^{\prime\prime\prime}\) etc., quae omnia a reliquis sunt independentia\HistoricalNote{*)}{Si productum e numeris quotcunque \(r,\allowbreak r^{\prime},\allowbreak r^{\prime\prime}\) etc. quadratum est: quisque ipsorum e. g. \(r\) erit residuum cuiusvis numeri primi (nullum ex ipsis metientis), qui reliquorum \(r^{\prime},\allowbreak r^{\prime\prime}\) etc. residuum est. Ut igitur residua quotcunque tamquam independentia considerari possint, nullum productum nec e binis, nec e ternis etc. quadratum esse oportet.}, cum singulis exclusiones similes institui possunt, per quas multitudo numerorum in \(\Omega\) rapidissime diminuetur, ita ut mox vel omnes deleti sint, in quo casu \(M\) certo erit numerus primus, vel tam pauci restent (inter quos omnes divisores primi ipsius \(M\), si quos habet, manifesto reperientur), ut divisio per ipsos nullo negotio tentari possit. Pro numero millionem non multum superante plerumque sex aut septem; pro numero ex octo aut novem figuris constante, novem aut decem exclusiones abunde sufficient. Duo iam sunt, de quibus agere oportebit, \textit{primo} quomodo residua ipsius \(M\) idonea et satis multa inveniri possint, \textit{deinde} quo pacto exclusionem ipsam commodissime perficere liceat. Sed ordinem harum quaestionum invertemus, praesertim quoniam secunda docebit, qualia potissimum residua ad hunc finem sint commoda.

\Needspace{6\baselineskip}\Article{331}
Numeros primos, quorum residuum est numerus datus \(r\) (quem per nullum quadratum divisibilem supponere licet), ab iis, quorum non-residuum est, sive divisores expr. \(xx-r\) a non-divisoribus distinguere, in Sect. IV copiose docuimus, scilicet omnes priores sub certis huiusmodi formulis \(rz+a,\allowbreak \ rz+b\) etc., aut talibus \(4rz+a,\allowbreak \ 4rz+b\) etc. contentos esse, posterioresque sub aliis similibus. Quoties \(r\) est numerus valde parvus, exclusiones adiumento harum formularum
\SourceLeaf{409}
percommode perfici possunt; e. g. excludendi erunt omnes numeri formae \(4z+3\), quando \(r=-1\); omnes numeri formarum \(8z+3\) et \(8z+5\), quando \(z=2\) etc. Sed quum non semper in potestate sit, huiusmodi residua numeri propositi \(M\) invenire, neque formularum applicatio pro valore magno ipsius \(r\) satis commoda sit, ingens lucrum est, laboremque exclusionis mirifice sublevat, si pro multitudine satis magna numerorum \((r)\) per quadratum non divisibilium tum positivorum tum negativorum \textit{tabula} iam constructa habetur, in qua numeri primi, quorum residua sunt illi singuli \((r)\), ab iis, quorum non-residua sunt, distinguuntur. Talis tabula perinde adornari poterit ac specimen ad calcem huius operis adiectum supraque iam descriptum; sed ut ad institutum praesens utilitatem satis amplam praestet, numeri primi in margine positi (moduli) longe ulterius puta saltem usque ad \(1000\) aut ad \(10000\) continuati esse debent, praetereaque commoditas multum augetur, si in facie etiam numeri compositi et negativi recipiuntur, etsi hoc non sit absolute necessarium, ut e Sect. IV perspicuum est. Ad summum autem commoditatis fastigium usus talis tabulae evehetur, si singulae columnellae verticales, e quibus constat, exsecantur lamellisque aut baculis (Neperianis similibus) agglutinantur, ita ut eae, quae in quovis casu sunt necessariae i. e. quae numeris \(r,\allowbreak r^{\prime},\allowbreak r^{\prime\prime}\) etc., residuis numeri propositi in factores resolvendi, respondent, separate examinari possint. Quibus iuxta tabulae columnam primam (quae modulos exhibet) \textit{rite} positis, i. e. ita, ut loca singulorum baculorum eidem numero primo columnae primae respondentium cum hoc in directum iaceant, sive in eadem linea horizontali siti sint: manifesto ei numeri primi, qui post exclusiones cum residuis \(r,\allowbreak r^{\prime},\allowbreak r^{\prime\prime}\), ex \(\Omega\) remanent, per solam inspectionem immediate cognosci poterunt; nimirum hi convenient cum iis in columna prima, quibus in \textit{omnibus} baculis adiacentibus lineolae respondent, reiicique debent omnes, quibus in \textit{ullo} bacillo spatium vacuum adiacet. Per exemplum haec sufficienter illustrabuntur. Si alicunde constat, numeros \(-6,\allowbreak +13,\allowbreak -14,\allowbreak +17,\allowbreak +37,\allowbreak -53\) esse residua ipsius \(997331\), consociandae erunt columna prima (quae in hoc casu usque ad \(997\) continuata esse debet, i. e. usque ad numerum primum proxime minorem quam \(\surd{997331}\)) atque lamellae, in quarum facie numeri \(-6,\allowbreak +13\) etc. sunt suprascripti. Ecce partem schematis hoc modo prodeuntis
\SourceLeaf{410}
\[\renewcommand{\arraystretch}{1.05}\begin{array}{|r|c|c|c|c|c|c|}&-6&+13&-14&+17&+37&-53\\\hline 3&-&-&-&&-&-\\5&-&&-&&&\\7&-&&-&&-&\\11&-&&&&-&\\13&&-&-&-&&-\\17&&-&&-&&-\\19&&&-&-&&-\\23&&-&-&&&-\\&&&\text{etc.}&&&\\113&&-&-&&&-\\127&-&-&-&-&-&-\\131&-&-&-&&&\\&&&\text{etc.}&&&\end{array}\]

Quemadmodum hic ex sola inspectione cognoscitur, ex iis numeris primis, \textit{qui in hac schematis parte continentur}, solum \(127\) post exclusiones cum residuis \(-6,\allowbreak 13\) etc. in \(\Omega\) relinqui, ita schema integrum usque ad \(997\) extensum ostendit, \textit{omnino} nullum alium ex \(\Omega\) remanere; divisione autem tentata, \(997331\) per \(127\) revera divisibilis invenitur. Hoc itaque modo ille numerus in factores primos \(127\times7853\) resolutus habetur\HistoricalNote{*)}{Auctor apparatum satis amplum tabulae hic descriptae, quem ad usum suum construendum curavit, publici iuris lubenter faceret, si paucitas eorum, quibus usui esse potest, sumtibus talis incepti sustentandis sufficeret. Si quis interea arithmeticae amator, principiis probe penetratis, proprio marte talem tabulam sibi condere optat, auctor magnae voluptati sibi ducet, omnia cum eo emolumenta ac artificia per literas communicare.}.

Ceterum ex hac expositione abunde colligitur, praesertim utilia esse residua non nimis magna, aut saltem in factores primos non nimis magnos resolubilia, quum tabulae auxiliaris usus immediatus non ultra numeros in facie positos pateat, ususque mediatus tales tantum complectatur, qui in factores in tabula contentos resolvi possunt.

\Needspace{6\baselineskip}\Article{332}
Ad invenienda residua numeri dati \(M\) tres methodos diversas trademus, quarum expositioni duas observationes praemittimus, quarum adiumento e residuis minus idoneis simpliciora derivari possunt. \textit{Primo}, si numerus \(akk\) per quadratum \(kk\) divisibilis (quod ad \(M\) primum esse supponitur) est residuum ipsius \(M\), etiam \(a\) erit residuum; propter hanc rationem residua per magna
\SourceLeaf{411}
quadrata divisibilia aeque utilia sunt ac parva; omniaque residua per methodos sequentes suppeditata a factoribus suis quadratis statim liberata supponemus. \textit{Secundo} si duo pluresve numeri sunt residua, etiam productum ex ipsis residuum erit. Combinando hanc observationem cum praec., persaepe e pluribus residuis, quae non omnia sunt satis simplicia, aliud admodum simplex deduci potest, si modo illa multos factores communes implicant. Hanc ob caussam talia quoque residua valde sunt opportuna, quae e multis factoribus non nimis magnis composita sunt, convenietque omnia statim in factores suos resolvere. Vis harum observationum melius per exempla usumque frequentem quam per praecepta percipietur.

I. Methodus simplicissima, iisque, qui per frequentem exercitationem iam aliquam dexteritatem sibi conciliaverunt, commodissima, consistit in eo, ut \(M\) aut generalius multiplum quodcunque ipsius \(M\) quomodocunque in duas partes decomponatur \(kM=a+b\) (sive utraque sit positiva sive altera positiva altera negativa), quarum productum signo mutato erit residuum ipsius \(M\); erit enim \(-ab\equiv aa\equiv bb\ (\mathrm{mod.}\ M)\), adeoque \(-ab\,R\,M\). Numeri \(a,\allowbreak b\) ita accipiendi sunt, ut productum per quadratum magnum divisibile quotiensque vel parvus vel saltem in factores non nimis magnos resolubilis evadat, quod semper non difficile effici poterit. Imprimis commendandum est, ut pro \(a\) accipiatur vel quadratum, vel quadratum duplex, vel triplex etc. a numero \(M\) numero vel parvo vel in factores commodos resolubili discrepans. Ita e. g. invenitur \[\begin{aligned}
997331&=999^2-2.5.67\\
&=994^2+5.11.13^2=2.706^2+3.17.3^2\\
&=3.575^2+11.31.4^2=3.577^2-7.13.4^2\\
&=3.578^2-7.19.37=11.299^2+2.3.5.29.4^2\\
&=11.301^2+5.12^2
\end{aligned}\] etc. Hinc habentur residua sequentia \(2.5.67,\allowbreak \ -5.11,\allowbreak \ -2.3.17,\allowbreak \ -3.11.31,\allowbreak \ 3.7.13,\allowbreak \ 3.7.19.37,\allowbreak -2.3.5.11.29\); discerptio ultima suppeditat residuum \(-5.11\) quod iam habemus. Pro residuis \(-3.11.31,\allowbreak \ -2.3.5.11.29\) haec adoptare possumus \(3.5.31,\allowbreak \ 2.3.29\), ex illorum combinatione cum \(-5.11\) oriunda.

II. Methodus secunda et tertia inde petuntur, quod, si duae formae binariae \((A,\allowbreak B,\allowbreak C),\allowbreak \ (A^{\prime},\allowbreak B^{\prime},\allowbreak C^{\prime})\) eiusdem determinantis \(M\), aut \(-M\), aut generalius \(\pm kM\), ad idem genus pertinent, numeri \(AA^{\prime},\allowbreak \ AC^{\prime},\allowbreak \ A^{\prime}C\) sunt residua ipsius \(kM\); hoc nullo negotio inde perspicitur, quod numerus quivis characteristicus unius formae, puta \(m\), etiam est numerus char. alterius, adeoque \(mA,\allowbreak \ mC,\allowbreak \)
\SourceLeaf{412}
\(mA^{\prime},\allowbreak \ mC^{\prime}\) omnes residua ipsius \(kM\). Si itaque \((a,\allowbreak b,\allowbreak a^{\prime})\) est forma reducta determinantis positivi \(M\) aut generalius \(kM\), atque \((a^{\prime},\allowbreak b^{\prime},\allowbreak a^{\prime\prime}),\allowbreak \ (a^{\prime\prime},\allowbreak b^{\prime\prime},\allowbreak a^{\prime\prime\prime})\) etc. formae ex ipsius periodo, adeoque ipsi aequivalentes et a potiori sub eodem genere contentae: numeri \(aa^{\prime},\allowbreak \ aa^{\prime\prime},\allowbreak \ aa^{\prime\prime\prime}\) etc. omnes erunt residua ipsius \(M\). Computus multitudinis magnae formarum talis periodi facillime adiumento algorithmi art. 187 instituitur; residua simplicissima plerumque prodeunt statuendo \(a=1\); ea quae factores nimis magnos implicant, erunt reiicienda. Ecce initia periodorum formarum \((1,\allowbreak 998,\allowbreak -1327)\) et \((1,\allowbreak 1412,\allowbreak -918)\), quarum determinantes sunt \(997331,\allowbreak \ 1994662\): \[\begin{array}{rrr|rrr}\bigl(1,&998,&-1327\bigr)&\bigl(1,&1412,&-918\bigr)\\ \bigl(-1327,&329,&670\bigr)&\bigl(-918,&1342,&211\bigr)\\ \bigl(670,&341,&-1315\bigr)&\bigl(211,&1401,&-151\bigr)\\ \bigl(-1315,&974,&37\bigr)&\bigl(-151,&1317,&1723\bigr)\\ \bigl(37,&987,&-626\bigr)&\bigl(1723,&406,&-1062\bigr)\\ \bigl(-626,&891,&325\bigr)&\bigl(-1062,&656,&1473\bigr)\\ \bigl(325,&734,&-1411\bigr)&\bigl(1473,&817,&-901\bigr)\\ \bigl(-1411,&677,&382\bigr)&\bigl(-901,&985,&1137\bigr)\\ \bigl(382,&851,&-715\bigr)&\multicolumn{3}{c}{\mathrm{etc.}}\end{array}\] Sunt itaque residua numeri \(997331\) omnes numeri \(-1327,\allowbreak 670\) etc.; negligendo autem ea, quae factores nimis magnos implicant, haece habemus: \(2.5.67,\allowbreak \ 37,\allowbreak \ 13,\allowbreak -17.83,\allowbreak \ -5.11.13,\allowbreak \ -2.3.17,\allowbreak \ -2.59,\allowbreak \ -17.53\); residuum \(2.5.67\), nec non hoc \(-5.11\), quod e combinatione tertii cum quinto evolvitur, iam supra erueramus.

III. Si \(C\) est classis quaecunque formarum det. neg. \(-M\) sive generalius \(-kM\), a principali diversa, ipsiusque periodus haec \(2C,\allowbreak \ 3C\) etc. (art. 307): classes \(2C,\allowbreak \ 4C\) etc. ad genus principale pertinebunt; hae vero \(3C,\allowbreak \ 5C\) etc. ad idem genus ut \(C\). Si itaque \((a,\allowbreak b,\allowbreak c)\) est forma (simplicissima) ex \(C\) atque \((a^{\prime},\allowbreak b^{\prime},\allowbreak c^{\prime})\) forma ex aliqua classe illius periodi puta ex \(nC\), erit vel \(a^{\prime}\) vel \(aa^{\prime}\) residuum ipsius \(M\), prout \(n\) par vel impar (in casu priori manifesto etiam \(c^{\prime}\), in posteriori \(ac^{\prime},\allowbreak \ ca^{\prime}\) et \(cc^{\prime}\)). Evolutio periodi, i. e. formarum simplicissimarum in ipsius classibus, mira facilitate perficitur, quando \(a\) est valde parvus, praesertim quando est \(=3\), quod semper efficere licet, quando \(kM\equiv2\ (\mathrm{mod.}\ 3)\). Ecce initium periodi classis, in qua est forma \((3,\allowbreak 1,\allowbreak 332444)\)
\SourceLeaf{413}
\[\begin{array}{crrr|crrr}C&\bigl(3,&1,&332444\bigr)&6C&\bigl(729.&-209,&1428\bigr)\\ 2C&\bigl(9,&-2,&110815\bigr)&7C&\bigl(476,&209,&2187\bigr)\\ 3C&\bigl(27,&7,&36940\bigr)&8C&\bigl(1027,&342,&1085\bigr)\\ 4C&\bigl(81,&34,&12327\bigr)&9C&\bigl(932,&-437,&1275\bigr)\\ 5C&\bigl(243,&34,&4109\bigr)&10C&\bigl(425,&12,&2347\bigr)\end{array}\] Hinc promanant residua (inutilibus reiectis) \(3.476,\allowbreak \ 1027,\allowbreak \ 1085,\allowbreak \ 425\) sive (tollendo factores quadratos) \(3.7.17,\allowbreak \ 13.79,\allowbreak \ 5.7.31,\allowbreak \ 17\), e quorum combinatione apta cum octo residuis in II inventis facile eruuntur duodecim sequentia \(-2.3,\allowbreak \ 13,\allowbreak \ -2.7,\allowbreak 17,\allowbreak \ 37,\allowbreak \ -53,\allowbreak \ -5.11,\allowbreak \ 79,\allowbreak \ -83,\allowbreak \ -2.59,\allowbreak \ -2.5.31,\allowbreak \ 2.5.67\); sex priora sunt eadem, quibus in art. 331 usi sumus. Adiici potuissent residua \(19\) et \(-29\), si ea quoque in usum vocare voluissemus, quae in I reperta sunt; reliqua illic eruta ab iis quae hic evolvimus iam sunt dependentia.

\Needspace{6\baselineskip}\Article{333}
\textsc{Methodus secunda}, numerum datum \(M\) in factores resolvendi, petitur e consideratione valorum talis expr. \(\surd{-D}\ (\mathrm{mod.}\ M)\), observationibusque sequentibus inititur.

I. Quando \(M\) est numerus primus aut potestas numeri primi (imparis ipsumque \(D\) non metientis), erit \(-D\) residuum vel non-residuum ipsius \(M\), prout \(M\) vel in forma divisorum vel in forma non-divisorum ipsius \(xx+D\) continetur, et in casu priori expressio \(\surd{-D}\ (\mathrm{mod.}\ M)\) duos tantummodo valores diversos habebit, qui oppositi erunt.

II. Quando vero \(M\) est compositus, puta \(=pp^{\prime}p^{\prime\prime}\) etc., designantibus \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) etc. numeros primos (diversos impares ipsumque \(D\) non metientes) aut talium numerorum potestates: \(-D\) tunc tantummodo residuum ipsius \(M\) erit quando est residuum singulorum \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) etc., i. e. quando hi numeri omnes in formis divisorum ipsius \(xx+D\) continentur. Designando autem valores expr. \(\surd{-D}\) sec. modulos \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) etc. resp. per \(\pm r,\allowbreak \ \pm r^{\prime},\allowbreak \ \pm r^{\prime\prime}\) etc., omnes valores eiusdem expressionis sec. mod. \(M\) orientur, eruendo numeros, qui secundum \(p\) sint \(\equiv r\) aut \(\equiv-r\), secundum \(p^{\prime}\) aut \(\equiv r^{\prime}\) aut \(\equiv-r^{\prime}\) etc., quocirca ipsorum multitudo fiet \(=2^\mu\), designante \(\mu\) multitudinem numerorum \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) etc. Quodsi itaque hi valores sunt \(R,\allowbreak -R,\allowbreak R^{\prime},\allowbreak -R^{\prime},\allowbreak R^{\prime\prime}\) etc., sponte erit \(R\equiv R\) secundum omnes \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) etc., sed secundum nullos \(R\equiv-R\), unde divisor communis
\SourceLeaf{414}
maximus numeri \(M\) cum \(R-R\) erit \(M\), et \(1\) div. comm. max. ipsius \(M\) cum \(R+R\); sed valores duo nec identici nec oppositi ut \(R\) et \(R^{\prime}\) necessario unum pluresve numerorum \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) etc., neque vero secundum omnes, congrui erunt, et secundum reliquos \(R\equiv-R^{\prime}\); hinc illorum productum erit divisor communis maximus numerorum \(M\) et \(R-R^{\prime}\), productumque horum d. c. m. ipsorum \(M\) et \(R+R^{\prime}\). Hinc facile sequitur, si omnes divisores communes maximi ipsius \(M\) cum differentiis inter singulos valores expr. \(\surd{-D}\ (\mathrm{mod.}\ M)\) atque aliquem valorem datum computentur, horum complexum continere numeros \(1,\allowbreak p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) etc. atque omnia producta e binis, ternis etc. horum numerorum. \textit{Hoc itaque modo e} \textit{valoribus illius expressionis numeros \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) etc. eruere licebit.}

Ceterum quum methodus art. 327 singulos hosce valores ad valores expressionum huius formae \(\frac mn\ (\mathrm{mod.}\ M)\) reducat, ita ut denominator \(n\) ad \(M\) primus sit: ad institutum praesens ne necessarium quidem est, has ipsas computare. Nam div. comm. max. numeri \(M\) cum differentia inter \(R\) et \(R^{\prime}\), qui cum \(\frac mn,\allowbreak \frac{m^{\prime}}{n^{\prime}}\) conveniunt, manifesto etiam erit div. comm. max. ipsorum \(M\) et \(nn^{\prime}(R-R^{\prime})\). sive ipsorum \(M\) et \(mn^{\prime}-m^{\prime}n\), quippe cui \(nn^{\prime}(R-R^{\prime})\) secundum modulum \(M\) est congruus.

\Needspace{6\baselineskip}\Article{334}
Applicatio observationum praecc. ad problema, de quo agimus, duplici modo institui potest; prior non solum decidet, utrum numerus propositus \(M\) primus sit an compositus, sed in hoc casu etiam factores ipsos suppeditat; posterior autem eatenus praestat, quod plerumque calculum expeditiorem permittit, sed factores ipsos numerorum compositorum, quos quoque a primis prorsus distinguit, interdum non profert, nisi pluries repetatur.

I. Investigetur numerus negativus \(-D\), qui sit residuum quadraticum ipsius \(M\), ad quem finem methodi in art. 332 sub I et II traditae adhiberi poterunt. Per se quidem arbitrarium est, quidnam residuum eligatur, neque hic ut in methodo praec. opus est, ut \(D\) sit numerus parvus; sed calculus eo brevior erit, quo minor est multitudo classium formarum binariarum in singulis generibus pr. pr. det. \(-D\) contentarum; quamobrem imprimis talia residua, quae inter \(65\) numeros art. 303 continentur, si quae se offerunt, opportuna erunt. Ita pro \(M=997331\) ex omnibus residuis negativis supra erutis hoc \(-102\) maxime
\SourceLeaf{415}
idoneum esset. Eruantur omnes valores diversi expr. \(\surd{-D}\ (\mathrm{mod.}\ M)\); quodsi duo tantum proveniunt (oppositi), \(M\) certo erit vel numerus primus vel numeri primi potestas; si plures, puta \(2^\mu\), \(M\) compositus erit ex \(\mu\) numeris primis, aut primorum potestatibus, diversis, qui factores per methodum art. praec. erui poterunt. Utrum vero hi factores numeri primi sint an primorum potestates, tum per se facillimum erit dignoscere; tum etiam via ipsa, per quam valores expr. \(\surd{-D}\) inveniuntur, omnes numeros primos, quorum potestas aliqua ipsum \(M\) metitur, sponte indicat; scilicet si \(M\) divisibilis est per quadratum numeri primi \(\pi\), ille calculus certo etiam unam pluresve repraesentationes tales numeri \(M\), \(M=amm+2bmn+cnn\), produxerit, in quibus divisor comm. max. numerorum \(m,\allowbreak n\) est \(\pi\) (et quidem ideo, quod in hoc casu \(-D\) etiam est residuum ipsius \(\frac{M}{\pi\pi}\)). Quando vero nulla repraesentatio prodiit, in qua \(m\) et \(n\) divisorem communem habent, hoc certum indicium est, \(M\) per nullum quadratum divisibilem esse adeoque omnes \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) etc. numeros primos.

Ex. Per methodum supra traditam inveniuntur quatuor valores expr. \(\surd{-408}\ (\mathrm{mod.}\ 997331)\) cum valoribus harum \(\pm\frac{1664}{113},\allowbreak \ \pm\frac{2824}{3}\) convenientes; divisores communes maximi \(997331\) cum his \(3.1664-113.2824\) et \(3.1664+113.2824\) sive cum \(314120\) et \(324104\) erunt hi \(7853\) et \(127\), unde \(997331=127.7853\), ut supra.

II. Accipiatur aliquis numerus negativus \(-D\) talis, ut \(M\) contentus sit in forma divisorum ipsius \(xx+D\); per se arbitrarium est, quis huiusmodi numerus eligatur, sed commoditatis caussa imprimis videndum est, ut multitudo classium in generibus det. \(-D\) sit quam maxime parva. Ceterum inventio talis numeri nulli difficultati obnoxia est, si tentando adeatur; nam plerumque inter multitudinem considerabilem numerorum tentatorum pro totidem fere \(M\) in forma divisorum continetur, ac in forma non-divisorum. Quare maxime e re erit, tentamen a \(65\) numeris art. 303 inchoare (et quidem a maximis), et si eveniret, ut nullus idoneus esset (quod tamen generaliter loquendo inter \(16384\) casus semel tantum accidit), ad alios progredi, ubi classes binae in singulis generibus continentur. — Tunc investigentur valores expr. \(\surd{-D}\ (\mathrm{mod.}\ M)\), et si qui inveniuntur, factores ipsius \(M\) prorsus eodem modo inde deducantur ut supra; si vero nulli valores prodeunt, adeoque \(-D\) est non-residuum ipsius \(M\), certo \(M\) neque numerus primus neque numeri primi potestas esse poterit. Quodsi in hoc
\SourceLeaf{416}
casu factores ipsi desiderantur, vel eandem operationem repetere oportet, alios valores pro \(D\) accipiendo, vel ad methodum aliam confugere.

Ita e. g. tentamine facto \(997331\) contentus invenitur in forma non-divisorum ipsorum \(xx+1848,\allowbreak \ xx+1365,\allowbreak \ xx+1320\), sed in forma divisorum ipsius \(xx+840\); pro valoribus expr. \(\surd{-840}\ (\mathrm{mod.}\ 997331)\) prodeunt expr. \(\pm\frac{1272}{163},\allowbreak \pm\frac{3288}{125}\), unde iidem factores deducuntur ut ante. — Si quis plura exempla desiderat, art. 328 consulat, ubi primum docet esse \(5428681=307.17683\); secundum, \(4272943\) esse numerum primum; tertium, \(997331\) certe e pluribus primis compositum esse.

\[\begin{array}{ccc}*& &*\\ &*&\end{array}\]

Ceterum limites huius operis praecipua tantum momenta utriusque methodi factores investigandi hic exsequi permiserunt; disquisitionem uberiorem una cum pluribus tabulis auxiliaribus aliisque subsidiis alii occasioni reservamus.
\BookRule{0.22\textwidth}
\clearpage
\SourceLeaf{417}

\Needspace{9\baselineskip}\begin{center}{\Large SECTIO SEPTIMA}\par\medskip DE\par\medskip {\large AEQUATIONIBUS CIRCULI SECTIONES DEFINIENTIBUS.}\end{center}
\BookRule{0.5\textwidth}

\Needspace{6\baselineskip}\Article{335}
Inter incrementa splendidissima, mathesi per recentiorum labores adiecta, theoria functionum a circulo pendentium procul dubio locum imprimis insignem tenet. Cui mirabili quantitatum generi, ad quod in disquisitionibus maxime heterogeneis saepissime deferimur, cuiusque subsidio nulla universae matheseos pars carere potest, summi geometrae recentiores industriam sagacitatemque suam tam assidue impenderunt, disciplinamque tam vastam inde efformaverunt, ut parum exspectari potuisset, ullam huius theoriae partem, nedum elementarem atque in limine quasi positam, gravium adhuc incrementorum capacem esse. Loquor de theoria functionum trigonometricarum, arcubus cum peripheria commensurabilibus respondentium, sive de theoria polygonorum regularium, cuius quam parva pars hucusque enucleata sit, Sectio praesens patefaciet. Mirari possent lectores, talem disquisitionem in hocce potissimum opere, disciplinae primo aspectu maxime heterogeneae imprimis dicato, institui; sed tractatio ipsa abunde declarabit, quam intimo nexu hoc argumentum cum arithmetica sublimiori coniunctum sit.

Ceterum principia theoriae, quam exponere aggredimur, multo latius patent, quam hic extenduntur. Namque non solum ad functiones circulares, sed pari suc\SourceLeaf{418}%
cessu ad multas alias functiones transcendentes applicari possunt, e. g. ad eas, quae ab integrali \(\int\frac{dx}{\surd{(1-x^4)}}\) pendent, praetereaque etiam ad varia congruentiarum genera: sed quoniam de illis functionibus transcendentibus amplum opus peculiare paramus, de congruentiis autem in continuatione disquisitionum arithmeticarum copiose tractabitur, hoc loco solas functiones circulares considerare visum est. Imo has quoque, quas summa generalitate amplecti liceret, per subsidia in art. sq. exponenda ad casum simplicissimum reducemus, tum brevitati consulentes, tum ut principia plane nova huius theoriae eo facilius intelligantur.

\Needspace{9\baselineskip}\begin{center}\textit{Disquisitio reducitur ad casum simplicissimum, ubi multitudo partium, in quas circulum secare oportet,} \textit{est numerus primus.}\end{center}

\Needspace{6\baselineskip}\Article{336}
Designando circuli peripheriam sive quatuor angulos rectos per \(P\), supponendoque \(m,\allowbreak n\) esse integros, atque \(n\) productum e factoribus inter se primis \(a,\allowbreak b,\allowbreak c\) etc.: angulus \(A=\frac{mP}{n}\) per art. 310 sub hanc formam reduci potest \(A=(\frac\alpha a+\frac\beta b+\frac\gamma c+\mathrm{etc.})P\), functionesque trigonometricae ipsi respondentes e functionibus ad partes \(\frac{\alpha P}a,\allowbreak \frac{\beta P}b\) etc. pertinentibus per methodos notas deducentur. Quoniam itaque pro \(a,\allowbreak b,\allowbreak c\) etc. numeros primos aut numerorum primorum potestates accipere licet: manifesto sufficit, sectionem circuli in partes, quarum multitudo est numerus primus aut primi potestas, considerare, polygonumque \(n\) laterum e polygonis \(a,\allowbreak b,\allowbreak c\) etc. laterum protinus habebitur. Attamen hoc loco disquisitionem ad eum casum restringemus, ubi circulus in partes dividendus est, quarum multitudo est numerus primus (impar), sequenti praesertim ratione inducti. Constat, functiones circulares angulo \(\frac{mP}{pp}\) respondentes e functionibus ad \(\frac{mP}p\) pertinentibus per solutionem aequationis \(p^{\mathrm{ti}}\) gradus derivari, et perinde ex illis per aequationem aeque altam functiones ad \(\frac{mP}{p^3}\) pertinentes etc., ita ut, si polygonum \(p\) laterum iam habeatur, ad determinationem polygoni \(p^\lambda\) laterum necessario solutio \(\lambda-1\) aequationum \(p^{\mathrm{ti}}\) gradus requiratur. Etiamsi vero theoriam sequentem ad hunc quoque casum extendere licet, tamen hac via non minus ad totidem aequationes \(p^{\mathrm{ti}}\) gradus delabemur, quae, siquidem \(p\) est numerus primus, ad inferiores deprimi nullo modo possunt. Ita e. g. infra ostendetur, polygonum \(17\) laterum geometrice construi posse: sed ad determinationem polygoni \(289\) laterum aequationem \(17^{\mathrm{mi}}\) gradus nullo modo evitare licet.
\SourceLeaf{419}

\Needspace{9\baselineskip}\begin{center}\textit{Aequationes pro functionibus trigonometricis arcuum, qui sunt pars aut partes totius peripheriae;} \textit{reductio functionum trigonometricarum ad radices aequationis \(x^n-1=0\).}\end{center}

\Needspace{6\baselineskip}\Article{337}
Satis constat, functiones trigonometricas omnium angulorum \(\frac{kP}n\), denotando per \(k\) indefinite omnes numeros \(0,\allowbreak 1,\allowbreak 2\ldots n-1\), per radices aequationum \(n^{\mathrm{ti}}\) gradus exprimi, puta \textit{sinus} per radices huius (I) \[\begin{aligned}
x^n-\frac14nx^{n-2}+\frac1{16}\frac{n.n-3}{1.2}x^{n-4}
&-\frac1{64}\frac{n.n-4.n-5}{1.2.3}x^{n-6}\\
&+\mathrm{etc.}\pm\frac1{2^{n-1}}nx=0
\end{aligned}\] \textit{cosinus} per radices huius (II) \[\begin{aligned}
x^n-\frac14nx^{n-2}+\frac1{16}\frac{n.n-3}{1.2}x^{n-4}
&-\frac1{64}\frac{n.n-4.n-5}{1.2.3}x^{n-6}\\
&+\mathrm{etc.}\pm\frac1{2^{n-1}}nx-\frac1{2^{n-1}}=0
\end{aligned}\] denique \textit{tangentes} per radices huius (III) \[\begin{aligned}
x^n-\frac{n.n-1}{1.2}x^{n-2}&+\frac{n.n-1.n-2.n-3}{1.2.3.4}x^{n-4}\\
&-\mathrm{etc.}\pm nx=0
\end{aligned}\] Hae aequationes (quae generaliter pro quovis valore impari ipsius \(n\) valent, II vero pro pari quoque), ponendo \(n=2m+1\), facile ad gradum \(m^{\mathrm{tum}}\) deprimuntur; scilicet I et III, dividendo partem a laeva per \(x\) et substituendo \(y\) pro \(xx\). Aequatio II autem manifesto radicem \(x=1\ (=\cos0)\) implicat, et e reliquis binae semper aequales sunt (\(\cos\frac Pn=\cos\frac{(n-1)P}n,\allowbreak \ \cos\frac{2P}n=\cos\frac{(n-2)P}n\) etc.); quare ipsius pars a laeva per \(x-1\) divisibilis, quotiensque quadratum erit, cuius radicem quadratam extrahendo, aequatio II reducitur ad hanc \[\begin{aligned}
x^m+\frac12x^{m-1}-\frac14(m-1)x^{m-2}&-\frac18(m-2)x^{m-3}\\
&+\frac1{16}\frac{m-2.m-3}{1.2}x^{m-4}\\
&+\frac1{32}\frac{m-3.m-4}{1.2}x^{m-5}-\mathrm{etc.}=0
\end{aligned}\] cuius radices erunt cosinus angulorum \(\frac Pn,\allowbreak \frac{2P}n,\allowbreak \frac{3P}n\ldots\frac{mP}n\). Ulteriores reductiones harum aequationum, pro eo quidem casu, ubi \(n\) est numerus primus, hactenus non habebantur.

Attamen nulla harum aequationum tam tractabilis et ad institutum nostrum tam idonea est, quam haec \(x^n-1=0\). cuius radices cum radicibus illarum arctissime connexas esse constat. Scilicet, scribendo brevitatis caussa \(i\) pro quantitate imaginaria \(\surd{-1}\), radices aequationis \(x^n-1=0\) exhibentur per \[\cos\frac{kP}n+i\sin\frac{kP}n=r,\]
\SourceLeaf{420}
ubi pro \(k\) accipiendi sunt omnes numeri \(0,\allowbreak 1,\allowbreak 2\ldots n-1\). Quocirca quum sit \(\frac1r=\cos\frac{kP}n-i\sin\frac{kP}n\), radices aequationis I exhibebuntur per \(\frac1{2i}(r-\frac1r)\) sive per \(i\frac{1-rr}{2r}\); radices aequationis II per \(\frac12(r+\frac1r)=\frac{1+rr}{2r}\); denique radices aequationis III per \(\frac{i(1-rr)}{1+rr}\). Hanc ob caussam disquisitionem considerationi aequationis \(x^n-1=0\) superstruemus, ipsum \(n\) esse numerum primum imparem supponendo. Ne vero investigationum ordinem interrumpere oporteat, sequens lemma hic praemittimus.

\Needspace{6\baselineskip}\Article{338}
\textsc{Problema.} \textit{Data aequatione} \[(W)\ldots z^m+Az^{m-1}+\mathrm{etc.}=0,\] \textit{invenire aequationem \((W^{\prime})\), cuius radices sint potestates \(\lambda^{tae}\) radicum aequationis \((W)\),} \textit{designante \(\lambda\) exponentem integrum positivum datum.} \textit{Sol.} Designatis radicibus aequationis \(W\) per \(a,\allowbreak b,\allowbreak c\) etc., radices aequ. \(W^{\prime}\) esse debebunt \(a^\lambda,\allowbreak b^\lambda,\allowbreak c^\lambda\) etc. Per theorema notum Newtonianum e coëfficientibus aequ. \(W\) invenire licet aggregata quarumlibet potestatum radicum \(a,\allowbreak b,\allowbreak c\) etc. Quaerantur itaque summae \[\begin{gathered}
a^\lambda+b^\lambda+c^\lambda+\mathrm{etc.},\quad
a^{2\lambda}+b^{2\lambda}+c^{2\lambda}\ \mathrm{etc.}\ \mathrm{etc.}\\
\text{usque ad}\quad a^{m\lambda}+b^{m\lambda}+c^{m\lambda}+\mathrm{etc.}
\end{gathered}\] unde via inversa per idem theorema coëfficientes aequ. \(W^{\prime}\) deduci poterunt. \textit{Q. E. F.} — Simul hinc liquet, si omnes coëfficientes in \(W\) sint rationales, omnes quoque in \(W^{\prime}\) rationales evadere. Alia quidem via probari potest, si illi omnes integri sint, etiam hos omnes integros fieri: huic autem theoremati, ad institutum nostrum non adeo necessario, hic non immoramur.

\Needspace{6\baselineskip}\Article{339}
Aequatio \(x^n-1=0\) (in suppositione semper abhinc subintelligenda, \(n\) esse numerum primum imparem) unicam radicem realem implicat, \(x=1\); \(n-1\) reliquae, quas aequatio \[x^{n-1}+x^{n-2}+\mathrm{etc.}+x+1=0\] complectitur, omnes sunt imaginariae, harum complexum per \(\Omega\), functionemque \[x^{n-1}+x^{n-2}+\mathrm{etc.}+x+1\quad\text{per}\quad X\]
\SourceLeaf{421}
denotabimus. Si itaque \(r\) est radix quaecunque ex \(\Omega\), erit \(1=r^n=r^{2n}\) etc., et generaliter \(r^{en}=1\) pro quovis valore integro ipsius \(e\), positivo seu negativo; hinc perspicuum est, si \(\lambda,\allowbreak \mu\) sint integri secundum \(n\) congrui, fore \(r^\lambda=r^\mu\). Si vero \(\lambda,\allowbreak \mu\) sec. mod. \(n\) incongrui sunt, \(r^\lambda\) et \(r^\mu\) inaequales erunt; in hoc enim casu integer \(\nu\) ita accipi potest, ut fiat \((\lambda-\mu)\nu\equiv1\ (\mathrm{mod.}\ n)\), unde \(r^{(\lambda-\mu)\nu}=r\), adeoque \(r^{\lambda-\mu}\) certo non \(=1\). Porro patet, quamvis potestatem ipsius \(r\) etiam radicem aequ. \(x^n-1=0\) esse; quocirca quum quantitates \(1\ (=r^{0}),\allowbreak r,\allowbreak rr\ldots r^{n-1}\) omnes sint diversae, hae exhibebunt omnes radices aequ. \(x^n-1=0\), et proin hae \(r,\allowbreak rr,\allowbreak r^3\ldots r^{n-1}\) cum \(\Omega\) coincident. Facile hinc generalius colligitur, \(\Omega\) convenire cum \(r^e,\allowbreak r^{2e},\allowbreak r^{3e}\ldots r^{(n-1)e}\), si \(e\) sit integer quicunque per \(n\) non divisibilis, positivus seu negativus. Erit itaque \[X=(x-r^e)(x-r^{2e})(x-r^{3e})\ldots(x-r^{(n-1)e})\] unde \[\begin{gathered}
r^e+r^{2e}+r^{3e}+\ldots+r^{(n-1)e}=-1,\\
\text{et}\quad1+r^e+r^{2e}+\ldots+r^{(n-1)e}=0
\end{gathered}\]

Duas radices tales ut \(r\) et \(\frac1r\ (=r^{n-1})\), aut generaliter \(r^e\) et \(r^{-e}\) \textit{reciprocas} vocabimus; manifestum est, productum ex duobus factoribus simplicibus \(x-r\) et \(x-\frac1r\) fieri reale \(=xx-2x\cos\omega+1\), ita ut angulus \(\omega\) vel angulo \(\frac Pn\) vel alicui multiplo eius sit aequalis.

\Needspace{6\baselineskip}\Article{340}
Quoniam itaque, una radice ex \(\Omega\) per \(r\) expressa, omnes radices aequ. \(x^n-1=0\) per potestates ipsius \(r\) exprimuntur, productum, e pluribus radicibus huius aequ. quomodocunque conflatum, per \(r^\lambda\) exhiberi poterit, ita ut \(\lambda\) sit vel \(0\), vel positivus et \(<n\). Designando itaque per \(\varphi(t,\allowbreak u,\allowbreak v\ldots)\) functionem algebraicam rationalem integram indeterminatarum \(t,\allowbreak u,\allowbreak v\) etc., qualem per summam talium partium \(ht^\alpha u^\beta v^\gamma\ldots\) exprimere licet: manifestum est, si pro \(t,\allowbreak u,\allowbreak v\) etc. quaedam e radicibus aequ. \(x^n-1=0\) substituantur, puta \(t=a,\allowbreak u=b,\allowbreak v=c\) etc., \(\varphi(a,\allowbreak b,\allowbreak c\ldots)\) sub formam \[A+A^{\prime} r+A^{\prime\prime} rr+A^{\prime\prime\prime} r^3+\ldots+A^\nu r^{n-1}\] reduci posse, ita ut coëfficientes \(A,\allowbreak A^{\prime}\) etc. (e quibus etiam aliqui deesse adeoque \(=0\) fieri possunt) sint quantitates determinatae, insuperque omnes hos coëfficientes integros fieri, si omnes coëfficientes determinati in \(\varphi(t,\allowbreak u,\allowbreak v\ldots)\), i. e. omnes
\SourceLeaf{422}
\(h\) sint integri. Quodsi vero postea pro \(t,\allowbreak u,\allowbreak v\ldots\) substituantur \(aa,\allowbreak bb,\allowbreak cc\ldots\) resp., quaevis pars ut \(ht^\alpha u^\beta v^\gamma\ldots\), quae antea reducebatur ad \(r^\sigma\), nunc fiet \(r^{2\sigma}\). unde facile concluditur, fieri \[\varphi(aa,bb,cc\ldots)=A+A^{\prime} rr+A^{\prime\prime} r^4+A^{\prime\prime\prime} r^6+\ldots+A^\nu r^{2n-2}\] Perinde erit generaliter, pro valore quocunque integro ipsius \(\lambda\), \[\varphi(a^\lambda,b^\lambda,c^\lambda\ldots)=A+A^{\prime} r^\lambda+A^{\prime\prime} r^{2\lambda}+\ldots+A^\nu r^{(n-1)\lambda}\] quae propositio maximi est momenti, fundamentumque disquisitionum sequentium constituit. — Hinc sequitur etiam \[\varphi(1,1,1\ldots)=\varphi(a^n,b^n,c^n\ldots)=A+A^{\prime}+A^{\prime\prime}+\ldots+A^\nu\] nec non \[\begin{aligned}
\varphi(a,b,c\ldots)+\varphi(aa,bb,cc\ldots)&+\varphi(a^3,b^3,c^3\ldots)\\
&+\ldots+\varphi(a^n,b^n,c^n\ldots)=nA
\end{aligned}\] quae itaque summa semper fit integra per \(n\) divisibilis, quando omnes coëfficientes determinati in \(\varphi(t,\allowbreak u,\allowbreak v\ldots)\) sunt integri.

\Needspace{9\baselineskip}\begin{center}\textit{Theoria radicum aequationis \(x^n-1=0\) (ubi supponitur, \(n\) esse numerum primum).} \textit{Omittendo radicem \(1\), reliquae \((\Omega)\) continentur in aequatione \(X=x^{n-1}+x^{n-2}+\mathrm{etc.}+x+1=0\).} \textit{Functio \(X\) resolvi nequit in factores inferiores, in quibus omnes coëfficientes sint rationales.}\end{center}

\Needspace{6\baselineskip}\Article{341}
\textsc{Theorema.} \textit{Si functio \(X\) per functionem inferioris gradus} \[P=x^\lambda+Ax^{\lambda-1}+Bx^{\lambda-2}+\ldots+Kx+L\] \textit{est divisibilis, coëfficientes \(A,\allowbreak B\ldots L\) omnes integri esse nequeunt.}

\textit{Dem.} Sit \(X=PQ\), atque \(\mathfrak P\) complexus radicum aequationis \(P=0\), \(\mathfrak Q\) complexus radicum aequationis \(Q=0\), ita ut \(\Omega\) constet ex \(\mathfrak P\) et \(\mathfrak Q\) simul sumtis. Porro sit \(\mathfrak R\) complexus radicum ipsis \(\mathfrak P\) reciprocarum, \(\mathfrak S\) complexus radicum ipsis \(\mathfrak Q\) reciprocarum, sintque radices, quae continentur in \(\mathfrak R\), radices aequationis \(R=0\) (quam fieri \(x^\lambda+\frac KLx^{\lambda-1}+\mathrm{etc.}+\frac ALx+\frac1L=0\) facile perspicitur), eaeque quae continentur in \(\mathfrak S\) radices aequationis \(S=0\). Manifesto etiam radices \(\mathfrak R\) et \(\mathfrak S\) iunctae complexum \(\Omega\) efficient, ac erit \(RS=X\). Iam quatuor casus distinguimus.
\SourceLeaf{423}

I. Quando \(\mathfrak P\) convenit cum \(\mathfrak R\) adeoque \(P=R\). In hoc casu manifesto binae semper radices in \(\mathfrak P\) reciprocae erunt, adeoque \(P\) productum ex \(\frac12\lambda\) factoribus talibus duplicibus \(xx-2x\cos\omega+1\); quum talis factor sit \(=(x-\cos\omega)^2+\sin\omega^2\), facile perspicietur, \(P\) pro valore quocunque reali ipsius \(x\) necessario valorem realem positivum obtinere. Sint aequationes, quarum radices sunt quadrata, cubi, biquadrata \(\ldots\) potestates \(n-1^{tae}\) radicum in \(\mathfrak P\) resp. hae \(P^{\prime}=0\), \(P^{\prime\prime}=0,\allowbreak P^{\prime\prime\prime}=0,\allowbreak \ldots P^\nu=0\), sintque valores functionum \(P,\allowbreak P^{\prime},\allowbreak P^{\prime\prime}\ldots P^\nu\), quos obtinent statuendo \(x=1\), resp. \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\ldots p^\nu\), tunc per ante dicta \(p\) erit quantitas positiva et prorsus simili ratione etiam \(p^{\prime},\allowbreak p^{\prime\prime}\) etc. positivae erunt. Quum itaque \(p\) sit valor functionis \((1-t)(1-u)(1-v)\) etc., quem obtinet ponendo pro \(t,\allowbreak u,\allowbreak v\) etc. radices in \(\mathfrak P\); \(p^{\prime}\) valor eiusdem, statuendo pro \(t,\allowbreak u,\allowbreak v\) etc. quadrata illarum radicum etc., insuperque valor pro \(t=1,\allowbreak u=1,\allowbreak v=1\) etc. manifesto fiat \(=0\): summa \(p+p^{\prime}+p^{\prime\prime}\ldots+p^\nu\) erit integer per \(n\) divisibilis. Praeterea facile perspicietur, productum \(PP^{\prime} P^{\prime\prime}\ldots\) fieri \(=X^\lambda\), adeoque \(pp^{\prime} p^{\prime\prime}\ldots=n^\lambda\). Iam si omnes coëfficientes in \(P\) rationales essent, omnes quoque in \(P^{\prime},\allowbreak P^{\prime\prime}\) etc. per art. 338 rationales evaderent; per art. 42 autem cuncti hi coëfficientes necessario forent integri. Hinc etiam \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) etc. omnes integri forent, quorum productum quum sit \(n^\lambda\), multitudo vero \(n-1>\lambda\), necessario quidam ex ipsis (saltem \(n-1-\lambda\)) esse debebunt \(=1\), reliqui vero ipsi \(n\) vel potestati ipsius \(n\) aequales. Quodsi itaque \(g\) ex ipsis sunt \(=1\), summa \(p+p^{\prime}+\mathrm{etc.}\) manifesto erit \(\equiv g\ (\mathrm{mod.}\ n)\) adeoque certo per \(n\) non divisibilis. Quare suppositio consistere nequit.

II. Quando \(\mathfrak P\) et \(\mathfrak R\) non quidem coincidunt, attamen quasdam radices communes continent, sit \(\mathfrak T\) harum complexus atque \(T=0\) aequatio, cuius radices sunt. Tunc \(T\) erit divisor communis maximus functionum \(P,\allowbreak R\) (ut e theoria aequationum constat). Manifesto autem binae semper radices in \(\mathfrak T\) reciprocae erunt, unde per ante demonstrata omnes coëfficientes in \(T\) rationales esse nequeunt. Hoc vero certo eveniret, si omnes in \(P\) adeoque etiam omnes in \(R\) rationales essent, ut e natura operationis, divisorem comm. max. investigandi sponte sequitur. Quare suppositio est absurda.

III. Quando \(\mathfrak Q\) et \(\mathfrak S\) vel coincidunt, vel saltem radices communes implicant, prorsus eodem modo omnes coëfficientes in \(Q\) rationales esse nequeunt; fierent vero rationales, si omnes in \(P\) rationales essent; hoc itaque est impossibile.

IV. Si vero neque \(\mathfrak P\) cum \(\mathfrak R\), neque \(\mathfrak Q\) cum \(\mathfrak S\) ullam radicem commu\SourceLeaf{424}%
nem habet, omnes radices \(\mathfrak P\) necessario reperientur in \(\mathfrak S\), omnesque \(\mathfrak Q\) in \(\mathfrak R\), unde erit \(P=S\) et \(Q=R\). Quamobrem \(X=PQ\) erit productum ex \(P\) in \(R\) i. e. \[\begin{gathered}
\text{ex}\quad x^\lambda+Ax^{\lambda-1}\ldots+Kx+L\\
\text{in}\quad x^\lambda+\frac KLx^{\lambda-1}\ldots+\frac ALx+\frac1L
\end{gathered}\] unde statuendo \(x=1\), fit \[nL=(1+A\ldots+K+L)^2\] Iam si omnes coëfficientes in \(P\) rationales, adeoque per art. 42 etiam integri essent, \(L\) qui coëfficientem ultimum in \(X\) i. e. unitatem metiri debet, necessario foret \(=\pm1\), unde \(\pm n\) esset numerus quadratus. Quod quum hypothesi repugnet, suppositio consistere nequit.

Ex hoc itaque theoremate liquet, quomodocunque \(X\) in factores resolvatur, horum coëfficientes partim saltem irrationales fieri, adeoque aliter, quam per aequationem elevatam, determinari non posse.

\Needspace{9\baselineskip}\begin{center}\textit{Propositum disquisitionum sequentium declaratur.}\end{center}

\Needspace{6\baselineskip}\Article{342}
Propositum disquisitionum sequentium, quod paucis declaravisse haud inutile erit, eo tendit, ut \(X\) in factores continuo plures \textsc{gradatim} resolvatur, et quidem ita, ut horum coëfficientes per aequationes ordinis quam infimi determinentur, usque dum hoc modo ad factores simplices sive ad radices \(\Omega\) ipsas perveniatur. Scilicet ostendemus, si numerus \(n-1\) quomodocunque in factores integros \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\) etc. resolvatur (pro quibus singulis numeros primos accipere licet), \(X\) in \(\alpha\) factores \(\frac{n-1}{\alpha}\) dimensionum resolvi posse, quorum coëfficientes per aequationem \(\alpha^{\mathrm{ti}}\) gradus determinentur; singulos hos factores iterum in \(\varbeta\) alios \(\frac{n-1}{\alpha\varbeta}\) dimensionum adiumento aequationis \(\varbeta^{\mathrm{ti}}\) gradus etc., ita ut designante \(\nu\) multitudinem factorum \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\) etc. inventio radicum \(\Omega\) ad resolutionem \(\nu\) aequationum \(\alpha^{\mathrm{ti}},\allowbreak \varbeta^{\mathrm{ti}},\allowbreak \gamma^{\mathrm{ti}}\) etc. gradus reducatur. \textit{E. g.} pro \(n=17\), ubi \(n-1=2.2.2.2\), quatuor aequationes quadraticas solvere oportebit; pro \(n=73\) tres quadraticas duasque cubicas.

Quum in sequentibus persaepe tales potestates radicis \(r\) considerandae sint, quarum exponentes rursus sunt dignitates, huiusmodi expressiones autem non sine molestia typis describantur: ad facilitandam impressionem sequenti in po\SourceLeaf{425}%
sterum abbreviatione utemur. Pro \(r,\allowbreak rr,\allowbreak r^3\) etc. scribemus \([1],\allowbreak [2],\allowbreak [3]\) etc., generaliterque pro \(r^\lambda\), denotante \(\lambda\) integrum quemcunque, \([\lambda]\). Tales itaque expressiones penitus determinatae nondum sunt, sed fiunt, simulac pro \(r\) sive \([1]\) radix determinata ex \(\Omega\) accipitur. Erunt itaque generaliter \([\lambda],\allowbreak [\mu]\) aequales vel inaequales, prout \(\lambda,\allowbreak \mu\) secundum modulum \(n\) congrui sunt vel incongrui; porro \([0]=1;\allowbreak \ [\lambda].[\mu]=[\lambda+\mu];\allowbreak \ [\lambda]^\nu=[\lambda\nu]\); summa \([0]+[\lambda]+[2\lambda]\ldots+[(n-1)\lambda]\) vel \(0\) vel \(n\), prout \(\lambda\) per \(n\) non divisibilis est vel divisibilis.

\Needspace{9\baselineskip}\begin{center}\textit{Omnes radices \(\Omega\) in certas classes (periodos) distribuuntur.}\end{center}

\Needspace{6\baselineskip}\Article{343}
Si, pro modulo \(n\). \(g\) est numerus talis, qualem in Sect. III radicem primitivam diximus, \(n-1\) numeri \(1,\allowbreak g,\allowbreak gg\ldots g^{n-2}\) his \(1,\allowbreak 2,\allowbreak 3\ldots n-1\) secundum mod. \(n\) congrui erunt, etsi alio ordine, puta quivis numerus unius seriei congruum habebit in altera. Hinc sponte sequitur, radices \([1],\allowbreak [g],\allowbreak [gg]\ldots[g^{n-2}]\) cum \(\Omega\) coincidere; et prorsus simili modo generalius \[[\lambda],[\lambda g],[\lambda gg]\ldots[\lambda g^{n-2}]\quad\text{cum}\quad\Omega\] coincident, designante \(\lambda\) integrum quemcunque per \(n\) non divisibilem. Porro quum sit \(g^{n-1}\equiv1\ (\mathrm{mod.}\ n)\), nullo negotio perspicietur, duas radices \([\lambda g^\mu],\allowbreak [\lambda g^\nu]\) identicas vel diversas esse, prout \(\mu,\allowbreak \nu\) secundum \(n-1\) congrui sint vel incongrui. Si itaque \(G\) est alia radix primitiva, radices \([1],\allowbreak [g]\ldots[g^{n-2}]\) etiam cum his \([1],\allowbreak [G]\ldots[G^{n-2}]\) convenient, si ad ordinem non respicitur. Sed praeterea facile probatur, si \(e\) sit divisor ipsius \(n-1\), atque ponatur \(n-1=ef,\allowbreak \ g^e=h\), \(G^e=H\), etiam \(f\) numeros \(1,\allowbreak h,\allowbreak hh\ldots h^{f-1}\) his \(1,\allowbreak H,\allowbreak H^2\ldots H^{f-1}\) secundum \(n\) congruos esse (sine respectu ordinis). Supponamus enim \(G\equiv g^\omega\ (\mathrm{mod.}\ n)\) sitque \(\mu\) numerus arbitrarius positivus et \(<f\) atque \(\nu\) residuum minimum ipsius \(\mu\omega\ (\mathrm{mod.}\ f)\). Tunc erit \(\nu e\equiv\mu\omega e\ (\mathrm{mod.}\ n-1)\), hinc \(g^{\nu e}\equiv g^{\mu\omega e}\equiv G^{\mu e}\ (\mathrm{mod.}\ n)\), sive \(H^\mu\equiv h^\nu\), i. e. quivis numerus posterioris seriei \(1,\allowbreak H,\allowbreak H^2\) etc. congruum habebit in serie \(1,\allowbreak h,\allowbreak hh\ldots\), et perinde vice versa. — Hinc manifestum est, \(f\) radices \([1],\allowbreak [h],\allowbreak [hh]\ldots[h^{f-1}]\) identicas esse cum his \([1],\allowbreak [H],\allowbreak [H^2]\ldots[H^{f-1}]\), generaliusque eodem modo facile perspicietur, \[\begin{gathered}
[\lambda],[\lambda h],[\lambda hh]\ldots[\lambda h^{f-1}]\\
\text{cum}\quad[\lambda],[\lambda H],[\lambda H^2]\ldots[\lambda H^{f-1}]
\end{gathered}\] convenire. \textit{Aggregatum} talium \(f\) radicum \([\lambda]+[\lambda h]+\mathrm{etc.}+[\lambda h^{f-1}]\), quod, quum
\SourceLeaf{426}
non mutetur accipiendo pro \(g\) aliam radicem primitivam, tamquam independens a \(g\) considerandum est, per \((f;\allowbreak \lambda)\) designabimus; earundem radicum \textit{complexum} vocabimus \textit{periodum} \((f,\allowbreak \lambda)\), ubi ad radicum ordinem non respicitur\HistoricalNote{*)}{\normalfont Aggregatum in sequentibus etiam periodi valorem numericum vocare liceat, aut simpliciter periodum, ubi ambiguitas non metuenda.}. — In exhibenda tali periodo e re erit, singulas radices, e quibus constat, ad expressionem simplicissimam reducere, puta pro numeris \(\lambda,\allowbreak \lambda h,\allowbreak \lambda hh\) etc. residua minima sec. mod. \(n\) substituere, secundum quorum magnitudinem, si placet, etiam periodi partes ordinari poterunt.

\textit{E. g.} Pro \(n=19\), ubi \(2\) est radix primitiva, periodus \((6,\allowbreak 1)\) constat e radicibus \([1],\allowbreak [8],\allowbreak [64],\allowbreak [512],\allowbreak [4096],\allowbreak [32768]\), sive \([1],\allowbreak [7],\allowbreak [8],\allowbreak [11],\allowbreak [12],\allowbreak [18]\). Similiter periodus \((6,\allowbreak 2)\) constat ex \([2],\allowbreak [3],\allowbreak [5],\allowbreak [14],\allowbreak [16],\allowbreak [17]\). Periodus \((6,\allowbreak 3)\) cum praec. identica invenitur. Periodus \((6,\allowbreak 4)\) continet \([4],\allowbreak [6],\allowbreak [9],\allowbreak [10],\allowbreak [13],\allowbreak [15]\).

\Needspace{9\baselineskip}\begin{center}\textit{Varia theoremata de periodis radicum \(\Omega\).}\end{center}

\Needspace{6\baselineskip}\Article{344}
Circa huiusmodi periodos statim se offerunt observationes sequentes:

I. Quum sit \(\lambda h^f\equiv\lambda,\allowbreak \ \lambda h^{f+1}\equiv\lambda h\) etc. \((\mathrm{mod.}\ n)\), manifestum est, ex iisdem radicibus, e quibus constet \((f,\allowbreak \lambda)\), etiam constare \((f,\allowbreak \lambda h),\allowbreak (f,\allowbreak \lambda hh)\) etc.; generaliter itaque designante \([\lambda^{\prime}]\) radicem quamcunque ex \((f,\allowbreak \lambda)\), haec periodus cum \((f,\allowbreak \lambda^{\prime})\) omnino identica erit. Si itaque duae periodi ex aeque multis radicibus constantes (quales \textit{similes} dicemus) ullam radicem communem habent, manifesto identicae erunt. Quare fieri nequit, ut duae radices in aliqua periodo simul contineantur, in alia simili vero una earum tantum reperiatur; porro patet, si duae radices \([\lambda],\allowbreak [\lambda^{\prime}]\) ad eandem periodum \(f\) terminorum pertineant, valorem expr. \(\frac{\lambda^{\prime}}{\lambda}\ (\mathrm{mod.}\ n)\) alicui potestati ipsius \(h\) congruum esse, sive supponi posse \(\lambda^{\prime}\equiv\lambda g^{\nu e}\ (\mathrm{mod.}\ n)\).

II. Si \(f=n-1,\allowbreak \ e=1\), periodus \((f,\allowbreak 1)\) manifesto cum \(\Omega\) coincidit; in reliquis vero casibus \(\Omega\) ex \(e\) periodis \((f,\allowbreak 1),\allowbreak (f,\allowbreak g),\allowbreak (f,\allowbreak gg)\ldots(f,\allowbreak g^{e-1})\) compositus erit. Hae periodi itaque omnino inter se diversae erunt, patetque, quamvis aliam similem periodum \((f,\allowbreak \lambda)\) cum harum aliqua coincidere, siquidem \([\lambda]\) ad \(\Omega\) pertineat, i. e. si \(\lambda\) per \(n\) non divisibilis sit. Periodus \((f,\allowbreak 0)\) autem aut \((f,\allowbreak kn)\) manifesto ex \(f\) unitatibus est composita. Aeque facile perspicitur.
\SourceLeaf{427}
si \(\lambda\) sit numerus quicunque per \(n\) non divisibilis, etiam complexum \(e\) periodorum \((f,\allowbreak \lambda),\allowbreak (f,\allowbreak \lambda g),\allowbreak (f,\allowbreak \lambda gg)\ldots(f,\allowbreak \lambda g^{e-1})\) cum \(\Omega\) convenire. — Ita \textit{e. g.} pro \(n=19,\allowbreak \ f=6\), \(\Omega\) constat e tribus periodis \((6,\allowbreak 1),\allowbreak (6,\allowbreak 2),\allowbreak (6,\allowbreak 4)\), ad quarum aliquam quaevis alia similis, praeter \((6,\allowbreak 0)\) reducitur.

III. Si \(n-1\) est productum e tribus numeris positivis \(a,\allowbreak b,\allowbreak c\), manifestum est, quamvis periodum \(bc\) terminorum ex \(b\) periodis \(c\) terminorum compositam esse, puta \((bc,\allowbreak \lambda)\) ex \((c,\allowbreak \lambda),\allowbreak (c,\allowbreak \lambda g^a),\allowbreak (c,\allowbreak \lambda g^{2a})\ldots(c,\allowbreak \lambda g^{ab-a})\), unde hae sub illa contentae dicentur. Ita pro \(n=19\) periodus \((6,\allowbreak 1)\) constat e tribus \((2,\allowbreak 1),\allowbreak (2,\allowbreak 8),\allowbreak (2,\allowbreak 7)\), quarum prima continet radices \(r,\allowbreak r^{18}\); secunda \(r^8,\allowbreak r^{11}\); tertia \(r^7,\allowbreak r^{12}\).

\Needspace{6\baselineskip}\Article{345}
\textsc{Theorema.} \textit{Sint \((f,\allowbreak \lambda),\allowbreak (f,\allowbreak \mu)\) duae periodi similes, identicae aut diversae,} \textit{constetque \((f,\allowbreak \lambda)\) e radicibus \([\lambda],\allowbreak [\lambda^{\prime}],\allowbreak [\lambda^{\prime\prime}]\) etc. Tunc productum ex \((f,\allowbreak \lambda)\) in \((f,\allowbreak \mu)\)} \textit{erit aggregatum \(f\) periodorum similium puta} \[=(f,\lambda+\mu)+(f,\lambda^{\prime}+\mu)+(f,\lambda^{\prime\prime}+\mu)+\mathrm{etc.}=W\]

\textit{Dem.} Sit ut supra \(n-1=ef\); \(g\) radix primitiva pro modulo \(n\), atque \(h=g^e\), unde per praecedentia erit \((f,\allowbreak \lambda)=(f,\allowbreak \lambda h)=(f,\allowbreak \lambda hh)\) etc. Hinc productum quaesitum erit \[=[\mu].(f,\lambda)+[\mu h].(f,\lambda h)+[\mu hh].(f,\lambda hh)+\mathrm{etc.}\] adeoque \[\begin{array}{@{}l@{\;}l@{\;}l@{}}
=[\lambda+\mu]&+[\lambda h+\mu]&\ldots+[\lambda h^{f-1}+\mu]\\
+[\lambda h+\mu h]&+[\lambda hh+\mu h]&\ldots+[\lambda h^f+\mu h]\\
+[\lambda hh+\mu hh]&+[\lambda h^3+\mu hh]&\ldots+[\lambda h^{f+1}+\mu hh]\ \mathrm{etc.}
\end{array}\] quae expressio omnino \(ff\) radices continet. Quodsi hic singulae columnae verticales seorsim in summam colliguntur, manifesto prodit \[(f,\lambda+\mu)+(f,\lambda h+\mu)+\ldots+(f,\lambda h^{f-1}+\mu)\] quam expressionem cum \(W\) convenire nullo negotio perspicitur, quum numeri \(\lambda,\allowbreak \lambda^{\prime},\allowbreak \lambda^{\prime\prime}\) etc. per hyp. ipsis \(\lambda,\allowbreak \lambda h,\allowbreak \lambda hh\ldots\lambda h^{f-1}\) secundum modulum \(n\) congrui esse debeant (quonam ordine hic nihil interest) adeoque etiam \[\begin{gathered}
\lambda+\mu,\ \lambda^{\prime}+\mu,\ \lambda^{\prime\prime}+\mu\quad\mathrm{etc.}\quad\text{ipsis}\\
\lambda+\mu,\ \lambda h+\mu,\ \lambda hh+\mu\ldots\lambda h^{f-1}+\mu.\quad\textit{Q. E. D.}
\end{gathered}\]
\SourceLeaf{428}

Huic theoremati adiungimus corollaria sequentia:

I. Designante \(k\) integrum quemcunque, productum ex \((f,\allowbreak k\lambda)\) in \((f,\allowbreak k\mu)\) erit \[=(f,k(\lambda+\mu))+(f,k(\lambda^{\prime}+\mu))+(f,k(\lambda^{\prime\prime}+\mu))+\text{etc.}\]

II. Quum singulae partes, e quibus \(W\) constat, vel cum aggregato \((f,\allowbreak 0)\), quod est \(=f\), vel cum aliquo ex his \((f,\allowbreak 1),\allowbreak \ (f,\allowbreak g),\allowbreak \ (f,\allowbreak gg)\ldots(f,\allowbreak g^{e-1})\) conveniant, \(W\) ad formam sequentem reduci poterit \[\begin{aligned}
W=af+b(f,1)+b^{\prime}(f,g)&+b^{\prime\prime}(f,gg)\\
&+\ldots+b^\varepsilon(f,g^{e-1})
\end{aligned}\] ubi coëfficientes \(a,\allowbreak b,\allowbreak b^{\prime}\) etc. erunt integri positivi (sive etiam quidam \(=0\)): porro patet, productum ex \((f,\allowbreak k\lambda)\) in \((f,\allowbreak k\mu)\) tunc fieri \[=af+b(f,k)+b^{\prime}(f,kg)+\ldots+b^\varepsilon(f,kg^{e-1})\] Ita \textit{e. g.} pro \(n=19\) productum ex aggregato \((6.1)\) in se ipsum, sive quadratum huius aggregati fit \(=(6,\allowbreak 2)+(6,\allowbreak 8)+(6,\allowbreak 9)+(6.12)+(6,\allowbreak 13)+(6,\allowbreak 19)=6+2(6,\allowbreak 1)+(6,\allowbreak 2)+2(6,\allowbreak 4).\)

III. Quum productum ex singulis partibus ipsius \(W\) in periodum similem \((f,\allowbreak \nu)\) ad formam analogam reduci possit, manifestum est, etiam productum e tribus periodis \((f,\allowbreak \lambda).(f,\allowbreak \mu).(f,\allowbreak \nu)\) per \(cf+d(f,\allowbreak 1)\ldots+d^\varepsilon(f,\allowbreak g^{e-1})\) exhiberi posse, et coëfficientes \(c,\allowbreak d\) etc. integros ac positivos (sive \(=0\)) evadere, insuperque pro valore quocunque integro ipsius \(k\) fieri \[(f,k\lambda).(f,k\mu).(f,k\nu)=cf+d(f,k)+d^{\prime}(f,kg)+\text{etc.}\] Perinde hoc theorema ad producta e periodis similibus quotcunque extenditur nihilque interest, sive hae periodi omnes diversae sint, sive partim aut cunctae identicae.

IV. Hinc colligitur, si in functione quacunque algebraica rationali integra \(F=\varphi(t,\allowbreak u,\allowbreak v\ldots)\) pro indeterminatis \(t,\allowbreak u,\allowbreak v\) etc. resp. substituantur periodi similes \((f,\allowbreak \lambda),\allowbreak (f,\allowbreak \mu),\allowbreak (f,\allowbreak \nu)\) etc., eius valorem ad formam \[A+B(f,1)+B^{\prime}(f,g)+B^{\prime\prime}(f,gg)+\ldots+B^\varepsilon(f,g^{e-1})\] reducibilem esse, coëfficientesque \(A,\allowbreak B,\allowbreak B^{\prime}\) etc. omnes integros fieri, si omnes coëfficientes determinati in \(F\) sint integri; si vero postea pro \(t,\allowbreak u,\allowbreak v\) etc. resp.
\SourceLeaf{429}
substituantur \((f,\allowbreak k\lambda),\allowbreak (f,\allowbreak k\mu),\allowbreak (f,\allowbreak k\nu)\) etc. valorem ipsius \(F\) reduci ad \(A+B(f,\allowbreak k)+B^{\prime}(f,\allowbreak kg)+\text{etc.}\)

\Needspace{6\baselineskip}\Article{346}
\textsc{Theorema.} \textit{Supponendo, \(\lambda\) esse numerum per \(n\) non divisibilem, et scribendo} \textit{brevitatis ergo \(p\) pro \((f,\allowbreak \lambda)\), quaevis alia similis periodus \((f,\allowbreak \mu)\), ubi etiam \(\mu\) per \(n\)} \textit{non divisibilis supponitur, reduci poterit sub formam talem} \[\alpha+\beta p+\gamma pp+\ldots+\theta p^{e-1}\] \textit{ita ut coëfficientes \(\alpha,\allowbreak \beta\) etc. sint quantitates determinatae rationales.}

\textit{Dem.} Designentur ad abbreviandum periodi \((f,\allowbreak \lambda g),\allowbreak (f,\allowbreak \lambda gg),\allowbreak (f,\allowbreak \lambda g^3)\) etc. usque ad \((f,\allowbreak \lambda g^{e-1})\), quarum multitudo est \(e-1\), et cum quarum aliqua \((f,\allowbreak \mu)\) necessario conveniet, per \(p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime\prime\prime}\) etc. Habebitur itaque statim aequatio \[0=1+p+p^{\prime}+p^{\prime\prime}+p^{\prime\prime\prime}+\text{etc.}\quad\mathinner{\ldotp\ \ldotp\ \ldotp\ \ldotp\ \ldotp}\quad(\mathrm I)\] evolvendo autem secundum praecepta art. praec. valores potestatum ipsius \(p\) usque ad \(e-1^{\mathrm{tam}}\), \(e-2\) aliae tales promanabunt. \[\begin{aligned}0&=pp+A+ap+a^{\prime} p^{\prime}+a^{\prime\prime} p^{\prime\prime}+a^{\prime\prime\prime} p^{\prime\prime\prime}+\text{etc.}\quad\mathinner{\ldotp\ \ldotp}\quad(\mathrm{II})\\0&=p^3+B+bp+b^{\prime} p^{\prime}+b^{\prime\prime} p^{\prime\prime}+b^{\prime\prime\prime} p^{\prime\prime\prime}+\text{etc.}\quad\mathinner{\ldotp\ \ldotp}\quad(\mathrm{III})\\0&=p^4+C+cp+c^{\prime} p^{\prime}+c^{\prime\prime} p^{\prime\prime}+c^{\prime\prime\prime} p^{\prime\prime\prime}+\text{etc.}\quad\mathinner{\ldotp\ \ldotp}\quad(\mathrm{IV})\quad\text{etc.}\end{aligned}\] ubi omnes coëfficientes \(A,\allowbreak a,\allowbreak a^{\prime}\) etc. \(B,\allowbreak b,\allowbreak b^{\prime}\) etc. etc. erunt integri, atque, quod probe notandum est et ex art. praec. sponte sequitur, a \(\lambda\) omnino independentes; \textit{i. e.} eaedem aequationes etiamnum valebunt, quicunque alius valor ipsi \(\lambda\) tribuatur; haec annotatio manifesto etiam ad aequ. I extenditur, si modo \(\lambda\) per \(n\) non divisibilis accipiatur. --- Supponamus \((f,\allowbreak \mu)=p^{\prime}\); facillime enim perspicietur, si \((f,\allowbreak \mu)\) cum alia periodo ex \(p^{\prime\prime},\allowbreak p^{\prime\prime\prime}\) etc. conveniat, ratiocinia sequentibus prorsus analoga adhiberi posse. Quum multitudo aequationum I, II, III etc. sit \(e-1\), quantitates \(p^{\prime\prime},\allowbreak p^{\prime\prime\prime}\) etc., quarum multitudo \(=e-2\), per methodos notas inde eliminari possunt, ita ut prodeat aequatio talis \((Z)\) ab ipsis libera \[0=\mathfrak A+\mathfrak Bp+\mathfrak Cpp+\text{etc.}+\mathfrak Mp^{e-1}+\mathfrak Np^{\prime}\] quod ita fieri poterit, ut omnes coëfficientes \(\mathfrak A,\allowbreak \mathfrak B\ldots\mathfrak N\) sint integri atque certe non omnes \(=0\). Iam si hic non est \(\mathfrak N=0\), protinus liquet, \(p^{\prime}\) inde ita, ut in
\SourceLeaf{430}
theoremate enuntiatum est, determinari. Superest itaque, ut demonstremus, \(\mathfrak N=0\) fieri non posse.

Supponendo esse \(\mathfrak N=0\), aequatio \(Z\) fit \(\mathfrak Mp^{e-1}+\text{etc.}+\mathfrak Bp+\mathfrak A=0\), cui, quum ultra gradum \(e-1^{\mathrm{tum}}\) certo non ascendat, plures quam \(e-1\) valores diversi ipsius \(p\) satisfacere nequeunt. At quum aequationes, e quibus \(Z\) deducta fuit, a \(\lambda\) sint independentes, liquet, etiam \(Z\) a \(\lambda\) non pendere, sive locum habere, quicunque integer per \(n\) non divisibilis pro \(\lambda\) accipiatur. Quare aequ. \(Z\) satisfiet, cuicunque ex \(e\) aggregatis \((f,\allowbreak 1),\allowbreak (f,\allowbreak g),\allowbreak (f,\allowbreak gg)\ldots(f,\allowbreak g^{e-1})\) aequalis statuatur \(p\), unde sponte sequitur, haec aggregata omnia inaequalia esse non posse, sed ad minimum duo inter se aequalia esse debere. Contineat unum e duobus talibus aggregatis aequalibus radices \([\zeta],\allowbreak [\zeta^{\prime}],\allowbreak [\zeta^{\prime\prime}]\) etc., alterum has \([\eta],\allowbreak [\eta^{\prime}],\allowbreak [\eta^{\prime\prime}]\) etc., supponamusque (quod licet), omnes numeros \(\zeta,\allowbreak \zeta^{\prime},\allowbreak \zeta^{\prime\prime}\) etc., \(\eta,\allowbreak \eta^{\prime},\allowbreak \eta^{\prime\prime}\) etc. esse positivos et \(<n\); manifesto omnes etiam diversi erunt, nullusque \(=0\). Designetur functio \[x^\zeta+x^{\zeta^{\prime}}+x^{\zeta^{\prime\prime}}+\text{etc.}-x^\eta-x^{\eta^{\prime}}-x^{\eta^{\prime\prime}}-\text{etc.}\] cuius terminus summus non ultra \(x^{n-1}\) ascendet, per \(Y\), patetque fieri \(Y=0\), si statuatur \(x=[1]\); hinc \(Y\) implicabit factorem \(x-[1]\), quem cum functione in praec. per \(X\) denotata \textit{communem} habebit; hoc vero absurdum esse, facile monstrari poterit. Si enim \(Y\) cum \(X\) ullum factorem communem haberet, divisor communis \textit{maximus} functionum \(X,\allowbreak Y\) (quem certo usque ad \(n-1\) dimensiones ascendere non posse iam inde patet, quod \(Y\) per \(x\) est divisibilis), omnes coëfficientes suos rationales haberet, ut e natura operationum, divisorem communem maximum duarum talium functionum investigandi, quarum coëfficientes omnes sunt rationales, sponte sequitur. Sed in art. 341 ostendimus, \(X\) implicare non posse factorem pauciorum quam \(n-1\) dimensionum, cuius coëfficientes omnes sint rationales: quamobrem suppositio, esse \(\mathfrak N=0\), consistere nequit.

\textit{Ex.} Pro \(n=19,\allowbreak \ f=6\). fit \(pp=6+2p+p^{\prime}+2p^{\prime\prime}\), unde et ex \(0=1+p+p^{\prime}+p^{\prime\prime}\) deducitur \(p^{\prime}=4-pp,\allowbreak \ p^{\prime\prime}=-5-p+pp\). Quare \[\begin{aligned}(6,2)&=4-(6,1)^2,\ &(6,4)&=-5-(6,1)+(6,1)^2\\(6,\allowbreak 4)&=4-(6,\allowbreak 2)^2,\allowbreak \ &(6.1)&=-5-(6,\allowbreak 2)+(6,\allowbreak 2)^2\\(6,\allowbreak 1)&=4-(6,\allowbreak 4)^2,\allowbreak \ &(6,\allowbreak 2)&=-5-(6,\allowbreak 4)+(6,\allowbreak 4)^2\end{aligned}\]
\SourceLeaf{431}

\Needspace{6\baselineskip}\Article{347}
\textsc{Theorema.} \textit{Si \(F=\varphi(t,\allowbreak u.v\ldots)\) est functio invariabilis\HistoricalNote{*)}{\normalfont Functiones invariabiles eas vocari constat, quibus omnes indeterminatae eodem modo insunt, sive clarius, quae non mutantur, quomodocunque indeterminatae inter se permutentur; cuiusmodi sunt \textit{e. g.} summa omnium, productum ex omnibus, summa productorum e binis etc.} algebraica} \textit{rationalis integra \(f\) indeterminatarum \(t,\allowbreak u,\allowbreak v\) etc., atque substituendo pro his \(f\) radices in periodo \((f,\allowbreak \lambda)\) contentas, valor ipsius \(F\) per praecepta art. 340 ad formam} \[A+A^{\prime}[1]+A^{\prime\prime}[2]+\text{etc.}=W\] \textit{reducitur: radices quae in hac expressione ad eandem periodum quamcunque \(f\) terminorum pertinent, coëfficientes aequales habebunt.}

\textit{Dem.} Sint \([p],\allowbreak [q]\) duae radices ad unam eandemque periodum pertinentes, supponanturque \(p,\allowbreak q\) positivi et minores quam \(n\), ita ut demonstrare oporteat, \([p]\) et \([q]\) in \(W\) eundem coëfficientem habere. Sit \(q\equiv pg^{\nu e}\ (\mathrm{mod.}\ n)\); sint porro radices in \((f,\allowbreak \lambda)\) contentae \([\lambda],\allowbreak [\lambda^{\prime}],\allowbreak [\lambda^{\prime\prime}]\) etc., ubi numeros \(\lambda,\allowbreak \lambda^{\prime},\allowbreak \lambda^{\prime\prime}\) etc. positivos et minores quam \(n\) supponimus; denique sint residua minima positiva numerorum \(\lambda g^{\nu e},\allowbreak \lambda^{\prime} g^{\nu e},\allowbreak \lambda^{\prime\prime} g^{\nu e}\) etc., secundum modulum \(n\), haec \(\mu,\allowbreak \mu^{\prime},\allowbreak \mu^{\prime\prime}\) etc., quae manifesto cum numeris \(\lambda,\allowbreak \lambda^{\prime},\allowbreak \lambda^{\prime\prime}\) etc. identica erunt, etsi ordine transposito. Iam ex art. 340 patet, \[\varphi([\lambda g^{\nu e}],[\lambda^{\prime} g^{\nu e}],[\lambda^{\prime\prime} g^{\nu e}]\ldots)=(\mathrm I)\] reduci ad \[\begin{gathered}
A+A^{\prime}[g^{\nu e}]+A^{\prime\prime}[2g^{\nu e}]+\mathrm{etc.}\\
\text{aut ad}\quad A+A^{\prime}[\theta]+A^{\prime\prime}[\theta^{\prime}]+\mathrm{etc.}=(W^{\prime})
\end{gathered}\] designando per \(\theta,\allowbreak \theta^{\prime}\) etc. residua minima numerorum \(g^{\nu e},\allowbreak 2g^{\nu e}\) etc. secundum modulum \(n\), unde manifestum est, \([q]\) habere eundem coëfficientem in \((W^{\prime})\), quem \([p]\) habeat in \((W)\). Sed nullo negotio perspicitur, ex evolutione expressionis \((\mathrm I)\) idem provenire atque ex evolutione huius \(\varphi([\mu],\allowbreak [\mu^{\prime}].[\mu^{\prime\prime}]\ \text{etc.})\), quoniam \(\mu\equiv\lambda g^{\nu e},\allowbreak \mu^{\prime}\equiv\lambda^{\prime} g^{\nu e}\) etc. \(\ (\mathrm{mod.}\ n)\); haec vero expressio idem producit ac haec \(\varphi([\lambda],\allowbreak [\lambda^{\prime}],\allowbreak [\lambda^{\prime\prime}]\ \text{etc.})\), quoniam numeri \(\mu,\allowbreak \mu^{\prime},\allowbreak \mu^{\prime\prime}\) etc. ordine tantum ab his \(\lambda,\allowbreak \lambda^{\prime},\allowbreak \lambda^{\prime\prime}\) etc. discrepant, cuius in functione invariabili nihil interest. Hinc colligitur, \(W^{\prime}\) omnino identicam fore cum \(W\); quamobrem radix \([q]\) eundem coëfficientem in \(W\) habebit ut \([p]\). \textit{Q. E. D.}

Hinc manifestum est, \(W\) reduci posse sub formam
\SourceLeaf{432}
\[A+a(f,1)+a^{\prime}(f,g)+a^{\prime\prime}(f,gg)\ldots+a^\varepsilon(f,g^{e-1})\] ita ut coëfficientes \(A,\allowbreak a\ldots a^\varepsilon\) sint quantitates determinatae, quae insuper integri erunt, si omnes coëfficientes rationales in \(F\) sunt integri. — Ita \textit{e. g.} si \(n=19\), \(f=6,\allowbreak \ \lambda=1\), atque functio \(\varphi\) designat aggregatum productorum e binis indeterminatis, eius valor reducitur ad \(3+(6,1)+(6,4)\).

Porro facile perspicietur, si postea pro \(t,\allowbreak u,\allowbreak v\) etc. radices ex alia periodo \((f,k\lambda)\) substituantur, valorem ipsius \(F\) fieri \[A+a(f,k)+a^{\prime}(f,kg)+a^{\prime\prime}(f,kgg)+\text{etc.}\]

\Needspace{6\baselineskip}\Article{348}
Quum in aequatione quacunque \[x^f-\alpha x^{f-1}+\beta x^{f-2}-\gamma x^{f-3}\ldots=0\] coëfficientes \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. sint functiones invariabiles radicum, puta \(\alpha\) summa omnium, \(\beta\) summa productorum e binis, \(\gamma\) summa productorum e ternis etc.: in aequatione, cuius radices sunt radices in periodo \((f,\lambda)\) contentae, coëfficiens primus erit \(=(f,\lambda)\), singuli reliqui vero sub formam talem \[A+a(f,1)+a^{\prime}(f,g)\ldots+a^\varepsilon(f,g^{e-1})\] reduci poterunt, ubi omnes \(A,\allowbreak a,\allowbreak a^{\prime}\) etc. erunt integri; praetereaque patet, aequationem, cuius radices sint radices in quacunque alia periodo \((f,k\lambda)\) contentae, ex illa derivari, si in singulis coëfficientibus pro \((f,1)\) substituitur \((f,k)\); pro \((f,g),\allowbreak (f,kg)\) et generaliter pro \((f,p),\allowbreak (f,kp)\). Hoc itaque modo assignari poterunt \(e\) aequationes \(z=0,\allowbreak z^{\prime}=0,\allowbreak z^{\prime\prime}=0\) etc., quarum radices sint radices contentae in \((f,1)\), in \((f,g)\), \((f,gg)\) etc., quamprimum \(e\) aggregata \((f,1),\allowbreak (f,g),\allowbreak (f,gg)\) etc. innotuerunt, aut potius quamprimum \textit{unum} quodcunque eorum inventum est, quoniam per art. 346 ex uno omnia reliqua rationaliter deducere licet. Quo pacto simul functio \(X\) in \(e\) factores \(f\) dimensionum resoluta habetur: productum enim e functionibus \(z,\allowbreak z^{\prime},\allowbreak z^{\prime\prime}\) etc. manifesto erit \(=X\).

\textit{Ex.} Pro \(n=19\) summa omnium radicum in periodo \((6,1)\) est \(=(6,1)=\alpha\); summa productorum e binis fit \(=3+(6,1)+(6,4)=\beta\); similiter
\SourceLeaf{433}
summa productorum e ternis invenitur \(=2+2(6,1)+(6,2)=\gamma\); summa productorum e quaternis \(=3+(6,1)+(6,4)=\delta\); summa productorum e quinis \(=(6,1)=\varepsilon\); productum ex omnibus \(=1\); quare aequatio \[z=x^6-\alpha x^5+\beta x^4-\gamma x^3+\delta xx-\varepsilon x+1=0\] omnes radices in \((6,1)\) contentas complectitur. Quodsi in coëfficientibus \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. pro \((6,1),\allowbreak (6,2),\allowbreak (6,4)\) resp. substituantur \((6,2),\allowbreak (6,4),\allowbreak (6,1)\), prodibit aequatio \(z^{\prime}=0\), quae radices in \((6,2)\) complectetur; et si eadem commutatio hic denuo applicatur, habebitur aequatio \(z^{\prime\prime}=0\), radices in \((6,4)\) complectens, productumque \(zz^{\prime}z^{\prime\prime}\) erit \(=X\).

\Needspace{6\baselineskip}\Article{349}
Plerumque commodius est, praesertim quoties \(f\) est numerus magnus, coëfficientes \(\beta,\allowbreak \gamma\) etc. secundum theorema Newtonianum e summis potestatum radicum deducere. Scilicet sponte patet, summam quadratorum radicum in \((f,\lambda)\) contentarum esse \(=(f,2\lambda)\), summam cuborum \(=(f,3\lambda)\) etc. Scribendo itaque brevitatis caussa pro \((f,\lambda),\allowbreak (f,2\lambda),\allowbreak (f,3\lambda)\), etc. \(q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime}\) etc. erit \[\alpha=q,\quad 2\beta=\alpha q-q^{\prime},\quad 3\gamma=\beta q-\alpha q^{\prime}+q^{\prime\prime}\quad\text{etc.}\] ubi producta e duabus periodis per art. 345 statim in summas periodorum sunt convertenda. Ita in exemplo nostro, scribendo pro \((6,1),\allowbreak (6,2),\allowbreak (6,4)\) resp. \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) fiunt \(q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime},\allowbreak q^{\prime\prime\prime},\allowbreak q^{\prime\prime\prime\prime},\allowbreak q^{\prime\prime\prime\prime\prime}\) resp. \(=p,\allowbreak p^{\prime},\allowbreak p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\); hinc \[\begin{aligned}
\alpha&=p,\quad2\beta=pp-p^{\prime}=6+2p+2p^{\prime\prime}\\
3\gamma&=(3+p+p^{\prime\prime})p-pp^{\prime}+p^{\prime}=6+6p+3p^{\prime}\\
4\delta&=(2+2p+p^{\prime})p-(3+p+p^{\prime\prime})p^{\prime}\\
&\qquad+pp^{\prime}-p^{\prime\prime}=12+4p+4p^{\prime\prime}\quad\mathrm{etc.}
\end{aligned}\] Ceterum sufficit semissem coëfficientium tantum hoc modo computare; etenim non difficile probatur, ultimos ordine inverso primis vel aequales esse, puta ultimum \(=1\), penultimum \(=\alpha\), antepenultimum \(=\beta\) etc., vel ex iisdem resp. deduci, si pro \((f,1),\allowbreak (f,g)\) etc. substituantur \((f,-1),\allowbreak (f,-g)\) etc. sive \((f,n-1)\), \((f,n-g)\) etc. Casus prior locum habet, quando \(f\) est par; posterior, quando \(f\) impar; coëfficiens ultimus autem semper fit \(=1\). Fundamentum huius rei innititur theoremati art. 79; sed brevitatis caussa huic argumento non immoramur.
\SourceLeaf{434}

\Needspace{6\baselineskip}\Article{350}
\textsc{Theorema.} \textit{Sit \(n-1\) productum e tribus integris positivis \(\alpha,\allowbreak \beta,\allowbreak \gamma\); constet} \textit{periodus \((\beta\gamma,\lambda)\), quae est \(\beta\gamma\) terminorum, ex \(\beta\) periodis minoribus \(\gamma\) terminorum} \textit{his \((\gamma,\lambda).(\gamma,\lambda^{\prime}),\allowbreak (\gamma,\lambda^{\prime\prime})\) etc., supponamusque, si in functione \(\beta\) indeterminatarum,} \textit{similiter affecta ut in art. 347, puta in \(F=\varphi(t,u,v\ldots)\) pro indeterminatis \(t,\allowbreak u,\allowbreak v\) etc.} \textit{substituantur aggregata \((\gamma,\lambda),\allowbreak (\gamma,\lambda^{\prime}),\allowbreak (\gamma,\lambda^{\prime\prime})\) etc. resp., eius valorem per praecepta} \textit{art. 345. IV reduci ad} \[\begin{aligned}
A+a(\gamma,1)+a^{\prime}(\gamma,g)&\ldots+a^\zeta(\gamma,g^{\alpha\beta-\alpha})\\
&\ldots+a^\theta(\gamma,g^{\alpha\beta-1})=W
\end{aligned}\] \textit{Tum dico, si \(F\) sit functio invariabilis, eas periodos in \(W\), quae sub eadem periodo} \textit{\(\beta\gamma\) terminorum contentae sint, \textit{i. e.} generaliter tales \((\gamma,g^\mu)\) et \((\gamma,g^{\alpha\nu+\mu})\), designante} \textit{\(\nu\) integrum quemcunque, coëfficientes eosdem habituras esse.}

\textit{Dem.} Quum periodus \((\beta\gamma,\lambda g^\alpha)\) identica sit cum hac \((\beta\gamma,\lambda)\), minores hae \((\gamma,\lambda g^\alpha),\allowbreak (\gamma,\lambda^{\prime}g^\alpha),\allowbreak (\gamma,\lambda^{\prime\prime}g^\alpha)\) etc., e quibus manifesto prior constat, necessario cum iis convenient, e quibus posterior constat, etsi alio ordine. Quodsi itaque, illis pro \(t,\allowbreak u,\allowbreak v\) etc. resp. substitutis, \(F\) in \(W^{\prime}\) transire supponitur, \(W^{\prime}\) coincidet cum \(W\). At per art. 347 erit \[\begin{aligned}
W^{\prime}&=A+a(\gamma,g^\alpha)+a^{\prime}(\gamma,g^{\alpha+1})\\
&\qquad\ldots+a^\zeta(\gamma,g^{\alpha\beta})\ldots+a^\theta(\gamma,g^{\alpha\beta+\alpha-1})\\
&=A+a(\gamma,g^\alpha)+a^{\prime}(\gamma,g^{\alpha+1})\\
&\qquad\ldots+a^\zeta(\gamma,1)\ldots+a^\theta(\gamma,g^{\alpha-1})
\end{aligned}\] quare quum haec expressio cum \(W\) convenire debeat, coëfficiens primus, secundus, tertius etc. in \(W\) (incipiendo ab \(a\)) necessario conveniet cum \(\alpha+1^{\mathrm{to}},\allowbreak \alpha+2^{\mathrm{to}},\allowbreak \alpha+3^{\mathrm{to}}\) etc., unde nullo negotio concluditur, generaliter coëfficientes periodorum \((\gamma,g^\mu),\allowbreak (\gamma,g^{\alpha+\mu}),\allowbreak (\gamma,g^{2\alpha+\mu})\ldots(\gamma,g^{\nu\alpha+\mu})\), qui sunt \(\mu+1^{\mathrm{tus}},\allowbreak \alpha+\mu+1^{\mathrm{tus}},\allowbreak 2\alpha+\mu+1^{\mathrm{tus}}\ldots\nu\alpha+\mu+1^{\mathrm{tus}}\), inter se convenire debere. \textit{Q. E. D.}

Hinc manifestum est, \(W\) reduci posse ad formam \[A+a(\beta\gamma,1)+a^{\prime}(\beta\gamma,g)\ldots+a^\varepsilon(\beta\gamma,g^{\alpha-1})\] ubi omnes coëfficientes \(A,\allowbreak a\) etc. integri erunt, si omnes coëfficientes determinati in \(F\) sunt integri. Porro facile perspicietur, si postea pro indeterminatis in \(F\) substituantur \(\beta\) periodi \(\gamma\) terminorum in alia periodo \(\beta\gamma\) terminorum, puta in \((\beta\gamma,\lambda k)\) contentae, quae manifesto erunt \((\gamma,\lambda k),\allowbreak (\gamma,\lambda^{\prime}k),\allowbreak (\gamma,\lambda^{\prime\prime}k)\) etc., valorem inde prodeuntem fore \(A+a(\beta\gamma,k)+a^{\prime}(\beta\gamma,gk)\ldots+a^\varepsilon(\beta\gamma,g^{\alpha-1}k)\).
\SourceLeaf{435}

Ceterum patet, theorema ad eum quoque casum extendi posse, ubi \(\alpha=1\), sive \(\varbeta\gamma=n-1\); scilicet hic \textit{omnes} coëfficientes in \(W\) aequales erunt, unde \(W\) reducetur sub formam \(A+a(\varbeta\gamma,1)\).

\Needspace{6\baselineskip}\Article{351}
Retentis itaque omnibus signis art. praec., manifestum est, singulos coëfficientes aequationis, cuius radices sunt \(\varbeta\) aggregata \((\gamma,\lambda),\allowbreak (\gamma,\lambda^{\prime}),\allowbreak (\gamma,\lambda^{\prime\prime})\) etc., sub formam talem \[A+a(\varbeta\gamma,1)+a^{\prime}(\varbeta\gamma,g)\ldots+a^\varepsilon(\varbeta\gamma,g^{\alpha-1})\] reduci posse, atque numeros \(A,\allowbreak a\) etc. omnes fieri integros; aequationem autem, cuius radices sint \(\varbeta\) periodi \(\gamma\) terminorum in alia periodo \((\varbeta\gamma,k\lambda)\) contentae, ex illa derivari, si ubique in coëfficientibus pro qualibet periodo \((\varbeta\gamma,\mu)\) substituatur \((\varbeta\gamma,k\mu)\). Si igitur \(\alpha=1\), omnes \(\varbeta\) periodi \(\gamma\) terminorum determinabuntur per aequationem \(\varbeta^{\mathrm{ti}}\) gradus, cuius singuli coëfficientes sub formam \(A+a(\varbeta\gamma,1)\) rediguntur, \textit{adeoque sunt quantitates cognitae}, quoniam \((\varbeta\gamma,1)=(n-1,1)=-1\). Si vero \(\alpha>1\), coëfficientes aequationis, cuius radices sunt omnes periodi \(\gamma\) terminorum in aliqua periodo data \(\varbeta\gamma\) terminorum contentae, quantitates cognitae erunt, simulac valores numerici omnium \(\alpha\) periodorum \(\varbeta\gamma\) terminorum innotuerunt. — Ceterum calculus coëfficientium harum aequationum saepe commodius instituitur, praesertim quando \(\varbeta\) non est valde parvus, si primo summae potestatum radicum eruuntur, ac dein ex his per theorema Newtonianum coëfficientes deducuntur, simili modo ut supra art. 349.

\textit{Ex. I.} Quaeritur pro \(n=19\) aequatio, cuius radices sint aggregata \((6,1),\allowbreak (6,2),\allowbreak (6,4)\). Designando has radices per \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) resp., et aequationem quaesitam per \[x^3-Axx+Bx-C=0\] fit \[A=p+p^{\prime}+p^{\prime\prime},\quad B=pp^{\prime}+pp^{\prime\prime}+p^{\prime}p^{\prime\prime},\quad C=pp^{\prime}p^{\prime\prime}\] Hinc \[A=(18,1)=-1\] porro habetur
\SourceLeaf{436}
\[\begin{gathered}
pp^{\prime}=p+2p^{\prime}+3p^{\prime\prime},\quad pp^{\prime\prime}=2p+3p^{\prime}+p^{\prime\prime},\\
p^{\prime}p^{\prime\prime}=3p+p^{\prime}+2p^{\prime\prime}
\end{gathered}\] unde \[B=6(p+p^{\prime}+p^{\prime\prime})=6(18,1)=-6\] denique fit \[\begin{aligned}
C=(p+2p^{\prime}+3p^{\prime\prime})p^{\prime\prime}&=3(6,0)+11(p+p^{\prime}+p^{\prime\prime})\\
&=18-11=7
\end{aligned}\] quare aequatio quaesita \[x^3+xx-6x-7=0\] Utendo methodo altera habemus \[p+p^{\prime}+p^{\prime\prime}=-1\] \[\begin{gathered}
pp=6+2p+p^{\prime}+2p^{\prime\prime},\quad p^{\prime}p^{\prime}=6+2p^{\prime}+p^{\prime\prime}+2p,\\
p^{\prime\prime}p^{\prime\prime}=6+2p^{\prime\prime}+p+2p^{\prime}
\end{gathered}\] unde \[pp+p^{\prime}p^{\prime}+p^{\prime\prime}p^{\prime\prime}=18+5(p+p^{\prime}+p^{\prime\prime})=13\] similiterque \[p^3+p^{\prime3}+p^{\prime\prime3}=36+34(p+p^{\prime}+p^{\prime\prime})=2\] hinc per theorema Newtonianum eadem aequatio derivatur ut ante.

II. Quaeritur pro \(n=19\) aequatio, cuius radices sint aggregata \((2,1),\allowbreak (2,7),\allowbreak (2,8)\). Quibus resp. per \(q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime}\) designatis, invenitur \[\begin{gathered}
q+q^{\prime}+q^{\prime\prime}=(6,1),\\
qq^{\prime}+qq^{\prime\prime}+q^{\prime}q^{\prime\prime}=(6,1)+(6,4),\quad qq^{\prime}q^{\prime\prime}=2+(6,2)
\end{gathered}\] unde, retentis signis ex. praec., aequatio quaesita erit \[x^3-pxx+(p+p^{\prime\prime})x-2-p^{\prime}=0\] Aequatio, cuius radices sunt aggregata \((2,2),\allowbreak (2,3),\allowbreak (2,5)\), sub \((6,2)\) contenta, e praecedente deducitur, substituendo pro \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) resp. \(p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p\), eademque substitutione iterum facta, prodit aequatio, cuius radices sunt aggregata \((2,4),\allowbreak (2,6)\). \((2,9)\) sub \((6,4)\) contenta.

\Needspace{9\baselineskip}\begin{center}\textit{Disquisitionibus praec. superstruitur solutio aequationis \(X=0\).}\end{center}

\Needspace{6\baselineskip}\Article{352}
Theoremata praecedentia cum consectariis annexis praecipua totius theoriae momenta continent, modusque valores radicum \(\Omega\) inveniendi paucis iam tradi poterit.
\SourceLeaf{437}

Ante omnia accipiendus est numerus \(g\), qui pro modulo \(n\) sit radix primitiva, residuaque minima potestatum ipsius \(g\) usque ad \(g^{n-2}\) secundum modulum \(n\) eruenda. Resolvatur \(n-1\) in factores, et quidem, si problema ad aequationes gradus quam infimi reducere lubet, in factores primos; sint hi (ordine prorsus arbitrario) \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\ldots\zeta\), ponaturque \[\frac{n-1}{\alpha}=\varbeta\gamma\ldots\zeta=a,\qquad\frac{n-1}{\alpha\varbeta}=\gamma\ldots\zeta=b,\quad\text{etc.}\] Distribuantur omnes radices \(\Omega\) in \(\alpha\) periodos \(a\) terminorum; hae singulae rursus in \(\varbeta\) periodos \(b\) terminorum; hae singulae denuo in \(\gamma\) periodos etc. Quaeratur per art. praec. aequatio \(\alpha^{\mathrm{ti}}\) gradus \((A)\), cuius radices sint illa \(\alpha\) aggregata \(a\) terminorum, quorum itaque valores per resolutionem huius aequationis innotescent.

At hic difficultas oritur, quum incertum videatur, cuinam radici aequationis \((A)\) quodvis aggregatum aequale statuendum sit, puta quaenam radix per \((a,1)\), quaenam per \((a,g)\) etc. denotari debeat: huic rei sequenti modo remedium afferri poterit. Per \((a,1)\) designari potest radix quaecunque aequationis \((A)\); quum enim quaevis radix huius aequ. sit aggregatum \(a\) radicum ex \(\Omega\), omninoque arbitrarium sit, quaenam radix ex \(\Omega\) per \([1]\) denotetur, manifesto supponere licebit, aliquam ex iis radicibus, e quibus radix quaecunque data aequ. \((A)\) constat, per \([1]\) exprimi, unde illa radix aequ. \((A)\) fiet \((a,1)\); radix \([1]\) vero hinc nondum penitus determinatur, sed etiamnum prorsus arbitrarium seu indefinitum manet, quamnam radicem ex iis, quae \((a,1)\) constituunt, pro \([1]\) adoptare velimus. Simulac vero \((a,1)\) determinatum est, etiam omnia reliqua aggregata \(a\) terminorum rationaliter inde deduci poterunt (art. 346). Hinc simul patet, unicam tantummodo radicem per huius resolutionem eruere oportere. — Potest etiam methodus sequens, minus directa, ad hunc finem adhiberi. Accipiatur pro \([1]\) radix determinata, \textit{i. e.} ponatur \([1]=\cos\frac{kP}{n}+i\sin\frac{kP}{n}\), integro \(k\) ad lubitum electo, ita tamen ut per \(n\) non sit divisibilis; quo facto etiam \([2],\allowbreak [3]\) etc. radices determinatas indicabunt, unde etiam aggregata \((a,1),\allowbreak (a,g)\) etc. quantitates determinatas designabunt. Quibus e tabulis sinuum levi tantum calamo computatis, puta ea praecisione, ut quae maiora quaeve minora sint decidi possit, nullum dubium superesse poterit, quibusnam signis singulae radices aequ. \((A)\) sint distinguendae.

Quando hoc modo omnia \(\alpha\) aggregata \(a\) terminorum inventa sunt, investigetur per art. praec. aequatio \((B)\) \(\varbeta^{\mathrm{ti}}\) gradus, cuius radices sint \(\varbeta\) aggregata \(b\) terminorum sub \((a,1)\) contenta; coëfficientes huius aequationis omnes erunt quan\SourceLeaf{438}%
titates cognitae. Quum adhuc arbitrarium sit, quaenam ex \(a=\varbeta b\) radicibus sub \((a,1)\) contentis per \([1]\) denotetur, quaelibet radix data aequ. \((B)\) per \((b,1)\) exprimi poterit, quia manifesto supponere licet, aliquam \(b\) radicum, e quibus composita est, per \([1]\) denotari. Investigetur itaque una radix quaecunque aequationis \((B)\) per eius resolutionem, statuatur \(=(b,1)\), deriventurque inde per art. 346 omnia reliqua aggregata \(b\) terminorum. Hoc modo simul calculi confirmationem nanciscimur, quum semper ea aggregata \(b\) terminorum, quae ad easdem periodos \(a\) terminorum pertinent, summas notas conficere debeant. — In quibusdam casibus aeque expeditum esse potest, \(\alpha-1\) alias aequationes \(\varbeta^{\mathrm{ti}}\) gradus eruere, quarum radices sint resp. singula \(\varbeta\) aggregata \(b\) terminorum in reliquis periodis \(a\) terminorum, \((a,g),\allowbreak (a,gg)\) etc. contenta, atque \textit{omnes} radices tum harum aequationum tum aequationis \(B\) per resolutionem investigare: tunc vero simili modo ut supra adiumento tabulae sinuum decidere oportebit, quibusnam periodis \(b\) terminorum singulae radices hoc modo prodeuntes aequales statui debeant. Ceterum ad hocce iudicium varia alia artificia adhiberi possunt, quae hoc loco complete explicare non licet; unum tamen, pro eo casu ubi \(\varbeta=2\), quod imprimis utile est, ac per exempla brevius quam per praecepta declarari poterit, in exemplis sequentibus cognoscere licebit.

Postquam hoc modo valores omnium \(\alpha\varbeta\) aggregatorum \(b\) terminorum inventi sunt, prorsus simili modo hinc per aequationes \(\gamma^{\mathrm{ti}}\) gradus omnia \(\alpha\varbeta\gamma\) aggregata \(c\) terminorum determinari poterunt. Scilicet \textit{vel unam} aequationem \(\gamma^{\mathrm{ti}}\) gradus, cuius radices sint \(\gamma\) aggregata \(c\) terminorum sub \((b,1)\) contenta, per art. 350 eruere; per eius resolutionem unam radicem quamcunque elicere et \(=(c,1)\) statuere, tandemque hinc per art. 346 omnia reliqua similia aggregata deducere oportebit; \textit{vel} simili modo omnino \(\alpha\varbeta\) aequationes \(\gamma^{\mathrm{ti}}\) gradus evolvere, quarum radices sint resp. \(\gamma\) aggregata \(c\) terminorum in singulis periodis \(b\) terminorum contenta, valores omnium radicum omnium harum aequationum per resolutionem extrahere, tandemque ordinem harum radicum perinde ut supra adiumento tabulae sinuum, vel, pro \(\gamma=2\), per artificium infra in exemplis ostendendum determinare.

Hoc modo pergendo, manifesto tandem omnia \(\frac{n-1}{\zeta}\) aggregata \(\zeta\) terminorum habebuntur; evolvendo itaque per art. 348 aequationem \(\zeta^{\mathrm{ti}}\) gradus, cuius radices sint \(\zeta\) radices ex \(\Omega\) in \((\zeta,1)\) contentae, huius coëfficientes omnes erunt quantitates cognitae; quodsi per resolutionem una eius radix quaecunque elicitur, hanc \(=[1]\) statuere licebit, omnesque reliquae radices \(\Omega\) per huius potestates
\SourceLeaf{439}
habebuntur. Si magis placet, etiam omnes radices illius aequationis per resolutionem erui, praetereaque per solutionem \(\frac{n-1}{\zeta}-1\) aliarum aequationum \(\zeta^{\mathrm{ti}}\) gradus, quae resp. omnes \(\zeta\) radices in singulis reliquis periodis \(\zeta\) terminorum contentas exhibent, omnes reliquae radices \(\Omega\) inveniri poterunt.

Ceterum patet, simulac prima aequatio \((A)\) soluta sit, sive simulac valores omnium \(\alpha\) aggregatorum \(a\) terminorum habentur, etiam resolutionem functionis \(X\) in \(\alpha\) factores \(a\) dimensionum per art. 348 sponte haberi; porroque post solutionem aequ. \((B)\), sive postquam valores omnium \(\alpha\beta\) aggregatorum \(b\) terminorum inventi sint, singulos illos factores iterum in \(\beta\), sive \(X\) in \(\alpha\beta\) factores \(b\) dimensionum resolvi etc.

\Needspace{6\baselineskip}\Article{353}
\textit{Exemplum primum pro \(n=19\).} Quum hic fiat \(n-1=3.3.2\), inventio radicum \(\Omega\) ad solutionem duarum aequationum cubicarum uniusque quadraticae est reducenda. Hoc exemplum eo facilius intelligetur, quod operationes necessariae ad maximam partem in praecedentibus iam sunt contentae. Accipiendo pro radice primitiva \(g\) numerum 2, residua minima eius potestatum haec prodeunt (exponentes potestatum in serie prima residuis sunt suprascripti): {\small\setlength{\arraycolsep}{2pt}\[\begin{array}{rrrrrrrrrrrrrrrrrr}0.&1.&2.&3.&4.&5.&6.&7.&8.&9.&10.&11.&12.&13.&14.&15.&16.&17\\1.&2.&4.&8.&16.&13.&7.&14.&9.&18.&17.&15.&11.&3.&6.&12.&5.&10\end{array}\]}

Hinc per artt. 344, 345 facile deducitur distributio sequens omnium radicum \(\Omega\) in tres periodos senorum, harumque singularum in ternas binorum terminorum: \[\Omega=(18,1)\left\{\begin{array}{l}(6,1)\left\{\begin{array}{ll}(2,1)\ldots&[1],[18]\\2,8)\ldots&[8],[11]\\(2,7)\ldots&[7],[12]\end{array}\right.\\[8pt](6,2)\left\{\begin{array}{ll}(2,2)\ldots&[2],[17]\\(2,16)\ldots&[3],[16]\\(2,14)\ldots&[5],[14]\end{array}\right.\\[8pt](6,4)\left\{\begin{array}{ll}(2,4)\ldots&[4],[15]\\(2,13)\ldots&[6],[13]\\(2,9)\ldots&[9],[10]\end{array}\right.\end{array}\right.\]

Aequatio \((A)\), cuius radices sunt aggregata \((6,1),\allowbreak (6,2),\allowbreak (6,4)\), invenitur \(x^3+xx-6x-7=0\), cuius una radix eruitur \(-1{,}2218761623\). Hanc per \((6,1)\) exprimendo fit
\SourceLeaf{440}
\[\begin{aligned}(6,2)&=4-(6,1)^2=2{,}5070186441\\(6,4)&=-5-(6,1)+(6,1)^2=-2.2851424818\end{aligned}\] Hinc \(X\) in tres factores 6 dimensionum resoluta erit, si hi valores in art. 348 substituuntur.

Aequatio \((B)\), cuius radices sunt aggregata \((2,1),\allowbreak (2.7),\allowbreak (2,8)\), prodit haec \[x^3-(6,1)xx+((6,1)+(6,4))x-2-(6,2)=0\] sive \[x^3+1{,}2218761623xx-3{,}5070186441x-4{,}5070186441=0\] cuius una radix elicitur \(-1{,}3545631433\), quam per \((2,1)\) exprimemus. Per methodum art. 346 autem inveniuntur aequationes sequentes, ubi brevitatis caussa \(q\) pro \((2,1)\) scribitur: \[\begin{aligned}
(2,2)&=qq-2,\quad (2,3)=q^3-3q,\\
(2,4)&=q^4-4qq+2,\quad (2,5)=q^5-5q^3+5q\\
(2,6)&=q^6-6q^4+9qq-2,\\
(2,7)&=q^7-7q^5+14q^3-7q\\
(2,8)&=q^8-8q^6+20q^4-16qq+2,\\
(2,9)&=q^9-9q^7+27q^5-30q^3+9q
\end{aligned}\]

Commodius quam per praecepta art. 346 hae aequationes in casu praesenti per reflexiones sequentes evolvi possunt. Supponendo \[[1]=\cos\frac{kP}{19}+i\sin\frac{kP}{19}\] fit \[\begin{aligned}
\relax[18]&=\cos\frac{18kP}{19}+i\sin\frac{18kP}{19}\\
&=\cos\frac{kP}{19}-i\sin\frac{kP}{19},
\end{aligned}\] adeoque \((2,1)=2\cos\frac{kP}{19}\) nec non generaliter \[[\lambda]=\cos\frac{\lambda kP}{19}+i\sin\frac{\lambda kP}{19},\] adeoque \((2,\lambda)=[\lambda]+[18\lambda]=[\lambda]+[-\lambda]=2\cos\frac{\lambda kP}{19}\) Quare si \(\frac12q=\cos\omega\), erit \((2,2)=2\cos2\omega,\allowbreak (2,3)=2\cos3\omega\) etc., unde per aequationes notas pro cosinubus angulorum multiplicium eaedem formulae ut supra derivantur. — Iam ex his formulis valores numerici sequentes eliciuntur: \[\begin{array}{r|r}(2,2)=-0{,}1651586909&(2,6)=0{,}4909709743\\(2,3)=1{,}5782810188&(2,7)=-1{,}7589475024\\(2,4)=-1{,}9727226068&(2,8)=1{,}8916344834\\(2,5)=1{,}0938963162&(2,9)=-0{,}8033908493\end{array}\]
\SourceLeaf{441}

Valores ipsorum \((2,7),\allowbreak (2,8)\) etiam ex aequatione \((B)\), cuius duae reliquae radices sunt, elici possunt, dubiumque, utra harum radicum fiat \((2,7)\) et utra \((2,8)\), vel per calculum approximatum secundum formulas praecc., vel per tabulas sinuum tolletur, quae obiter tantum consultae ostendunt, fieri \((2,1)=2\cos\omega\) ponendo \(\omega=\frac7{19}P\), unde fieri oportet \[(2,7)=2\cos\frac{49}{19}P=2\cos\frac8{19}P,\] et \((2,8)=2\cos\frac{56}{19}P=2\cos\frac1{19}P\) Similiter aggregata \((2,2),\allowbreak (2,3),\allowbreak (2,5)\) etiam per aequationem \[x^3-(6,2)xx+((6,1)+(6,2))x-2-(6,4)=0\] cuius radices sunt, invenire licet, incertitudoque, quaenam radices illis aggregatis resp. aequales statuendae sint, prorsus eodem modo removebitur, ut ante; et perinde etiam aggregata \((2,4),\allowbreak (2,6),\allowbreak (2,9)\) per aequationem \[x^3-(6,4)xx+((6,2)+(6,4))x-2-(6,1)=0\] elici poterunt.

Denique \([1]\) et \([18]\) sunt radices aequationis \(xx-(2,1)x+1=0\), quarum altera fit \(=\frac12(2,1)+i\surd(1-\frac14(2,1)^2)=\frac12(2,1)+i\surd(\frac12-\frac14(2,2))\), altera \(=\frac12(2,1)-i\surd(\frac12-\frac14(2,2))\), hinc valores numerici \(=-0{,}6772815716\pm0{,}7357239107i\). Sedecim radices reliquae vel ex evolutione potestatum utriusvis harum radicum, vel e solutione octo aliarum similium aequationum deduci possunt, ubi in methodo posteriori vel per tabulas sinuum vel per artificium in ex. sq. explicandum decidi debebit, pro utra radice parti imaginariae signum positivum et pro utra negativum praefigendum sit. Hoc modo inventi sunt valores sequentes, ubi signum superius radici priori, inferius posteriori respondere supponitur: \[\begin{aligned}\relax[1]\text{ et }[18]&=-0{,}6772815716\pm0{,}7357239107i\\\relax[2]\text{ et }[17]&=-0{,}0825793455\mp0{,}9965844930i\\\relax[3]\text{ et }[16]&=0{,}7891405094\pm0{,}6142127127i\\\relax[4]\text{ et }[15]&=-0{,}9863613034\pm0{,}1645945903i\\\relax[5]\text{ et }[14]&=0{,}5469481581\mp0{,}8371664783i\\\relax[6]\text{ et }[13]&=0{,}2454854871\pm0{,}9694002659i\\\relax[7]\text{ et }[12]&=-0{,}8794737512\mp0{,}4759473930i\\\relax[8]\text{ et }[11]&=0{,}9458172417\mp0{,}3246994692i\\\relax[9]\text{ et }[10]&=-0.4016954247\pm0{,}9157733267i\end{aligned}\]

\SourceLeaf{442}

\Needspace{6\baselineskip}\Article{354}
\textit{Exemplum secundum pro \(n=17\).} Hic habetur \(n-1=2.2.2.2\), quamobrem calculus radicum \(\Omega\) ad quatuor aequationes quadraticas reducendus erit. Pro radice primitiva hic accipiemus numerum 3, cuius potestates residua minima sequentia secundum modulum 17 suppeditant: {\small\setlength{\arraycolsep}{2pt}\[\begin{array}{rrrrrrrrrrrrrrrr}0.&1.&2.&3.&4.&5.&6.&7.&8.&9.&10.&11.&12.&13.&14.&15\\1.&3.&9.&10.&13.&5.&15.&11.&16.&14.&8.&7.&4.&12.&2.&6\end{array}\]}

Hinc emergunt distributiones sequentes complexus \(\Omega\) in periodos duas octonorum, quatuor quaternorum, octo binorum terminorum: {\small\setlength{\arraycolsep}{2pt}\[\Omega=(16,1)\left\{\begin{array}{l}(8,1)\left\{\begin{array}{l}(4,1)\left\{\begin{array}{ll}(2,1)\ldots&[1],[16]\\(2,13)\ldots&[4],[13]\end{array}\right.\\[4pt](4,9)\left\{\begin{array}{ll}(2,9)\ldots&[8],[9]\\(2,15)\ldots&[2],[15]\end{array}\right.\end{array}\right.\\[8pt](8,3)\left\{\begin{array}{l}(4,3)\left\{\begin{array}{ll}(2,3)\ldots&[3],[14]\\(2,5)\ldots&[5],[12]\end{array}\right.\\[4pt](4.10)\left\{\begin{array}{ll}(2,10)\ldots&[7],[10]\\(2,11)\ldots&[6],[11]\end{array}\right.\end{array}\right.\end{array}\right.\]}

Aequatio \((A)\), cuius radices sunt aggregata \((8,1),\allowbreak (8,3)\), per praecepta art. 351 invenitur haec \(xx+x-4=0\); huius radices computantur \(-\frac12+\frac12\surd 17=1{,}5615528128\), et \(-\frac12-\frac12\surd 17=-2{,}5615528128\); priorem statuemus \(=(8,1)\), unde necessario posterior ponenda erit \(=(8,3)\).

Porro aequatio, cuius radices sunt aggregata \((4,1)\) et \((4,9)\), eruitur haec \((B):xx-(8,1)x-1=0\); huius sunt \(\frac12(8,1)\pm\frac12\surd(4+(8,1)^2)=\frac12(8,1)\pm\frac12\surd(12+3(8,1)+4(8,3))\); eam, in qua quantitati radicali signum positivum tribuitur, et cuius valor numericus est \(2{,}0494811777\), statuemus \(=(4,1)\), unde sponte altera, ubi quantitas radicalis negative sumitur et cuius valor est \(-0{,}4879283649\), per \((4,9)\) exprimi debet. Aggregata autem reliqua quatuor terminorum, puta \((4,3)\) et \((4,10)\) duplici modo indagari possunt. Scilicet \textit{primo} per methodum art. 346, quae formulas sequentes suppeditat, ubi ad abbreviandum pro \((4,1)\) scribitur \(p\): \[\begin{aligned}(4,3)&=-\frac32+3p-\frac12p^3=0{,}3441507314\\(4,10)&=\frac32+2p-pp-\frac12p^3=-2{,}9057035442\end{aligned}\]
\SourceLeaf{443}

Eadem methodus etiam hanc formulam largitur \((4,9)=-1-6p+pp+p^3\), unde valor idem elicitur, quem ante tradidimus. \textit{Secundo} vero aggregata \((4,3)\), \((4,10)\) etiam per resolutionem aequationis, cuius radices sunt, determinare licet, quae aequatio fit \(xx-(8,3)x-1=0\), unde eius radices sunt \(\frac12(8,3)\pm\frac12\surd(4+(8,3)^2)\), sive \(\frac12(8,3)+\frac12\surd(12+4(8,1)+3(8,3))\) et \(\frac12(8,3)-\frac12\surd(12+4(8,1)+3(8,3))\); dubium vero, \textit{utram} radicem per \((4,3)\) et utram per \((4,10)\) exprimere oporteat, per artificium sequens, cuius mentionem in art. 352 iniecimus, tolletur. Evolvatur productum ex \((4,1)-(4,9)\) in \((4,3)-(4,10)\), unde emergere invenietur \(2(8,1)-2(8,3)\)\HistoricalNote{*)}{Vera indoles huius artificii in eo consistit, quod a priori praevideri poterat, hocce productum evolutum aggregata quatuor terminorum non continere sed per sola aggregata octo terminorum exhiberi posse, cuius rei rationem hic brevitatis caussa praetereundam periti facillime deprehendent.}; iam huius expressionis valor manifesto est positivus puta \(=+2\surd 17\), praetereaque etiam producti factor primus \((4,1)-(4,9)\) positivus est puta \(=+\surd(12+3(8,1)+4(8,3))\), quare necessario etiam alter factor \((4,3)-(4,10)\) positivus esse debebit, et proin \((4,3)\) radici \textit{priori}, in qua signum positivum radicali praefigitur, et \((4,10)\) posteriori aequale statui. Ceterum hinc iidem valores numerici derivantur ut supra.

Cunctis aggregatis quatuor terminorum inventis, progredimur ad aggregata duorum terminorum. Aequatio \((C)\), cuius radices sunt hae \((2,1),\allowbreak (2,13)\) sub \((4,1)\) contentae, eruitur haec \(xx-(4,1)x+(4,3)=0\); huius radices sunt \(\frac12(4,1)\pm\frac12\surd(-4(4,3)+(4,1)^2)\) sive \(\frac12(4,1)\pm\frac12\surd(4+(4,9)-2(4,3))\): eam, ubi quantitas radicalis positive sumitur et cuius valor reperitur \(=1{,}8649444588\), statuimus \(=(2,1)\), unde \((2,13)\) aequale fiet alteri, cuius valor \(=0{,}1845367189\). Si aggregata reliqua duorum terminorum per methodum art. 346 investigare placet, pro \((2,2),\allowbreak (2,3),\allowbreak (2,4),\allowbreak (2,5),\allowbreak (2,6),\allowbreak (2,7),\allowbreak (2,8)\) eaedem formulae adhiberi poterunt, quae in ex. praec. pro quantitatibus similiter designatis tradidimus, puta \((2,2)\), (sive \((2,15)\)), \(=(2,1)^2-2\) etc. Si vero magis arridet, binas per resolutionem aequationis quadraticae computare, pro his \((2,9),\allowbreak (2,15)\) invenitur aequatio \(xx-(4,9)x+(4,10)=0\), cuius radices evolvuntur \(\frac12(4,9)\pm\frac12\surd(4+(4,1)-2(4,10))\); quo pacto vero signum ambiguum hic definire oporteat, simili modo decidetur ut supra. Scilicet per evolutionem producti \((2,1)-(2,13)\) in \((2,9)-(2,15)\) producitur \(-(4,1)+(4,9)-(4,3)+(4,10)\); quod quum manifesto sit negativum, factor \((2,1)-(2,13)\) vero positivus, necessario \((2,9)-(2,15)\)
\SourceLeaf{444}
negativus esse debebit, quocirca in expressione ante data signum superius positivum pro \((2,15)\), pro \((2,9)\) inferius negativum adoptandum erit. Hinc computatur \((2,9)=-1{,}9659461994\), \((2,15)=1{,}4780178344\). — Perinde quum ex evolutione producti ex \((2,1)-(2,13)\) in \((2,3)-(2,5)\) prodeat \((4,9)-(4,10)\), adeoque quantitas positiva, factorem \((2,3)-(2,5)\) positivum esse concludimus; hinc simili calculo ut ante instituto invenitur \[\begin{aligned}(2,3)&=\tfrac12(4,3)+\tfrac12\surd(4+(4,10)-2(4,9))\\&=0{,}8914767116\\(2,5)&=\tfrac12(4,3)-\tfrac12\surd(4+(4,10)-2(4,9))\\&=-0{,}5473259801\end{aligned}\]

Denique per operationes omnino analogas eruitur \[\begin{aligned}(2,10)&=\tfrac12(4,10)-\tfrac12\surd(4+(4,3)-2(4,1))\\&=-1{,}7004342715\\(2,11)&=\tfrac12(4,10)+\tfrac12\surd(4+(4,3)-2(4,1))\\&=-1{,}2052692728\end{aligned}\]

Superest ut ad radices \(\Omega\) ipsas descendamus. Aequatio \((D)\), cuius radices sunt \([1]\) et \([16]\), prodit \(xx-(2,1)x+1=0\), unde radices \(\frac12(2,1)\pm\frac12\surd((2,1)^2-4)\) aut potius \(\frac12(2,1)\pm i\surd(4-(2,1)^2)\) sive \(\frac12(2,1)\pm\frac12i\surd(2-(2,15))\); signum superius pro \([1]\), inferius pro \([16]\) adoptamus. Quatuordecim reliquae radices vel per potestates ipsius \([1]\) habebuntur; vel per resolutionem septem aequationum quadraticarum, quae singulae binas exhibent, ubi incertitudo de signis quantitatum radicalium per idem artificium tolli poterit ut in praecedentibus. Ita \([4]\) et \([13]\) sunt radices aequationis \(xx-(2,13)x+1=0\), adeoque \(\frac12(2,13)\pm\frac12i\surd(2-(2,9))\); per evolutionem producti ex \([1]-[16]\) in \([4]-[13]\) autem prodit \((2,5)-(2,3)\), adeoque quantitas realis negativa, quare quum \([1]-[16]\) sit \(+i\surd(2-(2,15))\), i. e. productum ex imaginaria \(i\) in realem \textit{positivam}, etiam \([4]-[13]\) esse debet productum ex \(i\) in realem \textit{positivam} propter \(ii=-1\); hinc colligitur, pro \([4]\) signum superius, pro \([13]\) inferius accipiendum esse. Simili modo pro radicibus \([8]\) et \([9]\) invenitur \(\frac12(2,9)\pm\frac12i\surd(2-(2,1))\), ubi, quoniam productum ex \([1]-[16]\) in \([8]-[9]\) fit \((2,9)-(2,10)\) adeoque negativum, pro \([8]\) signum superius, pro \([9]\) inferius accipere oportet. Computando perinde radices reliquas, sequentes valores numericos obtinemus, ubi radicibus prioribus signa superiora, posterioribus inferiora respondere subintelligendum est:
\SourceLeaf{445}
\[\begin{aligned}\relax[1],\ [16]&\quad\ldots\quad 0{,}9324722294\pm 0{,}3612416662i\\\relax [2],\ [15]&\quad\ldots\quad 0{,}7390089172\pm 0{,}6736956436i\\\relax [3],\ [14]&\quad\ldots\quad 0{,}4457383558\pm 0{,}8951632914i\\\relax [4],\ [13]&\quad\ldots\quad 0{,}0922683595\pm 0{,}9957341763i\\\relax [5],\ [12]&\quad\ldots\quad -0{,}2736629901\pm 0{,}9618256432i\\\relax [6],\ [11]&\quad\ldots\quad -0{,}6026346364\pm 0{,}7980172273i\\\relax [7],\ [10]&\quad\ldots\quad -0{,}8502171357\pm 0{,}5264321629i\\\relax [8],\ [9]&\quad\ldots\quad -0{,}9829730997\pm 0{,}1837495178i\end{aligned}\] \[\begin{matrix}*\qquad *\\{}*\end{matrix}\]

Possent quidem ea, quae in praecc. sunt tradita, ad solutionem aequationis \(x^n-1=0\) adeoque etiam ad inventionem functionum trigonometricarum arcubus cum peripheria commensurabilibus respondentium sufficere: attamen, propter rei gravitatem, finem huic disquisitioni imponere non possumus, quin antea ex magna copia quum observationum hoc argumentum illustrantium tum positionum ei affinium vel inde pendentium quaedam hic annectamus. Inter quae talia potissimum eligemus, quae sine magno aliarum disquisitionum apparatu absolvere licet, aliterque ea considerari nolimus quam ut \textit{specimina} huius amplissimae doctrinae, in posterum copiose pertractandae.

\Needspace{9\baselineskip}\begin{center}\itshape Disquisitiones ulteriores de radicum periodis.\\ Aggregata, in quibus terminorum multitudo par, sunt quantitates reales.\end{center}

\Needspace{6\baselineskip}\Article{355}
Quum \(n\) semper supponatur impar, erit \(2\) inter factores ipsius \(n-1\), complexusque \(\Omega\) ex \(\frac12(n-1)\) periodis duorum terminorum formatus. Talis periodus ut \((2,\lambda)\), e radicibus \([\lambda]\) et \([\lambda g^{\frac12(n-1)}]\) constabit, denotante \(g\) ut supra radicem primitivam quamcunque pro modulo \(n\). Sed fit \(g^{\frac12(n-1)}\equiv-1\ (\mathrm{mod.}\,n)\) adeoque \(\lambda g^{\frac12(n-1)}\equiv-\lambda\) (V. art. 62), unde \([\lambda g^{\frac12(n-1)}]=[-\lambda]\). Quare supponendo \([\lambda]=\cos\frac{kP}{n}+i\sin\frac{kP}{n}\), et proin \([-\lambda]=\cos\frac{kP}{n}-i\sin\frac{kP}{n}\), fit aggregatum \((2,\lambda)=2\cos\frac{kP}{n}\). Unde hoc loco hanc tantummodo conclusionem deducimus, valorem cuiusvis aggregati duorum terminorum esse quantitatem realem. Quum quaevis periodus, cuius terminorum multitudo par \(=2a\), in \(a\) periodos binorum terminorum discerpi possit, patet generalius, valorem cuiusvis aggregati,
\SourceLeaf{446}
cuius terminorum multitudo par, semper esse quantitatem realem. Quodsi itaque in art. 352 inter factores \(\alpha,\allowbreak \beta,\allowbreak \gamma\) etc. binarius ad ultimum locum reservatur, omnes operationes, usquedum ad aggregata duorum terminorum perveniatur, per quantitates reales absolventur, imaginariaeque tunc demum introducentur, quando ab his aggregatis ad radices ipsas progredieris.

\Needspace{9\baselineskip}\begin{center}\itshape De aequatione, per quam distributio radicum \(\Omega\) in duas periodos definitur.\end{center}

\Needspace{6\baselineskip}\Article{356}
Summam attentionem merentur aequationes auxiliares, per quas pro quolibet valore ipsius \(n\) aggregata complexum \(\Omega\) constituentia determinantur, quae mirum in modum cum proprietatibus maxime reconditis numeri \(n\) connexae sunt. Hoc vero loco disquisitionem ad duos casus sequentes restringemus: \textit{primo} de aequatione quadratica, cuius radices sunt aggregata \(\frac12(n-1)\) terminorum, \textit{secundo}, pro eo casu, ubi \(n-1\) factorem \(3\) implicat, de cubica, cuius radices sunt aggregata \(\frac13(n-1)\) terminorum, agemus.

Scribendo brevitatis caussa \(m\) pro \(\frac12(n-1)\) et designando per \(g\) radicem primitivam quamcunque pro modulo \(n\), complexus \(\Omega\) e duabus periodis \((m,1)\) et \((m,g)\) constabit, continebitque prior radices \([1],\allowbreak [gg],\allowbreak [g^4]\ldots[g^{n-3}]\), posterior has \([g],\allowbreak [g^3],\allowbreak [g^5]\ldots[g^{n-2}]\). Supponendo residua minima positiva numerorum \(gg,\allowbreak g^4\ldots g^{n-3}\) secundum modulum \(n\) esse, ordine arbitrario, \(R,\allowbreak R^{\prime},\allowbreak R^{\prime\prime}\) etc.; nec non residua horum \(g,\allowbreak g^3,\allowbreak g^5\ldots g^{n-2}\) haec \(N,\allowbreak N^{\prime},\allowbreak N^{\prime\prime}\) etc., radices, e quibus \((m,1)\) constat convenient cum his \([1],\allowbreak [R],\allowbreak [R^{\prime}],\allowbreak [R^{\prime\prime}]\) etc., radicesque periodi \((m,g)\) cum his \([N],\allowbreak [N^{\prime}],\allowbreak [N^{\prime\prime}]\) etc. Iam patet, omnes numeros \(1,\allowbreak R,\allowbreak R^{\prime},\allowbreak R^{\prime\prime}\) etc. esse \textit{residua quadratica} numeri \(n\), et quum omnes diversi ipsoque \(n\) minores sint ipsorumque multitudo \(=\frac12(n-1)\) adeoque multitudini cunctorum residuorum positivorum ipsius \(n\) infra \(n\) aequalis, haec residua cum illis numeris omnino convenient. Hinc sponte sequitur, omnes numeros \(N,\allowbreak N^{\prime},\allowbreak N^{\prime\prime}\) etc., qui tum inter se tum ab ipsis \(1,\allowbreak R,\allowbreak R^{\prime}\) etc. diversi sunt, et cum his simul sumti omnes numeros \(1,\allowbreak 2,\allowbreak 3\ldots n-1\) exhauriunt, cum omnibus \textit{non-residuis quadraticis} positivis ipsius \(n\) infra \(n\) convenire debere. Quodsi iam supponitur, aequationem, cuius radices sunt aggregata \((m,1),\allowbreak (m,g)\), esse \[xx-Ax+B=0\] fit \[A=(m,1)+(m,g)=-1,\quad B=(m,1)\times(m,g)\]
\SourceLeaf{447}

Productum ex \((m,1)\) in \((m,g)\) per art. 345 fit \[=(m,N+1)+(m,N^{\prime}+1)+(m,N^{\prime\prime}+1)+\text{etc.}=W\] atque hinc reducetur sub formam talem \(\alpha(m,0)+\beta(m,1)+\gamma(m,g)\). Ad determinationem coefficientium \(\alpha,\allowbreak \beta,\allowbreak \gamma\) observamus, \textit{primo}, fieri \(\alpha+\beta+\gamma=m\) (scilicet quoniam multitudo aggregatorum in \(W\) est \(=m\)); \textit{secundo}, esse \(\beta=\gamma\) (hoc sequitur ex art. 350, quum productum \((m,1)\times(m,g)\) sit functio invariabilis aggregatorum \((m,1),\allowbreak (m,g)\), e quibus aggregatum maius \((n-1,1)\) compositum est); \textit{tertio}, quum omnes numeri \(N+1,\allowbreak N^{\prime}+1,\allowbreak N^{\prime\prime}+1\) etc. infra limites \(2\) et \(n+1\) excl. contineantur, manifestum est, vel nullum aggregatum in \(W\) ad \((m,0)\) reduci adeoque esse \(\alpha=0\), quando inter numeros \(N,\allowbreak N^{\prime},\allowbreak N^{\prime\prime}\) etc. non occurrat \(n-1\), vel unum puta \((m,n)\), et proin haberi \(\alpha=1\), quando \(n-1\) inter numeros \(N,\allowbreak N^{\prime},\allowbreak N^{\prime\prime}\) etc. reperiatur. Hinc colligitur, in casu priori fieri \(\alpha=0,\allowbreak \ \beta=\gamma=\frac12m\), in posteriori \(\alpha=1,\allowbreak \ \beta=\gamma=\frac12(m-1)\), simul hinc sequitur, quum numeri \(\beta\) et \(\gamma\) necessario fiant integri, casum priorem locum habere, sive \(n-1\) (aut quod idem est \(-1\)) inter non-residua ipsius \(n\) non reperiri, quando \(m\) sit par sive \(n\) formae \(4k+1\); casum posteriorem vero adesse, sive \(n-1\) aut \(-1\) inter non-residua ipsius \(n\) reperiri, quoties \(m\) sit impar sive \(n\) formae \(4k+3\)\HistoricalNote{*)}{Hoc modo nacti sumus demonstrationem novam theorematis, \(-1\) esse residuum omnium numerorum primorum formae \(4k+1\), non-residuum omnium formae \(4k+3\), quod supra (art. 108, 109, 262) iam pluribus modis diversis comprobatum fuit. Si magis arridet, hoc theorema supponere, non necessarium erit ad distinctionem duorum casuum diversorum eius conditionis rationem habere, quod \(\beta,\allowbreak \gamma\) iam per se fiunt integri.}. Hinc productum quaesitum fit, propter \((m,0)=m\), \((m,1)+(m,g)=-1\), in casu priori \(=-\frac12m\), in posteriori \(=\frac12(m+1)\), adeoque aequatio quaesita in illo casu \(xx+x-\frac14(n-1)=0\), cuius radices sunt \(-\frac12\pm\frac12\surd n\), in hoc vero \(xx+x+\frac14(n+1)=0\), cuius radices \(-\frac12\pm\frac12i\surd n\).

Quaecunque itaque radix ex \(\Omega\) pro \([1]\) adoptata est, differentia inter summas \(\Sigma[\mathfrak R]\) et \(\Sigma[\mathfrak N]\), ubi pro \(\mathfrak R\) omnia residua, pro \(\mathfrak N\) omnia non-residua quadratica positiva ipsius \(n\) infra \(n\) substituenda sunt, erit \(=\pm\surd n\), pro \(n\equiv1\), et \(=\pm i\surd n\), pro \(n\equiv3\ (\mathrm{mod.}\,4)\). Nec non hinc facile sequitur, denotante \(k\) integrum quemcunque per \(n\) non divisibilem, fieri \[\begin{gathered}\Sigma\cos\frac{k\mathfrak RP}{n}-\Sigma\cos\frac{k\mathfrak NP}{n}=\pm\surd n\quad\text{et}\\\Sigma\sin\frac{k\mathfrak RP}{n}-\Sigma\sin\frac{k\mathfrak NP}{n}=0\end{gathered}\] pro \(n\equiv1\ (\mathrm{mod.}\,4)\); contra pro \(n\equiv3\ (\mathrm{mod.}\,4)\) differentiam illam \(=0\), hanc
\SourceLeaf{448}
\(=\pm\surd n\), quae theoremata propter elegantiam suam valde sunt memorabilia. Ceterum observamus, signa superiora semper valere, quando pro \(k\) accipiatur unitas aut generalius residuum quadraticum ipsius \(n\), inferiora, quando pro \(k\) non-residuum assumatur, nec non haecce theoremata salva vel potius aucta elegantia sua etiam ad valores quosvis compositos ipsius \(n\) extendi posse: sed de his rebus, quae altioris sunt indaginis, hoc loco tacere earumque considerationem ad aliam occasionem nobis reservare oportet

\Needspace{9\baselineskip}\begin{center}\itshape \textit{Demonstratio theorematis in Sect. IV commemorati.}\end{center}

\Needspace{6\baselineskip}\Article{357}
Sit aequatio \(m^{\mathrm{ti}}\) gradus, cuius radices sunt \(m\) radices in periodo \((m,1)\) contentae, haec \[x^m-ax^{m-1}+bx^{m-2}-\text{etc.}=0\] sive \(z=0\), eritque \(a=(m,1)\), singulique reliqui coëfficientes \(b\) etc. sub forma tali \(\mathfrak A+\mathfrak B(m,1)+\mathfrak C(m,g)\) comprehensi, ita ut \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) sint integri (art. 348); denotandoque per \(z^{\prime}\) functionem, in quam \(z\) transit, si pro \((m,1)\) ubique substituitur \((m,g)\), pro \((m,g)\) vero \((m,gg)\) sive quod idem est \((m,1)\), radices aequationis \(z^{\prime}=0\) erunt radices in \((m,g)\) contentae, productumque \[zz^{\prime}=\frac{x^n-1}{x-1}=X\]

Potest itaque \(z\) ad formam talem \(R+S(m,1)+T(m,g)\) reduci, ubi \(R,\allowbreak S,\allowbreak T\) erunt functiones integrae ipsius \(x\), quarum omnes coëfficientes etiam integri erunt; quo facto habebitur \[z^{\prime}=R+S(m,g)+T(m,1)\]

Hinc fit scribendo brevitatis caussa \(p\) et \(q\) pro \((m,1)\) et \((m,g)\) resp. \[\begin{aligned}2z&=2R+(S+T)(p+q)-(T-S)(p-q)\\&=2R-S-T-(T-S)(p-q)\end{aligned}\] similiterque \[2z^{\prime}=2R-S-T+(T-S)(p-q)\] unde ponendo \[2R-S-T=Y,\quad T-S=Z\]
\SourceLeaf{449}
fit \(4X=YY-(p-q)^2ZZ\), adeoque quum \((p-q)^2=\pm n\) \[4X=YY\mp nZZ\] signo superiori valente, quando \(n\) est formae \(4k+1\), inferiori, quando \(n\) formae \(4k+3\). Hoc est theorema, cuius demonstrationem supra (art. 124) polliciti sumus. Terminos duos summos functionis \(Y\) semper fieri \(2x^m+x^{m-1}\); summumque functionis \(Z\), \(x^{m-1}\) facile perspicietur; coëfficientes reliqui autem, qui manifesto omnes erunt integri, variant pro diversa indole numeri \(n\), nec formulae analyticae generali subiici possunt.

\textit{Ex.} Pro \(n=17\) aequatio, cuius radices sunt octo radices in \((8,1)\) contentae, per praecepta art. 348 eruitur \[\begin{aligned}x^8-px^7+(4+p+2q)x^6&-(4p+3q)x^5+(6+3p+5q)x^4\\&-(4p+3q)x^3+(4+p+2q)xx-px+1=0\end{aligned}\] unde \[\begin{aligned}R&=x^8+4x^6+6x^4+4xx+1\\S&=-x^7+x^6-4x^5+3x^4-4x^3+xx-x\\T&=2x^6-3x^5+5x^4-3x^3+2xx\end{aligned}\] atque hinc \[\begin{aligned}Y&=2x^8+x^7+5x^6+7x^5+4x^4\\&\qquad+7x^3+5xx+x+2\\Z&=x^7+x^6+x^5+2x^4+x^3+xx+x\end{aligned}\] Ecce adhuc alia quaedam exempla: {\small\setlength{\arraycolsep}{4pt}\[\begin{array}{c|l|l}n&Y&Z\\\hline 3&2x+1&1\\5&2xx+x+2&x\\7&2x^3+xx-x-2&xx+x.\\11&2x^5+x^4-2x^3+2xx-x-2&x^4+x\\13&2x^6+x^5+4x^4-x^3+4xx+x+2&x^5+x^3+x\\19&2x^9+x^8-4x^7+3x^6+5x^5-5x^4&x^8-x^6+x^5+x^4-x^3+x\\{}&{}-3x^3+4xx-x-2&{}\\23&2x^{11}+x^{10}-5x^9-8x^8-7x^7-4x^6&x^{10}+x^9-x^7-2x^6-2x^5\\{}&{}+4x^5+7x^4+8x^3+5xx-x-2&{}-x^4+xx+x\end{array}\]}
\SourceLeaf{450}

\Needspace{9\baselineskip}\begin{center}\itshape \textit{De aequatione pro distributione radicum \(\Omega\) in tres periodos.}\end{center}

\Needspace{6\baselineskip}\Article{358}
Progredimur ad considerationem aequationum cubicarum, per quas in eo casu, ubi \(n\) est formae \(3k+1\), tria aggregata \(\frac13(n-1)\) terminorum complexum \(\Omega\) componentia determinantur. Sit \(g\) radix primitiva quaecunque pro modulo \(n\), atque \(\frac13(n-1)=m\), qui erit integer par. Tunc tria aggregata, e quibus \(\Omega\) constat, erunt \((m,1),\allowbreak (m,g),\allowbreak (m,gg)\), pro quibus resp. scribemus \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), patetque primum continere radices \([1],\allowbreak [g^3],\allowbreak [g^6]\ldots[g^{n-4}]\), secundum has \([g],\allowbreak [g^4]\ldots[g^{n-3}]\), tertium has \([gg],\allowbreak [g^5]\ldots[g^{n-2}]\). Supponendo, aequationem quaesitam esse \[x^3-Axx+Bx-C=0\] fit \[\begin{gathered}A=p+p^{\prime}+p^{\prime\prime},\quad B=pp^{\prime}+p^{\prime}p^{\prime\prime}+pp^{\prime\prime},\\C=pp^{\prime}p^{\prime\prime}\end{gathered}\]

unde protinus habetur \(A=-1\). Sint residua minima positiva numerorum \(g^3\), \(g^6\ldots g^{n-4}\) secundum modulum \(n\) ordine arbitrario haec \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) etc., atque \(\mathfrak K\) ipsorum complexus superadiecto numero \(1\); similiter sint \(\mathfrak A^{\prime},\allowbreak \mathfrak B^{\prime},\allowbreak \mathfrak C^{\prime}\) etc. residua minima numerorum \(g,\allowbreak g^4,\allowbreak g^7\ldots g^{n-3}\), atque \(\mathfrak K^{\prime}\) illorum complexus: denique \(\mathfrak A^{\prime\prime},\allowbreak \mathfrak B^{\prime\prime},\allowbreak \mathfrak C^{\prime\prime}\) etc. residua minima ipsorum \(gg,\allowbreak g^5,\allowbreak g^8\ldots g^{n-2}\) et \(\mathfrak K^{\prime\prime}\) eorum complexus, unde omnes numeri in \(\mathfrak K,\allowbreak \mathfrak K^{\prime},\allowbreak \mathfrak K^{\prime\prime}\) diversi erunt et cum his \(1,\allowbreak 2,\allowbreak 3\ldots n-1\) convenient. Ante omnia hic observandum est, numerum \(n-1\) necessario in \(\mathfrak K\) reperiri, quippe quem esse residuum ipsius \(g^{\frac{3m}{2}}\) facile perspicitur. Hinc facile quoque consequitur, duos numeros tales \(h,\allowbreak n-h\) semper in \textit{eodem} trium complexuum \(\mathfrak K,\allowbreak \mathfrak K^{\prime},\allowbreak \mathfrak K^{\prime\prime}\) reperiri, si enim alter est residuum potestatis \(g^\lambda\), alter erit residuum potestatis \(g^{\lambda+\frac{3m}{2}}\), aut huius \(g^{\lambda-\frac{3m}{2}}\) si \(\lambda>\frac{3m}{2}\). Denotemus hocce signo \((\mathfrak K\mathfrak K)\) multitudinem numerorum in serie \(1,\allowbreak 2,\allowbreak 3\ldots n-1\), qui tum ipsi tum simul numeri proximi unitate maiores in \(\mathfrak K\) continentur; similiter sit \((\mathfrak K\mathfrak K^{\prime})\) multitudo numerorum in eadem serie, qui ipsi in \(\mathfrak K\) proxime sequentes vero in \(\mathfrak K^{\prime}\) continentur, unde simul significatio signorum \((\mathfrak K\mathfrak K^{\prime\prime}),\allowbreak (\mathfrak K^{\prime}\mathfrak K),\allowbreak (\mathfrak K^{\prime}\mathfrak K^{\prime}),\allowbreak (\mathfrak K^{\prime}\mathfrak K^{\prime\prime}),\allowbreak (\mathfrak K^{\prime\prime}\mathfrak K),\allowbreak (\mathfrak K^{\prime\prime}\mathfrak K^{\prime}),\allowbreak (\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})\) sponte innotescet. Quo facto dico \textit{primo}, fieri \((\mathfrak K\mathfrak K^{\prime})=(\mathfrak K^{\prime}\mathfrak K)\). Supponendo enim, \(h,\allowbreak h^{\prime},\allowbreak h^{\prime\prime}\) etc. esse omnes numeros seriei \(1,\allowbreak 2,\allowbreak 3\ldots n-1\), qui ipsi in \(\mathfrak K\) proxime maiores \(h+1,\allowbreak h^{\prime}+1,\allowbreak h^{\prime\prime}+1\) etc. autem in \(\mathfrak K^{\prime}\) continentur, et quorum ideo multitudo \(=(\mathfrak K\mathfrak K^{\prime})\), manifestum est, omnes numeros \(n-h-1\), \(n-h^{\prime}-1,\allowbreak n-h^{\prime\prime}-1\) etc. in \(\mathfrak K^{\prime}\) contineri, proxime maiores vero \(n-h,\allowbreak n-h^{\prime}\) etc.
\SourceLeaf{451}
in \(\mathfrak K\); quare quum tales numeri omnino dentur \((\mathfrak K^{\prime}\mathfrak K)\), certo nequit esse \((\mathfrak K^{\prime}\mathfrak K)<(\mathfrak K\mathfrak K^{\prime})\), et perinde demonstratur, esse non posse \((\mathfrak K\mathfrak K^{\prime})<(\mathfrak K^{\prime}\mathfrak K)\), quocirca hi numeri necessario aequales erunt. Prorsus eodem modo probatur \((\mathfrak K\mathfrak K^{\prime\prime})=(\mathfrak K^{\prime\prime}\mathfrak K)\), \((\mathfrak K^{\prime}\mathfrak K^{\prime\prime})=(\mathfrak K^{\prime\prime}\mathfrak K^{\prime})\). Secundo, quum necessario quemvis numerum ex \(\mathfrak K\), maximo \(n-1\) excepto, sequi debeat proxime maior vel in \(\mathfrak K\), vel in \(\mathfrak K^{\prime}\) vel in \(\mathfrak K^{\prime\prime}\) contentus, summa \((\mathfrak K\mathfrak K)+(\mathfrak K\mathfrak K^{\prime})+(\mathfrak K\mathfrak K^{\prime\prime})\) fiet aequalis multitudini omnium numerorum in \(\mathfrak K\) unitate deminutae puta \(=m-1\), et simili ratione erit \[\begin{aligned}(\mathfrak K^{\prime}\mathfrak K)+(\mathfrak K^{\prime}\mathfrak K^{\prime})+(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})\\{}=(\mathfrak K^{\prime\prime}\mathfrak K)+(\mathfrak K^{\prime\prime}\mathfrak K^{\prime})+(\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})=m\end{aligned}\]

His ita praeparatis evolvimus per praecepta art. 345 productum \(pp^{\prime}\) in \((m,\mathfrak A^{\prime}+1)+(m,\mathfrak B^{\prime}+1)+(m,\mathfrak C^{\prime}+1)+\text{etc.}\), quam expressionem facile perspicietur reduci ad \((\mathfrak K^{\prime}\mathfrak K)p+(\mathfrak K^{\prime}\mathfrak K^{\prime})p^{\prime}+(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})p^{\prime\prime}\), et quum per art. 345 I productum \(p^{\prime}p^{\prime\prime}\) ex illo oriatur, substituendo pro \((m,1),\allowbreak (m,g),\allowbreak (m,gg)\) resp. \((m,g),\allowbreak (m,gg)\), \((mg^3)\) i. e. pro \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) resp. \(p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p\), fiet \(p^{\prime}p^{\prime\prime}=(\mathfrak K^{\prime}\mathfrak K)p^{\prime}+(\mathfrak K^{\prime}\mathfrak K^{\prime})p^{\prime\prime}+(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})p\), et prorsus simili modo \(p^{\prime\prime}p=(\mathfrak K^{\prime}\mathfrak K)p^{\prime\prime}+(\mathfrak K^{\prime}\mathfrak K^{\prime})p+(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})p^{\prime}\). Hinc protinus sequitur \textit{primo} \[B=m(p+p^{\prime}+p^{\prime\prime})=-m\] \textit{secundo} quum simili ratione, ut antea \(pp^{\prime}\) evolutum est, etiam \(pp^{\prime\prime}\) ad \((\mathfrak K^{\prime\prime}\mathfrak K)p+(\mathfrak K^{\prime\prime}\mathfrak K^{\prime})p^{\prime}+(\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})p^{\prime\prime}\) reducatur, atque haec expressio cum praecedente identica esse debeat, necessario erit \((\mathfrak K^{\prime\prime}\mathfrak K)=(\mathfrak K^{\prime}\mathfrak K^{\prime})\) et \((\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})=(\mathfrak K^{\prime}\mathfrak K)\). Hinc colligitur statuendo \[\begin{aligned}(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})&=(\mathfrak K^{\prime\prime}\mathfrak K^{\prime})=a,\\(\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})&=(\mathfrak K^{\prime}\mathfrak K)=(\mathfrak K\mathfrak K^{\prime})=b,\\(\mathfrak K^{\prime}\mathfrak K^{\prime})&=(\mathfrak K^{\prime\prime}\mathfrak K)=(\mathfrak K\mathfrak K^{\prime\prime})=c\end{aligned}\] fieri \(m-1=(\mathfrak K\mathfrak K)+(\mathfrak K\mathfrak K^{\prime})+(\mathfrak K\mathfrak K^{\prime\prime})=(\mathfrak K\mathfrak K)+b+c\), atque \(a+b+c=m\), unde \((\mathfrak K\mathfrak K)=a-1\), ita ut illae novem quantitates incognitae ad tres, \(a,\allowbreak b,\allowbreak c\), sive potius propter aequationem \(a+b+c=m\) ad duas reductae sint. Denique patet, quadratum \(pp\) evolvi in \((m,1+1)+(m,\mathfrak A+1)+(m,\mathfrak B+1)+(m,\mathfrak C+1)+\text{etc.}\); inter partes huius expressionis reperietur \((m,n)\), quae reducitur ad \((m,0)\) sive ad \(m\), reliquas vero facile perspicietur reduci ad \((\mathfrak K\mathfrak K)p+(\mathfrak K\mathfrak K^{\prime})p^{\prime}+(\mathfrak K\mathfrak K^{\prime\prime})p^{\prime\prime}\), unde habebitur \(pp=m+(a-1)p+bp^{\prime}+cp^{\prime\prime}\).

Hoc itaque modo per disquisitiones praecedentes quatuor hasce reductiones nacti sumus.
\SourceLeaf{452}\[\begin{aligned}pp&=m+(a-1)p+bp^{\prime}+cp^{\prime\prime}\\pp^{\prime}&=bp+cp^{\prime}+ap^{\prime\prime}\\pp^{\prime\prime}&=cp+ap^{\prime}+bp^{\prime\prime}\\p^{\prime}p^{\prime\prime}&=ap+bp^{\prime}+cp^{\prime\prime}\end{aligned}\] ubi inter tres incognitas \(a,\allowbreak b,\allowbreak c\) aequatio conditionalis \[a+b+c=m\quad \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\ (\mathrm{I})\] intercedit, insuperque certum est, ipsas esse numeros integros. Hinc colligitur \[\begin{aligned}C=p\times p^{\prime}p^{\prime\prime}&=app+bpp^{\prime}+cpp^{\prime\prime}\\&=am+(aa+bb+cc-a)p\\&\quad+(ab+bc+ac)p^{\prime}+(ab+bc+ac)p^{\prime\prime}\end{aligned}\]

At quum \(pp^{\prime}p^{\prime\prime}\) sit functio invariabilis aggregatorum \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), coëfficientes, per quos haec in expr. praec. multiplicata sunt, necessario aequales erunt (art. 350), unde habetur aequatio nova \[aa+bb+cc-a=ab+bc+ac\quad \ldotp\,\ldotp\,\ldotp\ (\mathrm{II})\] atque hinc \(C=am+(ab+bc+ac)(p+p^{\prime}+p^{\prime\prime})\), sive (propter I, et \(p+p^{\prime}+p^{\prime\prime}=-1\)) \[C=aa-bc\quad \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\ (\mathrm{III})\]

Iam etsi \(C\) hic a tribus incognitis pendeat, inter quas duae tantum aequationes habentur, tamen hae, adiumento conditionis, ex qua \(a,\allowbreak b,\allowbreak c\) sunt integri, ad plenam determinationem ipsius \(C\) sufficiunt. Quod ut ostendamus, aequationem II ita exhibemus \[\begin{aligned}12a+12b+12c+4&=36aa+36bb+36cc\\&\quad-36ab-36ac-36bc\\&\quad-24a+12b+12c+4\end{aligned}\] pars prior, per I, fit \(=12m+4=4n\); posterior vero reducitur ad \[(6a-3b-3c-2)^2+27(b-c)^2\] aut scribendo \(k\) pro \(2a-b-c\), ad \((3k-2)^2+27(b-c)^2\). Hinc patet, numerum \(4n\) (i. e. generaliter quadruplum cuiuslibet primi formae \(3m+1\)) per formam \(xx+27yy\) repraesentari posse, quod quidem sine difficultate e theoria
\SourceLeaf{453}
generali formarum binariarum deduci potest, attamen satis mirum est, talem discerptionem cum valoribus ipsarum \(a,\allowbreak b,\allowbreak c\) cohaerere. At numerus \(4n\) semper unico tantum modo in quadratum et quadratum \(27^{\mathrm{plex}}\) discerpi potest, quod ita demonstramus\HistoricalNote{*)}{Magis directe haecce propositio e principiis Sect. V probari posset.}. Si supponatur \[4n=tt+27uu=t^{\prime}t^{\prime}+27u^{\prime}u^{\prime}\] fieret \textit{primo} \[(tt^{\prime}-27uu^{\prime})^2+27(tu^{\prime}+t^{\prime}u)^2=16nn\] \textit{secundo} \[(tt^{\prime}+27uu^{\prime})^2+27(tu^{\prime}-t^{\prime}u)^2=16nn\] \textit{tertio} \[(tu^{\prime}+t^{\prime}u)(tu^{\prime}-t^{\prime}u)=4n(u^{\prime}u^{\prime}-uu)\] ex aequatione tertia sequitur, ipsum \(n\), quoniam est numerus primus, alterutrum numerorum \(tu^{\prime}+t^{\prime}u,\allowbreak tu^{\prime}-t^{\prime}u\) metiri; e prima et secunda vero patet, utrumque hunc numerum esse minorem quam \(n\); quare is, quem \(n\) metitur, necessario esse debet \(=0\), adeoque etiam \(u^{\prime}u^{\prime}-uu=0\), unde \(u^{\prime}u^{\prime}=uu\) et \(t^{\prime}t^{\prime}=tt\), i. e. duae illae discerptiones non differunt. Si itaque discerptionem ipsius \(4n\) in quadratum et quadratum \(27^{\mathrm{plex}}\) notam supponimus (quam vel per methodum directam Sect. V vel per indirectam in artt. 323, 324 traditam eruere licet) puta si habetur \(4n=MM+27NN\), quadrata \((3k-2)^2,\allowbreak (b-c)^2\) determinata erunt, et loco aequationis II duas iam nacti erimus. Sed facile patet, non solum quadratum \((3k-2)^2\) sed etiam radicem ipsam \(3k-2\) penitus determinatam esse; quum enim necessario sit vel \(=+M\) vel \(=-M\), ambiguitas inde tolletur, quod \(k\) fieri debet integer, quamobrem statuetur \(3k-2=+M\) vel \(=-M\), prout \(M\) est formae \(3z+1\) vel \(3z+2\)\HistoricalNote{\(\dagger\))}{Manifesto \(M\) nequit esse formae \(3z\), alioquin enim \(4n\) per \(3\) divisibilis evaderet. — Ad ambiguitatem, utrum \(b-c\) statui debeat \(=N\), an \(=-N\), hic non opus est respicere, neque etiam per rei naturam ullo modo auferri potest, quum ab electione radicis primitivae \(g\) pendeat, ita ut pro aliis radicibus primitivis differentia \(b-c\) positiva evadat, pro aliis negativa.}. Iam quum fiat \(k=2a-b-c=3a-m\), erit \(a=\frac13(m+k),\allowbreak \ b+c=m-a=\frac13(2m-k)\), unde \[\begin{aligned}C=aa-bc&=aa-\tfrac14(b+c)^2+\tfrac14(b-c)^2\\&=\tfrac19(m+k)^2-\tfrac1{36}(2m-k)^2+\tfrac14NN\\&=\tfrac1{12}kk+\tfrac13km+\tfrac14NN\end{aligned}\] atque sic omnes coëfficientes aequ. quaesitae inventi. \(Q.E.F.\) — Haec formula
\SourceLeaf{454}
adhuc simplicior evadit, si pro \(NN\) eius valor ex aequ. \((3k-2)^2+27NN=4n=12m+4\) substituitur, unde elicitur calculo facto \[C=\tfrac19(m+k+3km)=\tfrac19(m+kn)\] Idem valor etiam ad \((3k-2)NN+k^3-2kk+k-km+m\) reduci potest, quae expressio, ad usum quidem minus idonea, protinus monstrat, \(C\) ut par est, certo evadere integrum.

\textit{Ex.} Pro \(n=19\), fit \(4n=49+27\), unde \(3k-2=+7,\allowbreak k=3\), \(C=\frac19(6+57)=7\) et aequatio quaesita \(x^3+xx-6x-7=0\) ut supra (art. 351). — Simili modo pro \(n=7,\allowbreak 13,\allowbreak 31,\allowbreak 37,\allowbreak 43,\allowbreak 61,\allowbreak 67\) valor ipsius \(k\) eruitur resp. \(1,\allowbreak -1,\allowbreak 2,\allowbreak -3,\allowbreak -2,\allowbreak 1,\allowbreak -1\), unde \(C=1,\allowbreak -1,\allowbreak 8,\allowbreak -11,\allowbreak -8,\allowbreak 9,\allowbreak -5\).

Ceterum etsi problema in hoc art. solutum satis intricatum sit, tamen id supprimere noluimus, tum propter solutionis elegantiam, tum quod variis artificiis in usum vocandis occasionem dedit, quae in aliis quoque quaestionibus insigni cum fructu adhiberi poterunt\HistoricalNote{*)}{Corollar. Sit \(\varepsilon\) radix aequationis \(x^3-1=0\) et habebis \((p+\varepsilon p^{\prime}+\varepsilon\varepsilon p^{\prime\prime})^3=\frac n2(M+N\surd -27)\). Fiat \(\dfrac M{\surd 4n}=\cos\varphi,\allowbreak \quad\dfrac{N\surd 27}{\surd 4n}=\sin\varphi\) eritque \[\begin{gathered}p=-\tfrac13+\tfrac23\cos\tfrac13\varphi\surd n;\\M\equiv+1\ (\operatorname{mod.}3);\quad1\equiv M(1.2.3\ldots m)^3\ (\operatorname{mod.}n)\end{gathered}\] Setzt man \(3x+1=y\) so wird die Gleichung \(y^3-3ny-Mn=0\).}.

\Needspace{9\baselineskip}\begin{center}\itshape \textit{Aequationum per quas radices \(\Omega\) inveniuntur reductio ad puras.}\end{center}

\Needspace{6\baselineskip}\Article{359}
Disquisitiones praecc. circa \textit{inventionem} aequationum auxiliarium versabantur: iam de earum \textit{solutione} proprietatem magnopere insignem explicabimus. Constat, omnes summorum geometrarum labores, aequationum ordinem quartum superantium resolutionem generalem, sive (ut accuratius quid desideretur definiam) \textsc{affectarum reductionem ad puras}, inveniendi semper hactenus irritos fuisse, et vix dubium manet, quin hocce problema non tam analyseos hodiernae vires superet, quam potius aliquid impossibile proponat (Cf. quae de hoc argumento annotavimus in \textit{Demonstr. nova etc. art. 9}). Nihilominus certum est, innumeras aequationes affectas cuiusque gradus dari, quae talem reductionem ad puras admittant, geometrisque gratum fore speramus, si nostras aequationes auxiliares semper huc referendas esse ostenderimus. Sed propter amplum ambitum huius disquisitionis,
\SourceLeaf{455}
praecipua tantum momenta, quae ad possibilitatem ostendendam necessaria sunt, hoc loco tradimus, uberioremque tractationem, qua hoc argumentum perdignum est, ad aliud tempus differimus. Praemittendae sunt quaedam observationes generales circa radices aequ. \(x^e-1=0\), quae eum quoque casum complectantur, ubi \(e\) est numerus compositus.

I. Exhibentur hae radices (ut ex libris elementaribus notum est) per \(\cos\frac{kP}e+i\sin\frac{kP}e\), ubi pro \(k\) accipiendi sunt \(e\) numeri \(0,\allowbreak 1,\allowbreak 2,\allowbreak 3\ldots e-1\), aut quicunque alii his secundum modulum \(e\) congrui. Una radix, pro \(k=0\) aut generaliter pro \(k\) per \(e\) divisibili fit \(=1\); cuivis alii valori ipsius \(k\) radix ab \(1\) diversa respondet.

II. Quum sit \((\cos\frac{kP}e+i\sin\frac{kP}e)^\lambda=\cos\frac{\lambda kP}e+i\sin\frac{\lambda kP}e\), patet, si \(R\) sit radix talis, quae respondeat valori ipsius \(k\) ad \(e\) primo, in progressione \(R,\allowbreak RR,\allowbreak R^3\) etc. terminum \(e^{\mathrm{tum}}\) quidem esse \(=1\), omnes antecedentes vero ab \(1\) diversos. Hinc statim sequitur, omnes \(e\) quantitates \(1,\allowbreak R,\allowbreak RR,\allowbreak R^3\ldots R^{e-1}\) inaequales esse, et quum manifesto omnes aequationi \(x^e-1=0\) satisfaciant, exhibebunt omnes radices huius aequationis.

III. Denique in eadem suppositione aggregatum \[1+R^\lambda+R^{2\lambda}\ldots+R^{\lambda(e-1)}\ \text{fit}\ =0\] pro quovis valore integro ipsius \(\lambda\) per \(e\) non divisibili; etenim est \(=\frac{1-R^{\lambda e}}{1-R^\lambda}\), cuius fractionis numerator fit \(=0\), denominator vero non \(=0\). Quando vero \(\lambda\) per \(e\) divisibilis est, illud aggregatum manifesto fit \(=e\).

\Needspace{6\baselineskip}\Article{360}
Sit, ut semper in praecc., \(n\) numerus primus, \(g\) radix primitiva pro modulo \(n\), atque \(n-1\) productum e tribus integris positivis \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\): brevitatis caussa disquisitionem ita statim instituemus, ut etiam ad casus ubi \(\alpha\) aut \(\gamma=1\) pateat; quando \(\gamma=1\), pro aggregatis \((\gamma,1),\allowbreak (\gamma,g)\) etc. radices \([1],\allowbreak [g]\) etc. accipere oportebit. Supponamus itaque, ex omnibus \(\alpha\) aggregatis \(\varbeta\gamma\) terminorum cognitis \((\varbeta\gamma,1),\allowbreak (\varbeta\gamma,g),\allowbreak (\varbeta\gamma,gg)\ldots(\varbeta\gamma,g^{\alpha-1})\) deducenda esse aggregata \(\gamma\) terminorum, quod negotium supra ad aequationem affectam \(\varbeta^{\mathrm{ti}}\) gradus reduximus, nunc vero per puram aeque altam absolvere docebimus. Ad abbreviandum pro aggregatis \[(\gamma,1),(\gamma,g^\alpha),(\gamma,g^{2\alpha})\ldots(\gamma,g^{\alpha\varbeta-\alpha})\]
\SourceLeaf{456}
quae sub \((\varbeta\gamma,1)\) contenta sunt, scribemus \(a,\allowbreak b,\allowbreak c\ldots m\) resp.; pro his \[(\gamma,g),(\gamma,g^{\alpha+1})\ldots(\gamma,g^{\alpha\varbeta-\alpha+1})\] sub \((\varbeta\gamma,g)\) contentis resp. \(a^{\prime},\allowbreak b^{\prime}\ldots m^{\prime}\); pro his \[(\gamma,gg),(\gamma,g^{\alpha+2})\ldots(\gamma,g^{\alpha\varbeta-\alpha+2})\] resp. \(a^{\prime\prime},\allowbreak b^{\prime\prime}\ldots m^{\prime\prime}\) etc. usque ad ea, quae sub \((\varbeta\gamma,g^{\alpha-1})\) continentur.

I. Iam designet \(R\) indefinite radicem aequationis \(x^{\varbeta}-1=0\), supponamusque ex evolutione potestatis \(\varbeta^{\mathrm{tae}}\) functionis \[t=a+Rb+RRc\ldots+R^{\varbeta-1}m\] oriri per praecepta art. 345 \[\begin{aligned}&N+Aa+Bb+Cc\ldots+Mm\\&{}+A^{\prime}a^{\prime}+B^{\prime}b^{\prime}+C^{\prime}c^{\prime}\ldots+M^{\prime}m^{\prime}\\&{}+A^{\prime\prime}a^{\prime\prime}+B^{\prime\prime}b^{\prime\prime}+C^{\prime\prime}c^{\prime\prime}\ldots+M^{\prime\prime}m^{\prime\prime}\\&{}+\text{etc.}=T\end{aligned}\] ubi omnes coëfficientes \(N,\allowbreak A,\allowbreak B,\allowbreak A^{\prime}\) etc. erunt functiones rationales integrae ipsius \(R\). Supponantur etiam potestates \(\varbeta^{\mathrm{tae}}\) duarum aliarum functionum \[\begin{aligned}u&=R^{\varbeta} a+Rb+RRc\ldots+R^{\varbeta-1}m,\\u^{\prime}&=b+Rc+RRd\ldots+R^{\varbeta-2}m+R^{\varbeta-1}a\end{aligned}\] resp. evolvi in \(U\) et \(U^{\prime}\), perspicieturque facile ex art. 350, quum \(u^{\prime}\) oriatur ex \(t\) commutando aggregata \(a,\allowbreak b,\allowbreak c\ldots m\) resp. cum \(b,\allowbreak c,\allowbreak d\ldots a\), fore \[\begin{aligned}&U^{\prime}=N+Ab+Bc+Cd\ldots+Ma\\&{}+A^{\prime}b^{\prime}+B^{\prime}c^{\prime}+C^{\prime}d^{\prime}\ldots+M^{\prime}a^{\prime}\\&{}+A^{\prime\prime}b^{\prime\prime}+B^{\prime\prime}c^{\prime\prime}+C^{\prime\prime}d^{\prime\prime}\ldots+M^{\prime\prime}a^{\prime\prime}\\&{}+\text{etc.}\end{aligned}\]

Porro patet, quum sit \(u=Ru^{\prime}\), fore \(U=R^{\varbeta} U^{\prime}\), quare propter \(R^{\varbeta}=1\) coëfficientes correspondentes in \(U\) et \(U^{\prime}\) aequales erunt; denique, quum \(t\) et \(u\) in eo tantum differant, quod \(a\) in \(t\) per unitatem, in \(u\) per \(R^{\varbeta}\) multiplicatur, facile intelligitur, omnes coëfficientes correspondentes (i. e. qui eadem aggregata multiplicant) in \(T\) et \(U\) aequales esse, et proin etiam omnes coëfficientes correspondentes in \(T\) et \(U^{\prime}\). Hinc tandem colligitur \(A=B=C\) etc. \(=M\);
\SourceLeaf{457}
\(A^{\prime}=B^{\prime}=C^{\prime}\) etc., \(A^{\prime\prime}=B^{\prime\prime}=C^{\prime\prime}\) etc. etc., unde \(T\) reducitur ad formam talem \[N+A(\varbeta\gamma,1)+A^{\prime}(\varbeta\gamma,g)+A^{\prime\prime}(\varbeta\gamma,gg)\ \text{etc.}\] ubi singuli coëfficientes \(N,\allowbreak A,\allowbreak A^{\prime}\) etc. sub formam talem reducere licet \[pR^{\varbeta-1}+p^{\prime}R^{\varbeta-2}+p^{\prime\prime}R^{\varbeta-3}+\text{etc.}\] ita ut \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) etc. sint numeri integri dati.

II. Si pro \(R\) accipitur radix determinata aequationis \(x^{\varbeta}-1=0\) (cuius solutionem iam haberi supponimus), et quidem talis, cuius nulla inferior potestas quam \(\varbeta^{\mathrm{ta}}\) unitati aequalis est, etiam \(T\) quantitas determinata erit, ex qua \(t\) per aequationem puram \(t^{\varbeta}-T=0\) derivare licet. At quum haec aequatio \(\varbeta\) radices habeat, quae erunt \(t,\allowbreak Rt,\allowbreak RRt\ldots R^{\varbeta-1}t\), dubium videri potest, quamnam radicem adoptare oporteat. Hoc vero prorsus arbitrarium esse, ita facile apparebit. Meminisse oportet, postquam omnia aggregata \(\varbeta\gamma\) terminorum determinata sint, radicem \([1]\) eatenus tantum definitam esse, ut aliqua ex \(\varbeta\gamma\) radicibus in \((\varbeta\gamma,1)\) contentis hoc signo denotari debeat; et proin omnino arbitrarium esse, quidnam ex \(\varbeta\) aggregatis ipsum \((\varbeta\gamma,1)\) constituentibus per \(a\) designare velimus. Quodsi iam, aliquo aggregato determinato per \(a\) expresso supponatur fieri \(t=\mathfrak{T}\), facile perspicietur, si postea aggregatum id, quod modo designabatur per \(b\), per \(a\) denotare lubeat, ea quae antea erant \(c,\allowbreak d\ldots a,\allowbreak b\), nunc fieri \(b,\allowbreak c\ldots m,\allowbreak a\), adeoque valorem ipsius \(t\) nunc \(=\frac{\mathfrak{T}}R=\mathfrak{T}R^{\varbeta-1}\). Simili modo si per \(a\) id aggregatum exprimere placet, quod ab initio erat \(c\), valor ipsius \(t\) fiet \(\mathfrak{T}R^{\varbeta-2}\), et ita porro \(t\) cuicunque quantitatum \(\mathfrak{T},\allowbreak \mathfrak{T}R^{\varbeta-1},\allowbreak \mathfrak{T}R^{\varbeta-2}\) etc. aequalis censeri potest, \(i.\ e.\) cuilibet radici aequ. \(x^{\varbeta}-T=0\), prout aliud aliudve aggregatum sub \((\varbeta\gamma,1)\) contentum per \((\gamma,1)\) expressum supponatur. \(Q.\ E.\ D.\)

III. Postquam quantitas \(t\) hoc modo determinata est, \(\varbeta-1\) alias investigare oportet, quae ex \(t\) prodeunt, si in eius expressione pro \(R\) successive \(RR,\allowbreak R^3,\allowbreak R^4\ldots R^{\varbeta}\) substituantur, puta \[\begin{aligned}t^{\prime}&=a+RRb+R^4c\ldots+R^{2\varbeta-2}m,\\t^{\prime\prime}&=a+R^3b+R^6c\ldots+R^{3\varbeta-3}m\ \text{etc.}\end{aligned}\] Ultima quidem iam habetur, quum manifesto fiat \(=a+b+c\ldots+m=(\varbeta\gamma,1)\); reliquae vero sequenti modo erui possunt. Si per praecepta art. 345, simili modo ut \(t^{\varbeta}\) antea in I, productum \(t^{\varbeta-2}t^{\prime}\) evolvitur, probabitur per methodum praecedenti prorsus analogam, quod inde prodeat ad formam talem
\SourceLeaf{458}
\[\mathfrak{N}+\mathfrak{A}(\varbeta\gamma,1)+\mathfrak{A}^{\prime}(\varbeta\gamma,g)+\mathfrak{A}^{\prime\prime}(\varbeta\gamma,gg)\ \text{etc.}=T^{\prime}\] reduci posse, ita ut \(\mathfrak{N},\allowbreak \mathfrak{A},\allowbreak \mathfrak{A}^{\prime}\) etc. sint functiones rationales integrae ipsius \(R\), adeoque \(T^{\prime}\) quantitas nota, unde habebitur \(t^{\prime}=\frac{T^{\prime}tt}{T}\). Prorsus eodem modo, si ex evolutione producti \(t^{\varbeta-3}t^{\prime\prime}\) prodire supponitur \(T^{\prime\prime}\), haec expressio similem formam habebit et proin ex eius valore noto derivabitur \(t^{\prime\prime}\) per aequationem \(t^{\prime\prime}=\frac{T^{\prime\prime}t^3}{T}\); perinde \(t^{\prime\prime\prime}\) per aequationem talem invenietur \(t^{\prime\prime\prime}=\frac{T^{\prime\prime\prime\prime}t^4}{T}\), ita ut \(T^{\prime\prime\prime}\) sit quantitas nota etc.

Haec methodus non foret applicabilis, si fieri posset \(t=0\), unde etiam esse deberet \(T=T^{\prime}=T^{\prime\prime}\) etc. \(=0\); sed probari potest, hoc esse impossibile, etsi demonstrationem propter prolixitatem hoc loco supprimere oporteat. — Dantur etiam artificia peculiaria, per quae fractiones \(\frac{T^{\prime}}T,\allowbreak \frac{T^{\prime\prime}}T\) etc. in functiones rationales \textit{integras} ipsius \(R\) convertere licet: nec non methodi breviores pro eo casu ubi \(\alpha=1\) valores ipsarum \(t^{\prime},\allowbreak t^{\prime\prime}\) etc. eruendi, quae omnia hic silentio praeterire debemus.

IV. Denique simulac \(t,\allowbreak t^{\prime},\allowbreak t^{\prime\prime}\) etc. inventae sunt, habebitur statim per obs. III art. praec. \(t+t^{\prime}+t^{\prime\prime}+\text{etc.}=\varbeta a\), unde valor ipsius \(a\) notus erit, ex quo per art. 346 valores omnium reliquorum aggregatorum \(\gamma\) terminorum derivari poterunt. — Valores ipsorum \(b,\allowbreak c,\allowbreak d\) etc. etiam per aequationes sequentes elici possunt, quarum ratio cuivis attendenti facile patebit: \[\begin{aligned}\varbeta b&=R^{\varbeta-1}t+R^{\varbeta-2}t^{\prime}+R^{\varbeta-3}t^{\prime\prime}+\text{etc.}\\\varbeta c&=R^{2\varbeta-2}t+R^{2\varbeta-4}t^{\prime}+R^{2\varbeta-6}t^{\prime\prime}+\text{etc.}\\\varbeta d&=R^{3\varbeta-3}t+R^{3\varbeta-6}t^{\prime}+R^{3\varbeta-9}t^{\prime\prime}+\text{etc. etc.}\end{aligned}\]

Ex magno numero observationum ad disquisitionem praec. pertinentium hic unam tantum attingimus. Quod attinet ad solutionem aequationis purae \(x^{\varbeta}-T=0\), facile patet, \(T\) in plerisque casibus valorem imaginarium \(P+iQ\) habere, unde illa solutio partim a sectione anguli (cuius tangens \(=\frac QP\)) partim a sectione rationis (unitatis ad \(\surd(PP+QQ)\)) in \(\varbeta\) partes, ut constat, pendebit. Ubi valde mirabile est (quod tamen fusius hic non exsequimur), valorem ipsius \({}^{\varbeta}\!\surd(PP+QQ)\) semper \textit{rationaliter} per quantitates iam notas exprimi posse, ita ut, praeter extractionem radicis quadraticae, ad solutionem \textit{sola} sectio anguli requiratur, \(e.\ g.\) pro \(\varbeta=3\) sola trisectio anguli.

Tandem quum nihil obstet, quo minus statuamus \(\alpha=1,\allowbreak \gamma=1\) adeoque
\SourceLeaf{459}
\(\varbeta=n-1\): manifestum est, solutionem aequationis \(x^n-1=0\) statim reduci posse ad solutionem aequationis purae \(n-1^{\mathrm{ti}}\) gradus \(x^{n-1}-T=0\), ubi \(T\) per radices aequationis \(x^{n-1}-1=0\) determinabitur. Unde adiumento observationis modo factae colligitur, sectionem circuli integri in \(n\) partes requirere \(1^{\circ}\) sectionem circuli integri in \(n-1\) partes, \(2^{\circ}\) sectionem alius arcus, qui illa sectione facta construi potest, in \(n-1\) partes, \(3^{\circ}\) extractionem unius radicis quadratae, et quidem ostendi potest, hanc semper esse \(\surd n\).

\Needspace{9\baselineskip}\begin{center}\itshape \textit{Applicatio disquisitionum praecedentium ad functiones trigonometricas.}\\\textit{Methodus, angulos quibus singulae radices \(\Omega\) respondeant dignoscendi.}\end{center}

\Needspace{6\baselineskip}\Article{361}
Superest, ut nexum inter radices \(\Omega\) atque functiones trigonometricas angulorum \(\frac Pn,\allowbreak \frac{2P}n,\allowbreak \frac{3P}n\ldots\frac{(n-1)P}n\) adhuc propius contemplemur. Methodus, quam pro inveniendis radicibus \(\Omega\) exposuimus, ita comparata est, ut adhuc incertum relinquat (nisi tabulae sinuum inter laborem ita ut supra diximus consultae fuerint, quod tamen minus directum foret), \textit{quaenam} radices \textit{singulis} illis angulis respondeant \(i.\ e.\) quaenam radix sit \(=\cos\frac Pn+i\sin\frac Pn\), quaenam \(=\cos\frac{2P}n+i\sin\frac{2P}n\) etc. Haec vero incertitudo facile discutitur, reflectendo, cosinus angulorum \(\frac Pn,\allowbreak \frac{2P}n,\allowbreak \frac{3P}n\ldots\frac{(n-1)P}{2n}\) continuo decrescere (siquidem etiam signorum ratio habeatur), sinus omnes positivos esse; angulos \(\frac{(n-1)P}n,\allowbreak \frac{(n-2)P}n,\allowbreak \frac{(n-3)P}n\ldots\frac{(n+1)P}{2n}\) vero eosdem resp. cosinus habere ut illos, sinus autem negativos ceterum magnitudine absoluta sinubus illorum aequales. Quare e radicibus \(\Omega\) duae istae, quae partes reales maximas (inter se aequales) habent, respondebunt angulis \(\frac Pn,\allowbreak \frac{(n-1)P}n\), et quidem priori ea, ubi quantitas imaginaria \(i\) per quantitatem positivam, posteriori ea, ubi \(i\) per quantitatem negativam multiplicata est. Ex \(n-3\) reliquis radicibus istae rursus, quae maximas partes reales habent, angulis \(\frac{2P}n,\allowbreak \frac{(n-2)P}n\) respondebunt et sic porro. — Simulac ea radix cui angulus \(\frac Pn\) respondet agnita est, eae quae angulis reliquis respondent etiam inde distingui poterunt, quod, si illa supponatur esse \(=[\lambda]\), angulis \(\frac{2P}n,\allowbreak \frac{3P}n,\allowbreak \frac{4P}n\) etc. manifesto respondebunt radices \([2\lambda],\allowbreak [3\lambda],\allowbreak [4\lambda]\) etc. Ita in exemplo art. 353 illico videtur, angulo \(\frac1{19}P\) aliam radicem respondere non posse quam hanc \([11]\) anguloque \(\frac{18}{19}P\) radicem \([8]\): similiter angulis \(\frac2{19}P,\allowbreak \frac{17}{19}P,\allowbreak \frac3{19}P,\allowbreak \frac{16}{19}P\) etc. respondebunt radices \([3],\allowbreak [16],\allowbreak [14],\allowbreak [5]\) etc. In exemplo art. 354 angulo \(\frac1{17}P\) manifesto respondet radix \([1]\), angulo \(\frac2{17}P\) haec \([2]\) etc. Hoc itaque modo cosinus et sinus angulorum \(\frac Pn,\allowbreak \frac{2P}n\) etc. plene determinati erunt.
\SourceLeaf{460}

\Needspace{9\baselineskip}\begin{center}\itshape \textit{Tangentes, cotangentes, secantes et cosecantes e sinubus et cosinubus absque divisione derivantur.}\end{center}

\Needspace{6\baselineskip}\Article{362}
Quod vero attinet ad reliquas functiones trigonometricas horum angulorum, possent eae quidem e cosinubus et sinubus respondentibus per methodos vulgo notas facile derivari, puta secantes et tangentes, dividendo unitatem et sinus per cosinus; nec non cosecantes et cotangentes, dividendo unitatem et cosinus per sinus. Sed commodius plerumque idem obtinetur adiumento formularum sequentium absque divisionibus per meras additiones. Sit \(\omega\) angulus quicunque ex his \(\frac Pn,\allowbreak \frac{2P}n\ldots\frac{(n-1)P}n\) atque \(\cos\omega+i\sin\omega=R\), unde \(R\) erit aliqua e radicibus \(\Omega\), \[\begin{aligned}\cos\omega&=\tfrac12(R+\tfrac1R)=\frac{1+RR}{2R},\\\sin\omega&=\tfrac1{2i}(R-\tfrac1R)=\frac{i(1-RR)}{2R}\end{aligned}\] Hinc fit \[\begin{gathered}\sec\omega=\frac{2R}{1+RR}.\quad\operatorname{tang}\omega=\frac{i(1-RR)}{1+RR},\\\operatorname{cosec}\omega=\frac{2Ri}{RR-1},\quad\operatorname{cotang}\omega=\frac{i(RR+1)}{RR-1}\end{gathered}\] Iam numeratores harum quatuor fractionum ita transformare ostendemus, ut per denominatores divisibiles evadant.

I. Propter \(R=R^{n+1}=R^{2n+1}\), fit \(2R=R+R^{2n+1}\), quam expressionem per \(1+RR\) divisibilem esse patet, quum \(n\) sit numerus impar. Hinc fit \[\sec\omega=R-R^3+R^5-R^7\ldots+R^{2n-1}\] adeoque (quum propter \(\sin\omega=-\sin(2n-1)\omega,\allowbreak \ \sin3\omega=-\sin(2n-3)\omega\) etc. manifesto fiat \(\sin\omega-\sin3\omega+\sin5\omega\ldots+\sin(2n-1)\omega=0\)) \[\sec\omega=\cos\omega-\cos3\omega+\cos5\omega\ldots+\cos(2n-1)\omega\] sive tandem, (quoniam \(\cos\omega=\cos(2n-1)\omega,\allowbreak \ \cos3\omega=\cos(2n-3)\omega\) etc.), \[=2(\cos\omega-\cos3\omega+\cos5\omega\ldots\mp\cos(n-2)\omega)\pm\cos n\omega\] signo superiori vel inferiori valente prout \(n\) est formae \(4k+1\) vel \(4k+3\). Manifesto haec formula etiam ita exhiberi potest \[\sec\omega=\pm(1-2\cos2\omega+2\cos4\omega\ldots\pm2\cos(n-1)\omega)\]

II. Simili modo substituendo \(1-R^{2n+2}\) pro \(1-RR\), prodit
\SourceLeaf{461}
\[\operatorname{tang}\omega=i(1-RR+R^4-R^6\ldots-R^{2n})\] sive (quoniam \(1-R^{2n}=0,\allowbreak \ RR-R^{2n-2}=2i\sin2\omega,\allowbreak \ R^4-R^{2n-4}=2i\sin4\omega\) etc.), \[\operatorname{tang}\omega=2(\sin2\omega-\sin4\omega+\sin6\omega\ldots\mp\sin(n-1)\omega)\]

III. Quum habeatur \(1+RR+R^4\ldots+R^{2n-2}=0\) fit \[\begin{aligned}n&=n-1-RR-R^4\ldots R^{2n-2}\\&=(1-1)+(1-RR)+(1-R^4)\ldots+(1-R^{2n-2})\end{aligned}\] cuius aggregati partes singulae per \(1-RR\) sunt divisibiles. Hinc \[\begin{aligned}\frac n{1-RR}&=1+(1+RR)+(1+RR+R^4)\ldots\\&\quad+(1+RR+R^4\ldots+R^{2n-4})\\&=(n-1)+(n-2)RR+(n-3)R^4\ldots+R^{2n-4}\end{aligned}\] quocirca multiplicando per \(2\), subtrahendo \[0=(n-1)(1+RR+R^4\ldots+R^{2n-2})\] rursusque per \(R\) multiplicando fit \[\begin{aligned}\frac{2nR}{1-RR}&=(n-1)R+(n-3)R^3+(n-5)R^5\ldots\\&\quad-(n-3)R^{2n-3}-(n-1)R^{2n-1}\end{aligned}\] unde protinus deducitur \[\begin{aligned}\operatorname{cosec}\omega&=\frac1n\bigl((n-1)\sin\omega+(n-3)\sin3\omega\ldots\\&\qquad\qquad-(n-1)\sin(2n-1)\omega\bigr)\\&=\frac2n\bigl((n-1)\sin\omega+(n-3)\sin3\omega\\&\qquad\qquad+\text{etc.}+2\sin(n-2)\omega\bigr)\end{aligned}\] quae formula etiam ita exhiberi potest \[\operatorname{cosec}\omega=-\frac2n(2\sin2\omega+4\sin4\omega+6\sin6\omega\ldots+(n-1)\sin(n-1)\omega)\]

IV. Multiplicando valorem ipsius \(\frac n{1-RR}\) supra traditum per \(1+RR\) et subtrahendo \[0=(n-1)(1+RR+R^4\ldots+R^{2n-2})\] prodit \[\frac{n(1+RR)}{1-RR}=(n-2)RR+(n-4)R^4+(n-6)R^6\ldots-(n-2)R^{2n-2}\]
\SourceLeaf{462}
unde statim sequitur \[\begin{aligned}\operatorname{cotang}\omega&=\frac1n\bigl((n-2)\sin2\omega+(n-4)\sin4\omega\\&\qquad+(n-6)\sin6\omega\ldots-(n-2)\sin(n-2)\omega\\&=\frac2n((n-2)\sin2\omega+(n-4)\sin4\omega\ldots\\&\qquad+3\sin(n-3)\omega+\sin(n-1)\omega)\end{aligned}\] quam formulam etiam hocce modo exhibere licet \[\operatorname{cotang}\omega=-\frac2n(\sin\omega+3\sin3\omega\ldots+(n-2)\sin(n-2)\omega)\]

\Needspace{9\baselineskip}\begin{center}\textit{Methodus, aequationes pro functionibus trigonometricis successive deprimendi.}\end{center}

\Needspace{6\baselineskip}\Article{363}
Quemadmodum, supponendo \(n-1=ef\), functio \(X\) in \(e\) factores \(f\) dimensionum resolvi potest, simulac valores omnium \(e\) aggregatorum \(f\) terminorum innotuerunt (art. 348): ita tunc etiam, supponendo \(Z=0\) esse aequationem \(n-1^{\mathrm{ti}}\) ordinis, cuius radices sint sinus aut quaelibet aliae functiones trigonometricae angulorum \(\frac Pn,\allowbreak \frac{2P}n\ldots\frac{(n-1)P}n\), functio \(Z\) in \(e\) factores \(f\) dimensionum resolvi poterit, cuius rei praecipua momenta haec sunt.

Constet \(\Omega\) ex \(e\) periodis \(f\) terminorum his \((f,1)=P,\allowbreak P^{\prime}.P^{\prime\prime}\) etc., periodusque \(P\) e radicibus \([1],\allowbreak [a],\allowbreak [b],\allowbreak [c]\) etc.; \(P^{\prime}\) ex his \([a^{\prime}],\allowbreak [b^{\prime}],\allowbreak [c^{\prime}]\) etc.; \(P^{\prime\prime}\) ex his \([a^{\prime\prime}],\allowbreak [b^{\prime\prime}],\allowbreak [c^{\prime\prime}]\) etc. etc. Respondeat radici \([1]\) angulus \(\omega\), adeoque radicibus \([a],\allowbreak [b]\) etc. anguli \(a\omega,\allowbreak b\omega\) etc., radicibus \([a^{\prime}],\allowbreak [b^{\prime}]\) etc. anguli \(a^{\prime}\omega,\allowbreak b^{\prime}\omega\) etc., radicibus \([a^{\prime\prime}],\allowbreak [b^{\prime\prime}]\) etc. anguli \(a^{\prime\prime}\omega,\allowbreak b^{\prime\prime}\omega\) etc. etc.: perspicieturque facile, omnes hos angulos simul sumtos cum angulis \(\frac Pn,\allowbreak \frac{2P}n,\allowbreak \frac{3P}n\ldots\frac{(n-1)P}n\) respectu functionum trigonometricarum\HistoricalNote{*)}{Hoc respectu duo anguli conveniunt, quorum differentia vel peripheriae integrae vel alicui eius multiplo aequalis est, quales \textit{secundum peripheriam congruos} vocare possemus, si congruentiam sensu aliquantum latiori intelligere luberet.} convenire. Quodsi itaque functio, de qua agitur, per characterem \(\varphi\) angulo praefixum denotetur; productum ex \(e\) factoribus \[x-\varphi\omega,\quad x-\varphi a\omega,\quad x-\varphi b\omega\quad\text{etc.}\] statuatur \(=Y\), productum ex his \(x-\varphi a^{\prime}\omega,\allowbreak x-\varphi b^{\prime}\omega\) etc. \(=Y^{\prime}\), productum ex his \(x-\varphi a^{\prime\prime}\omega,\allowbreak x-\varphi b^{\prime\prime}\omega\) etc. \(=Y^{\prime\prime}\) etc.: necessario erit productum \(YY^{\prime}Y^{\prime\prime}\ldots=Z\). Superest iam, ut demonstremus, omnes coëfficientes in functionibus \(Y,\allowbreak Y^{\prime},\allowbreak Y^{\prime\prime}\) etc. ad formam talem
\SourceLeaf{463}
\[A+B(f,1)+C(f,g)+D(f,gg)\ldots+L(f,g^{e-1})\] reduci posse, quo facto manifesto omnes pro cognitis habendi erunt, simulac valores omnium aggregatorum \(f\) terminorum innotuerunt: hoc sequenti modo efficiemus.

Sicuti \(\cos\omega=\tfrac12[1]+\tfrac12[1]^{n-1},\allowbreak \ \sin\omega=-\tfrac12i[1]+\tfrac12i[1]^{n-1}\), ita per art. praec. reliquae quoque functiones trigonometricae anguli \(\omega\) ad formam talem reduci possunt \(\mathfrak A+\mathfrak B[1]+\mathfrak C[1]^2+\mathfrak D[1]^3+\text{etc.}\), nulloque negotio perspicitur, functionem anguli \(k\omega\) tunc fieri \(=\mathfrak A+\mathfrak B[k]+\mathfrak C[k]^2+\mathfrak D[k]^3+\text{etc.}\) denotante \(k\) integrum quemcunque. Iam quum singuli coëfficientes in \(Y\) sint functiones rationales integrae invariabiles ipsarum \(\varphi\omega,\allowbreak \varphi a\omega,\allowbreak \varphi b\omega\) etc., perspicuum est, si pro his quantitatibus valores sui substituantur, singulos coëfficientes fieri functiones rationales integras invariabiles ipsarum \([1],\allowbreak [a],\allowbreak [b]\) etc.; quamobrem per art. 347 ad formam \(A+B(f,1)+C(f,g)+\text{etc.}\) reducentur. Et prorsus simili ratione etiam omnes coëfficientes in \(Y^{\prime},\allowbreak Y^{\prime\prime}\) etc. ad formam similem reducere licebit. \textit{Q. E. D.}

\Needspace{6\baselineskip}\Article{364}
Circa problema art. praec. quasdam adhuc observationes adiicimus.

I. Quum singuli coëfficientes in \(Y^{\prime}\) sint functiones tales radicum in periodo \(P^{\prime}\) (quam \(=(f,a^{\prime})\) statuere licet) contentarum, quales functiones radicum in \(P\) sunt coëfficientes respondentes in \(Y\), ex art. 347 manifestum est, \(Y^{\prime}\) ex \(Y\) derivari posse, si modo ubique in \(Y\) pro \((f,1),\allowbreak (f,g),\allowbreak (f,gg)\) etc. resp. substituantur \((f,a^{\prime}),\allowbreak (f,a^{\prime}g),\allowbreak (f,a^{\prime}gg)\) etc. Et perinde \(Y^{\prime\prime}\) ex \(Y\) derivabitur substituendo ubique in \(Y\) pro \((f,1),\allowbreak (f,g),\allowbreak (f,gg)\) etc. resp. \((f,a^{\prime\prime}),\allowbreak (f,a^{\prime\prime}g),\allowbreak (f,a^{\prime\prime}gg)\) etc. etc. Simulatque igitur functio \(Y\) evoluta est, reliquae \(Y^{\prime},\allowbreak Y^{\prime\prime}\) etc. nullo negotio inde sequentur.

II. Supponendo \[Y=x^f-\alpha x^{f-1}+\varbeta x^{f-2}-\text{etc.}\] coëfficientes \(\alpha,\allowbreak \varbeta\) etc. erunt resp. summa radicum aequ. \(Y=0\quad i.\ e.\) quantitatum \(\varphi\omega,\allowbreak \varphi a\omega,\allowbreak \varphi b\omega\) etc., summa productorum e binis etc. At plerumque hi coëfficientes multo commodius eruentur per methodum ei, quae art. 349 tradita est, similem, computando summam radicum \(\varphi\omega,\allowbreak \varphi a\omega,\allowbreak \varphi b\omega\) etc., summam quadratorum,
\SourceLeaf{464}
cuborum etc., atque hinc per theorema Newtonianum illos coëfficientes deducendo. — Quoties \(\varphi\) designat tangentem, secantem, cotangentem aut cosecantem, adhuc alia compendia dantur, quae tamen silentio hic praeterimus.

III. Considerationem peculiarem meretur is casus, ubi \(f\) est numerus par, adeoque quaevis periodus \(P,\allowbreak P^{\prime},\allowbreak P^{\prime\prime}\) etc. ex \(\tfrac12f\) periodis binorum terminorum composita. Constet \(P\) ex his \((2,1),\allowbreak (2,\mathfrak{a}),\allowbreak (2,\mathfrak{b}),\allowbreak (2,\mathfrak{c})\) etc., convenientque numeri \(1,\allowbreak \mathfrak{a},\allowbreak \mathfrak{b},\allowbreak \mathfrak{c}\) etc. atque \(n-1,\allowbreak n-\mathfrak{a}.n-\mathfrak{b},\allowbreak n-\mathfrak{c}\) etc. simul sumti, cum his \(1,\allowbreak a,\allowbreak b,\allowbreak c\) etc. aut saltem (quod hic eodem redit) his secundum modulum \(n\) congrui erunt. Sed est \(\varphi(n-1)\omega=\pm\varphi\omega,\allowbreak \ \varphi(n-\mathfrak{a})\omega=\pm\varphi \mathfrak{a}\omega\) etc., signis superioribus valentibus, quoties \(\varphi\) designat cosinum aut secantem, inferioribus. quando \(\varphi\) exprimit sinum, tangentem, cotangentem aut cosecantem. Hinc colligitur, in duobus casibus prioribus inter factores, e quibus compositus est \(Y\), binos semper aequales. adeoque \(Y\) quadratum esse, et quidem \(Y=yy\), si \(y\) ponatur aequalis producto ex \[x-\varphi\omega,\ x-\varphi \mathfrak{a}\omega,\ x-\varphi \mathfrak{b}\omega\text{ etc.}\]

Similiter in iisdem casibus functiones reliquae \(Y^{\prime},\allowbreak Y^{\prime\prime}\) etc. quadrata erunt, et quidem supponendo \(P^{\prime}\) constare ex \((2,\mathfrak{a}^{\prime}),\allowbreak (2,\mathfrak{b}^{\prime}),\allowbreak (2,\mathfrak{c}^{\prime})\) etc.; \(P^{\prime\prime}\) ex \((2,\mathfrak{a}^{\prime\prime}),\allowbreak (2,\mathfrak{b}^{\prime\prime}),\allowbreak (2,\mathfrak{c}^{\prime\prime})\) etc. etc., productum ex \(x-\varphi \mathfrak{a}^{\prime}\omega,\allowbreak x-\varphi \mathfrak{b}^{\prime}\omega,\allowbreak x-\varphi \mathfrak{c}^{\prime}\omega\) etc. esse \(=y^{\prime}\), productum ex \(x-\varphi \mathfrak{a}^{\prime\prime}\omega,\allowbreak x-\varphi \mathfrak{b}^{\prime\prime}\omega\) etc. \(=y^{\prime\prime}\) etc., erit \(Y^{\prime}=y^{\prime}y^{\prime},\allowbreak \ Y^{\prime\prime}=y^{\prime\prime}y^{\prime\prime}\) etc.; nec non etiam functio \(Z\) quadratum erit (conf. supra art.337), et radix producto ex \(y,\allowbreak y^{\prime},\allowbreak y^{\prime\prime}\) etc. aequalis. Ceterum facile perspicitur, \(y^{\prime},\allowbreak y^{\prime\prime}\) etc. perinde ex \(y\) derivari, ut \(Y^{\prime},\allowbreak Y^{\prime\prime}\) etc. ex \(Y\) sequi ante in I diximus; nec non singulos coëfficientes in \(y\) quoque ad formam \[A+B(f,1)+C(f,g)+\text{etc.}\] reduci posse, quum summae singularum potestatum rad. aequ. \(y=0\) manifesto sint semisses potestatum aequ. \(Y=0\), adeoque ad talem formam reducibiles. In quatuor casibus posterioribus autem \(Y\) erit productum e factoribus \[xx-(\varphi\omega)^2,\ xx-(\varphi \mathfrak{a}\omega)^2,\ xx-(\varphi \mathfrak{b}\omega)^2\text{ etc.}\] adeoque formae \[x^f-\lambda x^{f-2}+\mu x^{f-4}-\text{etc.}\] patetque coëfficientes \(\lambda,\allowbreak \mu\) etc. e summis quadratorum, biquadratorum etc. ra\SourceLeaf{465}dicum \(\varphi\omega,\allowbreak \varphi \mathfrak{a}\omega,\allowbreak \varphi \mathfrak{b}\omega\) etc. deduci posse; et similiter se habebunt functiones \(Y^{\prime},\allowbreak Y^{\prime\prime}\) etc.

\textit{Ex.} I. Sit \(n=17,\allowbreak f=8\) atque designet \(\varphi\) cosinum. Hinc fit \[\begin{aligned}Z=\bigl(&x^8+\tfrac12x^7-\tfrac74x^6-\tfrac34x^5+\tfrac{15}{16}x^4\\&+\tfrac5{16}x^3-\tfrac5{32}xx-\tfrac1{32}x+\tfrac1{256}\bigr)^2\end{aligned}\] oportetque adeo \(\surd Z\) in duos factores quaternarum dimensionum \(y,\allowbreak y^{\prime}\) resolvere. Periodus \(P=(8,1)\) constat ex \((2,1),\allowbreak (2,9),\allowbreak (2,13),\allowbreak (2,15)\), unde \(y\) erit productum e factoribus \[x-\varphi\omega,\ x-\varphi9\omega,\ x-\varphi13\omega,\ x-\varphi15\omega\] Substituendo \(\tfrac12[k]+\tfrac12[n-k]\) pro \(\varphi k\omega\), invenitur \[\begin{gathered}\varphi\omega+\varphi9\omega+\varphi13\omega+\varphi15\omega=\tfrac12(8,1),\\(\varphi\omega)^2+(\varphi9\omega)^2+(\varphi13\omega)^2+(\varphi15\omega)^2=2+\tfrac14(8,1)\end{gathered}\] perinde summa cuborum \(=\tfrac38(8,1)+\tfrac18(8,3)\), summa biquadratorum \(=1\tfrac12+\tfrac5{16}(8,1)\); hinc per theorema Newtonianum coëfficientibus in \(y\) determinatis prodit \[\begin{aligned}y&=x^4-\tfrac12(8,1)x^3+\tfrac14((8,1)+2(8,3))xx\\&\quad-\tfrac18((8,1)+3(8,3))x+\tfrac1{16}((8,1)+(8,3))\end{aligned}\] \(y^{\prime}\) vero ex \(y\) derivatur commutando \((8,1)\) cum \((8,3)\); substituendo itaque pro \((8,1),\allowbreak (8,3)\) valores \(-\tfrac12+\tfrac12\surd17,\allowbreak -\tfrac12-\tfrac12\surd17\) fit \[\begin{aligned}y&=x^4+(\tfrac14-\tfrac14\surd17)x^3-(\tfrac38+\tfrac18\surd17)xx\\&\quad+(\tfrac14+\tfrac18\surd17)x-\tfrac1{16}\end{aligned}\] \[\begin{aligned}y^{\prime}&=x^4+(\tfrac14+\tfrac14\surd17)x^3-(\tfrac38-\tfrac18\surd17)xx\\&\quad+(\tfrac14-\tfrac18\surd17)x-\tfrac1{16}\end{aligned}\] Simili modo \(\surd Z\) in quatuor factores binarum dimensionum resolvi potest, quorum primus erit \((x-\varphi\omega)(x-\varphi13\omega)\), secundus \((x-\varphi9\omega)(x-\varphi15\omega)\), tertius \((x-\varphi3\omega)(x-\varphi5\omega)\), quartus \((x-\varphi10\omega)(x-\varphi11\omega)\), omnesque coëfficientes in his factoribus per quatuor aggregata \((4,1),\allowbreak (4,9),\allowbreak (4,3),\allowbreak (4,10)\) exprimi poterunt. Manifesto autem productum e factore primo in secundum erit \(y\), productum e tertio in quartum \(y^{\prime}\).

\textit{Ex.} II. Si, omnibus reliquis manentibus, \(\varphi\) sinum indicare supponitur, ita ut \[\begin{aligned}Z&=x^{16}-\tfrac{17}4x^{14}+\tfrac{119}{16}x^{12}-\tfrac{221}{32}x^{10}\\&\quad+\tfrac{935}{256}x^8-\tfrac{561}{512}x^6+\tfrac{357}{2048}x^4-\tfrac{51}{4096}xx+\tfrac{17}{65536}\end{aligned}\] in duos factores 8 dimensionum \(y,\allowbreak y^{\prime}\) resolvere oporteat, erit \(y\) productum e
\SourceLeaf{466}
quatuor factoribus duplicibus \[xx-(\varphi\omega)^2,\ xx-(\varphi9\omega)^2,\ xx-(\varphi13\omega)^2,\ xx-(\varphi15\omega)^2\] Iam quum sit \(\varphi k\omega=-\tfrac12i[k]+\tfrac12i[n-k]\), erit \[\begin{aligned}(\varphi k\omega)^2&=-\tfrac14[2k]+\tfrac12[n]-\tfrac14[2n-2k]\\&=\tfrac12-\tfrac14[2k]-\tfrac14[2n-2k]\end{aligned}\] hinc deducitur summa quadratorum radicum \(\varphi\omega,\allowbreak \varphi9\omega,\allowbreak \varphi13\omega.\varphi15\omega\) haec \(2-\tfrac14(8,1)\), earundem biquadratorum summa \(=\tfrac32-\tfrac3{16}(8,1)\), summa potestatum sextarum \(=\tfrac54-\tfrac9{64}(8,1)-\tfrac1{64}(8,3)\), summa octavarum \(\tfrac{35}{32}-\tfrac{27}{256}(8,1)-\tfrac1{32}(8,3)\). Hinc fit \[\begin{aligned}y={}&x^8-(2-\tfrac14(8,1))x^6\\&+(\tfrac32-\tfrac5{16}(8,1)+\tfrac18(8,3))x^4\\&-(\tfrac12-\tfrac9{64}(8,1)+\tfrac5{64}(8,3))xx\\&+\tfrac1{16}-\tfrac5{256}(8,1)+\tfrac3{256}(8,3)\end{aligned}\] \(y^{\prime}\) derivatur ex \(y\) commutando \((8,1),\allowbreak (8,3)\), ita ut per substitutionem valorum horum aggregatorum habeatur \[\begin{aligned}y&=x^8-(\tfrac{17}8-\tfrac18\surd17)x^6+(\tfrac{51}{32}-\tfrac7{32}\surd17)x^4\\&\quad-(\tfrac{17}{32}-\tfrac7{64}\surd17)xx+\tfrac{17}{256}-\tfrac1{64}\surd17\end{aligned}\] \[\begin{aligned}y^{\prime}&=x^8-(\tfrac{17}8+\tfrac18\surd17)x^6+(\tfrac{51}{32}+\tfrac7{32}\surd17)x^4\\&\quad-(\tfrac{17}{32}+\tfrac7{64}\surd17)xx+\tfrac{17}{256}+\tfrac1{64}\surd17\end{aligned}\] Perinde \(Z\) in quatuor factores resolvi potest, quorum coëfficientes per aggregata quatuor terminorum exprimi possunt, et quidem productum e duobus erit \(y\), productum e duobus reliquis \(y^{\prime}\).

\Needspace{9\baselineskip}\begin{center}\textit{Sectiones circuli, quas per aequationes quadraticas sive per\\constructiones geometricas perficere licet.}\end{center}

\Needspace{6\baselineskip}\Article{365}
Reduximus itaque, per disquisitiones praecedentes, sectionem circuli in \(n\) partes, si \(n\) est numerus primus, ad solutionem tot aequationum, in quot factores resolvere licet numerum \(n-1\), quarum aequationum gradus per magnitudinem factorum determinantur. Quoties itaque \(n-1\) est potestas numeri 2, quod evenit pro valoribus ipsius \(n\) his 3, 5, 17, 257, 65537 etc., sectio circuli ad solas aequationes quadraticas reducetur, functionesque trigonometricae angulorum \(\frac Pn,\allowbreak \frac{2P}n\) etc. per radices quadraticas plus minusve complicatas (pro magnitudine ipsius \(n\)) exhiberi poterunt; quocirca in his casibus sectio circuli in \(n\) partes, sive descriptio polygoni regularis \(n\) laterum manifesto per constructiones geome\SourceLeaf{467}tricas absolvi poterit. Ita \(e.\ g.\) pro \(n=17\) ex artt.354.361 facile pro cosinu anguli \(\tfrac1{17}P\) expressio haec derivatur: \[\begin{aligned}&-\tfrac1{16}+\tfrac1{16}\surd17+\tfrac1{16}\surd(34-2\surd17)\\&\quad+\tfrac18\surd(17+3\surd17-\surd(34-2\surd17)\\&\qquad\qquad-2\surd(34+2\surd17))\end{aligned}\] cosinus multiplorum illius anguli formam similem, sinus autem uno signo radicali plus habent. Magnopere sane est mirandum, quod, quum iam Euclidis temporibus circuli divisibilitas geometrica in tres et quinque partes nota fuerit, nihil his inventis intervallo 2000 annorum adiectum sit, omnesque geometrae tanquam certum pronunciaverint, praeter illas sectiones easque, quae sponte inde emanant, puta sectiones in \(15,\allowbreak 3.2^\mu,\allowbreak 5.2^\mu,\allowbreak 15.2^\mu\) nec non in \(2^\mu\) partes, nullas alias per constructiones geometricas absolvi posse. — Ceterum facile probatur, si numerus primus \(n\) sit \(=2^m+1\), etiam exponentem \(m\) alios factores primos quam numerum 2 implicare non posse, adeoque vel \(=1\) vel \(=2\) vel altiori potestati numeri 2 aequalem esse debere; si enim \(m\) per ullum numerum imparem \(\zeta\) (unitate maiorem) divisibilis esset atque \(m=\zeta\eta\), foret \(2^m+1\) divisibilis per \(2^\eta+1\), adeoque necessario compositus. Omnes itaque valores ipsius \(n\), pro quibus ad meras aequationes quadraticas deferimur. sub forma \(2^{2^\nu}+1\) continentur; ita quinque numeri 3, 5, 17, 257, 65537 prodeunt statuendo \(\nu=0,\allowbreak 1,\allowbreak 2,\allowbreak 3,\allowbreak 4\) sive \(m=1,\allowbreak 2,\allowbreak 4,\allowbreak 8,\allowbreak 16\). Neutiquam vero pro \textit{omnibus} numeris sub illa forma contentis sectio circuli geometrice perficitur, sed pro iis tantum, qui sunt numeri primi. Fermatius quidem inductione deceptus affirmaverat, omnes numeros sub illa forma contentos necessario primos esse: at ill. Euler hanc regulam iam pro \(\nu=5\) sive \(m=32\) erroneam esse, numero \(2^{32}+1=4294967297\) factorem 641 involvente, primus animadvertit.

Quoties autem \(n-1\) alios factores primos praeter 2 implicat, semper ad aequationes altiores deferimur; puta ad unam pluresve cubicas, quando 3 semel aut pluries inter factores primos ipsius \(n-1\) recurrit, ad aequationes quinti gradus, quando \(n-1\) divisibilis est per 5 etc., \textsc{omnique rigore demonstrare possumus, has aequationes elevatas nullo modo nec evitari nec ad inferiores reduci posse,} etsi limites huius operis hanc demonstrationem hic tradere non patiantur, quod tamen monendum esse duximus, ne quis adhuc alias sectiones praeter eas, quas theoria nostra suggerit, \(e.g.\) sectiones in 7, 11, 13, 19 etc. partes, ad constructiones geometricas perducere speret, tempusque inutiliter terat.
\SourceLeaf{468}

\Needspace{6\baselineskip}\Article{366}
Si circulus in \(a^\alpha\) partes secandus est, designante \(a\) numerum primum, manifesto hoc geometrice perficere licet, quando \(a=2\), neque vero pro ullo alio valore ipsius \(a\), siquidem \(\alpha>1\); tunc enim praeter eas aequationes, quae ad sectionem in \(a\) partes requiruntur, necessario adhuc \(\alpha-1\) alias \(a^{\mathrm{ti}}\) gradus solvere oportet; etiam has nullo modo nec evitare nec deprimere licet. Gradus itaque aequationum necessariarum e factoribus primis numeri \((a-1)a^{\alpha-1}\) generaliter (scilicet pro eo quoque casu ubi \(\alpha=1\)) cognosci possunt.

Denique si circulus in \(N=a^\alpha b^\beta c^\gamma\ldots\) partes secandus est, denotantibus \(a,\allowbreak b,\allowbreak c\) etc. numeros primos inaequales, sufficit, sectiones in \(a^\alpha,\allowbreak b^\beta,\allowbreak c^\gamma\) etc. partes perfecisse (art. 336); quare ut gradus aequationum ad hunc finem necessariarum cognoscantur, factores primos numerorum \[(a-1)a^{\alpha-1},\quad(b-1)b^{\beta-1},\quad(c-1)c^{\gamma-1}\ \text{etc.}\] sive quod hic eodem redit producti ex his numeris considerare oportet. Observetur, hoc productum exprimere multitudinem numerorum ad \(N\) primorum ipsoque minorum (art. 38). Geometrice itaque sectio tunc tantummodo absolvitur, quando hic numerus est potestas binarii; quando vero factores primos alios quam \(2\) puta \(p,\allowbreak p^{\prime}\) etc. implicat, aequationes gradus \(p^{\mathrm{ti}},\allowbreak p^{\prime\mathrm{ti}}\) etc. nullo modo evitari possunt. Hinc colligitur generaliter, ut circulus geometrice in \(N\) partes dividi possit, \(N\) esse debere \textit{vel} \(2\) aut altiorem potestatem ipsius \(2\), \textit{vel} numerum primum formae \(2^m+1\), \textit{vel} productum e pluribus huiusmodi numeris primis, \textit{vel} productum ex uno tali primo aut pluribus in \(2\) aut potestatem altiorem ipsius \(2\); sive brevius, requiritur, ut \(N\) neque ullum factorem primum imparem qui non est formae \(2^m+1\), implicet, neque etiam ullum factorem primum formae \(2^m+1\) pluries. Huiusmodi valores ipsius \(N\) infra \(300\) reperiuntur hi \(38\): \(2,\allowbreak 3,\allowbreak 4,\allowbreak 5,\allowbreak 6,\allowbreak 8,\allowbreak 10,\allowbreak 12,\allowbreak 15,\allowbreak 16,\allowbreak 17,\allowbreak 20,\allowbreak 24,\allowbreak 30,\allowbreak 32,\allowbreak 34,\allowbreak 40,\allowbreak 48,\allowbreak 51,\allowbreak 60,\allowbreak 64,\allowbreak 68,\allowbreak 80,\allowbreak 85,\allowbreak 96,\allowbreak 102,\allowbreak 120,\allowbreak 128,\allowbreak 136,\allowbreak 160,\allowbreak 170,\allowbreak 192,\allowbreak 204,\allowbreak 240,\allowbreak 255,\allowbreak 256,\allowbreak 257,\allowbreak 272.\)
\SourceLeaf{469}

\clearpage
\SourceLeaf{470}

\Needspace{9\baselineskip}\begin{center}ADDITAMENTA.\end{center}
\BookRule{0.15\linewidth}
\textit{Ad art.} 28. Solutio aequationis indeterminatae \(ax=by\pm1\) non primo ab ill. Eulero. (ut illic dicitur) sed iam a geometra \(17^{\mathrm{mi}}\) saeculi Bachet de Meziriac, celebri Diophanti editore et commentatore, perfecta est, cui ill. La Grange hunc honorem vindicavit (\textit{Add. à l'Algèbre d'Euler p.} 525, ubi simul methodi indoles indicata est), Bachet inventum suum in editione secunda libri \textit{Problèmes plaisans} \textit{et délectables qui se font par les nombres}, 1624, tradidit; in editione prima (à Lyon 1612), quam solam mihi videre licuit, nondum exstat. verumtamen iam annuntiatur.

\textit{Ad artt.} 151, 296, 297. Ill. Le Gendre demonstrationem suam denuo exposuit in opere praeclaro \textit{Essai d'une théorie des nombres} p. 214 sqq., attamen ita, ut nihil essentiale mutatum sit: quamobrem haec methodus etiamnum omnibus obiectionibus in art. 297 prolatis obnoxia manet. Theorema quidem (cui una suppositio innititur), in quavis progressione arithmetica \(l,\allowbreak l+k,\allowbreak l+2k\) etc., numeros primos reperiri, si \(k\) et \(l\) divisorem communem non habeant, fusius in hoc opere consideratum est p. 12 sqq.: sed rigori geometrico nondum satisfactum esse videtur. Attamen tunc quoque, quando hoc theorema plene demonstratum erit: suppositio altera supererit (dari numeros primos formae \(4n+3\), quorum non-residuum quadraticum sit numerus primus datus formae \(4n+1\) positive sumtus), quae an \textit{rigorose} demonstrari possit, nisi theorema fundamentale ipsum iam \textit{supponatur}, nescio. Ceterum observare oportet, ill. Le Gendre hanc posteriorem suppositionem non tacite assumsisse, sed ipsum quoque eam non dissimulavisse, p. 221.
\SourceLeaf{471}

\textit{Ad artt.} 288---293. De eodem argumento, quod hic tamquam applicatio specialis theoriae formarum ternariarum exhibetur, et respectu rigoris et generalitatis ita absolutum esse videtur, ut nihil amplius desiderari possit, ill. Le Gendre in parte III operis sui p. 321---400 disquisitionem multo ampliorem instituit\HistoricalNote{*)}{Vel nobis non monentibus lectores cavebunt, ne nostras formas ternarias cum eo, quod ill. Le Gendre \textit{forme trinaire d'un nombre} dixit, confundant. Scilicet per hanc expressionem indicavit decompositionem numeri in tria quadrata.}. Principiis et methodis usus est a nostris prorsus diversis: attamen hac via compluribus difficultatibus implicatus est, quae effecerunt, ut theoremata palmaria demonstratione rigorosa munire non licuerit. Has difficultates ipse candide indicavit: sed ni fallimur hae quidem facilius forsan auferri poterunt, quam ea, quod in hac quoque disquisitione theorema modo memoratum (In quavis progressione arithmetica etc.) suppositum est, p. 371 annot. in fine.

\textit{Ad art.} 306 VIII. In chiliade tertia determinantium negativorum reperti sunt \(37\) irregulares, inter quos \(18\) habent indicem irregularitatis \(2\), et \(19\) reliqui indicem \(3\).

\textit{Ad eundem} X. Quaestionem hic propositam plene solvere nuper successit, quam disquisitionem plures partes tum Arithmeticae sublimioris tum Analyseos mirifice illustrantem in continuatione huius operis trademus quam primum licebit. Eadem docuit, coëfficientem \(m\) in art. 304, esse \(=\gamma\pi=2{,}3458847616\), designante \(\gamma\) eandem quantitatem ut in art. 302, et \(\pi\) ut ibidem semicircumferentiam circuli, cuius radius \(1\).
\BookRule{0.28\linewidth}

\begin{landscape}\thispagestyle{empty}

\SourceLeaf{472}
\centerline{\large\textls[600]{TABULAE.}}\smallskip
\vfill\HistoricalFoot{}{59*}\clearpage\thispagestyle{empty}
\SourceLeaf{473}\HistoricalHead{468}{L}{}
\centerline{\textsc{Tabula I.} (artt. 58, 91)}\smallskip
\begingroup\centering\fontsize{10}{11}\selectfont\renewcommand{\arraystretch}{0.87}\setlength{\tabcolsep}{4pt}
\begin{tabular}{r||r|*{4}{*{4}{r@{\,}}r}*{3}{r@{\,}}r}\hline
\rule{0pt}{9pt} &  & \(2\). & \(3\). & \(5\). & \(7\). & \(11\) & \(13\). & \(17\). & \(19\). & \(23\). & \(29\) & \(31\). & \(37\). & \(41\). & \(43\). & \(47\) & \(53\). & \(59\). & \(61\). & \(67\). & \(71\) & \(73\). & \(79\). & \(83\). & \(89\)\\\hline
\rule{0pt}{9pt}\(3\) & \(2\) & \(1\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(5\) & \(2\) & \(1\). & \(3\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(7\) & \(3\) & \(2\). & \(1\). & \(5\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(9\) & \(2\) & \(1\). & \(\ast\). & \(5\). & \(4\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(11\) & \(2\) & \(1\). & \(8\). & \(4\). & \(7\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(13\) & \(6\) & \(5\). & \(8\). & \(9\). & \(7\). & \(11\) &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(16\) & \(5\) & \(\ast\). & \(3\). & \(1\). & \(2\). & \(1\) & \(3\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(17\) & \(10\) & \(10\). & \(11\). & \(7\). & \(9\). & \(13\) & \(12\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(19\) & \(10\) & \(17\). & \(5\). & \(2\). & \(12\). & \(6\) & \(13\). & \(8\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(23\) & \(10\) & \(8\). & \(20\). & \(15\). & \(21\). & \(3\) & \(12\). & \(17\). & \(5\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(25\) & \(2\) & \(1\). & \(7\). & \(\ast\). & \(5\). & \(16\) & \(19\). & \(13\). & \(18\). & \(11\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(27\) & \(2\) & \(1\). & \(\ast\). & \(5\). & \(16\). & \(13\) & \(8\). & \(15\). & \(12\). & \(11\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(29\) & \(10\) & \(11\). & \(27\). & \(18\). & \(20\). & \(23\) & \(2\). & \(7\). & \(15\). & \(24\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(31\) & \(17\) & \(12\). & \(13\). & \(20\). & \(4\). & \(29\) & \(23\). & \(1\). & \(22\). & \(21\). & \(27\) &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(32\) & \(5\) & \(\ast\). & \(3\). & \(1\). & \(2\). & \(5\) & \(7\). & \(4\). & \(7\). & \(6\). & \(3\) & \(0\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(37\) & \(5\) & \(11\). & \(34\). & \(1\). & \(28\). & \(6\) & \(13\). & \(5\). & \(25\). & \(21\). & \(15\) & \(27\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(41\) & \(6\) & \(26\). & \(15\). & \(22\). & \(39\). & \(3\) & \(31\). & \(33\). & \(9\). & \(36\). & \(7\) & \(28\). & \(32\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  & \\
\(43\) & \(28\) & \(39\). & \(17\). & \(5\). & \(7\). & \(6\) & \(40\). & \(16\). & \(29\). & \(20\). & \(25\) & \(32\). & \(35\). & \(18\)\phantom{.} &  &  &  &  &  &  &  &  &  &  & \\
\(47\) & \(10\) & \(30\). & \(18\). & \(17\). & \(38\). & \(27\) & \(3\). & \(42\). & \(29\). & \(39\). & \(43\) & \(5\). & \(24\). & \(25\). & \(37\)\phantom{.} &  &  &  &  &  &  &  &  &  & \\
\(49\) & \(10\) & \(2\). & \(13\). & \(41\). & \(\ast\). & \(16\) & \(9\). & \(31\). & \(35\). & \(32\). & \(24\) & \(7\). & \(38\). & \(27\). & \(36\). & \(23\) &  &  &  &  &  &  &  &  & \\
\(53\) & \(26\) & \(25\). & \(9\). & \(31\). & \(38\). & \(46\) & \(28\). & \(42\). & \(41\). & \(39\). & \(6\) & \(45\). & \(22\). & \(33\). & \(30\). & \(8\) &  &  &  &  &  &  &  &  & \\
\(59\) & \(10\) & \(25\). & \(32\). & \(34\). & \(44\). & \(45\) & \(23\). & \(14\). & \(22\). & \(27\). & \(4\) & \(7\). & \(41\). & \(2\). & \(13\). & \(53\) & \(28\)\phantom{.} &  &  &  &  &  &  &  & \\
\(61\) & \(10\) & \(47\). & \(42\). & \(14\). & \(23\). & \(45\) & \(20\). & \(49\). & \(22\). & \(39\). & \(25\) & \(13\). & \(33\). & \(18\). & \(41\). & \(40\) & \(51\). & \(17\)\phantom{.} &  &  &  &  &  &  & \\
\(64\) & \(5\) & \(\ast\). & \(3\). & \(1\). & \(10\). & \(5\) & \(15\). & \(12\). & \(7\). & \(14\). & \(11\) & \(8\). & \(9\). & \(14\). & \(13\). & \(12\) & \(5\). & \(1\). & \(3\)\phantom{.} &  &  &  &  &  & \\
\(67\) & \(12\) & \(29\). & \(9\). & \(39\). & \(7\). & \(61\) & \(23\). & \(8\). & \(26\). & \(20\). & \(22\) & \(43\). & \(44\). & \(19\). & \(63\). & \(64\) & \(3\). & \(54\). & \(5\)\phantom{.} &  &  &  &  &  & \\
\(71\) & \(62\) & \(58\). & \(18\). & \(14\). & \(33\). & \(43\) & \(27\). & \(7\). & \(38\). & \(5\). & \(4\) & \(13\). & \(30\). & \(55\). & \(44\). & \(17\) & \(59\). & \(29\). & \(37\). & \(11\)\phantom{.} &  &  &  &  & \\
\(73\) & \(5\) & \(8\). & \(6\). & \(1\). & \(33\). & \(55\) & \(59\). & \(21\). & \(62\). & \(46\). & \(35\) & \(11\). & \(64\). & \(4\). & \(51\). & \(31\) & \(53\). & \(5\). & \(58\). & \(50\). & \(44\) &  &  &  & \\
\(79\) & \(29\) & \(50\). & \(71\). & \(34\). & \(19\). & \(70\) & \(74\). & \(9\). & \(10\). & \(52\). & \(1\) & \(76\). & \(23\). & \(21\). & \(47\). & \(55\) & \(7\). & \(17\). & \(75\). & \(54\). & \(33\) & \(4\)\phantom{.} &  &  & \\
\(81\) & \(11\) & \(25\). & \(\ast\). & \(35\). & \(22\). & \(1\) & \(38\). & \(15\). & \(12\). & \(5\). & \(7\) & \(14\). & \(24\). & \(29\). & \(10\). & \(13\) & \(45\). & \(53\). & \(4\). & \(20\). & \(33\) & \(48\). & \(52\)\phantom{.} &  & \\
\(83\) & \(50\) & \(3\). & \(52\). & \(81\). & \(24\). & \(72\) & \(67\). & \(4\). & \(59\). & \(16\). & \(36\) & \(32\). & \(60\). & \(38\). & \(49\). & \(69\) & \(13\). & \(20\). & \(34\). & \(53\). & \(17\) & \(43\). & \(47\)\phantom{.} &  & \\
\(89\) & \(30\) & \(72\). & \(87\). & \(18\). & \(7\). & \(4\) & \(65\). & \(82\). & \(53\). & \(31\). & \(29\) & \(57\). & \(77\). & \(67\). & \(59\). & \(34\) & \(10\). & \(45\). & \(19\). & \(32\). & \(26\) & \(68\). & \(46\). & \(27\)\phantom{.} & \\
\(97\) & \(10\) & \(86\). & \(2\). & \(11\). & \(53\). & \(82\) & \(83\). & \(19\). & \(27\). & \(79\). & \(47\) & \(26\). & \(41\). & \(71\). & \(44\). & \(60\) & \(14\). & \(65\). & \(32\). & \(51\). & \(25\) & \(20\). & \(42\). & \(91\). & \(18\)\\
\hline\end{tabular}\par\endgroup\end{landscape}
\begin{landscape}\thispagestyle{empty}
\SourceLeaf{474}\HistoricalHead{469}{R}{}
\centerline{\textsc{Tabula II.} (art. 99).}\medskip
\begingroup\centering\fontsize{10}{11}\selectfont\renewcommand{\arraystretch}{1.08}\setlength{\tabcolsep}{1.8pt}
\begin{tabular}{r||*{26}{c|}}\hline
 & \SourceUncertain{\(-1\)}{\(1\)} & +2 & +3 & +5 & +7 & +11 & +13 & +17 & +19 & +23 & +29 & +31 & +37 & +41 & +43 & +47 & +53 & +59 & +61 & +67 & +71 & +73 & +79 & +83 & +89 & +97\\\hline
3 &  &  & — &  & — &  & — &  & — &  &  & — & — &  & — &  &  &  & — & — &  & — & — &  &  & —\\
5 & — &  &  & — &  & — &  &  & — &  & — & — &  & — &  &  &  & — & — &  & — &  & — &  & — & \\
7 &  & — &  &  & — & — &  &  &  & — & — &  & — &  & — &  & — &  &  & — & — &  & — &  &  & \\
11 &  &  & — & — &  & — &  &  &  & — &  & — & — &  &  & — & — & — &  & — & — &  &  &  & — & —\\
13 & — &  & — &  &  &  & — & — &  & — & — &  &  &  & — &  & — &  & — &  &  &  & — &  &  & \\
17 & — & — &  &  &  &  & — & — & — &  &  &  &  &  & — & — & — & — &  & — &  &  &  & — & — & \\
19 &  &  &  & — & — & — &  & — & — & — &  &  &  &  & — & — &  &  & — &  &  & — &  & — &  & \\
23 &  & — & — &  &  &  & — &  &  & — & — & — &  & — &  & — &  & — &  &  & — & — &  &  &  & \\
29 & — &  &  & — & — &  & — &  &  & — & — &  &  &  &  &  & — & — &  & — & — &  &  & — &  & \\
31 &  & — &  & — & — &  &  &  & — &  &  & — &  & — &  & — &  & — &  & — & — &  &  &  &  & —\\
37 & — &  & — &  & — & — &  &  &  &  &  &  & — & — &  & — & — &  &  & — & — & — &  & — &  & \\
41 & — & — &  & — &  &  &  &  &  & — &  & — & — & — & — &  &  & — & — &  &  & — &  & — &  & \\
43 &  &  &  &  &  & — & — & — &  & — &  & — &  & — & — & — & — & — &  & — &  &  & — & — &  & —\\
47 &  & — & — &  & — &  &  & — &  &  &  &  & — &  &  & — & — & — & — &  & — &  & — & — & — & —\\
53 & — &  &  &  & — & — & — & — &  &  & — &  & — &  & — & — & — & — &  &  &  &  &  &  & — & —\\
59 &  &  & — & — & — &  &  & — & — &  & — &  &  & — &  &  & — & — &  &  & — &  & — &  &  & \\
61 & — &  & — & — &  &  & — &  & — &  &  &  &  & — &  & — &  &  & — &  &  & — &  & — &  & —\\
67 &  &  &  &  &  &  &  & — & — & — & — &  & — &  &  & — &  & — &  & — & — & — &  & — & — & \\
71 &  & — & — & — &  &  &  &  & — &  & — &  & — &  & — &  &  &  &  &  & — & — & — & — & — & \\
73 & — & — & — &  &  &  &  &  & — & — &  &  & — & — &  &  &  &  & — & — & — & — & — &  & — & —\\
79 &  & — &  & — &  & — & — &  & — & — &  & — &  &  &  &  &  &  &  & — &  & — & — & — & — & —\\
83 &  &  & — &  & — & — &  & — &  & — & — & — & — & — &  &  &  & — & — &  &  &  &  & — &  & \\
89 & — & — &  & — &  & — &  & — &  &  &  &  &  &  &  & — & — &  &  & — & — & — & — &  & — & —\\
97 & — & — & — &  &  & — &  &  &  &  &  & — &  &  & — & — & — &  & — &  &  & — & — &  & — & —\\
\hline\end{tabular}\par\endgroup\end{landscape}

\SourceLeaf{475}\HistoricalHead{470}{L}{}

\Needspace{5\baselineskip}\begin{center}\textsc{Tabula III.} (art. 316).\end{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.0}\setlength{\LTpre}{0pt}
\begin{longtable}{r||>{\raggedright\arraybackslash}p{0.88\linewidth}}\hline
3 & \mbox{(0)\,.\,.\,}\mbox{3}; \mbox{(1)\,.\,.\,}\mbox{6}\\
7 & \mbox{(0)\,.\,.\,}\mbox{142857}\\
9 & \mbox{(0)\,.\,.\,}\mbox{1}; \mbox{(1)\,.\,.\,}\mbox{2}; \mbox{(2)\,.\,.\,}\mbox{4}; \mbox{(3)\,.\,.\,}\mbox{8}; \mbox{(4)\,.\,.\,}\mbox{7}; \mbox{(5)\,.\,.\,}\mbox{5}\\
11 & \mbox{(0)\,.\,.\,}\mbox{09}; \mbox{(1)\,.\,.\,}\mbox{18}; \mbox{(2)\,.\,.\,}\mbox{36}; \mbox{(3)\,.\,.\,}\mbox{72}; \mbox{(4)\,.\,.\,}\mbox{45}\\
13 & \mbox{(0)\,.\,.\,}\mbox{076923}; \mbox{(1)\,.\,.\,}\mbox{461538}\\
17 & \mbox{(0)\,.\,.\,}\mbox{0588235294} \mbox{117647}\\
19 & \mbox{(0)\,.\,.\,}\mbox{0526315789} \mbox{47368421}\\
23 & \mbox{(0)\,.\,.\,}\mbox{0434782608} \mbox{6956521739} \mbox{13}\\
27 & \mbox{(0)\,.\,.\,}\mbox{037}; \mbox{(1)\,.\,.\,}\mbox{074}; \mbox{(2)\,.\,.\,}\mbox{148}; \mbox{(3)\,.\,.\,}\mbox{296}; \mbox{(4)\,.\,.\,}\mbox{592}; \mbox{(5)\,.\,.\,}\mbox{185}\\
29 & \mbox{(0)\,.\,.\,}\mbox{0344827586} \mbox{2068965517} \mbox{24137931}\\
31 & \mbox{(0)\,.\,.\,}\mbox{0322580645} \mbox{16129}; \mbox{(1)\,.\,.\,}\mbox{5483870967} \mbox{74193}\\
37 & \mbox{(0)\,.\,.\,}\mbox{027}; \mbox{(1)\,.\,.\,}\mbox{135}; \mbox{(2)\,.\,.\,}\mbox{675}; \mbox{(3)\,.\,.\,}\mbox{378}; \mbox{(4)\,.\,.\,}\mbox{891}; \mbox{(5)\,.\,.\,}\mbox{459}\newline \mbox{(6)\,.\,.\,}\mbox{297}; \mbox{(7)\,.\,.\,}\mbox{486}; \mbox{(8)\,.\,.\,}\mbox{432}; \mbox{(9)\,.\,.\,}\mbox{162}; \mbox{(10)\,.\,.\,}\mbox{810}; \mbox{(11)\,.\,.\,}\mbox{054}\\
41 & \mbox{(0)\,.\,.\,}\mbox{02439}; \mbox{(1)\,.\,.\,}\mbox{14634}; \mbox{(2)\,.\,.\,}\mbox{87804}; \mbox{(3)\,.\,.\,}\mbox{26829}; \mbox{(4)\,.\,.\,}\mbox{60975}; \mbox{(5)\,.\,.\,}\mbox{65853}; \mbox{(6)\,.\,.\,}\mbox{95121}; \mbox{(7)\,.\,.\,}\mbox{70731}\\
43 & \mbox{(0)\,.\,.\,}\mbox{0232558139} \mbox{5348837209} \mbox{3}; \mbox{(1)\,.\,.\,}\mbox{6511627906} \mbox{9767441860} \mbox{4}\\
47 & \mbox{(0)\,.\,.\,}\mbox{0212765957} \mbox{4468085106} \mbox{3829787234} \mbox{0425531914} \mbox{893617}\\
49 & \mbox{(0)\,.\,.\,}\mbox{0204081632} \mbox{6530612244} \mbox{8979591836} \mbox{7346938775} \mbox{51}\\
53 & \mbox{(0)\,.\,.\,}\mbox{0188679245} \mbox{283}; \mbox{(1)\,.\,.\,}\mbox{4905660377} \mbox{358}; \mbox{(2)\,.\,.\,}\mbox{7547169811} \mbox{320}; \mbox{(3)\,.\,.\,}\mbox{6226415094} \mbox{339}\\
59 & \mbox{(0)\,.\,.\,}\mbox{0169491525} \mbox{4237288135} \mbox{5932203389} \mbox{8305084745} \mbox{7627118644} \mbox{06779661}\\
61 & \mbox{(0)\,.\,.\,}\mbox{0163934426} \mbox{2295081967} \mbox{2131147540} \mbox{9836065573} \mbox{7704918032} \mbox{7868852459}\\
67 & \mbox{(0)\,.\,.\,}\mbox{0149253731} \mbox{3432835820} \mbox{8955223880} \mbox{597}; \mbox{(1)\,.\,.\,}\mbox{1791044776} \mbox{1194029850} \mbox{7462686567} \mbox{164}\\
71 & \mbox{(0)\,.\,.\,}\mbox{0140845070} \mbox{4225352112} \mbox{6760563380} \mbox{28169}; \mbox{(1)\,.\,.\,}\mbox{8732394366} \mbox{1971830985} \mbox{9154929577} \mbox{46478}\\
73 & \mbox{(0)\,.\,.\,}\mbox{01369863}; \mbox{(1)\,.\,.\,}\mbox{06849315}; \mbox{(2)\,.\,.\,}\mbox{34246575}; \mbox{(3)\,.\,.\,}\mbox{71232876}; \mbox{(4)\,.\,.\,}\mbox{56164383}\newline \mbox{(5)\,.\,.\,}\mbox{80821917}; \mbox{(6)\,.\,.\,}\mbox{04109589}; \mbox{(7)\,.\,.\,}\mbox{20547945}; \mbox{(8)\,.\,.\,}\mbox{02739726}\\
79 & \mbox{(0)\,.\,.\,}\mbox{0126582278} \mbox{481}; \mbox{(1)\,.\,.\,}\mbox{3670886075} \mbox{949}; \mbox{(2)\,.\,.\,}\mbox{6455696202} \mbox{531}\newline \mbox{(3)\,.\,.\,}\mbox{7215189873} \mbox{417}; \mbox{(4)\,.\,.\,}\mbox{9240506329} \mbox{113}; \mbox{(5)\,.\,.\,}\mbox{7974683544} \mbox{303}\\
81 & \mbox{(0)\,.\,.\,}\mbox{012345679}; \mbox{(1)\,.\,.\,}\mbox{135802469}; \mbox{(2)\,.\,.\,}\mbox{493827160}; \mbox{(3)\,.\,.\,}\mbox{432098765}; \mbox{(4)\,.\,.\,}\mbox{753086419}; \mbox{(5)\,.\,.\,}\mbox{283950617}\\
83 & \mbox{(0)\,.\,.\,}\mbox{0120481927} \mbox{7108433734} \mbox{9397590361} \mbox{4457831325} \mbox{3}\newline \mbox{(1)\,.\,.\,}\mbox{6024096385} \mbox{5421686746} \mbox{9879518072} \mbox{2891566265} \mbox{0}\\
89 & \mbox{(0)\,.\,.\,}\mbox{0112359550} \mbox{5617977528} \mbox{0898876404} \mbox{4943820224} \mbox{7191}\newline \mbox{(1)\,.\,.\,}\mbox{3370786516} \mbox{8539325842} \mbox{6966292134} \mbox{8314606741} \mbox{5730}\\
97 & \mbox{(0)\,.\,.\,}\mbox{0103092783} \mbox{5051546391} \mbox{7525773195} \mbox{8762886597} \mbox{9381443298} \mbox{9690721649} \mbox{4845360824} \mbox{7422680412}\newline \mbox{3711340206} \mbox{185567}\\
\hline\end{longtable}\endgroup\clearpage

\SourceLeaf{476}

\Needspace{5\baselineskip}\begin{center}\textls[300]{CONTENTA}.\end{center}
\BookRule{0.15\linewidth}

\ContentsHeading{\textsc{Dedicatio}}{p. 3.}

\ContentsHeading{\textsc{Praefatio}}{p. 5.}

\ContentsHeading{\textsc{Sectio prima.} De numerorum congruentia in genere}{p. 9.}

\ContentsEntry{Numeri congrui, moduli, residua et non-residua, art. 1 sq.}

\ContentsEntry{Residua minima, 4.}

\ContentsEntry{Propositiones elementares de congruis, 5.}

\ContentsEntry{Quaedam applicationes, 12.}

\ContentsHeading{\textsc{Sectio secunda.} De congruentiis primi gradus}{p. 14.}

\ContentsEntry{Theoremata praeliminaria de numeris primis, factoribus etc., art. 13.}

\ContentsEntry{Solutio congruentiarum primi gradus, 26.}

\ContentsEntry{De inveniendo numero secundum modulos datos residuis datis congruo, 32.}

\ContentsEntry{Congruentiae lineares quae plures incognitas implicant, 37.}

\ContentsEntry{Theoremata varia, 38.}

\ContentsHeading{\textsc{Sectio tertia.} De residuis potestatum}{p. 38.}

\ContentsEntry{Residua terminorum progressionis geometricae ab unitate incipientis constituunt seriem periodicam, art. 45.}

\ContentsEntry{\textit{Considerantur primo moduli qui sunt numeri primi.}}

\ContentsEntry{Ponendo modulum \(=p\), multitudo terminorum in periodo metitur numerum \(p-1\), art. 49.}

\ContentsEntry{Fermatii theorema, 50.}

\ContentsEntry{Quot numeris respondeant periodi, in quibus terminorum multitudo est divisor datus numeri \(p-1\), art. 52.}

\ContentsEntry{Radices primitivae, bases, indices, 57.}

\ContentsEntry{Algorithmus indicum, 58.}

\ContentsEntry{De radicibus congruentiae \(x^n\equiv A\), art. 60.}

\ContentsEntry{Nexus indicum in systematibus diversis, 69.}

\ContentsEntry{Bases usibus peculiaribus accommodatae, 72.}

\ContentsEntry{Methodus radices primitivas assignandi, 73.}

\ContentsEntry{Theoremata varia de periodis et radicibus primitivis, 75.}

\ContentsEntry{(Theorema Wilsonianum, 76).}

\SourceLeaf{477}\HistoricalHead{472}{L}{CONTENTA.}

\ContentsEntry{\textit{De modulis qui sunt numerorum primorum potestates}, art. 82.}

\ContentsEntry{\textit{Moduli qui sunt potestates binarii}, 90.}

\ContentsEntry{\textit{Moduli e pluribus primis compositi}, 92.}

\ContentsHeading{\textsc{Sectio quarta.} De congruentiis secundi gradus}{p. 73.}

\ContentsEntry{Residua et non-residua quadratica, art. 94.}

\ContentsEntry{Quoties modulus est numerus primus, multitudo residuorum ipso minorum multitudini non-residuorum aequalis, 96.}

\ContentsEntry{Quaestio, utrum numerus compositus residuum numeri primi dati sit an non-residuum, ab indole factorum pendet, 98.}

\ContentsEntry{De modulis, qui sunt numeri compositi, 100.}

\ContentsEntry{Criterium generale, utrum numerus datus numeri primi dati residuum sit an non-residuum, 106.}

\ContentsEntry{\textit{Disquisitiones de numeris primis quorum residua aut non-residua sunt numeri dati}, 107.}

\ContentsEntry{Residuum \(-1\), art. 108.}

\ContentsEntry{Residua \(+2\) et \(-2\), art. 112.}

\ContentsEntry{Residua \(+3\) et \(-3\), art. 117.}

\ContentsEntry{Residua \(+5\) et \(-5\), art. 121.}

\ContentsEntry{De \(\pm7\), art. 124.}

\ContentsEntry{Praeparatio ad disquisitionem generalem, 125.}

\ContentsEntry{Per inductionem theorema generale \textit{(fundamentale)} stabilitur, conclusionesque inde deducuntur, 130.}

\ContentsEntry{Demonstratio rigorosa huius theorematis, 135.}

\ContentsEntry{Methodus analoga, theorema art. 114 demonstrandi, 145.}

\ContentsEntry{Solutio problematis generalis, 146.}

\ContentsEntry{De formis linearibus omnes numeros primos continentibus, quorum vel residuum vel non-residuum est numerus quicunque datus, 147.}

\ContentsEntry{De aliorum laboribus circa has investigationes, 151.}

\ContentsEntry{De congruentiis secundi gradus non puris, 152.}

\ContentsHeading{\textsc{Sectio quinta.} De formis aequationibusque indeterminatis secundi gradus}{p. 120.}

\ContentsEntry{Disquisitionis propositum; formarum definitio et signum, art. 153.}

\ContentsEntry{Numerorum repraesentatio; determinans, 154.}

\ContentsEntry{Valores expr. \(\BareRoot{(bb-ac)}\) (mod. \(M\)) ad quos repraesentatio numeri \(M\) per formam \((a,b,c)\) pertinet, 155.}

\ContentsEntry{Forma aliam implicans, sive sub alia contenta; transformatio, propria et impropria, 157.}

\ContentsEntry{Aequivalentia, propria et impropria, 158.}

\ContentsEntry{Formae oppositae, 159, contiguae, 160.}

\ContentsEntry{Divisores communes coëfficientium formarum, 161.}

\ContentsEntry{Nexus omnium transformationum similium formae datae in formam datam, 162.}

\ContentsEntry{Formae ancipites, 163.}

\ContentsEntry{Theorema circa casum ubi forma sub alia simul proprie et improprie contenta est, 164.}

\ContentsEntry{Generalia de repraesentationibus numerorum per formas, earumque \SourceUncertain{nēxu}{nexu} cum transformationibus, 166.}

\ContentsEntry{\textit{De formis determinantis negativi}, 171.}

\ContentsEntry{Applicationes speciales ad discerptionem numerorum in quadrata duo, in quadratum simplex et duplex, in simplex et triplex, 182.}

\ContentsEntry{\textit{De formis determinantis positivi non-quadrati}, 183.}

\SourceLeaf{478}\HistoricalHead{473}{R}{CONTENTA.}

\ContentsEntry{\textit{De formis determinantis quadrati}, art. 206.}

\ContentsEntry{Formae sub aliis contentae quibus tamen non aequivalent, 213.}

\ContentsEntry{\textit{Formae determinantis \(0\)}, art. 215.}

\ContentsEntry{Solutio generalis omnium aequationum indeterminatarum secundi gradus duas incognitas implicantium per numeros integros, 216.}

\ContentsEntry{Annotationes historicae, 222.}

\Needspace{5\baselineskip}\begin{center}\textit{Disquisitiones ulteriores de formis.}\end{center}

\ContentsEntry{Distributio formarum determinantis dati in classes, art. 223; classium in ordines, 226.}

\ContentsEntry{Ordinum partitio in genera, 228.}

\ContentsEntry{\textit{De compositione formarum}, 234.}

\ContentsEntry{Compositio ordinum, 245, generum, 246, classium, 249.}

\ContentsEntry{Pro determinante dato in singulis generibus eiusdem ordinis classes aeque multae continentur, 252.}

\ContentsEntry{Comparantur multitudines classium in singulis generibus ordinum diversorum contentarum, 253.}

\ContentsEntry{De multitudine classium ancipitum, 257.}

\ContentsEntry{Certe semissi omnium characterum pro determinante dato assignabilium genera proprie primitiva (positiva pro det. neg.) respondere nequeunt, 261.}

\ContentsEntry{Theorematis fundamentalis et reliquorum theorematum ad residua \(-1,\allowbreak +2,\allowbreak -2\) pertinentium demonstratio secunda, 262.}

\ContentsEntry{Ea characterum semissis, quibus genera respondere nequeunt, propius determinatur, 263.}

\ContentsEntry{Methodus peculiaris, numeros primos in duo quadrata decomponendi, 265.}

\Needspace{5\baselineskip}\begin{center}\textit{Digressio continens tractatum de formis ternariis}, art. 266 sqq.\end{center}

\ContentsEntry{\textit{Quaedam applicationes ad theoriam formarum binariarum.}}

\ContentsEntry{De invenienda forma e cuius duplicatione forma binaria data generis principalis oriatur, 286.}

\ContentsEntry{Omnibus characteribus, praeter eos, qui in artt. 262, 263 impossibiles inventi sunt, genera revera respondent, 287 III.}

\ContentsEntry{Theoria decompositionis tum numerorum tum formarum binariarum in tria quadrata, 288.}

\ContentsEntry{Demonstratio theorematum Fermatianorum, quemvis integrum in tres numeros trigonales vel quatuor quadrata discerpi posse, 293.}

\ContentsEntry{Solutio aequationis \(axx+byy+czz=0\), art. 294.}

\ContentsEntry{De methodo per quam ill. Le Gendre theorema fundamentale tractavit, 296.}

\ContentsEntry{Repraesentatio cifrae per formas ternarias quascunque, 299.}

\ContentsEntry{Solutio generalis aequationum indeterminatarum secundi gradus duas incognitas implicantium per quantitates rationales, 300.}

\ContentsEntry{De multitudine mediocri generum\SourceUncertain{.}{,} 301; classium, 302.}

\ContentsEntry{Algorithmus singularis classium proprie primitivarum; determinantes regulares et irregulares etc., 305.}

\ContentsHeading{\textsc{Sectio sexta.} Variae applicationes disquisitionum praecedentium}{p. 380.}

\ContentsEntry{Resolutio fractionum in simpliciores, art. 309.}

\ContentsEntry{Conversio fractionum communium in decimales, 312.}

\ContentsEntry{Solutio congruentiae \(xx\equiv A\) per methodum exclusionis, 319.}

\ContentsEntry{Solutio aequationis indeterminatae \(mxx+nyy=A\) per exclusiones, 323.}\HistoricalFoot{}{60}

\SourceLeaf{479}\HistoricalHead{474}{L}{CONTENTA.}

\ContentsEntry{Alia methodus congruentiam \(xx\equiv A\) solvendi pro eo casu ubi \(A\) est negativus, art. 327.}

\ContentsEntry{Duae methodi, numeros compositos a primis dignoscendi, illorumque factores investigandi, 329.}

\ContentsHeading{\textsc{Sectio septima.} De aequationibus, circuli sectiones definientibus}{p. 412.}

\ContentsEntry{Disquisitio reducitur ad casum simplicissimum, ubi multitudo partium, in quas circulum secare oportet, est numerus primus, art. 336.}

\ContentsEntry{Aequationes pro functionibus trigonometricis arcuum qui sunt pars aut partes totius peripheriae; reductio functionum trigonometricarum ad radices aequationis \(x^n-1=0\), art. 337.}

\ContentsEntry{\textit{Theoria radicum huius aequationis} (ubi supponitur, \(n\) esse numerum primum).}

\ContentsEntry{Omittendo radicem \(1\), reliquae \((\Omega)\) continentur in aequatione \(X=x^{n-1}+x^{n-2}+\mathrm{etc.}+x+1=0\).%
\space Functio \(X\) resolvi nequit in factores inferiores, in quibus omnes coëfficientes sint rationales, 341.}

\ContentsEntry{Propositum disquisitionum sequentium declaratur, 342.}

\ContentsEntry{Omnes radices \(\Omega\) in certas classes (periodos) distribuuntur, 343.}

\ContentsEntry{Varia theoremata de his periodis, 344 sqq.}

\ContentsEntry{His disquisitionibus superstruitur solutio aequationis \(X=0\), art. 352.}

\ContentsEntry{Exempla pro \(n=19\), ubi negotium ad duas aequationes cubicas unamque quadraticam, et pro \(n=17\), ubi ad quatuor quadraticas reducitur, artt. 353. 354.}

\Needspace{4\baselineskip}\ContentsEntry{\textit{Disquisitiones ulteriores de hoc argumento.}}

\ContentsEntry{Aggregata, in quibus terminorum multitudo par, sunt quantitates reales, 355.}

\ContentsEntry{De aequatione, per quam distributio radicum \(\Omega\) in \textit{duas} periodos definitur, 356.}

\ContentsEntry{Demonstratio theorematis in Sect. IV commemorati, 357.}

\ContentsEntry{De aequatione pro distributione radicum \(\Omega\) in \textit{tres} periodos, 358.}

\ContentsEntry{Aequationum, per quas radices \(\Omega\) inveniuntur reductio ad puras, 359.}

\ContentsEntry{\textit{Applicatio disquisitionum praecedentium ad functiones trigonometricas.}}

\ContentsEntry{Methodus, angulos quibus singulae radices \(\Omega\) respondeant dignoscendi, 361.}

\ContentsEntry{Tangentes, cotangentes, secantes et cosecantes e sinubus et cosinubus absque divisione derivantur, 362.}

\ContentsEntry{Methodus, aequationes pro functionibus trigonometricis successive deprimendi, 363.}

\ContentsEntry{Sectiones circuli, quas per aequationes quadraticas sive per constructiones geometricas perficere licet, 365.}

\ContentsHeading{\textsc{Additamenta}}{p. 465.}

\ContentsHeading{\textsc{Tabulae}}{p. 467.}

\BookRule{0.3\linewidth}

\Needspace{5\baselineskip}\begin{center}\textsc{Goslariae ex Officina E. W. G. Kircher.}\end{center}
\clearpage
\SourceLeaf{480}

\Needspace{5\baselineskip}\begin{center}ANHANG.\end{center}
\BookRule{0.15\linewidth}

\Needspace{5\baselineskip}\begin{center}\small HANDSCHRIFTLICHE AUFZEICHNUNGEN VON GAUSS.\end{center}

Zu Art. 40. \textit{Accedente numero tertio \(C\), sit \(\lambda^{\prime}\) maximus divisor communis numerorum \(\lambda,C\), determinenturque numeri \(k,\gamma\) ita ut sit \(k\lambda+\gamma C=\lambda^{\prime}\), unde erit \(k\alpha A+k\beta B+\gamma C=\lambda^{\prime}\). Manifesto autem \(\lambda^{\prime}\) est divisor communis numerorum \(A,B.C\), et quidem maximus, si enim exstaret major \(=\theta\), foret \[k\alpha.\frac{A}{\theta}+k\beta.\frac{B}{\theta}+\gamma.\frac{C}{\theta}=\frac{\lambda^{\prime}}{\theta}\quad\textit{integer, Q. E. A.}\]}

\textit{Factum est itaque quod propositum fuerat. dum statuimus \(k\alpha=a,\ k\beta=b,\ \gamma=c,\ \lambda^{\prime}=\mu\).}

Zu Art. 114. \textit{Concinnius.demonstratio ita adornatur \((a^{3n}-a^n)^2=2+(a^{4n}+1)(a^{2n}-2)\), \((a^{3n}+a^n)^2=-2+(a^{4n}+1)(a^{2n}+2)\) adeoque \(\surd2\equiv\pm(a^{3n}-a^n),\ \surd-2\equiv\pm(a^{3n}+a^n)\ (\mathrm{mod.}\ 8n+1)\)}

Zu den in Art. 256 VI angegebenen 16 positiven Determinanten von der Form \(8n+5\), für welche die Anzahl der eigentlich primitiven Classen drei mal grösser ist als die der uneigentlich primitiven ‘37, .. 573’ sind hinzugefügt: \textit{677, 701, 709, 757, 781, 813, 829, 877, 885, 901, 909, 925, 933, 973, 997 adeoque inter 125 exstant 31.}

Zu den Worten des Art. 301: Hoc modo summa mult. gen. pro dett. \(-\): usque ad \(-100\) invenitur \(=234,4\) quum revera sit 233. — — \textit{a \(-1\) usque ad \(-3000\), tabula 11166, formula 11167,9.}

Zu Art. 336. \textit{Wären alle Zahlen der Form \(2^{2^m}+1\) Primzahlen, so würde ein hinlänglich genäherter Ausdruck für die Menge der in Rede stehenden Zahlen \((N)\) kleiner als die gegebene Zahl \(M\), folgender sein \(\frac12\left(\frac{\log M}{\log2}\right)^2\).}

Zu dem Lehrsatze in Art. 42 über die Theiler einer algebraischen ganzen rationalen Function mit ganzzahligen Coëfficienten — — \textit{1797 Jul.22.}

Zu den Worten des Art. 130: Postquam rigorose demonstravimus, quemvis numerum primum formae \(4n+1\), et positive et negative acceptum, alicuius numeri primi ipso minoris non-residuum esse, — — \textit{Hanc demonstrationem deteximus 1796 Apr. 8.}

Zu Art. 131. \textit{Theorema fundamentale per inductionem detectum 1795 Martio. Demonstratio prima, quae in hac sectione traditur, inventa 1796 Apr.}

\SourceLeaf{481}

Zu den Worten des Art. 133: Investigationem (theor. fund.) adhuc generalius instituamus. Contemplemur duos numeros quoscunque impares inter se primos, signis quibuscunque affectos, \(P\) et \(Q\). — — \textit{1796 Apr. 29.}

Zu den Worten des Art. 145: Praeterea theoremata ad residua \(+2\) et \(-2\) pertinentia tunc supponi debuissent; quum vero nostra demonstratio absque his theorematibus sit perfecta, novam hinc methodum nanciscimur, illa demonstrandi. — — \textit{1797 Febr. 4.}

Zu der Ueberschrift der Sectio quinta: De formis aequationibusque indeterminatis secundi gradus. — — \textit{Inde a Jun. 22. 1796.}

Zu den Worten des Art. 234: .. ad aliud argumentum gravissimum transimus a nemine hucusque attactum, de formarum compositione. — — \textit{Hae disquiss. inchoatae autumno 1798.}

Zu den Worten des Art. 262: Ex hoc principio methodum novam haurire possumus, non modo theorema fundamentale, sed etiam reliqua theoremata Sect. praec. ad residua \(-1,\allowbreak +2,\allowbreak -2\) pertinentia demonstrandi, — — \textit{Principia huius methodi primum se obtulerunt 1796 Jul. 27, at exculta et ad formam praesentem redacta Vere a. 1800.}

Zu den Worten des Art. 266: .. sed quoniam complures veritates ad has spectantes, eaeque pulcherrimae, adhuc supersunt, quarum fons proprius in theoria formarum ternariarum secundi gradus est quaerendus, brevem ad hanc theoriam digressionem hic intercalamus, — — \textit{Febr. 14. 1799.}

Zu den Worten des Art. 272: scilicet ostendendo, primo, quo pacto quaevis forma ternaria ad formam simpliciorem reduci possit, dein, formarum simplicissimarum (ad quas per tales reductiones perveniatur), multitudinem pro quovis determinante dato esse finitam. — — \textit{1800 Febr. 13.}

Zu den Worten des Art. 287 III: Prorsus simili ratione probatur, in ordine improprie primitivo eos characteres, qui per praecepta art. 264 II, III soli possibiles inveniuntur, omnes possibiles esse, sive sint \(P\) sive \(Q\). — Haecce theoremata, etc. — — \textit{Demonstratione primum munita sunt Mense Aprili 1798.}

Zu den Worten des Art. 302: Multitudo classium mediocris autem (quae definitione opus non habebit) valde regulariter crescit, — — \textit{Idea prima initio a. 1799.}

Zu den Worten des Art. 306 X: Denique observamus, quum omnes proprietates in hoc art. et praec. consideratae imprimis a numero \(n\) pendeant, qui simile quid est ac \(p-1\) in Sect. III, hunc numerum summa attentione dignum esse; quamobrem quam maxime optandum esset, ut inter ipsum atque determinantem, ad quem pertinet, nexus generalis detegatur. — — \textit{Ex voto nobis-ac sic successit ut nihil amplius desiderandum supersit Nov. 30—Dec. 3. 1800.}

Zu Art. 365. \textit{Circulum in 17 partes divisibilem esse geometrice, deteximus 1796 Mart. 30.}

\BookRule{0.3\linewidth}

\clearpage
\SourceLeaf{482}
\Needspace{6\baselineskip}\begin{center}\bfseries SCHLUSSBEMERKUNG ZUR NEUEN AUSGABE.\end{center}

Dieser erste Band von \textsc{Gauss} Werken ist ein Wiederabdruck der im Jahre 1801 in Octav erschienenen sieben Sectionen der Disquis. Arithm. Die achte Section, auf die an mehreren Stellen verwiesen wird und die \textsc{Gauss} wol anfangs mit den übrigen zu veröffentlichen beabsichtigte, findet sich unter seinen Handschriften. Da er die Ausarbeitung derselben aber nicht in gleicher Weise abgeschlossen hat wie die der sieben ersten Sectionen, so wird sie in dieser Ausgabe den arithmetischen Abhandlungen des Nachlasses sich anschliessen.

Textänderungen sind in den Disqu. Ar. nur an folgenden Stellen vorgenommen:

In Art. 125 sind die beiden Einschaltungen (si \(>5\)) und (\(>17\); sed \(-13N3,\allowbreak\ -17N5\)) eingefügt worden.

In Art. 126. \textit{Demonstr.} ist ‘in serie (I) \(a\) terminos esse per \(p\) divisibiles, \(b\) terminos per \(p^2\) divisibiles, \(c\) terminos per \(p^3\) divisibiles etc.’ statt ‘in serie (I) \(a\) terminos esse per \(p\) divisibiles neque vero per \(p^2\), \(b\) terminos per \(p^2\) non autem per \(p^3\) divisibiles, \(c\) terminos per \(p^3\) non autem per \(p^4\) etc.’ gesetzt worden.

In Art. 128 III sind die nach ‘Si enim \(+b\) vel \(-b\equiv r\ (\mathrm{mod.}\ p)\), erit \(bb\equiv rr\ (\mathrm{mod.}\ 2p)\), adeoque terminus \(\frac12(a-bb)\) per \(p\) divisibilis.’ in der Ausgabe von 1801 noch folgenden Worte ‘multoque magis \(2(a-bb)\).’ ausgelassen.

In Art. 129 ist überall \(2\surd a+1\) statt \(2\surd a\) und demnach 9 statt 4 als diejenige Zahl, bis zu welcher \(a\) jedenfalls nicht herabgeht, gesetzt worden.

In Art. 139 lautete der Schluss der Untersuchung über den Fall (4) ‘Facile vero perspicitur, ex ista aequatione deduci posse haec \(a^{\prime}pRh,\allowbreak\ \pm ahpRa^{\prime},\allowbreak\ \pm aa^{\prime}hRp\); quae cum iis quae in (2) invenimus conveniunt. In reliquis autem demonstratio est eadem.’ Dieses ist gemäss der Note geändert, die \textsc{Gauss} dem Art. 2 der Abhandlung \textit{Theorematis arithmetici demonstratio nova} beigefügt hat: ‘Haud abs re erit, levem aliquem errorem, qui nescio qua negligentia in illius demonstrationis expositionem irrepsit, hic indicare atque corrigere. Pag. (108) inde a l. (14) ratiocinia sequentia sunt substituenda: Facile vero perspicitur, ex ista aequatione deduci posse haec \(a^{\prime}pRh\ldots(\alpha);\allowbreak\ \pm ahRa^{\prime}\ldots(\delta);\allowbreak\ \pm ahRp\ldots(\gamma)\). Ex \((\alpha)\) quod convenit cum \((\alpha)\) in (2) sequitur perinde ut illic, esse vel simul \(hRp,\allowbreak\ hRa^{\prime}\), vel \(hNp,\allowbreak\ hNa^{\prime}\). Sed in casu priori foret per \((\delta)\), \(aRa^{\prime}\) contra hyp.; quare erit \(hNp\), adeoque per \((\gamma)\) etiam \(aNp\).

\SourceLeaf{483}
In Art. 171 ist zufolge einer handschriftlichen Bemerkung ‘in qua \(A\) nec maior quam \(\surd{\frac43D},\allowbreak\ C\), nec minor quam \(2B\)’ statt ‘in qua \(A\) non \(>\surd{\frac43D}\), \(B\) non \(>\frac12A\), \(C\) non \(<A\)’ gesetzt worden.

In Art. 174. \textit{Methodus secunda.} ist ‘Quum \(a\) non erit \(>\surd{\frac43D}\), omnes formae quae hoc modo prodeunt, manifesto erunt reductae.’ gesetzt statt ‘Si quae formae hoc modo prodeunt, in quibus \(a>\surd{\frac43D}\), erunt reiiciendae, reliquae vero omnes manifesto erunt reductae.’

In Art. 256 VI enthält die frühere Ausgabe unter den positiven Determinanten von der Form \(8n+5\), für welche die Anzahl der Classen in der eigentlich primitiven Ordnung dreimal grösser ist als die in der uneigentlich primitiven, auch den Determinant 397, dem aber von beiden Arten gleich viel Classen zugehören.

In Art. 302 ist zufolge einer handschriftlichen Bemerkung die Anzahl der Classen für das zweite Tausend der negativen Determinanten zu 28595 angegeben und nicht zu 28603, wie in der frühern Ausgabe steht.

In Art. 303 sind für die Classificationen II. 4; II. 5; IV. 2 die Mengen der Determinanten nach den im Nachlass vorgefundenen Tafeln zu 31, 44, 69 angegeben und nicht wie in der früheren Ausgabe zu 32, 42, 68.

In Art. 325 ist ‘\(23t,\allowbreak\ 23t\pm1,\allowbreak\ 23t\pm5,\allowbreak\ 23t\pm7,\allowbreak\ 23t\pm9,\allowbreak\ 23t\pm10\). His deletis superstites inveniuntur 119, 127, qui duo soli ipsi \(V\) valorem quadratum conciliant’, gesetzt statt ‘\(23t,\allowbreak\ 23t\pm5,\allowbreak\ 23t\pm7\), \(23t\pm9,\allowbreak\ 23t\pm10\). His deletis superstites inveniuntur 119, 127, 137, e quibus duo priores soli ipsi \(V\) valorem quadratum conciliant.’

In Art. 360 IV sind die Worte ‘quum pro plerisque aliis aequationibus cubicis, quarum radices omnes reales sunt, simul anguli et rationis trisectio evitari nequeat.’ die auf: ‘e. g. pro \(\beta=3\) sola trisectio anguli’, folgten, und deren Unrichtigkeit \textsc{Gauss} in seinem Handexemplare notirt hat, ausgelassen.

Die Noten auf Seite 80, 102, 133, 211, 263, 265, 449, sind dem handschriftlichen Nachlasse entlehnt.

Die äussere Form ist bei der neuen Ausgabe zur Erleichterung der Uebersicht einigen Abänderungen gegen den Druck dieses Werkes im Jahre 1801 unterworfen, man glaubte sich dazu um so mehr berechtigt, als \textsc{Gauss} ausgesprochener Weise auch in anderen Punkten auf Raumersparniss Rücksicht genommen. Viele Formeln, die der Textzeile eingeschlossen waren, sind abgesondert herausgesetzt. Die Inhaltsangaben, die zusammengestellt dem Werke vorangingen, sind auch den einzelnen Abtheilungen und nicht nur den Sectionen wie in der ersten Ausgabe beigefügt, die allgemeineren darunter sind den Seiten als Überschrift gegeben.

\BookRule{45mm}

\begin{center}\small GÖTTINGEN,\\ GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-DRUCKEREI\\ W. FR. KAESTNER.\end{center}

\clearpage
\endgroup
\clearpage
\renewcommand{\EdPrefix}{en-}
\renewcommand{\BookRunningTitle}{Arithmetical Investigations}
\selectlanguage{english}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup   % the part's own redefinitions (the Latin redefines \Article and \SourceLeaf) end with it
% Part II. English translation, from english/ of the XeLaTeX package; only anchors and image paths changed

\frontmatter
%% ---- begin sections/edition_title.tex (inlined; the line after its last line continues the line that input it)
\begin{titlepage}
\centering
\vspace*{1cm}
{\Large Carl Friedrich Gauss\par}
\bigskip
{\huge Arithmetical Investigations\par}
\bigskip
{\Large English translation\par}
\medskip
{\large Volume I\par}
\vfill
\begin{minipage}{0.90\linewidth}
\small
This volume contains the historical title matter, dedication, preface, all seven sections, additions, tables, historical contents, Gauss's manuscript notes and the historical editor's closing note. The page references in the historical contents are those of the source.

Historical source: Carl Friedrich Gauss, Werke, Volume I, Göttingen, 1863. Disquisitiones Arithmeticae was first published in Leipzig in 1801.

AI-translated into English using OpenAI GPT-6.1 Sol at reasoning effort max.
\end{minipage}
\end{titlepage}

%% ---- begin sections/translation_sources.tex (inlined; the line after its last line continues the line that input it)
\clearpage
\newcount\SavedTranslationPage
\SavedTranslationPage=\value{page}
\hypersetup{pageanchor=false}
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\pdfbookmark[0]{Translation sources and terminology}{en-translation-sources-I}\hypertarget{en-translation-sources-I}{}\zlabel{en-translation-sources-I}
\noindent{\Large\bfseries Translation sources and terminology\par}\medskip
\small\raggedright
Historical text: Carl Friedrich Gauss, \emph{Werke}, Volume I, Göttingen, 1863. Historical editorial contributions retain their own authorship and signatures. Originally German passages are rendered in modern German in the German reader; their historical originals are supplied separately.

These English and German editions are AI-translated using OpenAI GPT-6.1 Sol at reasoning effort max, with AI-produced typesetting. The following named human translations and writings are scholarly references for the terminology and usage specified below. Gauss's original-language text remains the mathematical source.

\par\medskip\noindent\textbf{H. Maser.}\par\nobreak\smallskip\noindent German translator and editor, \emph{Carl Friedrich Gauss' Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Corresponding arithmetical passages and German mathematical terminology.\par
\url{https://archive.org/details/carlfriedrichga00gausgoog}
\par\medskip\noindent\textbf{James Caddall Morehead and Adam Miller Hiltebeitel.}\par\nobreak\smallskip\noindent Translators of Gauss's \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856, TeX edition. Related English geometrical terminology and usage.\par
\url{https://www.gutenberg.org/ebooks/36856}
\par\medskip\noindent\textbf{Paul Taylor; Bernard Leak.}\par\nobreak\smallskip\noindent Taylor's English translation of Gauss's second proof of the fundamental theorem of algebra, with corrections by Leak, 1983. Related English algebraic terminology. The consulted online edition identifies the translation as December 1983, its LaTeX version as August 2003, and the underlying source as last modified on 8 June 2007. Its acknowledgements credit Mark Wainwright for returning Taylor’s notes and Nikita Danilov for typo corrections.\par
\url{https://www.paultaylor.eu/misc/gauss.html}
\par\medskip\noindent\textbf{Ulrich Görtz.}\par\nobreak\smallskip\noindent \emph{Algebra}, WS 2021/22, 3.1.1–3.1.3 and opening of 3.1.4; \emph{Lineare Algebra II}, SS 2021, 18.4. Contemporary German arithmetic and algebraic usage.\par
\url{https://math.ug/a-ws2122/sect0006.html}\par
\url{https://math.ug/la2-ss21/sec-quotient-ring.html}
\par\medskip\noindent\textbf{Nikolay Moshchevitin.}\par\nobreak\smallskip\noindent \emph{Eine Bemerkung über positiv definite quadratische Formen und rationale Punkte}, arXiv:1510.06214v3. Related contemporary German terminology for quadratic forms.\par
\url{https://arxiv.org/abs/1510.06214v3}

\par\medskip\noindent The unsigned title vignette is from the \href{https://commons.wikimedia.org/w/index.php?oldid=1179960952}{1870 second printing of \textit{Werke} I}, digitized from the University of California Libraries copy. The same design appears on the \href{https://gdz.sub.uni-goettingen.de/id/PPN235993352}{1863 Göttingen title leaf}. \href{https://creativecommons.org/publicdomain/mark/1.0/}{Public Domain Mark 1.0}.
\clearpage\endgroup\clearpage
\setcounter{page}{\the\SavedTranslationPage}
\hypersetup{pageanchor=true}

%% ---- begin sections/front_titles.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{2}
\thispagestyle{empty}
\vspace*{1cm}
\begin{center}
\textsc{CARL FRIEDRICH GAUSS COLLECTED WORKS}

\bigskip

\textsc{VOLUME I.}
\end{center}
\clearpage

\SourceLeaf{4}
\thispagestyle{empty}
\vspace*{1cm}
\begin{center}
\textsc{CARL FRIEDRICH GAUSS}

\bigskip

{\Large\textsc{COLLECTED WORKS}}

\medskip

\textsc{VOLUME ONE}

\bigskip

\includegraphics[height=0.342857\linewidth]{gauss_title_vignette_1870.jpg}

\bigskip

\textsc{EDITED}

\smallskip

{\scriptsize BY THE}

\smallskip

\textsc{ROYAL SOCIETY OF SCIENCES}

{\scriptsize AT}

\textsc{GÖTTINGEN}

\bigskip

1863.
\end{center}
\clearpage

\SourceLeaf{5}
\thispagestyle{empty}
\vspace*{2cm}
\begin{center}
\small EX\\BIBLIOTHECA\\REGIA ACADEM.\\GEORGIAE\\AUG.

\medskip
\emph{From the Royal Library of Georgia Augusta University}
\end{center}
\clearpage
\SourceLeaf{6}
\thispagestyle{empty}
\vspace*{1cm}
\begin{center}
{\Large\textsc{ARITHMETICAL}}

\medskip

{\Large\textsc{INVESTIGATIONS}}

\bigskip

\textsc{BY}

\bigskip

\textsc{D. CARL FRIEDRICH GAUSS.}

\bigskip

\BookRule{0.45\linewidth}

\bigskip

\textsc{LEIPZIG}

\medskip

\textsc{ON COMMISSION WITH GERH. FLEISCHER JR.}

\bigskip

1801.
\end{center}
\clearpage

\clearpage
\pdfbookmark[0]{Dedication}{en-dedication}\hypertarget{en-dedication}{}\zlabel{en-dedication}
%% ---- begin sections/dedication.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{8}
\begin{center}
\textsc{TO HIS MOST SERENE HIGHNESS}

\smallskip

\textsc{THE PRINCE AND LORD}

\smallskip

{\Large\textsc{CHARLES WILLIAM FERDINAND}}

\smallskip

\textsc{DUKE OF BRUNSWICK AND LÜNEBURG.}

\smallskip

\BookRule{0.25\linewidth}

\smallskip

\textsc{MOST SERENE PRINCE}
\end{center}

\noindent I consider it a great happiness that \textsc{You} allow me to dedicate this work to \textsc{Your} most exalted name; a sacred duty of gratitude binds me to offer it to \textsc{You}. For if \textsc{Your} favour, Most Serene Prince, had not first opened the way to learning for me, and if \textsc{Your} constant support had not sustained my studies, I could not have devoted myself entirely to mathematics, to which I have always been drawn by a passionate love. Indeed, it was \textsc{Your} kindness alone that enabled me to begin the very investigations of which this volume presents a part, continue them for several years, and put them in writing, by freeing me from other concerns so that I could give them my chief attention. When at last I wished to publish them, \textsc{Your} generosity removed every obstacle delaying their appearance. I can reflect on these great services \textsc{You} have rendered me and my efforts with a grateful heart and silent admiration \SourceLeaf{9}more readily than I can celebrate them with fitting and worthy praise. I not only feel unequal to that task, but also believe that everyone knows how customary it is for \textsc{You} to show such exceptional generosity to all who seem to contribute to the cultivation of the finest studies. Even those sciences commonly thought harder to understand and less useful in everyday life are not excluded from \textsc{Your} protection: \textsc{You Yourself}, with a mind of such wisdom and such knowledge of everything that promotes the prosperity of human society, have fully recognised the close and necessary bond joining all the sciences. If \textsc{You}, Most Serene Prince, judge this book, a witness both to my deep gratitude towards \textsc{You} and to work devoted to a most noble science, not unworthy of the exceptional favour with which You have embraced me for so long, I will congratulate myself on having spent my efforts usefully and attained the honour I desired above all others

\begin{center}
\textsc{MOST SERENE PRINCE}
\end{center}

\noindent\hspace*{1.5em}Brunswick, July 1801.

\smallskip
\begin{flushright}
Your Highness's most devoted servant

\smallskip
\textsc{C. F. Gauss.}
\end{flushright}

\clearpage
\pdfbookmark[0]{Preface}{en-preface}\hypertarget{en-preface}{}\zlabel{en-preface}
%% ---- begin sections/preface.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{10}
\begin{center}
{\Large\textsc{PREFACE:}}

\medskip
\BookRule{0.07\linewidth}
\end{center}

The investigations in this work belong to the part of mathematics that deals with integers; fractions are mostly excluded, and irrational quantities always are. What is called indeterminate or Diophantine analysis, which teaches us to select, from the infinitely many solutions of an indeterminate problem, those expressed by integers or at least by rational numbers (usually with the further condition that they be positive), is not this discipline itself but a very special part of it. Its relation to the discipline is much like that of the art of reducing and solving equations (Algebra) to the whole of Analysis. Just as all investigations into the general properties of quantities belong to the domain of \emph{Analysis}, so integers (and fractions insofar as they are determined through integers) are the proper subject of \textsc{Arithmetic}. But what is usually taught under the name of Arithmetic hardly goes beyond the art of writing numbers and calculating (that is, representing numbers by suitable signs, for example in the decimal system, and carrying out arithmetical operations). Some further matters are added that either do not belong to Arithmetic at all (such as the theory of logarithms), or at least are not specific to integers but apply to all quantities. So it seems useful to distinguish two parts of Arithmetic: to assign these matters to elementary Arithmetic, and to reserve all general investigations into the properties specific to integers for \emph{Higher Arithmetic}, which alone concerns us here.

Higher Arithmetic includes the matters that Euclid presented in Book VII and the following books of the Elements, with the elegance and rigour usual among the ancients; they are, however, confined to the very beginnings of this science. The celebrated work of Diophantus, devoted entirely to \SourceLeaf{11}indeterminate problems, contains many questions whose difficulty and subtle methods inspire considerable respect for the author's ingenuity and insight, especially when we consider how few resources were available to him. But these problems call for dexterity and skilful handling rather than deeper principles; they are also too special and rarely lead to more general conclusions. So this book seems to mark an epoch in the history of mathematics more because it contains the first traces of symbolic notation and Algebra than because it enriched Higher Arithmetic with new discoveries. By far the greater part is owed to more recent scholars. Among them a few men, but men of immortal glory---P. \textsc{de Fermat}, L. \textsc{Euler}, L. \textsc{La Grange}, A. M. \textsc{Le Gendre} (to pass over a few others)---opened the way into the inner sanctuary of this divine science and revealed the riches it holds. I will not recount here which discoveries came from each of these mathematicians. These can be learned from the prefaces to the Additions with which the distinguished La Grange enriched Euler's Algebra, and to the work recently published by the distinguished Le Gendre that I will mention shortly. Most are also cited in their proper places in these Arithmetical Investigations.

The purpose of this work, which I publicly promised to publish five years ago, was to make known my investigations in Higher Arithmetic, some undertaken before that time and some afterwards. To explain why the science is taken up here almost from its beginnings, and why many investigations to which others have already devoted their efforts are taken up again, I thought I should point out that, when I first turned to this kind of investigation at the beginning of 1795, I knew nothing of what more recent scholars had accomplished in this field and had no means of learning about it. While occupied with another task, I happened upon a remarkable arithmetical truth (unless I am mistaken, it was the theorem of article 108). I found it very beautiful in itself and suspected that it was connected with greater things, so I worked as hard as I could to understand its principles and find a rigorous proof. When I finally succeeded as I had hoped, these questions had so caught my interest that I could not leave them. As one thing kept opening the way to another, most of what is presented in the first four Sections of this work was completed before I had seen anything of the similar work of other \SourceLeaf{12}mathematicians. Later, when I had the opportunity to read the writings of these great minds, I recognised that most of my thinking had been spent on matters long since settled. But following in their footsteps, I worked all the more eagerly to develop Arithmetic further; this led to various investigations, some of which are presented in Sections V, VI and VII. When, after some time, I decided to publish the fruits of my nightly work, I let myself be persuaded---all the more readily because several people wished it---to keep even the earlier investigations. At that time there was no book from which one could learn the work of other mathematicians on these subjects, scattered through the Transactions of Academies; many of my investigations were entirely new and most used new methods; and, finally, all were so \emph{closely} connected with one another and with the later investigations that even the new material could not be explained conveniently enough without taking up the rest from the beginning.

Meanwhile an excellent work appeared by a man who had already done much for Higher Arithmetic: \emph{Le Gendre, Essai d'une théorie des nombres, Paris, year VI}. He not only carefully collected and arranged everything accomplished so far in this science, but also added a great many new discoveries of his own. This book reached me late, after most of my work had already been printed, so I could not mention it wherever the similarity of the subjects might have provided an opportunity. It seemed necessary to add in the Additions some observations on just a few passages; I hope that this most courteous and fair-minded man will take them kindly.

During the printing of this work, repeatedly interrupted and prolonged by various obstacles into a fourth year, I continued investigations I had already begun but had decided to publish later to keep the book from becoming too large, and also began several new ones. Several others that, for the same reason, I had only touched on briefly, since a fuller treatment seemed less necessary (for example, those in articles 37, 82 and following, and elsewhere), were later taken up again and led to more general investigations that seem well worth publishing (compare also what is said in the Additions about article 306). Finally, the book grew far larger than I had expected, especially because of the length of Section V, so several things originally intended for it had to be \SourceLeaf{13}cut, including the whole \emph{eighth} Section (already mentioned at various places in this volume, and containing a general treatment of algebraic congruences of any degree). All this will easily fill a volume as large as the present one, and will be published as soon as an opportunity arises.

In several difficult questions I have used synthetic proofs and left out the analysis by which they were found. The main reason was the need for brevity, which I had to consider as far as possible.

The theory of the division of the circle, or of regular polygons, treated in Section VII, does not \emph{itself}, \emph{in its own right}, belong to Arithmetic; its \emph{principles}, however, must be drawn solely from Higher Arithmetic. This may be as unexpected to mathematicians as I hope the new truths drawn from this source will be welcome to them.

These are the matters I wished to explain to the reader in advance. It is not for me to judge the work itself. My greatest wish is that what fills gaps that have remained until now, or opens the way to new discoveries, may please those who have the advancement of the sciences at heart.

\BookRule{0.16\linewidth}

\clearpage
\mainmatter
\pdfbookmark[0]{First section}{en-first_section}\hypertarget{en-first_section}{}\zlabel{en-first_section}
%% ---- begin sections/first_section.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{14}
\begin{center}
{\Large\textsc{ARITHMETICAL INVESTIGATIONS.}}

\BookRule{\linewidth}

\textsc{FIRST SECTION}

{\scriptsize\textsc{ON}}

\textsc{THE CONGRUENCE OF NUMBERS IN GENERAL.}

\BookRule{0.10\linewidth}
\end{center}

\Needspace{5\baselineskip}
\begin{center}
\emph{Congruent numbers, moduli, residues and nonresidues.}
\end{center}

\Article{1}

If the number $a$ divides the difference between the numbers $b, c$, $b$ and $c$ are said to be \emph{congruent with respect to $a$}; otherwise, \emph{incongruent}: we call $a$ itself the \emph{modulus}. Each of the numbers $b, c$ is called a \emph{residue} of the other in the former case, but a \emph{nonresidue} in the latter.

These notions apply to all integers, both positive and negative\HistoricalNote{*)}{The modulus must always be taken \emph{absolutely}, that is, without any sign.}, but are not to be extended to fractions. \emph{For example,} $-9$ and $+16$ are congruent with respect to the modulus $5$; $-7$ is a residue of $+15$ with respect to the modulus $11$, but a nonresidue with respect to the modulus $3$. Also, since every number divides zero, every number is regarded as congruent to itself modulo any modulus.

\Article{2}

All the residues of a given number $a$ with respect to the modulus $m$ are contained in the formula $a+km$, where $k$ denotes an indeterminate integer. The simpler propositions that we will give later can be proved from this without difficulty; but anyone can see their truth just as easily by inspection.

\SourceLeaf{15}
From now on we will denote the congruence of numbers by the sign $\equiv$, adding the modulus in parentheses where necessary, $-16\equiv 9\ (\mathrm{mod.}\ 5)$. $-7\equiv 15\ (\mathrm{mod.}\ 11)$\HistoricalNote{*)}{We have adopted this sign because of the close analogy between equality and congruence. For the same reason, the distinguished Le Gendre, in the paper we will often cite below, kept the equality sign itself for congruence; we have hesitated to follow him, to avoid ambiguity.}.

\Article{3}

\textsc{Theorem.} \emph{Given $m$ successive integers}
\[
a,\ a+1,\ a+2\ \GaussFourDots\ a+m-1
\]
\emph{and another integer $A$, exactly one of the former is congruent to the latter modulo $m$.}

If $\frac{a-A}{m}$ is an integer, then $a\equiv A$; if it is a fraction, let the next greater integer (or, when it is negative, the next \emph{smaller}, disregarding the sign) be $=k$. Then $A+km$ will fall between $a$ and $a+m$, and so is the required number. It is clear that all the quotients $\frac{a-A}{m}$, $\frac{a+1-A}{m}$, $\frac{a+2-A}{m}$ etc. lie between $k-1$ and $k+1$; so no more than one of them can be an integer.

\Needspace{5\baselineskip}
\begin{center}\emph{Least residues.}\end{center}
\Article{4}

Every number will therefore have a residue both in the series $0, 1, 2,\ldots m-1$ and in the series $0, -1, -2,\ \GaussFourDots\ -(m-1)$, which we will call \emph{least residues}. It is clear that, unless $0$ is a residue, there are always two, one \emph{positive}, the other \emph{negative}. If they are unequal in magnitude, one will be $<\frac{m}{2}$; otherwise both will be $=\frac{m}{2}$, without regard to sign. So every number has a residue not exceeding half the modulus, which will be called the \emph{absolutely least residue}.

\emph{E.g.} $-13$, modulo $5$, has the least positive residue $2$, which is also the absolutely least residue, while $-3$ is the least negative residue; $+5$, modulo $7$, is its own least positive residue, while $-2$ is the least negative and also the absolutely least residue.

\Needspace{5\baselineskip}
\begin{center}\emph{Elementary propositions concerning congruences.}\end{center}
\Article{5}

With these notions established, let us collect the properties of congruent numbers that are immediately apparent.

\SourceLeaf{16}
\emph{Numbers congruent modulo a composite number are also congruent modulo any divisor of it.}

\emph{If several numbers are congruent to the same number modulo the same modulus, they will be congruent to one another} (modulo that same modulus).

The modulus is also understood to be the same in the statements that follow.

\emph{Congruent numbers have the same least residues; incongruent numbers have different ones.}

\Article{6}

\emph{If there are any number of integers $A, B, C$ etc. and as many others $a, b, c$ etc., congruent to them modulo any modulus,}
\[
A\equiv a,\ B\equiv b\ \text{\itshape etc.,\quad then}\quad A+B+C+\text{\itshape etc.}\equiv a+b+c+\text{\itshape etc.}
\]

\emph{If $A\equiv a, B\equiv b$, then $A-B\equiv a-b$.}

\Article{7}

\emph{If $A\equiv a$, then also $kA\equiv ka$.}

If $k$ is a positive number, this is just a particular case of the proposition in the preceding article, with $A=B=C$ etc., $a=b=c$ etc. If $k$ is negative, $-k$ will be positive, so $-kA\equiv -ka$, and then $kA\equiv ka$.

\emph{If $A\equiv a, B\equiv b$, then $AB\equiv ab$.} For $AB\equiv Ab\equiv ba$.

\Article{8}

\emph{If there are any number of integers $A, B, C$ etc. and as many others $a, b, c$ etc. congruent to them, $A\equiv a, B\equiv b$ etc., the products of each set will be congruent, $ABC\ \text{\itshape etc.}\equiv abc\ \text{\itshape etc.}$}

By the preceding article, $AB\equiv ab$, and for the same reason $ABC\equiv abc$; in the same way, any number of further factors may be added.

If all the numbers $A, B, C$ etc. are taken to be equal, and likewise the corresponding numbers $a, b, c$ etc., we have this theorem: \emph{If $A\equiv a$ and $k$ is a positive integer, then $A^{k}\equiv a^{k}$.}

\Article{9}

\emph{Let $\mathrm{X}$ be an algebraic function of the indeterminate $x$, of the form}
\[
Ax^{a}+Bx^{b}+Cx^{c}+\text{\itshape etc.}
\]
\emph{where $A, B, C$ etc. denote any integers, and $a, b, c$ etc. denote non-negative integers. Then, if values congruent modulo any modulus are assigned to the indeterminate $x$, the resulting values of the function $\mathrm{X}$ will be congruent.}

\SourceLeaf{17}
Let $f, g$ be congruent values of $x$. Then, by the preceding article, $f^{a}\equiv g^{a}$ and $Af^{a}\equiv Ag^{a}$, and in the same way $Bf^{b}\equiv Bg^{b}$ etc. Hence
\[
Af^{a}+Bf^{b}+Cf^{c}+\text{etc.}\equiv Ag^{a}+Bg^{b}+Cg^{c}+\text{etc.}\quad\text{\itshape Q. E. D.}
\]

It is also easy to see how to extend this theorem to functions of several indeterminates.

\Article{10}

So, if all consecutive integers are substituted for $x$, and the values of the function $\mathrm{X}$ are reduced to least residues, these will form a series in which the same terms recur after an interval of $m$ terms (where $m$ denotes the modulus); in other words, the series will be formed from a \emph{period} of $m$ terms repeated infinitely often. Let, for example, $\mathrm{X}=x^{3}-8x+6$ and $m=5$; then, for $x=0, 1, 2, 3$ etc., the values of $\mathrm{X}$ yield the least positive residues $1, 4, 3, 4, 3, 1, 4$ etc., where the first five, $1, 4, 3, 4, 3$, repeat indefinitely. And if the series is continued backwards, that is, negative values are assigned to $x$, the same period appears with the order of its terms reversed. This makes it clear that no terms other than those in this period can occur anywhere in the series.

\Article{11}

In this example, then, $\mathrm{X}$ can be neither $\equiv 0$ nor $\equiv 2$ (mod. 5), much less $=0$ or $=2$. It follows that the equations $x^{3}-8x+6=0$ and $x^{3}-8x+4=0$ cannot be solved by integers and consequently, as is well known, cannot be solved by rational numbers. In general it is evident that the equation $\mathrm{X}=0$, where $\mathrm{X}$ is a function of the unknown $x$, of the form
\[
x^{n}+Ax^{n-1}+Bx^{n-2}+\text{etc.}+N
\]
with $A, B, C$ etc. integers and $n$ a positive integer (a form to which, as is known, all algebraic equations can be reduced), has no rational root if the congruence $\mathrm{X}\equiv 0$ cannot be satisfied modulo some modulus. But this criterion, which has arisen naturally here, will be treated more fully in Sect. VIII. This example can certainly give at least some idea of the usefulness of these investigations.

\SourceLeaf{18}
\Needspace{5\baselineskip}
\begin{center}\emph{Some applications.}\end{center}
\Article{12}

Many things usually taught in arithmetic books rest on the theorems given in this chapter, for example the rules for testing whether a proposed number is divisible by 9, 11, or other numbers. \emph{Modulo} 9 all powers of the number 10 are congruent to one. Thus, if the proposed number has the form $a+10b+100c+\text{etc.}$, it will give the same least residue modulo 9 as $a+b+c+\text{etc.}$ So, if the individual digits of a number written in decimal notation are added without regard to the positions they occupy, this sum and the proposed number give the same least residues. So the given number is divisible by 9 if the sum is divisible by 9, and conversely. The same also holds for the divisor 3. Since, \emph{modulo} 11, $100\equiv 1$, we have in general $10^{2k}\equiv 1$. $10^{2k+1}\equiv 10\equiv -1$, and a number of the form $a+10b+100c+\text{etc.}$ gives the same least residue modulo 11 as $a-b+c$ etc.; the familiar rule follows at once. All similar rules are readily deduced from the same principle.

The preceding results also explain the rules usually recommended for checking arithmetic operations. When other numbers are to be obtained from given numbers by addition, subtraction, multiplication, or raising to powers, the given numbers are replaced by their least residues modulo an arbitrary modulus (usually 9 or 11, since in our decimal system residues for these moduli can be found so easily, as we have just shown). The numbers arising from this must be congruent to those derived from the proposed numbers; if they are not, we conclude that an error has crept into the calculation.

But these and similar matters are well known, so there is no need to spend more time on them.

\par\bigskip\bigskip\BookRule{0.29\linewidth}

\clearpage
\pdfbookmark[0]{Second section: Articles 13–44}{en-second_section_13_20}\hypertarget{en-second_section_13_20}{}\zlabel{en-second_section_13_20}
%% ---- begin sections/second_section_13_20.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{19}
\begin{center}
{\large\bfseries SECTION TWO}\par\bigskip
{\small\bfseries ON}\par\bigskip
{\large\bfseries CONGRUENCES OF THE FIRST DEGREE.}
\end{center}
\begin{center}\rule{0.09\linewidth}{0.3pt}\end{center}
\begin{center}\emph{Preliminary theorems on prime numbers, factors, etc.}\end{center}
\Article{13}
\textsc{Theorem}. \emph{The product of two positive numbers smaller than a given prime number is not divisible by that prime.}

Let $p$ be prime, and $a$ positive and $<p$: then there will be no positive number $b$ smaller than $p$ such that $ab\equiv 0\ (\mathrm{mod.}\ p)$.

\emph{Proof.} If anyone denies this, let us suppose that there are numbers $b, c, d$ etc., all $<p$, such that $ab\equiv 0$, $ac\equiv 0$, $ad\equiv 0$ etc. (mod. $p$). Let $b$ be the smallest of all, so that all numbers smaller than $b$ lack this property. Clearly $b>1$: for if $b=1$, we would have $ab=a<p$ (\emph{hyp.}), so it would not be divisible by $p$. So $p$, being prime, cannot be divided by $b$, but will fall between the two nearest multiples of $b$, $mb$ and $(m+1)b$. Let $p-mb=b^{\prime}$; then $b^{\prime}$ will be a positive number and $<b$. Now, since we have supposed that $ab\equiv 0\ (\mathrm{mod.}\ p)$, we also have $mab\equiv 0$ (art. 7), and so, subtracting this from $ap\equiv 0$, we obtain $a(p-mb)=ab^{\prime}\equiv 0$; that is, $b^{\prime}$ must be included among the numbers $b, c, d$ etc., although it is smaller than the least of them, $b$. \emph{Q.~E.~A.}

\Article{14}
\emph{If neither $a$ nor $b$ can be divided by the prime number $p$: their product $ab$ likewise cannot be divided by $p$.}

\SourceLeaf{20}
Let the least positive residues of the numbers $a, b$, with respect to the modulus $p$, be $\alpha, \beta$, neither of which will be $0$ (\emph{hyp.}) Now if $ab\equiv 0$ (mod. $p$), then, because $ab\equiv\alpha\beta$, we would also have $\alpha\beta\equiv 0$, which is incompatible with the preceding theorem.

A proof of this theorem was already given by Euclid, \emph{El.} VII. 32. Nevertheless, we did not wish to omit it, both because several more recent writers have either passed off vague reasoning as a proof or omitted the theorem altogether, and because this simpler case makes it easier to understand the method used here, which we will use later to resolve much deeper matters.

\Article{15}
\emph{If none of the numbers $a, b, c, d$ etc. can be divided by the prime number $p$, their product $abcd$ etc. likewise cannot be divided by $p$.}

By the preceding article, $ab$ cannot be divided by $p$; therefore neither can $abc$; hence neither can $abcd$ etc.

\Article{16}
\textsc{Theorem}. \emph{Any composite number can be decomposed into prime factors in only one way.}

\emph{Proof.} That every composite number can be decomposed into prime factors is known from the elements, but it is generally, and improperly, assumed without saying so that this cannot be done in several different ways. Let us suppose that a composite number $A$, which is $=a^\alpha b^\beta c^\gamma$ etc., where $a, b, c$ etc. denote distinct prime numbers, can be decomposed into prime factors in yet another way. First, it is evident that no primes other than $a, b, c$ etc. can enter this second system of factors, since any other prime cannot divide the number $A$ composed of these. Likewise, none of the primes $a, b, c$ etc. can be absent from this second system of factors, since otherwise it would not divide $A$ (preceding art.). Thus these two decompositions into factors can differ only in that some prime occurs more often in one than in the other. Let $p$ be such a prime, occurring $m$ times in one decomposition, but $n$ times in the other, and let $m>n$: now remove the factor $p$ from each system $n$ times, so that in one it still remains $m-n$ times, while from the other it has entirely disappeared. That is, there are two decompositions of the number $\frac{A}{p^n}$ into factors, one of which is wholly free of the factor $p$, while the other contains it $m-n$ times, contrary to what we have just proved.

\SourceLeaf{21}
\Article{17}
If, therefore, a composite number $A$ is the product of $B, C, D$ etc., it is clear that among the prime factors of the numbers $B, C, D$ etc. there can be none except those that are also among the factors of the number $A$, and that each of these factors must occur in $B, C, D$ etc., taken together, as often as in $A$. From this we obtain a criterion for whether the number $B$ divides another number $A$ or not. It will do so if $B$ contains neither other prime factors nor any one of them more often than $A$; if either of these conditions fails, $B$ will not divide $A$.

It can easily be derived from this, with the aid of counting combinations, that if $A=a^\alpha b^\beta c^\gamma$ etc., where, as above, $a, b, c$ etc. denote distinct prime numbers: $A$ has
\[
(\alpha+1)(\beta+1)(\gamma+1)\ \mathrm{etc.}
\]
distinct divisors, including $1$ and $A$.

\Article{18}
If, then, $A=a^\alpha b^\beta c^\gamma$ etc., $K=k^\kappa l^\lambda m^{\mu}$ etc., and the primes $a, b, c$ etc., $k, l, m$ etc. are all distinct, it is clear that $A$ and $K$ have no common divisor except $1$, or are coprime.

Given several numbers $A, B, C$ etc., their \emph{greatest common divisor} is determined as follows. Decompose them all into their prime factors, and select from these those that are common to all the numbers $A, B, C$ etc. (if there are no such factors, no divisor will be common to all). Then record how often each of these prime factors is contained in each of $A, B, C$ etc., or \emph{what exponent} each has in the individual numbers $A, B, C$ etc. Finally, assign to each prime factor the least of all the exponents it has in $A, B, C$ etc., and form their product, which will be the common measure sought.

But when the \emph{least common multiple} of the numbers $A, B, C$ etc. is desired, proceed as follows. Collect all the primes that divide any one of the numbers $A, B, C$ etc., assign to each the greatest of all the exponents it has in the numbers $A, B, C$ etc., and thus form the product of them all, which will be the multiple sought.

\emph{Example.} Let $A=504=2^3 3^2 7$; $B=2880=2^6 3^2 5$; $C=864=2^5 3^3$. To find the greatest common divisor we have the prime factors $2, 3$, to which the exponents $3, 2$ are to be assigned; hence the result is $=2^3 3^2=72$; but the least common multiple will be $2^6 3^3 5.7=60480$.

\SourceLeaf{22}
We omit the proofs because they are easy. Moreover, how these problems are to be solved when the resolution of the numbers $A, B, C$ etc. into factors is not given is known from the elements.

\Article{19}
\emph{If the numbers $a, b, c$ etc. are coprime to another number $k$, their product $abc$ etc. is also coprime to $k$.}

For since none of the numbers $a, b, c$ etc. has a prime factor in common with $k$, and the product $abc$ etc. cannot have prime factors other than those that are factors of one of the numbers $a, b, c$ etc., the product $abc$ etc. will likewise have no prime factor in common with $k$. So, by the preceding article, $k$ is coprime to $abc$ etc.

\emph{If the numbers $a, b, c$ etc. are pairwise coprime, and each divides another number $k$: their product will also divide the number $k$.}

This follows just as easily from arts. 17, 18. For let any prime divisor of the product $abc$ etc. be $p$, occurring in it $\pi$ times, and it is clear that one of the numbers $a, b, c$ etc. must contain this same divisor $\pi$ times. Therefore $k$ also, which this number divides, contains $\pi$ copies of the divisor $p$. The same holds for the remaining divisors of the product $abc$ etc.

So \emph{if two numbers $m, n$ are congruent with respect to several moduli $a, b, c$ etc. that are pairwise coprime, they will also be congruent with respect to their product.} For since $m-n$ is divisible by each of $a, b, c$ etc., it can also be divided by their product.

Finally, \emph{if $a$ is coprime to $b$ and $ak$ is divisible by $b$, then $ak$ will also be divisible by $b$.} For since $ak$ is divisible both by $a$ and by $b$, it can also be divided by $ab$; that is, $\frac{ak}{ab}=\frac{k}{b}$ will be an integer.

\Article{20}
\emph{When $A=a^\alpha b^\beta c^\gamma$ etc., where $a, b, c$ etc. denote distinct prime numbers, is some power, say $=k^n$: all the exponents $\alpha, \beta, \gamma$ etc. will be divisible by $n$.}

For the number $k$ contains no prime factors other than $a, b, c$ etc. Let it contain the factor $a$ exactly $\alpha^{\prime}$ times; then $k^n$, or $A$, will contain this factor $n\alpha^{\prime}$ times; so $n\alpha^{\prime}=\alpha$, and $\frac{\alpha}{n}$ is an integer. Similarly, $\frac{\beta}{n}$ etc. are shown to be integers.

\clearpage
%% ---- begin sections/second_section_21_29.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{23}
\Article{21}

\emph{If $a, b, c$ etc. are pairwise coprime, and their product $abc$ etc. is a power, say $=k^n$, then each of the numbers $a, b, c$ etc. is a power of the same kind.}

Let $a = l^\lambda m^\mu p^\pi$ etc., where $l, m, p$ etc. are distinct prime numbers. By \emph{hypothesis}, none of these is a factor of $b, c$ etc. So the product $abc$ etc. contains the factor $l$ $\lambda$ times, the factor $m$ $\mu$ times, etc. It follows from the \emph{preceding article} that $\lambda, \mu, \pi$ etc. are divisible by $n$, and so
\[
{}^{n}\!\surd a = l^{\frac{\lambda}{n}} \, m^{\frac{\mu}{n}} \, p^{\frac{\pi}{n}} \text{ etc.}
\]
is an integer. The same holds for the remaining numbers $b, c$ etc.

These facts about prime numbers were needed first; we now turn to matters more directly connected with our aim.

\Article{22}

\emph{If the numbers $a, b$, both divisible by a number $k$, are congruent modulo a number $m$ coprime to $k$, then $\frac{a}{k}$ and $\frac{b}{k}$ are congruent modulo the same number.}

For $a-b$ is clearly divisible by $k$, and also by $m$ (\emph{by hypothesis}). So, by \emph{Article 19}, $\frac{a-b}{k}$ is divisible by $m$, that is, $\frac{a}{k} \equiv \frac{b}{k}$ (mod. $m$).

If, with the other conditions unchanged, $m$ and $k$ have greatest common divisor $e$, then $\frac{a}{k} \equiv \frac{b}{k}$ (mod. $\frac{m}{e}$). For $\frac{k}{e}$ and $\frac{m}{e}$ are coprime. Now $a-b$ is divisible by both $k$ and $m$, so $\frac{a-b}{e}$ is divisible by both $\frac{k}{e}$ and $\frac{m}{e}$, and therefore by $\frac{km}{ee}$. In other words, $\frac{a-b}{k}$ is divisible by $\frac{m}{e}$, or $\frac{a}{k} \equiv \frac{b}{k}$ (mod. $\frac{m}{e}$).

\Article{23}

\emph{If $a$ is coprime to $m$, and $e, f$ are incongruent modulo $m$, then $ae, af$ are also incongruent modulo $m$.}

This is simply the converse of the theorem in the preceding article.

It follows that, if $a$ is multiplied by every integer from $0$ to $m-1$ and the products are reduced to their least residues modulo $m$, all these residues are distinct. None of these residues is $> m$, and there are $m$ of them, just as many as the numbers from $0$ to $m-1$. So none of these numbers can be missing from the residues.

\SourceLeaf{24}
\Article{24}

\emph{The expression $ax+b$}, where $a, b$ are given numbers and $x$ is an indeterminate or variable number, \emph{can be made congruent to any given number modulo a number $m$ coprime to $a$.}

Let $c$ be the number to which the expression is to be congruent, and let the least positive residue of $c-b$ modulo $m$ be $e$. By the preceding article, there must be a value of $x < m$ for which the least residue of the product $ax$ modulo $m$ is $e$. Call this value $v$. Then $av \equiv e \equiv c-b$, so $av+b \equiv c$ (mod. $m$). \emph{Q. E. F.}

\Article{25}

By analogy with equations, we call an expression that states that two quantities are congruent a \emph{congruence}. If it contains an unknown, we say that it is \emph{solved} when a value of the unknown satisfying the congruence has been found (a \emph{root}). This also explains what is meant by a \emph{solvable congruence and an unsolvable congruence}. Finally, we can readily see that distinctions similar to those for equations apply here. Examples of \emph{transcendental} congruences will occur below. \emph{Algebraic} congruences are divided into those of the first, second and higher \emph{degrees}, according to the highest exponent of the unknown. We can also consider several congruences containing several unknowns, and investigate their \emph{elimination}.

\Needspace{6\baselineskip}
\begin{center}
\emph{Solving congruences of the first degree.}
\end{center}

\Article{26}

So, by Article 24, the congruence of the first degree $ax+b \equiv c$ is always solvable when the modulus is coprime to $a$. If $v$ is a suitable value of $x$, or a root of the congruence, then clearly every number congruent to $v$ modulo the modulus of the given congruence is also a root (Article 9). It is just as easy to see that every root must be congruent to $v$: if $t$ is another root, then $av+b \equiv at+b$, so $av \equiv at$, and therefore $v \equiv t$ (Article 22). Thus the congruence $x \equiv v$ (mod. $m$) gives the complete solution of the congruence $ax+b \equiv c$.

Solutions of a congruence obtained from congruent values of $x$ are immediately apparent, and in this respect congruent numbers are to be regarded as equivalent. We will therefore count such solutions as one and the same. Since
\SourceLeaf{25}
our congruence $ax+b \equiv c$ has no other solutions, we will say that it is solvable in only one way, or that it has only one root. For \emph{example}, the congruence $6x+5 \equiv 13$ (mod. $11$) has no roots other than those that are $\equiv 5$ (mod. $11$). Things are different for congruences of higher degrees, and even for congruences of the first degree when the unknown is multiplied by a number that is not coprime to the modulus.

\Article{27}

We still need to say something about how to find the solution of such a congruence. First, a congruence of the form $ax+t \equiv u$, whose modulus we assume to be coprime to $a$, depends on the congruence $ax \equiv \pm 1$: if $x \equiv r$ satisfies the latter, then $x \equiv \pm(u-t)r$ satisfies the former. The congruence $ax \equiv \pm 1$, with its modulus denoted by $b$, is equivalent to the indeterminate equation $ax = by \pm 1$. How to solve this is already well known, so it will be enough to give the computational algorithm here.

If the quantities $A, B, C, D, E$ etc. depend on $\alpha, \beta, \gamma, \delta$ etc. through the relations
\[
A = \alpha, \quad B = \beta A + 1, \quad C = \gamma B + A, \quad D = \delta C + B, \quad
E = \varepsilon D + C \text{ etc.}
\]
we use the following notation for brevity:
\begingroup
\renewcommand{\thefootnote}{*)}
\[
A = [\alpha], \quad B = [\alpha, \beta], \quad C = [\alpha, \beta, \gamma], \quad
D = [\alpha, \beta, \gamma, \delta] \text{ etc.}\footnotemark.
\]
\footnotetext{
This relation can be studied much more generally, which we may take up on another occasion. Here we add only two propositions useful in the present investigation:

\[1^{\mathrm{o}}.\quad [\alpha,\beta,\gamma\mathinner{\ldotp\ldotp\ldotp\ldotp} \lambda,\mu].[\beta,\gamma\mathinner{\ldotp\ldotp\ldotp\ldotp} \lambda] -
[\alpha,\beta,\gamma\ldots \lambda][\beta,\gamma\ldots \lambda,\mu] = \pm 1,\]
where the upper sign is taken when the number of terms $\alpha,\beta,\gamma\ldots \lambda,\mu$ is even, and the lower sign when it is odd.

$2^{\mathrm{o}}$. The order of the numbers $\alpha,\beta,\gamma$ etc. can be reversed:
$[\alpha,\beta,\gamma\ldots \lambda,\mu]=[\mu,\lambda\mathinner{\ldotp\ldotp\ldotp\ldotp}\gamma,\beta,\alpha].$

We omit the proofs here; they are not difficult.
}
\endgroup
Now consider the indeterminate equation $ax = by \pm 1$, where $a, b$ are positive. We may assume that $a$ is not $< b$. Following the familiar algorithm for finding the greatest common divisor of two numbers, form the equations by ordinary division:
\[
a = \alpha b + c, \quad b = \beta c + d, \quad c = \gamma d + e \text{ etc.}
\]
Here $\alpha, \beta, \gamma$ etc. and $c, d, e$ etc. are positive integers, and $b, c, d, e$ decrease successively until we reach $m = \mu n + 1$,
\SourceLeaf{26}
as we know must eventually happen. Then
\[
a=[n,\mu,\mathinner{\ldotp\ldotp\ldotp\ldotp} \gamma,\beta,\alpha], \quad b=[n,\mu\mathinner{\ldotp\ldotp\ldotp\ldotp} \gamma,\beta]
\]
and, on setting
\[
x=[\mu,\mathinner{\ldotp\ldotp\ldotp\ldotp} \gamma,\beta], \quad y=[\mu,\mathinner{\ldotp\ldotp\ldotp\ldotp} \gamma,\beta,\alpha]
\]
we have $ax=by+1$ when the number of terms $\alpha,\beta,\gamma\mathinner{\ldotp\ldotp\ldotp\ldotp} \mu,n$ is even, or $ax=by-1$ when it is odd. \emph{Q. E. F.}

\Article{28}

The distinguished Euler was the first to give the general solution of indeterminate equations of this kind, in \emph{Comment. Petrop. T.} VII, \emph{p.} 46. His method substitutes other unknowns for $x, y$ and is now well known. The distinguished La Grange approached the matter somewhat differently. The theory of continued fractions shows that, if the fraction $\frac{b}{a}$ is converted into the continued fraction
\[
\cfrac{1}{\alpha + \cfrac{1}{\beta + \cfrac{1}{\gamma + \text{etc.} + \cfrac{1}{\mu + \frac{x}{n}}}}}
\]
and, after its last part $\frac{x}{n}$ has been removed, the result is converted back to an ordinary fraction $\frac{x}{y}$, then $ax=by\pm1$, provided that $a$ is coprime to $b$. Both methods lead to the same algorithm. La Grange's investigations appear in \emph{Hist. de l'Ac. de Berlin Année} 1767, \emph{p.} 175, and, together with others, in the \emph{Supplements added to the French translation of Euler's Algebra}.

\Article{29}

The congruence $ax+t \equiv u$, whose modulus is not coprime to $a$, is easily reduced to the preceding case. Let the modulus be $m$, and let the greatest common divisor of $a, m$ be $\delta$. First, every value of $x$ satisfying the congruence modulo $m$ clearly also satisfies it modulo $\delta$ (Article 5). But we always have $ax \equiv 0$ (mod. $\delta$), since $\delta$ divides $a$. So the given congruence is not solvable unless $t \equiv u$ (mod. $\delta$), that is, unless $t-u$ is divisible by $\delta$.

\SourceLeaf{27}
Now put $a = \delta e$, $m = \delta f$, $t - u = \delta k$; then $e$ is coprime to $f$. The given congruence $\delta e x + \delta k \equiv 0 \ (\mathrm{mod.}\ \delta f)$ is then equivalent to $ex + k \equiv 0 \ (\mathrm{mod.}\ f)$. In other words, every value of $x$ satisfying the latter also satisfies the former, and conversely. For $ex+k$ is clearly divisible by $f$ whenever $\delta e x + \delta k$ is divisible by $\delta f$, and conversely. We have already shown how to solve the congruence $ex+k\equiv 0\ (\mathrm{mod.}\ f)$. This also shows that, if $v$ is one value of $x$, then $x \equiv v \ (\mathrm{mod.}\ f)$ gives the complete solution of the given congruence.

\clearpage
%% ---- begin sections/second_section_30_37.tex (inlined; the line after its last line continues the line that input it)
\Article{30}

When the modulus is composite, the following method is sometimes preferable.

Let the modulus be $=mn$ and the given congruence $ax\equiv b$. First solve this congruence modulo $m$, and suppose that it is satisfied when $x\equiv v \ (\mathrm{mod.}\ \frac{m}{\delta})$, where $\delta$ denotes the greatest common divisor of $m,a$. Every value of $x$ satisfying the congruence $ax\equiv b$ modulo $mn$ clearly also satisfies it modulo $m$, and so has the form $v+\frac{m}{\delta}x^{\prime}$, where $x^{\prime}$ is an indeterminate number. Conversely, however, not every number of the form $v+\frac{m}{\delta}x^{\prime}$ satisfies the congruence modulo $mn$. To determine $x^{\prime}$ so that $v+\frac{m}{\delta}x^{\prime}$ is a root of the congruence $ax\equiv b \ (\mathrm{mod.}\ mn)$, we can solve the congruence $\frac{am}{\delta}x^{\prime}+av\equiv b\ (\mathrm{mod.}\ mn)$, which is equivalent to $\frac{a}{\delta}x^{\prime}\equiv\frac{b-av}{m}\ (\mathrm{mod.}\ n)$. Thus the solution of any congruence of the first degree modulo $mn$ can be reduced to the solution of two congruences modulo $m$ and $n$. If $n$ is itself a product of two factors, the solution of the congruence modulo $n$ similarly depends on solving two congruences whose moduli are those factors. In general, solving a congruence with any composite modulus depends on solving other congruences whose moduli are factors of that number. These factors can always be chosen to be primes, if that seems convenient.

\emph{Example.} Consider the congruence $19x\equiv 1 \ (\mathrm{mod.}\ 140)$. First solve it modulo $2$, giving $x\equiv 1\ (\mathrm{mod.}\ 2)$. Put $x=1+2x^{\prime}$; then $38x^{\prime}\equiv -18\ (\mathrm{mod.}\ 140)$, which is equivalent to $19x^{\prime}\equiv -9\ (\mathrm{mod.}\ 70)$. If this is
\SourceLeaf{28}
again solved modulo $2$, we get $x^{\prime}\equiv 1\ (\mathrm{mod.}\ 2)$. Setting $x^{\prime}=1+2x^{\prime\prime}$ gives $38x^{\prime\prime}\equiv -28\ (\mathrm{mod.}\ 70)$, or $19x^{\prime\prime}\equiv -14\ (\mathrm{mod.}\ 35)$. Solving this modulo $5$ gives $x^{\prime\prime}\equiv 4\ (\mathrm{mod.}\ 5)$, and substituting $x^{\prime\prime}=4+5x^{\prime\prime\prime}$ gives $95x^{\prime\prime\prime}\equiv -90\ (\mathrm{mod.}\ 35)$, or $19x^{\prime\prime\prime}\equiv -18\ (\mathrm{mod.}\ 7)$. Finally, this gives $x^{\prime\prime\prime}\equiv 2\ (\mathrm{mod.}\ 7)$, and on setting $x^{\prime\prime\prime}=2+7x^{\prime\prime\prime\prime}$ we obtain $x=59+140x^{\prime\prime\prime\prime}$. So $x\equiv 59\ (\mathrm{mod.}\ 140)$ is the complete solution of the given congruence.

\Article{31}

Just as the root of the equation $ax=b$ is expressed by $\frac{b}{a}$, we will denote any root of the congruence $ax\equiv b$ by $\frac{b}{a}$, adding the modulus to distinguish the congruence. For example, $\frac{19}{17}\ (\mathrm{mod.}\ 12)$ denotes any number that is $\equiv 11\ (\mathrm{mod.}\ 12)$\begingroup\renewcommand{\thefootnote}{*)}\footnote{which, by analogy, can be denoted by $\frac{11}{1}\ (\mathrm{mod.}\ 12)$.}\endgroup. In general, what precedes shows that $\frac{a}{b}\ (\mathrm{mod.}\ c)$ represents nothing real (or, if one prefers, something imaginary) if $a,c$ have a common divisor that does not divide $b$. Except in this case, the expression $\frac{b}{a}\ (\mathrm{mod.}\ c)$ always has real values, and indeed infinitely many. These are all congruent modulo $c$ when $a$ is coprime to $c$, or modulo $\frac{c}{\delta}$ when $\delta$ is the greatest common divisor of $c,a$.

The calculation rules for these expressions are much like those for ordinary fractions. Here are a few properties that follow easily from what precedes.

\hangindent=1.7em\hangafter=1
1.\quad If, modulo $c$, $a\equiv\alpha$, $b\equiv\beta$, then the expressions $\frac{a}{b}\ (\mathrm{mod.}\ c)$ and $\frac{\alpha}{\beta}\ (\mathrm{mod.}\ c)$ are equivalent.

\hangindent=1.7em\hangafter=1
2.\quad $\frac{a\delta}{b\delta}\ (\mathrm{mod.}\ c\delta)$ and $\frac{a}{b}\ (\mathrm{mod.}\ c)$ are equivalent.

\hangindent=1.7em\hangafter=1
3.\quad $\frac{ak}{bk}\ (\mathrm{mod.}\ c)$ and $\frac{a}{b}\ (\mathrm{mod.}\ c)$ are equivalent when $k$ is coprime to $c$.

Many other similar propositions could be given. But they present no difficulty and are not especially needed for what follows, so we move on.

\Needspace{6\baselineskip}
\begin{center}\small\emph{Finding a number congruent to given residues modulo given numbers.}\end{center}

\Article{32}

The problem of \emph{finding all numbers that give specified residues modulo any number of given moduli} will be very useful later, and is easily solved using what precedes. First let there be two moduli $A,B$, for which the number
\SourceLeaf{29}
we seek, $z$, is to be congruent to $a,b$, respectively. All values of $z$ therefore have the form $Ax+a$, where $x$ is indeterminate but must satisfy $Ax+a\equiv b\ (\mathrm{mod.}\ B)$. If the greatest common divisor of $A,B$ is $\delta$, the complete solution of this congruence has the form $x\equiv v\ (\mathrm{mod.}\ \frac{B}{\delta})$, or equivalently $x=v+\frac{kB}{\delta}$, where $k$ is an arbitrary integer. The formula $Av+a+\frac{kAB}{\delta}$ therefore includes all values of $z$, that is, $z\equiv Av+a\ (\mathrm{mod.}\ \frac{AB}{\delta})$ is the complete solution of the problem. If the moduli $A,B$ are joined by a third, $C$, for which the desired number $z$ is to be $\equiv c$, we clearly proceed in the same way, since the first two conditions have already been combined into one. Specifically, if the greatest common divisor of $\frac{AB}{\delta}.$ and $C$ is $=\varepsilon$, and the congruence $\frac{AB}{\delta}x+Av+a\equiv c\ (\mathrm{mod.}\ C)$ has solution $x\equiv w\ (\mathrm{mod.}\ \frac{C}{\varepsilon})$, then the congruence $z\equiv\frac{ABw}{\delta}+Av+a\ (\mathrm{mod.}\ \frac{ABC}{\delta\varepsilon})$ solves the problem completely. We proceed similarly however many moduli are given. Notice that $\frac{AB}{\delta}$, $\frac{ABC}{\delta\varepsilon}$ are the least common multiples of $A,B$ and $A,B,C$, respectively. So, for any number of moduli $A,B,C$ etc., if their least common multiple is $M$, the complete solution has the form $z\equiv r\ (\mathrm{mod.}\ M)$. If any of the auxiliary congruences is unsolvable, we must conclude that the problem is impossible. Clearly this cannot happen when all the numbers $A,B,C$ etc. are pairwise coprime.

\emph{Example.} Let $A,B,C$ and $a,b,c$ be $504,35,16$ and $17,-4,33$. The two conditions that $z$ be $\equiv 17\ (\mathrm{mod.}\ 504)$ and $\equiv -4\ (\mathrm{mod.}\ 35)$ are equivalent to the single condition that it be $\equiv 521\ \mathrm{mod.}\ 2520)$. Combining this with $z\equiv 33\ (\mathrm{mod.}\ 16)$ gives $z\equiv 3041\ (\mathrm{mod.}\ 5040)$.

\Article{33}

When the numbers $A,B,C$ etc. are pairwise coprime, their product is known to be their least common multiple. In that case, all the congruences $z\equiv a\ (\mathrm{mod.}\ A)$, $z\equiv b\ (\mathrm{mod.}\ B)$ etc. are clearly equivalent to the single congruence $z\equiv r\ (\mathrm{mod.}\ R)$, where $R$ is the product of $A,B,C$ etc. Conversely, the single condition $z\equiv r\ (\mathrm{mod.}\ R)$ can therefore be split into several. If $R$ is factored in any way into pairwise coprime factors $A,B,C$ etc., the conditions $z\equiv r\ (\mathrm{mod.}\ A)$, $z\equiv r\ (\mathrm{mod.}\ B)$, $z\equiv r\ (\mathrm{mod.}\ C)$ etc. meet the requirement in full. This observation gives us a way
\SourceLeaf{30}
not only to detect immediately any impossibility in the given conditions, but also to make the calculation more convenient and orderly.

\Article{34}

As above, let the given conditions be $z\equiv a\ (\mathrm{mod.}\ A)$, $z\equiv b\ (\mathrm{mod.}\ B)$, $z\equiv c\ (\mathrm{mod.}\ C)$. Factor each modulus into pairwise coprime factors: $A$ into $A^{\prime}A^{\prime\prime}A^{\prime\prime\prime}$ etc., $B$ into $B^{\prime}B^{\prime\prime}B^{\prime\prime\prime}$ etc., and so on. Choose these so that the numbers $A^{\prime},A^{\prime\prime}$ etc., $B^{\prime},B^{\prime\prime}$ etc. are primes or powers of primes. If one of the numbers $A,B,C$ etc. is already a prime or a power of a prime, it needs no factorization. What precedes shows that we can replace the given conditions by $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$, $z\equiv a\ (\mathrm{mod.}\ A^{\prime\prime})$, $z\equiv a\ (\mathrm{mod.}\ A^{\prime\prime\prime})$ etc., $z\equiv b\ (\mathrm{mod.}\ B^{\prime})$, $z\equiv b\ (\mathrm{mod.}\ B^{\prime\prime})$ etc. Now, unless all the numbers $A,B,C$ etc. are pairwise coprime, for example if $A$ is not coprime to $B$, the prime divisors of $A,B$ clearly cannot all be different. Among the factors $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ etc., at least one must have an equal, a multiple or a divisor among $B^{\prime},B^{\prime\prime},B^{\prime\prime\prime}$ etc. \emph{First}, if $A^{\prime}=B^{\prime}$, the conditions $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$, $z\equiv b\ (\mathrm{mod.}\ B^{\prime})$ must be identical, that is, $a\equiv b\ (\mathrm{mod.}\ A^{\prime}\ \text{or}\ B^{\prime})$, so either can be discarded. If $a\equiv b\ (\mathrm{mod.}\ A^{\prime})$ does not hold, the problem is impossible. \emph{Second}, if $B^{\prime}$ is a multiple of $A^{\prime}$, the condition $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$ must be included in $z\equiv b\ (\mathrm{mod.}\ B^{\prime})$. In other words, the condition $z\equiv b\ (\mathrm{mod.}\ A^{\prime})$, which follows from the latter, must be identical to the former. So the condition $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$ can be discarded unless it conflicts with the other condition, in which case the problem is impossible. After all redundant conditions have been discarded in this way, all the remaining moduli among $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ etc., $B^{\prime},B^{\prime\prime},B^{\prime\prime\prime}$ etc. are clearly pairwise coprime. We can then be sure that the problem is possible and proceed by the rules already given.

\Article{35}

\emph{Example.} If, as above, we require $z\equiv 17\ (\mathrm{mod.}\ 504)$, $\equiv -4\ (\mathrm{mod.}\ 35)$ and $\equiv 33\ (\mathrm{mod.}\ 16)$, these conditions can be split into $z\equiv 17\ (\mathrm{mod.}\ 8)$, $\equiv 17\ (\mathrm{mod.}\ 9)$, $\equiv 17\ (\mathrm{mod.}\ 7)$, $\equiv -4\ (\mathrm{mod.}\ 5)$, $\equiv -4\ (\mathrm{mod.}\ 7)$, $\equiv 33\ (\mathrm{mod.}\ 16)$. We can discard $z\equiv 17\ (\mathrm{mod.}\ 8)$, $z\equiv 17\ (\mathrm{mod.}\ 7)$, since the former is included in $z\equiv 33\ (\mathrm{mod.}\ 16)$, and the latter is identical to $z\equiv -4\ (\mathrm{mod.}\ 7)$. This leaves

\SourceLeaf{31}\[
z\equiv\left\{\begin{array}{rl}
17 & (\mathrm{mod.}\ 9)\\
-4 & (\mathrm{mod.}\ 5)\\
-4 & (\mathrm{mod.}\ 7)\\
33 & (\mathrm{mod.}\ 16)
\end{array}\right.
\quad\text{so}\quad z\equiv 3041\ (\mathrm{mod.}\ 5040).
\]

It is usually more convenient to recombine separately those remaining conditions that came from the same original condition, since this is easily done. For \emph{example}, if some of the conditions $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$, $z\equiv a\ (\mathrm{mod.}\ A^{\prime\prime})$ etc. have been discarded, the condition reconstructed from the rest is $z\equiv a$ modulo the product of all the remaining moduli among $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ etc. Thus, in our example, the conditions $z\equiv -4\ (\mathrm{mod.}\ 5)$, $z\equiv -4\ (\mathrm{mod.}\ 7)$ immediately give back the condition $z\equiv -4\ (\mathrm{mod.}\ 35)$ from which they came. This also shows that, as far as shortening the calculation is concerned, it does matter which redundant conditions we discard. But explaining this and other practical devices, which are learned much more easily through use than through rules, is not our purpose here.

\Article{36}

When all the moduli $A,B,C,D$ etc. are pairwise coprime, the following method is often preferable. Find a number $\alpha$ that is congruent to unity modulo $A$ and to zero modulo the product of the other moduli. Equivalently, let $\alpha$ be any value (usually the \emph{least}) of the expression $\frac{1}{BCD\ \mathrm{etc.}}\ (\mathrm{mod.}\ A)$, multiplied by $BCD$ etc. (see Article 32). Similarly, let $\beta\equiv 1\ (\mathrm{mod.}\ B)$ and $\equiv 0\ (\mathrm{mod.}\ ACD\ \mathrm{etc.})$, $\gamma\equiv 1\ (\mathrm{mod.}\ C)$ and $\equiv 0\ (\mathrm{mod.}\ ABD\ \mathrm{etc.})$, etc. Then, if we seek a number $z$ congruent modulo $A,B,C,D$ etc. to $a,b,c,d$ etc., respectively, we can put

\[
z\equiv\alpha a+\beta b+\gamma c+\delta d\ \mathrm{etc.}\ (\mathrm{mod.}\ ABCD\ \mathrm{etc.}).
\]

For clearly $\alpha a\equiv a\ (\mathrm{mod.}\ A.)$, whereas the remaining terms $\beta b,\gamma c$ etc. are all $\equiv 0\ (\mathrm{mod.}\ A)$, so $z\equiv a\ (\mathrm{mod.}\ A)$. The proof is similar for the other moduli. This solution is preferable to the earlier one when several such problems must be solved with the same moduli $A,B,C$ etc., since the numbers $\alpha,\beta,\gamma$ etc. then have constant values. This occurs in the chronological problem of finding which year in the Julian Period has a given indiction, golden number and solar cycle. Here $A=15$, $B=19$, $C=28$. Since
\SourceLeaf{32}
the value of the expression $\frac{1}{19.28}\ (\mathrm{mod.}\ 15)$, or $\frac{1}{532}\ (\mathrm{mod.}\ 15)$, is $13$, we have $\alpha=6916$. Similarly, for $\beta$ we find $4200$, and for $\gamma$, $4845$. The desired number is therefore the least residue of $6916a+4200b+4845c$, where $a$ denotes the indiction, $b$ the golden number and $c$ the solar cycle.

\Needspace{6\baselineskip}
\begin{center}\emph{Linear congruences with several unknowns.}\end{center}

\Article{37}

This is enough about congruences of the first degree with one unknown. We still have to consider congruences involving several unknowns. A fully rigorous treatment of every detail would require a lengthy account, and our purpose here is to give only what seems most worth attention, rather than to exhaust the subject. So we restrict the investigation to a few observations, leaving a fuller treatment for another occasion.

1) As with equations, we see that here too there must be as many congruences as unknowns to be determined.

2) So let the given congruences be

\[
\begin{array}{l@{\qquad}c@{\qquad}r}
ax+by+cz\ldots\equiv f\ (\mathrm{mod.}\ m)&\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp&(A)\\
a^{\prime}x+b^{\prime}y+c^{\prime}z\ldots\equiv f^{\prime}&\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp&(A^{\prime})\\
a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z\ldots\equiv f^{\prime\prime}&\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp&(A^{\prime\prime})\\
\mathrm{etc.}&&
\end{array}
\]

as many in number as the unknowns $x,y,z$ etc.

Now determine numbers $\xi,\xi^{\prime},\xi^{\prime\prime}$ etc. such that

\[\begin{array}{l}
b\xi+b^{\prime}\xi^{\prime}+b^{\prime\prime}\xi^{\prime\prime}+\mathrm{etc.}=0\\
c\xi+c^{\prime}\xi^{\prime}+c^{\prime\prime}\xi^{\prime\prime}+\mathrm{etc.}=0\\
\qquad\mathrm{etc.}
\end{array}\]

and so that they are all integers with no common factor. The theory of linear equations shows that this is possible. Similarly, determine $v,v^{\prime},v^{\prime\prime}$ etc., $\zeta,\zeta^{\prime},\zeta^{\prime\prime}$ etc., and so on, such that

\[
\begin{array}{l}av+a^{\prime}v^{\prime}+a^{\prime\prime}v^{\prime\prime}+\mathrm{etc.}=0\\cv+c^{\prime}v^{\prime}+c^{\prime\prime}v^{\prime\prime}+\mathrm{etc.}=0\\\qquad\mathrm{etc.}\end{array}
\]

\SourceLeaf{33}\[\begin{array}{l}
a\zeta+a^{\prime}\zeta^{\prime}+a^{\prime\prime}\zeta^{\prime\prime}+\mathrm{etc.}=0\\
b\zeta+b^{\prime}\zeta^{\prime}+b^{\prime\prime}\zeta^{\prime\prime}+\mathrm{etc.}=0\\
\qquad\mathrm{etc.}\quad\mathrm{etc.}
\end{array}\]

3) Clearly, if the congruences $A,A^{\prime},A^{\prime\prime}$ etc. are multiplied by $\xi,\xi^{\prime},\xi^{\prime\prime}$ etc., then by $v,v^{\prime},v^{\prime\prime},$ etc., and so on, and the results are added, we obtain the congruences

\[
\begin{array}{l}(a\xi+a^{\prime}\xi^{\prime}+a^{\prime\prime}\xi^{\prime\prime}+\mathrm{etc.})x\equiv f\xi+f^{\prime}\xi^{\prime}+f^{\prime\prime}\xi^{\prime\prime}+\mathrm{etc.}\\(bv+b^{\prime}v^{\prime}+b^{\prime\prime}v^{\prime\prime}+\mathrm{etc.})y\equiv fv+f^{\prime}v^{\prime}+f^{\prime\prime}v^{\prime\prime}+\mathrm{etc.}\\(c\zeta+c^{\prime}\zeta^{\prime}+c^{\prime\prime}\zeta^{\prime\prime}+\mathrm{etc.})z\equiv f\zeta+f^{\prime}\zeta^{\prime}+f^{\prime\prime}\zeta^{\prime\prime}+\mathrm{etc.}\\\qquad\mathrm{etc.}\end{array}
\]

which we write for brevity as

\[
\Sigma(a\xi)x\equiv\Sigma(f\xi),\quad\Sigma(bv)y\equiv\Sigma(fv),\quad\Sigma(c\zeta)z\equiv\Sigma(f\zeta)\ \mathrm{etc.}
\]

4) We must now distinguish several cases.

\emph{First}, when all the coefficients of the unknowns, $\Sigma(a\xi),\Sigma(av)$ etc., are coprime to the modulus $m$, these congruences can be solved by the rules already given, and the complete solution of the problem is expressed by congruences of the form $x\equiv p\ (\mathrm{mod.}\ m)$, $y\equiv q\ (\mathrm{mod.}\ m)$ etc.\begingroup\renewcommand{\thefootnote}{*)}\footnote{This conclusion needs a proof, which we omit here. Strictly speaking, our analysis shows only that the given congruences cannot be solved by other values of the unknowns $x,y$ etc.; it does not show that these values satisfy them. There might be no solution at all. A similar error in reasoning is often made in accounts of linear equations.}\endgroup For \emph{example}, consider the congruences

\[x+3y+z\equiv1,\quad4x+y+5z\equiv7,\quad2x+2y+z\equiv3\ (\mathrm{mod.}\ 8)\]

We find $\xi=9$, $\xi^{\prime}=1$, $\xi^{\prime\prime}=-14$, giving $-15x\equiv-26$, so $x\equiv6\ (\mathrm{mod.}\ 8)$. Similarly, we find $15y\equiv-4$, $15z\equiv1$, and therefore $y\equiv4$, $z\equiv7\ (\mathrm{mod.}\ 8)$.

5) \emph{Second}, suppose not all the coefficients $\Sigma(a\xi),\Sigma(bv)$ etc. are coprime to the modulus. Let $\alpha,\beta,\gamma$ etc. be the greatest common divisors of $m$ with $\Sigma(a\xi),\Sigma(bv),\Sigma(c\zeta)$ etc., respectively. The problem is clearly impossible unless these divide $\Sigma(f\xi),\Sigma(fv),\Sigma(f\zeta)$ etc., respectively. If these conditions hold, the congruences in (3) are completely solved by $x\equiv p\ (\mathrm{mod.}\ \frac{m}{\alpha})$, $y\equiv q\ (\mathrm{mod.}\ \frac{m}{\beta})$, $z\equiv r\ (\mathrm{mod.}\ \frac{m}{\gamma})$ etc. Or, if one prefers, there are $\alpha$ distinct values of $x$ (that is, incongruent modulo $m$, namely $p,p+\frac{m}{\alpha}\ldots p+\frac{(\alpha-1)m}{\alpha}$),
\SourceLeaf{34}
$\beta$ distinct values of $y$ etc. satisfying those congruences. Clearly every solution of the given congruences, if there are any at all, will be found among these. But we cannot reverse this conclusion. In general, not every combination of all $\alpha$ values of $x$ with all values of $y$ and all values of $z$ etc. satisfies the problem. Only some combinations do, and their connection can be expressed by one or more congruences serving as conditions. A complete solution of this problem is not needed for what follows, so we will not pursue it further here, but will be content to give some idea of it through an example.

Let the given congruences be

\[3x+5y+z\equiv4,\quad2x+3y+2z\equiv7,\quad5x+y+3z\equiv6\ (\mathrm{mod.}\ 12)\]

Here $\xi,\xi^{\prime},\xi^{\prime\prime}$, $v,v^{\prime},v^{\prime\prime}$, $\zeta,\zeta^{\prime},\zeta^{\prime\prime}$ are respectively $=1,-2,1$, $1,1,-1$, $-13,22,-1$, giving $4x\equiv-4$, $7y\equiv5$, $28z\equiv96$. These give four values of $x$, namely $\equiv2,5,8.\ 11$, one value of $y$, namely $\equiv11$, and four values of $z$, namely $\equiv0,3,6,9\ (\mathrm{mod.}\ 12)$. To find which combinations of values of $x$ and $z$ are allowed, we substitute for $x,y,z$ in the given congruences, respectively, $2+3t$, $11$, $3u$. They become

\[57+9t+3u\equiv0,\quad30+6t+6u\equiv0,\quad15+15t+9u\equiv0\ (\mathrm{mod.}\ 12)\]

which are easily seen to be equivalent to

\[19+3t+u\equiv0,\quad10+2t+2u\equiv0,\quad5+5t+3u\equiv0\ (\mathrm{mod.}\ 4)\]

The first clearly requires $u\equiv t+1\ (\mathrm{mod.}\ 4)$. Substituting this value in the other congruences shows that they too are satisfied. So the values of $x$, namely $2,5,8,11$ (obtained by setting $t\equiv0.\ 1,2,3$), must be combined with the values of $z$, namely $z\equiv3,6,9,0$, respectively. Thus there are four solutions in all:

\[\begin{array}{r@{\;}r@{,\quad}r@{,\quad}r@{,\quad}r@{\ }l}
x\equiv&2&5&8&11&(\mathrm{mod.}\ 12)\\
y\equiv&11&11&11&11&\\
z\equiv&3&6&9&0&
\end{array}\]

\begin{center}$\ast\quad\underset{\ast}{\phantom{\ast}}\quad\ast$\end{center}

\clearpage
%% ---- begin sections/second_section_38_44.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{35}
These investigations have achieved the aim of this section. We add a few more propositions based on similar principles, which we will often need later.

\Needspace{6\baselineskip}
\begin{center}\emph{Various theorems.}\end{center}

\Article{38}
\textsc{Problem.} \emph{Find how many positive numbers are smaller than a given positive number $A$ and coprime to it.}

For brevity, let the symbol $\phi$, placed before a given number, denote the number of positive numbers coprime to it and smaller than it. We therefore seek $\phi A$.

I. When $A$ is prime, clearly all numbers from $1$ to $A-1$ are coprime to $A$. So in this case
\[\phi A=A-1\]

II. When $A$ is a power of a prime, say $=p^m$, none of the numbers divisible by $p$ are coprime to $A$, whereas all the others are. So, from the $p^m-1$ numbers, we must discard $p,2p,3p....(p^{m-1}-1)p$. This leaves $p^m-1-(p^{m-1}-1)$, or $p^{m-1}(p-1)$. Thus
\[\phi p^m=p^{m-1}(p-1)\]

III. The remaining cases are easily reduced to these by the following proposition: \emph{If $A$ is resolved into pairwise coprime factors $M,N,P$ etc., then}
\[\phi A=\phi M.\,\phi N.\,\phi P\ \textit{etc.}\]
The proof is as follows. Let the numbers coprime to $M$ and smaller than $M$ be $m,m^{\prime}.m^{\prime\prime}$ etc., so their number is $=\phi M$. Similarly, let the numbers coprime to $N,P$ etc., respectively, and smaller than them be $n,n^{\prime},n^{\prime\prime}$ etc., $p,p^{\prime},p^{\prime\prime}$ etc., whose numbers are $\phi N,\phi P$ etc. Every number coprime to the product $A$ is also coprime to each of its factors $M,N,P$ etc., and conversely (Article 19). Also, every number congruent to one of $m,m^{\prime},m^{\prime\prime}$ etc. modulo $M$ is coprime to $M$, and conversely; the same holds for $N,P$ etc. So the question becomes: how many numbers below $A$ are congruent, modulo $M$, to one of $m,m^{\prime},m^{\prime\prime}$ etc., modulo $N$, to one of $n,n^{\prime},n^{\prime\prime}$
\SourceLeaf{36}
etc., and so on? By Article 32, all numbers giving specified residues modulo each of $M,N,P$ etc. are congruent modulo their product $A$. So below $A$ there is just one number congruent to given residues modulo each of $M,N,P$ etc. The number we seek is therefore the number of combinations of each of $m,m^{\prime},m^{\prime\prime}$ with each of $n,n^{\prime},n^{\prime\prime}$ and each of $p,p^{\prime},p^{\prime\prime}$ etc. The theory of combinations shows that this number is $=\phi M.\,\phi N.\,\phi P$ etc. \mbox{\emph{Q. E. D.}}

IV. It is now easy to see how to apply this to the case in question. Resolve $A$ into its prime factors, or write it in the form $a^\alpha b^\beta c^\gamma$ etc., where $a,b,c$ etc. are distinct primes. Then
\[
\begin{aligned}
\phi A&=\phi a^\alpha.\,\phi b^\beta.\,\phi c^\gamma\ \mathrm{etc.}\\
&=a^{\alpha-1}(a-1)\,b^{\beta-1}(b-1)\,c^{\gamma-1}(c-1)\ \mathrm{etc.}
\end{aligned}
\]
or, more neatly,
\[\phi A=A\,\frac{a-1}{a}.\,\frac{b-1}{b}.\,\frac{c-1}{c}\ \mathrm{etc.}\]

\emph{Example.} Let $A=60=2^2.\,3.\,5$, so that $\phi A=\frac{1}{2}.\,\frac{2}{3}.\,\frac{4}{5}.\,60=16$. The numbers coprime to $60$ are $1,7,11,13,17,19,23,29,31,37,41,43,47,49,53.\,59.$

The first solution of this problem appears in the distinguished Euler's paper \emph{theoremata arithmetica nova methodo demonstrata}, Comm. nov. Ac. Petrop. VIII, p. 74. The proof was later repeated in another paper, \emph{Speculationes circa quasdam insignes proprietates numerorum}, Acta Petrop. VIII, p. 17.

\Article{39}
If we define the symbol $\phi$ so that $\phi A$ gives the number of numbers coprime to $A$ and \emph{not greater than} $A$, then clearly $\phi1$ is no longer $=0$, but $=1$. All other cases remain unchanged. Adopting this definition, we have the following theorem.

\emph{If $a,a^{\prime},a^{\prime\prime}$ etc. are all the divisors of $A$, including unity and $A$ itself, then}
\[\phi a+\phi a^{\prime}+\phi a^{\prime\prime}+\textit{etc.}=A\]

\emph{Example.} Let $A=30$; then $\phi1+\phi2+\phi3+\phi5+\phi6+\phi10+\phi15+\phi30=1+1+2+4+2+4+8+8=30$.

\emph{Proof.} Multiply all the numbers coprime to $a$ and not greater than $a$ by $\frac{A}{a}$, and likewise all those coprime to $a^{\prime}$ by $\frac{A}{a^{\prime}}$, and so on. This gives $\phi a+\phi a^{\prime}
+\phi a^{\prime\prime}+$ etc. numbers, none greater than $A$. Now
\SourceLeaf{37}

1) these numbers are all distinct. Those generated from the \emph{same} divisor of $A$ are clearly distinct. If equal numbers were generated from different divisors $M,N$ and numbers $\mu,\nu$ coprime to them, respectively, that is, if $\frac{A}{M}\mu=\frac{A}{N}\nu$, then $\mu N=\nu M$. We may assume $M>N$. Since $M$ is coprime to $\mu$ and divides $\mu N$, it also divides $N$: the greater divides the smaller. \emph{Q. E. A.}

2) These numbers include every one of $1,2,3....A$. Let any number not exceeding $A$ be $t$, and let the greatest common divisor of $A,t$ be $\delta$. Then $\frac{A}{\delta}$ is a divisor of $A$ coprime to $\frac{t}{\delta}$. Clearly the number $t$ is among those generated from the divisor $\frac{A}{\delta}$.

3) So the number of these numbers is $A$, and therefore
\[\phi a+\phi a^{\prime}+\phi a^{\prime\prime}+\mathrm{etc.}=A.\quad\emph{Q. E. D.}\]

\Article{40}
\emph{If the greatest common divisor of $A,B,C,D$ etc. is $=\mu$, numbers $a,b,c,d$ etc. can be found such that}
\[aA+bB+cC+\textit{etc.}=\mu\]

\emph{Proof.} First consider just two numbers $A,B$, with greatest common divisor $=\lambda$. The congruence $Ax\equiv\lambda\ (\mathrm{mod.}\ B)$ is then solvable (Article 30). Let a root be $\equiv\alpha$, and put $\frac{\lambda-A\alpha}{B}=\beta$. Then $\alpha A+\beta B=\lambda$, as required.

On adding a third number $C$, let the greatest common divisor of the numbers $\lambda,C$ be $=\lambda^{\prime}$. This is also the greatest common divisor of $A,B,C$\HistoricalNote{*)}{For $\lambda^{\prime}$ clearly divides all of $A,B,C$. If it were not the \emph{greatest} common divisor, that divisor would be greater than $\lambda^{\prime}$. But, since this greatest common divisor divides $A,B,C$, it also divides $k\alpha A+k\beta B+\gamma C$, that is, $\lambda^{\prime}$: the greater divides the smaller. \emph{Q. E. A.} --- This follows even more easily from Article 18.}. Find numbers $k,\gamma$ such that $k\lambda+\gamma C=\lambda^{\prime}$; then $k\alpha A+k\beta B+\gamma C=\lambda^{\prime}$.

On adding a fourth number $D$, let the greatest common divisor of $\lambda^{\prime},D$, which is easily seen to be also the greatest common divisor of $A,B,C,D$, be $=\lambda^{\prime\prime}$, and put $k^{\prime}\lambda^{\prime}+\delta D=\lambda^{\prime\prime}$. Then $kk^{\prime}\alpha A+kk^{\prime}\beta B+k^{\prime}\gamma C+\delta D=\lambda^{\prime\prime}$.

\SourceLeaf{38}
We can proceed in the same way however many other numbers are added.

So, if the numbers $A,B,C,D$ etc. have no common divisor, we can clearly obtain
\[aA+bB+cC+\mathrm{etc.}=1\]

\Article{41}
\emph{If $p$ is prime and there are $p$ objects, any number of which may be equal, provided they are not all equal, then the number of permutations of these objects is divisible by $p$.}

\emph{Example.} The five objects $A,A,A,B,B$ can be arranged in ten different ways.

This theorem is easily proved from the familiar theory of permutations. Suppose there are $a$ equal objects $=A$, then $b$ equal objects $=B$, then $c$ equal objects $=C$, and so on, where any of the numbers $a,b,c$ etc. may also be unity, so that
\[a+b+c+\mathrm{etc.}=p\]
The number of permutations is
\[=\frac{1.2.3......p}{1.2.3...a.1.2..b.1.2..c\ \mathrm{etc.}}\]
The numerator of this fraction is clearly divisible by the denominator, since the number of permutations must be an integer. The numerator is divisible by $p$, whereas the denominator, being composed of factors smaller than $p$, is not divisible by $p$ (Article 15). So the number of permutations is divisible by $p$ (Article 19).

We hope, though, that some readers will also enjoy the following proof.

Call two permutations \emph{similar} when the order of their objects differs only in this way: the object occupying the first position in one occupies another position in the other, while the remaining objects follow in the same order, and the object that was first follows the one that was last\HistoricalNote{*)}{If we imagine similar permutations written around a circle, with the last object next to the first, they do not differ at all, since no position can be called first or last.}. Thus, in our example, the permutations $ABAAB$ and $ABABA$ are similar, since the objects in the first, second, etc. positions of the former occur in the third, fourth, etc. positions of the latter, in the same order.

\SourceLeaf{39}

Each permutation contains $p$ objects, so we can obtain $p-1$ similar permutations by moving the object that was first to the second, third, etc. positions. If no two of these can be identical, then the total number of permutations is clearly divisible by $p$, since it is $p$ times the number of mutually dissimilar permutations. So suppose that two permutations

\[PQ\ldots TV\ldots YZ;\qquad V\ldots YZPQ\ldots T\]

\noindent obtained from each other by shifting the terms are identical, that is, $P=V$ etc. Let the term $P$, which is first in the former, occupy position $n+1$ in the latter. Then, in the latter sequence, the term in position $n+1$ equals the first, that in position $n+2$ equals the second, and so on. Thus the term in position $2n+1$ again equals the first, and the same holds for $3n+1$ etc. In general, the term in position $kn+m$ equals that in position $m$. Here, if $kn+m$ exceeds $p$, either the sequence $V\ldots YZPQ\ldots T$ is to be repeated from the beginning, or we subtract from $kn+m$ the nearest smaller multiple of $p$. If we now choose $k$ so that $kn\equiv1\ (\mathrm{mod.}p)$, which is possible because $p$ is prime, it follows in general that the term in position $m$ equals that in position $m+1$. Thus every term equals the next, \emph{that is}, all terms are equal, contrary to the hypothesis.

\Article{42}

\emph{If the coefficients $A,B,C\ldots.N$, $a,b,c\ldots.n$ of two functions of the form}

\[
\begin{array}{l@{\qquad}c}
x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}+N
\quad\mathinner{\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp}&(P)\\
x^\mu+ax^{\mu-1}+bx^{\mu-2}+cx^{\mu-3}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}+n
\quad\mathinner{\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp}&(Q)
\end{array}
\]

\noindent\emph{are all rational, but not all integers, and the product of $(P)$ and $(Q)$ is}

\[=x^{m+\mu}+\mathfrak{A}x^{m+\mu-1}+\mathfrak{B}x^{m+\mu-2}+\emph{etc.}+\mathfrak{Z}\]

\noindent\emph{then its coefficients $\mathfrak{A},\mathfrak{B}\ldots.\mathfrak{Z}$ cannot all be integers.}

\emph{Proof.} Express all fractions among the coefficients $A,B$ etc., $a,b$ etc. in lowest terms, and choose any prime $p$ dividing one or more of their denominators. We may assume that $p$ divides the denominator of a fractional coefficient in $(P)$. If $(Q)$ is divided by $p$, then $\frac{(Q)}{p}$ clearly also has at least one fractional coefficient whose denominator contains the factor $p$, namely the first coefficient $\frac{1}{p}$.

\SourceLeaf{40}

There is clearly a fractional term in $(P)$ whose denominator contains a \emph{higher} power of $p$ than the denominators of all preceding fractional terms, and a power \emph{no lower} than the denominators of all following terms. Let this term be $=Gx^g$, and let the number of factors of $p$ in the denominator of $G$ be $=t$. There is a similar term in $\frac{(Q)}{p}$; let it be $=\varGamma x^\gamma$, and let the number of factors of $p$ in the denominator of $\varGamma$ be $=\tau$. Clearly $t+\tau$ is at least $=2$. With these preparations, the term $x^{g+\gamma}$ in the product of $(P)$ and $(Q)$ has a fractional coefficient whose denominator contains $t+\tau-1$ factors of $p$. The proof is as follows.

In $(P)$, let the terms preceding $Gx^g$ be ${}^{\prime}Gx^{g+1}$, ${}^{\prime\prime}Gx^{g+2}$ etc., and those following it $G^{\prime}x^{g-1}$, $G^{\prime\prime}x^{g-2}$ etc. Similarly, in $\frac{(Q)}{p}$, let $\varGamma x^\gamma$ be preceded by ${}^{\prime}\varGamma x^{\gamma+1}$, ${}^{\prime\prime}\varGamma x^{\gamma+2}$ etc. and followed by $\varGamma^{\prime}x^{\gamma-1}$, $\varGamma^{\prime\prime}x^{\gamma-2}$ etc. Then, in the product of $(P)$, $\frac{(Q)}{p}$, the coefficient of $x^{g+\gamma}$ is

\[
\begin{aligned}
&=G\varGamma+{}^{\prime}G\varGamma^{\prime}+{}^{\prime\prime}G\varGamma^{\prime\prime}+\text{etc.}\\
&\phantom{=G\varGamma}\mathord{+}{}^{\prime}\varGamma G^{\prime}+{}^{\prime\prime}\varGamma G^{\prime\prime}+\text{etc.}
\end{aligned}
\]

The term $G\varGamma$ is a fraction whose denominator, in lowest terms, contains $t+\tau$ factors of $p$. If fractional, the other terms have fewer factors of $p$ in their denominators, since each is a product of two factors, one involving no more than $t$ and the other fewer than $\tau$ factors of $p$, or one no more than $\tau$ and the other fewer than $t$. Thus $G\varGamma$ has the form $\frac{e}{fp^{t+\tau}}$, and the sum of the remaining terms has the form $\frac{e^{\prime}}{f^{\prime}p^{t+\tau-\delta}}$, where $\delta$ is positive and $e,f,f^{\prime}$ are free of the factor $p$. Their total sum is therefore $=\frac{ef^{\prime}+e^{\prime}fp^\delta}{ff^{\prime}p^{t+\tau}}$. Its numerator is not divisible by $p$, so no reduction can leave fewer than $t+\tau$ such factors in the denominator. The coefficient of $x^{g+\gamma}$ in the product of $(P),(Q)$ is consequently

\[=\frac{ef^{\prime}+e^{\prime}fp^\delta}{ff^{\prime}p^{t+\tau-1}}.\]

\noindent\emph{that is, a fraction} whose denominator contains $t+\tau-1$ factors of $p$.\par
\noindent\mbox{\emph{Q. E. D.}}

\SourceLeaf{41}

\Article{43}

\emph{A congruence of degree $m$}

\[Ax^m+Bx^{m-1}+Cx^{m-2}+\emph{etc.}+Mx+N\equiv0\]

\noindent\emph{whose modulus is a prime $p$ not dividing $A$ cannot be solved in more than $m$ different ways, or have more than $m$ roots incongruent modulo $p$} (see Articles 25, 26).

If anyone denies this, suppose that there are congruences of various degrees $m,n$ etc. having more than $m,n$ etc. roots, and let the smallest such degree be $m$, so that all such congruences of lower degrees satisfy our theorem. Since it has already been proved for the first degree (Article 26), $m$ must be $=2$ or greater. The congruence

\[Ax^m+Bx^{m-1}+\text{etc.}+Mx+N\equiv0\]

\noindent therefore has at least $m+1$ roots, say $x\equiv\alpha,x\equiv\beta,x\equiv\gamma$ etc. We may suppose all the numbers $\alpha,\beta,\gamma$ etc. positive and smaller than $p$, with $\alpha$ the least. Substitute for $x$ the expression $y+\alpha$, so that the given congruence becomes

\[A^{\prime}y^m+B^{\prime}y^{m-1}+C^{\prime}y^{m-2}....+M^{\prime}y+N^{\prime}\equiv0\]

Clearly this is satisfied by setting $y\equiv0$, or $\equiv\beta-\alpha$, or $\equiv\gamma-\alpha$, etc. All these roots are distinct, and their number is $=m+1$. Since $y\equiv0$ is a root, $N^{\prime}$ must be divisible by $p$. So the expression

\[y(A^{\prime}y^{m-1}+B^{\prime}y^{m-2}+\text{etc.}+M^{\prime})\text{ is }\equiv0\ (\mathrm{mod.}p),\]

\noindent when $y$ is assigned one of the $m$ values $\beta-\alpha,\gamma-\alpha$ etc., all of which are $>0$ and $<p$. In each of these cases, therefore, we also have

\[A^{\prime}y^{m-1}+B^{\prime}y^{m-2}+\text{etc.}+M^{\prime}\text{ is }\equiv0\ \text{(Article 22)}\]

\noindent\emph{that is}, the congruence \qquad $A^{\prime}y^{m-1}+B^{\prime}y^{m-2}+\text{etc.}+M^{\prime}\equiv0$

\noindent of degree $m-1$ has $m$ roots and so contradicts our theorem. For $A^{\prime}$ is clearly $=A$ and therefore not divisible by $p$, as required. Yet we assumed that every congruence of degree lower than $m$ satisfies the theorem. \mbox{\emph{Q. E. A.}}

\SourceLeaf{42}

\Article{44}

Although we assumed here that the modulus $p$ does not divide the coefficient of the highest term, the theorem is not restricted to this case. If the first coefficient, or even some of the following ones, were divisible by $p$, these terms could be discarded, eventually lowering the degree of the congruence until its first coefficient was no longer divisible by $p$. This holds unless all the coefficients are divisible by $p$, in which case the congruence is an identity and the unknown is entirely unrestricted.

The distinguished La Grange was the first to state and prove this theorem (\emph{M\'em. de l'Ac. de Berlin, Ann\'ee} 1768, \emph{p.} 192). It also appears in the distinguished Le Gendre's paper \emph{Recherches d'Analyse ind\'etermin\'ee, Hist. de l'Acad. de Paris} 1785, \emph{p.} 466. The distinguished Euler proved in \emph{Nov. Comm. Ac. Petr.} XVIII, \emph{p.} 93 that the congruence $x^n-1\equiv0$ cannot have more than $n$ distinct roots. Although this is a special case, the method used by this great man is easily adapted to all congruences. He had previously dealt with an even more restricted case in \emph{Comm. nov. Ac. Petr.} V, \emph{p.} 6, but that method cannot be applied generally. In Section VIII below we will prove the theorem in yet another way. However different all these methods may appear at first, those familiar with the subject who compare them will easily see that they all rest on the same principle. Since we consider this theorem here only as a lemma, and a full treatment does not belong here, we will not discuss composite moduli separately.

\BookRule{0.28\linewidth}

\clearpage
\pdfbookmark[0]{Third section: Articles 45–93}{en-third_section_45_60}\hypertarget{en-third_section_45_60}{}\zlabel{en-third_section_45_60}
%% ---- begin sections/third_section_45_60.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{43}\begin{center}
{\Large SECTION THREE}\par\bigskip
{\small ON}\par\bigskip
{\Large RESIDUES OF POWERS.}
\end{center}

\begin{center}\rule{0.09\linewidth}{0.3pt}\end{center}

\begin{center}\small\emph{The residues of the terms of a geometric progression beginning with unity form a periodic sequence.}\end{center}

\Article{45}

\textsc{Theorem.} \emph{In every geometric progression $1,a,aa,a^3$ etc., besides the first term $1$, there is another term $a^t$ congruent to unity modulo a number $p$ coprime to $a$, with exponent $t<p$.}

\emph{Proof.} Since the modulus $p$ is coprime to $a$, and therefore to every power of $a$, no term of the progression is $\equiv0\ (\mathrm{mod.}p)$. Each is congruent to one of the numbers $1,2,3....p-1$. There are $p-1$ such numbers, so if more than $p-1$ terms of the progression are considered, they cannot all have distinct least residues. Thus at least two of the terms $1,a,aa,a^3....a^{p-1}$ are congruent. Let $a^m\equiv a^n$, with $m>n$. Dividing by $a^n$ gives $a^{m-n}\equiv1$ (Article 22), where $m-n<p$ and $>0$.\par
\noindent\mbox{\emph{Q. E. D.}}

\emph{Example.} In the progression $2,4,8$ etc., the first term congruent to unity modulo $13$ is $2^{12}=4096$. But modulo $23$, the same progression gives $2^{11}=2048\equiv1$. Similarly, the sixth power of $5$, namely $15625$, is congruent to unity modulo $7$, and the fifth power, $3125$, modulo $11$. So in some cases a power with exponent less than $p-1$ is congruent to unity; in others we must go as far as the power with exponent $p-1$.

\SourceLeaf{44}\Article{46}

If the progression is continued beyond a term congruent to unity, the residues from the beginning occur again. If $a^t\equiv1$, then $a^{t+1}\equiv a,a^{t+2}\equiv aa$ etc., until the term $a^{2t}$ is reached. Its least residue is again $\equiv1$, and it starts the \emph{period} of residues once more. Thus there is a period containing $t$ residues, which always repeats from the beginning as soon as it ends. No residues other than those in this period occur anywhere in the progression. In general, $a^{mt}\equiv1$ and $a^{mt+n}\equiv a^n$, which in our notation is expressed as follows:

\[\text{\emph{If }}r\equiv\rho\ (mod.\,t),\quad\text{\emph{then}}\quad a^r\equiv a^\rho\ (mod.\,p).\]

\Article{47}

This theorem gives a shortcut for finding residues of powers, however large their exponents, once a power congruent to unity is known. For \emph{example}, to find the residue obtained by dividing $3^{1000}$ by $13$, we have, since $3^3\equiv1\ (\mathrm{mod.}\ 13)$, $t\equiv3$. Since $1000\equiv1\ (\mathrm{mod.}\ 3)$, it follows that $3^{1000}\equiv3\ (\mathrm{mod.}\ 13)$.

\Article{48}

If $a^t$ is the \emph{lowest} power congruent to unity, apart from $a^{0}=1$, which we leave out of consideration here, the $t$ terms making up the period of residues are all distinct, as the proof of Article 45 readily shows. We can then reverse the proposition of Article 46: if $a^m\equiv a^n\ (\mathrm{mod.}p)$, then $m\equiv n\ (\mathrm{mod.}t)$. For if $m,n$ were incongruent modulo $t$, their least residues $\mu,\nu$ would differ. But $a^\mu\equiv a^m,a^\nu\equiv a^n$, so $a^\mu\equiv a^\nu$: \emph{that is}, the powers below $a^t$ would not all be incongruent, contrary to the hypothesis.

So, if $a^k\equiv1\ (\mathrm{mod.}p)$, then $k\equiv0\ (\mathrm{mod.}t)$, \emph{that is}, $k$ is divisible by $t$.

So far we have considered any moduli, provided they are coprime to $a$. We will now consider prime moduli separately, and later build a more general investigation on this foundation.

\SourceLeaf{45}\begin{center}\small\emph{First we consider moduli that are prime numbers.}\end{center}

\Article{49}

\textsc{Theorem.} \emph{If $p$ is prime and does not divide $a$, and $a^t$ is the lowest power of $a$ congruent to unity modulo $p$, then the exponent $t$ is either $=p-1$ or a divisor of that number.}

Compare the examples in Article 45.

\emph{Proof.} We have already shown that $t$ is either $=p-1$ or $<p-1$. It remains to prove that in the latter case $t$ always divides $p-1$.

I. Take the least positive residues of all the terms $1,a,aa....a^{t-1}$ and denote them by $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc., so that $\alpha=1,\alpha^{\prime}\equiv a,\alpha^{\prime\prime}\equiv aa$ etc. They are clearly all distinct: if two terms $a^m,a^n$ gave the same residue, then, assuming $m>n$, we would have $a^{m-n}\equiv1$ with $m-n<t$, \mbox{\emph{Q. E. A.}}, since no power below $a^t$ is congruent to unity (\emph{by hypothesis}). All the numbers $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. are in the sequence $1,2,3...p-1$, but do not exhaust it, since $t<p-1$. Denote the collection of all $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. by $(A)$. Thus $(A)$ contains $t$ terms.

II. Choose any number $\beta$ from $1,2,3...p-1$ that is absent from $(A)$. Multiply $\beta$ by all of $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc., and let the resulting least residues be $\beta,\beta^{\prime},\beta^{\prime\prime}$ etc. Their number is again $t$. These residues are distinct both from each other and from all of $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. If the \emph{first} assertion were false, we would have $\beta a^m\equiv\beta a^n$, and division by $\beta$ would give $a^m\equiv a^n$, contrary to what we just proved. If the \emph{second} were false, we would have $\beta a^m\equiv a^n$. When $m<n$, this gives $\beta\equiv a^{n-m}$, \emph{that is}, $\beta$ would be congruent to one of $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc., contrary to the hypothesis. When $m>n$, multiplication by $a^{t-m}$ gives $\beta a^t\equiv a^{t+n-m}$, or, since $a^t\equiv1$, $\beta\equiv a^{t+n-m}$, the same contradiction. Denote the collection of all $\beta,\beta^{\prime},\beta^{\prime\prime}$ etc., whose number is $=t$, by $(B)$. We now have $2t$ numbers from $1,2,3...p-1$. If $(A)$ and $(B)$ include all these numbers, then $\frac{p-1}{2}=t$, and the theorem is proved.

III. If some numbers are still missing, let $\gamma$ be one of them. Multiply all of $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ etc. by it, and let the least residues of the products be $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ etc. Denote their collection by $(C$. Then $(C)$ contains $t$ numbers from $1,2,3...p-1$, all distinct from each other and from the numbers in $(A)$ and $(B)$.
\SourceLeaf{46}
The first two assertions are proved as in II; the third as follows. If $\gamma a^m\equiv\beta a^n$, then $\gamma\equiv\beta a^{n-m}$ or $\equiv\beta a^{t+n-m}$, according as $m<n$ or $>n$. In either case $\gamma$ would be congruent to a member of $(B)$, contrary to the hypothesis. We thus have $3t$ numbers from $1,2,3...p-1$. If none are missing, $t=\frac{p-1}{3}$, and the theorem is proved.

IV. If some numbers are still missing, proceed in the same way to a fourth collection $(D)$, and so on. Since there are only finitely many numbers $1,2,3....p-1$, they must eventually be exhausted. Their number is therefore a multiple of $t$, so $t$ divides $p-1$. \mbox{\emph{Q. E. D.}}

\Needspace{6\baselineskip}
\begin{center}\small\emph{Fermat's theorem.}\end{center}

\Article{50}

Since $\frac{p-1}{t}$ is an integer, raising both sides of the congruence $a^t\equiv1$ to the power with exponent $\frac{p-1}{t}$ gives $a^{p-1}\equiv1$. \emph{In other words, $a^{p-1}-1$ is always divisible by $p$ when $p$ is prime and does not divide $a$.}

This theorem deserves close attention for both its elegance and its exceptional usefulness. It is usually called \emph{Fermat's theorem}, after its discoverer; see \emph{Fermatii Opera Mathem. Tolosae} 1679, \emph{fol. p.} 163. He gave no proof, though he said he had one. The distinguished Euler was the first to publish a proof, in his paper \emph{Theorematum quorundam ad numeros primos spectantium demonstratio, Comm. Acad. Petrop. T.} VIII\begingroup\renewcommand{\thefootnote}{*)}\footnote{In an earlier paper this great man had not yet reached his goal: \emph{Comm. Petr. T.} VI, \emph{p.} 106. --- In the famous controversy between Maupertuis and Konig, which began over the principle of least action but soon turned to unrelated matters, K\"onig said he possessed a manuscript in Leibniz's own hand containing a proof of this theorem entirely agreeing with Euler's: \emph{Appel au public. p.} $106$. Although we do not wish to deny the credibility of this testimony, Leibniz certainly never published his discovery. Compare \emph{Hist. de l'Ac. de Prusse, A.} 1750, \emph{p.} 530.}\endgroup. It rests on expanding $(a+1)^p$. The form of the coefficients readily shows that $(a+1)^p-a^p-1$ is always divisible by $p$. So $(a+1)^p-(a+1)$ is divisible by $p$ whenever $a^p-a$ is divisible by $p$. Since $1^p-1$ is always divisible by $p$, so is $2^p-2$, and therefore $3^p-3$ etc., and in general $a^p-a$. If $p$ does not divide $a$, then $a^{p-1}-1$ is also divisible by $p$. This is enough to show the character of the method. The distinguished Lambert gave a similar proof in \emph{Actis Erudit.} 1769,
\SourceLeaf{47}
\emph{p.} 109. But expanding a binomial power seemed rather foreign to number theory, so the distinguished Euler sought another proof. It appears in \emph{Comment. nov. Petr. T.} VII, \emph{p.} 70, and entirely agrees with the proof we gave in the preceding article. We will meet some further proofs later. Here we may add one based on principles similar to those of Euler's first proof. The following proposition, of which our theorem is only a special case, will also be used in other investigations below.

\Article{51}

\emph{The polynomial $a+b+c+\mathit{etc.}$, raised to the power with exponent $p$, is, modulo $p$,}

\[\equiv a^p+b^p+c^p+\mathit{etc.}\]

\noindent\emph{provided that $p$ is prime.}

\emph{Proof.} The power with exponent $p$ of the polynomial $a+b+c+\text{etc.}$ consists of terms of the form $\varkappa a^\alpha b^\beta c^\gamma$ etc., where $\alpha+\beta+\gamma\text{ etc.}=p$, and $\varkappa$ denotes the number of permutations of $p$ objects, of which $\alpha,\beta,\gamma$ etc. are respectively $=a,b,c$ etc. In Article 41 we showed that this number is always divisible by $p$, unless all the objects are equal, \emph{that is}, unless one of the numbers $\alpha,\beta,\gamma$ etc. is $=p$ and the others $=0$. So all terms of $(a+b+c+\text{etc.})^p$, except $a^p,b^p,c^p$ etc., are divisible by $p$. When considering congruence modulo $p$, we can therefore discard them, giving

\[(a+b+c+\mathrm{etc.})^p\equiv a^p+b^p+c^p+\mathrm{etc.}\quad\text{\emph{Q. E. D.}}\]

If all the quantities $a,b,c$ etc. are now set $=1$, and their number $=k$, this gives $k^p\equiv k$, as in the preceding article.

\Needspace{6\baselineskip}
\begin{center}\emph{How many numbers give periods whose number of terms is a given divisor of $p-1$.}\end{center}

\Article{52}

Only divisors of $p-1$ can be the exponents of the lowest powers to which numbers are raised to become congruent to unity. So we ask whether all divisors of $p-1$ can occur, and how many numbers belong to each exponent when all numbers not divisible by $p$ are classified according to the exponent of their lowest power congruent to unity. We should first note that it is enough to consider the positive numbers
\SourceLeaf{48}
from $1$ to $p-1$. Congruent numbers clearly have to be raised to the same lowest power to become congruent to unity, so any number belongs to the same exponent as its least positive residue. We must therefore find how, in this respect, the numbers $1,2,3\GaussFourDots p-1$ are distributed among the individual factors of $p-1$. For brevity, if $d$ is a divisor of $p-1$, including $1$ and $p-1$, let $\psi d$ denote the number of positive numbers smaller than $p$ whose lowest power congruent to unity has exponent $d$.

\Article{53}

To make the investigation easier to follow, we give an example. For $p=19$, the numbers $1,2,3\GaussFourDots18$ are distributed among the divisors of $18$ as follows:

\[
\begin{array}{r|l}
1 & \phantom{1}1.\\
2 & 18.\\
3 & \phantom{1}7,\ 11.\\
6 & \phantom{1}8,\ 12.\\
9 & \phantom{1}4,\ 5.\ 6,\ 9,\ 16,\ 17.\\
18 & \phantom{1}2,\ 3,\ 10,\ 13.\ 14,\ 15.
\end{array}
\]

Thus, in this case, $\psi1=1$, $\psi2=1$, $\psi3=2$, $\psi6=2$, $\psi9=6$, $\psi18=6$. A little attention shows that as many numbers belong to each exponent as there are numbers no greater than it and coprime to it. So, at least in this case, using the notation of Article 39, $\psi d=\phi d$. We prove that this observation holds generally as follows.

I. Suppose we have a number $a$ \emph{belonging} to exponent $d$, \emph{that is}, whose power with exponent $d$ is congruent to unity, while all lower powers are incongruent to it. All its powers $aa,a^3,a^4\GaussFourDots a^d$, or their least residues, also have the first property: their powers with exponent $d$ are congruent to unity. We can also say that the least residues of $a,aa,a^3\GaussFourDots a^d$, all distinct, are roots of the congruence $x^d\equiv1$. Since this congruence cannot have more than $d$ distinct roots, no numbers other than the least residues of $a,aa,a^3\GaussFourDots a^d$ exist between $1$ and $p-1$, inclusive, whose powers with exponent\SourceLeaf{49} $d$ congruent to unity. Thus all numbers belonging to exponent $d$ are among the least residues of $a,aa,a^3\GaussFourDots a^d$. We determine which ones they are, and how many, as follows. If $k$ is coprime to $d$, no power of $a^k$ with exponent $<d$ is congruent to unity. For let $\frac{1}{k}\,(\operatorname{mod.}d)\equiv m$ (see Article 31); then $a^{km}\equiv a$. If the power with exponent $e$ of $a^k$ were congruent to unity with $e<d$, we would also have $a^{kme}\equiv1$, and therefore $a^e\equiv1$, contrary to the hypothesis. So the least residue of $a^k$ clearly belongs to exponent $d$. If, however, $k$ has a common divisor $\delta$ with $d$, the least residue of $a^k$ does not belong to exponent $d$, since its power with exponent ${\frac{d}{\delta}}$ is already congruent to unity. For $\frac{kd}{\delta}$ is divisible by $d$, or $\equiv0\,(\operatorname{mod.}d)$, and so $a^{\frac{kd}{\delta}}\equiv1$. Thus as many numbers belong to exponent $d$ as there are numbers among $1,2,3\GaussFourDots d$ coprime to $d$. But remember that this conclusion assumes we already have one number $a$ belonging to exponent $d$. It remains uncertain whether there could be an exponent to which no number belongs at all. The conclusion is therefore limited to saying that $\psi d$ is either $=0$ or $=\phi d$.

\Article{54}

II. Let all the divisors of $p-1$ be $d,d^{\prime},d^{\prime\prime}$ etc. Since all numbers $1,2,3\GaussFourDots p-1$ are distributed among these, we have

\[\psi d+\psi d^{\prime}+\psi d^{\prime\prime}+\text{etc.}=p-1\]

But in Article 40 we proved that

\[\phi d+\phi d^{\prime}+\phi d^{\prime\prime}+\text{etc.}=p-1\]

The preceding article shows that $\psi d$ is equal to or smaller than $\phi d$, and cannot be larger. The same holds for $\psi d^{\prime}$ and $\phi d^{\prime}$, etc. If any of $\psi d,\psi d^{\prime},\psi d^{\prime\prime}$ etc. were smaller than the corresponding term among $\phi d,\phi d^{\prime},\phi d^{\prime\prime}$, or if several were, the two sums could not be equal. We finally conclude that $\psi d$ \emph{is always equal to $\phi d$}, and therefore does not depend on the size of $p-1$.

\Article{55}

One special case of the preceding\SourceLeaf{50} proposition deserves particular attention: \emph{there are always numbers for which no power with exponent below $p-1$ is congruent to unity}. There are as many of them between $1$ and $p-1$ as there are numbers below $p-1$ coprime to $p-1$. The proof of this theorem is far from as obvious as it may seem at first. Because of its importance, we may add another proof somewhat different from the preceding one: different methods often do much to clarify more difficult matters. Resolve $p-1$ into its prime factors, writing $p-1=a^\alpha b^\beta c^\gamma$ etc., where $a,b,c$ etc. are distinct primes. We will complete the proof by establishing the following:

I. We can always find a number $A$, or several, belonging to exponent $a^\alpha$, and similarly numbers $B,C$ etc. belonging to exponents $b^\beta,c^\gamma$ etc., respectively.

II. The product of all the numbers $A,B,C$ etc., or its least residue, belongs to exponent $p-1$. We prove these as follows.

I. Let $g$ be one of the numbers $1,2,3\ldots p-1$ \emph{not} satisfying the congruence $x^{\frac{p-1}{a}}\equiv1\,(\operatorname{mod.}p)$, since these numbers cannot all satisfy a congruence of degree $<p-1$. I claim that, if the power with exponent ${\frac{p-1}{a^\alpha}}$ of $g$ is set $\equiv h$, this number, or its least residue, belongs to exponent $a^\alpha$.

For the power with exponent $a^{\alpha}$ of $h$ is clearly congruent to the power with exponent $p-1$ of $g$, \emph{that is}, to unity. But the power with exponent $a^{\alpha-1}$ of $h$ is congruent to the power with exponent ${\frac{p-1}{a}}$ of $g$, \emph{that is}, it is incongruent to unity. Still less can the powers with exponents $a^{\alpha-2},\ a^{\alpha-3}$ etc. of $h$ be congruent to unity. Yet the exponent of the lowest power of $h$ congruent to unity, or the exponent to which $h$ belongs, must divide $a^\alpha$ (Article 48). Since $a^\alpha$ is divisible only by itself and lower powers of $a$, $a^\alpha$ must be the exponent to which $h$ belongs. \mbox{\emph{Q. E. D.}} The same method proves the existence of numbers belonging to exponents $b^\beta,c^\gamma$ etc.

II. Suppose the product of all $A,B,C$ etc. belongs not to exponent $p-1$ but to a smaller exponent $t$. Then $t$ divides $p-1$ (Article 48), so $\frac{p-1}{t}$ is an integer greater than unity. This quotient is clearly either one of the primes $a,b,c$ etc. or at least divisible by one of them (Article 17), for \emph{example} by $a$; the reasoning is similar for the others.

\SourceLeaf{51}
So $t$ divides $\frac{p-1}{a}$, and the product $ABC$ etc. is also congruent to unity when raised to the power with exponent ${\frac{p-1}{a}}$ (Article 46). Each of $B,C$ etc., excluding $A$, is clearly congruent to unity when raised to the power with exponent ${\frac{p-1}{a}}$, since the exponents $b^\beta,c^\gamma$ etc. to which they belong divide $\frac{p-1}{a}$. Thus
\[A^{\frac{p-1}{a}}B^{\frac{p-1}{a}}C^{\frac{p-1}{a}}\text{ etc.}\equiv A^{\frac{p-1}{a}}\equiv1.\]
So the exponent to which $A$ belongs must divide $\frac{p-1}{a}$ (Article 48), \emph{that is}, $\frac{p-1}{a^{\alpha+1}}$ must be an integer. But $\frac{p-1}{a^{\alpha+1}}=\frac{b^\beta c^\gamma\text{ etc.}}{a}$ cannot be an integer (Article 15). We must therefore conclude that our assumption is impossible, \emph{that is}, the product $ABC$ etc. really does belong to exponent $p-1$. \mbox{\emph{Q. E. D.}}

The second proof seems somewhat longer than the first; the first, on the other hand, is less direct than the second.

\Article{56}
This theorem is a striking example of the care often needed in number theory to avoid taking things for certain when they are not. The celebrated Lambert mentions this proposition in the paper cited above, \emph{Acta Erudit.} 1769, \emph{p.} 127, but does not even touch on the need for a proof. No one attempted a proof except the great Euler: \emph{Comment. nov. Ac. Petrop. T.} XVIII, for 1773, \emph{Demonstrationes circa residua ex divisione potestatum per numeros primos resultantia}, p. 85 onwards. See especially Article 37, where he discusses the need for a proof at greater length. But the proof given by this most perceptive man has two gaps. First, in Article 31 and the following articles, he tacitly assumes that the congruence $x^n\equiv1$, expressing his reasoning in our notation, really has $n$ distinct roots, though previously he had shown only that it cannot have \emph{more}. Second, he derived the formula in Article 34 by induction alone.

\Needspace{6\baselineskip}
\begin{center}\emph{Primitive roots, bases, indices.}\end{center}

\Article{57}
Following the distinguished Euler, we call numbers belonging to exponent $p-1$ \emph{primitive roots}. If $a$ is a primitive root, the least residues of the powers $a,aa,a^3\ldots a^{p-1}$
\SourceLeaf{52}
are all distinct. So they must include all the numbers $1,2,3,\ldots p-1$, since there are just as many of these as of the least residues. In other words, every number not divisible by $p$ is congruent to a power of $a$. This remarkable property is very useful, and greatly eases the arithmetic of congruences, much as logarithms ease ordinary arithmetic. We choose any primitive root $a$ as a \emph{base}, to which we refer all numbers not divisible by $p$. If $a^e\equiv b\,(\operatorname{mod.}p)$, we call $e$ the \emph{index} of $b$. For \emph{example}, for modulus $19$, taking the primitive root $2$ as base gives the following correspondence:

\begin{center}
\begingroup\small\setlength{\tabcolsep}{1.5pt}
\begin{tabular}{@{}l@{\quad}*{18}{r}@{}}
numbers & 1. & 2. & 3. & 4. & 5. & 6. & 7. & 8. & 9. & 10. & 11. & 12. & 13. & 14. & 15. & 16. & 17. & 18.\\
indices & 0. & 1. & 13. & 2. & 16. & 14. & 6. & 3. & 8. & 17. & 12. & 15. & 5. & 7. & 11. & 4. & 10. & 9.
\end{tabular}
\endgroup
\end{center}

For a fixed base, each number clearly has several indices, but they are all congruent modulo $p-1$. Whenever we discuss indices, those congruent modulo $p-1$ will therefore be regarded as equivalent, just as numbers themselves are regarded as equivalent when congruent modulo $p$.

\Needspace{6\baselineskip}
\begin{center}\emph{Calculation with indices.}\end{center}

\Article{58}
The theorems on indices are entirely analogous to those on logarithms.

\emph{The index of a product of any number of factors is congruent to the sum of the indices of the individual factors modulo $p-1$.}

\emph{The index of a power of a number is congruent to the product of the index of the given number and the exponent of the power, modulo $p-1$.}

We omit the proofs because they are easy.

So, in constructing a table from which the indices of all numbers can be found for different moduli, we can omit both numbers greater than the modulus and composite numbers. A specimen is appended at the end of this work, \emph{Table} I. Its first vertical column lists the primes and prime powers from $3$ to $97$, to be taken as moduli, with the chosen base beside each. The indices of successive primes follow, separated into groups of five by a small
gap\SourceLeaf{53}, with the primes arranged above in the same order. Thus the index of a given prime for a given modulus can be found easily and reliably.

For \emph{example}, if $p=67$, the index of $60$, with $12$ as base, is
\[\equiv2\operatorname{Ind.}2+\operatorname{Ind.}3+\operatorname{Ind.}5\ (\operatorname{mod.}66)\equiv58+9+39\equiv40\]

\Article{59}
\emph{The index of any value of the expression $\frac{a}{b}(\mathit{mod.}p.),$ (Article 31) is congruent modulo $p-1$ to the difference between the indices of the numerator $a$ and denominator $b$, provided that the numbers $a,b$ are not divisible by $p$.}

For let any such value be $c$. Then $bc\equiv a\,(\operatorname{mod.}p)$, so
\[\operatorname{Ind.}b+\operatorname{Ind.}c\equiv\operatorname{Ind.}a\,(\operatorname{mod.}p-1)\]
and therefore
\[\operatorname{Ind.}c\equiv\operatorname{Ind.}a-\operatorname{Ind.}b\]

If we have a table giving the index of each number for any prime modulus, and another giving the number belonging to a given index, every congruence of the first degree can be solved very easily, since all can be reduced to congruences with prime moduli (Article 30).

For \emph{example}, given the congruence
\[29x+7\equiv0\,(\operatorname{mod.}47)\quad\text{then}\quad x\equiv\frac{-7}{29}(\operatorname{mod.}47)\]
we obtain
\[\operatorname{Ind.}x\equiv\operatorname{Ind.}-7-\operatorname{Ind.}29\equiv\operatorname{Ind.}40-\operatorname{Ind.}29\equiv15-43\equiv18(\operatorname{mod.}46)\]
The number with index $18$ is $3$, so $x\equiv3\,(\operatorname{mod.}47)$. --- We have not supplied the second table, but another can take its place, as we will show in Section VI.

\Needspace{6\baselineskip}
\begin{center}\emph{Roots of the congruence $x^n\equiv A$.}\end{center}

\Article{60}
As in Article 31, where we introduced notation for roots of congruences of the first degree, we will now also use a symbol for roots of pure congruences of higher degrees. Just as ${}^{n}\!\surd A$ means a root of the equation $x^n=A$, adding a modulus gives ${}^{n}\!\surd A\,(\operatorname{mod.}p)$ to denote any root of the congruence $x^n\equiv A\,(\operatorname{mod.}p)$. We say that the expression ${}^{n}\!\surd A\,(\operatorname{mod.}p)$ has as many values as it has values incongruent modulo $p$, since all values congruent modulo $p$
\SourceLeaf{54}
are to be regarded as equivalent (Article 26). If $A,B$ are congruent modulo $p$, the expressions ${}^{n}\!\surd A,{}^{n}\!\surd B\,(\operatorname{mod.}p)$ are clearly equivalent.

If we put ${}^{n}\!\surd A\equiv x\,(\operatorname{mod.}p)$, then $n\operatorname{Ind.}x\equiv\operatorname{Ind.}A\,(\operatorname{mod.}p-1)$. The rules of the preceding section give the values of $\operatorname{Ind.}x$ from this congruence, and from them the corresponding values of $x$. Clearly $x$ has as many values as the congruence $n\operatorname{Ind.}x\equiv\operatorname{Ind.}A\,(\operatorname{mod.}p-1)$ has roots. Thus ${}^{n}\!\surd A$ has just one value when $n$ is coprime to $p-1$. If, however, the numbers $n,p-1$ have greatest common divisor $\delta$, then $\operatorname{Ind.}x$ has $\delta$ values incongruent modulo $p-1$, and ${}^{n}\!\surd A$ has just as many values incongruent modulo $p$, provided that $\operatorname{Ind.}A$ is divisible by $\delta$. If this condition fails, ${}^{n}\!\surd A$ has no real value.

\emph{Example.} Find the values of ${}^{15}\!\surd11\,(\operatorname{mod.}19)$. We must solve the congruence $15\operatorname{Ind.}x\equiv\operatorname{Ind.}11\equiv6\,(\operatorname{mod.}18)$, giving the three values $\operatorname{Ind.}x\equiv4,10,16\,(\operatorname{mod.}18)$. The corresponding values of $x$ are $6,9,4$.

\clearpage
%% ---- begin sections/third_section_61_72.tex (inlined; the line after its last line continues the line that input it)
\Article{61}
However convenient this method is when the necessary tables are available, we must not forget that it is indirect. So it is worth investigating how much direct methods can achieve. Here we will give what can be drawn from the preceding results, leaving other matters that require deeper considerations for Section VIII. We begin with the simplest case, where $A=1$, that is, where we seek the roots of the congruence $x^n\equiv1\,(\operatorname{mod.}p)$. Taking any primitive root as the base, we must then have $n\operatorname{Ind.}x\equiv0\,(\operatorname{mod.}p-1)$. When $n$ is coprime to $p-1$, this congruence has just one root, namely $\operatorname{Ind.}x\equiv0\,(\operatorname{mod.}p-1)$. Thus \emph{in this case} ${}^{n}\!\surd1\,(\operatorname{mod.}p)$ has a single value, namely $\equiv1$. If, however, the numbers $n,p-1$ have greatest common divisor $\delta$, the complete solution of the congruence $n\operatorname{Ind.}x\equiv0\,(\operatorname{mod.}p-1)$ is $\operatorname{Ind.}x\equiv0\,(\operatorname{mod.}\frac{p-1}{\delta})$ (see Article 29). \emph{In other words,} $\operatorname{Ind.}x$ must be congruent modulo $p-1$ to one of the numbers
\[0,\frac{p-1}{\delta}.\ \frac{2(p-1)}{\delta},\frac{3(p-1)}{\delta},\GaussFourDots\frac{(\delta-1)(p-1)}{\delta}\]
or have $\delta$ values incongruent modulo $p-1$. So $x$ also has $\delta$ different values in this case (incongruent modulo
\SourceLeaf{55}$p$). It follows that the expression ${}^{\delta}\!\surd {1}$ also has $\delta$ different values, whose indices agree exactly with those just given. Thus the expression ${}^{\delta}\!\surd {1}\,(\operatorname{mod.}p)$ is entirely equivalent to ${}^{n}\!\surd {1}\,(\operatorname{mod.}p)$: the congruence $x^\delta\equiv1\,(\operatorname{mod.}p)$ has the same roots as $x^n\equiv1\,(\operatorname{mod.}p)$. The former has lower degree if $\delta$ and $n$ are unequal.

\emph{Example.} ${}^{15}\!\surd {1}\,(\operatorname{mod.}19)$ has three values, since $3$ is the greatest common divisor of $15,18$, and these are also the values of ${}^{3}\!\surd {1}\,(\operatorname{mod.}19)$. They are $1,7,11$.

\Article{62}
This reduction therefore saves us from having to solve any congruences of the form $x^n\equiv1$ except those in which $n$ divides $p-1$. Below we will show that congruences of this form can always be reduced further, although the preceding results are not enough for this. One case can already be settled here, namely $n=2$. The values of ${}^{2}\!\surd {1}$ are clearly $+1$ and $-1$, since there cannot be more than two, and $+1$ and $-1$ are always incongruent unless the modulus is $=2$. In that case it is clear in itself that ${}^{2}\!\surd {1}$ can have only one value. It follows that $+1$ and $-1$ are also the values of ${}^{2m}\!\surd {1}$ when $m$ is coprime to $\frac{p-1}{2}$. This always happens when the modulus is such that $\frac{p-1}{2}$ is a prime number (unless $p-1=2m$, in which case all the numbers $1,2,3\GaussFourDots p-1$ are roots), \emph{for example} when $p=3,5,7,11,23,47,59,83,107$, etc. As a corollary, note that the index of $-1$ is always $\equiv\frac{p-1}{2}\,(\operatorname{mod.}p-1)$, whichever primitive root is taken as the base. For $2\operatorname{Ind.}(-1)\equiv0\,(\operatorname{mod.}p-1)$. Thus $\operatorname{Ind.}(-1)$ is either $\equiv0$ or $\equiv\frac{p-1}{2}\,(\operatorname{mod.}p-1)$. But $0$ is always the index of $+1$, and $+1$ and $-1$ must always have different indices (apart from the case $p=2$, which need not concern us here).

\Article{63}
In Article 60 we showed that the expression ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ has $\delta$ different values or none at all, if $\delta$ is the greatest common divisor of $n,p-1$. Just as we have shown that ${}^{n}\!\surd {A}$ and ${}^{\delta}\!\surd {A}$ are equivalent when $A\equiv1$, we will now prove more generally that the expression ${}^{n}\!\surd {A}$ can always be reduced to another, ${}^{\delta}\!\surd {B}$, to which it is equivalent. Denote any value of the former by $x$; then $x^n\equiv A$. Now
\SourceLeaf{56}let $t$ be any value of $\frac{\delta}{n}\,(\operatorname{mod.}p-1)$, which clearly has real values by Article 31. Then $x^{tn}\equiv A^t$, while $x^{tn}\equiv x^\delta$ because $tn\equiv\delta\,(\operatorname{mod.}p-1)$. So $x^\delta\equiv A^t$, and every value of ${}^{n}\!\surd {A}$ is also a value of ${}^{\delta}\!\surd {A^t}$. Whenever ${}^{n}\!\surd {A}$ has real values, it is therefore entirely equivalent to ${}^{\delta}\!\surd {A^t}$, since it has neither other values nor fewer. Yet when ${}^{n}\!\surd {A}$ has no real value, ${}^{\delta}\!\surd {A^t}$ may still have real values.

\emph{Example.} If we seek the values of ${}^{21}\!\surd {2}\,(\operatorname{mod.}31)$, the greatest common divisor of $21$ and $30$ is $3$, and one value of $\frac{3}{21}\,(\operatorname{mod.}30)$ is $3$. So if ${}^{21}\!\surd {2}$ has real values, it is equivalent to ${}^{3}\!\surd {2^3}$, or ${}^{3}\!\surd {8}$. Indeed, the values of the latter expression, namely $2,10.19$, are found to satisfy the former as well.

\Article{64}
To avoid the risk of carrying out this operation for nothing, we need a rule that lets us decide at once whether ${}^{n}\!\surd {A}$ has real values. If a table of indices is available, this is straightforward: Article 60 shows that real values exist if the index of $A$, with any primitive root taken as the base, is divisible by $\delta$, and otherwise do not exist. But this can also be determined without such a table. For if we set the index of $A$ equal to $k$, then, if it is divisible by $\delta$, $\frac{k(p-1)}{\delta}$ is divisible by $p-1$, and conversely. Now the index of $A^{\frac{p-1}{\delta}}$ is $\frac{k(p-1)}{\delta}$. So if ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ has real values, $A^{\frac{p-1}{\delta}}$ is congruent to unity; otherwise it is not. Thus in the example of the preceding article we have $2^{10}=1024\equiv1\,(\operatorname{mod.}31)$, from which we conclude that ${}^{21}\!\surd {2}\,(\operatorname{mod.}31)$ has real values.
Similarly, this tells us that ${}^{2}\!\surd {-1}\,(\operatorname{mod.}p)$ always has two real values when $p$ is of the form $4m+1$, but none when $p$ is of the form $4m+3$, because $(-1)^{2m}=1$ and $(-1)^{2m+1}=-1$. This elegant theorem, usually stated as follows: \emph{If $p$ is a prime of the form $4m+1$, a square $aa$ can be found such that $aa+1$ is divisible by $p$; but if $p$ is of the form $4m-1$, no such square exists}, was proved in this way by Euler in \emph{Comm. nov. Acad. Petrop. T.} XVIII, \emph{p.} 112, for the year 1773. He had given another proof much earlier, in \emph{Comm. nov. T.} V, \emph{p.} 5, which appeared in 1760. In an earlier paper, \emph{Comm. nov. T.} IV, \emph{p.} 25, he had not yet
\SourceLeaf{57}completed the matter. Later La Grange also gave a proof of the theorem, \emph{Nouveaux Mém. de l'Ac. de Berlin A.} 1775, \emph{p.} 342. We will give yet another proof in the next section, where this subject will be treated in its own right.

\Article{65}
Having shown how to reduce all expressions ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ to ones in which $n$ divides $p-1$, and having obtained a test for whether real values exist, we will examine more closely expressions ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ in which $n$ divides $p-1$. First we will show how the individual values of an expression are related; then we will give some methods that often allow one value to be found.

\emph{First,} when $A\equiv1$ and $r$ is one of the $n$ values of ${}^{n}\!\surd {1}\,(\operatorname{mod.}p)$, so that $r^n\equiv1\,(\operatorname{mod.}p)$, all powers of $r$ are also values of that expression. The number of different values among them equals the exponent to which $r$ belongs (Article 48). So if $r$ is a value belonging to the exponent $n$, the powers of $r$, namely $r,r^2,r^3\GaussFourDots r^n$ (the last of which may be replaced by \emph{unity}), include all the values of ${}^{n}\!\surd {1}\,(\operatorname{mod.}p)$. In Section VIII we will discuss more fully the methods available for finding such values belonging to the exponent $n$.

\emph{Second.} When $A$ is incongruent to unity and one value of ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$, say $z$, is known, the others are obtained as follows. Let the values of ${}^{n}\!\surd {1}$ be

\[1,\ r,\ r^2\ldots r^{n-1}\]

as just shown. Then all the values of ${}^{n}\!\surd {A}$ are

\[z,\ zr,\ zr^2\GaussFourDots zr^{n-1}\]

For all these satisfy $x^n\equiv A$: if any one of them is put $\equiv zr^k$, its power with exponent $n$, namely $z^n r^{nk}$, because of $r^n\equiv1$ and $z^n\equiv A$, is congruent to $A$. Article 23 readily shows that they are all different; and there cannot be more values than these, whose number is $n$, for the expression ${}^{n}\!\surd {A}$. Thus, \emph{for example,} if one value of ${}^{2}\!\surd {A}$ is $z$, the other is $-z$. Finally,
\SourceLeaf{58}we must conclude that all values of ${}^{n}\!\surd {A}$ cannot be found unless all values of ${}^{n}\!\surd {1}$ are also known.

\Article{66}
Our second aim was to show when one value of ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ can be found directly, assuming that $n$ divides $p-1$. This happens when some value is congruent to a power of $A$. Since this case occurs quite often, it is worth spending some time on it. Let such a value, \emph{if one exists,} be $z$, so that $z\equiv A^k$ and $A\equiv z^n\,(\operatorname{mod.}p)$. It follows that $A\equiv A^{kn}$. So if we have a number $k$ such that $A\equiv A^{kn}$, then $A^k$ is the value sought. But this condition is equivalent to $1\equiv kn\,(\operatorname{mod.}t)$, where $t$ denotes the exponent to which $A$ belongs (Articles 46, 48). For this congruence to be possible, $n$ must be coprime to $t$. In that case $k\equiv\frac{1}{n}\,(\operatorname{mod.}t)$. But if $t$ and $n$ have a common divisor other than unity, no value $z$ can be congruent to a power of $A$.

\Article{67}
Since this solution requires us to know $t$, let us see how to proceed when that number is unknown. First, it is easy to see that $t$ must divide $\frac{p-1}{n}$ if ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ has real values, as we always assume here. For let $y$ be any value. Then both $y^{p-1}\equiv1$ and $y^n\equiv A\,(\operatorname{mod.}p)$ hold. Raising both sides of the latter congruence to the power with exponent $\frac{p-1}{n}$ gives $A^{\frac{p-1}{n}}\equiv1$, so $\frac{p-1}{n}$ is divisible by $t$ (Article 48). Now if $\frac{p-1}{n}$ is coprime to $n$, the congruence $kn\equiv1$ of the preceding article can also be solved modulo $\frac{p-1}{n}$. Any value of $k$ satisfying the congruence for this modulus clearly satisfies it also modulo $t$, which divides $\frac{p-1}{n}$ (Article 5). We have then found what was sought. But if $\frac{p-1}{n}$ is not coprime to $n$, remove from $\frac{p-1}{n}$ all its prime factors that also divide $n$, taking them out of $\frac{p-1}{n}$. This gives a number $\frac{p-1}{nq}$ coprime to $n$, where $q$ denotes the product of all the prime factors removed. If the condition reached in the preceding article holds, namely that $t$ is coprime to $n$, then $t$ is also coprime to $q$, and therefore divides $\frac{p-1}{nq}$ as well. So if we solve $kn\equiv1\,(\operatorname{mod.}\frac{p-1}{nq})$ (which is possible because $n$ is coprime to $\frac{p-1}{nq}$), the value of $k$ will also satisfy the congruence modulo
\SourceLeaf{59}$t$, as required. The whole method consists in finding a number that can take the place of the unknown $t$. But we must remember that when $\frac{p-1}{n}$ is not coprime to $n$, we have assumed the condition of the preceding article to hold. If it fails, all the conclusions will be wrong. If, by following the rules given without regard to this, we find a value for $z$ whose power with exponent $n$ is not congruent to $A$, that tells us that the condition fails and this method cannot be used at all.

\Article{68}
Even in this case, however, the work may often prove useful. It is worth investigating how this false value is related to the true ones. Suppose, then, that $k,z$ have been duly determined, but $z^n$ is not $\equiv A\,(\operatorname{mod.}p)$. If we can determine the values of ${}^{n}\!\surd{\frac{A}{z^n}}\,(\operatorname{mod.}p)$, multiplying each of them by $z$ gives the values of ${}^{n}\!\surd{A}$. For if $v$ is a value of ${}^{n}\!\surd{\frac{A}{z^n}}$, then $(vz)^n\equiv A$. But ${}^{n}\!\surd{\frac{A}{z^n}}$ is simpler than ${}^{n}\!\surd{A}$ in that $\frac{A}{z^n}\,(\operatorname{mod.}p)$ usually belongs to a smaller exponent than $A$. More precisely, if the greatest common divisor of $t,q$ is $d$, then $\frac{A}{z^n}\,(\operatorname{mod.}p)$ belongs to the exponent $d$. This is proved as follows. Substituting the value of $z$ gives $\frac{A}{z^n}\equiv\frac{1}{A^{kn-1}}\,(\operatorname{mod.}p)$. Now $kn-1$ is divisible by $\frac{p-1}{nq}$ (preceding article), while $\frac{p-1}{n}$ is divisible by $t$ (ibid.), or $\frac{p-1}{nd}$ by $\frac{t}{d}$. But $\frac{t}{d}$ is coprime to $\frac{q}{d}$ by hypothesis, so $\frac{p-1}{nd}$ is also divisible by $\frac{tq}{dd}$, or $\frac{p-1}{nq}$ by $\frac{t}{d}$. Thus $kn-1{}^{\prime}$ is also divisible by $\frac{t}{d}$, and $(kn-1)d$ by $t$. Hence $A^{(kn-1)d}\equiv1\,(\operatorname{mod.}p)$. It readily follows that $\frac{A}{z^n}$, raised to the power with exponent $d$, is congruent to unity. It is also easy to prove that $\frac{A}{z^n}$ cannot belong to an exponent smaller than $d$, but since this is not needed for our purpose, we will not dwell on it. We can therefore be certain that $\frac{A}{z^n}\,(\operatorname{mod.}p)$ always belongs to a smaller exponent than $A$, with just one exception: when $t$ divides $q$, so that $d=t$.

But what do we gain from $\frac{A}{z^n}$ belonging to a smaller exponent than $A$? More numbers can occur as $A$ than as $\frac{A}{z^n}$. When several such expressions ${}^{n}\!\surd{A}$ have to be evaluated for the same modulus, this lets us obtain several from the same source. Thus, \emph{for example,} we can always determine at least one value of ${}^{2}\!\surd{A}\,(\operatorname{mod.}29)$,
\SourceLeaf{60}provided that the values of ${}^{2}\!\surd{-1}\,(\operatorname{mod.}29)$ (which are $\pm12$) are known. The preceding article readily shows that one value of such expressions can always be determined directly when $t$ is odd, and that $d$ is $=2$ when $t$ is even. But no number except $-1$ belongs to the exponent $2$.

\emph{Examples.} Find ${}^{3}\!\surd{31}\,(\operatorname{mod.}37)$. Here $p-1=36$, $n=3$, $\frac{p-1}{3}=12$, and so $q=3$. We must therefore have $3k\equiv1\,(\operatorname{mod.}4)$, which is obtained by putting $k=3$. Hence $z\equiv31^3\,(\operatorname{mod.}37)\equiv6$, and indeed we find $6^3\equiv31\,(\operatorname{mod.}37)$. If the values of ${}^{3}\!\surd{1}\,(\operatorname{mod.}37)$ are known, the remaining values of ${}^{3}\!\surd{6}$ can also be determined. The former are $1,10,26$; multiplying $6$ by them gives the remaining values $\equiv23$ and $8$.

If, instead, we seek a value of ${}^{2}\!\surd{3}\,(\operatorname{mod.}37)$, then $n=2$, $\frac{p-1}{n}=18$, and therefore $q=2$. We must have $2k\equiv1\,(\operatorname{mod.}9)$, giving $k\equiv5\,(\operatorname{mod.}9)$. Thus $z\equiv3^5\equiv21\,(\operatorname{mod.}37)$. But $21^2$ is not $\equiv3$, but $\equiv34$. Now $\frac{3}{34}\,(\operatorname{mod.}37)\equiv-1$ and ${}^{2}\!\surd{-1}\,(\operatorname{mod.}37)\equiv\pm6$, giving the true values $\pm6\,.\,21\equiv\pm15$.

This is about as much as we can give here on evaluating such expressions. Direct methods will clearly often turn out to be rather lengthy. But this drawback affects almost all direct methods in number theory, and we did not think it a reason to omit showing what they can achieve here. We should also note that explaining individually the special devices that often suggest themselves to someone experienced is outside our purpose.

\Needspace{10\baselineskip}
\begin{center}\emph{Relations between indices in different systems.}\end{center}

\Article{69}
We now return to the roots we called primitive. We showed that, with any primitive root taken as the base, all numbers whose indices are coprime to $p-1$ are also primitive roots, and no others. This at once gives the number of primitive roots; see Article 53. In general, we may choose whichever primitive root we wish as the base. So here too, as in calculations with logarithms, there can be several systems, so to speak\begingroup\renewcommand{\thefootnote}{*)}\footnote{They differ, however, in that the number of systems for logarithms is infinite, while here it equals the number of primitive roots. Congruent bases clearly generate the same system.}\endgroup.
\SourceLeaf{61}Let us see how they are connected. Let $a,b$ be two primitive roots and $m$ another number. When $a$ is taken as the base, let the index of $b$ be $\equiv\beta$, and that of $m$ be $\equiv\mu\,(\operatorname{mod.}p-1)$. When $b$ is taken as the base, let the index of $a$ be $\equiv\alpha$, and that of $m$ be $\equiv\nu\,(\operatorname{mod.}p-1)$. Then $\alpha\beta\equiv1\,(\operatorname{mod.}p-1)$. For $a^\beta\equiv b$, so $a^{\alpha\beta}\equiv b^\alpha\equiv a\,(\operatorname{mod.}p)$ by hypothesis, and hence $\alpha\beta\equiv1\,(\operatorname{mod.}p-1)$. Similar reasoning gives $\nu\equiv\alpha\mu$ and $\mu\equiv\beta\nu\,(\operatorname{mod.}p-1)$. So a table of indices constructed for the base $a$ can easily be converted into one with base $b$. For if, for the base $a$, the index of $b$ is $\equiv\beta$, then for the base $b$ the index of $a$ is $\equiv\frac{1}{\beta}\,(\operatorname{mod.}p-1)$. Multiplying all the indices in the table by this number gives all the indices for the base $b$.

\Article{70}
Although a given number may have several indices when different primitive roots are taken as the base, they all agree in having the same greatest common divisor with $p-1$. For suppose the index of the given number for the base $a$ is $m$, and for the base $b$ is $n$. Suppose their greatest common divisors with $p-1$, namely $\mu,\nu$, are unequal. One is then larger, say $\mu>\nu$, so $\mu$ does not divide $n$. But if the index of $a$ when $b$ is taken as the base is denoted by $\alpha$, then, by the preceding article, $n\equiv\alpha m\,(\operatorname{mod.}p-1)$. Thus $\mu$ also divides $n$, \emph{contrary to the assumption.}

That this greatest common divisor of the indices of a given number and $p-1$ is independent of the base also follows from its being equal to $\frac{p-1}{t}$, where $t$ is the exponent to which the number whose indices we are considering belongs. For if the index for any base is $k$, then $t$ is the smallest number which, multiplied by $k$, gives a multiple of $p-1$, excluding zero (see Articles 48, 58). In other words, it is the smallest value of $\frac{0}{k}\,(\operatorname{mod.}p-1)$ other than zero. That this equals the greatest common divisor of $k$ and $p-1$ follows readily from Article 29.

\Article{71}
It is also easy to prove that the base can always be chosen so that a number belonging to the exponent $t$ has any given index whose greatest common divisor with $p-1$ is $=\frac{p-1}{t}$. Denote this divisor briefly by $d$, and let the desired index be $\equiv dm$. When any
\SourceLeaf{62}primitive root $a$ is taken as the base, let the index of the given number be $\equiv dn$. Then $m,n$ are coprime to $\frac{p-1}{d}$, or $t$. Now if $\varepsilon$ is a value of $\frac{dn}{dm}\,(\operatorname{mod.}p-1)$ and is also coprime to $p-1$, then $a^\varepsilon$ is a primitive root. Taking it as the base gives the number in question the index $dm$, as required (for $a^{\varepsilon dm}\equiv a^{dn}\equiv$ the given number). That $\frac{dn}{dm}\,(\operatorname{mod.}p-1)$ has values coprime to $p-1$ is proved as follows. This expression is equivalent to $\frac{n}{m}\,(\operatorname{mod.}\frac{p-1}{d})$, or $\frac{n}{m}\,(\operatorname{mod.}t)$; see Article 31, 2. All its values are coprime to $t$. For if a value $e$ had a common divisor with $t$, this divisor would also have to divide $me$, and therefore $n$, to which $me$ is congruent modulo $t$. This contradicts the hypothesis that $n$ is coprime to $t$. So when every prime divisor of $p-1$ also divides $t$, \emph{all} values of $\frac{n}{m}\,(\operatorname{mod.}t)$ are coprime to $p-1$, and their number is $=d$. But if $p-1$ has other prime divisors $f,g,h$, etc., that do not divide $t$, choose any value, writing $\frac{n}{m}\,(\operatorname{mod.}t)\equiv e$. Since $t,f,g,h$, etc., are all pairwise coprime, a number $\varepsilon$ can be found that is congruent modulo $t$ to $e$ and, modulo $f,g,h$, etc., to any numbers respectively coprime to them (Article 32). Such a number is divisible by no prime factor of $p-1$, and is therefore coprime to $p-1$, as required. Finally, the theory of combinations readily gives $=\frac{p-1\,.\,f-1\,.\,g-1\,.\,h-1.\ \mathrm{etc.}}{t\,.\,f\,.\,g\,.\,h\,.\,\mathrm{etc.}}$ for the number of such values. But to keep this digression from growing too long, we omit the proof, since it is not particularly needed for our purpose.

\begin{center}\emph{Bases suited to particular uses.}\end{center}

\Article{72}
Although the choice of a primitive root as the base is generally entirely arbitrary, some bases can sometimes offer particular advantages over others. In Table I we always took $10$ as the base when it was a primitive root. Otherwise we always chose the base so that the index of $10$ was as small as possible, \emph{that is,} $=\frac{p-1}{t}$, where $t$ denotes the exponent to which $10$ belongs. In Section VI we will show what this gains us, when the same table is put to other uses as well. But since some choice may still remain here, as the preceding article shows, we adopted a fixed rule: among all primitive roots meeting the requirement, we always chose the \emph{smallest} as the base. Thus for $p=73$, where $t=8$ and $d=9$, $a^\varepsilon$ has $\frac{72\,.\,2}{8\,.\,3}$, \emph{that is,} $6$ values, namely $5,14,20,28,39,40$. So we took the smallest, $5$, as the base.

\clearpage
%% ---- begin sections/third_section_73_93.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{63}
\begin{center}\emph{A method for finding primitive roots.}\end{center}

\Article{73}
Methods for finding primitive roots rely largely on trial. Comparing what we gave in Article 55 with what we will give below on solving the congruence $x^n\equiv1$ provides almost everything that direct methods can achieve. Euler admits, in \emph{Opusc. Analyt. T.} I, \emph{p.} 152, that finding these numbers seems extremely difficult, and that their nature must be counted among the deepest mysteries of numbers. But they can be determined quite readily by trial, as follows. With experience, one learns to shorten the lengthy work by various special devices; these are learned much faster through practice than through rules.

$1^{0}$. Take any number coprime to $p$ (we always use this letter for the modulus), say $a$. It usually shortens the calculation to choose as small a number as possible, \emph{for example} $2$. Determine its period (Article 46), \emph{that is,} the least residues of its powers, until a power $a^t$ is reached whose least residue is $1$\HistoricalNote{*)}{One readily sees that the powers themselves need not be known, since the least residue of each can easily be obtained from the least residue of the preceding power.}. If $t=p-1$, then $a$ is a primitive root.

$2^{0}$. But if $t<p-1$, take another number $b$ not contained in the period of $a$, and find its period in the same way. Denote the exponent to which $b$ belongs by $u$. It is easy to see that $u$ can neither equal $t$ nor be a proper divisor of it: in either case we would have $b^t\equiv1$, which is impossible, since the period of $a$ includes all numbers whose power with exponent $t$ is congruent to unity (Article 53). If $u$ is $=p-1$, then $b$ is a primitive root. If $u$ is not $=p-1$ but is a multiple of $t$, we have gained a number belonging to a larger exponent, and have moved closer to our aim of finding a number belonging to the \emph{largest} exponent. If $u$ is neither $=p-1$ nor a multiple of $t$, we can still find a number belonging to an exponent larger than $t,u$, namely the least common multiple of $t,u$. Let this be $=y$, and factor $y$ into two coprime factors $m,n$, one dividing $t$ and the other $u$\HistoricalNote{\ensuremath{\dagger})}{Article 18 readily shows how this can be done. Factor $y$ into distinct primes or powers of distinct primes. Each factor divides one of the numbers $t,u$, or both. Assign each to $t$ or $u$, according to which it divides; if it divides both, either assignment may be made. Let the product of those assigned to $t$ be $=m$, and the product of the rest $=n$. It is then easy to see that $m$ divides $t$, $n$ divides $u$, and $mn=y$.}. Now take the power with exponent $\frac{t}{m}$ of $a$, putting it $\equiv A$, and the
\SourceLeaf{64}power with exponent $\frac{u}{n}$ of $b$, putting it $\equiv B\,(\operatorname{mod.}p)$. The product $AB$ will be a number belonging to the exponent $n$. For $A$ clearly belongs to the exponent $m$, and $B$ to $n$. So the product $AB$ belongs to $mn$, since $m,n$ are coprime. This can be proved in exactly the same way as in Article 55, II.

$3^{0}$. If now $y=p-1$, then $AB$ is a primitive root. Otherwise, as before, another number not in the period of $AB$ must be used. This is either a primitive root, or belongs to an exponent larger than $y$, or at least allows us, as before, to find a number belonging to an exponent larger than $y$. Since the numbers obtained by repeating this operation belong to continually increasing exponents, we must eventually find one belonging to the \emph{largest} exponent, \emph{that is,} a primitive root, \emph{as required.}

\Needspace{7\baselineskip}
\Article{74}
An example will make these rules clearer. Let $p=73$, and seek a primitive root for it. First try $2$, whose period is

\[\setlength{\arraycolsep}{2.5pt}\begin{array}{@{}rrrrrrrrrrl@{}}
1.&2.&4.&8.&16.&32.&64.&55.&37.&1&\text{etc.}\\
0.&1.&2.&3.&4.&5.&6.&7.&8.&9&\text{etc.}
\end{array}\]

Since the power with exponent $9$ is already congruent to unity, $2$ is not a primitive root. Try another number not in the period of $2$, \emph{for example} $3$, whose period is

\[\setlength{\arraycolsep}{2.5pt}\begin{array}{@{}rrrrrrrrrrrrrl@{}}
1.&3.&9.&27.&8.&24.&72.&70.&64.&46.&65.&49.&1&\text{etc.}\\
0.&1.&2.&3.&4.&5.&6.&7.&8.&9.&10.&11.&12&\text{etc.}
\end{array}\]

So $3$ is not a primitive root either. But the least common multiple of the exponents to which $2,3$ belong, \emph{that is,} of $9,12$, is $36$. By the rules of the preceding article, this factors into $9$ and $4$. We must therefore raise $2$ to the power with exponent $\frac{9}{9}$, \emph{that is,} keep $2$ itself, and raise $3$ to the power with exponent $3$. Their product is $54$, which therefore belongs to the exponent $36$. Finally, calculating the period of $54$ and again trying a number not in it, \emph{for example} $5$, will show that this number is a primitive root.

\SourceLeaf{65}
\begin{center}\emph{Various theorems on periods and primitive roots.}\end{center}

\Article{75}
Before leaving this subject, we will give a few propositions whose simplicity seems to make them worth attention.

\emph{The product of all the terms in the period of any number is $\equiv1$ when their number, or the exponent to which the number belongs, is odd, and $\equiv-1$ when that exponent is even.}

\emph{Example.} For the modulus $13$, the period of $5$ consists of $1,5,12,8$, whose product is $480\equiv-1\,(\operatorname{mod.}13)$.

For the same modulus, the period of $3$ consists of $1,3,9$, whose product is $27\equiv1\,(\operatorname{mod.}13)$.

\emph{Proof.} Let the exponent to which the number belongs be $t$, and its index $\frac{p-1}{t}$. This is always possible with a suitable choice of base (Article 71). Then the index of the product of all terms of the period is

\[\equiv(1+2+3+\text{etc.}+t-1)\frac{p-1}{t}=\frac{(t-1)(p-1)}{2}\]

\emph{that is,} $\equiv0\,(\operatorname{mod.}p-1)$ when $t$ is odd, and $\equiv\frac{p-1}{2}$ when $t$ is even. Thus in the first case the product $\equiv1\,(\operatorname{mod.}p)$, and in the second $\equiv-1\,(\operatorname{mod.}p)$ (Article 62). \mbox{\emph{Q. E. D.}}

\Article{76}
If the number in the preceding theorem is a primitive root, its period includes all the numbers $1,2,3\mathpunct{.\,.\,.\,.\,.\,.}\,p-1$, whose product is therefore always $\equiv-1$ (for $p-1$ is always even, apart from the single case $p=2$, where $-1$ and $+1$ are equivalent). This elegant theorem, usually stated as follows: \emph{the product of all numbers smaller than a given prime, increased by unity, is divisible by that prime}, was first stated by Waring and attributed to Wilson, Esq., \emph{Meditt. algebr. Ed.} 3, \emph{p.} 380. But neither could prove it. Waring admits that the proof seems all the harder because no \emph{notation} can be devised to express a prime number. --- In our view, however, truths of this kind should be drawn from concepts rather than notations. Later La Grange gave a proof, \emph{Nouv. M\'em. de l'Ac. de Berlin,} 1771. It rests on considering
\SourceLeaf{66}the coefficients obtained by expanding the product

\[x+1.\,x+2.\,x+3\mathpunct{.\,.\,.\,.}\,x+p-1\]

\noindent Namely, if this product is put

\[\equiv x^{p-1}+Ax^{p-2}+Bx^{p-3}+\text{etc.}+Mx+N\]

\noindent the coefficients $A,B$, etc., $M$ will be divisible by $p$, while $N$ will be $=1.2.3\mathpunct{.\,.\,.\,.}\,p-1$. Now for $x=1$ the product is divisible by $p$, but is then $\equiv1+N\,(\operatorname{mod.}p)$. So $1+N$ must be divisible by $p$.

Finally, Euler gave a proof in \emph{Opusc. analyt. T.} I, \emph{p.} 329, agreeing with the one we have given here. If such men thought this theorem worth their consideration, we hope readers will not mind if we add another proof.

\Article{77}
When modulo $p$ the product of two numbers $a,b$ is congruent to unity, let us follow Euler in calling the numbers $a,b$ \emph{partners}. By the preceding section, every positive number smaller than $p$ has exactly one positive partner smaller than $p$. It is easy to prove that among $1,2,3\mathpunct{.\,.\,.\,.}\,p-1$, only $1$ and $p-1$ are their own partners. For numbers that are their own partners are roots of $xx\equiv1$, which, being of the second degree, cannot have more than two roots, \emph{that is,} any besides $1$ and $p-1$. Removing these, the remaining numbers $2.3\mathpunct{.\,.\,.\,.}\,p-2$ are paired off. Their product is therefore $\equiv1$, so the product of all the numbers $1,2,3\mathpunct{.\,.\,.}\,p-1$ is $\equiv p-1$, or $\equiv-1$. \mbox{\emph{Q. E. D.}}

\emph{For example,} for $p=13$ the numbers $2,3,4\mathpunct{.\,.\,.\,.}\,11$ are paired as follows: $2$ with $7$; $3$ with $9$; $4$ with $10$; $5$ with $8$; $6$ with $11$. Namely, $2.7\equiv1$; $3.9\equiv1$, etc. So $2.3.4\mathpunct{.\,.\,.\,.}\,11\equiv1$, and therefore $1.2.3\mathpunct{.\,.\,.\,.}\,12\equiv-1$.

\Needspace{9\baselineskip}
\Article{78}
Wilson’s theorem can be stated more generally as follows. \emph{The product of all numbers smaller than any given number $A$ and coprime to it is congruent modulo $A$ to unity, taken either negatively or positively.} Unity is to be taken negatively when $A$ has the form $p^m$ or $2p^m$, where $p$ denotes a
\SourceLeaf{67}prime other than $2$, and also when $A=4$; positively in every other case. The theorem as stated by Wilson is included in the first case. --- \emph{For example,} for $A=15$ the product of $1,2,4,7,8,11,13,14$ is $\equiv1\,(\operatorname{mod.}15)$. For brevity we give no proof. We only note that it can be carried out as in the preceding article, except that $xx\equiv1$ may have more than two roots, requiring some special considerations. A proof could also be obtained by considering indices, as in Article 75, together with what we will soon give on nonprime moduli.

\Needspace{8\baselineskip}
\Article{79}
We return to listing other propositions (Article 75).

\emph{The sum of all terms in the period of any number is $\equiv0$}, as in the example of Article 75, $1+5+12+8=26\equiv0\,(\operatorname{mod.}13)$.

\emph{Proof.} Let the number whose period is in question be $=a$, and the exponent to which it belongs $=t$. The sum of all terms of the period is then
\[\equiv1+a+aa+a^3+\text{etc.}+a^{t-1}\equiv\frac{a^t-1}{a-1}\,(\operatorname{mod.}p)\]
But $a^t-1\equiv0$, so this sum is always $\equiv0$ (Article 22), unless $a-1$ is divisible by $p$, or $a\equiv1$. We must therefore exclude this case if we wish to call even a single term a \emph{period}.

\Article{80}
\emph{The product of all primitive roots is $\equiv1$}, with the single exception $p=3$, when there is just one primitive root, $2$.

\emph{Proof.} With any primitive root taken as the base, the indices of all primitive roots are the numbers coprime to $p-1$ and smaller than it. The sum of these numbers, \emph{that is,} the index of the product of all primitive roots, is $\equiv0\,(\operatorname{mod.}p-1)$, so the product $\equiv1\,(\operatorname{mod.}p)$. For if $k$ is coprime to $p-1$, clearly $p-1-k$ is also coprime to $p-1$. Thus the numbers coprime to $p-1$ pair off into sums divisible by $p-1$. (But $k$ can never equal $p-1-k$, apart from the case $p-1=2$, or $p=3$, which we have excluded: in every other case $\frac{p-1}{2}$ is clearly not coprime to $p-1$.)

\SourceLeaf{68}
\Article{81}
\emph{The sum of all primitive roots is either} $\equiv0$ (when $p-1$ is divisible by a \emph{square}) \emph{or $\equiv\pm1\,(\mathit{mod.}p)$} (when $p-1$ is a product of distinct primes; take the positive sign if their number is even and the negative sign if it is odd).

\emph{Examples.} $1^{0}$ For $p=13$, the primitive roots are $2,6,7,11$, whose sum is $26\equiv0\,(\operatorname{mod.}13)$.

$2^{0}$ For $p=11$, the primitive roots are $2,6,7,8$, whose sum is $23\equiv+1\,(\operatorname{mod.}11)$.

$3^{0}$ For $p=31$, the primitive roots are $3,11,12,13,17.\,21,22,24$, whose sum is $123\equiv-1\,(\operatorname{mod.}31)$.

\emph{Proof.} We showed above (Article 55, II) that if $p-1$ is $=a^{\alpha}b^{\beta}c^{\gamma}$, etc. (where $a,b,c$, etc., denote distinct primes), and $A,B,C$, etc., are any numbers belonging respectively to the exponents $a^{\alpha},b^{\beta},c^{\gamma}$, etc., all products $ABC$, etc., are primitive roots. It is also easy to prove that every primitive root can be represented by such a product, and in only one way\HistoricalNote{*)}{Determine the numbers $\mathfrak{a},\mathfrak{b},\mathfrak{c}$, etc., so that $\mathfrak{a}\equiv1\,(\operatorname{mod.}a^{\alpha})$ and $\equiv0\,(\operatorname{mod.}b^{\beta}c^{\gamma}\text{etc.})$; $\mathfrak{b}\equiv1\,(\operatorname{mod.}b^{\beta})$ and $\equiv0\,(\operatorname{mod.}a^{\alpha}c^{\gamma}\text{etc.})$, etc. (see Article 32). Then $\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\text{etc.}\equiv1\,(\operatorname{mod.}p-1)$ (Article 19). Now if any primitive root $r$ is to be represented by a product $ABC$, etc., take $A\equiv r^{\mathfrak{a}},B\equiv r^{\mathfrak{b}},C\equiv r^{\mathfrak{c}}$, etc. Then $A$ belongs to the exponent $a^{\alpha}$, $B$ to the exponent $b^{\beta}$, etc. The product of all $A,B,C$, etc., is $\equiv r\,(\operatorname{mod.}p)$. Finally, it is easy to see that $A,B,C$, etc., cannot be determined in any other way.}.

So these products can take the place of the primitive roots themselves. Since in these products every value of $A$ must be combined with every value of $B$, etc., the sum of all the products equals the product of the sum of all values of $A$, the sum of all values of $B$, the sum of all values of $C$, etc., as is known from the theory of combinations. Denote all values of $A$; $B$, etc., by $A,A^{\prime},A^{\prime\prime}$, etc.; $B,B^{\prime},B^{\prime\prime}$, etc., etc. Then the sum of all primitive roots
\[\equiv(A+A^{\prime}+\text{etc.})(B+B^{\prime}+\text{etc.})\text{etc.}\]
Now I say that if the exponent $\alpha$ is $=1$, the sum $A+A^{\prime}+A^{\prime\prime}+\text{etc.}$ will be $\equiv-1\,(\operatorname{mod.}p)$; but if $\alpha$ is $>1$, this sum will be $\equiv0$. The same applies to the other exponents $\beta,\gamma$, etc. Once this is proved, the truth of our theorem will
\SourceLeaf{69}be evident. For when $p-1$ is divisible by a square, one of the exponents $\alpha,\beta,\gamma$, etc., exceeds unity. So one of the factors whose product is congruent to the sum of all primitive roots is $\equiv0$, and therefore so is the product itself. But when $p-1$ is divisible by no square, all the exponents $\alpha,\beta,\gamma$, etc., are $=1$. The sum of all primitive roots is then congruent to a product with as many factors, each $\equiv-1$, as there are numbers $a,b,c$, etc. It is therefore $\equiv\pm1$, according to whether their number is even or odd. The claims are proved as follows.

$1^{0}$. When $\alpha=1$ and $A$ is a number belonging to the exponent $a$, the other numbers belonging to this exponent are $A^2,A^3\GaussFourDots A^{a-1}$. But
\[1+A+A^2+A^3\GaussFourDots+A^{a-1}\]
is the sum of a complete period, and therefore $\equiv0$ (Article 79). So
\[A+A^2+A^3\GaussFourDots+A^{a-1}\equiv-1\]

$2^{0}$. But when $\alpha>1$ and $A$ is a number belonging to the exponent $a^{\alpha}$, the other numbers belonging to this exponent are obtained by removing from $A^2,A^3,A^4\GaussFourDots A^{a^{\alpha}-1}$ the terms $A^a,A^{2a},A^{3a}$, etc.; see Article 53. Their sum is therefore
\[\equiv1+A+A^2\GaussFourDots+A^{a^{\alpha}-1}-(1+A^a+A^{2a}\GaussFourDots+A^{a^{\alpha}-a})\]
\emph{that is,} congruent to the difference of two periods, and thus $\equiv0$. \mbox{\emph{Q. E. D.}}

\begin{center}\emph{Moduli that are powers of primes.}\end{center}

\Article{82}
Everything given so far rests on the assumption that the modulus is prime. We still have to consider the case where a composite number is taken as the modulus. But the properties here are neither as elegant as in the previous case, nor do they require subtle devices to find them. Rather, almost everything can be drawn simply from applying the preceding principles. Going through every detail would therefore be unnecessary and tedious. So we will briefly give what this case shares with the previous one and what is particular to it.

\SourceLeaf{70}
\Needspace{10\baselineskip}
\Article{83}
The propositions of Articles 45–48 have already been proved in general. But the proposition of Article 49 must be modified as follows:

\emph{If $f$ denotes how many numbers are coprime to $m$ and smaller than $m$, that is, if $f=\phi m$ (Article 38), the exponent $t$ of the lowest power of a given number $a$ coprime to $m$ that is congruent to unity modulo $m$ is either $=f$ or a proper divisor of that number.}

The proof in Article 49 also applies here if we replace $p$ everywhere by $m$, $p-1$ by $f$, and the numbers $1,2,3,\GaussFourDots p-1$ by the numbers coprime to $m$ and smaller than $m$. We therefore refer the reader there. The other proofs mentioned there (Articles 50, 51) cannot be applied to this case without considerable complications. --- But for the following propositions, Article 52 onward, a major difference appears between moduli that are powers of primes and those divisible by several primes. So we will consider moduli of the first kind separately.

\Article{84}
If the modulus $m=p^n$, where $p$ is prime, then $f=p^{n-1}(p-1)$ (Article 38). Applying the investigations of Articles 53, 54 to this case, with the changes prescribed in the preceding article, shows that everything proved there also holds here, provided we have first proved that a congruence of the form $x^t-1\equiv0\,(\operatorname{mod.}p^n)$ cannot have more than $t$ different roots. For a prime modulus we derived this from the more general proposition of Article 43. But that proposition, in its full extent, holds only for prime moduli, and so cannot be applied here. Nevertheless, we will prove the proposition for this particular case by a special method. Below, in Section VIII, we will show how to reach the same result more easily.

\Article{85}
We set out to prove the following theorem:

\emph{If the greatest common divisor of $t$ and $p^{n-1}(p-1)$ is $e$, the congruence $x^t\equiv1\,(\mathit{mod.}p^n)$ has $e$ different roots.}

Let $e=kp^{\nu}$, where $k$ does not contain the factor $p$, and therefore divides $p-1$.
\SourceLeaf{71}Then the congruence $x^t\equiv1$ has, modulo $p$, exactly $k$ different roots. Denote these by $A,B,C$, etc. Any root of the same congruence modulo $p^n$ must be congruent modulo $p$ to one of $A,B,C$, etc. We will now show that $x^t\equiv1.\,(\operatorname{mod.}p^n)$ has $p^{\nu}$ roots congruent to $A$, as many congruent to $B$, etc., modulo $p$. The total number of roots will then be $kp^{\nu}$, or $e$, as asserted. We will arrange the proof as follows. \emph{First,} we show that if $\alpha$ is a root congruent to $A$ modulo $p$, then

\[\alpha+p^{n-\nu},\ \alpha+2p^{n-\nu},\ \alpha+3p^{n-\nu},\mathinner{.\,.\,.\,.}\alpha+(p^{\nu}-1)p^{n-\nu}\]

are also roots. \emph{Second,} among numbers congruent to $A$ modulo $p$, no numbers besides those of the form $\alpha+hp^{n-\nu}$ (where $h$ is any integer) can be roots. This clearly gives $p^{\nu}$ different roots and no more. The same holds for roots congruent to each of $B,C$, etc. \emph{Third,} we show how a root congruent to $A$ modulo $p$ can always be found.

\Needspace{10\baselineskip}
\Article{86}
\textsc{Theorem.} \emph{If, as in the preceding article, $t$ is divisible by $p^{\nu}$ but not by $p^{\nu+1}$, then}

\[\begin{aligned}
(\alpha+hp^{\mu})^t-\alpha^t&\equiv0\,(mod.p^{\mu+\nu}),\\
&\textit{but}\ \equiv\alpha^{t-1}hp^{\mu}t\,(mod.p^{\mu+\nu+1})
\end{aligned}\]

The latter part of the theorem does not hold when both $p=2$ and $\mu=1$.

We could prove this theorem by expanding the power of the binomial and showing that every term after the second is divisible by $p^{\mu+\nu+1}$. But examining the denominators of the coefficients leads to some complications, so we prefer the following method.

\emph{First} suppose $\mu>1$ and $\nu=1$. Because

\[x^t-y^t=(x-y)(x^{t-1}+x^{t-2}y+x^{t-3}y^2+\text{etc.}+y^{t-1})\]

we have

\[\begin{aligned}
(\alpha+hp^{\mu})^t-\alpha^t={}&hp^{\mu}((\alpha+hp^{\mu})^{t-1}\\
&+(\alpha+hp^{\mu})^{t-2}\alpha+\text{etc.}+\alpha^{t-1})
\end{aligned}\]

But $\alpha+hp^{\mu}\equiv\alpha\,(\operatorname{mod.}p^2)$,
\SourceLeaf{72}so each term $(\alpha+hp^{\mu})^{t-1}$, $(\alpha+hp^{\mu})^{t-2}\alpha$, etc., is $\equiv\alpha^{t-1}(\operatorname{mod.}p^2)$. Thus their sum is $\equiv t\alpha^{t-1}(\operatorname{mod.}p^2)$, or of the form $t\alpha^{t-1}+Vp^2$, where $V$ is some number. Hence $(\alpha+hp^{\mu})^t-\alpha^t$ has the form

\[\begin{aligned}
&\alpha^{t-1}hp^{\mu}t+Vhp^{\mu+2},\\
&\textit{that is,}\ \equiv\alpha^{t-1}hp^{\mu}t(\operatorname{mod.}p^{\mu+2})\quad\text{and}\ \equiv0\,(\operatorname{mod.}p^{\mu+1}).
\end{aligned}\]

\noindent So the theorem is proved in this case.

Now if the theorem failed for other values of $\nu$, still with $\mu>1$, there would necessarily be a boundary up to which it was always true and beyond which it was false. Let the smallest value of $\nu$ for which it is false be $=\varphi$. We readily see that if $t$ is divisible by $p^{\varphi-1}$ but not by $p^{\varphi}$, the theorem is still true, but becomes false when $t$ is replaced by $tp$. So we have

\[\begin{aligned}
(\alpha+hp^{\mu})^t&\equiv\alpha^t+\alpha^{t-1}hp^{\mu}t(\operatorname{mod.}p^{\mu+\varphi})\\
&\text{or}\ =\alpha^t+\alpha^{t-1}hp^{\mu}t+up^{\mu+\varphi}
\end{aligned}\]

\noindent where $u$ is an integer. But since the theorem is already proved for $\nu=1$, we have

\[\begin{aligned}
(\alpha^t+\alpha^{t-1}hp^{\mu}t+up^{\mu+\varphi})^p\equiv{}&\alpha^{tp}+\alpha^{tp-1}hp^{\mu+1}t\\
&+\alpha^{tp-t}up^{\mu+\varphi+1}\,(\operatorname{mod.}p^{\mu+\varphi+1})
\end{aligned}\]

\noindent and therefore also

\[(\alpha+hp^{\mu})^{tp}\equiv\alpha^{tp}+\alpha^{tp-1}hp^{\mu}tp\,(\operatorname{mod.}p^{\mu+\varphi+1})\]

\noindent \emph{that is,} the theorem is true even when $t$ is replaced by $tp$, \emph{that is,} for $\nu=\varphi$, contrary to the hypothesis. Thus the theorem is true for all values of $\nu$.

\Needspace{10\baselineskip}
\Article{87}
The case $\mu=1$ remains. By a method entirely like the one used in the preceding article, without the binomial theorem, we can show that

\[\begin{aligned}
(\alpha+hp)^{t-1}&\equiv\alpha^{t-1}+\alpha^{t-2}(t-1)hp\quad(\operatorname{mod.}p^2)\\
\alpha(\alpha+hp)^{t-2}&\equiv\alpha^{t-1}+\alpha^{t-2}(t-2)hp\\
\alpha\alpha(\alpha+hp)^{t-3}&\equiv\alpha^{t-1}+\alpha^{t-2}(t-3)hp\\
\text{etc.}\quad&
\end{aligned}\]

\noindent so their sum, since the number of terms $=t$, is

\SourceLeaf{73}
\[\equiv t\alpha^{t-1}+\tfrac{(t-1)t}{2}\alpha^{t-2}hp(\operatorname{mod.}p^2)\]

Since $t$ is divisible by $p$, $\dfrac{(t-1)t}{2}$ is also divisible by $p$ in every case except $p=2$, as already noted in the preceding article. In the other cases $\tfrac{(t-1)t}{2}\alpha^{t-2}hp\equiv0\,(\operatorname{mod.}p^2)$, so that sum is also $\equiv t\alpha^{t-1}(\operatorname{mod.}p^2)$, as in the preceding article. The rest of the proof proceeds exactly as there.

We therefore conclude in general, with the single exception $p=2$, that

\[(\alpha+hp^{\mu})^t\equiv\alpha^t(\operatorname{mod.}p^{\mu+\nu})\]

\noindent and $(\alpha+hp^{\mu})^t\ \textit{not}\equiv\alpha^t$ for any modulus that is a higher power of $p$ than $p^{\mu+\nu}$, provided $h$ is not divisible by $p$ and $p^{\nu}$ is the highest power of $p$ dividing $t$.

The first and second propositions we set out to prove in Article 85 follow at once:

\emph{first,} if $\alpha^t\equiv1$, then also $(\alpha+hp^{n-\nu})^t\equiv1\,(\operatorname{mod.}p^n)$;

\emph{second,} suppose a number $\alpha^{\prime}$, congruent to $A$ and therefore also to $\alpha$ modulo $p$, but not congruent to the latter modulo $p^{n-\nu}$, satisfied $x^t\equiv1\,(\operatorname{mod.}p^n)$. Put $\alpha^{\prime}$ equal to $=\alpha+lp^{\lambda}$, with $l$ not divisible by $p$. Then $\lambda<n-\nu$, and $(\alpha+lp^{\lambda})^t$ is congruent modulo $p^{\lambda+\nu}$ to $\alpha^t$, but not modulo $p^n$, which is a higher power. So $\alpha^{\prime}$ cannot be a root of $x^t\equiv1$.

\Article{88}
The \emph{third} task was to find a root of $x^t\equiv1\,(\operatorname{mod.}p^n)$ congruent to $A$. Here we show only how this can be done if a root of the same congruence modulo $p^{n-1}$ is already known. This clearly suffices: starting with the modulus $p$, for which $A$ is a root, we can pass to the modulus $p^2$ and then to every successive power.

So let $\alpha$ be a root of $x^t\equiv1\,(\operatorname{mod.}p^{n-1})$, and seek a root of the same congruence modulo $p^n$. Put this root $=\alpha+hp^{n-\nu-1}$; the preceding article shows that it must have this form. (The case $\nu=n-1$
\SourceLeaf{74}will be considered separately later; $n-1$ cannot be exceeded by $\nu$.) We must therefore have

\[(\alpha+hp^{n-\nu-1})^t\equiv1(\operatorname{mod.}p^{n-1})\]

\noindent But\hfill $(\alpha+hp^{n-\nu-1})^t\equiv\alpha^t+\alpha^{t-1}htp^{n-\nu-1}\,(\operatorname{mod.}p^n)$\hfill\mbox{}

\noindent So if $h$ is chosen so that $1\equiv\alpha^t+\alpha^{t-1}htp^{n-\nu-1}\,(\operatorname{mod.}p^n)$, or, since by hypothesis $1\equiv\alpha^t(\operatorname{mod.}p^{n-1})$ and $t$ is divisible by $p^{\nu}$, so that $\dfrac{\alpha^t-1}{p^{n-1}}+\alpha^{t-1}h\dfrac{t}{p^{\nu}}$ is divisible by $p$, the requirement is met. The preceding section shows that this is always possible, since we assume here that $t$ cannot be divided by a power of $p$ higher than $p^{\nu}$, and so $\alpha^{t-1}\dfrac{t}{p^{\nu}}$ is coprime to $p$.

But if $\nu=n-1$, \emph{that is,} $t$ is divisible by $p^{n-1}$ or even by a higher power of $p$, every value $A$ satisfying $x^t\equiv1$ modulo $p$ also satisfies it modulo $p^n$. For let $t=p^{n-1}\tau$; then $t\equiv\tau(\operatorname{mod.}p-1)$. Since $A^t\equiv1\,(\operatorname{mod.}p)$, we therefore also have $A^{\tau}\equiv1\,(\operatorname{mod.}p)$. Put $A^{\tau}=1+hp$; then $A^t=(1+hp)^{p^{n-1}}\equiv1(\operatorname{mod.}p^n)$ by Article 87.

\Article{89}
Everything derived in Article 57 onward with the help of the theorem that $x^t\equiv1$ cannot have more than $t$ different roots also holds for a modulus that is a power of a prime. If we call the numbers belonging to the exponent $p^{n-1}(p-1)$ \emph{primitive roots}, or equivalently the numbers whose periods contain all numbers not divisible by $p$, primitive roots exist here too. Everything given above on indices and their use, and on solving $x^t\equiv1$, can also be applied here. Since there are no difficulties in doing so, repeating everything from the beginning would be unnecessary. We have also shown how to derive the roots of $x^t\equiv1$ modulo $p^n$ from those of the same congruence modulo $p$. But we must add a few things about moduli that are powers of 2, since they were excluded above.

\Needspace{12\baselineskip}
\begin{center}\emph{Moduli that are powers of two.}\end{center}

\Article{90}
\emph{If a power of 2 higher than the second, say $2^n$, is taken as the modulus, the power with exponent $2^{n-2}$ of any odd number is congruent to unity.}
\SourceLeaf{75}\emph{For example,} $3^8=6561\equiv1\,(\operatorname{mod.}32)$.

Every odd number has one of the forms $1+4h$ or $-1+4h$, so the proposition follows at once from the theorem of Article 86.

Since the exponent to which any odd number belongs modulo $2^n$ must divide $2^{n-2}$, it belongs to one of $1,2,4,8\mathinner{.\,.\,.\,.}2^{2n-2}$. Which one can be decided easily as follows. Let the given number be $=4h\pm1$, and the exponent of the highest power of 2 dividing $h$ be $=m$ (which may also be $=0$, namely when $h$ is odd). Then the exponent to which the given number belongs is $=2^{n-m-2}$, provided $n>m+2$. But if $n=$ or $<m+2$, the given number is $\equiv\pm1$, and so belongs either to the exponent 1 or to the exponent 2. For a number of the form $\pm1+2^{m+2}k$ (equivalent to $4h\pm1$), raised to the power with exponent $2^{n-m-2}$, is congruent to unity modulo $2^n$, but is not when raised to a power whose exponent is a lower power of 2. This follows readily from Article 86. So any number of the form $8k+3$ or $8k+5$ belongs to the exponent $2^{n-2}$.

\Article{91}
Thus there are no \emph{primitive roots} here in the sense used above: no numbers whose periods include all numbers smaller than the modulus and coprime to it. Yet an analogue is easy to see. A power of a number of the form $8k+3$ with odd exponent is always of the form $8k+3$, while one with even exponent is always of the form $8k+1$. So no power can have the form $8k+5$ or $8k+7$. Now the period of a number of the form $8k+3$ contains $2^{n-2}$ different terms, each of the form $8k+3$ or $8k+1$, and there are no more than $2^{n-2}$ such numbers smaller than the modulus. Thus every number of the form $8k+1$ or $8k+3$ is congruent modulo $2^n$ to some power of any number of the form $8k+3$. Similarly, the period of a number of the form $8k+5$ can be shown to contain all numbers of the forms $8k+1$ and $8k+5$. So if a number of the form $8k+5$ is taken as the base, all numbers of the forms $8k+1$ and $8k+5$, taken positively, and all numbers of the forms $8k+3$ and $8k+7$, taken negatively, acquire real indices. Indices congruent modulo $2^{n-2}$ must here be treated as equivalent. This is how to understand our Table I, where for the moduli 16, 32 and 64
\SourceLeaf{76}(no table is needed for the modulus $8$) we always took $5$ as the base. \emph{For example,} the number $19$, which is of the form $8n+3$ and must therefore be taken \emph{negatively}, has, for the modulus $64$, the index $7$. This means $5^7\equiv-19\,(\operatorname{mod.}64)$.

But numbers of the forms $8n+1$, $8n+5$, taken negatively, and those of the forms $8n+3$, $8n+7$, taken positively, would have to be assigned imaginary indices, so to speak. Introducing these reduces the calculation of indices to a very simple algorithm. But a fully rigorous treatment would take us too far afield, so we leave it for another occasion, when we may undertake a fuller account of the theory of imaginary quantities. In our view, no one has yet reduced that theory to clear concepts. Those with experience will readily find this algorithm for themselves. Those with less practice can still use the table just as people use logarithms without knowing recent authors’ discussions of imaginary \emph{logarithms}, provided they have a good grasp of the principles established above.

\begin{center}\small\emph{Moduli composed of several primes.}\end{center}

\Article{92}
For a modulus composed of several primes, almost everything about residues of powers can be derived from the general theory of congruences. But below we will show more fully how to reduce any congruence for such a modulus to congruences whose moduli are prime or powers of primes, so we need not spend much time on this here. We only note that the very fine property holding for the other moduli, namely that there always exist numbers whose periods include all numbers coprime to the modulus, fails here. There is just one exception: when the modulus is twice a prime or twice a power of a prime.
For if the modulus $m$ is put in the form $A^aB^bC^c$, etc., where $A,B,C$, etc., are distinct primes, and $A^{a-1}(A-1)$ is denoted by $\alpha$, $B^{b-1}(B-1)$ by $\beta$, etc., and finally $z$ is coprime to $m$, then $z^{\alpha}\equiv1\,(\operatorname{mod.}A^a)$. $z^{\beta}\equiv1\,(\operatorname{mod.}B^b)$, etc. So if $\mu$ is the least common multiple of $\alpha,\beta,\gamma$, etc., then $z^{\mu}\equiv1$ for all the moduli $A^a,B^b$, etc., and therefore also modulo $m$, their product. But except when $m$ is twice a prime or twice a power of a prime, the least common multiple of $\alpha,\beta,\gamma$, etc., is smaller than their product, since $\alpha,\beta,\gamma$, etc., cannot be pairwise coprime, but certainly have the common divisor $2$. So no number’s
\SourceLeaf{77}period can contain as many terms as there are numbers coprime to the modulus and smaller than it, since their number equals the product of $\alpha,\beta,\gamma$, etc. Thus, \emph{for example,} for $m=1001$ any number coprime to $m$, raised to the power with exponent $60$, is congruent to unity, since $60$ is a common multiple of $6,10,12$. --- But the case where the modulus is twice a prime or twice a power of a prime is entirely similar to the case of a prime or a power of a prime.

\Article{93}
We have already mentioned here and there the writings in which other mathematicians treated the subject of this section. But readers wanting some matters explained more fully than our wish for brevity allowed are referred particularly to the following papers by Euler. They are especially recommended for the clarity in which this great man always excelled above all others.

\emph{Theoremata circa residua ex divisione potestatum relicta Comm. nov. Petr. T.} VII, \emph{p.} 49 onward.

\emph{Demonstrationes circa residua ex divisione potestatum per numeros primos resultantia.}\par
\hspace*{\parindent}\emph{Ibid. T.} XVIII, \emph{p.} 85 onward.

To these may be added \emph{Opusculorum analyt. T.} I, papers 5 and 8.

\begin{center}\rule{.28\linewidth}{.25pt}\end{center}

\clearpage
\pdfbookmark[0]{Fourth section: Articles 94–152}{en-fourth_section_94_111}\hypertarget{en-fourth_section_94_111}{}\zlabel{en-fourth_section_94_111}
%% ---- begin sections/fourth_section_94_111.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{78}\begin{center}
{\Large FOURTH SECTION}\par\bigskip
{\small ON}\par\bigskip
{\Large CONGRUENCES OF THE SECOND DEGREE.}
\end{center}

\begin{center}\rule{.09\linewidth}{.25pt}\end{center}

\Needspace{10\baselineskip}
\begin{center}\small\emph{Quadratic residues and nonresidues.}\end{center}

\Article{94}

{\rightskip=0pt plus 3em
\textsc{Theorem.} \emph{For any number $m$ taken as modulus, among the numbers \mbox{$0,1,2,3....m-1$}, at most $\tfrac12m+1$ can be congruent to a square when $m$ is even, and at most $\tfrac12m+\tfrac12$ when $m$ is odd.}\par}

\emph{Proof.} Since the squares of congruent numbers are congruent, any number that can be congruent to a square will also be congruent to a square whose root is $<m$. So it is enough to consider the least residues of the squares $0,1,4,9....(m-1)^2$. But we readily see that $(m-1)^2\equiv1$, $(m-2)^2\equiv2^2$, $(m-3)^2\equiv3^2$, etc. Thus, when $m$ is even, the squares $(\tfrac12m-1)^2$ and $(\tfrac12m+1)^2$, $(\tfrac12m-2)^2$ and $(\tfrac12m+2)^2$, etc. have the same least residues; when $m$ is odd, the squares $(\tfrac12m-\tfrac12)^2$ and $(\tfrac12m+\tfrac12)^2$, $(\tfrac12m-\tfrac32)^2$ and $(\tfrac12m+\tfrac32)^2$, etc. are congruent. So no numbers other than those congruent to one of the squares $0,1,4,9....(\tfrac12m)^2$ can be congruent to a square when $m$ is even; when it is odd, every number congruent to a square must be congruent to one of $0,1,4,9....(\tfrac12m-\tfrac12)^2$. There are therefore at most $\tfrac12m+1$ distinct least residues in the first case, and $\tfrac12m+\tfrac12$ in the second. \mbox{\emph{Q. E. D.}}

\emph{Example.} Modulo $13$, the squares of the numbers $0,1,2,3...6$ have the least residues $0,1,4,9,3,12,10$; after these, the same residues \SourceLeaf{79}recur in reverse order, $10,12,3$, etc. So any number congruent to none of these residues, or equivalently congruent to one of $2,5,6,7.\ 8,11$, cannot be congruent to a square.

Modulo $15$ we find the residues $0,1,4,9,1,10,6,4$, after which the same residues recur in reverse order. Here the number of residues that can be congruent to a square is even smaller than $\tfrac12m+\tfrac12$, since they are $0,1,4,6,9,10$. The numbers $2,3,5,7,8,11,12,13,14$, and those congruent to any one of them, cannot be congruent to a square modulo $15$.

\Article{95}
It follows that, for any modulus, all numbers can be divided into two classes: one contains the numbers that can be congruent to a square, and the other those that cannot. We will call the former \emph{quadratic residues of the number taken as modulus}\HistoricalNote{*)}{Strictly speaking, we are using the genitive here in a different sense from before. We should say that $r$ is a residue of the square $aa$ modulo $m$ when $r\equiv aa\,(\operatorname{mod.}m)$; but for brevity, throughout this section we call \emph{$r$} a quadratic residue \emph{of $m$ itself}, without any risk of ambiguity. From now on we will not use the word \emph{residue} to mean a congruent number, except when speaking of \emph{least} residues, where no doubt can arise.}, and the latter its \emph{quadratic nonresidues}, or simply \emph{residues} and \emph{nonresidues} whenever there is no risk of ambiguity. It is enough to classify all the numbers $0,1,2\ldots m-1$, since congruent numbers must belong to the same class.

In this investigation too, we will begin with prime moduli; this is to be understood even when we do not say so explicitly. The prime number $2$ must, however, be excluded: we will consider only \emph{odd} primes.

\Needspace{10\baselineskip}
\begin{center}\small\emph{When the modulus is prime, there are as many residues smaller than it as nonresidues.}\end{center}

\Article{96}
\emph{Taking the prime number $p$ as modulus, half the numbers $1,2,3\GaussFourDots p-1$ are quadratic residues, and the rest are nonresidues; that is, there are $\tfrac12(p-1)$ residues and just as many nonresidues.}

For it is easy to prove that all the squares $1,4,9\ldots\tfrac14(p-1)^2$ are incongruent. If $rr\equiv r^{\prime}r^{\prime}(\operatorname{mod.}p)$ were possible with the numbers $r,r^{\prime}$ unequal and no greater than $\tfrac12(p-1)$, then, taking $r>r^{\prime}$, as we may, $(r-r^{\prime})(r+r^{\prime})$ would be positive and \SourceLeaf{80}divisible by $p$. But both factors $r-r^{\prime}$ and $r+r^{\prime}$ are smaller than $p$, so this assumption is impossible (Article 13). Thus there are $\tfrac12(p-1)$ quadratic residues among the numbers $1,2,3\GaussFourDots p-1$. There cannot be more, since adding the residue $0$ gives $\tfrac12(p+1)$, and the total number of residues cannot exceed this. So the remaining numbers are nonresidues, and their number is $=\tfrac12(p-1)$.

Since zero is always a residue, we exclude it and numbers divisible by the modulus from these investigations. This case needs no explanation and would only spoil the neatness of the theorems. For the same reason we have excluded the modulus $2$.

\Article{97}
Several results that we will present in this section can also be derived from the principles of the previous section. Since it is useful to examine the same truth by different methods, we will show this connection. We readily see that all numbers congruent to a square have \emph{even} indices, while those that cannot be congruent to any square have odd indices. Since $p-1$ is even, there are as many even indices as odd ones, namely $\tfrac12(p-1)$, and therefore as many residues as nonresidues.

\emph{Examples.}\quad The residues for the following moduli are
\begin{center}
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
$3$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1.$\\
$5$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1,4.$\\
$7$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1,2,4.$\\
$11$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1,3,4,5,9.$\\
$13$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1.3.4,9,10,12.$\\
$17$ & $\GaussFourDots,$ & $1,2,4,8,9,13,15,16.$\\
\multicolumn{3}{c}{etc.}
\end{tabular}
\end{center}
The other numbers smaller than these moduli are nonresidues.

\Needspace{10\baselineskip}
\begin{center}\small\emph{Whether a composite number is a residue or a nonresidue of a given prime depends on its factors.}\end{center}

\Article{98}
\textsc{Theorem.}\quad \emph{The product of two quadratic residues of the prime number $p$ is a residue; the product of a residue and a nonresidue is a nonresidue; and the product of two nonresidues is a residue.}

\SourceLeaf{81}\emph{Proof.}\quad I.\quad Let $A,B$ be residues arising from the squares $aa,bb$, so that $A\equiv aa$, $B\equiv bb$. Their product $AB$ is congruent to the square of $ab$, and is therefore a residue.

II.\quad When $A$ is a residue, say $\equiv aa$, and $B$ is a nonresidue, $AB$ is a nonresidue. For suppose, if possible, that $AB\equiv kk$, and let $\frac{k}{a}\,(\mathrm{mod.}\,p)\equiv b$. Then $aaB\equiv aabb$, so $B\equiv bb$: that is, $B$ is a residue, contrary to the hypothesis.

\emph{Another proof.}\quad Multiply all the residues among $1,2,3\GaussFourDots p-1$ (whose number is $=\tfrac12(p-1)$) by $A$. All the products are quadratic residues, and they are all incongruent. If we now multiply the nonresidue $B$ by $A$, the product will be congruent to none of those already obtained. If it were a residue, there would therefore be $\tfrac12(p+1)$ incongruent residues, not yet including the residue $0$, contrary to Article 96.

III.\quad Let $A,B$ be nonresidues. Multiply all the residues among $1,2,3\GaussFourDots p-1$ by $A$; we obtain $\tfrac12(p-1)$ mutually incongruent nonresidues (II). The product $AB$ cannot be congruent to any of them; so if it were a nonresidue, there would be $\tfrac12(p+1)$ mutually incongruent nonresidues, contrary to Article 96. So the product, etc. \mbox{\emph{Q. E. D.}}

These theorems follow still more easily from the principles of the previous section. The indices of residues are always even, and those of nonresidues odd; so the index of the product of two residues or of two nonresidues is even, and the product itself is a residue. In contrast, the index of the product of a residue and a nonresidue is odd, so the product itself is a nonresidue.

Both methods of proof can also be used for the following theorems: \emph{The value of the expression $\frac{a}{b}\,(\mathit{mod.}\,p)$ is a residue when the numbers $a,b$ are both residues or both nonresidues; it is a nonresidue when one of the numbers $a,b$ is a residue and the other a nonresidue.} These also follow by reversing the preceding theorems.

\Article{99}
In general, a product of any number of factors is a residue both when all the factors are residues and when an even number of them are nonresidues. When an odd number of the factors are nonresidues, the product is a nonresidue. So we can readily decide \SourceLeaf{82}whether a composite number is a residue if we know the character of each of its factors. For this reason, we have included only prime numbers in Table II. The table is arranged as follows. The moduli are placed in the margin\HistoricalNote{*)}{We will soon show how we can also dispense with composite moduli.}, and the successive prime numbers in the body of the table. When one of these primes is a residue of a modulus, a short line is placed in the corresponding space; when the prime is a nonresidue of the modulus, that space is left empty.

\Needspace{10\baselineskip}
\begin{center}\small\emph{Composite moduli.}\end{center}

\Article{100}
Before moving on to more difficult matters, we must add a few observations about nonprime moduli.

If, for a prime number $p$, a power $p^n$ is taken as modulus (where we assume that $p$ is not $2$), half the numbers not divisible by $p$ and smaller than the modulus are residues, and half are nonresidues; that is, the number of each is $=\tfrac12(p-1)p^{n-1}$.

For if $r$ is a residue, it is congruent to a square whose root does not exceed half the modulus; see Article 94. We readily see that there are $\tfrac12(p-1)p^{n-1}$ numbers not divisible by $p$ and smaller than half the modulus. It remains to prove that their squares are all incongruent, or give distinct quadratic residues. If the squares of two numbers $a,b$, not divisible by $p$ and smaller than half the modulus, were congruent, then $aa-bb$, or $(a-b)(a+b)$, would be divisible by $p^n$ (taking $a>b$, as we may). This is possible only if \emph{either} one of the numbers $a-b.\ a+b$ is divisible by $p^n$, which is impossible since each is $<p^n$, \emph{or} one is divisible by $p^m$ and the other by $p^{n-m}$, so both are divisible by $p$. But this too is impossible. Their sum and difference, $2a$ and $2b$, would then also be divisible by $p$, and therefore so would $a$ and $b$, contrary to the hypothesis. --- We conclude that, among the numbers not divisible by $p$ and smaller than the modulus, there are $\tfrac12(p-1)p^{n-1}$ residues; the remaining numbers, of which there are just as many, are nonresidues. \mbox{\emph{Q. E. D.}} --- This theorem can also be derived by considering indices, much as in Article 97.

\Needspace{8\baselineskip}
\Article{101}
\emph{Every number not divisible by $p$ that is a residue of $p$ is also a residue \SourceLeaf{83}of $p^n$; every nonresidue of $p$ is also a nonresidue of $p^n$.}

The latter part of this proposition needs no proof. If the first part were false, then among the numbers smaller than $p^n$ and not divisible by $p$, more would be residues of $p$ than of $p^n$, that is, more than $\frac{1}{2}p^{n-1}(p-1)$. But we readily see that the number of residues of $p$ among these numbers is exactly $=\frac{1}{2}p^{n-1}(p-1)$.

It is just as easy to find an actual square congruent to a given residue modulo $p^n$, if a square congruent to it modulo $p$ is known.

If we have a square $aa$ congruent to the given residue $A$ modulo $p^\mu$, we can derive a square congruent to $A$ modulo $p^\nu$ (where we assume $\nu>\mu$ and $=$ or $<2\mu$) as follows. Put the root of the required square $=\pm a+xp^\mu$, a form that it must clearly have. We must then have $aa\pm2axp^\mu+xxp^{2\mu}\equiv A\,(\mathrm{mod.}\,p^\nu)$, or, since $2\mu\geq\nu$, $A-aa\equiv\pm2axp^\mu\,(\mathrm{mod.}\,p^\nu)$. Let $A-aa=p^{\mu}d$; then $x$ is the value of the expression $\pm\frac{d}{2a}\,(\mathrm{mod.}\,p^{\nu-\mu})$, which is equivalent to $\pm\frac{A-aa}{2ap^\mu}\,(\mathrm{mod.}\,p^\nu)$.

So a square congruent to $A$ modulo $p$ gives a square congruent to $A$ modulo $p^2$; from here we can move up to the modulus $p^4$, then to $p^8$, etc.

\emph{Example.} Given the residue $6$, congruent modulo $5$ to the square $1$, we find the square $9^2$ to which it is congruent modulo $25$, then $16^2$ to which it is congruent modulo $125$, etc.

\Needspace{7\baselineskip}
\Article{102}
As for numbers divisible by $p$, their squares are clearly divisible by $pp$. So all numbers divisible by $p$ but not by $pp$ are nonresidues of $p^n$. In general, given a number $p^k A$ where $A$ is not divisible by $p$, we must distinguish the following cases:

1) When $k=$ or $>n$, we have $p^k A\equiv0\,(\mathrm{mod.}\,p^n)$, a residue.

2) When $k<n$ and the exponent is odd, $p^k A$ is a nonresidue.

For if $p^k A=p^{2\kappa+1}A\equiv ss\,(\mathrm{mod.}\,p^n)$, then $ss$ would be divisible by $p^{2\kappa+1}$, which is possible only if $s$ is divisible by $p^{\kappa+1}$. But then $ss$ \SourceLeaf{84}would also be divisible by $p^{2\kappa+2}$, and therefore (since $2\kappa+2$ is certainly no greater than $n$) so would $p^k A$, \emph{that is,} $p^{2\kappa+1}A$. Thus $A$ would be divisible by $p$, contrary to the hypothesis.

3) When $k<n$ and the exponent is even. Then $p^k A$ is a residue or a nonresidue of $p^n$ according as $A$ is a residue or a nonresidue of $p$. For when $A$ is a residue of $p$, it is also a residue of $p^{n-k}$. If $A\equiv aa (\mathrm{mod.}\,p^{n-k})$, then $Ap^k\equiv aap^k\,(\mathrm{mod.}\,p^n)$, and $aap^k$ is a square. But when $A$ is a nonresidue of $p$, $p^k A$ cannot be a residue of $p^n$. For suppose $p^k A\equiv aa\,(\mathrm{mod.}\,p^n)$; then $aa$ must be divisible by $p^k$. The quotient is a square congruent to $A$ modulo $p^{n-k}$, and therefore also modulo $p$; \emph{that is,} $A$ would be a residue of $p$, contrary to the hypothesis.

\Article{103}
Since we excluded the case $p=2$, we must now say something about it. When the modulus is $2$, every number is a residue, and there are no nonresidues. When the modulus is $4$, all odd numbers of the form $4k+1$ are residues, and all those of the form $4k+3$ are nonresidues. Finally, when the modulus is $8$ or a higher power of $2$, all odd numbers of the form $8k+1$ are residues, and the others, those of the forms $8k+3,\ 8k+5,\ 8k+7$, are nonresidues. The latter part of this proposition is clear, since the square of any odd number, whether of the form $4k+1$ or $4k-1$, has the form $8k+1$. We prove the first part as follows.

1) If either the sum or the difference of two numbers is divisible by $2^{n-1}$, their squares are congruent modulo $2^n$. For if one is put $=a$, the other has the form $2^{n-1}h\pm a$, whose square is $\equiv aa\,(\mathrm{mod.}\,2^n)$.

2) Every odd number that is a quadratic residue of $2^n$ is congruent to a square whose root is odd and $<2^{n-2}$. Let $aa$ be any square congruent to that number, and let $a\equiv\pm\alpha (\mathrm{mod.}\,2^{n-1})$, with $\alpha$ no greater than half the modulus (Article 4). Then $aa\equiv\alpha\alpha$, so the given number is also $\equiv\alpha\alpha$. Both $a$ and $\alpha$ are clearly odd, and $\alpha<2^{n-2}$.

3) The squares of all odd numbers smaller than $2^{n-2}$ are incongruent modulo $2^n$. For let $r$ and $s$ be two such numbers. If their squares were congruent modulo $2^n$, then $(r-s)(r+s)$ would be divisible by $2^n$ (taking $r>s$). But the numbers $r-s,\ r+s$ clearly cannot both be divisible by $4$; \SourceLeaf{85}so if one is divisible only by $2$, to make their product divisible by $2^n$, the other would have to be divisible by $2^{n-1}$. \mbox{\emph{Q. E. A.}} since both are $<2^{n-2}$.

\Needspace{8\baselineskip}
4) Finally, reduce these squares to their \emph{least positive residues}. We obtain $2^{n-3}$ distinct quadratic residues smaller than the modulus\HistoricalNote{*)}{Since the number of odd numbers below $2^{n-2}$ is $2^{n-3}$.}, each of the form $8k+1$. But there are exactly $2^{n-3}$ numbers of the form $8k+1$ smaller than the modulus, so they must all occur among those residues. \mbox{\emph{Q. E. D.}}

\Needspace{3\baselineskip}
To find a square congruent to a given number of the form $8k+1$ modulo $2^n$, we can use a method like that of Article 101; see also Article 88. --- Finally, what we said in general in Article 102 also applies to even numbers.

\Article{104}
The following facts about the number of distinct values (\emph{that is,} values incongruent modulo the given modulus) admitted by an expression such as $V=\surd A\,(\mathrm{mod.}\,p^n)$, when $A$ is a residue of $p^n$, follow easily from what precedes. (As before, we assume that $p$ is prime, and for brevity include the case $n=1$ from the outset.) I. If $A$ is not divisible by $p$, $V$ has \emph{one} value for $p=2,\ n=1$, namely $V \equiv1$; \emph{two} when $p$ is odd, and also for $p=2,\ n=2$: if one is put $\equiv v$, the other is $\equiv-v$; \emph{four} for $p=2,\ n>2$: if one is put $\equiv v$, the others are $\equiv-v,\ 2^{n-1}+v,\ 2^{n-1}-v$. II. If $A$ is divisible by $p$ but not by $p^n$, let the highest power of $p$ dividing $A$ be $p^{2\mu}$ (its exponent must clearly be even), and let $A=ap^{2\mu}$. All values of $V$ are then clearly divisible by $p^\mu$, and the quotients are values of the expression $V^{\prime}=\surd a\,(\mathrm{mod.}\,p^{n-2\mu})$. So all distinct values of $V$ are obtained by multiplying all values of the expression $V^{\prime}$ lying between $0$ and $p^{n-\mu}$ by $p^\mu$. They are therefore given by

\[
vp^\mu,\quad
vp^\mu+p^{n-\mu},\quad
vp^\mu+2p^{n-\mu}\ldots vp^\mu+(p^\mu-1)p^{n-\mu}
\]

where $v$ stands in turn for all \emph{distinct} values of the expression $V^{\prime}$. Their number is thus $p^\mu,\ 2p^\mu$ or $4p^\mu$, according as the number of the latter values (by case I) is $1,\ 2$ or $4$. III. If $A$ is divisible by $p^n$, put $n=2m$ or $=2m-1$ according as it is even or odd. We readily see that all numbers divisible by $p^m$, and no others, are values of $V$. So all its distinct values are $0,p^m,2p^m\ldots(p^{n-m}-1)p^m$, and their number is $p^{n-m}$.

\SourceLeaf{86}\Article{105}
There remains the case where the modulus $m$ is composed of several primes. Let $m=abc\ldots$, where $a,b,c$, etc. denote distinct primes or powers of distinct primes. If $n$ is a residue of $m$, then $n$ is clearly also a residue of each of $a,b,c$, etc.; so $n$ is certainly a nonresidue of $m$ if it is a nonresidue of any of $a,b,c$, etc. Conversely, if $n$ is a residue of each of $a,b,c$, etc., it is also a residue of their product $m$. For suppose $n\equiv A^2$, $B^2,C^2$, etc. modulo $a,b,c$, etc., respectively. Find a number $N$ congruent to $A,B,C$, etc. modulo $a,b,c$, etc., respectively (Article 32). Then $n\equiv NN$ modulo all these moduli, and therefore modulo their product $m$. --- We readily see that combining \emph{any} value of $A$, or of the expression $\surd n\,(\mathrm{mod.}\,a)$, with \emph{any} value of $B$, with \emph{any} value of $C$, etc., gives a value of $N$, or of the expression $\surd n\,(\mathrm{mod.}\,m)$; that distinct combinations give distinct values of $N$; and that all the combinations give all the values. So the number of all distinct values of $N$ equals the product of the numbers of values of $A,B,C$, etc., which we showed how to determine in the preceding article. --- Furthermore, if one value of the expression $\surd n\,(\mathrm{mod.}\,m)$, or of $N$, is known, it is also a value of all of $A,B,C$, etc. Since all the other values of these quantities can then be derived by the preceding article, all the other values of $N$ can readily be obtained from one.

\Needspace{6\baselineskip}
\emph{Example.} Let the modulus be $315$, and ask whether $46$ is a residue or a nonresidue of it. The prime divisors of $315$ are $3,5,7$, and $46$ is a residue of each of them, so it is also a residue of $315$. Furthermore, since $46\equiv1$ and $\equiv64 (\mathrm{mod.}\,9)$; $\equiv1$ and $\equiv16\,(\mathrm{mod.}\,5)$; $\equiv4$ and $\equiv25\,(\mathrm{mod.}\,7)$, we find the roots of the squares to which $46$ is congruent modulo $315$: $19,26,44,89,226$, $271,289,296$.

\Needspace{10\baselineskip}
\begin{center}
\small\itshape
A general criterion for deciding whether a given number is a residue or a nonresidue of a given prime.
\end{center}

\Article{106}
It follows from what precedes that, if we can always decide whether a given \emph{prime number} is a residue or a nonresidue of a \emph{given prime}, all other cases can be reduced to this one. We must therefore make every effort to find reliable criteria for this case. Before starting that investigation, we give a criterion drawn from the previous section which, though \SourceLeaf{87}of almost no practical use, deserves mention for its simplicity and generality.

\emph{Any number $A$ not divisible by the prime $2m+1$ is a residue or a nonresidue of that prime according as $A^m\equiv+1$ or $\equiv-1\,(\operatorname{mod.}2m+1)$.}

For the modulus $2m+1$, let the index of $A$ in any system be $a$. Then $a$ is even when $A$ is a residue of $2m+1$, and odd when $A$ is a nonresidue. The index of $A^m$ is $ma$, \emph{that is,} $\equiv0$ or $\equiv m\,(\operatorname{mod.}2m)$, according as $a$ is even or odd. Thus $A^m$ is $\equiv+1$ in the first case, and $\equiv-1\,(\operatorname{mod.}2m+1)$ in the second. See Articles 57 and 62.

\emph{Example.}\quad $3$ is a residue of $13$ because $3^6\equiv1\,(\operatorname{mod.}13)$, while $2$ is a nonresidue of $13$ because $2^6\equiv-1\,(\operatorname{mod.}13)$.

But whenever the numbers to be tested are even moderately large, this criterion is quite useless because of the enormous amount of calculation.

\Needspace{10\baselineskip}
\begin{center}\emph{Investigations of the primes for which given numbers are residues or nonresidues.}\end{center}

\Article{107}
Given a modulus, it is very easy to specify all the numbers that are its residues or nonresidues. Put that number $=m$. We must determine the squares whose roots do not exceed half of $m$, or numbers congruent to these squares modulo $m$ (still quicker methods are available in practice). Then all numbers congruent to one of them modulo $m$ are residues of $m$, and all numbers congruent to none of them are nonresidues. --- But the inverse question, \emph{given a number, to specify all numbers of which it is a residue or a nonresidue}, calls for a much deeper investigation. We will therefore examine this problem, on whose solution the one proposed in the preceding article depends, starting with the simplest cases.

\Needspace{10\baselineskip}
\begin{center}\emph{The residue $-1$.}\end{center}

\Article{108}
\textsc{Theorem.}\quad \emph{For every prime of the form $4n+1$, $-1$ is a quadratic residue; for every prime of the form $4n+3$, it is a nonresidue.}

\emph{Example.}\quad $-1$ is a residue of the numbers $5,\allowbreak 13,\allowbreak 17,\allowbreak 29,\allowbreak 37,\allowbreak 41,\allowbreak 53,\allowbreak 61.73,\allowbreak 89,\allowbreak 97$, etc., arising respectively from the squares of $2,\allowbreak 5,\allowbreak 4,\allowbreak 12,\allowbreak 6,\allowbreak 9,\allowbreak 23,\allowbreak 11,\allowbreak 27,\allowbreak 34,\allowbreak 22$, etc.; \SourceLeaf{88}it is a nonresidue of the numbers $3,\allowbreak 7,\allowbreak 11,\allowbreak 19,\allowbreak 23,\allowbreak 31,\allowbreak 43,\allowbreak 47,\allowbreak 59,\allowbreak 67,\allowbreak 71,\allowbreak 79,\allowbreak 83$, etc.

We already mentioned this theorem in Article 64. Its proof follows easily from Article 106: for a prime of the form $4n+1$ we have $(-1)^{2n}\equiv1$, and for one of the form $4n+3$ we have $(-1)^{2n+1}\equiv-1$. This proof agrees with the one given there. But the theorem is so elegant and useful that another proof will not be out of place.

\Article{109}
Denote the collection of all residues of the prime $p$ that are smaller than $p$, excluding the residue $0$, by the letter $C$. Their number is always $=\frac{p-1}{2}$, so it is even when $p$ has the form $4n+1$, and odd when $p$ has the form $4n+3$. As in Article 77, where we considered numbers in general, call residues \emph{partners} when their product is $\equiv1$ (mod.~$p$); for if $r$ is a residue, $\frac{1}{r}$ (mod.~$p$) is clearly a residue too. Since a residue cannot have more than one partner among the residues $C$, all the residues $C$ can be divided into classes, each containing two partner residues. If no residue were its own partner, \emph{that is,} if each class contained two \emph{unequal} residues, the total number of residues would be twice the number of classes. But if some residues are their own partners, \emph{that is,} if some classes contain only one residue, or, if preferred, the same residue twice, let the number of these classes be $=a$, and that of the remaining classes $=b$; then the number of all residues $C$ is $=a+2b$. So when $p$ has the form $4n+1$, $a$ is even; when $p$ has the form $4n+3$, $a$ is odd. But no numbers smaller than $p$ other than $1$ and $p-1$ can be their own partners (see Article 77), and the first, $1$, certainly occurs among the residues. So in the first case $p-1$ (or, equivalently here, $-1$) must be a residue, and in the second a nonresidue; otherwise in the former case we would have $a=1$, and in the latter $=2$, which is impossible.

\Article{110}
This proof too is due to the distinguished Euler, who also first found the earlier one. See \emph{Opusc. Anal. Vol. I, p. 135.} --- It is easy to see that it rests on principles like those of our second proof of Wilson's theorem in Article 77. But \SourceLeaf{89}if we assume that theorem, we can give an even easier proof. Among the numbers $1,2,3\ldots p-1$ there are $\frac{p-1}{2}$ quadratic residues of $p$ and just as many nonresidues; so the number of nonresidues is even when $p$ has the form $4n+1$, and odd when $p$ has the form $4n+3$. Thus the product of all the numbers $1,2,3\ldots p-1$ is a residue in the first case and a nonresidue in the second (Article 99). But this product is always $\equiv-1$ (mod.~$p$); so $-1$ too is a residue in the first case and a nonresidue in the second.

\Needspace{12\baselineskip}
\Article{111}
So if $r$ is a residue of a prime of the form $4n+1$, $-r$ is also a residue of that prime, while all the nonresidues of such a prime remain nonresidues when their signs are reversed\HistoricalNote{*)}{So when we speak of any number as a residue or a nonresidue of a number of the form $4n+1$, we can disregard its sign altogether, or even give it the double sign $\pm$.}. The opposite happens for primes of the form $4n+3$: reversing the sign turns residues into nonresidues and vice versa. See Article 98.

We also readily derive the general rule: $-1$ \emph{is a residue of every number divisible neither by $4$ nor by any prime of the form $4n+3$, and a nonresidue of every other number.} See Articles 103 and 105.

\clearpage
%% ---- begin sections/fourth_section_112_120.tex (inlined; the line after its last line continues the line that input it)
\Needspace{10\baselineskip}
\begin{center}\emph{The residues $+2$ and $-2$.}\end{center}

\Article{112}
We move on to the residues $+2$ and $-2$.

{\rightskip=0pt plus 4em
Collecting from Table II all the primes for which $+2$ is a residue gives $7,17,23,31,41,47,71,73,79.89,97$. We readily notice that none of them have either the form $8n+3$ or the form $8n+5$.\par}

Let us see whether we can turn this observed pattern into a certainty.

First, every composite number of the form $8n+3$ or $8n+5$ must have a prime factor of one of the forms $8n+3$ or $8n+5$. For primes of the forms $8n+1$, $8n+7$ alone can produce only numbers of the form $8n+1$ or $8n+7$. So if our observation holds in general, there is no number at all of the form \SourceLeaf{90}$8n+3$, $8n+5$ for which $+2$ is a residue. Certainly no such number below $100$ has $+2$ as a residue. If there are such numbers beyond this bound, let the smallest be $=t$. Then $t$ has either the form $8n+3$ or $8n+5$; $+2$ is a residue of it, but a nonresidue of all smaller numbers of these forms. Put $2\equiv aa$ (mod.~$t$). We can always choose $a$ odd and $<t$ (for $a$ has at least two positive values smaller than $t$ whose sum is $=t$, so one is even and the other odd; see Articles 104 and 105). Then let $aa=2+tu$, or $tu=aa-2$. Now $aa$ has the form $8n+1$, so $tu$ has the form $8n-1$, and $u$ has the form $8n+3$ or $8n+5$, according as $t$ has the latter or the former form. But the equation $aa=2+tu$ also gives $2\equiv aa$ (mod.~$u$), \emph{that is,} $2$ is also a residue of $u$. We readily see that $u<t$, so $t$ is not the smallest counterexample to our observation, contrary to the hypothesis. Thus the pattern we found by inspection holds in general.

Combining this with the proposition of Article 111 gives the following theorems.

I. \emph{For every prime of the form $8n+3$, $+2$ is a nonresidue and $-2$ a residue.}

II. \emph{For every prime of the form $8n+5$, both $+2$ and $-2$ are nonresidues.}

\Article{113}
Similarly, inspection of Table II gives the following primes for which $-2$ is a residue: $3,11,17,19,41,43,59,67,73,83,89,97$\HistoricalNote{*)}{By considering $-2$ as the product of $+2$ and $-1$; see Article 111.}. None have the forms $8n+5$, $8n+7$; let us see whether this observation too can be established as a general theorem. As in the preceding article, every composite number of the form $8n+5$ or $8n+7$ has a prime factor of the form $8n+5$ or $8n+7$. So if our observation holds in general, $-2$ cannot be a residue of any number of the form $8n+5$ or $8n+7$. If such numbers exist, let the smallest be $=t$, and put $-2=aa-tu$. Choose $a$ odd and smaller than $t$, as above; then $u$ has the form $8n+5$ or $8n+7$, according as $t$ has the form $8n+7$ or $8n+5$. From $aa+2=tu$ and $a<t$ we readily find that \SourceLeaf{91}$u$ is also smaller than $t$. Finally, $-2$ is a residue of $u$ too; \emph{that is,} $t$ is not the smallest counterexample to our observation, contrary to the hypothesis. So $-2$ must be a nonresidue of every number of the forms $8n+5$, $8n+7$.

Combining this with the proposition of Article 111 gives these theorems:

I.\quad \emph{For every prime of the form $8n+5$, both $-2$ and $+2$ are nonresidues,} as we already found in the preceding article.

II.\quad \emph{For every prime of the form $8n+7$, $-2$ is a nonresidue and $+2$ a residue.}

In both proofs we could also have chosen an even value of $a$. We would then have had to distinguish the case where $a$ has the form $4n+2$ from the case where $a$ has the form $4n$. The argument proceeds just as above, without any difficulty.

\Article{114}
One case remains: the prime has the form $8n+1$. The preceding method does not handle this case, which requires quite different devices.

For the prime modulus $8n+1$, let $a$ be any primitive root. Then (Article 62) $a^{4n}\equiv-1\,(\operatorname{mod.}8n+1)$. This congruence can also be written $(a^{2n}+1)^2\equiv2a^{2n}\,(\operatorname{mod.}8n+1)$, or $(a^{2n}-1)^2\equiv-2a^{2n}$. So both $2a^{2n}$ and $-2a^{2n}$ are residues of $8n+1$. Since $a^{2n}$ is a square not divisible by the modulus, both $+2$ and $-2$ are residues as well (Article 98).

\Article{115}
It will be useful to add another proof of this theorem, related to the preceding one as the second proof of the theorem of Article 108 (Article 109) is related to the first (Article 108). Readers familiar with these matters will then see more easily that neither pair of proofs is as different as it may seem at first sight.

\Needspace{5\baselineskip}
I.\quad For any prime modulus of the form $4m+1$, among the smaller numbers $1,2,3\ldots4m$, there are $m$ that can be congruent to a fourth power, while the remaining $3m$ cannot.

This follows easily from the principles of the previous section, but a proof without them is not difficult either. We proved that, for such a modulus, $-1$ \SourceLeaf{92}is always a quadratic residue. So let $ff\equiv-1$. If $z$ is any number not divisible by the modulus, the fourth powers of the four numbers $+z,-z,+fz,-fz$ (which are clearly incongruent) are congruent to one another. The fourth power of a number congruent to none of these four cannot be congruent to their fourth powers: otherwise the congruence $x^4\equiv z^4$, of the fourth degree, would have more than $4$ roots, contrary to Article 43. Thus all the numbers $1,2,3,\ldots4m$ give only $m$ incongruent fourth powers; among those same numbers, $m$ are congruent to them, and the rest cannot be congruent to any fourth power.

\Needspace{5\baselineskip}
II.\quad For a prime modulus of the form $8n+1$, $-1$ can be congruent to a fourth power ($-1$ is a \emph{biquadratic residue} of that prime).

For the number of all biquadratic residues smaller than $8n+1$ (excluding zero) is $=2n$, \emph{that is,} even. Also, if $r$ is a biquadratic residue of $8n+1$, it is easy to prove that the value of the expression $\frac{1}{r}\,(\operatorname{mod.}8n+1)$ is one too. So all the biquadratic residues can be divided into classes as we divided the quadratic residues in Article 109; the rest of the proof proceeds in exactly the same way as there.

\Needspace{7\baselineskip}
III.\quad Now let $g^4\equiv-1$, and let $h$ be the value of the expression $\frac{1}{g}\,(\operatorname{mod.}8n+1)$. Then
\[
(g\pm h)^2=g^2+h^2\pm2gh\equiv g^2+h^2\pm2
\]
(because $gh\equiv1$). But $g^4\equiv-1$, so $-h^2\equiv g^4h^2\equiv g^2$, and finally $g^2+h^2\equiv0$ and $(g\pm h)^2\equiv\pm2$; \emph{that is,} both $+2$ and $-2$ are quadratic residues of $8n+1$. \mbox{\emph{Q. E. D.}}

\Needspace{9\baselineskip}
\Article{116}
The preceding results also readily give this general rule: $+2$ \emph{is a residue of every number divisible neither by $4$ nor by any prime of the form $8n+3$ or $8n+5$; it is a nonresidue of all the others} (\emph{for example,} all numbers of the forms $8n+3$, $8n+5$, whether prime or composite).

$-2$ \emph{is a residue of every number divisible neither by $4$ nor by any prime of the form $8n+5$ or $8n+7$, and a nonresidue of all the others.}

These elegant theorems were already known to the perceptive Fermat, \emph{Op. Mathem., p.} 168. But he never \SourceLeaf{93}communicated the proof he claimed to have. Later the distinguished Euler repeatedly sought it in vain; the distinguished Lagrange was the first to find a rigorous proof, \emph{Nouv. M\'em. de l'Ac. de Berlin}, 1775, \emph{pp.} 349, 351. Euler seems still to have been unaware of this when he wrote the paper preserved in \emph{Opusc. Analyt.}, Vol. I, p. 259.

\Needspace{10\baselineskip}
\begin{center}\emph{The residues $+3$ and $-3$.}\end{center}

\Article{117}
We move on to the residues $+3$ and $-3$, starting with the latter.

From Table II we find the following primes for which $-3$ is a residue: 3, 7. 13, 19, 31, 37, 43, 61, 67, 73, 79, 97. None have the form $6n+5$. We prove as follows that there are no primes of this form for which $-3$ is a residue beyond the table's range either. First, every composite number of the form $6n+5$ must have a prime factor of the same form. As long as no primes of the form $6n+5$ have $-3$ as a residue, no such composite numbers occur either. If there are such numbers beyond the table's range, let the smallest be $=t$, and put $-3=aa-tu$. Choosing $a$ even and smaller than $t$, we have $u<t$, and $-3$ is a residue of $u$. If $a$ has the form $6n\pm2$, then $tu$ has the form $6n+1$, so $u$ has the form $6n+5$. \mbox{\emph{Q. E. A.}} For we assumed that $t$ was the smallest counterexample to our observation. If $a$ has the form $6n$, then $tu$ has the form $36n+3$, so $\frac{1}{3}tu$ has the form $12n+1$, and $\frac{1}{3}u$ has the form $6n+5$. But $-3$ is clearly also a residue of $\frac{1}{3}u$, and $\frac{1}{3}u<t$, \mbox{\emph{Q. E. A.}} Thus $-3$ cannot be a residue of any number of the form $6n+5$.

Every number of the form $6n+5$ has either the form $12n+5$ or $12n+11$, the former being included in $4n+1$ and the latter in $4n+3$. So we obtain the following theorems:

I.\quad \emph{For every prime of the form $12n+5$, both $-3$ and $+3$ are nonresidues.}

II.\quad \emph{For every prime of the form $12n+11$, $-3$ is a nonresidue and $+3$ a residue.}

\SourceLeaf{94}\Article{118}
From Table II we find the following numbers for which $+3$ is a residue: 3, 11, 13, 23, 37, 47, 59, 61, 71, 73, 83, 97. None have the form $12n+5$ or $12n+7$. That no numbers at all of the forms $12n+5$, $12n+7$ have $+3$ as a residue can be proved in exactly the same way as in Articles 112, 113 and 117, so we omit this work. Comparing with Article 111 gives the theorems:

I.\quad \emph{For every prime of the form $12n+5$, both $+3$ and $-3$ are nonresidues} (as we already found in the preceding article).

II.\quad \emph{For every prime of the form $12n+7$, $+3$ is a nonresidue and $-3$ a residue.}

\Needspace{8\baselineskip}
\Article{119}
This method gives no result for numbers of the form $12n+1$, which therefore require special devices. Inspection readily suggests that $+3$ and $-3$ are residues of every prime of this form. We need only prove that $-3$ is a residue of such numbers, since then $+3$ must be one too (Article 111). We will prove more generally that $-3$ is a residue of every prime of the form $3n+1$.

Let $p$ be such a prime, and let $a$, for the modulus $p$, belong to the exponent $3$ (such numbers exist by Article 54, since $3$ divides $p-1$). Then $a^3\equiv1\,(\operatorname{mod.}p)$, \emph{that is,} $a^3-1$, or $(a^2+a+1)(a-1)$, is divisible by $p$. But $a$ cannot be $\equiv1\,(\operatorname{mod.}p)$, since $1$ belongs to the exponent $1$. So $a-1$ is not divisible by $p$, but $a^2+a+1$ is, and therefore so is $4aa+4a+4$; \emph{that is,} $(2a+1)^2\equiv-3\,(\operatorname{mod.}p)$, or $-3$ is a residue of $p$. \mbox{\emph{Q. E. D.}}

This proof, which is independent of the preceding ones, also covers the primes of the form $12n+7$ already dealt with in the preceding article.

We also note that this argument could be presented along the lines of the method used in Articles 109 and 115, but for brevity we do not pursue this.

\SourceLeaf{95}\Article{120}
The preceding results readily give the following theorems (see Articles 102, 103 and 105).

I. $-3$ \emph{is a residue of all numbers divisible neither by $8$, nor by $9$, nor by any prime of the form $6n+5$, and a nonresidue of all the others.}

II. $+3$ \emph{is a residue of all numbers divisible neither by $4$, nor by $9$, nor by any prime of the form $12n+5$ or $12n+7$, and a nonresidue of all the others.}

Keep this particular case especially in mind:

$-3$ is a \emph{residue} of all primes of the form $3n+1$, or equivalently \emph{all those that are residues of $3$}; it is a \emph{nonresidue} of all primes of the form $6n+5$, or, excluding $2$, all those of the form $3n+2$, \emph{that is, all those that are nonresidues of $3$.} All the other cases clearly follow from this.

The propositions concerning the residues $+3$ and $-3$ were already known to Fermat, \emph{Opera Wallisii}, Vol. II, \emph{p.} 857. But the distinguished Euler first gave proofs, \emph{Comm. nov. Petr.}, Vol. VIII, \emph{p.} 105 ff. It is all the more surprising that proofs of the propositions concerning the residues $+2$ and $-2$, based on entirely similar devices, always escaped his insight. See also the paper by the distinguished Lagrange, \emph{Nouv. M\'em. de l'Ac. de Berlin}, 1775, \emph{p.} 352.

\clearpage
%% ---- begin sections/fourth_section_121_129.tex (inlined; the line after its last line continues the line that input it)
\Needspace{10\baselineskip}
\begin{center}\emph{The residues $+5$ and $-5$.}\end{center}

\Article{121}
Inspection suggests that $+5$ is a nonresidue of every odd number of the form $5n+2$ or $5n+3$, \emph{that is,} of every odd number that is a nonresidue of $5$. We prove that this rule has no exceptions as follows. Let the smallest exception, if there is one, be $=t$. It is therefore a nonresidue of $5$, while $5$ is a residue of $t$. Let $aa=5+tu$, with $a$ even and smaller than $t$. Then $u$ is odd and smaller than $t$, and $+5$ is a residue of $u$. If $a$ is not divisible by $5$, neither is $u$. But $tu$ is clearly a residue of $5$, so, since $t$ is a nonresidue of $5$, $u$ is a nonresidue too. \emph{That is,} there is an odd nonresidue of $5$, of which $+5$ is a residue, smaller than $t$, contrary to the hypothesis. If $a$ is divisible by $5$, \SourceLeaf{96}put $a=5b$ and $u=5v$; then $tv\equiv -1\equiv 4\,(\operatorname{mod.}5)$, \emph{that is,} $tv$ is a residue of 5. The rest of the proof proceeds as in the first case.

\Article{122}
Thus, for all primes that are nonresidues of 5 and have the form $4n+1$, \emph{that is,} all primes of the form $20n+13$ or $20n+17$, both $+5$ and $-5$ are nonresidues. For all primes of the form $20n+3$ or $20n+7$, $+5$ is a nonresidue and $-5$ a residue.

In just the same way we can prove that $-5$ is a nonresidue of all primes of the forms $20n+11$, $20n+13$, $20n+17$, $20n+19$. It follows that $+5$ is a residue of all primes of the form $20n+11$ or $20n+19$, and a nonresidue of all those of the form $20n+13$ or $20n+17$. Every prime except 2 and 5 (of which $\pm 5$ is a residue) has one of the forms $20n+1,3,7,9,11,13,17,19$, so we can now decide every case except those of the form $20n+1$ or $20n+9$.

\Article{123}
Inspection readily suggests that $+5$ and $-5$ are residues of all primes of the form $20n+1$ or $20n+9$. If this holds in general, we have the elegant law that \emph{$+5$ is a residue of every prime that is a residue of 5} (these have one of the forms $5n+1$ or $5n+4$, or one of $20n+1,9,11,19$; the third and fourth of the latter have already been dealt with), \emph{but a nonresidue of every odd number that is a nonresidue of 5}, as we proved above. This theorem is enough to decide whether $+5$ (and therefore $-5$, considered as the product of $+5$ and $-1$) is a residue or a nonresidue of any given number. Finally, note the analogy between this theorem and the one concerning the residue $-3$ in Article 120.

But proving this observed pattern is not so easy. For a prime of the form $20n+1$, or more generally of the form $5n+1$, we can proceed much as in Articles 114 and 119. For the modulus $5n+1$, let $a$ be any number belonging to the exponent 5; such numbers exist by the previous section. \SourceLeaf{97}Then $a^5\equiv1$, or $(a-1)(a^4+a^3+a^2+a+1)\equiv0\ (\mathrm{mod.}\,5n+1)$. Since we cannot have $a\equiv1$, and therefore cannot have $a-1\equiv0$, we must have $a^4+a^3+a^2+a+1$ $\equiv0$. Thus $4(a^4+a^3+a^2+a+1)=(2aa+a+2)^2-5a^2$ is also $\equiv0$, \textit{that is,} $5a^2$ is a residue of $5n+1$, and so is $5$, since $a^2$ is a residue not divisible by $5n+1$ (for $a$ is not divisible by $5n+1$ because $a^5\equiv1)$. \mbox{\textit{Q. E. D.}}

The case of a prime of the form $5n+4$, however, requires subtler methods. The propositions used to resolve it will be treated more generally later, so we touch on them only briefly here.

\Needspace{8\baselineskip}
I. If $p$ is a prime and $b$ a given quadratic nonresidue of $p$, the value of the expression

\[
(A)\ldots\quad\frac{(x+\surd b)^{p+1}-(x-\surd b)^{p+1}}{\surd b}
\]

(from whose expansion the irrationality clearly disappears) is always divisible by $p$, whatever number is substituted for $x$. Inspection of the coefficients in the expansion of $A$ shows that all terms from the second to the next-to-last, inclusive, are divisible by $p$, so $A\equiv2(p+1)(x^p+xb^{\frac{p-1}{2}})$ $(\mathrm{mod.}\,p)$. Since $b$ is a nonresidue of $p$, we have $b^{\frac{p-1}{2}}\equiv-1\ (\mathrm{mod.}\,p)$ (Article $106$), while $x^p$ is always $\equiv x$ (previous section). So $A\equiv0$. \mbox{\textit{Q. E. D.}}

\Needspace{8\baselineskip}
II. In the congruence $A\equiv0\ (\mathrm{mod.}\,p)$, the indeterminate $x$ has degree $p$, and all the numbers $0,1,2....p-1$ are roots. Let $e$ be a divisor of $p+1$. Then the expression

\[
\frac{(x+\surd b)^e-(x-\surd b)^e}{\surd b}
\]

(which we denote by $B$) is free of irrationality when expanded, and the indeterminate $x$ has degree $e-1$ in it. Elementary analysis tells us that $A$ is divisible by $B$ identically. I now say that there are $e-1$ values of $x$ which, substituted into $B$, make $B$ divisible by $p$. For put $A\equiv BC$. Then $x$ in $C$ has degree $p-e+1$, so the congruence $C\equiv0\ (\mathrm{mod.}\,p)$ has at most $p-e+1$ roots. Thus all the remaining numbers among $0,1,2,3....p-1$, whose number is $=e-1$, are roots of the congruence $B\equiv0$.

\Needspace{8\baselineskip}
III. Now let $p$ have the form $5n+4$, let $e=5$, let $b$ be a nonresidue of $p$, and determine $a$ so that

\SourceLeaf{98}\[
\frac{(a+\surd b)^5-(a-\surd b)^5}{\surd b}
\]

is divisible by $p$. This expression becomes

\[
=10a^4+20aab+2bb=2((b+5aa)^2-20a^4)
\]

So $(b+5aa)^2-20a^4$ too is divisible by $p$, \textit{that is,} $20a^4$ is a residue of $p$. Since $4a^4$ is a residue not divisible by $p$ (we readily see that $a$ cannot be divisible by $p$), $5$ is also a residue of $p$. \mbox{\textit{Q. E. D.}}

Thus the theorem stated at the beginning of this article holds in general. ---

We also note that the proofs for both cases are due to the distinguished Lagrange, \textit{M\'em. de l'Ac. de Berlin}, $1775$, \textit{p.} $352$ ff.

\Needspace{10\baselineskip}
\begin{center}\textit{On $\pm7$.}\end{center}

\Article{124}
By a similar method we prove that

$-7$ \textit{is a nonresidue of every number that is a nonresidue of $7$.}

Inspection suggests, on the other hand, that

$-7$ \textit{is a residue of every prime that is a residue of $7$.}

But no one has yet proved this rigorously. For those residues of $7$ that have the form $4n-1$, the proof is easy: a method already familiar from what precedes shows that $+7$ is always a nonresidue of such primes, and so $-7$ a residue. But this gains us little, since the remaining cases cannot be treated by this method. We can handle one more case much as in Articles $119$, $123$. If $p$ is a prime of the form $7n+1$, and $a$, for the modulus $p$, belongs to the exponent $7$, then

\[
\frac{4(a^7-1)}{a-1}=(2a^3+a^2-a-2)^2+7(a^2+a)^2
\]

is clearly divisible by $p$, so $-7(a^2+a)^2$ is a residue of $p$. But $(a^2+a)^2$, being a square, is a residue of $p$, and is not divisible by $p$. For since $a$ is assumed to belong to the exponent $7$, it can be neither $\equiv0$ nor $\equiv-1\ (\mathrm{mod.}\,p)$; \textit{that is,} neither $a$ nor $a+1$ is divisible by $p$, and neither is the square $(a+1)^2a^2$. Thus $7$ too is clearly a residue of $p$. \SourceLeaf{99}\mbox{\textit{Q. E. D.}} --- But primes of the form $7n+2$ or $7n+4$ resist all the methods given so far. This proof too was first found by the distinguished Lagrange at the cited place. --- In Section VII below we will show in general that the expression $\frac{4(x^p-1)}{x-1}$ can always be reduced to the form $X^2\mp pY^2$ (taking the upper sign when $p$ is a prime of the form $4n+1$, and the lower when it has the form $4n+3$), where $X,Y$ denote rational functions of $x$, free of fractions. Lagrange did not carry out this decomposition beyond the case $p=7$; see the cited place, p. $352$.

\Needspace{10\baselineskip}
\begin{center}\textit{Preparation for the general investigation.}\end{center}

\Article{125}
The preceding methods do not suffice to establish general proofs, so it is time to present another that is free of this defect. We begin with a theorem whose proof eluded our efforts for quite some time, although at first sight it seems so obvious that some have not even seen the need for a proof. It is this: \textit{Every number, except squares taken positively, is a nonresidue of some primes.} We will use this theorem only as an aid in proving others, so we treat here only the cases needed for that purpose. The remaining cases will follow of their own accord later. We will therefore show that \textit{every prime of the form $4n+1$, taken either positively or negatively}\HistoricalNote{*)}{The need to exclude $+1$ is clear.}, \textit{is a nonresidue of some primes}, and, if $>5$, of primes smaller than itself.

\textit{First}, suppose the prime $p$, of the form $4n+1$ ($>17$; but $-13\,N3$, $-17\,N5$), is to be taken \textit{negatively}. Let $2a$ be the even number immediately greater than $\surd p$. We readily see that $4aa$ is always $<2p$, or $4aa-p<p$. Now $4aa-p$ has the form $4n+3$, and $+p$ is a quadratic residue of $4aa-p$ (since $p\equiv4aa\ (\mathrm{mod.}\,4aa-p)$). If $4aa-p$ is prime, $-p$ is therefore a nonresidue of it. If not, $4aa-p$ must have a factor of the form $4n+3$; since $+p$ must be a residue of this factor too, $-p$ is a nonresidue of it. \mbox{\textit{Q. E. D.}}

For primes taken \textit{positively}, we distinguish two cases. \textit{First}, let $p$ be a prime of the form $8n+5$. Let $a$ be any positive number $<\surd\!\frac12 p$. Then $8n+5-2aa$ is a positive number of the form $8n+5$ or $8n+3$, according as $a$ \SourceLeaf{100}is even or odd. It must therefore be divisible by a prime of the form $8n+3$ or $8n+5$, since a product of any number of factors of the forms $8n+1$ and $8n+7$ cannot have either the form $8n+3$ or $8n+5$. Let this prime be $q$; then $8n+5\equiv2a^2\ (\mathrm{mod.}\,q)$. But $2$ is a nonresidue of $q$ (Article $112$), and therefore so are $2a^2$\HistoricalNote{*)}{Article $98$. For $a^2$ is clearly a residue of $q$ not divisible by $q$; otherwise the prime $p$ too would be divisible by $q$. \mbox{\textit{Q. E. A.}}} and $8n+5$. \mbox{\textit{Q. E. D.}}

\Article{126}
But that every prime of the form $8n+1$, taken positively, is a nonresidue of some smaller prime cannot be proved by such obvious devices. This truth is of the greatest importance, so we cannot pass over a rigorous proof, even though it is somewhat long. We first give the following

\Needspace{10\baselineskip}
\textsc{Lemma.} \textit{Suppose two sequences of numbers}

\[
A,B,C\ \textit{etc.}\ ....\ (\mathrm{I}),\quad A^{\prime},B^{\prime},C^{\prime}\ \textit{etc.}\ ....\ (\mathrm{II})
\]

(whether they have the same number of terms does not matter) \textit{are such that, for any prime or prime power $p$ dividing a term of the second sequence, or several terms, at least as many terms of the first sequence are divisible by $p$ as of the second. Then I say that the product of all the numbers} (I) \textit{is divisible by the product of all the numbers} (II).

\textit{Example.} Let (I) consist of $12,18,45$ and (II) of $3,4,5,6,9$. Then the numbers of terms divisible by $2,4,3,9,5$ are respectively $2,1,3,2,1$ in (I) and $2,1,3,1,1$ in (II). The product of all terms of (I), $=9720$, is divisible by the product of all terms of (II), $3240$.

\textit{Proof.} Let the product of all terms of (I) be $=Q$, and that of all terms of sequence (II) $=Q^{\prime}$. Any prime divisor of $Q^{\prime}$ clearly also divides $Q$. We now show that every prime factor of $Q^{\prime}$ occurs in $Q$ with an exponent at least as large as in $Q^{\prime}$. Let $p$ be such a divisor, and suppose that sequence (I) has $a$ terms divisible by $p$, $b$ terms divisible by $p^2$, $c$ terms divisible by $p^3$, etc. Let $a^{\prime},b^{\prime},c^{\prime}$, etc. have analogous meanings for sequence (II). We readily see that $p$ occurs in $Q$ with exponent \SourceLeaf{101}$a+b+c+$, etc., and in $Q^{\prime}$ with exponent $a^{\prime}+b^{\prime}+c^{\prime}+$, etc. But $a^{\prime}$ is no greater than $a$, $b^{\prime}$ no greater than $b$, etc., by hypothesis; so $a^{\prime}+b^{\prime}+c^{\prime}$, etc. is certainly not $>a+b+c$, etc. --- Thus no prime can have a larger exponent in $Q^{\prime}$ than in $Q$, so $Q$ is divisible by $Q^{\prime}$ (Article $17$). \mbox{\textit{Q. E. D.}}

\Needspace{10\baselineskip}
\Article{127}
\textsc{Lemma.} \textit{The progression $1,2,3,4,....n$ cannot have more terms divisible by any number $h$ than the progression $a,a+1,a+2.....a+n-1$, which has the same number of terms.}

If $n$ is a multiple of $h$, both progressions clearly have $\frac nh$ terms divisible by $h$. Otherwise, put $n=eh+f$, with $f$ $<h$. The first sequence then has $e$ terms divisible by $h$, and the second either just as many or $e+1$.

As a corollary we obtain the proposition known from the theory of figurate numbers, but, unless we are mistaken, never yet proved directly, that

\[
\frac{a.a+1.a+2....a+n-1}{1\ .\ 2\ .\ 3\ ....\ n}
\]

is always an integer.

Finally, the lemma could have been stated more generally as follows:

In the progression $a,a+1,a+2,....a+n-1$, there are at least as many terms congruent modulo $h$ to any given number $r$ as there are in $1,2,3....n$ divisible by $h$.

\Needspace{12\baselineskip}
\Article{128}
\textsc{Theorem.} \textit{Let $a$ be any number of the form $8n+1$, let $p$ be any number coprime to $a$ of which $+a$ is a residue, and finally let $m$ be arbitrary. Then I say that the progression}

\[
\begin{gathered}a,\ \tfrac12(a-1),\ 2(a-4),\ \tfrac12(a-9),\ 2(a-16),\\ ....\ 2(a-m^2),\quad\textit{or}\quad\tfrac12(a-m^2)\end{gathered}
\]

\textit{according as $m$ is even or odd, has at least as many terms divisible by $p$ as the progression}

\[
1,\ 2,\ 3,\ ....\ 2m+1
\]

We denote the first progression by (I) and the second by (II).

\SourceLeaf{102}\textit{Proof.} I. When $p=2$, all terms of (I) except the first, \textit{that is,} $m$ terms, are divisible; there are just as many in (II).

II. Let $p$ be odd, or twice or four times an odd number, and let $a\equiv rr\ (\mathrm{mod.}\,p)$. Then the progression $-m,-(m-1),-(m-2),.....+m$ (which has as many terms as $(\mathrm{II})$ and will be denoted by (III)) has at least as many terms congruent modulo $p$ to $r$ as sequence (II) has terms divisible by $p$ (preceding article). No two of them can differ only in sign and not in magnitude\HistoricalNote{*)}{For if $r\equiv-f\equiv+f\,(\operatorname{mod.}p)$, $2f$ would be divisible by $p$, and therefore so would $2a$ (because $ff\equiv a\,(\operatorname{mod.}p)$). This is possible only if $p=2$, since $a$ is coprime to $p$ by hypothesis. But we have already treated this case separately.}. Finally, each has a corresponding term of (I) divisible by $p$. For if $\pm b$ is a term of (III) congruent to $r$ modulo $p$, then $a-bb$ is divisible by $p$. If $b$ is even, the term $2(a-bb)$ of (I) is divisible by $p$. If $b$ is odd, the term $\frac12(a-bb)$ is divisible by $p$: for $\frac{a-bb}{p}$ is clearly an \textit{even} integer, since $a-bb$ is divisible by $8$, while the highest power of two dividing $p$ is at most $4$ (by hypothesis $a$ has the form $8n+1$, and $bb$, as the square of an odd number, has the same form, so their difference has the form $8n$). Thus sequence (I) has as many terms divisible by $p$ as (III) has terms congruent to $r$ modulo $p$, \textit{that is,} at least as many as (II) has terms divisible by $p$. \mbox{\textit{Q. E. D.}}

III. Let $p$ have the form $8n$, and let $a\equiv rr\ (\mathrm{mod.}\,2p)$. We readily see that $a$, being a residue of $p$ by hypothesis, is also a residue of $2p$. Then sequence (III) has at least as many terms congruent to $r$ modulo $p$ as (II) has terms divisible by $p$, and all of them differ in magnitude. But each has a corresponding term of (I) divisible by $p$. For if $+b$ or $-b\equiv r\ (\mathrm{mod.}\,p)$, then $bb\equiv rr\ (\mathrm{mod.}\,2p)$\HistoricalNote{\(\dagger\))}{For $bb-rr=(b-r)(b+r)$ is a product of two factors, one divisible by $p$ by hypothesis, the other by $2$ (since both $b$ and $r$ are odd); so $bb-rr$ is divisible by $2p$.}, so the term $\frac12(a-bb)$ is divisible by $p$. Thus (I) has at least as many terms divisible by $p$ as (II). \mbox{\textit{Q. E. D.}}

\Needspace{10\baselineskip}
\Article{129}
\textsc{Theorem.} \textit{If $a$ is a prime of the form $8n+1$, then below $2\surd a+1$ there must be a prime of which $a$ is a nonresidue.}

\SourceLeaf{103}\textit{Proof.} Suppose, if possible, that $a$ is a residue of all primes smaller than $2\surd a+1$. Then $a$ is also a residue of all composite numbers smaller than $2\surd a+1$ (compare the rules for deciding whether a number is a residue of a composite number, Article $105$). Let the integer immediately below $\surd a$ be $=m$. Then the sequence

\[
\begin{gathered}(\mathrm I)......a,\tfrac12(a-1),2(a-4),\tfrac12(a-9)....2(a-mm)\\ \text{or}\quad\tfrac12(a-mm)\end{gathered}
\]

has at least as many terms divisible by any number smaller than $2\surd a+1$ as the sequence

\[
(\mathrm{II}).....1,2,3,4....2m+1\quad\text{(preceding article)}
\]

So the product of all terms of (I) is divisible by the product of all terms of (II) (Article $126$). But the former is either \mbox{$=a(a-1)(a-4)....(a-mm)$} or half this product, according as $m$ is even or odd. Thus the product $a(a-1)(a-4)....(a-mm)$ is certainly divisible by the product of all terms of $(\mathrm{II})$; and since all these terms are coprime to $a$, this remains true when the factor $a$ is omitted. But the product of all terms of $(\mathrm{II})$ can also be written

\[
(m+1).((m+1)^2-1).((m+1)^2-4)....((m+1)^2-m^2)
\]

So

\[
\frac1{m+1}.\frac{a-1}{(m+1)^2-1}.\frac{a-4}{(m+1)^2-4}....\frac{a-m^2}{(m+1)^2-m^2}
\]

is an integer, even though it is a product of fractions smaller than one. For $\surd a$ must be irrational, so $m+1>\surd a$, and therefore $(m+1)^2>a.$ Thus our assumption is impossible. \mbox{\textit{Q. E. D.}}

Since $a$ is certainly $>9$, we have $2\surd a+1<a$, so there is a prime $<a$ of which $a$ is a nonresidue.

\clearpage
%% ---- begin sections/fourth_section_130_134.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}\textit{A general (fundamental) theorem is established by examining cases, and conclusions are drawn from it.}\end{center}

\Article{130}
Having rigorously proved that every prime of the form $4n+1$, taken both positively and negatively, is a nonresidue of some smaller prime, \SourceLeaf{104}we now turn to a more exact and general comparison of primes, according to whether one is a residue or nonresidue of another.

We have rigorously proved above that $-3$ and $+5$ are residues or nonresidues of all primes that are respectively residues or nonresidues of $3, 5$.

Examining the following numbers shows that $-7$, $-11$, $+13$, $+17$, $-19$, $-23$, $+29$, $-31$, $+37$, $+41$, $-43$, $-47$, $+53$, $-59$, etc., are residues or nonresidues of all primes that, taken positively, are respectively residues or nonresidues of those primes. This examination is very easy with the help of Table II.

Anyone paying a little attention will notice that, among these primes, those of the form $4n+1$ carry a positive sign, while those of the form $4n+3$ carry a negative sign.

\Article{131}
We will soon prove that what we have found here by examining cases holds generally. Before taking up that task, however, we must work out everything that follows from the theorem if it is assumed true. We state the theorem itself as follows.

\emph{If $p$ is a prime of the form $4n+1$, then $+p$ (or, if $p$ has the form $4n+3$, then $-p$) is a residue or nonresidue of every prime that, taken positively, is a residue or nonresidue of $p$.}

Since almost everything that can be said about quadratic residues rests on this theorem, the name \emph{fundamental theorem}, which we will use from now on, is quite appropriate.

To present our reasoning as briefly as possible, we will use $a, a^{\prime}, a^{\prime\prime}$, etc., for primes of the form $4n+1$, and $b, b^{\prime}, b^{\prime\prime}$, etc., for primes of the form $4n+3$; $A, A^{\prime}, A^{\prime\prime}$, etc., for any numbers of the form $4n+1$, and $B, B^{\prime}, B^{\prime\prime}$, etc., for any numbers of the form $4n+3$. Finally, the letter $R$ between two quantities will indicate that the first is a residue of the second, while the letter $N$ will have the opposite meaning. \emph{For example,} $+5R11$, $\pm 2N5$ will mean that $+5$ is a residue of $11$, and $+2$ or $-2$ is a nonresidue of $5$. \SourceLeaf{105}Combining the fundamental theorem with the theorems of Article $111$ now gives the following propositions easily.

\[
\begin{array}{rccc}&\text{If}&&\text{then}\\[5pt]
1.&\pm aRa^{\prime}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm a^{\prime} Ra\\[4pt]
2.&\pm aNa^{\prime}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm a^{\prime} Na\\[4pt]
3.&\left\{\begin{array}{l}+aRb\\-aNb\end{array}\right\}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm bRa\\[4pt]
4.&\left\{\begin{array}{l}+aNb\\-aRb\end{array}\right\}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm bNa\\[4pt]
5.&\pm bRa&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+aRb\\-aNb\end{array}\right.\\[4pt]
6.&\pm bNa&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+aNb\\-aRb\end{array}\right.\\[4pt]
7.&\left\{\begin{array}{l}+bRb^{\prime}\\-bNb^{\prime}\end{array}\right\}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+b^{\prime} Nb\\-b^{\prime} Rb\end{array}\right.\\[4pt]
8.&\left\{\begin{array}{l}+bNb^{\prime}\\-bRb^{\prime}\end{array}\right\}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+b^{\prime} Rb\\-b^{\prime} Nb\end{array}\right.\\[4pt]
\end{array}
\]

\Article{132}
These contain every case arising from the comparison of two primes. The following propositions concern any numbers, but their proofs are less immediate.

\[
\begin{array}{rccc}&\text{If}&&\text{then}\\[5pt]
9.&\pm aRA&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm ARa\\[4pt]
10.&\pm bRA&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+ARb\\-ANb\end{array}\right.\\[4pt]
11.&+aRB&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm BRa\\[4pt]
12.&-aRB&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm BNa\\[4pt]
13.&+bRB&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}-BRb\\+BNb\end{array}\right.\\[4pt]
14.&-bRB&\mathinner{.\ .\ .\ \phantom{.\ .\ .}\ .}&\left\{\begin{array}{l}+BRb\\-BNb\end{array}\right.\\[4pt]
\end{array}
\]

\SourceLeaf{106}Since the proofs of all these propositions must be drawn from the same principles, we need not develop them all. The proof of Proposition $9$, which we give, can serve as an example. First, observe that every number of the form $4n+1$ has either no factor of the form $4n+3$, or two, or four, etc.; \emph{that is,} the number of such factors (which may include equal ones) is always even. Every number of the form $4n+3$, however, contains an odd number of factors of the form $4n+3$ (\emph{that is,} either one, or three, or five, etc.). The number of factors of the form $4n+1$ remains undetermined.

\emph{Proposition} $9$ is proved as follows. Let $A$ be the product of the prime factors $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$, etc., $b,b^{\prime},b^{\prime\prime}$, etc. The number of factors $b,b^{\prime},b^{\prime\prime}$, etc., will be even (there may also be none, which amounts to the same thing). Now, if $a$ is a residue of $A$, it is also a residue of all the factors $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$, etc., $b,b^{\prime},b^{\prime\prime}$, etc. So, by Propositions $1,3$ of the preceding article, each of these factors is a residue of $a$, and so is their product $A$. The same must hold for $-A$. --- If, however, $-a$ is a residue of $A$, and therefore of all the factors $a^{\prime},a^{\prime\prime}$, etc., $b,b^{\prime}$, etc., each of $a^{\prime},a^{\prime\prime}$, etc., will be a residue of $a$, but each of $b,b^{\prime}$, etc., a nonresidue. Since the number of the latter is even, the product of all the factors, \emph{that is,} $A$, will be a residue of $a$, and so will $-A$.

\Article{133}
Let us make the investigation still more general. Consider any two coprime odd numbers, with any signs, $P$ and $Q$. Think of $P$ as resolved into its prime factors without regard to its sign, and let $p$ denote how many of these have $Q$ as a nonresidue. If a prime of which $Q$ is a nonresidue occurs several times among the factors of $P$, it must also be counted several times. Similarly, let $q$ be the number of prime factors of $Q$ of which $P$ is a nonresidue. The numbers $p,q$ will then have a certain relation to each other, depending on the nature of the numbers $P,Q$. Specifically, if one of $p,q$ is even or odd, the forms of the numbers $P,Q$ will tell us whether the other is even or odd. The following table presents this relation.

$p,q$ will be both even or both odd when the numbers $P,Q$ have the forms:

\[
\begin{array}{rl}1.&+A,\quad+A^{\prime}\\2.&+A,\quad-A^{\prime}\\\SourceLeaf{107}3.&+A,\quad+B\\4.&+A,\quad-B\\5.&-A,\quad-A^{\prime}\\6.&+B,\quad-B^{\prime}\end{array}
\]

In contrast, one of the numbers $p,q$ will be even and the other odd when the numbers $P,Q$ have the forms:

\[
\begin{array}{rl}7.&-A,\quad+B\\8.&-A,\quad-B\\9.&+B,\quad+B^{\prime}\\10.&-B,\quad-B^{\prime}{}^{*)}\end{array}
\]

\HistoricalDisplayNote{*)}{\begin{tabular}{@{}ll@{}}Let &$l=1$ if both $P,Q\equiv3\,(\operatorname{mod.}4)$, otherwise $l=0$\\&$m=1$ if both $P,Q$ are negative, otherwise $m=0$\end{tabular}\par Then the relation depends on $l+m$.}

\emph{Example.} Let the given numbers be $-55$ and $+1197$, which belong to the fourth case. Now $1197$ is a nonresidue of one prime factor of $55$. That factor is the number $5$, while $-55$ is a nonresidue of three prime factors of $1197$, namely the numbers $3,3,19$.

If $P$ and $Q$ denote primes, these propositions reduce to those given in Article $131$. In this case $p$ and $q$ cannot be greater than $1$, so if $p$ is assumed even, it must be $=0$, \emph{that is,} $Q$ is a residue of $P$; if $p$ is odd, $Q$ is a nonresidue of $P$. And conversely. Thus, writing $a,b$ in place of $A,B$, we obtain from $8$ that if $-a$ is a residue or nonresidue of $b$, then $-b$ is a nonresidue or residue of $a$, which agrees with $3$ and $4$ of Article $131$.

In general, however, $Q$ can be a residue of $P$ only if $p=0$. So if $p$ is odd, $Q$ is certainly a nonresidue of $P$.

The propositions of the preceding article can also be derived from this without difficulty.

We will soon see, moreover, that this general presentation is more than sterile speculation, since a complete proof of the fundamental theorem could hardly be carried out without it.

\SourceLeaf{108}\Article{134}
We now turn to the deduction of these propositions.

I.\quad As before, think of $P$ as resolved into its prime factors, ignoring signs, and also resolve $Q$ into factors in any way, but taking account of the sign of $Q$. Pair each of the former factors with each of the latter. If $s$ denotes the number of all pairs in which the factor of $Q$ is a nonresidue of the factor of $P$, then $p$ and $s$ will be both even or both odd. For let the prime factors of $P$ be $f,f^{\prime},f^{\prime\prime}$, etc., and among the factors into which $Q$ has been resolved, let there be $m$ that are nonresidues of $f$, $m^{\prime}$ nonresidues of $f^{\prime}$, $m^{\prime\prime}$ nonresidues of $f^{\prime\prime}$, etc. It is then easy to see that

\[
s=m+m^{\prime}+m^{\prime\prime}+\text{etc.}
\]

while $p$ expresses how many of the numbers $m,m^{\prime},m^{\prime\prime}$, etc., are odd. It follows at once that $s$ is even when $p$ is even, and odd when $p$ is odd.

II.\quad This holds generally, however $Q$ is resolved into factors. Let us turn to particular cases. First, consider the cases where one of the numbers, $P$, is positive, while the other, $Q$, has either the form $+A$ or the form $-B$. Resolve $P,Q$ into their prime factors. Give every factor of $P$ a positive sign, and every factor of $Q$ a positive or negative sign according to whether it has the form $a$ or $b$. Then $Q$ will clearly have either the form $+A$ or $-B$, as required. Pair each factor of $P$ with each factor of $Q$, and let $s$, as before, denote the number of pairs in which the factor of $Q$ is a nonresidue of the factor of $P$. Similarly, let $t$ denote the number of pairs in which the factor of $P$ is a nonresidue of the factor of $Q$. The fundamental theorem shows that these two sets of pairs are identical, so $s=t$. Finally, what we have just proved gives $p\equiv s\, (\mathrm{mod.}\ 2)$, $q\equiv t\, (\mathrm{mod.}\ 2)$, and therefore $p\equiv q\, (\mathrm{mod.}\ 2)$.

We thus have Propositions $1,3,4$ and $6$ of Article $133$.

The remaining propositions can be obtained directly by a similar method, but require one new consideration. It is easier to derive them from the preceding results as follows.

III.\quad Again, let $P,Q$ denote any two coprime odd numbers, and $p,q$ the numbers of prime factors of $P,Q$ of which $Q$, $P$, respectively, are nonresidues. Finally, let $p^{\prime}$ be the number of prime factors of $P$ of which \SourceLeaf{109}$-Q$ is a nonresidue (when $Q$ itself is negative, $-Q$ clearly denotes a positive number). Divide all the prime factors of $P$ into four classes:

1) Factors of the form $a$ of which $Q$ is a residue.

2) Factors of the form $b$ of which $Q$ is a residue. Let their number be $\chi$.

3) Factors of the form $a$ of which $Q$ is a nonresidue. Let their number be $\psi$.

4) Factors of the form $b$ of which $Q$ is a nonresidue. Their number $=\omega$.

We then easily see that $p=\psi+\omega$, $p^{\prime}=\chi+\psi$.

\Needspace{5\baselineskip}
Now, when $P$ has the form $\pm A$, $\chi+\omega$, and therefore also $\chi-\omega$, is even. So $p^{\prime}=p+\chi-\omega\equiv p\, (\mathrm{mod.}\ 2)$. When $P$ has the form $\pm B$, a similar argument shows that the numbers $p,p^{\prime}$ are incongruent modulo $2$.

IV.\quad Let us apply this to the individual cases. First, let both $P$ and $Q$ have the form $+A$. By Proposition $1$, we have $p\equiv q\, (\mathrm{mod.}\ 2)$; but $p^{\prime}\equiv p\, (\mathrm{mod.}\ 2)$, so also $p^{\prime}\equiv q\ (\mathrm{mod.}\ 2)$. This agrees with Proposition $2$. --- Similarly, let $P$ have the form $-A$. With $Q$ of the form $+A$, we have $p\equiv q\, (\mathrm{mod.}\ 2)$ by Proposition $2$, which we have just proved. From this, since $p^{\prime}\equiv p$, we get $p^{\prime}\equiv q$. Proposition $5$ is therefore proved as well.

In the same way, Proposition $7$ follows from $3$; Proposition $8$ from either $4$ or $7$; Proposition $9$ from $6$; and Proposition $10$ from the same proposition.

\clearpage
%% ---- begin sections/fourth_section_135_144.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}\emph{Rigorous proof of the fundamental theorem.}\end{center}

\Article{135}
The preceding article did not prove the propositions of Article $133$, but showed that their truth depends on the truth of the fundamental theorem, which we assumed for the time being. The method of deduction itself, however, shows that they hold for the numbers $P,Q$ as long as the fundamental theorem holds when all the prime factors of these numbers are compared with one another, even if it does not hold generally. We now turn to the proof of the fundamental theorem itself, beginning with the following explanation.

\emph{We will say that the fundamental theorem is true up to a number $M$ if it holds for any two primes neither of which exceeds $M$.}

The same meaning applies when we say that the theorems of Articles $131,132,133$ are true up to some bound. It is easy to see that if the fundamental theorem is known to be true up to a bound, these propositions will also hold up to that same bound.

\SourceLeaf{110}\Article{136}
Checking the small numbers easily confirms the fundamental theorem and gives a bound up to which it certainly holds. We assume that this check has been made, but it does not matter how far we have taken it. It would even suffice to have confirmed it only up to the number $5$, and this requires just the single observation that $+5N3$, $\pm3N5$.

Now, if the fundamental theorem is not true generally, there will be some bound $T$ up to which it holds, but it will no longer hold up to the next number, $T+1$. This is the same as saying that there are two primes, the larger of which is $T+1$, whose comparison contradicts the fundamental theorem, while any other two primes, provided both are smaller than $T+1$, agree with it. So the propositions of Articles $131,132,133$ also hold up to $T$. We will now show that this supposition is impossible. We must distinguish the following cases according to the forms of $T+1$ and of the smaller prime, less than $T+1$, which we have supposed contradicts the theorem when compared with $T+1$. We denote that prime by $p$.

When both $T+1$ and $p$ have the form $4n+1$, the fundamental theorem could fail in two ways, namely if we had simultaneously \emph{either}

\[
\begin{array}{ll}&\pm pR(T+1)\quad\text{and}\quad\pm(T+1)Np\\\textit{or, simultaneously}&\pm pN(T+1)\quad\text{and}\quad\pm(T+1)Rp\end{array}
\]

When both $T+1$ and $p$ have the form $4n+3$, the fundamental theorem would fail if we had simultaneously \emph{either}

\[
\begin{array}{ll}&+pR(T+1)\quad\text{and}\quad-(T+1)Np\\\text{(or, equivalently}&-pN(T+1)\quad\text{and}\quad+(T+1)Rp)\\\textit{or}&+pN(T+1)\quad\text{and}\quad-(T+1)Rp\\\text{(or}&-pR(T+1)\quad\text{and}\quad+(T+1)Np)\end{array}
\]

\Needspace{8\baselineskip}
When $T+1$ has the form $4n+1$, but $p$ has the form $4n+3$, the fundamental theorem would fail if we had \emph{either}

\[
\begin{array}{ll}&\pm pR(T+1)\ \text{and}\ +(T+1)Np\ (\text{or}\ -(T+1)Rp)\\\textit{or}&\pm pN(T+1)\ \text{and}\ -(T+1)Np\ (\text{or}\ +(T+1)Rp)\end{array}
\]

\SourceLeaf{111}When $T+1$ has the form $4n+3$, but $p$ has the form $4n+1$, the fundamental theorem would fail if we had \emph{either}

\[
\begin{array}{ll}&+pR(T+1)\ (\text{or}\ -pN(T+1))\ \text{and}\ \pm(T+1)Np\\\textit{or}&+pN(T+1)\ (\text{or}\ -pR(T+1))\ \text{and}\ \pm(T+1)Rp\end{array}
\]

If we can prove that none of these eight cases can occur, we will also be certain that the truth of the fundamental theorem is not restricted by any bound. We now take up this task. But since some of these cases depend on others, we cannot keep the order in which we have listed them here.

\Needspace{9\baselineskip}
\Article{137}
\emph{First case. When $T+1$ has the form $4n+1$ $(=a)$, and $p$ has the same form, and moreover $\pm pRa$, we cannot have $\pm aNp$.} This was the first case above.

Let $+p\equiv e^2(\mathrm{mod.}\ a)$, with $e$ even and $<a$ (which can always be arranged). We must now distinguish two cases.

I.\quad When $e$ is not divisible by $p$, put $e^2=p+af$. Then $f$ is positive, of the form $4n+3$ (or of the form $B$), $<a$, and not divisible by $p$. Also $e^2\equiv p(\mathrm{mod.}\ f)$, \emph{that is,} $pRf$, and therefore, by Proposition $11$ of Article $132$, $\pm fRp$ (since $p,f<a$, these propositions hold for them). But we also have $afRp$, so $\pm aRp$ as well.

II.\quad When $e$ is divisible by $p$, put $e=gp$, and $e^2=p+aph$, or $pg^2=1+ah$. Then $h$ has the form $4n+3$ ($B$), and is coprime to $p$ and $g^2$. Also $pg^2Rh$, and therefore $pRh$, which by Proposition $11$ of Article $132$ gives $\pm hRp$. But we also have $-ahRp$, because $-ah\equiv1(\mathrm{mod.}\ p)$, so $\mp aRp$ as well.

\Needspace{9\baselineskip}
\Article{138}
\emph{Second case. When $T+1$ has the form $4n+1$ $(=a)$, $p$ the form $4n+3$, and $\pm pR(T+1)$, we cannot have $+(T+1)Np$, or $-(T+1)Rp$.} This was the fifth case above.

As above, let $e^2=p+fa$, with $e$ even and $<a$.

I.\quad When $e$ is not divisible by $p$, $f$ is not divisible by $p$ either. Moreover, $f$ is positive, of the form $4n+1$ (or $A$), and $<a$. We have $+pRf$, \SourceLeaf{112}and therefore $+fRp$ (Proposition 10 of Article 132). But we also have $+faRp$, so $+aRp$, or $-aNp$.

II. When $e$ is divisible by $p$, let $e=pg$, and $f=ph$. Then $g^2p=1+ha$. Now $h$ is positive, of the form $4n+3$ $(B)$, and coprime to $p$ and $g^2$. Also $+g^2pRh$, and therefore $+pRh$, which gives $-hRp$ (Proposition 13 of Article 132). But $-haRp$, so $+aRp$ and $-aNp$.

\Needspace{10\baselineskip}
\Article{139}
\textit{Third case. When $T+1$ has the form $4n+1$ $(=a)$, $p$ the same form, and $\pm pNa$, we cannot have $\pm aRp$.} (The second case above.)

Take a prime smaller than $a$ of which $+a$ is a nonresidue; we proved above that such primes exist (Articles 125, 129). We must consider two cases separately, according to whether this prime has the form $4n+1$ or $4n+3$, since it has not been proved that such primes exist in \textit{both} forms.

I. Let this prime have the form $4n+1$ and be $=a^{\prime}$. Then $\pm a^{\prime}Na$ (Article 131), and therefore $\pm a^{\prime}pRa$. So let $e^2\equiv a^{\prime}p\ (\mathrm{mod.}\ a)$, with $e$ even and $<a$. We must now distinguish four cases again.

1) When $e$ is divisible by neither $p$ nor $a^{\prime}$, put $e^2=a^{\prime}p\pm af$, taking the signs so that $f$ is positive. Then $f<a$, and it is coprime to $a^{\prime}$ and $p$; for the upper sign it has the form $4n+3$, and for the lower sign the form $4n+1$. For brevity, let $[x,y]$ denote the number of prime factors of the number $y$ of which $x$ is a nonresidue. Then $a^{\prime}pRf$, and therefore $[a^{\prime}p,f]=0$. So $[f,a^{\prime}p]$ is even (Propositions 1, 3 of Article 133), \textit{that is,} either $=0$ or $=2$. Thus $f$ is a residue of either both the numbers $a^{\prime},p$ or neither. The former is impossible, since $\pm af$ is a residue of $a^{\prime}$, and $\pm aNa^{\prime}$ by hypothesis; this gives $\pm fNa^{\prime}$. So $f$ must be a nonresidue of both the numbers $a^{\prime},p$. But since $\pm afRp$, we have $\pm aNp$. \mbox{\textit{Q. E. D.}}

2) When $e$ is divisible by $p$ but not by $a^{\prime}$, let $e=gp$, and $g^2p=a^{\prime}\pm ah$, choosing the sign so that $h$ is positive. Then $h<a$, and it is coprime to $a^{\prime},g$ and $p$; for the upper sign it has the form $4n+3$, and for the lower sign the form $4n+1$. From the equation $g^2p=a^{\prime}\pm ah$, on multiplying by $p$ and $a^{\prime}$, we easily deduce $pa^{\prime}Rh\,.\,.\,.\,.\,.(\alpha)$; $\pm ahpRa^{\prime}\,.\,.\,.\,.(\beta)$; $aa^{\prime}hRp\,.\,.\,.\,.\,.(\gamma)$. From $(\alpha)$ follows $[pa^{\prime},h]=0$, and therefore (Propositions 1, 3 of Article 133) $[h,pa^{\prime}]$ is even, \textit{that is,} \SourceLeaf{113}$h$ is a nonresidue of either both $p,a^{\prime}$ or neither. \textit{In the former case,} $(\beta)$ gives $\pm apNa^{\prime}$, and since $\pm aNa^{\prime}$ by hypothesis, we have $\pm pRa^{\prime}$. The fundamental theorem, which holds for the numbers $p,a^{\prime}$ smaller than $T+1$, then gives $\pm a^{\prime}Rp$. From this and $hNp$, by $(\gamma)$ we obtain $\pm aNp$. \mbox{\textit{Q. E. D.}} \textit{In the latter case,} $(\beta)$ gives $\pm apRa^{\prime}$, then $\pm pNa^{\prime}$, $\pm a^{\prime}Np$, and finally, together with $hRp$, by $(\gamma)$ we obtain $\pm aNp$. \mbox{\textit{Q. E. D.}}

3) When $e$ is divisible by $a^{\prime}$ but not by $p$, the proof proceeds almost exactly as in the preceding case. It will present no difficulty to anyone who has understood that case thoroughly.

4) When $e$ is divisible by both $a^{\prime}$ and $p$, and therefore also by their product $a^{\prime}p$ (we assume the numbers $a^{\prime},p$ to be \textit{unequal}, since otherwise what we are trying to prove, namely $aNp$, would already be contained in the hypothesis $aNa^{\prime}$), let $e=ga^{\prime}p$, and $g^2a^{\prime}p=1\pm ah$. Then $h<a$, and it is coprime to $a^{\prime}$ and $p$; for the upper sign it has the form $4n+3$, and for the lower sign the form $4n+1$. It is easy to see that the following can be deduced from this equation: $a^{\prime}pRh\,.\,.\,.\,.(\alpha)$; $\pm ahRa^{\prime}\,.\,.\,.\,.(\beta)$; $\pm ahRp\,.\,.\,.\,.(\gamma)$. From $(\alpha)$, which agrees with $(\alpha)$ in (2), we find as there that either $hRp$, $hRa^{\prime}$ hold simultaneously, or $hNp$, $hNa^{\prime}$. But in the former case, $(\beta)$ would give $aRa^{\prime}$, contrary to the hypothesis. So $hNp$, and therefore by $(\gamma)$ also $aNp$.

II. When this prime has the form $4n+3$, the proof is so similar to the preceding one that we thought it unnecessary to give it. For those eager to work it out for themselves (which we strongly recommend), we only note that, after reaching an equation such as $e^2=bp\pm af$ (where $b$ denotes that prime), it will make the argument clearer to consider the two signs separately.

\Needspace{8\baselineskip}
\Article{140}
\textit{Fourth case. When $T+1$ has the form $4n+1$ $(=a)$, $p$ the form $4n+3$, and $\pm pNa$, we cannot have $+aRp$, or $-aNp$.} (The sixth case above.)

Since its proof is exactly like the proof of the third case, we omit its proof too for brevity.

\SourceLeaf{114}\Needspace{9\baselineskip}
\Article{141}
\textit{Fifth case. When $T+1$ has the form $4n+3$ $(=b)$, $p$ the same form, and $+pRb$, or $-pNb$, we cannot have $+bRp$, or $-bNp$.} (The third case above.)

Let $p\equiv e^2\ (\mathrm{mod.}\ b)$, with $e$ even and $<b$.

I. When $e$ is not divisible by $p$, put $e^2=p+bf$. Then $f$ is positive, of the form $4n+3$, $<b$, and coprime to $p$. Also $pRf$, and therefore, by Proposition 13 of Article 132, $-fRp$. From this and $+bfRp$ we get $-bRp$, and therefore $+bNp$. \mbox{\textit{Q. E. D.}}

II. When $e$ is divisible by $p$, let $e=pg$, and $ggp=1+bh$. Then $h$ has the form $4n+1$ and is coprime to $p$; $p\equiv g^2p^2\ (\mathrm{mod.}\ h)$, and therefore $pRh$. This gives $+hRp$ (Proposition 10 of Article 132), which together with $-bhRp$ yields $-bRp$, or $+bNp$. \mbox{\textit{Q. E. D.}}

\Needspace{8\baselineskip}
\Article{142}
\textit{Sixth case. When $T+1$ has the form $4n+3$ $(=b)$, $p$ the form $4n+1$, and $pRb$, we cannot have $\pm bNp$.} (The seventh case above.)

We omit the proof, which is exactly like the preceding one.

\Needspace{9\baselineskip}
\Article{143}
\textit{Seventh case. When $T+1$ has the form $4n+3$ $(=b)$, $p$ the same form, and $+pNb$, or $-pRb$, we cannot have $+bNp$, or $-bRp$.} (The fourth case above.)

Let $-p\equiv e^2\ (\mathrm{mod.}\ b)$, with $e$ even and $<b$.

I. When $e$ is not divisible by $p$, let $-p=e^2-bf$. Then $f$ is positive, of the form $4n+1$, coprime to $p$, and smaller than $b$ (for $e$ is certainly no greater than $b-1$, and $p<b-1$, so $bf=e^2+p<b^2-b$, \textit{that is,} $f<b-1$). Also $-pRf$, which gives $+fRp$ (Proposition 10 of Article 132); from this and $+bfRp$ we get $+bRp$, or $-bNp$.

II. When $e$ is divisible by $p$, let $e=pg$, and $g^2p=-1+bh$. Then $h$ is positive, of the form $4n+3$, coprime to $p$, and $<b$. Also $-pRh$, which gives $+hRp$ (Proposition 14 of Article 132). From this and $bhRp$ follows $+bRp$, or $-bNp$. \mbox{\textit{Q. E. D.}}

\SourceLeaf{115}\Needspace{8\baselineskip}
\Article{144}
\textit{Eighth case. When $T+1$ has the form $4n+3$ $(=b)$, $p$ the form $4n+1$, and $+pNb$, or $-pRb$, we cannot have $\pm bRp$.} (The last case above.)

The proof proceeds just as in the preceding case.

\clearpage
%% ---- begin sections/fourth_section_145_152.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}\textit{An analogous method for proving the theorem of Article 114.}\end{center}

\Article{145}
In the preceding proofs we always took an even value for $e$ (Articles 137\,..\,144). An odd value could also have been used, but we would then have had to introduce further distinctions. Those who enjoy these investigations will find it useful to try working out these cases for themselves. We would also then have had to assume the theorems concerning the residues $+2$ and $-2$. But since our proof was completed without these theorems, it gives us a new method of proving them. This is worth something, since the methods we used above to prove that $\pm2$ is a residue of every prime of the form $8n+1$ may seem less direct. We will assume that the remaining cases (concerning primes of the forms $8n+3$, $8n+5$, $8n+7$) have been proved by the methods given above, and that this theorem has only been found by examining examples. The following reasoning will turn this evidence into certainty.

If $\pm2$ were not a residue of all primes of the form $8n+1$, let the smallest prime of this form of which $\pm2$ is a nonresidue be $=a$, so that the theorem holds for all primes smaller than $a$. Then take a prime $<\frac{1}{2}a$ of which $a$ is a nonresidue (its existence follows easily from Article 129). Let it be $=p$. The fundamental theorem then gives $pNa$, and this gives $\pm2pRa$. --- So let $e^2\equiv2p\ (\mathrm{mod.}\ a)$, with $e$ odd and $<a$. We must now distinguish two cases.

I. When $e$ is not divisible by $p$, let $e^2=2p+aq$. Then $q$ is positive, of the form $8n+7$ or $8n+3$ (according to whether $p$ has the form $4n+1$ or $4n+3$), $<a$, and not divisible by $p$. Divide all the prime factors of $q$ into four classes: let there be $e$ of the form $8n+1$, $f$ of the form $8n+3$, $g$ of the form $8n+5$, and $h$ of the form $8n+7$. Let the product of the factors in the first class be $E$, and the products of the factors in the second, third and fourth classes respectively $F,G.H$\HistoricalNote{*)}{If a class contains no factors, we must write $1$ in place of their product.}.

\SourceLeaf{116}With this done, consider \textit{first} the case where $p$ has the form $4n+1$, or $q$ the form $8n+7$. It is easy to see that $2RE$, $2RH$, which gives $pRE$, $pRH$, and finally $ERp$, $HRp$. Also $2$ is a nonresidue of every factor of the form $8n+3$ or $8n+5$, and so is $p$; therefore each such factor is a nonresidue of $p$. It follows easily that $FG$ is a residue of $p$ if $f+g$ is even, and a nonresidue if $f+g$ is odd. But $f+g$ cannot be odd: listing all the cases shows that $EFGH$, or $q$, would have either the form $8n+3$ or $8n+5$ if $f+g$ were odd, whatever the individual $e,f,g,h$ might be, contrary to the hypothesis. Thus $FGRp$, $EFGHRp$, or $qRp$, and finally, because $aqRp$, $aRp$, contrary to the hypothesis. \textit{Second,} when $p$ has the form $4n+3$, we can similarly show that $pRE$, and therefore $ERp$; $-pRF$, and therefore $FRp$; and finally that $g+h$ is even, so $GHRp$. This finally gives $qRp$, $aRp$, contrary to the hypothesis.

II. When $e$ is divisible by $p$, the proof can be carried out in a similar way and worked out without difficulty by experienced readers (the only readers for whom this article is written). We omit it for brevity.

\Needspace{10\baselineskip}
\begin{center}\textit{Solution of the general problem.}\end{center}

\Article{146}
The fundamental theorem and the propositions concerning the residues $-1$ and $\pm2$ always let us determine whether any given number is a residue or nonresidue of a given prime. It will be useful, however, to bring together here the other results given above, so that we have everything needed to solve the following

\textsc{Problem:} \textit{Given any two numbers $P$, $Q$, determine whether the second, $Q$, is a residue or nonresidue of the first, $P$.}

\textit{Solution.} I. Let $P=a^{\alpha}b^{\beta}c^{\gamma}$, etc., where $a,b,c$, etc., denote distinct positive primes (since $P$ must clearly be taken in absolute value). For brevity, in this article we will call the \textit{relation} of two numbers $x,y$ simply the relation in which the first, $x$, is a residue or nonresidue of the second, $y$. Thus the relation of $Q,P$ depends on the relations of $Q,a^{\alpha}$; $Q,b^{\beta}$, etc. (Article 105).

II. To find the relation of $Q,a^{\alpha}$ (the same applies to the others, $Q,b^{\beta}$, etc.), we must distinguish two cases.

\SourceLeaf{117}1. When $Q$ is divisible by $a$, put $Q=Q^{\prime}a^e$, so that $Q^{\prime}$ is not divisible by $a$. If $e=\alpha$ or $e>\alpha$, then $QRa^{\alpha}$; if $e<\alpha$ and the exponent is odd, then $QNa^{\alpha}$; finally, if $e<\alpha$ and the exponent is even, $Q$ has the same relation to $a^{\alpha}$ as $Q^{\prime}$ has to $a^{\alpha-e}$. This reduces the present case to

2. When $Q$ is not divisible by $a$. Here we again distinguish two cases.

$(A)$ When $a=2$. Then $QRa^{\alpha}$ always holds when $\alpha=1$. When $\alpha=2$, $Q$ must have the form $4n+1$; finally, when $\alpha=3$ or $>3$, $Q$ must have the form $8n+1$. If this condition holds, then $QRa^{\alpha}$.

$(B)$ When $a$ is another prime. Then $Q$ has the same relation to $a^{\alpha}$ as to $a$ (see Article 101).

III. The relation of any number $Q$ to an odd prime $a$ is found as follows. When $Q>a$, replace $Q$ by its least positive residue modulo $a$\HistoricalNote{*)}{\textit{Residue} in the sense of Article 4. --- It is usually better to take the \textit{absolutely} least residue.}. This has the same relation to $a$ as $Q$ does.

Next, resolve $Q$, or the number taken in its place, into its prime factors $p,p^{\prime},p^{\prime\prime}$, etc., adding the factor $-1$ when $Q$ is negative. The relation of $Q$ to $a$ is known to depend on the relations of the individual $p,p^{\prime},p^{\prime\prime}$, etc., to $a$. Specifically, if $2m$ of these factors are nonresidues of $a$, then $QRa$; if there are $2m+1$, then $QNa$. It is easy to see that if among the factors $p,p^{\prime},p^{\prime\prime}$, etc., two, four, six, or generally $2k$ equal ones occur, they can safely be left out.

IV. If the factors $p.p^{\prime},p^{\prime\prime}$ include $-1$ and $2$, their relation to $a$ can be found from Articles 108, 112, 113, 114. The relation of the remaining factors to $a$ depends on the relation of $a$ to them (the fundamental theorem and the propositions of Article 131). Let $p$ be one of them. Treating the numbers $a,p$ as we previously treated $Q$ and $a$, which are respectively larger, we find that the relation of $a$ to $p$ can either be determined from Articles 108---114 (if the least residue of $a$ $(\mathrm{mod.}\ p)$ has no odd prime factors), or depends in turn on the relation of $p$ to certain primes smaller than $p$. The same applies to the remaining factors $p^{\prime},p^{\prime\prime}$, etc. It is now easy to see that \SourceLeaf{118}continuing this operation eventually brings us to numbers whose relations can be determined from the propositions of Articles 108---114. An example will make this clearer.

\textit{Example.} We seek the relation of $+453$ to $1236$. We have $1236=4.3.103$; $+453R4$ by II. 2 $(A)$; $+453R3$ by II. 1. So it remains to find the relation of $+453$ to $103$. This is the same as that of $+41$ $(\equiv453,\ \mathrm{mod.}\ 103)$ to $103$, and the same as that of $+103$ to $41$ (by the fundamental theorem), or of $-20$ to $41$. But $-20R41$, since $-20=-1.2.2.5$; $-1R41$ (Article 108); and $+5R41$, because $41\equiv1$ and it is therefore a residue of $5$ (by the fundamental theorem). Thus $+453R103$, and finally $+453R1236$. In fact, $453\equiv297^2\ (\mathrm{mod.}\ 1236)$.

\Needspace{12\baselineskip}
\begin{center}\textit{Linear forms containing all primes of which any given number is a residue or nonresidue.}\end{center}

\Article{147}
Given any number $A$, we can exhibit certain \textit{formulas} containing all numbers coprime to $A$ of which $A$ is a residue, or all numbers that can be \textit{divisors} of numbers of the form $xx-A$ (where $xx$ denotes an indeterminate square)\HistoricalNote{*)}{We will simply call such numbers \textit{divisors of $xx-A$}; the meaning of \textit{non-divisors} is then clear.}. For brevity, however, we consider only those divisors that are odd and coprime to $A$, since the remaining cases easily reduce to these.

First, let $A$ be either a positive prime of the form $4n+1$ or a negative prime of the form $4n-1$. By the fundamental theorem, all primes that, taken positively, are residues of $A$ will be divisors of $xx-A$; all primes (except the number $2$, which is always a divisor) that are nonresidues of $A$ will be non-divisors of $xx-A$. Let all residues of $A$ smaller than $A$ (excluding zero) be $r,r^{\prime},r^{\prime\prime}$, etc., and all nonresidues $n,n^{\prime},n^{\prime\prime}$, etc. Every prime contained in one of the forms $Ak+r$, $Ak+r^{\prime}$, $Ak+r^{\prime\prime}$, etc., will be a divisor of $xx-A$, while every prime in one of the forms $Ak+n$, $Ak+n^{\prime}$, etc., will be a non-divisor, where $k$ denotes an indeterminate integer. We call the former \textit{divisor forms of $xx-A$}, and the latter \textit{non-divisor forms}. There are $\frac{1}{2}(A-1)$ of each. Further, if $B$ is an odd composite number and $ARB$, all prime factors of $B$ lie in one of the \SourceLeaf{119}former forms, and so does $B$. Thus \textit{every} odd number contained in a non-divisor form is a non-divisor of $xx-A$. But this theorem cannot be reversed: if $B$ is an odd composite non-divisor of $xx-A$, some prime factors of $B$ will be non-divisors; if their number is \textit{even}, $B$ will nevertheless lie in a divisor form. See Article 99.

\textit{Example.} In this way, for $A=-11$ we find the following divisor forms of $xx+11$: $11k+\nobreak{}1,\allowbreak{}3,\allowbreak{}4,\allowbreak{}5,\allowbreak{}9$; the non-divisor forms are $11k+\nobreak{}2,\allowbreak{}6,\allowbreak{}7,\allowbreak{}8,\allowbreak{}10$. Thus $-11$ is a nonresidue of all odd numbers contained in one of the latter forms, but a residue of all primes belonging to one of the former.

\Needspace{12\baselineskip}
Similar forms exist for the divisors and non-divisors of $xx-A$, whatever number $A$ denotes. It is easy to see, however, that we need consider only values of $A$ not divisible by any square. For if $A=a^2A^{\prime}$, all divisors\HistoricalNote{*)}{Those coprime to $A$, of course.} of $xx-A$ are also divisors of $xx-A^{\prime}$, and the same holds for non-divisors. --- We distinguish three cases: 1) when $A$ has the form $+(4n+1)$ or $-(4n-1)$; 2) when $A$ has the form $-(4n+1)$ or $+(4n-1)$; 3) when $A$ is even, or has the form $\pm(4n+2)$.

\Needspace{10\baselineskip}
\Article{148}
\textit{First case:} when $A$ has the form $+(4n+1)$ or $-(4n-1)$. Resolve $A$ into its prime factors, giving a positive sign to those of the form $4n+1$, and a negative sign to those of the form $4n-1$ (so their product is $=A$). Let these factors be $a,b,c,d$, etc. Divide all numbers smaller than $A$ and coprime to $A$ into two classes. Put in the first class all numbers that are nonresidues of none of $a,b,c,d$, etc., or of two, or four, or generally an even number of them; in the second, those that are nonresidues of one of $a,b,c$, etc., or of three, etc., or generally an odd number. Denote the former by $r,r^{\prime},r^{\prime\prime}$, etc., and the latter by $n,n^{\prime},n^{\prime\prime}$, etc. Then $Ak+r$, $Ak+r^{\prime}$, $Ak+r^{\prime\prime}$, etc., are divisor forms of $xx-A$, while $Ak+n$, $Ak+n^{\prime}$, etc., are non-divisor forms of $xx-A$ (\textit{that is, every prime except $2$ is a divisor or non-divisor of $xx-A$ according to whether it lies in one of the former or latter forms}). For if $p$ is \SourceLeaf{120}a positive prime and a residue or nonresidue of one of $a,b,c$, etc., that number itself is a residue or nonresidue of $p$ (by the fundamental theorem). So if $a,b,c$, etc., include $m$ numbers of which $p$ is a nonresidue, just as many are nonresidues of $p$. Thus if $p$ lies in one of the former forms, $m$ is even and $ARp$; if it lies in one of the latter, $m$ is odd and $ANp$.

\textit{Example.} Let $A=+105=-3\times+5\times-7$. Then $r,r^{\prime},r^{\prime\prime}$, etc., are the following: $1,\allowbreak{}4,\allowbreak{}16,\allowbreak{}46,\allowbreak{}64,\allowbreak{}79$ (nonresidues of none of $3,\allowbreak{}5,\allowbreak{}7$); $2,\allowbreak{}8,\allowbreak{}23,\allowbreak{}32,\allowbreak{}53,\allowbreak{}92$ (nonresidues of $3,\allowbreak{}5$); $26,\allowbreak{}41,\allowbreak{}59,\allowbreak{}89,\allowbreak{}101,\allowbreak{}104$ (nonresidues of $3,\allowbreak{}7$); $13,\allowbreak{}52,\allowbreak{}73,\allowbreak{}82,\allowbreak{}97,\allowbreak{}103$ (nonresidues of $5,\allowbreak{}7$). --- The numbers $n,n^{\prime},n^{\prime\prime}$, etc., are the following: $11,\allowbreak{}29,\allowbreak{}44,\allowbreak{}71,\allowbreak{}74,\allowbreak{}86$; $22,\allowbreak{}37,\allowbreak{}43,\allowbreak{}58,\allowbreak{}67,\allowbreak{}88$; $19,\allowbreak{}31,\allowbreak{}34,\allowbreak{}61,\allowbreak{}76,\allowbreak{}94$; $17,\allowbreak{}38.47,\allowbreak{}62,\allowbreak{}68,\allowbreak{}83$. The first six are nonresidues of $3$, the next six nonresidues of $5$, followed by the nonresidues of $7$, and finally those that are nonresidues of all three at once.

The theory of combinations and Articles 32, 96 easily show that the number of $r,r^{\prime},r^{\prime\prime}$, etc., is
\[
=t\left(1+\frac{l\, .\, l-1}{1\, .\, 2}+\frac{l\, .\, l-1\, .\, l-2\, .\, l-3}{1\, .\, 2\, .\, 3\, .\, 4}+ .\, .\, .\, .\, .\right)
\]
and the number of $n,n^{\prime},n^{\prime\prime}$, etc.,
\[
=t\left(l+\frac{l\, .\, l-1\, .\, l-2}{1\, .\, 2\, .\, 3}+\frac{l\, .\, l-1\, .\, .\, .\, .\, l-4}{1\, .\, 2\, .\, .\, .\, .\, 5}+ .\, .\, .\right)
\]
where $l$ denotes the number of $a,b,c$, etc.;
\[
t=2^{-l}(a-1)(b-1)(c-1)\text{ etc.}
\]
and each series is continued until it terminates. (There are $t$ numbers that are residues of all of $a,b,c$, etc., $\frac{t\, .\, l\, .\, l-1}{1\, .\, 2}$ that are nonresidues of two, etc.; but brevity does not permit us to explain this proof more fully.) The sum of each series\HistoricalNote{*)}{Leaving out the factor $t$.} is $=2^{l-1}$. The first comes from
\[
1+(l-1)+\frac{l-1\, .\, l-2}{1\, .\, 2}+ .\, .\, .
\]
by joining the second and third terms, the fourth and fifth, etc.; the second comes from the same series by joining the first and second terms, the third and fourth, etc. Thus there are as many divisor forms of $xx-A$ as non-divisor forms, namely $\frac{1}{2}(a-1)(b-1)(c-1)$, etc.

\SourceLeaf{121}\Needspace{10\baselineskip}
\Article{149}
We can consider the \textit{second and third cases} together here. We can always put $A$ $=(-1)Q$, or $=(+2)Q$, or $=(-2)Q$, where $Q$ denotes a number of the form $+(4n+1)$ or $-(4n-1)$, such as we considered in the preceding article. In general, let $A=\alpha Q$, with $\alpha$ either $=-1$ or $=\pm2$. Then $A$ is a residue of all numbers of which either both $\alpha$ and $Q$ are residues or neither is; it is a nonresidue of all numbers of which exactly one of $\alpha,Q$ is a nonresidue. The divisor and non-divisor forms of $xx-A$ follow easily. If $\alpha=-1$, divide all numbers smaller than $4A$ and coprime to it into two classes. Put in the first those lying in a divisor form of $xx-Q$ and also in the form $4n+1$, and those lying in a non-divisor form of $xx-Q$ and also in the form $4n+3$; put the rest in the second. Let the former be $r,r^{\prime},r^{\prime\prime}$, etc., and the latter $n,n^{\prime},n^{\prime\prime}$, etc. Then $A$ is a residue of all primes in one of the forms $4Ak+r$, $4Ak+r^{\prime}$, $4Ak+r^{\prime\prime}$, etc., and a nonresidue of all primes in one of the forms $4Ak+n$, $4Ak+n^{\prime}$, etc. --- If $\alpha=\pm2$, divide all numbers smaller than $8Q$ and coprime to it into two classes. Put in the first those lying in a divisor form of $xx-Q$ and also in one of the forms $8n+1$, $8n+7$ for the upper sign, or $8n+1$, $8n+3$ for the lower sign; also those lying in a non-divisor form of $xx-Q$ and in one of $8n+3$, $8n+5$ for the upper sign, or $8n+5$, $8n+7$ for the lower sign. Put the rest in the second class. Denoting the numbers of the first class by $r,r^{\prime},r^{\prime\prime}$, etc., and those of the second by $n,n^{\prime},n^{\prime\prime}$, etc., $\pm2Q$ is a residue of all primes in one of the forms $8Qk+r$, $8Qk+r^{\prime}$, $8Qk+r^{\prime\prime}$, etc., and a nonresidue of all primes in one of the forms $8Qk+n$, $8Qk+n^{\prime}$, $8Qk+n^{\prime\prime}$, etc. It can easily be proved that here too there are as many divisor forms of $xx-A$ as non-divisor forms.

\textit{Example.} This gives $+10$ as a residue of all primes in one of the forms $40k+\nobreak{}1,\allowbreak{}3,\allowbreak{}9,\allowbreak{}13,\allowbreak{}27,\allowbreak{}31,\allowbreak{}37,\allowbreak{}39$, but a nonresidue of all primes contained in one of $40k+\nobreak{}7,\allowbreak{}11,\allowbreak{}17,\allowbreak{}19,\allowbreak{}21,\allowbreak{}23,\allowbreak{}29,\allowbreak{}33$.

\SourceLeaf{122}\Needspace{8\baselineskip}
\Article{150}
These forms have several quite notable properties, but we give just one. If $B$ is a composite number coprime to $A$, and $2m$ of its prime factors lie in a non-divisor form of $xx-A$, then $B$ lies in a divisor form of $xx-A$. If, however, the number of prime factors of $B$ lying in a non-divisor form of $xx-A$ is odd, $B$ too lies in a non-divisor form. We omit the proof, which is not difficult. It follows that every prime, and also every odd composite number coprime to $A$ that lies in a non-divisor form, is a non-divisor: some prime factor of such a number must necessarily be a non-divisor.

\Needspace{12\baselineskip}
\begin{center}\textit{The work of others on these investigations.}\end{center}

\Article{151}
The fundamental theorem, certainly one of the most elegant results of this kind, has not so far been stated by anyone in the simple form given above. This is all the more surprising since the distinguished Euler already knew certain other propositions resting on it, from which he could easily have returned to it. He knew that there are certain forms containing all prime divisors of numbers of the form $xx-A$, and other forms containing all prime non-divisors of numbers of that same form, so that the latter exclude the former; and he had found a method for determining these forms. But all his attempts to reach a proof were unsuccessful and only made this truth, found from examples, more probable. In his paper \textit{Novae demonstrationes circa divisores numerorum formae $xx+nyy$}, read to the St Petersburg Academy on 20 November 1775 and preserved after the death of that great man in \textit{Vol.} I of the Academy's \textit{Nov. Act.}, p. 47 ff., he does seem to have thought he had succeeded. But an error entered here: on p. 65 he \textit{tacitly} assumed that such divisor and non-divisor forms exist\HistoricalNote{*}{Namely, that there are numbers $r,r^{\prime},r^{\prime\prime}$, etc.; $n,n^{\prime},n^{\prime\prime}$, etc., all different and $<4A$, such that all prime divisors of $xx-A$ lie in one of the forms $4Ak+r$, $4Ak+r^{\prime}$, etc., and all prime non-divisors in one of $4Ak+n$, $4Ak+n^{\prime}$, etc. (where $k$ denotes an indeterminate number).}. From this it was not difficult to derive \textit{what} they must be, but the method he used to support this supposition does not seem \SourceLeaf{123}suitable. In another paper, \textit{De criteriis aequationis $fxx+gyy=hzz$ utrumque resolutionem admittat necne}, Opusc. Anal., Vol. I (where $f,g,h$ are given, and $x,y,z$ indeterminate), he found by examining examples that if the equation is solvable for some value $h=s$, it is also solvable for every other value congruent to $s$ modulo $4fg$, provided it is a prime. The supposition we mentioned can easily be proved from this proposition. But the proof of this theorem too eluded all his efforts\HistoricalNote{*)}{As he admits himself, in the cited work, p. 216: ``A proof of this most elegant theorem is still wanted, after many have long sought it in vain.\,\ldots\ Whoever succeeds in finding a proof of this theorem must therefore be thought to have achieved a great deal.'' --- Many other passages of Opusc. Anall. show how eagerly that immortal man wanted a proof of this theorem and others that are only special cases of the fundamental theorem. Compare \textit{Additamentum ad diss.} VIII, Vol. I, and \textit{diss.} XIII, Vol. II, and several papers in Comment. Petrop., already cited in various places.}. This is not surprising, since in our view one had to start from the fundamental theorem. The truth of this proposition will, moreover, follow directly from what we teach in the next section.

After Euler, the distinguished Le Gendre worked on the same subject in his excellent paper \textit{Recherches d'analyse indéterminée}, Hist. de l'Ac. des Sc., 1785, p. 465 ff. He reached a theorem equivalent in substance to the fundamental theorem: if $p,q$ denote two positive primes, the absolutely least residues of the powers $p^{\frac{q-1}{2}}$, $q^{\frac{p-1}{2}}$ modulo $q,p$, respectively, are either both $+1$ or both $-1$ when either $p$ or $q$ has the form $4n+1$. When both $p$ and $q$ have the form $4n+3$, one least residue is $+1$ and the other $-1$ (p. 516). By Article 106, it follows that the \textit{relation} (in the sense of Article 146) of $p$ to $q$ and of $q$ to $p$ is \textit{the same} when either $p$ or $q$ has the form $4n+1$, and \textit{opposite} when both $p$ and $q$ have the form $4n+3$. This proposition is among those of Article 131; it also follows from 1, 3, 9 of Article 133. Conversely, the fundamental theorem can be derived from it. Le Gendre also attempted a proof; since it is highly ingenious, we will discuss it more fully in the next section. But he assumed several things without proof (as he himself admits on p. 520, \textit{We have only assumed}, etc.), some of which have so far been proved by no one, and some, in our view at least, cannot be proved without the fundamental theorem itself. So his approach seems unable to reach the goal, and our proof must be regarded as the first. --- We will, moreover, give \textit{two other proofs} of this most important theorem below, entirely different from the preceding proof and from each other.

\SourceLeaf{124}\Needspace{12\baselineskip}
\begin{center}\textit{Quadratic congruences with a linear term.}\end{center}

\Article{152}
So far we have treated the pure congruence $xx\equiv A\ (\mathrm{mod.}\,m)$ and shown how to decide whether it is solvable. Finding \textit{the roots themselves} was reduced in Article 105 to the case where $m$ is a prime or a power of a prime, and the latter case in Article 101 to the case where $m$ is a prime. For this case, what we gave in Article 61 ff., together with what we will teach in Sections V and VIII, contains almost everything that can be obtained by direct methods. But where these methods apply, they are usually infinitely longer than the indirect methods we will teach in Section VI, and are therefore notable more for their beauty than for their practical usefulness. --- \textit{Quadratic congruences with a linear term} can easily be reduced to pure ones. Given the congruence
\[
axx+bx+c\equiv 0
\]
to be solved modulo $m$, the following congruence is equivalent to it:
\[
4aaxx+4abx+4ac\equiv 0\ (\mathrm{mod.}\,4am)
\]
\textit{that is,} every number satisfying either one also satisfies the other. This can be written as
\[
(2ax+b)^2\equiv bb-4ac\ (\mathrm{mod.}\,4am)
\]
from which all values of $2ax+b$ smaller than $4am$, if there are any, can be found. Denoting these by $r,r^{\prime},r^{\prime\prime}$, etc., all solutions of the proposed congruence follow from the solutions of the congruences
\[
2ax\equiv r-b,\quad 2ax\equiv r^{\prime}-b\text{ etc.}\ (\mathrm{mod.}\,4am)
\]
which we taught how to find in Section II. We also observe that various tricks can usually shorten the solution. \textit{For example,} in place of the proposed congruence one can find an equivalent congruence
\[
a^{\prime}xx+2b^{\prime}x+c^{\prime}\equiv 0
\]
in which $a^{\prime}$ divides $m$. Brevity does not allow us to explain this here; the last section may be consulted on these matters.

\clearpage
%% ---- begin sections/fifth_section_153_158.tex (inlined; the line after its last line continues the line that input it)
\pdfbookmark[0]{Section V: Quadratic forms and indeterminate equations}{en-section-five}\hypertarget{en-section-five}{}\zlabel{en-section-five}
\SourceLeaf{125}
\begin{center}
SECTION FIVE

QUADRATIC FORMS AND

INDETERMINATE EQUATIONS OF THE SECOND DEGREE
\end{center}
\begin{center}\rule{.35\linewidth}{.4pt}\end{center}

\begin{center}
\textit{Aim of the investigation; definition and notation of forms.}
\end{center}

\Article{153}
In this section we will mainly study functions of two indeterminates $x,y$ of the form
\[
axx+2bxy+cyy
\]
where $a,b,c$ are given integers. We will call these \textit{forms of the second degree}, or simply \textit{forms}. This investigation will provide the basis for solving the famous problem of finding all solutions of any indeterminate equation of the second degree in two unknowns, whether the unknowns are required to have integer values or only rational values. The distinguished Lagrange has already solved this problem in full generality. Many further results about the nature of \textit{forms} have been discovered for the first time, either by this great geometer himself or by the distinguished Euler; others, discovered earlier by Fermat, have been supplied with proofs by them. But as we pursued our investigation of forms closely, so many new results presented themselves that we thought it worth taking up the whole subject again from the beginning. We had all the more reason to do so because we found that the discoveries of these men, scattered over many places, were known to few people; because the method we will use is largely our own; and finally
\SourceLeaf{126}
because our results could not even be understood without a fresh account of theirs. We have no doubt that many excellent results in this field still lie hidden, on which others can try their strength. We will always give the history of notable results in its proper place.

We will denote the form $axx+2bxy+cyy$, when the indeterminates $x,y$ are not at issue, by $(a,b,c)$. This notation will thus stand, without specifying the indeterminates, for the sum of three parts: the product of the given number $a$ and the square of any indeterminate; the product of twice the number $b$, this indeterminate and another indeterminate; and the product of the number $c$ and the square of the second indeterminate. \textit{For example}, $(1,0,2)$ will denote the sum of a square and twice a square. Although the forms $(a,b,c)$ and $(c,b,a)$ denote the same thing if we consider only the \textit{parts themselves}, they differ if we also consider the \textit{order} of the parts. We will therefore distinguish them carefully from now on; the advantages of doing this will become clear enough in what follows.

\Needspace{8\baselineskip}
\begin{center}
\textit{Representation of numbers; determinant.}
\end{center}

\Article{154}
We will say that a given number is \textit{represented} by a given form if integer values are assigned to the indeterminates of the form so that its value equals the given number. We have the following

\textsc{Theorem.} \textit{If the number $M$ can be represented by the form $(a,b,c)$ so that the values of the indeterminates that give this representation are relatively prime, then $bb-ac$ is a quadratic residue of the number $M$.}

\textit{Proof.} Let the values of the indeterminates be $m,n$, so that
\[
amm+2bmn+cnn=M
\]
and choose numbers $\mu,\nu$ so that $\mu m+\nu n=1$ (Article 40). Expansion easily shows that
\[
\begin{aligned}
&amm+2bmn+cnn)(a\nu\nu-2b\mu\nu+c\mu\mu\\
&\qquad={}(\mu(mb+nc)-\nu(ma+nb))^2-(bb-ac)(m\mu+n\nu)^2
\end{aligned}
\]
or
\[
M(a\nu\nu-2b\mu\nu+c\mu\mu)=(\mu(mb+nc)-\nu(ma+nb))^2-(bb-ac)
\]
So
\SourceLeaf{127}
\[
bb-ac\equiv(\mu(mb+nc)-\nu(ma+nb))^2\ (\mathrm{mod.}\,M)
\]
that is, $bb-ac$ is a quadratic residue of $M$.

We will call the number $bb-ac$ the \textit{determinant} of the form $(a,b,c)$; we will show later that the properties of a form depend above all on the nature of this number.

\begin{center}
\textit{Values of the expression $\BareRoot{(bb-ac)}(\mathit{mod.}\,M)$ to which a representation of the number $M$ by the form $(a,b,c)$ belongs.}
\end{center}

\Article{155}
Thus
\[
\mu(mb+nc)-\nu(ma+nb)
\]
is a value of the expression
\[
\BareRoot{(bb-ac)}\ (\mathrm{mod.}\,M)
\]
Now the numbers $\mu,\nu$ can be chosen in infinitely many ways so that $\mu m+\nu n=1$, giving one value after another of that expression. Let us see how these values are related. Suppose not only that $\mu m+\nu n=1$, but also that $\mu^{\prime}m+\nu^{\prime}n=1$, and put
\[
\mu(mb+nc)-\nu(ma+nb)=v,\quad
\mu^{\prime}(mb+nc)-\nu^{\prime}(ma+nb)=v^{\prime}
\]
Multiplying the equation $\mu m+\nu n=1$ by $\mu^{\prime}$, the other equation $\mu^{\prime}m+\nu^{\prime}n=1$ by $\mu$, and subtracting gives $\mu^{\prime}-\mu=n(\mu^{\prime}\nu-\mu\nu^{\prime})$. Similarly, multiplying the first by $\nu^{\prime}$ and the second by $\nu$, and then subtracting, gives $\nu^{\prime}-\nu=m(\mu\nu^{\prime}-\mu^{\prime}\nu)$. This immediately gives
\[
v^{\prime}-v=(\mu^{\prime}\nu-\mu\nu^{\prime})(amm+2bmn+cnn)=(\mu^{\prime}\nu-\mu\nu^{\prime})M
\]
or $v^{\prime}\equiv v\ (\mathrm{mod.}\,M)$. So however $\mu,\nu$ are chosen, the formula $\mu(mb+nc)-\nu(ma+nb)$ cannot give \textit{different} (that is, incongruent) values of the expression $\BareRoot{(bb-ac)}\ (\mathrm{mod.}\,M)$. If $v$ is any value of that formula, we will say that the representation of the number $M$ by the form $axx+2bxy+cyy$ in which $x=m$, $y=n$ \textit{belongs to the value $v$ of the expression $\BareRoot{(bb-ac)}(\mathit{mod.}\,M)$}. It is also easy to show that if one value of this formula is $v$ and $v^{\prime}\equiv v\ (\mathrm{mod.}\,M)$, the numbers $\mu,\nu$ that give $v$ can be replaced by other numbers $\mu^{\prime},\nu^{\prime}$ that give $v^{\prime}$. In fact, putting
\[
\mu^{\prime}=\mu+\frac{n(v^{\prime}-v)}{M},\quad
\nu^{\prime}=\nu-\frac{m(v^{\prime}-v)}{M}
\]
gives
\[
\mu^{\prime}m+\nu^{\prime}n=\mu m+\nu n=1
\]
\SourceLeaf{128}
and the value of the formula obtained from $\mu^{\prime},\nu^{\prime}$ exceeds the value obtained from $\mu,\nu$ by the quantity $(\mu^{\prime}\nu-\mu\nu^{\prime})M$. This quantity becomes $=(\mu m+\nu n)(v^{\prime}-v)=v^{\prime}-v$, giving the value $=v^{\prime}$.

\Article{156}
If we have two representations of the same number $M$ by the same form $(a,b,c)$, in each of which the values of the indeterminates are relatively prime, they may belong either to the same value of the expression $\surd(bb-ac)\ (\mathrm{mod.}\,M)$ or to different values. Let
\[
M=amm+2bmn+cnn=am^{\prime}m^{\prime}+2bm^{\prime}n^{\prime}+cn^{\prime}n^{\prime}
\]
and
\[
\mu m+\nu n=1,\quad \mu^{\prime}m^{\prime}+\nu^{\prime}n^{\prime}=1
\]
Clearly, if
\[
\mu(mb+nc)-\nu(ma+nb)\equiv\mu^{\prime}(m^{\prime}b+n^{\prime}c)-\nu^{\prime}(m^{\prime}a+n^{\prime}b)\ (\mathrm{mod.}\,M)
\]
the congruence remains true however we replace $\mu,\nu$ and $\mu^{\prime},\nu^{\prime}$ by other suitable values. In this case we will say that the two representations belong to the \textit{same} value of the expression $\surd(bb-ac)\ (\mathrm{mod.}\,M)$. But if the congruence fails for any choice of $\mu,\nu$ and $\mu^{\prime},\nu^{\prime}$, it will hold for none, and the representations will belong to \textit{different} values. If, on the other hand,
\[
\mu(mb+nc)-\nu(ma+nb)\equiv-(\mu^{\prime}(m^{\prime}b+n^{\prime}c)-\nu^{\prime}(m^{\prime}a+n^{\prime}b))
\]
we will say that the representations belong to \textit{opposite} values of the expression $\surd(bb-ac)$. We will also use all these terms when considering several representations of the same number by \textit{different} forms with the same determinant.

\textit{Example.} Take the form $(3,7,-8)$, with determinant $=73$. It gives the following representations of the number $57$:
\[
3\mathbin{.}13^2+14\mathbin{.}13\mathbin{.}25-8\mathbin{.}25^2;\quad
3\mathbin{.}5^2+14\mathbin{.}5\mathbin{.}9-8\mathbin{.}9^2
\]
For the first we can put $\mu=2$, $\nu=-1$, giving the value of the expression $\surd73\ (\mathrm{mod.}\,57)$ to which the representation belongs:
\[
{}=2(13\mathbin{.}7-25\mathbin{.}8)+(13\mathbin{.}3+25\mathbin{.}7)=-4
\]
\SourceLeaf{129}
Similarly, putting $\mu=2$, $\nu=-1$, we find that the second representation belongs to the value $+4$. So the two representations belong to opposite values.

Before going further, we note that forms with determinant $=0$ are excluded entirely from the investigations that follow. They would only disrupt the orderly form of the theorems and so need a treatment of their own.

\begin{center}
\textit{A form containing another, or contained in another; proper and improper transformation.}
\end{center}

\Article{157}
If a form $F$, with indeterminates $x,y$, can be changed into another form $F^{\prime}$, with indeterminates $x^{\prime},y^{\prime}$, by substitutions
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
in which $\alpha,\beta,\gamma,\delta$ are integers, we will say that the first \textit{contains} the second, or that the second \textit{is contained in the first}. Let the form $F$ be
\[
axx+2bxy+cyy
\]
and the form $F^{\prime}$ be
\[
a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}
\]
We then have the following three equations:
\[
\begin{aligned}
a^{\prime}&=a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma\\
b^{\prime}&=a\alpha\beta+b(\alpha\delta+\beta\gamma)+c\gamma\delta\\
c^{\prime}&=a\beta\beta+2b\beta\delta+c\delta\delta
\end{aligned}
\]
Multiplying the second equation by itself and the first by the third, then subtracting and removing the terms that cancel, gives
\[
b^{\prime}b^{\prime}-a^{\prime}c^{\prime}=(bb-ac)(\alpha\delta-\beta\gamma)^2
\]
It follows that the determinant of the form $F^{\prime}$ is divisible by the determinant of the form $F$, and that the quotient is a square. These determinants therefore have \textit{the same sign}. If, in addition, the form $F^{\prime}$ can be changed into the form $F$ by a similar substitution, that is, if both $F^{\prime}$ is contained in $F$ and $F$ in $F^{\prime}$,
\SourceLeaf{130}
the determinants of the forms are equal\HistoricalNote{*)}{The preceding analysis clearly shows that this proposition also extends to forms with determinant $=0$. But the equation $(\alpha\delta-\beta\gamma)^2=1$ must not be extended to that case.} and $(\alpha\delta-\beta\gamma)^2=1$. In this case we will call the forms \textit{equivalent}. Equality of determinants is therefore a necessary condition for equivalence of forms, although equivalence certainly does not follow from it alone. --- We will call the substitution $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$ a \textit{proper transformation} if $\alpha\delta-\beta\gamma$ is positive, and an \textit{improper transformation} if $\alpha\delta-\beta\gamma$ is negative. We will say that the form $F^{\prime}$ is \textit{properly} or \textit{improperly} contained in the form $F$ if $F$ can be changed into $F^{\prime}$ by a proper or improper transformation. Thus, if the forms $F,F^{\prime}$ are equivalent, $(\alpha\delta-\beta\gamma)^2=1$, so that for a proper transformation $\alpha\delta-\beta\gamma=+1$, and for an improper one $=-1$. --- We will call several transformations \textit{similar} if they are all proper or all improper; a proper and an improper transformation will be called \textit{dissimilar}.

\begin{center}
\textit{Proper and improper equivalence.}
\end{center}

\Article{158}
\textit{If the forms $F,F^{\prime}$ have equal determinants and $F^{\prime}$ is contained in $F$, then $F$ is also contained in $F^{\prime}$, properly or improperly according as $F^{\prime}$ is properly or improperly contained in $F$.} Suppose $F$ changes into $F^{\prime}$ on putting
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
Then $F^{\prime}$ changes into $F$ on putting
\[
x^{\prime}=\delta x-\beta y,\quad y^{\prime}=-\gamma x+\alpha y
\]
For this substitution clearly produces from $F^{\prime}$ the same result as putting in $F$
\[
x=\alpha(\delta x-\beta y)+\beta(-\gamma x+\alpha y),\quad
y=\gamma(\delta x-\beta y)+\delta(-\gamma x+\alpha y)
\]
or
\[
x=(\alpha\delta-\beta\gamma)x,\quad y=(\alpha\delta-\beta\gamma)y
\]
This clearly changes $F$ into $(\alpha\delta-\beta\gamma)^2F$, that is, back into $F$ (the preceding article). The second transformation is clearly proper or improper according as the first is proper or improper.

If both $F^{\prime}$ is \textit{properly} contained in $F$ and $F$ in $F^{\prime}$, we will call the forms \textit{properly \SourceLeaf{131}equivalent}; if each is improperly contained in the other, we will call them \textit{improperly equivalent}. --- The use of these distinctions will soon become clear.

\textit{Example.} The form $2xx-8xy+3yy$ changes, under the substitutions $x=2x^{\prime}+y^{\prime}$, $y=3x^{\prime}+2y^{\prime}$, into the form $-13x^{\prime}x^{\prime}-12x^{\prime}y^{\prime}-2y^{\prime}y^{\prime}$, and the latter changes into the former on putting $x^{\prime}=2x-y$, $y^{\prime}=-3x+2y$. So the forms $(2,-4,3)$, $(-13,-6,-2)$ are \textit{properly equivalent}.

\Needspace{12\baselineskip}
The problems we will now take up are these. I. Given any two forms with the same determinant, determine whether they are equivalent, and whether properly, improperly, or in both ways, since this too is possible. If their determinants are unequal, determine whether at least one contains the other, properly, improperly, or in both ways. Finally, find all transformations of one into the other, both proper and improper. II. Given any form, determine whether a given number can be represented by it, and find all its representations. But forms with negative determinant need a different method here from forms with positive determinant. We will therefore first give what is common to both, then consider forms of each kind separately.

\clearpage
%% ---- begin sections/fifth_section_159_162.tex (inlined; the line after its last line continues the line that input it)
\begin{center}
\textit{Opposite forms.}
\end{center}

\Article{159}
\textit{If the form $F$ contains the form $F^{\prime}$, and this in turn contains the form $F^{\prime\prime}$, then the form $F$ also contains the form $F^{\prime\prime}$.}

Let the indeterminates of the forms $F,F^{\prime},F^{\prime\prime}$ be $x,y$, $x^{\prime},y^{\prime}$, $x^{\prime\prime},y^{\prime\prime}$ respectively, and suppose $F$ changes into $F^{\prime}$ on putting
\[
x=\alpha x^{\prime}+\beta y^{\prime}.\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
and $F^{\prime}$ into $F^{\prime\prime}$ on putting
\[
x^{\prime}=\alpha^{\prime}x^{\prime\prime}+\beta^{\prime}y^{\prime\prime},\quad y^{\prime}=\gamma^{\prime}x^{\prime\prime}+\delta^{\prime}y^{\prime\prime}
\]
Clearly, $F$ will change into $F^{\prime\prime}$ on putting
\[
x=\alpha(\alpha^{\prime}x^{\prime\prime}+\beta^{\prime}y^{\prime\prime})+\beta(\gamma^{\prime}x^{\prime\prime}+\delta^{\prime}y^{\prime\prime}),\quad
y=\gamma(\alpha^{\prime}x^{\prime\prime}+\beta^{\prime}y^{\prime\prime})+\delta(\gamma^{\prime}x^{\prime\prime}+\delta^{\prime}y^{\prime\prime})
\]
or
\[
x=(\alpha\alpha^{\prime}+\beta\gamma^{\prime})x^{\prime\prime}+(\alpha\beta^{\prime}+\beta\delta^{\prime})y^{\prime\prime},\quad
y=(\gamma\alpha^{\prime}+\delta\gamma^{\prime})x^{\prime\prime}+(\gamma\beta^{\prime}+\delta\delta^{\prime})y^{\prime\prime}
\]
So $F$ contains $F^{\prime\prime}$.

\SourceLeaf{132}
Since
\[
(\alpha\alpha^{\prime}+\beta\gamma^{\prime})(\gamma\beta^{\prime}+\delta\delta^{\prime})
 -(\alpha\beta^{\prime}+\beta\delta^{\prime})(\gamma\alpha^{\prime}+\delta\gamma^{\prime})
 =(\alpha\delta-\beta\gamma)(\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime})
\]
the result is positive if $\alpha\delta-\beta\gamma$ and $\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}$ are both positive or both negative, and negative if one is positive and the other negative. So the form $F$ contains the form $F^{\prime\prime}$ \textit{properly} if $F$ contains $F^{\prime}$ in the same way as $F^{\prime}$ contains $F^{\prime\prime}$, and \textit{improperly} if in different ways.

It follows that if we have any number of forms $F,F^{\prime},F^{\prime\prime},F^{\prime\prime\prime}$, etc., each containing the next, the first contains the last, \textit{properly} if the number of forms that contain their successor improperly is even, and \textit{improperly} if this number is odd.

\textit{If the form $F$ is equivalent to the form $F^{\prime}$, and the form $F^{\prime}$ to the form $F^{\prime\prime}$, then the form $F$ is equivalent to the form $F^{\prime\prime}$: properly if the form $F$ is equivalent to the form $F^{\prime}$ in the same way as the form $F^{\prime}$ is to the form $F^{\prime\prime}$, and improperly if in different ways.}

For since the forms $F,F^{\prime}$ are respectively equivalent to $F^{\prime},F^{\prime\prime}$, not only does each of the former contain the corresponding latter form, so that $F$ contains $F^{\prime\prime}$, but the latter also contain the former. So $F,F^{\prime\prime}$ are equivalent. The preceding result shows that $F$ contains $F^{\prime\prime}$ properly or improperly according as $F$ is equivalent to $F^{\prime}$ in the same way as $F^{\prime}$ is to $F^{\prime\prime}$, or in different ways; the same is true of $F^{\prime\prime}$ containing $F$. Thus, in the first case $F,F^{\prime\prime}$ are properly equivalent, and in the second, improperly equivalent.

\textit{The forms $(a,-b,c)$, $(c,b,a)$, $(c,-b,a)$ are equivalent to the form $(a,b,c)$: the first two improperly, and the last properly.}

For $axx+2bxy+cyy$ changes into $ax^{\prime}x^{\prime}-2bx^{\prime}y^{\prime}+cy^{\prime}y^{\prime}$ on putting $x=x^{\prime}+0.y^{\prime}$, $y=0.x^{\prime}-y^{\prime}$, and this transformation is improper because $1\times-1-0.0=-1$; into the form $cx^{\prime}x^{\prime}+2bx^{\prime}y^{\prime}+ay^{\prime}y^{\prime}$ by the improper transformation $x=0.x^{\prime}+y^{\prime}$, $y=x^{\prime}+0.y^{\prime}$; and into the form $cx^{\prime}x^{\prime}-2bx^{\prime}y^{\prime}+ay^{\prime}y^{\prime}$ by the proper transformation $x=0.x^{\prime}-y^{\prime}$, $y=x^{\prime}+0.y^{\prime}$.

It is therefore clear that any form equivalent to the form $(a,b,c)$ is \textit{properly} equivalent either to that form itself or to the form $(a,-b,c)$. Similarly, if any form contains the form $(a,b,c)$ or is contained in it, it \textit{properly} contains either the form $(a,b,c)$ or the form $(a,-b,c)$, or is \textit{properly} contained in one of them. We will call the forms $(a,b,c)$, $(a,-b,c)$ \textit{opposite}.

\SourceLeaf{133}
\begin{center}
\textit{Neighboring forms.}
\end{center}
\Article{160}
If the forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ have the same determinant, and in addition $c=a^{\prime}$ and $b\equiv-b^{\prime}\; (\mathrm{mod.}\,c)$, or $b+b^{\prime}\equiv0\; (\mathrm{mod.}\,c)$, we will call them \textit{neighboring} forms. When a more precise description is needed, we will call the first a neighbor of the second \textit{on the left}, and the second a neighbor of the first \textit{on the right}.

For \textit{example}, the form $(7,3,2)$ is a neighbor of the form $(3,4,7)$ on the right, and the form $(3.1.3)$ is a neighbor of its opposite $(3,-1,3)$ on both sides.

\textit{Neighboring forms are always properly equivalent.} For the form $axx+2bxy+cyy$ changes into the neighboring form $cx^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}$ under the substitution $x=-y^{\prime}$, $y=x^{\prime}+\frac{b+b^{\prime}}{c}y^{\prime}$ (which is proper because $0\times\frac{b+b^{\prime}}{c}-1\times-1=1$), as is easily proved by expansion using the equation $bb-ac=b^{\prime}b^{\prime}-cc^{\prime}$; and $\frac{b+b^{\prime}}{c}$ is an integer by hypothesis. --- These definitions and conclusions do not apply if $c=a^{\prime}=0$. This case can occur only for forms whose determinant is a square.

The forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ are properly equivalent if $a=a^{\prime}.\ b\equiv b^{\prime}\; (\mathrm{mod.}\,a)$. For the form $(a,b,c)$ is properly equivalent to the form $(c,-b,a)$ (the preceding article), and the latter is a neighbor of the form $(a^{\prime},b^{\prime},c^{\prime})$ on the left.

\begin{center}
\textit{Common divisors of the coefficients of forms.}
\end{center}
\Article{161}
\textit{If the form $(a,b,c)$ contains the form $(a^{\prime},b^{\prime},c^{\prime})$, every common divisor of the numbers $a,b,c$ also divides the numbers $a^{\prime},b^{\prime},c^{\prime}$, and every common divisor of the numbers $a,2b,c$ divides $a^{\prime},2b^{\prime},c^{\prime}$.}

For if the form $axx+2bxy+cyy$ changes under the substitutions $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$ into the form $a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}$, we have the equations
\[
\begin{aligned}
a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma&=a^{\prime}\\
a\alpha\beta+b(\alpha\delta+\beta\gamma)+c\gamma\delta&=b^{\prime}\\
a\beta\beta+2b\beta\delta+c\delta\delta&=c^{\prime}
\end{aligned}
\]
from which the proposition follows immediately (for its second part, use $2a\alpha\beta+2b(\alpha\delta+\beta\gamma)+2c\gamma\delta=2b^{\prime}$ in place of the second equation).

\SourceLeaf{134}
It follows that the greatest common divisor of the numbers $a,b(2b),c$ also divides the greatest common divisor of the numbers $a^{\prime},b^{\prime}(2b^{\prime}),c^{\prime}$. If, in addition, the form $(a^{\prime},b^{\prime},c^{\prime})$ contains the form $(a,b,c)$, that is, if the forms are equivalent, the greatest common divisor of the numbers $a,b(2b),c$ equals the greatest common divisor of the numbers $a^{\prime},b^{\prime}(2b^{\prime}),c^{\prime}$, since each must then divide the other. Thus, if in this case $a,b(2b),c$ have no common divisor, that is, if their greatest common divisor $=1$, then $a^{\prime},b^{\prime}(2b^{\prime}),c^{\prime}$ also have no common divisor.

\Needspace{18\baselineskip}
\begin{center}
\textit{Connection between all similar transformations of a given form into a given form.}
\end{center}
\Article{162}
\textsc{Problem.} \textit{If the form}
\[
AXX+2BXY+CYY\quad\mathinner{.\,.\,.}\quad F
\]
\textit{contains the form}
\[
axx+2bxy+cyy\quad\mathinner{.\,.\,.\,.\,.}\quad f
\]
\textit{and one transformation of the former into the latter is given, derive from it all the other transformations similar to it.}

\textit{Solution.} Let the given transformation be $X=\alpha x+\beta y$, $Y=\gamma x+\delta y$. First suppose that another similar transformation $X=\alpha^{\prime}x+\beta^{\prime}y$, $Y=\gamma^{\prime}x+\delta^{\prime}y$ is given, and investigate what follows from this. For the forms and their determinants, write $F,f,\ =D,d$, and put $\alpha\delta-\beta\gamma=e$, $\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}=e^{\prime}$. We have (Article 157) $d=Dee=De^{\prime}e^{\prime}$. Since by hypothesis $e,e^{\prime}$ have the same sign, $e=e^{\prime}$. We have the following six equations:
\[
\begin{aligned}
A\alpha\alpha+2B\alpha\gamma+C\gamma\gamma&=a&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[1]\\
A\alpha^{\prime}\alpha^{\prime}+2B\alpha^{\prime}\gamma^{\prime}+C\gamma^{\prime}\gamma^{\prime}&=a&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[2]\\
A\alpha\beta+B(\alpha\delta+\beta\gamma)+C\gamma\delta&=b&\quad\mathinner{.\,.\,.\,.\,.\,.}\quad&[3]\\
A\alpha^{\prime}\beta^{\prime}+B(\alpha^{\prime}\delta^{\prime}+\beta^{\prime}\gamma^{\prime})+C\gamma^{\prime}\delta^{\prime}&=b&\quad\mathinner{.\,.\,.\,.\,.\,.}\quad&[4]\\
A\beta\beta+2B\beta\delta+C\delta\delta&=c&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[5]\\
A\beta^{\prime}\beta^{\prime}+2B\beta^{\prime}\delta^{\prime}+C\delta^{\prime}\delta^{\prime}&=c&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[6]
\end{aligned}
\]
If, for brevity, we denote the numbers
\[
\begin{gathered}
A\alpha\alpha^{\prime}+B(\alpha\gamma^{\prime}+\gamma\alpha^{\prime})+C\gamma\gamma^{\prime}\\
A(\alpha\beta^{\prime}+\beta\alpha^{\prime})+B(\alpha\delta^{\prime}+\beta\gamma^{\prime}+\gamma\beta^{\prime}+\delta\alpha^{\prime})+C(\gamma\delta^{\prime}+\delta\gamma^{\prime})\\
A\beta\beta^{\prime}+B(\beta\delta^{\prime}+\delta\beta^{\prime})+C\delta\delta^{\prime}
\end{gathered}
\]
\SourceLeaf{135}
by $a^{\prime},2b^{\prime},c^{\prime}$, we derive the following new equations from the preceding ones\HistoricalNote{*)}{These equations arise as follows: $7$ comes from $1.2$ (that is, by multiplying equation (1) by equation (2), or rather by multiplying the left side of the former by the left side of the latter, and its right side by the right side of the latter, and equating the products); $8$ from $1.4+2.3$; the next, unnumbered equation from $1.6+2.5+3.4+3.4$; the next unnumbered one from $3.4$; $11$ from $3.6+4.5$; $12$ from $5.6$. We will always use similar notation in what follows. We must leave the expansion to the reader.}:
\[
\begin{aligned}
a^{\prime}a^{\prime}-D(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})^2&=aa&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad&[7]\\
2a^{\prime}b^{\prime}-D(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})&=2ab&\quad\mathinner{.\,.}\quad&[8]\\
4b^{\prime}b^{\prime}-D\bigl((\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})^2+2ee^{\prime}\bigr)&=2bb+2ac
\end{aligned}
\]
Adding $2Dee^{\prime}=2d=2bb-2ac$ gives
\[
\begin{aligned}
4b^{\prime}b^{\prime}-D(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})^2&=4bb&\quad\mathinner{.\,.\,.\,.\,.}\quad&[9]\\
a^{\prime}c^{\prime}-D(\alpha\delta^{\prime}-\gamma\beta^{\prime})(\beta\gamma^{\prime}-\delta\alpha^{\prime})&=bb
\end{aligned}
\]
and subtracting $D(\alpha\delta-\beta\gamma)(\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime})=bb-ac$ gives
\[
\begin{aligned}
a^{\prime}c^{\prime}-D(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})(\beta\delta^{\prime}-\delta\beta^{\prime})&=ac&\quad\mathinner{.\,.\,.\,.\,.\,.}\quad&[10]\\
2b^{\prime}c^{\prime}-D(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})(\beta\delta^{\prime}-\delta\beta^{\prime})&=2bc&\quad\mathinner{.\,.}\quad&[11]\\
c^{\prime}c^{\prime}-D(\beta\delta^{\prime}-\delta\beta^{\prime})^2&=cc&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad&[12]
\end{aligned}
\]
Now let the greatest common divisor of the numbers $a,2b,c$ be $m$, and choose the numbers $\mathfrak{A},\mathfrak{B},\mathfrak{C}$ so that
\[
\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c=m
\]
(Article 40). Multiply the equations $7,8,9,10,11,12$ by $\mathfrak{A}\mathfrak{A},\allowbreak 2\mathfrak{A}\mathfrak{B},\allowbreak \mathfrak{B}\mathfrak{B},\allowbreak 2\mathfrak{A}\mathfrak{C},\allowbreak 2\mathfrak{B}\mathfrak{C},\allowbreak \mathfrak{C}\mathfrak{C}$ respectively and add the products. If, for brevity, we put
\[
\begin{aligned}
\mathfrak{A}a^{\prime}+2\mathfrak{B}b^{\prime}+\mathfrak{C}c^{\prime}&=T&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad&[13]\\
\mathfrak{A}(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})&+\mathfrak{B}(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})&&\\
{}+\mathfrak{C}(\beta\delta^{\prime}-\delta\beta^{\prime})&=U&\quad\mathinner{.\,.}\quad&[14]
\end{aligned}
\]
where $T,U$ are clearly integers, we obtain
\[
TT-DUU=mm
\]
So we have reached this elegant conclusion: \textit{any two similar transformations of the form $F$ into $f$ give an integer solution of the indeterminate equation $tt-Duu=mm$}, namely $t=T,\ u=U$. Since in
\SourceLeaf{136}
our reasoning we did not assume the transformations to be \textit{different}, even \textit{one} transformation considered twice must give a solution. In that case, however, because $\alpha^{\prime}=\alpha,\ \beta^{\prime}=\beta$, etc., we have $a^{\prime}=a,\ b^{\prime}=b,\ c^{\prime}=c$, and so $T=m,\ U=0$, a solution that is obvious in itself.

Now consider the first transformation and the solution of the indeterminate equation as known, and investigate how the second transformation can be derived from them, or how $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$ depend on $\alpha,\beta,\gamma,\delta,\ T,U$. For this purpose, first multiply equation $[1]$ by $\delta\alpha^{\prime}-\beta\gamma^{\prime}$, $[2]$ by $\alpha\delta^{\prime}-\gamma\beta^{\prime}$, $[3]$ by $\alpha\gamma^{\prime}-\gamma\alpha^{\prime}$, $[4]$ by $\gamma\alpha^{\prime}-\alpha\gamma^{\prime}$, and add the products. This gives
\[
(e+e^{\prime})a^{\prime}=(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})a\quad\mathinner{.\,.\,.\,.\,.\,.}\quad[15]
\]
Similarly, from
\[
(\delta\beta^{\prime}-\beta\delta^{\prime})([1]-[2])+(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})([3]+[4])+(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})([5]-[6])
\]
we get
\[
2(e+e^{\prime})b^{\prime}=2(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})b\quad\mathinner{.\,.\,.\,.\,.}\quad[16]
\]
Finally, from $(\delta\beta^{\prime}-\beta\delta^{\prime})([3]-[4])+(\alpha\delta^{\prime}-\gamma\beta^{\prime})[5]+(\delta\alpha^{\prime}-\beta\gamma^{\prime})[6]$ we get
\[
(e+e^{\prime})c^{\prime}=(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})c\quad\mathinner{.\,.\,.\,.\,.\,.}\quad[17]
\]
Substituting these values $(15,16,17)$ into $13$ gives
\[
(e+e^{\prime})T=(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})(\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c)
\]
or
\[
2eT=(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})m\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad[18]
\]
from which $T$ can be derived much more easily than from $[13]$. --- Combining this equation with $15,16,17$ gives $ma^{\prime}=Ta,\ 2mb^{\prime}=2Tb,\ mc^{\prime}=Tc$. Substituting these values of $a^{\prime},2b^{\prime},c^{\prime}$ into equations $7\text{---}12$ and writing $TT$ as $mm+DUU$, we obtain, after the required changes,
\[
\begin{aligned}
(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})^2mm&=aaUU\\
(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})mm&=2abUU
\end{aligned}
\]
\SourceLeaf{137}
\[
\begin{aligned}
(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})^2mm&=4bbUU\\
(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})(\beta\delta^{\prime}-\delta\beta^{\prime})mm&=acUU\\
(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})(\beta\delta^{\prime}-\delta\beta^{\prime})mm&=2bcUU\\
(\beta\delta^{\prime}-\delta\beta^{\prime})^2mm&=ccUU
\end{aligned}
\]
Using equation $[14]$ and the equation $\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c=m$, we easily derive the following (multiply the first, second and fourth; the second, third and fifth; the fourth, fifth and sixth equations by $\mathfrak{A},\mathfrak{B},\mathfrak{C}$ respectively, and add the products):
\[
\begin{aligned}
(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})Umm&=maUU\\
(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})Umm&=2mbUU\\
(\beta\delta^{\prime}-\delta\beta^{\prime})Umm&=mcUU
\end{aligned}
\]
and then, dividing by $mU$\HistoricalNote{*)}{This would not be allowed if $U=0$. In that case, however, equations $19,20,21$ would follow immediately from the first, third and sixth of the preceding equations.},
\[
\begin{aligned}
aU&=(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})m&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.}\quad&[19]\\
2bU&=(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})m&\quad\mathinner{.\,.\,.\,.\,.}\quad&[20]\\
cU&=(\beta\delta^{\prime}-\delta\beta^{\prime})m&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.}\quad&[21]
\end{aligned}
\]
Any of these equations gives $U$ much more easily than $[14]$ does. --- It also follows that however $\mathfrak{A},\mathfrak{B},\mathfrak{C}$ are chosen (which can be done in infinitely many ways), both $T$ and $U$ retain their respective values.

Now multiplying equation $18$ by $\alpha$, $19$ by $2\beta$, and $20$ by $-\alpha$, and adding gives
\[
2\alpha eT+2(\beta a-\alpha b)U=2(\alpha\delta-\beta\gamma)\alpha^{\prime}m=2e\alpha^{\prime}m
\]
Similarly, from $\beta[18]+\beta[20]-2\alpha[21]$ we get
\[
2\beta eT+2(\beta b-\alpha c)U=2(\alpha\delta-\beta\gamma)\beta^{\prime}m=2e\beta^{\prime}m
\]
Further, from $\gamma[18]+2\delta[19]-\gamma[20]$ we get
\[
2\gamma eT+2(\delta a-\gamma b)U=2(\alpha\delta-\beta\gamma)\gamma^{\prime}m=2e\gamma^{\prime}m
\]
Finally, from $\delta[18]+\delta[20]-2\gamma[21]$ we get
\[
2\delta eT+2(\delta b-\gamma c)U=2(\alpha\delta-\beta\gamma)\delta^{\prime}m=2e\delta^{\prime}m
\]

\SourceLeaf{138}
Substituting in these formulas the values of $a,b,c$ from $1,3,5$ gives
\[
\begin{aligned}
\alpha^{\prime}m&=\alpha T-(\alpha B+\gamma C)U\\
\beta^{\prime}m&=\beta T-(\beta B+\delta C)U\\
\gamma^{\prime}m&=\gamma T+(\alpha A+\gamma B)U\\
\delta^{\prime}m&=\delta T+(\beta A+\delta B)U\text{\textsuperscript{*)}}
\end{aligned}
\]
\HistoricalDisplayNote{*)}{From this we easily derive
\[
\begin{aligned}
AeU&=(\delta\gamma^{\prime}-\gamma\delta^{\prime})m\\
2BeU&=(\alpha\delta^{\prime}-\delta\alpha^{\prime}+\gamma\beta^{\prime}-\beta\gamma^{\prime})m\\
CeU&=(\beta\alpha^{\prime}-\alpha\beta^{\prime})m
\end{aligned}
\]}

The preceding analysis shows that there is no transformation of the form $F$ into $f$ similar to the given one that is not included in the formula
\[
\begin{aligned}
X&=\tfrac{1}{m}(\alpha t-(\alpha B+\gamma C)u)x+\tfrac{1}{m}(\beta t-(\beta B+\delta C)u)y\\
Y&=\tfrac{1}{m}(\gamma t+(\alpha A+\gamma B)u)x+\tfrac{1}{m}(\delta t+(\beta A+\delta B)u)y\quad\mathinner{.\,.\,.}\quad(\mathrm{I})
\end{aligned}
\]
where $t,u$ stand for all integers satisfying the equation $tt-Duu=mm$. We cannot yet conclude that all values of $t,u$ satisfying that equation give suitable transformations when substituted into formula $(\mathrm{I})$. But:

1. The form $F$ always changes, under a substitution coming from any such values of $t,u$, into the form $f$. This is easily confirmed by expansion using equations $1,3,5$ and the equation $tt-Duu=mm$. We omit the calculation for brevity; it is longer than it is difficult.

2. Every transformation derived from the formula is similar to the given one. For
\[
\begin{aligned}
&\tfrac{1}{m}(\alpha t-(\alpha B+\gamma C)u)\times\tfrac{1}{m}(\delta t+(\beta A+\delta B)u)\\
&\quad-\tfrac{1}{m}(\beta t-(\beta B+\delta C)u)\times\tfrac{1}{m}(\gamma t+(\alpha A+\gamma B)u)\\
&\qquad=\tfrac{1}{mm}(\alpha\delta-\beta\gamma)(tt-Duu)=\alpha\delta-\beta\gamma
\end{aligned}
\]
3. If the forms $F,f$ have unequal determinants, formula $(\mathrm{I})$ may for some values of $t,u$ give substitutions involving \textit{fractions}, which must therefore be rejected. All the others will be suitable transformations, and there will be no others beyond them.

4. If, however, the forms $F,f$ have the same determinant and so are \textit{equivalent}, formula $(\mathrm{I})$ will give no transformations involving fractions
\SourceLeaf{139}
and will therefore give the complete solution of the problem in this case. We prove this as follows.

The theorem of the preceding article shows that in this case $m$ is also a common divisor of the numbers $A,2B,C$. Since $tt-Duu=mm$, we have $tt-BBuu=mm-ACuu$, so $tt-BBuu$ is divisible by $mm$. Then certainly $4tt-4BBuu$ is also divisible by it, and (because $2B$ is divisible by $m$) so is $4tt$ by $mm$, and therefore $2t$ by $m$. Thus $\frac{2}{m}(t+Bu),\ \frac{2}{m}(t-Bu)$ are integers, and, since their difference $\frac{4}{m}Bu$ is even, they are either both even or both odd. If both were odd, their product would also be odd. But as four times the number $\frac{1}{mm}(tt-BBuu)$, which we have just shown to be an integer, this product is necessarily even. So that case is impossible, and $\frac{2}{m}(t+Bu),\ \frac{2}{m}(t-Bu)$ are always even, giving integers $\frac{1}{m}(t+Bu),\ \frac{1}{m}(t-Bu)$. It follows without difficulty that all four coefficients in $(\mathrm{I})$ are always integers. \mbox{\textit{Q.E.D.}}

It follows that once all solutions of the equation $tt-Duu=mm$ are known, all transformations of the form $(A,B,C)$ into $(a,b,c)$ similar to the given transformation can be derived from them. We will show later how to find those solutions. Here we note only that their number is always finite when $D$ is negative, or positive and a square; it is infinite when $D$ is positive and not a square. In the latter case, if also the equality $D$$=d$ does not hold (point $3^{0}$ above), one would also have to investigate how to distinguish in advance the values of $t,u$ that give substitutions free of fractions from those that give fractional substitutions. But for this case we will give another method below, free of this drawback (Article 214).

\textit{Example.} The form $xx+2yy$ changes under the proper substitution $x=2x^{\prime}+7y^{\prime}$, $y=x^{\prime}+5y^{\prime}$ into the form $(6,24,99)$. We want \textit{all} proper transformations of the former form into the latter. Here $D=-2,\ m=3$, so the equation to solve is $tt+2uu=9$. It is satisfied in six different ways, namely by putting $t=3,-3,1,-1,1,-1;\ u=0,0,2,2,-2,-2$ respectively. The third and sixth solutions give fractional substitutions and must therefore be rejected. The others give four substitutions:
\[
x=\left\{\begin{aligned}
&2x^{\prime}+7y^{\prime}\\
&-2x^{\prime}-7y^{\prime}\\
&-2x^{\prime}-9y^{\prime}\\
&2x^{\prime}+9y^{\prime}
\end{aligned}\right.
\qquad
y=\left\{\begin{aligned}
&x^{\prime}+5y^{\prime}\\
&-x^{\prime}-5y^{\prime}\\
&x^{\prime}+3y^{\prime}\\
&-x^{\prime}-3y^{\prime}
\end{aligned}\right.
\]
(the first of which is the given one).

\clearpage
%% ---- begin sections/fifth_section_163_165.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{140}
\Needspace{8\baselineskip}
\begin{center}
\textit{Ambiguous forms.}
\end{center}
\Article{163}
We have already mentioned in passing that a form $F$ may contain another form $F^{\prime}$ both properly and improperly. This clearly happens if between the forms $F,F^{\prime}$ we can place another form $G$ so that $F$ contains $G$ and $G$ contains $F^{\prime}$, and the form $G$ is improperly equivalent to itself. For suppose $F$ contains $G$ properly or improperly. Since $G$ contains $G$ improperly, $F$ also contains $G$ improperly or properly, respectively, and thus in either case both properly and improperly (Article 159). It follows in the same way that however $G$ is assumed to contain $F^{\prime}$, $F$ must always contain $F^{\prime}$ both properly and improperly. --- That forms improperly equivalent to themselves exist can be seen from the most obvious case, where the middle term of the form $=0$. Such a form is its own opposite (Article 159) and so is improperly equivalent to itself. More generally, every form $(a,b,c)$ in which $2b$ is divisible by $a$ has this property. For the form $(c,b,a)$ is its neighbor on the left (Article 160), and so is properly equivalent to it. But by Article 159, $(c,b,a)$ is improperly equivalent to the form $(a,b,c)$, so $(a,b,c)$ is improperly equivalent to itself. We will call forms $(a,b,c)$ in which $2b$ is divisible by $a$ \textit{ambiguous}. We therefore have the following theorem:

\textit{A form $F$ contains another form $F^{\prime}$ both properly and improperly if an ambiguous form can be found that is contained in $F$ and contains $F^{\prime}$.} But this proposition also has a converse, namely:

\Needspace{18\baselineskip}
\begin{center}
\textit{Theorem on the case where one form is contained in another both properly and improperly.}
\end{center}
\Article{164}
\textsc{Theorem.} \textit{If the form}
\[
Axx+2Bxy+Cyy\quad\mathinner{.\,.\,.\,.\,.}\quad(F)
\]
\textit{contains the form}
\[
A^{\prime}x^{\prime}x^{\prime}+2B^{\prime}x^{\prime}y^{\prime}+C^{\prime}y^{\prime}y^{\prime}\quad\mathinner{.\,.\,.\,.}\quad(F^{\prime})
\]
\textit{both properly and improperly, an ambiguous form can be found that is contained in $F$ and contains the form $F^{\prime}$.}

Suppose the form $F$ changes into the form $F^{\prime}$ both under the substitution
\[
x=\alpha x^{\prime}+\beta y^{\prime},\qquad y=\gamma x^{\prime}+\delta y^{\prime}
\]
\SourceLeaf{141}
and under the following dissimilar substitution:
\[
x=\alpha^{\prime}x^{\prime}+\beta^{\prime}x^{\prime},\qquad y=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime}
\]
Denoting the numbers $\alpha\delta-\beta\gamma,\ \alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}$ by $e,e^{\prime}$, we have $B^{\prime}B^{\prime}-A^{\prime}C^{\prime}=ee(BB-AC)=e^{\prime}e^{\prime}(BB-AC)$, and so $ee=e^{\prime}e^{\prime}$. Since by hypothesis $e,e^{\prime}$ have opposite signs, $e=-e^{\prime}$, or $e+e^{\prime}=0$. It is now clear that if, in $F^{\prime}$, we substitute for $x^{\prime}$ the expression $\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime}$, and make the corresponding replacement $y^{\prime},-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime}$, the same form results as when we write in $F$
\[
\begin{aligned}
\text{\textit{either} 1) for }x\quad&\alpha(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime})+\beta(-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime})\\
\text{\textit{that is}}\quad&(\alpha\delta^{\prime}-\beta\gamma^{\prime})x^{\prime\prime}+(\beta\alpha^{\prime}-\alpha\beta^{\prime})y^{\prime\prime}\\
\text{and for }y\quad&\gamma(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime})+\delta(-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime})\\
\text{\textit{that is}}\quad&(\gamma\delta^{\prime}-\delta\gamma^{\prime})x^{\prime\prime}+(\delta\alpha^{\prime}-\gamma\beta^{\prime})y^{\prime\prime}\\
\text{\textit{or} 2) for }x\quad&\alpha^{\prime}(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime})+\beta^{\prime}(-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime})\quad\text{\textit{that is}}\quad e^{\prime}x^{\prime\prime}\\
\text{and for }y\quad&\gamma^{\prime}(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime})+\delta^{\prime}(-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime})\quad\text{\textit{that is}}\quad e^{\prime}y^{\prime\prime}
\end{aligned}
\]
Thus, denoting the numbers $\alpha\delta^{\prime}-\beta\gamma^{\prime},\ \beta\alpha^{\prime}-\alpha\beta^{\prime},\ \gamma\delta^{\prime}-\delta\gamma^{\prime},\ \delta\alpha^{\prime}-\gamma\beta^{\prime}$ by $a,b,c,d$, the form $F$ changes under the two substitutions
\[
x=ax^{\prime\prime}+by^{\prime\prime},\quad y=cx^{\prime\prime}+dy^{\prime\prime};\qquad x=e^{\prime}x^{\prime\prime},\quad y=e^{\prime}y^{\prime\prime}
\]
into the same form. This gives the following three equations:
\[
\begin{aligned}
Aaa+2Bac+Ccc&=Ae^{\prime}e^{\prime}&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[1]\\
Aab+B(ad+bc)+Ccd&=Be^{\prime}e^{\prime}&\quad\mathinner{.\,.\,.\,.\,.}\quad&[2]\\
Abb+2Bbd+Cdd&=Ce^{\prime}e^{\prime}&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[3]
\end{aligned}
\]
From the values of $a,b,c,d$, however, we find
\[
ad-bc=ee^{\prime}=-ee=-e^{\prime}e^{\prime}\quad\mathinner{.\,.\,.\,.\,.\,.}\quad[4]
\]
Then from $d[1]-c[2]$ we get
\[
(Aa+Bc)(ad-bc)=(Ad-Bc)e^{\prime}e^{\prime}
\]
and so
\[
A(a+d)=0
\]
Further, from $(a+d)[2]-b[1]-c[3]$ we get

\SourceLeaf{142}

\[
(Ab+B(a+d)+Cc)(ad-bc)=(-Ab+B(a+d)-Cc)e^{\prime}e^{\prime}
\]

and so

\[
B(a+d)=0
\]

Finally, from $a[3]-b[2]$ we get

\[
(Bb+Cd)(ad-bc)=(-Bb+Ca)e^{\prime}e^{\prime}
\]

and so

\[
C(a+d)=0
\]

Since $A,B,C$ cannot all be $=0$, we must have $a+d=0$, or $a=-d$.

From $a[2]-b[1]$ we get

\[
(Ba+Cc)(ad-bc)=(Ba-Ab)e^{\prime}e^{\prime}
\]

and thus

\[
Ab-2Ba-Cc=0\quad\mathinner{.\ .\ .\ .\ .\ .\ .\ .}\quad[5]
\]

The equations $e+e^{\prime}=0$, $a+d=0$, or

\[
\alpha\delta-\beta\gamma+\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}=0,\quad\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime}=0
\]

give $(\alpha+\alpha^{\prime})(\delta+\delta^{\prime})=(\beta+\beta^{\prime})(\gamma+\gamma^{\prime})$, or

\[
(\alpha+\alpha^{\prime}):(\gamma+\gamma^{\prime})=(\beta+\beta^{\prime}):(\delta+\delta^{\prime})
\]

Let this ratio\HistoricalNote{*)}{If all of $\alpha+\alpha^{\prime}$, $\gamma+\gamma^{\prime}$, $\beta+\beta^{\prime}$, $\delta+\delta^{\prime}$ were $=0$, the ratio would be indeterminate, and the method would not apply. But a little thought shows that this is inconsistent with our assumptions. For we would have $\alpha\delta-\beta\gamma=\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}$, that is, $e=e^{\prime}$, and thus, since $e=-e^{\prime}$, $e=e^{\prime}=0$. Then $B^{\prime}B^{\prime}-A^{\prime}C^{\prime}$, that is, the determinant of the form $F^{\prime}$, would also become $=0$. We have excluded such forms entirely.} be written in lowest terms as $m:n$, so that $m,n$ are relatively prime, and choose $\mu,\nu$ so that $\mu m+\nu n=1$. Further, let $r$ be the greatest common divisor of the numbers $a,b,c$. Its square therefore divides $aa+bc$, or $bc-ad$, or $ee$, so $r$ also divides $e$. With these choices, suppose the form $F$ changes under the substitution

\[
x=mt+\frac{\nu e}{r}u,\qquad y=nt-\frac{\mu e}{r}u
\]

into the form $Mtt+2Ntu+Puu$, $(G)$. This form will be ambiguous and will contain the form $F^{\prime}$.

\SourceLeaf{143}

\emph{Proof.} I. To show that the form $G$ is ambiguous, we will prove that

\[
M(b\mu\mu-2a\mu\nu-c\nu\nu)=2Nr
\]

Since $r$ divides $a,b,c$, the number $\frac{1}{r}(b\mu\mu-2a\mu\nu-c\nu\nu)$ is an integer, and so $2N$ is a multiple of $M$. Now

\[
\begin{gathered}M=Amm+2Bmn+Cnn,\\Nr=(Am\nu-B(m\mu-n\nu)-Cn\mu)e\quad\mathinner{.\ .}\quad[6]\end{gathered}
\]

Further, expansion easily confirms that

\[
\begin{aligned}2e+2a&=e-e^{\prime}+a-d\\&=(\alpha-\alpha^{\prime})(\delta+\delta^{\prime})-(\beta-\beta^{\prime})(\gamma+\gamma^{\prime})\end{aligned}
\]

\[
2b=(\alpha+\alpha^{\prime})(\beta-\beta^{\prime})-(\alpha-\alpha^{\prime})(\beta+\beta^{\prime})
\]

Since $m(\gamma+\gamma^{\prime})=n(\alpha+\alpha^{\prime})$, $m(\delta+\delta^{\prime})=n(\beta+\beta^{\prime})$, this gives

\[
m(2e+2a)=-2nb\quad\text{or}
\]

\[
me+ma+nb=0\quad\mathinner{.\ .\ .\ .\ .\ .\ .\ .\ .}\quad[7]
\]

Similarly,

\[
\begin{aligned}2e-2a&=e-e^{\prime}-a+d\\&=(\alpha+\alpha^{\prime})(\delta-\delta^{\prime})-(\beta+\beta^{\prime})(\gamma-\gamma^{\prime})\end{aligned}
\]

\[
2c=(\gamma-\gamma^{\prime})(\delta+\delta^{\prime})-(\gamma+\gamma^{\prime})(\delta-\delta^{\prime})
\]

and so $n(2e-2a)=-2mc$, or

\[
ne-na+mc=0\quad\mathinner{.\ .\ .\ .\ .\ .\ .\ .\ .}\quad[8]
\]

Now add to $mm(b\mu\mu-2a\mu\nu-c\nu\nu)$ the expression

\[
\begin{gathered}(1-m\mu-n\nu)(m\nu(e-a)+(m\mu+1)b)\\+(me+ma+nb)(m\mu\nu+\nu)+(ne-na+mc)m\nu\nu\end{gathered}
\]

which clearly $=0$, because

\[
1-\mu m-\nu u=0,\quad me+ma+nb=0,\quad ne-na+mc=0
\]

Expanding the products and removing the terms that cancel gives $2m\nu e+b$. So

\[
mm(b\mu\mu-2a\mu\nu-c\nu\nu)=2m\nu e+b\quad\mathinner{.\ .\ .\ .\ .}\quad[9]
\]

Similarly, adding to $mn(b\mu\mu-2a\mu\nu-c\nu\nu)$ the following:

\SourceLeaf{144}

\[
\begin{gathered}(1-m\mu-n\nu)((n\nu-m\mu)e-(1+m\mu+n\nu)a)\\-(me+ma+nb)m\mu\mu+(ne-na+mc)n\nu\nu\end{gathered}
\]

gives

\[
mn(b\mu\mu-2a\mu\nu-c\nu\nu)=(n\nu-m\mu)e-a\quad .\ .\ .\ .\ [10]
\]

Finally, adding to $nn(b\mu\mu-2a\mu\nu-c\nu\nu)$ the expression

\[
\begin{gathered}(m\mu+n\nu-1)(n\mu(e+a)+(n\nu+1)c)\\-(me+ma+nb)n\mu\mu-(ne-na+mc)(n\mu\nu+\mu)\end{gathered}
\]

gives

\[
nn(b\mu\mu-2a\mu\nu-c\nu\nu)=-2n\mu e-c\quad .\ .\ .\ .\ [11]
\]

Now from $9$, $10$, $11$, we derive

\[
\begin{gathered}(Amm+2Bmn+Cnn)(b\mu\mu-2a\mu\nu-c\nu\nu)\\=2e(Am\nu+B(n\nu-m\mu)-Cn\mu)+Ab-2Ba-Cc\end{gathered}
\]

or, because of $[6],$,

\[
M(b\mu\mu-2a\mu\nu-c\nu\nu)=2Nr.\quad Q.\ E.\ D.
\]

II. To prove that the form $G$ contains the form $F^{\prime}$, we will show \emph{first} that $G$ changes into $F^{\prime}$ on putting

\[
\begin{gathered}t=(\mu\alpha+\nu\gamma)x^{\prime}+(\mu\beta+\nu\delta)y^{\prime},\\u=\frac re(n\alpha-m\gamma)x^{\prime}+\frac re(n\beta-m\delta)y^{\prime}\ .\ .\ .\ (S)\end{gathered}
\]

and \emph{second} that $\frac{r}{e}(n\alpha-m\gamma)$, $\frac{r}{e}(n\beta-m\delta)$ are integers.

1. Since $F$ changes into $G$ on putting

\[
x=mt+\frac{\nu e}{r}u,\quad y=nt-\frac{\mu e}{r}u
\]

the form $G$ changes under substitution $(S)$ into the same form as $F$ does on putting

\[
\begin{aligned}x={}&m((\mu\alpha+\nu\gamma)x^{\prime}+(\mu\beta+\nu\delta)y^{\prime})\\&+\nu((n\alpha-m\gamma)x^{\prime}+(n\beta-m\delta)y^{\prime})\end{aligned}
\]

\emph{that is}, $=\alpha(m\mu+n\nu)x^{\prime}+\beta(m\mu+n\nu)y^{\prime}$, or $=\alpha x^{\prime}+\beta y^{\prime}$,

and

\[
\begin{aligned}y={}&n((\mu\alpha+\nu\gamma)x^{\prime}+(\mu\beta+\nu\delta)y^{\prime})\\&-\mu((n\alpha-m\gamma)x^{\prime}+(n\beta-m\delta)y^{\prime})\end{aligned}
\]

\emph{that is}, $=\gamma(n\nu+m\mu)x^{\prime}+\delta(n\nu+m\mu)y^{\prime}$, or $=\gamma x^{\prime}+\delta y^{\prime}$.

\SourceLeaf{145}

But this substitution changes $F$ into $F^{\prime}$, so substitution $(S)$ also changes $G$ into $F^{\prime}$.

2. From the values of $e,b,d$ we find $\alpha^{\prime}e+\gamma b-\alpha d=0$, or, because $d=-a$, $n\alpha^{\prime}e+n\alpha a+n\gamma b=0$. Then $[7]$ gives $n\alpha^{\prime}e+n\alpha a=m\gamma e+m\gamma a$, or

\[
(n\alpha-m\gamma)a=(m\gamma-n\alpha^{\prime})e\quad .\ .\ .\ .\ .\ .\ .\ [12]
\]

Further, $\alpha nb=-\alpha m(e+a)$, $\gamma mb=-m(\alpha^{\prime}e+\alpha a)$, and so

\[
(n\alpha-m\gamma)b=(\alpha^{\prime}-\alpha)me\quad .\ .\ .\ .\ .\ .\ .\ [13]
\]

Finally, $\gamma^{\prime}e-\gamma a+\alpha c=0$. Multiplying by $n$ and substituting for $na$ its value from $[8]$ gives

\[
(n\alpha-m\gamma)c=(\gamma-\gamma^{\prime})ne\quad .\ .\ .\ .\ .\ .\ .\ [14]
\]

Similarly, we derive $\beta^{\prime}e+\delta b-\beta d=0$, or $n\beta^{\prime}e+n\delta b+n\beta a=0$, and therefore, by $[7],$, $n\beta^{\prime}e+n\beta a=m\delta e+m\delta a$, or

\[
(n\beta-m\delta)a=(m\delta-n\beta^{\prime})e\quad .\ .\ .\ .\ .\ .\ .\ [15]
\]

Further, $\beta nb=-\beta m(e+a)$, $\delta mb=-m(\beta^{\prime}e+\beta a)$, and so

\[
(n\beta-m\delta)b=(\beta^{\prime}-\beta)me\quad .\ .\ .\ .\ .\ .\ .\ [16]
\]

Finally, $\delta e-\delta a+\beta c=0$. Multiplying by $n$ and substituting for $na$ its value from $[8]$ gives

\[
(n\beta-m\delta)c=(\delta-\delta^{\prime})ne\quad .\ .\ .\ .\ .\ .\ .\ [17]
\]

Now, since the greatest common divisor of the numbers $a,b,c$ is $r$, integers $\mathfrak{A},\mathfrak{B},\mathfrak{C}$ can be chosen so that

\[
\mathfrak{A}a+\mathfrak{B}b+\mathfrak{C}c=r
\]

Then $12$, $13$, $14$ and $15$, $16$, $17$ give

\[
\begin{aligned}&\mathfrak A(m\gamma-n\alpha^{\prime})+\mathfrak B(\alpha^{\prime}-\alpha)m+\mathfrak C(\gamma-\gamma^{\prime})n\\&\qquad=\frac re(n\alpha-m\gamma)\\&\mathfrak A(m\delta-n\beta^{\prime})+\mathfrak B(\beta^{\prime}-\beta)m+\mathfrak C(\delta-\delta^{\prime})n\\&\qquad=\frac re(n\beta-m\delta)\end{aligned}
\]

so $\frac{r}{e}(n\alpha-n\gamma),\quad\frac{r}{e}(n\beta-m\delta)$ are integers. $Q.\ E.\ D.$

\SourceLeaf{146}

\Article{165}

\emph{Example.} The form $3xx+14xy-4yy$ changes into the form $-12x^{\prime}x^{\prime}-18x^{\prime}y^{\prime}+39y^{\prime}y^{\prime}$ both properly, on putting

\[
x=4x^{\prime}+11y^{\prime},\quad y=-x^{\prime}-2y^{\prime}
\]

and improperly, on putting

\[
x=-74x^{\prime}+89y^{\prime},\quad y=15x^{\prime}-18y^{\prime}
\]

Here $\alpha+\alpha^{\prime}$, $\beta+\beta^{\prime}$, $\gamma+\gamma^{\prime}$, $\delta+\delta^{\prime}$ are $-70$, $100$, $14$, $-20$, and $-70:14=100:-20=5:-1$. So we put $m=5$, $n=-1$, $\mu=0$, $\nu=-1$. The numbers $a,b,c$ are found to be $-237$, $-1170$, $48$, whose greatest common divisor $=3=r$; finally, $e=3$. Thus transformation $(S)$ is $x=5t-u$, $y=-t$. It changes the form $(3,7,-4)$ into the ambiguous form $tt-16tu+3uu$.

If the forms $F,F^{\prime}$ are equivalent, the form $G$, contained in $F$, is also contained in $F^{\prime}$. But since it also contains that same form, it is equivalent to it, and so also to the form $F$. In this case, therefore, the theorem can be stated as follows:

\emph{If $F,F^{\prime}$ are both properly and improperly equivalent, an ambiguous form equivalent to both can be found.} --- In this case $e=\pm1$, so $r.$, which divides $e$, must also be $=1$.

Let this suffice for the transformation of forms in general. We now turn to \emph{representations}.

\clearpage
%% ---- begin sections/fifth_section_166_170.tex (inlined; the line after its last line continues the line that input it)
\begin{center}\emph{General results on representations of numbers by forms and their connection with transformations.}\end{center}

\Article{166}

\emph{If the form $F$ contains the form $F^{\prime}$, every number that can be represented by $F^{\prime}$ can also be represented by $F$.}

Let the indeterminates of the forms $F,F^{\prime}$ be $x,y;x^{\prime},y^{\prime}$ respectively. Suppose the number $M$ is represented by $F^{\prime}$ on putting $x^{\prime}=m$, $y^{\prime}=n$, and that the form $F$ changes into $F^{\prime}$ under the substitution

\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]

\SourceLeaf{147}

Then clearly, on putting

\[
x=\alpha m+\beta n,\quad y=\gamma m+\delta n
\]

$F$ takes the value $M$.

If $M$ can be represented in several ways by the form $F^{\prime}$, for example also on putting $x^{\prime}=m^{\prime}$, $y^{\prime}=n^{\prime}$, several representations of $M$ by $F$ follow. For if both

\[
\alpha m+\beta n=\alpha m^{\prime}+\beta n^{\prime}\quad\text{and}\quad\gamma m+\delta n=\gamma m^{\prime}+\delta n^{\prime}
\]

we would have either $\alpha\delta-\beta\gamma=0$, making the determinant of the form $F=0$, contrary to hypothesis, or $m=m^{\prime}$, $n=n^{\prime}$. So $M$ can be represented in at least as many different ways by $F$ as by $F^{\prime}$.

Thus, if both $F$ contains $F^{\prime}$ and $F^{\prime}$ contains $F$, \emph{that is}, if $F,F^{\prime}$ are equivalent, and the number $M$ can be represented by either form, it can also be represented by the other, and in just as many different ways by one as by the other.

Finally, we note that in this case the greatest common divisor of the numbers $m,n$ equals the greatest common divisor of $\alpha m+\beta n$, $\gamma m+\delta n$. Let the former $=\Delta$, and choose the numbers $\mu,\nu$ so that $\mu m+\nu n=\Delta$. Then

\[
\begin{gathered}(\delta\mu-\gamma\nu)(\alpha m+\beta n)-(\beta\mu-\alpha\nu)(\gamma m+\delta n)\\=(\alpha\delta-\beta\gamma)(\mu m+\nu n)=\pm\Delta\end{gathered}
\]

So the greatest common divisor of $\alpha m+\beta n$, $\gamma m+\delta n$ divides $\Delta$. But $\Delta$ also divides it, since it clearly divides $\alpha m+\beta n$, $\gamma m+\delta n$. The greatest common divisor must therefore be $=\Delta.$ --- Thus, if $m,n$ are relatively prime, $\alpha m+\beta n.\quad\gamma m+\delta n$ are also relatively prime.

\Needspace{12\baselineskip}
\Article{167}

\textsc{Theorem.} \emph{Suppose the forms}

\[
axx+2bxy+cyy\quad .\ .\ .\ .\ .\ .\ (F)
\]

\[
a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}\quad .\ .\ .\ .\ .\ .\ (F^{\prime})
\]

\emph{are equivalent, their determinant $=D$, and the latter changes into the former on putting}

\[
x^{\prime}=\alpha x+\beta y,\quad y^{\prime}=\gamma x+\delta y
\]

\SourceLeaf{148}

\emph{Suppose also that the number $M$ is represented by $F$ on putting $x=m$, $y=n$, and so by $F^{\prime}$ on putting}

\[
x^{\prime}=\alpha m+\beta n=m^{\prime},\quad y^{\prime}=\gamma m+\delta n=n^{\prime}
\]

\emph{with $m$ relatively prime to $n$, and therefore also $m^{\prime}$ to $n^{\prime}$. Then the two representations belong either to the same value of the expression $\surd D(\operatorname{mod.}M)$ or to opposite values, according as the transformation of the form $F^{\prime}$ into $F$ is proper or improper.}

\emph{Proof.} Choose the numbers $\mu,\nu$ so that $\mu m+\nu n=1$, and put

\[
\frac{\delta\mu-\gamma\nu}{\alpha\delta-\beta\gamma}=\mu^{\prime},\quad \frac{-\beta\mu+\alpha\nu}{\alpha\delta-\beta\gamma}=\nu^{\prime}
\]

These are integers because $\alpha\delta-\gamma\beta=\pm1$. Then

\[
\mu^{\prime}m^{\prime}+\nu^{\prime}n^{\prime}=1.\quad\text{(See the end of the preceding article.)}
\]

Further, put

\[
\begin{gathered}\mu(bm+cn)-\nu(am+bn)=V,\\\mu^{\prime}(b^{\prime}m^{\prime}+c^{\prime}n^{\prime})-\nu^{\prime}(a^{\prime}m^{\prime}+b^{\prime}n^{\prime})=V^{\prime}\end{gathered}
\]

Then $V,V^{\prime}$ are values of the expression $\surd D(\operatorname{mod.}M)$ to which the first and second representations belong. If in $V^{\prime}$ we substitute the values of $\mu^{\prime},\nu^{\prime},m^{\prime},n^{\prime}$, and in $V$ substitute

\[
\begin{array}{lll}\text{for}&a,&a^{\prime}\alpha\alpha+2b^{\prime}\alpha\gamma+c^{\prime}\gamma\gamma\\\text{for}&b,&a^{\prime}a\beta+b^{\prime}(\alpha\delta+\beta\gamma)+c^{\prime}\gamma\delta\\\text{for}&c,&a^{\prime}\beta\beta+2b^{\prime}\beta\delta+c^{\prime}\delta\delta\end{array}
\]

expansion gives $V=V^{\prime}(\alpha\delta-\beta\gamma).$

So either $V=V^{\prime}$ or $V=-V^{\prime}$, according as $\alpha\delta-\beta\gamma=+1$ or $=-1$. \emph{That is}, the representations belong to the same value of the expression $\surd D(\operatorname{mod.}M)$ or to opposite values, according as the transformation of the form $F^{\prime}$ into $F$ is proper or improper. $Q.\ E.\ D.$

Thus, if several representations of the number $M$ by the form $(a,b,c)$, using relatively prime values of the indeterminates $x,y$, belong to \emph{different} values of the expression $\surd D(\operatorname{mod.}M)$, the corresponding representations by the form $(a^{\prime},b^{\prime},c^{\prime})$ belong to those same respective values. If there is no representation of the number $M$ by a form belonging to a particular value, there is also none belonging to this value by an equivalent form.

\SourceLeaf{149}

\Article{168}

\textsc{Theorem.} \emph{If the number $M$ is represented by the form $axx+2bxy+cyy$ by assigning to $x,y$ relatively prime values $m,n$, and the value of the expression $\surd D(\operatorname{mod.}M)$ to which this representation belongs is $N$, then the forms $(a,b,c)$, $(M,N,\frac{NN-D}{M})$ are properly equivalent.}

\emph{Proof.} Article $155$ shows that integers $\mu,\nu$ can be found so that

\[
m\mu+n\nu=1,\quad \mu(bm+cn)-\nu(am+bn)=N
\]

Then the form $(a,b,c)$, under the substitution $x=mx^{\prime}-\nu y^{\prime}$, $y=nx^{\prime}+\mu y^{\prime}$, which is clearly proper, changes into a form whose determinant $=$ $D(m\mu+n\nu)^2$, \emph{that is}, $=D$, and so into an equivalent form. If we write this form $=(M^{\prime},N^{\prime},\frac{N^{\prime}N^{\prime}-D}{M^{\prime}})$, we have

\[
\begin{gathered}M^{\prime}=amm+2bmn+cnn=M,\\N^{\prime}=-m\nu a+(m\mu-n\nu)b+n\mu c=N\end{gathered}
\]

\begingroup\rightskip=0pt plus 3em\relax
So the form into which $(a,b,c)$ changes under that transformation is $(M,N,\frac{NN-D}{M})$. $Q.\ E.\ D.$
\par\endgroup

The equations

\[
m\mu+n\nu=1,\quad \mu(mb+nc)-\nu(ma+nb)=N
\]

also give

\[
\begin{gathered}\mu=\frac{nN+ma+nb}{amm+2bmn+cnn}=\frac{nN+ma+nb}{M},\\\nu=\frac{mb+nc-mN}{M}\end{gathered}
\]

so these numbers are integers.

We must also note that this proposition does not apply if $M=0$, since the term $\frac{NN-D}{M}$ is then indeterminate\HistoricalNote{*)}{In this case, if we wish to extend our wording to it, saying that $N$ is a value of the expression $\surd D(\operatorname{mod.}M)$, or that $NN\equiv D(\operatorname{mod.}M)$, means that $NN-D$ is a multiple of $M$, and so $=0$.}.

\Article{169}

If we have several representations of the number $M$ by $(a,b,c)$ belonging to the same value of the expression $\surd D(\operatorname{mod.}M)$, $N$ (always assuming the values of $x,y$ to be relatively prime), several proper transformations of the form $(a,b,c)..(F)$ into $(M.\ N,\frac{NN-D}{M})..(G)$ can also be derived from them. For if such a representation also comes from the values $x=m^{\prime}$, $y=n^{\prime}$, then $(F)$ also changes under the substitution

\SourceLeaf{150}

\[
\begin{gathered}x=m^{\prime}x^{\prime}+\frac{m^{\prime}N-m^{\prime}b-n^{\prime}c}{M}y^{\prime},\\y=n^{\prime}x^{\prime}+\frac{n^{\prime}N+m^{\prime}a+n^{\prime}b}{M}y^{\prime}\end{gathered}
\]

into $(G)$. Conversely, every proper transformation of the form $(F)$ into $(G)$ gives a representation of the number $M$ by the form $(F)$ belonging to the value $N$. For if $(F)$ changes into $(G)$ on putting $x=mx^{\prime}-\nu y^{\prime}$, $y=nx^{\prime}+\mu y^{\prime}$, then $M$ is represented by $(F)$ on putting $x=m$, $y=n$. Since here $m\mu+n\nu=1$, the value of the expression $\surd D(\operatorname{mod.}M)$ to which the representation belongs is $\mu(bm+cn)-\nu(am+bn)$, \emph{that is}, $N$. Several different proper transformations give just as many different representations belonging to $N$\HistoricalNote{*)}{If two different proper transformations are assumed to give the same representation, they must have the following form:
\[
\begin{aligned}
1)\quad &x=mx^{\prime}-\nu y^{\prime},\quad y=nx^{\prime}+\mu y^{\prime};\\
2)\quad &x=mx^{\prime}-\nu^{\prime}y^{\prime},\quad y=nx^{\prime}+\mu^{\prime}x^{\prime}.
\end{aligned}
\]
But the two equations
\[
\begin{gathered}
m\mu+n\nu=m\mu^{\prime}+n\nu^{\prime},\\
\mu(mb+nc)-\nu(ma+nb)=\mu^{\prime}(mb+nc)-\nu^{\prime}(ma+nb),
\end{gathered}
\]
easily give either $M=0$ or $\mu=\mu^{\prime}$, $\nu=\nu^{\prime}$. We have already excluded $M=0$.}. --- It follows easily that once all proper transformations of the form $(F)$ into $(G)$ are known, they give all representations of $M$ by $(F)$ belonging to the value $N$. So the problem of finding representations of a given number by a given form, in which the indeterminates have relatively prime values, has been reduced to finding all proper transformations of that form into a given equivalent form.

Applying the results of Article $162$, we easily conclude: if one representation of the number $M$ by the form $(F)$ belonging to the value $N$ is $x=\alpha$, $y=\gamma$, then the general formula including all representations of the same number by the form $(F)$ belonging to the value $N$ is

\[
x=\frac{\alpha t-(\alpha b+\gamma c)u}{m},\quad y=\frac{\gamma t+(\alpha a+\gamma b)u}{m}
\]

where $m$ is the greatest common divisor of the numbers $a,2b,c$, and $t,u$ stand for all numbers satisfying the equation $tt-Duu=mm$.

\Article{170}

If the form $(a,b,c)$ is equivalent to an ambiguous form, and so is both properly and improperly equivalent to the form $(M,N,\frac{NN-D}{M})$, or properly equivalent both to the form $(M,N,\frac{NN-D}{M})$ and to $(M,-N,\frac{NN-D}{M})$, there are representations of the number $M$ by the form \SourceLeaf{151}$(F)$ belonging both to the value $N$ and to the value $-N$. Conversely, if several representations of the number $M$ by the same form $(F)$ belong to \emph{opposite} values of the expression $\surd D(\operatorname{mod.}M)$, $N,-N$, then the form $(F)$ is both properly and improperly equivalent to the form $(G)$, and an ambiguous form equivalent to $(F)$ can be found.

\Needspace{7\baselineskip}
Let these general results on representations suffice here. We will discuss representations in which the indeterminates do not have relatively prime values below. As for other properties, forms with negative determinant need a completely different treatment from forms with positive determinant, so we will now consider them separately. We begin with the former, as the easier ones.

\clearpage
%% ---- begin sections/fifth_section_171_176.tex (inlined; the line after its last line continues the line that input it)
\begin{center}\emph{Forms with negative determinant.}\end{center}

\Article{171}

\textsc{Problem.}\quad \emph{Given any form $(a,b,a^{\prime})$ with negative determinant $=-D$, where $D$ denotes a positive number, find a properly equivalent form $(A,B,C)$ in which $A$ is no greater than $\surd\tfrac43D,$ $C$, and no smaller than $2B$.}

\emph{Solution.}\quad We assume that the given form does not satisfy all three conditions at once; otherwise there would be no need to look for another form.\quad Let $b^{\prime}$ be the absolutely least residue of the number $-b$ modulo $a^{\prime}$\HistoricalNote{*)}{Notice that if, in a form $(a,b,a^{\prime})$, the first or last term $a$ or $a^{\prime}$ is $=0$, its determinant is a positive square, so this cannot happen in the present case. --- For a similar reason, the outer terms $a,a^{\prime}$ of a form with negative determinant cannot have opposite signs.}, and let $a^{\prime\prime}=\frac{b^{\prime}b^{\prime}+D}{a^{\prime}}$, which is an integer because $b^{\prime}b^{\prime}\equiv bb$, $b^{\prime}b^{\prime}+D\equiv bb+D\equiv aa^{\prime}\equiv$ $0(\operatorname{mod.}a^{\prime}).$\quad Now if $a^{\prime\prime}<a^{\prime}$, again let $b^{\prime\prime}$ be the absolutely least residue of $-b^{\prime}$ modulo $a^{\prime\prime}$, and let $a^{\prime\prime\prime}=\frac{b^{\prime\prime}b^{\prime\prime}+D}{a^{\prime\prime}}$. If again $a^{\prime\prime\prime}<a^{\prime\prime}$, once more let $b^{\prime\prime\prime}$ be the absolutely least residue of $-b^{\prime\prime}$ modulo $a^{\prime\prime\prime}$ and let $a^{\prime\prime\prime\prime}=\frac{b^{\prime\prime\prime}b^{\prime\prime\prime}+D}{a^{\prime\prime\prime}}$.\quad Continue this operation until the sequence $a^{\prime},a^{\prime\prime}$, $a^{\prime\prime\prime},a^{\prime\prime\prime\prime}$ etc. reaches a term $a^{m+1}$ no smaller than its predecessor $a^m$. This must eventually happen, since otherwise we would have an infinite sequence of integers that keep decreasing.\quad Then the form $(a^m,b^m,a^{m+1})$ satisfies all the conditions.

\emph{Proof.}\quad I.\quad In the sequence of forms $(a,b,a^{\prime}),\ (a^{\prime},b^{\prime},a^{\prime\prime}),\ (a^{\prime\prime},b^{\prime\prime},a^{\prime\prime\prime})$ etc., each is a neighbor of its predecessor, so the last is properly equivalent to the first (Articles $159$, $160).$
\SourceLeaf{152}
II. Since $b^m$ is the absolutely least residue of $-b^{m-1}$ modulo $a^m$, it is no greater than $\frac12 a^m$ (Article 4).

III. Since $a^m a^{m+1}=D+b^m b^m$, and $a^{m+1}$ is not $<a^m$, $a^m a^m$ is not $>D+b^m b^m$. Since $b^m$ is not $>\frac12 a^m$, $a^m a^m$ is not $>D+\frac14 a^m a^m$, and $\frac34 a^m a^m$ is not $>D$; finally, $a^m$ is \emph{not} $>\BareRoot{\frac43 D}$.

\emph{Example.} Let the given form be $(304,217,155)$, whose determinant $=-31$. Here we find the sequence of forms:
\[
(304,217,155),\ (155,-62,25),\ (25,12,7),\ (7,2,5),\ (5,-2,7).
\]
The last is the one we want. --- In the same way, for the form $(121,49,20)$, whose determinant $=-19$, we find the equivalent forms $(20,-9,5)$, $(5,-1,4)$, $(4,1,5)$; so $(4,1,5)$ is the form we want.

We will call forms $(A,B,C)$ with negative determinant, in which $A$ is no greater than $\BareRoot{\frac43 D},C$ and no smaller than $2B$, \emph{reduced forms}. So for any form with negative determinant, a properly equivalent reduced form can be found.

\Needspace{8\baselineskip}
\Article{172}
\textsc{Problem.} \emph{Find the conditions under which two nonidentical reduced forms with the same determinant $-D$, $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$, can be properly equivalent.}

\emph{Solution.} We may assume that $a^{\prime}$ is not $>a$, and that the form $axx+2bxy+cyy$ changes into $a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}$ under the proper substitution $x=\alpha x^{\prime}+\varbeta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$. Then we have the equations
\[
\begin{aligned}
a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma&=a^{\prime}&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad&[1]\\
a\alpha\varbeta+b(\alpha\delta+\varbeta\gamma)+c\gamma\delta&=b^{\prime}&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[2]\\
\alpha\delta-\varbeta\gamma&=1&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad&[3]
\end{aligned}
\]
From [1] we get $aa^{\prime}=(a\alpha+b\gamma)^2+D\gamma\gamma$, so $aa^{\prime}$ is positive. Since $ac=D+bb$, $a^{\prime}c^{\prime}=D+b^{\prime}b^{\prime}$, $ac$ and $a^{\prime}c^{\prime}$ are also positive; so $a,a^{\prime},c,c^{\prime}$ all have the same sign. But both $a$ and $a^{\prime}$ are not $>\BareRoot{\frac43 D}$, so $aa^{\prime}$ is not $>\BareRoot{\frac43 D}$; still less, then, can $D\gamma\gamma\ (=aa^{\prime}-(a\alpha+b\gamma)^2)$ be greater than $\frac43 D$. Thus $\gamma$ is either $=0$ or $=\pm1$.

I. If $\gamma=0$, [3] gives either $\alpha=1,\delta=1$ or $\alpha=-1$, $\delta=-1$.
\SourceLeaf{153}
In both cases [1] gives $a^{\prime}=a$, and [2] gives $b^{\prime}-b=\pm\beta a$. But $b$ is not $>\frac12 a$, and $b^{\prime}$ is not $>\frac12 a^{\prime}$, so it is also not $>\frac12 a$. Thus the equation $b^{\prime}-b=\pm\beta a$ can hold only if

\emph{either} $b=b^{\prime}$, which would give $c^{\prime}=\frac{b^{\prime}b^{\prime}+D}{a^{\prime}}=\frac{bb+D}{a}=c$, making the forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ identical, against our assumption;

\emph{or} $b=-b^{\prime}=\pm\frac12 a$. In this case too, $c^{\prime}=c$, and the form $(a^{\prime},b^{\prime},c^{\prime})$ is $(a,-b,c)$, \emph{that is}, the opposite of the form $(a,b,c)$. It is also clear that these forms are ambiguous, since $2b=\pm a$.

II. If $\gamma=\pm1$, [1] gives $a\alpha\alpha+c-a^{\prime}=\pm2b\alpha$. But $c$ is no smaller than $a$, so it is no smaller than $a^{\prime}$. Thus $a\alpha\alpha+c-a^{\prime}$, or $2b\alpha$, is certainly no smaller than $a\alpha\alpha$. Since $2b$ is no greater than $a$, $\alpha$ is no smaller than $\alpha\alpha$; so necessarily either $\alpha=0$ or $=\pm1$.

1) If $\alpha=0$, [1] gives $a^{\prime}=c$, and since $a$ is neither greater than $c$ nor smaller than $a^{\prime}$, necessarily $a^{\prime}=a=c$. Further, [3] gives $\beta\gamma=-1$, so [2] gives $b+b^{\prime}=\pm\delta c=\pm\delta a$. From this, as in (I), we get

\emph{either} $b=b^{\prime}$, in which case the forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ would be identical, against our assumption;

\emph{or} $b=-b^{\prime}$, in which case the forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ are opposite.

2) If $\alpha=\pm1$, [1] gives $\pm2b=a+c-a^{\prime}$. So, since $a$ is not smaller and $c<a^{\prime}$ does not hold, $2b$ is not $<a$ and not $<c$. But $2b$ is also not $>a$ or $>c$, so necessarily $\pm2b=a=c$, and from the equation $\pm2b=a+c-a^{\prime}$, also $=a^{\prime}$. Thus [2] gives
\[
b^{\prime}=a(\alpha\beta+\gamma\delta)+b(\alpha\delta+\beta\gamma)
\]
or, since $\alpha\delta-\beta\gamma=1$,
\[
b^{\prime}-b=a(\alpha\beta+\gamma\delta)+2b\beta\gamma=a(\alpha\beta+\gamma\delta\pm\beta\gamma)
\]
so necessarily, as before,

\emph{either} $b=b^{\prime}$, making the forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ identical, against our assumption;

\emph{or} $b=-b^{\prime}$, so those forms are opposite. In this case too, since $a=\pm2b$, the forms are ambiguous.

From all this we conclude that the forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ can be properly equivalent only if they are opposite and, at the same time, \emph{either} ambiguous \emph{or} $a=c=a^{\prime}=c^{\prime}$.
\SourceLeaf{154}
That the forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ are properly equivalent in these cases could also have been seen easily in advance. For opposite forms must be improperly equivalent, and if they are also ambiguous, they must be properly equivalent too. If $a=c$, the form $(\frac{D+(a-b)^2}{a},a-b,a)$ is a neighbor of the form $(a,b,c)$ and so equivalent to it. But since $D+bb=ac=aa$, we have $\frac{D+(a-b)^2}{a}=2a-2b$, and the form $(2a-2b,a-b,a)$ is ambiguous; so $(a,b,c)$ is properly equivalent to its opposite too.

We can now decide just as easily when two reduced forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ that are not opposite can be improperly equivalent. They are improperly equivalent if $(a,b,c)$, $(a^{\prime},-b^{\prime},c^{\prime})$, which are not identical, are properly equivalent, and conversely. Thus the condition for \emph{the former} to be improperly equivalent is that they are identical and, in addition, either ambiguous or $a=c$. --- Reduced forms that are neither identical nor opposite can be neither properly nor improperly equivalent.

\Needspace{8\baselineskip}
\Article{173}
\textsc{Problem.} \emph{Given two forms $F$ and $F^{\prime}$ with the same negative determinant, determine whether they are equivalent.}

\emph{Solution.} Find two reduced forms $f$, $f^{\prime}$ properly equivalent to the forms $F$, $F^{\prime}$, respectively. If the forms $f$, $f^{\prime}$ are properly equivalent, improperly equivalent, or equivalent in both ways, so are $F$, $F^{\prime}$. If $f$, $f^{\prime}$ are not equivalent in any way, neither are $F$, $F^{\prime}$.

The preceding article gives four possible cases:

1) If $f$, $f^{\prime}$ are neither identical nor opposite, $F$, $F^{\prime}$ are not equivalent in any way.

2) If $f$, $f^{\prime}$ are \emph{first} either identical or opposite, and \emph{second} either ambiguous or have equal outer terms, $F$, $F^{\prime}$ are both properly and improperly equivalent.

3) If $f$, $f^{\prime}$ are identical, but neither ambiguous nor have equal outer terms, $F,F^{\prime}$ are only properly equivalent.

4) If $f$, $f^{\prime}$ are opposite, but neither ambiguous nor have equal outer terms, $F,F^{\prime}$ are only improperly equivalent.

\emph{Example.} For the forms $(41,35,30)$, $(7,18,47)$, whose determinant $=-5$, we find the equivalent reduced forms $(1,0,5)$, $(2,1,3)$; so the given forms are not equivalent in any way. --- But the forms $(23,38,63)$, $(15,20,27)$ have the same equivalent reduced
\SourceLeaf{155}
form $(2,1,3)$. Since it is also ambiguous, the forms $(23,38,63)$, $(15,20,27)$ are both properly and improperly equivalent. --- For the forms $(37,53,78)$, $(53,73,102)$, the equivalent reduced forms are $(9,2,9)$, $(9,-2,9)$. Since the reduced forms are opposite and their outer terms are equal, the given forms are both properly and improperly equivalent.

\Needspace{8\baselineskip}
\Article{174}
The number of all reduced forms with a given determinant $-D$ is always finite and fairly small in relation to the number $D$. The forms themselves can be found in two ways. Denote the reduced forms with determinant $-D$ generally by $(a,b,c)$; we then have to determine all the values of $a,b,c$.

\emph{First method.} For $a$, take all numbers, both positive and negative, no greater than $\surd{\frac43 D}$, for which $-D$ is a quadratic residue. For each $a$, let $b$ successively equal all values of the expression $\surd{-D}\ (\mathrm{mod.}\ a)$ no greater than $\frac12 a$, taken both positively and negatively. For $c$, given each determined pair of values of $a,b$, put $=\frac{D+bb}{a}$. Discard any forms produced this way in which $c<a$; the others are clearly reduced.

\emph{Second method.} For $b$, take all numbers, both positive and negative, no greater than $\frac12\surd{\frac43 D}$, or $\surd{\frac13 D}$. For each $b$, factor $bb+D$ in every possible way into two factors (also taking differences of sign into account), both no smaller than $2b$. Put one factor---the smaller one when they are unequal---$=a$, and the other $=c$. Since $a$ is not $>\surd{\frac43 D}$, all forms obtained this way are clearly reduced. --- Finally, it is clear that no reduced form can fail to be found by either method.

\emph{Example.} Let $D=85$. Here the bound on the values of $a$ is $\surd{\frac{340}{3}}$, which lies between $10$ and $11$. The numbers between $1$ and $10$ (inclusive) for which $-85$ is a residue are $1,2,5,10$. This gives twelve forms:
\[
\begin{gathered}
(1,0,85),\ (2,1,43),\ (2,-1,43),\ (5,0,17),\\
(10,5,11),\ (10.\,-5,11);\ (-1,0,-85),\ (-2,1,-43),\\
(-2,-1,-43).\ (-5,0,-17),\ (-10,5,-11,\ (-10,-5,-11).
\end{gathered}
\]
The other method gives, for the values of $b$, the bound $\surd{\frac{85}{3}}$, which lies between $5$ and $6$. For $b=0$, we get the forms
\SourceLeaf{156}
\[
(1,0,85),\ (-1,0,-85),\ (5,0,17),\ (-5,0,-17),
\]
and for $b=\pm1$, these: $(2,\pm1,43)$, $(-2,\pm1,-43)$.

For $b=\pm2$, there are none, since $89$ cannot be factored into two factors both not $<4$. The same holds for $\pm3$, $\pm4$. Finally, for $b=\pm5$, we get
\[
(10,\pm5,11),\ (-10,\pm5.\,-11).
\]

\Needspace{8\baselineskip}
\Article{175}
From all reduced forms with a given determinant, discard one of each pair of forms that, though not identical, are properly equivalent. The remaining forms have this notable property: every form with the same determinant is properly equivalent to one of them, and to only one (otherwise some of them would be properly equivalent to one another). Thus \emph{all forms with the same determinant can be divided into as many classes as there are forms remaining}, by putting forms properly equivalent to the same reduced form into the same class. For $D=85$, for example, the remaining forms are
\[
\begin{gathered}
(1,0,85),\ (2,1,43),\ (5,0,17),\ (10,5,11),\\
(-1,0.\,-84),\ (-2,1,-43).\ (-5,0,-17),\ (-10,5,-11)
\end{gathered}
\]
so all forms with determinant $-85$ can be divided into eight classes, according as they are properly equivalent to the first form, the second, etc. Clearly, forms in the same class are properly equivalent, and forms from different classes cannot be properly equivalent. We will discuss this subject of classifying forms much more fully below. Here we add just one observation. We showed above that if the determinant of the form $(a,b,c)$ is negative $=-D$, $a$ and $c$ have the same sign (since $ac=bb+D$, which is positive). In the same way, it is easy to see that if the forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ are equivalent, all of $a,c,a^{\prime},c^{\prime}$ have the same sign. For if the first changes into the second under the substitution $x=\alpha x^{\prime}+\varbeta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$, then $a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma=a^{\prime}$, giving $aa^{\prime}=(a\alpha+b\varbeta)^2+D\gamma\gamma$, which is certainly nonnegative. Since $a$ cannot be zero and $a^{\prime}=0$ cannot hold, $aa^{\prime}$ is positive, so $a,a^{\prime}$ have the same sign.

This makes it clear that forms whose outer terms are positive are completely separate from those whose outer terms are negative. It is enough to consider just the reduced forms with positive outer terms, since
\SourceLeaf{157}
the others are equal in number and come from them by giving the outer terms opposite signs. The same holds for the forms to be discarded from the reduced forms and those to be retained.

\Needspace{8\baselineskip}
\Article{176}
Here, then, is a table of forms for certain negative determinants, according to which all other forms with the same determinant can be divided into classes. In line with the observation in the preceding article, we give only half of them, those with positive outer terms.
\[
\begin{array}{r|l}
\multicolumn{1}{r}{D}&\\
1&(1,0,1).\\
2&(1,0,2).\\
3&(1,0,3),\ (2,1,2).\\
4&(1,0,4),\ (2,0,2).\\
5&(1,0,5),\ (2,1,3).\\
6&(1,0,6),\ (2,0,3).\\
7&(1,0,7),\ (2,1,4).\\
8&(1,0,8),\ (2,0,4),\ (3,1,3).\\
9&(1,0,9),\ (2,1,5),\ (3.\,0,3).\\
10&(1,0,10),\ (2,0,5).\\
11&(1,0,11),\ (2,1,6),\ (3,1,4),\ (3,-1,4).\\
12&(1,0,12),\ (2,0,6),\ (3,0,4),\ (4,2,4).
\end{array}
\]
There would be no need to continue this table further here, since below we will show how to arrange it much more usefully.

So every form with determinant $-1$ is properly equivalent to the form $xx+yy$ if its outer terms are positive, or to $-xx-yy$ if they are negative; every form with determinant $-2$ whose outer terms are positive is properly equivalent to the form $xx+2yy$, etc.; every form with determinant $-11$ whose outer terms are positive, to one of $xx+11yy$, $2xx+2xy+6yy$, $3xx+2xy+4yy$, $3xx-2xy+4yy$, etc.

\clearpage
%% ---- begin sections/fifth_section_177_181.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{177}
\textsc{Problem.} \emph{Given a sequence of forms, each a right neighbor of its predecessor, find a proper transformation of the first into any form in the sequence.}

\SourceLeaf{158}
\emph{Solution.} Let the forms be $(a,b,a^{\prime})=F$; $(a^{\prime},b^{\prime},a^{\prime\prime})=F^{\prime}$; $(a^{\prime\prime},b^{\prime\prime},a^{\prime\prime\prime})=F^{\prime\prime}$; $(a^{\prime\prime\prime},b^{\prime\prime\prime},a^{\prime\prime\prime\prime})=F^{\prime\prime\prime}$ etc. Denote $\frac{b+b^{\prime}}{a^{\prime}}$, $\frac{b^{\prime}+b^{\prime\prime}}{a^{\prime\prime}}$, $\frac{b^{\prime\prime}+b^{\prime\prime\prime}}{a^{\prime\prime\prime}}$ etc. by $h^{\prime},h^{\prime\prime},h^{\prime\prime\prime}$ etc., respectively. Let the indeterminates of the forms $F,F^{\prime},F^{\prime\prime}$ etc. be $x,y$; $x^{\prime},y^{\prime}$; $x^{\prime\prime},y^{\prime\prime}$ etc. Suppose $F$ changes
\[
\begin{array}{ll@{\qquad}l@{\qquad}l}
\text{into }F^{\prime}&\text{for}&x=\alpha^{\prime}x^{\prime}+\beta^{\prime}y^{\prime},&y=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime}\\
F^{\prime\prime}&\ldots&x=\alpha^{\prime\prime}x^{\prime\prime}+\beta^{\prime\prime}y^{\prime\prime},&y=\gamma^{\prime\prime}x^{\prime\prime}+\delta^{\prime\prime}y^{\prime\prime}\\
F^{\prime\prime\prime}&\ldots&x=\alpha^{\prime\prime\prime}x^{\prime\prime\prime}+\beta^{\prime\prime\prime}y^{\prime\prime\prime},&y=\gamma^{\prime\prime\prime}x^{\prime\prime\prime}+\delta^{\prime\prime\prime}y^{\prime\prime\prime}\\
&&\text{etc.}&
\end{array}
\]
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{l@{\enspace}l@{\enspace}l}
\text{Then since }F\text{ changes into }F^{\prime}\text{ for}&x=-y^{\prime},&y=x^{\prime}+h^{\prime}y^{\prime}\\
\hfill F^{\prime}\text{ into }F^{\prime\prime}\text{ for}&x^{\prime}=-y^{\prime\prime},&y^{\prime}=x^{\prime\prime}+h^{\prime\prime}y^{\prime\prime}\\
\hfill F^{\prime\prime}\text{ into }F^{\prime\prime\prime}\text{ for}&x^{\prime\prime}=-y^{\prime\prime\prime},&y^{\prime\prime}=x^{\prime\prime\prime}+h^{\prime\prime\prime}y^{\prime\prime\prime}\text{ etc. (Article\ 160)}
\end{array}
\]
}
we easily obtain the following algorithm (Article 159):
\[
\begin{array}{ll@{\qquad}ll}
\alpha^{\prime}=0&\beta^{\prime}=-1&\gamma^{\prime}=1&\delta^{\prime}=h^{\prime}\\
\alpha^{\prime\prime}=\beta^{\prime}&\beta^{\prime\prime}=h^{\prime\prime}\beta^{\prime}-\alpha^{\prime}&\gamma^{\prime\prime}=\delta^{\prime}&\delta^{\prime\prime}=h^{\prime\prime}\delta^{\prime}-\gamma^{\prime}\\
\alpha^{\prime\prime\prime}=\beta^{\prime\prime}&\beta^{\prime\prime\prime}=h^{\prime\prime\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}&\gamma^{\prime\prime\prime}=\delta^{\prime\prime}&\delta^{\prime\prime\prime}=h^{\prime\prime\prime}\delta^{\prime\prime}-\gamma^{\prime\prime}\\
\alpha^{\prime\prime\prime\prime}=\beta^{\prime\prime\prime}&\beta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\beta^{\prime\prime\prime}-\alpha^{\prime\prime\prime}&\gamma^{\prime\prime\prime\prime}=\delta^{\prime\prime\prime}&\delta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\delta^{\prime\prime\prime}-\gamma^{\prime\prime\prime}\\
&\text{etc.}&&
\end{array}
\]
or
\[
\begin{array}{ll@{\qquad}ll}
\alpha^{\prime}=0&\beta^{\prime}=-1&\gamma^{\prime}=1&\delta^{\prime}=h^{\prime}\\
\alpha^{\prime\prime}=\beta^{\prime}&\beta^{\prime\prime}=h^{\prime\prime}\beta^{\prime}&\gamma^{\prime\prime}=\delta^{\prime}&\delta^{\prime\prime}=h^{\prime\prime}\delta^{\prime}-1\\
\alpha^{\prime\prime\prime}=\beta^{\prime\prime}&\beta^{\prime\prime\prime}=h^{\prime\prime\prime}\beta^{\prime\prime}-\beta^{\prime}&\gamma^{\prime\prime\prime}=\delta^{\prime\prime}&\delta^{\prime\prime\prime}=h^{\prime\prime\prime}\delta^{\prime\prime}-\delta^{\prime}\\
\alpha^{\prime\prime\prime\prime}=\beta^{\prime\prime\prime}&\beta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\beta^{\prime\prime\prime}-\beta^{\prime\prime}&\gamma^{\prime\prime\prime\prime}=\delta^{\prime\prime\prime}&\delta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\delta^{\prime\prime\prime}-\delta^{\prime\prime}\\
&\text{etc.}&&
\end{array}
\]

That all these transformations are proper follows easily both from their construction and from Article 159.

This very simple algorithm is convenient for calculation and is analogous to the algorithm given in Article 27; it can also be reduced to that algorithm\HistoricalNote{*)}{In the notation of Article 27, we have $\beta^n=\pm[-h^{\prime\prime},h^{\prime\prime\prime},-h^{\prime\prime\prime\prime}\ldots\pm h^n]$, where the alternative signs must be $-\,-$; $-\,+$; $+\,-$; $+\,+$, according as $n$ has the form $4k+0$; $1$; $2$; $3$, and
\[
\delta^n=\pm[h^{\prime},-h^{\prime\prime},h^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp\ldotp\pm h^n]
\]
where the alternative signs must be $+\,-$; $+\,+$; $-\,-$; $-\,+$, according as $n$ has the form $4k+0$; $1$; $2$; $3$. But to keep this brief, we cannot develop this further; anyone can easily confirm it for themselves.}. This solution
\SourceLeaf{159}
is not restricted to forms with negative determinant: it applies to all cases, provided none of the numbers $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ etc. is $=0$.

\Needspace{8\baselineskip}
\Article{178}
\textsc{Problem.} \emph{Given two properly equivalent forms $F$, $f$ with the same negative determinant, find a proper transformation of one into the other.}

\emph{Solution.} Suppose the form $F$ is $(A,B,A^{\prime})$, and that the method of Article 171 has given the sequence of forms $(A^{\prime},B^{\prime},A^{\prime\prime})$, $(A^{\prime\prime},B^{\prime\prime},A^{\prime\prime\prime})$ etc. up to $(A^m,B^m,A^{m+1})$, which is reduced. Similarly, suppose $f$ is $(a,b,a^{\prime})$, and the same method has given the sequence $(a^{\prime},b^{\prime},a^{\prime\prime})$, $(a^{\prime\prime},b^{\prime\prime},a^{\prime\prime\prime})$ up to $(a^n,b^n,a^{n+1})$, which is reduced. There are then two possible cases.

I. The forms $(A^m,B^m,A^{m+1})$, $(a^n,b^n,a^{n+1})$ are either identical, or opposite and also ambiguous. Then the forms $(A^{m-1},B^{m-1},A^m)$, $(a^n,-b^{n-1},a^{n-1})$ are neighbors (where $A^{m-1}$ denotes the next-to-last term of the sequence $A,A^{\prime},A^{\prime\prime}\ldots A^m$, and $B^{m-1}$, $a^{n-1}$, $b^{n-1}$ have similar meanings). For $A^m=a^n$, $B^{m-1}\equiv-B^m\ (\mathrm{mod.}\ A^m)$, $b^{n-1}\equiv-b^n\ (\mathrm{mod.}\ a^n\text{ or }A^m)$, giving $B^{m-1}-b^{n-1}\equiv b^n-B^m$ and so $\equiv0$ if the forms $(A^m,B^m,A^{m+1})$, $(a^n,b^n,a^{n+1})$ are identical, and $\equiv2b^n$, so $\equiv0$, if they are opposite and ambiguous. Thus, in the sequence of forms
\[
\begin{gathered}
(A,B,A^{\prime}),\ (A^{\prime},B^{\prime},A^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(A^{m-1},B^{m-1},A^m),\\
(a^n,-b^{n-1},a^{n-1}),\ (a^{n-1},-b^{n-2},a^{n-2})\ldots(a^{\prime},-b,a),\ (a,b,a^{\prime})
\end{gathered}
\]
each form is a neighbor of its predecessor. By the preceding article, we can therefore find a proper transformation of the first, $F$, into the last, $f$.

II. The forms $(A^m,B^m,A^{m+1})$, $(a^n,b^n,a^{n+1})$ are not identical but opposite, and also $A^m=A^{m+1}=a^n=a^{n+1}$. Then the sequence of forms
\[
\begin{gathered}
(A,B,A^{\prime}),\ (A^{\prime},B^{\prime},A^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(A^m,B^m,A^{m+1}),\\
(a^n,-b^{n-1},a^{n-1}),\ (a^{n-1},-b^{n-2},a^{n-2})\ldotp\ldotp\ldotp\ldotp(a^{\prime},-b,a),\ (a,b,a^{\prime})
\end{gathered}
\]
has the same property. For $A^{m+1}=a^n$, and $B^m-b^{n-1}=-(b^n+b^{n-1})$ is divisible by $a^n$. So the preceding article gives a proper transformation of the first form $F$ into the last $f$.

\SourceLeaf{160}
\emph{Example.} For the forms $(23.\,38,63)$, $(15,20,27)$, we have the sequence
\[
\begin{gathered}
(23,38,63).\ (63,25,10),\ (10,5,3),\ (3,1.\,2),\\
(2.\,-7,27),\ (27,-20,15),\ (15,20,27)
\end{gathered}
\]
so
\[
h^{\prime}=1,\quad h^{\prime\prime}=3,\quad h^{\prime\prime\prime}=2,\quad h^{\prime\prime\prime\prime}=-3,\quad h^{\prime\prime\prime\prime\prime}=-1,\quad h^{\prime\prime\prime\prime\prime\prime}=0.
\]
This gives the following transformation of the form $23xx+76xy+63yy$ into $15tt+40tu+27uu$: $x=-13t-18u$, $y=8t+11u$.

This solution easily gives the solution of the problem: \emph{If the forms $F,f$ are improperly equivalent, find an improper transformation of the form $F$ into $f$.} For let $f=att+2btu+a^{\prime}uu$; then the opposite form $app-2bpq+a^{\prime}qq$ is properly equivalent to the form $F$. Find a proper transformation of the form $F$ into that form, $x=\alpha p+\beta q$, $y=\gamma p+\delta q$. Clearly $F$ changes into $f$ on putting $x=\alpha t-\beta u$, $y=\gamma t-\delta u$, and this transformation is improper.

So if the forms $F,f$ are both properly and improperly equivalent, we can find both a proper and an improper transformation.

\Needspace{8\baselineskip}
\Article{179}
\textsc{Problem.} \emph{If the forms $F$, $f$ are equivalent, find all transformations of the form $F$ into $f$.}

\emph{Solution.} If the forms $F$, $f$ are equivalent in only one way, \emph{that is}, only properly or only improperly, use the preceding article to find one transformation of the form $F$ into $f$. Clearly there can be no other transformations except those similar to this one. If the forms $F$, $f$ are both properly and improperly equivalent, find two transformations, one proper and the other improper. Now take the form $F=(A,B,C)$, with $BB-AC=-D$, and let the greatest common divisor of the numbers $A,2B,C$ be $=m$. Article 162 shows that, in the first case, all transformations of the form $F$ into $f$ can be derived from one transformation; in the second, all proper transformations can be derived from the proper one and all improper transformations from the improper one, provided we have all solutions of the equation $tt+Duu=mm$. Once these have been found, the problem is solved.

But we have $D=AC-BB$, $4D=4AC-4BB$, so $\frac{4D}{mm}=4\frac{AC}{mm}-(\frac{2B}{m})^2$ is an integer. Now if

1) $\frac{4D}{mm}>4$, we have $D>mm$. So in $tt+Duu=mm$, $u$ must be $=0$, and $t$ can have no values other than $+m$ and $-m$. Thus,
\SourceLeaf{161}
if $F$, $f$ are equivalent in only one way and one transformation is
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
there can be no others except this one, which comes from $t=m$ (Article 162), and
\[
x=-\alpha x^{\prime}-\beta y^{\prime},\quad y=-\gamma x^{\prime}-\delta y^{\prime}
\]
If $F$, $f$ are both properly and improperly equivalent, and we have a proper transformation
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
and an improper one
\[
x=\alpha^{\prime}x^{\prime}+\beta^{\prime}y^{\prime},\quad y=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime}
\]
there is no other proper transformation except the former (from $t=m$) and
\[
x=-\alpha x^{\prime}-\beta y^{\prime},\ y=-\gamma x^{\prime}-\delta y^{\prime}\ (\text{from }t=-m)
\]
and likewise no improper transformation except
\[
\begin{gathered}
x=\alpha^{\prime}x^{\prime}+\beta^{\prime}y^{\prime},\quad y=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime};\\
\text{and }x=-\alpha^{\prime}x^{\prime}-\beta^{\prime}y^{\prime},\quad y^{\prime}=-\gamma^{\prime}x^{\prime}-\delta^{\prime}y^{\prime}
\end{gathered}
\]

2) If $\frac{4D}{mm}=4$, or $D=mm$, the equation $tt+Duu=mm$ has four solutions $t,u;=m,0;\ -m,0;\ 0,1;\ 0,-1$. So if $F$, $f$ are equivalent in only one way and one transformation is
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
there are exactly \emph{four} transformations,
\[
x=\pm\alpha x^{\prime}\pm\beta y^{\prime},\quad y=\pm\gamma x^{\prime}\pm\delta y^{\prime}
\]
\[
\begin{aligned}
x&=\mp\frac{\alpha B+\gamma C}{m}x^{\prime}\mp\frac{\beta B+\delta C}{m}y^{\prime},\\
y&=\pm\frac{\alpha A+\gamma B}{m}x^{\prime}\pm\frac{\beta A+\delta B}{m}y^{\prime}
\end{aligned}
\]

If $F$, $f$ are equivalent in two ways, or there is another transformation dissimilar to the given one, this also gives four transformations dissimilar to the former four, making \emph{eight} transformations. --- It is also easy to prove that in this case $F$, $f$ really are always equivalent in both ways. For since $D=mm=AC-BB$, $m$ divides $B$ too. The form $(\frac{A}{m},\frac{B}{m},\frac{C}{m})$ has determinant $=-1$, so it is equivalent to the form $(1,0,1)$ or to $(-1,0,-1)$.
\SourceLeaf{162}
It is easy to see that the same transformation that changes $(\frac{A}{m},\frac{B}{m},\frac{C}{m})$ into $(\pm1,0,\pm1)$ changes the form $(A,B,C)$ into $(\pm m,0,\pm m)$, which is ambiguous. So the form $(A,B,C)$, being equivalent to an ambiguous form, is both properly and improperly equivalent to every form equivalent to it.

3) If $\frac{4D}{mm}=3$, or $4D=3mm$, $m$ is even, and all solutions of the equation $tt+Duu=mm$ are these six:
\[
t,u;=m,0;\;-m,0;\;\tfrac12m,1;\;-\tfrac12m,-1;\;\tfrac12m,-1;\;-\tfrac12m,1
\]
So if we have two dissimilar transformations of the form $F$ into $f$,
\[
\begin{aligned}
x&=\alpha x^{\prime}+\beta y^{\prime},& y&=\gamma x^{\prime}+\delta y^{\prime}\\
x&=\alpha^{\prime}x^{\prime}+\beta^{\prime}y^{\prime},& y&=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime}
\end{aligned}
\]
we have twelve transformations, namely six similar to the first,
\[
x=\pm\alpha x^{\prime}\pm\beta y^{\prime},\quad y=\pm\gamma x^{\prime}\pm\delta y^{\prime}
\]
\[
\begin{aligned}
x&=\pm(\tfrac12\alpha-\tfrac{\alpha B+\gamma C}{m})x^{\prime}\pm(\tfrac12\beta-\tfrac{\beta B+\delta C}{m})y^{\prime}\\
y&=\pm(\tfrac12\gamma+\tfrac{\alpha A+\gamma B}{m})x^{\prime}\pm(\tfrac12\delta+\tfrac{\beta A+\delta B}{m})y^{\prime}
\end{aligned}
\]
\[
\begin{aligned}
x&=\pm(\tfrac12\alpha+\tfrac{\alpha B+\gamma C}{m})x^{\prime}\pm(\tfrac12\beta+\tfrac{\beta B+\delta C}{m})y^{\prime}\\
y&=\pm(\tfrac12\gamma-\tfrac{\alpha A+\gamma B}{m})x^{\prime}\pm(\tfrac12\delta-\tfrac{\beta A+\delta B}{m})y^{\prime}
\end{aligned}
\]
and six similar to the second, obtained from these by replacing $\alpha$, $\beta$, $\gamma$, $\delta$ with $\alpha^{\prime}$, $\beta^{\prime}$, $\gamma^{\prime}$, $\delta^{\prime}$.

That in this case $F,f$ are always equivalent in both ways is proved as follows. The form $(\frac{2A}{m},\frac{2B}{m},\frac{2C}{m})$ has determinant $=-\frac{4D}{mm}=-3$, so this form (Article 176) is equivalent either to the form $(\pm1,0,\pm3)$ or to $(\pm2,\pm1,\pm2)$. From this it is easy to see that the form $(A,B,C)$ is equivalent either to the form $(\pm\tfrac12m,0,\pm\tfrac32m)$ or to $(\pm m,\tfrac12m,\pm m)$\HistoricalNote{*)}{It can be proved that the form $(A,B,C)$ is necessarily equivalent to the latter, but this is not needed here.}, both of which are ambiguous, and so is equivalent in both ways to every equivalent form.

4) If we assume $\frac{4D}{mm}=2$, we get $(\frac{2B}{m})^2=4\frac{AC}{mm}-2$, and so $\equiv2\ (\mathrm{mod.}\ 4)$.
\SourceLeaf{163}
But no square can be $\equiv2\ (\mathrm{mod.}\ 4)$, so this case cannot occur.

5) Assuming $\frac{4D}{mm}=1$, we get $(\frac{2B}{m})^2=4\frac{AC}{mm}-1\equiv-1\ (\mathrm{mod.}\ 4)$. Since this is impossible, this case cannot occur either.

Since $D$ is neither $=0$ nor negative, no cases other than those listed are possible.

\Needspace{8\baselineskip}
\Article{180}
\textsc{Problem.} \textit{Find all representations of a given number $M$ by the form $axx+2bxy+cyy\ldots F$ with negative determinant $-D$, in which $x,y$ take relatively prime values.}

\textit{Solution.} Article 154 shows that $M$ cannot be represented in the required way unless $-D$ is a quadratic residue of $M$. First find all distinct (\textit{that is}, incongruent) values of the expression $\surd-D\ (\mathrm{mod.}\ M)$, say $N,-N,N^{\prime},-N^{\prime},N^{\prime\prime},-N^{\prime\prime}$ etc. To make the calculation simpler, all $N,N^{\prime}$ etc. can be chosen so that they are not $>\tfrac12M$. Since each representation must belong to one of these values, consider each value separately.

If the forms $F,(M,N,\frac{D+NN}{M})$ are not properly equivalent, there can be no representation of $M$ belonging to the value $N$ (Article 168). If they are, find a proper transformation of the form $F$ into
\[
Mx^{\prime}x^{\prime}+2Nx^{\prime}y^{\prime}+\frac{D+NN}{M}y^{\prime}y^{\prime}
\]
say
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
Then $x=\alpha,y=\gamma$ is a representation of the number $M$ by $F$ belonging to $N$. Let the greatest common divisor of the numbers $A,2B,C,=m$. We distinguish three cases (preceding article):

1) If $\frac{4D}{mm}>4$, there are no representations belonging to $N$ other than these \textit{two}: $x=\alpha,y=\gamma$; $x=-\alpha,y=-\gamma$ (Articles 169, 179).

2) If $\frac{4D}{mm}=4$, there are \textit{four} representations
\[
x=\pm\alpha,\quad y=\pm\gamma;\quad x=\mp\frac{\alpha B+\gamma C}{m},\quad y=\pm\frac{\alpha A+\gamma B}{m}
\]
3) If $\frac{4D}{mm}=3$, there are \textit{six} representations
\SourceLeaf{164}
\[
\begin{aligned}
x&=\pm\alpha,&y&=\pm\gamma;\\
x&=\pm(\tfrac12\alpha-\tfrac{\alpha B+\gamma C}{m}),&y&=\pm(\tfrac12\gamma+\tfrac{\alpha A+\gamma B}{m})\\
x&=\pm(\tfrac12\alpha+\tfrac{\alpha B+\gamma C}{m}),&y&=\pm(\tfrac12\gamma-\tfrac{\alpha A+\gamma B}{m})
\end{aligned}
\]
Representations belonging to the values $-N.N^{\prime},-N^{\prime}$ etc. must be found in the same way.

\Needspace{25\baselineskip}
\Article{181}
Finding the representations of the number $M$ by the form $F$ in which $x,y$ take values that are not relatively prime can easily be reduced to the case already considered. Suppose such a representation is obtained on putting $x=\mu e,y=\mu f$, where $\mu$ is the greatest common divisor of $\mu e,\mu f$, that is, $e,f$ are relatively prime. Then $M=\mu\mu(Aee+2Bef+Cff)$, which is therefore divisible by $\mu\mu$. The substitution $x=e,y=f$ is a representation of the number $\frac{M}{\mu\mu}$ by the form $F$ in which $x,y$ take relatively prime values. So if $M$ is divisible by no square (other than 1), \textit{for example}, if it is prime, there are no such representations of $M$. If $M$ has square divisors, let them be $\mu\mu,\nu\nu,\pi\pi$ etc. First find all representations of the number $\frac{M}{\mu\mu}$ by the form $(A,B,C)$ in which $x,y$ take relatively prime values. Multiplying these values by $\mu$ gives all representations of $M$ in which the greatest common divisor of the numbers $x,y$ is $\mu$. Similarly, all representations of $\frac{M}{\nu\nu}$ in which the values of $x,y$ are relatively prime give all representations of $M$ in which the greatest common divisor of the values of $x,y$ is $\nu$, etc.

So the preceding rules find all representations of a given number by a given form with negative determinant.

\clearpage
%% ---- begin sections/fifth_section_182.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}
\textit{Special applications to writing numbers as sums of two squares, a square and twice a square, a square and three times a square.}
\end{center}

\Needspace{8\baselineskip}
\Article{182}
We turn to some special cases, both for their remarkable elegance and for the sustained attention the distinguished Euler gave them, which has earned them something of the status of classics.

I. A number can be represented by the form $xx+yy$ with $x$ relatively prime to $y$ (or written as a sum of
\SourceLeaf{165}
two relatively prime squares) only if $-1$ is a quadratic residue of it. Conversely, every such number, taken positively, can be represented. Let $M$ be such a number, and let all values of the expression $\surd-1\ (\mathrm{mod.}\ M)$ be $N,-N,N^{\prime},-N^{\prime},N^{\prime\prime},-N^{\prime\prime}$ etc. Then, by Article 176, the form $(M,N,\frac{NN+1}{M})$ is properly equivalent to the form $(1,0,1)$. Let a proper transformation of the latter into the former be $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$. The representations of the number $M$ by the form $xx+yy$ belonging to $N$ are then these four\HistoricalNote{*)}{This case is clearly covered by (2) of Article {180}.}: $x=\pm\alpha,y=\pm\gamma$; $x=\mp\gamma,y=\pm\alpha$.

Since the form $(1,0,1)$ is ambiguous, the form $(M,-N,\frac{NN+1}{M})$ is clearly also properly equivalent to it, and the former changes properly into the latter on putting $x=\alpha x^{\prime}-\beta y^{\prime}$, $y=-\gamma x^{\prime}+\delta y^{\prime}$. This gives four representations of $M$ belonging to $-N$: $x=\pm\alpha,y=\mp\gamma$; $x=\pm\gamma,y=\pm\alpha$. So there are eight representations of $M$, half belonging to $N$ and half to $-N$. But all these give only \textit{one} decomposition of the number $M$ into two squares, $M=\alpha\alpha+\gamma\gamma$, if we consider only the squares themselves, without regard to their order or the signs of their roots.

So if there are no values of the expression $\surd-1\ (\mathrm{mod.}\ M)$ other than $N$ and $-N$, as happens, \textit{for example}, when $M$ is prime, $M$ can be written as a sum of two relatively prime squares in only one way. Now $-1$ is a quadratic residue of every prime of the form $4n+1$ (Article 108), and a prime clearly cannot be written as a sum of two squares that are not relatively prime. We therefore have the theorem:

\textit{Every prime of the form $4n+1$ can be written as a sum of two squares, in only one way.}
\[
\begin{gathered}
1=0+1,\quad5=1+4,\quad13=4+9,\quad17=1+16,\\
29=4+25,\quad37=1+36,\quad41=16+25,\quad53=4+49,\\
61=25+36,\quad73=9+64,\quad89=25+64,\quad97=16+81\quad\text{etc.}
\end{gathered}
\]
This very elegant theorem was already known to Fermat, but was first proved by the distinguished Euler, \textit{Comm. nov. Petr. Vol.}\ V, \textit{for the years} 1754, 1755, \textit{p.}\ 3 ff. \textit{Vol.}\ IV contains a paper on the same subject, \textit{p.}\ 3 ff., but he had not yet completed the matter there; see especially Article 27.

\SourceLeaf{166}
So if a number of the form $4n+1$ can be written as a sum of two squares either in several ways or in no way, it is certainly not prime.

\Needspace{5\baselineskip}
Conversely, if the expression $\surd-1\ (\mathrm{mod.}\ M)$ has values other than $N$ and $-N$, there are further representations of $M$ belonging to them. In this case, then, $M$ can be written as a sum of two squares in several ways, \textit{for example}, $65=1+64=16+49$, $221=25+196=100+121$.

The remaining representations, in which $x,y$ take values that are not relatively prime, can easily be found by our general method. We only note that if a number has factors of the form $4n+3$ that cannot be removed by dividing by any square (which happens if one or more such factors has an \textit{odd exponent}), it cannot be written as a sum of two squares in any way\HistoricalNote{*)}{If the number $M=2^{\mu}Sa^{\alpha}b^{\beta}c^{{\gamma}}\ldots$, where $a,b,c$ etc. are distinct primes of the form $4n+1$, and $S$ is the product of all prime factors of $M$ of the form $4n+3$ (every positive number can be put in this form by taking $\mu=0$ when $M$ is odd, and $S=1$ when $M$ has no factors of the form $4n+3$), then $M$ can be written as a sum of two squares in \textit{no way} if $S$ is not a square. If $S$ is a square, there are $\tfrac12(\alpha+1)(\beta+1)(\gamma+1)$ etc. decompositions of $M$ when at least one of the numbers $\alpha,\beta,\gamma$ etc. is odd, or $\tfrac12(\alpha+1)(\beta+1)(\gamma+1)\text{ etc.}+\tfrac12$ when all $\alpha,\beta,\gamma$ etc. are even (considering only the squares themselves). Anyone with some practice in combinatorics can derive the proof of this theorem from our general theory without much difficulty. We cannot dwell on it here, any more than on other \textit{special cases}. Compare Article 105.}.

II. The form $xx+2yy$ cannot represent a number for which $-2$ is a nonresidue with $x$ relatively prime to $y$; every other number can be represented. Let $-2$ be a residue of the number $M$, and $N$ a value of the expression $\surd-2\ (\mathrm{mod.}\ M)$. Then, by Article 176, the forms $(1,0,2)$, $(M,N,\frac{NN+2}{M})$ are properly equivalent. Let the first change properly into the second on putting $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$. Then $x=\alpha,y=\gamma$ is a representation of the number $M$ belonging to $N$. Except this one and $x=-\alpha,y=-\gamma$, no others belong to $N$ (Article 180).

As above, we see that the representations $x=\pm\alpha,y=\mp\gamma$ belong to the value $-N$. All four representations give just one decomposition of $M$ into a square and twice a square. If there are no values other than $N$ and $-N$ of the expression $\surd-2\ (\mathrm{mod.}\ M)$, there are no other decompositions. With the propositions of Article 116, this easily gives the theorem:

\SourceLeaf{167}
\textit{Every prime of the form $8n+1$ or $8n+3$ can be written as a square plus twice a square, in only one way.}
\[
\begin{gathered}
1=1+0,\quad3=1+2,\quad11=9+2,\quad17=9+8,\\
19=1+18,\quad41=9+32.\quad43=25+18,\quad59=9+50,\\
67=49+18,\quad73=1+72,\quad83=81+2,\\
89=81+8,\quad97=25+72\quad\text{etc.}
\end{gathered}
\]
Fermat also knew this theorem, like several similar ones, but the distinguished La Grange first gave a proof, \textit{Suite des recherches d'Arithmétique}, Nouv. Mém. de l'Ac. de Berlin 1775, p. 323 ff. The distinguished Euler had already settled many points on this subject, \textit{Specimen de usu observationum in mathesi pura}, Comm. nov. Petr. Vol. VI, p. 185 ff. But a complete proof of the theorem always eluded his efforts, p. 220. Compare also the paper in Vol. VIII (for the years 1760, 1761), \textit{Supplementum quorundam theorematum arithmeticorum}, near the end.

\Needspace{12\baselineskip}
III. A similar method proves that every number of which $-3$ is a quadratic residue can be represented either by the form $xx+3yy$ or by $2xx+2xy+2yy$, with the value of $x$ relatively prime to the value of $y$. Since $-3$ is a residue of all primes of the form $3n+1$ (Article 119), and the form $2xx+2xy+2yy$ clearly represents only \textit{even} numbers, we have, as above, the theorem:

\textit{Every prime of the form $3n+1$ can be written as a square plus three times a square, in only one way.}
\[
\begin{gathered}
1=1+0,\quad7=4+3,\quad13=1+12,\quad19=16+3,\\
31=4+27,\quad37=25+12,\quad43=16+27,\quad61=49+12,\\
67=64+3,\quad73=25+48\quad\text{etc.}
\end{gathered}
\]
The distinguished Euler first gave a proof of this theorem in the paper just cited, \textit{Comm. nov. Petr. Vol.}\ VIII, \textit{p.}\ 105 ff.

We could proceed further in the same way and, \textit{for example}, show that every prime of the form $20n+1$, $20n+3$, $20n+7$, or $20n+9$ (of which $-5$ is a residue) can be represented by one of the forms $xx+5yy$, $2xx+2xy+3yy$: primes of the forms $20n+1$ and $20n+9$ by the first, primes of the forms $20n+3,20n+7$ by the second. Also, twice a prime of the forms $20n+1,20n+9$ can be represented by the form $2xx+2xy+3yy$, and twice a prime of the forms $20n+3,20n+7$ by the form $xx+5yy$. But anyone can derive this proposition and infinitely many other special ones for themselves from the preceding results and those to be given
\SourceLeaf{168}
below. --- So we turn to \textit{forms with positive determinant}. Since their nature is quite different according as the determinant is a square or not a square, we first exclude forms with square determinant here and will consider them separately later.

\clearpage
%% ---- begin sections/fifth_section_183_184.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}
\textit{Forms with positive nonsquare determinant.}
\end{center}

\Needspace{8\baselineskip}
\Article{183}
\textsc{Problem.} \textit{Given any form $(a,b,a^{\prime})$ with positive nonsquare determinant $=D$, find a properly equivalent form $(A,B,C)$ in which $B$ is positive and $<\surd D$, and $A$, if positive, or $-A$, if $A$ is negative, lies between $\surd D+B$ and $\surd D-B$.}

\textit{Solution.} We assume the given form does not yet satisfy both conditions; otherwise there would be no need to look for another form. We also note that in a form with \textit{nonsquare} determinant, the first or last term cannot be $=0$ (Article 171, note). Let $b^{\prime}\equiv-b\ (\mathrm{mod.}\ a^{\prime})$, lying between the bounds $\surd D$ and $\surd D\mp a^{\prime}$ (taking the upper sign when $a^{\prime}$ is positive and the lower when it is negative). That this is possible is easily proved as in Article 3. Put $\frac{b^{\prime}b^{\prime}-D}{a^{\prime}}=a^{\prime\prime}$, which is an integer because $b^{\prime}b^{\prime}-D\equiv bb-D\equiv aa^{\prime}\equiv0\ (\mathrm{mod.}\ a^{\prime})$. Now if $a^{\prime\prime}<a^{\prime}$, again let $b^{\prime\prime}\equiv-b^{\prime}\ (\mathrm{mod.}\ a^{\prime\prime})$, lying between $\surd D$ and $\surd D\mp a^{\prime\prime}$ (according as $a^{\prime\prime}$ is positive or negative), and $\frac{b^{\prime\prime}b^{\prime\prime}-D}{{a^{\prime\prime}}}=a^{\prime\prime\prime}$. If again $a^{\prime\prime\prime}<a^{\prime\prime}$, once more let $b^{\prime\prime\prime}\equiv-b^{\prime\prime}\ (\mathrm{mod.}\ a^{\prime\prime\prime})$, lying between $\surd D$ and $\surd D\mp a^{\prime\prime\prime}$, and $\frac{b^{\prime\prime\prime}b^{\prime\prime\prime}-D}{a^{\prime\prime\prime}}=a^{\prime\prime\prime\prime}$. Continue this operation until the sequence $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime},a^{\prime\prime\prime\prime}$ etc. reaches a term $a^{m+1}$ no smaller than its predecessor $a^m$. This must eventually happen, since otherwise we would have an infinite sequence of integers that keep decreasing. Then, on putting $a^m=A$, $b^m=B$, $a^{m+1}=C$, the form $(A,B,C)$ satisfies all the conditions.

\textit{Proof.} I. In the sequence of forms $(a,b,a^{\prime})$, $(a^{\prime},b^{\prime},a^{\prime\prime})$, $(a^{\prime\prime},b^{\prime\prime},a^{\prime\prime\prime})$ etc., each is a neighbor of its predecessor; so the last, $(A,B,C)$, is properly equivalent to the first, $(a,b,a^{\prime})$.

II. Since $B$ lies between $\surd D$ and $\surd D\mp A$ (always taking the upper sign when $A$ is positive and the lower when $A$ is negative), putting $\surd D-B=p$, $B-(\surd D\mp A)=q$ clearly makes $p,q$ positive. It is easy to confirm that $qq+2pq+2p\surd D=D+AA-BB$; so $D+AA-BB$ is a positive number, which we put $=r$. Then, since $D=BB-AC$,
\SourceLeaf{169}
we get $r=AA-AC$, so $AA-AC$ is positive. But by assumption $A$ is no greater than $C$, so this clearly requires $AC$ to be negative, making the signs of $A,C$ opposite. This gives $BB=D+AC<D$, and so $B<\surd D$.

III. Further, since $-AC=D-BB$, we have $AC<D$, and so (since $A$ is not $>C$) $A<\surd D$. Thus $\surd D\mp A$ is positive, as is $B$, which lies between $\surd D$ and $\surd D\mp A$.

IV. So $\surd D+B\mp A$ is certainly positive. Since $\surd D-B\mp A=-q$ is negative, $\pm A$ lies between $\surd D+B$ and $\surd D-B$. \textit{Q. E. D.}

\textit{Example.} Let the given form be $(67,97,140)$, whose determinant $=29$. Here we find the sequence of forms $(67,97,140)$, $(140,-97,67)$, $(67,-37,20)$, $(20,-3,-1)$, $(-1,5,4)$. The last is the one we want.

We will call forms $(A,B,C)$ with positive nonsquare determinant $D$, in which $A$, taken positively, lies between $\surd D+B$ and $\surd D-B$, while $B$ is positive and $<\surd D$, \textit{reduced forms}. Reduced forms with positive nonsquare determinant thus differ somewhat from reduced forms with negative determinant. But because of the close analogy between them, we did not want to introduce different names.

\Needspace{8\baselineskip}
\Article{184}
If we could recognize the equivalence of two \textit{reduced} forms with positive determinant as easily as for forms with negative determinant (Article 172), we could decide without difficulty whether two \textit{arbitrary} forms with the same positive determinant are equivalent. But the situation here is quite different: many reduced forms can be equivalent to one another. Before taking up this problem, we must look more deeply into the nature of reduced forms (with positive nonsquare determinant, which is always understood here).

1) If $(a,b,c)$ is a reduced form, $a$ and $c$ have opposite signs. For putting the determinant of the form $=D$, we have $ac=bb-D$, which is negative because $b<\surd D$.

2) The number $c$, like $a$, taken positively, lies between $\surd D+b$ and $\surd D-b$. For $-c=\frac{D-bb}{a}$, so, disregarding the sign, $c$ lies between $\frac{D-bb}{\surd D+b}$ and $\frac{D-bb}{\surd D-b}$, \textit{that is}, between $\surd D-b$ and $\surd D+b$.

3) So $(c,b,a)$ is also a reduced form.

\SourceLeaf{170}
4) Both $a$ and $c$ are $<2\surd D$. Each is $<\surd D+b$, so also $<2\surd D$.

5) The number $b$ lies between $\surd D$ and $\surd D\mp a$ (taking the upper sign when $a$ is positive and the lower when it is negative). Since $\pm a$ lies between $\surd D+b$ and $\surd D-b$, $\pm a-(\surd D-b)$, or $b-(\surd D\mp a)$, is positive. But $b-\surd D$ is negative, so $b$ lies between $\surd D$ and $\surd D\mp a$. --- Exactly the same argument shows that $b$ lies between $\surd D$ and $\surd D\mp c$ (according as $c$ is positive or negative).

6) \textit{Every reduced form $(a,b,c)$ has exactly one reduced neighbor on each side.}

Put $a^{\prime}=c$, $b^{\prime}\equiv-b\ (\mathrm{mod.}\ a^{\prime})$, lying between $\surd D$ and $\surd D\mp a^{\prime}$\HistoricalNote{*)}{Where there are alternative signs, the upper sign always applies when $a^{\prime}$ is positive and the lower when $a^{\prime}$ is negative.}, and $c^{\prime}=\frac{b^{\prime}b^{\prime}-D}{a^{\prime}}$. Then the form $(a^{\prime},b^{\prime},c^{\prime})$ is a right neighbor of the form $(a,b,c)$. It is also clear that any reduced right neighbor of the form $(a,b,c)$ must be this $(a^{\prime},b^{\prime},c^{\prime})$. That it really is reduced is proved as follows.

A) On putting
\[
\surd D+b\mp a^{\prime}=p,\quad\pm a^{\prime}-(\surd D-b)=q,\quad\surd D-b=r
\]
these $p,q,r$ are positive, by (2) above and the definition of a reduced form. Further, put
\[
b^{\prime}-(\surd D\mp a)=q^{\prime},\quad\surd D-b^{\prime}=r^{\prime}
\]
Then $q^{\prime},r^{\prime}$ are positive, since $b^{\prime}$ lies between $\surd D$ and $\surd D\mp a^{\prime}$. Finally, let $b+b^{\prime}=\pm ma$; then $m$ is an integer. Clearly $p+q^{\prime}=b+b^{\prime}$, so $b+b^{\prime}$, or $\pm ma^{\prime}$, is positive, and therefore so is $m$. Thus $m-1$ is certainly nonnegative. Further, we get
\[
r+q^{\prime}\pm ma^{\prime}=2b^{\prime}\pm a^{\prime},\quad\text{or}\quad2b^{\prime}=r+q^{\prime}\pm(m-1)a^{\prime}
\]
so $2b^{\prime}$ and $b^{\prime}$ must be positive. Since $b^{\prime}+r^{\prime}=\surd D$, we have $b^{\prime}<\surd D$.

\Needspace{9\baselineskip}
B) Further, we get
\[
r\pm ma^{\prime}=\surd D+b^{\prime},\quad\text{or}\quad r\pm(m-1)a^{\prime}=\surd D+b^{\prime}\mp a^{\prime}
\]
so $\surd D+b^{\prime}\mp a^{\prime}$ is positive. From this, and since $\pm a^{\prime}-(\surd D-b^{\prime})=q^{\prime}$,
\SourceLeaf{171}
and so is positive, $\pm a^{\prime}$ lies between $\surd D+b^{\prime}$ and $\surd D-b^{\prime}$. --- Thus $(a^{\prime},b^{\prime},c^{\prime})$ is a reduced form.

The same argument proves that if we put ${}^{\prime}c=a$, ${}^{\prime}b\equiv-b\ (\mathrm{mod.}\ {}^{\prime}c)$, lying between $\surd D$ and $\surd D\pm{}^{\prime}c$, and ${}^{\prime}a=\frac{{}^{\prime}b{}^{\prime}b-D}{{}^{\prime}c}$, the form $({}^{\prime}a,{}^{\prime}b,{}^{\prime}c)$ is reduced. Clearly this form is a left neighbor of the form $(a,b,c)$, and no reduced form other than $({}^{\prime}a,{}^{\prime}b,{}^{\prime}c)$ can have this property.

\textit{Example.} The reduced form $(5,11,-14)$, whose determinant $=191$, has the reduced right neighbor $(-14,3,13)$ and the left neighbor $(-22,9,5)$.

7) If the reduced form $(a,b,c)$ has the reduced right neighbor $(a^{\prime},b^{\prime},c^{\prime})$, the reduced form $(c,b,a)$ has the left neighbor $(c^{\prime},b^{\prime},a^{\prime})$. If the reduced form $(a,b,c)$ has the left neighbor $({}^{\prime}a,{}^{\prime}b,{}^{\prime}c)$, the reduced form $(c,b,a)$ has the reduced right neighbor $({}^{\prime}c,{}^{\prime}b,{}^{\prime}a)$. The forms $(-{}^{\prime}a,{}^{\prime}b,-{}^{\prime}c)$, $(-a,b,-c)$, $(-a^{\prime},b^{\prime},-c^{\prime})$ are also reduced, with the second a right neighbor of the first, and the third of the second; or the first a left neighbor of the second, and the second of the third. The same holds for the three forms $(-c^{\prime},b^{\prime},-a^{\prime})$, $(-c,b,-a)$, $(-{}^{\prime}c,{}^{\prime}b,-{}^{\prime}a)$. These facts are so clear that no further discussion is needed.

\clearpage
%% ---- begin sections/fifth_section_185_187.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{185}
The number of all reduced forms with a given determinant $D$ is always finite, and the forms themselves can be found in two ways. Let us denote all reduced forms with determinant $D$ in general by $(a,b,c)$, so that we have to determine all the values of $a,b,c$.

\textit{First method.} For $a$, take all numbers (both positive and negative) less than $2\surd D$ for which $D$ is a quadratic residue. For each $a$, set $b$ equal to all positive values of the expression $\surd D\ (\mathrm{mod.}\ a)$ lying between $\surd D$ and $\surd D\mp a$; and $c$ is to be set, for each pair of determined values of $a,b$, $=\frac{bb-D}{a}$. Any forms obtained this way in which $\pm a$ lies outside the interval between $\surd D+b$ and $\surd D-b$ must be discarded.

\textit{Second method.} For $b$, take all positive numbers less than $\surd D$. For each $b$, factor $bb-D$ in every possible way into two factors which, disregarding their signs, lie between $\surd D+b$ and $\surd D-b$, and set one $=a$ and the other $=c$. Each factorization clearly gives two forms, since each factor must be set both $=a$ and $=c$.
\par
\SourceLeaf{172}
\textit{Example.} Let $D=79$; then there are twenty-two values of $a$: ${\mp1}$, $2$, $3$, $5$, $6$, $7$, $9$, $10$, $13$, $14$, $15$. These give nineteen forms:
\[
\begin{gathered}
(1,8,-15),\quad (2,7,-15),\quad {(3,8,-5)},\quad (3,7,-10),\\
(5,8,-3),\quad (5,7,-6),\quad (6,7,-5),\quad (6,5,-9),\\
(7,4,-9),\quad (7,3,-10),\quad (9,5,-6),\quad (9,4,-7),\\
(10,7,-3),\quad (10,3,-7),\quad (13,1,-6),\quad (14,3,-5),\\
(15,8,-1),\quad (15,7,-2),\quad (15,2,-5)
\end{gathered}
\]
and just as many others obtained from them by changing the signs of the outer terms, namely $(-1,8,15)$, $(-2,7,15)$, etc., making thirty-eight in all. But six of these, $(\pm13,1,\mp6)$, $(\pm14,3,\mp5)$, $(\pm15,2,\mp5)$, must be discarded; the remaining thirty-two include all the reduced forms. The second method gives the same forms in the following order\HistoricalNote{*)}{For $b=1$, ${-78}$ cannot be factored into two factors which, disregarding their signs, lie between $\surd79+1$ and $\surd79-1$. So this value must be skipped, and for the same reason so must the values $2$ and $6$.}:
\[
\begin{gathered}
(\pm7,3,\mp10),\quad (\pm10,3,\mp7),\quad {\pm7,4,\mp9)},\quad (\pm9,4,\mp7),\\
(\pm6,5,\mp9),\quad (\pm9,5,\mp6),\quad (\pm2,7,\mp15),\quad (\pm3,7,\mp10),\\
(\pm5,7,\mp6),\quad (\pm6,7,\mp5),\quad (\pm10,7,\mp3),\quad (\pm15,7,\mp2),\\
(\pm1,8,\mp15),\quad (\pm3,8,\mp5),\quad (\pm5,8,\mp3),\quad (\pm15,8,\mp1).
\end{gathered}
\]

\Needspace{8\baselineskip}
\Article{186}
Let $F$ be a reduced form with determinant $D$, and let $F^{\prime}$ be its reduced right neighbor; let $F^{\prime\prime}$ in turn be the reduced right neighbor of this form, $F^{\prime\prime\prime}$ the reduced right neighbor of $F^{\prime\prime}$, and so on. All the forms $F^{\prime},F^{\prime\prime},F^{\prime\prime\prime}$ etc. are then completely determined, and are properly equivalent both to one another and to $F$. But since the number of all reduced forms with a given determinant is finite, the forms in the infinite sequence $F,F^{\prime},F^{\prime\prime}$ etc. cannot all be different. Suppose $F^m$ and $F^{m+n}$ are identical. Then $F^{m-1}$, $F^{m+n-1}$ are reduced left neighbors of the same reduced form, and so are identical; in the same way $F^{m-2}$ and $F^{m+n-2}$ etc., and finally $F$ and $F^n$, are identical. So if the sequence $F,F^{\prime},F^{\prime\prime}$ etc. is continued far enough, the first form $F$ must eventually recur. If we suppose that $F^n$ is the first form identical to $F$, or that all $F^{\prime},F^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$ are different from $F$, we easily see that all the forms $F,F^{\prime},F^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$ are different. We will call this collection of \SourceLeaf{173}forms the \textit{period of the form} $F$. If the sequence is continued beyond the last form of the period, the same forms $F,F^{\prime},F^{\prime\prime}$ etc. appear again, and the whole infinite sequence $F,F^{\prime},F^{\prime\prime}$ etc. consists of this period of $F$ repeated infinitely often.

The sequence $F,F^{\prime},F^{\prime\prime}$ etc. can also be continued backwards by placing before $F$ the reduced form ${}^{\prime}F$, its left neighbor; before this, the reduced form ${}^{\prime\prime}F$, its left neighbor, and so on. This gives a sequence of forms infinite \textit{in both directions}:
\[
\mathinner{\ldotp\ldotp\ldotp\ldotp} {}^{\prime\prime\prime}F,\ {}^{\prime\prime}F,\ {}^{\prime}F,\ F,\ F^{\prime},\ F^{\prime\prime},\ F^{\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp}
\]
We easily see that ${}^{\prime}F$ is identical to $F^{n-1}$, ${}^{\prime\prime}F$ to $F^{n-2}$, etc., so the sequence on the left also consists of the period of $F$ repeated infinitely often.

If we assign to the forms $F,F^{\prime},F^{\prime\prime}$ etc., ${}^{\prime}F$, ${}^{\prime\prime}F$ etc. the indices $0$, $1$, $2$ etc., $-1$, $-2$ etc., and in general to $F^m$ the index $m$ and to ${}^mF$ the index $-m$, then clearly \textit{any two forms of the sequence are identical or different according as their indices are congruent or incongruent modulo $n$.}

\textit{Example.} The period of the form $(3,8,-5)$, with determinant $=79$, is found to be ${3,8,-5)}$, $(-5,7,6)$, $(6,5,-9)$, $(-9,4,7)$, $(7,3,-10)$, $(-10,7,3)$. After the last, $(3,8,-5)$ appears again. So here $n=6$.

\Needspace{8\baselineskip}
\Article{187}
Here are some general observations about these periods.

1) If the forms $F,F^{\prime},F^{\prime\prime}$ etc.; ${}^{\prime}F,{}^{\prime\prime}F,{}^{\prime\prime\prime}F$ etc. are written as
\[
\begin{gathered}
{a,b,-a^{\prime})},\quad (-a^{\prime},b^{\prime},a^{\prime\prime}),\quad (a^{\prime\prime},b^{\prime\prime},-a^{\prime\prime\prime})\text{ etc.};\\
(-{}^{\prime}a,{}^{\prime}b,a),\quad ({}^{\prime\prime}a,{}^{\prime\prime}b,-{}^{\prime}a),\quad (-{}^{\prime\prime\prime}a,{}^{\prime\prime\prime}b,{}^{\prime\prime}a)
\end{gathered}
\]
then all $a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ etc., ${}^{\prime}a,{}^{\prime\prime}a,{}^{\prime\prime\prime}a$ etc. have \textit{the same sign} (Article~184,~1), while all $b,b^{\prime},b^{\prime\prime}$ etc., ${}^{\prime}b,{}^{\prime\prime}b$ etc. are positive.

2) This shows that the number $n$ (the number of forms making up the period of $F$) is always \textit{even}. For the first term of any form $F^m$ in this period clearly has the same sign as the first term $a$ of $F$ if $m$ is even, and the opposite sign if $m$ is odd. Since $F^n$ and $F$ are identical, $n$ must be even.
\SourceLeaf{174}

\Needspace{14\baselineskip}
3) By Article~184,~6, the algorithm for finding the numbers $b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}$ etc., $a^{\prime\prime},a^{\prime\prime\prime}$ etc. is as follows:
\[
\begin{array}{lll}
b^{\prime}\equiv-b\ (\mathrm{mod.}\ a^{\prime})&\text{between }\surd D\text{ and }\surd D\mp a^{\prime};&a^{\prime\prime}=\dfrac{D-b^{\prime}b^{\prime}}{a^{\prime}}\\[6pt]
b^{\prime\prime}\equiv-b^{\prime}\ (\mathrm{mod.}\ a^{\prime\prime})&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\quad\surd D\mp a^{\prime\prime};&a^{\prime\prime\prime}=\dfrac{D-b^{\prime\prime}b^{\prime\prime}}{a^{\prime\prime}}\\[6pt]
b^{\prime\prime\prime}\equiv-b^{\prime\prime}\ (\mathrm{mod.}\ a^{\prime\prime\prime})&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\quad\surd D\mp a^{\prime\prime\prime};&a^{\prime\prime\prime\prime}=\dfrac{D-b^{\prime\prime\prime}b^{\prime\prime\prime}}{a^{\prime\prime\prime}}
\end{array}
\]
\centerline{etc.}
In the second column we take the upper or lower signs according as $a,a^{\prime},a^{\prime\prime}$ etc. are positive or negative. Instead of the formulas in the third column, we may also use the following, which are more convenient when $D$ is large:
\[
\begin{aligned}
a^{\prime\prime}&=\frac{b+b^{\prime}}{a^{\prime}}(b-b^{\prime})+a\\
a^{\prime\prime\prime}&=\frac{b^{\prime}+b^{\prime\prime}}{a^{\prime\prime}}(b^{\prime}-b^{\prime\prime})+a^{\prime}\\
a^{\prime\prime\prime\prime}&=\frac{b^{\prime\prime}+b^{\prime\prime\prime}}{a^{\prime\prime\prime}}({b^{\prime\prime}}-b^{\prime\prime\prime})+a^{\prime\prime}
\end{aligned}
\]
\centerline{etc.}

4) Any form $F^m$ contained in the period of $F$ has essentially the same period as $F$. Its period is $F^m$, $F^{m+1}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$, $F,F^{\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{m-1}$, containing the same forms in the same order as the period of $F$, and differing from it only in where it begins and ends.

5) So all reduced forms with the same determinant $D$ can be \textit{distributed} into periods. Take any one of these forms, $F$, and find its period $F,F^{\prime},F^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$, which we will denote by $P$. If this does not yet include all reduced forms with determinant $D$, let $G$ be one not contained in it, and $Q$ its period. Then $P$ and $Q$ clearly cannot have a form in common; otherwise $G$ would also have to be contained in $P$, and the periods would coincide entirely. If $P$ and $Q$ do not yet exhaust all reduced forms, one of the missing forms, $H$, supplies a third period $R$, having no form in common with either $P$ or $Q$. We can continue this way until all the reduced forms are exhausted. For \textit{example}, all reduced forms with determinant $79$ are distributed into six periods:
\SourceLeaf{175}
\[
\begin{array}{rl}
\mathrm{I.}&(1,8,-15),\quad (-15,7,2),\quad (2,7,-15),\quad (-15,8,1).\\
\mathrm{II.}&(-1,8,15),\quad (15,7,-2),\quad (-2,7,15),\quad (15,8,-1).\\
\mathrm{III.}&(3,8,-5),\quad (-5,7,6),\quad (6,5,-9),\\
&(-9,4,7),\quad (7,3,-10),\quad (-10,7,3).\\
\mathrm{IV.}&(-3,8,5),\quad (5,7,-6),\quad (-6,5,9),\\
&(9,4,-7),\quad (-7,3,10),\quad (10,7,-3).\\
\mathrm{V.}&(5,8,-3),\quad (-3,7,10),\quad (10,3,-7),\\
&(-7,4,9),\quad (9,5,-6),\quad (-6,7,5).\\
\mathrm{VI.}&(-5,8,3),\quad (3,7,-10),\quad (-10,3,7),\\
&(7,4,-9),\quad (-9,5,6),\quad (6,7,-5).
\end{array}
\]

6) Let us call forms made up of the same terms in reverse order, such as $(a,b,-a^{\prime})$, $(-a^{\prime},b,a)$, \textit{associated forms}. By Article~184,~7 we easily see that if the period of the reduced form $F$ is $F,F^{\prime},F^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$, if $F$ has the associated form $f$, and if the forms $F^{n-1},F^{n-2}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{\prime\prime},F^{\prime}$ have the respective associated forms $f^{\prime},f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} f^{n-2},f^{n-1}$, then the period of $f$ is $f,f^{\prime},f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} f^{n-2},f^{n-1}$. So it consists of just as many forms as the period of $F$. We will call the periods of associated forms \textit{associated periods}. In our example, periods III and VI are associated, as are IV and V.

7) But the form $f$ may itself occur in the period of its associated form $F$, as in periods I and II of our example. Then the period of $F$ agrees with that of $f$, or \textit{the period of $F$ is associated with itself}. Whenever this happens, two ambiguous forms occur in this period. Suppose the period of $F$ consists of $2n$ forms, or that $F$ and $F^{2n}$ are identical; and let $2m+1$ be the index of $f$ in the period of $F$\HistoricalNote{*)}{This index must be odd, since the first terms of the forms ${F},f$ clearly have opposite signs (\textit{see above}, $2$).}, so that $F^{2m+1}$ and $F$ are associated. Then $F^{\prime}$ and $F^{2m}$ are also associated, as are $F^{\prime\prime}$ and $F^{2m-1}$ etc., and so also $F^m$ and $F^{m+1}$. Let $F^m=(a^m,b^m,-a^{m+1})$, $F^{m+1}=(-a^{m+1},b^{m+1},a^{m+2})$. Then $b^m+b^{m+1}\equiv0\ (\mathrm{mod.}\ a^{m+1})$; but by the definition of associated forms, $b^m=b^{m+1}$, and so $2b^{m+1}\equiv0\ (\mathrm{mod}\ a^{m+1})$, or the form $F^{m+1}$ is ambiguous. --- In the same way $F^{2m+1}$ and $F^{2n}$ are associated; so are $F^{2m+2}$ and $F^{2n-1}$, $F^{2m+3}$ and $F^{2n-2}$ etc., and finally $F^{m+n}$ and $F^{m+n+1}$. The latter is ambiguous, as a similar argument easily proves. But $m+1$ and $m+n+1$ are incongruent modulo $2n$, so the forms $F^{m+1}$ and $F^{m+n+1}$ are not identical (Article~186, where $n$ denotes what $2n$ denotes here). Thus in I the ambiguous forms are $(1,8,-15)$, $(2,7,-15)$, and in II they are $(-1,8,15)$, $(-2,7,15)$.
\SourceLeaf{176}

8) Conversely, \textit{every period containing an ambiguous form is associated with itself.} For if $F^m$ is a reduced ambiguous form, we easily see that its associated form (which is also reduced) is also its left neighbor, \textit{that is}, $F^{m-1}$ and $F^m$ are associated. But then the whole period is associated with itself. --- This shows that \textit{a period cannot contain exactly one ambiguous form.}

9) But \textit{it cannot contain more than two either.} Suppose the period of $F$, consisting of $2n$ forms, contains three ambiguous forms $F^\lambda,F^\mu,F^\nu$, with respective indices $\lambda,\mu,\nu$, so that $\lambda,\mu,\nu$ are distinct numbers lying between $0$ and $2n-1$ inclusive. Then the forms $F^{\lambda-1}$ and $F^\lambda$ are associated; so are $F^{\lambda-2}$ and $F^{\lambda+1}$ etc., and finally $F$ and $F^{2\lambda-1}$. For the same reason $F$ and $F^{2\mu-1}$ are associated, as are $F$ and $F^{2\nu-1}$. So $F^{2\lambda-1}$, $F^{2\mu-1}$, $F^{2\nu-1}$ are identical, and the indices $2\lambda-1$, $2\mu-1$, $2\nu-1$ are congruent modulo $2n$, and consequently $\lambda\equiv\mu\equiv\nu\ (\mathrm{mod.}\ n)$. \textit{This is absurd}, since between $0$ and $2n-1$ there clearly cannot lie three distinct numbers congruent modulo $n$.

\clearpage
%% ---- begin sections/fifth_section_188_190.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{188}
Since all forms in the same period are properly equivalent, the question arises whether forms in different periods can also be properly equivalent. But before showing that \textit{this is impossible}, we must discuss some points about transformations of reduced forms.

Since we will often be dealing with transformations of forms in what follows, from now on we will always use the following abbreviated notation to keep the writing as short as possible. If a form $LXX+2MXY+NYY$ is transformed by the substitution $X=\alpha x+\beta y$, $Y=\gamma x+\delta y$ into the form $lxx+2mxy+nyy$, we will simply say that $(L,M,N)$ is transformed into $(l,m,n)$ by the substitution $\alpha,\beta,\gamma,\delta$. This way we will not need separate symbols for the indeterminates of each form under consideration. --- But clearly the \textit{first} indeterminate must be carefully distinguished from the \textit{second} in every form.

{\rightskip=0pt plus 4em\relax
Let the reduced form $(a,b,-a^{\prime})\mathinner{\ldotp\ldotp\ldotp} f$ with determinant $D$ be given. As in Article~186, form the sequence of reduced forms infinite in both directions, $\mathinner{\ldotp\ldotp\ldotp\ldotp} {}^{\prime\prime}f,{}^{\prime}f,f,f^{\prime},f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp}$, and let
\SourceLeaf{177}
\[
\begin{aligned}
f^{\prime}&=(-a^{\prime},b^{\prime},a^{\prime\prime}),& f^{\prime\prime}&=(a^{\prime\prime},b^{\prime\prime},-a^{\prime\prime\prime})\quad\text{etc.}\\
{}^{\prime}f&=(-{}^{\prime}a,{}^{\prime}b,a),& {}^{\prime\prime}f&=({}^{\prime\prime}a,{}^{\prime\prime}b,-{}^{\prime}a)\quad\text{etc.}
\end{aligned}
\]
Set
\[
\begin{array}{llll}
\dfrac{b+b^{\prime}}{-a^{\prime}}=h^{\prime},&\dfrac{b^{\prime}+b^{\prime\prime}}{a^{\prime\prime}}=h^{\prime\prime},&\dfrac{b^{\prime\prime}+b^{\prime\prime\prime}}{-a^{\prime\prime\prime}}=h^{\prime\prime\prime}&\text{etc.}\\[6pt]
\dfrac{{}^{\prime}b+b}{a}=h,&\dfrac{{}^{\prime\prime}b+{}^{\prime}b}{-{}^{\prime}a}={}^{\prime}h,&\dfrac{{}^{\prime\prime\prime}b+{}^{\prime\prime}b}{{}^{\prime\prime}a}={}^{\prime\prime}h&\text{etc.}
\end{array}
\]
Then clearly, if (as in Article~177) the numbers $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ etc., $\beta^{\prime},\beta^{\prime\prime},\beta^{\prime\prime\prime}$ etc., and so on are formed by the following algorithm
{\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{llll}
\alpha^{\prime}=0&\beta^{\prime}=-1&\gamma^{\prime}=1&\delta^{\prime}=h^{\prime}\\
\alpha^{\prime\prime}=\beta^{\prime}&\beta^{\prime\prime}=h^{\prime\prime}\beta^{\prime}&\gamma^{\prime\prime}=\delta&\delta^{\prime\prime}=h^{\prime\prime}\delta^{\prime}-1\\
\alpha^{\prime\prime\prime}=\beta^{\prime\prime}&\beta^{\prime\prime\prime}=h^{\prime\prime\prime}\beta^{\prime\prime}-\beta^{\prime}&\gamma^{\prime\prime\prime}=\delta^{\prime\prime}&\delta^{\prime\prime\prime}=h^{\prime\prime\prime}\delta^{\prime\prime}-\delta^{\prime}\\
\alpha^{\prime\prime\prime\prime}=\beta^{\prime\prime\prime}&\beta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\beta^{\prime\prime\prime}-\beta^{\prime\prime}&\gamma^{\prime\prime\prime\prime}=\delta^{\prime\prime\prime}&\delta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\delta^{\prime\prime\prime}-\delta^{\prime\prime}
\\
\multicolumn{4}{c}{\text{etc.}}
\end{array}
\]
}
$f$ will be transformed
\[
\begin{array}{@{}rlll@{}}
\text{into}&f^{\prime}&\text{by the substitution}&\alpha^{\prime},\ \beta^{\prime},\ \gamma^{\prime},\ \delta^{\prime}\\
&f^{\prime\prime}&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}&\alpha^{\prime\prime},\ \beta^{\prime\prime},\ \gamma^{\prime\prime},\ \delta^{\prime\prime}\\
&f^{\prime\prime\prime}&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}&\alpha^{\prime\prime\prime},\ \beta^{\prime\prime\prime},\ \gamma^{\prime\prime\prime},\ \delta^{\prime\prime\prime}
\end{array}
\]
\centerline{etc.}
and all these transformations will be proper.\par}

\Needspace{24\baselineskip}
Since ${}^{\prime}f$ goes into $f$ by the proper substitution $0,-1,1,h$ (Article~158), $f$ goes into ${}^{\prime}f$ by the proper substitution $h,1,-1,0$. For a similar reason ${}^{\prime}f$ goes into ${}^{\prime\prime}f$ by the proper substitution ${}^{\prime}h,1,-1,0$; ${}^{\prime\prime}f$ into ${}^{\prime\prime\prime}f$ by the proper substitution ${}^{\prime\prime}h,1,-1,0$, and so on. From Article~159, in the same way as in Article~177, we conclude that if the numbers ${}^{\prime}\alpha,{}^{\prime\prime}\alpha,{}^{\prime\prime\prime}\alpha$ etc., ${}^{\prime}\beta,{}^{\prime\prime}\beta,{}^{\prime\prime\prime}\beta$ etc., and so on are formed by the following algorithm
{\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{llll}
{}^{\prime}\alpha=h&{}^{\prime}\beta=1&{}^{\prime}\gamma=-1&{}^{\prime}\delta=0\\
{}^{\prime\prime}\alpha={}^{\prime}h\,{}^{\prime}\alpha-1&{}^{\prime\prime}\beta={}^{\prime}\alpha&{}^{\prime\prime}\gamma={}^{\prime}h\,{}^{\prime}\gamma&{}^{\prime\prime}\delta={}^{\prime}\gamma\\
{}^{\prime\prime\prime}\alpha={}^{\prime\prime}h\,{}^{\prime\prime}\alpha-{}^{\prime}\alpha&{}^{\prime\prime\prime}\beta={}^{\prime\prime}\alpha&{}^{\prime\prime\prime}\gamma={}^{\prime\prime}h\,{}^{\prime\prime}\gamma-{}^{\prime}\gamma&{}^{\prime\prime\prime}\delta={}^{\prime\prime}\gamma\\
{}^{\prime\prime\prime\prime}\alpha={}^{\prime\prime\prime}h\,{}^{\prime\prime\prime}\alpha-{}^{\prime\prime}\alpha&{}^{\prime\prime\prime\prime}\beta={}^{\prime\prime\prime}\alpha&{}^{\prime\prime\prime\prime}\gamma={}^{\prime\prime\prime}h\,{}^{\prime\prime\prime}\gamma-{}^{\prime\prime}\gamma&{}^{\prime\prime\prime\prime}\delta={}^{\prime\prime\prime}\gamma
\\
\multicolumn{4}{c}{\text{etc.}}
\end{array}
\]
}
$f$ will be transformed
\SourceLeaf{178}
\[
\begin{array}{@{}rlll@{}}
\text{into}&{}^{\prime}f&\text{by the substitution}&{}^{\prime}\alpha,\ {}^{\prime}\beta,\ {}^{\prime}\gamma,\ {}^{\prime}\delta\\
&{}^{\prime\prime}f&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}&{}^{\prime\prime}\alpha,\ {}^{\prime\prime}\beta,\ {}^{\prime\prime}\gamma,\ {}^{\prime\prime}\delta\\
&{}^{\prime\prime\prime}f&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}&{}^{\prime\prime\prime}\alpha,\ {}^{\prime\prime\prime}\beta,\ {}^{\prime\prime\prime}\gamma,\ {}^{\prime\prime\prime}\delta
\end{array}
\]
\centerline{etc.}
and all these transformations will be proper.

If we set $\alpha=1$, $\beta=0$, $\gamma=0$, $\delta=1$, these numbers will have the same relation to the form $f$ as $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$ have to $f^{\prime}$, $\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ to $f^{\prime\prime}$ etc., ${}^{\prime}\alpha,{}^{\prime}\beta,{}^{\prime}\gamma,{}^{\prime}\delta$ to ${}^{\prime}f$ etc. Namely, the substitution $\alpha,\beta,\gamma,\delta$ takes the form $f$ into $f$. The infinite sequences $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ etc., ${}^{\prime}\alpha,{}^{\prime\prime}\alpha,{}^{\prime\prime\prime}\alpha$ etc. join together by inserting the term $\alpha$ so that they can be regarded as one continuous sequence, infinite in both directions and following the same law throughout: $\mathinner{\ldotp\ldotp\ldotp} {}^{\prime\prime\prime}\alpha,{}^{\prime\prime}\alpha,{}^{\prime}\alpha,\alpha,\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp}$. The law of this sequence is
\[
\begin{gathered}
{}^{\prime\prime\prime}\alpha+{}^{\prime}\alpha={}^{\prime\prime}h\,{}^{\prime\prime}\alpha,\quad {}^{\prime\prime}\alpha+\alpha={}^{\prime}h\,{}^{\prime}\alpha,\quad {}^{\prime}\alpha+\alpha^{\prime}=h\alpha,\\
\alpha+\alpha^{\prime\prime}=h^{\prime}\alpha^{\prime},\quad \alpha^{\prime}+\alpha^{\prime\prime\prime}=h^{\prime\prime}\alpha^{\prime\prime}\text{ etc.}
\end{gathered}
\]
or, in general (if we take a negative index written on the right to mean the same as a positive one on the left),
\[
\alpha^{m-1}+\alpha^{m+1}=h^m{\alpha^m}
\]
Similarly the sequence $\mathinner{\ldotp\ldotp\ldotp} {}^{\prime\prime}\beta,{}^{\prime}\beta,\beta,\beta^{\prime},\beta^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}$ is continuous, with the law
\[
\beta^{m-1}+\beta^{m+1}=h^{m+1}\beta^m
\]
and is essentially identical to the preceding sequence, with all its terms moved one place: ${}^{\prime\prime}\beta={}^{\prime}\alpha$, ${}^{\prime}\beta=\alpha$, $\beta=\alpha^{\prime}$ etc. The law of the continuous sequence $\mathinner{\ldotp\ldotp\ldotp\ldotp} {}^{\prime\prime}\gamma,\allowbreak {}^{\prime}\gamma,\allowbreak \gamma,\allowbreak \gamma^{\prime},\allowbreak \gamma^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ is
\[
\gamma^{m-1}+\gamma^{m+1}=h^m{\gamma^m}
\]
and the law of $\mathinner{\ldotp\ldotp\ldotp} {}^{\prime\prime}\delta,{}^{\prime}\delta,\delta,\delta^{\prime},\delta^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}$ is
\[
\delta^{m-1}+\delta^{m+1}=h^{m+1}\delta^m
\]
and in addition, in general, $\delta^m=\gamma^{m+1}$.

\textit{Example.} Let the given form $f$ be $(3,8,-5)$. It will be transformed
\SourceLeaf{179}
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{@{}lll@{}}
\multicolumn{2}{l}{\text{into the form}}&\text{by the substitution}\\
{}^{\prime\prime\prime\prime\prime\prime\prime}f&(-10,7,3)&-805,\ -152,\ +143,\ +27\\
{}^{\prime\prime\prime\prime\prime\prime}f&(3,8,-5)&-152,\ +45,\ +27,\ -8\\
{}^{\prime\prime\prime\prime\prime}f&(-5,7,6)&+45,\ +17,\ -8,\ -3\\
{}^{\prime\prime\prime\prime}f&(6,5,-9)&+17,\ -11,\ -3,\ +2\\
{}^{\prime\prime\prime}f&(-9,4,7)&-11,\ -6,\ +2,\ +1\\
{}^{\prime\prime}f&(7,3,-10)&-6,\ +5,\ +1,\ -1\\
{}^{\prime}f&(-10,7,3)&+5,\ +1,\ -1,\ 0\\
f&(3,8,-5)&+1,\ 0,\ 0,\ +1\\
f^{\prime}&(-5,7,6)&0,\ -1,\ +1,\ -3\\
f^{\prime\prime}&(6,5,-9)&-1,\ -2,\ -3,\ -7\\
f^{\prime\prime\prime}&(-9,4,7)&-2,\ +3,\ -7,\ +10\\
f^{\prime\prime\prime\prime}&(7,3,-10)&+3,\ +5,\ +10,\ +17\\
f^{\prime\prime\prime\prime\prime}&(-10,7,3)&+5,\ -8,\ +17,\ -27\\
f^{\prime\prime\prime\prime\prime\prime}&(3,8,-5)&-8,\ -45,\ -27,\ -152\\
f^{\prime\prime\prime\prime\prime\prime\prime}&(-5,7,6)&-45,\ +143,\ -152,\ +483
\end{array}
\]
\centerline{etc.}

\Needspace{8\baselineskip}
\Article{189}

The following points about this algorithm should be noted.

1) All $a,a^{\prime},a^{\prime\prime}$ etc., ${}^{\prime}a,{}^{\prime\prime}a$ etc. have the same sign; all $b,b^{\prime},b^{\prime\prime}$ etc., ${}^{\prime}b,{}^{\prime\prime}b$ etc. are positive. In the sequence $\mathinner{\ldotp\ldotp\ldotp} {}^{\prime\prime}h,{}^{\prime}h,h,h^{\prime},h^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp}$ the signs alternate: if all $a,a^{\prime}$ etc. are positive, $h^m$ or ${}^m h$ is positive when $m$ is even and negative when $m$ is odd; but if $a,a^{\prime}$ etc. are negative, $h^m$ or ${}^m h$ is negative for even $m$ and positive for odd.

2) If $a$ is positive, and so $h^{\prime}$ negative, $h^{\prime\prime}$ positive, etc., then $\alpha^{\prime\prime}=-1$ is negative, $\alpha^{\prime\prime\prime}=h^{\prime\prime}\alpha^{\prime\prime}$ negative and $>\alpha^{\prime\prime}$ (or $=\alpha^{\prime\prime}$ if $h^{\prime\prime}=1$); $\alpha^{\prime\prime\prime\prime}=h^{\prime\prime\prime}\alpha^{\prime\prime\prime}-\alpha^{\prime\prime}$ positive and $>\alpha^{\prime\prime\prime}$ (since $h^{\prime\prime\prime}\alpha^{\prime\prime\prime}$ is positive and $\alpha^{\prime\prime}$ negative); $\alpha^{\prime\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\alpha^{\prime\prime\prime\prime}-\alpha^{\prime\prime\prime}$ positive and $>\alpha^{\prime\prime\prime\prime}$ (since $h^{\prime\prime\prime\prime}\alpha^{\prime\prime\prime\prime}$ is positive), and so on. We easily conclude that the sequence $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ etc. grows without bound, and that two positive signs are always followed by two negative ones, so that $\alpha^m$ has the sign $+,+,-,-$ according as $m\equiv0,1,2,3\ (\mathrm{mod.}\ 4)$. If $a$ is negative, a similar argument gives $\alpha^{\prime\prime}$ negative, $\alpha^{\prime\prime\prime}$ positive and either $>$ or $=\alpha^{\prime\prime}$; $\alpha^{\prime\prime\prime\prime}$ positive and $>\alpha^{\prime\prime\prime}$; $\alpha^{\prime\prime\prime\prime\prime}$ negative and $>\alpha^{\prime\prime\prime\prime}$, and so on,
\SourceLeaf{180}
so that the sequence $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ etc. keeps growing, and the term $\alpha^m$ has the sign $+,-,-,+$ according as $m\equiv0,1,2,3\ (\mathrm{mod.}\ 4)$.

\Needspace{32\baselineskip}
3) In this way we find that all four infinite sequences $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ etc., $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ etc.; $\alpha^{\prime},\alpha,{}^{\prime}\alpha,{}^{\prime\prime}\alpha$ etc.; $\gamma,{}^{\prime}\gamma,{}^{\prime\prime}\gamma$ etc. keep growing, and so do the following sequences identical to them: $\beta,\beta^{\prime},\beta^{\prime\prime}$ etc.; ${}^{\prime}\delta,\delta,\delta^{\prime},\delta^{\prime\prime}$ etc.; $\beta,{}^{\prime}\beta,{}^{\prime\prime}\beta$ etc.; ${}^{\prime}\delta,{}^{\prime\prime}\delta$ etc. According as $m\equiv0,1,2,3\ (\mathrm{mod.}\ 4)$, the signs are
\[
\begin{array}{ll}
\text{of }\alpha^m,\quad +\ \pm\ -\ \mp;&\text{of }\beta^m,\quad \pm\ -\ \mp\ +\\[6pt]
\text{of }\gamma^m,\quad \pm\ +\ \mp\ -;&\text{of }\delta^m,\quad +\ \mp\ -\ \pm\\[6pt]
\text{of }{}^m\alpha,\quad +\ \pm\ -\ \mp;&\text{of }{}^m\beta,\quad \mp\ +\ \pm\ -\\[6pt]
\text{of }{}^m\gamma,\quad \mp\ -\ \pm\ +;&\text{of }{}^m\delta,\quad +\ \mp\ -\ \pm
\end{array}
\]
with the upper signs applying when $a$ is positive and the lower when $a$ is negative. Keep the following property especially in mind: if $m$ denotes any positive index, $\alpha^m$ and $\gamma^m$ have the same sign when $a$ is positive. Opposite signs when $a$ is negative, and similarly for $\beta^m$ and $\delta^m$; conversely, ${}^m\alpha$ and ${}^m\gamma$, or ${}^m\beta$ and ${}^m\delta$, have the same sign when $a$ is negative and opposite signs when $a$ is positive.

4) In the notation of Article~27, the magnitude of $\alpha^m$ etc. can be expressed conveniently as follows. Set
\[
\begin{gathered}
\mp h^{\prime}=k^{\prime},\quad \pm h^{\prime\prime}=k^{\prime\prime},\quad \mp h^{\prime\prime\prime}=k^{\prime\prime\prime}\text{ etc.}\\
\pm h=k,\quad \mp{}^{\prime}h={}^{\prime}k,\quad \pm{}^{\prime\prime}h={}^{\prime\prime}k\text{ etc.}
\end{gathered}
\]
so that all $k^{\prime},k^{\prime\prime}$ etc., $k,{}^{\prime}k$ etc. are positive numbers:
{\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{ll}
\alpha^m=\pm[k^{\prime\prime},k^{\prime\prime\prime},k^{\prime\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} k^{m-1}];&\beta^m=\pm[k^{\prime\prime},k^{\prime\prime\prime},k^{\prime\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp} {k^m]}\\[6pt]
\gamma^m=\pm[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp} k^{m-1}];&\delta^m=\pm[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} k^m]\\[6pt]
{}^m\alpha=\pm[k,{}^{\prime}k,{}^{\prime\prime}k\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}{}^{m-1}k];&{}^m\beta=\pm[k,{}^{\prime}k,{}^{\prime\prime}k\mathinner{\ldotp\ldotp\ldotp\ldotp}{}^{m-2}k]\\[6pt]
{}^m\gamma=\pm[{}^{\prime}k,{}^{\prime\prime}k\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}{}^{m-1}k];&{}^m\delta=\pm[{}^{\prime}k,{}^{\prime\prime}k\mathinner{\ldotp\ldotp\ldotp\ldotp}{}^{m-2}k]
\end{array}
\]
}
The \textit{signs}, however, must be determined by the rules just given. With these formulas, whose proof we omit because it is easy, the calculation can always be carried out very quickly.
\SourceLeaf{181}

\Needspace{8\baselineskip}
\Article{190}

\textsc{Lemma.} \textit{Let $m,\mu,m^{\prime},n,\nu,n^{\prime}$ denote any integers, but with none of the last three $=0$. I say that if $\frac{\mu}{\nu}$ lies strictly between $\frac{m}{n}$ and $\frac{m^{\prime}}{n^{\prime}}$, and $mn^{\prime}-nm^{\prime}={\mp1}$, the denominator $\nu$ is greater than $n$ and $n^{\prime}$.}

\textit{Proof.} Clearly $\mu nn^{\prime}$ lies between $\nu mn^{\prime}$ and $\nu nm^{\prime}$, and so differs from either bound by less than the bounds differ from each other; \textit{that is}, $\nu mn^{\prime}-\nu nm^{\prime}>\mu nn^{\prime}-\nu mn^{\prime}$ and $>\mu nn^{\prime}-\nu nm^{\prime}$, or $\nu>n^{\prime}(\mu n-\nu m)$ and $>n(\mu n^{\prime}-\nu m^{\prime})$. Since $\mu n-\nu m$ is certainly not $=0$ (otherwise $\frac{\mu}{\nu}=\frac{m}{n}$, contrary to the hypothesis), nor is $\mu n^{\prime}-\nu m^{\prime}=0$ (for a similar reason), but each is at least $=1$, it follows that $\nu>n^{\prime}$ and $>n$. \mbox{\textit{Q. E. D.}}

So $\nu$ clearly cannot be $=1$; \textit{that is}, if $mn^{\prime}-nm^{\prime}=\pm1$, no integer can lie between the fractions $\frac{m}{n}$, $\frac{m^{\prime}}{n^{\prime}}$. In particular, zero cannot lie between them, \textit{that is}, these fractions cannot have opposite signs.

\clearpage
%% ---- begin sections/fifth_section_191_192.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{191}

\textsc{Theorem.} \textit{If a reduced form $(a,b,-a^{\prime})$ with determinant $D$ goes by the substitution $\alpha,\beta,\gamma,\delta$ into the reduced form $(A,B,-A^{\prime})$ with the same determinant, then,} first, \textit{$\frac{\pm\surd D-b}{a}$ lies between $\frac{\alpha}{\gamma}$ and $\frac{\beta}{\delta}$ (provided neither $\gamma$ nor $\delta=0$, that is, both bounds are finite), taking the upper sign when neither bound has the sign opposite to that of $a$ (or, more clearly, when either both have the coefficient's sign, or one has that sign and the other is $=0$), and the lower sign when neither has the same sign as $a$;} second, \textit{$\frac{\pm\surd D+b}{a^{\prime}}$ lies between $\frac{\gamma}{\alpha}$ and $\frac{\delta}{\beta}$ (provided neither $\alpha$ nor $\beta=0$), taking the upper sign when neither bound has the sign opposite to that of $a^{\prime}$ (or $a$), and the lower sign when neither has the same sign as $a^{\prime}$}\HistoricalNote{*)}{Other cases clearly cannot occur, since by the preceding article, because $\alpha\delta-\beta\gamma=\pm1$, the two bounds can neither have opposite signs nor both be $=0$.}.

\textit{Proof.} We have the equations
\[
\begin{array}{rcll}
a\alpha\alpha+2b\alpha\gamma-a^{\prime}\gamma\gamma&=&A&\qquad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\qquad[1]\\[4pt]
a\beta\beta+2b\beta\delta-a^{\prime}\delta\delta&=&-A^{\prime}&\qquad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\qquad[2]
\end{array}
\]
From these we obtain
\[
\begin{array}{rcll}
\dfrac{\alpha}{\gamma}&=&\dfrac{\pm\surd\bigl(D+\frac{aA}{\gamma\gamma}\bigr)-b}{{a}}&\qquad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\qquad[3]\\[12pt]
\dfrac{\beta}{\delta}&=&\dfrac{\pm\surd\bigl(D-\frac{aA^{\prime}}{\delta\delta}\bigr)-b}{a}&\qquad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\qquad[4]
\end{array}
\]
\SourceLeaf{182}
\begin{equation*}
\frac{\gamma}{\alpha}=\frac{\pm\surd\bigl(D-\frac{a^{\prime}A}{\alpha\alpha}\bigr)+b}{a^{\prime}}
\quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[5]}
\end{equation*}
\begin{equation*}
\frac{\delta}{\beta}=\frac{\pm\surd\bigl(D+\frac{a^{\prime}A^{\prime}}{\beta\beta}\bigr)+b}{a^{\prime}}
\quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[6]}
\end{equation*}
Equation 3, 4. 5, 6 must be discarded if $\gamma,\delta,\alpha,\beta$ respectively $=0$. --- But it remains uncertain which \textit{signs} to give the radical quantities. We decide this as follows.

In [3] and [4] the upper signs must clearly be taken when neither $\frac{\alpha}{\gamma}$ nor $\frac{\beta}{\delta}$ has the sign opposite to that of $a$, since taking the lower sign would make $\frac{a\alpha}{\gamma}$ and $\frac{a\beta}{\delta}$ negative quantities. But $A$ and $A^{\prime}$ have the same sign, so $\surd D$ falls between $\surd\bigl(D+\frac{aA}{\gamma\gamma}\bigr)$ and $\surd\bigl(D-\frac{aA^{\prime}}{\delta\delta}\bigr)$, and therefore in this case $\frac{\surd D-b}{a}$ lies between $\frac{\alpha}{\gamma}$ and $\frac{\beta}{\delta}$. So the first part of the theorem is proved for the first case.

In the same way we see that in [5] and [6] the lower signs must be taken when neither $\frac{\gamma}{\alpha}$ nor $\frac{\delta}{\beta}$ has the same sign as $a^{\prime}$ or $a$, since taking the upper sign would necessarily make $\frac{a^{\prime}\gamma}{\alpha}$, $\frac{a^{\prime}\delta}{\beta}$ positive quantities. It follows at once that in this case $\frac{-\surd D+b}{a^{\prime}}$ lies between $\frac{\gamma}{\alpha}$ and $\frac{\delta}{\beta}$. So the second part of the theorem is also proved for the second case. If it could be shown just as easily that in [3] and [4] the lower signs must be taken when neither of the quantities $\frac{\alpha}{\gamma}$, $\frac{\beta}{\delta}$ has the same sign as $a$, and in [5] and [6] the upper signs when neither $\frac{\gamma}{\alpha}$ nor $\frac{\delta}{\beta}$ has the opposite sign, it would follow in the same way that in the former case $\frac{-\surd D-b}{a}$ lies between $\frac{\alpha}{\gamma}$ and $\frac{\beta}{\delta}$, and in the latter $\frac{\surd D+b}{a^{\prime}}$ between $\frac{\gamma}{\alpha}$ and $\frac{\delta}{\beta}$. The first part of the theorem would then also be proved for the second case, and the second part for the first. But although this is not difficult, it cannot be done without some detours. We prefer the following method.

When none of the numbers $\alpha,\beta.\gamma,\delta=0$, $\frac{\alpha}{\gamma}$ and $\frac{\beta}{\delta}$ have the same signs as $\frac{\gamma}{\alpha}$, $\frac{\delta}{\beta}$. So when neither of these quantities has the same sign as $a^{\prime}$ or $a$, and therefore $\frac{-\surd D+b}{a^{\prime}}$ falls between $\frac{\gamma}{\alpha}$ and $\frac{\delta}{\beta}$, neither of the quantities $\frac{\alpha}{\gamma}$, $\frac{\beta}{\delta}$ has the same sign as $a$, and $\frac{a^{\prime}}{-\surd D+b}=\frac{-\surd D-b}{a}$ (because $aa^{\prime}=D-bb$) falls between $\frac{\alpha}{\gamma}$ and $\frac{\beta}{\delta}$. Thus, provided neither $\alpha$ nor $\beta=0$, the first part of the theorem is also proved for the second case (for the condition that neither $\gamma$ nor $\delta=0$ is already included in the theorem itself). Similarly, when none of the numbers $\alpha,\beta,\gamma,\delta=0$,
\SourceLeaf{183}
and neither $\frac{\alpha}{\gamma}$ nor $\frac{\beta}{\delta}$ has the sign opposite to that of $a$ or $a^{\prime}$, so that ${\frac{\surd D-b}{a^{\prime}}}$ lies between $\frac{\alpha}{\gamma}$ and $\frac{\beta}{\delta}$, then $\frac{\gamma}{\alpha}$ and $\frac{\delta}{\beta}$ also do not have the sign opposite to that of $a^{\prime}$, and $\frac{a}{\surd D-b}=\frac{\surd D+b}{a^{\prime}}$ falls between $\frac{\gamma}{\alpha}$ and $\frac{\delta}{\beta}$. Thus, provided neither $\gamma$ nor $\delta=0$, the second part of the theorem is also proved for the second case.

It would therefore remain only to prove that the first part of the theorem also holds in the second case if either of the numbers $\alpha,\beta$ is $=0$, and the second part in the first case if either $\gamma$ or $\delta=0$. But \textit{all these cases are impossible}. For the \textit{first} part of the theorem, suppose that neither $\gamma$ nor $\delta=0$, that $\frac{\alpha}{\gamma}$, $\frac{\beta}{\delta}$ do not have the same sign as $a$, and that 1) $\alpha=0$. Then the equation $\alpha\delta-\beta\gamma=\pm1$ gives $\beta=\pm1$, $\gamma=\pm1$. From [1] we get $A=-a^{\prime}$, so $A$ and $a^{\prime}$, and therefore also $a$ and $A^{\prime}$, have opposite signs, giving $\surd\bigl(D-\frac{aA^{\prime}}{\delta\delta}\bigr)>\surd D>b$. In [4] the lower sign must therefore be taken, since with the upper sign $\frac{\beta}{\delta}$ would clearly acquire the same sign as $a$. So $\frac{\beta}{\delta}>\frac{-\surd D-b}{a}>1$ (because $a<\surd D+b$ by the definition of a reduced form), \textit{which is absurd}, since $\beta=\pm1$ and $\delta$ is not $=0$. --- 2) Let $\beta=0$. Then the equation $\alpha\delta-\beta\gamma=\pm1$ gives $\alpha=\pm1$, $\delta=\pm1$. From [2] we get $-A^{\prime}=-a^{\prime}$, so $a^{\prime}$ and $a$ and $A$ have the same sign, giving ${\surd\bigl(D+\frac{aA}{\alpha\alpha}\bigr)}>\surd D>b$. In [3] the lower sign must therefore be taken, since with the upper sign $\frac{\alpha}{\gamma}$ would acquire the same sign as $a$. So $\frac{\alpha}{\gamma}>\frac{-\surd D-b}{a}>1$, \textit{which is absurd} for the same reason as before. --- For the \textit{second} part, suppose that neither $\alpha$ nor $\beta=0$, that $\frac{\gamma}{\alpha}$, $\frac{\delta}{\beta}$ do not have the sign opposite to that of $a^{\prime}$, and that 1) $\gamma=0$. The equation $\alpha\delta-\beta\gamma=\pm1$ gives $\alpha=\pm1$, $\delta=\pm1$. From [1] we get $A=a$, so $a^{\prime}$ and $A^{\prime}$ have the same sign, giving $\surd\bigl(D+\frac{a^{\prime}A^{\prime}}{\beta\beta}\bigr)>\surd D>b$. In [6] the upper sign must therefore be taken, since with the lower sign $\frac{\delta}{\beta}$ would acquire the sign opposite to that of $a^{\prime}$. Thus $\frac{\delta}{\beta}>\frac{\surd D+b}{a^{\prime}}>1$, \textit{which is absurd}, since $\delta=\pm1$ and $\beta$ is not $=0$. Finally, 2) if $\delta=0$, then $\alpha\delta-\beta\gamma=\pm1$ gives $\beta=\pm1$, $\gamma=\pm1$, and therefore from [2], $-A^{\prime}=a$. This gives $\surd\bigl(D-\frac{a^{\prime}A}{\alpha\alpha}\bigr)>\surd D>b$, so in [5] the upper sign must be taken. Thus $\frac{\gamma}{\alpha}>\frac{\surd D+b}{a^{\prime}}>1$, \textit{which is absurd}. --- So the theorem is proved in its full scope.

\Needspace{9\baselineskip}
Since the difference between $\frac{\alpha}{\gamma}$ and $\frac{\beta}{\delta}$ is $=\frac{1}{\gamma\delta}$, the difference between $\frac{\pm\surd D-b}{a}$ and $\frac{\alpha}{\gamma}$ or $\frac{\beta}{\delta}$ is $<\frac{1}{\gamma\delta}$; and between $\frac{\pm\surd D-b}{a}$ and $\frac{\alpha}{\gamma}$, or between that quantity and $\frac{\beta}{\delta}$, no fraction can lie whose denominator is not greater than $\gamma$ or $\delta$ (\textit{the preceding lemma}). --- In the same way the difference of the quantity ${\frac{\pm\surd D+b}{a}}$ from the fraction $\frac{\gamma}{\alpha}$ or $\frac{\delta}{\beta}$
\SourceLeaf{184}
is less than $\frac{1}{\alpha\beta}$, and between that quantity and either of these fractions no fraction can lie whose denominator is not greater than $\alpha$ and $\beta$.

\Needspace{8\baselineskip}
\Article{192}
Applying the preceding theorem to the algorithm of Article~188 shows that the quantity $\frac{\surd D-b}{a}$, which we will denote by $L$, lies between $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ and $\frac{\beta^{\prime}}{\delta^{\prime}}$, between $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ and $\frac{\beta^{\prime\prime}}{\delta^{\prime\prime}}$, between $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ and $\frac{\beta^{\prime\prime\prime}}{\delta^{\prime\prime\prime}}$, etc. (for it follows easily from the end of Article~189,~3 that none of these bounds has the sign opposite to that of $a$, so the radical quantity $\surd D$ must be given the positive sign), or between $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ and $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, between $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ and $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$, etc. Thus all the fractions $\frac{\alpha^{\prime}}{\gamma^{\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime}}$ etc. lie on the same side of $L$, and all $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime\prime}}$ etc. on the other side. But since $\gamma^{\prime}<\gamma^{\prime\prime\prime}$, $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ lies \textit{outside} the interval between $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ and $L$, and for a similar reason $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ outside $L$ and $\frac{\alpha^{\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ outside $L$ and $\frac{\alpha^{\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime}}$, etc. So these quantities clearly lie in the following order:
\[
\frac{\alpha^{\prime}}{\gamma^{\prime}},\ \frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}},\ \frac{\alpha^{\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime}}\mathinner{\ldotp\ldotp\ldotp} L\mathinner{\ldotp\ldotp\ldotp}\frac{\alpha^{\prime\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime\prime}},\ \frac{\alpha^{\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime}},\ \frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}
\]
The difference between $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ and $L$ is less than the difference between $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ and $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, \textit{that is}, $<\frac{1}{\gamma^{\prime}\gamma^{\prime\prime}}$, and similarly the difference between $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ and $L$ is $<\frac{1}{\gamma^{\prime\prime}\gamma^{\prime\prime\prime}}$, etc. So the fractions $\frac{\alpha^{\prime}}{\gamma^{\prime}}$, $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ etc. keep approaching the limit $L$ more closely, and since $\gamma^{\prime},\gamma^{\prime\prime},\gamma^{\prime\prime\prime}$ keep growing without bound, the difference between the fractions and the limit can be made smaller than any given quantity.

By Article~189, none of the quantities $\frac{\gamma}{\alpha}$, $\frac{{}^{\prime}\gamma}{{}^{\prime}\alpha}$, $\frac{{}^{\prime\prime}\gamma}{{}^{\prime\prime}\alpha}$ etc. has the same sign as $a$. An argument entirely similar to the preceding one therefore shows that these quantities and $\frac{-\surd D+b}{a^{\prime}}$, which we will denote by $L^{\prime}$, lie in the following order:
\[
\frac{\gamma}{\alpha},\ \frac{{}^{\prime\prime}\gamma}{{}^{\prime\prime}\alpha},\ \frac{{}^{\prime\prime\prime\prime}\gamma}{{}^{\prime\prime\prime\prime}\alpha}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp} L^{\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}\frac{{}^{\prime\prime\prime\prime\prime}\gamma}{{}^{\prime\prime\prime\prime\prime}\alpha},\ \frac{{}^{\prime\prime\prime}\gamma}{{}^{\prime\prime\prime}\alpha},\ \frac{{}^{\prime}\gamma}{{}^{\prime}\alpha}
\]
The difference between $\frac{\gamma}{\alpha}$ and $L^{\prime}$ is less than $\frac{1}{{}^{\prime}\alpha\alpha}$, the difference between $\frac{{}^{\prime}\gamma}{{}^{\prime}\alpha}$ and $L^{\prime}$ less than $\frac{1}{{}^{\prime\prime}\alpha{}^{\prime}\alpha}$, etc. So the fractions $\frac{\gamma}{\alpha}$, $\frac{{}^{\prime}\gamma}{{}^{\prime}\alpha}$ etc. keep approaching $L^{\prime}$ more closely, and the difference can be made smaller than any given quantity.

In the \textit{example} of Article~188 we have $L=\frac{\surd79-{8}}{3}=0{,}2960648$, and the approximating fractions are $\frac{0}{1}$, $\frac{1}{3}$, $\frac{2}{7}$, $\frac{3}{10}$, $\frac{5}{17}$, $\frac{8}{27}$, $\frac{45}{152}$, $\frac{143}{483}$, etc. Now $\frac{143}{483}=0{,}2960662$. --- There we also have $L^{\prime}=\frac{-\surd79+{8}}{5}=-0{,}1776388$, and the approximating fractions are $\frac{0}{1}$, $-\frac{1}{5}$, $-\frac{1}{6}$, $-\frac{2}{11}$, $-\frac{3}{17}$, $-\frac{8}{45}$, $-\frac{27}{152}$, $-\frac{143}{805}$, etc. But $\frac{143}{805}=0{,}1776397$.

\clearpage
%% ---- begin sections/fifth_section_193.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{185}
\Needspace{8\baselineskip}
\Article{193}
\textsc{Theorem.} \textit{If the reduced forms $f$, $F$ are properly equivalent, one is contained in the period of the other.}

Let $f=(a,b,-a^{\prime})$, $F=(A,B,-A^{\prime})$, let the determinant of these forms be $D$, and let the former pass into the latter by the proper substitution $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{D}$. I then claim that if we find the period of the form $f$ and work out the sequence, infinite in both directions, of reduced forms and transformations of $f$ into them, as in Article 188, \textit{either} $+\mathfrak{A}$ equals some term of the sequence $\mathinner{\ldotp\ldotp\ldotp}{}^{\prime\prime}\alpha,{}^{\prime}\alpha,\alpha,\alpha^{\prime},\alpha^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}$, and, on setting this term $=\alpha^m$, $+\mathfrak{B}$ is $=\beta^m$, $+\mathfrak{C}=\gamma^m$, $+\mathfrak{D}=\delta^m$; \textit{or} $-\mathfrak{A}$ equals some term $\alpha^m$, and $-\mathfrak{B},-\mathfrak{C},-\mathfrak{D}$ are respectively $=\beta^m,\gamma^m,\delta^m$ (where $m$ may also denote a negative index). In either case $F$ is clearly identical to $f^m$.

\textit{Proof.} I. We have the four equations
\begin{align*}
a\mathfrak{A}\mathfrak{A}+2b\mathfrak{A}\mathfrak{C}-a^{\prime}\mathfrak{C}\mathfrak{C}&=A \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[1]}\\
a\mathfrak{A}\mathfrak{B}+b(\mathfrak{A}\mathfrak{D}+\mathfrak{B}\mathfrak{C})-a^{\prime}\mathfrak{C}\mathfrak{D}&=B \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[2]}\\
a\mathfrak{B}\mathfrak{B}+2b\mathfrak{B}\mathfrak{D}-a^{\prime}\mathfrak{D}\mathfrak{D}&=-A^{\prime} \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[3]}\\
\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}&=1 \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[4]}
\end{align*}
We \textit{first} consider the case where one of the numbers $\mathfrak{A}\ \mathfrak{B},\mathfrak{C},\mathfrak{D}=0$.

$1^{\circ}$ If $\mathfrak{A}=0$, [4] gives $\mathfrak{B}\mathfrak{C}=-1$, so $\mathfrak{B}=\pm1$, $\mathfrak{C}=\mp1$. Then [1] gives $-a^{\prime}=A$, and [2] gives $-b\pm a^{\prime}\mathfrak{D}=B$, or $B\equiv-b\ (\mathrm{mod.}\ a^{\prime}\text{ or }A)$. It follows that the form $(A,B,-A^{\prime})$ is a right neighbor of the form $(a,b,-a^{\prime})$. Since the former is reduced, it must be identical to $f^{\prime}$. So $B=b^{\prime}$, and [2] therefore gives $b+b^{\prime}=-a^{\prime}\mathfrak{C}\mathfrak{D}=\pm a^{\prime}\mathfrak{D}$; since $\frac{b+b^{\prime}}{-a^{\prime}}=h^{\prime}$, we get $\mathfrak{D}=\mp h^{\prime}$. We conclude that $\mp\mathfrak{A},\mp\mathfrak{B},\mp\mathfrak{C},\mp\mathfrak{D}$ are respectively $=0,-1,+1,h^{\prime}$, or $=\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$.

$2^{\circ}$ If $\mathfrak{B}=0$, [4] gives $\mathfrak{A}=\pm1$, $\mathfrak{D}=\pm1$; [3] gives $a^{\prime}=A^{\prime}$; and [2] gives $b\mp a^{\prime}\mathfrak{C}=B$, or $b\equiv B\ (\mathrm{mod.}\ a^{\prime})$. Since both $f$ and $F$ are reduced forms, both $b$ and $B$ lie between $\surd D$ and $\surd D\mp a^{\prime}$ (according as $a^{\prime}$ is positive or negative, Article 185, 5). So we must have $b=B$ and $\mathfrak{C}=0$. Thus the forms $f$, $F$ are identical, and $\pm\mathfrak{A},\pm\mathfrak{B},\pm\mathfrak{C},\pm\mathfrak{D}=1,0,0,1=\alpha,\beta,\gamma\ \delta$ respectively.

$3^{\circ}$ If $\mathfrak{C}=0$, [4] gives $\mathfrak{A}=\pm1$, $\mathfrak{D}=\pm1$; [1] gives $a=A$; and [2] gives $\pm a\mathfrak{B}+b=B$, or $b\equiv B\ (\mathrm{mod.}\ a)$. But both $b$ and $B$ lie between $\surd D$
\SourceLeaf{186}
and $\surd D\mp a$, so we must have $B=b$ and $\mathfrak{B}=0$. This case therefore does not differ from the preceding one.

$4^{\circ}$ If $\mathfrak{D}=0$, [4] gives $\mathfrak{B}=\pm1$, $\mathfrak{C}=\mp1$; [3] gives $a=-A^{\prime}$; and [2] gives $\pm a\mathfrak{A}-b=B$, or $B\equiv-b\ (\mathrm{mod.}\ a)$. So $F$ is a left neighbor of $f$, and is therefore identical to the form ${}^{\prime}f$. Since $\frac{{}^{\prime}b+b}{a}=h$ and $B={}^{\prime}b$, we get $\pm\mathfrak{A}=h$. We conclude that $\pm\mathfrak{A},\pm\mathfrak{B},\pm\mathfrak{C},\pm\mathfrak{D}$ are respectively $=h,1,-1,0$, $={}^{\prime}\alpha,{}^{\prime}\beta,{}^{\prime}\gamma,{}^{\prime}\delta$.

It remains to consider the case where none of the numbers $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{D}=0$. By the lemma in Article 190, the quantities $\frac{\mathfrak{A}}{\mathfrak{C}}$, $\frac{\mathfrak{B}}{\mathfrak{D}}$, $\frac{\mathfrak{C}}{\mathfrak{A}}$, $\frac{\mathfrak{D}}{\mathfrak{B}}$ then have the same sign. This gives two cases, since this sign can either agree with the sign of $a$, $a^{\prime}$, or be opposite to it.

II. If $\frac{\mathfrak{A}}{\mathfrak{C}}$, $\frac{\mathfrak{B}}{\mathfrak{D}}$ have the same sign as $a$, the quantity $\frac{\surd D-b}{a}$ (which we will denote by $L$) lies between these fractions (Article 191). We will now prove that $\frac{\mathfrak{A}}{\mathfrak{C}}$ equals one of the fractions $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime}}$ etc., and $\frac{\mathfrak{B}}{\mathfrak{D}}$ equals the next one: namely, if $\frac{\mathfrak{A}}{\mathfrak{C}}$ is $=\frac{\alpha^m}{\gamma^m}$, then $\frac{\mathfrak{B}}{\mathfrak{D}}$ is $=\frac{\alpha^{m+1}}{\gamma^{m+1}}$. In the preceding article we showed that the quantities $\frac{\alpha^{\prime}}{\gamma^{\prime}}$, $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ etc. (which we will denote briefly by (1), (2), (3) etc.), together with $L$, have the following order (I): $(1),(3),(5)\mathinner{\ldotp\ldotp\ldotp} L\mathinner{\ldotp\ldotp\ldotp}(6),(4),(2)$. The first of these quantities is $=0$ (since $\alpha^{\prime}=0$); all the others have the same sign as $L$, or $a$. But by hypothesis $\frac{\mathfrak{A}}{\mathfrak{C}}$, $\frac{\mathfrak{B}}{\mathfrak{D}}$ (for which we will write $\mathfrak{M},\mathfrak{N}$) have the same sign. Clearly, then, these quantities lie to the right of (1) (or, if you prefer, on the same side as $L$); and since $L$ lies between them, one lies to the right of $L$ and the other to its left. It is easy to show that $\mathfrak{M}$ cannot lie to the right of (2), for otherwise $\mathfrak{N}$ would lie between (1) and $L$. It would follow \textit{first} that (2) lies between $\mathfrak{M}$ and $\mathfrak{N}$, so the denominator of the fraction (2) is greater than that of $\mathfrak{N}$ (Article 190); and \textit{second} that $\mathfrak{N}$ lies between (1) and (2), so the denominator of $\mathfrak{N}$ is greater than that of (2). \textit{This is a contradiction.}

Let us suppose that $\mathfrak{M}$ equals none of the fractions (2), (3), (4) etc., and see what follows. If the fraction $\mathfrak{M}$ lies to the left of $L$, it must clearly lie either between (1) and (3), or between (3) and (5), or between (5) and (7), and so on (since $L$ is irrational, and is therefore certainly unequal to $\mathfrak{M}$, while the fractions (1), (3), (5) etc. can come closer to $L$ than any given quantity unequal to $L$). If, however, $\mathfrak{M}$ lies to the right of $L$, it must lie either between (2) and (4), or between (4) and (6), or between (6) and (8), and so on. So let $\mathfrak{M}$ lie between
\SourceLeaf{187}
$(m)$ and $(m+2)$. The quantities $\mathfrak{M},(m),(m+1),(m+2),L$ clearly lie in the following order:
\begin{center}
(II)\HistoricalNote{*)}{It makes no difference here whether the order in (II) is the same as that in (I) or the reverse; \textit{i.e.}, whether $(m)$ also lies to the left of $L$ in (I), or to its right.}:\qquad $(m),\ (\mathfrak{M}),\ (m+2),\ L,\ (m+1)$
\end{center}
We must then have $\mathfrak{N}=(m+1)$. For $\mathfrak{N}$ lies to the right of $L$. If it also lay to the right of $(m+1)$, then $(m+1)$ would lie between $\mathfrak{M}$ and $\mathfrak{N}$, giving $\gamma^{m+1}>\mathfrak{C}$, while $\mathfrak{M}$ would lie between $(m)$ and $(m+1)$, giving $\mathfrak{C}>\gamma^{m+1}$ (Article 190), \textit{a contradiction}. If, on the other hand, $\mathfrak{N}$ lay to the left of $(m+1)$, or between $(m+2)$ and $(m+1)$, we would have $\mathfrak{D}>\gamma^{m+2}$; and since $(m+2)$ lies between $\mathfrak{M}$ and $\mathfrak{N}$, we would have $\gamma^{m+2}>\mathfrak{D}$, \textit{a contradiction}. So $\mathfrak{N}=(m+1)$, or $\frac{\mathfrak{B}}{\mathfrak{D}}=\frac{\alpha^{m+1}}{\gamma^{m+1}}=\frac{\beta^m}{\delta^m}$.

Since $\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}=1$, $\mathfrak{B}$ is relatively prime to $\mathfrak{D}$, and for the same reason $\beta^m$ is relatively prime to $\delta^m$. We can thus easily see that the equation $\frac{\mathfrak{B}}{\mathfrak{D}}=\frac{\beta^m}{\delta^m}$ can hold only if either $\mathfrak{B}=\beta^m$, $\mathfrak{D}=\delta^m$, or $\mathfrak{B}=-\beta^m$, $\mathfrak{D}=-\delta^m$. Now the form $f$ is transformed by the proper substitution $\alpha^m,\beta^m,\gamma^m,\delta^m$ into the form $f^m$, which is $(\pm a^m,b^m,\mp a^{m+1})$, so we have the equations
\begin{align*}
a\alpha^m\alpha^m+2b\alpha^m\gamma^m-a^{\prime}\gamma^m\gamma^m&=\pm a^m \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[5]}\\
a\alpha^m\beta^m+b(\alpha^m\delta^m+\beta^m\gamma^m)-a^{\prime}\gamma^m\delta^m&=b^m \quad \mathinner{\ldotp\ldotp\ldotp\ldotp} \tag*{[6]}\\
a\beta^m\beta^m+2b\beta^m\delta^m-a^{\prime}\delta^m\delta^m&=\mp a^{m+1} \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[7]}\\
\alpha^m\delta^m-\beta^m\gamma^m&=1 \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[8]}
\end{align*}
These give (from equations 7 and 3) $\mp a^{m+1}=-A^{\prime}$. Further, multiplying equation [2] by $\alpha^m\delta^m-\beta^m\gamma^m$ and equation [6] by $\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}$, and subtracting, we readily confirm by expansion that
\begin{equation*}
\begin{aligned}
B-b^m={}&(\mathfrak{C}\alpha^m-\mathfrak{A}\gamma^m)\bigl(a\mathfrak{B}\beta^m\\
&\qquad+b(\mathfrak{D}\beta^m+\mathfrak{B}\delta^m)-a^{\prime}\mathfrak{D}\delta^m\bigr)\\
&+(\mathfrak{B}\delta^m-\mathfrak{D}\beta^m)\bigl(a\mathfrak{A}\alpha^m\\
&\qquad+b(\mathfrak{C}\alpha^m+\mathfrak{A}\gamma^m)-a^{\prime}\mathfrak{C}\gamma^m\bigr)
\quad \mathinner{\ldotp\ldotp}
\end{aligned}
\tag*{[9]}
\end{equation*}
or, since either $\beta^m=\mathfrak{B}$, $\delta^m=\mathfrak{D}$ or $\beta^m=-\mathfrak{B}$, $\delta^m=-\mathfrak{D}$,
\[
\begin{aligned}
B-b^m&=\pm(\mathfrak{C}\alpha^m-\mathfrak{A}\gamma^m)(a\mathfrak{B}\mathfrak{B}+2b\mathfrak{B}\mathfrak{D}-a^{\prime}\mathfrak{D}\mathfrak{D})\\
&=\mp(\mathfrak{C}\alpha^m-\mathfrak{A}\gamma^m)A^{\prime}
\end{aligned}
\]
Thus $B\equiv b^m\ (\mathrm{mod.}\ A^{\prime})$. But both $B$ and $b^m$ lie between $\surd D$ and $\surd D\mp A^{\prime}$, so we must have $B=b^m$, and therefore $\mathfrak{C}\alpha^m-\mathfrak{A}\gamma^m=0$, or $\frac{\mathfrak{A}}{\mathfrak{C}}=\frac{\alpha^m}{\gamma^m}$, \textit{i.e.}, $\mathfrak{M}=(m)$.

In this way, from the assumption that $\mathfrak{M}$ equals none of the quantities (2), (3), (4) etc., we have deduced that it really does equal one of them. If, however, we assume from
\SourceLeaf{188}
the start that $\mathfrak{M}=(m)$, we clearly have either $\mathfrak{A}=\alpha^m$, $\mathfrak{C}=\gamma^m$, or $-\mathfrak{A}=\alpha^m$, $-\mathfrak{C}=\gamma^m$. In either case [1] and [5] give $A=\pm a^m$, and [9] gives $B-b^m=\pm(\mathfrak{B}\delta^m-\mathfrak{D}\beta^m)A$, or $B\equiv b^m\ (\mathrm{mod.}\ A)$. As above, we conclude that $B=b^m$, and hence $\mathfrak{B}\delta^m=\mathfrak{D}\beta^m$. Since $\mathfrak{B}$ is relatively prime to $\mathfrak{D}$, and $\beta^m$ to $\delta^m$, we have either $\mathfrak{B}=\beta^m$, $\mathfrak{D}=\delta^m$ or $-\mathfrak{B}=\beta^m$, $-\mathfrak{D}=\delta^m$; so [7] gives $-A^{\prime}=\mp a^{m+1}$. The forms $F$, $f^m$ are therefore identical. Using the equation $\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}=\alpha^m\delta^m-\beta^m\gamma^m$, it is easy to prove that we must take $+\mathfrak{B}=\beta^m$, $+\mathfrak{D}=\delta^m$ when $+\mathfrak{A}=\alpha^m$, $+\mathfrak{C}=\gamma^m$; but $-\mathfrak{B}=\beta^m$, ${-\mathfrak{D}=-\delta^m}$ when $-\mathfrak{A}=\alpha^m$, $-\mathfrak{C}=\gamma^m$. \textit{This proves the claim.}

III. If the sign of the quantities $\frac{\mathfrak{A}}{\mathfrak{C}}$ etc. is opposite to that of $a$, the proof is so similar to the preceding one that it is enough to indicate its main points. The quantity $\frac{-\surd D+b}{a^{\prime}}$ lies between $\frac{\mathfrak{C}}{\mathfrak{A}}$ and $\frac{\mathfrak{D}}{\mathfrak{B}}$. The fraction $\frac{\mathfrak{D}}{\mathfrak{B}}$ equals one of the fractions
\begin{equation*}
\frac{{}^{\prime}\delta}{{}^{\prime}\beta},\ \frac{{}^{\prime\prime}\delta}{{}^{\prime\prime}\beta},\ \frac{{}^{\prime\prime\prime}\delta}{{}^{\prime\prime\prime}\beta}\text{ etc.}
\quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{(I)}
\end{equation*}
\begin{equation*}
\text{when this is }=\frac{{}^m\delta}{{}^m\beta},\qquad \frac{\mathfrak{C}}{\mathfrak{A}}\text{ is }=\frac{{}^m\gamma}{{}^m\alpha}
\quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{(II)}
\end{equation*}
We prove (I) as follows. If we suppose that $\frac{\mathfrak{D}}{\mathfrak{B}}$ equals none of those fractions, it must lie between two of them, $\frac{{}^m\delta}{{}^m\beta}$ and $\frac{{}^{m+2}\delta}{{}^{m+2}\beta}$. From this, just as above, we deduce that we must have
\[
\frac{\mathfrak{C}}{\mathfrak{A}}=\frac{{}^{m+1}\delta}{{}^{m+1}\beta}=\frac{{}^m\gamma}{{}^m\alpha}
\]
and either $\mathfrak{A}={}^m\alpha$, $\mathfrak{C}={}^m\gamma$, or $-\mathfrak{A}={}^m\alpha$, $-\mathfrak{C}={}^m\gamma$. But $f$ passes by the proper substitution ${}^m\alpha,{}^m\beta,{}^m\gamma,{}^m\delta$ into the form
\[
{}^m f=(\pm{}^m a,{}^m b,\mp{}^{m-1}a)
\]
This gives three equations. Combining them with equations 1, 2, 3, 4 and with ${}^m\alpha{}^m\delta-{}^m\beta{}^m\gamma=1$, we deduce, as above, that the first term $A$ of the form $F$ equals the first term of ${}^m f$, and that the middle term of the former is congruent to that of the latter modulo $A$. Since both forms are reduced, and the middle term of each therefore lies between $\surd D$ and $\surd D\mp A$, it follows that these middle terms are equal; from this we deduce $\frac{{}^m\delta}{{}^m\beta}=\frac{\mathfrak{D}}{\mathfrak{B}}$. So here the truth of assertion (I) has been derived from the assumption that it is false.

But if we assume $\frac{{}^m\delta}{{}^m\beta}=\frac{\mathfrak{D}}{\mathfrak{B}}$, then, in just the same way and by the same equations,
\SourceLeaf{189}
we prove that ${\frac{{}^m\gamma}{{}^m\beta}}=\frac{\mathfrak{C}}{\mathfrak{A}}$ also holds, as stated in (II). Using the equations $\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}=1$, ${}^m\alpha{}^m\delta-{}^m\beta{}^m\gamma=1$, we then deduce that either
\[
\mathfrak{A}={}^m\alpha,\ \mathfrak{B}={}^m\beta,\ \mathfrak{C}={}^m\gamma,\ \mathfrak{D}={}^m\delta
\]
or
\[
-\mathfrak{A}={}^m\alpha,\ -\mathfrak{B}={}^m\beta,\ -\mathfrak{C}={}^m\gamma,\ -\mathfrak{D}={}^m\delta
\]
and that the forms $F$, ${}^m f$ are identical. \textit{This proves the claim.}

\clearpage
%% ---- begin sections/fifth_section_194_196.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{194}
Since the forms we called associated above (Article 187, 6) are always improperly equivalent (Article 159), it is clear that if the reduced forms $F$, $f$ are improperly equivalent, and $F$ has the associated form $G$, then $f$, $G$ are properly equivalent, so $G$ is contained in the period of $f$. Thus if the forms $F$, $f$ are both properly and improperly equivalent, both $F$ and $G$ must occur in the period of $f$. This period is therefore associated with itself and contains two ambiguous forms (Article 187, 7). This gives a fine confirmation of the theorem in Article 165, which already assured us that there is an ambiguous form equivalent to $F$, $f$.

\Needspace{8\baselineskip}
\Article{195}
\textsc{Problem.} \textit{Given any two forms $\Phi$, $\varphi$ with the same determinant, decide whether or not they are equivalent.}

\textit{Solution.} Find two reduced forms $F$, $f$ properly equivalent to the given forms $\Phi$, $\varphi$ respectively (Article 183). According as these are equivalent only properly, only improperly, in both ways, or in neither, the given forms will likewise be equivalent only properly, only improperly, in both ways, or in neither. Work out the period of either reduced form, \textit{e.g.}, that of $f$. If $F$ occurs in this period but the form associated with $F$ does not, we clearly have the \textit{first} case; if this associated form occurs but $F$ itself does not, the \textit{second}; if both occur, the \textit{third}; if neither, the \textit{fourth}.

\textit{Example.} Let the given forms be $(129,92,65)$, $(42,59,81)$, with determinant 79. We find the reduced forms $(10,7,-3)$, $(5,8,-3)$ properly equivalent to them. The period of the former is $(10,7,-3)$, $(-3,8,5)$, $(5,7,-6)$, $(-6,5,9)$, $(9,4.\,-7)$, $(-7,3,10)$. Since the form $(5,8,-3)$ itself does not occur in this period,
\SourceLeaf{190}
but its associated form $(-3,8,5)$ does, we conclude that the given forms are equivalent only improperly.

If all the reduced forms with a given determinant are divided into periods $P$, $Q$, $R$ etc., as above (Article 187, 5), and we choose any one form from each period (from $P$ $F$, from $Q$ $G$, from $R$ $H$ etc.), no two of these forms $F,G,H$ etc. can be properly equivalent. But every other form with the same determinant is properly equivalent to one of these, and to \textit{only one}. Clearly, then, \textit{all forms with this determinant can be divided into as many classes as there are periods}, by putting those properly equivalent to $F$ in the first class, those properly equivalent to $G$ in the second, and so on. In this way all forms in the same class will be properly equivalent, while forms in different classes cannot be properly equivalent. But we will not dwell on this subject here, since we will discuss it more fully below.

\Needspace{8\baselineskip}
\Article{196}
\textsc{Problem.} \textit{Given two properly equivalent forms $\Phi$, $\varphi$, find a proper transformation of one into the other.}

\textit{Solution.} By the method in Article 183 we can find two sequences of forms
\[
\Phi,\Phi^{\prime},\Phi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}\Phi^n\quad\text{and}\quad\varphi,\varphi^{\prime},\varphi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}\varphi^\nu
\]
such that each form is properly equivalent to its predecessor, and the last forms $\Phi^n$, $\varphi^\nu$ are reduced. Since $\Phi$, $\varphi$ are assumed properly equivalent, $\Phi^n$ must be contained in the period of $\varphi^\nu$. Let $\varphi^\nu=f$, and let its period as far as $\Phi^n$ be
\[
f,\ f^{\prime},\ f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp} f^{m-1},\ \Phi^n
\]
so that $\Phi^n$ has index $m$ in this period. Denote the forms opposite to the associated forms of
\begin{center}
$\Phi,\ \Phi^{\prime},\ \Phi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}\Phi^n$\quad by $\Psi,\ \Psi^{\prime},\ \Psi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}\Psi^n$ respectively\HistoricalNote{*)}{Thus $\Psi$ is obtained from $\Phi$ by interchanging the first and last terms and giving the middle term the opposite sign; similarly for the others.}.
\end{center}
Then in the sequence
\SourceLeaf{191}
\[
\varphi,\ \varphi^{\prime},\ \varphi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp} f,\ f^{\prime},\ f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp} f^{m-1},\ \Psi^{n-1},\ \Psi^{n-2}\mathinner{\ldotp\ldotp\ldotp}\Psi,\ \Phi
\]
each form is a right neighbor of its predecessor. So by Article 177 we can find a proper transformation of the first form $\varphi$ into the last $\Phi$. This is easy to see for the other forms in the sequence; for $f^{m-1}$, $\Psi^{n-1}$, it is proved as follows. Let
\[
\begin{gathered}f^{m-1}=(g,h,i);\quad f^m\text{ or }\Phi^n=(g^{\prime},h^{\prime},i^{\prime});\\ \Phi^{n-1}=(g^{\prime\prime},h^{\prime\prime},i^{\prime\prime})\end{gathered}
\]
The form $(g^{\prime},h^{\prime},i^{\prime})$ is a right neighbor both of $(g,h,i)$ and of $(g^{\prime\prime},h^{\prime\prime},i^{\prime\prime})$; hence $i=g^{\prime}=i^{\prime\prime}$ and $-h\equiv h^{\prime}\equiv-h^{\prime\prime}\ (\mathrm{mod.}\ i\text{ or }g^{\prime}\text{ or }i^{\prime\prime})$. It follows that the form $(i^{\prime\prime},-h^{\prime\prime},g^{\prime\prime})$, \textit{i.e.}, $\Psi^{n-1}$, is a right neighbor of $(g,h,i)$, \textit{i.e.}, $f^{m-1}$.

If the forms $\Phi$, $\varphi$ are improperly equivalent, $\varphi$ is properly equivalent to the form opposite to $\Phi$. So we can find a proper transformation of $\varphi$ into the form opposite to $\Phi$. If this is given by the substitution $\alpha,\beta,\gamma,\delta$, it is easy to see that $\varphi$ is improperly transformed into $\Phi$ itself by the substitution $\alpha,-\beta,\gamma,-\delta$.

This also shows that if the forms $\Phi$, $\varphi$ are both properly and improperly equivalent, we can find \textit{two} transformations, one proper and one improper.

\textit{Example.} We seek an improper transformation of the form $(129,92,65)$ into $(42,59,81)$, which we found in the preceding article to be improperly equivalent to it. We must therefore first find a proper transformation of $(129,92,65)$ into $(42,-59,81)$. For this purpose we work out the sequence of forms $(129,92,65)$, $(65,-27,10)$, $(10,7,-3)$, $(-3,8,5)$, $(5,22,81)$, $(81,59,42)$, $(42,-59,81)$. From this we derive the proper transformation $-47,56,73,-87$, which takes $(129,92,65)$ into $(42,-59,81)$; so the improper transformation $-47,\allowbreak-56,\allowbreak73,\allowbreak87$ takes it into $(42,59,81)$.

\clearpage
%% ---- begin sections/fifth_section_197_200.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{197}
If we have one transformation of a form $(a,b,c)\mathinner{\ldotp\ldotp\ldotp}\varphi$ into an equivalent form $\Phi$, we can derive from it \textit{all} similar transformations of $\varphi$ into $\Phi$, provided we can find all the solutions of the indeterminate equation $tt-Duu=mm$,
\SourceLeaf{192}
where \(D\) denotes the determinant of the forms \(\Phi,\varphi\), and \(m\) the greatest common divisor of \(a,2b,c\) (Article~162). Having already solved this problem above for a negative value of \(D\), we will now tackle it for a positive value. Clearly, any value of \(t\) satisfying the equation still satisfies it when its sign is reversed, and the same is true of any value of \(u\). So it is enough to find all \textit{positive} values of \(t,u\), and each solution in positive values will stand for four solutions. We will do this by showing \textit{first} how to find the \textit{smallest} values of \(t,u\) (apart from the obvious ones \(t=m,\ u=0\)), and \textit{then} how to derive all the others from them.

\Needspace{8\baselineskip}
\Article{198}
\textsc{Problem.} \textit{Find the smallest numbers \(t,u\) satisfying the indeterminate equation \(tt-Duu=mm\), given a form \((M,N,P)\) whose determinant is \(D\) and for which \(M,2N,P\) have greatest common divisor \(n\).}

\textit{Solution.} Choose any reduced form \((a,b,-a^{\prime})\ldots f\) with determinant \(D\), in which \(a,2b,a^{\prime}\) have greatest common divisor \(m\). Such a form clearly exists, since we can find a reduced form equivalent to \((M,N,P)\), which by Article~161 has this property. But for our present purpose we can use any reduced form satisfying this condition. Work out the period of \(f\), which we will suppose consists of \(n\) forms. Retaining all the notation used in Article~188, \(f^n\) is \((+a^n,b^n,-a^{n+1})\), since \(n\) is even; and \(f\) passes into this form by the proper substitution \(\alpha^n,\beta^n,\gamma^n,\delta^n\). But \(f\) and \(f^n\) are identical, so \(f\) also passes into \(f^n\) by the proper substitution \(1,0,0,1\). From these two similar transformations of \(f\) into \(f^n\), Article~162 gives a solution of \(tt-Duu=mm\) \textit{in integers}, namely \(t=\frac12(\alpha^n+\delta^n)m\) (equation~18, Article~162), \(u=\frac{\gamma^n m}{a}\) (equation~19)\HistoricalNote{*)}{\begin{tabular}[t]{@{}l@{}}\(\begin{array}{@{}rll@{}}
\text{In Article 162 we had}&\alpha,\beta,\gamma,\delta;&\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime};\\
\text{here we have}&1,0,0,1;&\alpha^n,\beta^n,\gamma^n,\delta^n;\end{array}\)
\\[0.6ex]\(\begin{array}{@{}lll@{}}A,B,C;&a,b,c;&e,\\a,b,-a^{\prime};&a,b,-a^{\prime};&1.\end{array}\)\end{tabular}}. Denote these values by \(T,U\), taking them positive if they are not already so. These \(T,U\) will be the smallest values of \(t,u\), apart from \(t=m,\ u=0\) (from which they must differ, since \(\gamma^n\) clearly cannot be \(=0\)).

For suppose there are still smaller values of \(t,u\), say \(\mathfrak{t},\mathfrak{u}\), which are positive, with \(\mathfrak{u}\) not \(=0\). Then by Article~162 the form \(f\) is transformed by the proper substitution \(\frac1m(\mathfrak{t}-b\mathfrak{u}),\ \frac1m a^{\prime}\mathfrak{u},\ \frac1m a\mathfrak{u},\ \frac1m(\mathfrak{t}+b\mathfrak{u})\) into a form identical to
\SourceLeaf{193}
itself. By Article~193, II, \textit{either} \(\frac1m(\mathfrak{t}-b\mathfrak{u})\) \textit{or} \(-\frac1m(\mathfrak{t}-b\mathfrak{u})\) must equal one of the numbers \(\alpha^{\prime\prime},\alpha^{\prime\prime\prime},\alpha^{\prime\prime\prime\prime}\) etc., say \(=\alpha^\mu\) (for since \(\mathfrak{tt}=D\mathfrak{uu}+mm=bb\mathfrak{uu}+aa^{\prime}\mathfrak{uu}+mm\), we have \(\mathfrak{tt}>bb\mathfrak{uu}\), so \(\mathfrak{t}-b\mathfrak{u}\) is positive; hence the fraction \(\frac{\mathfrak{t}-b\mathfrak{u}}{a\mathfrak{u}}\), corresponding to \(\frac{\mathfrak{A}}{\mathfrak{C}}\) in Article~193, has the same sign as \(a\) or \(a^{\prime}\)). In the first case \(\frac1m a^{\prime}\mathfrak{u},\ \frac1m a\mathfrak{u},\ \frac1m(\mathfrak{t}+b\mathfrak{u})\), and in the second the same quantities with their signs reversed, are respectively \(=\beta^\mu,\gamma^\mu,\delta^\mu\). But since \(\mathfrak{u}<U\), \textit{i.e.}, \(\mathfrak{u}<\frac{\gamma^n m}{a}\) and \(>0\), we have \(\gamma^\mu<\gamma^n\) and \(>0\). Since the sequence \(\gamma,\gamma^{\prime},\gamma^{\prime\prime}\) etc. increases continually, \(\mu\) must lie strictly between \(0\) and \(n\). But the corresponding form \(f^\mu\) is identical to \(f\), \textit{a contradiction}, since all the forms \(f,f^{\prime},f^{\prime\prime}\) etc. as far as \(f^{n-1}\) are assumed distinct. We conclude that the smallest values of \(t,u\) (apart from \(m,0\)) are \(T,U\).

\textit{Example.} If \(D=79,\ m=1\), we can use the form \((3,8,-5)\), for which \(n=6\) and \(\alpha^n=-8,\ \gamma^n=-27,\ \delta^n=-152\) (Article~188). This gives \(T=80,\ U=9\), the smallest values of \(t,u\) satisfying \(tt-79uu=1\).

\Needspace{8\baselineskip}
\Article{199}
For practical use we can obtain still more convenient formulas. We have \(2b\gamma^n=-a(\alpha^n-\delta^n)\), which follows easily from Article~162 by multiplying equation~\([19]\) by \(2b\) and \([20]\) by \(a\), and changing the notation used there to our present notation. This gives \(\alpha^n+\delta^n=2\delta^n-\frac{2b}{a}\gamma^n\), so
\[
\pm T=m\left(\delta^n-\frac{b}{a}\gamma^n\right),\quad \pm U=\frac{\gamma^n m}{a}
\]
By a similar method we obtain
\[
\pm T=m\left(\alpha^n+\frac{b}{a^{\prime}}\beta^n\right),\quad \pm U=\frac{\beta^n m}{a^{\prime}}
\]
Both sets of formulas are very convenient, since \(\gamma^n=\delta^{n-1}\), \(\alpha^n=\beta^{n-1}\). If we use the latter, it is enough to calculate just the sequence \(\beta^{\prime},\beta^{\prime\prime},\beta^{\prime\prime\prime}\ldots\beta^n\); if we prefer the former, just the sequence \(\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}\) etc. Further, Article~189, 3 easily shows that, since \(n\) is necessarily even, \(\alpha^n\) and \(\frac{b}{a^{\prime}}\beta^n\) have the same sign, as do \(\delta^n\) and \(\frac{b}{a}\gamma^n\). So in the first formula for \(T\) we must take the absolute difference, and in the second the absolute sum; we need not consider the signs at all. Returning to the notation used in Article~189, 4, the first formula gives
\[
\begin{aligned}T&=m[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^n]-\frac{mb}{a}[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^{n-1}],\\U&=\frac{m}{a}[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^{n-1}]\end{aligned}
\]
\SourceLeaf{194}
and the second
\[
\begin{aligned}T&=m[k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^{n-1}]+\frac{mb}{a^{\prime}}[k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^n],\\U&=\frac{m}{a^{\prime}}[k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^n]\end{aligned}
\]
where the value of \(T\) can also be written \(m\left[k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^n,\frac{b}{a^{\prime}}\right]\).

\textit{Example.} For \(D=61,\ m=2\) we can use the form \((2,7,-6)\), for which we find \(n=6\), and \(k^{\prime},k^{\prime\prime},k^{\prime\prime\prime},k^{\prime\prime\prime\prime},k^{\prime\prime\prime\prime\prime},k^{\prime\prime\prime\prime\prime\prime}\) respectively \(=2,2,7,2,2,7\). This gives
\[
\begin{aligned}T&=2[2,2,7,2,2,7]-7[2,2,7,2,2]\\&=2888-1365=1523\end{aligned}
\]
from the first formula; the second gives the same result:
\[
T=2[2,7,2,2]+\tfrac73[2,7,2,2.7]
\]
\[
U\text{ is }=[2,2,7,2,2]=\tfrac13[2,7,2,2,7]=195.
\]
There are other ways to shorten the calculation, but to keep this account brief we cannot discuss them more fully here.

\Needspace{8\baselineskip}
\Article{200}
To obtain \textit{all} values of \(t,u\) from the smallest ones, we write the equation \(TT-DUU=mm\) as
\[
\left(\frac{T}{m}+\frac{U}{m}\surd D\right)\left(\frac{T}{m}-\frac{U}{m}\surd D\right)=1
\]
which also gives
\[
\left(\frac{T}{m}+\frac{U}{m}\surd D\right)^e\left(\frac{T}{m}-\frac{U}{m}\surd D\right)^e=1\quad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\tag*{[1]}
\]
where \(e\) denotes any number. For brevity, we will generally denote the values of the quantities
\begingroup\postdisplaypenalty=10000
\[
\begin{gathered}\frac{m}{2}\left(\frac{T}{m}+\frac{U}{m}\surd D\right)^e+\frac{m}{2}\left(\frac{T}{m}-\frac{U}{m}\surd D\right)^e,\\
\frac{m}{2\surd D}\left(\frac{T}{m}+\frac{U}{m}\surd D\right)^e-\frac{m}{2\surd D}\left(\frac{T}{m}-\frac{U}{m}\surd D\right)^e\text{\textsuperscript{*)}}\end{gathered}
\]
\HistoricalDisplayNote{*)}{Only in these four expressions and in equation~\([1]\) does \(e\) denote the \textit{exponent} of a power; elsewhere superscript letters always denote an \textit{index}.}\endgroup
by \(t^e,u^e\) respectively: \textit{i.e.}, their values for \(e=0\) by \(t^{0},u^{0}\) (which are \(m,0\)); for \(e=1\) by \(t^{\prime},u^{\prime}\) (which are \(T,U\)); for \(e=2\) by \(t^{\prime\prime},u^{\prime\prime}\); for \(t=3\) by \(t^{\prime\prime\prime},u^{\prime\prime\prime}\) etc. --- We will prove that if \(e\) takes all nonnegative integers, \textit{i.e.}, \(0\) and all positive integers from \(1\) to \(\infty\), these expressions give all positive values of \(t,u\): namely, I) all values of these expressions
\SourceLeaf{195}
are indeed values of \(t,u\); II) all these values are integers; III) there are no positive values of \(t,u\) not contained in these formulas.

I. Substituting the values of \(t^e,u^e\), we readily confirm, using equation~\([1]\), that
\[
(t^e+u^e\surd D)(t^e-u^e\surd D)=mm,\quad \textit{i.e.}\quad t^e t^e-Du^e u^e=mm
\]

II. In the same way we easily confirm that, in general,
\[
t^{e+1}+t^{e-1}=\frac{2T}{m}t^e,\quad u^{e+1}+u^{e-1}=\frac{2T}{m}u^e
\]
The two sequences \(t^{0},t^{\prime},t^{\prime\prime},t^{\prime\prime\prime}\) etc., \(u^{0},u^{\prime},u^{\prime\prime},u^{\prime\prime\prime}\) etc. therefore satisfy recurrence relations, both with coefficients \(\frac{2T}{m},-1\), namely
\[
t^{\prime\prime}=\frac{2T}{m}t^{\prime}-t^{0},\quad t^{\prime\prime\prime}=\frac{2T}{m}t^{\prime\prime}-t^{\prime}\text{ etc.,}\quad u^{\prime\prime}=\frac{2T}{m}u^{\prime}\text{ etc.}
\]
Now by hypothesis there is a form \((M,N,P)\) with determinant \(D\), in which \(M,2N,P\) are divisible by \(m\). So
\[
TT=(NN-MP)UU+mm
\]
and \(4TT\) is clearly divisible by \(mm\). Thus \(\frac{2T}{m}\) is an integer, and a positive one. But we have \(t^{0}=m,\ t^{\prime}=T,\ u^{0}=0,\ u^{\prime}=U\), all integers, so all of \(t^{\prime\prime},t^{\prime\prime\prime}\) etc., \(u^{\prime\prime},u^{\prime\prime\prime}\) etc. are integers too. Further, since \(TT>mm\), all of \(t^{0},t^{\prime},t^{\prime\prime},t^{\prime\prime\prime}\) etc. are clearly positive and increase continually without bound, as do all of \(u^{0},u^{\prime},u^{\prime\prime},u^{\prime\prime\prime}\) etc.

III. Suppose there are other positive values of \(t,u\) not contained in the sequences \(t^{0},t^{\prime},t^{\prime\prime}\) etc., \(u^{0},u^{\prime},u^{\prime\prime}\) etc., say \(\mathfrak{T},\mathfrak{U}\). Since the sequence \(u^{0},u^{\prime}\) etc. increases from \(0\) without bound, \(\mathfrak{U}\) must clearly lie between two consecutive terms, \(u^n\) and \(u^{n+1}\), so that \(\mathfrak{U}>u^n\) and \(\mathfrak{U}<u^{n+1}\). To show that this assumption is absurd, we observe the following.

\(1^{\circ}\) The equation \(tt-Duu=mm\) is also satisfied by taking
\[
t=\frac1m(\mathfrak{T}t^n-D\mathfrak{U}u^n),\quad u=\frac1m(\mathfrak{U}t^n-\mathfrak{T}u^n).
\]
\SourceLeaf{196}
This is readily confirmed by substitution. We show as follows that these values, which we will briefly denote by \(=\tau,\upsilon\), are always \textit{integers}. If \((M,N,P)\) is a form with determinant \(D\), and \(m\) is a common divisor of \(M,2N,P\), then both \(\mathfrak{T}+N\mathfrak{U}\) and \(t^n+Nu^n\) are divisible by \(m\), and so is \(\mathfrak{U}(t^n+Nu^n)-u^n(\mathfrak{T}+N\mathfrak{U})\), or \(\mathfrak{U}t^n-\mathfrak{T}u^n\). Thus \(\upsilon\) is an integer, and so is \(\tau\), since \(\tau\tau=D\upsilon\upsilon+mm\).

\(2^{\circ}\) Clearly \(\upsilon\) cannot be \(=0\), for this would give
\[
\mathfrak{UU}t^n t^n=\mathfrak{TT}u^n u^n
\]
or
\[
\mathfrak{UU}(Du^n u^n+mm)=u^n u^n(D\mathfrak{UU}+mm)
\]
or \(\mathfrak{UU}=u^n u^n\), contrary to the hypothesis \(\mathfrak{U}>u^n\). So, since apart from \(0\) the smallest value of \(u\) is \(U\), \(\upsilon\) is certainly no smaller than \(U\).

\(3^{\circ}\) From the values of \(t^n,t^{n+1},u^n,u^{n+1}\) we easily confirm that
\[
mU=u^{n+1}t^n-t^{n+1}u^n.
\]
So \(\mathfrak{U}t^n-\mathfrak{T}u^n\) is certainly no smaller than \(u^{n+1}t^n-t^{n+1}u^n\).

\(4^{\circ}\) Now the equation \(\mathfrak{TT}-D\mathfrak{UU}=mm\) gives
\[
\frac{\mathfrak{T}}{\mathfrak{U}}=\surd\left(D+\frac{mm}{\mathfrak{UU}}\right)
\]
and similarly
\[
\frac{t^{n+1}}{u^{n+1}}=\surd\left(D+\frac{mm}{u^{n+1}u^{n+1}}\right)
\]
from which we easily deduce \(\frac{\mathfrak{T}}{\mathfrak{U}}>\frac{t^{n+1}}{u^{n+1}}\). This and the conclusion in \(3^{\circ}\) give
\[
\begin{aligned}&(\mathfrak{U}t^n-\mathfrak{T}u^n)\left(t^n+u^n\frac{\mathfrak{T}}{\mathfrak{U}}\right)\\&\qquad>(u^{n+1}t^n-t^{n+1}u^n)\left(t^n+u^n\frac{t^{n+1}}{u^{n+1}}\right)\end{aligned}
\]
or, expanding and substituting for \(\mathfrak{TT},\ t^n t^n,\ t^{n+1}t^{n+1}\) their values \(D\mathfrak{UU}+mm,\allowbreak\ Du^n u^n+mm,\allowbreak\ Du^{n+1}u^{n+1}+mm\),
\[
\frac1{\mathfrak{U}}(\mathfrak{UU}-u^n u^n)>\frac1{u^{n+1}}(u^{n+1}u^{n+1}-u^n u^n)
\]
Since both quantities are clearly positive, rearrangement gives \(\mathfrak{U}+\frac{u^n u^n}{u^{n+1}}>u^{n+1}+\frac{u^n u^n}{\mathfrak{U}}\), \textit{a contradiction}, because the first part of the first quantity is \textit{smaller}
\SourceLeaf{197}
than the first part of the second quantity, and its second part is also smaller than the second part of the other. So the assumption cannot hold, and the sequences \(t^{0},t^{\prime},t^{\prime\prime}\) etc., \(u^{0},u^{\prime},u^{\prime\prime}\) etc. give all positive values of \(t,u\).

\textit{Example.} For \(D=61,\ m=2\) we found the smallest positive values of \(t,u\) to be \(1523,195\). So \textit{all} positive values are given by the formulas
\[
\begin{aligned}
t&=\left(\frac{1523}{2}+\frac{195}{2}\surd61\right)^e+\left(\frac{1523}{2}-\frac{195}{2}\surd61\right)^e\\
u&=\frac1{\surd61}\left(\left(\frac{1523}{2}+\frac{195}{2}\surd61\right)^e-\left(\frac{1523}{2}-\frac{195}{2}\surd61\right)^e\right)
\end{aligned}
\]
We find
\[
\begin{aligned}
t^{0}&=2,\quad t^{\prime}=1523,\\
t^{\prime\prime}&=1523t^{\prime}-t^{0}=2319527,\\
t^{\prime\prime\prime}&=1523t^{\prime\prime}-t^{\prime}=3532618098\text{ etc.}\\
u^{0}&=0,\quad u^{\prime}=195,\\
u^{\prime\prime}&=1523u^{\prime}-u^{0}=296985,\\
u^{\prime\prime\prime}&=1523u^{\prime\prime}-u^{\prime}=452307960\text{ etc.}
\end{aligned}
\]

\clearpage
%% ---- begin sections/fifth_section_201_202.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{201}
We add the following observations on the problem treated in the preceding articles.

1) We have shown how to solve \(tt-Duu=mm\) in every case where \(m\) is the greatest common divisor of three numbers \(M,2N,P\) such that \(NN-MP=D\). It is worth finding all numbers that can be such divisors, or all values of \(m\) for a given value of \(D\). Put \(D=nnD^{\prime}\), with \(D^{\prime}\) entirely free of square factors. We obtain this by taking \(nn\) to be the largest square dividing \(D\); if \(D\) itself already has no square factor, we must put \(n=1\). I then claim the following.

\textit{First}, if \(D^{\prime}\) has the form \(4k+1\), every divisor of \(2n\) is a value of \(m\), and conversely. For if \(g\) divides \(2n\), we have the form \(\left(g,n,\frac{nn(1-D^{\prime})}{g}\right)\), with determinant \(D\), in which \(g,2n,\frac{nn(D^{\prime}-1)}{g}\) clearly have greatest common divisor \(g\) (for \(\frac{nn(D^{\prime}-1)}{gg}=\frac{4nn}{gg}\cdot\frac{D^{\prime}-1}{4}\) is clearly an integer). Conversely, suppose \(g\) is a value of \(m\), namely the greatest common divisor of \(M,2N,P\), with \(NN-MP=D\). Clearly \(4D\), or \(4nnD^{\prime}\), is divisible by \(gg\). It follows that \(2n\) must be divisible by \(g\). For if \(g\) did not divide \(2n\), then \(g\) and \(2n\) would have a greatest common divisor smaller than \(g\). Putting this \(=\delta\), and
\SourceLeaf{198}
\(2n=\delta n^{\prime},\ g=\delta g^{\prime}\), we would have \(n^{\prime}n^{\prime}D^{\prime}\) divisible by \(g^{\prime}g^{\prime}\), \(n^{\prime}\) relatively prime to \(g^{\prime}\), and therefore \(n^{\prime}n^{\prime}\) to \(g^{\prime}g^{\prime}\), so \(D^{\prime}\) would also be divisible by \(g^{\prime}g^{\prime}\), contrary to the hypothesis that \(D^{\prime}\) has no square factor.

\textit{Second}, if \(D^{\prime}\) has the form \(4k+2\) or \(4k+3\), every divisor of \(n\) is a value of \(m\), and conversely every value of \(m\) divides \(n\). For if \(g\) divides \(n\), we have the form \(\left(g,0,-\frac{nnD^{\prime}}{g}\right)\), whose determinant \(=D\), and in which \(g,0,\frac{nnD^{\prime}}{g}\) clearly have greatest common divisor \(g\). --- Conversely, suppose \(g\) is a value of \(m\), namely the greatest common divisor of \(M,2N,P\), with \(NN-MP=D\). As above, \(g\) divides \(2n\), or \(\frac{2n}{g}\) is an integer. If this quotient were odd, the square \(\frac{4nn}{gg}\) would be \(\equiv1\ (\mathrm{mod.}\ 4)\), so \(\frac{4nnD^{\prime}}{gg}\) would be either \(\equiv2\) or \(\equiv3\ (\mathrm{mod.}\ 4)\). But \(\frac{4nnD^{\prime}}{gg}=\frac{4D}{gg}=\frac{4NN}{gg}-\frac{4MP}{gg}\equiv\frac{4NN}{gg}(\mathrm{mod.}\ 4)\), so \(\frac{4NN}{gg}\) would be either \(\equiv2\) or \(\equiv3\ (\mathrm{mod.}\ 4)\), \textit{a contradiction}, since every square must be congruent to zero or one modulo \(4\). So the quotient \(\frac{2n}{g}\) must be even, and \(\frac{n}{g}\) an integer, or \(g\) a divisor of \(n\).

Thus \(1\) is always a value of \(m\), or the equation \(tt-Duu=1\) can be solved by the preceding method for every positive nonsquare value of \(D\); and \(2\) is a value of \(m\) exactly when \(D\) has either the form \(4k\) or \(4k+1\).

2) If \(m\) is greater than \(2\) but is an admissible number, solving \(tt-Duu=mm\) can be reduced to solving a similar equation in which \(m\) is either \(1\) or \(2\). Put \(D=nnD^{\prime}\) as before. If \(m\) divides \(n\), then \(mm\) divides \(D\). If the smallest values of \(p,q\) in \(pp-\frac{D}{mm}qq=1\) are \(p=P,\ q=Q\), the smallest values of \(t,u\) in \(tt-Duu=mm\) are \(t=mP,\ u=Q\). --- But if \(m\) does not divide \(n\), it at least divides \(2n\) and is certainly even, while \(\frac{4D}{mm}\) is an integer. If we then find that the smallest values of \(p,q\) in \(pp-\frac{4D}{mm}qq=4\) are \(p=P,\ q=Q\), the smallest values of \(t,u\) in \(tt-Duu=mm\) are \(t=\frac{m}{2}P,\ u=Q\). --- In both cases this method clearly derives not only from the smallest values of \(p,q\) the smallest values of \(t,u\), but from \textit{all} values of the former \textit{all} values of the latter.

3) Let \(t^{0},u^{0};\ t^{\prime},u^{\prime};\ t^{\prime\prime},u^{\prime\prime}\) etc. denote all positive values of
\SourceLeaf{199}
\(t,u\) in \(tt-Duu=mm\) (as in the preceding article). Suppose some values in this sequence are congruent to its first values modulo any given \(r\), say \(t^\rho\equiv t\) (or \(\equiv m\)), \(u^\rho\equiv u^{0}\), or \(\equiv0\ (\mathrm{mod.}\ r)\), and at the same time the next values are congruent to the second values, say
\[
t^{\rho+1}\equiv t^{\prime},\quad u^{\rho+1}\equiv u^{\prime}\quad(\mathrm{mod.}\ r)
\]
Then we also have
\[
t^{\rho+2}\equiv t^{\prime\prime},\quad u^{\rho+2}\equiv u^{\prime\prime};\quad t^{\rho+3}\equiv t^{\prime\prime\prime},\quad u^{\rho+3}\equiv u^{\prime\prime\prime}\text{ etc.}
\]
This follows easily because both sequences \(t^{0},t^{\prime},t^{\prime\prime}\) etc., \(u^{0},u^{\prime},u^{\prime\prime}\) etc. satisfy recurrence relations: since
\[
t^{\prime\prime}=\frac{2T}{m}t^{\prime}-t^{0},\quad t^{\rho+2}=\frac{2T}{m}t^{\rho+1}-t^\rho
\]
we have
\[
t^{\prime\prime}\equiv t^{\rho+2}
\]
and similarly for the others. --- It follows that, in general,
\[
t^{h+\rho}\equiv t^h,\quad u^{h+\rho}\equiv u^h(\mathrm{mod.}\ r)
\]
where \(h\) denotes any number; and, more generally still, if
\[
\mu\equiv\nu\ (\mathrm{mod.}\ \rho),\quad\text{then }t^\mu\equiv t^\nu,\quad u^\mu\equiv u^\nu(\mathrm{mod.}\ r).
\]

4) We can always satisfy the conditions required in the preceding observation: we can always find an index \(\rho\) (for any given modulus \(r\)) such that
\[
t^\rho\equiv t^{0},\quad t^{\rho+1}\equiv t^{\prime},\quad u^\rho\equiv u^{0},\quad u^{\rho+1}\equiv u^{\prime}
\]
To prove this we observe the following.

\textit{First}, we can always satisfy the third condition. The criteria given in (1) readily show that \(pp-rrDqq=mm\) is also solvable. If the smallest positive values of \(p,q\) (apart from \(m,0\)) are \(P,Q\), the values of \(t,u\) clearly include \(t=P,\ u=rQ\). So \(P,rQ\) occur in the sequences \(t^{0},t^{\prime}\) etc., \(u^{0},u^{\prime}\) etc.; and if \(P=t^\lambda,\ rQ=u^\lambda\), then \(u^\lambda\equiv0\equiv u^{0}(\mathrm{mod.}\ r)\). It is also easy to see that between \(u^{0}\) and \(u^\lambda\) no term is congruent to \(u^{0}\) modulo \(r\).

\textit{Second}, if the other three conditions also hold, namely if \(u^{\lambda+1}\equiv u^{\prime},\ t^\lambda\equiv t^{0},\ t^{\lambda+1}\equiv t^{\prime}\) as well, we clearly need only put \(\rho=\lambda\). If,
\SourceLeaf{200}
however, one or another of these conditions fails, I claim that we can certainly put \(\rho=2\lambda\). For equation~\([1]\) and the general formulas for \(t^e,u^e\) in the preceding article give
\[
t^{2\lambda}=\frac1m(t^\lambda t^\lambda+Du^\lambda u^\lambda)=\frac1m(mm+2Du^\lambda u^\lambda)
\]
and therefore
\[
\frac{t^{2\lambda}-t^{0}}{r}=\frac{2Du^\lambda u^\lambda}{mr}
\]
This quantity is an integer, since by hypothesis \(r\) divides \(u^\lambda\), and \(mm\) divides \(4D\), so all the more \(m\) divides \(2D\). --- Further, \(u^{2\lambda}=\frac2m t^\lambda u^\lambda\), and since
\[
4t^\lambda t^\lambda=4Du^\lambda u^\lambda+4mm
\]
which is therefore divisible by \(mm\), \(2t^\lambda\) is divisible by \(m\), so \(u^{2\lambda}\) is divisible by \(r\), or
\[
u^{2\lambda}\equiv u^{0}\ (\mathrm{mod.}\ r)
\]
Third, we find
\[
t^{2\lambda+1}=t^{\prime}+\frac{2Du^\lambda u^{\lambda+1}}{m}
\]
and since \(\frac{2Du^\lambda}{mr}\) is an integer for the same reason, we have
\[
t^{2\lambda+1}\equiv t^{\prime}\ (\mathrm{mod.}\ r)
\]
Finally, we find
\[
u^{2\lambda+1}=u^{\prime}+\frac{2t^{\lambda+1}u^\lambda}{m}
\]
and since \(2t^{\lambda+1}\) is divisible by \(m\), and \(u^\lambda\) by \(r\), we have
\[
u^{2\lambda+1}\equiv u^{\prime}\ (\mathrm{mod.}\ r).\quad \textit{This proves the claim.}
\]

We will see the use of the last two observations in what follows.

\Needspace{8\baselineskip}
\Article{202}
The special case of the problem, solving \(tt-Duu=1\), was already studied by the mathematicians of the preceding century. The very perceptive Fermat proposed this problem to the English analysts. Wallis names Brounker as the inventor of the solution he gives in \textit{Alg. Cap.}~98, \textit{Opp. T.}~II \textit{p.}~418 ff.; Ozanam names Fermat; and finally the distinguished Euler, who treats it in \textit{Comm. Petr.}~VI \textit{p.}~175, \textit{Comm. nov.}~XI \textit{p.}~28\HistoricalNote{*)}{In this paper the algorithm we presented in Article~27 is expressed in similar notation, which we neglected to mention there.}, \textit{Algebra P.}~II \textit{p.}~226, \textit{Opusc. An.}~I \textit{p.}~310, names Pell. This is why
\SourceLeaf{201}
some authors have called the problem \textit{Pell's problem}. All these solutions agree in substance with the one we obtain by choosing in Article~198 the reduced form in which \(a=1\). But no one before the distinguished La Grange rigorously\HistoricalNote{*)}{What Wallis offers for this purpose at the cited place, pp.~427, 428, carries no weight. His false reasoning consists in assuming, on p.~428, line~4, that for a given quantity \(p\) we can find integers \(a,z\) such that \(\frac{z}{a}\) is smaller than \(p\), with a shortfall smaller than the \textit{specified} one. This is certainly true when the \textit{specified} shortfall is \textit{a given quantity}, but not when it depends on \(a\) and \(z\), and so is variable, as happens in the present case.} proved that the operation they prescribe must eventually \textit{terminate}, or that the problem is always \textit{actually solvable}: \textit{Mélanges de la Soc. de Turin T.}~IV \textit{p.}~19, and more neatly in \textit{Hist. de l'Ac. de Berlin}, 1767, \textit{p.}~237. This investigation also appears in the \textit{supplements to Euler's Algebra}, already cited several times. Our method, however (based on entirely different principles and not restricted to \(m=1\)), usually offers several ways to reach the solution, since in Article~198 we can start from any other reduced form \((a,b,-a^{\prime})\).

\clearpage
%% ---- begin sections/fifth_section_203_205.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{203}
\textsc{Problem.} \textit{If the forms \(\Phi,\varphi\) are equivalent, give all transformations of one into the other.}

\textit{Solution.} When these forms are equivalent in only one way (\textit{i.e.}, either only properly or only improperly), find by Article~196 one transformation of \(\varphi\) into \(\Phi\), say \(\alpha,\beta,\gamma,\delta\). Clearly no transformations other than those similar to this one can exist. But when \(\varphi,\Phi\) are both properly and improperly equivalent, find two dissimilar transformations, \textit{i.e.}, one proper and one improper, say \(\alpha,\beta,\gamma,\delta\) and \(\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}\). Every other transformation will be similar to one or the other. So let the form \(\varphi\) be \((a,b,c)\), its determinant \(=D\), the greatest common divisor of \(a,2b,c\) be \(m\) (as throughout the preceding discussion), and let \(t,u\) range over all numbers satisfying \(tt-Duu=mm\). In the first case all transformations of \(\varphi\) into \(\Phi\) are contained in the first of the following formulas, I; in the second case, either in the first, I, or in the second, II.
\[
\begin{array}{@{}lll@{}}
\mathrm{I}\;\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&\frac1m(\alpha t-(\alpha b+\gamma c)u),&\frac1m(\beta t-(\beta b+\delta c)u)\\[1ex]
&\frac1m(\gamma t+(\alpha a+\gamma b)u),&\frac1m(\delta t+(\beta a+\delta b)u)\\[1.5ex]
\mathrm{II}\;\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&\frac1m(\alpha^{\prime}t-(\alpha^{\prime}b+\gamma^{\prime}c)u),&\frac1m(\beta^{\prime}t-(\beta^{\prime}b+\delta^{\prime}c)u)\\[1ex]
&\frac1m(\gamma^{\prime}t+(\alpha^{\prime}a+\gamma^{\prime}b)u),&\frac1m(\delta^{\prime}t+(\beta^{\prime}a+\delta^{\prime}b)u)
\end{array}
\]
\SourceLeaf{202}
\textit{Example.} - We seek all transformations of $(129,92,65)$ into $(42,59,81)$. In Article~195 we found that these are equivalent only improperly, and in the next article we obtained the improper transformation $-47,-56,73,87$ of the former into the latter. So all transformations of $(129,92,65)$ into $(42,59,81)$ are given by the formula
\[
-(47t+421u),\quad -(56t+503u).\quad 73t+653u,\quad 87t+780u
\]
where $t$, $u$ range over all numbers satisfying $tt-79uu=1$. These are given by
\[
\begin{aligned}
\pm t&=\tfrac12\bigl((80+9\sqrt{79})^e+(80-9\sqrt{79})^e\bigr)\\
\pm u&=\tfrac{1}{2\sqrt{79}}\bigl((80+9\sqrt{79})^e-(80-9\sqrt{79})^e\bigr)
\end{aligned}
\]
where $e$ takes all nonnegative integers.

\Needspace{8\baselineskip}
\Article{204}
Clearly, the general formula giving all transformations becomes \textit{simpler} as the initial transformation from which it is derived becomes simpler. Since we can choose which transformation to start from, we can often make the general formula simpler by deriving a simpler transformation from the formula first found, giving $t$, $u$ particular values, and then forming another formula from it. For \textit{example}, putting $t=80$, $u=-9$ in the formula found in the preceding article's example gives a simpler transformation than the one we started from, namely $29,47,-37,-60$. From this we derive the general formula $29t-263u$, $47t-424u$, $-37t+337u$, $-60t+543u$. So once we have obtained a general formula by the preceding rules, we can try giving $t$, $u$ particular values $\pm t^{\prime},\pm u^{\prime};\ \pm t^{\prime\prime},\pm u^{\prime\prime}$ etc., to see whether we get a simpler transformation than the one from which the formula was derived. If so, we can derive a simpler formula from that transformation. --- Some freedom remains in judging simplicity. If it were worth the effort, we could put this on a fixed footing, and also assign \textit{bounds} in the sequence $t^{\prime},u^{\prime};\ t^{\prime\prime},u^{\prime\prime}$ etc. beyond which the transformations become continually less simple. We would then need to try only those within the bounds, without going further. But with the methods we have given, the simplest transformation usually appears either at
\SourceLeaf{203}
once or on taking $t$, $u$ to have the values $\pm t^{\prime},\pm u^{\prime}$. So to keep this account brief, we leave out this investigation.

\Needspace{8\baselineskip}
\Article{205}
\textsc{Problem.} \textit{Find all representations of a given number $M$ by a given formula $axx+2bxy+cyy$, with positive nonsquare determinant $=D$.}

\textit{Solution.} First we observe that finding representations in values of $x$, $y$ that are not relatively prime can be reduced to the case of relatively prime values of the indeterminates, in exactly the same way as above for forms with negative determinant (Article~181). So it would be unnecessary to repeat this here. For representations in relatively prime values of $x,y$ to be possible, $D$ must be a quadratic residue of $M$. If all values of the expression $\sqrt D\;(\mathrm{mod.}\,M)$ are $N,-N,N^{\prime},-N^{\prime},N^{\prime\prime},-N^{\prime\prime}$ etc. (which we may take so that none is $>\tfrac12M$), every representation of $M$ by the given form belongs to one of these values. We must therefore first find these values, and then investigate the representations belonging to each in turn. There are no representations belonging to $N$ unless the forms $(a,b,c)$ and $(M,N,\frac{NN-D}{M})$ are properly equivalent. If they are, find any proper transformation of the former into the latter, say $\alpha,\beta,\gamma,\delta$. We then have the representation of $M$ by $(a,b,c)$ belonging to $N$, namely $x=\alpha$, $y=\gamma$, and all representations belonging to this value are given by
\[
x=\tfrac1m\bigl(\alpha t-(\alpha b+\gamma c)u\bigr),\qquad
y=\tfrac1m\bigl(\gamma t+(\alpha a+\gamma b)u\bigr)
\]
where $m$ denotes the greatest common divisor of $a,2b,c$, and $t$, $u$ range over all numbers satisfying $tt-Duu=mm$. --- Clearly this general formula becomes simpler as the transformation $\alpha,\beta,\gamma,\delta$ from which it is derived becomes simpler. So it is useful first to find the simplest transformation of $(a,b,c)$ into $(M,N,\frac{NN-D}{M})$, as in the preceding article, and derive the formula from it. --- In exactly the same way, general formulas give the representations belonging to the remaining values $-N,N^{\prime},-N^{\prime}$ etc., if there are any.

\textit{Example.} We seek all representations of $585$ by the formula
\SourceLeaf{204}
$42xx+62xy+21yy$. For representations in values of $x$, $y$ that are not relatively prime, it is immediately clear that the only possible ones have greatest common divisor of $x$, $y$ equal to $3$, since $585$ is divisible by only one square, $9$. So once we have found all representations of $\frac{585}{9}$, \textit{i.e.}, $65$, by the form $42x^{\prime}x^{\prime}+62x^{\prime}y^{\prime}+21y^{\prime}y^{\prime}$, in which $x^{\prime}$ is relatively prime to $y^{\prime}$, all representations of $585$ by $42xx+62xy+21yy$ in which $x$ is not relatively prime to $y$ follow by putting $x=3x^{\prime}$, $y=3y^{\prime}$. The values of $\sqrt{79}\;(\mathrm{mod.}\,65)$ are $\pm12,\pm27$. A representation of $65$ belonging to $-12$ is $x^{\prime}=2$, $y^{\prime}=-1$. So all representations of $65$ belonging to this value are given by $x^{\prime}=2t-41u$, $y^{\prime}=-t+53u$, and all representations of $585$ arising \textit{from these} by $x=6t-123u$, $y=-3t+159u$. In the same way we find the general formula giving all representations of $65$ belonging to $+12$, namely $x^{\prime}=22t-199u$, $y^{\prime}=-23t+211u$; and the formula containing all representations of $585$ arising from these, $x=66t-597u$, $y^{\prime}=-69t+633u$. For the values $+27$ and $-27$, however, there is no representation of $65$. --- To find the representations of $585$ in relatively prime values of $x$, $y$, we must first find the values of $\sqrt{79}\;(\mathrm{mod.}\,585)$, which are $\pm77,\pm103,\pm157,\pm248$. No representation is found to belong to $\pm77,\pm103,\pm248$. But to $-157$ belongs the representation $x=3$, $y=1$, from which we derive the general formula giving all representations belonging to this value, $x=3t-114u$, $y=t+157u$. Similarly, we find the representation belonging to $+157$, namely $x=83$, $y=-87$, and the formula containing all similar representations, $x=83t-746u$, $y=-87t+789u$. So we have four general formulas containing all representations of $585$ by $42xx+62xy+21yy$:
\[
\begin{aligned}
x&=6t-123u&\qquad y&=-3t+159u\\
x&=66t-597u& y&=-69t+633u\\
x&=3t-114u& y&=t+157u\\
x&=83t-746u& y&=-87t+789u
\end{aligned}
\]
where $t,u$ range over all integers satisfying $tt-79uu=1$.

To keep this account brief, we will not dwell on special applications of the preceding investigations into forms with positive nonsquare deter\SourceLeaf{205}minant. Anyone can work these out without difficulty, along the lines of Articles~176, 182. We turn at once to forms with positive square determinant, the only ones left to consider.

\clearpage
%% ---- begin sections/fifth_section_206_207.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}
\textit{Forms with square determinant.}
\end{center}

\Needspace{8\baselineskip}
\Article{206}
\textsc{Problem.} \textit{Given a form $(a,b,c)$ with square determinant $hh$, where $h$ denotes its positive root, find a properly equivalent form $(A,B,C)$ in which $A$ lies between $0$ and $2h-1$, inclusive, $B$ $=h$, and $C=0$.}

\textit{Solution.} I. Since $hh=bb-ac$, we have $(h-b):a=c:-(h+b)$. Let $\beta:\delta$ be an equal ratio, with $\beta$ relatively prime to $\delta$, and determine $\alpha$, $\gamma$ so that $\alpha\delta-\beta\gamma=1$, which is possible. Let the substitution $\alpha,\beta,\gamma,\delta$ take $(a,b,c)$ into $(a^{\prime},b^{\prime},c^{\prime})$, which is therefore properly equivalent to it. We have
\[
\begin{aligned}
b^{\prime}&=a\alpha\beta+b(\alpha\delta+\beta\gamma)+c\gamma\delta\\
&=(h-b)\alpha\delta+b(\alpha\delta+\beta\gamma)-(h+b)\beta\gamma\\
&=h(\alpha\delta-\beta\gamma)=h\\
c^{\prime}&=a\beta\beta+2b\beta\delta+c\delta\delta\\
&=(h-b)\beta\delta+2b\beta\delta-(h+b)\beta\delta=0
\end{aligned}
\]
So if $a^{\prime}$ also already lies between $0$ and $2h-1$, the form $(a^{\prime},b^{\prime},c^{\prime})$ satisfies all the conditions.

II. But if $a^{\prime}$ lies outside the bounds $0$ and $2h-1$, let $A$ be the least positive residue of $a^{\prime}$ modulo $2h$, which clearly lies between these bounds, and put $A-a^{\prime}=2hk$. Then the form $(a^{\prime},b^{\prime},c^{\prime})$, \textit{i.e.}, $(a^{\prime},h,0)$, passes by the substitution $1,0,k,1$ into $(A,h,0)$, which is properly equivalent to $(a^{\prime},b^{\prime},c^{\prime})$, $(a,b,c)$ and satisfies all the conditions. --- Clearly the form $(a,b,c)$ passes into $(A,h,0)$ by the substitution $\alpha+\beta k,\beta,\gamma+\delta k,\delta$.

\textit{Example.} Let the given form be $(27,15,8)$, with determinant $=9$. Here $h=3$; the ratio in smallest terms equal to $-12:27=8:-18$ is $4:-9$. So putting $\beta=4$, $\delta=-9$, $\alpha=-1$, $\gamma=2$, the form $(a^{\prime},b^{\prime},c^{\prime})$ becomes $(-1,3,0)$, which passes into $(5,3,0)$ by the substitution $1,0,1,1$. This is therefore
\SourceLeaf{206}
the required form, and the given form passes into it by the proper substitution $3,4,-7,-9$.

We will call such forms $(A,B,C)$, in which $C=0$, $B=h$, and $A$ lies between $0$ and $2h-1$, \textit{reduced forms}. They must therefore be carefully distinguished from reduced forms with negative determinant or positive nonsquare determinant.

\Needspace{8\baselineskip}
\Article{207}
\textsc{Theorem.} \textit{Two reduced forms $(a,h,0)$, $(a^{\prime},h,0)$ that are not identical cannot be properly equivalent.}

\textit{Proof.} Suppose they are properly equivalent, and let the former pass into the latter by the proper substitution $\alpha,\beta,\gamma,\delta$. We then have four equations:
\begin{align*}
a\alpha\alpha+2h\alpha\gamma&=a^{\prime}\tag*{. . . . . . . . . [1]}\\
a\alpha\beta+h(\alpha\delta+\beta\gamma)&=h\tag*{. . . . . . . [2]}\\
a\beta\beta+2h\beta\delta&=0\tag*{. . . . . . . . . . [3]}\\
\alpha\delta-\beta\gamma&=1\tag*{. . . . . . . . . . . [4]}
\end{align*}
Multiplying the second equation by $\beta$, the third by $\alpha$, and subtracting gives $-h(\alpha\delta-\beta\gamma)\beta=\beta h$, or, by [4], $-\beta h=\beta h$, so we must have $\beta=0$. Thus [4] gives $\alpha\delta=1$ and $\alpha=\pm1$. Then [1] gives $a\pm2\gamma h=a^{\prime}$. This equation cannot hold unless $\gamma=0$ (since by hypothesis both $a$ and $a^{\prime}$ lie between $0$ and $2h-1$), \textit{i.e.}, unless $a=a^{\prime}$, or the forms $(a,h,0)$, $(a^{\prime},h,0)$ are identical, contrary to the hypothesis.

We can therefore easily solve the following problems, which caused much greater difficulty for nonsquare determinants.

I. \textit{Given two forms $F$, $F^{\prime}$ with the same square determinant, determine whether they are properly equivalent.} Find two reduced forms properly equivalent to $F$, $F^{\prime}$ respectively. If they are identical, the given forms are properly equivalent; otherwise they are not.

II. \textit{Under the same assumptions, determine whether they are improperly equivalent.} Let the form opposite to one of the given forms, \textit{e.g.}, $F$, be $G$. If it is properly equivalent to $F^{\prime}$, then $F$ and $F^{\prime}$ are improperly equivalent, and conversely.

\clearpage
%% ---- begin sections/fifth_section_208_211.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{208}
\textsc{Problem.} \textit{Given two properly equivalent forms $F$, $F^{\prime}$ with determinant $hh$, find a proper transformation of one into the other.}

\SourceLeaf{207}
\textit{Solution.} Let $F$ be properly equivalent to a reduced form $\Phi$, which, by hypothesis, is therefore also properly equivalent to $F^{\prime}$. By Article~206, find a proper transformation of $F$ into $\Phi$, say $\alpha,\beta,\gamma,\delta$, and also a proper transformation of $F^{\prime}$ into $\Phi$, say $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$. Then $\Phi$ passes into $F^{\prime}$ by the proper substitution $\delta^{\prime},-\beta^{\prime},-\gamma^{\prime},\alpha^{\prime}$, and so $F$ passes into $F^{\prime}$ by the proper substitution
\[
\alpha\delta^{\prime}-\beta\gamma^{\prime},\quad\beta\alpha^{\prime}-\alpha\beta^{\prime},\quad
\gamma\delta^{\prime}-\delta\gamma^{\prime},\quad\delta\alpha^{\prime}-\gamma\beta^{\prime}
\]

It is useful to develop another formula for this transformation of $F$ into $F^{\prime}$, for which we need not even know the reduced form $\Phi$ itself. Let
\[
F\text{ be }(a,b,c),\quad F^{\prime}=(a^{\prime},b^{\prime},c^{\prime}),\quad\Phi=(A,h,0)
\]
Since the ratio in smallest terms equal to $h-b:a$ or $c:-(h+b)$ is $\beta:\delta$, we easily see that $\frac{h-b}{\beta}=\frac a\delta$ is an \textit{integer}; call it $f$. Likewise, $\frac c\beta=\frac{-h-b}{\delta}$ is an integer; put it $=g$. We have
\[
\begin{gathered}A=a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma\quad\text{so}\\
\beta A=a\alpha\alpha\beta+2b\alpha\beta\gamma+c\beta\gamma\gamma\end{gathered}
\]
or, substituting for $a\beta$ the value $\delta(h-b)$, and for $c$ the value $\beta g$,
\[
\beta A=\alpha\alpha\delta h+b(2\beta\gamma-\alpha\delta)\alpha+\beta\beta\gamma\gamma g
\]
or, since $b=-h-\delta g$,
\[
\beta A=2\alpha(\alpha\delta-\beta\gamma)h+(\alpha\delta-\beta\gamma)^2g=2\alpha h+g
\]
Similarly,
\[
\begin{aligned}
\delta A&=a\alpha\alpha\delta+2b\alpha\gamma\delta+c\gamma\gamma\delta\\
&=\alpha\alpha\delta\delta f+b(2\alpha\delta-\beta\gamma)\gamma-\beta\gamma\gamma h\\
&=(\alpha\delta-\beta\gamma)^2f+2\gamma(\alpha\delta-\beta\gamma)h=2\gamma h+f
\end{aligned}
\]
So
\[
\alpha=\tfrac{\beta A-g}{2h},\qquad\gamma=\tfrac{\delta A-f}{2h}
\]
In exactly the same way, putting
\[
\frac{h-b^{\prime}}{\beta^{\prime}}=\frac{a^{\prime}}{\delta^{\prime}}=f^{\prime},\qquad
\frac{c^{\prime}}{\beta^{\prime}}=\frac{-h-b^{\prime}}{\delta^{\prime}}=g^{\prime}
\]
gives
\[
\alpha^{\prime}=\tfrac{\beta^{\prime} A-g^{\prime}}{2h},\qquad\gamma^{\prime}=\tfrac{\delta^{\prime} A-f^{\prime}}{2h}
\]
\SourceLeaf{208}
Substituting these values of $\alpha,\gamma,\alpha^{\prime},\gamma^{\prime}$ into the formula just given for the transformation of $F$ into $F^{\prime}$ turns it into
\[
\tfrac{\beta f^{\prime}-\delta^{\prime}g}{2h},\quad
\tfrac{\beta^{\prime}g-\beta g^{\prime}}{2h},\quad
\tfrac{\delta f^{\prime}-\delta^{\prime}f}{2h},\quad
\tfrac{\beta^{\prime}f-\delta g^{\prime}}{2h}
\]
from which $A$ has disappeared entirely.

If two improperly equivalent forms $F$, $F^{\prime}$ are given and we seek an improper transformation of one into the other, let $G$ be the form opposite to $F$, and let a proper transformation of $G$ into $F^{\prime}$ be $\alpha,\beta,\gamma.\ \delta$. Then clearly $\alpha,\beta,-\gamma,-\delta$ is an improper transformation of $F$ into $F^{\prime}$.

Finally, if the given forms are both properly and improperly equivalent, we can clearly find two transformations in this way, one proper and one improper.

\Needspace{8\baselineskip}
\Article{209}
All that remains is to show how to derive all the other similar transformations from one transformation. This depends on solving the indeterminate equation $tt-hhuu=mm$, where $m$ denotes the greatest common divisor of $a,2b,c$, if $(a,b,c)$ is either of the equivalent forms. But this equation can always be solved in only two ways: either put $t=m$, $u=0$, or $t=-m$, $u=0$. For suppose there is another solution $t=T$, $u=U$, with $U$ not $=0$. Since $mm$ certainly divides $4hh$, we have $\frac{4TT}{mm}=\frac{4hhUU}{mm}+4$, and both $\frac{4TT}{mm}$ and $\frac{4hhUU}{mm}$ are integer squares. But we easily see that $4$ cannot be the difference of two integer squares unless the smaller square is $0$, \textit{i.e.}, $U=0$, contrary to the hypothesis. --- So if $F$ passes into $F^{\prime}$ by the substitution $\alpha,\beta,\gamma,\delta$, there is no other transformation similar to this one except $-\alpha,-\beta,-\gamma,-\delta$. If two forms are equivalent only properly, or only improperly, there are therefore only \textit{two} transformations. If they are both properly and improperly equivalent, there are \textit{four}, namely two proper and two improper.

\Needspace{8\baselineskip}
\Article{210}
\textsc{Theorem.} \textit{If two reduced forms $(a,h,0)$, $(a^{\prime},h,0)$ are improperly equivalent, then $aa^{\prime}\equiv mm\;(\mathit{mod.}\,2mh)$, where $m$ denotes the greatest common divisor of $a,2h$ or $a^{\prime},2h$. Conversely, if $a,2h;\ a^{\prime},2h$ have the same greatest common}
\SourceLeaf{209}
\textit{divisor $m$ and $aa^{\prime}\equiv mm\;(\mathit{mod.}\,2mh)$, then the forms $(a,h,0)$, $(a^{\prime},h,0)$ are improperly equivalent.}

\textit{Proof.} I. Let $(a,h,0)$ pass into $(a^{\prime},h,0)$ by the improper substitution $\alpha,\beta,\gamma,\delta$, so that we have four equations:
\begin{align*}
a\alpha\alpha+2h\alpha\gamma&=a^{\prime}\tag*{. . . . . . . . . . . . [1]}\\
a\alpha\beta+h(\alpha\delta+\beta\gamma)&=h\tag*{. . . . . . . . . . [2]}\\
a\beta\beta+2h\beta\delta&=0\tag*{. . . . . . . . . . . . [3]}\\
\alpha\delta-\beta\gamma&=-1\tag*{. . . . . . . . . . . . . [4]}
\end{align*}
Multiplying [4] by $h$ and subtracting it from [2], which we write as $[2]-h[4]$, gives
\begin{equation*}
(a\alpha+2h\gamma)\beta=2h\tag*{. . . . . . . . . . . . [5]}
\end{equation*}
Similarly, from $\gamma\delta[2]-\gamma\gamma[3]-(a+a\beta\gamma+h\gamma\delta)[4]$, after removing the terms that cancel, we get
\begin{equation*}
-a\alpha\delta=a+2h\gamma\delta,\quad\text{or}\quad -(a\alpha+2h\gamma)\delta=a\tag*{. . [6]}
\end{equation*}
Finally, we get $a[1]\ldots a\alpha(a\alpha+2h\gamma)=aa^{\prime}$, or
\[
(a\alpha+2h\gamma)^2-aa^{\prime}=2h\gamma(a\alpha+2h\gamma)
\]
or
\begin{equation*}
(a\alpha+2h\gamma)^2\equiv aa^{\prime}\;(\mathrm{mod.}\,2h(a\alpha+2h\gamma))\tag*{. . . . . [7]}
\end{equation*}
Now [5] and [6] show that $a\alpha+2h\gamma$ divides $2h$ and $a$, and therefore also $m$, the greatest common divisor of $a,2h$. But clearly $m$ also divides $a\alpha+2h\gamma$. So $a\alpha+2h\gamma$ must be either $=+m$ or $=-m$. It follows at once from [7] that $mm\equiv aa^{\prime}\;(\mathrm{mod.}\,2mh)$. \textit{This proves the claim.}

II. If $a,2h;\ a^{\prime},2h$ have the same greatest common divisor $m$ and, in addition, $aa^{\prime}\equiv mm\;(\mathrm{mod.}\,2mh)$, then $\frac a m$, $\frac{2h}{m}$, $\frac{a^{\prime}}{m}$, $\frac{aa^{\prime}-mm}{2mh}$ are integers. It is easy to check that $(a,h,0)$ passes into $(a^{\prime},h,0)$ by the substitution $-\frac{a^{\prime}}{m},-\frac{2h}{m},\frac{aa^{\prime}-mm}{2mh},\frac a m$, and that this transformation is improper. So these forms are improperly equivalent. \textit{This proves the claim.}

From this we can also decide at once whether a given reduced form $(a,h,0)$ is improperly equivalent to itself. If $a,2h$ have greatest common divisor $m$, the required condition is $aa\equiv mm\;(\mathrm{mod.}\,2mh)$.

\SourceLeaf{210}
\Needspace{8\baselineskip}
\Article{211}
We obtain all reduced forms with given determinant $hh$ by substituting in the indefinite form $(A,h,0)$, for $A$, all numbers from $0$ to $2h-1$, inclusive. So there are $2h$ of them. Clearly all forms with determinant $hh$ can be divided into that many \textit{classes}, and these have the same properties we discussed above (Articles~175, 195) for classes of forms with negative determinant and positive nonsquare determinant. For example, all forms with determinant $25$ divide into ten classes, which can be distinguished by the reduced form in each. These reduced forms are $(0,5,0)$, $(1,5,0)$, $(2,5,0)$, $(5,5,0)$, $(8,5,0)$, $(9,5,0)$, which are also improperly equivalent to themselves; $(3,5,0)$, to which $(7,5,0)$ is improperly equivalent; and $(4,5,0)$, to which $(6,5,0)$ is improperly equivalent.

\clearpage
%% ---- begin sections/fifth_section_212.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{212}
\textsc{Problem.} \textit{Find all representations of a given number $M$ by a given form $axx+2bxy+cyy$ with determinant $hh$.}

We can solve this problem from the principles of Article~168 in exactly the same way as we showed above (Articles~180, 181, 205) for forms with negative determinant and positive nonsquare determinant. Since this involves no difficulty, it would be unnecessary to repeat it here. It is useful, however, to derive the solution from another principle specific to the present case.

Putting, as in Articles~206, 208,
\[
\begin{gathered}
h-b:a=c:-(h+b)=\beta:\delta\\
\frac{h-b}{\beta}=\frac a\delta=f;\quad
\frac c\beta=\frac{-h-b}{\delta}=g
\end{gathered}
\]
we can easily prove that the given form is the product of the factors $\delta x-\beta y$ and $fx-gy$. So every representation of $M$ by the given form gives a factorization of $M$ into two factors. If all divisors of $M$ are $d,d^{\prime},d^{\prime\prime}$ etc. (including $1$ and $M$, and taking each \textit{twice}, both positively and negatively), we clearly obtain all representations of $M$ by putting in turn
\[
\begin{aligned}
\delta x-\beta y&=d,&\quad fx-gy&=\frac M d\\
\delta x-\beta y&=d^{\prime},& fx-gy&=\frac M{d^{\prime}}\quad\text{etc.}
\end{aligned}
\]
finding the values of $x$, $y$ from these equations, and discarding the representations in which $x$
\SourceLeaf{211}
or $y$ has a fractional value. From the first two equations we clearly get
\[
x=\tfrac{\beta M-gdd}{(\beta f-\delta g)d}\quad\text{and}\quad
y=\tfrac{\delta M-fdd}{(\beta f-\delta g)d}
\]
These values are always \textit{determinate}, since $\beta f-\delta g=2h$, so the numerator is certainly not $=0$. --- We could have solved the other problems from the same principle, namely that every form with square determinant factors into two factors. But here too we preferred to use a method analogous to the one given above for forms with nonsquare determinant.

\textit{Example.} We seek all representations of $12$ by $3xx+4xy-7yy$. This factors into $x-y$ and $3x+7y$. All divisors of $12$ are $\pm1,2,3,4,6,12$. Putting $x-y=1$, $3x+7y=12$ gives $x=\frac{19}{10}$, $y=\frac9{10}$, which we must discard because they are fractional. In the same way the divisors $-1,\pm3,\pm4,\pm6,\pm12$ give unusable values. But the divisor $+2$ gives $x=2,y=0$, and $-2$ gives $x=-2$, $y=0$. So there are no representations beyond these two.

This method cannot be used if $M=0$. In that case all values of $x,y$ must clearly satisfy either $\delta x-\beta y=0$ or $fx-gy=0$. All solutions of the first equation are contained in the formula $x=\beta z$, $y=\delta z$, where $z$ ranges over all integers (since, as assumed, $\beta$, $\delta$ are relatively prime). Similarly, putting the greatest common divisor of $f,g$ $=m$, all solutions of the second equation are given by $x=\frac{gz}{m},y=\frac{hz}{m}$. These two general formulas therefore contain all representations of $M$ in this case.

\begin{center}
\(\begin{matrix} *&\qquad&*\\[-0.8ex]&*&\end{matrix}\)
\end{center}

In the preceding discussion we have set out everything needed to recognize equivalence, find all transformations of forms, and find all representations of given numbers by given forms, so that there seems to be nothing more to ask for. All that remains is to show, given two forms that cannot be equivalent because their \textit{determinants are unequal}, how to decide whether one is contained in the other and, if so, how to find all transformations of the former into the latter.

\clearpage
%% ---- begin sections/fifth_section_213_214.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{212}
\Needspace{12\baselineskip}
\begin{center}
\textit{Forms contained in others but not equivalent to them.}
\end{center}

\Needspace{8\baselineskip}
\Article{213}
Above, in Articles~157, 158, we showed that if a form $f$ with determinant $D$ contains a form $F$ with determinant $E$ and passes into it by the substitution $\alpha,\beta,\gamma,\delta$, then $E=(\alpha\delta-\beta\gamma)^2D$. If $\alpha\delta-\beta\gamma=\pm1$, the form $f$ not only contains $F$ but is equivalent to it. So if $f$ contains $F$ without being equivalent to it, the quotient $\frac{E}{D}$ is an integer greater than 1. The problem we must now solve is therefore \textit{to decide whether a given form $f$ with determinant $D$ contains a given form $F$ with determinant $Dee$}, where $e$ is assumed to be a positive number greater than 1. We will do this by showing how to give a finite collection of forms contained in $f$, such that $F$, if contained in $f$, must be equivalent to one of them.

I. Let all the positive divisors of $e$ (including 1 and $e$) be $m,m^{\prime},m^{\prime\prime}$ etc., and let $e=mn=m^{\prime}n^{\prime}=m^{\prime\prime}n^{\prime\prime}$ etc. For brevity, denote the form into which $f$ passes by the proper substitution $m.\,0,0,n$ by $(m;0)$, the form into which $f$ passes by the proper substitution $m,1,0,n$ by $(m;1)$, etc., and generally the form into which $f$ passes by the proper substitution $m,k,0,n$ by $(m;k)$. Similarly, let $f$ pass by the proper substitution $m^{\prime},0,0,n^{\prime}$ into $(m^{\prime};0)$, by $m^{\prime},1,0,n^{\prime}$ into $(m^{\prime};1)$, etc., by $m^{\prime\prime},0,0,n^{\prime\prime}$ into $(m^{\prime\prime};0)$, and so on. All these forms are properly contained in $f$, and each has determinant $=Dee$. Denote the collection of all forms $(m;0)$, $(m;1)$, $(m;2)\ldotp\ldotp\ldotp\ldotp(m;m-1)$, $(m^{\prime};0)$, $(m^{\prime};1)\ldots(m^{\prime};m^{\prime}-1)$; $(m^{\prime\prime};0)$ etc., whose number is $m+m^{\prime}+m^{\prime\prime}+\text{etc.}$ and which are easily seen to be all distinct, by $\Omega$.

For \textit{example}, if the form $f$ is $(2,5,7)$ and $e=5$, then $\Omega$ contains the following six forms: $(1;0)$, $(5;0)$, $(5;1)$, $(5;2)$, $(5;3)$, $(5;4)$. Written out, these are $(2,25,175)$, $(50,25,7)$, $(50,35,19)$, $(50,45,35)$, $(50,55,55)$, $(50,65,79)$.

II. I now claim that if a form $F$ with determinant $Dee$ is properly contained in $f$, it must be properly equivalent to one of the forms $\Omega$. Suppose $f$ passes into $F$ by the proper substitution $\alpha,\beta,\gamma,\delta$. Then $\alpha\delta-\beta\gamma=e$. Let the greatest common divisor of $\gamma,\delta$ (which cannot both be 0), taken positively, be $=n$, and let $\frac{e}{n}=m$, which is clearly an
\SourceLeaf{213}
integer. Choose $g,h$ so that $\gamma g+\delta h=n$, and finally let $k$ be the least positive residue of $\alpha g+\beta h$ modulo $m$. Then $(m;k)$, which clearly belongs to $\Omega$, is properly equivalent to $F$, and passes into it by the proper substitution
\[
\frac{\gamma}{n}\cdot\frac{\alpha g+\beta h-k}{m}+h,\quad
\frac{\delta}{n}\cdot\frac{\alpha g+\beta h-k}{m}-g,\quad
\frac{\gamma}{n},\quad\frac{\delta}{n}
\]
For \textit{first}, these four numbers are clearly integers; \textit{second}, it is easy to check that the substitution is proper; \textit{third}, the form into which $(m;k)$ passes by this substitution is clearly the same as the one into which $f$\HistoricalNote{*)}{Since it passes by the substitution $m,k,0,n$ into $(m;k)$. See Article~159.} passes by the substitution
\[
m\left(\frac{\gamma}{n}\cdot\frac{\alpha g+\beta h-k}{m}+h\right)+\frac{k\gamma}{n},\quad
m\left(\frac{\delta}{n}\cdot\frac{\alpha g+\beta h-k}{m}-g\right)+\frac{k\delta}{n},\quad\gamma,\quad\delta
\]
or, since $mn=e=\alpha\delta-\beta\gamma$, and therefore $\beta\gamma+mn=\alpha\delta$, $\alpha\delta-mn=\beta\gamma$, by
\[
\frac{1}{n}(\alpha\gamma g+\alpha\delta h),\quad
\frac{1}{n}(\beta\gamma g+\beta\delta h),\quad\gamma,\quad\delta
\]
or finally, since $\gamma g+\delta h=n$, by $\alpha,\beta,\gamma,\delta$, \textit{i.e.}, by hypothesis, into $F$. So $(m;k)$ and $F$ are properly equivalent. \textit{This proves the claim.}

We can therefore always decide whether a given form $f$ with determinant $D$ properly contains a form $F$ with determinant $Dee$. To decide whether $f$ improperly contains $F$, we need only investigate whether the form opposite to $F$ is properly contained in $f$ (Article~159).

\Needspace{8\baselineskip}
\Article{214}
\textsc{Problem.} \textit{Given two forms, $f$ with determinant $D$ and $F$ with determinant $Dee$, the former properly containing the latter, give all proper transformations of $f$ into $F$.}

\textit{Solution.} Let $\Omega$ denote the same collection of forms as in the preceding article. Select from it all forms to which $F$ is properly equivalent; let them be $\Phi,\Phi^{\prime},\Phi^{\prime\prime}$ etc. Each of these forms gives proper transformations of $f$ into $F$ in the following way, different forms giving different transformations (\textit{i.e.}, each gives distinct ones), and all together giving all of them (\textit{i.e.}, there is no proper transformation of $f$ into $F$ that is not supplied by one of the forms $\Phi,\Phi^{\prime}$ etc.). Since the method is the same for all forms $\Phi,\Phi^{\prime}$ etc., we will discuss just one.

\SourceLeaf{214}
Let $\Phi$ be $(M;K)$, and $e=MN$, so that $f$ passes into $\Phi$ by the proper substitution $M,K,0,N$. Further, let all proper transformations of $\Phi$ into $F$ be denoted by $\mathfrak{a},\mathfrak{b},\mathfrak{c},\mathfrak{d}$. Then clearly $f$ passes into $\Phi$ by the proper substitution $M\mathfrak{a}+K\mathfrak{c},M\mathfrak{b}+K\mathfrak{d},N\mathfrak{c},N\mathfrak{d}$. In this way every proper transformation of $\Phi$ into $F$ gives a proper transformation of $f$ into $F$. --- Treat the remaining forms $\Phi^{\prime},\Phi^{\prime\prime}$ etc. in the same way: each of their proper transformations into $F$ gives a proper transformation of $f$ into $F$.

To see that this solution is complete in every respect, we must show:

I. \textit{This gives all possible proper transformations of $f$ into $F$.} Let any proper transformation of $f$ into $F$ be $\alpha,\beta,\gamma,\delta$. As in II of the preceding article, let $n$ be the greatest common divisor of $\gamma,\delta$, and determine $m,g,h,k$ as there. Then $(m;k)$ is among the forms $\Phi,\Phi^{\prime}$ etc., and
\[
\frac{\gamma}{n}\cdot\frac{\alpha g+\beta h-k}{m}+h,\quad
\frac{\delta}{n}\cdot\frac{\alpha g+\beta h-k}{m}-g,\quad
\frac{\gamma}{n},\quad\frac{\delta}{n}
\]
is one of its proper transformations into $F$. From this the rule just given produces the transformation $\alpha,\beta,\gamma,\delta$. All this was proved in the preceding article.

\Needspace{26\baselineskip}
II. \textit{All transformations obtained in this way are distinct; none is obtained twice.} It is easy to see that different transformations of the same form $\Phi$ or $\Phi^{\prime}$ etc. into $F$ cannot produce the same transformation of $f$ into $F$. To prove that different forms, \textit{e.g.}, $\Phi$ and $\Phi^{\prime}$, also cannot give the same transformation, we argue as follows. Suppose the proper transformation $\alpha,\beta,\gamma,\delta$ of $f$ into $F$ is obtained \textit{both} from the proper transformation $\mathfrak{a},\mathfrak{b},\mathfrak{c},\mathfrak{d}$ of $\Phi$ into $F$ \textit{and} from the proper transformation $\mathfrak{a}^{\prime},\mathfrak{b}^{\prime},\mathfrak{c}^{\prime},\mathfrak{d}^{\prime}$ of $\Phi^{\prime}$ into $F$. Let $\Phi=(M;K)$, $\Phi^{\prime}=(M^{\prime};K^{\prime})$, $e=MN=M^{\prime}N^{\prime}$. Then we have the equations
\begin{align*}
\alpha&=M\mathfrak{a}+K\mathfrak{c}=M^{\prime}\mathfrak{a}^{\prime}+K^{\prime}\mathfrak{c}^{\prime} \tag*{. . . . . . . [1]}\\
\beta&=M\mathfrak{b}+K\mathfrak{d}=M^{\prime}\mathfrak{b}^{\prime}+K^{\prime}\mathfrak{d}^{\prime} \tag*{. . . . . . . [2]}\\
\gamma&=N\mathfrak{c}=N^{\prime}\mathfrak{c}^{\prime} \tag*{. . . . . . . . . . . . . [3]}
\\
\SourceLeaf{215}\delta&=N\mathfrak{d}=N^{\prime}\mathfrak{d}^{\prime} \tag*{. . . . . . . . . . . . . [4]}\\
\mathfrak{a}\mathfrak{d}-\mathfrak{b}\mathfrak{c}&=\mathfrak{a}^{\prime}\mathfrak{d}^{\prime}-\mathfrak{b}^{\prime}\mathfrak{c}^{\prime}=1 \tag*{. . . . . . . . . [5]}
\end{align*}
From $\mathfrak{a}[4]-\mathfrak{b}[3]$, with the help of equation [5], we get $N=N^{\prime}(\mathfrak{a}\mathfrak{d}^{\prime}-\mathfrak{b}\mathfrak{c}^{\prime})$, so $N^{\prime}$ divides $N$. Similarly, $\mathfrak{a}^{\prime}[4]-\mathfrak{b}^{\prime}[3]$ gives $N(\mathfrak{a}^{\prime}\mathfrak{d}-\mathfrak{b}^{\prime}\mathfrak{c})=N^{\prime}$, so $N$ divides $N^{\prime}$. Since both $N$ and $N^{\prime}$ are assumed positive, we must have $N=N^{\prime}$ and $M=M^{\prime}$, and then [3] and [4] give $\mathfrak{c}=\mathfrak{c}^{\prime}$, $\mathfrak{d}=\mathfrak{d}^{\prime}$. Further, $\mathfrak{a}[2]-\mathfrak{b}[1]$ gives
\[
K=M^{\prime}(\mathfrak{a}\mathfrak{b}^{\prime}-\mathfrak{b}\mathfrak{a}^{\prime})+K^{\prime}(\mathfrak{a}\mathfrak{d}^{\prime}-\mathfrak{b}\mathfrak{c}^{\prime})=M(\mathfrak{a}\mathfrak{b}^{\prime}-\mathfrak{b}\mathfrak{a}^{\prime})+K^{\prime}
\]
so $K\equiv K^{\prime}\;(\mathrm{mod.}\,M)$. This can hold only if $K=K^{\prime}$, since both $K$ and $K^{\prime}$ lie between 0 and $M-1$. So the forms $\Phi,\Phi^{\prime}$ are not distinct, contrary to the hypothesis.

Clearly, if $D$ is negative or a positive square, this method lets us actually find all proper transformations of $f$ into $F$. But if $D$ is positive and nonsquare, we can give general formulas containing all proper transformations, of which there are infinitely many.

Finally, if $F$ is improperly contained in $f$, the method given lets us easily obtain all improper transformations of the former into the latter. Namely, suppose $\alpha,\beta,\gamma,\delta$ denote all proper transformations of $f$ into the form opposite to $F$. Then all improper transformations of $f$ into $F$ are given by $\alpha,-\beta,\gamma,-\delta$.

\textit{Example.} We seek all transformations of $(2,5,7)$ into $(275,0,-1)$, which is both properly and improperly contained in the former. We gave the collection $\Omega$ for this case in the preceding article. Investigation shows that both $(5;1)$ and $(5;4)$ are properly equivalent to $(275,0,-1)$. By the theory developed above, all proper transformations of $(5;1)$, \textit{i.e.}, $(50,35,19)$, into $(275,0,-1)$ are found to be contained in the general formula
\[
16t-275u,\quad -t+16u,\quad -15t+275u,\quad t-15u
\]
where $t,u$ range over all integers satisfying $tt-275uu=1$.
\SourceLeaf{216}
So all proper transformations of $(2,5,7)$ into $(275,0,-1)$ arising from these are contained in the general formula
\[
65t-1100u,\quad -4t+65u,\quad -15t+275u,\quad t-15u
\]
Similarly, all proper transformations of $(5,4)$, \textit{i.e.}, $(50,65,79)$, into $(275,0,-1)$ are contained in the general formula
\[
14t+275u,\quad t+14u,\quad -15t-275u,\quad -t-15u
\]
and so all proper transformations of $(2,5,7)$ into $(275,0,-1)$ arising from these are contained in
\[
10t+275u,\quad t+10u,\quad -15t-275u,\quad -t-15u
\]
These two formulas therefore contain all the required proper transformations\HistoricalNote{*)}{All proper transformations are given more elegantly by the formula
\[
10t+55u,\quad t+2u,\quad -15t-55u,\quad -t-3u
\]
where $t,u$ range over all integers satisfying $tt-11uu=1$.}. --- In the same way we find that all improper transformations of $(2,5,7)$ into $(275,0,-1)$ are contained in the following two formulas:
\[
\text{(I)}\;\ldots\quad 65t-1100u,\quad 4t-65u,\quad -15t+275u,\quad -t+15u
\]
and
\[
\text{(II)}\;\ldots\quad 10t+275u,\quad -t-10u,\quad -15t-275u,\quad t+15u
\]

\clearpage
%% ---- begin sections/fifth_section_215.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}
\textit{Forms with determinant 0.}
\end{center}

\Needspace{8\baselineskip}
\Article{215}
So far we have excluded forms with determinant 0 from all our investigations. We must add a few things about them to make our theory complete in every respect. We have proved generally that if a form with determinant $D$ contains a form with determinant $D^{\prime}$, then $D^{\prime}$ is a multiple of $D$. So a form with determinant $=0$ clearly cannot contain any form whose determinant is not also $=0$. Only two problems therefore remain: $1^{\mathrm{o}}$ \textit{given two forms $f,F$, the latter with determinant 0, decide whether the former contains the latter, and if it does, give all transformations of the former into the latter;} $2^{\mathrm{o}}$ \textit{find all representations of a given number by a given form with determinant 0.} The first problem requires one
\SourceLeaf{217}
method when the determinant of the first form $f$ is also 0, and another when it is not 0. We will now set all this out.

I. First we observe that every form $axx+2bxy+cyy$ with determinant $bb-ac=0$ can be written as $m(gx+hy)^2$, where $g,h$ are relatively prime and $m$ is an integer. For let $m$ be the greatest common divisor of $a,c$, taken with the same sign as these numbers themselves (we easily see that they cannot have opposite signs). Then $\frac{a}{m},\frac{c}{m}$ are relatively prime nonnegative integers; their product is $=\frac{bb}{mm}$, \textit{i.e.}, a square, so they themselves are squares (Article~21). Let $\frac{a}{m}=gg$, $\frac{c}{m}=hh$. Then $g,h$ are also relatively prime, $gghh=\frac{bb}{mm}$, and $gh=\pm\frac{b}{m}$. Clearly, then,
\[
m(gx\pm hy)^2=axx+2bxy+cyy
\]

Now let two forms $f,F$ be given, both with determinant 0, and let
\[
f=m(gx+hy)^2,\quad F=M(GX+HY)^2
\]
where $g$ is relatively prime to $h$, and $G$ to $H$. I claim that if $f$ contains $F$, then $m$ either equals $M$ or at least divides $M$, and the quotient is a square. Conversely, if $\frac{M}{m}$ is an integer square, $F$ is contained in $f$. For suppose $f$ passes by the substitution
\[
x=\alpha X+\beta Y,\quad y=\gamma X+\delta Y
\]
into $F$. Then
\[
\frac{M}{m}(GX+HY)^2=((\alpha g+\gamma h)X+(\beta g+\delta h)Y)^2
\]
from which we easily get that $\frac{M}{m}$ is a square. Put it $=ee$. Then
\[
e(GX+HY)=\pm((\alpha g+\gamma h)X+(\beta g+\delta h)Y),\quad\text{\textit{i.e.}}
\]
\[
\pm eG=\alpha g+\gamma h,\quad\pm eH=\beta g+\delta h
\]
So if $\mathfrak{G},\mathfrak{H}$ are chosen so that $\mathfrak{G}G+\mathfrak{H}H=1$, we have
\[
\pm e=\mathfrak{G}(\alpha g+\gamma h)+\mathfrak{H}(\beta g+\delta h),\quad\text{so an \textit{integer.}\quad\textit{Q.E.D.}}
\]
Conversely, suppose $\frac{M}{m}$ is an integer square $=ee$. Then $f$ contains $F$. Namely, we can choose integers $\alpha,\beta,\gamma,\delta$ so that
\SourceLeaf{218}
\[
\alpha g+\gamma h=\pm eG,\quad \beta g+\delta h=\pm eH
\]
For choose integers $\mathfrak{g},\mathfrak{h}$ so that $\mathfrak{g}g+\mathfrak{h}h=1$. We satisfy these equations by putting
\[
\begin{aligned}
\alpha&=\pm eG\mathfrak{g}+hz, &\quad\gamma&=\pm eG\mathfrak{h}-gz\\
\beta&=\pm eH\mathfrak{g}+hz^{\prime}, &\quad\delta&=\pm eH\mathfrak{h}-gz^{\prime}
\end{aligned}
\]
whatever integer values we give $z,z^{\prime}$. So $F$ is contained in $f$. \textit{This proves the claim.} We also easily see that these formulas give all possible values of $\alpha,\beta,\gamma,\delta$, \textit{i.e.}, all transformations of $f$ into $F$, if $z,z^{\prime}$ range over all integers.

II. Given two forms $f=axx+2bxy+cyy$ with determinant not $=0$, and $F=M(GX+HY)^2$ with determinant $=0$ (where, as before, $G,H$ are relatively prime), I claim \textit{first} that if $f$ contains $F$, then $M$ can be represented by $f$; \textit{second}, if $M$ can be represented by $f$, then $F$ is contained in $f$; \textit{third}, if in this case all representations of $M$ by $f$ are given by $x=\xi,y=\upsilon$, then all transformations of $f$ into $F$ are given by $G\xi,H\zeta,G\upsilon,H\upsilon$. We prove all this as follows.

$1^{\mathrm{o}}$ Suppose $f$ passes into $F$ by the substitution $\alpha,\beta,\gamma,\delta$, and choose $\mathfrak{G},\mathfrak{H}$ so that $\mathfrak{G}G+\mathfrak{H}H=1$. Clearly, putting $x=\alpha\mathfrak{G}+\beta\mathfrak{H}$, $y=\gamma\mathfrak{G}+\delta\mathfrak{H}$ makes the value of $f$ equal to $M$, so $M$ is representable by $f$.

$2^{\mathrm{o}}$ Suppose $a\xi\xi+2b\xi\upsilon+c\upsilon\upsilon=M$. Clearly, by the substitution $G\xi,H\xi,G\upsilon,H\upsilon$, the form $f$ passes into $F$. To see that

$3^{\mathrm{o}}$ in this case the substitution $G\xi,H\zeta,G\upsilon,H\upsilon$ gives \textit{all} transformations of $f$ into $F$, if $\xi,\upsilon$ give all values of $x,y$ that make $f=M$, we argue as follows. Let $\alpha,\beta,\gamma,\delta$ be any transformation of $f$ into $F$, and, as before, $\mathfrak{G}G+\mathfrak{H}H=1$. Among the values of $x,y$ are then
\[
x=\alpha\mathfrak{G}+\beta\mathfrak{H},\quad y=\gamma\mathfrak{G}+\delta\mathfrak{H}
\]
which give the substitution
\SourceLeaf{219}
\[
G(\alpha\mathfrak{G}+\beta\mathfrak{H}),\quad H(\alpha\mathfrak{G}+\beta\mathfrak{H}),\quad G(\gamma\mathfrak{G}+\delta\mathfrak{H}),\quad H(\gamma\mathfrak{G}+\delta\mathfrak{H})
\]
or
\[
\begin{aligned}
&\alpha+\mathfrak{H}(\beta G-\alpha H), &\quad&\beta+\mathfrak{G}(\alpha H-\beta G)\\
&\gamma+\mathfrak{H}(\delta G-\gamma H), &&\delta+\mathfrak{G}(\gamma H-\delta G)
\end{aligned}
\]
But since
\[
\begin{aligned}a(\alpha X+\beta Y)^2+2b(\alpha X+\beta Y)(\gamma X+\delta Y)&{}\\
{}+c(\gamma X+\delta Y)^2&=M(GX+HY)^2\end{aligned}
\]
we have
\[
\begin{aligned}
a(\alpha\delta-\beta\gamma)^2&=M(\delta G-\gamma H)^2\\
c(\beta\gamma-\alpha\delta)^2&=M(\beta G-\alpha H)^2
\end{aligned}
\]
and therefore (since the determinant of $f$, multiplied by $(\alpha\delta-\beta\gamma)^2$, equals the determinant of $F$, \textit{i.e.}, $=0$, so that also $\alpha\delta-\beta\gamma=0$),
\[
\delta G-\gamma H=0,\quad \beta G-\alpha H=0
\]
The substitution thus becomes $\alpha,\beta,\gamma,\delta$, which shows that the formula given supplies \textit{all} transformations of $f$ into $F$.

III. It remains to show how to give all representations of a given number by a given form with determinant 0. Let the form be $m(gx+hy)^2$. Clearly the number must be divisible by $m$, and the quotient must be a square. If we put the given number $=mee$, then for the same values of $x,y$ that make $m(gx+hy)^2=mee$, clearly $gx+hy$ is either $=+e$ or $=-e$. So we obtain all representations by finding all integer solutions of the linear equations $gx+hy=e$, $gx+hy=-e$. These are known to be solvable, since $g,h$ are relatively prime, as assumed. Namely, if we choose $\mathfrak{g},\mathfrak{h}$ so that $\mathfrak{g}g+\mathfrak{h}h=1$, we satisfy the first equation by putting $x=\mathfrak{g}e+hz$, $y=\mathfrak{h}e-gz$, and the second by putting $x=-\mathfrak{g}e+hz$, $y=-\mathfrak{h}e-gz$, where $z$ is any integer. These formulas give \textit{all} integer values of $x,y$ if $z$ ranges over all integers.

\clearpage
%% ---- begin sections/fifth_section_216.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{220}
\Needspace{12\baselineskip}
\begin{center}
\textit{General solution in integers of all indeterminate equations of the second degree in two unknowns.}
\end{center}

As a finishing touch to these investigations, we add

\Needspace{8\baselineskip}
\Article{216}
\textsc{Problem.} \textit{Find all integer solutions of the general}\HistoricalNote{*)}{If an equation is given whose second, fourth or fifth coefficient is not even, multiplying it by 2 gives it the form assumed here.} \textit{indeterminate equation of the second degree in two unknowns}
\[
axx+2bxy+cyy+2dx+2ey+f=0
\]
\textit{(where $a,b,c$ etc. are any given integers).}

\textit{Solution.} In place of the unknowns $x,y$, introduce
\[
p=(bb-ac)x+be-cd\quad\text{and}\quad q=(bb-ac)y+bd-ae
\]
which are clearly always integers when $x,y$ are integers. This gives the equation
\[
app+2bpq+cqq+f(bb-ac)^2+(bb-ac)(aee-2bde+cdd)=0
\]
or, putting for brevity
\[
f(bb-ac)^2+(bb-ac)(aee-2bde+cdd)=-M
\]
the equation
\[
app+2bpq+cqq=M
\]
We have already shown how to find all solutions of this equation, \textit{i.e.}, all representations of $M$ by $(a,b,c)$. From each set of values of $p,q$, determine the corresponding values of $x,y$ by the equations
\[
x=\frac{p+cd-be}{bb-ac},\quad y=\frac{q+ae-bd}{bb-ac}
\]
We easily see that all these values satisfy the given equation, and that no integer values of $x,y$ are missed by this method. So if we discard the fractional values from all the values of $x,y$ obtained in this way, all the required solutions remain.

We make the following observations about this solution.

\SourceLeaf{221}
$1^{\mathrm{o}}$ If either $M$ cannot be represented by $(a,b,c)$, or no representation gives \textit{integer} values of $x,y$, then the equation has no integer solution.

$2^{\mathrm{o}}$ If the determinant of $(a,b,c)$, \textit{i.e.}, $bb-ac$, is negative, or is a positive square and at the same time $M$ is not $=0$, the number of representations of $M$ by $(a,b,c)$ is finite. So the number of all solutions of the given equation, if there are any, is also finite.

$3^{\mathrm{o}}$ If $bb-ac$ is positive and nonsquare, or is a square and at the same time $M=0$, then $M$, if it can be represented at all, can be represented in \textit{infinitely many different ways} by $(a,b,c)$. But it is impossible to find all these representations \textit{themselves} and try whether they give integer or fractional values of $x,y$. So we need a rule that lets us be \textit{certain} when no representation at all can give integer values of $x,y$ (for however many representations we \textit{try} in this case, without such a rule we would never reach certainty). If some representations give integer values of $x,y$ and others fractional values, we must show how to distinguish the latter from the former in advance, in general.

$4^{\mathrm{o}}$ If $bb-ac=0$, the values of $x,y$ cannot be determined at all by the preceding formulas. So we must find a \textit{special method} for this case.

\clearpage
%% ---- begin sections/fifth_section_217_221.tex (inlined; the line after its last line continues the line that input it)
\Article{217}
For the case where $bb-ac$ is a positive nonsquare number, we showed above that all representations of the number $M$ by the form $app+2bpq+cqq$ (if there are any at all) can be given by one or more formulas such as
\[
p=\tfrac{1}{m}(\mathfrak{A}t+\mathfrak{B}u),\quad q=\tfrac{1}{m}(\mathfrak{C}t+\mathfrak{D}u)
\]
where $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{D}$ denote given integers, $m$ the greatest common divisor of the numbers $a,2b,c$, and finally $t,u$ range over all integers satisfying the equation $tt-(bb-ac)uu=mm$. Since all values of $t,u$ can be taken both positively and negatively, we can replace each of those formulas by \textit{four} others:
\[
\begin{aligned}
p&=\tfrac{1}{m}(\mathfrak{A}t+\mathfrak{B}u), &\quad q&=\tfrac{1}{m}(\mathfrak{C}t+\mathfrak{D}u)\\
p&=\tfrac{1}{m}(\mathfrak{A}t-\mathfrak{B}u), &q&=\tfrac{1}{m}(\mathfrak{C}t-\mathfrak{D}u)
\end{aligned}
\]
\SourceLeaf{222}
\[
\begin{aligned}
p&=\tfrac{1}{m}(-\mathfrak{A}t+\mathfrak{B}u),&
q&=\tfrac{1}{m}(-\mathfrak{C}t+\mathfrak{D}u)\\
p&=-\tfrac{1}{m}(\mathfrak{A}t+\mathfrak{B}u),&
q&=-\tfrac{1}{m}(\mathfrak{C}t+\mathfrak{D}u)
\end{aligned}
\]
The total number of formulas is now four times as large as before, while $t$ and $u$ no longer stand for all numbers satisfying the equation $tt-(bb-ac)uu=mm$, but only the positive ones. We must therefore consider each of these forms separately and determine which values of $t$, $u$ give integer values of $x$, $y$.

The formula
\[
p=\tfrac{1}{m}(\mathfrak{A}t+\mathfrak{B}u),\quad
q=\tfrac{1}{m}(\mathfrak{C}t+\mathfrak{D}u)\qquad .\ .\ .\ .\ [1]
\]
gives the following values of $x$, $y$:
\[
x=\frac{\mathfrak{A}t+\mathfrak{B}u+mcd-mbe}{m(bb-ac)},\quad
y=\frac{\mathfrak{C}t+\mathfrak{D}u+mae-mbd}{m(bb-ac)}
\]
But we showed above that all (positive) values of $t$ form a recurrent sequence $t^{0},t^{\prime},t^{\prime\prime}$ etc., and that the corresponding values of $u$ likewise form a recurrent sequence $u^{0},u^{\prime},u^{\prime\prime}$ etc.; also, that we can specify a number $\rho$ such that, for any given modulus,
\[
t^\rho\equiv t^{0},\quad t^{\rho+1}\equiv t^{\prime},\quad t^{\rho+2}\equiv t^{\prime\prime}\ \text{etc.},\quad
u^\rho\equiv u^{0},\quad u^{\rho+1}\equiv u^{\prime}\ \text{etc.}
\]
We take the number $m(bb-ac)$ as this modulus. For brevity, we denote the values of $x$, $y$ obtained by setting $t=t^{0}$, $u=u^{0}$, to which we assign the index $0$, by $x^{0},y^{0}$; similarly, those obtained by setting $t=t^{\prime}$, $u=u^{\prime}$, by $x^{\prime},y^{\prime}$, to which we assign the index $1$, etc. It is then easy to see that if $x^h,y^h$ are integers and $\rho$ is correctly determined, then $x^{h+\rho},y^{h+\rho}$, as well as $x^{h+2\rho},y^{h+2\rho}$ and, in general, $x^{h+k\rho},y^{h+k\rho}$, will also be integers. Conversely, if $x^h$ or $y^h$ is fractional, then $x^{h+k\rho}$ or $y^{h+k\rho}$, respectively, will also be fractional. We readily conclude that if we work out the values of $x$, $y$ with indices $0,1,2\,.\,.\,.\,.\,\rho-1$, and for none of these indices are \textit{both} $x$ \textit{and} $y$ integers, then there is no index at all for which both $x$ and $y$ take integer values. In that case, no integer values of $x$, $y$ can be derived from formula [1]. But if some of those indices, say $\mu,\mu^{\prime},\mu^{\prime\prime}$ etc., correspond to integer values of $x$, $y$, then all integer values of $x$, $y$ that can be obtained from formula [1] are those whose indices are contained in one of the formulas $\mu+k\rho,\ \mu^{\prime}+k\rho,$
\SourceLeaf{223}
$\mu^{\prime\prime}+k\rho$ etc., where $k$ ranges over all positive integers, including zero.

The remaining formulas containing the values of $p$, $q$ must be treated in exactly the same way. If none of these formulas were to yield integer values of $x$, $y$, the proposed equation could not be solved in integers at all. Whenever it is in fact solvable, however, all its integer solutions can be given by the rules set out above.

\Needspace{8\baselineskip}
\Article{218}
When $bb-ac$ is a square number and $M=0$, all values of $p$, $q$ are contained in two formulas of the kind $p=\mathfrak{A}z$, $q=\mathfrak{B}z$; $p=\mathfrak{A}^{\prime}z$, $q=\mathfrak{B}^{\prime}z$, where $z$ ranges over all integers, while $\mathfrak{A},\mathfrak{B},\mathfrak{A}^{\prime},\mathfrak{B}^{\prime}$ are given integers, the first and second being relatively prime, and likewise the third and fourth (Article 212). Thus all integer values of $x$, $y$ arising from the first formula are contained in formula [1]
\[
x=\frac{\mathfrak{A}z+cd-be}{bb-ac},\quad
y=\frac{\mathfrak{B}z+ae-bd}{bb-ac}
\]
and all the remaining ones arising from the second formula in this formula [2]:
\[
x=\frac{\mathfrak{A}^{\prime}z+cd-be}{bb-ac},\quad
y=\frac{\mathfrak{B}^{\prime}z+ae-bd}{bb-ac}
\]
But since either formula can also give fractional values (unless $bb-ac=1$), we must separate, in each formula, the values of $z$ that make both $x$ and $y$ integers from the others. It is enough, however, to consider the first formula alone, since exactly the same method applies to the other.

Since $\mathfrak{A}$, $\mathfrak{B}$ are relatively prime, we can determine two numbers $\mathfrak{a}$, $\mathfrak{b}$ such that $\mathfrak{a}\mathfrak{A}+\mathfrak{b}\mathfrak{B}=1$. This gives
\[
(\mathfrak{a}x+\mathfrak{b}y)(bb-ac)=z+\mathfrak{a}(cd-be)+\mathfrak{b}(ae-bd)
\]
so it is immediately clear that all values of $z$ capable of producing integer values of $x$, $y$ must be congruent to the number $\mathfrak{a}(be-cd)+\mathfrak{b}(bd-ae)$ modulo $bb-ac$, or be contained in the formula $(bb-ac)z^{\prime}+\mathfrak{a}(be-cd)+\mathfrak{b}(bd-ae)$, where $z^{\prime}$ ranges over all integers. From this we easily obtain, in place of formula [1], the following:
\SourceLeaf{224}
\[
\begin{aligned}
x&=\mathfrak{A}z^{\prime}+\mathfrak{b}\times\frac{\mathfrak{A}(bd-ae)-\mathfrak{B}(be-cd)}{bb-ac}\\
y&=\mathfrak{B}z^{\prime}-\mathfrak{a}\times\frac{\mathfrak{A}(bd-ae)-\mathfrak{B}(be-cd)}{bb-ac}
\end{aligned}
\]
It clearly gives, either for all values of $z^{\prime}$ or for none, integer values of $x,y$. The first case always occurs when $\mathfrak{A}(bd-ae)$ and $\mathfrak{B}(be-cd)$ are congruent modulo $bb-ac$, and the second when they are incongruent. --- Formula [2] must be treated in exactly the same way, separating its integer solutions (if it can give any) from the others.

\Needspace{8\baselineskip}
\Article{219}
When $bb-ac=0$, the form $axx+2bxy+cyy$ can be written as $m(\alpha x+\beta y)^2$, where $m,\alpha,\beta$ are integers (Article 215). Set $\alpha x+\beta y=z$; the proposed equation becomes
\[
mzz+2dx+2ey+f=0
\]
and from this and $z=\alpha x+\beta y$ we obtain
\[
x=\frac{\beta mzz+2ez+\beta f}{2\alpha e-2\beta d},\quad
y=\frac{\alpha mzz+2dz+\alpha f}{2\beta d-2\alpha e}
\]
It is now clear that, unless $\alpha e=\beta d$ (a case we will consider separately in a moment), the values of $x$, $y$ derived from these formulas by giving $z$ any value satisfy the proposed equation. It remains only to show how to determine the values of $z$ that give integer values of $x$, $y$.

Since $\alpha x+\beta y=z$, only \textit{integer} values can be taken for $z$. Moreover, if some value of $z$ makes both $x$ and $y$ integers, all values of $z$ congruent to it modulo $2\alpha e-2\beta d$ clearly also produce integer values. So substitute for $z$ all integers from $0$ to $2\alpha e-2\beta d-1$ (when $\alpha e-\beta d$ is positive) or to $2\beta d-2\alpha e-1$ (when $\alpha e-\beta d$ is negative), inclusive. If none of these values makes both $x$ and $y$ integers, then no value of $z$ at all will produce integer values of $x,y$, and the proposed equation cannot be solved in integers. But if some of those values of $z$ give integer values of $x,y$, say $\zeta,\zeta^{\prime},\zeta^{\prime\prime}$ etc. (which can also be found by solving quadratic congruences using the principles of Section IV), \textit{all} solutions follow\SourceLeaf{225} by setting $z=(2\alpha e-2\beta d)v+\zeta$, $z=(2\alpha e-2\beta d)v+\zeta^{\prime}$ etc., where $v$ ranges over all integers.

\Needspace{8\baselineskip}
\Article{220}
For the excluded case where $\alpha e=\beta d$, we must find a separate method. Suppose $\alpha$, $\beta$ are relatively prime, as Article 215, I shows we may assume. Then $\frac{d}{\alpha}=\frac{e}{\beta}$ is an integer (Article 19), which we set $=h$. The proposed equation now takes the form
\[
(m\alpha x+m\beta y+h)^2-hh+mf=0
\]
and so clearly has no rational solution unless $hh-mf$ is a square number. Let $hh-mf=kk$; the following two equations are clearly equivalent to the proposed equation:
\[
m\alpha x+m\beta y+h+k=0,\quad\text{and}\quad
m\alpha x+m\beta y+h-k=0
\]
\textit{i.e.}, every solution of the proposed equation also satisfies one or the other of these equations, and conversely. The first equation clearly cannot be solved in integers unless $h+k$ is divisible by $m$, and similarly the second admits no integer solution unless $h-k$ is divisible by $m$. These conditions also suffice for the solvability of each equation (since $\alpha$, $\beta$ are assumed relatively prime), and all the solutions can be given by the known rules.

\Needspace{8\baselineskip}
\Article{221}
We illustrate the case considered in Article 217 (since it is the most difficult of all) by an example. Let the proposed equation be $xx+8xy+yy+2x-4y+1=0$. From this, by first introducing the other unknowns $p=15x-9$. $q=15y+6$, we derive the equation $pp+8pq+qq=-540$. All its integer solutions are found to be contained in the following four formulas:
\[
\begin{aligned}
p&=6t,&q&=-24t-90u\\
p&=6t,&q&=-24t+90u\\
p&=-6t,&q&=24t-90u\\
p&=-6t,&q&=24t+90u
\end{aligned}
\]
where $t$, $u$ range over all positive integers satisfying the equation
\SourceLeaf{226}
$tt-15uu=1$, which are contained in the formula
\[
\begin{aligned}
t&=\tfrac{1}{2}\bigl((4+\sqrt{15})^n+(4-\sqrt{15})^n\bigr)\\
u&=\frac{1}{2\sqrt{15}}\bigl((4+\sqrt{15})^n-(4-\sqrt{15})^n\bigr)
\end{aligned}
\]
when $n$ ranges over all positive integers (including zero). Thus all values of $x,y$ are contained in the following formulas:
\[
\begin{aligned}
x&=\tfrac{1}{5}(2t+3),&y&=-\tfrac{1}{5}(8t+30u+2)\\
x&=\tfrac{1}{5}(2t+3),&y&=-\tfrac{1}{5}(8t-30u+2)\\
x&=\tfrac{1}{5}(-2t+3),&y&=\tfrac{1}{5}(8t-30u-2)\\
x&=\tfrac{1}{5}(-2t+3),&y&=\tfrac{1}{5}(8t+30u-2)
\end{aligned}
\]
Applying our rules correctly, we find that to obtain \textit{integer} values, the first and second formulas require those values of $t,u$ that arise from an \textit{even} index $n$; the third and fourth require those obtained from an \textit{odd} $n$. --- The simplest solutions are $x=1,-1,-1$; $y=-2,0,12$, respectively.

We should also note that the solution of the problem explained in the preceding articles can usually be shortened by various devices, especially in excluding unusable solutions, \textit{i.e.}, those involving fractions. But to avoid going on too long, we have had to pass over these here.

\clearpage
%% ---- begin sections/fifth_section_222_225.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}
\textit{Historical remarks.}
\end{center}

\Needspace{8\baselineskip}
\Article{222}
Since several of the matters we have discussed so far have also been considered by other mathematicians, we cannot pass over their contributions in silence. The distinguished La Grange made general investigations into the \textit{equivalence of forms}, \textit{Nouv. M\'em. de l'Ac. de Berlin,} 1773 \textit{p.} 263 and 1775 \textit{p.} 323 ff. In particular, he showed that for any given determinant there is a finite number of forms such that every form with that determinant is equivalent to one of them, and so all forms with a given determinant can be divided into classes. Later, the celebrated Le Gendre discovered several elegant properties of this classification, mostly by induction from observed cases; we will give these below and support them with proofs. But no one had yet reached the distinction between proper and improper equivalence, whose usefulness is most apparent in the finer investigations.

The distinguished La Grange was the first to solve completely\SourceLeaf{227} the famous problem explained in Article 216 ff., \textit{Hist. de l'Ac. de Berlin,} 1767 \textit{p.} 165 and 1768 \textit{p.} 181 ff. A solution (but a less complete one) also appears in the \textit{Suppl. ad Euleri Algebram}, already cited several times. Earlier, the distinguished Euler had tackled the same subject, \textit{Comm. Petr. T.} VI \textit{p.} 175; \textit{Comm. Nov. T.} IX \textit{p.} 3; \textit{Ibid. T.} XVIII \textit{p.} 185 ff. But he always restricted his investigation to deriving other solutions from some solution he assumes already known; moreover, his methods can provide \textit{all} solutions in only a few cases (see La Grange, \textit{Hist. de l'Ac. de Berlin} 1767, \textit{p.} 237). Since the last of these three papers is later than La Grange's solution, which covers the problem in full generality and leaves nothing to be desired in this respect, Euler seems not yet to have known that solution at the time (Volume XVIII of the Commentaries belongs to the year 1773 and was published in 1774). Our solution, however (like everything else we have given so far in this section), rests on entirely different principles.

The relevant results given by others, Diophantus, Fermat, etc., concern very special cases. Since we have already mentioned above those that seemed particularly worth recording, we will refrain from listing everything individually.

\begin{center}
$\begin{array}{ccc}\ast&&\ast\\&\ast&\end{array}$
\end{center}

What we have set out so far about forms of the second degree should be regarded only as the first elements of this theory. As we pursued this investigation more closely, a vast field opened up before us; in what follows we will select from it those matters that seem especially worth attention. For this subject is so fertile that, for brevity, we must pass over in silence many other things we have already managed to discover; far more, without doubt, still lie hidden and await new efforts. At the start of these investigations, we should note at once that forms with determinant $0$ are excluded unless we state otherwise.

\Needspace{12\baselineskip}
\begin{center}
\textit{FURTHER INVESTIGATIONS INTO FORMS.}
\end{center}

\Needspace{12\baselineskip}
\begin{center}
\textit{Division of forms with a given determinant into classes.}
\end{center}

\Needspace{8\baselineskip}
\Article{223}
We have already shown above (Articles 175, 195, 211) that for any given integer $D$ (positive or negative), we can specify a finite number of forms $F,F^{\prime},F^{\prime\prime}$ etc. with determinant $D$, such that every form with determinant\SourceLeaf{228} $D$ is properly equivalent to one, and only one, of them. Thus all forms with determinant $D$ (of which there are infinitely many) can be \textit{classified} according to those forms: the collection of all forms properly equivalent to $F$ makes up the first class; those properly equivalent to $F^{\prime}$ make up the second, etc.

From each class of forms with a given determinant $D$, we can choose a form and regard it as a \textit{representative form} of the whole class. In itself, the choice of form from each class is entirely arbitrary, but we should always prefer one that seems to surpass the others in \textit{simplicity}. The simplicity of a form $(a,b,c)$ must clearly be judged from the size of the numbers $a,b,c$, and we may rightly call a form $(a^{\prime},b^{\prime},c^{\prime})$ less simple than $(a,b,c)$ if $a^{\prime}>a$, $b^{\prime}>b$, $c^{\prime}>c$. But this does not settle the matter completely: for \textit{example}, it remains our choice which of the forms $(17,0,-45)$, $(5,0,-153)$ we prefer to call simpler. Usually, however, it will be useful to follow this rule:

I. When the determinant $D$ is negative, take the reduced forms contained in the individual classes as their representative forms. If two reduced forms occur in the same class (which will be opposite, Article 172), take the one whose middle term is positive.

II. When the determinant $D$ is positive and nonsquare, work out the period of a reduced form contained in the proposed class. This period will contain either two ambiguous forms or none (Article 187).

1) In the first case, let the ambiguous forms be $(A,B,C)$, $(A^{\prime},B^{\prime},C^{\prime})$; let the least residues of the numbers $B,B^{\prime}$ modulo $A,A^{\prime}$ be $M,M^{\prime}$, respectively (these can be taken positively unless they are $=0$); finally, let $\frac{D-MM}{A}=N$, $\frac{D-M^{\prime}M^{\prime}}{A^{\prime}}=N^{\prime}$. With this done, take whichever of the forms $(A,M,-N)$, $(A^{\prime},M^{\prime},-N^{\prime})$ seems simplest as the representative form. In deciding this, prefer a form whose middle term is $=0$. If the middle term is $0$ in both or in neither, prefer the form with the smaller first term; and when the first terms are equal in size but opposite in sign, prefer the positive sign to the negative.

2) If there is no ambiguous form in the whole period, choose from all the forms of the period the one with the smallest first term, disregarding its sign\SourceLeaf{229}. If two forms occur in the same period with the same first term positive in one and negative in the other, prefer the former to the latter. Let this form be $(A,B,C)$, and derive from it, in the same way as in the preceding case, another form $(A,M,-N)$ (namely, by taking $M$ to be the absolutely least residue of $B$ modulo $A$, and setting $N=\frac{D-MM}{A}$). Take this last form as the representative.

If the same smallest first term $A$ happens to be shared by several forms of the period, treat all these forms in the way prescribed, and take as representative the resulting form whose middle term is as small as possible.

{\rightskip=0pt plus 2em Thus, for \textit{example}, for $D=305$ we have, among others, the period $(17,4,-17)$, $(-17,13,8)$, $(8,11,-23)$, $(-23,12,7)$, $(7,16,-7)$, $(-7,12,23)$, $(23,11,-8)$, $(-8,13,17)$. From it we first choose the form $(7,16,-7)$, and then derive from this the representative form $(7,2,-43)$.\par}

III. When the determinant is a positive square $=kk$, find the reduced form $(A,k,0)$ contained in the proposed class. If $A<k$ or $=k$, take this form itself as the representative. But if $A>k$, take in its place the form $(A-2k,k,0)$, whose first term will be negative but smaller than $k$.

\textit{Example.} In this way all forms with determinant $-235$ are divided into sixteen classes, whose representatives are $(1,0,235)$, $(2,1,118)$, $(4,1,59)$, $(4,-1,59)$, $(5,0,47)$, $(10,5,26)$, $(13,5,20)$, $(13,-5,20)$, and eight others differing from the preceding ones only in the signs of their outer terms: $(-1,0,-235)$, $(-2,1,-118)$ etc.

All forms with determinant $79$ fall into six classes, whose representatives are $(1,0,-79)$, $(3.\,1,-26)$, $(3,-1,-26)$, $(-1,0.\,79)$, $(-3,1,26)$, $-3.\,-1,26)$.

\Needspace{8\baselineskip}
\Article{224}
This classification therefore separates properly equivalent forms completely from the others. Two forms with the same determinant $D$, if they belong to the same class, will be properly equivalent. Any number representable by one can also be represented by the other; and if a number $M$ can be represented by the first form with relatively prime values of the indeterminates\SourceLeaf{230}, the same number can be represented by the other form in the same way, with both representations belonging to the same value of the expression $\sqrt{D}\ (\mathrm{mod.}\ M)$. But if two forms belong to different classes, they will not be properly equivalent. From the representability of a given number by one, we cannot infer its representability by the other. On the contrary, if the number $M$ can be represented by one with relatively prime values of the indeterminates, we are immediately certain that there is no similar representation of the same number by the other form belonging to the same value of the expression $\sqrt{D}(\mathrm{mod.}\ M)$ (see Articles 167, 168).

On the other hand, two forms $F,F^{\prime}$ from different classes $K,K^{\prime}$ can indeed be improperly equivalent. In this case, \textit{every} form from one class will be improperly equivalent to \textit{every} form from the other. Every form from $K$ will have its opposite in $K^{\prime}$, and the classes $K,K^{\prime}$ themselves will be called \textit{opposite}. Thus in the first example of the preceding article, the third class of forms with determinant $-235$ is opposite to the fourth, and the seventh to the eighth; in the second example, the second class is opposite to the third, and the fifth to the sixth. So, given any two forms from opposite classes, every number $M$ representable by one is also representable by the other. If one representation uses relatively prime values of the indeterminates, the other can do so too, but these two representations belong to opposite values of the expression $\sqrt{D}\ (\mathrm{mod.}\ M)$. --- The rules given above for choosing representative forms are arranged so that opposite classes always receive opposite representative forms.

Finally, there are also classes \textit{opposite to themselves}. If a form and its opposite belong to the same class, it is easy to see that all forms in this class are both properly and improperly equivalent to one another and have their opposites in the same class. Every class containing an ambiguous form has this property; conversely, every class opposite to itself necessarily contains an ambiguous form (Articles 163, 165), and so is called an \textit{ambiguous class}. Thus among the classes of forms with determinant $-235$ there are eight ambiguous ones, represented by $(1,0,235)$, $(2,1,118)$, $(5,0,47)$, $(10,5,26)$, $(-1,0,-235)$, $(-2,1,-118)$, $(-5,0,-47)$, $(-10,5,-26)$; among the classes of forms with determinant $79$ there are two, represented by $(1,0,-79)$, $(-1,0,79)$. --- If the representative forms have been determined by our rules, the ambiguous classes can easily be recognized from them. For a positive\SourceLeaf{231} nonsquare determinant, an ambiguous class certainly receives an ambiguous representative form (Article 194). For a negative determinant, the representative form of an ambiguous class is either itself ambiguous or has equal outer terms (Article 172). Finally, for a positive square determinant, Article 210 makes it easy to decide whether the representative form is improperly equivalent to itself, and thus whether the class it represents is ambiguous.

\Needspace{8\baselineskip}
\Article{225}
We have already shown above (Article 175) that in a form $(a,b,c)$ with negative determinant, the outer terms have the same sign, both as each other and as the outer terms of any equivalent form. If $a,c$ are positive, we call the form $(a,b,c)$ \textit{positive}. We also call the whole class containing $(a,b,c)$, which consists only of positive forms, a \textit{positive class}. Conversely, $(a,b,c)$ will be a \textit{negative form}, contained in a \textit{negative class}, if $a,c$ are negative. Negative numbers cannot be represented by a positive form, nor positive numbers by a negative form. If the form $(a,b,c)$ represents a positive class, the form $(-a,b,-c)$ represents a negative class. It follows that there are as many positive classes as negative ones, and that once the former have been specified, the latter are also known. Thus in investigating forms with negative determinant, it is usually enough to consider the positive classes, whose properties transfer easily to the negative classes.

This distinction applies only to forms with negative determinant. Forms with positive determinant can represent both positive and negative numbers without distinction; indeed, two forms such as $(a,b,c)$, $(-a,b,-c)$ quite often belong to the same class in this case.

\clearpage
%% ---- begin sections/fifth_section_226_230.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}
\textit{Division of classes into orders.}
\end{center}

\Needspace{8\baselineskip}
\Article{226}
We call a form $(a,b,c)$ \textit{primitive} if the numbers $a,b,c$ share no nontrivial divisor; otherwise it is called \textit{derived}. More precisely, if the greatest common divisor of the numbers $a,b,c$ is set $=m$, the form $(a,b,c)$ is \textit{derived from the primitive form} $\left(\frac{a}{m},\frac{b}{m},\frac{c}{m}\right)$. This definition immediately shows that all forms whose determinant is divisible by no square (except $1$) must be primitive. Further, Article 161 shows that if a given class of forms with determinant $D$ contains a primitive form, all forms of this class are primitive; in that case
\SourceLeaf{232}
the class itself is called \textit{primitive}. It is also clear that if a form $F$ with determinant $D$ is derived from a primitive form $f$ with determinant $\frac{D}{mm}$, and the classes containing the forms $F$, $f$ are $K$, $k$, respectively, then all forms in the class $K$ are derived from the primitive class $k$. In this case we therefore call the class $K$ itself \textit{derived from the primitive class $k$}.

If $(a,b,c)$ is a primitive form, but $a$, $c$ are not both even (\textit{i.e.}, both are odd, or at least one is), it is easy to see that not only $a$, $b$, $c$, but also $a$, $2b$, $c$ share no nontrivial divisor. In this case the form $(a,b,c)$ is called \textit{properly primitive}, or simply a \textit{proper form}. But if $(a,b,c)$ is a primitive form and the numbers $a$, $c$ are both even, the numbers $a$, $2b$, $c$ clearly have the common divisor $2$ (which is also their greatest common divisor), and $(a,b,c)$ is called an \textit{improperly primitive form}, or simply an \textit{improper form}\HistoricalNote{*)}{We chose the terms \textit{properly} and \textit{improperly} here because no more suitable ones came to mind. We mention this so that no one will look for a hidden connection between this meaning and the one we have used since Article 157: there is none. In any case, there is certainly no need to fear ambiguity here.}. In this case $b$ must be odd (otherwise $(a,b,c)$ would not be primitive); so $bb\equiv1\ (\mathrm{mod.}\ 4)$, and since $ac$ is divisible by $4$, the determinant $bb-ac\equiv1\ (\mathrm{mod.}\ 4)$. Improper forms therefore occur only for a determinant of the form $4n+1$ if positive, or of the form $-(4n+3)$ if negative. --- Article 161 also makes it clear that if a given class contains a properly primitive form, all forms of this class are properly primitive; conversely, a class containing an improperly primitive form consists only of improperly primitive forms. Thus in the first case the class itself is called \textit{properly primitive}, or simply \textit{proper}; in the second, \textit{improperly primitive}, or \textit{improper}. For \textit{example}, among the positive classes of forms with determinant $-235$, six are proper, namely those represented by $(1,0,235)$, $(4,1,59)$, $(4,-1,59)$, $(5,0,47)$, $(13,5,20)$, $(13,-5,20)$, and there are just as many among the negative classes; two in each group are improper. --- The classes of forms with determinant $79$ (a number of the form $4n+3$) are all proper.

If a form $(a,b,c)$ is derived, specifically from the primitive form $\left(\frac{a}{m},\frac{b}{m},\frac{c}{m}\right)$, the latter can be either properly or improperly primitive. In the first case $m$ is also the greatest common divisor of the numbers $a$, $2b$, $c$; in the second their greatest common divisor is $2m$. This explains the distinction between a \textit{form derived from a properly primitive form} and a \textit{form derived from an improperly primitive form}; and also (since by Article 161 all forms in the same class behave alike in this respect)
\SourceLeaf{233}
between a \textit{class derived from a properly primitive class} and a \textit{class derived from an improperly primitive class}.

These distinctions give us a first foundation for dividing all classes of forms with a given determinant into different \textit{orders}. We place two classes represented by the forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ in the \textit{same order} if \textit{both} the numbers $a$, $b$, $c$ have the same greatest common divisor as $a^{\prime}$, $b^{\prime}$, $c^{\prime}$, \textit{and} $a$, $2b$, $c$ have the same greatest common divisor as $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$. If either or both of these conditions fail, the classes belong to \textit{different orders}. It follows at once that all properly primitive classes form one order, and all improperly primitive classes another. If $mm$ is a square dividing the determinant $D$, the classes derived from properly primitive classes with determinant $\frac{D}{mm}$ form a separate order, and those derived from improperly primitive classes with determinant $\frac{D}{mm}$ another, etc. If $D$ is divisible by no square (except $1$), there are no orders of derived classes. Thus there is either just one order (when $D\equiv2$ or $3$ modulo $4$), namely the order of properly primitive classes, or two (when $D\equiv1\ (\mathrm{mod.}\ 4)$), namely the order of properly primitive classes and the order of improperly primitive classes. The principles of combinatorics readily give the following general rule. Suppose $D=D^{\prime}2^{2\mu}a^{2\alpha}b^{2\beta}c^{2\gamma}\ldots.$, where $D^{\prime}$ has no square factor and $a$, $b$, $c$ etc. are distinct odd primes (any number can be put in this form by setting $\mu=0$ when $D$ is not divisible by $4$, and setting $\alpha$, $\beta$, $\gamma$ etc. all $=0$, or, equivalently, omitting the factors $a^{2\alpha}$, $b^{2\beta}$, $c^{2\gamma}$ etc., when $D$ is divisible by no odd square). Then there are either
\[
(\mu+1)(\alpha+1)(\beta+1)(\gamma+1)\ldots
\]
orders, namely when $D^{\prime}\equiv2$ or $3\ (\mathrm{mod.}\ 4)$, or
\[
(\mu+2)(\alpha+1)(\beta+1)(\gamma+1)\ldots
\]
orders when $D^{\prime}\equiv1\ (\mathrm{mod.}\ 4)$. But we omit the proof of this rule, since it is neither difficult nor particularly necessary here.

\textit{Example} 1. For $D=45=5.3^2$ there are six classes, represented by $(1,0,-45)$, $(-1.\,0,45)$, $(2,1,-22)$, $(-2,1,22)$, $(3.\,0,-15)$, $(6,3,-6)$. They are divided into four orders: Order I contains the two proper classes represented by $(1,0,-45)$, $(-1,0,45)$; Order II contains the two improper classes\SourceLeaf{234}, represented by $(2,1,-22)$, $(-2,1,22)$; Order III contains one class derived from a proper class with determinant $5$, namely the one represented by $(3,0,-15)$; Order IV consists of one class derived from an improper class with determinant $5$, namely the one represented by $(6,3,-6)$.

\textit{Example} 2. The positive classes with determinant $-99=-11.3^2$ are divided into four orders. Order I comprises the following properly primitive classes\HistoricalNote{*)}{For brevity, we use representative forms in place of the classes they represent.}: $(1,0,99)$, $(4,1,25)$. $(4,-1,25)$, $(5,1,20)$, $(5,-1,20)$, $(9,0,11)$; Order II contains the improper classes $(2,1,50)$, $(10,1,10)$; Order III, the classes derived from proper classes with determinant $-11$, $(3,0,33)$, $(9,3,12)$, $(9,-3,12)$; Order IV, the single class derived from an improper class with determinant $-11$, $(6,3,18)$. --- The negative classes with this determinant can be divided into orders in exactly the same way.

We note that \textit{opposite classes always belong to the same order}; the reason for this theorem is easy to see.

\Needspace{8\baselineskip}
\Article{227}
Among these different orders, the order of properly primitive classes especially deserves the closest attention. Each derived class comes from a certain primitive class (with a smaller determinant), and considering the latter usually gives what concerns the former directly. Below we will show that every improperly primitive class is, in a similar way, associated, so to speak, with either a single properly primitive class or three (with the same determinant). Further, for negative determinants we may pass over the negative classes, since a certain positive class always corresponds to each of them. To understand the nature of properly primitive classes more deeply, we will first explain a certain essential distinction by which the whole order of proper classes can be subdivided into several \textit{genera}. Since we have not yet touched on this very important subject, we must take it up from the beginning.

\Needspace{12\baselineskip}
\begin{center}
\textit{Division of orders into genera.}
\end{center}

\Needspace{8\baselineskip}
\Article{228}
\textsc{Theorem.} \textit{Any properly primitive form $F$ represents infinitely many numbers not divisible by any given prime $p$.}

\textit{Proof.} If the form $F=axx+2bxy+cyy$, clearly $p$ cannot divide all three numbers $a$, $2b$, $c$ at once. Now if $a$ is not divisible by $p$\SourceLeaf{235}, it is clear that taking for $x$ any number not divisible by $p$, and for $y$ a number divisible by $p$, makes the value of the form $F$ not divisible by $p$. If $c$ is not divisible by $p$, the same result follows by giving $x$ a divisible value and $y$ a nondivisible one. Finally, if both $a$ and $c$ are divisible by $p$, so that $2b$ is not, the form $F$ takes a value not divisible by $p$ when both $x$ and $y$ are given any values not divisible by $p$. \textit{Q.E.D.}

The theorem clearly also holds for \textit{improperly primitive} forms, provided $p=2$ does not hold.

Since several conditions of this kind can hold at once, with the same number divisible by certain given primes and not divisible by others (see Article 32), it is easy to see that the numbers $x$, $y$ can be chosen in infinitely many ways so that the primitive form $axx+2bxy+cyy$ takes a value not divisible by any number of given primes. Only $2$ must be excluded from those primes when the form is improperly primitive. Thus we can state the theorem more generally as follows: \textit{Any primitive form represents infinitely many numbers relatively prime to any given number (which must be odd when the form is improperly primitive).}

\Needspace{8\baselineskip}
\Article{229}
\textsc{Theorem.} \textit{Let $F$ be a primitive form with determinant $D$, and $p$ a prime dividing $D$. Then the numbers not divisible by $p$ that can be represented by the form $F$ agree in this respect: either they are all quadratic residues of $p$, or they are all nonresidues.}

\textit{Proof.} Let $F=(a,b,c)$; let $m$, $m^{\prime}$ be any two numbers not divisible by $p$ that can be represented by the form $F$, namely
\[
m=agg+2bgh+chh,\qquad m^{\prime}=ag^{\prime}g^{\prime}+2bg^{\prime}h^{\prime}+ch^{\prime}h^{\prime}
\]
Then
\[
mm^{\prime}=(agg^{\prime}+b(gh^{\prime}+hg^{\prime})+chh^{\prime})^2-D(gh^{\prime}-hg^{\prime})^2
\]
so $mm^{\prime}$ is congruent to a square modulo $D$, and therefore also modulo $p$, \textit{i.e.}, $mm^{\prime}$ is a quadratic residue of $p$. It follows that either both $m$, $m^{\prime}$ are quadratic residues of $p$, or both are nonresidues. \textit{Q.E.D.}

\SourceLeaf{236}
Similarly, when the determinant $D$ is divisible by $4$, we prove that all odd numbers representable by $F$ are either all $\equiv1$. or all $\equiv3\ (\mathrm{mod.}\ 4)$. For in this case the product of two such numbers is always a quadratic residue of $4$, and so $\equiv1\ (\mathrm{mod.}\ 4)$; hence either both are $\equiv1$, or both $\equiv3$.

Finally, when $D$ is divisible by $8$, the product of any two odd numbers representable by $F$ is a quadratic residue of $8$, and therefore $\equiv1\ (\mathrm{mod.}\ 8)$. Thus in this case the odd numbers representable by $F$ are either all $\equiv1$, or all $\equiv3$, or all $\equiv5$, or all $\equiv7\ (\mathrm{mod.}\ 8)$.

Thus, for \textit{example}, since the form $(10,3,17)$ represents the number $10$, which is a nonresidue of $7$, all numbers not divisible by $7$ that this form represents are nonresidues of $7$. --- Since $-3$ is representable by the form $(-3,1,49)$ and modulo $4$ is $\equiv1$, all odd numbers representable by this form behave in the same way.

If it were needed for our present purpose, we could easily prove that the numbers representable by the form $F$ have no such fixed relation to any prime not dividing $D$: both residues and nonresidues of any prime not dividing $D$ can be represented by the form $F$ without distinction. For the numbers $4$ and $8$, on the other hand, something similar also holds in other cases, which we cannot pass over.

I. \textit{When the determinant $D$ of the primitive form $F$ is $\equiv3\ (\mathit{mod.}\ 4)$, the odd numbers representable by the form $F$ are either all $\equiv1$, or all $\equiv3\ (\mathit{mod.}\ 4)$.} For if $m$, $m^{\prime}$ are two numbers representable by $F$, their product $mm^{\prime}$ can be put in the form $pp-Dqq$ as above. If both $m$, $m^{\prime}$ are odd, one of the numbers $p$, $q$ must be even and the other odd, so one of the squares $pp$, $qq$ is $\equiv0$ and the other $\equiv1\ (\mathrm{mod.}\ 4)$. It follows easily that $pp-Dqq$ is certainly $\equiv1\ (\mathrm{mod.}\ 4)$, and so either both $m$, $m^{\prime}$ are $\equiv1$, or both $\equiv3\ (\mathrm{mod.}\ 4)$. For \textit{example}, the form $(10,3,17)$ cannot represent odd numbers other than those of the form $4n+1$.

II. \textit{When the determinant $D$ of the primitive form $F$ is $\equiv2\ (\mathit{mod.}\ 8)$, the odd numbers representable by the form $F$ are either partly $\equiv1$ and partly $\equiv7$, or partly $\equiv3$ and partly $\equiv5\ (\mathit{mod.}\ 8)$.} For let $m$, $m^{\prime}$ be two odd numbers
\SourceLeaf{237}
representable by $F$, so that their product $mm^{\prime}$ can be put in the form $pp-Dqq$. Since both $m$, $m^{\prime}$ are odd, $p$ must be odd (because $D$ is even), and so $pp\equiv1\ (\mathrm{mod.}\ 8)$; but $qq$ is either $\equiv0$, $\equiv1$, or $\equiv4$, and therefore $Dqq$ is either $\equiv0$ or $\equiv2$. Hence $mm^{\prime}=pp-Dqq$ is either $\equiv1$ or $\equiv7\ (\mathrm{mod.}\ 8)$. Thus if $m$ is either $\equiv1$ or $\equiv7$, $m^{\prime}$ is also either $\equiv1$ or $\equiv7$; but if $m$ is either $\equiv3$ or $\equiv5$, $m^{\prime}$ is also either $\equiv3$ or $\equiv5$. For \textit{example}, all odd numbers representable by the form $(3,1,5)$ are either $\equiv3$ or $\equiv5\ (\mathrm{mod.}\ 8)$, and no numbers of the form $8n+1$ or $8n+7$ can be represented by that form.

III. \textit{When the determinant $D$ of the primitive form $F$ is $\equiv6\ (\mathit{mod.}\ 8)$, this form can represent odd numbers only in the two cases $\equiv1$ and $\equiv3\ (\mathit{mod.}\ 8)$, or only in the two cases $\equiv5$ and $\equiv7\ (\mathit{mod.}\ 8)$.} Anyone can easily work out a proof entirely similar to the preceding one (in II). --- Thus, for \textit{example}, the only odd numbers representable by the form $(5,1,7)$ are those either $\equiv5$ or $\equiv7\ (\mathrm{mod.}\ 8)$.

\Needspace{8\baselineskip}
\Article{230}
Thus all numbers representable by a given primitive form $F$ with determinant $D$ have a fixed relation to each prime divisor of $D$ (by which they themselves are not divisible). The odd numbers representable by $F$ also have, in certain cases, a fixed relation to the numbers $4$ and $8$: namely to $4$ whenever $D$ is either $\equiv0$ or $\equiv3\ (\mathrm{mod.}\ 4)$, and to $8$ whenever $D$ is either $\equiv0$, $\equiv2$, or $\equiv6\ (\mathrm{mod.}\ 8)$\HistoricalNote{*)}{For determinants divisible by $8$, the relation to the number $4$ can be left out, since in this case it is already contained in the relation to $8$.}. We call such a relation to each of these numbers a \textit{character}, or an \textit{individual character}, of the form $F$, and express it as follows. When only quadratic residues of the prime $p$ can be represented by the form $F$, we assign it the character $Rp$, and in the opposite case the character $Np$. Similarly, we write $1,4$ when the form $F$ cannot represent any odd numbers except those that are $\equiv1\ (\mathrm{mod.}\ 4)$. This makes it immediately clear which characters the signs $3,4$; $1,8$; $3,8$; $5,8$; $7,8$ express. Finally, to forms that represent only odd numbers that modulo
\SourceLeaf{238}
$8$ are either $\equiv1$ or $\equiv7$, we assign the character $1\ \mathit{and}\ 7,8$. The meaning of the characters $3\ \mathit{and}\ 5,8$; $1\ \mathit{and}\ 3,8$; $5\ \mathit{and}\ 7,8$ then follows by itself.

The individual characters of a given primitive form $(a,b,c)$ with determinant $D$ can always be found from at least one of the numbers $a$, $c$ (both of which are clearly representable by that form). For whenever $p$ is a prime divisor of $D$, at least one of the numbers $a$, $c$ is certainly not divisible by $p$. If both were divisible by $p$, then $p$ would also divide $bb(=D+ac)$. and therefore $b$ as well; \textit{i.e.}, the form $(a,b,c)$ would not be primitive. Similarly, whenever the form $(a,b,c)$ has a fixed relation to the number $4$ or $8$, at least one of the numbers $a$, $c$ is certainly odd, and this determines that relation. For \textit{example}, the character of the form $(7,0,23)$ with respect to the number $23$ follows from the number $7$ and is $N23$; the character of the same form with respect to $7$ is obtained from the number $23$, namely $R7$; finally, this form's character with respect to $4$, namely $3,4$, can be found from either $7$ or $23$.

Since all numbers representable by a form $F$ in a class $K$ are also representable by every other form of that class, each character of the form $F$ clearly also belongs to all the other forms in this class. We may therefore regard them as characters of the whole class. Thus the individual characters of any given primitive class are found from its representative form. Opposite classes always have all their characters in common.

\clearpage
%% ---- begin sections/fifth_section_231_232.tex (inlined; the line after its last line continues the line that input it)
\Article{231}
The collection of \textit{all} individual characters of a given form or class makes up the complete character of that form or class. For \textit{example}, the complete character of the form $(10,3,17)$, or of the whole class it represents, is $1,4$; $N7$; $N23$. Similarly, the complete character of the form $(7,1,-17)$ is $7,8$; $R3$; $N5$, since the individual character $3,4$ is left out in this case because it is already contained in the character $7,8$. --- On this basis we subdivide the whole order of properly primitive classes (positive ones when the determinant is negative) with a given determinant into several different \textit{genera}: classes with the same complete character belong to the same genus, and classes with different complete characters to different genera. We assign each genus the complete character of the classes it contains. Thus, for \textit{example}, for the determinant $-161$ there are sixteen
\SourceLeaf{239}
positive properly primitive classes. They are divided into four genera as follows:
\begin{center}
\begin{tabular}{c|l}
Character & \multicolumn{1}{c}{Representative forms of the classes} \\
$1,4;\ R7;\ R23$ & $(1,0,161)$, $(2,1,81)$, $(9,1,18)$, $(9,-1,18)$ \\
$1,4;\ N7;\ N23$ & $(5,2,33)$, $(5,-2,33)$, $(10,3,17)$, $(10,-3,17)$ \\
$3,4;\ R7;\ N23$ & $(7,0,23)$, $(11,2,15)$, $(11,-2,15)$, $(14,7,15)$ \\
$3,4;\ N7;\ R23$ & $(3,1,54)$, $(3,-1,54)$, $(6,1,27)$, $(6,-1,27)$
\end{tabular}
\end{center}

For the number of different complete characters possible in principle, keep the following in mind.

I. When the determinant $D$ is divisible by $8$, four different individual characters are possible with respect to $8$; the number $4$ gives no separate character (note to the preceding article). In addition, each odd prime divisor of $D$ gives two characters. So if there are $m$ of these divisors, there are altogether $2^{m+2}$ different complete characters (setting $m=0$ whenever $D$ is a power of two).

II. When the determinant $D$ is not divisible by $8$, but is divisible by $4$ and also by $m$ odd primes, there are altogether $2^{m+1}$ different complete characters.

III. When the determinant $D$ is even but not divisible by $4$, it is either $\equiv2\ (\mathrm{mod.}\ 8)$ or $\equiv6$. In the first case there are two individual characters with respect to $8$, namely $1\ \mathit{and}\ 7,8$ and $3\ \mathit{and}\ 5,8$; in the second case there are just as many. Thus, setting the number of odd prime divisors of $D$ $=m$, there are altogether $2^{m+1}$ different complete characters.

IV. When $D$ is odd, it is either $\equiv1$ or $\equiv3\ (\mathrm{mod.}\ 4)$. In the latter case there are two different characters with respect to $4$, whereas in the former case no such relation enters the complete character. Thus, with $m$ denoting the same thing as before, there are $2^m$ different complete characters in the former case and $2^{m+1}$ in the latter.

But we must take care to note that this by no means implies that as many genera actually
\SourceLeaf{240}
exist as there are different characters possible in principle. In our example, only half of these actually correspond to classes or genera. There are no positive classes with the characters $1,4;\ R7;\ N23$ or $1,4;\ N7;\ R23$; or $3,4;\ R7;\ R23$ or $3,4;\ N7;\ N23$. We will discuss this very important subject more fully below.

From now on we call the form $(1,0,-D)$, which is undoubtedly the simplest of all forms with determinant $D$, the \textit{principal form}. The whole class containing it is called the \textit{principal class}, and the whole genus containing the principal class, the \textit{principal genus}. We must therefore distinguish carefully between the principal form, a form in the principal class, and a form in the principal genus; likewise between the principal class and a class in the principal genus. We always use these names even if, for some determinant, there are no classes other than the principal class, or no genera other than the principal genus. This happens, for \textit{example}, quite often when $D$ is a positive prime of the form $4n+1$.

\Needspace{8\baselineskip}
\Article{232}
Although our discussion of the characters of forms was introduced primarily to subdivide the \textit{positive properly primitive} order, nothing prevents us from applying the same ideas to negative forms and classes, or to improperly primitive ones. The positive improperly primitive order, the negative properly primitive order, and the negative improperly primitive order can all be subdivided into genera by the same principle. Thus, for \textit{example}, after the properly primitive order of forms with determinant $145$ has been divided into the following two genera,
\begin{center}
\begin{tabular}{l|l}
$R5,\ R29$ & $(1,0,-145)$, $(5,0,-29)$ \\
$N5,\ N29$ & $(3,1,-48)$, $(3,-1,-48)$
\end{tabular}
\end{center}
the improperly primitive order can likewise be divided into two genera:
\begin{center}
\begin{tabular}{l|l}
$R5,\ R29$ & $(4,1,-36)$, $(4,-1,-36)$ \\
$N5,\ N29$ & $(2,1,-72)$, $(10,5,-12)$
\end{tabular}
\end{center}
Or, just as the positive classes of forms with determinant $-129$ are divided into four genera,
\SourceLeaf{241}
\begin{center}
\begin{tabular}{l|l}
$1,4;\ R3;\ R43$ & $(1,0,129)$, $(10,1,13)$, $(10,-1,13)$ \\
$1,4;\ N3;\ N43$ & $(2,1,65)$, $(5,1,26)$, $(5,-1.\,26)$ \\
$3,4;\ R3;\ N43$ & $(3,0,43)$, $(7,2,19)$, $(7,-2,19)$ \\
$3,4;\ N3;\ R43$ & $(6,3,23)$, $(11,5,14)$, $(11,-5,14)$
\end{tabular}
\end{center}
the negative classes also fall into four orders:
\begin{center}
\begin{tabular}{l|l}
$3,4;\ N3;\ N43$ & $(-1,0,-129)$, $(-10,1,-13)$, $(-10,-1,-13)$ \\
$3,4;\ R3;\ R43$ & $(-2,1,-65)$, $(-5,1,-26)$, $(-5,-1,-26)$ \\
$1,4;\ N3;\ R43$ & $(-3,0,-43)$, $(-7,2,-19)$, $(-7,-2,-19)$ \\
$1,4;\ R3;\ N43$ & $(-6,3,-23)$, $(-11,5,-14)$, $(-11,-5,-14)$
\end{tabular}
\end{center}
But since the system of negative classes is always so similar to that of positive classes, it will usually seem unnecessary to construct it separately. Below we will show how to reduce the improperly primitive order to the properly primitive one.

Finally, no new rules are needed for subdividing derived orders. Every derived order comes from a primitive order (with a smaller determinant), and its individual classes correspond naturally to the individual classes of the latter. So the subdivision of the derived order can clearly be obtained from that of the primitive order.

\clearpage
%% ---- begin sections/fifth_section_233_234.tex (inlined; the line after its last line continues the line that input it)
\Article{233}
If a (primitive) form $F=(a,b,c)$ is such that two numbers $g$, $h$ can be found with $gg\equiv a$, $gh\equiv b$, $hh\equiv c$ for a given modulus $m$, we will call this form a quadratic residue of the number $m$, and $gx+hy$ a value of the expression $\surd(axx+2bxy+cyy)(\mathrm{mod.}\ m)$, or, more briefly, $(g,h)$ a value of the expression $\surd(a,b,c)$ or $\surd F(\mathrm{mod.}\ m)$. More generally, if a multiplier $M$, relatively prime to the modulus $m$, is such that we can have
\[
gg\equiv aM,\quad gh\equiv bM,\quad hh\equiv cM\quad (\mathrm{mod.}\ m)
\]
we will call $M\times(a,b,c)$ or $MF$ a quadratic residue of $m$, and $(g,h)$ a value of the expression $\surd M(a,b,c)$ or $\surd MF(\mathrm{mod.}\ m)$. For \textit{example}, the form $(3,1,54)$ is a quadratic residue of $23$, and $(7,10)$ is a value of the expression $\surd(3,1,54)(\mathrm{mod.}\ 23)$; similarly, $(2,-4)$ is a value of the expression $\surd5(10,3,17)(\mathrm{mod.}\ 23)$. We will show the use of these definitions below; here we note the following propositions:

\par
\SourceLeaf{242}
I. If $M(a,b,c)$ is a quadratic residue of the number $m$, this number divides the determinant of the form $(a,b,c)$. For if $(g,h)$ is a value of the expression $\surd M(a,b,c)$ (mod.\ $m$), or
\[
gg\equiv aM,\quad gh\equiv bM,\quad hh\equiv cM\ (\mathrm{mod.}\ m)
\]
then $bbMM-acMM\equiv0$, or $(bb-ac)MM$ is divisible by $m$. But since $M$ is assumed relatively prime to $m$, $bb-ac$ is also divisible by $m$.

II. If $M(a,b,c)$ is a quadratic residue of $m$, and $m$ is either a prime number or a power of a prime number, say $=p^\mu$, the individual character of the form $(a,b,c)$ with respect to the number $p$ is either $Rp$ or $Np$, according as $M$ is a residue or a nonresidue of $p$. This follows at once because both $aM$ and $cM$ are residues of $m$, or of $p$, and at least one of the numbers $a$, $c$ is not divisible by $p$ (Article 230).

Similarly, if (with the other conditions unchanged) $m=4$, either $1,4$ or $3,4$ is the individual character of the form $(a,b,c)$, according as $M\equiv1$ or $\equiv3$; a similar result holds for $m=8$ or a higher power of the number $2$. The individual character is $1,8;\ 3,8;\ 5,8;\ 7,8$ for the form $(a,b,c)$, according as $M\equiv1;\ 3;\ 5;\ 7\ (\mathrm{mod.}\ 8)$, respectively.

III. Conversely, if $m$ is a prime number or a power of an odd prime number $=p^\mu$, dividing the determinant $bb-ac$, and $M$ is either a residue or a nonresidue of $p$, according as the character of the form $(a,b,c)$ with respect to $p$ is $Rp$ or $Np$, respectively, then $M(a,b,c)$ is a quadratic residue of $m$. For when $a$ is not divisible by $p$, $aM$ is a residue of $p$ and therefore also of $m$; so if $g$ is a value of the expression $\surd aM$ (mod.\ $m$), and $h$ a value of the expression $\frac{bg}{a}$ (mod.\ $m$), we have $gg\equiv aM;\ ah\equiv bg$, and so
\[
agh\equiv bgg\equiv abM\quad\text{and}\quad gh\equiv bM
\]
and finally
\[
ahh\equiv bgh\equiv bbM\equiv bbM-(bb-ac)M\equiv acM
\]
and so $hh\equiv cM$, \textit{i.e.}, $(g,h)$ is a value of the expression $\surd M(a,b,c)$. But when $a$ is divisible by $m$, $c$ certainly is not; it is then easy to see that the same result follows if we take for $h$ a value of the expression $\surd cM$ (mod.\ $m$). For $g$ we take a value of the expression $\frac{bh}{c}$ (mod.\ $m$).

Similarly, we prove that if we have $m$ $=4$ and this number divides $bb-ac$, and we take the number $M$ either $\equiv1$ or $\equiv3$, according as $1,4$ or $3,4$ is the individual character
\SourceLeaf{243}
of the form $(a,b,c)$, then $M(a,b,c)$ is a quadratic residue of $m$. Likewise, if we have $m$ $=8$ or a higher power of $2$, by which $bb-ac$ is divisible, and we take $M$ to be $\equiv1;\ 3;\ 5;\ 7\ (\mathrm{mod.}\ 8)$, as the individual character of the form $(a,b,c)$ with respect to the number $8$ requires, then $M(a,b,c)$ is a quadratic residue of $m$.

IV. If the determinant of the form $(a,b,c)$ is given by $=D$, and $M(a,b,c)$ is a quadratic residue of $D$, all the individual characters of the form $(a,b,c)$, both with respect to each odd prime divisor of $D$ and with respect to the number $4$ or the number $8$ (if they divide $D$), can be read off at once from the number $M$. For \textit{example}, since $3(20,10,27)$ is a quadratic residue of $440$, namely $(150,9)$ is a value of the expression $\surd3(20,10,27)$ modulo $440$, and $3N5$, $3R11$, the characters of the form $(20,10,27)$ are $3,8;\ N5;\ R11$. Only the individual characters with respect to the numbers $4$ and $8$, whenever these do not divide the determinant, have no necessary connection with the number $M$

V. Conversely, if the number $M$, relatively prime to $D$, contains all the individual characters of the form $(a,b,c)$ (except the characters with respect to the numbers $4,8$, when these do not divide $D$), then $M(a,b,c)$ is a quadratic residue of $D$. For III shows that if $D$ is put in the form $\pm A^\alpha B^\beta D^\gamma\ldots$, where $A$, $B$, $C$, etc. are distinct prime numbers, then $M(a,b,c)$ is a quadratic residue of each of $A^\alpha$, $B^\beta$, $C^\gamma$, etc. So if a value of the expression $\surd M(a,b,c)$ modulo $A^\alpha$ is $(\mathfrak{A},\mathfrak{A}^{\prime})$; modulo $B^\beta$, $(\mathfrak{B},\mathfrak{B}^{\prime})$; modulo $C^\gamma$, $(\mathfrak{C},\mathfrak{C}^{\prime})$, etc., and the numbers $g$, $h$ are determined so that $g\equiv\mathfrak{A},\mathfrak{B},\mathfrak{C}$, etc.; $h\equiv\mathfrak{A}^{\prime},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime}$, etc., for the moduli $A^\alpha$, $B^\beta$, $C^\gamma$, etc., respectively (Article 32), we readily see that $gg\equiv aM$, $gh\equiv bM$, $hh\equiv cM$ for all the moduli $A^\alpha$, $B^\beta$, $C^\gamma$, etc., and therefore also for the modulus $D$, which is their product.

VI. For these reasons, numbers such as $M$ will be called \textit{characteristic numbers} of the form $(a,b,c)$. By V, several such numbers can be found without difficulty as soon as all the individual characters of this form are known; the simplest ones, however, are usually found most easily by trial. Clearly, if $M$ is a characteristic number of a given primitive form with determinant $D$, all numbers congruent to $M$ modulo $D$ are characteristic numbers of the same form; forms in the same class, or even in different classes of the same genus, have the same characteristic numbers, so any characteristic
\SourceLeaf{244}
number of a given form can also be assigned to the whole class and genus; finally, $1$ is always a characteristic number of the principal form, class and genus, or every form of the principal genus is a residue of its own determinant.

VII. If $(g,h)$ is a value of the expression $\surd M(a,b,c)$ (mod.\ $m$), and $g^{\prime}\equiv g$, $h^{\prime}\equiv h$ (mod.\ $m$), then $(g^{\prime},h^{\prime})$ is also a value of the same expression. Such values can be regarded as \textit{equivalent}; but if $(g,h)$, $(g^{\prime},h^{\prime})$ are values of the same expression $\surd M(a,b,c)$, and we do not have both $g^{\prime}\equiv g$, $h^{\prime}\equiv h$ (mod.\ $m$), they must be counted as \textit{distinct}. Clearly, whenever $(g,h)$ is a value of such an expression, $(-g,-h)$ is one too, and it is easy to prove that these values are always distinct unless $m=2$. It is just as easy to prove that the expression $\surd M(a,b,c)$ (mod.\ $m$) cannot have more distinct values than two such (opposite) ones when $m$ is either an odd prime number, a power of an odd prime number, or $=4$; but when $m$ is $=8$ or a higher power of the number $2$, there are exactly four. From this, using VI, we easily deduce that if the determinant $D$ of the form $(a,b,c)$ is $=\pm2^\mu A^\alpha B^\beta\ldots$, where $A$, $B$, etc. denote distinct odd prime numbers whose number is given by $=n$, and $M$ is a characteristic number of this form, there are exactly $2^n$, $2^{n+1}$ or $2^{n+2}$ distinct values of the expression $\surd M(a,b,c)$ (mod.\ $D$), according as $\mu$ is $<2$, $=2$ or $>2$. For \textit{example}, there are sixteen values of the expression $\surd7(12,6,-17)$ (mod.\ $240$), namely $(\pm18,\mp11)$, $(\pm18,\pm29)$, $(\pm18,\mp91)$, $(\pm18,\pm109)$, $(\pm78,\pm19)$, $(\pm78,\pm59)$, $(\pm78,\mp61)$, $(\pm78,\mp101)$. We omit a fuller proof for brevity, since it is not particularly needed for what follows.

VIII. Finally, we observe that if two equivalent forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ have determinant $D$ and characteristic number $M$, and the first passes into the second by the substitution $\alpha,\beta,\gamma,\delta$, then any value of the expression $\surd M(a,b,c)$, such as $(g,h)$, gives a value of the expression $\surd M(a^{\prime},b^{\prime},c^{\prime})$, namely $(\alpha g+\gamma h,\beta g+\delta h)$. Anyone can work out the proof without difficulty.

\Needspace{12\baselineskip}
\begin{center}
\textit{Composition of forms.}
\end{center}

\Needspace{8\baselineskip}
\Article{234}
Having discussed the division of forms into classes, genera and orders, and explained the general properties that follow directly from these distinctions, we turn to another very important subject, which no one has yet
\SourceLeaf{245}
considered: the \textit{composition} of forms. At the start of this investigation, we insert the following lemma at once, so that we will not later have to interrupt the continuous sequence of proofs.

\textsc{Lemma.} \textit{Suppose we have four sequences of integers}
\[
\begin{gathered}a,a^{\prime},a^{\prime\prime}\ldots a^n;\qquad b,b^{\prime},b^{\prime\prime}\ldots b^n;\\c,c^{\prime},c^{\prime\prime}\ldots c^n;\qquad d,d^{\prime},d^{\prime\prime}\ldots d^n\end{gathered}
\]
\textit{with equally many terms (say $n+1$), such that}
\[
cd^{\prime}-dc^{\prime},\quad cd^{\prime\prime}-dc^{\prime\prime}\ \text{\textit{etc.}},\quad c^{\prime}d^{\prime\prime}-d^{\prime}c^{\prime\prime}\ \text{\textit{etc. etc.}}
\]
\textit{are respectively}
\[
=k(ab^{\prime}-ba^{\prime}),\quad k(ab^{\prime\prime}-ba^{\prime\prime})\ \text{\textit{etc.}},\quad k(a^{\prime}b^{\prime\prime}-b^{\prime}a^{\prime\prime})\ \text{\textit{etc. etc.}}
\]
\textit{or, in general,}
\[
c^\lambda d^\mu-d^\lambda c^\mu=k(a^\lambda b^\mu-b^\lambda a^\mu)
\]
\textit{where $k$ denotes a given integer; $\lambda$, $\mu$ are any two distinct integers between $0$ and $n$ inclusive, the larger being $\mu$}\HistoricalNote{*)}{We regard $a$ as $a^{0}$, $b$ as $b^{0}$, etc. --- The same equation clearly also holds when $\lambda=\mu$ or $\lambda>\mu$.}\textit{; suppose also that all the $a^\lambda b^\mu-b^\lambda a^\mu$ have no common divisor. Then four integers $\alpha,\beta,\gamma,\delta$ can be found such that}
\[
\begin{aligned}
\alpha a+\beta b&=c, &\alpha a^{\prime}+\beta b^{\prime}&=c^{\prime}, &\alpha a^{\prime\prime}+\beta b^{\prime\prime}&=c^{\prime\prime}\ \text{\textit{etc.}}\\
\gamma a+\delta b&=d, &\gamma a^{\prime}+\delta b^{\prime}&=d^{\prime}, &\gamma a^{\prime\prime}+\delta b^{\prime\prime}&=d^{\prime\prime}\ \text{\textit{etc.}}
\end{aligned}
\]
\textit{or, in general,}
\[
\alpha a^\nu+\beta b^\nu=c^\nu,\quad\gamma a^\nu+\delta b^\nu=a^\nu
\]
\textit{and then we have}
\[
\alpha\delta-\beta\gamma=k
\]

Since by hypothesis the numbers $ab^{\prime}-ba^{\prime}$, $ab^{\prime\prime}-ba^{\prime\prime}$, etc., $a^{\prime}b^{\prime\prime}-b^{\prime}a^{\prime\prime}$, etc. (of which there are $=\frac12(n+1)n$) have no common divisor, we can find as many other integers such that, when the former are multiplied by these respectively, the sum of the products is $=1$ (Article 40). Denote these multipliers by $(0,1)$, $(0,2)$, etc., $(1,2)$, etc., or, in general, denote the multiplier of $a^\lambda b^\mu-b^\lambda a^\mu$ by $(\lambda,\mu)$, so that
\[
\Sigma(\lambda,\mu)(a^\lambda b^\mu-b^\lambda a^\mu)=1
\]
(By the letter $\Sigma$ we mean the sum of all values of the expression that
\SourceLeaf{246}
follows it, obtained by giving $\lambda$, $\mu$ all distinct values between $0$ and $n$, with $\mu>\lambda$). Now if we set
\[
\begin{aligned}
\Sigma(\lambda,\mu)(c^\lambda b^\mu-b^\lambda c^\mu)&=\alpha, &\Sigma(\lambda,\mu)(a^\lambda c^\mu-c^\lambda a^\mu)&=\beta\\
\Sigma(\lambda,\mu)(d^\lambda b^\mu-b^\lambda d^\mu)&=\gamma, &\Sigma(\lambda,\mu)(a^\lambda d^\mu-d^\lambda a^\mu)&=\delta
\end{aligned}
\]
these $\alpha,\beta,\gamma.\delta$ have the required properties.

\textit{Proof.} I. If $\nu$ denotes any integer between $0$ and $n$, we have
\[
\begin{aligned}
\alpha a^\nu+\beta b^\nu
&=\Sigma(\lambda,\mu)(c^\lambda b^\mu a^\nu-b^\lambda c^\mu a^\nu+a^\lambda c^\mu b^\nu-c^\lambda a^\mu b^\nu)\\
&=\frac1k\Sigma(\lambda,\mu)(c^\lambda d^\mu c^\nu-d^\lambda c^\mu c^\nu)\\
&=\frac1k c^\nu\Sigma(\lambda,\mu)(c^\lambda d^\mu-d^\lambda c^\mu)\\
&=c^\nu\Sigma(\lambda,\mu)(a^\lambda b^\mu-b^\lambda a^\mu)=c^\nu
\end{aligned}
\]
And a similar calculation gives
\[
\gamma a^\nu+\delta b^\nu=d^\nu.\qquad\text{\textit{Q. E. P.}}
\]

II. Since we therefore have
\[
c^\lambda=\alpha a^\lambda+\beta b^\lambda,\quad c^\mu=\alpha a^\mu+\beta b^\mu
\]
we get
\[
c^\lambda b^\mu-b^\lambda c^\mu=\alpha(a^\lambda b^\mu-b^\lambda a^\mu)
\]
and similarly
\[
\begin{aligned}
a^\lambda c^\mu-c^\lambda a^\mu&=\beta(a^\lambda b^\mu-b^\lambda a^\mu)\\
d^\lambda b^\mu-b^\lambda d^\mu&=\gamma(a^\lambda b^\mu-b^\lambda a^\mu)\\
a^\lambda d^\mu-d^\lambda a^\mu&=\delta(a^\lambda b^\mu-b^\lambda a^\mu)
\end{aligned}
\]
From these formulas the values of $\alpha,\beta,\gamma,\delta$ can be found much more easily, provided we choose $\lambda$, $\mu$ so that $a^\lambda b^\mu-b^\lambda a^\mu$ is not $=0$. This is certainly possible, because by hypothesis all the $a^\lambda b^\mu-b^\lambda a^\mu$ have no common divisor, and so they cannot \textit{all} be $=0$. --- From the same equations, multiplying the first by the fourth and the second by the third, and subtracting, we obtain
\[
(\alpha\delta-\beta\gamma)(a^\lambda b^\mu-b^\lambda a^\mu)^2
=(a^\lambda b^\mu-b^\lambda a^\mu)(c^\lambda d^\mu-d^\lambda c^\mu)
=k(a^\lambda b^\mu-b^\lambda a^\mu)^2
\]
and so necessarily
\[
\alpha\delta-\beta\gamma=k.\qquad\text{\textit{Q. E. S.}}
\]

\clearpage
%% ---- begin sections/fifth_section_235.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{247}
\Article{235}
If the form
\[
AXX+2BXY+CYY\ldots F
\]
passes into the product of two forms
\[
axx+2bxy+cyy\ldots f,\quad\text{and}\quad a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}\ldots f^{\prime}
\]
by a substitution of the kind
\[
\begin{aligned}
X&=pxx^{\prime}+p^{\prime}xy^{\prime}+p^{\prime\prime}yx^{\prime}+p^{\prime\prime\prime}yy^{\prime}\\
Y&=qxx^{\prime}+q^{\prime}xy^{\prime}+q^{\prime\prime}yx^{\prime}+q^{\prime\prime\prime}yy^{\prime}
\end{aligned}
\]
(which, for brevity, we will always express below as follows: If $F$ passes into $ff^{\prime}$ by the substitution $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$\HistoricalNote{*)}{In this notation, then, careful attention must be paid both to the order of the coefficients $p,p^{\prime}$, etc., and to that of the forms $f,f^{\prime}$. It is easy to see that if the order of the forms $f,f^{\prime}$ is reversed, so that the first becomes the second, the coefficients $p^{\prime},q^{\prime}$ must be exchanged with $p^{\prime\prime},q^{\prime\prime}$, while each of the others stays in its place.}), we will simply say that the form $F$ is \textit{transformable} into $ff^{\prime}$; if, in addition, this transformation is such that the six numbers
\[
\begin{gathered}pq^{\prime}-qp^{\prime},\quad pq^{\prime\prime}-qp^{\prime\prime},\quad pq^{\prime\prime\prime}-qp^{\prime\prime\prime},\\p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime},\quad p^{\prime}q^{\prime\prime\prime}-q^{\prime}p^{\prime\prime\prime},\quad p^{\prime\prime}q^{\prime\prime\prime}-q^{\prime\prime}p^{\prime\prime\prime}\end{gathered}
\]
have no common divisor, we will call the form $F$ \textit{composed} of the forms $f,f^{\prime}$.

We begin this investigation with the most general assumption, that the form $F$ passes into $ff^{\prime}$ by the substitution $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$, and work out what follows from it. This assumption is clearly exactly equivalent to the following nine equations (\textit{i.e.}, as soon as these equations hold, $F$ passes into $ff^{\prime}$ by the stated substitution, and conversely):
\begin{align*}
App+2Bpq+Cqq&=aa^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[1]}\\
Ap^{\prime}p^{\prime}+2Bp^{\prime}q^{\prime}+Cq^{\prime}q^{\prime}&=ac^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[2]}\\
Ap^{\prime\prime}p^{\prime\prime}+2Bp^{\prime\prime}q^{\prime\prime}+Cq^{\prime\prime}q^{\prime\prime}&=ca^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[3]}\\
Ap^{\prime\prime\prime}p^{\prime\prime\prime}+2Bp^{\prime\prime\prime}q^{\prime\prime\prime}+Cq^{\prime\prime\prime}q^{\prime\prime\prime}&=cc^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[4]}\\
App^{\prime}+B(pq^{\prime}+qp^{\prime})+Cqq^{\prime}&=ab^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[5]}\\
App^{\prime\prime}+B(pq^{\prime\prime}+qp^{\prime\prime})+Cqq^{\prime\prime}&=ba^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[6]}\\
Ap^{\prime}p^{\prime\prime\prime}+B(p^{\prime}q^{\prime\prime\prime}+q^{\prime}p^{\prime\prime\prime})+Cq^{\prime}q^{\prime\prime\prime}&=bc^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[7]}\\
Ap^{\prime\prime}p^{\prime\prime\prime}+B(p^{\prime\prime}q^{\prime\prime\prime}+q^{\prime\prime}p^{\prime\prime\prime})+Cq^{\prime\prime}q^{\prime\prime\prime}&=cb^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[8]}\\
\begin{aligned}A(pp^{\prime\prime\prime}+p^{\prime}p^{\prime\prime})&+B(pq^{\prime\prime\prime}+qp^{\prime\prime\prime}+p^{\prime}q^{\prime\prime}+q^{\prime}p^{\prime\prime})\\&+C(qq^{\prime\prime\prime}+q^{\prime}q^{\prime\prime})\end{aligned}&=2bb^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[9]}
\end{align*}

\SourceLeaf{248}
Let the determinants of the forms $F,f,f^{\prime}$ be $D,d,d^{\prime}$, respectively; let the greatest common divisors of the numbers $A,2B,C;\ a,2b,c;\ a^{\prime},2b^{\prime},c^{\prime}$ be $M,m,m^{\prime}$, respectively (all taken positively). Further, determine six integers $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{A}^{\prime},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime}$ so that
\[
\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c=m,\qquad
\mathfrak{A}^{\prime}a^{\prime}+2\mathfrak{B}^{\prime}b^{\prime}+\mathfrak{C}^{\prime}c^{\prime}=m^{\prime}
\]
Finally, denote the numbers
\[
\begin{gathered}pq^{\prime}-qp^{\prime},\quad pq^{\prime\prime}-qp^{\prime\prime},\quad pq^{\prime\prime\prime}-qp^{\prime\prime\prime},\\p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime},\quad p^{\prime}q^{\prime\prime\prime}-q^{\prime}p^{\prime\prime\prime},\quad p^{\prime\prime}q^{\prime\prime\prime}-q^{\prime\prime}p^{\prime\prime\prime}\end{gathered}
\]
by $P,Q,R,S,T,U$, respectively, and let their greatest common divisor, taken positively, be $=k$. --- Now, setting
\begin{align*}
App^{\prime\prime\prime}+B(pq^{\prime\prime\prime}+qp^{\prime\prime\prime})+Cqq^{\prime\prime\prime}&=bb^{\prime}+\Delta\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[10]}
\end{align*}
we obtain from equation 9
\begin{align*}
Ap^{\prime}p^{\prime\prime}+B(p^{\prime}q^{\prime\prime}+q^{\prime}p^{\prime\prime})+Cq^{\prime}q^{\prime\prime}&=bb^{\prime}-\Delta\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[11]}
\end{align*}

From these eleven equations $1\ldots11$ we derive the following new ones\HistoricalNote{*)}{These equations arise as follows: 12 from $5.5-1.2$; 13 from $5.9-1.7-2.6$; 14 from $10.11-6.7$; 15 from $5.8+5.8+10.10+11.11-1.4-2.3-6.7-6.7$; 16 from $8.9-3.7-4.6$; 17 from $8.8-3.4$. The other six are derived in the same way, if we exchange equations $2,5,7$ with equations $3,6,8$, respectively, and keep the remaining ones $1,4,9,10,11$ in the same positions throughout; thus 18 comes from $6.6-1.3$, etc.}:
\begin{align*}
DPP&=d^{\prime}aa\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[12]}\\
DP(R-S)&=2d^{\prime}ab\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[13]}\\
DPU&=d^{\prime}ac-(\Delta\Delta-dd^{\prime})\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[14]}\\
D(R-S)^2&=4d^{\prime}bb+2(\Delta\Delta-dd^{\prime})\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[15]}\\
D(R-S)U&=2d^{\prime}bc\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[16]}\\
DUU&=d^{\prime}cc\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[17]}\\
DQQ&=da^{\prime}a^{\prime}\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[18]}\\
DQ(R+S)&=2da^{\prime}b^{\prime}\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[19]}\\
DQT&=da^{\prime}c^{\prime}-(\Delta\Delta-dd^{\prime})\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[20]}\\
D(R+S)^2&=4db^{\prime}b^{\prime}+2(\Delta\Delta-dd^{\prime})\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[21]}\\
D(R+S)T&=2db^{\prime}c^{\prime}\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[22]}\\
DTT&=dc^{\prime}c^{\prime}\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[23]}
\end{align*}

From these we in turn deduce the following two:
\SourceLeaf{249}
\[
\begin{aligned}
0&=2d^{\prime}aa(\Delta\Delta-dd^{\prime})\\
0&=(\Delta\Delta-dd^{\prime})^2-2d^{\prime}ac(\Delta\Delta-dd^{\prime})
\end{aligned}
\]
namely, the first from $12.15-13.13$, the second from $14.14-12.17$; from this it is easy to see that necessarily $\Delta\Delta-dd^{\prime}=0$, whether $a=0$ or not $=0$\HistoricalNote{*)}{This derivation of the equation $\Delta\Delta=dd^{\prime}$ is enough for our present purpose; otherwise we could give a more elegant analysis, but one too long for this place, by directly deriving from equations $1\ldots11$ the equation $0=(\Delta\Delta-dd^{\prime})^2$.}. So we will suppose that in equations $14,15,20,21$, $\Delta\Delta-dd^{\prime}$ is removed from the right sides.

Now, setting
\[
\begin{aligned}
\mathfrak{A}P+\mathfrak{B}(R-S)+\mathfrak{C}U&=mn^{\prime}\\
\mathfrak{A}^{\prime}Q+\mathfrak{B}^{\prime}(R+S)+\mathfrak{C}^{\prime}T&=m^{\prime}n
\end{aligned}
\]
(where we must carefully note that $n,n^{\prime}$ can also be fractions, although $mn^{\prime},m^{\prime}n$ are necessarily integers), we readily deduce from equations $12\ldots17$
\[
Dmmn^{\prime}n^{\prime}=d^{\prime}(\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c)^2=d^{\prime}mm
\]
and similarly from equations $18\ldots23$
\[
Dm^{\prime}m^{\prime}nn=d(\mathfrak{A}^{\prime}a^{\prime}+2\mathfrak{B}^{\prime}b^{\prime}+\mathfrak{C}^{\prime}c^{\prime})^2=dm^{\prime}m^{\prime}
\]

Thus $d=Dnn,\ d^{\prime}=Dn^{\prime}n^{\prime}$, and we obtain the \textsc{first conclusion}: \textit{The determinants of the forms $F,f,f^{\prime}$ necessarily have the ratios of squares to one another;} and the \textsc{second}: \textit{$D$ always divides the numbers $dm^{\prime}m^{\prime},d^{\prime}mm$.} So $D,d,d^{\prime}$ clearly have the same sign, and no form can be transformable into the product $ff^{\prime}$ if its determinant is greater than the greatest common divisor of the numbers $dm^{\prime}m^{\prime},d^{\prime}mm$.

Multiply equations $12,13,14$ by $\mathfrak{A},\mathfrak{B},\mathfrak{C}$, respectively; likewise multiply equations $13,15,16$, and $14,16,17$, by the same numbers; add each three products, and divide the sum by $Dmn^{\prime}$, replacing $d^{\prime}$ by $Dn^{\prime}n^{\prime}$. We then get
\[
P=an^{\prime},\quad R-S=2bn^{\prime},\quad U=cn^{\prime}
\]

Similarly, multiplying equations $18,19,20$, as well as $19,21,22$ and $20,22,23$, by $\mathfrak{A}^{\prime},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime}$, respectively, we obtain
\[
Q=a^{\prime}n,\quad R+S=2b^{\prime}n,\quad T=c^{\prime}n
\]

\SourceLeaf{250}
This gives the \textsc{third conclusion}: \textit{The numbers $a,2b,c$ are proportional to the numbers $P,R-S,U$, and if their ratio to the latter is put as 1 to $n^{\prime}$, then $n^{\prime}$ is a square root of $\frac{d^{\prime}}{D}$; similarly, the numbers $a^{\prime},2b^{\prime},c^{\prime}$ have the same ratio to $Q,R+S,T$, and if this is put as 1 to $n$, then $n$ is a square root of $\frac{d}{D}$.}

The quantities $n,n^{\prime}$, however, may be either positive or negative square roots of $\frac{d}{D},\frac{d^{\prime}}{D}$. This gives us a distinction that may seem fruitless at first, but whose use will become clear enough below. Namely, in the transformation of the form $F$ into $ff^{\prime}$, we will say that the form $f$ is taken \textit{directly} when $n$ is positive, and \textit{inversely} when $n$ is negative; similarly, $f^{\prime}$ is taken directly or inversely according as $n^{\prime}$ is positive or negative. If we also require that $k$ be $=1$, the form $F$ will be said to be composed \textit{either} directly of both forms $f,f^{\prime}$, \textit{or} inversely of both, \textit{or} directly of $f$ and inversely of $f^{\prime}$, \textit{or} inversely of $f$ and directly of $f^{\prime}$, according as $n,n^{\prime}$ are both positive, both negative, the first positive and the second negative, or the first negative and the second positive. Anyone will readily understand that these relations do not depend on the order in which the forms $f,f^{\prime}$ are placed (see the first note to this article).

We further observe that the greatest common divisor of the numbers $P,\allowbreak Q,\allowbreak R,\allowbreak S,\allowbreak T,\allowbreak U$, namely $k$, divides the numbers $mn^{\prime},m^{\prime}n$ (as is clear from the values established above), and so the square $kk$ divides $mmn^{\prime}n^{\prime},m^{\prime}m^{\prime}nn$, and $Dkk$ divides $d^{\prime}mm,dm^{\prime}m^{\prime}$. Conversely, every common divisor of $mn^{\prime},m^{\prime}n$ also divides $k$. For let $e$ be such a divisor; it clearly also divides the numbers $an^{\prime},2bn^{\prime},cn^{\prime},a^{\prime}n,2b^{\prime}n,c^{\prime}n$, \textit{i.e.}, the numbers $P,R-S,U,Q,R+S,T$, and therefore also $2R$ and $2S$. Now if $\frac{2R}{e}$ were odd, $\frac{2S}{e}$ would have to be odd too (since their sum and difference are even), and so their product would also be odd. But this product is $=\frac{4}{ee}(b^{\prime}b^{\prime}nn-bbn^{\prime}n^{\prime})=\frac{4}{ee}(d^{\prime}nn+a^{\prime}c^{\prime}nn-dn^{\prime}n^{\prime}-acn^{\prime}n^{\prime})=\frac{4}{ee}(a^{\prime}c^{\prime}nn-acn^{\prime}n^{\prime})$ and is therefore even, since $e$ divides $a^{\prime}n,c^{\prime}n,an^{\prime},cn^{\prime}$. So $\frac{2R}{e}$ is necessarily even, and therefore $R$, as well as $S$, is divisible by $e$. Since $e$ thus divides all six numbers $P,Q,R,S,T,U$, it also divides their greatest common divisor $k$. \textit{Q. E. D.} --- We conclude that $k$ is the greatest common divisor of the numbers $mn^{\prime},m^{\prime}n$; from this it is easy to see that \textit{$Dkk$ is the greatest common divisor of the numbers $dm^{\prime}m^{\prime},d^{\prime}mm$.} This is the \textsc{fourth conclusion}. So whenever $F$ is composed of $f$ and $f^{\prime}$, $D$ is clearly the greatest common divisor of the numbers $dm^{\prime}n^{\prime},d^{\prime}mm$, and conversely; this property could also have been adopted as the definition of a composed form. Thus a form composed of the
\SourceLeaf{251}
forms $f,f^{\prime}$ has the greatest possible determinant among all forms transformable into the product $ff^{\prime}$.

Before we can proceed further, we must first determine more precisely the value of $\Delta$, which we have shown to be $=\surd dd^{\prime}=\surd DDnnn^{\prime}n^{\prime}$, but whose \textit{sign} has not yet been determined by this. For this purpose, from the fundamental equations 1---11 we derive $DPQ=\Delta aa^{\prime}$ (this equation comes from $5.6-1.11$), and so $Daa^{\prime}nn^{\prime}=\Delta aa^{\prime}$, from which, unless one of the numbers $a,a^{\prime}$ is $=0$, we get $\Delta=Dnn^{\prime}$. But in exactly the same way, eight other equations can be derived from the fundamental equations, in which $Dnn^{\prime}$ on the left and $\Delta$ on the right are multiplied by $2ab^{\prime},ac^{\prime},2ba^{\prime},4bb^{\prime},2bc^{\prime},ca^{\prime},2cb^{\prime},cc^{\prime}$\HistoricalNote{*)}{For brevity we must leave out the analysis, which readers can easily find for themselves.}. From this we easily conclude, since neither all of $a,2b,c$ nor all of $a^{\prime},2b^{\prime},c^{\prime}$ can be $=0$, that in all cases $\Delta=Dnn^{\prime}$, and therefore $\Delta$ has the same sign as $D,d,d^{\prime}$, or the opposite sign, according as $n,n^{\prime}$ have the same or different signs.

We further observe that the numbers $aa^{\prime},2ab^{\prime},ac^{\prime},2ba^{\prime},4bb^{\prime},2bc^{\prime},ca^{\prime},2cb^{\prime},cc^{\prime},2bb^{\prime}+2\Delta,2bb^{\prime}-2\Delta$ are all divisible by $mm^{\prime}$. This is evident for the first nine; for the other two, it can be proved in the same way as we showed above that $R$ and $S$ are divisible by $e$. Namely, $4bb^{\prime}+4\Delta$ and $4bb^{\prime}-4\Delta$ are clearly divisible by $mm^{\prime}$ (since $4\Delta=\surd16dd^{\prime}$, and $4d$ is divisible by $mm$, $4d^{\prime}$ by $m^{\prime}m^{\prime}$, and therefore $16dd^{\prime}$ by $mmm^{\prime}m^{\prime}$ and $4\Delta$ by $mm^{\prime}$), and the difference of the quotients is even; their product is easily shown to be even, so each quotient is even, and $2bb^{\prime}+2\Delta,2bb^{\prime}-2\Delta$ are divisible by $mm^{\prime}$.

The following six equations are now easily deduced from the eleven fundamental equations:
\[
\begin{aligned}
APP&=aa^{\prime}q^{\prime}q^{\prime}-2ab^{\prime}qq^{\prime}+ac^{\prime}qq\\
AQQ&=aa^{\prime}q^{\prime\prime}q^{\prime\prime}-2ba^{\prime}qq^{\prime\prime}+ca^{\prime}qq\\
ARR&=aa^{\prime}q^{\prime\prime\prime}q^{\prime\prime\prime}-2(bb^{\prime}+\Delta)qq^{\prime\prime\prime}+cc^{\prime}qq\\
ASS&=ac^{\prime}q^{\prime\prime}q^{\prime\prime}-2(bb^{\prime}-\Delta)q^{\prime}q^{\prime\prime}+ca^{\prime}q^{\prime}q^{\prime}\\
ATT&=ac^{\prime}q^{\prime\prime\prime}q^{\prime\prime\prime}-2bc^{\prime}q^{\prime}q^{\prime\prime\prime}+cc^{\prime}q^{\prime}q^{\prime}\\
AUU&=ca^{\prime}q^{\prime\prime\prime}q^{\prime\prime\prime}-2cb^{\prime}q^{\prime\prime}q^{\prime\prime\prime}+cc^{\prime}q^{\prime\prime}q^{\prime\prime}
\end{aligned}
\]

It follows that all of $APP,AQQ$, etc. are divisible by $mm^{\prime}$, and from this, since $kk$ is the greatest common divisor of the numbers $PP,QQ,$
\SourceLeaf{252}
$RR$, etc., it is easy to deduce that $Akk$ is also divisible by $mm^{\prime}$. If we substitute for $a,2b,c$, $a^{\prime},2b^{\prime},c^{\prime}$ their values $\frac{P}{n^{\prime}}$, etc., or $\frac{1}{n^{\prime}}(pq^{\prime}-qp^{\prime})$, etc., these become six other equations, in which the right sides are products of the quantity $\frac{1}{nn^{\prime}}(q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime})$ with $PP,QQ,RR$, etc. We leave this very easy calculation to the readers. It follows (since not all of $PP,QQ$, etc. can be $=0$) that $Ann^{\prime}=q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime}$.

Similarly, six other equations are derived from the fundamental equations, differing from the previous ones only in that $A$ is everywhere replaced by $C$, and $q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ by $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$, respectively. We do not write them down, for brevity. In the same way it follows that $Ckk$ is divisible by $mm^{\prime}$ and that $Cnn^{\prime}=p^{\prime}p^{\prime\prime}-pp^{\prime\prime\prime}$.

Finally, the same source gives these six equations:
\[
\begin{aligned}
BPP&=-aa^{\prime}p^{\prime}q^{\prime}+ab^{\prime}(pq^{\prime}+qp^{\prime})-ac^{\prime}pq\\
BQQ&=-aa^{\prime}p^{\prime\prime}q^{\prime\prime}+ba^{\prime}(pq^{\prime\prime}+qp^{\prime\prime})-ca^{\prime}pq\\
BRR&=-aa^{\prime}p^{\prime\prime\prime}q^{\prime\prime\prime}+(bb^{\prime}+\Delta)(pq^{\prime\prime\prime}+qp^{\prime\prime\prime})-cc^{\prime}pq\\
BSS&=-ac^{\prime}p^{\prime\prime}q^{\prime\prime}+(bb^{\prime}-\Delta)(p^{\prime}q^{\prime\prime}+q^{\prime}p^{\prime\prime})-ca^{\prime}p^{\prime}q^{\prime}\\
BTT&=-ac^{\prime}p^{\prime\prime\prime}q^{\prime\prime\prime}+bc^{\prime}(p^{\prime}q^{\prime\prime\prime}+q^{\prime}p^{\prime\prime\prime})-cc^{\prime}p^{\prime}q^{\prime}\\
BUU&=-ca^{\prime}p^{\prime\prime\prime}q^{\prime\prime\prime}+cb^{\prime}(p^{\prime\prime}q^{\prime\prime\prime}+q^{\prime\prime}p^{\prime\prime\prime})-cc^{\prime}p^{\prime\prime}q^{\prime\prime}
\end{aligned}
\]
from which we conclude, just as before, that $2Bkk$ is divisible by $mm^{\prime}$ and that $2Bnn^{\prime}=pq^{\prime\prime\prime}+qp^{\prime\prime\prime}-p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime}$.

Since $Akk,2Bkk,Ckk$ are therefore divisible by $mm^{\prime}$, we readily see that $Mkk$ must also be divisible by $mm^{\prime}$. But the fundamental equations show that $M$ divides $aa^{\prime},\allowbreak 2ab^{\prime},\allowbreak ac^{\prime},\allowbreak 2ba^{\prime},\allowbreak 4bb^{\prime},\allowbreak 2bc^{\prime},\allowbreak ca^{\prime},\allowbreak 2cb^{\prime},\allowbreak cc^{\prime}$, and therefore also $am^{\prime},2bm^{\prime},cm^{\prime}$ (the greatest common divisors of the first, middle and last three, respectively); finally, it also divides $mm^{\prime}$, their greatest common divisor. So in the case where the form $F$ is composed of the forms $f,f^{\prime}$, or $k=1$, we necessarily have $M=mm^{\prime}$. This is the \textsc{fifth conclusion}.

If the greatest common divisor of the numbers $A,B,C$ is $\mathfrak{M}$, it is either $=M$ (when the form $F$ is properly primitive or derived from a properly primitive form) or $=\frac{1}{2}M$ (when $F$ is improperly primitive or derived from an improperly primitive form); similarly, if we denote the greatest common divisors of the numbers $a,b,c;\ a^{\prime},b^{\prime},c^{\prime}$ by $\mathfrak{m},\mathfrak{m}^{\prime}$, respectively, then $\mathfrak{m}$ is either $=m$ or $\frac{1}{2}m$, and $\mathfrak{m}^{\prime}$ either $=m^{\prime}$ or $=\frac{1}{2}m^{\prime}$. Now clearly $\mathfrak{m}\mathfrak{m}$ divides $d^{\prime}$, $\mathfrak{m}^{\prime}\mathfrak{m}^{\prime}$ divides $d^{\prime}$, and therefore $\mathfrak{m}\mathfrak{m}\mathfrak{m}^{\prime}\mathfrak{m}^{\prime}$ divides $dd^{\prime}$ or $\Delta\Delta$, and $\mathfrak{m}\mathfrak{m}^{\prime}$ divides $\Delta$.
\SourceLeaf{253}
From the last six equations for $BPP$, etc. it then follows that $\mathfrak{m}\mathfrak{m}^{\prime}$ divides $Bkk$ and so (since it also divides $Akk,Ckk$) also $\mathfrak{M}kk$. Thus whenever $F$ is composed of $f,f^{\prime}$, $\mathfrak{m}\mathfrak{m}^{\prime}$ divides $\mathfrak{M}$. So when, in this case, both $f,f^{\prime}$ are properly primitive or derived from properly primitive forms, or $\mathfrak{m}\mathfrak{m}^{\prime}=mm^{\prime}=M$, we have $\mathfrak{M}=M$, or $F$ is a similar form. But when, under the same assumption, either both $f,f^{\prime}$ or at least one of them is improperly primitive or derived from an improperly primitive form, for \textit{example} the form $f$, the fundamental equations show that $aa^{\prime},2ab^{\prime},ac^{\prime},ba^{\prime},2bb^{\prime},bc^{\prime},ca^{\prime},2cb^{\prime},cc^{\prime}$ are divisible by $\mathfrak{M}$, and therefore also $am^{\prime},bm^{\prime},cm^{\prime}$, and consequently $\mathfrak{m}m^{\prime}=\frac{1}{2}mm^{\prime}=\frac{1}{2}M$ too. So in this case we necessarily have $\mathfrak{M}=\frac{1}{2}M$, or the form $F$ is also improperly primitive or derived from an improperly primitive form. These give the \textsc{sixth conclusion}.

Finally, we observe that if the nine equations
\[
\begin{gathered}
an^{\prime}=P,\quad 2bn^{\prime}=R-S,\quad cn^{\prime}=U\\
a^{\prime}n=Q,\quad 2b^{\prime}n=R+S,\quad c^{\prime}n=T\\
\begin{gathered}Ann^{\prime}=q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime},\\2Bnn^{\prime}=pq^{\prime\prime\prime}+qp^{\prime\prime\prime}-p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime},\\Cnn^{\prime}=p^{\prime}p^{\prime\prime}-pp^{\prime\prime\prime}\end{gathered}
\end{gathered}
\]
(which we will denote by $\Omega$, since we will often need to return to them below) are \textit{assumed} to hold, even treating $n,n^{\prime}$ as unknowns, but neither being $=0$, substitution readily confirms that the fundamental equations $1\ldots9$ are necessarily true as well, or that the form $(A,B,C)$ passes by the substitution $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ into the product of the forms $(a,b,c)(a^{\prime},b^{\prime},c^{\prime})$; and also that
\[
bb-ac=nn(BB-AC),\quad b^{\prime}b^{\prime}-a^{\prime}c^{\prime}=n^{\prime}n^{\prime}(BB-AC)
\]
We leave to the readers' efforts the calculation, which would be too long to include here.

\clearpage
%% ---- begin sections/fifth_section_236.tex (inlined; the line after its last line continues the line that input it)
\Article{236}
\textsc{Problem.} \textit{Given two forms whose determinants are either equal or at least have the ratio of squares to one another, find a form composed of them.}

\textit{Solution.} Let the forms to be composed be $(a,b,c)\ldots f$, $(a^{\prime},b^{\prime},c^{\prime})\ldots f^{\prime}$; let their determinants be $d,d^{\prime}$; let the greatest common divisors of the numbers $a,2b,c;\ a^{\prime},2b^{\prime},c^{\prime}$ be $m,m^{\prime}$, respectively; let the greatest common divisor of the numbers $dm^{\prime}m^{\prime},d^{\prime}mm$, taken with the same sign as $d,d^{\prime}$,
\SourceLeaf{254}
be $D$. Then $\frac{dm^{\prime}m^{\prime}}{D},\frac{d^{\prime}mm}{D}$ are positive, relatively prime numbers whose product is a square; so they are themselves squares (Article 21). Thus $\sqrt{\frac{d}{D}},\sqrt{\frac{d^{\prime}}{D}}$ are rational quantities, which we put $=n,n^{\prime}$, taking for $n$ the positive or negative value according as the form $f$ is to enter the composition directly or inversely; similarly, we determine the sign of $n^{\prime}$ from the way in which $f^{\prime}$ is to enter the composition. Thus $mn^{\prime},m^{\prime}n$ are relatively prime integers; but $n$ and $n^{\prime}$ may also be fractions. Having done this, we observe that $an^{\prime},cn^{\prime},a^{\prime}n,c^{\prime}n,bn^{\prime}+b^{\prime}n,bn^{\prime}-b^{\prime}n$ are integers. This is evident for the first four (since $an^{\prime}=\frac{a}{m}mn^{\prime}$, etc.); for the other two, it is proved in the same way as we proved in the preceding article that $R$ and $S$ are divisible by $e$.

Now take any four integers $\mathfrak{Q},\mathfrak{Q}^{\prime},\mathfrak{Q}^{\prime\prime},\mathfrak{Q}^{\prime\prime\prime}$, with only the condition that the four quantities on the left in the following equation (I) are not all $=0$ at once, and put
\[
\begin{aligned}
\mathfrak{Q}^{\prime}an^{\prime}+\mathfrak{Q}^{\prime\prime}a^{\prime}n+\mathfrak{Q}^{\prime\prime\prime}(bn^{\prime}+b^{\prime}n)&=\mu q\qquad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\qquad\text{(I)}\\
-\mathfrak{Q}an^{\prime}+\mathfrak{Q}^{\prime\prime\prime}c^{\prime}n-\mathfrak{Q}^{\prime\prime}(bn^{\prime}-b^{\prime}n)&=\mu q^{\prime}\\
\mathfrak{Q}^{\prime\prime\prime}cn^{\prime}-\mathfrak{Q}a^{\prime}n+\mathfrak{Q}^{\prime}(bn^{\prime}-b^{\prime}n)&=\mu q^{\prime\prime}\\
-\mathfrak{Q}^{\prime\prime}cn^{\prime}-\mathfrak{Q}^{\prime}c^{\prime}n-\mathfrak{Q}(bn^{\prime}+b^{\prime}n)&=\mu q^{\prime\prime\prime}
\end{aligned}
\]
so that $q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ are integers with no common divisor. We achieve this by taking for $\mu$ the greatest common divisor of the four numbers on the left in these equations. Then, by Article 40, four integers $\mathfrak{P},\mathfrak{P}^{\prime},\mathfrak{P}^{\prime\prime},\mathfrak{P}^{\prime\prime\prime}$ can be found such that
\[
\mathfrak{P}q+\mathfrak{P}^{\prime}q^{\prime}+\mathfrak{P}^{\prime\prime}q^{\prime\prime}+\mathfrak{P}^{\prime\prime\prime}q^{\prime\prime\prime}=1
\]
Now determine the numbers $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$ by the following equations:
\[
\begin{aligned}
\mathfrak{P}^{\prime}an^{\prime}+\mathfrak{P}^{\prime\prime}a^{\prime}n+\mathfrak{P}^{\prime\prime\prime}(bn^{\prime}+b^{\prime}n)&=p\qquad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\qquad\text{(II)}\\
-\mathfrak{P}an^{\prime}+\mathfrak{P}^{\prime\prime\prime}c^{\prime}n-\mathfrak{P}^{\prime\prime}(bn^{\prime}-b^{\prime}n)&=p^{\prime}\\
\mathfrak{P}^{\prime\prime\prime}cn^{\prime}-\mathfrak{P}a^{\prime}n+\mathfrak{P}^{\prime}(bn^{\prime}-b^{\prime}n)&=p^{\prime\prime}\\
-\mathfrak{P}^{\prime\prime}cn^{\prime}-\mathfrak{P}^{\prime}c^{\prime}n-\mathfrak{P}(bn^{\prime}+b^{\prime}n)&=p^{\prime\prime\prime}
\end{aligned}
\]
Finally, put
\[
\begin{gathered}q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime}=Ann^{\prime},\\pq^{\prime\prime\prime}+qp^{\prime\prime\prime}-p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime}=2Bnn^{\prime},\\p^{\prime}p^{\prime\prime}-pp^{\prime\prime\prime}=Cnn^{\prime}\end{gathered}
\]
\SourceLeaf{255}
Then $A,B,C$ are integers, and the form $(A,B,C)\ldots F$ is composed of the forms $f,f^{\prime}$.

\textit{Proof.} I. From equations I, the following four equations are confirmed without difficulty:
\[
\begin{aligned}
0&=q^{\prime}cn^{\prime}-q^{\prime\prime}c^{\prime}n-q^{\prime\prime\prime}(bn^{\prime}-b^{\prime}n)\qquad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\qquad\text{(III)}\\
0&=qcn^{\prime}+q^{\prime\prime\prime}a^{\prime}n-q^{\prime\prime}(bn^{\prime}+b^{\prime}n)\\
0&=q^{\prime\prime\prime}an^{\prime}+qc^{\prime}n-q^{\prime}(bn^{\prime}+b^{\prime}n)\\
0&=q^{\prime\prime}an^{\prime}-q^{\prime}a^{\prime}n-q(bn^{\prime}-b^{\prime}n)
\end{aligned}
\]

II. Now suppose that the integers $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{A}^{\prime},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime},\mathfrak{N},\mathfrak{N}^{\prime}$ have been determined so that
\[
\begin{aligned}
\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c&=m\\
\mathfrak{A}^{\prime}a^{\prime}+2\mathfrak{B}^{\prime}b^{\prime}+\mathfrak{C}^{\prime}c^{\prime}&=m^{\prime}\\
\mathfrak{N}m^{\prime}n+\mathfrak{N}^{\prime}mn^{\prime}&=1
\end{aligned}
\]
Then we have
\[
\begin{aligned}\mathfrak{A}a\mathfrak{N}^{\prime}n^{\prime}&+2\mathfrak{B}b\mathfrak{N}^{\prime}n^{\prime}+\mathfrak{C}c\mathfrak{N}^{\prime}n^{\prime}\\&+\mathfrak{A}^{\prime}a^{\prime}\mathfrak{N}n+2\mathfrak{B}^{\prime}b^{\prime}\mathfrak{N}n+\mathfrak{C}^{\prime}c^{\prime}\mathfrak{N}n=1\end{aligned}
\]
From this and equations (III), we readily confirm that if we put
\[
\begin{aligned}
-q^{\prime}\mathfrak{A}\mathfrak{N}^{\prime}-q^{\prime\prime}\mathfrak{A}^{\prime}\mathfrak{N}-q^{\prime\prime\prime}(\mathfrak{B}\mathfrak{N}^{\prime}+\mathfrak{B}^{\prime}\mathfrak{N})&=\mathfrak{q}\\
q\mathfrak{A}\mathfrak{N}^{\prime}-q^{\prime\prime\prime}\mathfrak{C}^{\prime}\mathfrak{N}+q^{\prime\prime}(\mathfrak{B}\mathfrak{N}^{\prime}-\mathfrak{B}^{\prime}\mathfrak{N})&=\mathfrak{q}^{\prime}\\
-q^{\prime\prime\prime}\mathfrak{C}\mathfrak{N}^{\prime}+q\mathfrak{A}^{\prime}\mathfrak{N}-q^{\prime}(\mathfrak{B}\mathfrak{N}^{\prime}-\mathfrak{B}^{\prime}\mathfrak{N})&=\mathfrak{q}^{\prime\prime}\\
q^{\prime\prime}\mathfrak{C}\mathfrak{N}^{\prime}+q^{\prime}\mathfrak{C}^{\prime}\mathfrak{N}+q(\mathfrak{B}\mathfrak{N}^{\prime}+\mathfrak{B}^{\prime}\mathfrak{N})&=\mathfrak{q}^{\prime\prime\prime}
\end{aligned}
\]
we have
\[
\begin{aligned}
\mathfrak{q}^{\prime}an^{\prime}+\mathfrak{q}^{\prime\prime}a^{\prime}n+\mathfrak{q}^{\prime\prime\prime}(bn^{\prime}+b^{\prime}n)&=q\qquad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\qquad\text{(IV)}\\
-\mathfrak{q}an^{\prime}+\mathfrak{q}^{\prime\prime\prime}c^{\prime}n-\mathfrak{q}^{\prime\prime}(bn^{\prime}-b^{\prime}n)&=q^{\prime}\\
\mathfrak{q}^{\prime\prime\prime}cn^{\prime}-\mathfrak{q}a^{\prime}n+\mathfrak{q}^{\prime}(bn^{\prime}-b^{\prime}n)&=q^{\prime\prime}\\
-\mathfrak{q}^{\prime\prime}cn^{\prime}-\mathfrak{q}^{\prime}c^{\prime}n-\mathfrak{q}(bn^{\prime}+b^{\prime}n)&=q^{\prime\prime\prime}
\end{aligned}
\]

Whenever $\mu=1$, these equations are unnecessary; in their place we can keep equations (I), to which they are entirely analogous. If we now work out from equations II, IV the values of $Ann^{\prime},2Bnn^{\prime},Cnn^{\prime}$ (\textit{i.e.}, of the numbers $q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime}$, etc.), and remove the terms that cancel one another, we find that the terms of each
\SourceLeaf{256}
are products of integers either with $nn^{\prime}$, with $dn^{\prime}n^{\prime}$, or with $d^{\prime}nn$, and that all the terms making up $2Bnn^{\prime}$ also contain the factor 2. From this (since $dn^{\prime}n^{\prime}=d^{\prime}nn$, and so $\frac{dn^{\prime}n^{\prime}}{nn^{\prime}}=\frac{d^{\prime}nn}{nn^{\prime}}=\sqrt{dd^{\prime}}$ are integers) we conclude that $A,B,C$ are integers. \textit{Q. E. P.}

III. Substituting from equations (II) the values of $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$, we readily verify, with the help of equations (III) and of
\[
\mathfrak{P}q+\mathfrak{P}^{\prime}q^{\prime}+\mathfrak{P}^{\prime\prime}q^{\prime\prime}+\mathfrak{P}^{\prime\prime\prime}q^{\prime\prime\prime}=1
\]
that
\[
\begin{aligned}
pq^{\prime}-qp^{\prime}&=an^{\prime},\\ pq^{\prime\prime\prime}-qp^{\prime\prime\prime}-p^{\prime}q^{\prime\prime}+q^{\prime}p^{\prime\prime}&=2bn^{\prime},\\p^{\prime\prime}q^{\prime\prime\prime}-q^{\prime\prime}p^{\prime\prime\prime}&=cn^{\prime}\\
pq^{\prime\prime}-qp^{\prime\prime}&=a^{\prime}n,\\ pq^{\prime\prime\prime}-qp^{\prime\prime\prime}+p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime}&=2b^{\prime}n,\\p^{\prime}q^{\prime\prime\prime}-q^{\prime}p^{\prime\prime\prime}&=c^{\prime}n
\end{aligned}
\]
These equations are identical to the first six ($\Omega$) of the preceding article; the other three already hold by hypothesis. So (\textit{at the end of the same article}) the form $F$ passes into $ff^{\prime}$ by the substitution $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime}\,q^{\prime\prime\prime}$; its determinant is $=D$, or equal to the greatest common divisor of the numbers $dm^{\prime}m^{\prime},d^{\prime}mm$, and therefore, by the fourth conclusion of the preceding article, $F$ is composed of $f,f^{\prime}$. \textit{Q. E. S.} Finally, it is easy to see that $F$ is composed of $f,f^{\prime}$ \textit{in the way} required, since the signs of the quantities $n,n^{\prime}$ were determined correctly from the start.

\clearpage
%% ---- begin sections/fifth_section_237_239.tex (inlined; the line after its last line continues the line that input it)
\Article{237}
\textsc{Theorem.} \textit{If a form $F$ is transformable into the product of two forms $f,f^{\prime}$, and the form $f^{\prime}$ contains the form $f^{\prime\prime}$, then $F$ is also transformable into the product of the forms $f,f^{\prime\prime}$.}

\textit{Proof.} Keep all the notation of Article 235 for the forms $F,f,f^{\prime}$; let the form $f^{\prime\prime}$ be $=(a^{\prime\prime},b^{\prime\prime},c^{\prime\prime})$, and let $f^{\prime}$ pass into $f^{\prime\prime}$ by the substitution $\alpha.\ \beta,\gamma,\delta$. Then it is easy to see that $F$ passes into $ff^{\prime\prime}$ by the substitution
\[
\begin{array}{llll}
\alpha p+\gamma p^{\prime},&\beta p+\delta p^{\prime},&\alpha p^{\prime\prime}+\gamma p^{\prime\prime\prime},&\beta p^{\prime\prime}+\delta p^{\prime\prime\prime}\\
\alpha q+\gamma q^{\prime},&\beta q+\delta q^{\prime},&\alpha q^{\prime\prime}+\gamma q^{\prime\prime\prime},&\beta q^{\prime\prime}+\delta q^{\prime\prime\prime}
\end{array}
\qquad\text{\textit{Q. E. D.}}
\]

For brevity, put the coefficients
\[
\begin{gathered}\alpha p+\gamma p^{\prime},\quad\beta p+\delta p^{\prime}\ \text{etc.}\\=\mathfrak{P},\mathfrak{P}^{\prime},\mathfrak{P}^{\prime\prime},\mathfrak{P}^{\prime\prime\prime};\quad\mathfrak{Q},\mathfrak{Q}^{\prime},\mathfrak{Q}^{\prime\prime},\mathfrak{Q}^{\prime\prime\prime}\end{gathered}
\]
\SourceLeaf{257}
and the number $\alpha\delta-\beta\gamma=e$; from equations $\Omega$ of Article 235 we readily verify that
\[
\begin{aligned}
\mathfrak{P}\mathfrak{Q}^{\prime}-\mathfrak{Q}\mathfrak{P}^{\prime}&=an^{\prime}e\\
\mathfrak{P}\mathfrak{Q}^{\prime\prime\prime}-\mathfrak{Q}\mathfrak{P}^{\prime\prime\prime}-\mathfrak{P}^{\prime}\mathfrak{Q}^{\prime\prime}+\mathfrak{Q}^{\prime}\mathfrak{P}^{\prime\prime}&=2bn^{\prime}e\\
\mathfrak{P}^{\prime\prime}\mathfrak{Q}^{\prime\prime\prime}-\mathfrak{Q}^{\prime\prime}\mathfrak{P}^{\prime\prime\prime}&=cn^{\prime}e\\
\mathfrak{P}\mathfrak{Q}^{\prime\prime}-\mathfrak{Q}\mathfrak{P}^{\prime\prime}&=\alpha\alpha a^{\prime}n+2\alpha\gamma b^{\prime}n+\gamma\gamma c^{\prime}n=a^{\prime\prime}n\\
\mathfrak{P}\mathfrak{Q}^{\prime\prime\prime}-\mathfrak{Q}\mathfrak{P}^{\prime\prime\prime}+\mathfrak{P}^{\prime}\mathfrak{Q}^{\prime\prime}-\mathfrak{Q}^{\prime}\mathfrak{P}^{\prime\prime}&=2b^{\prime\prime}n\\
\mathfrak{P}^{\prime}\mathfrak{Q}^{\prime\prime\prime}-\mathfrak{Q}^{\prime}\mathfrak{P}^{\prime\prime\prime}&=c^{\prime\prime}n\\
\mathfrak{Q}^{\prime}\mathfrak{Q}^{\prime\prime}-\mathfrak{Q}\mathfrak{Q}^{\prime\prime\prime}&=Ann^{\prime}e\\
\mathfrak{P}\mathfrak{Q}^{\prime\prime\prime}+\mathfrak{Q}\mathfrak{P}^{\prime\prime\prime}-\mathfrak{P}^{\prime}\mathfrak{Q}^{\prime\prime}-\mathfrak{Q}^{\prime}\mathfrak{P}^{\prime\prime}&=2Bnn^{\prime}e\\
\mathfrak{P}^{\prime}\mathfrak{P}^{\prime\prime}-\mathfrak{P}\mathfrak{P}^{\prime\prime\prime}&=Cnn^{\prime}e
\end{aligned}
\]
Now, denoting the determinant of the form $f^{\prime\prime}$ by $d^{\prime\prime}$, we have that $e$ is a square root of $\frac{d^{\prime\prime}}{d^{\prime}}$, positive or negative according as the form $f^{\prime}$ contains the form $f^{\prime\prime}$ properly or improperly. So $n^{\prime}e$ is a square root of $\frac{d^{\prime\prime}}{D}$. Thus the preceding nine equations are clearly entirely analogous to equations $\Omega$ of Article 235, and the form $f$ is taken in the transformation of the form $F$ into $ff^{\prime\prime}$ in the same way as in the transformation of the form $F$ into $ff^{\prime}$; but the form $f^{\prime\prime}$ is taken in the former either in the same way as $f^{\prime}$ in the latter, or in the opposite way, according as $f^{\prime}$ contains $f^{\prime\prime}$ properly or improperly.

\Needspace{8\baselineskip}
\Article{238}
\textsc{Theorem.} \textit{If a form $F$ is contained in a form $F^{\prime}$ and is transformable into the product of the forms $f,f^{\prime}$, then the form $F^{\prime}$ is also transformable into the same product.}

\textit{Proof.} Keeping the same notation as above for the forms $F,f,f^{\prime}$, and supposing that the form $F^{\prime}$ passes into $F$ by the substitution $\alpha,\beta,\gamma,\delta$, we readily see that $F^{\prime}$, by the substitution
\[
\begin{array}{llll}
\alpha p+\beta q,&\alpha p^{\prime}+\beta q^{\prime},&\alpha p^{\prime\prime}+\beta q^{\prime\prime},&\alpha p^{\prime\prime\prime}+\beta q^{\prime\prime\prime}\\
\gamma p+\delta q,&\gamma p^{\prime}+\delta q^{\prime},&\gamma p^{\prime\prime}+\delta q^{\prime\prime},&\gamma p^{\prime\prime\prime}+\delta q^{\prime\prime\prime}
\end{array}
\]
becomes the same as $F$ does by the substitution $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$, and therefore $F^{\prime}$ passes into $ff^{\prime}$ by that substitution. \textit{Q. E. D.}

Further, a calculation like the one in the preceding article readily confirms that $F^{\prime}$ is transformable into $ff^{\prime}$ in the same way as $F$, when $F^{\prime}$ contains $F$ properly; but when $F$ is improperly contained in $F^{\prime}$, the transformations of the form $F$ into $ff^{\prime}$ and of the form $F^{\prime}$ into $ff^{\prime}$ are opposite with respect to each of the forms $f,f^{\prime}$: namely,
\SourceLeaf{258}
whichever of these forms enters one transformation directly is taken inversely in the other.

Combining this theorem with the theorem of the preceding article gives the following more general one: \textit{If a form $F$ is transformable into the product $ff^{\prime}$, and the forms $f,f^{\prime}$ contain the forms $g,g^{\prime}$, respectively, while the form $F$ is contained in the form $G$, then $G$ is transformable into the product $gg^{\prime}$.} For by the theorem of this article, $G$ is transformable into $ff^{\prime}$, then by the theorem of the preceding article into $fg^{\prime}$, and by the same theorem also into $gg^{\prime}$. Further, if all three forms $f,f^{\prime},G$ contain the forms $g,g^{\prime},F$ properly, then $G$ is clearly transformable into $gg^{\prime}$ in the same way with respect to the forms $g,g^{\prime}$ as $F$ into $ff^{\prime}$ with respect to the forms $f,f^{\prime}$; the same happens if all three containments are improper. Finally, it is just as easy to determine \textit{how} $G$ is transformable into $gg^{\prime}$ if one of these containments differs from the other two.

If the forms $F,f,f^{\prime}$ are equivalent to the forms $G,g,g^{\prime}$, respectively, the latter have the same determinants as the former, and for the forms $f,f^{\prime}$, the numbers $m,m^{\prime}$ are the same for the forms $g,g^{\prime}$ (Article 161). From this, by the fourth conclusion of Article 235, we deduce without difficulty that in this case $G$ is \textit{composed} of $g,g^{\prime}$ if $F$ is composed of $f,f^{\prime}$. Also, the form $g$ enters the former composition in the same way as $f$ enters the latter, when $F$ is equivalent to $G$ in the same way as $f$ to $g$, and conversely; similarly, $g^{\prime}$ is taken in the former composition in the same or the opposite way as $f^{\prime}$ in the latter, according as the equivalence of the forms $f^{\prime},g^{\prime}$ is of the same or a different kind as the equivalence of the forms $F,G$.

\Needspace{8\baselineskip}
\Article{239}
\textsc{Theorem.} \textit{If a form $F$ is composed of the forms $f,f^{\prime}$, then every other form transformable into the product $ff^{\prime}$ in the same way as $F$ contains $F$ properly.}

\textit{Proof.} Keeping all the notation of Article 235 for $F,f,f^{\prime}$, equations $\Omega$ hold here too. Suppose the form $F^{\prime}=(A^{\prime},B^{\prime},C^{\prime})$, whose determinant is $=D^{\prime}$, passes into the product $ff^{\prime}$ by the substitution $\mathfrak{p},\mathfrak{p}^{\prime},\mathfrak{p}^{\prime\prime},\mathfrak{p}^{\prime\prime\prime};\ \mathfrak{q},\mathfrak{q}^{\prime},\mathfrak{q}^{\prime\prime},\mathfrak{q}^{\prime\prime\prime}$, and denote the numbers
\[
\begin{gathered}\mathfrak{p}\mathfrak{q}^{\prime}-\mathfrak{q}\mathfrak{p}^{\prime},\quad
\mathfrak{p}\mathfrak{q}^{\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime},\quad
\mathfrak{p}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime\prime}.\\
\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime}-\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime},\quad
\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime\prime},\quad
\mathfrak{p}^{\prime\prime}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}^{\prime\prime}\mathfrak{p}^{\prime\prime\prime}\end{gathered}
\]
by
\[
P^{\prime},Q^{\prime},R^{\prime},S^{\prime},T^{\prime},U^{\prime}
\]
\SourceLeaf{259}
respectively. Then we have nine equations entirely analogous to $\Omega$, namely
\[
\begin{gathered}
P^{\prime}=a\mathfrak{n}^{\prime},\quad R^{\prime}-S^{\prime}=2b\mathfrak{n}^{\prime},\quad U^{\prime}=c\mathfrak{n}^{\prime}\\
Q^{\prime}=a^{\prime}\mathfrak{n},\quad R^{\prime}+S^{\prime}=2b^{\prime}\mathfrak{n},\quad T^{\prime}=c^{\prime}\mathfrak{n}\\
\mathfrak{q}^{\prime}\mathfrak{q}^{\prime\prime}-\mathfrak{q}\mathfrak{q}^{\prime\prime\prime}=A^{\prime}\mathfrak{n}\mathfrak{n}^{\prime},\\
\mathfrak{p}\mathfrak{q}^{\prime\prime\prime}+\mathfrak{q}\mathfrak{p}^{\prime\prime\prime}-\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime}-\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime}=2B^{\prime}\mathfrak{n}\mathfrak{n}^{\prime},\\
\mathfrak{p}^{\prime}\mathfrak{p}^{\prime\prime}-\mathfrak{p}\mathfrak{p}^{\prime\prime\prime}=C^{\prime}\mathfrak{n}\mathfrak{n}^{\prime}
\end{gathered}
\]
which we will denote by $\Omega^{\prime}$. Here the quantities $\mathfrak{n},\mathfrak{n}^{\prime}$ are square roots of $\frac{d}{D^{\prime}},\frac{d^{\prime}}{D^{\prime}}$, taken with the same signs as $n,n^{\prime}$, respectively; so if the positive square root of $\frac{D}{D^{\prime}}$ (which is an integer) is put $=k$, then $\mathfrak{n}=kn$, $\mathfrak{n}^{\prime}=kn^{\prime}$. From this and the first six equations in $\Omega$ and $\Omega^{\prime}$, we clearly have
\[
\begin{gathered}
P^{\prime}=kP,\quad Q^{\prime}=kQ,\quad R^{\prime}=kR\\
S^{\prime}=kS,\quad T^{\prime}=kT,\quad U^{\prime}=kU
\end{gathered}
\]
So by the lemma of Article 234, four integers $\alpha,\beta,\gamma,\delta$ can be determined such that
\[
\begin{aligned}
\alpha p+\beta q&=\mathfrak{p}.&\gamma p+\delta q&=\mathfrak{q}\\
\alpha p^{\prime}+\beta q^{\prime}&=\mathfrak{p}^{\prime},&\gamma p^{\prime}+\delta q^{\prime}&=\mathfrak{q}^{\prime}\ \text{etc.}
\end{aligned}
\]
and
\[
\alpha\delta-\beta\gamma=k
\]
Substituting these values of $\mathfrak{p},\mathfrak{q},\mathfrak{p}^{\prime},\mathfrak{q}^{\prime}$, etc. into the last three equations $\Omega^{\prime}$, we readily verify, with the help of the equations $\mathfrak{n}=kn,\ \mathfrak{n}^{\prime}=kn^{\prime}$ and the last three of $\Omega$, that
\[
\begin{aligned}
A^{\prime}\alpha\alpha+2B^{\prime}\alpha\gamma+C^{\prime}\gamma\gamma&=A\\
A^{\prime}\alpha\beta+B^{\prime}(\alpha\delta+\beta\gamma)+C^{\prime}\gamma\delta&=B\\
A^{\prime}\beta\beta+2B^{\prime}\beta\delta+C^{\prime}\delta\delta&=C
\end{aligned}
\]
Thus the form $F^{\prime}$ passes by the substitution $\alpha,\beta,\gamma,\delta$ (which is proper, since $\alpha\delta-\beta\gamma=k$ is positive) into $F$, \textit{i.e.}, it contains the form $F$ properly. \textit{Q. E. D.}

So if $F^{\prime}$ is also composed of the forms $f,f^{\prime}$ (in the same way as $F$ is composed of them), the forms $F,F^{\prime}$ have the same determinant, and are therefore properly equivalent. More generally, if a form $G$ is composed of the forms $g,g^{\prime}$ in the same way as
\SourceLeaf{260}
$F$ of $f,f^{\prime}$, respectively, and the forms $g,g^{\prime}$ are properly equivalent to $f,f^{\prime}$, then the forms $F,G$ are properly equivalent.

Since the case in which both forms enter the composition directly is the simplest, and the others are easily reduced to it, we will consider only this case below. Thus whenever a form is simply said to be composed of two others, we must always understand that it is properly composed of each of them\HistoricalNote{*)}{Similarly, in the composition of ratios (which has a close analogy with the composition of forms), it is usually understood that the ratios to be composed are to be taken directly, unless the opposite is stated.}. The same restriction will apply whenever a form is said to be transformable into the product of two others.

\clearpage
%% ---- begin sections/fifth_section_240_241.tex (inlined; the line after its last line continues the line that input it)
\Article{240}
\textsc{Theorem.} \textit{Suppose that from the forms $f,f^{\prime}$ the form $F$ is composed; from $F$ and $f^{\prime\prime}$ the form $\mathfrak{F}$; from $f,f^{\prime\prime}$ the form $F^{\prime}$; and from $F^{\prime}$ and $f^{\prime}$ the form $\mathfrak{F}^{\prime}$. Then the forms $\mathfrak{F},\mathfrak{F}^{\prime}$ are properly equivalent.}

\textit{Proof.} I. Let
\[
\begin{aligned}
f&=axx+2bxy+cyy\\
f^{\prime}&=a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}\\
f^{\prime\prime}&=a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2b^{\prime\prime}x^{\prime\prime}y^{\prime\prime}+c^{\prime\prime}y^{\prime\prime}y^{\prime\prime}\\
F&=AXX+2BXY+CYY\\
F^{\prime}&=A^{\prime}X^{\prime}X^{\prime}+2B^{\prime}X^{\prime}Y^{\prime}+C^{\prime}Y^{\prime}Y^{\prime}\\
\mathfrak{F}&=\mathfrak{A}\mathfrak{X}\mathfrak{X}+2\mathfrak{B}\mathfrak{X}\mathfrak{Y}+\mathfrak{C}\mathfrak{Y}\mathfrak{Y}\\
\mathfrak{F}^{\prime}&=\mathfrak{A}^{\prime}\mathfrak{X}^{\prime}\mathfrak{X}^{\prime}+2\mathfrak{B}^{\prime}\mathfrak{X}^{\prime}\mathfrak{Y}^{\prime}+\mathfrak{C}^{\prime}\mathfrak{Y}^{\prime}\mathfrak{Y}^{\prime}
\end{aligned}
\]
and let the determinants of these seven forms be $d,d^{\prime},d^{\prime\prime},D,D^{\prime},\mathfrak{D},\mathfrak{D}^{\prime}$, respectively. All have the same sign and the ratios of squares to one another. Further, let $m$ be the greatest common divisor of the numbers $a,2b,c$, and let $m^{\prime},m^{\prime\prime},M$ have similar meanings for the forms $f^{\prime},f^{\prime\prime};F$. Then, by the fourth conclusion of Article 235, $D$ is the greatest common divisor of the numbers $dm^{\prime}m^{\prime},d^{\prime}mm$, and therefore $Dm^{\prime\prime}m^{\prime\prime}$ of the numbers $dm^{\prime}m^{\prime}m^{\prime\prime}m^{\prime\prime},d^{\prime}mmm^{\prime\prime}m^{\prime\prime}$; $M=mm^{\prime}$; $\mathfrak{D}$ is the greatest common divisor of the numbers $Dm^{\prime\prime}m^{\prime\prime}$, $d^{\prime\prime}MM$, or of the numbers $Dm^{\prime\prime}m^{\prime\prime},d^{\prime\prime}mmm^{\prime}m^{\prime}$. It follows that $\mathfrak{D}$ is the greatest common divisor of the three numbers $dm^{\prime}m^{\prime}m^{\prime\prime}m^{\prime\prime},d^{\prime}mmm^{\prime\prime}m^{\prime\prime},d^{\prime\prime}mmm^{\prime}m^{\prime}$; but by a similar argument $\mathfrak{D}^{\prime}$ is the greatest common divisor of the same three numbers. So, since $\mathfrak{D},\mathfrak{D}^{\prime}$ have the same sign, we have $\mathfrak{D}=\mathfrak{D}^{\prime}$, or the forms $\mathfrak{F},\mathfrak{F}^{\prime}$ have the same determinant.

\SourceLeaf{261}
II. Now let $F$ pass into $ff^{\prime}$ by the substitution
\[
\begin{aligned}
X&=pxx^{\prime}+p^{\prime}xy^{\prime}+p^{\prime\prime}yx^{\prime}+p^{\prime\prime\prime}yy^{\prime}\\
Y&=qxx^{\prime}+q^{\prime}xy^{\prime}+q^{\prime\prime}yx^{\prime}+q^{\prime\prime\prime}yy^{\prime}
\end{aligned}
\]
and $\mathfrak{F}$ into $Ff^{\prime\prime}$ by the substitution
\[
\begin{aligned}
\mathfrak{X}&=\mathfrak{p}Xx^{\prime\prime}+\mathfrak{p}^{\prime}Xy^{\prime\prime}+\mathfrak{p}^{\prime\prime}Yx^{\prime\prime}+\mathfrak{p}^{\prime\prime\prime}Yy^{\prime\prime}\\
\mathfrak{Y}&=\mathfrak{q}Xx^{\prime\prime}+\mathfrak{q}^{\prime}Xy^{\prime\prime}+\mathfrak{q}^{\prime\prime}Yx^{\prime\prime}+\mathfrak{q}^{\prime\prime\prime}Yy^{\prime\prime}
\end{aligned}
\]
and denote the positive square roots of $\frac{d}{D},\frac{d^{\prime}}{D},\frac{D}{\mathfrak{D}}.\ \frac{d^{\prime\prime}}{\mathfrak{D}}$ by $n,n^{\prime},\mathfrak{N},\mathfrak{n}^{\prime\prime}$. Then, by Article 235, we have eighteen equations, half belonging to the transformation of the form $F$ into $ff^{\prime}$, the other half to that of the form $\mathfrak{F}$ into $Ff^{\prime\prime}$. The first is $pq^{\prime}-qp^{\prime}=an^{\prime}$; the others can easily be formed on its model, and we omit them here for brevity. The quantities $n,n^{\prime},\mathfrak{N},\mathfrak{n}^{\prime\prime}$, however, are rational, but not necessarily integers.

III. Substituting the values of $X,Y$ into those of $\mathfrak{X},\mathfrak{Y}$ gives a substitution of the following kind:
\[
\begin{aligned}
\mathfrak{X}={}&(1)xx^{\prime}x^{\prime\prime}+(2)xx^{\prime}y^{\prime\prime}+(3)xy^{\prime}x^{\prime\prime}+(4)xy^{\prime}y^{\prime\prime}\\
&+(5)yx^{\prime}x^{\prime\prime}+(6)yx^{\prime}y^{\prime\prime}+(7)yy^{\prime}x^{\prime\prime}+(8)yy^{\prime}y^{\prime\prime}\\
\mathfrak{Y}={}&(9)xx^{\prime}x^{\prime\prime}+(10)xx^{\prime}y^{\prime\prime}+(11)xy^{\prime}x^{\prime\prime}+(12)xy^{\prime}y^{\prime\prime}\\
&+(13)yx^{\prime}x^{\prime\prime}+(14)yx^{\prime}y^{\prime\prime}+(15)yy^{\prime}x^{\prime\prime}+(16)yy^{\prime}y^{\prime\prime}
\end{aligned}
\]
by which $\mathfrak{F}$ clearly passes into the product $ff^{\prime}f^{\prime\prime}$. The coefficient $(1)$ is $=p\mathfrak{p}+q\mathfrak{p}^{\prime\prime}$; we do not give the values of the other fifteen, since anyone can work them out without difficulty. Denote the number $(1)(10)-(2)(9)$ by $(1,2)$, the number $(1)(11)-(3)(9)$ by $(1,3)$, and, in general, $(g)(8+h)-(h)(8+g)$ by $(g,h)$, supposing $g,h$ to be distinct integers between 1 and 16, the larger being $h$\HistoricalNote{*)}{The present meaning of these symbols must not be confused with the meaning they had in Article 234; for the numbers expressed by them \textit{here} correspond exactly to those which, in Article 234, were multiplied by the numbers denoted \textit{there} by similar symbols.}; in this way we have twenty-eight symbols in all. Now, denoting the positive square roots of $\frac{d}{\mathfrak{D}},\frac{d^{\prime}}{\mathfrak{D}}$ by $\mathfrak{n},\mathfrak{n}^{\prime}$ (which are $=n\mathfrak{N},n^{\prime}\mathfrak{N}$), we derive the following 28 equations:

\SourceLeaf{262}
\[
\begin{aligned}
(1,2)&=aa^{\prime}\mathfrak{n}^{\prime\prime}\\
(1,3)&=aa^{\prime\prime}\mathfrak{n}^{\prime}\\
(1,4)&=ab^{\prime}\mathfrak{n}^{\prime\prime}+ab^{\prime\prime}\mathfrak{n}^{\prime}\\
(1,5)&=a^{\prime}a^{\prime\prime}\mathfrak{n}\\
(1,6)&=a^{\prime}b\mathfrak{n}^{\prime\prime}+a^{\prime}b^{\prime\prime}\mathfrak{n}\\
(1,7)&=a^{\prime\prime}b\mathfrak{n}^{\prime}+a^{\prime\prime}b^{\prime}\mathfrak{n}\\
(1,8)&=bb^{\prime}\mathfrak{n}^{\prime\prime}+bb^{\prime\prime}\mathfrak{n}^{\prime}+b^{\prime}b^{\prime\prime}\mathfrak{n}+\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime},\\
(2,3)&=ab^{\prime\prime}\mathfrak{n}^{\prime}-ab^{\prime}\mathfrak{n}^{\prime\prime}\\
(2,4)&=ac^{\prime\prime}\mathfrak{n}^{\prime}\\
(2,5)&=a^{\prime}b^{\prime\prime}\mathfrak{n}-a^{\prime}b\mathfrak{n}^{\prime\prime}\\
(2,6)&=a^{\prime}c^{\prime\prime}\mathfrak{n}\\
(2,7)&=bb^{\prime\prime}\mathfrak{n}^{\prime}+b^{\prime}b^{\prime\prime}\mathfrak{n}-bb^{\prime}\mathfrak{n}^{\prime\prime}-\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime},\\
(2,8)&=bc^{\prime\prime}\mathfrak{n}^{\prime}+b^{\prime}c^{\prime\prime}\mathfrak{n}\\
(3,4)&=ac^{\prime}\mathfrak{n}^{\prime\prime}
\end{aligned}
\]
\[
\begin{aligned}
(3,5)&=a^{\prime\prime}b^{\prime}\mathfrak{n}-a^{\prime\prime}b\mathfrak{n}^{\prime}\\
(3,6)&=bb^{\prime}\mathfrak{n}^{\prime\prime}+b^{\prime}b^{\prime\prime}\mathfrak{n}-bb^{\prime\prime}\mathfrak{n}^{\prime}-\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\\
(3,7)&=a^{\prime\prime}c^{\prime}\mathfrak{n}\\
(3,8)&=bc^{\prime}\mathfrak{n}^{\prime\prime}+b^{\prime\prime}c\mathfrak{n}\\
(4,5)&=b^{\prime}b^{\prime\prime}\mathfrak{n}-bb^{\prime}\mathfrak{n}^{\prime\prime}-bb^{\prime\prime}\mathfrak{n}^{\prime}+\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\\
(4,6)&=b^{\prime}c^{\prime\prime}\mathfrak{n}-bc^{\prime\prime}\mathfrak{n}^{\prime}\\
(4,7)&=b^{\prime\prime}c^{\prime}\mathfrak{n}-bc^{\prime}\mathfrak{n}^{\prime\prime}\\
(4,8)&=c^{\prime}c^{\prime\prime}\mathfrak{n}\\
(5,6)&=ca^{\prime}\mathfrak{n}^{\prime\prime}\\
(5,7)&=ca^{\prime\prime}\mathfrak{n}^{\prime}\\
(5,8)&=b^{\prime}c\mathfrak{n}^{\prime\prime}+b^{\prime\prime}c\mathfrak{n}^{\prime}\\
(6,7)&=b^{\prime\prime}c\mathfrak{n}^{\prime}-b^{\prime}c\mathfrak{n}^{\prime\prime}\\
(6,8)&=cc^{\prime\prime}\mathfrak{n}^{\prime}\\
(7,8)&=cc^{\prime}\mathfrak{n}^{\prime\prime}
\end{aligned}
\]
which we will denote by $\Phi$, and nine others:
\[
\begin{aligned}
(10)(11)-(9)(12)&=a\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{A}\\
(1)(12)-(2)(11)-(3)(10)+(4)(9)&=2a\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{B}\\
(2)(3)-(1)(4)&=a\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{C}\\
-(9)(16)+(10)(15)+(11)(14)-(12)(13)&=2b\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{A}\\
\begin{gathered}
(1)(16)-(2)(15)-(3)(14)+(4)(13)\{\\
+(5)(12)-(6)(11)-(7)(10)+(8)(9)\}
\end{gathered}&=4b\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{B}\\
-(1)(8)+(2)(7)+(3)(6)-(4)(5)&=2b\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{C}\\
(14)(15)-(13)(16)&=c\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{A}\\
(5)(16)-(6)(15)-(7)(14)+(8)(13)&=2c\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{B}\\
(6)(7)-(5)(8)&=c\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{C}
\end{aligned}
\]
which we will denote by $\Psi$\HistoricalNote{*)}{We should note that 18 other equations like these $\Psi$ can be derived, with the factors $a$, $2b$, $c$ on the right replaced by $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$; $a^{\prime\prime}$, $2b^{\prime\prime}$, $c^{\prime\prime}$. But we omit them, since they are not needed for our purpose.}.

IV. Deriving the origin of all these 37 equations would take too long. It will be enough to verify a few, on whose model the others can be proved without much difficulty.

\leavevmode\SourceLeaf{263}
1) We have
\[
\begin{aligned}
(1,2)&=(1)(10)-(2)(9)\\
&=(\mathfrak{p}\mathfrak{q}^{\prime}-\mathfrak{q}\mathfrak{p}^{\prime})pp\\&\quad+(\mathfrak{p}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime\prime}-\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime}+\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime})pq\\&\quad+(\mathfrak{p}^{\prime\prime}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}^{\prime\prime}\mathfrak{p}^{\prime\prime\prime})qq\\
&=\mathfrak{n}^{\prime\prime}(App+2Bpq+Cqq)=\mathfrak{n}^{\prime\prime}aa^{\prime}
\end{aligned}
\]
which is the first equation.

2) We obtain
\[
\begin{aligned}(1,3)&=(1)(11)-(3)(9)\\&=(\mathfrak{p}\mathfrak{q}^{\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime})(pq^{\prime}-qp^{\prime})\\&=a^{\prime\prime}\mathfrak{N}an^{\prime}=aa^{\prime\prime}\mathfrak{n}^{\prime}\end{aligned}
\]
the second equation.

3) We have
\[
\begin{aligned}
(1,8)&=(1)(16)-(8)(9)\\
&=(\mathfrak{p}\mathfrak{q}^{\prime}-\mathfrak{q}\mathfrak{p}^{\prime})pp^{\prime\prime\prime}\\&\quad+(\mathfrak{p}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime\prime})pq^{\prime\prime\prime}\\&\quad-(\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime}-\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime})qp^{\prime\prime\prime}\\&\quad+(\mathfrak{p}^{\prime\prime}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}^{\prime\prime}\mathfrak{p}^{\prime\prime\prime})qq^{\prime\prime\prime}\\
&=\mathfrak{n}^{\prime\prime}(App^{\prime\prime\prime}+B(pq^{\prime\prime\prime}+qp^{\prime\prime\prime})+Cqq^{\prime\prime\prime})\\&\quad+b^{\prime\prime}\mathfrak{N}(pq^{\prime\prime\prime}-qp^{\prime\prime\prime})\\
&=\mathfrak{n}^{\prime\prime}(bb^{\prime}+\surd dd^{\prime})+b^{\prime\prime}\mathfrak{N}(b^{\prime}n+bn^{\prime})\text{\textsuperscript{*)}}\\
&=\mathfrak{n}^{\prime\prime}bb^{\prime}+\mathfrak{n}^{\prime}bb^{\prime\prime}+\mathfrak{n}b^{\prime}b^{\prime\prime}+\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}
\end{aligned}
\]
\HistoricalDisplayNote{*)}{This follows from equation 10 of Article 235 and what follows it. The radical quantity $\surd dd^{\prime}$ becomes $=Dnn^{\prime}=\mathfrak{D}nn^{\prime}\mathfrak{N}\mathfrak{N}=\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}$.}
the eighth equation in $\Phi$. We leave the remaining equations for the readers to verify.

V. It follows from equations $\Phi$ that the twenty-eight numbers $(1,2)$, $(1,3)$, etc. have no common divisor, as follows. First we observe that the twenty-seven products of three factors, whose first factor is either $\mathfrak{n}$, second one of the numbers $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$, and third one of the numbers $a^{\prime\prime}$, $2b^{\prime\prime}$, $c^{\prime\prime}$; or whose first is $\mathfrak{n}^{\prime}$, second one of the numbers $a$, $2b$, $c$, and third one of the numbers $a^{\prime\prime}$, $2b^{\prime\prime}$, $c^{\prime\prime}$; or, finally, whose first is $\mathfrak{n}^{\prime\prime}$, second one of the numbers $a$, $2b$, $c$, and third one of the numbers $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$---each of these twenty-seven products, by equations $\Phi$, equals either one of the twenty-eight numbers $(1,2)$, $(1,3)$, etc., or a sum or difference of several of them (for \textit{example}, $\mathfrak{n}a^{\prime}a^{\prime\prime}=(1,5)$, $2\mathfrak{n}a^{\prime}b^{\prime\prime}=(1,6)+(2,5)$, $4\mathfrak{n}b^{\prime}b^{\prime\prime}=(1,8)+(2,7)+(3,6)+(4,5)$, and so on). So if these numbers had a common divisor, it would necessarily divide all those products as well. From this, with the help of Article 40 and the method often used above, we readily deduce that the same divisor must also divide the numbers $\mathfrak{n}m^{\prime}m^{\prime\prime}$, $\mathfrak{n}^{\prime}mm^{\prime\prime}$, $\mathfrak{n}^{\prime\prime}mm^{\prime}$, and therefore their
\SourceLeaf{264}
squares, which are $\frac{dm^{\prime}m^{\prime}m^{\prime\prime}m^{\prime\prime}}{\mathfrak{D}}$, $\frac{d^{\prime}mmm^{\prime\prime}m^{\prime\prime}}{\mathfrak{D}}$, $\frac{d^{\prime\prime}mmm^{\prime}m^{\prime}}{\mathfrak{D}}$, would be divisible by its square, \textit{which is absurd}, since by I the greatest common divisor of the three numerators is $\mathfrak{D}$, and therefore the squares themselves can have no common divisor.

VI. All this concerns the transformation of the form $\mathfrak{F}$ into $ff^{\prime}f^{\prime\prime}$, and was derived from the transformations of the form $F$ into $ff^{\prime}$ and of the form $\mathfrak{F}$ into $Ff^{\prime\prime}$. But in exactly the same way, from the transformations of the form $F^{\prime}$ into $ff^{\prime\prime}$ and of the form $\mathfrak{F}^{\prime}$ into $F^{\prime}f^{\prime}$, we derive a transformation of the form $\mathfrak{F}^{\prime}$ into $ff^{\prime}f^{\prime\prime}$ of the following kind:
\[
\begin{aligned}
\mathfrak{X}^{\prime}&=(1)^{\prime}xx^{\prime}x^{\prime\prime}+(2)^{\prime}xx^{\prime}y^{\prime\prime}+(3)^{\prime}xy^{\prime}x^{\prime\prime}+\text{etc.}\\
\mathfrak{Y}^{\prime}&=(9)^{\prime}xx^{\prime}x^{\prime\prime}+(10)^{\prime}xx^{\prime}y^{\prime\prime}+(11)^{\prime}xy^{\prime}x^{\prime\prime}+\text{etc.}
\end{aligned}
\]
(denoting all coefficients as in the transformation of the form $\mathfrak{F}$ into $ff^{\prime}f^{\prime\prime}$, and adding a prime to each to distinguish them). From this, as before, we derive 28 equations analogous to $\Phi$, which we will denote by $\Phi^{\prime}$, and nine others analogous to $\Psi$, which we will denote by $\Psi^{\prime}$. Namely, denoting
\[
(1)^{\prime}(10)^{\prime}-(2)^{\prime}(9)^{\prime}\text{ by }(1,2)^{\prime},\quad
(1)^{\prime}(11)^{\prime}-(3)^{\prime}(9)^{\prime}\text{ by }(1,3)^{\prime}
\]
the equations $\Phi^{\prime}$ are
\[
(1,2)^{\prime}=aa^{\prime}\mathfrak{n}^{\prime\prime},\quad (1,3)^{\prime}=aa^{\prime\prime}\mathfrak{n}^{\prime},\quad\text{etc.}
\]
and the equations $\Psi^{\prime}$ are
\[
(10)^{\prime}(11)^{\prime}-(9)^{\prime}(12)^{\prime}=a\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{A}^{\prime},\quad\text{etc.}
\]
(For brevity we leave the fuller working to the readers; those familiar with the subject will find that a new calculation is not even necessary, and that the first analysis is easily carried over by analogy.) With this done, from $\Phi$ and $\Phi^{\prime}$ we immediately have
\[
(1,2)=(1,2)^{\prime},\quad (1,3)=(1,3)^{\prime},\quad (1,4)=(1,4)^{\prime},\quad (2,3)=(2,3)^{\prime},\quad\text{etc.}
\]
From this, and because all of $(1,2)$, $(1,3)$, $(2,3)$, etc. have no common divisor (by V), the lemma of Article 234 shows that four integers $\alpha$, $\beta$, $\gamma$, $\delta$ can be determined such that
\[
\begin{aligned}
\alpha(1)^{\prime}+\beta(9)^{\prime}&=(1),\\\alpha(2)^{\prime}+\beta(10)^{\prime}&=(2),\\\alpha(3)^{\prime}+\beta(11)^{\prime}&=(3),\quad\text{etc.}\\
\gamma(1)^{\prime}+\delta(9)^{\prime}&=(9),\\\gamma(2)^{\prime}+\delta(10)^{\prime}&=(10),\\\gamma(3)^{\prime}+\delta(11)^{\prime}&=(11),\quad\text{etc.}
\end{aligned}
\]
and $\alpha\delta-\beta\gamma=1$.

\SourceLeaf{265}
VII. From this, substituting from the first three equations $\Psi$ the values of $a\mathfrak{A}$, $a\mathfrak{B}$, $a\mathfrak{C}$, and from the first three equations $\Psi^{\prime}$ the values of $a\mathfrak{A}^{\prime}$, $a\mathfrak{B}^{\prime}$, $a\mathfrak{C}^{\prime}$, we readily verify that
\[
\begin{aligned}
a(\mathfrak{A}\alpha\alpha+2\mathfrak{B}\alpha\gamma+\mathfrak{C}\gamma\gamma)&=a\mathfrak{A}^{\prime}\\
a(\mathfrak{A}\alpha\beta+\mathfrak{B}(\alpha\delta+\beta\gamma)+\mathfrak{C}\gamma\delta)&=a\mathfrak{B}^{\prime}\\
a(\mathfrak{A}\beta\beta+2\mathfrak{B}\beta\delta+\mathfrak{C}\delta\delta)&=a\mathfrak{C}^{\prime}
\end{aligned}
\]
Unless $a=0$, it clearly follows that the form $\mathfrak{F}$ passes into $\mathfrak{F}^{\prime}$ by the proper substitution $\alpha$, $\beta$, $\gamma$, $\delta$. --- But using the next three equations in place of the first three in $\Psi$ and $\Psi^{\prime}$, we readily verify three equations entirely analogous to those just given, with the factor $a$ everywhere replaced by $b$. So the same conclusion clearly still holds, provided we do not have $b=0$. Finally, using the last three equations $\Psi$, $\Psi^{\prime}$, we find in the same way that the conclusion is true unless $c=0$. Therefore, since certainly not all of $a$, $b$, $c$ can be $=0$ at once, the form $\mathfrak{F}$ necessarily passes by the substitution $\alpha$, $\beta$, $\gamma$, $\delta$ into $\mathfrak{F}^{\prime}$, and so is properly equivalent to this form. \textit{Q. E. D.}

\Needspace{8\baselineskip}
\Article{241}
We will call a form such as $\mathfrak{F}$ or $\mathfrak{F}^{\prime}$, obtained by composing one of three given forms with the form composed of the other two, \textit{composed of these three forms}. The preceding article shows that the order in which the three forms are composed makes no difference. Similarly, given any number of forms $f$, $f^{\prime}$, $f^{\prime\prime}$, $f^{\prime\prime\prime}$, etc. (whose determinants must have the ratios of squares to one another), if we compose the form $f$ with $f^{\prime}$, the resulting form with $f^{\prime\prime}$, the next result with $f^{\prime\prime\prime}$, etc., the form obtained at the end of this operation is said to be composed \textit{of all the forms} $f$, $f^{\prime}$, $f^{\prime\prime}$, $f^{\prime\prime\prime}$, etc. It is easy to prove that here too the order of composition is arbitrary; \textit{i.e.}, whatever the order in which these forms are composed, the forms resulting from the composition are always properly equivalent. --- Further, if the forms $f$, $f^{\prime}$, $f^{\prime\prime}$, etc. are properly equivalent to the forms $g$, $g^{\prime}$, $g^{\prime\prime}$, etc., respectively, then the form composed of the latter is clearly properly equivalent to that composed of the former.

\clearpage
%% ---- begin sections/fifth_section_242_243.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{266}
\Needspace{8\baselineskip}
\Article{242}
The preceding propositions cover the composition of forms in its full generality. We now move on to more particular applications, with which we did not want to interrupt their sequence. First we return to the problem of Article 236, restricting it by the following conditions: \textit{first}, the forms to be composed have the same determinant, that is, $d=d^{\prime}$; \textit{second}, $m$. $m^{\prime}$ are coprime; \textit{third}, the required form is composed directly from each of $f$, $f^{\prime}$. Then $mm$, $m^{\prime}m^{\prime}$ are also coprime, so the greatest common divisor of $dm^{\prime}m^{\prime}$, $d^{\prime}mm$, \textit{that is,}\ $D$, becomes $=d=d^{\prime}$, and $n=n^{\prime}=1$. We set the four quantities $\mathfrak{Q}$, $\mathfrak{Q}^{\prime}$, $\mathfrak{Q}^{\prime\prime}$, $\mathfrak{Q}^{\prime\prime\prime}$, which can be chosen at will, equal to $=-1$, $0$, $0$, $0$ respectively. This is always allowed except in the single case where $a$, $a^{\prime}$, $b+b^{\prime}$ are all $=0$, which we therefore leave aside here. Clearly this case can occur only for forms whose determinant is a positive square. It is then clear that $\mu$ becomes the greatest common divisor of $a$, $a^{\prime}$, $b+b^{\prime}$; the numbers $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ must be chosen so that
\[
\mathfrak{P}^{\prime}a+\mathfrak{P}^{\prime\prime}a^{\prime}+\mathfrak{P}^{\prime\prime\prime}(b+b^{\prime})=\mu
\]
while $\mathfrak{P}$ itself is entirely arbitrary. Substituting their values for $p$, $q$, $p^{\prime}$, $q^{\prime}$ etc. in the cited passage gives
\[
\begin{gathered}A=\frac{aa^{\prime}}{\mu\mu},\\ B=\frac{1}{\mu}(\mathfrak{P}aa^{\prime}+\mathfrak{P}^{\prime}ab^{\prime}+\mathfrak{P}^{\prime\prime}a^{\prime}b+\mathfrak{P}^{\prime\prime\prime}(bb^{\prime}+D))\end{gathered}
\]
and $C$ can be determined from the equation $AC=BB-D$, unless $a$ is zero and $a^{\prime}=0$ also holds.

In this solution, then, the value of $A$ does not depend on the values of $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ (which can be determined in infinitely many different ways). But $B$ takes different values when these numbers are assigned different values, and it is worth investigating how all the values of $B$ are connected. To this end we observe:

I. However $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ are determined, the resulting values of $B$ are all congruent modulo $A$. Suppose that setting
\[
\begin{gathered}\mathfrak{P}=\mathfrak{p},\\ \mathfrak{P}^{\prime}=\mathfrak{p}^{\prime},\\ \mathfrak{P}^{\prime\prime}=\mathfrak{p}^{\prime\prime},\\ \mathfrak{P}^{\prime\prime\prime}=\mathfrak{p}^{\prime\prime\prime},\\\text{gives } B=\mathfrak{B}\end{gathered}
\]
but setting
\[
\begin{gathered}\mathfrak{P}=\mathfrak{p}+\mathfrak{d},\\ \mathfrak{P}^{\prime}=\mathfrak{p}^{\prime}+\mathfrak{d}^{\prime},\\ \mathfrak{P}^{\prime\prime}=\mathfrak{p}^{\prime\prime}+\mathfrak{d}^{\prime\prime}.\\ \mathfrak{P}^{\prime\prime\prime}=\mathfrak{p}^{\prime\prime\prime}+\mathfrak{d}^{\prime\prime\prime},\\\text{gives } B=\mathfrak{B}+\mathfrak{D}\end{gathered}
\]
\SourceLeaf{267}
Then
\[
\begin{gathered}a\mathfrak{d}^{\prime}+a^{\prime}\mathfrak{d}^{\prime\prime}+(b+b^{\prime})\mathfrak{d}^{\prime\prime\prime}=0,\\
aa^{\prime}\mathfrak{d}+ab^{\prime}\mathfrak{d}^{\prime}+a^{\prime}b\mathfrak{d}^{\prime\prime}+(bb^{\prime}+D)\mathfrak{d}^{\prime\prime\prime}=\mu\mathfrak{D}\end{gathered}
\]
Multiply the first side of the latter equation by $a\mathfrak{p}^{\prime}+a^{\prime}\mathfrak{p}^{\prime\prime}+(b+b^{\prime})\mathfrak{p}^{\prime\prime\prime}$, the second by $\mu$, and subtract from the first product the quantity
\[
(ab^{\prime}\mathfrak{p}^{\prime}+a^{\prime}b\mathfrak{p}^{\prime\prime}+(bb^{\prime}+D)\mathfrak{p}^{\prime\prime\prime})(a\mathfrak{d}^{\prime}+a^{\prime}\mathfrak{d}^{\prime\prime}+(b+b^{\prime})\mathfrak{d}^{\prime\prime\prime})
\]
which, by the former equation, is clearly $=0$. Expanding and cancelling the terms that cancel each other gives
\[
\begin{aligned}aa^{\prime}(&\mu\mathfrak{d}\\&+((b^{\prime}-b)\mathfrak{p}^{\prime\prime}+c^{\prime}\mathfrak{p}^{\prime\prime\prime})\mathfrak{d}^{\prime}\\&+((b-b^{\prime})\mathfrak{p}^{\prime}+c\mathfrak{p}^{\prime\prime\prime})\mathfrak{d}^{\prime\prime}\\&-(c^{\prime}\mathfrak{p}^{\prime}+c\mathfrak{p}^{\prime\prime})\mathfrak{d}^{\prime\prime\prime})=\mu\mu\mathfrak{D}\end{aligned}
\]
so clearly $\mu\mu\mathfrak{D}$ is divisible by $aa^{\prime}$, or $\mathfrak{D}$ by $\frac{aa^{\prime}}{\mu\mu}$, \textit{that is,}\ by $A$, and
\[
\mathfrak{B}\equiv\mathfrak{B}+\mathfrak{D}\ (\mathrm{mod.}\ A)
\]

II. If the values $\mathfrak{p}$, $\mathfrak{p}^{\prime}$, $\mathfrak{p}^{\prime\prime}$ $\mathfrak{p}^{\prime\prime\prime}$ of $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ give $B=\mathfrak{B}$, other values of these numbers can be found that give $B$ any specified value congruent to $\mathfrak{B}$ modulo $A$, say $\mathfrak{B}+kA$. First we observe that the four numbers $\mu$, $c$, $c^{\prime}$, $b-b^{\prime}$ cannot have a common divisor. For if they had one, it would divide the six numbers $a$, $a^{\prime}$, $b+b^{\prime}$, $c$, $c^{\prime}$, $b-b^{\prime}$, and therefore both $a$, $2b$, $c$ and $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$, and consequently also $m$, $m^{\prime}$, which are coprime by hypothesis. We can therefore assign four integers $h$, $h^{\prime}$, $h^{\prime\prime}$, $h^{\prime\prime\prime}$ so that
\[
h\mu+h^{\prime}c+h^{\prime\prime}c^{\prime}+h^{\prime\prime\prime}(b-b^{\prime})=1
\]
Having done this, if we set
\[
\begin{aligned}
kh&=\mathfrak{d},\\k(h^{\prime\prime}(b+b^{\prime})-h^{\prime\prime\prime}a^{\prime})&=\mu\mathfrak{d}^{\prime}\\
k(h^{\prime}(b+b^{\prime})+h^{\prime\prime\prime}a)&=\mu\mathfrak{d}^{\prime\prime},\\-k(h^{\prime}a^{\prime}+h^{\prime\prime}a)&=\mu\mathfrak{d}^{\prime\prime\prime}
\end{aligned}
\]
it is clear that $\mathfrak{d}$, $\mathfrak{d}^{\prime}$, $\mathfrak{d}^{\prime\prime}$, $\mathfrak{d}^{\prime\prime\prime}$ are integers. Further, we easily confirm that
\[
a\mathfrak{d}^{\prime}+a^{\prime}\mathfrak{d}^{\prime\prime}+(b+b^{\prime})\mathfrak{d}^{\prime\prime\prime}=0
\]
\[
\begin{aligned}aa^{\prime}\mathfrak{d}+ab^{\prime}\mathfrak{d}^{\prime}+a^{\prime}b\mathfrak{d}^{\prime\prime}+(bb^{\prime}+D)\mathfrak{d}^{\prime\prime\prime}\\&=\frac{aa^{\prime}k}{\mu}(\mu h+ch^{\prime}+c^{\prime}h^{\prime\prime}+(b-b^{\prime})h^{\prime\prime\prime})\\&=\mu kA\end{aligned}
\]
The former equation shows that $\mathfrak{p}+\mathfrak{d}$, $\mathfrak{p}^{\prime}+\mathfrak{d}^{\prime}$, $\mathfrak{p}^{\prime\prime}+\mathfrak{d}^{\prime\prime}$, $\mathfrak{p}^{\prime\prime\prime}+\mathfrak{d}^{\prime\prime\prime}$ are also values of $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$; the latter shows that these values produce $B=\mathfrak{B}+kA$. \textit{Q. E. D.} ---
\SourceLeaf{268}
It is clear from this that $B$ can always be determined so that it lies between $0$ and $A-1$ inclusive if $A$ is positive, or between $0$ and $-A-1$ if $A$ is negative.

\Needspace{8\baselineskip}
\Article{243}
From the equations
\[
\begin{gathered}\mathfrak{P}^{\prime}a+\mathfrak{P}^{\prime\prime}a^{\prime}+\mathfrak{P}^{\prime\prime\prime}(b+b^{\prime})=\mu,\\
B=\frac{1}{\mu}(\mathfrak{P}aa^{\prime}+\mathfrak{P}^{\prime}ab^{\prime}+\mathfrak{P}^{\prime\prime}a^{\prime}b+\mathfrak{P}^{\prime\prime\prime}(bb^{\prime}+D))\end{gathered}
\]
we obtain
\[
\begin{aligned}B&=b+\frac{a}{\mu}(\mathfrak{P}a^{\prime}+\mathfrak{P}^{\prime}(b^{\prime}-b)-\mathfrak{P}^{\prime\prime\prime}c)\\&=b^{\prime}+\frac{a^{\prime}}{\mu}(\mathfrak{P}a+\mathfrak{P}^{\prime\prime}(b-b^{\prime})-\mathfrak{P}^{\prime\prime\prime}c^{\prime})\end{aligned}
\]
so
\[
B\equiv b\ (\mathrm{mod.}\ \tfrac{a}{\mu})\quad\text{and}\quad B\equiv b^{\prime}\ (\mathrm{mod.}\ \tfrac{a^{\prime}}{\mu})
\]
Whenever $\frac{a}{\mu}$, $\frac{a^{\prime}}{\mu}$ are coprime, there is only one number between $0$ and $A-1$ (or between $0$ and $-A-1$ when $A$ is negative) that modulo $\frac{a}{\mu}$ is $\equiv b$, and is $\equiv b^{\prime}$ modulo $\frac{a^{\prime}}{\mu}$. If we set this number $=B$ and $\frac{BB-D}{A}=C$, it is clear that $(A,B,C)$ is composed from the forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$. In this case, then, to find the composite form we no longer need to consider the numbers $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$\HistoricalNote{*)}{This can always be done by using the congruences
\[
\frac{aB}{\mu}\equiv\frac{ab^{\prime}}{\mu},\quad\frac{a^{\prime}B}{\mu}\equiv\frac{a^{\prime}b}{\mu},\quad\frac{(b+b^{\prime})B}{\mu}\equiv\frac{bb^{\prime}+D}{\mu}\ (\mathrm{mod.}\ A)
\]
}. Thus, \textit{for example,}\ if we seek a form composed from $(10,3,11)$, $(15,2,7)$, then $a$, $a^{\prime}$, $b+b^{\prime}$ are respectively $=10,15,5$; $\mu=5$; so $A=6$; $B\equiv3\ (\mathrm{mod.}\ 2)$ and $\equiv2\ (\mathrm{mod.}\ 3)$, giving $B=5$ and $(6,5,21)$ as the required form. --- The condition that $\frac{a}{\mu}$, $\frac{a^{\prime}}{\mu}$ are coprime is entirely equivalent to the condition that the two numbers $a$, $a^{\prime}$ have no greater common divisor than the three $a$, $a^{\prime}$, $b+b^{\prime}$; or, what comes to the same thing, that the greatest common divisor of $a$, $a^{\prime}$ also divides $b+b^{\prime}$. The following particular cases should especially be noted:

1) Given two forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ of the same determinant $D$, such that the greatest common divisor of $a$, $2b$, $c$ is coprime to the greatest common divisor of $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$, and $a$ is coprime to $a^{\prime}$, the form $(A,B,C)$ composed from them is found by setting $A=aa^{\prime}$, $B\equiv b\ (\mathrm{mod.}\ a)$ and $\equiv b^{\prime}\ (\mathrm{mod.}\ a^{\prime})$, $C=\frac{BB-D}{A}$. This case always applies when one of the forms to be composed is the principal form, say $a=1$, $b=0$, $c=-D$. Then $A=a^{\prime}$, and $B$ can be set
\SourceLeaf{269}
$=b^{\prime}$, giving $C=c^{\prime}$; so \textit{the form composed from the principal form and any other form of the same determinant is that other form itself.}

2) If two \textit{opposite}, properly primitive forms, say $(a,b,c)$ and $(a,-b,c)$, are to be composed, then $\mu=a$. It is easy to see from this that the principal form $(1,0,-D)$ is composed from them.

3) Given any number of properly primitive forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$, $(a^{\prime\prime},b^{\prime\prime},c^{\prime\prime})$ etc. of the same determinant $D$, whose leading coefficients $a$, $a^{\prime}$, $a^{\prime\prime}$ etc. are pairwise coprime, the form $(A,B,C)$ composed from all of them is found. Set $A$ equal to the product of all $a$, $a^{\prime}$, $a^{\prime\prime}$ etc.; $B$ congruent to $b$, $b^{\prime}$, $b^{\prime\prime}$ etc. modulo $a$, $a^{\prime}$, $a^{\prime\prime}$ etc. respectively; $C=\frac{BB-D}{A}$. For it is easy to see that from the two forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ the form $(aa^{\prime},B,\frac{BB-D}{aa^{\prime}})$ is composed; from this and $(a^{\prime\prime},b^{\prime\prime},c^{\prime\prime})$ the form $(aa^{\prime}a^{\prime\prime},B,\frac{BB-D}{aa^{\prime}a^{\prime\prime}})$ etc. --- Conversely:

4) Given a properly primitive form $(A,B,C)$ of determinant $D$, resolve the coefficient $A$ into any number of pairwise coprime factors $a$, $a^{\prime}$, $a^{\prime\prime}$ etc.; choose numbers $b$, $b^{\prime}$, $b^{\prime\prime}$ etc. equal to $B$, or at least congruent to it modulo $a$, $a^{\prime}$, $a^{\prime\prime}$ etc. respectively, and set $ac=bb-D$, $a^{\prime}c^{\prime}=b^{\prime}b^{\prime}-D$, $a^{\prime\prime}c^{\prime\prime}=b^{\prime\prime}b^{\prime\prime}-D$ etc. Then the form $(A,B,C)$ is composed from the forms $(a,b,c)$, $(a^{\prime}\ b^{\prime}\ c^{\prime})$, $(a^{\prime\prime}\ b^{\prime\prime}\ c^{\prime\prime})$, or is \textit{resolvable into these forms}. It is proved without difficulty that the same proposition still holds even if the form $(A,B,C)$ is improperly primitive or derived. In this way, then, any form can be resolved into others of the same determinant whose leading coefficients are all either primes or powers of primes. Such a resolution can often be usefully applied when one form is to be composed from several given forms. Thus, \textit{for example,}\ if we seek the form composed from $(3,1,134)$, $(10,3,41)$, $(15,2,27)$, resolve the second into $(2,1,201)$, $(5,-2,81)$, and the third into $(3,-1,134)$, $(5,2,81)$. Clearly the form composed from the five forms $(3,1,134)$, $(2,1,201)$, $(5,-2,81)$, $(3,-1,134)$, $(5,2,81)$, in whatever order they are taken, is also composed from the three given forms. But composing the first with the fourth gives the principal form $(1,0,401)$; composing the third with the fifth gives the same form; so composing all of them gives the form $(2,1,201)$.

\SourceLeaf{270}
5) Since the method is useful, it is worth explaining it further. The preceding observation shows that the problem of composing any number of given properly primitive forms of the same determinant can be reduced to composing forms whose leading coefficients are powers of primes (for a prime can be regarded as the first power of itself). We should therefore consider especially the case where two properly primitive forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ are to be composed, in which $a$ and $a^{\prime}$ are powers of the \textit{same} prime. Let $a=h^{\varkappa}$, $a^{\prime}=h^{\lambda}$, where $h$ denotes a prime, and suppose, as we may, that $\varkappa$ is not less than $\lambda$. Then $h^{\lambda}$ is the greatest common divisor of $a$, $a^{\prime}$. If it also divides $b+b^{\prime}$, we have the case considered at the beginning of this article, and $(A,B,C)$ is composed from the given forms if we set $A=h^{\varkappa-\lambda}$, $B\equiv b\ (\mathrm{mod.}\ h^{\varkappa-\lambda})$ and $\equiv b^{\prime}\ (\mathrm{mod.}\ 1)$, where the latter condition can clearly be omitted; $C=\frac{BB-D}{A}$. But if $h^{\lambda}$ does not divide $b+b^{\prime}$, the greatest common divisor of these numbers must itself be a power of $h$. Let it be $=h^{\nu}$; then $\nu<\lambda$ (we must set $\nu=0$. if $h^{\lambda}$ and $b+b^{\prime}$ happen to be coprime). If, then, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ are determined so that
\[
\mathfrak{P}^{\prime}h^{\varkappa}+\mathfrak{P}^{\prime\prime}h^{\lambda}+\mathfrak{P}^{\prime\prime\prime}(b+b^{\prime})=h^{\nu}
\]
while $\mathfrak{P}$ is chosen at will, the form $(A,B,C)$ is composed from the given forms if we set
\[
\begin{gathered}A=h^{\varkappa+\lambda-2\nu},\\
B=b+h^{\varkappa-\nu}(\mathfrak{P}h^{\lambda}-\mathfrak{P}^{\prime}(b-b^{\prime})-\mathfrak{P}^{\prime\prime\prime}c),\\
C=\frac{BB-D}{A}\end{gathered}
\]
But it is easy to see that in this case $\mathfrak{P}^{\prime}$ can also be chosen at will. So setting $\mathfrak{P}=\mathfrak{P}^{\prime}=0$ gives
\[
B=b-\mathfrak{P}^{\prime\prime\prime}ch^{\varkappa-\nu}
\]
or, in general,
\[
B=kA+b-\mathfrak{P}^{\prime\prime\prime}ch^{\varkappa-\nu}
\]
where $k$ denotes an arbitrary number (preceding article). Only $\mathfrak{P}^{\prime\prime\prime}$ enters this very simple formula; it is a value of the expression $\frac{h^{\nu}}{b+b^{\prime}}\ (\mathrm{mod.}\ h^{\lambda})$\HistoricalNote{*)}{or of the expression $\frac{1}{\frac{b+b^{\prime}}{h^{\nu}}}\ (\mathrm{mod.}\ h^{\lambda-\nu})$, giving $B\equiv b-\frac{ch^{\varkappa-\nu}}{\frac{b+b^{\prime}}{h^{\nu}}}\equiv\frac{(D+bb^{\prime}):h^{\nu}}{(b+b^{\prime}):h^{\nu}}\ (\mathrm{mod.}\ A)$}. If, \textit{for example,}\ we seek the form composed from $(16,3,19)$ and $(8,1,37)$, then $h=2$, $\varkappa=4$, $\lambda=3$, $\nu=2$.
\SourceLeaf{271}
So $A=8$, and $\mathfrak{P}^{\prime\prime\prime}$ is a value of the expression $\frac{4}{4}\ (\mathrm{mod.}\ 8)$, such as $1$, giving $B=8k-73$. Thus, setting $k=9$ gives $B=-1$ and $C=37$, or $(8,-1,37)$ as the required form.

Given, then, any number of forms whose leading coefficients are all powers of primes, we must check whether some of their leading coefficients are powers of the \textit{same} prime and compose these with each other using the rule just given. This produces forms whose leading coefficients are still powers of primes, but of entirely different primes; the form composed from them can therefore be determined by the third observation. \textit{For example,}\ given the forms $(3,1,47)$, $(4,0,35)$, $(5,0,28)$, $(16,2,9)$, $(9,7,21)$, $(16,6,11)$, the first and fifth give the form $(27,7,7)$; the second and fourth give $(16,-6,11)$, and this and the sixth give $(1,0,140)$, which can be left out. This leaves $(5,0,28)$, $(27,7,7)$, which produce $(135,-20,4)$; in its place we can take the properly equivalent $(4,0,35)$. This, then, is the result of composing the six given forms.

Other useful practical methods can also be drawn from this source. But to avoid going on too long, we leave out a fuller treatment of this matter and move on to more difficult things.

\clearpage
%% ---- begin sections/fifth_section_244_245.tex (inlined; the line after its last line continues the line that input it)
\Article{244}
If a form $f$ can represent the number $a$, a form $f^{\prime}$ the number $a^{\prime}$, and the form $F$ can be transformed into $ff^{\prime}$, it is easy to see that the product $aa^{\prime}$ can be represented by the form $F$. It follows at once that, when the determinants of these forms are negative, the form $F$ is positive if $f$, $f^{\prime}$ are both positive or both negative; by contrast, $F$ is negative if one of the forms $f$, $f^{\prime}$ is positive and the other negative. Let us focus especially on the case considered in the preceding article, where $F$ is composed from $f$, $f^{\prime}$. Also, $f$, $f^{\prime}$ and $F$ have the same determinant $D$. Suppose further that the representations of the numbers $a$, $a^{\prime}$ by the forms $f$, $f^{\prime}$ use coprime values of the indeterminates, and that the former belongs to the value $b$ of the expression $\surd D\ (\mathrm{mod.}\ a)$, the latter to the value $b^{\prime}$ of the expression $\surd D\ (\mathrm{mod.}\ a^{\prime})$, and set $bb-D=ac$, $b^{\prime}b^{\prime}-D=a^{\prime}c^{\prime}$. Then, by Article 168, the forms $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ are properly equivalent to the forms $f$, $f^{\prime}$, so $F$ is also composed from those two forms. But the form $(A,B,C)$ is composed from the same forms if, denoting the greatest common divisor of $a$, $a^{\prime}$, $b+b^{\prime}$ by $=\mu$, we set $A=\frac{aa^{\prime}}{\mu\mu}$, $B\equiv b$ and $b^{\prime}$ modulo $\frac{a}{\mu}$, $\frac{a^{\prime}}{\mu}$. respectively,
\SourceLeaf{272}
$AC=BB-D$; so this form is properly equivalent to the form $F$. Now the form $Axx+2Bxy+Cyy$ represents the number $aa^{\prime}$ on setting $x=\mu$, $y=0$, the greatest common divisor of these values being $\mu$. Thus $aa^{\prime}$ can also be represented by the form $F$ so that the values of the indeterminates have greatest common divisor $\mu$ (Article~166). Whenever $\mu=1$, therefore, $aa^{\prime}$ can be represented by the form $F$ by assigning coprime values to the indeterminates, and this representation belongs to the value $B$ of the expression $\surd D$ (modulo $aa^{\prime}$) that is congruent to $b$, $b^{\prime}$ modulo $a$, $a^{\prime}$ respectively. The condition $\mu=1$ always holds when $a$, $a^{\prime}$ are coprime; more generally, when the greatest common divisor of $a$, $a^{\prime}$ is coprime to $b+b^{\prime}$.

\Needspace{11\baselineskip}
\begin{center}
\textit{Composition of orders.}
\end{center}

\Article{245}
\textsc{Theorem.} \textit{If the form $f$ belongs to the same order as $g$, and likewise $f^{\prime}$ to the same order as $g^{\prime}$, the form $F$ composed from $f$, $f^{\prime}$ has the same determinant and belongs to the same order as the form $G$ composed from $g$, $g^{\prime}$.}

\textit{Proof.} Let the forms be $f,f^{\prime},F=(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$, $(A,B,C)$ respectively, and their determinants $=d,d^{\prime},D$. Further, let the greatest common divisor of $a,2b,c$ be $=m$, and the greatest common divisor of $a,b,c$ be $=\mathfrak{m}$; let $m^{\prime}$, $\mathfrak{m}^{\prime}$ have similar meanings for the form $f^{\prime}$, and $M$, $\mathfrak{M}$ for the form $F$. Then the order of the form $f$ is determined by the numbers $d,m,\mathfrak{m}$, so the same numbers also apply to the form $g$. Likewise, the numbers $d^{\prime},m^{\prime},\mathfrak{m}^{\prime}$ are the same for the form $g^{\prime}$ as for the form $f^{\prime}$. Now, by Article~235, the numbers $D,M,\mathfrak{M}$ are determined by $d,d^{\prime},m,m^{\prime},\mathfrak{m},\mathfrak{m}^{\prime}$: namely, $D$ is the greatest common divisor of $dm^{\prime}m^{\prime}$, $d^{\prime}mm$; $M=mm^{\prime}$; and $\mathfrak{M}=\mathfrak{m}\mathfrak{m}^{\prime}$ (if both $m=\mathfrak{m}$, $m^{\prime}=\mathfrak{m}^{\prime}$) or $=2\mathfrak{m}\mathfrak{m}^{\prime}$ (if $m=2\mathfrak{m}$ or $m^{\prime}=2\mathfrak{m}^{\prime}$). These properties of $D,M,\mathfrak{M}$ follow from the fact that $F$ is composed from $f,f^{\prime}$, so it is easy to see that $D,M$ and $\mathfrak{M}$ also apply to the form $G$, and therefore $G$ belongs to the same order as $F$. \textit{Q.~E.~D.}

For this reason, we call the order containing the form $F$ composed from the orders containing the forms $f,f^{\prime}$. Thus, \textit{for example,}\ two properly primitive orders always give an order of the same kind; a properly primitive and an improperly primitive order give an improperly primitive order. --- A similar meaning is intended when an order is said to be composed from several other orders.

\clearpage
%% ---- begin sections/fifth_section_246_248.tex (inlined; the line after its last line continues the line that input it)
\Needspace{11\baselineskip}
\SourceLeaf{273}
\begin{center}
\textit{Composition of genera.}
\end{center}

\Article{246}
\textsc{Problem.} \textit{Given any two primitive forms $f,f^{\prime}$, whose composition gives $F$, determine from the genera to which $f,f^{\prime}$ belong the genus to which $F$ belongs.}

\textit{Solution.} I. First consider the case where at least one of the forms $f,f^{\prime}$, say the first, is properly primitive, and denote the determinants of the forms $f,f^{\prime},F$ by $d,d^{\prime},D$. Then $D$ is the greatest common divisor of $dm^{\prime}m^{\prime}$, $d^{\prime}$, where $m^{\prime}$ is either $1$ or $2$, according as the form $f^{\prime}$ is properly or improperly primitive; $F$ belongs to the properly primitive order in the former case and to the improperly primitive order in the latter. Now the genus of the form $F$ is determined by its individual characters, with respect both to each odd prime divisor of $D$ and, in certain cases, to the numbers $4$ or $8$. We must therefore determine each of these.

$1^{\circ}$. If $p$ is any odd prime divisor of $D$, it must also divide $d,d^{\prime}$, so the relations of the forms $f,f^{\prime}$ to $p$ also occur among their characters. Now if $f$ can represent the number $a$, and $f^{\prime}$ the number $a^{\prime}$, the product $aa^{\prime}$ can be represented by $F$. So if both $f$ and $f^{\prime}$ can represent quadratic residues modulo $p$ (not divisible by $p$), $F$ can also represent quadratic residues modulo $p$; \textit{that is,}\ if both $f,f^{\prime}$ have the character $Rp$, the form $F$ has the same character. Likewise $F$ has the character $Rp$ if both $f,f^{\prime}$ have the character $Np$; by contrast, $F$ has the character $Np$ if one of the forms $f,f^{\prime}$ has $Rp$ and the other $Np$.

$2^{\circ}$. If the complete character of the form $F$ includes a relation to the number $4$, such a relation must also occur among the characters of the forms $f$, $f^{\prime}$. For this happens only when $D$ is $\equiv0$ or $\equiv3$ (modulo $4$). When $D$ is divisible by $4$, both $dm^{\prime}m^{\prime}$ and $d^{\prime}$ are also divisible by $4$. It follows at once that $f^{\prime}$ cannot be improperly primitive, and therefore $m^{\prime}=1$; thus both $d$ and $d^{\prime}$ are divisible by $4$, and the character of each includes a relation to $4$. When $D\equiv3$ (modulo $4$), $D$ divides $d,d^{\prime}$; the quotients are squares, so $d,d^{\prime}$ must also be either $\equiv0$ or $\equiv3$ (modulo $4$), and among the \SourceLeaf{274}characters of $f,f^{\prime}$ a relation to $4$ occurs. It follows, just as in ($1^{\circ}$), that the form $F$ has the character $1,4$ if either both $f,f^{\prime}$ have $1,4$ or both have $3,4$; by contrast, the form $F$ has the character $3,4$ if one of the forms $f,f^{\prime}$ has $1,4$ and the other $3,4$.

$3^{\circ}$. When $D$ is divisible by $8$, $d^{\prime}$ is too; so $f^{\prime}$ is certainly properly primitive, $m^{\prime}=1$, and $d$ is also divisible by $8$. Thus among the characters of the form $F$, one of the characters $1,8$; $3,8$; $5,8$; $7,8$ can occur only if the characters of both forms $f$, $f^{\prime}$ also include such a relation to $8$. As before, we easily confirm that the form $F$ has the character $1,8$ if $f$ and $f^{\prime}$ have the same character with respect to $8$; the form $F$ has the character $3,8$ if one of the forms $f,f^{\prime}$ has $1,8$ and the other $3,8$, or one has $5,8$ and the other $7,8$; $F$ has $5,8$ if $f,f^{\prime}$ have $1,8$ and $5,8$, or $3,8$ and $7,8$; $F$ has $.7,8$ if $f$ and $f^{\prime}$ have either $1,8$ and $7,8$, or $3,8$ and $5,8$.

$4^{\circ}$. When $D\equiv2$ (modulo $8$), $d^{\prime}$ is either $\equiv0$ or $\equiv2$ (modulo $8$), so $m^{\prime}=1$, and therefore $d$ is also either $\equiv0$ or $\equiv2$ (modulo $8$). But $d,d^{\prime}$ cannot both be divisible by $8$, since $D$ is their \textit{greatest} common divisor. Thus one of the characters $1\text{ \textit{and} }7,8$; $3\text{ \textit{and} }5,8$ can be assigned to the form $F$ only when either both forms $f,f^{\prime}$ have one of those characters, or one has one of them and the other one of the characters $1,8$; $3,8$; $5,8$; $7,8$. It is easy to deduce that the character of the form $F$ is determined by the following table, where the character in the margin belongs to one of the forms $f,f^{\prime}$ and the character at the top to the other:
\[
\begin{array}{||c||c|c||}
\hline\hline
 & 1\text{ \textit{and} }7,8 & 3\text{ \textit{and} }5,8 \\
 & \text{or }1,8 & \text{or }3,8 \\
 & \text{or }7,8 & \text{or }5,8 \\
\hline\hline
1\text{ \textit{and} }7,8 & 1\text{ \textit{and} }7,8 & 3\text{ \textit{and} }5,8 \\
\hline
3\text{ \textit{and} }5,8 & 3\text{ \textit{and} }5,8 & 1\text{ \textit{and} }7.8 \\
\hline\hline
\end{array}
\]

$5^{\circ}$. In the same way we prove that the form $F$ cannot be assigned either of the characters $1\text{ \textit{and} }3,8$; $5\text{ \textit{and} }7,8$ unless at least one of the forms $f,f^{\prime}$ also has one of those characters and the other either one of them or one of the characters $1,8$; $3,8$; $5,8$; $7,8$.
\SourceLeaf{275}
The character of the form $F$ is determined by the following table, whose margin and top give the characters of the forms $f,f^{\prime}$:
\[
\begin{array}{||c||c|c||}
\hline\hline
 & 1\text{ \textit{and} }3,8 & 5\text{ \textit{and} }7,8 \\
 & \text{or }1,8 & \text{or }5,8 \\
 & \text{or }3,8 & \text{or }7,8 \\
\hline\hline
1\text{ \textit{and} }3,8 & 1\text{ \textit{and} }3,8 & 5\text{ \textit{and} }7,8 \\
\hline
5\text{ \textit{and} }7,8 & 5\text{ \textit{and} }7,8 & 1\text{ \textit{and} }3.8 \\
\hline\hline
\end{array}
\]

II. If both forms $f,f^{\prime}$ are improperly primitive, $D$ is the greatest common divisor of $4d.\ 4d^{\prime}$, or $\frac{1}{4}D$ is the greatest common divisor of $d.\ d^{\prime}$. It follows easily that $d$, $d^{\prime}$ and $\frac{1}{4}D$ are all $\equiv1$ (modulo $4$). Setting $F=(A,B,C)$, the greatest common divisor of $A,B,C$ is $=2$. and the greatest common divisor of $A,2B,C$ is $4$. Thus $F$ is a form derived from the improperly primitive form $(\frac{1}{2}A,\frac{1}{2}B,\frac{1}{2}C)$, whose determinant is $\frac{1}{4}D$ and whose genus determines the genus of the form $F$. As that form is improperly primitive, its character includes no relations to $4$ or $8$, only relations to the individual odd prime divisors of $\frac{1}{4}D$. Now all these divisors clearly also divide $d,d^{\prime}$, and half of any product of two factors. one representable by $f$ and the other by $f^{\prime}$, can be represented by the form $(\frac{1}{2}A.\ \frac{1}{2}B,\frac{1}{2}C)$. It is therefore easy to see that the character of this form with respect to any odd prime $p$ dividing $\frac{1}{4}D$ is $Rp$, \textit{both} if $2Rp$ and the forms $f,f^{\prime}$ have the same character with respect to $p$. \textit{and} if $2Np$ and the characters of the forms $f,f^{\prime}$ with respect to $p$ are opposite; by contrast, the character of that form is $Np$, \textit{both} if $f,f^{\prime}$ have the same character with respect to $p$ and $2Np$, \textit{and} if $f,f^{\prime}$ have opposite characters and $2Rp$.

\Needspace{8\baselineskip}
\Article{247}
The solution of the preceding problem shows that if $g$ is a primitive form of the same order and genus as $f$, and $g^{\prime}$ a primitive form of the same order and genus as $f^{\prime}$, the form composed from $g$ and $g^{\prime}$ belongs to the same genus as the form composed from $f$ and $f^{\prime}$. This gives the meaning of a \textit{genus}
\SourceLeaf{276}
\textit{composed} from two other genera (or even more). Further, the same solution shows that if $f,f^{\prime}$ have the same determinant, $f$ is a form of the principal genus and $F$ is composed from $f$ and $f^{\prime}$, then $F$ belongs to the same genus as $f^{\prime}$. So the principal genus can always be left out when composing it with other genera of the same determinant. But if, with the other conditions unchanged, $f$ does not belong to the principal genus and $f^{\prime}$ is a primitive form, $F$ certainly belongs to a different genus from $f^{\prime}$. Finally, if $f,f^{\prime}$ are properly primitive forms of the same genus, $F$ belongs to the principal genus; but if $f,f^{\prime}$ are both properly primitive with the same determinant but of different genera, $F$ cannot belong to the principal genus. Thus, when any properly primitive form is composed \textit{with itself}, the resulting form, which is also properly primitive with the same determinant, must belong to the principal genus.

\Needspace{8\baselineskip}
\Article{248}
\textsc{Problem.} \textit{Given any two forms $f,f^{\prime}$, from which $F$ is composed, determine from the genera of the forms $f,f^{\prime}$ the genus of the form $F$.}

\textit{Solution.} Let $f=(a,b,c)$, $f^{\prime}=(a^{\prime},b^{\prime},c^{\prime})$, $F=(A,B,C)$, and let $\mathfrak{m}$ be the greatest common divisor of $a,b,c$, and $\mathfrak{m}^{\prime}$ the greatest common divisor of $a^{\prime},b^{\prime},c^{\prime}$, so that $f,f^{\prime}$ are derived from the primitive forms $(\frac{a}{\mathfrak{m}},\allowbreak \frac{b}{\mathfrak{m}},\allowbreak \frac{c}{\mathfrak{m}})$, $(\frac{a^{\prime}}{\mathfrak{m}^{\prime}},\allowbreak \frac{b^{\prime}}{\mathfrak{m}^{\prime}},\allowbreak \frac{c^{\prime}}{\mathfrak{m}^{\prime}})$, which we denote by $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ respectively. Now, if at least one of the forms $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ is properly primitive, the greatest common divisor of $A,B,C$ is $\mathfrak{m}\mathfrak{m}^{\prime}$, so $F$ is derived from the primitive form $(\frac{A}{\mathfrak{m}\mathfrak{m}^{\prime}},\allowbreak \frac{B}{\mathfrak{m}\mathfrak{m}^{\prime}},\allowbreak \frac{C}{\mathfrak{m}\mathfrak{m}^{\prime}})\ldots\mathfrak{F}$; thus the genus of the form $F$ depends on the genus of the form $\mathfrak{F}$. But it is easy to see that $\mathfrak{F}$ is transformed into $\mathfrak{f}\mathfrak{f}^{\prime}$ by the same substitution that transforms $F$ into $ff^{\prime}$, so $\mathfrak{F}$ is composed from $\mathfrak{f}$, $\mathfrak{f}^{\prime}$, and its genus can be determined by the problem of Article~246. --- But if both $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ are improperly primitive, the greatest common divisor of $A,B,C$ is $2\mathfrak{m}\mathfrak{m}^{\prime}$, and the form $\mathfrak{F}$ is still composed from $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ and is clearly derived from the properly primitive form $(\frac{A}{2\mathfrak{m}\mathfrak{m}^{\prime}},\allowbreak \frac{B}{2\mathfrak{m}\mathfrak{m}^{\prime}},\allowbreak \frac{C}{2\mathfrak{m}\mathfrak{m}^{\prime}})$. The genus of this form can therefore be determined by Article~246; and since $F$ is derived from the same form, its genus follows at once.

This solution shows that the theorem set out in the preceding article for primitive forms, namely \textit{if $f^{\prime},g^{\prime}$ belong to the same genera as $f,g$ respectively, the form composed from $f^{\prime},g^{\prime}$ belongs to the same genus as the form composed from $f,g$}, holds in general for any forms.

\clearpage
%% ---- begin sections/fifth_section_249_252.tex (inlined; the line after its last line continues the line that input it)
\Needspace{11\baselineskip}
\SourceLeaf{277}
\begin{center}
\textit{Composition of classes.}
\end{center}

\Article{249}
\textsc{Theorem.} \textit{If the forms $f,f^{\prime}$ belong to the same orders, genera and classes as $g,g^{\prime}$ respectively, the form composed from $f$ and $f^{\prime}$ belongs to the same class as the form composed from $g$ and $g^{\prime}$.}

This theorem, whose truth follows at once from Article~239, gives the meaning of a \textit{class composed from two given classes}, or even \textit{from several}.

If any class $K$ is composed with the principal class, the class $K$ itself results; that is, the principal class can be left out when composing it with other classes of the same determinant. Composing two opposite properly primitive classes always gives the principal class of the same determinant (see Article~243). Since every ambiguous class is opposite to itself, composing any properly primitive ambiguous class with itself gives the principal class of the same determinant.

The converse of the last proposition also holds: namely, \textit{if composing a properly primitive class $K$ with itself gives the principal class $H$ of the same determinant, $K$ must be an ambiguous class.} For if $K^{\prime}$ is the class opposite to $K$, the three classes $K,K,K^{\prime}$ give the same composite class as $H$ and $K^{\prime}$. The former give $K$ (since $K$ and $K^{\prime}$ produce $H$, and this with $K$ gives $K$ itself), the latter $K^{\prime}$; so $K$ coincides with $K^{\prime}$ and is therefore an ambiguous class.

The following proposition should also be noted: \textit{If the classes $K,L$ are opposite to the classes $K^{\prime},L^{\prime}$ respectively, the class composed from $K$ and $L$ is opposite to the class composed from $K^{\prime}$ and $L^{\prime}$.} Let the forms $f,g,f^{\prime},g^{\prime}$ belong to the classes $K,L,K^{\prime},L^{\prime}$ respectively; let the form $F$ be composed from $f,g$, and $F^{\prime}$ from $f^{\prime},g^{\prime}$. Since $f^{\prime}$ is improperly equivalent to $f$, and $g^{\prime}$ to $g$, while $F$ is composed directly from each of $f,g$, $F$ is also composed from $f^{\prime},g^{\prime}$, but inversely from each. So any form improperly equivalent to $F$ is composed directly from $f^{\prime},g^{\prime}$ and is therefore properly equivalent to $F^{\prime}$ (Articles~238,~239). Thus $F,F^{\prime}$ are improperly equivalent, and the classes to which they belong are opposite.

It follows that if an ambiguous class $K$ is composed with an ambiguous class $L$. an ambiguous class always results. For it is opposite to the class composed from the classes opposite to $K,L$, and therefore to itself, since these classes are opposite to themselves.

\SourceLeaf{278}
Finally, we observe that, given any two classes $K,L$ of the same determinant, the first of which is properly primitive, we can always find a class $M$ of the same determinant whose composition with $K$ gives $L$. Clearly we achieve this by taking for $M$ the class composed from $L$ and the class opposite to $K$. It is also very easy to see that this is the only class with this property; that is, distinct classes of the same determinant, composed with the same properly primitive class, produce distinct classes.

Composition of classes can conveniently be denoted by the addition sign $+$, just as identity of classes is denoted by the equality sign. With these signs the proposition just given can be expressed as follows. If $K^{\prime}$ is the class opposite to $K$, $K+K^{\prime}$ is the principal class of the same determinant, so $K+K^{\prime}+L=L$; setting $K^{\prime}+L=M$ therefore gives $K+M=L$, as required. But if, besides $M$, there were another $M$ with the same property, that is, $K+M^{\prime}=L$, we would have $K+K^{\prime}+M^{\prime}=L+K^{\prime}=M$, giving $M^{\prime}=M$. --- If several identical classes are composed, we can indicate this, as in multiplication, by putting their number before them, so that $2K$ means the same as $K+K$, $3K$ the same as $K+K+K$ etc. The same signs could also be applied to forms, so that $(a,b,c)+(a^{\prime},b^{\prime},c^{\prime})$ would denote a form composed from $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$. But to avoid even the appearance of ambiguity, we prefer not to use this abbreviation, especially since we have already assigned a particular meaning to a sign such as $\surd M(a,b,c)$. --- We say that the class $2K$ arises by \textit{doubling} the class $K$, the class $3K$ by \textit{tripling}, and so on.

\Needspace{8\baselineskip}
\Article{250}
If $D$ is a number divisible by $mm$ (where we suppose $m$ positive), there is an order of forms of determinant $D$ derived from the properly primitive order of determinant $\frac{D}{mm}$ (or \textit{two} when $D$ is negative, namely a positive and a negative order). Clearly the form $(m,0,-\frac{D}{m})$ belongs to that order, namely the positive one, and may rightly be regarded as its \textit{simplest form} (just as $(-m,0,\frac{D}{m})$ is the simplest in the negative order when $D$ is negative). If also $\frac{D}{mm}\equiv1$ (modulo $4$), there is an order of forms of determinant $D$ derived from the improperly primitive order of determinant $\frac{D}{mm}$. Clearly the form $(2m,m,\frac{mm-D}{2m})$ belongs to it and is regarded as its simplest form. (When $D$ is negative there are again two orders, and in the negative order the form $(-2m,-m,\frac{D-mm}{2m})$ is regarded as the simplest.) Thus, \textit{for example,} if we also include the case where $m=1$, in the four orders
\SourceLeaf{279}
of forms of determinant $45$ the simplest forms are $(1,0,-45)$, $(2,1,-22)$. $(3,0,-15)$, $(6,3,-6)$. With this understood, we have the following

\textsc{Problem.} \textit{Given any form $F$ of the order $O$, find a properly primitive (positive) form of the same determinant whose composition with the simplest form in $O$ gives $F$.}

\textit{Solution.} Let the form $F=(ma,mb,mc)$ be derived from the primitive form $f=(a,b,c)$, whose determinant is $=d$, and suppose \textit{first} that $f$ is properly primitive. First we observe that if $a$ is not coprime to $2dm$, there are certainly other forms properly equivalent to $(a,b,c)$ whose leading coefficients have this property. For by Article~228 that form represents numbers coprime to $2dm$. Let $a^{\prime}=a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma$ be such a number, and suppose, as we may, that $\alpha,\gamma$ are coprime. Then choose $\beta,\delta$ so that $\alpha\delta-\beta\gamma=1$, and transform $f$ by the substitution $\alpha,\beta,\gamma,\delta$ into the form $(a^{\prime},b^{\prime},c^{\prime})$, which is properly equivalent to it and has the required property. Since $F$ and $(a^{\prime}m,b^{\prime}m,c^{\prime}m)$ are also properly equivalent, we easily see that it is enough to consider the case where $a$ is coprime to $2dm$. Then $(a,bm,cmm)$ is a properly primitive form (for if $a,2bm,cmm$ had a common divisor, it would also divide $2dm=2bbm-2acm$) of the same determinant as $F$. It is easily confirmed that $F$ is transformed into the product of the form $(m,0,-dm)$, which, unless $F$ is a negative form, is the simplest in the order $O$, and $(a,bm,cmm)$, by the substitution $1,0,-b,-cm;\ 0,m,a,bm$. So the criterion in observation~4 of Article~235 shows that $F$ is composed from $(m,0,-dm)$ and $(a,bm,cmm)$. But when $F$ is a negative form, it is transformed into the product of the simplest form of the same order $(-m,0,dm)$ and the positive form $(-a,bm,-cmm)$ by the substitution $1,0,b,-cm;\ 0,-m,-a,bm$, and is therefore composed from them.

\textit{Second}, if $f$ is an improperly primitive form, we may suppose $\frac{1}{2}a$ coprime to $2dm$. For if this property does not yet hold for the form $f$, a form properly equivalent to $f$ and having this property can be found. It follows easily that $(\frac{1}{2}a,bm,2cmm)$ is a properly primitive form of the same determinant as $F$. We confirm just as easily that $F$ is transformed into the product of the forms
\[
(\pm2m,\pm m,\pm\tfrac{1}{2}(m-dm)),\quad
(\pm\tfrac{1}{2}a,bm,\pm2cmm)
\]
by the substitution
\SourceLeaf{280}
\[
1,0,\tfrac{1}{2}(1\mp b),-cm;\quad 0,\pm2m,\pm\tfrac{1}{2}a,(b\pm1)m
\]
where the lower signs are to be taken when $F$ is a negative form and the upper signs in the remaining cases. The form is therefore composed from these two forms, the former being the simplest in the order $O$, the latter a properly primitive (positive) form.

\Needspace{8\baselineskip}
\Article{251}
\textsc{Problem.} \textit{Given two forms $F,f$ of the same determinant $D$ and belonging to the same order $O$, find a properly primitive form of determinant $D$ whose composition with $f$ produces $F$.}

\textit{Solution.} Let $\varphi$ be the simplest form of the order $O$; let $\mathfrak{F}$, $\mathfrak{f}$ be properly primitive forms of determinant $D$ whose compositions with $\varphi$ give $F.\ f$ respectively; finally, let $f^{\prime}$ be a properly primitive form whose composition with $\mathfrak{f}$ gives $\mathfrak{F}$. Then the form $F$ is composed from the three forms $\varphi,\mathfrak{f},f^{\prime}$, or from the two $f,f^{\prime}$. \textit{Q.~E.~I.}

Thus any class of a given order can be regarded as composed from any given class of the same order and some properly primitive class of the same determinant.

\Needspace{11\baselineskip}
\begin{center}
\textit{For a given determinant, the individual genera of the same order contain equally many classes.}
\end{center}

\Article{252}
\textsc{Theorem.} \textit{For a given determinant, the individual genera of the same order contain equally many classes.}

\textit{Proof.} Let the genera $G$ and $H$ belong to the same order, let $G$ consist of $n$ classes $K,K^{\prime},K^{\prime\prime}\ldots K^{n-1}$, and let $L$ be any class of the genus $H$. By the preceding article, find a properly primitive class $M$ of the same determinant whose composition with $K$ gives $L$, and denote the classes obtained by composing $M$ with $K^{\prime},K^{\prime\prime}\ldots K^{n-1}$ by $L^{\prime},L^{\prime\prime}\ldots L^{n-1}$ respectively. Then the last observation of Article~249 shows that all the classes $L,L^{\prime},L^{\prime\prime}\ldots L^{n-1}$ are distinct, and by Article~248 they all belong to the same genus, \textit{that is,}\ the genus $H$. Finally, we easily see that $H$ cannot contain any other classes, since any class of the genus $H$ can be regarded as composed from $M$ and another class of the same determinant, which must always belong to the genus $G$. So $H$, like $G$, contains $n$ distinct classes. \textit{Q.~E.~D.}

\clearpage
%% ---- begin sections/fifth_section_253_255.tex (inlined; the line after its last line continues the line that input it)
\Needspace{11\baselineskip}
\SourceLeaf{281}
\begin{center}
\textit{Comparing the numbers of classes in the individual genera of different orders.}
\end{center}

\Article{253}
The preceding theorem assumes that the order is the same and must not be extended to different orders. Thus, \textit{for example,}\ for the determinant $-171$ there are $20$ positive classes, which fall into four orders: the properly primitive order contains two genera, each comprising six classes; in the improperly primitive order two genera have four classes, two each; in the order derived from the properly primitive order of determinant $-19$ there is a single genus comprising three classes; finally, the order derived from the improperly primitive order of determinant $-19$ has a single genus consisting of one class. The negative classes behave in the same way. It is therefore worth investigating the general principle on which the connection between the numbers of classes in different orders depends. Suppose $K,L$ are two classes of the same (positive) order $O$ of determinant $D$, and $M$ a properly primitive class of the same determinant whose composition with $K$ gives $L$, such as can always be found by Article~251. In some cases $M$ may be the \textit{only} properly primitive class whose composition with $K$ produces $L$; in others several distinct properly primitive classes may have this property. Suppose in general that there are $r$ such properly primitive classes $M,M^{\prime},M^{\prime\prime}\ldots M^{r-1}$, each of which, composed with $K$, gives the same class $L$, and denote their collection by $W$. Further, let $L^{\prime}$ be another class of the order $O$ (different from $L$), and $N^{\prime}$ a properly primitive class of determinant $D$ whose composition with $L$ gives $L^{\prime}$, and denote the collection of classes $N^{\prime}+M,N^{\prime}+M^{\prime},N^{\prime}+M^{\prime\prime}\ldots N^{\prime}+M^{r-1}$ (all properly primitive and distinct) by $W^{\prime}$. It is then easy to see that $K$, composed with any class in $W^{\prime}$, produces $L^{\prime}$, so $W$ and $W^{\prime}$ have no class in common. We also verify without difficulty that no properly primitive class outside the collection $W^{\prime}$, when composed with $K$, produces $L^{\prime}$. Likewise, if $L^{\prime\prime}$ is another class of the order $O$, different from the classes $L,L^{\prime}$, there are $r$ properly primitive forms, distinct both from one another and from the forms $W,W^{\prime}$, each of which, composed with $K$, produces $L^{\prime\prime}$. The same holds for all the remaining classes of the order $O$. Since every properly primitive (positive) class of determinant $D$, composed with $K$, produces a class of the order $O$, we easily conclude that if the total number of classes of the order $O$ is $n$, the total number of properly primitive (positive) classes of the same determinant is $rn$.

\SourceLeaf{282}We therefore have the general rule: if \(K\), \(L\) denote any classes of the order \(O\), and \(r\) the number of distinct properly primitive classes of the same determinant whose compositions with \(K\) each produce \(L\), the total number of classes in the properly primitive (positive) order is \(r\) times as large as the number of classes of the order \(O\).

Since the classes \(K\), \(L\) in the order \(O\) can be chosen entirely at will, we may also take identical classes. It is useful to take the class. which contains the simplest form of this order. Taking this for \(K\) and \(L\), then, reduces the matter to finding all the properly primitive classes whose compositions with \(K\) reproduce \(K\) itself. The following prepares the way for this.

\Needspace{8\baselineskip}
\Article{254}
\textsc{Theorem.} \textit{If \(F=(A,B,C)\) is the simplest form of the order \(O\) of determinant \(D\), and \(f=(a,b,c)\) a properly primitive form of the same determinant, this form \(f\) can represent the number \(AA\) if \(F\) is obtained by composing the forms \(f\), \(F\); and conversely, \(F\) is composed from itself and \(f\) if \(AA\) can be represented by \(f\).}

\textit{Proof.} I. If \(F\) is transformed into the product \(fF\) by the substitution \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime\prime\prime};\allowbreak \ q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime},\allowbreak q^{\prime\prime\prime}\), Article 235 gives
\[
\begin{gathered}A(aq^{\prime\prime}q^{\prime\prime}-2bqq^{\prime\prime}+cqq)=A^3,\quad\text{so}\\ AA=aq^{\prime\prime}q^{\prime\prime}-2bqq^{\prime\prime}+cqq.\quad\textit{First part proved.}\end{gathered}
\]

II. \textit{Assume} that \(AA\) can be represented by \(f\), and denote the values of the indeterminates that give this representation by \(q^{\prime\prime}\). \(-q\), so that \(AA=aq^{\prime\prime}q^{\prime\prime}-2bqq^{\prime\prime}+cqq\), and set
\[
\begin{aligned}
q^{\prime\prime}a-q(b+B)&=Ap,\\ -qC&=Ap^{\prime},\\ q^{\prime\prime}(b-B)-qc&=Ap^{\prime\prime}\\ -q^{\prime\prime}C&=Ap^{\prime\prime\prime},\\ q^{\prime\prime}a-q(b-B)&=Aq^{\prime},\\ q^{\prime\prime}(b+B)-qc&=Aq^{\prime\prime\prime}
\end{aligned}
\]
Having done this, we easily confirm that \(F\) is transformed into the product \(fF\) by the substitution \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime\prime\prime};\allowbreak \ q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime},\allowbreak q^{\prime\prime\prime}\). and is therefore composed from \(f\) and \(F\), provided all the numbers \(p\), \(p^{\prime}\) etc. are integers. Now, by the description of the simplest form, \(B\) is either \(0\) or \(\frac12 A\), so \(\frac{2B}{A}\) is an integer; the same description shows that \(\frac{C}{A}\) is always an integer. Thus \(q^{\prime}-p\), \(p^{\prime}\), \(q^{\prime\prime\prime}-p^{\prime\prime}\), \(p^{\prime\prime\prime}\) are integers, and it only remains to prove that \(p\) and \(p^{\prime\prime}\) are integers. But we have
\SourceLeaf{283}
\[
pp+\frac{2pqB}{A}=a-\frac{qqC}{A},\quad p^{\prime\prime}p^{\prime\prime}+\frac{2p^{\prime\prime}q^{\prime\prime}B}{A}=c-\frac{q^{\prime\prime}q^{\prime\prime}C}{A}
\]
so if \(B=0\), we have
\[
pp=a-\frac{qqC}{A},\quad p^{\prime\prime}p^{\prime\prime}=c-\frac{q^{\prime\prime}q^{\prime\prime}C}{A}
\]
and therefore \(p,p^{\prime\prime}\) are integers; but if \(B=\frac12 A\), we have
\[
pp+pq=a-\frac{qqC}{A},\quad p^{\prime\prime}p^{\prime\prime}+p^{\prime\prime}q^{\prime\prime}=c-\frac{q^{\prime\prime}q^{\prime\prime}C}{A}
\]
from which it follows just as easily that \(p\) and \(p^{\prime\prime}\) are integers in this case too. We conclude that \(F\) is composed from \(f\) and \(F\). \textit{Second part proved.}

\Needspace{8\baselineskip}
\Article{255}
The problem is therefore reduced to finding all properly primitive classes of determinant \(D\) whose forms can represent \(AA\). Clearly \(AA\) can be represented by any form whose leading coefficient is either \(AA\) or the square of a divisor of \(A\). Conversely, if \(AA\) can be represented by a form \(f\), assigning to its indeterminates the values \(\alpha e\), \(\gamma e\) with greatest common divisor \(e\), the form \(f\) is transformed by the substitution \(\alpha,\beta,\gamma,\delta\) into a form whose leading coefficient is \(\frac{AA}{ee}\). This form is properly equivalent to \(f\) if \(\beta\), \(\delta\) are chosen so that \(\alpha\delta-\beta\gamma=1\). Thus any class whose forms can represent \(AA\) contains forms whose leading coefficient is \(AA\) or the square of a divisor of \(A\). The task is therefore to find all properly primitive classes of determinant \(D\) in which such forms occur. This is done as follows. Let \(a,a^{\prime},a^{\prime\prime}\) etc. be all the (positive) divisors of \(A\); find all the values of the expression \(\surd D\ (\mathrm{mod.}\,aa)\) lying between \(0\) and \(aa-1\) inclusive, denoting them by \(b,b^{\prime},b^{\prime\prime}\) etc., and set
\[
bb-D=aac,\quad b^{\prime}b^{\prime}-D=aac^{\prime},\quad b^{\prime\prime}b^{\prime\prime}-D=aac^{\prime\prime}\text{ etc.}
\]
Denote the collection of forms \((aa,b,c)\), \((aa,b^{\prime},c^{\prime})\) etc. by \(V\). It is easy to see that any class of determinant \(D\) containing a form with leading coefficient \(aa\) must also contain a form from \(V\). Likewise find all forms of determinant \(D\) whose leading coefficient is \(a^{\prime}a^{\prime}\) and whose middle coefficient lies between \(0\) and \(a^{\prime}a^{\prime}-1\) inclusive, and denote their collection by \(V^{\prime}\); similarly let \(V^{\prime\prime}\)
\SourceLeaf{284}
be the collection of such forms with leading coefficient \(a^{\prime\prime}a^{\prime\prime}\), and so on. Remove from \(V,V^{\prime},V^{\prime\prime}\) etc. all forms that are not properly primitive, sort the remaining forms into classes, and if several belong to the same class, retain only one in each class. This gives all the required classes, and their number is to unity as the number of all properly primitive (positive) classes is to the number of classes in the order \(O\).

\textit{Example.} Let \(D=-531\), and let \(O\) be the positive order derived from the improperly primitive order of determinant \(-59\), whose simplest form is \((6,3,90)\), so \(A=6\). Here \(a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}\) are \(1,2,3,6\); \(V\) contains the form \((1,0,531)\); \(V^{\prime}\) the forms \((4,1,133)\), \((4,3,135)\); \(V^{\prime\prime}\) the forms \((9,0,59)\), \((9,3,60)\), \((9,6,63)\); finally \(V^{\prime\prime\prime}\) the forms \((36,3,15)\), \((36,9,17)\), \((36,15,21)\), \((36,21,27)\), \((36,27,35)\), \((36,33,45)\). But six of these twelve forms must be removed: the second and third from \(V^{\prime\prime}\), and the first, third, fourth and sixth from \(V^{\prime\prime\prime}\), all of which are derived forms. The six remaining forms are found to belong to distinct classes. In fact, the number of properly primitive (positive) classes of determinant \(-531\) is \(18\), and the number of improperly primitive (positive) classes of determinant \(-59\) (or the number of classes of determinant \(-531\) derived from them) is \(3\), so the former is to the latter as \(6\) to \(1\).

\clearpage
%% ---- begin sections/fifth_section_256.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{256}
The following general observations will make this solution still clearer.

I. If the order \(O\) is derived from a properly primitive order, \(AA\) divides \(D\); but if \(O\) is improperly primitive or derived from an improperly primitive order, \(A\) is even, \(D\) is divisible by \(\frac14 AA\), and the quotient is \(\equiv1\ (\mathrm{mod.}\,4)\). Thus the square of any divisor of \(A\) divides either \(D\) itself or at least \(4D\), and in the latter case the quotient is always \(\equiv1\ (\mathrm{mod.}\,4)\).

II. If \(aa\) divides \(D\), all the values of the expression \(\surd D\ (\mathrm{mod.}\,aa)\) that lie between \(0\) and \(aa-1\) are \(0,a,2a\ldots aa-a\), so \(a\) is the number of forms in \(V\); but only as many of them are properly primitive as there are numbers in
\[
\frac{D}{aa},\quad\frac{D}{aa}-1,\quad\frac{D}{aa}-4\ldots\frac{D}{aa}-(a-1)^2
\]
\SourceLeaf{285}
that have no common divisor with \(a\). When \(a=1\), \(V\) consists of a single form, \((1,0,-D)\), which is always properly primitive. When \(a\) is \(2\) or any power of \(2\), half of those \(a\) numbers are even and half odd, so \(V\) contains \(\frac12 a\) properly primitive forms. When \(a\) is another prime number \(p\) or a power of a prime number \(p\), three cases must be distinguished: all those \(a\) numbers are relatively prime to \(a\), and so all the forms in \(V\) are properly primitive, if \(\frac{D}{aa}\) is not divisible by \(p\) and is also a quadratic nonresidue modulo \(p\); but if \(p\) divides \(\frac{D}{aa}\), \(V\) contains \(\frac{(p-1)a}{p}\) properly primitive forms; finally, if \(\frac{D}{aa}\) is a quadratic residue modulo \(p\) not divisible by \(p\), \(V\) contains \(\frac{(p-2)a}{p}\) properly primitive forms. All this is proved without difficulty. In general, setting \(a=2^\nu p^\pi q^\chi r^\rho\ldots\), where \(p,q,r\) etc. denote distinct odd primes, the number of properly primitive forms in \(V\) is \(NPQR\ldots\), where we must set
\[
\begin{aligned}
N&=1\quad(\text{if }\nu=0)\text{ or }N=2^{\nu-1}\ (\text{if }\nu>0)\\
P&=p^\pi\quad(\text{if }\tfrac{D}{aa}\text{ is a quadratic nonresidue modulo }p)\text{ or}\\
P&=(p-1)p^{\pi-1}\quad(\text{if }\tfrac{D}{aa}\text{ is divisible by }p\text{})\text{ or}\\
P&=(p-2)p^{\pi-1}\quad(\text{if }\tfrac{D}{aa}\text{ is a quadratic residue modulo }p\\ &\qquad\text{and is not divisible by }p\text{})
\end{aligned}
\]
and \(Q,R\) etc. are to be defined from \(q,r\) etc. in the same way as \(P\) from \(p\).

III. If \(aa\) does not divide \(D\), \(\frac{4D}{aa}\) is an integer and \(\equiv1\ (\mathrm{mod.}\,4)\), and the values of the expression \(\surd D\ (\mathrm{mod.}\,aa)\) are \(\frac12 a,\frac32 a,\frac52 a\ldots aa-\frac12 a\). Thus the number of forms in \(V\) is \(a\), but only as many of them are properly primitive as there are numbers in
\[
\frac{D}{aa}-\tfrac14,\quad\frac{D}{aa}-\tfrac94,\quad\frac{D}{aa}-\tfrac{25}{4}\quad\ldots\quad\frac{D}{aa}-(a-\tfrac12)^2
\]
that are relatively prime to \(a\). Whenever \(\frac{4D}{aa}\equiv1\ (\mathrm{mod.}\,8)\), all these numbers are even, so \(V\) contains no properly primitive form; but when \(\frac{4D}{aa}\equiv5\ (\mathrm{mod.}\,8)\). all those numbers are odd, so all forms in \(V\) are properly primitive if \(a\) is \(2\) or a power of \(2\). In general, in this case there are as many properly primitive forms in \(V\) as there are numbers in that list divisible by no odd prime divisor of \(a\). This number is \(NPQR\ldots\) if \(a=2^\nu p^\pi q^\chi r^\rho\ldots\), where we must set \(N=2^\nu\) and derive \(P,Q,R\) etc. from \(p,q,r\) etc. in the same way as in the preceding case.

\SourceLeaf{286}
IV. In this way, then, the numbers of properly primitive forms in \(V,V^{\prime},V^{\prime\prime}\) etc. can be determined. For the sum of all these numbers, the following general rule is found without much difficulty: if \(A=2^\nu\mathfrak{A}^\alpha\mathfrak{B}^\beta\mathfrak{C}^\gamma\ldots\), where \(\mathfrak A,\mathfrak B,\mathfrak C\) etc. denote distinct odd primes, the total number of properly primitive forms in \(V,V^{\prime},V^{\prime\prime}\) etc. is \(=\frac{A\mathfrak{nabc}\ldots}{2\mathfrak{ABC}\ldots}\), where we must set
\[
\begin{aligned}
\mathfrak n&=1\ (\text{if }\tfrac{4D}{AA}\equiv1,\ \mathrm{mod.}\,8),\text{ or}\\
\mathfrak n&=2\ (\text{if }\tfrac{D}{AA}\text{ is an integer}),\text{ or}\\
\mathfrak n&=3\ (\text{if }\tfrac{4D}{AA}\equiv5,\ \mathrm{mod.}\,8);\text{ further}\\
\mathfrak a&=\mathfrak A\ (\text{if }\mathfrak A\text{ divides }\tfrac{4D}{AA}\text{}),\text{ or}\\
\mathfrak a&=\mathfrak A\pm1\ (\text{if }\mathfrak A\text{ does not divide }\tfrac{4D}{AA}\text{,}\\ &\qquad\text{taking the upper sign}\\
&\qquad\text{or the lower according as }\tfrac{4D}{AA}\text{ is a nonresidue}\\ &\qquad\text{or a quadratic residue modulo }\mathfrak A)
\end{aligned}
\]
and finally derive \(\mathfrak b,\mathfrak c\) etc. from \(\mathfrak B,\mathfrak C\) in the same way as \(\mathfrak a\) from \(\mathfrak A\). To give the proof in greater detail here. is ruled out by the need to be brief.

V. As for the number of classes supplied by the properly primitive forms in \(V,V^{\prime},V^{\prime\prime}\) etc., the following three cases must be distinguished.

\textit{First}, when \(D\) is a negative number, each properly primitive form in \(V,V^{\prime}\) etc. constitutes a separate class; that is, the number of classes sought is expressed by the formula given in the preceding observation, with two exceptions: when \(\frac{4D}{AA}\) is either \(=-4\) or \(=-3\), or equivalently when \(D\) is either \(=-AA\) or \(=-\frac34 AA\). To prove this theorem, clearly we need only show that two distinct forms from \(V,V^{\prime},V^{\prime\prime}\) etc. cannot be properly equivalent. Suppose, then, that \((hh,i,k)\), \((h^{\prime}h^{\prime},i^{\prime},k^{\prime})\) are two distinct properly primitive forms from \(V,V^{\prime},V^{\prime\prime}\) etc. belonging to the same class, and that the former is transformed into the latter by the proper substitution \(\alpha,\beta,\gamma,\delta\). We then have the equations
\[
\begin{gathered}\alpha\delta-\beta\gamma=1,\\ hh\alpha\alpha+2i\alpha\gamma+k\gamma\gamma=h^{\prime}h^{\prime},\\ hh\alpha\beta+i(\alpha\delta+\beta\gamma)+k\gamma\delta=i^{\prime}\end{gathered}
\]
From these we easily conclude, \textit{first}, that \(\gamma\) certainly is not \(=0\) (which would imply \(\alpha=\pm1\), \(hh=h^{\prime}h^{\prime}\), \(i^{\prime}\equiv i\ (\mathrm{mod.}\,hh)\), and thus that the proposed forms are identical, contrary to the
\SourceLeaf{287}
hypothesis); \textit{second}, that \(\gamma\) is divisible by the greatest common divisor of the numbers \(h,h^{\prime}\); (for, setting this divisor \(=r\), it clearly also divides \(2i,2i^{\prime}\) but is relatively prime to \(k\); moreover, \(rr\) divides \(hhk-h^{\prime}h^{\prime}k^{\prime}=ii-i^{\prime}i^{\prime}\), from which we easily deduce that \(r\) also divides \(i-i^{\prime}\). But we have \(\alpha i^{\prime}-\beta h^{\prime}h^{\prime}=\alpha i+\gamma k\), so \(\gamma k\) and therefore also \(\gamma\) are divisible by \(r\)); \textit{third}, that \((\alpha hh+\gamma i)^2-D\gamma\gamma=hhh^{\prime}h^{\prime}\). Setting \(\alpha hh+\gamma i=rp\), \(\gamma=rq\), then, \(p\) and \(q\) are integers, the latter not \(=0\), and \(pp-Dqq=\frac{hhh^{\prime}h^{\prime}}{rr}\). But \(\frac{hhh^{\prime}h^{\prime}}{rr}\) is the least number divisible by both \(hh\) and \(h^{\prime}h^{\prime}\), and therefore divides \(AA\) and so also \(4D\). Thus \(\frac{4Drr}{hhh^{\prime}h^{\prime}}\) is a (negative) integer; setting it \(=-e\), we have \(pp-Dqq=-\frac{4D}{e}\), or \(4=(\frac{2rp}{hh^{\prime}})^2+eqq\). In this equation the term \((\frac{2rp}{hh^{\prime}})^2\), being a square less than \(4\), must be either \(0\) or \(1\). In the former case \(eqq=4\), and \(D=-(\frac{hh^{\prime}}{rq})^2\), from which it follows that \(\frac{4D}{AA}\) is a square with a negative sign and therefore certainly not \(\equiv1\ (\mathrm{mod.}\,4)\), so \(O\) is neither improperly primitive nor derived from an improperly primitive order. Thus \(\frac{D}{AA}\) is an integer, from which we easily deduce that \(e\) is divisible by \(4\), \(qq=1\), \(D=-(\frac{hh^{\prime}}{r})^2\), and that \(\frac{AA}{D}\) too is an integer. We must therefore have \(D=-AA\), or \(\frac{D}{AA}=-1\), which is the first exception. In the latter case \(eqq=3\), so \(e=3\) and \(4D=-3(\frac{hh^{\prime}}{r})^2\); thus \(3(\frac{hh^{\prime}}{rA})^2\) is an integer which, since multiplication by the integer square \((\frac{rA}{hh^{\prime}})^2\) gives \(3\), can only be \(3\). Hence \(4D=-3AA\), or \(D=-\frac34 AA\), which is the second exception. In all the remaining cases, therefore, all properly primitive forms in \(V,V^{\prime},V^{\prime\prime}\) etc. belong to distinct classes. --- For the exceptional cases it is enough to state the results of an investigation that is not difficult but must be omitted here to keep things brief. In the former case the properly primitive forms in \(V,V^{\prime},V^{\prime\prime}\) etc. always belong to the same class in pairs, in the latter in threes, so the total number of classes sought is, in the former case, half the value of the expression given in the preceding observation, and in the latter one third of it.

\textit{Second}, when \(D\) is a positive square, each properly primitive form in \(V,V^{\prime},V^{\prime\prime}\) etc. constitutes a separate class without exception. For suppose \((hh,i,k)\), \((h^{\prime}h^{\prime},i^{\prime},k^{\prime})\) are two such distinct properly equivalent forms, and that the former is transformed into the latter by the proper substitution \(\alpha,\beta,\gamma,\delta\). All the arguments used in the preceding case that do not assume \(D\) negative clearly hold here too. Thus, with \(p,q,r\)
\SourceLeaf{288}
denoting the same things as there, \(\frac{4Drr}{hhh^{\prime}h^{\prime}}\) is again an integer, but now positive rather than negative and also a square. Setting it \(=gg\), we have \((\frac{2rp}{hh^{\prime}})^2-ggqq=4\), \textit{which is absurd,} since the difference of two squares cannot be \(4\) unless the smaller square is \(0\). The assumption therefore cannot hold.

For the \textit{third} case, however, where \(D\) is a positive nonsquare, we do not yet have a general rule for comparing the number of properly primitive forms in \(V,V^{\prime},V^{\prime\prime}\) etc. with the number of distinct classes resulting from them. We can indeed say that the latter either equals the former or is a divisor of it. We have even discovered a special connection between the quotient of these numbers and the smallest values of \(t,u\) satisfying the equation \(tt-Duu=AA\), but describing it here would take too long. Whether that quotient can be found in every case merely by inspecting the numbers \(D,A\) (as in the preceding cases), we cannot say with certainty. Here are some examples, whose number anyone can easily increase. For \(D=13\), \(A=2\), the number of properly primitive forms in \(V\) etc. is \(3\), all equivalent, so they constitute a single class; for \(D=37\), \(A=2\), there are again three properly primitive forms in \(V\) etc., belonging to three distinct classes; for \(D=588\), \(A=7\), there are eight properly primitive forms in \(V\) etc., constituting four classes; for \(D=867\), \(A=17\), \(V\) etc. contain \(18\) properly primitive forms, and just as many for \(D=1445\), \(A=17\), but for the former determinant they fall into two classes, and for the latter into six.

VI. Applying this general theory to the case. where \(O\) is an improperly primitive order, we conclude that the number of classes in this order is to the total number of classes in the properly primitive order as \(1\) is to the number of distinct properly primitive classes constituted by the three forms \((1,0,-D)\), \((4,1,\frac{1-D}{4})\), \((4,3,\frac{9-D}{4})\). Just one class results when \(D\equiv1\ (\mathrm{mod.}\,8)\), because in this case the second and third forms are improperly primitive; but when \(D\equiv5\ (\mathrm{mod.}\,8)\), all three forms are properly primitive and produce as many distinct classes if \(D\) is negative, except for the single case \(D=-3\), in which they constitute one class. Finally, the case where \(D\) is positive (of the form \(8n+5\)) is among those for which a general rule is still lacking. We can nevertheless say that in this case the three forms
\SourceLeaf{289}
belong either to three distinct classes or to one, never to two. For it is easy to see that if the forms \((1,0,-D)\), \((4,1,\frac{1-D}{4})\), \((4,3,\frac{9-D}{4})\) belong respectively to the classes \(K,K^{\prime},K^{\prime\prime}\), then \(K+K^{\prime}=K^{\prime}\), \(K^{\prime}+K^{\prime}=K^{\prime\prime}\); thus, if \(K\) and \(K^{\prime}\) are assumed identical, \(K^{\prime}\) and \(K^{\prime\prime}\) are identical too. Likewise, if \(K\) and \(K^{\prime\prime}\) are assumed identical, \(K^{\prime}\) and \(K^{\prime\prime}\) are identical too; finally, since \(K^{\prime}+K^{\prime\prime}=K\), the assumption that \(K^{\prime}\) and \(K^{\prime\prime}\) are identical implies that \(K\) and \(K^{\prime\prime}\) coincide too. Thus either all three classes \(K,K^{\prime},K^{\prime\prime}\) are distinct or all three are identical. \textit{For example,} below \(600\) there are \(75\) numbers of the form \(8n+5\), including \(16\) determinants for which the former case holds, so the number of classes in the properly primitive order is three times that in the improperly primitive order, namely \(37,\allowbreak 101,\allowbreak 141,\allowbreak 189,\allowbreak 197,\allowbreak 269.\ 325,\allowbreak 333,\allowbreak 349,\allowbreak 373,\allowbreak 381,\allowbreak 389,\allowbreak 405,\allowbreak 485,\allowbreak 557,\allowbreak 573\); for the remaining \(59\) the latter case holds, so the number of classes is the same in both orders.

VII. There is hardly any need to observe that the preceding investigation not only allows us to compare the numbers of classes in different orders of the same determinant, but also applies to any different determinants whose ratio is that of squares. Namely, if \(O\) denotes any order of determinant \(dmm\), and \(O^{\prime}\) an order of determinant \(dm^{\prime}m^{\prime}\), \(O\) can be compared with the properly primitive order of determinant \(dmm\), and this with the order derived from the properly primitive order of determinant \(d\), or, what comes to the same thing for the number of classes, with this order itself. The order \(O^{\prime}\) can be compared with that same order in exactly the same way.

\clearpage
%% ---- begin sections/fifth_section_257.tex (inlined; the line after its last line continues the line that input it)
\Needspace{11\baselineskip}
\begin{center}
\textit{The number of ambiguous classes.}
\end{center}

\Article{257}
Of all classes in a given order of a given determinant, the ambiguous classes in particular call for a fuller investigation, and determining their number will open the way to many other things. It is enough, however, to determine this number in the properly primitive order alone, since the remaining cases can easily be reduced to this one. We will do this by first showing how to find all properly primitive ambiguous forms \((A,B,C)\) of the proposed determinant \(D\) in which either \(B=0\) or \(B=\frac12 A\), and then how to find from their number the number of all properly primitive ambiguous classes of determinant \(D\).

\SourceLeaf{290}
I. Clearly all properly primitive forms \((A,0,C)\) of determinant \(D\) are found by taking for \(A\) each divisor of \(D\) (both positive and negative) for which \(C=-\frac{D}{A}\) is relatively prime to \(A\). Thus when \(D=1\), there are two such forms, \((1,0,-1)\), \((-1,0,1)\); just as many when \(D=-1\), namely \((1,0,1)\), \((-1,0,-1)\); when \(D\) is a prime number or a power of a prime (with either a positive or a negative sign), there are four: \((1,0,-D)\), \((-1,0,D)\), \((D,0,-1)\), \((-D,0,1)\). In general, when \(D\) is divisible by \(n\) distinct primes (among which \(2\) too must be counted here), there are altogether \(2^{n+1}\) such forms. Namely, setting \(D=\pm PQR\ldots\), where \(P,Q,R\) etc. denote distinct primes or powers of distinct primes, whose number is \(=n\), the values of \(A\) are \(1,P,Q,R\) etc. and products of any number of these numbers. By the theory of combinations the number of these values is \(2^n\), but it must be doubled, since each value must be given both a positive and. a negative sign.

II. Likewise, all properly primitive forms \((2B,B,C)\) of determinant \(D\) are obtained by taking for \(B\) all divisors of \(D\) (positive and negative) for which \(C=\frac12(B-\frac{D}{B})\) is an integer relatively prime to \(2B\). Since \(C\) must be odd, and therefore \(CC\equiv1\ (\mathrm{mod.}\,8)\), it follows from \(D=BB-2BC=(B-C)^2-CC\) that \(D\) is either \(\equiv3\ (\mathrm{mod.}\,4)\) when \(B\) is odd, or \(\equiv0\ (\mathrm{mod.}\,8)\) when \(B\) is even. Thus whenever \(D\) is congruent to one of the numbers \(1,2,4,5,6\) modulo \(8\), there are no such forms. When \(D\equiv3\ (\mathrm{mod.}\,4)\), \(C\) is an odd integer whatever divisor of \(D\) is taken for \(B\); but for \(C\) to have no common divisor with \(2B\), \(B\) must be chosen so that \(\frac{D}{B}\) is relatively prime to \(B\). Thus for \(D=-1\) there are two forms, \((2,1,1)\), \((-2.\ -1,-1)\), and in general it is easy to see that if the number of all primes dividing \(D\) is \(n\), altogether \(2^{n+1}\) forms result. --- When \(D\) is divisible by \(8\), \(C\) is an integer if we take for \(B\) any even divisor of \(\frac12 D\); the other condition, that \(C=\frac12 B-\frac{D}{2B}\) be relatively prime to \(2B\), is satisfied \textit{first} by taking for \(B\) all divisors of \(D\) that are twice an odd number and for which \(\frac{D}{B}\) has no common divisor with \(B\). Their number (counting the different signs) is \(2^{n+1}\) if \(D\) is assumed divisible by \(n\) distinct odd primes; \textit{second}, by taking for \(B\) all divisors of
\SourceLeaf{291}
\(\frac12 D\) that are divisible by four and for which \(\frac{D}{2B}\) is relatively prime to \(B\). Their number too is \(2^{n+1}\), so in this case there are altogether \(2^{n+2}\) such forms. Namely, setting \(D=\pm2^\mu PQR\ldots\), where \(\mu\) denotes an exponent greater than \(2\) and \(P,Q,R\) distinct odd primes or powers of such primes whose number is \(n\), we can take \textit{both} for \(\frac12 B\) \textit{and} for \(\frac{D}{2B}\) the values \(1,P,Q,R\) etc. and products of any number of these numbers, with both positive and negative signs.

From all this we conclude that if \(D\) is assumed divisible by \(n\) distinct odd primes (setting \(n=0\) when \(D=\pm1\) or \(\pm2\) or a power of two), the number of all properly primitive forms \((A,B,C)\) in which \(B\) is either \(0\) or \(\frac12 A\) is \(2^{n+1}\) when \(D\) is either \(\equiv1\) or \(\equiv5\ (\mathrm{mod.}\,8)\); \(2^{n+2}\) when \(D\equiv2,3,4,6\text{ or }7\ (\mathrm{mod.}\,8)\); and finally \(2^{n+3}\) when \(D\equiv0\ (\mathrm{mod.}\,8)\). Comparing this with what we gave in Article 231 for the number of all possible characters of primitive forms of determinant \(D\), we see that the former is in every case exactly twice the latter. Moreover, when \(D\) is negative, there are clearly as many positive as negative forms among those forms.

\clearpage
%% ---- begin sections/fifth_section_258_260.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{258}
All the forms found in the preceding article clearly belong to ambiguous classes, and conversely every properly primitive ambiguous class of determinant \(D\) must contain at least one of those forms. Such a class certainly contains ambiguous forms, and every properly primitive ambiguous form \((a,b,c)\) of determinant \(D\) is equivalent to one of the forms of the preceding article, namely either
\[
(a,0,-\tfrac{D}{a})\text{ or }(a,\tfrac12 a,\tfrac14 a-\tfrac{D}{a})
\]
according as \(b\) is \(\equiv0\) or \(\equiv\frac12 a\ (\mathrm{mod.}\,a)\). The problem is therefore reduced to finding how many distinct classes those forms constitute.

If the form \((a,0,c)\) is among the forms of the preceding article, the form \((c,0,a)\) occurs among them too and is always different from it, with the single exception \(a=c=\pm1\), and therefore \(D=-1\), which we will set aside for a while. Since these forms clearly belong to the same class, it is enough to retain one, and we will discard the one whose leading coefficient is greater than the third; we also set aside the case \(a=-c=\pm1\), or \(D=1\). In this way we can reduce all the forms
\SourceLeaf{292}
$(A,0,C)$ to half their number, always retaining one of each pair; and in all those remaining we have $A<\sqrt{\pm D}$.

Likewise, if the form $(2b,b,c)$ occurs among the forms of the preceding article, so does
\[
(4c-2b,\ 2c-b,\ c)=\left(-\frac{2D}{b},\ -\frac{D}{b},\ c\right)
\]
which is properly equivalent to it and different from it, with the single exception that we set aside, $c=b=\pm1$, or $D=-1$. Of these two forms it is enough to retain the one whose leading coefficient is less than the other's (in this case they cannot be equal in magnitude but different in sign). Thus all the forms $(2B,B,C)$ too can be reduced to half their number, always discarding one of each pair; and in those remaining we have $B<\frac{D}{B}$, or $B<\sqrt{\pm D}$. In this way only half of all the forms of the preceding article remain. We will denote their collection by $W$, and need only show how many distinct classes arise from these forms. Moreover, when $D$ is negative, there are clearly as many positive as negative forms in $W$.

I. When $D$ is negative, the individual forms in $W$ belong to distinct classes. For all the forms $(A,0,C)$ are reduced; likewise all the forms $(2B,B,C)$ are reduced except those in which $C<2B$. In such a form $2C<2B+C$, so (since $B<\frac{D}{B}$, \textit{that is,}\ $B<2C-B$, and therefore $2B<2C$, or $B<C$) we have $2C-2B<C$ and $C-B<\frac12 C$, and hence $(C,C-B,C)$, which is clearly equivalent to it, is a reduced form. This gives as many reduced forms as there are forms in $W$, and since it is easy to see that neither identical nor opposite forms can occur among them (with the single exception $C-B=0$, in which $B=C=\pm1$, and therefore $D=-1$, which we have already set aside), they all belong to distinct classes. We conclude that the number of all properly primitive ambiguous classes of determinant $D$ equals the number of forms in $W$, or half the number of forms in the preceding article. In the exceptional case $D=-1$ the same result holds by compensation: there are two classes, one containing the forms $(1,0,1)$, $(2,1,1)$, and the other $(-1,0,-1)$, $(-2,-1,-1)$. In general, then, for a negative determinant the number of all properly primitive ambiguous classes equals the number of all
\SourceLeaf{293}
assignable characters of primitive forms of this determinant; but the number of positive properly primitive ambiguous classes is half as great.

II. When $D$ is a positive square $=hh$, it is not difficult to prove that the individual forms in $W$ belong to distinct classes. But in this case we can reach the solution still more briefly as follows. By Article 210 every properly primitive ambiguous class of determinant $hh$, and no other class, contains one reduced form $(a,h,0)$, in which $a$ is a value of the expression $\sqrt{1}\ (\mathrm{mod.}\ 2h)$ lying between $0$ and $2h-1$ inclusive. Thus there are as many properly primitive ambiguous classes of determinant $hh$ as that expression has values. From Article 105 it follows without difficulty that the number of these values is $2^n$ or $2^{n+1}$ or $2^{n+2}$, according as $h$ is odd, twice an odd number, or divisible by four; that is, according as $D\equiv1$ or $\equiv4$ or $\equiv0\ (\mathrm{mod.}\ 8)$, where $n$ denotes the number of distinct odd prime divisors of $h$, or of $D$. Thus the number of properly primitive ambiguous classes is always half the total number of forms found in the preceding article, or equal to the number of forms in $W$, or of all possible characters.

III. When $D$ is a positive nonsquare, derive from each form $(A,B,C)$ in $W$ another form $(A,B^{\prime},C^{\prime})$ by taking $B^{\prime}\equiv B\ (\mathrm{mod.}\ A)$ between the bounds $\sqrt{D}$ and $\sqrt{D}\mp A$ (using the upper or lower sign according as $A$. is positive or negative), and $C^{\prime}=\frac{B^{\prime}B^{\prime}-D}{A}$; denote their collection by $W^{\prime}$. Clearly these forms are properly primitive ambiguous forms of determinant $D$, all distinct; moreover, they are all reduced. For when $A<\sqrt{D}$, $B^{\prime}$ is clearly $<\sqrt{D}$ and positive; also $B^{\prime}>\sqrt{D}\mp A$, so $A>\sqrt{D}-B^{\prime}$, and therefore $A$, taken positively, certainly lies between $\sqrt{D}+B^{\prime}$ and $\sqrt{D}-B^{\prime}$. But when $A>\sqrt{D}$, we cannot have $B=0$ (since we discarded those forms), and must have $B=\frac12 A$. Thus $B^{\prime}$ equals $\frac12 A$ in magnitude and has a positive sign (for since $A<2\sqrt{D}$, $\pm\frac12 A$ lies between the bounds assigned to $B^{\prime}$ and is congruent to $B$ modulo $A$, so $B^{\prime}=\pm\frac12 A$). Hence $B^{\prime}<\sqrt{D}$, which gives $2B^{\prime}<\sqrt{D}+B^{\prime}$, or $A<\sqrt{D}+B^{\prime}$; therefore $\pm A$ must lie between the bounds $\sqrt{D}+B^{\prime}$ and $\sqrt{D}-B^{\prime}$. Finally, $W^{\prime}$ contains all reduced properly primitive ambiguous forms of determinant $D$. For if $(a,b,c)$ is such a form, either $b\equiv0$ or $b\equiv\frac12 a\ (\mathrm{mod.}\ a)$. In the former case we clearly cannot have $b<a$, and therefore not $a>\sqrt{D}$, so the form $\left(a,0,-\frac{D}{a}\right)$ certainly belongs
\SourceLeaf{294}
to $W$, and the corresponding $(a,b,c)$ to $W^{\prime}$; in the latter we certainly have $a<2\sqrt{D}$, so $\left(a,\allowbreak \frac12 a,\allowbreak \frac14 a-\frac{D}{a}\right)$ belongs to $W$, and the corresponding $(a,b,c)$ to $W^{\prime}$. Thus the number of forms in $W$ equals the number of all reduced properly primitive ambiguous forms of determinant $D$. But since each ambiguous class contains \textit{two} reduced ambiguous forms (Articles 187, 194), the number of all properly primitive ambiguous classes of determinant $D$ is half the number of forms in $W$, or half the number of all assignable characters.

\Needspace{8\baselineskip}
\Article{259}
The number of improperly primitive ambiguous classes of a given determinant $D$ always equals the number of properly primitive ambiguous classes of the same determinant. Let $K$ be the principal class, and $K^{\prime}$, $K^{\prime\prime}$ etc. the remaining properly primitive ambiguous classes of this determinant; let $L$ be any improperly primitive ambiguous class of the same determinant, \textit{for example,}\ the one containing the form $(2,1,\frac12-\frac12 D)$. Composing the class $L$ with $K$ gives the class $L$ itself. Suppose composing the class $L$ with $K^{\prime}$, $K^{\prime\prime}$ etc. gives the classes $L^{\prime}$, $L^{\prime\prime}$ etc. respectively. Clearly all belong to the same determinant $D$ and are improperly primitive and ambiguous. The theorem will therefore be proved once we have shown that all the classes $L$, $L^{\prime}$, $L^{\prime\prime}$ etc. are distinct and that there are no other improperly primitive ambiguous classes of determinant $D$. For this we distinguish the following cases.

I. When the number of improperly primitive classes equals the number of properly primitive classes, each of the former arises by composing the class $L$ with a definite properly primitive class, so all $L$, $L^{\prime}$, $L^{\prime\prime}$ etc. must be distinct. If $\mathfrak{L}$ denotes any improperly primitive ambiguous class of determinant $D$, there is a properly primitive class $\mathfrak{K}$ such that $\mathfrak{K}+L=\mathfrak{L}$. If the class $\mathfrak{K}$ has opposite class $\mathfrak{K}^{\prime}$, we also have (since the classes $L$, $\mathfrak{L}$ are their own opposites) $\mathfrak{K}^{\prime}+L=\mathfrak{L}$. Thus $\mathfrak{K}$ must be identical to $\mathfrak{K}^{\prime}$ and therefore ambiguous; so $\mathfrak{K}$ occurs among the classes $K$, $K^{\prime}$, $K^{\prime\prime}$ etc., and $\mathfrak{L}$ among $L$, $L^{\prime}$, $L^{\prime\prime}$ etc.

II. When the number of improperly primitive classes is one third the number of properly primitive classes, let $H$ be the class containing the form $\left(4,\allowbreak 1,\allowbreak \frac{1-D}{4}\right)$, and $H^{\prime}$ the one containing $\left(4,\allowbreak 3,\allowbreak \frac{9-D}{4}\right)$. Then $H$, $H^{\prime}$ are properly primitive and distinct both
\SourceLeaf{295}
from one another and from the principal class $K$, and $H+H^{\prime}=K$; $2H=H^{\prime}$, $2H^{\prime}=H$. If $\mathfrak{L}$ is any improperly primitive class of determinant $D$ arising by composing the class $L$ with the properly primitive class $\mathfrak{K}$, we also have $\mathfrak{L}=L+\mathfrak{K}+H$ and $\mathfrak{L}=L+\mathfrak{K}+H^{\prime}$. Besides the three (properly primitive and distinct) classes $\mathfrak{K}$, $\mathfrak{K}+H$, $\mathfrak{K}+H^{\prime}$, no others composed with $L$ produce $\mathfrak{L}$. Thus, if $\mathfrak{L}$ is ambiguous and $\mathfrak{K}^{\prime}$ opposite to $\mathfrak{K}$, we also have $L+\mathfrak{K}^{\prime}=\mathfrak{L}$, so $\mathfrak{K}^{\prime}$ must be identical to one of those three classes. If $\mathfrak{K}^{\prime}=\mathfrak{K}$, $\mathfrak{K}$ is ambiguous; if $\mathfrak{K}^{\prime}=\mathfrak{K}+H$, we have $K=\mathfrak{K}+\mathfrak{K}^{\prime}=2\mathfrak{K}+H=2(\mathfrak{K}+H^{\prime})$, so $\mathfrak{K}+H^{\prime}$ is ambiguous; likewise if $\mathfrak{K}^{\prime}=\mathfrak{K}+H^{\prime}$, $\mathfrak{K}+H$ is ambiguous. We conclude that $\mathfrak{L}$ must occur among the classes $L$, $L^{\prime}$, $L^{\prime\prime}$ etc. But it is easy to see that among the three classes $\mathfrak{K}$, $\mathfrak{K}+H$, $\mathfrak{K}+H^{\prime}$ more than one cannot be ambiguous. For if both $\mathfrak{K}$ and $\mathfrak{K}+H$ were ambiguous, or identical to their respective opposites $\mathfrak{K}^{\prime}$, $\mathfrak{K}^{\prime}+H^{\prime}$, we would have $\mathfrak{K}+H=\mathfrak{K}+H^{\prime}$. The same conclusion follows from assuming $\mathfrak{K}$ and $\mathfrak{K}+H^{\prime}$ ambiguous; finally, if $\mathfrak{K}+H$, $\mathfrak{K}+H^{\prime}$ were ambiguous, or identical to their opposites $\mathfrak{K}^{\prime}+H^{\prime}$, $\mathfrak{K}^{\prime}+H$, we would have $\mathfrak{K}+H+\mathfrak{K}^{\prime}+H=\mathfrak{K}^{\prime}+H^{\prime}+\mathfrak{K}+H^{\prime}$, giving $2H=2H^{\prime}$, or $H^{\prime}=H$. Thus there is only one properly primitive ambiguous class whose composition with $L$ produces $\mathfrak{L}$, so all $L$, $L^{\prime}$, $L^{\prime\prime}$ etc. are distinct.

The number of ambiguous classes in a \textit{derived} order clearly equals the number of ambiguous classes in the primitive order from which it is derived, and so can always be determined from what precedes.

\Needspace{8\baselineskip}
\Article{260}
\textsc{Problem.} \textit{A properly primitive class $K$ of determinant $D$ arises by doubling a properly primitive class $k$ of the same determinant. Find a\,l\,l such classes whose doubling gives the class $K$.}

\textit{Solution.} Let $H$ be the principal class of determinant $D$, and $H^{\prime}$, $H^{\prime\prime}$, $H^{\prime\prime\prime}$ etc. the remaining properly primitive ambiguous classes of the same determinant; denote the classes obtained by composing these with $k$, namely $k+H^{\prime}$, $k+H^{\prime\prime}$, $k+H^{\prime\prime\prime}$, by $k^{\prime}$, $k^{\prime\prime}$, $k^{\prime\prime\prime}$ etc. Then all the classes $k$, $k^{\prime}$, $k^{\prime\prime}$ etc. are properly primitive, of determinant $D$, and distinct; it is just as easy to see that doubling each gives the class $K$. If $\mathfrak{K}$ denotes any properly primitive class of determinant $D$ whose doubling produces the class $K$, it must occur among the classes $k$, $k^{\prime}$, $k^{\prime\prime}$ etc. For set $\mathfrak{K}=k+\mathfrak{H}$, where $\mathfrak{H}$ is a properly primitive class of determinant $D$ (Article 249). and then
\SourceLeaf{296}
$2k+2\mathfrak{H}=2\mathfrak{K}=K=2k$, from which we easily conclude that $2\mathfrak{H}$ coincides with the principal class, $\mathfrak{H}$ is ambiguous, that is, occurs among $H$, $H^{\prime}$, $H^{\prime\prime}$ etc., and $\mathfrak{K}$ among $k$, $k^{\prime}$, $k^{\prime\prime}$ etc. These classes therefore give the complete solution to the problem.

Moreover, when $D$ is negative, clearly half of the classes $k$, $k^{\prime}$, $k^{\prime\prime}$ etc. are positive and half negative.

Thus every properly primitive class of determinant $D$ that can arise by doubling any such class arises by doubling exactly as many such classes as there are properly primitive ambiguous classes of determinant $D$. Consequently, if the number of all properly primitive classes of determinant $D$ is $r$, and the number of all properly primitive ambiguous classes of this determinant is $n$, the number of all properly primitive classes of the same determinant obtainable by doubling such a class is $\frac{r}{n}$. The same formula results if, for a negative determinant, the symbols $r$, $n$ denote the numbers of \textit{positive} classes: the former \textit{all} properly primitive classes, the latter only the ambiguous ones. Thus, \textit{for example,}\ for $D=-161$ the number of all positive properly primitive classes is $16$, and the number of ambiguous classes $4$, so the number of all classes obtainable by doubling some class must be $4$. And indeed all classes in the principal genus are found to have this property: the principal class $(1,0,161)$ arises by doubling the four ambiguous classes; $(2,1,81)$ by doubling the classes $(9,1,18)$, $(9,-1,18)$, $(11,2,15)$, $(11,-2,15)$; $(9,1,18)$ by doubling the classes $(3,1,54)$, $(6,1,27)$, $(5,-2,33)$, $(10,3,17)$; finally $(9,-1,18)$ by doubling the classes $(3,-1,54)$, $(6,-1,27)$, $(5,2,33)$, $(10,-3,17)$.

\clearpage
%% ---- begin sections/fifth_section_261_263.tex (inlined; the line after its last line continues the line that input it)
\Needspace{11\baselineskip}
\begin{center}
\textit{At least half of all assignable characters for a given determinant cannot correspond to properly primitive genera (positive for a negative determinant).}
\end{center}

\Needspace{8\baselineskip}
\Article{261}
\textsc{Theorem.} \textit{For a positive nonsquare determinant, at least half of all assignable characters cannot correspond to any properly primitive genera; for a negative determinant, to any positive properly primitive genera.}

\textit{Proof.} Let $m$ be the number of all properly primitive (positive) genera of determinant $D$, and $k$ the number of classes in each genus, so that $km$ is the number of all properly primitive (positive) classes; let $n$ be the number of all distinct assignable characters for this determinant. Then
\SourceLeaf{297}
by Article 258 the number of all properly primitive (positive) ambiguous classes is $\frac12 n$. Hence by the preceding article the number of all properly primitive classes obtainable by doubling such a class is $\frac{2km}{n}$. But by Article 247 all these classes belong to the principal genus, which contains $k$ classes. Thus, if all classes of the principal genus can be obtained by doubling some class (as will be proved below to hold in every case), we have $\frac{2km}{n}=k$, or $m=\frac12 n$; but certainly we cannot have $\frac{2km}{n}>k$, and therefore not $m>\frac12 n$. Since, then, the number of all properly primitive (positive) genera is certainly no greater than half the number of all assignable characters, at least half of these characters cannot correspond to such genera. \textit{This proves the theorem.} --- It must be kept in mind, however, that this does not yet show that half of all assignable characters actually correspond to properly primitive (positive) genera. The truth of this very important proposition can only be brought out below from the deepest mysteries of numbers.

Since for a negative determinant there are always as many negative as positive genera, clearly no more than half of all assignable characters can belong to negative properly primitive genera. We will discuss this below, as well as improperly primitive genera. Finally, the theorem does not extend to positive square determinants: in this case it is easy to see that genera actually correspond to every assignable character.

\Needspace{11\baselineskip}
\begin{center}
\textit{A second proof of the fundamental theorem and the other theorems concerning the residues $-1$, $+2$, $-2$.}
\end{center}

\Needspace{8\baselineskip}
\Article{262}
Thus, when only two distinct characters can be assigned for a given nonsquare determinant $D$, only one corresponds to a properly primitive (positive) genus (which can only be the principal genus); the other belongs to no properly primitive (positive) form of that determinant. This happens for the determinants $-1$, $2$, $-2$, $-4$. prime numbers of the form $4n+1$ taken positively and those of the form $4n+3$ taken negatively; finally, for all odd powers of primes of the form $4n+1$ taken positively, and for powers of primes of the form $4n+3$ taken positively or negatively according as their exponents are even or odd. From this principle we can draw a new method of proving not only the fundamental theorem but also the other theorems of the preceding section concerning the residues $-1$, $+2$, $-2$. It is entirely different from the methods used in the
\SourceLeaf{298}
preceding section and seems no less elegant. We will pass over the determinant $-4$ and those that are powers of primes, since they teach us nothing new.

Thus for the determinant $-1$ there is no positive form with character $3,4$; for the determinant $+2$ there is no form at all with character $3\ \mathit{and}\ 5,8$; for the determinant $-2$ no positive form has character $5\ \mathit{and}\ 7,8$; for the determinant $+p$, if $p$ is a prime of the form $4n+1$, or for the determinant $-p$, if $p$ is a prime of the form $4n+3$, no properly primitive form (positive in the latter case) has character $Np$. We therefore prove the theorems of the preceding section as follows.

I. $-1$ is a nonresidue of every (positive) number of the form $4n+3$. For if $-1$ were a residue of such a number $A$, setting $-1=BB-AC$ would give $(A,B,C)$ as a positive form of determinant $-1$ with character $3,4$.

II. $-1$ is a residue of every prime $p$ of the form $4n+1$. For the character of the form $(-1,0,p)$, like that of every properly primitive form of determinant $p$. is $Rp$, and therefore $-1Rp$.

III. Both $+2$ and $-2$ are residues of every prime $p$ of the form $8n+1$. For either the forms $\left(8,\allowbreak 1,\allowbreak \frac{1-p}{8}\right)$, $\left(-8,\allowbreak 1,\allowbreak \frac{p-1}{8}\right)$ or the forms $\left(8,\allowbreak 3,\allowbreak \frac{9-p}{8}\right)$, $\left(-8,\allowbreak 3,\allowbreak \frac{p-9}{8}\right)$ are properly primitive (according as $n$ is odd or even), so their character is $Rp$. Thus $+8Rp$ and $-8Rp$, which also gives $2Rp$, $-2Rp$.

IV. $+2$ is a nonresidue of every number of the form $8n+3$ or $8n+5$. For if it were a residue of such a number $A$, there would be a form $(A,B,C)$ of determinant $+2$ with character $3\ \mathit{and}\ 5,8$.

V. Likewise $-2$ is a nonresidue of every number of the form $8n+5$ or $8n+7$; otherwise there would be a form $(A,B,C)$ of determinant $-2$ with character $5\ \mathit{and}\ 7,8$.

VI. $-2$ is a residue of every prime $p$ of the form $8n+3$. This proposition can be proved in two ways. \textit{First}, since by IV we have $+2Np$, and by I $-1Np$, we must have $-2Rp$. The \textit{second} proof comes from considering the determinant $+2p$, for which four characters can be assigned, namely $Rp$, $1\ \mathit{and}\ 3,8$; $Rp$, $5\ \mathit{and}\ 7,8$; $Np$, $1\ \mathit{and}\ 3,8$; $Np$, $5\ \mathit{and}\ 7,8$. Thus at least two cannot correspond to any genera. Now the form
\SourceLeaf{299}
$(1,0,-2p)$ has the first character, and the form $(-1,0,2p)$ the fourth, so the second and third must be rejected. Since the character of the form $(p,0,-2)$ relative to the number $8$ is $1\ \mathit{and}\ 3,8$, its character relative to $p$ can only be $Rp$, giving $-2Rp$.

VII. $+2$ is a residue of every prime $p$ of the form $8n+7$, which can be proved in two ways. \textit{First}, since I and V give $-1Np$, $-2Np$, we have $+2Rp$. \textit{Second}, since either $\left(8,\allowbreak 1,\allowbreak \frac{1+p}{8}\right)$ or $\left(8,\allowbreak 3,\allowbreak \frac{9+p}{8}\right)$ is a properly primitive form of determinant $-p$ (according as $n$ is even or odd), its character is $Rp$, and therefore $8Rp$ and $2Rp$.

VIII. Every prime $p$ of the form $4n+1$ is a nonresidue of every odd number $q$ that is a nonresidue of $p$. For if $p$ were a residue of $q$, clearly there would be a properly primitive form of determinant $p$ with character $Np$.

IX. Likewise, if any odd number $q$ is a nonresidue of a prime $p$ of the form $4n+3$, $-p$ is a nonresidue of $q$; otherwise there would be a positive properly primitive form of determinant $-p$ with character $Np$.

X. Every prime $p$ of the form $4n+1$ is a residue of every other prime $q$ that is a residue of $p$. If $q$ too is of the form $4n+1$, this follows at once from VIII; but if $q$ is of the form $4n+3$, $-q$ too is a residue of $p$ (by II), and therefore $pRq$ (by IX).

XI. If any prime $q$ is a residue of another prime $p$ of the form $4n+3$, $-p$ is a residue of $q$. For if $q$ is of the form $4n+1$; VIII gives $pRq$, and therefore (by II) $-pRq$. But the case where $q$ too is of the form $4n+3$ escapes this method, though it is easily settled by considering the determinant $+pq$. Of the four assignable characters for this determinant, $Rp$. $Rq$; $Rp$, $Nq$; $Np$, $Rq$; $Np$, $Nq$, two cannot correspond to any genera. Since the forms $(1,0,-pq)$, $(-1,0,pq)$ have respectively the first and fourth characters, the second and third cannot belong to any properly primitive form of determinant $pq$. Thus, since by hypothesis the character of the form $(q,0,-p)$ relative to the number $p$ is $Rp$, its character relative to $q$ must be $Rq$, and therefore $-pRq$. \textit{This proves the theorem.}

If in propositions VIII and IX $q$ is taken to denote a prime, those propositions together with X and XI give the fundamental theorem of the preceding section.
\Needspace{11\baselineskip}
\SourceLeaf{300}
\begin{center}
\textit{A closer determination of the half of the characters to which no genera can correspond.}
\end{center}

\Needspace{8\baselineskip}
\Article{263}
Having established the fundamental theorem by a new proof, we will show how to distinguish, for any given nonsquare determinant, the half of the characters that cannot correspond to any properly primitive (positive) forms. We can do this more briefly since its basis is already contained in the investigation of Articles 147--150. Let $ee$ be the greatest square dividing the proposed determinant $D$, and $D=D^{\prime}ee$, so that $D^{\prime}$ contains no square factor. Further, let $a$, $b$, $c$ etc. be all the odd prime divisors of $D^{\prime}$, so that $D^{\prime}$, apart from its sign, is either their product or twice that product. Let $\Omega$ denote the collection of individual characters $Na$, $Nb$, $Nc$ etc. alone when $D^{\prime}\equiv1\ (\mathrm{mod.}\ 4)$; with the character $3,4$ adjoined when $D^{\prime}\equiv3$ and $e$ is odd or twice an odd number; with $3,8$ and $7,8$ adjoined when $D^{\prime}\equiv3$ and $e$ is divisible by four; with either the character $3\ \mathit{and}\ 5,8$ or the two $3,8$ and $5,8$ adjoined when $D^{\prime}\equiv2\ (\mathrm{mod.}\ 8)$, according as $e$ is odd or even; finally, with either the character $5\ \mathit{and}\ 7,8$ or the two $5,8$ and $7,8$ adjoined when $D^{\prime}\equiv6\ (\mathrm{mod.}\ 8)$, according as $e$ is odd or even. Then no complete character containing an odd number of the individual characters in $\Omega$ can correspond to properly primitive (positive) genera of determinant $D$. In all cases, individual characters expressing a relation to prime divisors of $D$ that do not divide $D^{\prime}$ contribute nothing to the possibility or impossibility of genera. --- From the theory of combinations it is very easy to see that this indeed excludes half of all assignable complete characters.

These rules are proved as follows. From the principles of the preceding section, or the theorems proved again in the preceding article, it follows without difficulty that if $p$ is a prime (odd and positive) not dividing $D$ and having one of the rejected characters, $D^{\prime}$ contains an odd number of factors that are nonresidues of $p$, so $D^{\prime}$, and therefore also $D$, is a nonresidue of $p$. It is also easy to see that a product of any number of odd numbers relatively prime to $D$, none of which has any rejected character, cannot have such a character either. Conversely, any positive odd number relatively prime to $D$ that has one of the \SourceLeaf{301}rejected characters must therefore contain a prime factor with the same property, so $D$ is a nonresidue of that number. Thus, if there were a properly primitive (positive) form of determinant $D$ corresponding to a rejected character, $D$ would be a nonresidue of every positive odd number relatively prime to it represented by such a form, which clearly cannot be reconciled with the theorem of Article 154.

For examples, compare the classifications in Articles 231, 232; anyone can increase their number at will.

\clearpage
%% ---- begin sections/fifth_section_264_265.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{264}
In this way, then, for any given nonsquare determinant all assignable characters are divided equally into two types $P$, $Q$, so that no character in $Q$ can correspond to a properly primitive (positive) form, while for the remaining characters $P$, as far as we currently know, nothing prevents them from belonging to such forms. For these two types, note in particular the following proposition, which follows easily from their criterion: composing a character in $P$ with a character in $Q$ (by the rule of Article 246, just as if this too corresponded to a genus) gives a character in $Q$; but composing two characters in $P$. or two in $Q$ gives a character in $P$. With this theorem, half of all assignable characters can also be excluded for negative and improperly primitive genera, as follows.

I. For a negative determinant $D$, the negative genera are completely opposite to the positive ones in this respect: no character in $P$ belongs to a negative properly primitive genus, but all these genera have characters in $Q$. For when $D^{\prime}\equiv1\ (\mathrm{mod.}\ 4)$, $-D^{\prime}$ is a positive number of the form $4n+3$, so among $a$, $b$, $c$ etc. there are an odd number of numbers of the form $4n+3$, each of which has $-1$ as a nonresidue. Thus in this case the complete character of the form $(-1,0,D)$ contains an odd number of individual characters from $\Omega$, and so belongs to $Q$. When $D^{\prime}\equiv3\ (\mathrm{mod.}\ 4)$, the same reasoning shows that among $a$, $b$, $c$ etc. there are either no numbers of the form $4n+3$, or two, or four, and so on. But since either $3,4$ or $3,8$ or $7,8$ occurs in this case among the individual characters of the form $(-1,0,D)$, its complete character also here\textperiodcentered{}belongs to $Q$. The same conclusion follows just as easily in the remaining cases
\SourceLeaf{302}
so that the negative form $(-1, 0, D)$ always has a character in $Q$. Since this form, composed with any other negative properly primitive form of the same determinant, produces such a positive form, clearly no negative properly primitive form can have a character in $P$.

II. For improperly primitive (positive) genera it is proved in the same way that the situation is either the same as for properly primitive genera or the opposite, according as $D\equiv1$ or $\equiv5\;(\mathrm{mod.}\,8)$. For in the former case we also have $D^{\prime}\equiv1\;(\mathrm{mod.}\,8)$, from which it follows easily that among the numbers $a$, $b$, $c$ etc. there are either no numbers of the forms $8n+3$ and $8n+5$, or two, or four, and so on (for a product of any number of odd numbers, among which the numbers of the forms $8n+3$ and $8n+5$ together occur an odd number of times, is always either $\equiv3$ or $\equiv5\;(\mathrm{mod.}\,8)$, whereas the product of all $a$, $b$, $c$ etc. must equal either $D^{\prime}$ or $-D^{\prime}$). Thus the complete character of the form $(2, 1, \frac{1-D}{2})$ contains either no individual characters from $\Omega$, or two, or four, and so on, and therefore belongs to $P$. Now every improperly primitive (positive) form of determinant $D$ can be viewed as composed from $(2, 1, \frac{1-D}{2})$ and a properly primitive (positive) form of the same determinant, so clearly no improperly primitive (positive) form can have a character in $Q$ in this case. In the other case. $D\equiv5\;(\mathrm{mod.}\,8)$, everything is opposite: $D^{\prime}$, which is also $\equiv5$, certainly contains an odd number of factors of the forms $8n+3$ and $8n+5$. Thus the character of the form $(2, 1, \frac{1-D}{2})$, and therefore also the character of every improperly primitive (positive) form of determinant $D$, belongs to $Q$, so no character in $P$ can correspond to an improperly primitive positive genus.

III. Finally, for a negative determinant the negative improperly primitive genera are again opposite to the positive improperly primitive genera: the former cannot have a character in $P$ or in $Q$, according as $D\equiv1$ or $\equiv5\;(\mathrm{mod.}\,8)$, or according as $-D$ is of the form $8n+7$ or $8n+3$. This follows without difficulty from the fact that composing the form $(-1, 0, D)$, whose character is in $Q$, with negative improperly primitive forms of the same determinant produces positive improperly primitive forms. Thus, when characters $Q$ are excluded from the latter, characters $P$ must be excluded from the former, and conversely.

\Needspace{11\baselineskip}
\SourceLeaf{303}
\begin{center}
\textit{A special method of decomposing primes into two squares.}
\end{center}

\Needspace{8\baselineskip}
\Article{265}
The investigations of Articles 257, 258 into the number of ambiguous classes, on which everything above is built, give many other conclusions well worth attention, which must be omitted to keep this brief. But the following is so elegant that we cannot leave it out. For a positive determinant $p$ that is a prime of the form $4n+1$, we showed that there is only one properly primitive ambiguous class. Thus all properly primitive ambiguous forms of such a determinant are properly equivalent. If, then, $b$ is the positive integer immediately below $\surd p$, and $p-bb
=a^{\prime}$, the forms $(1, b, -a^{\prime})$, $(-1, b, a^{\prime})$ are properly equivalent; since both are clearly reduced, one occurs in the period of the other. Giving the former form index $0$ in its period, the index of the latter must be odd (since the leading coefficients of these two forms have opposite signs); set it $=2m+1$. Further, if the forms with indices $1, 2, 3$ etc. are respectively
\[
(-a^{\prime}, b^{\prime}, a^{\prime\prime}),\quad (a^{\prime\prime}, b^{\prime\prime}, -a^{\prime\prime\prime}),\quad (-a^{\prime\prime\prime}, b^{\prime\prime\prime}, a^{\prime\prime\prime\prime})\text{ etc.}
\]
then clearly the indices $2m$, $2m-1$, $2m-2$, $2m-3$ etc. correspond to the forms
\[
(a^{\prime}, b, -1),\quad (-a^{\prime\prime}, b^{\prime}, a^{\prime}),\quad (a^{\prime\prime\prime}, b^{\prime\prime}, -a^{\prime\prime}),\quad (-a^{\prime\prime\prime\prime}, b^{\prime\prime\prime}, a^{\prime\prime\prime})\text{ etc.}
\]
Thus, if the form of index $m$ is $(A, B, C)$, it is also $(-C, B, -A)$, so $C=-A$ and $p=BB+AA$. Consequently every prime of the form $4n+1$ can be decomposed into two squares (a proposition we derived above, in Article 182, from entirely different principles). Such a decomposition can be found by a very simple and entirely uniform method: develop the period of the reduced form whose determinant is that prime and whose leading coefficient is $1$, up to a form whose outer coefficients are equal in magnitude and opposite in sign. Thus, \textit{for example,}\ for $p=233$ we have $(1, 15, -8)$, $(-8, 9, 19)$, $(19, 10, -7)$, $(-7, 11, 16)$, $(16, 5, -13)$, $(-13, 8, 13)$, and $233=64+169$. Moreover, $A$ must clearly be odd (since $(A, B, -A)$ must be properly primitive), and so $B$ is even. --- Since for a positive determinant $p$ that is a prime of the form $4n+1$ the improperly primitive order too contains only one ambiguous class, clearly if $g$ is the
\SourceLeaf{304}
odd number immediately below $\surd p$, and $p-gg=4h$, the reduced improperly primitive forms $(2, g, -2h)$, $(-2, g, 2h)$ are properly equivalent, and therefore one occurs in the period of the other. Reasoning just as above shows that the period of the form $(2, g, -2h)$ contains a form whose outer coefficients are equal in magnitude and opposite in sign, so this too gives a decomposition of the number $p$ into two squares. The outer coefficients of this form are clearly even, and therefore its middle coefficient odd. Since a prime can be decomposed into two squares in only one way, the form found by this second method is either $(B, \pm A, -B)$ or $(-B, \pm A, B)$. Thus in our example, for $p=233$ we have $(2, 15, -4)$, $(-4, 13, 16)$, $(16, 3, -14)$, $(-14, 11, 8)$, $(8, 13, -8)$, and $233=169+64$ as above.

\clearpage
%% ---- begin sections/fifth_section_266_270.tex (inlined; the line after its last line continues the line that input it)
\Needspace{11\baselineskip}
\begin{center}
\textit{DIGRESSION CONTAINING A TREATMENT OF TERNARY FORMS.}
\end{center}

\Needspace{8\baselineskip}
\Article{266}
So far we have restricted our investigation to functions of the second degree involving \textit{two} indeterminates, and there has been no need to give them a special name. But we can clearly regard this subject as a very special part of the most general investigation \textit{of rational integral algebraic h\,o\,m\,o\,g\,e\,n\,e\,o\,u\,s functions of several indeterminates and various degrees}, and conveniently distinguish these functions by their degree as \textit{forms of the second, third, fourth degree, etc.}, and by the number of indeterminates as \textit{binary, ternary, quaternary forms}, etc. Thus the forms that we have so far called simply forms will be called \textit{binary forms of the second degree}; functions such as
\[
Axx+2Bxy+Cyy+2Dxz+2Eyz+Fzz
\]
where $A$, $B$, $C$, $D$, $E$, $F$ denote given integers) will be called \textit{ternary forms of the second degree}, and so on. This section is primarily devoted to binary forms of the second degree alone; but several truths concerning them, and very beautiful ones, still remain whose true source must be sought in the theory of ternary forms of the second degree. So we insert a short digression on that theory here, in which we will present, from its first elements, what is needed to complete the theory of binary forms. We \SourceLeaf{305}hope that mathematicians will find this more welcome than if we either suppressed those truths or derived them by less natural methods. We must reserve a fuller investigation of this very important subject for another occasion, both because its richness would already take us far beyond the limits of this work, and because we hope that it will be enriched by further substantial advances in the future. Quaternary, quinary, etc.\ forms of the second degree, and all forms of higher degrees, are entirely excluded from our purpose here\HistoricalNote{*)}{For this reason, whenever we speak simply of binary or ternary forms from now on, forms \textit{of the second degree} are always meant.}. Let it be enough to draw mathematicians' attention to this vast field, in which they will find abundant material for exercising their powers and enriching higher arithmetic with outstanding advances.

\Needspace{8\baselineskip}
\Article{267}
It will greatly help clarity to establish a fixed order among the three indeterminates entering a ternary form, just as for binary forms, so that the \textit{first, second} and \textit{third indeterminate} are distinguished from one another. In arranging the individual terms of a form, we will always follow this order: first comes the term involving the square of the first indeterminate, followed in turn by those involving the square of the second, the square of the third, twice the product of the second and third, twice the product of the first and third, and twice the product of the first and second. Finally, the given integers by which these squares and double products are multiplied will be called, in the same order, the \textit{first, second, third, fourth, fifth, sixth coefficient}. Thus
\[
axx+a^{\prime}x^{\prime}x^{\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2bx^{\prime}x^{\prime\prime}+2b^{\prime}xx^{\prime\prime}+2b^{\prime\prime}xx^{\prime}
\]
will be a ternary form in the proper order, whose first indeterminate is $x$, second $x^{\prime}$, third $x^{\prime\prime}$, first coefficient $a$, etc., fourth $b$, etc.\ But it will greatly shorten our notation if we do not always need to denote the indeterminates of a ternary form by special letters. So, when we disregard the indeterminates, we will also denote the same form by
\[
\begin{pmatrix}
a, & a^{\prime}, & a^{\prime\prime} \\
b, & b^{\prime}, & b^{\prime\prime}
\end{pmatrix}
\]
\SourceLeaf{306}

Setting
\[
\begin{array}{lll}
bb-a^{\prime}a^{\prime\prime}=A, & b^{\prime}b^{\prime}-aa^{\prime\prime}=A^{\prime}, & b^{\prime\prime}b^{\prime\prime}-aa^{\prime}=A^{\prime\prime} \\
ab-b^{\prime}b^{\prime\prime}=B, & a^{\prime}b^{\prime}-bb^{\prime\prime}=B^{\prime}, & a^{\prime\prime}b^{\prime\prime}-bb^{\prime}=B^{\prime\prime}
\end{array}
\]
gives another form
\[
\begin{pmatrix}
A, & A^{\prime}, & A^{\prime\prime} \\
B, & B^{\prime}, & B^{\prime\prime}
\end{pmatrix}\ldots F
\]
which we will call the \textit{adjoint of the form}
\[
\begin{pmatrix}
a, & a^{\prime}, & a^{\prime\prime} \\
b, & b^{\prime}, & b^{\prime\prime}
\end{pmatrix}\ldots f
\]
We then find, denoting for brevity the number
\[
abb+a^{\prime}b^{\prime}b^{\prime}+a^{\prime\prime}b^{\prime\prime}b^{\prime\prime}-aa^{\prime}a^{\prime\prime}-2bb^{\prime}b^{\prime\prime}\quad\text{by}\quad D
\]
\[
\begin{array}{lll}
BB-A^{\prime}A^{\prime\prime}=aD, & B^{\prime}B^{\prime}-AA^{\prime\prime}=a^{\prime}D, & B^{\prime\prime}B^{\prime\prime}-AA^{\prime}=a^{\prime\prime}D \\
AB-B^{\prime}B^{\prime\prime}=bD, & A^{\prime}B^{\prime}-BB^{\prime\prime}=b^{\prime}D, & A^{\prime\prime}B^{\prime\prime}-BB^{\prime}=b^{\prime\prime}D
\end{array}
\]
This shows that the adjoint of the form $F$ is the form
\[
\begin{pmatrix}
aD, & a^{\prime}D, & a^{\prime\prime}D \\
bD, & b^{\prime}D, & b^{\prime\prime}D
\end{pmatrix}
\]
The number $D$, on whose nature the properties of the ternary form $f$ chiefly depend, will be called the \textit{determinant} of this form. In this way the determinant of the form $F$ becomes $=DD$, or equal to the square of the determinant of the form $f$, of which it is the adjoint.

Thus, \textit{for example}, the ternary form $\left(\begin{smallmatrix}29,\allowbreak &13,\allowbreak &9\\7,\allowbreak &-1,\allowbreak &14\end{smallmatrix}\right)$ has the adjoint $\left(\begin{smallmatrix}-68,\allowbreak &-260,\allowbreak &-181\\217,\allowbreak &-111,\allowbreak &133\end{smallmatrix}\right)$, and the determinant of each $=1$.

Ternary forms of determinant $0$ will be entirely excluded from the following investigation, since, as will be shown in the theory of ternary forms to be presented more fully on another occasion, they are ternary only \textit{in appearance} and are in fact equivalent to binary forms.

\Needspace{8\baselineskip}
\Article{268}
If a ternary form $f$ of determinant $D$, whose indeterminates are $x$, $x^{\prime}$, $x^{\prime\prime}$ (the first $=x$, etc.), is transformed into a ternary form $g$ of determinant $E$, whose indeterminates are $y$, $y^{\prime}$, $y^{\prime\prime}$, by a substitution of the form
\SourceLeaf{307}
\[
\begin{aligned}
x&=\alpha y+\beta y^{\prime}+\gamma y^{\prime\prime} \\
x^{\prime}&=\alpha^{\prime}y+\beta^{\prime}y^{\prime}+\gamma^{\prime}y^{\prime\prime} \\
x^{\prime\prime}&=\alpha^{\prime\prime}y+\beta^{\prime\prime}y^{\prime}+\gamma^{\prime\prime}y^{\prime\prime}
\end{aligned}
\]
where all nine coefficients $\alpha$, $\beta$, etc.\ are assumed to be integers, then, for brevity, omitting the indeterminates, we will simply say that $f$ passes into $g$ by the substitution
$(S)$
\[
\begin{array}{ccc}
\alpha, & \beta, & \gamma \\
\alpha^{\prime}, & \beta^{\prime}, & \gamma^{\prime} \\
\alpha^{\prime\prime}, & \beta^{\prime\prime}, & \gamma^{\prime\prime}
\end{array}
\]
and that $f$ \textit{contains} $g$, or that $g$ \textit{is contained in $f$}. This assumption immediately gives six equations for the six coefficients in $g$, which we need not write down. An easy calculation then gives the following conclusions:

I. Denoting for brevity the number
\[
\alpha\beta^{\prime}\gamma^{\prime\prime}+\beta\gamma^{\prime}\alpha^{\prime\prime}+\gamma\alpha^{\prime}\beta^{\prime\prime}
-\gamma\beta^{\prime}\alpha^{\prime\prime}-\alpha\gamma^{\prime}\beta^{\prime\prime}-\beta\alpha^{\prime}\gamma^{\prime\prime}\quad\text{by }k
\]
we find, after the necessary reductions, $E=kkD$. Thus $D$ divides $E$, and the quotient is a square. So the number $k$ plays a role in transformations of ternary forms similar to that of the number $\alpha\delta-\beta\gamma$ in Article 157 for transformations of binary forms: it is a square root of the quotient of the determinants. We might therefore conjecture that the difference in the sign of $k$ also establishes here an essential distinction between proper and improper transformations and containments. But on looking more closely, it is clear. $f$ also passes into $g$ by the substitution
\[
\begin{array}{ccc}
-\alpha, & -\beta, & -\gamma \\
-\alpha^{\prime}, & -\beta^{\prime}, & -\gamma^{\prime} \\
-\alpha^{\prime\prime}, & -\beta^{\prime\prime}, & -\gamma^{\prime\prime}
\end{array}
\]
and in the value of $k$, replacing $\alpha$ by $-\alpha$, $\beta$ by $-\beta$, etc.\ gives $-k$. So this substitution would be dissimilar to the substitution $S$, and every ternary form containing another in one way would also contain it in the other. Such a \SourceLeaf{308}distinction, being of no use for ternary forms, will therefore be entirely ruled out here.

II. Denoting by $F$, $G$ the adjoints of $f$, $g$, respectively, the coefficients in $F$ are determined by the coefficients in $f$, and the coefficients in $G$ by the values of the coefficients of the form $g$, known from the equations supplied by the substitution $S$. Expressing the coefficients of the form $f$ by letters and comparing the values of the coefficients of the forms $F$, $G$, we readily confirm that $F$ contains the form $G$ and is transformed into it by the substitution
$(S^{\prime})$
\[
\begin{array}{ccc}
\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime}, & \gamma^{\prime}\alpha^{\prime\prime}-\gamma^{\prime\prime}\alpha^{\prime}, & \alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime} \\
\beta^{\prime\prime}\gamma-\beta\gamma^{\prime\prime}, & \gamma^{\prime\prime}\alpha-\gamma\alpha^{\prime\prime}, & \alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime} \\
\beta\gamma^{\prime}-\beta^{\prime}\gamma, & \gamma\alpha^{\prime}-\gamma^{\prime}\alpha, & \alpha\beta^{\prime}-\alpha^{\prime}\beta
\end{array}
\]
We omit the calculation itself, which presents no difficulties.

III. The form $g$ is, by the substitution $(S^{\prime\prime})$
\[
\begin{array}{ccc}
\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime}, & \beta^{\prime\prime}\gamma-\beta\gamma^{\prime\prime}, & \beta\gamma^{\prime}-\beta^{\prime}\gamma \\
\gamma^{\prime}\alpha^{\prime\prime}-\gamma^{\prime\prime}\alpha^{\prime}, & \gamma^{\prime\prime}\alpha-\gamma\alpha^{\prime\prime}, & \gamma\alpha^{\prime}-\gamma^{\prime}\alpha \\
\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime}, & \alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime}, & \alpha\beta^{\prime}-\alpha^{\prime}\beta
\end{array}
\]
clearly transformed into the same form into which $f$ passes by
\[
\begin{array}{ccc}
k, & 0, & 0 \\
0, & k, & 0 \\
0, & 0, & k
\end{array}
\]
that is, into the form obtained by multiplying each coefficient of the form $f$ by $kk$. We will denote this form by $f^{\prime}$.

IV. In exactly the same way it is proved that the form $G$, by the substitution
$(S^{\prime\prime\prime})$
\[
\begin{array}{ccc}
\alpha, & \alpha^{\prime}, & \alpha^{\prime\prime} \\
\beta, & \beta^{\prime}, & \beta^{\prime\prime} \\
\gamma, & \gamma^{\prime}, & \gamma^{\prime\prime}
\end{array}
\]
\SourceLeaf{309}
passes into the form obtained from $F$ by multiplying each coefficient by $kk$. We will denote this form by $F^{\prime}$.

We will say that the substitution $S^{\prime\prime\prime}$ arises \textit{by transposing} the substitution $S$. Clearly, $S$ then arises in turn by transposing the substitution $S^{\prime\prime\prime}$, and $S^{\prime}$, $S^{\prime\prime}$ each by transposing the other. --- The substitution $S^{\prime}$ can conveniently be called the \textit{adjoint} of the substitution $S$, so the adjoint of the substitution $S^{\prime\prime\prime}$ will be $S^{\prime\prime}$.

\Needspace{8\baselineskip}
\Article{269}
If not only the form $f$ contains $g$, but also the latter contains the former, the forms $f$, $g$ will be called \textit{equivalent}. In this case not only will $D$ divide $E$, but $E$ will also divide $D$, from which we easily conclude that $D=E$ must hold. Conversely, if a form $f$ contains a form $g$ of the same determinant, these two forms will be equivalent. For (using the same notation as in the preceding article and excluding the case where $D=0$) we will have $k=\pm1$, and so the form $f^{\prime}$. into which $g$ passes by the substitution $S^{\prime\prime}$, is identical to $f$, or $f$ is contained in $g$. It is also clear that in this case the forms $F$, $G$, adjoints of $f$, $g$, will be equivalent to each other, and the latter will pass into the former by the substitution $S^{\prime\prime\prime}$. Finally, conversely, if the forms $F$, $G$ are \textit{assumed} equivalent, and the former passes into the latter by the substitution $T$, the forms $f$, $g$ will also be equivalent: $f$ will pass into $g$ by the adjoint of the substitution $T$, and $g$ into $f$ by the transpose of the substitution $T$. For by these two substitutions, respectively, the adjoint of $F$ passes into the adjoint of $G$, and the latter into the former. But these two forms are obtained from $f$, $g$ by multiplying each coefficient by $D$, so we readily conclude that, by the same substitutions, $f$ passes into $g$. and $g$ into $f$, respectively.

\Needspace{8\baselineskip}
\Article{270}
If a ternary form $f$ contains a ternary form $f^{\prime}$, and the latter a form $f^{\prime\prime}$: then $f$ will also contain $f^{\prime\prime}$. For it is very easy to see that if the following transformations hold:
\[
\begin{array}{c|c}
f\text{ into }f^{\prime}\text{ by substitution} & f^{\prime}\text{ into }f^{\prime\prime}\text{ by substitution} \\[2pt]
\begin{array}{ccc}
\alpha, & \beta, & \gamma \\
\alpha^{\prime}, & \beta^{\prime}, & \gamma^{\prime} \\
\alpha^{\prime\prime}, & \beta^{\prime\prime}, & \gamma^{\prime\prime}
\end{array}
&
\begin{array}{ccc}
\delta, & \varepsilon, & \zeta \\
\delta^{\prime}, & \varepsilon^{\prime}, & \zeta^{\prime} \\
\delta^{\prime\prime}, & \varepsilon^{\prime\prime}, & \zeta^{\prime\prime}
\end{array}
\end{array}
\]
\SourceLeaf{310}
$f$ will be transformed by the substitution
\[
\begin{array}{ccc}
\alpha\delta+\beta\delta^{\prime}+\gamma\delta^{\prime\prime}, & \alpha\varepsilon+\beta\varepsilon^{\prime}+\gamma\varepsilon^{\prime\prime}, & \alpha\zeta+\beta\zeta^{\prime}+\gamma\zeta^{\prime\prime} \\
\alpha^{\prime}\delta+\beta^{\prime}\delta^{\prime}+\gamma^{\prime}\delta^{\prime\prime}, & \alpha^{\prime}\varepsilon+\beta^{\prime}\varepsilon^{\prime}+\gamma^{\prime}\varepsilon^{\prime\prime}, & \alpha^{\prime}\zeta+\beta^{\prime}\zeta^{\prime}+\gamma^{\prime}\zeta^{\prime\prime} \\
\alpha^{\prime\prime}\delta+\beta^{\prime\prime}\delta^{\prime}+\gamma^{\prime\prime}\delta^{\prime\prime}, & \alpha^{\prime\prime}\varepsilon+\beta^{\prime\prime}\varepsilon^{\prime}+\gamma^{\prime\prime}\varepsilon^{\prime\prime}, & \alpha^{\prime\prime}\zeta+\beta^{\prime\prime}\zeta^{\prime}+\gamma^{\prime\prime}\zeta^{\prime\prime}
\end{array}
\]

Thus, in the case where $f$ is equivalent to $f^{\prime}$, and $f^{\prime}$ to $f^{\prime\prime}$, the form $f$ will also be equivalent to the form $f^{\prime\prime}$. --- It is also immediately clear how these theorems are to be applied to more forms.

\clearpage
%% ---- begin sections/fifth_section_271.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{271}
It is now clear that all ternary forms, just like binary forms, can be divided into \textit{classes}, assigning equivalent forms to the same class and inequivalent forms to different classes. Forms with different determinants will therefore certainly belong to different classes, so there will be infinitely many classes of ternary forms. Ternary forms with the same determinant, however, make up sometimes fewer and sometimes more classes. But the outstanding property of these forms is that \textit{all forms with the same given determinant always make up a f\,i\,n\,i\,t\,e number of classes.} Before developing this very important theorem more fully, we must describe the following essential distinction among ternary forms.

Some ternary forms are such that both positive and negative numbers can be represented by them without distinction, \textit{for example} the form $xx+yy-zz$. They will therefore be called \textit{indefinite forms}. By others, on the contrary, negative numbers cannot be represented, but only positive ones (apart from zero, obtained by setting each indeterminate $=0$), as with $xx+yy+zz$, so they will be called \textit{positive forms}. Finally, by others positive numbers cannot be represented, as with $-xx-yy-zz$, so they will be called \textit{negative forms}. Positive and negative forms will be given the common name \textit{definite forms}. Here are general criteria by which these properties of forms can be distinguished.

Multiplying the ternary form
\[
f=axx+a^{\prime}x^{\prime}x^{\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2bx^{\prime}x^{\prime\prime}+2b^{\prime}xx^{\prime\prime}+2b^{\prime\prime}xx^{\prime}
\]
\SourceLeaf{311}
of determinant $D$ by $a$, and denoting the coefficients of the adjoint of $f$, as in Article 267, by $A$, $A^{\prime}$, $A^{\prime\prime}$, $B$, $B^{\prime}$, $B^{\prime\prime}$, gives
\[
(ax+b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime})^2-A^{\prime\prime}x^{\prime}x^{\prime}+2Bx^{\prime}x^{\prime\prime}-A^{\prime}x^{\prime\prime}x^{\prime\prime}=g
\]
Multiplying again by $A^{\prime}$ gives
\[
A^{\prime}(ax+b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime})^2-(A^{\prime}x^{\prime\prime}-Bx^{\prime})^2+aDx^{\prime}x^{\prime}=h
\]
From this we immediately conclude that if both $A^{\prime}$ and $aD$ are negative numbers, all values of $h$ are negative. Clearly, then, the form $f$ can represent only numbers whose sign is opposite to that of $aA^{\prime}$, \textit{that is}, the same as that of $a$, or opposite to that of $D$. In this case, therefore, $f$ will be a definite form, positive or negative according as $a$ is positive or negative, or according as $D$ is negative or positive.

If, however, either both $aD$, $A^{\prime}$ are positive, or one is positive and the other negative (neither $=0$), it is easy to see that $h$ can take both positive and negative values by a suitable choice of the quantities $x$, $x^{\prime}$, $x^{\prime\prime}$. In this case, then, $f$ can take values with both the same sign as $aA^{\prime}$ and the opposite sign, and so it will be an indefinite form.

In the case where $A^{\prime}=0$, but not $a=0$, we have
\[
g=(ax+b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime})^2-x^{\prime}(A^{\prime\prime}x^{\prime}-2Bx^{\prime\prime})
\]
Giving $x^{\prime}$ an arbitrary value (but not $=0$), and taking $x^{\prime\prime}$ so that $\frac{A^{\prime\prime}x^{\prime}}{2B}-x^{\prime\prime}$ has the same sign as $Bx^{\prime}$ (which is easily seen to be possible, since $B$ cannot be $=0$, as this would give $BB-A^{\prime}A^{\prime\prime}=aD=0$, and therefore also $D=0$, a case we exclude), makes $x^{\prime}(A^{\prime\prime}x^{\prime}-2Bx^{\prime\prime})$ a positive quantity. It is then easy to see that $x$ can be chosen so that $g$ takes a negative value. Clearly these values can also be chosen so that, if desired, they are all integers. Finally, it is clear that whatever values are assigned to $x^{\prime}$, $x^{\prime\prime}$, $x$ can be taken so large that $g$ becomes positive. We conclude that in this case the form $f$ is indefinite.
\SourceLeaf{312}
Finally, if \(a=0\), we will have
\[
f=a^{\prime}x^{\prime}x^{\prime}+2bx^{\prime}x^{\prime\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2x(b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime})
\]
Taking \(x^{\prime}\), \(x^{\prime\prime}\) arbitrarily, but so that \(b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime}\) is not \(=0\) (which is clearly possible unless both \(b^{\prime}\) and \(b^{\prime\prime}\) are \(=0\); but then we would have \(D=0\)), we readily see that \(x\) can be chosen so that \(f\) takes both positive and negative values. So in this case too \(f\) will be an indefinite form.

Just as here we have used the numbers \(aD\), \(A^{\prime}\) to judge the nature of the form \(f\), we can also use \(aD\) and \(A^{\prime\prime}\): \(f\) is a definite form if both \(aD\) and \(A^{\prime\prime}\) are negative, and indefinite in every other case. In exactly the same way, considering the numbers \(a^{\prime}D\) and \(A\), or \(a^{\prime}D\) and \(A^{\prime\prime}\), or \(a^{\prime\prime}D\) and \(A\), or finally \(a^{\prime\prime}D\) and \(A^{\prime}\), can serve the same purpose.

From all this it follows that in a definite form the six numbers \(A\), \(A^{\prime}\), \(A^{\prime\prime}\), \(aD\), \(a^{\prime}D\), \(a^{\prime\prime}D\) are negative. In a positive form, \(a\), \(a^{\prime}\), \(a^{\prime\prime}\) will be positive and \(D\) negative; in a negative form, \(a\), \(a^{\prime}\), \(a^{\prime\prime}\) will be negative and \(D\) positive. Thus all ternary forms with a given positive determinant fall into negative and indefinite forms, and all those with a negative determinant into positive and indefinite forms. Finally, there are no positive forms with a positive determinant, or negative forms with a negative determinant. --- From the same considerations it is easy to see that the adjoint of a definite form is always definite, and indeed \emph{negative}, while the adjoint of an indefinite form is indefinite.

Since all numbers representable by a given ternary form can clearly also be represented by every form equivalent to it, the ternary forms contained in the same class will either all be indefinite, all positive, or all negative. We may therefore extend these names of forms to entire classes as well.

\clearpage
%% ---- begin sections/fifth_section_272.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{272}
We will treat the theorem proposed in the preceding article, that all ternary forms of a given determinant fall into a \emph{finite} number of classes, by a method similar to the one we used for binary forms. We will first show how any ternary form can be reduced to a simpler form, and then that for any given determinant there are only finitely many simplest forms (reached by such reductions). Suppose \SourceLeaf{313}in general that a ternary form \(f=\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)\) of determinant \(D\) (different from zero) passes, by the substitution \((S)\)
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
into an equivalent form \(g=\left(\begin{smallmatrix}m,&m^{\prime},&m^{\prime\prime}\\n,&n^{\prime},&n^{\prime\prime}\end{smallmatrix}\right)\). Our task will be to determine \(\alpha\), \(\beta\), \(\gamma\), etc.\ so that the form \(g\) becomes simpler than \(f\). Let the adjoints of \(f\), \(g\) be, respectively, \(\left(\begin{smallmatrix}A,&A^{\prime},&A^{\prime\prime}\\B,&B^{\prime},&B^{\prime\prime}\end{smallmatrix}\right)\), \(\left(\begin{smallmatrix}M,&M^{\prime},&M^{\prime\prime}\\N,&N^{\prime},&N^{\prime\prime}\end{smallmatrix}\right)\). denoted by \(F\), \(G\). Then by Article 269, \(F\) will pass into \(G\) by the adjoint of the substitution \(S\), and \(G\) into \(F\) by the substitution obtained by transposing \(S\). The number
\[
\alpha\beta^{\prime}\gamma^{\prime\prime}+\alpha^{\prime}\beta^{\prime\prime}\gamma+\alpha^{\prime\prime}\beta\gamma^{\prime}-\alpha^{\prime\prime}\beta^{\prime}\gamma-\alpha\beta^{\prime\prime}\gamma^{\prime}-\alpha^{\prime}\beta\gamma^{\prime\prime}
\]
which must be either \(=+1\) or \(=-1\), will be denoted by \(k\). With this understood, we observe:

I. If we set \(\gamma=0\), \(\gamma^{\prime}=0\), \(\alpha^{\prime\prime}=0\), \(\beta^{\prime\prime}=0\), \(\gamma^{\prime\prime}=1\), we will have
\[
\begin{aligned}
m&=a\alpha\alpha+2b^{\prime\prime}\alpha\alpha^{\prime}+a^{\prime}\alpha^{\prime}\alpha^{\prime},\\
m^{\prime}&=a\beta\beta+2b^{\prime\prime}\beta\beta^{\prime}+a^{\prime}\beta^{\prime}\beta^{\prime},\\
m^{\prime\prime}&=a^{\prime\prime}\\
n&=b\beta^{\prime}+b^{\prime}\beta,\\
n^{\prime}&=b\alpha^{\prime}+b^{\prime}\alpha,\\
n^{\prime\prime}&=a\alpha\beta+b^{\prime\prime}(\alpha\beta^{\prime}+\beta\alpha^{\prime})+a^{\prime}\alpha^{\prime}\beta^{\prime}
\end{aligned}
\]
Also, \(\alpha\beta^{\prime}-\beta\alpha^{\prime}\) must be either \(=+1\) or \(=-1\). It is clear from this that the binary form \((a,b^{\prime\prime},a^{\prime})\), whose determinant is \(A^{\prime\prime}\), is transformed by the substitution \(\alpha\), \(\beta\), \(\alpha^{\prime}\), \(\beta^{\prime}\) into the binary form \((m,n^{\prime\prime},m^{\prime})\) of determinant \(M^{\prime\prime}\), and is therefore equivalent to it, because \(\alpha\beta^{\prime}-\beta\alpha^{\prime}=\pm1\). Thus \(M^{\prime\prime}=A^{\prime\prime}\), which is also easily confirmed directly. So unless \((a,b^{\prime\prime},a^{\prime})\) is already a simplest form in its class, we may choose \(\alpha\), \(\beta\), \(\alpha^{\prime}\), \(\beta^{\prime}\) so that \((m,n^{\prime\prime},m^{\prime})\) is a simpler form. Indeed, the theory of equivalence of binary forms readily shows that this can be done so that \(m\) is no greater than \(\sqrt{-\frac{4}{3}A^{\prime\prime}}\) if \(A^{\prime\prime}\) is negative, or no greater than \(\sqrt{A^{\prime\prime}}\) if \(A^{\prime\prime}\) is positive, or \(m=0\) if \(A^{\prime\prime}=0\). Thus in every case the (absolute) value of \(m\) can certainly be lowered below, or at least as far as, \(\sqrt{\pm\frac{4}{3}A^{\prime\prime}}\). In this way the form \(f\) is reduced to another with a smaller first coefficient, if possible, and whose adjoint has the same third coefficient as the form \(F\) adjoint to \(f\). This is the \emph{first reduction}.

\SourceLeaf{314}
II. If, however, we set \(\alpha=1\), \(\beta=0\), \(\gamma=0\), \(\alpha^{\prime}=0\), \(\alpha^{\prime\prime}=0\), we will have \(k=\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime}=\pm1\). So the adjoint of the substitution \(S\) will be
\[
\begin{array}{rrr}
\pm1,&0,&0\\
0,&\gamma^{\prime\prime},&-\beta^{\prime\prime}\\
0,&-\gamma^{\prime},&\beta^{\prime}
\end{array}
\]
by which \(F\) will pass into \(G\). We will therefore have
\[
\begin{aligned}
m&=a,\quad n^{\prime}=b^{\prime}\gamma^{\prime\prime}+b^{\prime\prime}\gamma^{\prime},\quad n^{\prime\prime}=b^{\prime}\beta^{\prime\prime}+b^{\prime\prime}\beta^{\prime}\\
m^{\prime}&=a^{\prime}\beta^{\prime}\beta^{\prime}+2b\beta^{\prime}\beta^{\prime\prime}+a^{\prime\prime}\beta^{\prime\prime}\beta^{\prime\prime}\\
m^{\prime\prime}&=a^{\prime}\gamma^{\prime}\gamma^{\prime}+2b\gamma^{\prime}\gamma^{\prime\prime}+a^{\prime\prime}\gamma^{\prime\prime}\gamma^{\prime\prime}\\
n&=a^{\prime}\beta^{\prime}\gamma^{\prime}+b(\beta^{\prime}\gamma^{\prime\prime}+\gamma^{\prime}\beta^{\prime\prime})+a^{\prime\prime}\beta^{\prime\prime}\gamma^{\prime\prime}\\
M^{\prime}&=A^{\prime}\gamma^{\prime\prime}\gamma^{\prime\prime}-2B\gamma^{\prime}\gamma^{\prime\prime}+A^{\prime\prime}\gamma^{\prime}\gamma^{\prime}\\
N&=-A^{\prime}\beta^{\prime\prime}\gamma^{\prime\prime}+B(\beta^{\prime}\gamma^{\prime\prime}+\gamma^{\prime}\beta^{\prime\prime})-A^{\prime\prime}\beta^{\prime}\gamma^{\prime}\\
M^{\prime\prime}&=A^{\prime}\beta^{\prime\prime}\beta^{\prime\prime}-2B\beta^{\prime}\beta^{\prime\prime}+A^{\prime\prime}\beta^{\prime}\beta^{\prime}
\end{aligned}
\]
It follows that the binary form \((A^{\prime\prime},B,A^{\prime})\), whose determinant is \(Da\), passes by the substitution \(\beta^{\prime}\), \(-\gamma^{\prime}\), \(-\beta^{\prime\prime}\), \(\gamma^{\prime\prime}\) into the form \((M^{\prime\prime},N,M^{\prime})\) of determinant \(Dm\), and so is equivalent to it (because \(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime}=\pm1\), or because \(Da=Dm\)). So unless \((A^{\prime\prime},B,A^{\prime})\) is already a simplest form in its class, the coefficients \(\beta^{\prime}\), \(\gamma^{\prime}\), \(\beta^{\prime\prime}\), \(\gamma^{\prime\prime}\) can be chosen so that \((M^{\prime\prime}.\,N,M^{\prime})\) is simpler. This can always be done so that \(M^{\prime\prime}\), without regard to sign, is no greater than \(\sqrt{\pm\frac{4}{3}Da}\). In this way the form \(f\) is reduced to another with the same first coefficient, but whose adjoint has, if possible, a smaller third coefficient than the form \(F\) adjoint to \(f\). This is the \emph{second reduction}.

III. Thus if \(f\) is a ternary form to which neither the first nor the second reduction is applicable, \emph{that is}, which cannot be transformed into a simpler form by either: we must have both \(aa<\) or \(=\frac{4}{3}A^{\prime\prime}\), and \(A^{\prime\prime}A^{\prime\prime}<\) or \(=\frac{4}{3}aD\), without regard to sign. Hence \(a^4\) will be \(<\) or \(=\frac{16}{9}A^{\prime\prime}A^{\prime\prime}\), and so \(a^4<\) or \(=\frac{64}{27}aD\), \(a^3<\) or \(=\frac{64}{27}D\), and \(a<\) or \(=\frac{4}{3}\sqrt[3]{D}\); from this again \(A^{\prime\prime}A^{\prime\prime}<\) or \(=\frac{16}{9}\sqrt[3]{D^4}\), and \(A^{\prime\prime}<\) or \(=\frac{4}{3}\sqrt[3]{D^2}\). So as long as \(a\) or \(A^{\prime\prime}\) still exceeds these bounds, one or the other of the preceding reductions must be applicable to the form \(f\). --- This conclusion must not be reversed, however, since it quite often
\SourceLeaf{315}
happens that a ternary form whose first coefficient, and the third coefficient of its adjoint, are already below those bounds can nevertheless be made still simpler by one or the other reduction.

\enlargethispage{-2\baselineskip}IV. If the first and second reductions are applied alternately to any given ternary form of determinant \(D\), \emph{that is}, the first or second to the form itself, the second or first to the resulting form, again the first or second to the next resulting form, etc., then clearly we must eventually reach a form to which neither can be applied any further. For the absolute magnitudes both of the first coefficients of the forms obtained in this way and of the third coefficients of their adjoints continually alternate between staying the same and decreasing. This process must eventually end somewhere, since otherwise there would be two infinite sequences of continually decreasing numbers. We have now obtained a remarkable theorem: \emph{Every ternary form of determinant \(D\) can be reduced to an equivalent form whose first coefficient is no greater than \(\frac{4}{3}\sqrt[3]{D}\), and the third coefficient of its adjoint no greater than \(\frac{4}{3}\sqrt[3]{D^2}\), without regard to sign, if the given form does not already have these properties.} --- Instead of the first coefficient of the form \(f\) and the third of the adjoint of \(f\), we could have treated in exactly the same way either the first coefficient of the form itself and the second of its adjoint; or the second of the form itself and the first or third of its adjoint; or the third of the form itself and the first or second of its adjoint. Each of these routes would equally have led us to our intended goal. But it is useful to keep consistently to one method, so that the operations involved can more easily be reduced to a fixed algorithm. Finally, we observe that for the two coefficients which we have shown how to lower below fixed bounds. still smaller bounds can be established if definite forms are separated from indefinite ones; this is not needed for our present purpose.

\clearpage
%% ---- begin sections/fifth_section_273_276.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{273}
Here are some examples to illustrate the preceding rules more fully.

\emph{Example} 1. Let \(f=\left(\begin{smallmatrix}19,&21,&50\\15,&28,&1\end{smallmatrix}\right)\); then \(F=\left(\begin{smallmatrix}-825,&-166,&-398\\257,&573,&-370\end{smallmatrix}\right)\), \(D=-1\). Since \((19,1,21)\) is a reduced binary form to which no other form with a first coefficient smaller than \(19\) is equivalent, the first reduction is not applicable here. But the theory of equivalence of binary forms shows that the binary form
\SourceLeaf{316}
\((A^{\prime\prime},B,A^{\prime})=(-398,257,-166)\) can be transformed into the simpler equivalent form \((-2,1,-10)\), into which it passes by the substitution \(2,7,3,11\). So, setting \(\beta^{\prime}=2\), \(\gamma^{\prime}=-7\), \(\beta^{\prime\prime}=-3\), \(\gamma^{\prime\prime}=11\), we must apply to the form \(f\) the substitution \(\left\{\begin{smallmatrix}1,&0,&0\\0,&2,&-7\\0,&-3,&11\end{smallmatrix}\right\}\), by which it is found to pass into \(\left(\begin{smallmatrix}19,&354,&4769\\-1299,&301,&-82\end{smallmatrix}\right)\ldots f^{\prime}\). The third coefficient of the adjoint of this form is \(-2\), so in this respect \(f^{\prime}\) must be regarded as simpler than \(f\).

The first reduction can be applied to the form \(f^{\prime}\). For since the binary form \((19,-82,354)\) is transformed into \((1,0,2)\) by the substitution \(13,4,3,1\): we must apply to the form \(f^{\prime}\) the substitution \(\left\{\begin{smallmatrix}13,&4,&0\\3,&1,&0\\0,&0,&1\end{smallmatrix}\right\}\), by which it passes into \(\left(\begin{smallmatrix}1,&2,&4769\\-95,&16,&0\end{smallmatrix}\right)\ldots f^{\prime\prime}\).

The second reduction can again be applied to the form \(f^{\prime\prime}\), whose adjoint is \(\left(\begin{smallmatrix}-513,&-4513,&-2\\-95,&32,&1520\end{smallmatrix}\right)\). For \((-2,-95,-4513)\) passes by the substitution \(47,1,-1,0\) into \((-1,1,-2)\): so we must apply to \(f^{\prime\prime}\) the substitution \(\left\{\begin{smallmatrix}1,&0,&0\\0,&47,&-1\\0,&1,&0\end{smallmatrix}\right\}\), by which it passes into \(\left(\begin{smallmatrix}1,&257,&2\\1,&0,&16\end{smallmatrix}\right)\ldots f^{\prime\prime\prime}\). Its first coefficient cannot be decreased any further by the first reduction, nor can the third coefficient of its adjoint by the second.

\emph{Example} 2. Let the given form be \(\left(\begin{smallmatrix}10,&26,&2\\7,&0,&4\end{smallmatrix}\right)\ldots f\), whose adjoint is \(\left(\begin{smallmatrix}-3,&-20,&-244\\70,&-28,&8\end{smallmatrix}\right)\) and whose determinant \(=2\). Applying the second and first reductions alternately gives, in succession,
\[
\begin{array}{c|c|c}
\text{substitutions}&\text{take}&\text{into}\\[3pt]
\left\{\begin{smallmatrix}1,&0,&0\\0,&-1,&0\\0,&4,&-1\end{smallmatrix}\right\}
&f&\left(\begin{smallmatrix}10,&2,&2\\-1,&0,&-4\end{smallmatrix}\right)=f^{\prime}\\[6pt]
\left\{\begin{smallmatrix}0,&-1,&0\\1,&-2,&0\\0,&0,&1\end{smallmatrix}\right\}
&f^{\prime}&\left(\begin{smallmatrix}2,&2,&2\\2,&-1,&0\end{smallmatrix}\right)=f^{\prime\prime}\\[6pt]
\left\{\begin{smallmatrix}1,&0,&0\\0,&-1,&0\\0,&2,&-1\end{smallmatrix}\right\}
&f^{\prime\prime}&\left(\begin{smallmatrix}2,&2,&2\\-2,&1,&-2\end{smallmatrix}\right)=f^{\prime\prime\prime}\\[6pt]
\left\{\begin{smallmatrix}1,&0,&0\\1,&1,&0\\0,&0,&1\end{smallmatrix}\right\}
&f^{\prime\prime\prime}&\left(\begin{smallmatrix}0,&2,&2\\-2,&-1,&0\end{smallmatrix}\right)=f^{\prime\prime\prime\prime}
\end{array}
\]
The form \(f^{\prime\prime\prime\prime}\) cannot be reduced any further by the first or second reduction.

\Needspace{8\baselineskip}
\Article{274}
When we have a ternary form whose first coefficient, and the third coefficient of its adjoint, have been lowered as far as possible by the preceding methods: the following method gives a further reduction.

\SourceLeaf{317}
Using the same notation as in Article 272, and setting \(\alpha=1\), \(\alpha^{\prime}=0\), \(\beta^{\prime}=1\), \(\alpha^{\prime\prime}=0\), \(\beta^{\prime\prime}=0\), \(\gamma^{\prime\prime}=1\), \emph{that is}, using the substitution
\[
\begin{array}{ccc}
1,&\beta,&\gamma\\
0,&1,&\gamma^{\prime}\\
0,&0,&1
\end{array}
\]
we have
\[
\begin{aligned}
m&=a,\quad m^{\prime}=a^{\prime}+2b^{\prime\prime}\beta+a\beta\beta,\\
m^{\prime\prime}&=a^{\prime\prime}+2b\gamma^{\prime}+2b^{\prime}\gamma+a\gamma\gamma+2b^{\prime\prime}\gamma\gamma^{\prime}+a^{\prime}\gamma^{\prime}\gamma^{\prime}\\
n&=b+a^{\prime}\gamma^{\prime}+b^{\prime}\beta+b^{\prime\prime}(\gamma+\beta\gamma^{\prime})+a\beta\gamma,\\
n^{\prime}&=b^{\prime}+a\gamma+b^{\prime\prime}\gamma^{\prime},\quad n^{\prime\prime}=b^{\prime\prime}+a\beta
\end{aligned}
\]
and also
\[
M^{\prime\prime}=A^{\prime\prime},\quad N=B-A^{\prime\prime}\gamma^{\prime},\quad N^{\prime}=B^{\prime}-N\beta-A^{\prime\prime}\gamma
\]
Thus a substitution of this kind leaves unchanged the coefficients \(a\), \(A^{\prime\prime}\) which were decreased by the preceding reductions. Our task is therefore to obtain decreases in the remaining coefficients by a suitable choice of \(\beta\), \(\gamma\), \(\gamma^{\prime}\). For this purpose we first observe that if \(A^{\prime\prime}=0\), we may assume that \(a=0\) as well. For if \(a\) is not \(=0\), the first reduction could still be applied once more, since every binary form of determinant \(0\) is equivalent to a form such as \((0,0,h)\), or one whose first coefficient \(=0\) (see Article 215). In exactly the same way we may assume that \(A^{\prime\prime}=0\) as well if \(a=0\), so that either neither of the numbers \(a\), \(A^{\prime\prime}\) is \(0\), or both are.

In the first case it is clear that \(\beta\), \(\gamma\), \(\gamma^{\prime}\) can be chosen so that, without regard to sign, \(n^{\prime\prime}\), \(N\), \(N^{\prime}\) are no greater, respectively, than \(\frac{1}{2}a\), \(\frac{1}{2}A^{\prime\prime}\), \(\frac{1}{2}A^{\prime\prime}\). Thus in the first example of the preceding article, the last form \(\left(\begin{smallmatrix}1,&257,&2\\1,&0,&16\end{smallmatrix}\right)\), whose adjoint is \(\left(\begin{smallmatrix}-513,&-2,&-1\\1,&-16,&32\end{smallmatrix}\right)\), passes by the substitution \(\left\{\begin{smallmatrix}1,&-16,&16\\0,&1,&-1\\0,&0,&1\end{smallmatrix}\right\}\) into \(\left(\begin{smallmatrix}1,&1,&1\\0,&0,&0\end{smallmatrix}\right)\ldots f^{\prime\prime\prime\prime}\), whose adjoint is \(\left(\begin{smallmatrix}-1,&-1,&-1\\0,&0,&0\end{smallmatrix}\right)\).

In the second case, where \(a=A^{\prime\prime}=0\), and therefore also \(b^{\prime\prime}=0\), we have
\[
\begin{aligned}
m&=0,\quad m^{\prime}=a^{\prime},\quad m^{\prime\prime}=a^{\prime\prime}+2b\gamma^{\prime}+2b^{\prime}\gamma+a^{\prime}\gamma^{\prime}\gamma^{\prime}\\
n&=b+a^{\prime}\gamma^{\prime}+b^{\prime}\beta,\quad n^{\prime}=b^{\prime},\quad n^{\prime\prime}=0
\end{aligned}
\]
So we will have
\[
D=a^{\prime}b^{\prime}b^{\prime}=m^{\prime}n^{\prime}n^{\prime}
\]
and it is easy to see that \(\beta\) and \(\gamma^{\prime}\) can be chosen so that \(n\) equals the residue of \(b\) of smallest absolute value modulo the greatest common divisor
\SourceLeaf{318}
of \(a^{\prime}\), \(b^{\prime}\); that is, so that \(n\) is no greater than half this divisor without regard to sign, and hence \(n=0\) whenever \(a^{\prime}\), \(b^{\prime}\) are coprime. Having determined \(\beta\), \(\gamma^{\prime}\) in this way, we can choose the value of \(\gamma\) so that \(m^{\prime\prime}\) is no greater than \(b^{\prime}\), without regard to sign. This would indeed be impossible if \(b^{\prime}=0\), but then we would have \(D=0\), a case we have excluded. Thus for the last form in \emph{Example} 2 of the preceding article we obtain \(n=-2-\beta+2\gamma^{\prime}\), so setting \(\beta=-2\), \(\gamma^{\prime}=0\) gives \(n=0\). Further, \(m^{\prime\prime}=2-2\gamma\), and setting \(\gamma=1\) gives \(m^{\prime\prime}=0\). We therefore have the substitution \(\left\{\begin{smallmatrix}1,&-2,&1\\0,&1,&0\\0,&0,&1\end{smallmatrix}\right\}\), by which that form passes into \(\left(\begin{smallmatrix}0,&2,&0\\0,&-1,&0\end{smallmatrix}\right)\ldots f^{\prime\prime\prime\prime\prime}\).

\Needspace{8\baselineskip}
\Article{275}
Suppose we have a sequence of equivalent ternary forms \(f\), \(f^{\prime}\), \(f^{\prime\prime}\), \(f^{\prime\prime\prime}\), etc., and transformations of each of these forms into the next. From the transformations of the form \(f\) into \(f^{\prime}\), and of the form \(f^{\prime}\) into \(f^{\prime\prime}\), Article 270 gives a transformation of the form \(f\) into \(f^{\prime\prime}\). From this and the transformation of the form \(f^{\prime\prime}\) into \(f^{\prime\prime\prime}\) follows a transformation of the form \(f\) into \(f^{\prime\prime\prime}\), etc.\ Clearly, in this way a transformation of the form \(f\) into any other in the sequence can be found. And since a transformation of the form \(f\) into any other equivalent form \(g\) gives a transformation of the form \(g\) into \(f\) (\(S^{\prime\prime}\) from \(S\), Articles 268, 269), we can in this way obtain a transformation of any form in the sequence \(f^{\prime}\), \(f^{\prime\prime}\), etc.\ into the first, \(f\). --- Thus for the forms in the first example of the preceding article we find the substitutions
\[
\begin{array}{rrr|rrr|rrr}
13,&4,&0&13,&188,&-4&13,&-20,&16\\
6,&2,&-7&6,&87,&-2&6,&-9,&7\\
-9,&-3,&11&-9,&-130,&3&-9,&14,&-11
\end{array}
\]
by which \(f\) passes into \(f^{\prime\prime}\), \(f^{\prime\prime\prime}\), \(f^{\prime\prime\prime\prime}\), respectively, and from the last substitution we obtain \(\left\{\begin{smallmatrix}1,&4,&4\\3,&1,&5\\3,&-2,&3\end{smallmatrix}\right\}\), by which \(f^{\prime\prime\prime\prime}\) passes into \(f\). Similarly, for \emph{Example} 2 of the preceding article, we obtain the substitutions
\[
\begin{array}{rrr|rrr}
1,&-1,&1&2,&-3,&-1\\
-3,&4,&-3&3,&1,&0\\
10,&-14,&11&2,&4,&1
\end{array}
\]
by which, respectively, the form \(\left(\begin{smallmatrix}10,&26,&2\\7,&0,&4\end{smallmatrix}\right)\) passes into \(\left(\begin{smallmatrix}0,&2,&0\\0,&-1,&0\end{smallmatrix}\right)\), and the latter into the former.

\Needspace{8\baselineskip}
\Article{276}
\textsc{Theorem.} \emph{The number of classes into which all ternary forms of a given determinant are divided is always finite.}

\SourceLeaf{319}
\emph{Proof.} I. The number of all forms \(\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)\) of a given determinant \(D\) in which \(a=0\), \(b^{\prime\prime}=0\), \(b\) is no greater than half the greatest common divisor of the numbers \(a^{\prime}\), \(b^{\prime}\); and \(a^{\prime\prime}\) no greater than \(b^{\prime}\), is clearly finite. For since we must have \(a^{\prime}b^{\prime}b^{\prime}=D\), the only possible values of \(b^{\prime}\) are \(+1\), \(-1\) and the roots, with positive and negative signs, of the squares dividing \(D\) (if there are any others besides \(1\)). There are finitely many such values. For each value of \(b^{\prime}\), however, the value of \(a^{\prime}\) is determined, and the values of \(b\), \(a^{\prime\prime}\) are clearly limited to finitely many possibilities.

II. Similarly, there are finitely many forms \(\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)\) of determinant \(D\) in which \(a\) is not \(=0\) and is no greater than \(\frac{4}{3}\sqrt[3]{\pm D}\); \(b^{\prime\prime}b^{\prime\prime}-aa^{\prime}=A^{\prime\prime}\) is not \(=0\) and is no greater than \(\frac{4}{3}\sqrt[3]{D^2}\); \(b^{\prime\prime}\) is no greater than \(\frac{1}{2}a\); and \(ab-b^{\prime}b^{\prime\prime}=B\) and \(a^{\prime}b^{\prime}-bb^{\prime\prime}=B^{\prime}\) are no greater than \(\frac{1}{2}A^{\prime\prime}\). For the number of all combinations of values of \(a\), \(b^{\prime\prime}\), \(A^{\prime\prime}\), \(B\), \(B^{\prime}\) will be finite. Once these are individually determined, the remaining coefficients of the form, \(a^{\prime}\), \(b\), \(b^{\prime}\), \(a^{\prime\prime}\), and the coefficients of its adjoint
\[
bb-a^{\prime}a^{\prime\prime}=A,\quad b^{\prime}b^{\prime}-aa^{\prime\prime}=A^{\prime},\quad a^{\prime\prime}b^{\prime\prime}-bb^{\prime}=B^{\prime\prime}
\]
will also be determined by the following equations:
\[
\begin{aligned}
a^{\prime}&=\frac{b^{\prime\prime}b^{\prime\prime}-A^{\prime\prime}}{a},\quad A^{\prime}=\frac{BB-aD}{A^{\prime\prime}},\\
A&=\frac{B^{\prime}B^{\prime}-a^{\prime}D}{A^{\prime\prime}},\quad B^{\prime\prime}=\frac{BB^{\prime}+b^{\prime\prime}D}{A^{\prime\prime}}\\
b&=\frac{AB-B^{\prime}B^{\prime\prime}}{D}=-\frac{Ba^{\prime}+B^{\prime}b^{\prime\prime}}{A^{\prime\prime}},\\
b^{\prime}&=\frac{A^{\prime}B^{\prime}-BB^{\prime\prime}}{D}=-\frac{Bb^{\prime\prime}+B^{\prime}a}{A^{\prime\prime}}\\
a^{\prime\prime}&=\frac{b^{\prime}b^{\prime}-A^{\prime}}{a}=\frac{bb-A}{a^{\prime}}=\frac{bb^{\prime}+B^{\prime\prime}}{b^{\prime\prime}}
\end{aligned}
\]
Now all those forms are obtained by choosing, from all combinations of values of \(a\), \(b^{\prime\prime}\), \(A^{\prime\prime}\), \(B\), \(B^{\prime}\), those for which \(a^{\prime}\), \(a^{\prime\prime}\), \(b\), \(b^{\prime}\) also take integer values, so their number is clearly finite.

III. All the forms in I and II therefore constitute finitely many classes. There may even be fewer classes than forms if some of the forms are equivalent to one another. Now by the preceding investigations every ternary form of determinant \(D\) must be equivalent to one of those forms, \emph{that is}, belong to one of the classes which they constitute: these classes will therefore contain all forms of determinant \(D\), \emph{that is}, all ternary forms of determinant \(D\) will be divided into finitely many classes. \emph{Q.E.D.}

\clearpage
%% ---- begin sections/fifth_section_277_279.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\SourceLeaf{320}
\Needspace{8\baselineskip}
\Article{277}
The rules for finding all the forms in I and II of the preceding article follow directly from their description, so a few examples will be enough. For \(D=1\), the choices of signs give these six forms I.
\[
\left(\begin{smallmatrix}0,&1,&0\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&1,&\pm1\\0,&\pm1,&0\end{smallmatrix}\right)
\]
In forms II, \(a\) and \(A^{\prime\prime}\) can have no values other than \(+1\) and \(-1\). For each of the four resulting combinations, \(b^{\prime\prime}\), \(B\) and \(B^{\prime}\) must be set \(=0\), giving four forms
\[
\left(\begin{smallmatrix}1,&-1,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&1,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&-1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-1,&-1\\0,&0,&0\end{smallmatrix}\right)
\]
Similarly, for \(D=-1\) we have six forms I and four forms II,
\[
\begin{gathered}
\left(\begin{smallmatrix}0,&-1,&0\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&-1,&\pm1\\0,&\pm1,&0\end{smallmatrix}\right);\quad
\left(\begin{smallmatrix}1,&-1,&-1\\0,&0,&0\end{smallmatrix}\right),\\
\left(\begin{smallmatrix}-1,&1,&-1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-1,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&1\\0,&0,&0\end{smallmatrix}\right)
\end{gathered}
\]
For \(D=2\) we obtain six forms I
\[
\left(\begin{smallmatrix}0,&2,&0\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&2,&\pm1\\0,&\pm1,&0\end{smallmatrix}\right)
\]
and eight forms II
\[
\begin{gathered}
\left(\begin{smallmatrix}1,&-1,&2\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&1,&2\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&-2\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-1,&-2\\0,&0,&0\end{smallmatrix}\right)\\
\left(\begin{smallmatrix}1,&-2,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&2,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&2,&-1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-2,&-1\\0,&0,&0\end{smallmatrix}\right)
\end{gathered}
\]
The number of classes arising from these forms in these three cases is, however, much smaller than the number of forms. For it is easily confirmed:

I. The form \(\left(\begin{smallmatrix}0,&1,&0\\0,&1,&0\end{smallmatrix}\right)\) passes into
\[
\left(\begin{smallmatrix}0,&1,&0\\0,&-1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&1,&1\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&1,&-1\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&-1\\0,&0,&0\end{smallmatrix}\right)
\]
by the respective substitutions
\[
\begin{array}{rrr|rrr|rrr|rrr}
1,&0,&0&0,&0,&1&0,&0,&1&1,&0,&-1\\
0,&1,&0&0,&1,&-1&0,&1,&1&1,&1,&-1\\
0,&0,&-1&\pm1,&1,&0&\pm1,&-1,&-1&0,&-1,&1
\end{array}
\]
while the form \(\left(\begin{smallmatrix}1,&1,&-1\\0,&0,&0\end{smallmatrix}\right)\) passes into \(\left(\begin{smallmatrix}1,&-1,&1\\0,&0,&0\end{smallmatrix}\right)\), \(\left(\begin{smallmatrix}-1,&1,&1\\0,&0,&0\end{smallmatrix}\right)\) merely by permuting the indeterminates. Thus those ten ternary forms of determinant \(1\) reduce to these two
\SourceLeaf{321}
\(\left(\begin{smallmatrix}0,&1,&0\\0,&1,&0\end{smallmatrix}\right)\), \(\left(\begin{smallmatrix}-1,&-1,&-1\\0,&0,&0\end{smallmatrix}\right)\); instead of the first, if preferred, we can also take \(\left(\begin{smallmatrix}1,&0,&0\\1,&0,&0\end{smallmatrix}\right)\). Since the former form is indefinite and the latter definite, it is clear that every indefinite ternary form of determinant \(1\) is equivalent to the form \(xx+2yz\), and every definite one to \(-xx-yy-zz\).

II. In exactly the same way we find that every indefinite ternary form of determinant \(-1\) is equivalent to the form \(-xx+2yz\), and every definite one to \(xx+yy+zz\).

III. For determinant \(2\), the second, sixth and seventh of the eight forms (II) can be discarded immediately, since they arise from the first merely by permuting the indeterminates. For the same reason we can also discard the fifth, which arises in this way from the third, and the eighth, which arises from the fourth. The three remaining forms, together with the six forms I, constitute three classes. For \(\left(\begin{smallmatrix}0,&2,&0\\0,&1,&0\end{smallmatrix}\right)\) passes into \(\left(\begin{smallmatrix}0,&2,&0\\0,&-1,&0\end{smallmatrix}\right)\) by the substitution \(\left\{\begin{smallmatrix}1,&0,&0\\0,&1,&0\\0,&0,&-1\end{smallmatrix}\right\}\), and the form \(\left(\begin{smallmatrix}1,&1,&-2\\0,&0,&0\end{smallmatrix}\right)\) into
\[
\begin{gathered}
\left(\begin{smallmatrix}0,&2,&1\\0,&1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&2,&1\\0,&-1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&2,&-1\\0,&1,&0\end{smallmatrix}\right),\\
\left(\begin{smallmatrix}0,&2,&-1\\0,&-1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&-1,&2\\0,&0,&0\end{smallmatrix}\right)
\end{gathered}
\]
by the respective substitutions
\[
\begin{array}{rrr|rrr|rrr|rrr|rrr}
1,&0,&1&1,&0,&-1&1,&0,&0&1,&0,&0&1,&0,&0\\
1,&2,&0&1,&2,&0&1,&2,&-1&1,&2,&1&0,&1,&2\\
1,&1,&0&1,&1,&0&1,&1,&-1&1,&1,&1&0,&1,&1
\end{array}
\]
Thus every ternary form of determinant \(2\) can be reduced to one of these three
\[
\left(\begin{smallmatrix}0,&2,&0\\0,&-1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&-2\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-1,&-2\\0,&0,&0\end{smallmatrix}\right)
\]
Instead of the first, if preferred, we can also take \(\left(\begin{smallmatrix}2,&0,&0\\1,&0,&0\end{smallmatrix}\right)\). Clearly every definite ternary form must be equivalent to the third, \(-xx-yy-2zz\), since the first two are indefinite. Every indefinite form is equivalent to the first or second: to the first, \(2xx+2yz\), if its first, second and third coefficients are all even (since it is easy to see that any substitution takes such a form into a form of the same kind, so it cannot be equivalent to the second form); but to the second, \(xx+yy-2zz\), if its first, second and third coefficients are not all even, but one, two or all are odd (for the same reason, the first form \(2xx+2yz\) cannot be transformed into such a form by any substitution).
\SourceLeaf{322}
So what happened in the examples of Articles 273, 274, namely that the definite form
$\left(\begin{smallmatrix}19,21,50\\15,28,1\end{smallmatrix}\right)$
of determinant $-1$ reduced to $xx+yy+zz$, and the indefinite form
$\left(\begin{smallmatrix}10,26,2\\7,0,4\end{smallmatrix}\right)$
of determinant $2$ to $2xx-2yz$, or, which amounts to the same thing, to $2xx+2yz$, could have been predicted in advance from the preceding investigations.

\Needspace{8\baselineskip}
\Article{278}
A ternary form with indeterminates $x,x^{\prime},x^{\prime\prime}$ \textit{represents} both numbers, by assigning specific values to $x,x^{\prime},x^{\prime\prime}$, and binary forms, by substitutions of the kind
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u
\]
where $m,n,m^{\prime}$, etc.\ denote fixed numbers, and $t,u$ the indeterminates of the represented form. A complete theory of ternary forms would therefore require solutions to the following problems: I.\ Find all representations of a given number by a given ternary form. II.\ Find all representations of a given binary form by a given ternary form. III.\ Decide whether two given ternary forms of the same determinant are equivalent, and if they are, find all transformations of one into the other. IV.\ Decide whether a given ternary form contains another given form of larger determinant, and if it does, find all transformations of the former into the latter. We will discuss these problems, which are much more difficult than the analogous problems for binary forms, more fully elsewhere. Here we restrict our investigation to showing how the first problem can be reduced to the second, and the second to the third. We will show how to solve the third in some very simple cases that shed particular light on the theory of binary forms. We exclude the fourth entirely here.

\Needspace{8\baselineskip}
\Article{279}
\textsc{Lemma.} \textit{Given any three integers $a,a^{\prime},a^{\prime\prime}$ (not all $=0$): find six others $B,B^{\prime},B^{\prime\prime},C,C^{\prime},C^{\prime\prime}$ such that}
\[
B^{\prime}C^{\prime\prime}-B^{\prime\prime}C^{\prime}=a,\qquad B^{\prime\prime}C-BC^{\prime\prime}=a^{\prime},\qquad BC^{\prime}-B^{\prime}C=a^{\prime\prime}
\]

\textit{Solution.} Let $\alpha$ be the greatest common divisor of $a,a^{\prime},a^{\prime\prime}$. and choose integers $A,A^{\prime},A^{\prime\prime}$ so that
\[
Aa+A^{\prime}a^{\prime}+A^{\prime\prime}a^{\prime\prime}=\alpha
\]
\SourceLeaf{323}
Next choose three integers $\mathfrak{C},\allowbreak \mathfrak{C}^{\prime},\allowbreak \mathfrak{C}^{\prime\prime}$ arbitrarily, with the sole condition that the three numbers
$\mathfrak{C}^{\prime}A^{\prime\prime}-\mathfrak{C}^{\prime\prime}A^{\prime},\allowbreak \ \mathfrak{C}^{\prime\prime}A-\mathfrak{C}A^{\prime\prime},\allowbreak \
\mathfrak{C}A^{\prime}-\mathfrak{C}^{\prime}A$, which we will denote, respectively, by $b,b^{\prime},b^{\prime\prime}$, and their greatest common divisor by $\beta$, are not all $=0$. Then set
\[
a^{\prime}b^{\prime\prime}-a^{\prime\prime}b^{\prime}=\alpha\beta C,\qquad
a^{\prime\prime}b-ab^{\prime\prime}=\alpha\beta C^{\prime},\qquad
ab^{\prime}-a^{\prime}b=\alpha\beta C^{\prime\prime}
\]
Clearly $C,C^{\prime},C^{\prime\prime}$ will be integers. Finally, choose integers
$\mathfrak{B},\allowbreak \mathfrak{B}^{\prime},\allowbreak \mathfrak{B}^{\prime\prime}$ so that
\[
\mathfrak{B}b+\mathfrak{B}^{\prime}b^{\prime}+\mathfrak{B}^{\prime\prime}b^{\prime\prime}=\beta
\]
put
\[
\mathfrak{B}a+\mathfrak{B}^{\prime}a^{\prime}+\mathfrak{B}^{\prime\prime}a^{\prime\prime}=h
\]
and set
\[
B=\alpha\mathfrak{B}-hA,\qquad
B^{\prime}=\alpha\mathfrak{B}^{\prime}-hA^{\prime},\qquad
B^{\prime\prime}=\alpha\mathfrak{B}^{\prime\prime}-hA^{\prime\prime}
\]
These values of $B,B^{\prime},B^{\prime\prime},C,C^{\prime},C^{\prime\prime}$ will satisfy the required equations.

For we find
\[
\begin{gathered}
aB+a^{\prime}B^{\prime}+a^{\prime\prime}B^{\prime\prime}=0\\
bA+b^{\prime}A^{\prime}+b^{\prime\prime}A^{\prime\prime}=0\quad\text{so}\quad bB+b^{\prime}B^{\prime}+b^{\prime\prime}B^{\prime\prime}=\alpha\beta
\end{gathered}
\]
Now the values of $C^{\prime},C^{\prime\prime}$ give
\[
\begin{aligned}
\alpha\beta(B^{\prime}C^{\prime\prime}-B^{\prime\prime}C^{\prime})
&=ab^{\prime}B^{\prime}-a^{\prime}bB^{\prime}-a^{\prime\prime}bB^{\prime\prime}+ab^{\prime\prime}B^{\prime\prime}\\
&=a(bB+b^{\prime}B^{\prime}+b^{\prime\prime}B^{\prime\prime})-b(aB+a^{\prime}B^{\prime}+a^{\prime\prime}B^{\prime\prime})=\alpha\beta a
\end{aligned}
\]
and hence $B^{\prime}C^{\prime\prime}-B^{\prime\prime}C^{\prime}=a$; similarly we find $B^{\prime\prime}C-BC^{\prime\prime}=a^{\prime}$, $BC^{\prime}-B^{\prime}C=a^{\prime\prime}$. \textit{Q.E.F.} --- We must omit here the analysis by which this solution was found, as well as the method for finding all solutions from one.

\clearpage
%% ---- begin sections/fifth_section_280_281.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{280}
Suppose that the binary form
\[
att+2btu+cuu\ldots\varphi
\]
\SourceLeaf{324}
whose determinant $=D$, is represented by the ternary form $f$, with
indeterminates $x,x^{\prime},x^{\prime\prime}$, by setting
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u
\]
and that $f$ has the adjoint form $F$, with indeterminates $X,X^{\prime},X^{\prime\prime}$.
Then a calculation readily confirms (if we use separate letters for the
coefficients of the forms $f,F$), or Article 268.\ II.\ directly shows,
that the number $D$ is represented by $F$ on setting
\[
X=m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime},\qquad X^{\prime}=m^{\prime\prime}n-mn^{\prime\prime},\qquad X^{\prime\prime}=mn^{\prime}-m^{\prime}n
\]
This representation of the number $D$ can conveniently be called
\textit{adjoint} to the representation of the form $\varphi$ by $f$.
If the values of $X,X^{\prime},X^{\prime\prime}$ have no common divisor, we will, for brevity,
call this representation of $D$ \textit{proper}; otherwise,
\textit{improper}. We will give the same names to the representation of
the form $\varphi$ by $f$ to which that representation of $D$ is
adjoint. Finding all proper representations of the number $D$ by
the form $F$ now rests on the following points:

I.\ Every representation of $D$ by $F$ can be derived from some
representation of some form of determinant $D$ by the form $f$,
\textit{i.e.}, is adjoint to such a representation.

For let any representation of $D$ by $F$ be given by $X=L$, $X^{\prime}=L^{\prime}$,
$X^{\prime\prime}=L^{\prime\prime}$. By the lemma in the preceding article, choose $m,m^{\prime},m^{\prime\prime},n,n^{\prime},n^{\prime\prime}$ so that
\[
m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime}=L,\qquad m^{\prime\prime}n-mn^{\prime\prime}=L^{\prime},\qquad mn^{\prime}-m^{\prime}n=L^{\prime\prime}
\]
and let $f$ be transformed by the substitution
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u
\]
into the binary form $\varphi=att+2btu+cuu$. It is then easy to see that $D$ will be
the determinant of the form $\varphi$, and that its representation by $f$
will have the proposed representation of $D$ by $F$ as its adjoint.

\textit{Example.} Let $f=xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}$, so that $F=-XX-X^{\prime}X^{\prime}-X^{\prime\prime}X^{\prime\prime}$;
let $D=-209$, with the representation by $F$ given by $X=1$, $X^{\prime}=8$, $X^{\prime\prime}=12$.
\SourceLeaf{325}
This gives $m,m^{\prime},m^{\prime\prime},n,n^{\prime},n^{\prime\prime}$ the values $-20,1,1,-12,0,1$, respectively, and gives $\varphi=402tt+482tu+145uu$.

II.\ If $\varphi,\chi$ are properly equivalent binary forms, every representation
of $D$ by $F$ that is adjoint to some representation of the form
$\varphi$ by $f$ will also be adjoint to some representation of the form
$\chi$ by $f$.

Let $p,q$ be the indeterminates of the form $\chi$; let $\varphi$ be
transformed into $\chi$ by the proper substitution $t=\alpha p+\beta q$, $u=\gamma p+\delta q$,
and let some representation of the form $\varphi$ by $f$ be given by
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u\ldots(R)
\]
It is then easy to see that, if we set
\[
\begin{aligned}
\alpha m+\gamma n&=g,&\quad \alpha m^{\prime}+\gamma n^{\prime}&=g^{\prime},&\quad \alpha m^{\prime\prime}+\gamma n^{\prime\prime}&=g^{\prime\prime}\\
\beta m+\delta n&=h,&\quad \beta m^{\prime}+\delta n^{\prime}&=h^{\prime},&\quad \beta m^{\prime\prime}+\delta n^{\prime\prime}&=h^{\prime\prime}
\end{aligned}
\]
the form $\chi$ will be represented by $f$ on setting
\[
x=gp+hq,\qquad x^{\prime}=g^{\prime}p+h^{\prime}q,\qquad x^{\prime\prime}=g^{\prime\prime}p+h^{\prime\prime}q\ldots(R^{\prime})
\]
and a calculation gives (since $\alpha\delta-\beta\gamma=1$)
\[
g^{\prime}h^{\prime\prime}-g^{\prime\prime}h^{\prime}=m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime},\quad
g^{\prime\prime}h-gh^{\prime\prime}=m^{\prime\prime}n-mn^{\prime\prime},\quad
gh^{\prime}-g^{\prime}h=mn^{\prime}-m^{\prime}n
\]
\textit{i.e.}, the representations $R,R^{\prime}$ have the same representation
of $D$ by $F$ as their adjoint.

Thus, in the preceding example, the form $\varphi$ is found to be equivalent to
$\chi=13pp-10pq+18qq$, into which it is transformed by the proper substitution
$t=-3p+q$, $u=5p-2q$. This gives the representation of the form $\chi$ by $f$
as $x=4q$, $x^{\prime}=-3p+q$, $x^{\prime\prime}=2p-q$, from which we obtain the same representation
of the number $-209$ that we started with.

III.\ Finally, suppose that two binary forms $\varphi,\chi$ of determinant $D$,
with indeterminates $t,u$; $p,q$, can be represented by $f$,
and that the same proper representation of $D$ by $F$ is adjoint
to some representation of one and to some representation of the other.
Then these forms must be properly equivalent. Suppose that $\varphi$ is
represented by $f$ on setting
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u
\]
\SourceLeaf{326}
and $\chi$ on setting
\[
x=gp+hq.\qquad x^{\prime}=g^{\prime}p+h^{\prime}q,\qquad x^{\prime\prime}=g^{\prime\prime}p+h^{\prime\prime}q
\]
and that
\[
\begin{aligned}
m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime}&=g^{\prime}h^{\prime\prime}-g^{\prime\prime}h^{\prime}=L\\
m^{\prime\prime}n-mn^{\prime\prime}&=g^{\prime\prime}h-gh^{\prime\prime}=L^{\prime}\\
mn^{\prime}-m^{\prime}n&=gh^{\prime}-g^{\prime}h=L^{\prime\prime}
\end{aligned}
\]
Choose integers $l,l^{\prime},l^{\prime\prime}$ so that $Ll+L^{\prime}l^{\prime}+L^{\prime\prime}l^{\prime\prime}=1$, and set
\[
\begin{aligned}
n^{\prime}l^{\prime\prime}-n^{\prime\prime}l^{\prime}&=M,&\quad n^{\prime\prime}l-nl^{\prime\prime}&=M^{\prime},&\quad nl^{\prime}-n^{\prime}l&=M^{\prime\prime}\\
l^{\prime}m^{\prime\prime}-l^{\prime\prime}m^{\prime}&=N,&\quad l^{\prime\prime}m-lm^{\prime\prime}&=N^{\prime},&\quad lm^{\prime}-l^{\prime}m&=N^{\prime\prime}
\end{aligned}
\]
Finally, set
\[
\begin{aligned}
gM+g^{\prime}M^{\prime}+g^{\prime\prime}M^{\prime\prime}&=\alpha,&\quad hM+h^{\prime}M^{\prime}+h^{\prime\prime}M^{\prime\prime}&=\beta\\
gN+g^{\prime}N^{\prime}+g^{\prime\prime}N^{\prime\prime}&=\gamma,&\quad hN+h^{\prime}N^{\prime}+h^{\prime\prime}N^{\prime\prime}&=\delta
\end{aligned}
\]
We readily obtain
\[
\begin{aligned}
\alpha m+\gamma n&=g-l(gL+g^{\prime}L^{\prime}+g^{\prime\prime}L^{\prime\prime})=g\\
\beta m+\delta n&=h-l(hL+h^{\prime}L^{\prime}+h^{\prime\prime}L^{\prime\prime})=h
\end{aligned}
\]
and, in the same way,
\[
\alpha m^{\prime}+\gamma n^{\prime}=g^{\prime},\quad \beta m^{\prime}+\delta n^{\prime}=h^{\prime},\quad
\alpha m^{\prime\prime}+\gamma n^{\prime\prime}=g^{\prime\prime},\quad \beta m^{\prime\prime}+\delta n^{\prime\prime}=h^{\prime\prime}
\]
This shows. $mt+nu$, $m^{\prime}t+n^{\prime}u$, $m^{\prime\prime}t+n^{\prime\prime}u$ are taken by the substitution
\[
t=\alpha p+\beta q,\quad u=\gamma p+\delta q\ldots(S)
\]
into $gp+hq$, $g^{\prime}p+h^{\prime}q$, $g^{\prime\prime}p+h^{\prime\prime}q$, respectively. So $\varphi$ is clearly
taken by the substitution $S$ into the same form as $f$ is on setting
\[
x=gp+hq,\qquad x^{\prime}=g^{\prime}p+h^{\prime}q,\qquad x^{\prime\prime}=g^{\prime\prime}p+h^{\prime\prime}q
\]
and therefore into the form $\chi$, to which it is thus equivalent.
Finally, making the required substitutions readily gives
\[
\alpha\delta-\beta\gamma=(Ll+L^{\prime}l^{\prime}+L^{\prime\prime}l^{\prime\prime})^2=1
\]
so the substitution $S$ is proper, and the forms $\varphi,\chi$ are properly equivalent.
\SourceLeaf{327}

These observations give the following rules for finding all proper
representations of $D$ by $F$: Work out all classes of binary
forms of determinant $D$, and choose one form at will from each.
Find all proper representations of each of these forms by $f$
(discarding those that cannot be represented by $f$), and from each
of these representations derive the representations of the number $D$
by $F$. From I and II it is clear that this gives all possible proper
representations, so the solution is complete; from III, that transformations
of forms from different classes certainly produce different representations.

\Needspace{8\baselineskip}
\Article{281}
Finding the \textit{improper} representations of a given number $D$
by the form $F$ is easily reduced to the preceding case. For if $D$
is divisible by no square (other than $1$), clearly there are no such
representations at all. Otherwise, if $D$ is divisible by the squares $\lambda\lambda,\mu\mu,\nu\nu$
and so on, all improper representations of $D$ by $F$ are found
by working out all proper representations of the numbers $\frac{D}{\lambda\lambda}$,
$\frac{D}{\mu\mu}$, $\frac{D}{\nu\nu}$, and so on by the same form, and multiplying the values
of the indeterminates by $\lambda,\mu,\nu$ and so on, respectively.

In this way, finding all representations of a given number by a given
ternary form \textit{that is adjoint to some ternary form} depends on the
second problem. The remaining cases reduce to this case, which at first
may seem to have rather limited scope, as follows. Let $D$ be the
number to be represented by the form
$\left(\begin{smallmatrix}g,g^{\prime},g^{\prime\prime}\\h,h^{\prime},h^{\prime\prime}\end{smallmatrix}\right)$,
with determinant $\Delta$, whose adjoint form is
$\left(\begin{smallmatrix}G,G^{\prime},G^{\prime\prime}\\H,H^{\prime},H^{\prime\prime}\end{smallmatrix}\right)=f$.
The form adjoint to this in turn will be
$\left(\begin{smallmatrix}\Delta g,\Delta g^{\prime},\Delta g^{\prime\prime}\\\Delta h,\Delta h^{\prime},\Delta h^{\prime\prime}\end{smallmatrix}\right)=F$,
and clearly the representations of the number $\Delta D$ by $F$
(whose determination depends on what precedes) are exactly identical
with the representations of the number $D$ by the proposed form.
--- Further, when all coefficients of the form $f$ have a common
divisor $\mu$, all coefficients of the form $F$ are clearly
divisible by $\mu\mu$. So $\Delta D$ must also be divisible by $\mu\mu$
(otherwise there would be no representations); and the representations
of the number $D$ by the proposed form coincide with the representations
of the number $\frac{\Delta D}{\mu\mu}$ by the form obtained from $F$ by dividing each
coefficient by $\mu\mu$. This form is adjoint to the one obtained from
$f$ by dividing each coefficient by $\mu$.

Finally, we note that this solution of the first problem does not apply
in the single case where
\SourceLeaf{328}
$D=0$; for here not all binary forms of determinant $D$ fall into
a finite number of classes. We will solve this case below on other principles.

\clearpage
%% ---- begin sections/fifth_section_282.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{282}
Finding the representations of a given binary form whose determinant is not
$=0$\HistoricalNote{*)}{For brevity, we pass over this case here; it requires a somewhat different method.}
by a given ternary form depends on the following observations:

I.\ From any proper representation of the binary form $(p,q,r)=\varphi$ of determinant
$D$ by the ternary form $f$ of determinant $\Delta$, we can derive
integers $B,B^{\prime}$ such that
\[
BB\equiv\Delta p,\qquad BB^{\prime}\equiv-\Delta q,\qquad
B^{\prime}B^{\prime}\equiv\Delta r\ (\mathrm{mod.}\ D)
\]
\textit{i.e.}, a value of the expression $\surd\Delta(p,\allowbreak -q,\allowbreak r)(\mathrm{mod.}\ D)$.
Let a proper representation of the form $\varphi$ by $f$ be given by
\[
x=\alpha t+\beta u,\qquad x^{\prime}=\alpha^{\prime}t+\beta^{\prime}u,\qquad x^{\prime\prime}=\alpha^{\prime\prime}t+\beta^{\prime\prime}u
\]
(where $x,x^{\prime},x^{\prime\prime}$; $t,u$ denote the indeterminates of the forms $f,\varphi$).
Choose integers $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ so that
\[
(\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime})\gamma+
(\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime})\gamma^{\prime}+
(\alpha\beta^{\prime}-\alpha^{\prime}\beta)\gamma^{\prime\prime}
\]
$=k$ is either $=+1$ or $=-1$, and let $f$ be transformed by the substitution
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
into the form
$\left(\begin{smallmatrix}a,a^{\prime},a^{\prime\prime}\\b,b^{\prime},b^{\prime\prime}\end{smallmatrix}\right)=g$,
whose adjoint is
$\left(\begin{smallmatrix}A,A^{\prime},A^{\prime\prime}\\B,B^{\prime},B^{\prime\prime}\end{smallmatrix}\right)=G$.
Then clearly $a=p$, $b^{\prime\prime}=q$, $a^{\prime}=r$, $A^{\prime\prime}=D$, and $\Delta$ will be the
determinant of the form $g$, so
\[
BB=\Delta p+A^{\prime}D,\qquad BB^{\prime}=-\Delta q+B^{\prime\prime}D,\qquad B^{\prime}B^{\prime}=\Delta r+AD
\]
Thus, \textit{for example}, the form $19tt+6tu+41uu$ is represented by $xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}$
on setting $x=3t+5u$, $x^{\prime}=3t-4u$, $x^{\prime\prime}=t$. Then, setting $\gamma=-1$, $\gamma^{\prime}=1$, $\gamma^{\prime\prime}=0$,
\SourceLeaf{329}
we obtain $B=-171$, $B^{\prime}=27$, or the value $(-171,27)$ of the expression
$\surd-1(19,\allowbreak -3,\allowbreak 41)(\mathrm{mod.}\ 770)$.

It follows that, if $\Delta(p,-q,r)$ is not a quadratic residue of $D$,
$\varphi$ cannot be properly represented by any ternary form of determinant
$\Delta$. So, in the case where $\Delta,D$ are relatively prime, $\Delta$
must be a characteristic number of the form $\varphi$.

II.\ Since $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ can be chosen in infinitely many different ways,
different values of $B,B^{\prime}$ will result. Let us see how they are related.
Suppose that $\delta,\delta^{\prime},\delta^{\prime\prime}$ too are such that
\[
(\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime})\delta+
(\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime})\delta^{\prime}+
(\alpha\beta^{\prime}-\alpha^{\prime}\beta)\delta^{\prime\prime}=\mathfrak{k}
\]
is either $=+1$ or $=-1$, and that the form $f$ is transformed
by the substitution
\[
\begin{array}{ccc}
\alpha,&\beta,&\delta\\
\alpha^{\prime},&\beta^{\prime},&\delta^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\delta^{\prime\prime}
\end{array}
\]
into
$\left(\begin{smallmatrix}\mathfrak{a},\mathfrak{a}^{\prime},\mathfrak{a}^{\prime\prime}\\\mathfrak{b},\mathfrak{b}^{\prime},\mathfrak{b}^{\prime\prime}\end{smallmatrix}\right)=\mathfrak{g}$,
whose adjoint is
$\left(\begin{smallmatrix}\mathfrak{A},\mathfrak{A}^{\prime},\mathfrak{A}^{\prime\prime}\\\mathfrak{B},\mathfrak{B}^{\prime},\mathfrak{B}^{\prime\prime}\end{smallmatrix}\right)=\mathfrak{G}$.
Then $g,\mathfrak{g}$ will be equivalent, and so will $G$ and $\mathfrak{G}$.
Applying the rules given in Articles 269, 270\HistoricalNote{*)}{From the transformation of the form $f$ into $g$, derive the transformation of $g$ into $f$; from this and the transformation of $f$ into $\mathfrak{g}$, derive the transformation of $g$ into $\mathfrak{g}$; finally, from this, by transposition, derive the transformation of $\mathfrak{G}$ into $G$.}
shows that, if we set
\[
\begin{aligned}
(\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime})\delta+
(\beta^{\prime\prime}\gamma-\beta\gamma^{\prime\prime})\delta^{\prime}+
(\beta\gamma^{\prime}-\beta^{\prime}\gamma)\delta^{\prime\prime}&=\zeta\\
(\gamma^{\prime}\alpha^{\prime\prime}-\gamma^{\prime\prime}\alpha^{\prime})\delta+
(\gamma^{\prime\prime}\alpha-\gamma\alpha^{\prime\prime})\delta^{\prime}+
(\gamma\alpha^{\prime}-\gamma^{\prime}\alpha)\delta^{\prime\prime}&=\eta
\end{aligned}
\]
the form $\mathfrak{G}$ is transformed into $G$ by the substitution
\[
\begin{array}{ccc}
k,&0,&0\\
0,&k,&0\\
\zeta,&\eta,&\mathfrak{k}
\end{array}
\]
This gives
\[
B=\eta\mathfrak{k}D+\mathfrak{k}k\mathfrak{B},\qquad
B^{\prime}=\zeta\mathfrak{k}D+\mathfrak{k}k\mathfrak{B}^{\prime}
\]
and so, since $\mathfrak{k}k=\pm1$, either $B\equiv\mathfrak{B}$, $B^{\prime}\equiv\mathfrak{B}^{\prime}$, or $B\equiv-\mathfrak{B}$, $B^{\prime}\equiv-\mathfrak{B}^{\prime}$
$(\mathrm{mod.}\ D)$. In the first case we call the values $(B,B^{\prime})$, $(\mathfrak{B},\mathfrak{B}^{\prime})$ equivalent;
in the second, opposite. We will say that the representation of the form
$\varphi$ \textit{belongs} to any value of the
\SourceLeaf{330}
expression $\surd\Delta(p,\allowbreak -q,\allowbreak r)(\mathrm{mod.}\ D)$ that can be derived from it by the method in I.
Thus all values to which the same representation belongs will be either
equivalent or opposite.

III.\ Conversely, suppose that, as in I above, the representation of the
form $\varphi$ by $f$ given by $x=\alpha t+\beta u$ and so on belongs to the value
$(B,B^{\prime})$ derived from it with the help of the transformation
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
It will also belong to any other value $(\mathfrak{B},\mathfrak{B}^{\prime})$ that is equivalent or
opposite to the first; \textit{i.e.}, in place of
$\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ we may choose other integers $\delta,\delta^{\prime},\delta^{\prime\prime}$ for which the equation
$(\Omega)$, namely
\[
(\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime})\delta+
(\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime})\delta^{\prime}+
(\alpha\beta^{\prime}-\alpha^{\prime}\beta)\delta^{\prime\prime}=\pm1
\]
holds, and which are such that the coefficients numbered $4$ and
$5$ in the form adjoint to the one into which $f$ is transformed
by the substitution $(S)$
\[
\begin{array}{ccc}
\alpha,&\beta,&\delta\\
\alpha^{\prime},&\beta^{\prime},&\delta^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\delta^{\prime\prime}
\end{array}
\]
become $=\mathfrak{B},\mathfrak{B}^{\prime}$, respectively. For set
\[
\pm B=\mathfrak{B}+\eta D,\qquad \pm B^{\prime}=\mathfrak{B}^{\prime}+\zeta D
\]
(taking the upper or lower signs here and below according as the values
$(B.\ B^{\prime})$, $(\mathfrak{B},\mathfrak{B}^{\prime})$ are equivalent or opposite).
Then $\zeta,\eta$ will be integers. Let $g$ be transformed by the substitution
\[
\begin{array}{ccc}
1,&0,&\zeta\\
0,&1,&\eta\\
0,&0,&\pm1
\end{array}
\]
into the form $\mathfrak{g}$. It is easy to see that its determinant is
$\Delta$, and that in its adjoint form the coefficients numbered
$4$ and $5$ become $=\mathfrak{B},\mathfrak{B}^{\prime}$, respectively. But on setting
\[
\alpha\zeta+\beta\eta\pm\gamma=\delta,\quad
\alpha^{\prime}\zeta+\beta^{\prime}\eta\pm\gamma^{\prime}=\delta^{\prime},\quad
\alpha^{\prime\prime}\zeta+\beta^{\prime\prime}\eta\pm\gamma^{\prime\prime}=\delta^{\prime\prime}
\]
\SourceLeaf{331}
it is easy to see that $f$ is transformed by the substitution
$(S)$ into $\mathfrak{g}$, and that the equation $(\Omega)$ is satisfied.
\textit{Q. E. D.}

\clearpage
%% ---- begin sections/fifth_section_283_284.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{283}
These principles give the following method for finding all proper
representations of the binary form
\[
\varphi=ptt+2qtu+ruu
\]
of determinant $D$ by the ternary form $f$ of determinant $\Delta$.

I.\ Find all different (\textit{i.e.}, nonequivalent) values of the expression
$\surd\Delta(p,\allowbreak -q,\allowbreak r)(\mathrm{mod.}\ D)$. We solved this problem above (Article 233) for the case where $\varphi$
is a primitive form and $\Delta$ is relatively prime to $D$. The remaining
cases are very easily reduced to this one, but brevity prevents us from
explaining this in detail here. We only note that, whenever $\Delta$ is
relatively prime to $D$, the expression $\Delta(p,-q,r)$ cannot be a quadratic
residue of $D$ unless $\varphi$ is a primitive form. For if we suppose
\[
\Delta p=BB-DA^{\prime},\qquad -\Delta q=BB^{\prime}-DB^{\prime\prime},\qquad \Delta r=B^{\prime}B^{\prime}-DA
\]
we get
\[
(DB^{\prime\prime}-\Delta q)^2=(DA^{\prime}+\Delta p)(DA+\Delta r)
\]
Expanding and substituting $qq-pr$ for $D$ then gives
\[
(qq-pr)(B^{\prime\prime}B^{\prime\prime}-AA^{\prime})-\Delta(Ap+2B^{\prime\prime}q+A^{\prime}r)+\Delta\Delta=0
\]
From this we easily conclude that, if $p,q,r$ had a common divisor, it
would also divide $\Delta\Delta$; but then $\Delta$ could not be relatively prime
to $D$. So $p,q,r$ cannot have a common divisor; that is, $\varphi$ will be
a primitive form.

II.\ Let us denote the number of these values by $m$, and suppose
that among them there are $n$ values opposite to themselves (setting
$n=0$ when there are none). Then the remaining $m-n$ values clearly
come in opposite pairs (since we suppose that all values have been found).
Discard either value at will from each opposite pair, and in all $\frac{1}{2}(m+n)$
values will remain. Thus, \textit{for example}, of the eight values of the expression
$\surd-1(19,-3,41)$
\SourceLeaf{332}
$(\mathrm{mod.}\,770)$, namely $(39,237)$, $(171,-27)$, $(269,-83)$, $(291,-127)$, $(-39,-237)$, $(-171,27)$, $(-269,83)$,
$(-291,127)$, the last four are to be discarded as opposite to the first four.
Further, if $(B,B^{\prime})$ is a value opposite to itself, clearly $2B$, $2B^{\prime}$,
and therefore also $2\Delta p$, $2\Delta q$, $2\Delta r$, will be divisible by $D$.
So, if $\Delta$, $D$ are relatively prime, $2p$, $2q$, $2r$
will also be divisible by $D$. Since, by I, in this case $p$,
$q$, $r$ cannot have a common divisor either, $2$ too must
be divisible by $D$. This is impossible unless $D$ is either
$=\pm1$ or $=\pm2$. So, for all values of $D$ greater than $2$,
we will always have $n=0$ if $\Delta$ is relatively prime to $D$.

III.\ Once this is done, every proper representation of the form $\varphi$
by $f$ must clearly belong to one of the remaining values, and to
exactly one. So we must go through these values in turn and find the
representations belonging to each. To find the representations belonging
to a \textit{given} value $(B,B^{\prime})$, first determine the ternary form $g=\left(\begin{smallmatrix}a,\,a^{\prime},\,a^{\prime\prime}\\b,\,b^{\prime},\,b^{\prime\prime}\end{smallmatrix}\right)$
whose determinant $=\Delta$ and in which $a=p$, $b^{\prime\prime}=q$, $a^{\prime}=r$, $ab-b^{\prime}b^{\prime\prime}=B$,
$a^{\prime}b^{\prime}-bb^{\prime\prime}=B^{\prime}$. The values of $a^{\prime\prime}$, $b$, $b^{\prime}$ are then found with the
help of the equations in II of Article 276. These readily show that, in
the case where $\Delta$, $D$ are relatively prime, $b,b^{\prime}\,a^{\prime\prime}$ must be
integers (since these three numbers give integers when multiplied both
by $D$ and by $\Delta$). Now, if either one of the coefficients
$b,b^{\prime},b^{\prime\prime}$ is fractional, or the forms $f$, $g$ are not equivalent,
there can be no representations of the form $\varphi$ by $f$ belonging
to $(B,B^{\prime})$. But if $b,b^{\prime},a^{\prime\prime}$ are integers and the forms $f$, $g$
are equivalent, every transformation of the former into the latter, such as
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
gives such a representation, namely
\[
x=\alpha t+\beta u,\quad x^{\prime}=\alpha^{\prime}t+\beta^{\prime}u,\quad x^{\prime\prime}=\alpha^{\prime\prime}t+\beta^{\prime\prime}u
\]
Clearly there can be no representation of this kind that cannot be
derived from some transformation. In this way, the part of the second
problem concerned with finding \textit{proper} representations has now
been reduced to the third problem.
\SourceLeaf{333}

IV.\ Further, different transformations of the form $f$ into $g$
always produce different representations, except in the single case
where the value $(B,B^{\prime})$ is opposite to itself. In that case two
transformations always give a single representation. For suppose that
$f$ is also transformed into $g$ by the substitution
\[
\begin{array}{ccc}
\alpha,&\beta,&\delta\\
\alpha^{\prime},&\beta^{\prime},&\delta^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\delta^{\prime\prime}
\end{array}
\]
(which gives the same representation as the preceding transformation).
Denoting by $k$, $\mathfrak{k}$, $\zeta$, $\eta$ the same numbers as in
II of the preceding article, we will have
\[
B=k\mathfrak{k}B+\eta\mathfrak{k}D,\quad B^{\prime}=k\mathfrak{k}B^{\prime}+\zeta\mathfrak{k}D
\]
So, if $k$, $\mathfrak{k}$ are supposed to be both $=+1$ or both
$=-1$, we will have (since we excluded the case $D=0$) $\zeta=0$,
$\eta=0$. This readily gives $\delta=\gamma$, $\delta^{\prime}=\gamma^{\prime}$, $\delta^{\prime\prime}=\gamma^{\prime\prime}$. Thus the two
transformations can differ only when one of the numbers $k$, $\mathfrak{k}$
is $+1$ and the other $-1$. Then $B\equiv-B$, $B^{\prime}\equiv-B^{\prime}$, $(\mathrm{mod.}\,D)$,
or the value $(B,B^{\prime})$ is opposite to itself.

V.\ From the criteria for definite and indefinite forms given above
(Article 271), it readily follows that, if $\Delta$ is positive, $D$
negative, and $\varphi$ a negative form, $g$ is a negative definite
form. But if $\Delta$ is positive, and either $D$ is positive, or
$D$ is negative and $\varphi$ a positive form, $g$ is an indefinite
form. Now $f$, $g$ certainly cannot be equivalent unless they
agree in this respect. So binary forms of positive determinant, as well
as positive binary forms, clearly cannot be properly represented by a
negative ternary form; nor can negative binary forms be properly represented
by an indefinite ternary form of positive determinant. A ternary form of
the former or latter kind represents only binary forms of the latter or
former kind, respectively. In the same way, a definite ternary form of
negative determinant (\textit{i.e.}, a positive form) represents only
positive binary forms, and an indefinite one only negative binary forms
and forms of positive determinant.

\Needspace{8\baselineskip}
\Article{284}
Since the \textit{improper} representations of the binary form $\varphi$
of determinant $D$ by the ternary form $f$, whose adjoint is
$F$, are those from which improper representations
\SourceLeaf{334}
of the number $D$ by the form $F$ follow, $\varphi$ clearly cannot
be improperly represented by $f$ unless $D$ has square factors.
Suppose that all squares dividing $D$ (other than $1$) are
$ee$, $e^{\prime}e^{\prime}$, $e^{\prime\prime}e^{\prime\prime}$, and so on (there will be finitely many,
since we suppose that $D=0$ does not hold). Every improper representation
of the form $\varphi$ by $f$ will give a representation of the number
$D$ by $F$ in which the values of the indeterminates have one
of the numbers $e$, $e^{\prime}$, $e^{\prime\prime}$, and so on as their greatest
common divisor. In this respect, for brevity, we will say that each
improper representation of the form $\varphi$ \textit{belongs} to the square
divisor $ee$ or $e^{\prime}e^{\prime}$ or $e^{\prime\prime}e^{\prime\prime}$, and so on. Now all representations
of the form $\varphi$ belonging to the same \textit{given} square divisor
$ee$ (whose root $e$ we take to be positive) are found by the
following rules. Their synthetic proof, which we prefer here for brevity,
will readily allow the analysis by which they were developed to be reconstructed.

\textit{First}, find all binary forms of determinant $\frac{D}{ee}$ that are
transformed into the form $\varphi$ by a proper substitution of the form
$T=\kappa t+\lambda u$, $U=\mu u$, where $T$, $U$ denote the indeterminates of
such a form; $t$, $u$ those of the form $\varphi$; $\kappa$,
$\mu$ positive integers (whose product is therefore $=e$); and
$\lambda$ a positive integer less than $\mu$ (or zero). These forms,
with their corresponding transformations, are found as follows:

Set $\kappa$ equal in turn to each positive divisor of $e$ (including
$1$ and $e$), and put $\mu=\frac{e}{\kappa}$. For each pair of fixed values
of $\kappa$, $\mu$, give $\lambda$ all integer values from $0$ to
$\mu-1$. This will certainly give all transformations. Now the form
that is transformed by any substitution $T=\kappa t+\lambda u$, $U=\mu u$ into $\varphi$
is found by determining the form into which $\varphi$ is transformed by
$t=\frac{1}{\kappa}T-\frac{\lambda}{e}U$, $u=\frac{1}{\mu}U$. In this way we obtain the forms corresponding to
each transformation; but of all these forms we must retain only those
whose three coefficients are all integers\HistoricalNote{*)}{If we could discuss this problem at greater length here, we could shorten the solution considerably. It is immediately clear that for $\kappa$ we need take only those divisors of $e$ whose square divides the first coefficient of the form $\varphi$. We reserve this problem, which also gives simpler solutions to the problems in Articles 213, 214, for another suitable occasion.}.

\textit{Second}, let $\Phi$ be one of these forms, transformed into
$\varphi$ by the substitution $T=\kappa t+\lambda u$, $U=\mu u$. Find all \textit{proper}
\SourceLeaf{335}
representations of the form $\Phi$ by $f$ (if there are any),
and express them generally by
\[
x=\mathfrak{A}T+\mathfrak{B}U,\quad x^{\prime}=\mathfrak{A}^{\prime}T+\mathfrak{B}^{\prime}U,\quad x^{\prime\prime}=\mathfrak{A}^{\prime\prime}T+\mathfrak{B}^{\prime\prime}U\quad\ldots\quad(\mathfrak{R})
\]
Finally, from each $(\mathfrak{R})$ derive the representation
\[
x=\alpha t+\beta u,\quad x^{\prime}=\alpha^{\prime}t+\beta^{\prime}u,\quad x^{\prime\prime}=\alpha^{\prime\prime}t+\beta^{\prime\prime}u\quad\ldots\quad(\rho)
\]
by the equations
\[
\begin{array}{llll}
\alpha=\kappa\mathfrak{A},&\alpha^{\prime}=\kappa\mathfrak{A}^{\prime},&\alpha^{\prime\prime}=\kappa\mathfrak{A}^{\prime\prime}&\ldots\quad(R)\\
\beta=\lambda\mathfrak{A}+\mu\mathfrak{B},&\beta^{\prime}=\lambda\mathfrak{A}^{\prime}+\mu\mathfrak{B}^{\prime},&\beta^{\prime\prime}=\lambda\mathfrak{A}^{\prime\prime}+\mu\mathfrak{B}^{\prime\prime}&
\end{array}
\]
Treat the other forms found by the first rule (if there are more) in exactly
the same way as the form $\Phi$, so that further representations are
derived from each of their proper representations. I say that this gives
all representations of the form $\varphi$ belonging to the divisor $ee$,
and each exactly once.

\textit{Proof.} I.\ That the ternary form $f$ is indeed transformed
by any substitution $(\rho)$ into $\varphi$ is so obvious that it needs
no further explanation. That each representation $(\rho)$ is improper
and belongs to the divisor $ee$ follows because the numbers $\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime}$,
$\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime}$, $\alpha\beta^{\prime}-\alpha^{\prime}\beta$ become $=e(\mathfrak{A}^{\prime}\mathfrak{B}^{\prime\prime}-\mathfrak{A}^{\prime\prime}\mathfrak{B}^{\prime})$, $e(\mathfrak{A}^{\prime\prime}\mathfrak{B}-\mathfrak{A}\mathfrak{B}^{\prime\prime})$, $e(\mathfrak{A}\mathfrak{B}^{\prime}-\mathfrak{A}^{\prime}\mathfrak{B})$, respectively.
Their greatest common divisor is therefore clearly $e$ (since
$(\mathfrak{R})$ is a proper representation).

II.\ We will show that, from any given representation $(\rho)$ of the
form $\varphi$, we can find a proper representation of a form of determinant
$\frac{D}{ee}$ included among the forms found by the first rule. In other words,
the given values of $\alpha,\allowbreak \alpha^{\prime},\allowbreak \alpha^{\prime\prime},\allowbreak \beta,\allowbreak \beta^{\prime},\allowbreak \beta^{\prime\prime}$ determine integer values of $\kappa$, $\lambda$,
$\mu$ satisfying the prescribed conditions, and values of $\mathfrak{A}$,
$\mathfrak{A}^{\prime}$, $\mathfrak{A}^{\prime\prime}$, $\mathfrak{B}$, $\mathfrak{B}^{\prime}$, $\mathfrak{B}^{\prime\prime}$ satisfying the equations
$(R)$, in exactly one way. First, the first three equations in $(R)$
immediately show that we must take $\kappa$ to be the positive greatest
common divisor of $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ (for since $\mathfrak{A}^{\prime}\mathfrak{B}^{\prime\prime}-\mathfrak{A}^{\prime\prime}\mathfrak{B}^{\prime}$,
$\mathfrak{A}^{\prime\prime}\mathfrak{B}-\mathfrak{A}\mathfrak{B}^{\prime\prime}$, $\mathfrak{A}\mathfrak{B}^{\prime}-\mathfrak{A}^{\prime}\mathfrak{B}$ must have no common divisor, $\mathfrak{A}$, $\mathfrak{A}^{\prime}$,
$\mathfrak{A}^{\prime\prime}$ cannot have one either). This also determines $\mathfrak{A}$, $\mathfrak{A}^{\prime}$,
$\mathfrak{A}^{\prime\prime}$, as well as $\mu=\frac{e}{\kappa}$ (which is readily seen to be an integer).
Suppose that three integers $\mathfrak{a}$, $\mathfrak{a}^{\prime}$, $\mathfrak{a}^{\prime\prime}$ are chosen so
that $\mathfrak{a}\mathfrak{A}+\mathfrak{a}^{\prime}\mathfrak{A}^{\prime}+\mathfrak{a}^{\prime\prime}\mathfrak{A}^{\prime\prime}=1$, and for brevity write $k$ for $\mathfrak{a}\mathfrak{B}+\mathfrak{a}^{\prime}\mathfrak{B}^{\prime}+\mathfrak{a}^{\prime\prime}\mathfrak{B}^{\prime\prime}$.
\SourceLeaf{336}
The last three equations in $(R)$ then give $\mathfrak{a}\beta+\mathfrak{a}^{\prime}\beta^{\prime}+\mathfrak{a}^{\prime\prime}\beta^{\prime\prime}=\lambda+\mu k$. So there is
clearly just one value of $\lambda$ between the limits $0$ and $\mu-1$.
Since this also gives $\mathfrak{B}$, $\mathfrak{B}^{\prime}$, $\mathfrak{B}^{\prime\prime}$ fixed values, all that
remains is to show that these are always integers. But we have
\[
\begin{aligned}
\mathfrak{B}=\frac{1}{\mu}(\beta-\lambda\mathfrak{A})
&=\frac{1}{\mu}(\beta(1-\mathfrak{a}\mathfrak{A})-\mathfrak{A}(\mathfrak{a}^{\prime}\beta^{\prime}+\mathfrak{a}^{\prime\prime}\beta^{\prime\prime}))+\mathfrak{A}k\\
&=\frac{1}{\mu}(\mathfrak{a}^{\prime\prime}(\mathfrak{A}^{\prime\prime}\beta-\mathfrak{A}\beta^{\prime\prime})-\mathfrak{a}^{\prime}(\mathfrak{A}\beta^{\prime}-\mathfrak{A}^{\prime}\beta))+\mathfrak{A}k\\
&=\frac{1}{e}(\mathfrak{a}^{\prime\prime}(\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime})-\mathfrak{a}^{\prime}(\alpha\beta^{\prime}-\alpha^{\prime}\beta))+\mathfrak{A}k
\end{aligned}
\]
so it is clearly an integer. In the same way we readily confirm that
$\mathfrak{B}^{\prime}$, $\mathfrak{B}^{\prime\prime}$ also take integer values. --- These arguments show
that there can be no improper representation of the form $\varphi$ by
$f$ belonging to the divisor $ee$ which the method given either
fails to produce or produces more than once.

If we now treat the remaining square divisors of $D$ in the same
way, finding the representations belonging to each, we will obtain all
improper representations of the form $\varphi$ by $f$.

Further, this solution readily shows that the theorem given for proper
representations at the end of the preceding article extends to improper
ones as well: in general, no positive binary form of negative determinant
can be represented by a negative ternary form, and so on. For if $\varphi$
is a binary form that cannot be properly represented by $f$ because
of that theorem, then none of the forms of determinants $\frac{D}{ee}$, $\frac{D}{e^{\prime}e^{\prime}}$,
and so on that contain $\varphi$ can be properly represented by $f$
either. All these forms have determinants of the same sign as $\varphi$.
Whenever these determinants are negative, they are all positive or all
negative forms according as $\varphi$ belongs to the former or the latter kind.

\clearpage
%% ---- begin sections/fifth_section_285_286.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{285}
We can say only a little here about the questions making up our third
problem (to which the first two were reduced above): given two ternary
forms of the same determinant, decide whether they are equivalent, and,
if they are, find all transformations of one into the other. A complete
solution, like the one we gave for the analogous problems for binary
forms, faces still greater difficulties here.
\SourceLeaf{337}
So we will restrict our investigation to certain special cases, for
which this digression was chiefly intended.

I\quad For determinant $+1$, we showed above that all ternary forms
fall into two classes, one containing all indefinite forms, the other
all definite (negative) forms. We immediately conclude that any two
ternary forms of determinant $1$ are equivalent if both are definite
or both indefinite; but if one is definite and the other indefinite,
they are not equivalent (the latter part clearly holds generally for
forms of any determinant). --- Likewise, any two forms of determinant
$-1$ will certainly be equivalent if both are definite or both indefinite.
--- Two definite forms of determinant $2$ will always be equivalent.
Two indefinite ones will not be equivalent if the first three coefficients
of one are all even, but those of the other are not all even; in the
remaining cases (if both have their first three coefficients all even,
or neither does) they will be equivalent. --- We could give many more
special propositions of this kind if we had worked out more examples
above (Article 277).

II.\ In all these cases, if $f$, $f^{\prime}$ denote equivalent ternary
forms, we can also find one transformation of either into the other.
For, in all cases, we gave above a fairly small set of forms in each
class of ternary forms, to one of which any form of the same class can
be reduced by uniform methods; there we also showed how to reduce all
of these to a single one. Let $F$ be this form in the class containing
$f$, $f^{\prime}$. The rules given above allow us to find transformations
of the forms $f$, $f^{\prime}$ into $F$, as well as of $F$ into
$f$, $f^{\prime}$. From these, Article 270 gives transformations of the
form $f$ into $f^{\prime}$ and of $f^{\prime}$ into $f$.

III.\ It would therefore remain only to show how all possible
transformations can be derived from one transformation of the ternary
form $f$ into another $f^{\prime}$. This problem depends on a simpler
one: finding all transformations of the ternary form $f$ into itself.
For if $f$ is transformed into itself by several substitutions
$(\tau)$, $(\tau^{\prime})$, $(\tau^{\prime\prime})$, and so on, and by the substitution $(t)$
into $f^{\prime}$, then combining the transformation $(t)$ with $(\tau)$, $(\tau^{\prime})$,
$(\tau^{\prime\prime})$, and so on according to Article 270 clearly gives transformations
that all take $f$ into $f^{\prime}$. Further, a calculation readily proves
that every transformation of the form $f$ into $f^{\prime}$ can be derived
in this way by combining the given transformation $(t)$ of the form
$f$ into $f^{\prime}$ with some (and indeed
\SourceLeaf{338}
\textit{just one}) transformation of the form $f$ into itself.
So combining the given transformation of the form $f$ into $f^{\prime}$
with \textit{all} transformations of $f$ into itself gives \textit{all}
transformations of $f$ into $f^{\prime}$, and each exactly once.

\Needspace{11\baselineskip}
Here we restrict the search for all transformations of the form $f$
into itself to the case where $f$ is a definite form whose coefficients
numbered $4,5,6$ are all $=0$\HistoricalNote{*)}{The remaining cases where $f$ is a definite form can be reduced to this one. But if $f$ is an indefinite form, an entirely different method is needed, and there will be infinitely many transformations.}.
So let $f=\left(\begin{smallmatrix}a,\,a^{\prime},\,a^{\prime\prime}\\0,\,0,\,0\end{smallmatrix}\right)$, and let all substitutions that take $f$ into itself
be expressed generally by
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
so that the following equations must hold:
\[
\begin{aligned}
a\alpha\alpha+a^{\prime}\alpha^{\prime}\alpha^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}\alpha^{\prime\prime}&=a&&\ldots\quad(\Omega)\\
a\beta\beta+a^{\prime}\beta^{\prime}\beta^{\prime}+a^{\prime\prime}\beta^{\prime\prime}\beta^{\prime\prime}&=a^{\prime}\\
a\gamma\gamma+a^{\prime}\gamma^{\prime}\gamma^{\prime}+a^{\prime\prime}\gamma^{\prime\prime}\gamma^{\prime\prime}&=a^{\prime\prime}\\
a\alpha\beta+a^{\prime}\alpha^{\prime}\beta^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}\beta^{\prime\prime}&=0\\
a\alpha\gamma+a^{\prime}\alpha^{\prime}\gamma^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}\gamma^{\prime\prime}&=0\\
a\beta\gamma+a^{\prime}\beta^{\prime}\gamma^{\prime}+a^{\prime\prime}\beta^{\prime\prime}\gamma^{\prime\prime}&=0
\end{aligned}
\]
We now have three cases to distinguish:

I.\ When $a$, $a^{\prime}$, $a^{\prime\prime}$ (which will have the same sign) are
all unequal, suppose that $a<a^{\prime}$, $a^{\prime}<a^{\prime\prime}$ (if their order of magnitude
is different, the same conclusions follow in exactly the same way).
Then the first equation in $(\Omega)$ clearly requires $\alpha^{\prime}=\alpha^{\prime\prime}=0$, and so
$\alpha=\pm1$. Equations $4,5$ then give $\beta=0$, $\gamma=0$. Likewise, equation
$2$ gives $\beta^{\prime\prime}=0$, and so $\beta^{\prime}=\pm1$. From equation $6$ we get
$\gamma^{\prime}=0$, and from $3$, $\gamma^{\prime\prime}=\pm1$, so (since the signs can be chosen
independently) there are in all $8$ different transformations.

II.\ When two of the numbers $a$, $a^{\prime}$, $a^{\prime\prime}$ are equal,
\textit{for example}, $a^{\prime}=a^{\prime\prime}$, and the third is different, suppose

\textit{first} that $a<a^{\prime}$. Then, as in the preceding case, $\alpha^{\prime}=0$,
$\alpha^{\prime\prime}=0$, $\alpha=\pm1$, $\beta=0$, $\gamma=0$. But equations $2,3,6$ readily give
\SourceLeaf{339}
either $\beta^{\prime}=\pm1$, $\gamma^{\prime}=0$, $\beta^{\prime\prime}=0$, $\gamma^{\prime\prime}=\pm1$, or $\beta^{\prime}=0$, $\gamma^{\prime}=\pm1$, $\beta^{\prime\prime}=\pm1$, $\gamma^{\prime\prime}=0$.

But if, \textit{second}, $a>a^{\prime}$, the same conclusions follow in this
way: equations $2,3$ necessarily give $\beta=0$, $\gamma=0$, and either
$\beta^{\prime}=\pm1$, $\gamma^{\prime}=0$, $\beta^{\prime\prime}=0$, $\gamma^{\prime\prime}=\pm1$, or $\beta^{\prime}=0$, $\gamma^{\prime}=\pm1$, $\beta^{\prime\prime}=\pm1$,
$\gamma^{\prime\prime}=0$. Under either supposition, equations $4,5$ give $\alpha^{\prime}=0$,
$\alpha^{\prime\prime}=0$, and equation $1$ gives $\alpha=\pm1$. So in either case there
are $16$ different transformations. --- The remaining two cases,
where either $a=a^{\prime\prime}$ or $a=a^{\prime}$, are handled in exactly the same way,
if we interchange the symbols $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ with $\beta$,
$\beta^{\prime}$, $\beta^{\prime\prime}$ in the first case, and with $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$
in the second, respectively.

III.\ When $a$, $a^{\prime}$, $a^{\prime\prime}$ are all equal, equations $1,2,3$
require that two of the three numbers $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$,
and likewise of $\beta$, $\beta^{\prime}$, $\beta^{\prime\prime}$, and also of $\gamma$,
$\gamma^{\prime}$, $\gamma^{\prime\prime}$, be $=0$, and the third $=\pm1$. But equations
$4,5,6$ readily show that only one of the three numbers $\alpha$,
$\beta$, $\gamma$ can be $=\pm1$, and likewise of $\alpha^{\prime}$, $\beta^{\prime}$,
$\gamma^{\prime}$, and of $\alpha^{\prime\prime}$, $\beta^{\prime\prime}$, $\gamma^{\prime\prime}$. \mbox{So there are only six combinations:}
\[
\begin{array}{c|c|c|c|c|c|c|}
\alpha&\alpha&\alpha^{\prime}&\alpha^{\prime}&\alpha^{\prime\prime}&\alpha^{\prime\prime}&=\pm1\\
\beta^{\prime}&\beta^{\prime\prime}&\beta&\beta^{\prime\prime}&\beta&\beta^{\prime}&=\pm1\\
\gamma^{\prime\prime}&\gamma^{\prime}&\gamma^{\prime\prime}&\gamma&\gamma^{\prime}&\gamma&=\pm1
\end{array}
\quad\text{The other six coefficients }=0
\]
The choices of signs therefore give $48$ transformations in all.
--- The same scheme includes the preceding cases as well: but of the
first six columns we must take only the first when $a$, $a^{\prime}$,
$a^{\prime\prime}$ are all unequal; the first and second when $a^{\prime}=a^{\prime\prime}$; the first
and third when $a=a^{\prime}$; the first and sixth when $a=a^{\prime\prime}$.

It follows that, if the form $f=axx+a^{\prime}x^{\prime}x^{\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}$ is transformed into an equivalent
form $f^{\prime}$ by the substitution
\[
x=\delta y+\varepsilon y^{\prime}+\zeta y^{\prime\prime},\quad x^{\prime}=\delta^{\prime}y+\varepsilon^{\prime}y^{\prime}+\zeta^{\prime}y^{\prime\prime},\quad x^{\prime\prime}=\delta^{\prime\prime}y+\varepsilon^{\prime\prime}y^{\prime}+\zeta^{\prime\prime}y^{\prime\prime}
\]
all transformations of the form $f$ into $f^{\prime}$ are contained
in the following scheme:
\[
\begin{array}{c|c|c|c|c|c|l}
x&x&x^{\prime}&x^{\prime}&x^{\prime\prime}&x^{\prime\prime}&=\pm(\delta y+\varepsilon y^{\prime}+\zeta y^{\prime\prime})\\
x^{\prime}&x^{\prime\prime}&x&x^{\prime\prime}&x&x^{\prime}&=\pm(\delta^{\prime}y+\varepsilon^{\prime}y^{\prime}+\zeta^{\prime}y^{\prime\prime})\\
x^{\prime\prime}&x^{\prime}&x^{\prime\prime}&x&x^{\prime}&x&=\pm(\delta^{\prime\prime}y+\varepsilon^{\prime\prime}y^{\prime}+\zeta^{\prime\prime}y^{\prime\prime})
\end{array}
\]
with the distinction that all of the first six columns must be used when $a=a^{\prime}=a^{\prime\prime}$;
\SourceLeaf{340}
columns $1$ and $2$ when $a^{\prime}$, $a^{\prime\prime}$ are equal and $a$
different; $1$ and $3$ when $a=a^{\prime}$; $1$ and $6$ when
$a=a^{\prime\prime}$; finally, only the first column when $a$, $a^{\prime}$, $a^{\prime\prime}$
are all unequal. The number of transformations will be $48$ in the
first case, $16$ in the second, third, and fourth, and $8$ in the fifth.

\Needspace{16\baselineskip}
\begin{center}
$\begin{array}{ccc}*&\quad&*\\&*&\end{array}$
\end{center}

\begin{center}
\textit{SOME APPLICATIONS TO THE THEORY OF BINARY FORMS.}
\end{center}

\begin{center}
\textit{Finding a form whose doubling gives a given binary form of the principal genus.}
\end{center}

From this brief account of the first elements of the theory of ternary
forms, we turn to some special applications. First place among them
belongs to the following

\Needspace{8\baselineskip}
\Article{286}
\textsc{Problem.} \textit{Given a binary form $F=(A,B,C)$ of determinant
$D$ belonging to the principal genus, find a binary form $f$
whose doubling gives it.}

\textit{Solution.} I.\ Find a proper representation of the form opposite
to $F$, namely $F^{\prime}=ATT-2BTU+CUU$, by the ternary form $xx-2yz$, say
\[
x=\alpha T+\beta U,\quad y=\alpha^{\prime}T+\beta^{\prime}U,\quad z=\alpha^{\prime\prime}T+\beta^{\prime\prime}U
\]
The preceding theory of ternary forms readily shows that this is possible.
For, by hypothesis, $F$ is in the principal genus, so there is a
value of the expression $\surd(A,\allowbreak B,\allowbreak C)(\mathrm{mod.}\,\allowbreak D)$. From it we can find a ternary form
$\varphi$ of determinant $1$ containing $(A,-B,C)$ as a part. All its
coefficients are readily seen to be integers. It is just as easy to see
that $\varphi$ will be an indefinite form (since, by hypothesis, $F$
certainly is not a negative form), so it must be equivalent to the form
$xx-2yz$. We can therefore give a transformation of the latter into the
former, which provides a proper representation of the form $F^{\prime}$
by $xx-2yz$. --- We will then have
\[
A=\alpha\alpha-2\alpha^{\prime}\alpha^{\prime\prime},\quad -B=\alpha\beta-\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime},\quad C=\beta\beta-2\beta^{\prime}\beta^{\prime\prime}
\]
\SourceLeaf{341}
Further, if we denote the numbers $\alpha\beta^{\prime}-\alpha^{\prime}\beta$, $\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime}$, $\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime}$ by $a,b,c$,
respectively, they will have no common divisor, and $D=bb-2ac$.

II.\ With the help of the last observation in Article 235, it follows
readily that $F$ is transformed by the substitution $2\beta^{\prime},\allowbreak \beta,\allowbreak \beta,\allowbreak \beta^{\prime\prime};\ 2\alpha^{\prime},\allowbreak \alpha,\allowbreak \alpha,\allowbreak \alpha^{\prime\prime}$ into
the product of the form $(2a,-b,c)$ with itself, and by the substitution
$\beta^{\prime},\allowbreak \beta,\allowbreak \beta,\allowbreak 2\beta^{\prime\prime};\ \alpha^{\prime},\allowbreak \alpha,\allowbreak \alpha,\allowbreak 2\alpha^{\prime\prime}$ into the product of the form $(a,-b,2c)$ with itself. Now the
greatest common divisor of the numbers $2a,2b,2c$ is $2$. So, if
$c$ is odd, $2a,2b,c$ will have no common divisor; that is, $(2a,-b,c)$ will
be a properly primitive form. Likewise, if $a$ is odd, $(a,-b,2c)$
will be a properly primitive form. In the first case $F$ arises
by doubling the form $(2a,-b,c)$, in the second by doubling the form
$(a,-b,2c)$ (see conclusion 4, Article 235); and one of these cases certainly
always occurs. For if both $a,c$ were even, $b$ would necessarily
be odd. We readily confirm that $\beta^{\prime\prime}a+\beta b+\beta^{\prime}c=0$, $\alpha^{\prime\prime}a+\alpha b+\alpha^{\prime}c=0$, which would imply
that $\beta b$, $\alpha b$, and therefore also $\alpha$ and $\beta$, were
even. But then $A$ and $C$ would be even, contrary to the
hypothesis that $F$ is a form of the principal genus and therefore
of the properly primitive order. --- Further, both $a$ and $c$
may be odd. In that case we immediately have two forms whose doubling
gives $F$.

\textit{Example.} Let the given form be $F=(5.\,2,31)$, of determinant $-151$.
A value of the expression $\surd(5,2,31)$ is found here to be $(55,22)$, giving
the ternary form $\varphi=\left(\begin{smallmatrix}5,&31,&4\\11,&0,&-2\end{smallmatrix}\right)$. The rules of Article 272 give an equivalent
form $\left(\begin{smallmatrix}1,&1.&-1\\0,&0,&0\end{smallmatrix}\right)$, which is transformed into $\varphi$ by the substitution
$\left\{\begin{smallmatrix}2,&2,&1\\1,&-6,&-2\\0,&3,&1\end{smallmatrix}\right\}$. Using the transformations given in Article 277, we then find
that $\left(\begin{smallmatrix}1,&0,&0\\-1,&0,&0\end{smallmatrix}\right)$ is transformed into $\varphi$ by the substitution $\left\{\begin{smallmatrix}3.&-7,&-2\\2,&-1,&0\\1,&-9,&-3\end{smallmatrix}\right\}$.
So $a=11$, $b=-17$, $c=20$. Since $a$ is odd, $F$ arises
by doubling the form $(11,17,40)$, and is transformed into the product of
this form with itself by the substitution $-1,-7,-7,-18;\ 2,3,3,2$.

\clearpage
%% ---- begin sections/fifth_section_287_288.tex (inlined; the line after its last line continues the line that input it)
\begin{center}
\textit{Genera actually correspond to all characters except those found impossible in Articles $263,264$.}
\end{center}

\Needspace{8\baselineskip}
\Article{287}
We add the following further remarks on the problem solved in the preceding article.

I.\ If the form $F$ is transformed by the substitution $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ into
the product of two forms $(h,i,k)$, $(h^{\prime},i^{\prime},k^{\prime})$ (both, as we always
\SourceLeaf{342}
suppose, understood in the proper sense), we have the following equations,
which are readily derived from conclusion 3 of Article 235:
\[
\begin{gathered}
p^{\prime\prime}hn^{\prime}-p^{\prime}h^{\prime}n-p(in^{\prime}-i^{\prime}n)=0\\
(p^{\prime\prime}-p^{\prime})(in^{\prime}+i^{\prime}n)-p(kn^{\prime}-k^{\prime}n)+p^{\prime\prime\prime}(hn^{\prime}-h^{\prime}n)=0\\
p^{\prime}kn^{\prime}-p^{\prime\prime}k^{\prime}n-p^{\prime\prime\prime}(in^{\prime}-i^{\prime}n)=0
\end{gathered}
\]
and three others obtained by interchanging the numbers $p$, $p^{\prime}$,
$p^{\prime\prime}$, $p^{\prime\prime\prime}$ with $q$, $q^{\prime}$, $q^{\prime\prime}$, $q^{\prime\prime\prime}$. Here $n$,
$n^{\prime}$ are the positive square roots of the quotients obtained by
dividing the determinants of the forms $(h,i,k)$, $(h^{\prime},i^{\prime},k^{\prime})$ by the determinant
of the form $F$. So, if these forms are identical, or $n=n^{\prime}$,
$h=h^{\prime}$, $i=i^{\prime}$, $k=k^{\prime}$, those equations become
\[
(p^{\prime\prime}-p^{\prime})hn=0,\quad (p^{\prime\prime}-p^{\prime})in=0,\quad (p^{\prime\prime}-p^{\prime})kn=0
\]
This \textit{necessarily} gives $p^{\prime}=p^{\prime\prime}$, and in exactly the same way
$q^{\prime}=q^{\prime\prime}$. --- So, giving the forms $(h,i,k)$, $(h^{\prime},i^{\prime},k^{\prime})$ the \textit{same}
indeterminates $t$, $u$, and denoting the indeterminates of the
form $F$ by $T$, $U$, the substitution transforms $F$ as follows:
\[
T=ptt+2p^{\prime}tu+p^{\prime\prime\prime}uu,\quad U=qtt+2q^{\prime}tu+q^{\prime\prime\prime}uu\quad\text{into}\quad (htt+2itu+kuu)^2
\]

II.\ If the form $F$ arises by doubling the form $f$, it also
arises by doubling any other form in the same class as $f$; in other words, the
class of the form $F$ arises by doubling the class of the form $f$
(see Article 238). Thus, in the example of the preceding article, $(5,2,31)$
also arises by doubling the form $(11,-5,16)$, which is properly equivalent
to $(11,17,40)$. From one class whose doubling gives the class of the form
$F$, we find \textit{all} such classes (if there are more) with the
help of Problem 260. In our example there is no other positive class of
this kind, since there is only one positive properly primitive ambiguous
class of determinant $-151$ (namely the principal class). Composing the
only negative ambiguous class $(-1,0,-151)$ with the class $(11,-5,16)$ gives the
class $(-11,-5.\ -16)$, so this will be the only negative class whose doubling
gives the class $(5,2,31)$.

III.\ The very solution of the problem in the preceding article has
shown that every properly primitive (positive) class of binary forms
belonging to the principal genus can arise by doubling some properly
primitive class of the same determinant. So the theorem of Article 261,
which assured us that \textit{at least} half of all characters
\SourceLeaf{343}
assignable to a given nonsquare determinant $D$ cannot correspond
to properly primitive (positive) genera, can now be extended: such genera
actually correspond to \textit{exactly} half of all these characters,
and so none can correspond to the other half (see the proof of that
theorem). In Article 264 all these assignable characters were divided
equally into two kinds $P$, $Q$. The latter $Q$ were proved
unable to correspond to properly primitive (positive) forms, while it
remained uncertain whether genera always actually correspond to each
of the remaining $P$. This doubt is now completely removed, and
we are sure that in the whole collection of characters $P$ there
is none without a corresponding genus. --- It also follows readily
that, for a negative determinant, in the \textit{negative} properly
primitive order, where Article 264, I showed all $P$ to be impossible
and \textit{only} $Q$ possible, \textit{all} $Q$ are actually
possible. For let $K$ denote any character in $Q$, $f$ any
form in the negative properly primitive order of forms of determinant
$D$, and $K^{\prime}$ its character, which will be in $Q$. Then the
character composed from $K$, $K^{\prime}$ (according to Article 246)
clearly belongs to $P$. So there are positive properly primitive
forms of determinant $D$ corresponding to it. Composing such a form
with $f$ clearly gives a negative properly primitive form of determinant
$D$ whose character is $K$. --- Exactly the same argument proves
that, in the improperly primitive order, the characters found by the
rules of Article 264 II, III to be the \textit{only} possible ones are
\textit{all} possible, whether they are $P$ or $Q$. --- Unless
we are very much mistaken, these theorems rank among the most beautiful
in the theory of binary forms, all the more so because, although they
are extremely simple, they lie so deep that a rigorous proof cannot be
given without the help of so many other investigations.

\Needspace{8\baselineskip}
\begin{center}
\textit{Theory of decomposing both numbers and binary forms into three squares.}
\end{center}
We now turn to another application of the preceding digression: the
decomposition of both numbers and binary forms into three squares.
We begin with the following

\Needspace{8\baselineskip}
\Article{288}
\textsc{Problem.} \textit{Let $M$ denote a positive number. Find the
conditions under which there can be primitive negative binary forms of
determinant $-M$ that are quadratic residues of $M$, that is, for which
$1$ is a characteristic number.}

\SourceLeaf{344}
\textit{Solution.} Let $\Omega$ denote the collection of all particular
characters given by the relations of the number $1$ both to each
(odd) prime divisor of $M$ and to the number $8$ or $4$
when it divides $M$. These characters will clearly be $Rp$,
$Rp^{\prime}$, $Rp^{\prime\prime}$, and so on, where $p$, $p^{\prime}$, $p^{\prime\prime}$, and so on
denote those prime divisors; also $1,4$ when $4$ divides it, and
$1,8$ when $8$ divides $M$. Further, let us use the letters
$P$, $Q$ in the same sense as in the preceding article, or in
Article 264. We now distinguish the following cases.

I.\ When $M$ is divisible by $4$, $\Omega$ will be a complete
character. Article 233 V shows that $1$ can be a characteristic
number only of forms whose character is $\Omega$. But $\Omega$ is
clearly the character of the principal form $(1,0,M)$, so it belongs to
$P$ and therefore cannot belong to a properly primitive negative
form. Since there are no improperly primitive forms for such a determinant,
in this case there are no primitive negative forms at all that are
residues of $M$.

II.\ When $M\equiv3\ (\mathrm{mod.}\ 4)$, exactly the same arguments hold, with the sole
exception that in this case there is an \textit{improperly} primitive
negative order. In it the characters $P$ will be possible or
impossible according as $M\equiv3$ or $\equiv7\ (\mathrm{mod.}\ 8)$; see Article 264, III.
So, in the first case there will be a genus in this order whose character
is $\Omega$, and $1$ will be a characteristic number of all forms
in it. In the second case there can be no negative forms at all with
this property.

III.\ When $M\equiv1\ (\mathrm{mod.}\ 4)$, $\Omega$ is not yet a complete character: the
relation to the number $4$ must be added. But $\Omega$ clearly
must enter the character of a form whose characteristic number is
$1$; conversely, any form whose character is either $\Omega;\ 1,4$ or
$\Omega;\ 3,4$ has characteristic number $1$. Now $\Omega;\ 1,4$ is clearly
the character of the principal genus, which belongs to $P$, and
so is impossible in the negative properly primitive order. For the same
reason, $\Omega;\ 3,4$ will belong to $Q$ (Article 263), so a genus in
the negative properly primitive order will correspond to it, all of
whose forms will have characteristic number $1$. There is no
improperly primitive order in this case, or in the next.

IV.\ When $M\equiv2\ (\mathrm{mod.}\ 4)$, we must add to $\Omega$ the relation to $8$
to make a complete character: either $1\mathbin{\textit{and}}3,8$ or $5\mathbin{\textit{and}}7,8$ when $M\equiv2\ (\mathrm{mod.}\ 8)$,
and either $1\mathbin{\textit{and}}7,8$ or $3\mathbin{\textit{and}}5,8$ when $M\equiv6\ (\mathrm{mod.}\ 8)$. In the first case the
character $\Omega;\ 1\mathbin{\textit{and}}3,\allowbreak 8$ clearly belongs to $P$, and so $\Omega;\ 5\mathbin{\textit{and}}7,\allowbreak 8$ to
$Q$. Thus a negative properly primitive genus will
\SourceLeaf{345}
correspond to it. In the second case, the same argument gives one genus
in the negative properly primitive order whose forms have the prescribed
property, namely the one whose character is $\Omega;\ 3\mathbin{\textit{and}}5,\allowbreak 8$.

It follows that primitive negative forms of determinant $-M$ with
characteristic number $1$ exist when $M$ is congruent to one
of the numbers $1$, $2$, $3$, $5$, $6$ modulo
$8$, and always in just one genus, which will be improper when
$M\equiv3$. There are no such forms at all when $M\equiv0,\allowbreak \ 4\text{ or }7\ (\mathrm{mod.}\ 8)$. Further, if
$(-a,-b,-c)$ is a primitive negative form with characteristic number
$+1$, clearly $(a,b,c)$ is a primitive positive form with characteristic
number $-1$. So, in the first five cases (when $M\equiv1,2,3,5,6$), there is
one primitive positive genus whose forms have characteristic number
$-1$, and it is \textit{improper} for $M\equiv3$. In the remaining
three cases (when $M\equiv0,4,7$) there can be no such positive forms at all.

\clearpage
%% ---- begin sections/fifth_section_289_291.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{289}
From the general theory given in Article 282, we obtain the following
results on proper representations of binary forms by the ternary form $xx+yy+zz=f$.

I.\ A binary form $\varphi$ cannot be properly represented by $f$
unless it is a primitive positive form and $-1$ (that is, the determinant
of the form $f$) is its characteristic number. So, for a positive
determinant, and also for a negative determinant $-M$ when $M$ is
either divisible by $4$ or of the form $8n+7$, there are no binary
forms properly representable by $f$.

II.\ But if $\varphi=(p,q,r)$ is a primitive positive form of determinant $-M$,
and $-1$ is a characteristic number of the form $\varphi$, and therefore
also of its opposite $(p,-q,r)$, there will be proper representations of
the form $\varphi$ by $f$ belonging to any given value of the expression
$\surd{}-(p,-q,r)$. For all coefficients of the ternary form $g$ of determinant
$-1$ (Article 283) will necessarily be integers, and $g$ will be
a definite form, so it is certainly equivalent to $f$ (Article 285, I).

III.\ By Article 283, III, the number of all representations belonging
to the same value of the expression $\surd{}-(p,-q,r)$ is, in every case except
$M=1$ and $M=2$, as large as the number of transformations of the
form $f$ into $g$, and so, by Article 285, $=48$. The same
article shows that, given one representation belonging to a given value,
we derive the other $47$ from it by permuting the values of $x$,
$y$, $z$
\SourceLeaf{346}
among themselves and reversing their signs in every possible way.
So all $48$ representations give \textit{a single} decomposition of
the form $\varphi$ into three squares, if we consider only the squares
themselves, without regard to their order or the signs of their roots.

IV.\ Let the number of all distinct odd primes dividing $M$ be
$=\mu$. It follows without difficulty from Article 233 that the number
of all distinct values of the expression $\surd{}-(p,\allowbreak -q,\allowbreak r)(\mathrm{mod.}\ M)$ will be $=2^\mu$. By
Article 283, we need consider only half of these (when $M>2$).
So the number of all proper representations of the form $\varphi$ by
$f$ will be $=48\,\allowbreak  .\,\allowbreak  2^{\mu-1}=3\,\allowbreak  .\,\allowbreak  2^{\mu+3}$, while the number of distinct decompositions
into three squares will be $=2^{\mu-1}$.

\textit{Example.} Let $\varphi=19tt+6tu+41uu$, so $M=770$. Here we must consider the
following four values of the expression $\surd{}-(19,\allowbreak -3,\allowbreak 41)(\mathrm{mod.}\ 770)$ (Article 283): $(39,237)$,
$(171,-27)$, $(269,-83)$, $(291,-127)$. To find the representations belonging to the
value $(39,237)$, we first obtain the ternary form $\left(\begin{smallmatrix}19,&41,&2\\3,&6,&3\end{smallmatrix}\right)=g$. By the rules
of Articles 272, 275, we find that $f$ goes into it by the substitution
$\left\{\begin{smallmatrix}1,&-6,&-0\\-3,&-2,&-1\\-3,&-1,&-1\end{smallmatrix}\right\}$, which gives the following representation of the form $\varphi$
by $f$:
\[
x=t-6u,\quad y=-3t-2u.\quad z=-3t-u
\]
For brevity, we do not write out the other $47$ representations
belonging to the same value, which arise by permuting these values and
reversing their signs. All $48$ representations give the same
decomposition of the form $\varphi$ into the three squares
\[
tt-12tu+36uu,\quad 9tt+12tu+4uu,\quad 9tt+6tu+uu
\]

In exactly the same way, the value $(171,-27)$ gives the decomposition into
the squares $(3t+5u)^2$, $(3t-4u)^2$, $tt$; the value $(269,-83)$ gives $(t+6u)^2+(3t+u)^2+(3t-2u)^2$;
and finally the value $(291,-127)$ gives $(t+3u)^2+(3t+4u)^2+(3t-4u)^2$. Each of these decompositions
is equivalent to $48$ representations. --- Besides these $192$
representations, or four decompositions, there will be no others, since
$770$ is divisible by no square, so improper representations cannot exist.

\SourceLeaf{347}
\Needspace{8\baselineskip}
\Article{290}
We will briefly discuss separately the forms of determinants $-1$
and $-2$, which were subject to certain exceptions. We first make
the general observation that, if $\varphi$, $\varphi^{\prime}$ are any equivalent
binary forms, and $(\Theta)$ is a given transformation of the former into
the latter, combining any representation of the form $\varphi$ by some
ternary form $f$ with the substitution $(\Theta)$ gives a representation
of the form $\varphi^{\prime}$ by $f$. Further, proper representations of
$\varphi$ give proper representations of $\varphi^{\prime}$ in this way; distinct
ones give distinct ones, and all of them give all of them. All this is
very easily checked by calculation. So either of the forms $\varphi$,
$\varphi^{\prime}$ can be represented by $f$ in as many ways as the other.

I.\ First let $\varphi=tt+uu$, and let $\varphi^{\prime}$ be any other positive binary
form of determinant $-1$, to which $\varphi$ will therefore be
equivalent. Let $\varphi$ go into $\varphi^{\prime}$ by the substitution $t=\alpha t^{\prime}+\beta u^{\prime}$,
$u=\gamma t^{\prime}+\delta u^{\prime}$. The form $\varphi$ is represented by the ternary form $f=zz+yy+zz$
by setting $x=t$, $y=u$, $z=0$. Permuting $x,y,z$ gives
\textit{six} representations, and changing the signs of $t$,
$u$ gives four from each, making $24$ distinct representations
in all. A single decomposition into three squares is equivalent to
these, and it is easy to see that there can be no other representations.
It follows that the form $\varphi^{\prime}$, too, can be decomposed into three
squares in only one way, namely $(\alpha t^{\prime}+\beta u^{\prime})^2$, $(\gamma t^{\prime}+\delta u^{\prime})^2$ and $0$.
This decomposition is equivalent to $24$ representations.

II.\ Let $\varphi=tt+2uu$, and let $\varphi^{\prime}$ be any other positive binary
form of determinant $-2$, into which $\varphi$ goes by the substitution
$t=\alpha t^{\prime}+\beta u^{\prime}$, $u=\gamma t^{\prime}+\delta u^{\prime}$. We then conclude, as in the preceding case, that
$\varphi$, and therefore also $\varphi^{\prime}$, can be decomposed into three
squares in only one way: $\varphi$ into $tt+uu+uu$, and $\varphi^{\prime}$ into
$(\alpha t^{\prime}+\beta u^{\prime})^2+(\gamma t^{\prime}+\delta u^{\prime})^2+(\gamma t^{\prime}+\delta u^{\prime})^2$. It is easy to see that such a decomposition is equivalent
to $24$ representations.

It follows that binary forms of determinants $-1$ and $-2$
agree completely with other binary forms as to the number of their
representations by the ternary form $xx+yy+zz$. For in both cases
$\mu=0$, and the formula given in IV of the preceding article does
indeed give $24$ representations. The reason is that the two
exceptions affecting these forms compensate for each other.

For brevity, we omit the application to the form $xx+yy+zz$ of the general
theory of improper representations developed in Article 284.

\SourceLeaf{348}
\Needspace{8\baselineskip}
\Article{291}
By Article 281, the problem of finding all proper representations of
a given positive \textit{number} $M$ by the form $xx+yy+zz$ first
reduces to finding the proper representations of the number $-M$
by the form $-xx-yy-zz=f$. By the rules of Article 280, these are obtained
as follows.

I.\ Find all classes of binary forms of determinant $-M$ whose
forms can be properly represented by $XX+YY+ZZ=F$ (the ternary form whose
adjoint is $f$). When $M\equiv0,\allowbreak \ 4\text{ or }7\ (\mathrm{mod.}\ 8)$, Article 288 shows that there are
no such classes, so $M$ cannot be decomposed into three squares
having no common divisor\HistoricalNote{*)}{This impossibility also
follows from the fact that the sum of three odd squares is necessarily
$\equiv3\ (\mathrm{mod.}\ 8)$; the sum of two odd squares and one even square is either
$\equiv2$ or $\equiv6$; the sum of one odd square and two even squares
is either $\equiv1$ or $\equiv5$; and finally the sum of three even
squares is either $\equiv0$ or $\equiv4$. But in the last case the
representation is clearly improper.}. But when $M\equiv1,\ 2,\ 5\text{ or }6$, there will
be a positive properly primitive genus, and when $M\equiv3$, an improperly
primitive genus, containing all those classes. Let $k$ denote
the number of these classes.

II.\ Now choose $k$ forms at will from these classes, one from
each, and call them $\varphi$, $\varphi^{\prime}$, $\varphi^{\prime\prime}$, and so on. Find all
proper representations of all of them by $F$. Their number will
therefore be $3\, .\, 2^{\mu+3}k=K$, where $\mu$ denotes the number of (odd)
prime factors of $M$. Finally, from any such representation, as
\[
X=mt+nu,\quad Y=m^{\prime}t+n^{\prime}u,\quad Z=m^{\prime\prime}t+n^{\prime\prime}u
\]
derive the following representation of $M$ by $xx+yy+zz$:
\[
x=m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime},\quad y=m^{\prime\prime}n-mn^{\prime\prime},\quad z=mn^{\prime}-m^{\prime}n
\]
The collection of these $K$ representations, which we denote by
$\Omega$, will necessarily contain all representations of $M$.

III.\ So we only need to ask whether \textit{identical} representations
can occur in $\Omega$. Article 280, III already shows that representations
in $\Omega$ derived from different forms, \textit{for example} from
$\varphi$ and $\varphi^{\prime}$, must be
\SourceLeaf{349}
distinct. So the only remaining question is whether distinct representations
of the same form, \textit{for example} $\varphi$, by $F$ can give
identical representations of the number $M$ by $xx+yy+zz$. It is
immediately clear that, if the representations of $\varphi$ include
\[
X=mt+nu,\quad Y=m^{\prime}t+n^{\prime}u,\quad Z=m^{\prime\prime}t+n^{\prime\prime}u\quad\ldots\ (r)
\]
they also include
\[
X=-mt-nu,\quad Y=-m^{\prime}t-n^{\prime}u,\quad Z=-m^{\prime\prime}t-n^{\prime\prime}u\quad\ldots\ (r^{\prime})
\]
and that both give the same representation of $M$, which we
denote by $(R)$. So let us examine whether this same $(R)$ can
also follow from other representations of the form $\varphi$. From
Article 280, III, on setting $\chi=\varphi$ there, we readily deduce that,
if all proper transformations of the form $\varphi$ into itself are
given by
\[
t=\alpha t+\beta u,\quad u=\gamma t+\delta u
\]
then all representations of the form $\varphi$ from which $R$
follows will be expressed by
\[
\begin{aligned}
x&=(\alpha m+\gamma n)t+(\beta m+\delta n)u\\
y&=(\alpha m^{\prime}+\gamma n^{\prime})t+(\beta m^{\prime}+\delta n^{\prime})u\\
z&=(\alpha m^{\prime\prime}+\gamma n^{\prime\prime})t+(\beta m^{\prime\prime}+\delta n^{\prime\prime})u
\end{aligned}
\]
But the theory of transformations of binary forms of negative determinant
developed in Article 179 shows that, in every case except $M=1$
and $M=3$, there are only two proper transformations of the form
$\varphi$ into itself: $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta=1,\allowbreak 0,\allowbreak 0,\allowbreak 1$ and $=-1,0,0,-1$, respectively. (Since
$\varphi$ is a primitive form, what was denoted by $m$ in Article
179 will be either $1$ or $2$, so, apart from the exceptional
cases, $(1)$ certainly applies there.) Thus $(R)$ can arise
only from $r$, $r^{\prime}$, so every proper representation of the
number $M$ occurs twice, and no more, in $\Omega$. The number
of all distinct proper representations of $M$ will therefore
be $\tfrac{1}{2}K=3\,\allowbreak  .\,\allowbreak  2^{\mu+2}k$.

As for the exceptional cases, Article 179 gives the number of proper
transformations of the form $\varphi$ into itself as $4$ for $M=1$, and
$6$ for $M=3$. And it is easily confirmed that the numbers
of proper representations of the numbers $1$, $3$ are
$\tfrac{1}{4}K$, $\tfrac{1}{6}K$, respectively. For each number can be decomposed
into three
\SourceLeaf{350}
squares in only one way: $1$ into $1+0+0$, and $3$ into
$1+1+1$. The decomposition of $1$ gives six distinct representations,
and that of $3$ gives eight. But $K$ is $=24$ for $M=1$
(where $\mu=0$, $k=1$), and $=48$ for $M=3$ (where $\mu=1$,
$k=1$).

Further, let $h$ denote the number of classes in the principal
genus, which by Article 252 equals the number of classes in any other
properly primitive genus. We observe that $k=h$ for $M\equiv1,\allowbreak \ 2,\allowbreak \ 5\text{ or }6\ (\mathrm{mod.}\ 8)$, but
$k=\tfrac{1}{3}h$ for $M\equiv3\ (\mathrm{mod.}\ 8)$, with the single exception of $M=3$, where
$k=h=1$. So, for numbers of the form $8n+3$, the number of representations
is \textit{in general} $=2^{\mu+2}h$, since for the number $3$ the two
exceptions compensate for each other.

\clearpage
%% ---- begin sections/fifth_section_292_293.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{292}
We distinguish decompositions of numbers into three squares (as we did
above for binary forms) from representations by the form $xx+yy+zz$ by
considering only the sizes of the squares in the former, but also their
order and the signs of their roots in the latter. So we regard the
representations $x=a$, $y=b$, $z=c$ and $x=a^{\prime}$, $y=b^{\prime}$, $z=c^{\prime}$ as
distinct unless $a=a^{\prime}$, $b=b^{\prime}$, $c=c^{\prime}$ all hold. But we regard the
decompositions into $aa+bb+cc$ and into $a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime}$ as one if these squares
are equal to those without regard to order. It follows that

I.\ A decomposition of the number $M$ into the squares $aa+bb+cc$
is equivalent to $48$ representations if none is $=0$ and
all are unequal; but to $24$ if \textit{either} one is $=0$
and the others unequal, \textit{or} none is $=0$ and two are equal.
If, however, in a decomposition of a given number into three squares,
two of them are $=0$, \textit{or} one is $=0$ and the others
equal, \textit{or} all are equal, it will be equivalent to $6$,
\textit{or} $12$, \textit{or} $8$ representations, respectively.
But these can occur only in the exceptional cases $M=1$, $2$,
$3$, respectively, since the representations must be proper.
Excluding these, let the number of all decompositions of the number
$M$ into three squares (without a common divisor) be $E$,
and suppose that among them there are $e$ with one square $0$
and $e^{\prime}$ with two equal squares. The former can also be regarded
as decompositions into two squares, and the latter as decompositions
into a square and twice a square. Then the number of all proper
representations of the number $M$ by $xx+yy+zz$ will be
\[
=24(e+e^{\prime})+48(E-e-e^{\prime})=48E-24(e+e^{\prime})
\]
\SourceLeaf{351}
But from the theory of binary forms we readily deduce that $e$
will be either $=0$ or $=2^{\mu-1}$, according as $-1$ is a quadratic
nonresidue or residue of $M$, and also $e^{\prime}=0$ or $=2^{\mu-1}$, according
as $-2$ is a nonresidue or residue of $M$. Here $\mu$ denotes
the number of (odd) prime factors of $M$ (see Article 182; we
omit a fuller account here). It follows readily that
\[
\begin{aligned}
E&=2^{\mu-2}k,&&\text{if both $-1$ and $-2$ are $N.R.$ of $M$;}\\
E&=2^{\mu-2}(k+2),&&\text{if both numbers are residues; finally}\\
E&=2^{\mu-2}(k+1),&&\text{if one is a residue and the other a nonresidue.}
\end{aligned}
\]
In the excluded cases $M=1$ and $M=2$, this formula would give
$E=\tfrac{3}{4}$, whereas it should be $E=1$. But for $M=3$ it correctly
gives $E=1$, the exceptions compensating for each other.

So, if $M$ is a prime, $\mu=1$, and therefore $E=\tfrac{1}{2}(k+2)$ when
$M\equiv1\ (\mathrm{mod.}\ 8)$; $E=\tfrac{1}{2}(k+1)$ when $M\equiv3$ or $\equiv5$. These special theorems
were discovered by induction by the distinguished Le Gendre and given
in his excellent paper, already cited several times, \textit{Hist.
de l'Ac. de Paris} 1785, p.\ 530 ff., though in a somewhat different
form. This is mainly because he did not distinguish proper from
improper equivalence, and so combined opposite classes.

II.\ To find all decompositions of the number $M$ into three
squares (without a common divisor), we do not need to find all proper
representations of all the forms $\varphi$, $\varphi^{\prime}$, $\varphi^{\prime\prime}$. First,
it is easy to confirm that all $(48)$ representations of the form
$\varphi$ belonging to the same value of the expression $\surd{}-(p,-q,r)$ (setting
$\varphi=(p,q,r)$) give the same decomposition of the number $M$. So it
is enough to have one of them, or, what comes to the same thing, only
to write down all distinct decompositions\HistoricalNote{*)}{We must
always understand \textit{proper}, if we choose to transfer this
term from representations to decompositions.} of the form $\varphi$
into three squares; and likewise for the others $\varphi^{\prime}$, $\varphi^{\prime\prime}$,
and so on. Next, if $\varphi$ belongs to a nonambiguous class, we may
entirely omit the form chosen from the opposite class; in other words,
it is enough to consider just one of two opposite classes. For the
choice of a form from each class is completely arbitrary. Suppose
that from the class opposite to the one containing $\varphi$ we choose
the form opposite to $\varphi$, and let it be $=\varphi^{\prime}$. Then we readily
see that, if
\SourceLeaf{352}
the proper decompositions of the form \(\varphi\) are expressed generally by
\[
(gt+hu)^2+(g^{\prime}t+h^{\prime}u)^2+(g^{\prime\prime}t+h^{\prime\prime}u)^2
\]
all decompositions of the form \(\varphi^{\prime}\) will be expressed by
\[
(gt-hu)^2+(g^{\prime}t-h^{\prime}u)^2+(g^{\prime\prime}t-h^{\prime\prime}u)^2
\]
and that these give the same decompositions of the number \(M\)
as the former. Finally, if \(\varphi\) is a form in an ambiguous class,
but is neither in the principal class nor equivalent to the form
\((2,0,\frac12 M)\) or \((2,1,\frac12(M+1))\) (according as \(M\) is even or odd),
we may omit half the values of the expression \(\surd-(p,-q,r)\). For brevity,
however, we do not discuss this shortcut further here. --- We can
also use these same shortcuts when all proper representations of
\(M\) by \(xx+yy+zz\) are wanted, since these are very easily obtained
from the decompositions.

As an example, we will find all decompositions of the number \(770\)
into three squares. Here \(\mu=3\), \(e=e^{\prime}=0\), and therefore \(E=2k\).
Classifying the positive binary forms of determinant \(-770\) gives
the number of positive classes as \(=32\). We omit this classification
for brevity, since anyone can easily construct it by the method of
Article 231. All these classes are properly primitive and distributed
among \(8\) genera, so that \(k=4\), and therefore \(E=8\). The
genus whose characteristic number is \(-1\) must clearly have the
particular characters with respect to the numbers \(5,7,11\) given by
\(R5;\ N7;\ N11\).
From Article 263, we readily conclude that its character with respect
to the number \(8\) must be \(1\text{ and }3,\ 8\). Now in the genus with character
\(1\text{ and }3,\ 8;\ R5;\ N7;\ N11\) there are four classes, as whose representatives we choose
the forms \((6,2,129)\), \((6,-2,129)\), \((19,3,41)\), \(19,-3,41)\). But we discard the
second and fourth classes, as they are opposite to the first and third.
We have already given four decompositions of the form \((19,3,41)\) in
Article 289. These give decompositions of the number \(770\) into
\(9+361+400\), \(16+25+729\), \(81+400+289\), \(576+169+25\). In the same way we find four
decompositions of the form \(6tt+4tu+129uu\) into
\[
\begin{gathered}
(t-8u)^2+(2t+u)^2+(t+8u)^2,\\
(t-10u)^2+(2t+5u)^2+(t+2u)^2\\
(2t-5u)^2+(t+10u)^2+(t+2u)^2,\\
(2t+7u)^2+(t-8u)^2+(t-4u)^2
\end{gathered}
\]
\SourceLeaf{353}
arising, respectively, from the following values of the expression
\(\surd-(6,-2,129)\): \((48,369)\), \((62,-149)\), \((92,-159)\), \((202,61)\). These give decompositions
of the number \(770\) into \(225+256+289\), \(1+144+625\), \(64+81+625\), \(16+225+529\).
Besides these eight decompositions there are no others.

What concerns decompositions of numbers into three squares having
common divisors follows so easily from the general theory of Article
281 that there is no need to spend time on it.

\Needspace{8\baselineskip}
\begin{center}\textit{Proof of Fermat's theorems that every integer can be decomposed into three triangular numbers or four squares.}\end{center}
\Article{293}
The preceding investigations also give a proof of the famous theorem
that \textit{every positive integer can be decomposed into three
triangular numbers}, discovered long ago by Fermat, but for which a
rigorous proof had been missing until now. Clearly any decomposition
of the number \(M\) into triangular numbers
\[
\tfrac12 x(x+1)+\tfrac12 y(y+1)+\tfrac12 z(z+1)
\]
gives a decomposition of the number \(8M+3\) into three odd squares
\[
(2x+1)^2+(2y+1)^2+(2z+1)^2
\]
and conversely. But by the preceding theory every positive integer
\(8M+3\) can be resolved into three squares, which must be odd (see
the note to Article 291). The number of such resolutions depends
both on the number of prime factors of \(8M+3\) and on the number
of classes into which the binary forms of determinant \(-(8M+3)\) are
distributed. There will be just as many decompositions of the number
\(M\) into three triangular numbers. We assume, however, that
\(\frac12 x(x+1)\) is regarded as a triangular number for any integer value
of \(x\). If one preferred to exclude zero, the theorem would
have to be changed to this: Every positive integer is either itself
a triangular number or can be resolved into two or three triangular
numbers. A similar change would be needed in the following theorem
if one preferred to exclude zero from the squares.

The same principles prove another theorem of Fermat: \textit{every
positive integer can be decomposed into four squares.} Subtract
any square (smaller than the number) from a number of the form
\(4n+2\), an even square from a number of the form
\SourceLeaf{354}
\(4n+1\), or an odd square from a number of the form \(4n+3\). In
all these cases the remainder can be resolved into three squares,
and so the given number into four. Finally, a number of the form
\(4n\) can be expressed as \(4^{\mu}N\), where \(N\) belongs to
one of the preceding three forms. Resolving \(N\) into four
squares also resolves \(4^{\mu}N\). From a number of the form \(8n+3\)
we can also subtract a square whose root is divisible by four; from
a number of the form \(8n+7\), a square whose root is twice an odd
number; and from a number of the form \(8n+4\), an odd square.
The remainder can then be resolved into three squares. This theorem
had already been proved by the distinguished La Grange, \textit{Nouv.
Mém. de l'Ac. de Berlin} 1770, p.\ 123. His proof, entirely different
from ours, was explained more fully by the distinguished Euler in
\textit{Actis Ac. Petr. Vol.}\ II, p.\ 48. --- Other theorems of Fermat,
which form a kind of continuation of these, stating that every integer
can be resolved into five pentagonal numbers, six hexagonal numbers,
seven heptagonal numbers, \textit{and so on}, still lack a proof
and seem to require deeper principles.

\clearpage
%% ---- begin sections/fifth_section_294_296.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}
\begin{center}\textit{Solution of the equation \(axx+byy+czz=0\).}\end{center}
\Article{294}
\textsc{Theorem.} \textit{Let \(a,b,c\) be pairwise coprime numbers, none
of which is \(=0\) or divisible by a square. The equation}
\[
axx+byy+czz=0\ldots(\Omega)
\]
\textit{will have no integer solution (apart from \(x=y=z=0\), which we
disregard) unless \(-bc,-ac,-ab\) are quadratic residues of \(a,b,c\), respectively,
and these numbers do not all have the same sign. But when these four
conditions hold, \((\Omega)\) will be solvable in integers.}

\textit{Proof.} If \((\Omega)\) is solvable in integers at all, it can also
be solved by values of \(x,y,z\) having no common divisor. For any values
satisfying the equation \(\Omega\) still satisfy it when divided by their
greatest common divisor. Now suppose \(app+bqq+crr=0\) and that \(p,q,r\) have
no common divisor. They will then also be pairwise coprime. For if
\(q,r\) had a common divisor \(\mu\), this would be coprime to \(p\),
but \(\mu\mu\) would divide \(app\), and therefore also \(a\), contrary
to the hypothesis. Likewise, \(p,r;\ p,q\) will be pairwise coprime. So
\(-app\) is represented by the binary form \(byy+czz\),
\SourceLeaf{355}
on assigning to \(y,z\) the coprime values \(q,r\). Its determinant
\(-bc\) will therefore be a quadratic residue of \(app\), and hence
also of \(a\) (Article 154). In the same way, \(-acRb,-abRc\). That \((\Omega)\)
cannot have a solution if \(a,b,c\) all have the same sign is so obvious
that it needs no explanation.

We will arrange the proof of the converse, which forms the second
part of the theorem, as follows. \textit{First}, we show how to find
a ternary form equivalent to \(\left(\begin{smallmatrix}a,b,c\\0,0,0\end{smallmatrix}\right)\ldots f\) whose coefficients \(2,3,4\) are
divisible by \(abc\). \textit{Second}, from this we will derive a
solution of the equation \((\Omega)\).

I.\ Find three integers \(A,B,C\) having no common divisor and such
that \(A\) is coprime to \(b\) and \(c\); \(B\) to \(a\)
and \(c\); \(C\) to \(a\) and \(b\); while \(aAA+bBB+cCC\) is
divisible by \(abc\). This is done as follows. Let \(\mathfrak A,\mathfrak B,\mathfrak C\) be values
of the expressions \(\surd-bc\pmod a\), \(\surd-ac\pmod b\), \(\surd-ab\pmod c\), respectively. They
will necessarily be coprime to \(a,b,c\), respectively. Choose three
integers \(\mathfrak a,\mathfrak b,\mathfrak c\) completely at will, provided they are coprime to
\(a,b,c\), respectively (\textit{for example}, all \(=1\)), and determine
\(A,B,C\) so that
\[
\begin{aligned}
A&\equiv\mathfrak b c\pmod b&&\text{and }\equiv\mathfrak c\mathfrak C\pmod c\\
B&\equiv\mathfrak c a\pmod c&&\text{and }\equiv\mathfrak a\mathfrak A\pmod a\\
C&\equiv\mathfrak a b\pmod a&&\text{and }\equiv\mathfrak b\mathfrak B\pmod b
\end{aligned}
\]
Then
\[
\begin{aligned}
aAA+bBB+cCC&\equiv\mathfrak a\mathfrak a(b\mathfrak A\mathfrak A+cbb)\\
&\equiv\mathfrak a\mathfrak a(b\mathfrak A\mathfrak A-\mathfrak A\mathfrak A b)\equiv0\pmod a
\end{aligned}
\]
so it will be divisible by \(a\), and likewise by \(b,c\), and
therefore also by \(abc\). Further, \(A\) is clearly necessarily
coprime to \(b\) and \(c\); \(B\) to \(a\) and \(c\);
\(C\) to \(a\) and \(b\). But if these values of \(A,B,C\) have
a (greatest) common divisor \(\mu\), this will clearly be coprime
to \(a,b,c\), and so to \(abc\). Dividing those values by \(\mu\)
therefore gives new ones with no common divisor, still making
\(aAA+bBB+cCC\) divisible by \(abc\), and so satisfying all the conditions.

II.\ With \(A,B,C\) determined in this way, \(Aa,Bb,Cc\) will also have
no common divisor. For if they had a common divisor \(\mu\), it
would necessarily be coprime to \(a\) (since the latter is coprime
to both \(Bb\) and \(Cc\)), and similarly to
\SourceLeaf{356}
\(b\) and \(c\). So \(\mu\) would also have to divide \(A,B,C\),
contrary to the hypothesis. We can therefore find integers \(\alpha,\beta,\gamma\)
such that \(\alpha Aa+\beta Bb+\gamma Cc=1\). Find, further, six integers \(\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime}\) such that
\[
\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime}=Aa,\quad
\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime}=Bb,\quad
\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime}=Cc
\]
Now let \(f\) go by the substitution
\[
\begin{array}{ccc}
\alpha,&\alpha^{\prime},&\alpha^{\prime\prime}\\
\beta,&\beta^{\prime},&\beta^{\prime\prime}\\
\gamma,&\gamma^{\prime},&\gamma^{\prime\prime}
\end{array}
\]
into \(\left(\begin{smallmatrix}m,m^{\prime},m^{\prime\prime}\\n,n^{\prime},n^{\prime\prime}\end{smallmatrix}\right)=g\) (which will be equivalent to \(f\)). I say that
\(m^{\prime},m^{\prime\prime},n\) will be divisible by \(abc\). For set
\[
\begin{aligned}
\beta^{\prime\prime}\gamma-\gamma^{\prime\prime}\beta&=A^{\prime},&\gamma^{\prime\prime}\alpha-\alpha^{\prime\prime}\gamma&=B^{\prime},&\alpha^{\prime\prime}\beta-\beta^{\prime\prime}\alpha&=C^{\prime}\\
\beta\gamma^{\prime}-\gamma\beta^{\prime}&=A^{\prime\prime},&\gamma\alpha^{\prime}-\alpha\gamma^{\prime}&=B^{\prime\prime},&\alpha\beta^{\prime}-\beta\alpha^{\prime}&=C^{\prime\prime}
\end{aligned}
\]
and we have
\[
\begin{aligned}
\alpha^{\prime}&=B^{\prime\prime}Cc-C^{\prime\prime}Bb,&\beta^{\prime}&=C^{\prime\prime}Aa-A^{\prime\prime}Cc,&\gamma^{\prime}&=A^{\prime\prime}Bb-B^{\prime\prime}Aa\\
\alpha^{\prime\prime}&=C^{\prime}Bb-B^{\prime}Cc,&\beta^{\prime\prime}&=A^{\prime}Cc-C^{\prime}Aa,&\gamma^{\prime\prime}&=B^{\prime}Aa-A^{\prime}Bb
\end{aligned}
\]
Substituting these values into the equations
\[
\begin{aligned}
m^{\prime}&=a\alpha^{\prime}\alpha^{\prime}+b\beta^{\prime}\beta^{\prime}+c\gamma^{\prime}\gamma^{\prime}\\
m^{\prime\prime}&=a\alpha^{\prime\prime}\alpha^{\prime\prime}+b\beta^{\prime\prime}\beta^{\prime\prime}+c\gamma^{\prime\prime}\gamma^{\prime\prime}\\
n&=a\alpha^{\prime}\alpha^{\prime\prime}+b\beta^{\prime}\beta^{\prime\prime}+c\gamma^{\prime}\gamma^{\prime\prime}
\end{aligned}
\]
gives, modulo \(a\),
\[
\begin{aligned}
m^{\prime}&\equiv bcA^{\prime\prime}A^{\prime\prime}(BBb+CCc)\equiv0\\
m^{\prime\prime}&\equiv bcA^{\prime}A^{\prime}(BBb+CCc)\equiv0\\
n&\equiv bcA^{\prime}A^{\prime\prime}(BBb+CCc)\equiv0
\end{aligned}
\]
that is, \(m^{\prime},m^{\prime\prime},n\) will be divisible by \(a\). In the same way,
these numbers are found to be divisible by \(b,c\), and therefore
also by \(abc\), as claimed.
\SourceLeaf{357}
\par
III.\ For convenience, write the determinant of the forms \(f,g\)
as \(-abc=d\), and set
\[
md=M,\quad m^{\prime}=M^{\prime}d,\quad m^{\prime\prime}=M^{\prime\prime}d,\quad n=Nd,\quad n^{\prime}=N^{\prime},\quad n^{\prime\prime}=N^{\prime\prime}
\]
Clearly \(f\) goes by the substitution \((S)\)
\[
\begin{array}{ccc}
\alpha d,&\alpha^{\prime},&\alpha^{\prime\prime}\\
\beta d,&\beta^{\prime},&\beta^{\prime\prime}\\
\gamma d,&\gamma^{\prime},&\gamma^{\prime\prime}
\end{array}
\]
into the ternary form \(\left(\begin{smallmatrix}Md,M^{\prime}d,M^{\prime\prime}d\\Nd,N^{\prime}d,N^{\prime\prime}d\end{smallmatrix}\right)=g^{\prime}\) of determinant \(d^3\), which will
therefore be contained under \(f\). I now say that this form
\(g^{\prime}\) is necessarily equivalent to \(\left(\begin{smallmatrix}d,0,0\\d,0,0\end{smallmatrix}\right)=g^{\prime\prime}\). For \(\left(\begin{smallmatrix}M,M^{\prime},M^{\prime\prime}\\N,N^{\prime},N^{\prime\prime}\end{smallmatrix}\right)=g^{\prime\prime\prime}\) is
clearly a ternary form of determinant \(1\). Further, since by
the hypothesis \(a,b,c\) do not all have the same sign, \(f\)
will be an indefinite form, from which it follows readily that
\(g^{\prime}\) and \(g^{\prime\prime\prime}\) must also be indefinite. So \(g^{\prime\prime\prime}\) will
be equivalent to the form \(\left(\begin{smallmatrix}1,0,0\\1,0,0\end{smallmatrix}\right)\) (Article 277), and we can find
a transformation \((S^{\prime})\) of the former into the latter. But clearly
\((S^{\prime})\) takes the form \(g^{\prime}\) into \(g^{\prime\prime}\). Thus \(g^{\prime\prime}\), too,
will be contained under \(f\), and combining the substitutions
\((S),(S^{\prime})\) gives a transformation of the form \(f\) into \(g^{\prime\prime}\).
If this is
\[
\begin{array}{ccc}
\delta,&\delta^{\prime},&\delta^{\prime\prime}\\
\varepsilon,&\varepsilon^{\prime},&\varepsilon^{\prime\prime}\\
\zeta,&\zeta^{\prime},&\zeta^{\prime\prime}
\end{array}
\]
we clearly have two solutions of the equation \((\Omega)\), namely
\(x=\delta^{\prime},y=\varepsilon^{\prime},z=\zeta^{\prime}\) and \(x=\delta^{\prime\prime},y=\varepsilon^{\prime\prime},z=\zeta^{\prime\prime}\). Neither set of values can all be \(=0\),
since necessarily
\[
\delta\varepsilon^{\prime}\zeta^{\prime\prime}+\delta^{\prime}\varepsilon^{\prime\prime}\zeta+\delta^{\prime\prime}\varepsilon\zeta^{\prime}-\delta\varepsilon^{\prime\prime}\zeta^{\prime}-\delta^{\prime}\varepsilon\zeta^{\prime\prime}-\delta^{\prime\prime}\varepsilon^{\prime}\zeta=d.\quad\text{As required.}
\]

\emph{Example.} Let the given equation be \(7xx-15yy+23zz=0\), which is solvable
because \(345\,R\,7,-161\,R\,15,105\,R\,23\). Here the values of \(\mathfrak A,\mathfrak B,\mathfrak C\) are \(3,7,6\);
setting \(\mathfrak a=\mathfrak b=\mathfrak c=1\) gives \(A=98,B=-39,C=-8\). From this we obtain the substitution
\[
\left\{\begin{array}{rrr}3,&5,&22\\-1,&2,&-28\\8,&25,&-7\end{array}\right\}
\]
which takes \(f\) into \(\left(\begin{smallmatrix}1520,14490,-7245\\-2415,-1246,4735\end{smallmatrix}\right)=g\). This gives
\[
(S)=\left\{\begin{array}{rrr}7245,&5,&22\\-2415,&2,&-28\\19320,&25,&-7\end{array}\right\},\quad
g^{\prime\prime\prime}=\left(\begin{smallmatrix}3670800,6,-3\\-1,-1246,4735\end{smallmatrix}\right).
\]
\SourceLeaf{358}
The form \(g^{\prime\prime\prime}\) is found to go into \(\left(\begin{smallmatrix}1,0,0\\1,0,0\end{smallmatrix}\right)\) by the substitution
\[
\left\{\begin{array}{rrr}3,&5,&1\\-2440,&-4066,&-813\\-433,&-722,&-144\end{array}\right\}\ldots(S^{\prime})
\]
Combining this with \((S)\) gives \(\left\{\begin{smallmatrix}9,11.12\\-1,9,-9\\-9,4,3\end{smallmatrix}\right\}\), which takes \(f\)
into \(g^{\prime\prime}\). So we have two solutions of the given equation,
\(x=11,y=9,z=4\) and \(x=12,y=-9,z=3\). The latter becomes simpler on dividing the
values by the common divisor \(3\), giving \(x=4,y=-3,z=1\).

\Article{295}
The latter part of the theorem in the preceding article can also
be proved as follows. Find an integer \(h\) such that \(ah\equiv\mathfrak C\pmod c\)
(we use the symbols \(\mathfrak A,\mathfrak B,\mathfrak C\) in the same sense as in the preceding
article), and set \(ahh+b=ci\). It is then easy to see that \(i\)
is an integer and that the number \(-ab\) is the determinant of
the binary form \((ac,ah,i)\ldots\varphi\). This form certainly will not be positive
(since by the hypothesis \(a,b,c\) do not all have the same sign,
\(ab\) and \(ac\) cannot both be positive). Further, it will
have characteristic number \(-1\), which we prove synthetically
as follows. Determine integers \(e,e^{\prime}\) such that
\[
\begin{aligned}
e&\equiv0\pmod a\text{ and }\equiv\mathfrak B\pmod b;\\
ce^{\prime}&\equiv\mathfrak A\pmod a\text{ and }\equiv h\mathfrak B\pmod b
\end{aligned}
\]
Then \((e,e^{\prime})\) will be a value of the expression \(\surd-(ac,ah,i)\pmod{-ab}\). For modulo
\(a\) we have
\[
\begin{aligned}
ee&\equiv0\equiv-ac,\quad ee^{\prime}\equiv0\equiv-ah\\
cce^{\prime}e^{\prime}&\equiv\mathfrak A\mathfrak A\equiv-bc\equiv-cci\quad\text{so }e^{\prime}e^{\prime}\equiv-i
\end{aligned}
\]
and modulo \(b\) we have
\[
\begin{aligned}
ee&\equiv\mathfrak B\mathfrak B\equiv-ac,\quad cee^{\prime}\equiv h\mathfrak B\mathfrak B\equiv-ach\quad\text{so }ee^{\prime}\equiv-ah\\
cce^{\prime}e^{\prime}&\equiv hh\mathfrak B\mathfrak B\equiv-achh\equiv-cci\quad\text{so }e^{\prime}e^{\prime}\equiv-i
\end{aligned}
\]
These same three congruences, which hold for both moduli \(a,b\),
will also hold modulo \(ab\). From the theory of ternary forms
we readily conclude that \(\varphi\) can be represented by the form
\(\left(\begin{smallmatrix}-1,0,0\\1,0,0\end{smallmatrix}\right)\). So let
\[
actt+2ahtu+iuu=-(\alpha t+\beta u)^2+2(\gamma t+\delta u)(\varepsilon t+\zeta u)
\]
\SourceLeaf{359}
Multiplying by \(c\) gives
\[
a(ct+hu)^2+buu=-c(\alpha t+\beta u)^2+2c(\gamma t+\delta u)(\varepsilon t+\zeta u)
\]
It follows that, if \(t,u\) are assigned definite values making
either \(\gamma t+\delta u\) or \(\varepsilon t+\zeta u\) become \(=0\), we have a solution
of the equation \(\Omega\). It is therefore satisfied both by
\[
x=\delta c-\gamma h,\quad y=\gamma,\quad z=\alpha\delta-\beta\gamma
\]
and by
\[
x=\zeta c-\varepsilon h,\quad y=\varepsilon,\quad z=\alpha\zeta-\beta\varepsilon
\]
Neither set of values can all become \(=0\). For if \(\delta c-\gamma h=0,\gamma=0\),
we would also have \(\delta=0\) and \(\varphi=-(\alpha t+\beta u)^2\), giving \(ab=0\), contrary
to the hypothesis; and likewise for the other set. --- In our example
we find the form \(\varphi\) to be \((161,-63,24)\), the value of the expression
\(\surd-\varphi\pmod{105}=(7,-51)\), and the following representation of the form \(\varphi\) by
\(\left(\begin{smallmatrix}-1,0,0\\1,0,0\end{smallmatrix}\right)\):
\[
\varphi=-(13t-4u)^2+2(11t-4u)(15t-5u)
\]
This gives the solutions \(x=7,y=11,z=-8\); \(x=20,y=15,z=-5\), or, on dividing by
\(5\) and disregarding the sign of \(z\), \(x=4,y=3,z=1\).

Of these two methods for solving the equation \(\Omega\), the latter
has the advantage of usually working with smaller numbers. But the
former, which can also be shortened by various devices we pass over
here, seems more elegant, especially because the numbers \(a,b,c\)
are treated in exactly the same way and the calculation is unchanged
by any permutation of them. This is different in the second method,
where the calculation is usually most convenient if we take the
smallest of the three given numbers for \(a\) and the largest
for \(c\), as we did in our example.

\begin{center}\itshape On the method by which the distinguished Le Gendre treated the fundamental theorem.\end{center}
\Article{296}
The elegant theorem discussed in the preceding articles was first
discovered by the distinguished Le Gendre, \emph{Hist. de l'Ac. de
Paris} 1784, p.\ 507, and supplied with a beautiful proof, entirely
different from our two. At the same place this excellent geometer
also tried to derive from it a proof of propositions agreeing with
the fundamental theorem of
\SourceLeaf{360}
the preceding section. We have already said above, in Article 151,
that this proof seems to us unsuitable for that purpose. This is
therefore the place to set out this proof, which is very elegant
in itself, briefly and to give the reasons for our judgement. We
begin with the following observation: \emph{If the numbers \(a,b,c\)
are all \(\equiv1\pmod4\), the equation \(axx+byy+czz=0\ldots(\Omega)\) cannot be solvable.} For it
is very easy to see that, in this case, the value of \(axx+byy+czz\) must
be either \(\equiv1\), \(\equiv2\) or \(\equiv3\pmod4\), unless \(x,y,z\) are all
taken even. So, if \(\Omega\) were solvable, it could only be by even
values of \(x,y,z\), \emph{which is absurd}: any values satisfying
the equation \(\Omega\) still satisfy it when divided by their greatest
common divisor, which must give at least one odd value. The different
cases of the theorem to be proved now reduce to the following points.

I.\ Let \(p,q\) be primes of the form \(4n+3\) (positive and unequal).
We cannot have \(p\,R\,q,q\,R\,p\) simultaneously. For if this were possible,
setting \(1=a,-p=b,-q=c\) would clearly satisfy all conditions for the
solvability of the equation \(axx+byy+czz=0\) (Article 294). But by the preceding
observation it has no solution, so the supposition cannot hold.
Proposition 7 of Article 131 follows immediately.

II.\ If \(p\) is a prime of the form \(4n+1\) and \(q\) a prime
of the form \(4n+3\), we cannot have \(q\,R\,p,p\,N\,q\) simultaneously. Otherwise
we would have \(-p\,R\,q\), and the equation \(xx+pyy-qzz=0\) would be solvable,
whereas by the preceding observation it has no solution. Cases 4
and 5 of Article 131 follow from this.

III.\ If \(p,q\) are primes of the form \(4n+1\), we cannot have
\(p\,R\,q,q\,N\,p\) simultaneously. Take another prime \(r\) of the form
\(4n+3\) that is a residue of \(q\) and of which \(p\) is a
nonresidue. Then the cases just proved (II) give \(q\,R\,r,r\,N\,p\). So, if
\(p\,R\,q,q\,N\,p\), we would have \(qr\,R\,p,pr\,R\,q,pq\,N\,r\), and therefore \(-pq\,R\,r\). Thus the
equation \(pxx+qyy-rzz=0\) would be solvable, contrary to the preceding
observation; so the supposition cannot hold. Cases 1 and 2 of
Article 131 follow from this.

This case is handled more neatly as follows. Let \(r\) be a
prime of the form \(4n+3\) of which \(p\) is a nonresidue. Then
we also have \(r\,N\,p\), and so (assuming \(p\,R\,q,q\,N\,p\)) \(qr\,R\,p\). Further,
\(-p\,R\,q,-p\,R\,r\), and therefore also \(-p\,R\,qr\). So the equation \(xx+pyy-qrzz=0\)
would be solvable, contrary to the preceding observation. From
this, and so on.

IV.\ If \(p\) is a prime of the form \(4n+1\) and \(q\) a prime
of the form \(4n+3\),
\SourceLeaf{361}
we cannot have \(p\,R\,q,q\,N\,p\) simultaneously. Take an auxiliary prime
\(r\) of the form \(4n+1\) that is a nonresidue of both \(p,q\).
Then (by II) \(q\,N\,r\), and (by III) \(p\,N\,r\); hence \(pq\,R\,r\). So,
if \(p\,R\,q,q\,N\,p\), we would also have \(pr\,N\,q,-pr\,R\,q,qr\,R\,p\), and the equation \(pxx-qyy+rzz=0\)
would be solvable, \emph{which is absurd}. --- Cases 3 and 6 of
Article 131 follow from this.

V.\ Let \(p,q\) be primes of the form \(4n+3\). We cannot have
\(p\,N\,q,q\,N\,p\) simultaneously. For suppose this were possible, and take
an auxiliary prime \(r\) of the form \(4n+1\) that is a nonresidue
of both \(p,q\). We would have \(qr\,R\,p,pr\,R\,q\); further (by II), \(p\,N\,r,q\,N\,r\),
giving \(pq\,R\,r\) and \(-pq\,R\,r\). Thus the equation \(-pxx-qyy+rzz=0\) would be
possible, contrary to the preceding observation. Case 8 of Article
131 follows from this.

\clearpage
%% ---- begin sections/fifth_section_297.tex (inlined; the line after its last line continues the line that input it)
\Article{297}
Anyone looking more closely at the preceding proof will readily see
that cases I and II have been settled without anything to object to.
But the proofs of the other cases rely on the existence of auxiliary
numbers. Unless that existence is proved, the method clearly loses
all force. These assumptions may be so plausible that a less attentive
reader might think they need no proof, and they certainly raise the
theorem to be proved to the highest degree of \emph{probability};
still, if geometric rigor is wanted, they must not be admitted without
proof. As for the assumption in IV and V that there is a prime \(r\)
of the form \(4n+1\) that is a nonresidue of two other given primes
\(p,q\), Section IV readily shows that all numbers less than \(4pq\)
and coprime to it (there are \(2(p-1)(q-1)\) of them) divide equally into four
classes. One contains nonresidues of both \(p,q\); the other three,
residues of \(p\) and nonresidues of \(q\), nonresidues of \(p\)
and residues of \(q\), and residues of both \(p,q\). In each class,
half the numbers are of the form \(4n+1\) and half of the form \(4n+3\).
So among them there will be \(\frac14(p-1)(q-1)\) nonresidues of both \(p,q\)
of the form \(4n+1\). Call these \(g.g^{\prime},g^{\prime\prime}\), and so on, and let the
remaining \(\frac74(p-1)(q-1)\) numbers be \(h,h^{\prime},h^{\prime\prime}\), and so on. Clearly all numbers
contained in the forms \(4pqt+g,4pqt+g^{\prime},4pqt+g^{\prime\prime}\), and so on, \((G)\) will also be
nonresidues of \(p,q\) of the form \(4n+1\). To establish the assumption,
we therefore only need to prove that the forms \((G)\) certainly
contain \emph{prime numbers}. This already seems very plausible
in itself, since these forms, together with \(4pqt+h,4pqt+h^{\prime}\), and so on,
\SourceLeaf{362}
\((H)\), contain all numbers coprime to \(4pq\), and therefore
also all prime numbers (except \(2,p,q\)). There seems to be no reason
why the series of primes should not be equally distributed among
those forms, so that an eighth belong to \((G)\) and the rest to
\((H)\). Yet such reasoning clearly falls far short of geometric
rigor. The distinguished Le Gendre himself admits that it seems
quite difficult to prove the theorem that a form \(kt+l\), with
\(k,l\) given coprime numbers and \(t\) varying, certainly contains
primes. He briefly points to a method that might lead there. But
many preliminary investigations seem necessary to us before this
route, at least, could lead to a rigorous proof. — — As for the
other assumption (III, second method), that there is a prime \(r\)
of the form \(3n+3\) of which another given prime \(p\) of the form
\(4n+1\) is a nonresidue, the distinguished Le Gendre has added
nothing at all. We proved above (Article 129) that primes of which
\(p\) is a nonresidue certainly exist. But our method hardly seems
suited to showing the existence of such primes \textit{that are
also of the form} \(4n+3\), as is required here, though not in our
first proof. We can, however, readily prove the truth of this
assumption as follows. By Article 287 there is a positive genus
of binary forms of determinant \(-p\) with character \(3,4;\ Np\).
Let \((a,b,c)\) be such a form, with \(a\) odd, as we may assume.
Then \(a\) will be of the form \(4n+3\), and will either itself
be prime or at least have a prime factor \(r\) of the form \(4n+3\).
But \(-pRa\), and therefore also \(-pRr\), giving \(pNr\). Still,
we must carefully note that the propositions of Articles 263, 287
rely on the fundamental theorem. So it would be circular reasoning
to base any part of it on them. — — Finally, the assumption in
III of the first method is much more unsupported still, so there
is no need to add anything further about it here.

Let us add an observation on case V, which the preceding method
does not adequately prove, but which is readily settled by the
following argument. If we had \(pNq,qNp\) simultaneously there, then
\(-pRq,-qRp\), from which we readily derive that \(-1\) is a characteristic
number of the form \((p,0,q)\). So, by the theory of ternary forms,
this form can be represented by \(xx+yy+zz\). Let
\[ptt+quu=(\alpha t+\varbeta u)^2+(\alpha^{\prime}t+\varbeta^{\prime}u)^2+(\alpha^{\prime\prime}t+\varbeta^{\prime\prime}u)^2\]
or
\[\begin{gathered}\alpha\alpha+\alpha^{\prime}\alpha^{\prime}+\alpha^{\prime\prime}\alpha^{\prime\prime}=p,\\\varbeta\varbeta+\varbeta^{\prime}\varbeta^{\prime}+\varbeta^{\prime\prime}\varbeta^{\prime\prime}=q,\\\alpha\varbeta+\alpha^{\prime}\varbeta^{\prime}+\alpha^{\prime\prime}\varbeta^{\prime\prime}=0\end{gathered}\]

\SourceLeaf{363}
Then equations 1 and 2 make all \(\alpha,\alpha^{\prime},\alpha^{\prime\prime},\varbeta,\varbeta^{\prime},\varbeta^{\prime\prime}\) odd. But clearly the third
equation cannot then hold. — Case II can also be settled in much
the same way.

\clearpage
%% ---- begin sections/fifth_section_298_300.tex (inlined; the line after its last line continues the line that input it)
\Needspace{7\baselineskip}\Article{298}
\textsc{Problem.} \textit{Let \(a,b,c\) be any numbers, none of them \(=0\). Find the conditions under which the equation}

\[axx+byy+czz=0\ldots(\omega).\]
\textit{Solution.} Let \(\alpha\alpha,\beta\beta,\gamma\gamma\) be the largest squares dividing \(bc,ac,ab\), respectively, and set \(\alpha a=\beta\gamma A,\ \beta b=\alpha\gamma B,\ \gamma c=\alpha\beta C\). Then \(A,B,C\) will be pairwise coprime integers. The equation \((\omega)\) will be solvable or unsolvable according as
\[AXX+BYY+CZZ=0\ldots(\Omega)\]
is solvable or unsolvable. This can be decided by Article 294.

\textit{Proof.} Set \(bc=\mathfrak A\alpha\alpha,\ ac=\mathfrak B\beta\beta,\ ab=\mathfrak C\gamma\gamma\). Then \(\mathfrak A,\mathfrak B,\mathfrak C\) are integers free of square factors, and \(\mathfrak A=BC,\ \mathfrak B=AC,\ \mathfrak C=AB\). So \(\mathfrak A\mathfrak B\mathfrak C=(ABC)^2\), and therefore \(ABC=A\mathfrak A=B\mathfrak B=C\mathfrak C\) is necessarily an integer. Let the greatest common divisor of the numbers \(\mathfrak A,A\mathfrak A\) be \(m\), and let \(\mathfrak A=gm,\ A\mathfrak A=hm\). Then \(g\) is coprime to \(h\) and, since \(\mathfrak A\) is free of square factors, also to \(m\). Now \(hhm=gAA\mathfrak A =g\mathfrak B\mathfrak C\), so \(g\) divides \(hhm\), which is clearly impossible unless \(g=\pm1\). Thus \(\mathfrak A=\pm m,\ A=\pm h\), so it is an integer; similarly, \(B,C\) are integers. \textit{This proves the first assertion.} — Since \(\mathfrak A=BC\) has no square factors, \(B,C\) must be coprime. Similarly, \(A\) is coprime to \(C\) and to \(B\). \textit{This proves the second assertion.} — Finally, if \((\Omega)\) is satisfied by \(X=P,Y=Q\), \(Z=R\), then clearly \((\omega)\) is solved by \(x=\alpha P,y=\beta Q,z=\gamma R\). Conversely, if the latter is satisfied by \(x=p,y=q,z=r\), the former is satisfied by \(X=\beta\gamma p\), \(Y=\alpha\gamma q,Z=\alpha\beta r\). So either both are solvable or neither is. \textit{This proves the third assertion.}

\Needspace{9\baselineskip}\begin{center}Representation of zero by arbitrary ternary forms.\end{center}

\Needspace{7\baselineskip}\Article{299}
\textsc{Problem.} \textit{Given a ternary form}

\[f=axx+a^{\prime}x^{\prime}x^{\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2bx^{\prime}x^{\prime\prime}+2b^{\prime}xx^{\prime\prime}+2b^{\prime\prime}xx^{\prime}\]

\SourceLeaf{364}
\textit{determine whether it can represent zero, with values of the indeterminates that are not all \(=0\).}

\textit{Solution.} I.\ When \(a=0\), the values of \(x^{\prime},x^{\prime\prime}\) can be chosen at will. The equation
\[a^{\prime} x^{\prime} x^{\prime}+2b x^{\prime} x^{\prime\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}=-2x(b^{\prime} x^{\prime\prime}+b^{\prime\prime}x^{\prime})\]
clearly gives \(x\) a definite rational value. Whenever this gives a fraction for \(x\), we need only multiply the values of \(x,x^{\prime},x^{\prime\prime}\) by its denominator to obtain integers. The only values of \(x^{\prime},x^{\prime\prime}\) to exclude are those making \(b^{\prime} x^{\prime\prime}+b^{\prime\prime}x^{\prime}=0\), unless they also make \(a^{\prime} x^{\prime} x^{\prime}+2b x^{\prime} x^{\prime\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}=0\), in which case \(x\) can be chosen at will. It is also clear that all possible solutions can be obtained in this way. The case where \(b^{\prime}\) is zero and \(b^{\prime\prime}=0\) holds does not belong here: then \(x\) does not occur in \(f\), so \(f\) is a binary form, and whether it can represent zero must be decided from the theory of such forms applied to \(f\).

II.\ When \(a=0\) does not hold, the equation \(f=0\) is equivalent to
\[(ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime})^2-A^{\prime\prime}x^{\prime} x^{\prime}+2B x^{\prime} x^{\prime\prime}-A^{\prime} x^{\prime\prime}x^{\prime\prime}=0\]
where we set
\[\begin{gathered}b^{\prime\prime}b^{\prime\prime}-aa^{\prime}=A^{\prime\prime},\\ ab-b^{\prime} b^{\prime\prime}=B,\\ b^{\prime} b^{\prime}-aa^{\prime\prime}=A^{\prime}\end{gathered}\]
If here \(A^{\prime}=0\) but not \(B=0\), then choosing \(ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime}\) and \(x^{\prime\prime}\) at will clearly determines \(x\) and \(x^{\prime}\) rationally. If they are not integers, a suitable multiplier will at least make them integers. For the one value of \(x^{\prime\prime}\), namely \(x^{\prime\prime}=0\), the value of \(ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime}\) is not arbitrary: it too must be set \(=0\). But then \(x^{\prime}\) can be chosen at will and will give a rational value of \(x\). — If, however, \(A^{\prime\prime}\) is zero and \(B=0\) holds, and if \(A^{\prime}\) is a square \(=kk\), then \(f=0\) clearly reduces to the two linear equations
\[\begin{gathered}ax+b^{\prime\prime}x^{\prime}+(b^{\prime}+k)x^{\prime\prime}=0,\\ ax+b^{\prime\prime}x^{\prime}+(b^{\prime}-k)x^{\prime\prime}=0\end{gathered}\]
of which \textit{either} one \textit{or} the other must hold. If instead, under the same assumption, \(A^{\prime}\) is not a square, the solution of the proposed equation clearly depends on \(x^{\prime\prime}=0\) and \(ax+b^{\prime\prime}x^{\prime}=0\), which must hold \textit{simultaneously}.
\SourceLeaf{365}

It hardly needs mentioning that the method in I also applies when \(a^{\prime}\) is zero or \(a^{\prime\prime}=0\) holds, and the method in II when \(A^{\prime}=0\).

III.\ When neither \(a\) is zero nor \(A^{\prime\prime}=0\) holds, the equation \(f=0\) is equivalent to
\[A^{\prime\prime}(ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime})^2-(A^{\prime\prime}x^{\prime}-Bx^{\prime\prime})^2+Da x^{\prime\prime}x^{\prime\prime}=0\]
where \(D\) denotes the determinant of the form \(f\), or \(Da\) denotes the number \(BB-A^{\prime} A^{\prime\prime}\). When \(D=0\), the solution works much as at the end of the preceding case. If \(A^{\prime\prime}\) is a square \(=kk\), the proposed equation reduces to
\[\begin{gathered}kax+(kb^{\prime\prime}-A^{\prime\prime})x^{\prime}+(kb^{\prime}+B)x^{\prime\prime}=0,\\ kax+(kb^{\prime\prime}+A^{\prime\prime})x^{\prime}+(kb^{\prime\prime}-B)x^{\prime\prime}=0\end{gathered}\]
but if \(A^{\prime\prime}\) is not a square, we must have
\[\begin{gathered}ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime}=0,\\ A^{\prime\prime}x^{\prime}-Bx^{\prime\prime}=0\end{gathered}\]
When, however, \(D\) is not \(=0\), we have reduced the problem to
\[A^{\prime\prime}tt-uu+Davv=0\]
whose solvability can be decided by the preceding article. If its only solution is \(t=0,\ u=0,\ v=0\), then clearly the proposed equation also has no solution other than \(x=0,\ x^{\prime}=0,\ x^{\prime\prime}=0\). But if it has another solution, any such integer values of \(t,u,v\) give, through the equations
\[\begin{gathered}ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime}=t,\\ A^{\prime\prime}x^{\prime}-Bx^{\prime\prime}=u,\\ x^{\prime\prime}=v\end{gathered}\]
at least rational values of \(x,x^{\prime},x^{\prime\prime}\). If these involve fractions, a suitable multiplier will make them integers.

As soon as \textit{one} integer solution of \(f=0\) has been found, the problem can be reduced to case I, and all solutions found as there, in the following way. Let \(f=0\) be satisfied by the values of \(x,x^{\prime},x^{\prime\prime}\) given by \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\), which we assume have no common factor. Choose integers \(\beta,\beta^{\prime},\beta^{\prime\prime},\ \gamma,\gamma^{\prime},\gamma^{\prime\prime}\) by Articles 40, 279 so that
\[\alpha(\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime})+\alpha^{\prime}(\beta^{\prime\prime}\gamma-\beta\gamma^{\prime\prime})+\alpha^{\prime\prime}(\beta\gamma^{\prime}-\beta^{\prime}\gamma)=1\]

\SourceLeaf{366}
and let \(f\) change under the substitution
\[\begin{gathered}x=\alpha y+\beta y^{\prime}+\gamma y^{\prime\prime}.\\ x^{\prime}=\alpha^{\prime} y+\beta^{\prime} y^{\prime}+\gamma^{\prime} y^{\prime\prime},\\ x^{\prime\prime}=\alpha^{\prime\prime}y+\beta^{\prime\prime}y^{\prime}+\gamma^{\prime\prime}y^{\prime\prime}\ldots(S)\end{gathered}\]
into
\[g=cyy+c^{\prime} y^{\prime} y^{\prime}+c^{\prime\prime}y^{\prime\prime}y^{\prime\prime}+2dy^{\prime} y^{\prime\prime}+2d^{\prime} yy^{\prime\prime}+2d^{\prime\prime}yy^{\prime}\]
Then clearly \(c=0\), and \(g\) is equivalent to \(f\). So from all solutions of \(g=0\) we readily obtain, through \(S\), all integer solutions of \(f=0\). Now I shows that all solutions of \(g=0\) are contained in the formulas
\[\begin{gathered}y=-z(c^{\prime} pp+2dpq+c^{\prime\prime}qq),\\ y^{\prime}=2z(d^{\prime\prime}pp+d^{\prime} pq),\\ y^{\prime\prime}=2z(d^{\prime\prime}pq+d^{\prime} qq)\end{gathered}\]
where \(p,q\) are arbitrary integers and \(z\) is an arbitrary number, for which fractions are also allowed, provided \(y,y^{\prime},y^{\prime\prime}\) remain integers. Substituting these values of \(y,y^{\prime},y^{\prime\prime}\) in \((S)\) gives all integer solutions of \(f=0\). — For example, if
\[f=xx+x^{\prime} x^{\prime}+x^{\prime\prime}x^{\prime\prime}-4x^{\prime} x^{\prime\prime}+2xx^{\prime\prime}+8xx^{\prime}\]
and one solution of \(f=0\) is \(x=1,\ x^{\prime}=-2,\ x^{\prime\prime}=1\), then setting \(\beta,\beta^{\prime},\beta^{\prime\prime},\ \gamma,\gamma^{\prime},\gamma^{\prime\prime}=0,1,0,0,0,1\) gives
\[g=y^{\prime} y^{\prime}+y^{\prime\prime}y^{\prime\prime}-4y^{\prime} y^{\prime\prime}+12yy^{\prime\prime}\]
So all integer solutions of \(g=0\) are contained in the formula
\[\begin{gathered}y=-z(pp-4pq+qq),\\ y^{\prime}=12zpq,\\ y^{\prime\prime}=12zqq\end{gathered}\]
and therefore all solutions of \(f=0\) in
\[\begin{gathered}x=-z(pp-4pq+qq)\\x^{\prime}=2z(pp+2pq+qq)\\x^{\prime\prime}=-z(pp-4pq-11qq)\end{gathered}\]

\Needspace{9\baselineskip}\begin{center}General solution in rational numbers of indeterminate equations of the second degree in two unknowns.\end{center}

\Needspace{7\baselineskip}\Article{300}
The problem of the preceding article directly gives the solution of the indeterminate equation
\[axx+2bxy+cyy+2dx+2ey+f=0\]

\SourceLeaf{367}
when only rational values are required. We have already solved it above, in Article 216 and the following articles, when integers are required. For all rational values of \(x,y\) can be written as \(\frac{t}{v},\frac{u}{v}\), with \(t,u,v\) integers. So solving that equation in rational numbers is clearly the same as solving
\[att+2btu+cuu+2dtv+2euv+fvv=0\]
in integers; this is the equation treated in the preceding article. Only solutions with \(v=0\) must be excluded. Such solutions cannot occur when \(bb-ac\) is not a square. For example, all rational solutions of the equation
\[xx+8xy+yy+2x-4y+1=0\]
which was solved generally in integers in Article 221, are contained in the formula
\[\begin{gathered}x=\frac{pp-4pq+qq}{pp-4pq-11qq},\\ y=-\frac{2pp+4pq+2qq}{pp-4pq-11qq}\end{gathered}\]
where \(p,q\) are any integers. — We have dealt only briefly here with these two closely connected problems, and have left out many observations related to them, partly to avoid too long a discussion and partly because we have another solution of the problem in the preceding article, based on more general principles. Since explaining it requires a deeper investigation of ternary forms, we must reserve it for another occasion.

\clearpage
%% ---- begin sections/fifth_section_301_302.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}On the average number of genera.\end{center}

\Needspace{7\baselineskip}\Article{301}
We return to binary forms, several of whose remarkable properties still need to be discussed. First we will add some observations on the number of genera and classes in the properly primitive order, positive for negative determinants. For brevity we restrict the investigation to this order.

The \textit{number of genera} into which all properly primitive forms, positive for negative determinants, of a given positive or negative determinant \(\pm D\) divide is always \(1,2,4\) or a higher power of \(2\). Its exponent depends on the factors of \(D\) and can be found entirely in advance from the preceding investigations. Since primes are mixed with numbers of varying degrees of compositeness in the natural series of numbers, the number of genera for several
\SourceLeaf{368}
successive determinants \(\pm D,\pm(D+1),\pm(D+2)\), and so on, now increases and now decreases, and this irregular series seems to have no order. Yet if we add the numbers of genera corresponding to many successive determinants
\[\pm D,\quad\pm(D+1)\;\ldots\;\pm(D+m)\]
and divide the sum by the number of determinants, we obtain the \textit{average number of genera}. This can be regarded as applying around the middle determinant \(\pm(D+\frac12m)\), and forms a very regular progression. We assume not only that \(m\) is large enough, but also that \(D\) is much larger, so that the ratio of the extreme determinants \(D,D+m\) does not differ too much from equality. The regularity of this progression is to be understood as follows. If \(D^{\prime}\) is much larger than \(D\), the average number of genera around the determinant \(\pm D^{\prime}\) will be noticeably larger than around \(D\). But if \(D,D^{\prime}\) do not differ too much, the average numbers of genera around \(D\) and \(D^{\prime}\) will also be nearly equal. Further, the average number of genera around the positive determinant \(+D\) is always found nearly equal to the average around the negative one, and the more closely so the larger \(D\) is. For a small value the former is a little larger than the latter. The following examples, taken from a table classifying binary forms for more than \(4000\) determinants, will illustrate these observations. Among the hundred determinants from \(801\) to \(900\), there are \(7\) to which just one genus corresponds, and \(32,52,8,1\) to which \(2,4,8.\ 16\) genera correspond, respectively. This gives \(359\) genera in all, so the average number \(=3{,}59\). The hundred negative determinants from \(-801\) to \(900\) give \(360\) genera. All the following examples come from negative determinants. In the \(16\)th hundred, from \(-1501\) to \(-1600\), the average number of genera is \(3{,}89\); in the \(25\)th hundred it is \(4{,}03\); in the \(51\)st it is \(4{,}24\); from the six hundred determinants \(-9401\;\ldots -10000\) we obtain \(4{,}59\). These examples show that the average number of genera grows much more slowly than the determinants themselves. But what is the law of this progression? — A rather difficult theoretical investigation, which would take too long to explain here, has shown that the average number of genera around the determinant \(+D\) or \(-D\) is very closely given by
\[\alpha\log D+\beta\]

\SourceLeaf{369}
where \(\alpha,\beta\) are constants, namely
\[\alpha=\frac{4}{\pi\pi}=0{,}4052847346\]
with \(\pi\) denoting half the circumference of a circle of radius \(1\), and
\[\beta=2\alpha g+3\alpha\alpha h-\frac16\alpha\log2=0{,}8830460462\]
where \(g\) is the sum of the series
\[\begin{aligned}&1-\log(1+1)+\frac12-\log(1+\frac12)\\&\quad+\frac13-\log(1+\frac13)+\text{etc.}=0{,}5772156649\end{aligned}\]
(see Euler, \textit{Inst. Calc. Diff.}, p.\ 444), while \(h\) is the sum of the series
\[\frac14\log2+\frac19\log3+\frac1{16}\log4+\text{etc.}\]
which has been found by approximation \(=0{,}9375482543\). This formula shows that the average number of genera increases in an arithmetic progression when the determinants increase in a geometric progression. The values of this formula for \(D=850\frac12\), \(1550\frac12,2450\frac12,5050\frac12,9700\frac12\) are \(3{,}617;3{,}86;4{,}046;4{,}339;4{,}604\), differing little from the averages given above. The larger the middle determinant, and the more determinants used to calculate the average, the less it will differ from the value of the formula. This formula also lets us find very closely the total number of genera corresponding to successive determinants \(\pm D,\pm(D+1)\ldots\pm(D+m)\), however far apart the extremes \(D,D+m\) are, by calculating and adding the corresponding average numbers for each. This sum will be
\[=\alpha(\log D+\log(D+1)+\text{etc.}+\log(D+m))+\beta(m+1)\]
or, with sufficient accuracy,
\[\begin{aligned}={}&\alpha((D+m)\log(D+m)-(D-1)\log(D-1))\\&+(\beta-\alpha)(m+1)\end{aligned}\]
In this way the sum of the numbers of genera for the determinants \(-1\) to \(-100\) is found \(=234{,}4\), while it is actually \(233\); similarly, from \(-1\) to \(-2000\), \(=7116{,}6\), while it is \(7112\); from \(-9001\) to \(-10000\), where it is \(4595\), the formula gives \(4594{,}9\). Such agreement could hardly have been expected.
\SourceLeaf{370}

\Needspace{9\baselineskip}\begin{center}On the average number of classes.\end{center}

\Needspace{7\baselineskip}\Article{302}
As regards the \textit{number of classes}, always understood as properly primitive classes, positive for negative determinants, positive determinants behave quite differently from negative ones. So we will consider the two separately. They agree in this: for a given determinant, each genus contains equally many classes. Thus the total number of classes equals the product of the number of genera and the number of classes in each genus.

First, for negative determinants, the number of classes corresponding to several successive determinants \(-D,-(D+1),-(D+2)\), and so on, forms just as irregular a progression as the number of genera. But the average number of classes, which will need no definition, grows very regularly, as the following examples show. The hundred determinants from \(-500\) to \(-600\) give \(1729\) classes, so the average number \(=17{,}29\). Similarly, in the \(15\)th hundred the average number of classes is \(28{,}26\); from the two hundreds \(24\) and \(25\) we obtain \(36{,}28\); from the three \(61,62\) and \(63\) we get \(58{,}50\); from the five \(91\ldots95\), \(71{,}56\); finally, from the five \(96\ldots100\), \(73{,}54\). These examples show that the average number of classes grows more slowly than the determinants, but much faster than the average number of genera. A little attention shows that it grows quite closely in proportion to the square roots of the middle determinants. Indeed, a theoretical investigation has shown us that the average number of classes around the determinant \(-D\) is approximately expressed by
\[\gamma\surd D-\delta\]
where
\[\gamma=0{,}7467183115=\frac{2\pi}{7e}\]
with \(e\) denoting the sum of the series
\[1+\frac18+\frac1{27}+\frac1{64}+\frac1{125}\;\text{etc.}\]

\[\delta=0{,}2026423673=\frac2{\pi\pi}\]
The averages calculated by this formula differ little from those taken above from the table of classifications. This formula also lets us find very closely the total number of all properly primitive classes, positive for negative determinants, corresponding to
\SourceLeaf{371}
successive determinants \(-D,-(D+1),-(D+2)\ldots-(D+m-1)\), however far apart the extremes may be, by adding the averages corresponding to those determinants according to the formula. This gives
\[=\gamma(\surd D+\surd(D+1)+\text{etc.}+\surd(D+m-1))-\delta m\]
or, very nearly,
\[=\frac23\gamma((D+m-\frac12)^{\frac32}-(D-\frac12)^{\frac32})-\delta m\]
For example, for the hundred determinants \(-1\ldots-100\) this total is calculated from the formula \(=481{,}1\), while it is actually \(477\). The thousand determinants \(-1\ldots-1000\) give \(15533\) classes according to the table; the formula gives \(15551{,}4\). The second thousand gives \(28595\) classes according to the table, and the formula \(28585{,}7\); similarly, the third thousand actually gives \(37092\) classes, and the formula \(37074{,}3\); the tenth thousand gives \(72549\) by the table, and \(72572\) by the formula.

\clearpage
%% ---- begin sections/fifth_section_303_305.tex (inlined; the line after its last line continues the line that input it)
\Needspace{7\baselineskip}\Article{303}
The table of negative determinants, arranged by their different classifications, offers many other remarkable observations. For determinants of the form \(-(8n+3)\), the number of classes, both in all the properly primitive genera together and in each separately, is always divisible by \(3\), with the sole exception of the determinant \(-3\). The reason follows directly from Article 256, VI. For determinants whose forms make up a single genus, the number of classes is always odd. For such a determinant there is just one ambiguous class, the principal class; the remaining classes occur in opposite pairs, so their number must be even, and the total odd. This latter property also holds for positive determinants. — Further, the sequence of determinants corresponding to any given classification, that is, to given numbers of genera and classes, always seems to end. We illustrate this rather surprising observation with a few examples. The first number, in Roman numerals, gives the number of properly primitive genera, positive for negative determinants; the next gives the number of classes in each genus. Then follows the sequence of determinants with this classification, their negative sign being omitted for brevity.

\SourceLeaf{372}

\begin{center}\begin{tabularx}{\textwidth}{@{}r@{\quad}X@{}}
I. 1\;\ldots & 1, 2, 3, 4, 7\\[2pt]
I. 3\;\ldots & 11, 19, 23, 27, 31, 43, 67, 163\\[2pt]
I. 5\;\ldots & 47, 79, 103. 127\\[2pt]
I. 7\;\ldots & 71, 151, 223, 343, 463, 487\\[2pt]
II. 1\;\ldots & 5, 6, 8, 9, 10, 12, 13, 15, 16, 18, 22, 25, 28, 37, 58\\[2pt]
II. 2\;\ldots & 14, 17, 20, 32, 34, 36, 39, 46, 49, 52, 55, 63, 64, 73, 82, 97, 100, 142, 148, 193\\[2pt]
IV. 1\;\ldots & 21, 24, 30, 33, 40, 42, 45, 48, 57, 60, 70, 72, 78, 85, 88, 93, 102, 112, 130, 133, 177, 190, 232, 253\\[2pt]
VIII. 1\;\ldots & 105, 120, 165, 168, 210, 240, 273, 280, 312, 330, 345. 357, 385, 408, 462, 520, 760\\[2pt]
XVI. 1\;\ldots & 840, 1320, 1365, 1848\\[2pt]
\end{tabularx}\end{center}
Similarly, there are \(20\) determinants, the largest \(=-1423\), with classification I.~9; \(4\), the largest \(=-1303\), with classification I.~11; and so on. Classifications II.~3; II.~4; II.~5; IV.~2 correspond to no more than \(48,31,44,69\) determinants, respectively, the largest of these being \(-652,-862,-1318\), \(-1012\). The table from which we took these examples has been extended far beyond the largest determinants occurring here\HistoricalNote{\ensuremath{\ast})}{As this is being printed, \textit{continuously} as far as \(-3000\), and also through the entire tenth thousand and several other scattered hundreds, together with very many individual determinants carefully chosen.}, without any further determinants of these classifications appearing. So there seems no doubt that the sequences listed really have ended, and by analogy we may extend the same conclusion to any other classification. For example, since the entire tenth thousand of determinants offered none with fewer than \(24\) classes, it is highly likely that classifications I.~23; I.~21, and so on; II.~11; II.~10, and so on; IV.~5; IV.~4; IV.~3; VIII.~2 had already ended before \(-9000\), or at least apply to very few determinants beyond \(-10000\). But \textit{rigorous} proofs of these observations seem very difficult. — It is no less remarkable that every determinant whose forms divide into \(32\) or more genera has at least two classes in each genus. Thus classifications XXXII.~1, LXIV. 1, and so on, do not occur at all; the smallest such determinant, \(-9240\), has classification XXXII.~2. It seems quite probable that, as the number of genera grows, more and more classifications fail to occur. In this respect the \(65\) determinants given above,
\SourceLeaf{373}
with classifications I.~1; II.~1; IV.~1; VIII.~1; XVI.~1, are very noteworthy. It is easy to see that they, and only they, have both these remarkable properties: all their classes of forms are ambiguous, and any forms contained in the same genus must be both properly and improperly equivalent. These same \(65\) numbers were already given by the distinguished Euler, from a slightly different viewpoint to be mentioned below and with a criterion easy to prove, in \textit{Nouv. Mém. de l’Ac. de Berlin}, 1776, p.\ 338.

\Needspace{7\baselineskip}\Article{304}
The number of properly primitive classes formed by binary forms with a positive \textit{square} determinant \(kk\) can be determined entirely in advance. It equals the number of numbers coprime to \(2k\) and smaller than it. From this, arguments that are not difficult but must be omitted here show that the average number of classes for such determinants around \(kk\) is approximately expressed by \(\frac{8k}{\pi\pi}\). — Positive nonsquare determinants, however, show quite remarkable behavior in this respect. For negative and square determinants, a small number of classes, for example classification I.~1 or I.~3 or II.~1, and so on, occurs only for small determinants and soon ceases altogether. By contrast, by far the greatest part of positive nonsquare determinants, at least those not very large, have classifications with just one class in each genus, so that I.~3; I.~5; II.~2; II.~3; IV.~2, and so on, are very rare. For example, among the \(90\) nonsquare determinants below \(100\), there are \(11,48,27\) with classifications I.~1, II.~1, IV.~1, respectively. Only one, \((37)\), has I.~3; two, \((34\text{ and }82)\), have II.~2; one, \((79)\), has II.~3. Yet as the determinants grow, larger numbers of classes gradually become more frequent. Thus among the \(96\) nonsquare determinants from \(101\) to \(200\), two, \((101,197)\), have I.~3; four, \((145,146,178,194)\), have II.~2; three, \((141,148,189)\), have II.~3. Of the \(197\) determinants from \(801\) to \(1000\), three have I.~3; four II.~2; fourteen II.~3; two II.~5; two II.~6; fifteen IV.~2; six IV.~3; two IV.~4; four VIII.~2; the remaining \(145\) have one class in each genus. — It would be an interesting question, worthy of mathematicians' ingenuity, to investigate the law by which determinants with one class in each genus become steadily rarer. So far we can neither decide theoretically nor conjecture with enough confidence from observation whether they eventually cease altogether, which seems unlikely, or at least become \textit{infinitely rare}, or whether their frequency comes ever closer
\SourceLeaf{374}
to a fixed limit. The average number of classes grows only a little faster than the number of genera, and far more slowly than the square roots of the determinants. Between \(800\) and \(1000\) it is found \(=5,01\). Let us add another observation that partly restores the analogy between positive and negative determinants. We have found that, for a positive determinant \(D\), it is not so much the number of classes itself as this number multiplied by the logarithm of \(t+u\surd D\), where \(t,u\) are the smallest numbers other than \(1,0\) satisfying \(tt-Duu=1\), that is analogous in several ways to the number of classes for a negative determinant. These ways cannot be explained more fully here. The average value of that product is expressed just as accurately by a formula of the form \(m\surd D-n\). But so far we have not been able to determine the values of the constants \(m,n\) theoretically. If any conclusion may be drawn from comparing a few hundreds of determinants, \(m\) seems to differ little from \(2\frac13\). — We reserve for another occasion a fuller discussion of the principles behind the preceding investigations into averages of quantities that do not follow an analytic law, but approach such a law asymptotically ever more closely. We now turn to another investigation, comparing different properly primitive classes of the same determinant, and bringing this long section to an end.

\Needspace{10\baselineskip}\begin{center}\textit{A special algorithm for properly primitive classes: regular and irregular determinants, and related matters.}\end{center}

\Needspace{7\baselineskip}\Article{305}
\textsc{Theorem.} \textit{Let \(K\) be the principal class of forms of a given determinant \(D\), and \(C\) any other class in the principal genus of forms of the same determinant. Let \(2C,3C, 4C\), and so on, be the classes obtained by doubling, tripling, quadrupling, and so on, the class \(C\), as in Article \(249\). If the progression \(C,2C,3C\), and so on, is continued far enough, it eventually reaches a class identical with \(K\). If \(mC\) is the first class identical with \(K\), and the total number of classes in the principal genus \(=n\), then either \(m=n\) or \(m\) is a proper divisor of \(n\).}

\textit{Proof.} I.\ All the classes \(K,C,2C,3C\), and so on, must belong to the principal genus by Article \(247\), so the first \(n+1\) classes of this series, \(K,C,2C\ldots nC\), clearly cannot all be different. Thus either \(K\) is identical with one of the classes \(C,2C,3C\ldots nC\), or at least two of these classes are identical with each other.
\SourceLeaf{375}
Let \(rC=sC\) and \(r>s\). Then also
\[\begin{gathered}(r-1)C=(s-1)C,\quad(r-2)C=(s-2)C\\\text{etc. and }(r+1-s)C=C\end{gathered}\]
giving \((r-s)C=K\). \textit{This proves the first assertion.}

II.\ This also gives at once either \(m=n\) or \(m<n\). It remains only to show that, in the latter case, \(m\) is a proper divisor of \(n\). Since the classes
\[K,C,2C\ldots(m-1)C,\text{ whose collection we denote by }\mathfrak C\]
do not yet exhaust the whole principal genus in this case, let \(C^{\prime}\) be a class of this genus not contained in \(\mathfrak C\). Consider the collection of classes obtained by composing \(C^{\prime}\) with each class in \(\mathfrak C\), namely
\[C^{\prime},C^{\prime}+C,C^{\prime}+2C\ldots C^{\prime}+(m-1)C\text{, denoted by }\mathfrak C^{\prime}\]
It is easy to see that all classes in \(\mathfrak C^{\prime}\) differ both from one another and from all those in \(\mathfrak C\), and belong to the principal genus. If \(\mathfrak C\) and \(\mathfrak C^{\prime}\) exhaust this genus, we therefore have \(n=2m\); if not, \(2m<n\). In the latter case let \(C^{\prime\prime}\) be a class of the principal genus contained in neither \(\mathfrak C\) nor \(\mathfrak C^{\prime}\), and consider the collection of classes obtained by composing \(C^{\prime\prime}\) with each class in \(\mathfrak C\), that is,
\[C^{\prime\prime},C^{\prime\prime}+C,C^{\prime\prime}+2C\ldots C^{\prime\prime}+(m-1)C\text{, denoted by }\mathfrak C^{\prime\prime}\]
These clearly all differ from one another and from all those in \(\mathfrak C\) and \(\mathfrak C^{\prime}\), and belong to the principal genus. So if \(\mathfrak C,\mathfrak C^{\prime},\mathfrak C^{\prime\prime}\) exhaust this genus, \(n=3m\); otherwise \(n>3m\). In that case another class \(C^{\prime\prime\prime}\), contained in the principal genus but in neither \(\mathfrak C,\mathfrak C^{\prime}\) nor \(\mathfrak C^{\prime\prime}\), can be treated in the same way and shows that either \(n=4m\) or \(n>4m\), and so on. Since \(n\) and \(m\) are finite numbers, the principal genus must eventually be exhausted. Then \(n\) is a multiple of \(m\), or \(m\) a proper divisor of \(n\). \textit{This proves the second assertion.}

\textit{Example.} Let \(D=-356,\ C=(5,2,72)\)\HistoricalNote{\ensuremath{\ast})}{Classes are always expressed here by the simplest \textit{forms} contained in them.}. We find \(2C=(20,8,21), 3C=(4,0,89),\ 4C=(20,-8,21),\ 5C=(5,-2,72),\ 6C=(1,0,356).\) Here
\SourceLeaf{376}
we therefore have \(m=6\), while \(n\) for this determinant is \(12\). Taking for \(C^{\prime}\) the class \((8,2,45)\), the other five classes in \(\mathfrak C^{\prime}\) are \((9,-2,40)\), \((9,2,40)\), \((8,-2,45)\), \((17,1,21)\), \((17,-1,21)\).

\clearpage
%% ---- begin sections/fifth_section_306_307.tex (inlined; the line after its last line continues the line that input it)
\Needspace{7\baselineskip}\Article{306}
The proof of the preceding theorem will be found entirely analogous to the proofs in Articles \(45,49\). Indeed, the theory of multiplication of classes has a very close affinity in every respect with the subject treated in Section III. But the limits of this work do not let us pursue this theory as fully as it deserves. So we will add only a few observations here, also leaving out proofs that would require a longer preparation, and reserve a fuller investigation for another occasion.

I.\ If the series \(K,C,2C,3C\), and so on, is continued beyond \((m-1)C\), the same classes appear again:
\[mC=K,\quad(m+1)C=C,\quad(m+2)C=2C\text{ etc.}\]
More generally, regarding \(K\) as \(0C\) for convenience, the classes \(gC,g^{\prime}C\) are identical or different according as \(g\) and \(g^{\prime}\) are congruent or incongruent modulo \(m\). Thus the class \(nC\) is always identical with the principal class \(K\).

II.\ We will call the collection of classes \(K,C,2C\ldots(m-1)C\), denoted above by \(\mathfrak C\), the \textit{period} of the class \(C\). This expression must not be confused with the \textit{periods of reduced forms} of positive nonsquare determinant treated in Article \(186\) and the following articles. Clearly, composing any number of classes in the same period produces a class also contained in that period:
\[gC+g^{\prime}C+g^{\prime\prime}C\text{ etc.}=(g+g^{\prime}+g^{\prime\prime}+\text{etc.})C\]

III.\ Since \(C+(m-1)C=K\), the classes \(C\) and \((m-1)C\) are opposite; so are \(2C\) and \((m-2)C\), \(3C\) and \((m-3)C\), and so on. If \(m\) is even, the class \(\tfrac12mC\) is therefore opposite to itself and so \textit{ambiguous}. Conversely, if \(\mathfrak C\) contains another ambiguous class besides \(K\), say \(gC\), then \(gC=(m-g)C\), giving \(g=m-g=\tfrac12m\). Thus, if \(m\) is even, there can be no ambiguous class other than \(K\) and \(\tfrac12mC\);
\SourceLeaf{377}
if \(m\) is odd, none other than \(K\) can be contained in \(\mathfrak C\).

IV.\ Suppose the period of a class \(hC\) contained in \(\mathfrak C\) is
\[K,hC,2hC,3hC\ldots(m^{\prime}-1)hC\]
Then \(m^{\prime}h\) is clearly the smallest multiple of \(h\) divisible by \(m\). So if \(m\) and \(h\) are coprime, \(m^{\prime}=m\), and the two periods contain the same classes arranged in different orders. More generally, if \(\mu\) denotes the greatest common divisor of \(m,h\), then \(m^{\prime}=\frac m\mu\). Thus the number of classes in the period of any class from \(\mathfrak C\) is either \(m\) or a proper divisor of \(m\). More precisely, as many classes in \(\mathfrak C\) have periods of \(m\) terms as there are numbers among \(0,1,2\ldots m-1\) coprime to \(m\), that is, \(\varphi m\), using the notation of Article \(39\). In general, as many classes in \(\mathfrak C\) have periods of \(\frac m\mu\) terms as there are numbers among \(0,1,2\ldots m-1\) having \(\mu\) as their greatest common divisor with \(m\). Their number is readily seen to be \(\varphi\frac m\mu\). So if \(m=n\), that is, if \(\mathfrak C\) contains the \textit{whole} principal genus, this genus contains exactly \(\varphi n\) classes whose periods include the whole genus, and \(\varphi e\) classes whose periods have \(e\) terms, where \(e\) is any divisor of \(n\). This conclusion holds in general whenever the principal genus contains a class whose period has \(n\) terms.

V.\ Under the same assumption, the system of classes of the principal genus is most conveniently arranged by adopting a class whose period has \(n\) terms as a kind of \textit{base}, and placing the classes of the principal genus in the order in which they occur in that period. If we assign the \textit{index} \(0\) to the principal class, \(1\) to the class chosen as base, and so on, then merely adding indices tells us which class results from composing any classes of the principal genus. Here is an example for the determinant \(-356\), with the class \((9,2,40)\) chosen as base:
\begin{center}\begin{tabular}{rl|rl|rl}
\(0\) & \((1,0,356)\) & \(4\) & \((20,8,21)\) & \(8\) & \((20,-8,21)\)\\[2pt]
\(1\) & \((9,2,40)\) & \(5\) & \((17,1,21)\) & \(9\) & \((8,2,45)\)\\[2pt]
\(2\) & \((5,2,72)\) & \(6\) & \((4,0,89)\) & \(10\) & \((5,-2,72)\)\\[2pt]
\(3\) & \((8,-2,45)\) & \(7\) & \((17,-1,21)\) & \(11\) & \((9,-2,40)\)\\[2pt]
\end{tabular}\end{center}

\SourceLeaf{378}

VI.\ The analogy with Section III, together with examination of more than \(200\) negative determinants and far more positive nonsquare ones, may seem to make it highly probable that this assumption holds for \textit{all} determinants. Yet that conclusion would be false, and extending the table of classifications would refute it. For brevity, let us call determinants for which the whole principal genus can be included in a single period \textit{regular}, and the others, for which this is impossible, \textit{irregular}. This subject seems to belong to the deepest mysteries of higher arithmetic and to leave room for extremely difficult investigations. We can illustrate it here only with a few observations, preceded by the following general one.

VII.\ If the principal genus contains classes \(C,C^{\prime}\) whose periods consist of \(m,m^{\prime}\) classes, and \(M\) is the smallest number divisible by \(m\) and \(m^{\prime}\), then the same genus also contains classes whose periods have \(M\) terms. Resolve \(M\) into two coprime factors \(r,r^{\prime}\), the former \((r)\) dividing \(m\) and the latter \((r^{\prime})\) dividing \(m^{\prime}\), as in Article \(73\). Then the class \(\frac mrC+\frac{m^{\prime}}{r^{\prime}}C^{\prime}=C^{\prime\prime}\) has the required property. For suppose the period of \(C^{\prime\prime}\) has \(g\) terms. Then
\[\begin{aligned}K=grC^{\prime\prime}&=gmC+\frac{grm^{\prime}}{r^{\prime}}C^{\prime}\\&=K+\frac{grm^{\prime}}{r^{\prime}}C^{\prime}=\frac{grm^{\prime}}{r^{\prime}}C^{\prime}\end{aligned}\]
so \(\frac{grm^{\prime}}{r^{\prime}}\) must be divisible by \(m^{\prime}\), or \(gr\) by \(r^{\prime}\), and therefore also \(g\) by \(r^{\prime}\). In exactly the same way \(g\) is found divisible by \(r\), and so also by \(rr^{\prime}=M\). But clearly \(MC^{\prime\prime}=K\), so \(M\) is also divisible by \(g\). Thus necessarily \(M=g\). It readily follows that the \textit{largest} number of classes contained in any period for a given determinant is divisible by the number of classes in every other period of a class from the same principal genus. This also gives a method of finding a class whose period is as large as possible, and so, for a regular determinant, includes the whole principal genus. It is entirely analogous to the method of Articles \(73,74\), though in practice various devices can shorten the work. The quotient of \(n\) by the number of classes in the largest period is \(1\) for regular determinants, but for irregular ones is always an integer greater than \(1\). For the latter it is particularly convenient for expressing the different kinds of irregularity, and may therefore be called the \textit{irregularity exponent}.
\SourceLeaf{379}

VIII.\ So far there is no general rule for distinguishing regular from irregular determinants in advance, especially since the latter include both primes and composite numbers. A few particular observations must therefore suffice. If the principal genus contains more than two ambiguous classes, the determinant is certainly irregular and its irregularity exponent even. If that genus contains just one or two, the determinant is either regular or at least has an odd irregularity exponent. All negative determinants of the form \(-(216k+27)\), except \(-27\) alone, are irregular, with irregularity exponent divisible by \(3\). The same holds for negative determinants of the forms \(-(1000k+75)\) and \(-(1000k+675)\), except \(-75\) alone, and for infinitely many others. If the irregularity exponent is a prime \(p\), or is at least divisible by \(p\), then \(n\) is divisible by \(pp\). Thus if \(n\) has no square divisor, the determinant is certainly regular. Only for positive \textit{square} determinants \(ee\) can we always tell in advance whether they are regular or irregular: regular when \(e\) is \(1\) or \(2\), an odd prime or a power of an odd prime, and irregular in all other cases. Among negative determinants, irregular ones grow steadily more frequent as the determinants grow. \textit{For example}, in the whole first thousand there are thirteen irregular ones: omitting the negative sign, \(576,580,820,884,900\), whose irregularity exponent is \(2\), and \(243,307,339,459,675,755,891,974\), whose irregularity exponent is \(3\). In the second thousand we have found \(13\) with exponent \(2\) and \(15\) with exponent \(3\); in the tenth thousand, \(31\) with exponent \(2\) and \(32\) with exponent \(3\). We cannot yet decide whether determinants with irregularity exponent greater than \(3\) occur below \(-10000\). Beyond this limit any given exponent can occur. It is highly probable that, as the determinants grow, the frequency of irregular negative determinants relative to regular ones approaches a constant ratio ever more closely. Determining that ratio would be very worthy of mathematicians' ingenuity. — For positive nonsquare determinants, irregular ones are much rarer. Certainly infinitely many have an even irregularity exponent, \textit{for example} \(3026\), for which it is \(2\). There also seems no doubt that ones with odd irregularity exponent exist, although we must admit that so far none has presented itself to us.

IX.\ For brevity we cannot discuss here the most convenient arrangement of the system of classes in the principal genus for an irregular determinant. We only observe that, since a single base does not suffice, two
\SourceLeaf{380}
or even more classes must be chosen, from whose multiplication and composition all the classes can be produced. This gives \textit{double or multiple indices}, serving much the same purpose as single indices for regular determinants. We will treat this more fully another time.

X.\ Finally, all the properties considered in this and the preceding article depend chiefly on the number \(n\), which is analogous to \(p-1\) in Section III. So this number deserves the closest attention, and it is most desirable to discover a general connection between it and its determinant. We think there is all the less reason to lose hope about this very important question, since we have already succeeded in expressing by an analytic formula the average value of the product of \(n\) and the number of genera, which can be determined in advance, at least for negative determinants, in Article \(302\).

\Needspace{7\baselineskip}\Article{307}
The investigations of the preceding articles cover only the classes of the principal genus. So they suffice both for positive determinants with just one genus altogether and for negative determinants with just one positive genus, if we choose not to consider the negative genus. It remains to add some observations on the other properly primitive genera as well.

I.\ If a genus \(G^{\prime}\), different from the principal genus \(G\) of the same determinant, contains any ambiguous class, it contains as many as \(G\). Let the ambiguous classes in \(G\) be \(L\), \(M,N\), and so on, including the principal class \(K\), and those in \(G^{\prime}\) be \(L^{\prime},M^{\prime},N^{\prime}\), and so on. Denote the collection of the former by \(A\), and of the latter by \(A^{\prime}\). Clearly all the classes \(L+L^{\prime},\ M+L^{\prime},\ N+L^{\prime}\), and so on, are ambiguous and different, and belong to \(G^{\prime}\), so must be contained in \(A^{\prime}\). Thus the number of classes in \(A^{\prime}\) certainly cannot be smaller than in \(A\). Likewise the classes \(L^{\prime}+L^{\prime}\), \(M^{\prime}+L^{\prime},\ N^{\prime}+L^{\prime}\), and so on, are different and ambiguous, belong to \(G\), and so are contained in \(A\). Thus the number of classes in \(A\) cannot be smaller than in \(A^{\prime}\). The numbers of classes in \(A\) and \(A^{\prime}\) must therefore be equal.

II.\ Since the total number of ambiguous classes equals the number of genera, by Articles \(261,287\) III, if \(G\) contains just one ambiguous
\SourceLeaf{381}
class, then clearly \textit{every} genus must contain one ambiguous class. If \(G\) contains two, half of all genera contain two each and the others none. Finally, if \(G\) contains more, say \(a\)\HistoricalNote{\ensuremath{\ast})}{This can happen only for irregular determinants, and \(a\) will always be a power of two.}, one \(a\)-th of all the genera contain \(a\) ambiguous classes each, and the others none.

III.\ In the case where \(G\) contains two ambiguous classes, let \(G,G^{\prime},G^{\prime\prime}\), and so on, be the genera containing two each, and \(H,H^{\prime},H^{\prime\prime}\), and so on, those containing none. Denote the former collection by \(\mathfrak G\) and the latter by \(\mathfrak H\). Composing two ambiguous classes always gives an ambiguous class, by Article \(249\). So composing two genera from \(\mathfrak G\) clearly always gives a genus from \(\mathfrak G\). It follows further that composing a genus from \(\mathfrak G\) with one from \(\mathfrak H\) gives a genus from \(\mathfrak H\). For if, \textit{for example}, \(G^{\prime}+H\) belonged not to \(\mathfrak H\) but to \(\mathfrak G\), then \(G^{\prime}+H+G^{\prime}\) would also have to belong to \(\mathfrak G\). \textit{This is a contradiction}, since \(G^{\prime}+G^{\prime}=G\), and therefore \(G^{\prime}+H+G^{\prime}=H\). Finally, the genera \(G+H\), \(G^{\prime}+H,\ G^{\prime\prime}+H\), and so on, together with \(H+H,\ H^{\prime}+H,\ H^{\prime\prime}+H\), and so on, are clearly all different, and so coincide with \(\mathfrak G\) and \(\mathfrak H\) taken together. But by what we have just proved the genera \(G+H,\ G^{\prime}+H,\ G^{\prime\prime}+H\), and so on, all belong to \(\mathfrak H\), and therefore exhaust this collection. So the remaining genera \(H+H,\ H^{\prime}+H\), \(H^{\prime\prime}+H\), and so on, must all belong to \(\mathfrak G\). \textit{That is}, composing two genera from \(\mathfrak H\) always gives a genus from \(\mathfrak G\).

IV.\ If \(E\) is a class of a genus \(V\) different from the principal genus \(G\), then clearly \(2E,4E\), \(6E\), and so on, all belong to \(G\), while \(3E,5E,7E\), and so on, belong to \(V\). If the period of \(2E\) has \(m\) terms, then in the series \(E,2E,3E\), and so on, the class \(2mE\), and no earlier one, is clearly identical with \(K\). So the period of \(E\) has \(2m\) terms. Thus the number of terms in the period of any class outside the principal genus is either \(2n\) or a proper divisor of \(2n\), where \(n\) is the number of classes in each genus.

V.\ Let \(C\) be a given class of the principal genus \(G\), and \(E\) a class of a genus \(V\) whose doubling gives \(C\), which always exists by Article \(286\). Let all the ambiguous classes, properly primitive and of the same determinant, be \(K,K^{\prime},K^{\prime\prime}\), and so on. Then \textit{all} classes whose
\SourceLeaf{382}
doubling gives \(C\) are \(E\ (=E+K),\ E+K^{\prime},\ E+K^{\prime\prime}\), and so on. Denote their collection by \(\mathfrak Q\). Their number equals the number of ambiguous classes, or the number of genera. Clearly, as many classes in \(\mathfrak Q\) belong to the genus \(V\) as there are ambiguous classes in \(G\). Denoting this number by \(a\), we see that each genus contains either \(a\) classes from \(\mathfrak Q\) or none. Thus, when \(a=1\), each genus contains one class from \(\mathfrak Q\); when \(a=2\), half of all genera contain two classes each from \(\mathfrak Q\), and the rest none. The former half either coincides entirely with \(\mathfrak G\), in the same sense as in III above, and the latter with \(\mathfrak H\), or the latter coincides with \(\mathfrak G\) and the former with \(\mathfrak H\). — When \(a\) is larger still, one \(a\)-th of all the genera always contain classes from \(\mathfrak Q\), each containing \(a\) classes.

VI.\ Now suppose \(C\) is a class whose period has \(n\) terms. In the case where \(a=2\), and therefore \(n\) is even, it is easy to see that none of \(\mathfrak Q\) can belong to \(G\). For such a class would then be contained in the period of \(C\). If it were \(=rC\), or \(2rC=C\), then \(2r\equiv1\; (\mathrm{mod}.\ n)\), \textit{which is a contradiction}. Since \(G\) belongs to \(\mathfrak G\), all the classes \(\mathfrak Q\) must therefore be distributed among the genera \(\mathfrak H\). Now, for a regular determinant, \(G\) contains exactly \(\varphi n\) classes whose periods have \(n\) terms. So in the case \(a=2\), each genus \(\mathfrak H\) contains exactly \(2\varphi n\) classes whose periods include \(2n\) terms, and therefore both their own genus and the principal genus. When \(a=1\), each genus other than the principal one contains \(\varphi n\) such classes.

VII.\ On these observations we base the following method of arranging the system of \textit{all} properly primitive classes as conveniently as possible for any given regular determinant; irregular ones are set aside entirely. Choose any class \(E\) whose period contains \(2n\) terms, and therefore both its own genus, say \(V\), and the principal genus \(G\). Arrange the classes of these two genera in their order in that period. This already finishes the task when there are no more than these two genera, or when it seems unnecessary to add the others, \textit{for example} for a negative determinant with just two positive genera. If four or more genera are to be arranged, treat the others as follows. Let \(V^{\prime}\) be one of the others and \(V+V^{\prime}=V^{\prime\prime}\). Then \(V^{\prime}\) and \(V^{\prime\prime}\) together contain two ambiguous classes, either one in each or two in one and none in the other. From these
\SourceLeaf{383}
choose any one \(A\). Composing \(A\) with each class in \(G\) and \(V\) clearly gives \(2n\) different classes belonging to \(V^{\prime}\) and \(V^{\prime\prime}\), and therefore exhausting these genera. So these too can be arranged. — If genera remain beyond these four, let \(V^{\prime\prime\prime}\) be one of them, and \(V^{\prime\prime\prime\prime},V^{\prime\prime\prime\prime\prime},V^{\prime\prime\prime\prime\prime\prime}\) the genera obtained by composing \(V^{\prime\prime\prime}\) with \(V,V^{\prime}\) and \(V^{\prime\prime}\). These four genera \(V^{\prime\prime\prime}\ldots V^{\prime\prime\prime\prime\prime\prime}\) contain four ambiguous classes. Choosing one of them, \(A^{\prime}\), and composing it with each class in \(G,V,V^{\prime},V^{\prime\prime}\) clearly produces all classes in \(V^{\prime\prime\prime}\ldots V^{\prime\prime\prime\prime\prime\prime}\). — If more genera remain, continue in the same way until all are exhausted. Clearly, if the number of genera to be arranged is \(2^\mu\), we need exactly \(\mu-1\) ambiguous classes. Any class in these genera can be produced either by multiplication of \(E\), or by composing a class obtained from such multiplication with one or more ambiguous classes. Here are two examples illustrating these rules. We cannot add more here on the use of such an arrangement or the devices that can lighten the work.

\Needspace{12\baselineskip}\begin{center}I. Determinant \(-161\).\par\smallskip Four positive genera; four classes in each.\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(G\)\par\smallskip
{\small \(1,4;\ R7;\ R23\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((1,0,161)=K\)\\\((9,1,18)=2E\)\\\((2,1,81)=4E\)\\\((9,-1,18)=6E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V\)\par\smallskip
{\small \(3,4;\ N7;\ R23\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((3,1,54)=E\)\\\((6,-1,27)=3E\)\\\((6,1,27)=5E\)\\\((3,-1,54)=7E\)
\end{tabular}
\end{minipage}
\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime}\)\par\smallskip
{\small \(3,4;\ R7;\ N23\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((7,0,23)=A\)\\\((11,-2,15)=A+2E\)\\\((14,7,15)=A+4E\)\\\((11,2,15)=A+6E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime}\)\par\smallskip
{\small \(1,4;\ N7;\ N23\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((10,3,17)=A+E\)\\\((5,2,33)=A+3E\)\\\((5,-2,33)=A+5E\)\\\((10,-3,17)=A+7E\)
\end{tabular}
\end{minipage}
\end{center}
\SourceLeaf{384}
\Needspace{12\baselineskip}\begin{center}II. Determinant \(-546\).\par\smallskip Eight positive genera; three classes in each.\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(G\)\par\smallskip
{\small \(1\text{ and }3, 8; R3; R7; R13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((1,0,546)=K\)\\\((22,-2,25)=2E\)\\\((22,2,25)=4E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V\)\par\smallskip
{\small \(5\text{ and }7, 8; N3; N7; N13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((5,2,110)=E\)\\\((21,0,26)=3E\)\\\((5,-2,110)=5E\)
\end{tabular}
\end{minipage}
\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime}\)\par\smallskip
{\small \(1\text{ and }3, 8; N3; R7; N13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((2,0,273)=A\)\\\((11,-2,50)=A+2E\)\\\((11,2,50)=A+4E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime}\)\par\smallskip
{\small \(5\text{ and }7, 8; R3; N7; R13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((10,2,55)=A+E\)\\\((13,0,42)=A+3E\)\\\((10,-2,55)=A+5E\)
\end{tabular}
\end{minipage}
\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime\prime}\)\par\smallskip
{\small \(1\text{ and }3, 8; N3; N7; R13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((3,0,182)=A^{\prime}\)\\\((17,7,35)=A^{\prime}+2E\)\\\((17,-7,35)=A^{\prime}+4E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime\prime\prime}\)\par\smallskip
{\small \(5\text{ and }7, 8; R3; R7; N13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((15,-3,37)=A^{\prime}+E\)\\\((7,0,78)=A^{\prime}+3E\)\\\((15,3,37)=A^{\prime}+5E\)
\end{tabular}
\end{minipage}
\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime\prime\prime\prime}\)\par\smallskip
{\small \(1\text{ and }3, 8; R3; N7; N13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((6,0,91)=A+A^{\prime}\)\\\((19,9,33)=A+A^{\prime}+2E\)\\\((19,-9,33)=A+A^{\prime}+4E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime\prime\prime\prime\prime}\)\par\smallskip
{\small \(5\text{ and }7, 8; N3; R7; R13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((23,11,29)=A+A^{\prime}+E\)\\\((14,0,39)=A+A^{\prime}+3E\)\\\((23,-11,29)=A+A^{\prime}+5E\)
\end{tabular}
\end{minipage}
\end{center}\BookRule{0.2\linewidth}

%% ---- begin sections/sixth_section_308_311.tex (inlined; the line after its last line continues the line that input it)
\clearpage\SourceLeaf{385}
\pdfbookmark[0]{Section VI: Various applications of the preceding investigations}{en-section-six}\hypertarget{en-section-six}{}\zlabel{en-section-six}
\begin{center}\Large SECTION VI.\par\medskip\normalsize VARIOUS APPLICATIONS OF THE PRECEDING INVESTIGATIONS.\end{center}\BookRule{0.16\linewidth}

\Needspace{7\baselineskip}
\Article{308}
We have already indicated in several places how rich higher arithmetic is in truths useful in other parts of mathematics as well. We thought it worthwhile to treat separately some applications that deserve a fuller account. Our aim is less to exhaust this subject, which could easily fill several volumes, than to illustrate it with a few examples. In this section we will first discuss the decomposition of fractions into simpler ones, then the conversion of common fractions into decimals. Next we will explain a new method of exclusion for solving indeterminate equations of the second degree, and finally give new, convenient methods for distinguishing primes from composite numbers and finding the factors of the latter. In the following section we will establish the general theory of a particular kind of functions, which extends very widely throughout analysis, insofar as it is very closely connected with higher arithmetic. In particular, we will seek to advance the theory of the division of the circle, of which only the first elements have so far become known.

\Needspace{9\baselineskip}\begin{center}\textit{Decomposition of fractions into simpler ones.}\end{center}

\Needspace{7\baselineskip}
\Article{309}
\textsc{Problem.} \textit{Decompose a fraction \(\frac mn\), whose denominator \(n\) is the product of two coprime numbers \(a,b\), into two other fractions with denominators \(a,b\).}

\SourceLeaf{386}
\textit{Solution.} Let the required fractions be \(\frac xa,\frac yb\). Then we must have \(bx+ay=m\). Thus \(x\) is a root of the congruence \(bx\equiv m\; (\mathrm{mod}.\ a)\), which can be found by Section II, while \(y\)\(=\frac{m-bx}{a}\).

As we know, the congruence \(bx\equiv m\) has infinitely many roots, all congruent modulo \(a\), but just one that is positive and less than \(a\). However, \(y\) may also turn out negative. We hardly need to point out that \(y\) can also be found from the congruence \(ay\equiv m\; (\mathrm{mod}.\ b)\), and \(x\) from the equation \(x=\frac{m-ay}{b}\). — \textit{For example}, given the fraction \(\frac{58}{77}\), the number \(4\) is the value of the expression \(\frac{58}{11}\; (\mathrm{mod}.\ 7)\), so \(\frac{58}{77}\) decomposes into \(\frac47+\frac2{11}\).

\Needspace{7\baselineskip}
\Article{310}
Suppose a fraction \(\frac mn\) is given whose denominator \(n\) is the product of any number of pairwise coprime factors \(a,b,c,d\), and so on. By the preceding article it can first be decomposed into two fractions with denominators \(a\) and \(bcd\), and so on; the second can again be decomposed into two with denominators \(b\) and \(cd\), and so on; the latter again into two, and so on. Finally the given fraction takes the form \[\frac mn=\frac\alpha a+\frac\beta b+\frac\gamma c+\frac\delta d+\text{etc.}\]
Clearly we may take the numerators \(\alpha,\beta,\gamma,\delta\), and so on, positive and less than their respective denominators, except the last. Once the others have been determined, the last is no longer arbitrary, and may even be negative or greater than its denominator, since we do not assume \(m<n\). It will then usually be useful to put it in the form \(\frac\varepsilon e\mp k\), with \(\varepsilon\) positive and less than \(e\), and \(k\) an integer. Finally, \(a,b,c\), and so on, can clearly be chosen as primes or powers of primes.

\textit{Example.} The fraction \(\frac{391}{924}\), with denominator \(=4.3.7.11\), decomposes in this way into \(\frac14+\frac{40}{231}\); \(\frac{40}{231}\) into \(\frac23-\frac{38}{77}\); and \(-\frac{38}{77}\) into \(\frac17-\frac7{11}\). Thus, writing \(\frac4{11}-1\) for \(-\frac7{11}\), we get \(\frac{391}{924}=\frac14+\frac23+\frac17+\frac4{11}-1\).

\Needspace{7\baselineskip}
\Article{311}
A fraction \(\frac mn\) can be put in the form \(\frac\alpha a+\frac\beta b+\text{etc.}\mp k\) in \textit{only one way}, with \(\alpha,\beta\), and so on, positive and less than \(a,b\), and so on. For suppose \[\frac mn=\frac\alpha a+\frac\beta b+\frac\gamma c+\text{etc.}\mp k=\frac{\alpha^{\prime}}a+\frac{\beta^{\prime}}b+\frac{\gamma^{\prime}}c+\text{etc.}\mp k^{\prime}\]
\SourceLeaf{387}
with \(\alpha^{\prime},\beta^{\prime}\), and so on, likewise positive and less than \(a,b\), and so on. Then necessarily \(\alpha=\alpha^{\prime},\ \beta=\beta^{\prime},\ \gamma=\gamma^{\prime}\), and so on, and \(k=k^{\prime}\). Multiplying by \(n=abc\), and so on, clearly gives \(m\equiv\alpha bcd\text{ etc.}\equiv\alpha^{\prime}bcd\text{ etc.}\; (\mathrm{mod}.\ a)\). Since \(bcd\), and so on, is coprime to \(a\), necessarily \(\alpha\equiv\alpha^{\prime}\), and hence \(\alpha=\alpha^{\prime}\). Likewise \(\beta=\beta^{\prime}\), and so on, from which \(k=k^{\prime}\) also follows at once. Now we are entirely free to choose which denominator's numerator to calculate first. So \textit{all} the numerators can clearly be found in the same way as \(\alpha\) in the preceding article: \(\beta\) from the congruence \(\beta acd\text{ etc.}\equiv m\; (\mathrm{mod}.\ b)\), \(\gamma\) from \(\gamma abd\text{ etc.}\equiv m\; (\mathrm{mod}.\ c)\), and so on. The sum of all the fractions found in this way either equals the given fraction \(\frac mn\), or differs from it by an integer \(=k\). This also gives us a check on the calculation. Thus, in the example of the preceding article, the values of the expressions \(\frac{391}{231}\; (\mathrm{mod}.\ 4)\), \(\frac{391}{308}\; (\mathrm{mod}.\ 3)\), \(\frac{391}{132}\; (\mathrm{mod}.\ 7)\), \(\frac{391}{84}\; (\mathrm{mod}.\ 11)\) immediately give the numerators \(1,2,1,4\) corresponding to the denominators \(4,3,7,11\), and the sum of these fractions is found to exceed the given fraction by one.

\clearpage
%% ---- begin sections/sixth_section_312_315.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Conversion of common fractions into decimals.}\end{center}

\Needspace{7\baselineskip}
\Article{312}
\textsc{Definition.} When a common fraction is converted into a decimal, we call the sequence of decimal digits\HistoricalNote{*)}{For brevity we restrict the following investigation to the usual decimal system, since it can easily be extended to any other.} (excluding the integer part, if there is one), whether finite or continuing indefinitely, the fraction's \textit{mantissa}. We use this expression, otherwise customary only for logarithms, in a wider sense. Thus, \textit{for example}, the mantissa of the fraction \(\frac18\) is \(125\), that of \(\frac{35}{16}\) is \(1875\), and that of \(\frac2{37}\) is \(054054\ldots\), continuing indefinitely.

It follows at once from this definition that the fractions \(\frac ln,\frac mn\), which have the same denominator, have the same or different mantissas according as their numerators \(l,m\) are congruent or incongruent modulo \(n\). A finite mantissa does not change if any number of zeros are added on the right. The mantissa of the fraction \(\frac{10m}{n}\) is obtained by removing the first digit from the mantissa of \(\frac mn\). More generally, the mantissa of \(\frac{10^\nu m}{n}\) is found by removing the first \(\nu\) digits from that of \(\frac mn\). The mantissa of \(\frac1n\) begins at once with a significant digit, \textit{that is}, one different from zero, if \(n\) is not \(>10\). But if \(n>10\), and the denominator is unequal to any power of \(10\) and has \(k\) digits, the first \(k-1\) digits of the mantissa of \(\frac1n\) are zeros, and only the next, the \(k\)-th, is significant. It follows easily that if \(\frac ln,\frac mn\) have different mantissas, \textit{that is},
\SourceLeaf{388}
if \(l,m\) are incongruent modulo \(n\), these mantissas certainly cannot agree in their first \(k\) digits, but must differ at or before the \(k\)-th digit.

\Needspace{7\baselineskip}
\Article{313}
\textsc{Problem.} \textit{Given the denominator of a fraction \(\frac mn\) and the first \(k\) digits of its mantissa, find the numerator \(m\), which we suppose less than \(n\).}

\textit{Solution.} Regard those \(k\) digits as an integer, multiply it by \(n\), and divide the product by \(.10^k\), or remove the last \(k\) digits. If the quotient is an integer, that is, if the digits removed are zeros, it is clearly the required numerator and the given mantissa is complete. Otherwise the required numerator is the next greater integer: the quotient increased by one after the following decimal digits have been discarded. The reason for this rule is so easily seen from the observations at the end of the preceding article that a fuller explanation is unnecessary.

\textit{Example.} If the first two digits of the mantissa of a fraction with denominator \(23\) are known to be \(69\), we have the product \(23.69=1587\). Removing its last two digits and adding one gives the required numerator \(=16\).

\Needspace{7\baselineskip}
\Article{314}
We begin with fractions whose denominators are primes or powers of primes, and will later show how the others can be reduced to these. First we observe at once that the mantissa of a fraction \(\frac a{p^\mu}\), whose numerator \(a\) we always suppose not divisible by the prime \(p\), is finite and has \(\mu\) digits if \(p=2\) or \(=5\). In the former case this mantissa, regarded as an integer, \(=5^\mu a\), and in the latter, \(=2^\mu a\). These facts are so obvious that they need no explanation.

If \(p\) is any other prime, however, \(10^r a\) is never divisible by \(p^\mu\), however large \(r\) is taken. Thus the mantissa of \(F=\frac a{p^\mu}\) must continue indefinitely. Suppose \(10^e\) is the lowest power of \(10\) congruent to unity modulo \(p^\mu\). Compare Section III, where we showed that \(e\) either equals \((p-1)p^{\mu-1}\) or is a proper divisor of it. It is easy to see that \(10^e a\) is also the first number in the series \(10a,100a\), \(1000a\), and so on, congruent to \(a\) modulo the same number. Now, by Article \(312\), the mantissas of the fractions \(\frac{10a}{p^\mu},\frac{100a}{p^\mu}\ldots\frac{10^e a}{p^\mu}\) arise by removing from the mantissa
\SourceLeaf{389}
of \(F\) the first digit, the first two \(\ldots e\) digits, respectively. So the same digits clearly repeat in this mantissa after the first \(e\) digits, and not sooner. We may call these first \(e\) digits, whose infinite repetition forms the mantissa, the \textit{period} of this mantissa or of the fraction \(F\). Clearly the length of the period, \textit{that is}, the number of digits it contains (\(=e\)), is entirely independent of the numerator \(a\), and is determined by the denominator alone. Thus, \textit{for example}, the period of \(\frac1{11}\) is \(09\), and that of \(\frac37\) is \(428571\)\HistoricalNote{*)}{The distinguished Robertson marks the beginning and end of the period by placing two dots above its first and last digits (\textit{Theory of circulating fractions, Philos. Trans.} \(1769\) \textit{p.} \(207\)), which we do not think necessary here.}.

\Needspace{7\baselineskip}
\Article{315}
Once the period of a fraction is known, its mantissa can therefore be extended to any number of digits. Further, if \(b\equiv10^\lambda a\; (\mathrm{mod}.\ p^\mu)\), the period of \(\frac b{p^\mu}\) clearly results from placing the first \(\lambda\) digits of the period of \(F\), assuming \(\lambda<e\), as we may, after the remaining \(e-\lambda\) digits. Thus, with the period of \(F\) we also have the periods of all fractions whose numerators are congruent to \(10a,100a,1000a\), and so on, modulo the denominator \(p^\mu\). Thus, \textit{for example}, since \(6\equiv3.10^2\; (\mathrm{mod}.\ 7)\), the period of \(\frac67\) is obtained at once from that of \(\frac37\) as \(857142\).

Whenever \(p^\mu\) is the modulus and \(10\) is a primitive root, by Articles \(57,89\), the period of \(\frac1{p^\mu}\) immediately gives the period of any other fraction \(\frac m{p^\mu}\) whose numerator \(m\) is not divisible by \(p\). We remove as many digits from its left and restore them on its right as there are units in the index of \(m\), with \(10\) taken as base. This makes clear why, in this case, \(10\) has always been taken as base in Table I; see Article \(72\).

\begin{samepage}
But when \(10\) is not a primitive root, the period of \(\frac1{p^\mu}\) gives only the periods of fractions whose numerators are congruent to some power of \(10\) modulo \(p^\mu\). Let \(10^e\) be the lowest power of \(10\) congruent to unity modulo \(p^\mu\), let \((p-1)p^{\mu-1}=ef\), and take as base a primitive root \(r\) for which the index of \(10\) is \(f\), by Article \(71\). In this system the numerators of the fractions whose periods can be obtained from that of \(\frac1{p^\mu}\) have indices \(f,2f,3f\ldots ef-f\). Similarly, the period of \(\frac r{p^\mu}\) gives the periods of fractions whose numerators \(10r,100r,1000r\), and so on, correspond to the indices \(f+1,2f+1,3f+1\), and so on. The period of the fraction with numerator \(rr\), whose index is \(2\), gives the periods of fractions whose numerators
\SourceLeaf{390}
have indices \(f+2,2f+2,3f+2\), and so on. More generally, the period of the fraction with numerator \(r^i\) gives the periods of fractions whose numerators have indices \(f+i,2f+i,3f+i\), and so on. It follows easily that, once we have the periods of the fractions with numerators \(1,r,rr,r^3\GaussFourDots r^{f-1}\), all the others can be deduced by transposition alone, using the following rule. Let the index of the numerator \(m\) of the given fraction \(\frac m{p^\mu}\), in the system with base \(r\), \(=i\), which we suppose less than \((p-1)p^{\mu-1}\). By division by \(f\), put \(i=\alpha f+\varbeta\), with \(\alpha,\varbeta\) positive integers, or also \(0\), and \(\varbeta<f\). Then the period of \(\frac m{p^\mu}\) is obtained from the period of the fraction with numerator \(r^{\varbeta}\), and so \(1\) when \(\varbeta=0\), by placing its first \(\alpha\) digits after the others. Thus we retain that very period when \(\alpha=0\). This sufficiently explains why, in constructing Table I, we followed the rule explained in Article \(72\).
\par\end{samepage}

\clearpage
%% ---- begin sections/sixth_section_316_318.tex (inlined; the line after its last line continues the line that input it)
\Needspace{7\baselineskip}
\Article{316}
Following these principles, we have constructed a table of the necessary periods for all denominators of the form \(p^\mu\) below \(1000\). We will publish it in full, or even extended further, when an occasion arises. Here Table III, carried only as far as \(100\), may suffice as a sample; it hardly needs explanation. For denominators for which \(10\) is a primitive root, it gives the periods of fractions with numerator \(1\), namely for \(7,17,19,23\SourceUncertain{,}{.}29,47,59,61,97\). For the others it gives \(f\) periods corresponding to the numerators \(1,r,rr,\ldots r^{f-1}\), distinguished by the attached numbers \((0),(1),(2)\), and so on. The same primitive root has always been chosen as base \(r\) as in Table I. Thus the rules of the preceding article give the period of any fraction whose denominator is in this table, after the numerator's index has been calculated from Table I. For denominators so small, however, we can complete the task just as easily without Table I. By ordinary division we calculate as many initial digits of the required mantissa as Article \(313\) requires to distinguish it from all others with the same denominator, no more than \(2\) for Table III. We then examine all the periods corresponding to the given denominator until we reach those initial digits, which will undoubtedly mark the beginning of the period. But we must point out that these digits may also be separated: the first, or several of them, may form the end of a period, and the remaining digit or digits its beginning.

\textit{Example.} We seek the period of \(\frac{12}{19}\). Here, for the modulus \(19\), Table I
\SourceLeaf{391}
gives \(\operatorname{ind.}12=2\operatorname{ind.}2+\operatorname{ind.}3=39\equiv3\; (\mathrm{mod}.\ 18)\), by Article \(57\). In this case there is just one period, corresponding to the numerator \(1\), so we must move its first three digits to the end. This gives the required period \(631578947368421052\). — The beginning of the period could have been found just as easily from its first two digits \(63\).

If we want the period of \(\frac{45}{53}\), then, for the modulus \(53\), \(\operatorname{ind.}45=2\operatorname{ind.}3 +\operatorname{ind.}5=49\). Here the number of periods is \(4=f\), and \(49=12f+1\), so, from the period marked \((1)\), the first \(12\) digits must be placed after the last digit. The required period is therefore \(8490566037735\). In this case the initial digits \(84\) are separated in the table.

We further observe that Table III can also give the number corresponding to a given index for a given modulus, listed there under the heading of denominator, as we promised in Article \(59\). By the preceding results, we can clearly find the period of the fraction whose numerator, though unknown, corresponds to the given index. It is enough to take as many initial digits of this period as the denominator has digits. From them, Article \(313\) gives the numerator, or the required number corresponding to the given index.

\Needspace{7\baselineskip}
\Article{317}
The preceding results give, without calculation, as many digits as we want of the mantissa of any fraction whose denominator is a prime or a power of a prime within the table's limits. But the investigations at the beginning of this section extend the table's range much further, to all fractions whose denominators are products of primes or powers of primes within those limits. For such a fraction can be decomposed into others whose denominators are these factors, and these can be converted into decimals to any number of digits; it remains only to add them. We hardly need to point out that the last digit of the resulting sum may be less than the correct one. But the shortfall clearly cannot reach as many units as there are individual fractions being added. It is therefore useful to calculate these to a few more digits than we want the given fraction to be correct to. As an example, consider the fraction \(\frac{6099380351}{1271808720}=F\)\HistoricalNote{*)}{This fraction is one of those that approximate the square root of \(23\) as closely as possible; its excess is less than seven units in the twentieth decimal place.}, whose denominator is the product of the numbers
\SourceLeaf{392}
\(16,\allowbreak 9,\allowbreak 5,\allowbreak 49,\allowbreak 13,\allowbreak 47,\allowbreak 59\). By the rules above we find \(F=1+\frac{11}{16}+\frac49+\frac45+\frac{22}{49}+\frac5{13}+\frac7{47}+\frac{52}{59}\). These individual fractions are converted into decimals as follows:
\[\renewcommand{\arraystretch}{1.25}\begin{array}{r@{\;}c@{\;}l@{\quad}l@{\quad}l}
1&{}={}&1&&\\
\frac{11}{16}&{}={}&0,6875&&\\
\frac45&{}={}&0,8&&\\
\frac49&{}={}&0,4444444444&4444444444&44\\
\frac{22}{49}&{}={}&0,4489795918&3673469387&75\\
\frac5{13}&{}={}&0,3846153846&1538461538&46\\
\frac7{47}&{}={}&0,1489361702&1276595744&68\\
\frac{52}{59}&{}={}&0,8813559322&0338983050&84\\\hline
F&{}={}&4,7958315233&1271954166&17
\end{array}\]
The shortfall of this sum from the correct value is certainly less than five units in the last, twenty-second, digit, so the first twenty-one digits cannot be changed by it. Extending the calculation to more digits replaces the last two digits \(17\) by \(1893936\ldots\). — Anyone will see, even without our pointing it out, that this method of converting common fractions into decimals is particularly suited to the case where many decimal digits are wanted. When a few suffice, ordinary division or logarithms can usually be used just as conveniently.

\Needspace{28\baselineskip}
\Article{318}
We have thus reduced the conversion of fractions whose denominators are composed of several distinct primes to the case where the denominator is a prime or a power of a prime. So we will add only a few observations about their mantissas. If the denominator contains neither the factor \(2\) nor \(5\), the mantissa here too consists of periods. For in this case as well the series \(10,\allowbreak 100,\allowbreak 1000\) eventually reaches a term congruent to unity modulo the denominator. The exponent of this term, which can easily be determined by Article \(92\), also gives the length of the period, independently of the numerator, provided the latter is coprime to the denominator. — But if the denominator has the form \(2^\alpha5^\beta N\), where \(N\) is coprime to \(10\), and \(\alpha\) and \(\beta\) are numbers at least one of which is not \(0\), the mantissa begins to consist of periods after the first \(\alpha\) or \(\beta\) digits, according as \(\alpha\) or \(\beta\) is greater. These periods agree in length with those of fractions with denominator \(N\).
\SourceLeaf{393}
This follows very easily from the decomposition of that fraction into two others with denominators \(2^\alpha5^\beta\) and \(N\), the former of which terminates after the first \(\alpha\) or \(\beta\) digits. — We could add many other observations on this subject, especially on devices for constructing a table like III as quickly as possible. For brevity we leave them out here all the more readily because much on this subject has already been given both by the distinguished Robertson in the work cited and by the distinguished Bernoulli (\textit{Nouv. Mém. de l'Ac. de Berlin} \(1771\ p.\ 273\)).

\clearpage
%% ---- begin sections/sixth_section_319_322.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Solving the congruence \(xx\equiv A\) by the method of exclusion.}\end{center}

\Needspace{6\baselineskip}
\Article{319}
We treated the \textit{solvability} of the congruence \(xx\equiv A\; (\mathrm{mod}.\ m)\), which is equivalent to the indeterminate equation \(xx=A+my\), in Section IV (Article \(146\)) in such a way that nothing further seems to be desired. As for finding the unknown itself, however, we have already observed above (Article \(152\)) that indirect methods are far preferable to direct ones. If \(m\) is a prime number (to which case the others are easily reduced), we could use the table of indices I for this purpose, combined with III according to the observation in Article \(316\), as we showed more generally in Article \(60\); but this method would be restricted to the limits of the table. For these reasons, we hope that lovers of arithmetic will welcome the following general and convenient method.

First of all, we observe that it is enough to find only those values of \(x\) that are positive and no greater than \(\frac12m\), since every other value is congruent modulo \(m\) to one of these or its negative. For such a value of \(x\), the value of \(y\) must lie between the bounds \(-\frac Am\) and \(\frac14m-\frac Am\). The method that immediately suggests itself would therefore consist in taking each value of \(y\) within these bounds (denoting their collection by \(\Omega\)), calculating the value of \(A+my\), which we shall denote by \(V\), and retaining only those for which \(V\) is a square. When \(m\) is a small number (\textit{e.g.} below \(40\)), this trial is so brief that there is hardly any need to shorten it; but when \(m\) is large, the work can be shortened as much as we please by the following \textit{method of exclusion}.

\Needspace{6\baselineskip}
\Article{320}
Let \(E\) be any integer coprime to \(m\) and greater than \(2\), and let all its distinct quadratic nonresidues (\textit{i.e.} incongruent modulo \(E\)) be \(a,\allowbreak b,\allowbreak c\), etc.;
\SourceLeaf{394}
finally, let the roots of the congruences
\[A+my\equiv a,\quad A+my\equiv b,\quad A+my\equiv c\quad\text{etc. modulo }E\]
be \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., which may all be taken positive and less than \(E\). If, then, \(y\) is assigned a value congruent to one of these numbers \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., modulo \(E\), the resulting value of \(V=A+my\) will be congruent to one of \(a,\allowbreak b,\allowbreak c\), etc., and hence a nonresidue of \(E\); it therefore cannot be a square. Thus, from \(\Omega\), all the numbers of the forms \(Et+\alpha,\allowbreak Et+\beta,\allowbreak Et+\gamma\), etc., can at once be excluded as useless, and it will be enough to try the remaining numbers, whose collection we shall call \(\Omega^{\prime}\). In this operation, the number \(E\) may be called an \textit{exclusion number}.

Now, taking another suitable number \(E^{\prime}\) as an exclusion number, we shall find in exactly the same way as many numbers \(\alpha^{\prime},\allowbreak \beta^{\prime},\allowbreak \gamma^{\prime}\), etc., as it has distinct quadratic nonresidues, to which \(y\) cannot be congruent modulo \(E^{\prime}\). We may therefore again remove from \(\Omega^{\prime}\) all the numbers of the forms \(E^{\prime}t+\alpha^{\prime},\allowbreak E^{\prime}t+\beta^{\prime},\allowbreak E^{\prime}t+\gamma^{\prime}\), etc. We can continue in this way, using further exclusion numbers, until the collection of numbers in \(\Omega\) has been reduced so much that actually trying all those left seems no more difficult than making further exclusions.

\textit{Example.} Given the equation \(xx=22+97y\), the bounds for the values of \(y\) will be \(-\frac{22}{97}\) and \(24\frac14-\frac{22}{97}\), so that, since the value \(0\) is obviously useless, \(\Omega\) will contain the numbers \(1,\allowbreak 2,\allowbreak 3\ldots24\). For \(E=3\) there is just one nonresidue, \(a=2\), giving \(\alpha=1\); hence we must exclude from \(\Omega\) all numbers of the form \(3t+1\), and the number of those remaining, \(\Omega^{\prime}\), will be \(16\). Similarly, for \(E=4\) we have \(a=2,\allowbreak b=3\), giving \(\alpha=0,\allowbreak \beta=1\); hence the numbers of the forms \(4t\) and \(4t+1\) must be rejected, leaving these eight: \(2,\allowbreak 3,\allowbreak 6,\allowbreak 11,\allowbreak 14,\allowbreak 15,\allowbreak 18,\allowbreak 23\). Likewise, for \(E=5\), we find that the numbers of the forms \(5t\) and \(5t+3\) must be rejected, leaving \(2,\allowbreak 6,\allowbreak 11,\allowbreak 14\). The exclusion number \(6\) would remove numbers of the forms \(6t+1\) and \(6t+4\), but these, which coincide with the numbers of the form \(3t+1\), are already absent. The exclusion number \(7\) removes the numbers of the forms \(7t+2,\allowbreak 7t+3,\allowbreak 7t+5\), leaving \(6,\allowbreak 11,\allowbreak 14\). Substituting these for \(y\) gives, respectively, \(V=604,\allowbreak 1089,\allowbreak 1380\), of which only the second value is a square; hence \(x=\mp33\).
\SourceLeaf{395}

\Needspace{6\baselineskip}
\Article{321}
The operation with the exclusion number \(E\) removes, from the values of \(V\) corresponding to the values of \(y\) in \(\Omega\), all those that are quadratic nonresidues of \(E\), while leaving the residues of the same number untouched. It is therefore easy to see that using the exclusion numbers \(E\) and \(2E\) makes no difference if \(E\) is odd, since in this case \(E\) and \(2E\) have the same residues and nonresidues. Hence, if the numbers \(3,\allowbreak 4,\allowbreak 5\), etc., are used successively as exclusion numbers, the numbers \(6,\allowbreak 10,\allowbreak 14\), etc., which are twice odd numbers, must be skipped as superfluous. It is also clear that the two operations with the exclusion numbers \(E,\allowbreak E^{\prime}\) remove all those values of \(V\) that are nonresidues of both \(E,\allowbreak E^{\prime}\) or of one of them, leaving those that are residues of both. Now, when \(E\) and \(E^{\prime}\) have no common divisor, all the numbers removed are nonresidues of the product \(EE^{\prime}\), and all those left are its residues. It is therefore evident that using the exclusion number \(EE^{\prime}\) has exactly the same effect in this case as using both \(E,\allowbreak E^{\prime}\), and is thus superfluous after these have been used. We may therefore also skip all exclusion numbers that can be resolved into two coprime factors, and it will be enough to use prime numbers that do not divide \(m\), or powers of primes. Finally, it is clear that, after the exclusion number \(p^\mu\), a power of the prime \(p\), has been used, the exclusion number \(p\) or \(p^\nu\), where \(\nu<\mu\), becomes superfluous. For, since \(p^\mu\) has left only its own residues among the values of \(V\), certainly no nonresidues of \(p\) or of any lower power \(p^\nu\) can remain. If, however, \(p\) or \(p^\nu\) has already been used before \(p^\mu\), the latter can evidently remove only those values of \(V\) that are at once residues of \(p\) (or \(p^\nu\)) and nonresidues of \(p^\mu\); hence it will be enough to take only nonresidues of \(p^\mu\) of this kind for \(a,\allowbreak b,\allowbreak c\), etc.

\Needspace{6\baselineskip}
\Article{322}
The calculation of the numbers \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., corresponding to any given exclusion number \(E\) is greatly shortened by the following observations. Let \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\), etc., be roots of the congruences \(my\equiv a,\allowbreak my\equiv b,\allowbreak my\equiv c\), etc., \((\mathrm{mod.}\ E)\), and \(k\) a root of \(my\equiv-A\); it will then be clear that \(\alpha\equiv\mathfrak A+k,\allowbreak \beta\equiv\mathfrak B+k,\allowbreak \gamma\equiv\mathfrak C+k\), etc. Now, if we really had to obtain \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\), etc., by solving these congruences, this way of finding \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., would certainly be no shorter than the one shown above; but this is by no means necessary. For, first, if \(E\) is a prime number and \(m\) a quadratic residue of \(E\), it follows from Article \(98\) that \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\), etc.,
\SourceLeaf{396}
which are the values of the expressions \(\frac am,\allowbreak \frac bm,\allowbreak \frac cm\), etc., \((\mathrm{mod.}\ E)\), are distinct nonresidues of \(E\), and therefore coincide exactly with \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., apart from their order, which does not matter here. If, under the same assumption, \(m\) is a nonresidue of \(E\), the numbers \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\), etc., will coincide with all the quadratic residues except \(0\). If \(E\) is the square of an odd prime number, \(=pp\), and \(p\) has already been used as an exclusion number, it is enough, by the preceding article, to take for \(a,\allowbreak b,\allowbreak c\), etc., those nonresidues of \(pp\) that are residues of \(p\), \textit{i.e.} the numbers \(p,\allowbreak 2p,\allowbreak 3p\ldots pp-p\) (namely, all numbers below \(pp\) except \(0\) that are divisible by \(p\)). It is then easy to see that \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\), etc., must give exactly the same numbers, only in a different order. Similarly, if, after the exclusion numbers \(p\) and \(pp\) have been used, we put \(E=p^3\), it will be enough to take for \(a,\allowbreak b,\allowbreak c\), etc., the products of the individual nonresidues of \(p\) by \(pp\); then \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\), etc., will give either the same numbers or the products of \(pp\) by the individual residues of \(p\) except \(0\), according as \(m\) is a residue or a nonresidue of \(p\). In general, taking for \(E\) any power of a prime number, say \(p^\mu\), after all lower powers have been used, we shall obtain for \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\), etc., the products of \(p^{\mu-1}\) either by all numbers less than \(p\), always excepting \(0\), when \(\mu\) is even; or by all nonresidues of \(p\) less than \(p\), when \(\mu\) is odd and \(mRp\); or by all residues, when \(mNp\). — If \(E=4\), and hence \(a=2,\allowbreak b=3\), we have for \(\mathfrak A,\allowbreak \mathfrak B\) either \(2\) and \(3\) or \(2\) and \(1\), according as \(m\equiv1\) or \(\equiv3\; (\mathrm{mod}.\ 4)\). If, after using the exclusion number \(4\), we put \(E=8\), we have \(\alpha=5\), giving \(\mathfrak A\) the values \(5,\allowbreak 7,\allowbreak 1,\allowbreak 3\), according as \(m\equiv1,\allowbreak 3,\allowbreak 5,\allowbreak 7\; (\mathrm{mod}.\ 8)\). In general, however, if \(E\) is any higher power of two, say \(2^\mu\), after the lower powers have been used, we must put \(a=2^{\mu-1},\allowbreak b=3.2^{\mu-2}\) when \(\mu\) is even, giving \(\mathfrak A=2^{\mu-1},\allowbreak \mathfrak B=3.2^{\mu-2}\) or \(=2^{\mu-2}\), according as \(m\equiv1\) or \(\equiv3\); but when \(\mu\) is odd, we must put \(a=5.2^{\mu-3}\), giving \(\mathfrak A\) equal to the product of \(2^{\mu-3}\) by \(5,\allowbreak 7,\allowbreak 1\) or \(3\), according as \(m\equiv1,\allowbreak 3,\allowbreak 5\) or \(7\; (\mathrm{mod}.\ 8)\).

Those familiar with the subject will, moreover, readily devise an apparatus by which the useless values of \(y\) can be removed \textit{mechanically} from \(\Omega\), once the numbers \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., have been calculated for as many exclusion numbers as seem necessary; but we cannot discuss this here, any more than other devices for shortening the work.

\clearpage
%% ---- begin sections/sixth_section_323_325.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Solving the indeterminate equation \(mxx+nyy=A\) by exclusions.}\end{center}

\Needspace{6\baselineskip}
\Article{323}
In Section V we showed how to find all representations of a given number \(A\) by the binary form \(mxx+nyy\),
\SourceLeaf{397}
or the solutions of the indeterminate equation \(mxx+nyy=A\), by a general method whose brevity, too, seems to leave nothing to be desired if all the values of the expression \(\surd{-mn}\) are already known modulo \(A\) itself and modulo that number divided by its square factors. Here, however, for the case where \(mn\) is positive, we shall explain a solution much more convenient than the direct one if those values must first be calculated for the latter. We shall assume that the numbers \(m\), \(n\) and \(A\) are positive and pairwise coprime, since the other cases can easily be reduced to this one. It is also evident that it is enough to find positive values of \(x,\allowbreak y\), since the others follow simply by changing the signs.

It is clear that \(x\) must be such that \(\frac{A-mxx}{n}\), for which we shall write \(V\), is positive, integral and a square. The first condition requires that \(x\) be no greater than \(\surd{\frac Am}\); the second holds of itself when \(n=1\), and otherwise requires that the value of the expression \(\frac Am\; (\mathrm{mod}.\ n)\) be a quadratic residue of \(n\). Denoting all the distinct values of the expression \(\surd{\frac Am}\; (\mathrm{mod}.\ n)\) by \(\pm r,\allowbreak \pm r^{\prime}\), etc., we must have \(x\) of one of the forms \(nt+r,\allowbreak nt-r,\allowbreak nt+r^{\prime}\), etc. The simplest procedure would therefore be to take all numbers of these forms below the bound \(\surd{\frac Am}\) (denoting their collection by \(\Omega\)), substitute them for \(x\), and retain only those for which \(V\) becomes a square. In the next article we shall show how to shorten this trial as much as we please.

\Needspace{6\baselineskip}
\Article{324}
The method of exclusion by which we shall do this consists, as in the preceding investigation, in taking several numbers at will, which here too we shall call \textit{exclusion numbers}, finding the values of \(x\) for which the value of \(V\) is a quadratic nonresidue of these exclusion numbers, and removing such values of \(x\) from \(\Omega\). Reasoning entirely analogous to that given in Article \(321\) shows that we need use only exclusion numbers that are primes or powers of primes. For an exclusion number of the latter kind, we need remove from the values of \(V\) only those of its nonresidues that are residues of all lower powers of the same prime, provided the exclusions with these have already been made.

Let the exclusion number therefore be \(E=p^\mu\), including the case \(\mu=1\), where \(p\) is a prime that does not divide \(m\), and suppose\HistoricalNote{*)}{For brevity, we include together the two cases in which \(n\) is and is not divisible by \(p\); in the latter we must put \(\nu=0\).} that \(p^\nu\) is the highest power
\SourceLeaf{398}
of the same prime by which \(n\) is divisible. Let \(a,\allowbreak b,\allowbreak c\), etc., be quadratic nonresidues of \(E\): all of them when \(\mu=1\), and the necessary ones, namely those that are residues of the lower powers, when \(\mu>1\). Calculate the roots of the congruences \(mz\equiv A-na,\allowbreak mz\equiv A-nb,\allowbreak mz\equiv A-nc\), etc., \((\mathrm{mod.}\ Ep^\nu=p^{\mu+\nu})\), and let them be \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc. It is easy to see that, if a value of \(x\) gives \(xx\equiv\alpha\) \((\mathrm{mod.}\ Ep^\nu)\), the corresponding value of \(V\) will be \(\equiv a\; (\mathrm{mod}.\ E)\), and thus a nonresidue of \(E\); and similarly for the other numbers \(\beta,\allowbreak \gamma\), etc. Conversely, it is equally easy to see that, if a value of \(x\) produces \(V\equiv a\; (\mathrm{mod}.\ E)\), then for the same value we have \(xx\equiv\alpha\; (\mathrm{mod}.\ Ep^\nu)\). Thus all values of \(x\) for which \(xx\) is congruent to none of the numbers \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., modulo \(Ep^\nu\) produce values of \(V\) congruent to none of the numbers \(a,\allowbreak b,\allowbreak c\), etc., modulo \(E\). Now select from the numbers \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., all the quadratic residues of \(Ep^\nu\), and call them \(g,\allowbreak g^{\prime},\allowbreak g^{\prime\prime}\), etc. Calculate the values of the expressions \(\surd g,\allowbreak \surd{g^{\prime}}.\surd{g^{\prime\prime}}\), etc., \((\mathrm{mod.}\ Ep^\nu)\), and suppose that these give \(\pm h,\allowbreak \pm h^{\prime},\allowbreak \pm h^{\prime\prime}\), etc. Once this has been done, it is clear that all numbers of the forms \(Ep^\nu t\pm h,\allowbreak Ep^\nu t\pm h^{\prime},\allowbreak Ep^\nu t\pm h^{\prime\prime}\), etc., can safely be removed from \(\Omega\), and that no value of \(x\) remaining in \(\Omega\) after this exclusion can correspond to a value of \(V\) of the forms \(Eu+a,\allowbreak Eu+b,\allowbreak Eu+c\), etc. Moreover, it is evident that such values of \(V\) cannot arise from any value of \(x\) at all if none of the numbers \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., are quadratic residues of \(Ep^\nu\); hence in this case the number \(E\) cannot be used as an exclusion number. — We may use as many exclusion numbers of this kind as we please, and thus reduce the collection of numbers in \(\Omega\) as much as we please.

Let us now see whether primes dividing \(m\), or powers of such primes, can also be used as exclusion numbers. Let \(B\) be the value of the expression \(\frac An\; (\mathrm{mod}.\ m)\). It is clear that \(V\) is always congruent to \(B\) modulo \(m\), whatever value is taken for \(x\), and thus that a necessary condition for the proposed equation to be solvable is that \(B\) be a quadratic residue of \(m\). Now let \(p\) denote any odd prime divisor of \(m\), which by hypothesis divides neither \(n\) nor \(A\), and hence does not divide \(B\) either. For any value of \(x\), \(V\) will be a residue of \(p\), and therefore of any power of \(p\) as well; hence \(p\) and its powers cannot serve as exclusion numbers. By exactly similar reasoning, when \(m\) is divisible by \(8\), a necessary condition for the proposed equation to be solvable is \(B\equiv1\; (\mathrm{mod}.\ 8)\). Then \(V\), for any value of \(x\), will also be \(\equiv1\) \((\mathrm{mod.}\ 8)\), and powers of two are therefore unsuitable for exclusion. — But
\SourceLeaf{399}
when \(m\) is divisible by \(4\) but not by \(8\), similar reasoning requires \(B\equiv1\) \((\mathrm{mod.}\ 4)\), and hence the value of the expression \(\frac An\; (\mathrm{mod}.\ 8)\) is either \(1\) or \(5\); denote it by \(C\). It is easy to see that, for an even value of \(x\), we have \(V\equiv C\), and for an odd value, \(V\equiv C+4\; (\mathrm{mod}.\ 8)\). Thus even values must be rejected when \(C=5\), and odd values when \(C=1\). — Finally, when \(m\) is divisible by \(2\) but not by \(4\), let \(C\), as before, be the value of the expression \(\frac An\; (\mathrm{mod}.\ 8)\), which will be \(1,\allowbreak 3,\allowbreak 5\) or \(7\); and let \(D\) be the value of \(\frac{\frac12m}{n}\; (\mathrm{mod}.\ 4)\), which will be \(1\) or \(3\). Now the value of \(V\) is evidently always \(\equiv C-2Dxx\; (\mathrm{mod}.\ 8)\), and hence, for even \(x\), \(\equiv C\), and for odd, \(\equiv C-2D\). It follows easily that all odd values of \(x\) must be rejected when \(C=1\); all even values when \(C=3\) and \(D=1\), or \(C=7\) and \(D=3\); and that all remaining values produce \(V\equiv1\; (\mathrm{mod}.\ 8)\), a residue of any power of two. In the other cases, namely when \(C=5\), or \(C=3\) and \(D=3\), or \(C=7\) and \(D=1\), we have \(V\equiv3,\allowbreak 5\) or \(7\; (\mathrm{mod}.\ 8)\), whether \(x\) is taken even or odd. Thus in these cases the proposed equation has no solution at all.

Moreover, just as we have shown here how to find the value of \(x\) by exclusions, we can, with the necessary changes, obtain the value of \(y\). The method of exclusion can therefore always be applied to the proposed problem in two ways, unless \(m=n=1\), when they coincide. Of these, the one for which \(\Omega\) contains fewer terms is generally preferable, and this can easily be estimated beforehand. — Finally, we hardly need to observe that, if after some exclusions \textit{all} numbers have disappeared from \(\Omega\), this must be regarded as a certain indication that the proposed equation is impossible.

\Needspace{6\baselineskip}
\Article{325}
\textit{Example.} Let the equation \(3xx+455yy=10857362\) be given. We shall solve it in two ways, \textit{first} by finding the values of \(x\), and then those of \(y\). The bound for the former in this case is \(\surd{3619120\frac23}\), which lies between \(1902\) and \(1903\); the value of the expression \(\frac A3\; (\mathrm{mod}.\ 455)\) is \(354\), and the values of the expression \(\surd{354}\; (\mathrm{mod}.\ 455)\) are \(\pm82,\allowbreak \pm152\), \(\pm173,\allowbreak \pm212\). Hence \(\Omega\) consists of the following \(33\) numbers: \(82,\allowbreak 152,\allowbreak 173,\allowbreak 212,\allowbreak \) \(243,\allowbreak 282,\allowbreak 303,\allowbreak 373,\allowbreak 537,\allowbreak 607,\allowbreak 628,\allowbreak 667,\allowbreak 698,\allowbreak 737,\allowbreak 758,\allowbreak 828,\allowbreak 992,\allowbreak 1062,\allowbreak 1083,\allowbreak \) \(1122,\allowbreak 1153,\allowbreak 1192,\allowbreak 1213,\allowbreak 1283,\allowbreak 1447,\allowbreak 1517,\allowbreak 1538,\allowbreak 1577,\allowbreak 1608,\allowbreak 1647,\allowbreak 1668,\allowbreak 1738,\allowbreak \) \(1902\). The number \(3\) cannot be used for exclusion in this case, because it divides \(m\). For the exclusion number \(4\) we have \(a=2,\allowbreak b=3\), giving \(\alpha=0,\allowbreak \beta=3\);
\SourceLeaf{400}
\(g=0\), and the values of the expression \(\surd{g}\ (\mathrm{mod.}\ 4)\) are \(0\) and \(2\). Thus all numbers of the forms \(4t\) and \(4t+2\), \textit{i.e.} all even numbers, must be removed from \(\Omega\); denote the sixteen remaining numbers by \(\Omega^{\prime}\). For \(E=5\), which also divides \(n\), the congruences \(mz\equiv A-2n\) and \(mz\equiv A-3n\ (\mathrm{mod.}\ 25)\) have roots \(9\) and \(24\), both residues of \(25\), and the values of the expressions \(\surd9\) and \(\surd{24}\ (\mathrm{mod.}\ 25)\) are \(\pm3,\allowbreak \ \pm7\). Removing from \(\Omega^{\prime}\) all numbers of the forms \(25t\pm3,\allowbreak \ 25t\pm7\) leaves these ten \((\Omega^{\prime\prime})\): \(173,\allowbreak 373,\allowbreak 537,\allowbreak 667,\allowbreak 737,\allowbreak 1083,\allowbreak 1213,\allowbreak 1283,\allowbreak 1517,\allowbreak 1577\). For \(E=7\), the congruences \(mz\equiv A-3n,\allowbreak \ mz\equiv A-5n,\allowbreak \ mz\equiv A-6n\) \((\mathrm{mod.}\ 49)\) have roots \(32,\allowbreak 39,\allowbreak 18\), all residues of \(49\), and the values of the expressions \(\surd{32},\allowbreak \surd{39},\allowbreak \surd{18}\ (\mathrm{mod.}\ 49)\) are \(\pm9,\allowbreak \pm23,\allowbreak \pm19\). Removing from \(\Omega^{\prime\prime}\) the numbers of the forms \(49t\pm9,\allowbreak \ 49t\pm19,\allowbreak \ 49t\pm23\) leaves these five \((\Omega^{\prime\prime\prime})\): \(537,\allowbreak 737\), \(1083,\allowbreak 1213,\allowbreak 1517\). For \(E=8\) we have \(a=5\), giving \(\alpha=5\), a nonresidue of \(8\); hence the exclusion number \(8\) cannot be used. The number \(9\) must be skipped for the same reason as \(3\). For \(E=11\), the numbers \(a,\allowbreak b\), etc., are \(2,\allowbreak 6\), \(7,\allowbreak 8,\allowbreak 10\); \(\nu=0\); hence \(\alpha,\allowbreak \beta\), etc., \(=8,\allowbreak 10,\allowbreak 5,\allowbreak 0,\allowbreak 1\), of which three are residues of \(11\), namely \(0,\allowbreak 1,\allowbreak 5\). It follows that we must remove from \(\Omega^{\prime\prime\prime}\) the numbers of the forms \(11t,\allowbreak \ 11t\pm1,\allowbreak \ 11t\pm4\), leaving \(537,\allowbreak 1083,\allowbreak 1213\). Trying these gives for \(V\) the respective values \(21961,\allowbreak 16129,\allowbreak 14161\), of which only the second and third are squares. Thus the proposed equation admits two solutions with positive values of \(x,\allowbreak y\), namely \(x=1083,\allowbreak y=127\) and \(x=1213,\allowbreak y=119\).

\textit{Second.} If we wish to find the other unknown of the same equation by exclusions, put the equation in the form \(455xx+3yy=10857362\), interchanging \(x\) and \(y\) so that all the notation of Articles \(323,\allowbreak 324\) may be retained. Here the bound for the values of \(x\) lies between \(154\) and \(155\); the value of the expression \(\frac Am\ (\mathrm{mod.}\ n)\) is \(1\), and the values of \(\surd1\ (\mathrm{mod.}\ 3)\) are \(+1\) and \(-1\). Hence \(\Omega\) contains all numbers of the forms \(3t+1\) and \(3t-1\), \textit{i.e.} all numbers not divisible by \(3\) up to and including \(154\), whose number is \(103\). Applying the rules given above, however, we find that for the exclusion numbers \(3;\allowbreak \ 4;\allowbreak \ 9;\allowbreak \ 11;\allowbreak \) \(17;\allowbreak \ 19;\allowbreak \ 23\) we must reject the numbers of the forms \(9t\pm4;\allowbreak \ 4t,\allowbreak \ 4t\pm2\), or all even numbers; \(27t\pm1,\allowbreak \ 27t\pm10;\allowbreak \ 11t,\allowbreak \ 11t\pm1,\allowbreak \ 11t\pm3;\allowbreak \ 17t\pm3,\allowbreak \ 17t\pm4,\allowbreak \ 17t\pm5\), \(17t\pm7;\allowbreak \ 19t\pm2,\allowbreak \ 19t\pm3,\allowbreak \ 19t\pm8,\allowbreak \ 19t\pm9;\allowbreak \ 23t,\allowbreak \ 23t\pm1,\allowbreak \ 23t\pm5,\allowbreak \ 23t\pm7\), \(23t\pm9,\allowbreak \ 23t\pm10\). Removing these leaves \(119,\allowbreak 127\), the only two that give \(V\) a square value, yielding the same solutions as those obtained above.
\SourceLeaf{401}

\clearpage
%% ---- begin sections/sixth_section_326_328.tex (inlined; the line after its last line continues the line that input it)
\Needspace{6\baselineskip}
\Article{326}
The preceding method is already so convenient in itself that it leaves hardly anything to be desired. Nevertheless, various devices can shorten it considerably, and we can touch on only a few of them here. We shall therefore restrict the investigation to the case where the exclusion number is an odd prime not dividing \(A\), or a power of such a prime, especially since the other cases can either be reduced to this one or treated by an analogous method. Suppose, \textit{first}, that the exclusion number \(E=p\) is a prime dividing neither of the numbers \(m,\allowbreak n\), and that the values of the expressions \(\frac Am,\allowbreak -\frac{na}m,\allowbreak -\frac{nb}m\), \(-\frac{nc}m\), etc., \((\mathrm{mod.}\ p)\) are respectively \(k,\allowbreak \mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\), etc. The numbers \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., are then found from the congruences \(\alpha\equiv k+\mathfrak A,\allowbreak \ \beta\equiv k+\mathfrak B,\allowbreak \ \gamma\equiv k+\mathfrak C\), etc., \((\mathrm{mod.}\ p)\). But the numbers \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\), etc., can be obtained without calculating the congruences, by a device entirely similar to that used in Article \(322\). They will coincide either with all nonresidues or with all residues of \(p\), except \(0\), according as the value of the expression \(-\frac mn\ (\mathrm{mod.}\ p)\), or, equivalently here, the number \(-mn\), is a residue or a nonresidue of \(p\). Thus, in \textit{example} II of the preceding article, for \(E=17\) we have \(k=7\); \(-mn=-1365\equiv12\) is a nonresidue of \(17\). Hence the numbers \(\mathfrak A,\allowbreak \mathfrak B\), etc., will be \(1,\allowbreak 2,\allowbreak 4,\allowbreak 8,\allowbreak 9,\allowbreak 13,\allowbreak 15,\allowbreak 16\), and the numbers \(\alpha,\allowbreak \beta\), etc., \(8,\allowbreak 9,\allowbreak 11,\allowbreak 15,\allowbreak 16,\allowbreak 3,\allowbreak 5,\allowbreak 6\). Of these, the residues are \(8,\allowbreak 9,\allowbreak 15,\allowbreak 16\), giving \(\pm h,\allowbreak h^{\prime}\), etc., the values \(\pm5,\allowbreak 3,\allowbreak 7,\allowbreak 4\). — Those who often have occasion to solve such problems will make their work much easier if, for several primes \(p\), they calculate the values of \(h,\allowbreak h^{\prime}\), etc., corresponding to the individual values of \(k\ (1,\allowbreak 2,\allowbreak 3\ldots p-1)\), under each of the two assumptions that \(-mn\) is a residue or a nonresidue of \(p\). We also observe that the number of values \(h,\allowbreak -h,\allowbreak h^{\prime}\), etc., is always \(\frac12(p-1)\) when both \(k\) and \(-mn\) are residues or both are nonresidues of \(p\); \(\frac12(p-3)\) when the former is \(R.\) and the latter \(NR.\); and \(\frac12(p+1)\) when the former is \(NR.\) and the latter \(R.\). But we must omit the proof of this theorem to avoid becoming too lengthy.

\textit{Second}, the cases where \(E\) is a prime dividing \(n\), or a power of an odd prime that does or does not divide \(n\), can be treated still more conveniently. We shall include all these cases together and, retaining all the notation of Article \(324\), put \(n=n^{\prime}p^\nu\), so that \(n^{\prime}\) is not divisible by \(p\). The numbers \(a,\allowbreak b,\allowbreak c\), etc., will be the products of \(p^{\mu-1}\) either by all numbers less than \(p\), except \(0\), or by all nonresidues of \(p\) below \(p\), according as \(\mu\) is even or odd; denote them generally by \(up^{\mu-1}\). Let \(k\) be the value of the expression \(\frac Am\ (\mathrm{mod.}\ p^{\mu+\nu})\). It will not be divisible by \(p\), since the same property is assumed of \(A\);
\SourceLeaf{402}
further, it is clear that all of \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., are congruent to \(k\) modulo \(p\), and hence that \(p^\mu\) excludes nothing from \(\Omega\) if \(kNp\). If, however, \(kRp\), and hence also \(kRp^{\mu+\nu}\), let \(r\) be a value of the expression \(\surd k\ (\mathrm{mod.}\ p^{\mu+\nu})\), which will not be divisible by \(p\), and \(e\) the value of \(-\frac{n^{\prime}}{2mr}\ (\mathrm{mod.}\ p)\). Then \(\alpha\equiv rr+2era p^\nu\ (\mathrm{mod.}\ p^{\mu+\nu})\), from which it follows easily that \(\alpha\) is a residue of \(p^{\mu+\nu}\), and that the values of the expression \(\surd\alpha\ (\mathrm{mod.}\ p^{\mu+\nu})\) are \(\pm(r+ea p^\nu)\); hence all of \(h,\allowbreak h^{\prime},\allowbreak h^{\prime\prime}\), etc., are expressed by \(r+uep^{\mu+\nu-1}\). Finally, it follows without difficulty that the numbers \(h,\allowbreak h^{\prime},\allowbreak h^{\prime\prime}\), etc., arise by adding \(r\) to the products of \(p^{\mu+\nu-1}\) either by all numbers below \(p\), except \(0\), when \(\mu\) is even; or by all nonresidues of \(p\) below this bound, when \(\mu\) is odd and \(eRp\), or, equivalently here, when \(-2mrn^{\prime}Rp\); or by all residues, except \(0\), when \(\mu\) is odd and \(-2mrn^{\prime}Np\).

\begin{samepage}
Moreover, once the numbers \(h,\allowbreak h^{\prime}\), etc., have been found for each exclusion number we wish to use, the exclusion itself can also be performed by mechanical operations, which anyone familiar with these matters can readily devise for themselves if it seems worth the effort.
\par\end{samepage}

Finally, we must observe that any equation \(axx+2bxy+cyy=M\) in which \(bb-ac\) is negative, \(=-D\), can easily be reduced to the form considered above. For, denoting the greatest common divisor of \(a,\allowbreak b\) by \(m\), and putting \[ a=ma^{\prime}.\quad b=mb^{\prime},\quad \frac Dm=a^{\prime}c-mb^{\prime}b^{\prime}=n,\quad a^{\prime}x+b^{\prime}y=x^{\prime} \] the equation is evidently equivalent to \(mx^{\prime}x^{\prime}+nyy=a^{\prime}M\), which can be solved by the rules given above. Of its solutions, however, we must retain only those in which \(x^{\prime}-b^{\prime}y\) is divisible by \(a^{\prime}\), or from which \(x\) acquires integer values.

\Needspace{9\baselineskip}\begin{center}\textit{Another method for solving the congruence \(xx\equiv A\) when \(A\) is negative.}\end{center}

\Needspace{6\baselineskip}\Article{327}
Just as the direct solution of the equation \(axx+2bxy+cyy=M\) given in Section V assumes the values of the expression \(\surd{(bb-ac)}\ (\mathrm{mod.}\ M)\) to be known, so, conversely, when \(bb-ac\) is negative, the indirect solution explained above supplies a very convenient method for finding these values. Especially for a very large value of \(M\), it is far preferable to the method of Article \(322\) and the following articles. We shall assume, however, that \(M\) is a prime number, or at least that its factors, if it is composite,
\SourceLeaf{403}
are still unknown. For, if we knew that a prime \(p\) divides \(M\), and that \(M=p^\mu M^{\prime}\), with \(M^{\prime}\) no longer containing the factor \(p\), it would be much more convenient to find the values of the expression \(\surd{(bb-ac)}\) separately for the moduli \(p^\mu\) and \(M^{\prime}\), the former from the values modulo \(p\), Article \(101\), and to deduce the values modulo \(M\) by combining these, Article \(105\).

We are therefore to find all the values of the expression \(\surd{-D}\ (\mathrm{mod.}\ M)\), assuming \(D\) and \(M\) positive, and \(M\) of a form of divisors of \(xx+D\), Article \(147\) and the following articles; otherwise it would already be certain that no numbers could satisfy the proposed expression. Let the required values, which always occur in opposite pairs, be \(\pm r,\allowbreak \pm r^{\prime},\allowbreak \pm r^{\prime\prime}\), etc., and let \(D+rr=Mh,\allowbreak \ D+r^{\prime}r^{\prime}=Mh^{\prime},\allowbreak \ D+r^{\prime\prime}r^{\prime\prime}=Mh^{\prime\prime}\), etc. Further, denote the classes to which the forms \((M,\allowbreak r,\allowbreak h),\allowbreak \ (M,\allowbreak -r,\allowbreak h),\allowbreak \ (M,\allowbreak r^{\prime},\allowbreak h^{\prime})\), \((M,\allowbreak -r^{\prime},\allowbreak h^{\prime}),\allowbreak \ (M,\allowbreak r^{\prime\prime},\allowbreak h^{\prime\prime}).\ (M,\allowbreak -r^{\prime\prime},\allowbreak h^{\prime\prime})\), etc., belong respectively by \(\mathfrak C,\allowbreak -\mathfrak C,\allowbreak \mathfrak C^{\prime},\allowbreak -\mathfrak C^{\prime}\), \(\mathfrak C^{\prime\prime},\allowbreak -\mathfrak C^{\prime\prime}\), etc., and their collection by \(\mathfrak G\). Generally speaking, these classes must be regarded as unknown. Nevertheless, it is clear, \textit{first}, that all are positive and properly primitive; \textit{second}, that all belong to the same genus, whose \textit{character} can easily be determined from the nature of the number \(M\), \textit{i.e.} from its relations to the individual prime divisors of \(D\), and also to \(4\) or \(8\) when these are necessary, Article \(230\). Since \(M\) is assumed to be of a form of divisors of \(xx+D\), we can be certain beforehand that this character must correspond to a genus of positive, properly primitive forms of determinant \(-D\), even if the expression \(\surd{-D}\ (\mathrm{mod.}\ M)\) should perhaps have no solutions. Thus, since this genus is known, all the classes it contains can be found; let them be \(C,\allowbreak C^{\prime},\allowbreak C^{\prime\prime}\), etc., and their collection \(G\).

It is therefore clear that each class \(\mathfrak C,\allowbreak -\mathfrak C\), etc., must be identical with some class in \(G\). Several classes in \(\mathfrak G\) may also be identical with one another, and hence with the same class in \(G\); and when \(G\) contains just one class, all those in \(\mathfrak G\) certainly coincide with it. Thus, if, from the classes \(C,\allowbreak C^{\prime},\allowbreak C^{\prime\prime}\), etc., we select the simplest forms \(f,\allowbreak f^{\prime},\allowbreak f^{\prime\prime}\), etc., one from each, a form from each class in \(\mathfrak G\) will be found among them. Now, if \(axx+2bxy+cyy\) is a form contained in the class \(\mathfrak C\), there will be two representations of \(M\) by it belonging to the value \(r\); if one is \(x=m,\allowbreak y=n\), the other is \(x=-m,\allowbreak y=-n\). The sole exception is the case \(D=1\), in which there are four representations; see Article \(180\).

It follows that, if all representations of \(M\) by each of the forms \(f,\allowbreak f^{\prime},\allowbreak f^{\prime\prime}\), etc., are found by the indirect method given above, and
\SourceLeaf{404}
the values of the expression \(\surd{-D}\ (\mathrm{mod.}\ M)\) to which the individual representations belong are then deduced, Article 154 and the following articles, \textit{all} values of this expression will be obtained, each twice, or, if \(D=1\), four times. \textit{Q. E. F.} If there are forms among \(f,\allowbreak f^{\prime}\), etc., by which \(M\) cannot be represented, this indicates that they belong to no class in \(\mathfrak G\), and they must therefore be disregarded. If, however, \(M\) cannot be represented by any of these forms, \(-D\) must be a quadratic nonresidue of \(M\). --- The following observations should also be kept in mind in these operations.

I. The representations of \(M\) by the forms \(f,\allowbreak f^{\prime}\), etc., used here are understood to be those in which the values of the indeterminates are coprime. If others occur in which these values have a common divisor \(\mu\), which can happen only when \(\mu\mu\) divides \(M\) and will certainly happen when \(-D\,\mathrm R\,\frac{M}{\mu\mu}\), they must be entirely disregarded for the present purpose, though they may be useful in another respect.

II. Other things being equal, the work is evidently easier the smaller the number of classes \(f,\allowbreak f^{\prime},\allowbreak f^{\prime\prime}\), etc., and therefore shortest when \(D\) is one of the 65 numbers given in Article 303, for which each genus contains only one class.

III. Since two such representations \(x=m,\allowbreak y=n\) and \(x=-m,\allowbreak y=-n\) always belong to the same value, it is clear that it is enough to consider only representations in which \(y\) is positive. Distinct representations \textit{of this kind} therefore always correspond to distinct values of the expression \(\surd{-D}\ (\mathrm{mod.}\ M)\), so that the number of all distinct values equals the number of all resulting representations of this kind, always excepting \(D=1\), when the former number is half the latter.

IV. Since knowing either of the two opposite values \(+r,\allowbreak -r\) immediately gives the other, the operations can be shortened somewhat further. If the value \(r\) is obtained from a representation of \(M\) by a form contained in the class \(C\), \textit{i.e.} if \(\mathfrak C=C\), the opposite value \(-r\) will evidently arise from a representation by a form in the class opposite to \(C\), which differs from the class \(C\) unless the latter is ambiguous. Hence, when not all classes in \(G\) are ambiguous, only half the remaining classes need be considered: one from each opposite pair. The other can be disregarded, since, without calculation, we can already foresee that its values will be opposite to those supplied by the first. When \(C\) is ambiguous, however, both values \(r\) and \(-r\) arise from it together. Namely, if the ambiguous form selected from \(C\) is
\SourceLeaf{405}
\(axx+2bxy+cyy\), and the value \(r\) came from the representation \(x=m,\allowbreak y=n\), the value \(-r\) will come from \(x=-m-\frac{2bn}{a},\allowbreak \ y=n\).

\begin{samepage}
V. In the case \(D=1\), there is just one class altogether, from which we may suppose that the form \(xx+yy\) has been selected. If the value \(r\) comes from the representation \(x=m,\allowbreak y=n\), the same value comes from \(x=-m,\allowbreak y=-n;\allowbreak \ x=n,\allowbreak y=-m;\allowbreak \ x=-n,\allowbreak y=m\), and the opposite value \(-r\) from \(x=m,\allowbreak y=-n;\allowbreak x=-m,\allowbreak y=n;\allowbreak \ x=n,\allowbreak y=m;\allowbreak \ x=-n,\allowbreak y=-m\). Thus one of these eight representations, which constitute a single decomposition, is enough, provided we associate the opposite value with the one obtained.
\par\end{samepage}

VI. By Article 155, the value of the expression \(\surd{-D}\ (\mathrm{mod.}\ M)\) to which the representation \(M=amm+2bmn+cnn\) belongs is \(\mu(mb+nc)-\nu(ma+nb)\), or any number congruent to it modulo \(M\), with \(\mu,\allowbreak \nu\) chosen so that \(\mu m+\nu n=1\). Denoting such a value by \(v\), we have \[\begin{aligned}
mv&\equiv\mu m(mb+nc)-\nu(M-mnb-nnc)\\
&\equiv(\mu m+\nu n)(mb+nc)\equiv mb+nc\ (\mathrm{mod.}\ M)
\end{aligned}\] Thus \(v\) is a value of the expression \(\frac{mb+nc}{m}\ (\mathrm{mod.}\ M)\); similarly, we find that \(v\) is a value of the expression \(-\frac{ma+nb}{n}\ (\mathrm{mod.}\ M)\). These formulas are often preferable to the one from which they were deduced.

\Needspace{6\baselineskip}\Article{328}
\textit{Examples.} I. We seek all values of the expression \(\surd{-1365}\ (\mathrm{mod.}\ 5428681=M)\). The number \(M\) is here \(\equiv1,\allowbreak 1,\allowbreak 1,\allowbreak 6,\allowbreak 11\ (\mathrm{mod.}\ 4,\allowbreak 3,\allowbreak 5,\allowbreak 7,\allowbreak 13)\), and is therefore of a form of divisors of \(xx+1,\allowbreak \ xx+3,\allowbreak \ xx-5\), and of a form of non-divisors of \(xx+7,\allowbreak \ xx-13\), and hence of a form of divisors of \(xx+1365\). The character of the genus in which the classes \(\mathfrak G\) are found will be \(1,\allowbreak 4;\allowbreak \ R3;\allowbreak \ R5;\allowbreak \ N7;\allowbreak \ N13\). This genus contains just one class, from which we choose the form \(6xx+6xy+229yy\). To find all representations of \(M\) by it, we put \(2x+y=x^{\prime}\), giving \(3x^{\prime}x^{\prime}+455yy=2M\). This equation admits four solutions in which \(y\) is positive, namely \(y=127,\allowbreak \ x^{\prime}=\pm1083,\allowbreak \ y=119,\allowbreak \ x^{\prime}=\pm1213\). These give four solutions of the equation \(6xx+6xy+229yy=M\) in which \(y\) is positive: \[\renewcommand{\arraystretch}{1.25}\begin{array}{c|r|r|r|r}x&478&-605&547&-666\\y&127&127&119&119\end{array}\] The first solution gives for \(v\) the value of the expression \(\frac{30517}{478}\), or \(-\frac{3249}{127}\ (\mathrm{mod.}\ M)\), from which we find
\SourceLeaf{406}
\(2350978\); the second produces the opposite value \(-2350978\); the third gives \(2600262\), and the fourth its opposite \(-2600262\).

II. If the values of the expression \(\surd{-286}\ (\mathrm{mod.}\ 4272943=M)\) are sought, the character of the genus containing the classes \(\mathfrak G\) is found to be \(1\text{ and }7,\allowbreak 8;\allowbreak \ R11;\allowbreak \ R13\). It is therefore the principal genus, containing three classes represented by the forms \((1,\allowbreak 0,\allowbreak 286)\), \((14,\allowbreak 6,\allowbreak 23),\allowbreak \ (14,\allowbreak -6,\allowbreak 23)\). The third may be disregarded, since it is opposite to the second. The form \(xx+286yy\) gives two representations of \(M\) in which \(y\) is positive, namely \(y=103,\allowbreak \ x=\pm1113\), yielding the values \(1493445,\allowbreak \ -1493445\) of the proposed expression. But by the form \((14,\allowbreak 6,\allowbreak 23)\), \(M\) is found not to be representable, so there are no values other than the two found.

\begin{samepage}
III. Given the expression \(\surd{-70}\ (\mathrm{mod.}\ 997331)\), the classes \(\mathfrak G\) must lie in the genus whose character is \(3\text{ and }5,\allowbreak 8;\allowbreak \ R5;\allowbreak \ N7\). There is just one class in this genus, represented by the form \((5,\allowbreak 0,\allowbreak 14)\). But calculation shows that \(997331\) cannot be represented by the form \((5,\allowbreak 0,\allowbreak 14)\); hence \(-70\) must be a quadratic nonresidue of that number.
\par\end{samepage}

\clearpage
%% ---- begin sections/sixth_section_329_330.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Two methods for distinguishing composite numbers from primes and finding the factors of the former.}\end{center}

\Needspace{6\baselineskip}\Article{329}
It is so well known that the problem of distinguishing primes from composite numbers and resolving the latter into their prime factors is among the most important and useful problems in all arithmetic, and has occupied the diligence and ingenuity of mathematicians both ancient and modern, that a lengthy discussion would be superfluous. Nevertheless, we must admit that all methods proposed so far are either restricted to very special cases or so laborious and lengthy that they exhaust even a practiced calculator's patience for numbers that do not exceed the limits of the tables constructed by deserving men, that is, numbers for which elaborate methods are unnecessary; for larger numbers they can generally hardly be used at all. Those tables, which are in everyone's hands and which we may hope will gradually be extended further, certainly suffice in most ordinary cases. Yet an experienced calculator quite often has occasion to gain great advantages from factoring large numbers, advantages that amply repay a moderate expenditure of time. Moreover, the dignity of the science seems to require that every means of solving so elegant and celebrated a problem be carefully developed. For these reasons we do not
\SourceLeaf{407}
doubt that the following two methods, whose effectiveness and brevity we can confirm from long experience, will be welcome to lovers of arithmetic. It is, moreover, inherent in the nature of the problem that \textit{every} method becomes progressively longer as the numbers to which it is applied grow larger. With the following methods, however, the difficulties increase very slowly, and numbers of seven, eight or even more digits have always been treated successfully, especially by the second method, with all the speed that can reasonably be expected for such large numbers, which by all methods known hitherto would require work intolerable even to an indefatigable calculator.

Before using the following methods, it is always very useful to try dividing the proposed number by some of the smallest primes, say \(2,\allowbreak 3,\allowbreak 5,\allowbreak 7\), etc., up to \(19\) or further. This is not only to avoid regretting the discovery, by subtle and elaborate methods, of a divisor that could have been found much more easily by division alone\HistoricalNote{*)}{All the more so because, generally speaking, scarcely one number in six is found not divisible by any of \(2,\allowbreak 3,\allowbreak 5\ldots19\).}, but also because, when none of these divisions succeeds, the second method makes very profitable use of the \textit{remainders} from them. Thus, for example, if \(314159265\) is to be resolved into its factors, division by \(3\) succeeds twice, followed by divisions by \(5\) and \(7\), giving \(314159265=9.5.7.997331\). It is therefore enough to examine more closely the number \(997331\), which is found not divisible by \(11,\allowbreak 13,\allowbreak 17,\allowbreak 19\). Similarly, given \(43429448\), we shall remove the factor \(8\) and apply the more elaborate methods to the quotient \(5428681\).

\Needspace{6\baselineskip}\Article{330}
The \textsc{first method} rests on the theorem that \textit{any positive or} \textit{negative number that is a quadratic residue of another number} \(M\) \textit{is also a residue of every} \textit{divisor of} \(M\)\textit{.} It is well known that, if \(M\) is divisible by no prime below \(\surd M\), then \(M\) is certainly prime. If, however, all primes below this bound dividing \(M\) are \(p,\allowbreak q\), etc., then \(M\) either consists of these \textit{alone}, or their powers, or can contain only \textit{one} other prime factor greater than \(\surd M\), which is found by dividing \(M\) by \(p,\allowbreak q\), etc., as often as possible. Denote the collection of all primes below \(\surd M\), excluding those by which division has already been tried unsuccessfully, by \(\Omega\). It is evident
\SourceLeaf{408}
that it is enough to find all prime divisors of \(M\) contained in \(\Omega\). Now, if we know from any source that a number \(r\), not a square, is a quadratic residue of \(M\), no prime for which \(r\) is \(NR.\) can be a divisor of \(M\). We may therefore remove from \(\Omega\) all such primes, which will generally make up about half of the whole. If another number that is not a square, \(r^{\prime}\), is also known to be a residue of \(M\), we may again exclude from the primes remaining in \(\Omega\) after the first exclusion those for which \(r^{\prime}\) is \(NR.\). These will again make up about half of them, provided the residues \(r\) and \(r^{\prime}\) are independent, \textit{i.e.} unless one is necessarily, of itself, a residue of all numbers of which the other is a residue, as would happen if \(rr^{\prime}\) were a square. If still other residues of \(M\) are known, \(r^{\prime\prime},\allowbreak r^{\prime\prime\prime}\), etc., all independent of the others\HistoricalNote{*)}{If the product of any number of \(r,\allowbreak r^{\prime},\allowbreak r^{\prime\prime}\), etc., is a square, each of them, for example \(r\), will be a residue of every prime, dividing none of these numbers, that is a residue of the remaining numbers \(r^{\prime},\allowbreak r^{\prime\prime}\), etc. Thus, for any number of residues to be regarded as independent, no product of two, three, etc., may be a square.}, similar exclusions can be made with each. These reduce the collection of numbers in \(\Omega\) very rapidly, so that soon either all are removed, in which case \(M\) is certainly prime, or so few remain, evidently including all prime divisors of \(M\), if it has any, that division by them can be tried without difficulty. For a number not much above a million, six or seven exclusions will generally be more than enough; for a number of eight or nine digits, nine or ten. Two points now remain to be discussed: \textit{first}, how to find sufficiently many suitable residues of \(M\), and \textit{then}, how to perform the exclusion itself most conveniently. But we shall reverse the order of these questions, especially because the second will show which residues are most suitable for this purpose.

\clearpage
%% ---- begin sections/sixth_section_331_334.tex (inlined; the line after its last line continues the line that input it)
\Needspace{6\baselineskip}\Article{331}
In Section IV we explained in detail how to distinguish the primes of which a given number \(r\) (which we may assume is divisible by no square) is a residue from those of which it is a nonresidue, or the divisors of the expression \(xx-r\) from its non-divisors: all the former are contained in certain formulas of the kind \(rz+a,\allowbreak \ rz+b\), etc., or of the kind \(4rz+a,\allowbreak \ 4rz+b\), etc., and the latter in other similar formulas. Whenever \(r\) is a very small number, these formulas allow the exclusions to be made
\SourceLeaf{409}
very conveniently; for example, we must exclude all numbers of the form \(4z+3\) when \(r=-1\); all numbers of the forms \(8z+3\) and \(8z+5\) when \(z=2\), etc. But we cannot always find such residues of the proposed number \(M\), and applying the formulas for a large value of \(r\) is not convenient enough. It is therefore an enormous advantage, and remarkably eases the work of exclusion, to have a \textit{table} already constructed for a sufficiently large collection of numbers \((r)\), both positive and negative, divisible by no square, distinguishing the primes of which each of these \((r)\) is a residue from those of which it is a nonresidue. Such a table can be arranged like the sample appended to this work and already described above; but to be sufficiently useful for the present purpose, the primes placed in the margin (the moduli) must be continued much further, say at least to \(1000\) or \(10000\). It is also much more convenient to include composite and negative numbers among the headings, although, as Section IV shows, this is not absolutely necessary. Such a table will be most convenient to use if its individual vertical columns are cut out and glued onto strips or rods (like Napier's), so that those needed in any given case, namely those corresponding to the numbers \(r,\allowbreak r^{\prime},\allowbreak r^{\prime\prime}\), etc., residues of the proposed number to be factored, can be examined separately. When they are placed \textit{properly} beside the first column of the table (which gives the moduli), that is, so that the positions on the individual rods corresponding to the same prime in the first column are aligned with it, or lie on the same horizontal line, we can clearly recognize at a glance the primes that, after the exclusions with the residues \(r,\allowbreak r^{\prime},\allowbreak r^{\prime\prime}\), remain in \(\Omega\): they are precisely those numbers in the first column that have a stroke beside them on \textit{all} the adjacent rods, and we must reject all those with a blank space beside them on \textit{any} rod. An example will make this sufficiently clear. If it is known from some source that the numbers \(-6,\allowbreak +13,\allowbreak -14,\allowbreak +17,\allowbreak +37,\allowbreak -53\) are residues of \(997331\), we must put together the first column (which in this case must extend to \(997\), the prime immediately below \(\surd{997331}\)) and the strips headed by the numbers \(-6,\allowbreak +13\), etc. Here is part of the resulting arrangement:
\SourceLeaf{410}
\[\renewcommand{\arraystretch}{1.05}\begin{array}{|r|c|c|c|c|c|c|}&-6&+13&-14&+17&+37&-53\\\hline 3&-&-&-&&-&-\\5&-&&-&&&\\7&-&&-&&-&\\11&-&&&&-&\\13&&-&-&-&&-\\17&&-&&-&&-\\19&&&-&-&&-\\23&&-&-&&&-\\&&&\text{etc.}&&&\\113&&-&-&&&-\\127&-&-&-&-&-&-\\131&-&-&-&&&\\&&&\text{etc.}&&&\end{array}\]

Just as a glance shows here that, among the primes \textit{included in this part of the arrangement}, only \(127\) remains after the exclusions with the residues \(-6,\allowbreak 13\), etc., in \(\Omega\), so the complete arrangement extended to \(997\) shows that \textit{absolutely} no other prime remains in \(\Omega\); on trying the division, we find that \(997331\) is indeed divisible by \(127\). In this way, therefore, that number has been resolved into the prime factors \(127\times7853\)\HistoricalNote{*)}{The author would gladly publish the fairly extensive apparatus of the table described here, which he had constructed for his own use, if the small number of people to whom it can be useful were sufficient to cover the costs of such an undertaking. If, meanwhile, any lover of arithmetic, having thoroughly understood the principles, wishes to construct such a table for himself by his own efforts, the author will take great pleasure in sharing with him by letter all the aids and devices.}.

This account also makes it sufficiently clear that residues which are not too large, or can at least be resolved into prime factors which are not too large, are particularly useful: the direct use of the auxiliary table does not extend beyond the numbers among its headings, and its indirect use covers only those that can be resolved into factors contained in the table.

\Needspace{6\baselineskip}\Article{332}
We will give three different methods of finding residues of a given number \(M\). Before explaining them, we make two observations that allow simpler residues to be derived from less suitable ones. \textit{First}, if a number \(akk\) divisible by the square \(kk\) (which is assumed coprime to \(M\)) is a residue of \(M\), then \(a\) is also a residue; for this reason, residues divisible by large
\SourceLeaf{411}
squares are just as useful as small ones, and we will assume that the square factors of all residues supplied by the following methods have been removed at once. \textit{Second}, if two or more numbers are residues, their product is also a residue. Combining this observation with the preceding one very often allows us to derive a very simple residue from several that are not all simple enough, provided they contain many common factors. For this reason, residues composed of many factors which are not too large are also very suitable, and it will be useful to resolve them all into their factors at once. The force of these observations will be better understood through examples and frequent use than through rules.

I. The simplest method, and the most convenient for those who have already gained some skill through frequent practice, consists in decomposing \(M\), or more generally any multiple of \(M\), in any way into two parts \(kM=a+b\) (whether both are positive or one positive and the other negative). Their product with its sign changed will be a residue of \(M\); for \(-ab\equiv aa\equiv bb\ (\mathrm{mod.}\ M)\), and hence \(-ab\,R\,M\). The numbers \(a,\allowbreak b\) should be chosen so that their product is divisible by a large square and the quotient is either small or at least resolvable into factors which are not too large; this can always be done without difficulty. We particularly recommend taking for \(a\) a square, or twice a square, or three times a square, etc., differing from the number \(M\) by a number which is either small or resolvable into convenient factors. For example, we find \[\begin{aligned}
997331&=999^2-2.5.67\\
&=994^2+5.11.13^2=2.706^2+3.17.3^2\\
&=3.575^2+11.31.4^2=3.577^2-7.13.4^2\\
&=3.578^2-7.19.37=11.299^2+2.3.5.29.4^2\\
&=11.301^2+5.12^2
\end{aligned}\] etc. This gives the following residues: \(2.5.67,\allowbreak \ -5.11,\allowbreak \ -2.3.17,\allowbreak \ -3.11.31,\allowbreak \ 3.7.13,\allowbreak \ 3.7.19.37,\allowbreak -2.3.5.11.29\); the last decomposition supplies the residue \(-5.11\), which we already have. Instead of the residues \(-3.11.31,\allowbreak \ -2.3.5.11.29\), we can take \(3.5.31,\allowbreak \ 2.3.29\), obtained by combining them with \(-5.11\).

\begin{samepage}
II. The second and third methods follow from the fact that, if two binary forms \((A,\allowbreak B,\allowbreak C),\allowbreak \ (A^{\prime},\allowbreak B^{\prime},\allowbreak C^{\prime})\) of the same determinant \(M\), or \(-M\), or more generally \(\pm kM\), belong to the same genus, the numbers \(AA^{\prime},\allowbreak \ AC^{\prime},\allowbreak \ A^{\prime}C\) are residues of \(kM\). This is readily seen from the fact that any characteristic number of one form, say \(m\), is also a characteristic number of the other, and hence \(mA,\allowbreak \ mC,\allowbreak \)
\SourceLeaf{412}
\(mA^{\prime},\allowbreak \ mC^{\prime}\) are all residues of \(kM\). Thus, if \((a,\allowbreak b,\allowbreak a^{\prime})\) is a reduced form of positive determinant \(M\), or more generally \(kM\), and \((a^{\prime},\allowbreak b^{\prime},\allowbreak a^{\prime\prime}),\allowbreak \ (a^{\prime\prime},\allowbreak b^{\prime\prime},\allowbreak a^{\prime\prime\prime})\), etc., are forms in its period, and hence equivalent to it and all the more certainly contained in the same genus, the numbers \(aa^{\prime},\allowbreak \ aa^{\prime\prime},\allowbreak \ aa^{\prime\prime\prime}\), etc., will all be residues of \(M\). A large number of forms in such a period can be calculated very easily with the algorithm of Article 187; the simplest residues usually result from setting \(a=1\); those containing factors which are too large should be rejected. Here are the beginnings of the periods of the forms \((1,\allowbreak 998,\allowbreak -1327)\) and \((1,\allowbreak 1412,\allowbreak -918)\), whose determinants are \(997331,\allowbreak \ 1994662\): \[\begin{array}{rrr|rrr}\bigl(1,&998,&-1327\bigr)&\bigl(1,&1412,&-918\bigr)\\ \bigl(-1327,&329,&670\bigr)&\bigl(-918,&1342,&211\bigr)\\ \bigl(670,&341,&-1315\bigr)&\bigl(211,&1401,&-151\bigr)\\ \bigl(-1315,&974,&37\bigr)&\bigl(-151,&1317,&1723\bigr)\\ \bigl(37,&987,&-626\bigr)&\bigl(1723,&406,&-1062\bigr)\\ \bigl(-626,&891,&325\bigr)&\bigl(-1062,&656,&1473\bigr)\\ \bigl(325,&734,&-1411\bigr)&\bigl(1473,&817,&-901\bigr)\\ \bigl(-1411,&677,&382\bigr)&\bigl(-901,&985,&1137\bigr)\\ \bigl(382,&851,&-715\bigr)&\multicolumn{3}{c}{\mathrm{etc.}}\end{array}\] Thus the number \(997331\) has all the numbers \(-1327,\allowbreak 670\), etc., as residues; omitting those containing factors which are too large, we have the following: \(2.5.67,\allowbreak \ 37,\allowbreak \ 13,\allowbreak -17.83,\allowbreak \ -5.11.13,\allowbreak \ -2.3.17,\allowbreak \ -2.59,\allowbreak \ -17.53\). The residue \(2.5.67\), as well as \(-5.11\), which results from combining the third with the fifth, had already been found above.
\par\end{samepage}

III. If \(C\) is any class of forms of negative determinant \(-M\), or more generally \(-kM\), different from the principal class, and its period is \(2C,\allowbreak \ 3C\), etc. (Article 307), the classes \(2C,\allowbreak \ 4C\), etc., will belong to the principal genus, and \(3C,\allowbreak \ 5C\), etc., to the same genus as \(C\). Thus, if \((a,\allowbreak b,\allowbreak c)\) is a (simplest) form in \(C\), and \((a^{\prime},\allowbreak b^{\prime},\allowbreak c^{\prime})\) a form in some class of that period, say \(nC\), either \(a^{\prime}\) or \(aa^{\prime}\) will be a residue of \(M\), according as \(n\) is even or odd (in the former case clearly also \(c^{\prime}\), and in the latter \(ac^{\prime},\allowbreak \ ca^{\prime}\) and \(cc^{\prime}\)). The period, that is, the simplest forms in its classes, can be worked out with remarkable ease when \(a\) is very small, especially in the case \(=3\), which can always be achieved when \(kM\equiv2\ (\mathrm{mod.}\ 3)\). Here is the beginning of the period of the class containing the form \((3,\allowbreak 1,\allowbreak 332444)\):
\SourceLeaf{413}
\[\begin{array}{crrr|crrr}C&\bigl(3,&1,&332444\bigr)&6C&\bigl(729.&-209,&1428\bigr)\\ 2C&\bigl(9,&-2,&110815\bigr)&7C&\bigl(476,&209,&2187\bigr)\\ 3C&\bigl(27,&7,&36940\bigr)&8C&\bigl(1027,&342,&1085\bigr)\\ 4C&\bigl(81,&34,&12327\bigr)&9C&\bigl(932,&-437,&1275\bigr)\\ 5C&\bigl(243,&34,&4109\bigr)&10C&\bigl(425,&12,&2347\bigr)\end{array}\] This gives the residues (rejecting the useless ones) \(3.476,\allowbreak \ 1027,\allowbreak \ 1085,\allowbreak \ 425\), or (removing square factors) \(3.7.17,\allowbreak \ 13.79,\allowbreak \ 5.7.31,\allowbreak \ 17\). By combining these suitably with the eight residues found in II, we easily obtain the following twelve: \(-2.3,\allowbreak \ 13,\allowbreak \ -2.7,\allowbreak 17,\allowbreak \ 37,\allowbreak \ -53,\allowbreak \ -5.11,\allowbreak \ 79,\allowbreak \ -83,\allowbreak \ -2.59,\allowbreak \ -2.5.31,\allowbreak \ 2.5.67\); the first six are the same as those we used in Article 331. We could have added the residues \(19\) and \(-29\) if we had also wished to use those found in I; the others obtained there already depend on those developed here.

\Needspace{6\baselineskip}\Article{333}
The \textsc{second method} of factoring a given number \(M\) comes from considering the values of an expression such as \(\surd{-D}\ (\mathrm{mod.}\ M)\), and rests on the following observations.

I. When \(M\) is a prime or a power of a prime (the prime being odd and not dividing \(D\)), \(-D\) will be a residue or a nonresidue of \(M\) according as \(M\) is contained in a form of divisors or in a form of non-divisors of \(xx+D\); in the former case the expression \(\surd{-D}\ (\mathrm{mod.}\ M)\) will have only two distinct values, which will be opposite.

II. But when \(M\) is composite, say \(=pp^{\prime}p^{\prime\prime}\), etc., where \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), etc., denote primes (distinct, odd, and not dividing \(D\)) or powers of such primes, \(-D\) will be a residue of \(M\) only when it is a residue of each of \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), etc., that is, when all these numbers are contained in forms of divisors of \(xx+D\). If we denote the values of the expression \(\surd{-D}\) modulo \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), etc., respectively, by \(\pm r,\allowbreak \ \pm r^{\prime},\allowbreak \ \pm r^{\prime\prime}\), etc., all the values of the same expression modulo \(M\) arise by finding the numbers which, modulo \(p\), are \(\equiv r\) or \(\equiv-r\), modulo \(p^{\prime}\), either \(\equiv r^{\prime}\) or \(\equiv-r^{\prime}\), etc. Their number will therefore be \(=2^\mu\), where \(\mu\) counts the numbers \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), etc. Thus, if these values are \(R,\allowbreak -R,\allowbreak R^{\prime},\allowbreak -R^{\prime},\allowbreak R^{\prime\prime}\), etc., we automatically have \(R\equiv R\) modulo all of \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), etc., but modulo none of them \(R\equiv-R\). Hence the greatest common
\SourceLeaf{414}
divisor of \(M\) and \(R-R\) will be \(M\), and \(1\) will be the greatest common divisor of \(M\) and \(R+R\). But two values which are neither identical nor opposite, such as \(R\) and \(R^{\prime}\), must be congruent modulo one or more of the numbers \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), etc., but not modulo all of them, and modulo the rest \(R\equiv-R^{\prime}\); hence the product of the former will be the greatest common divisor of \(M\) and \(R-R^{\prime}\), and the product of the latter the greatest common divisor of \(M\) and \(R+R^{\prime}\). It follows easily that, if we calculate all the greatest common divisors of \(M\) and the differences between the individual values of the expression \(\surd{-D}\ (\mathrm{mod.}\ M)\) and any given value, their collection contains the numbers \(1,\allowbreak p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), etc., and all products of two, three, etc., of these numbers. \textit{In this way, therefore, from} \textit{the values of that expression we can obtain the numbers \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), etc.}

Moreover, the method of Article 327 reduces each of these values to the values of expressions of the form \(\frac mn\ (\mathrm{mod.}\ M)\), where the denominator \(n\) is coprime to \(M\); for the present purpose it is not even necessary to calculate these expressions themselves. For the greatest common divisor of \(M\) and the difference between \(R\) and \(R^{\prime}\), which agree with \(\frac mn,\allowbreak \frac{m^{\prime}}{n^{\prime}}\), is clearly also the greatest common divisor of \(M\) and \(nn^{\prime}(R-R^{\prime})\). Equivalently, it is the greatest common divisor of \(M\) and \(mn^{\prime}-m^{\prime}n\), to which \(nn^{\prime}(R-R^{\prime})\) is congruent modulo \(M\).

\Needspace{12\baselineskip}\Article{334}
\enlargethispage{\baselineskip}
The preceding observations can be applied to our problem in two ways. The first not only decides whether the proposed number \(M\) is prime or composite, but in the latter case also supplies the factors themselves; the second has the advantage of usually allowing a quicker calculation, but sometimes fails to produce the factors themselves of composite numbers, which it likewise distinguishes completely from primes, unless it is repeated several times.

I. Find a negative number \(-D\) which is a quadratic residue of \(M\); for this purpose the methods given in Article 332 under I and II can be used. In itself, the choice of residue is arbitrary, and here, unlike the preceding method, we do not need \(D\) to be a small number; but the calculation will be shorter, the smaller the number of classes of binary forms in each properly primitive genus of determinant \(-D\). Hence residues among the \(65\) numbers of Article 303, if any present themselves, will be particularly suitable. Thus for \(M=997331\), of all the negative residues obtained above, \(-102\) would be the most
\SourceLeaf{415}
suitable. Find all the distinct values of the expression \(\surd{-D}\ (\mathrm{mod.}\ M)\); if only two result (opposite ones), \(M\) will certainly be either a prime or a power of a prime; if there are more, say \(2^\mu\), \(M\) will be composed of \(\mu\) distinct primes, or powers of primes, and these factors can be obtained by the method of the preceding article. Whether these factors are primes or powers of primes will be very easy to recognize in itself; furthermore, the very procedure by which the values of the expression \(\surd{-D}\) are found automatically indicates all primes some power of which divides \(M\). Namely, if \(M\) is divisible by the square of a prime \(\pi\), that calculation will certainly also have produced one or more representations of \(M\), \(M=amm+2bmn+cnn\), in which the greatest common divisor of the numbers \(m,\allowbreak n\) is \(\pi\) (indeed, because in this case \(-D\) is also a residue of \(\frac{M}{\pi\pi}\)). But when no representation has appeared in which \(m\) and \(n\) have a common divisor, this is a sure indication that \(M\) is divisible by no square, and hence all of \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), etc., are primes.

Example. By the method given above we find four values of the expression \(\surd{-408}\ (\mathrm{mod.}\ 997331)\) agreeing with the values of \(\pm\frac{1664}{113},\allowbreak \ \pm\frac{2824}{3}\); the greatest common divisors of \(997331\) with \(3.1664-113.2824\) and \(3.1664+113.2824\), or with \(314120\) and \(324104\), will be \(7853\) and \(127\), whence \(997331=127.7853\), as above.

II. Take any negative number \(-D\) such that \(M\) is contained in a form of divisors of \(xx+D\). In itself, the choice of such a number is arbitrary, but for convenience we should particularly seek to make the number of classes in the genera of determinant \(-D\) as small as possible. Finding such a number presents no difficulty if we proceed by trial; for usually, among a considerable collection of numbers tried, \(M\) is contained in a form of divisors for about as many as in a form of non-divisors. It will therefore be most useful to begin the trial with the \(65\) numbers of Article 303 (starting with the largest), and if it should happen that none is suitable (which, generally speaking, occurs only once in \(16384\) cases), to proceed to others for which each genus contains two classes. — Then find the values of the expression \(\surd{-D}\ (\mathrm{mod.}\ M)\), and if any are found, deduce the factors of \(M\) from them in exactly the same way as above; but if no values appear, so that \(-D\) is a nonresidue of \(M\), then \(M\) certainly cannot be either a prime or a power of a prime. If, in this
\SourceLeaf{416}
case, the factors themselves are wanted, we must either repeat the same operation, choosing other values for \(D\), or turn to another method.

Thus, for example, on making the trial, we find that \(997331\) is contained in a form of non-divisors of \(xx+1848,\allowbreak \ xx+1365,\allowbreak \ xx+1320\), but in a form of divisors of \(xx+840\); the values of the expression \(\surd{-840}\ (\mathrm{mod.}\ 997331)\) give the expressions \(\pm\frac{1272}{163},\allowbreak \pm\frac{3288}{125}\), from which the same factors are deduced as before. — Anyone wanting further examples may consult Article 328: the first shows that \(5428681=307.17683\); the second, that \(4272943\) is a prime; the third, that \(997331\) is certainly composed of several primes.

\[\begin{array}{ccc}*& &*\\ &*&\end{array}\]

The limits of this work have allowed us to pursue here only the main points of the two methods of finding factors; we reserve a fuller investigation, together with further auxiliary tables and other aids, for another occasion.
\BookRule{0.22\textwidth}
\clearpage

\clearpage
\pdfbookmark[0]{Seventh section: Articles 335–366}{en-seventh_section}\hypertarget{en-seventh_section}{}\zlabel{en-seventh_section}
%% ---- begin sections/seventh_section_335_340.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{417}

\Needspace{9\baselineskip}\begin{center}{\Large SEVENTH SECTION}\par\medskip ON\par\medskip {\large THE EQUATIONS DEFINING DIVISIONS OF THE CIRCLE.}\end{center}
\BookRule{0.5\textwidth}

\Needspace{6\baselineskip}\Article{335}
Among the most brilliant advances added to mathematics by the work of recent mathematicians, the theory of functions depending on the circle undoubtedly holds a particularly distinguished place. The greatest mathematicians of recent times have devoted their industry and insight so persistently to this remarkable kind of quantity, to which we are so often led in investigations of the most varied kinds, and whose help no part of mathematics can do without, and have built from it so vast a subject, that one could hardly have expected any part of this theory, much less an elementary part lying, as it were, at its very threshold, still to admit substantial advances. I am speaking of the theory of trigonometric functions corresponding to arcs commensurable with the circumference, or the theory of regular polygons; this section will show how little of it has so far been developed. Readers might wonder why such an investigation is undertaken in this work in particular, devoted chiefly to a subject which at first sight seems entirely different; but the treatment itself will make sufficiently clear how closely this subject is connected with higher arithmetic.

The principles of the theory we are about to present also extend much further than we carry them here. They can be applied not only to circular functions, but with equal\SourceLeaf{418}
success to many other transcendental functions, for example those depending on the integral \(\int\frac{dx}{\surd{(1-x^4)}}\), and also to various kinds of congruences. But since we are preparing an extensive separate work on those transcendental functions, and congruences will be treated in detail in the continuation of the arithmetical investigations, we have thought it appropriate to consider only circular functions here. Indeed, even these, which we could treat in the fullest generality, we will reduce to the simplest case by the means to be explained in the following articles, both for brevity and to make the entirely new principles of this theory easier to understand.

\Needspace{9\baselineskip}\begin{center}\textit{The investigation is reduced to the simplest case, in which the number of parts into which the circle is to be divided} \textit{is a prime.}\end{center}

\Needspace{6\baselineskip}\Article{336}
Denote the circumference of the circle, or four right angles, by \(P\), and suppose \(m,\allowbreak n\) are integers, and \(n\) the product of pairwise coprime factors \(a,\allowbreak b,\allowbreak c\), etc. By Article 310 the angle \(A=\frac{mP}{n}\) can be put in the form \(A=(\frac\alpha a+\frac\beta b+\frac\gamma c+\mathrm{etc.})P\), and its trigonometric functions can be derived by known methods from the functions belonging to the parts \(\frac{\alpha P}a,\allowbreak \frac{\beta P}b\), etc. Thus, since we can take primes or powers of primes for \(a,\allowbreak b,\allowbreak c\), etc., it clearly suffices to consider division of the circle into a number of parts equal to a prime or a power of a prime, and the polygon with \(n\) sides will follow immediately from the polygons with \(a,\allowbreak b,\allowbreak c\), etc., sides. Here, however, we will restrict the investigation to the case in which the circle is to be divided into a number of parts which is an (odd) prime, chiefly for the following reason. It is known that the circular functions corresponding to the angle \(\frac{mP}{pp}\) can be derived from the functions belonging to \(\frac{mP}p\) by solving an equation of degree \(p\), and likewise from these, by an equation of the same degree, the functions belonging to \(\frac{mP}{p^3}\), etc.; thus, if the polygon with \(p\) sides is already given, determining the polygon with \(p^\lambda\) sides necessarily requires solving \(\lambda-1\) equations of degree \(p\). Although the following theory can also be extended to this case, this route will still lead to just as many equations of degree \(p\), which, if \(p\) is a prime, cannot in any way be reduced to lower degrees. For example, it will be shown below that the polygon with \(17\) sides can be constructed geometrically; but in determining the polygon with \(289\) sides there is no way to avoid an equation of degree \(17\).
\SourceLeaf{419}

\Needspace{9\baselineskip}\begin{center}\textit{Equations for the trigonometric functions of arcs which are one or more parts of the whole circumference;} \textit{reduction of trigonometric functions to the roots of the equation \(x^n-1=0\).}\end{center}

\Needspace{6\baselineskip}\Article{337}
It is well known that the trigonometric functions of all the angles \(\frac{kP}n\), where \(k\) ranges over all the numbers \(0,\allowbreak 1,\allowbreak 2\ldots n-1\), can be expressed by roots of equations of degree \(n\): namely, the \textit{sines} by the roots of (I) \[\begin{aligned}
x^n-\frac14nx^{n-2}+\frac1{16}\frac{n.n-3}{1.2}x^{n-4}
&-\frac1{64}\frac{n.n-4.n-5}{1.2.3}x^{n-6}\\
&+\mathrm{etc.}\pm\frac1{2^{n-1}}nx=0
\end{aligned}\] the \textit{cosines} by the roots of (II) \[\begin{aligned}
x^n-\frac14nx^{n-2}+\frac1{16}\frac{n.n-3}{1.2}x^{n-4}
&-\frac1{64}\frac{n.n-4.n-5}{1.2.3}x^{n-6}\\
&+\mathrm{etc.}\pm\frac1{2^{n-1}}nx-\frac1{2^{n-1}}=0
\end{aligned}\] and finally the \textit{tangents} by the roots of (III) \[\begin{aligned}
x^n-\frac{n.n-1}{1.2}x^{n-2}&+\frac{n.n-1.n-2.n-3}{1.2.3.4}x^{n-4}\\
&-\mathrm{etc.}\pm nx=0
\end{aligned}\] These equations (which hold generally for every odd value of \(n\), and II also for even values) can easily be reduced, on setting \(n=2m+1\), to degree \(m\): I and III by dividing the left side by \(x\) and substituting \(y\) for \(xx\). Equation II clearly has the root \(x=1\ (=\cos0)\), and the remaining roots are always equal in pairs (\(\cos\frac Pn=\cos\frac{(n-1)P}n,\allowbreak \ \cos\frac{2P}n=\cos\frac{(n-2)P}n\), etc.); thus its left side is divisible by \(x-1\), and the quotient will be a square. Taking its square root reduces equation II to \[\begin{aligned}
x^m+\frac12x^{m-1}-\frac14(m-1)x^{m-2}&-\frac18(m-2)x^{m-3}\\
&+\frac1{16}\frac{m-2.m-3}{1.2}x^{m-4}\\
&+\frac1{32}\frac{m-3.m-4}{1.2}x^{m-5}-\mathrm{etc.}=0
\end{aligned}\] whose roots will be the cosines of the angles \(\frac Pn,\allowbreak \frac{2P}n,\allowbreak \frac{3P}n\ldots\frac{mP}n\). Further reductions of these equations, at least for the case in which \(n\) is a prime, have not so far been available.

None of these equations, however, is as easy to handle or as suitable for our purpose as \(x^n-1=0\), whose roots are known to be very closely connected with theirs. Namely, writing \(i\) for the imaginary quantity \(\surd{-1}\) for brevity, the roots of the equation \(x^n-1=0\) are given by \[\cos\frac{kP}n+i\sin\frac{kP}n=r,\]
\SourceLeaf{420}
where \(k\) is to take all the values \(0,\allowbreak 1,\allowbreak 2\ldots n-1\). Thus, since \(\frac1r=\cos\frac{kP}n-i\sin\frac{kP}n\), the roots of equation I are given by \(\frac1{2i}(r-\frac1r)\), or by \(i\frac{1-rr}{2r}\); the roots of equation II by \(\frac12(r+\frac1r)=\frac{1+rr}{2r}\); and finally the roots of equation III by \(\frac{i(1-rr)}{1+rr}\). For this reason we will base the investigation on considering the equation \(x^n-1=0\), assuming \(n\) to be an odd prime. To avoid having to interrupt the order of the investigations, we give the following lemma first.

\Needspace{6\baselineskip}\Article{338}
\textsc{Problem.} \textit{Given the equation} \[(W)\ldots z^m+Az^{m-1}+\mathrm{etc.}=0,\] \textit{find an equation \((W^{\prime})\) whose roots are the \(\lambda\)-th powers of the roots of the equation \((W)\),} \textit{where \(\lambda\) denotes a given positive integer exponent.} \textit{Solution.} Denote the roots of the equation \(W\) by \(a,\allowbreak b,\allowbreak c\), etc.; the roots of the equation \(W^{\prime}\) must be \(a^\lambda,\allowbreak b^\lambda,\allowbreak c^\lambda\), etc. By Newton's well-known theorem, the coefficients of the equation \(W\) allow us to find the sums of any powers of the roots \(a,\allowbreak b,\allowbreak c\), etc. Thus find the sums \[\begin{gathered}
a^\lambda+b^\lambda+c^\lambda+\mathrm{etc.},\quad
a^{2\lambda}+b^{2\lambda}+c^{2\lambda}\ \mathrm{etc.}\ \mathrm{etc.}\\
\text{up to}\quad a^{m\lambda}+b^{m\lambda}+c^{m\lambda}+\mathrm{etc.}
\end{gathered}\] from which, proceeding in reverse by the same theorem, we can deduce the coefficients of the equation \(W^{\prime}\). \textit{Q. E. F.} — At the same time this shows that, if all the coefficients in \(W\) are rational, all those in \(W^{\prime}\) will also be rational. It can indeed be proved by another route that, if the former are all integers, the latter will also all be integers; but we will not dwell here on this theorem, which is not so necessary for our purpose.

\Needspace{6\baselineskip}\Article{339}
The equation \(x^n-1=0\) (under the assumption, always to be understood from now on, that \(n\) is an odd prime) has a single real root, \(x=1\); the remaining \(n-1\) roots satisfy the equation \[x^{n-1}+x^{n-2}+\mathrm{etc.}+x+1=0\] and are all imaginary. We will denote their collection by \(\Omega\), and the function \[x^{n-1}+x^{n-2}+\mathrm{etc.}+x+1\quad\text{by}\quad X\]
\SourceLeaf{421}
respectively. Thus, if \(r\) is any root in \(\Omega\), we have \(1=r^n=r^{2n}\), etc., and generally \(r^{en}=1\) for every integer value of \(e\), positive or negative; hence, if \(\lambda,\allowbreak \mu\) are integers congruent modulo \(n\), we clearly have \(r^\lambda=r^\mu\). But if \(\lambda,\allowbreak \mu\) are incongruent modulo \(n\), \(r^\lambda\) and \(r^\mu\) will be unequal; for in this case an integer \(\nu\) can be chosen so that \((\lambda-\mu)\nu\equiv1\ (\mathrm{mod.}\ n)\), whence \(r^{(\lambda-\mu)\nu}=r\), and therefore \(r^{\lambda-\mu}\) is certainly not \(=1\). It is also clear that every power of \(r\) is a root of the equation \(x^n-1=0\); thus, since the quantities \(1\ (=r^{0}),\allowbreak r,\allowbreak rr\ldots r^{n-1}\) are all distinct, they give all the roots of the equation \(x^n-1=0\), and hence the collection \(r,\allowbreak rr,\allowbreak r^3\ldots r^{n-1}\) coincides with \(\Omega\). More generally, it follows easily that \(\Omega\) coincides with the collection \(r^e,\allowbreak r^{2e},\allowbreak r^{3e}\ldots r^{(n-1)e}\) if \(e\) is any integer not divisible by \(n\), positive or negative. We therefore have \[X=(x-r^e)(x-r^{2e})(x-r^{3e})\ldots(x-r^{(n-1)e})\] whence \[\begin{gathered}
r^e+r^{2e}+r^{3e}+\ldots+r^{(n-1)e}=-1,\\
\text{and}\quad1+r^e+r^{2e}+\ldots+r^{(n-1)e}=0
\end{gathered}\]

We will call two roots such as \(r\) and \(\frac1r\ (=r^{n-1})\), or generally \(r^e\) and \(r^{-e}\), \textit{reciprocal}; clearly the product of the two simple factors \(x-r\) and \(x-\frac1r\) is real, \(=xx-2x\cos\omega+1\), where the angle \(\omega\) is equal either to the angle \(\frac Pn\) or to one of its multiples.

\clearpage
\Needspace{6\baselineskip}\Article{340}
Thus, if one root in \(\Omega\) is denoted by \(r\), all the roots of the equation \(x^n-1=0\) are expressed by powers of \(r\), and a product formed in any way from several roots of this equation can be represented by \(r^\lambda\), where \(\lambda\) is either \(0\), or positive and \(<n\). Now let \(\varphi(t,\allowbreak u,\allowbreak v\ldots)\) denote a rational integral algebraic function of the indeterminates \(t,\allowbreak u,\allowbreak v\), etc., expressible as a sum of terms of the form \(ht^\alpha u^\beta v^\gamma\ldots\). It is clear that, if we substitute for \(t,\allowbreak u,\allowbreak v\), etc., some of the roots of the equation \(x^n-1=0\), say \(t=a,\allowbreak u=b,\allowbreak v=c\), etc., \(\varphi(a,\allowbreak b,\allowbreak c\ldots)\) can be put in the form \[A+A^{\prime} r+A^{\prime\prime} rr+A^{\prime\prime\prime} r^3+\ldots+A^\nu r^{n-1}\] where the coefficients \(A,\allowbreak A^{\prime}\), etc. (some of which may be absent and hence \(=0\)) are fixed quantities; moreover, all these coefficients will be integers if all the fixed coefficients in \(\varphi(t,\allowbreak u,\allowbreak v\ldots)\), that is, all the
\SourceLeaf{422}
\(h\), are integers. If we then replace \(t,\allowbreak u,\allowbreak v\ldots\) by \(aa,\allowbreak bb,\allowbreak cc\ldots\), respectively, any term such as \(ht^\alpha u^\beta v^\gamma\ldots\), which previously reduced to \(r^\sigma\), will now become \(r^{2\sigma}\). It follows easily that \[\varphi(aa,bb,cc\ldots)=A+A^{\prime} rr+A^{\prime\prime} r^4+A^{\prime\prime\prime} r^6+\ldots+A^\nu r^{2n-2}\] Similarly, for any integer value of \(\lambda\), we have in general \[\varphi(a^\lambda,b^\lambda,c^\lambda\ldots)=A+A^{\prime} r^\lambda+A^{\prime\prime} r^{2\lambda}+\ldots+A^\nu r^{(n-1)\lambda}\] This proposition is of the greatest importance and forms the foundation of the following investigations. — This also gives \[\varphi(1,1,1\ldots)=\varphi(a^n,b^n,c^n\ldots)=A+A^{\prime}+A^{\prime\prime}+\ldots+A^\nu\] and \[\begin{aligned}
\varphi(a,b,c\ldots)+\varphi(aa,bb,cc\ldots)&+\varphi(a^3,b^3,c^3\ldots)\\
&+\ldots+\varphi(a^n,b^n,c^n\ldots)=nA
\end{aligned}\] Thus this sum is always an integer divisible by \(n\) whenever all the fixed coefficients in \(\varphi(t,\allowbreak u,\allowbreak v\ldots)\) are integers.

\clearpage
%% ---- begin sections/seventh_section_341_344.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Theory of the roots of the equation \(x^n-1=0\) (where \(n\) is assumed prime).} \textit{Omitting the root \(1\), the remaining roots \((\Omega)\) are contained in the equation \(X=x^{n-1}+x^{n-2}+\mathrm{etc.}+x+1=0\).} \textit{The function \(X\) cannot be resolved into factors of lower degree whose coefficients are all rational.}\end{center}

\Needspace{6\baselineskip}\Article{341}
\textsc{Theorem.} \textit{If the function \(X\) is divisible by the function of lower degree} \[P=x^\lambda+Ax^{\lambda-1}+Bx^{\lambda-2}+\ldots+Kx+L\] \textit{the coefficients \(A,\allowbreak B\ldots L\) cannot all be integers.}

\textit{Proof.} Let \(X=PQ\), and let \(\mathfrak P\) be the collection of roots of the equation \(P=0\), and \(\mathfrak Q\) the collection of roots of the equation \(Q=0\), so that \(\Omega\) consists of \(\mathfrak P\) and \(\mathfrak Q\) taken together. Further, let \(\mathfrak R\) be the collection of roots reciprocal to those in \(\mathfrak P\), and \(\mathfrak S\) the collection of roots reciprocal to those in \(\mathfrak Q\). Let the roots contained in \(\mathfrak R\) be the roots of the equation \(R=0\) (which is easily seen to be \(x^\lambda+\frac KLx^{\lambda-1}+\mathrm{etc.}+\frac ALx+\frac1L=0\)), and those contained in \(\mathfrak S\) the roots of the equation \(S=0\). Clearly the roots \(\mathfrak R\) and \(\mathfrak S\) taken together also form the collection \(\Omega\), and \(RS=X\). We now distinguish four cases.
\SourceLeaf{423}

I. When \(\mathfrak P\) coincides with \(\mathfrak R\), and hence \(P=R\). In this case the roots in \(\mathfrak P\) clearly come in reciprocal pairs, so \(P\) is a product of \(\frac12\lambda\) quadratic factors of the form \(xx-2x\cos\omega+1\); since such a factor is \(=(x-\cos\omega)^2+\sin\omega^2\), it is easily seen that \(P\) necessarily takes a positive real value for every real value of \(x\). Let the equations whose roots are respectively the squares, cubes, fourth powers \(\ldots\) and powers of order \(n-1\) of the roots in \(\mathfrak P\) be \(P^{\prime}=0\), \(P^{\prime\prime}=0,\allowbreak P^{\prime\prime\prime}=0,\allowbreak \ldots P^\nu=0\), and let the values of the functions \(P,\allowbreak P^{\prime},\allowbreak P^{\prime\prime}\ldots P^\nu\) obtained by setting \(x=1\) be respectively \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\ldots p^\nu\). Then, by what was said above, \(p\) will be a positive quantity, and for exactly the same reason \(p^{\prime},\allowbreak p^{\prime\prime}\), etc., will also be positive. Now \(p\) is the value of the function \((1-t)(1-u)(1-v)\), etc., obtained by substituting for \(t,\allowbreak u,\allowbreak v\), etc., the roots in \(\mathfrak P\); \(p^{\prime}\) is the value of the same function when we substitute for \(t,\allowbreak u,\allowbreak v\), etc., the squares of those roots, etc.; moreover, the value for \(t=1,\allowbreak u=1,\allowbreak v=1\), etc., is clearly \(=0\). Thus the sum \(p+p^{\prime}+p^{\prime\prime}\ldots+p^\nu\) will be an integer divisible by \(n\). It is also easily seen that the product \(PP^{\prime} P^{\prime\prime}\ldots\) is \(=X^\lambda\), and hence \(pp^{\prime} p^{\prime\prime}\ldots=n^\lambda\). Now, if all the coefficients in \(P\) were rational, all those in \(P^{\prime},\allowbreak P^{\prime\prime}\), etc., would also be rational by Article 338; by Article 42, however, all these coefficients would necessarily be integers. Thus \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), etc., would all be integers; since their product is \(n^\lambda\), and their number satisfies \(n-1>\lambda\), some of them (at least \(n-1-\lambda\)) must necessarily be \(=1\), and the rest equal to \(n\) or to a power of \(n\). Thus, if \(g\) of them are \(=1\), the sum \(p+p^{\prime}+\mathrm{etc.}\) will clearly be \(\equiv g\ (\mathrm{mod.}\ n)\), and hence certainly not divisible by \(n\). The assumption therefore cannot hold.

II. When \(\mathfrak P\) and \(\mathfrak R\) do not coincide but contain some common roots, let \(\mathfrak T\) be their collection, and \(T=0\) the equation whose roots they are. Then \(T\) will be the greatest common divisor of the functions \(P,\allowbreak R\) (as is known from the theory of equations). The roots in \(\mathfrak T\) clearly come in reciprocal pairs; hence, by what has been proved above, the coefficients in \(T\) cannot all be rational. But they certainly would be if all those in \(P\), and hence also all those in \(R\), were rational, as follows directly from the nature of the operation of finding the greatest common divisor. The assumption is therefore absurd.

III. When \(\mathfrak Q\) and \(\mathfrak S\) either coincide or at least contain common roots, in exactly the same way the coefficients in \(Q\) cannot all be rational; but they would be rational if all those in \(P\) were rational. This is therefore impossible.

IV. But if neither the pair \(\mathfrak P\) and \(\mathfrak R\) nor the pair \(\mathfrak Q\) and \(\mathfrak S\) has any common\SourceLeaf{424}
root, all the roots \(\mathfrak P\) must be found in \(\mathfrak S\), and all those in \(\mathfrak Q\) in \(\mathfrak R\), whence \(P=S\) and \(Q=R\). Therefore \(X=PQ\) will be the product of \(P\) and \(R\), that is, \[\begin{gathered}
\text{of}\quad x^\lambda+Ax^{\lambda-1}\ldots+Kx+L\\
\text{and}\quad x^\lambda+\frac KLx^{\lambda-1}\ldots+\frac ALx+\frac1L
\end{gathered}\] whence, setting \(x=1\), we obtain \[nL=(1+A\ldots+K+L)^2\] Now, if all the coefficients in \(P\) were rational, and hence also integers by Article 42, \(L\), which must divide the last coefficient in \(X\), namely unity, would necessarily be \(=\pm1\), whence \(\pm n\) would be a square. Since this contradicts the hypothesis, the assumption cannot hold.

This theorem therefore shows that, however \(X\) is resolved into factors, at least some of their coefficients will be irrational, and hence cannot be determined except by an equation of higher degree.

\Needspace{9\baselineskip}\begin{center}\textit{The aim of the following investigations is explained.}\end{center}

\Needspace{6\baselineskip}\Article{342}
The aim of the following investigations, which it will be useful to explain briefly, is to resolve \(X\) \textsc{step by step} into more and more factors, determining their coefficients by equations of the lowest possible degree, until we reach linear factors, or the roots \(\Omega\) themselves. Namely, we will show that, if the number \(n-1\) is resolved in any way into integer factors \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\), etc. (each of which may be taken prime), \(X\) can be resolved into \(\alpha\) factors of degree \(\frac{n-1}{\alpha}\), whose coefficients are determined by an equation of degree \(\alpha\); each of these factors in turn into \(\varbeta\) others of degree \(\frac{n-1}{\alpha\varbeta}\), with the help of an equation of degree \(\varbeta\), etc. Thus, if \(\nu\) denotes the number of factors \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\), etc., finding the roots \(\Omega\) reduces to solving \(\nu\) equations of degrees \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\), etc. \textit{For example}, for \(n=17\), where \(n-1=2.2.2.2\), four quadratic equations must be solved; for \(n=73\), three quadratic and two cubic equations.

In what follows we will very often have to consider powers of the root \(r\) whose exponents are themselves powers, and such expressions are troublesome to set in type. To make printing easier, we will henceforth\SourceLeaf{425}
use the following abbreviation. For \(r,\allowbreak rr,\allowbreak r^3\), etc., we will write \([1],\allowbreak [2],\allowbreak [3]\), etc., and generally for \(r^\lambda\), where \(\lambda\) denotes any integer, \([\lambda]\). Such expressions are therefore not yet fully determined, but become so as soon as, for \(r\) or \([1]\), a specific root in \(\Omega\) is chosen. Thus, in general \([\lambda],\allowbreak [\mu]\) will be equal or unequal according as \(\lambda,\allowbreak \mu\) are congruent or incongruent modulo \(n\); furthermore \([0]=1;\allowbreak \ [\lambda].[\mu]=[\lambda+\mu];\allowbreak \ [\lambda]^\nu=[\lambda\nu]\); the sum \([0]+[\lambda]+[2\lambda]\ldots+[(n-1)\lambda]\) is either \(0\) or \(n\), according as \(\lambda\) is not divisible or is divisible by \(n\).

\Needspace{9\baselineskip}\begin{center}\textit{All the roots \(\Omega\) are distributed into certain classes (periods).}\end{center}

\Needspace{6\baselineskip}\Article{343}
If, for the modulus \(n\), \(g\) is a number of the kind we called a primitive root in Section III, the \(n-1\) numbers \(1,\allowbreak g,\allowbreak gg\ldots g^{n-2}\) will be congruent to \(1,\allowbreak 2,\allowbreak 3\ldots n-1\) modulo \(n\), although in a different order: each number of one sequence has a congruent number in the other. It follows at once that the roots \([1],\allowbreak [g],\allowbreak [gg]\ldots[g^{n-2}]\) coincide with \(\Omega\); in exactly the same way, more generally, \[\relax[\lambda],[\lambda g],[\lambda gg]\ldots[\lambda g^{n-2}]\quad\text{with}\quad\Omega\] coincide, where \(\lambda\) denotes any integer not divisible by \(n\). Further, since \(g^{n-1}\equiv1\ (\mathrm{mod.}\ n)\), it is readily seen that the two roots \([\lambda g^\mu],\allowbreak [\lambda g^\nu]\) are identical or different according as \(\mu,\allowbreak \nu\) are congruent or incongruent modulo \(n-1\). Thus, if \(G\) is another primitive root, the roots \([1],\allowbreak [g]\ldots[g^{n-2}]\) will also agree with \([1],\allowbreak [G]\ldots[G^{n-2}]\) if order is disregarded. But it is also easily proved that, if \(e\) is a divisor of \(n-1\), and we set \(n-1=ef,\allowbreak \ g^e=h\), \(G^e=H\), the \(f\) numbers \(1,\allowbreak h,\allowbreak hh\ldots h^{f-1}\) will be congruent to \(1,\allowbreak H,\allowbreak H^2\ldots H^{f-1}\) modulo \(n\) (without regard to order). For suppose \(G\equiv g^\omega\ (\mathrm{mod.}\ n)\), and let \(\mu\) be any positive number \(<f\), and \(\nu\) the least residue of \(\mu\omega\ (\mathrm{mod.}\ f)\). Then \(\nu e\equiv\mu\omega e\ (\mathrm{mod.}\ n-1)\), hence \(g^{\nu e}\equiv g^{\mu\omega e}\equiv G^{\mu e}\ (\mathrm{mod.}\ n)\), or \(H^\mu\equiv h^\nu\); that is, each number of the latter sequence \(1,\allowbreak H,\allowbreak H^2\), etc., has a congruent number in the sequence \(1,\allowbreak h,\allowbreak hh\ldots\), and likewise conversely. — It is therefore clear that the \(f\) roots \([1],\allowbreak [h],\allowbreak [hh]\ldots[h^{f-1}]\) are identical with \([1],\allowbreak [H],\allowbreak [H^2]\ldots[H^{f-1}]\); more generally, it is readily seen in the same way that \[\begin{gathered}
\relax[\lambda],[\lambda h],[\lambda hh]\ldots[\lambda h^{f-1}]\\
\text{with}\quad[\lambda],[\lambda H],[\lambda H^2]\ldots[\lambda H^{f-1}]
\end{gathered}\] agree. We will denote the \textit{sum} of such \(f\) roots \([\lambda]+[\lambda h]+\mathrm{etc.}+[\lambda h^{f-1}]\), which, since it does not\SourceLeaf{426}
change when another primitive root is taken for \(g\), must be regarded as independent of \(g\), by \((f;\allowbreak \lambda)\); the \textit{collection} of the same roots we will call the \textit{period} \((f,\allowbreak \lambda)\), without regard to the order of the roots\HistoricalNote{*)}{\normalfont In what follows, we may also call the sum the numerical value of the period, or simply the period where there is no risk of ambiguity.}. — In writing such a period, it will be useful to reduce each of its roots to the simplest expression, namely to substitute for the numbers \(\lambda,\allowbreak \lambda h,\allowbreak \lambda hh\), etc., the least residues modulo \(n\); the terms of the period may also be arranged by their size, if desired.

\textit{For example}, for \(n=19\), where \(2\) is a primitive root, the period \((6,\allowbreak 1)\) consists of the roots \([1],\allowbreak [8],\allowbreak [64],\allowbreak [512],\allowbreak [4096],\allowbreak [32768]\), or \([1],\allowbreak [7],\allowbreak [8],\allowbreak [11],\allowbreak [12],\allowbreak [18]\). Similarly the period \((6,\allowbreak 2)\) consists of \([2],\allowbreak [3],\allowbreak [5],\allowbreak [14],\allowbreak [16],\allowbreak [17]\). The period \((6,\allowbreak 3)\) is found to be identical with the preceding one. The period \((6,\allowbreak 4)\) contains \([4],\allowbreak [6],\allowbreak [9],\allowbreak [10],\allowbreak [13],\allowbreak [15]\).

\Needspace{9\baselineskip}\begin{center}\textit{Various theorems on the periods of the roots \(\Omega\).}\end{center}

\Needspace{6\baselineskip}\Article{344}
The following observations about these periods immediately present themselves:

I. Since \(\lambda h^f\equiv\lambda,\allowbreak \ \lambda h^{f+1}\equiv\lambda h\), etc., \((\mathrm{mod.}\ n)\), clearly the same roots that constitute \((f,\allowbreak \lambda)\) also constitute \((f,\allowbreak \lambda h),\allowbreak (f,\allowbreak \lambda hh)\), etc.; thus, in general, if \([\lambda^{\prime}]\) denotes any root in \((f,\allowbreak \lambda)\), this period will be completely identical with \((f,\allowbreak \lambda^{\prime})\). Hence, if two periods consisting of equally many roots (which we will call \textit{similar}) have any common root, they are clearly identical. Thus it is impossible for two roots to occur together in one period, while only one of them occurs in another similar period. It is also clear that, if two roots \([\lambda],\allowbreak [\lambda^{\prime}]\) belong to the same period of \(f\) terms, the value of the expression \(\frac{\lambda^{\prime}}{\lambda}\ (\mathrm{mod.}\ n)\) is congruent to some power of \(h\), or we may put \(\lambda^{\prime}\equiv\lambda g^{\nu e}\ (\mathrm{mod.}\ n)\).

II. If \(f=n-1,\allowbreak \ e=1\), the period \((f,\allowbreak 1)\) clearly coincides with \(\Omega\); in the other cases \(\Omega\) will be composed of \(e\) periods \((f,\allowbreak 1),\allowbreak (f,\allowbreak g),\allowbreak (f,\allowbreak gg)\ldots(f,\allowbreak g^{e-1})\). These periods are therefore all distinct, and clearly any other similar period \((f,\allowbreak \lambda)\) coincides with one of them, provided \([\lambda]\) belongs to \(\Omega\), that is, if \(\lambda\) is not divisible by \(n\). But the period \((f,\allowbreak 0)\), or \((f,\allowbreak kn)\), clearly consists of \(f\) units. It is just as easily seen\SourceLeaf{427}
that, if \(\lambda\) is any number not divisible by \(n\), the collection of \(e\) periods \((f,\allowbreak \lambda),\allowbreak (f,\allowbreak \lambda g),\allowbreak (f,\allowbreak \lambda gg)\ldots(f,\allowbreak \lambda g^{e-1})\) also coincides with \(\Omega\). — Thus, \textit{for example}, for \(n=19,\allowbreak \ f=6\), \(\Omega\) consists of the three periods \((6,\allowbreak 1),\allowbreak (6,\allowbreak 2),\allowbreak (6,\allowbreak 4)\), to one of which any other similar period, except \((6,\allowbreak 0)\), reduces.

III. If \(n-1\) is the product of three positive numbers \(a,\allowbreak b,\allowbreak c\), clearly any period of \(bc\) terms is composed of \(b\) periods of \(c\) terms: namely, \((bc,\allowbreak \lambda)\) of \((c,\allowbreak \lambda),\allowbreak (c,\allowbreak \lambda g^a),\allowbreak (c,\allowbreak \lambda g^{2a})\ldots(c,\allowbreak \lambda g^{ab-a})\), and these will therefore be said to be contained in the former. Thus, for \(n=19\), the period \((6,\allowbreak 1)\) consists of the three periods \((2,\allowbreak 1),\allowbreak (2,\allowbreak 8),\allowbreak (2,\allowbreak 7)\); the first contains the roots \(r,\allowbreak r^{18}\), the second \(r^8,\allowbreak r^{11}\), and the third \(r^7,\allowbreak r^{12}\).

\clearpage
%% ---- begin sections/seventh_section_345_346.tex (inlined; the line after its last line continues the line that input it)
\Needspace{6\baselineskip}\Article{345}
\textsc{Theorem.} \textit{Let \((f,\allowbreak \lambda),\allowbreak (f,\allowbreak \mu)\) be two similar periods, identical or distinct,} \textit{and let \((f,\allowbreak \lambda)\) consist of the roots \([\lambda],\allowbreak [\lambda^{\prime}],\allowbreak [\lambda^{\prime\prime}]\), etc. Then the product of \((f,\allowbreak \lambda)\) and \((f,\allowbreak \mu)\)} \textit{will be a sum of \(f\) similar periods, namely} \[=(f,\lambda+\mu)+(f,\lambda^{\prime}+\mu)+(f,\lambda^{\prime\prime}+\mu)+\mathrm{etc.}=W\]

\textit{Proof.} As above, let \(n-1=ef\); let \(g\) be a primitive root modulo \(n\), and \(h=g^e\), whence, by what precedes, \((f,\allowbreak \lambda)=(f,\allowbreak \lambda h)=(f,\allowbreak \lambda hh)\), etc. The required product will therefore be \[=[\mu].(f,\lambda)+[\mu h].(f,\lambda h)+[\mu hh].(f,\lambda hh)+\mathrm{etc.}\] and hence \[\begin{array}{@{}l@{\;}l@{\;}l@{}}
=[\lambda+\mu]&+[\lambda h+\mu]&\ldots+[\lambda h^{f-1}+\mu]\\
+[\lambda h+\mu h]&+[\lambda hh+\mu h]&\ldots+[\lambda h^f+\mu h]\\
+[\lambda hh+\mu hh]&+[\lambda h^3+\mu hh]&\ldots+[\lambda h^{f+1}+\mu hh]\ \mathrm{etc.}
\end{array}\] This expression contains altogether \(ff\) roots. If each vertical column is now summed separately, we clearly obtain \[(f,\lambda+\mu)+(f,\lambda h+\mu)+\ldots+(f,\lambda h^{f-1}+\mu)\] This expression is readily seen to agree with \(W\), since, by hypothesis, the numbers \(\lambda,\allowbreak \lambda^{\prime},\allowbreak \lambda^{\prime\prime}\), etc., must be congruent to \(\lambda,\allowbreak \lambda h,\allowbreak \lambda hh\ldots\lambda h^{f-1}\) modulo \(n\) (the order is immaterial here), and therefore so must also \[\begin{gathered}
\lambda+\mu,\ \lambda^{\prime}+\mu,\ \lambda^{\prime\prime}+\mu\quad\mathrm{etc.}\quad\text{to}\\
\lambda+\mu,\ \lambda h+\mu,\ \lambda hh+\mu\ldots\lambda h^{f-1}+\mu.\quad\textit{Q. E. D.}
\end{gathered}\]
\SourceLeaf{428}

We add the following corollaries to this theorem:

I. If \(k\) denotes any integer, the product of \((f,\allowbreak k\lambda)\) and \((f,\allowbreak k\mu)\) will be \[=(f,k(\lambda+\mu))+(f,k(\lambda^{\prime}+\mu))+(f,k(\lambda^{\prime\prime}+\mu))+\text{etc.}\]

II. Since each part of which \(W\) consists agrees either with the sum \((f,\allowbreak 0)\), which is \(=f\), or with one of \((f,\allowbreak 1),\allowbreak \ (f,\allowbreak g),\allowbreak \ (f,\allowbreak gg)\ldots(f,\allowbreak g^{e-1})\), \(W\) can be reduced to the following form \[\begin{aligned}
W=af+b(f,1)+b^{\prime}(f,g)&+b^{\prime\prime}(f,gg)\\
&+\ldots+b^\varepsilon(f,g^{e-1})
\end{aligned}\] where the coefficients \(a,\allowbreak b,\allowbreak b^{\prime}\), etc., will be positive integers (or some of them may also be \(=0\)). It is further clear that the product of \((f,\allowbreak k\lambda)\) and \((f,\allowbreak k\mu)\) then becomes \[=af+b(f,k)+b^{\prime}(f,kg)+\ldots+b^\varepsilon(f,kg^{e-1})\] Thus, \textit{for example}, for \(n=19\), the product of the sum \((6.1)\) with itself, or the square of this sum, becomes \(=(6,\allowbreak 2)+(6,\allowbreak 8)+(6,\allowbreak 9)+(6.12)+(6,\allowbreak 13)+(6,\allowbreak 19)=6+2(6,\allowbreak 1)+(6,\allowbreak 2)+2(6,\allowbreak 4).\)

III. Since the product of each part of \(W\) and a similar period \((f,\allowbreak \nu)\) can be reduced to an analogous form, it is clear that the product of three periods \((f,\allowbreak \lambda).(f,\allowbreak \mu).(f,\allowbreak \nu)\) can also be represented by \(cf+d(f,\allowbreak 1)\ldots+d^\varepsilon(f,\allowbreak g^{e-1})\), and that the coefficients \(c,\allowbreak d\), etc., will be integers and positive (or \(=0\)); moreover, for any integer value of \(k\), \[(f,k\lambda).(f,k\mu).(f,k\nu)=cf+d(f,k)+d^{\prime}(f,kg)+\text{etc.}\] In the same way this theorem extends to products of any number of similar periods, and it makes no difference whether these periods are all distinct, or partly or all identical.

IV. It follows that, if in any rational integral algebraic function \(F=\varphi(t,\allowbreak u,\allowbreak v\ldots)\) the indeterminates \(t,\allowbreak u,\allowbreak v\), etc., are replaced respectively by similar periods \((f,\allowbreak \lambda),\allowbreak (f,\allowbreak \mu),\allowbreak (f,\allowbreak \nu)\), etc., its value can be reduced to the form \[A+B(f,1)+B^{\prime}(f,g)+B^{\prime\prime}(f,gg)+\ldots+B^\varepsilon(f,g^{e-1})\] and the coefficients \(A,\allowbreak B,\allowbreak B^{\prime}\), etc., will all be integers if all the fixed coefficients in \(F\) are integers. If we then replace \(t,\allowbreak u,\allowbreak v\), etc., respectively
\SourceLeaf{429}
by \((f,\allowbreak k\lambda),\allowbreak (f,\allowbreak k\mu),\allowbreak (f,\allowbreak k\nu)\), etc., the value of \(F\) reduces to \(A+B(f,\allowbreak k)+B^{\prime}(f,\allowbreak kg)+\text{etc.}\)

\Needspace{6\baselineskip}\Article{346}
\textsc{Theorem.} \textit{Assuming that \(\lambda\) is a number not divisible by \(n\), and writing} \textit{\(p\) for \((f,\allowbreak \lambda)\) for brevity, any other similar period \((f,\allowbreak \mu)\), where \(\mu\) is also assumed not divisible by \(n\),} \textit{can be reduced to the following form} \[\alpha+\beta p+\gamma pp+\ldots+\theta p^{e-1}\] \textit{so that the coefficients \(\alpha,\allowbreak \beta\), etc., are fixed rational quantities.}

\textit{Proof.} For brevity, denote the periods \((f,\allowbreak \lambda g),\allowbreak (f,\allowbreak \lambda gg),\allowbreak (f,\allowbreak \lambda g^3)\), etc., up to \((f,\allowbreak \lambda g^{e-1})\), whose number is \(e-1\), and with one of which \((f,\allowbreak \mu)\) must agree, by \(p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime\prime\prime}\), etc. We then immediately have the equation \[0=1+p+p^{\prime}+p^{\prime\prime}+p^{\prime\prime\prime}+\text{etc.}\quad\mathinner{\ldotp\ \ldotp\ \ldotp\ \ldotp\ \ldotp}\quad(\mathrm I)\] Expanding the values of the powers of \(p\) up to the power with exponent \(e-1\), according to the rules of the preceding article, gives \(e-2\) further equations of the following kind. \[\begin{aligned}0&=pp+A+ap+a^{\prime} p^{\prime}+a^{\prime\prime} p^{\prime\prime}+a^{\prime\prime\prime} p^{\prime\prime\prime}+\text{etc.}\quad\mathinner{\ldotp\ \ldotp}\quad(\mathrm{II})\\0&=p^3+B+bp+b^{\prime} p^{\prime}+b^{\prime\prime} p^{\prime\prime}+b^{\prime\prime\prime} p^{\prime\prime\prime}+\text{etc.}\quad\mathinner{\ldotp\ \ldotp}\quad(\mathrm{III})\\0&=p^4+C+cp+c^{\prime} p^{\prime}+c^{\prime\prime} p^{\prime\prime}+c^{\prime\prime\prime} p^{\prime\prime\prime}+\text{etc.}\quad\mathinner{\ldotp\ \ldotp}\quad(\mathrm{IV})\quad\text{etc.}\end{aligned}\] Here all the coefficients \(A,\allowbreak a,\allowbreak a^{\prime}\), etc., \(B,\allowbreak b,\allowbreak b^{\prime}\), etc., etc., will be integers and, as should be carefully noted and follows directly from the preceding article, completely independent of \(\lambda\); \textit{that is}, the same equations will continue to hold whatever other value is assigned to \(\lambda\). This observation clearly extends to equation I as well, provided \(\lambda\) is taken not divisible by \(n\). --- Let us assume \((f,\allowbreak \mu)=p^{\prime}\); for it is readily seen that, if \((f,\allowbreak \mu)\) agrees with another of the periods \(p^{\prime\prime},\allowbreak p^{\prime\prime\prime}\), etc., arguments entirely analogous to those that follow can be used. Since the number of equations I, II, III, etc., is \(e-1\), the quantities \(p^{\prime\prime},\allowbreak p^{\prime\prime\prime}\), etc., whose number is \(=e-2\), can be eliminated from them by known methods, giving an equation of the following kind \((Z)\), free of those quantities, \[0=\mathfrak A+\mathfrak Bp+\mathfrak Cpp+\text{etc.}+\mathfrak Mp^{e-1}+\mathfrak Np^{\prime}\] This can be done so that all the coefficients \(\mathfrak A,\allowbreak \mathfrak B\ldots\mathfrak N\) are integers and certainly not all \(=0\). Now, if \(\mathfrak N=0\) does not hold, it is immediately clear that \(p^{\prime}\) is thereby determined in the way stated in the
\SourceLeaf{430}
theorem. It therefore remains to show that \(\mathfrak N=0\) cannot occur.

Assuming \(\mathfrak N=0\), equation \(Z\) becomes \(\mathfrak Mp^{e-1}+\text{etc.}+\mathfrak Bp+\mathfrak A=0\); since its degree certainly does not exceed \(e-1\), no more than \(e-1\) distinct values of \(p\) can satisfy it. But since the equations from which \(Z\) was derived are independent of \(\lambda\), it is clear that \(Z\) also does not depend on \(\lambda\), or holds whatever integer not divisible by \(n\) is taken for \(\lambda\). Thus equation \(Z\) will be satisfied whichever of the \(e\) sums \((f,\allowbreak 1),\allowbreak (f,\allowbreak g),\allowbreak (f,\allowbreak gg)\ldots(f,\allowbreak g^{e-1})\) is set equal to \(p\). It follows directly that these sums cannot all be unequal, but at least two must be equal to one another. Let one of two such equal sums contain the roots \([\zeta],\allowbreak [\zeta^{\prime}],\allowbreak [\zeta^{\prime\prime}]\), etc., and the other \([\eta],\allowbreak [\eta^{\prime}],\allowbreak [\eta^{\prime\prime}]\), etc.; assume (as we may) that all the numbers \(\zeta,\allowbreak \zeta^{\prime},\allowbreak \zeta^{\prime\prime}\), etc., \(\eta,\allowbreak \eta^{\prime},\allowbreak \eta^{\prime\prime}\), etc., are positive and \(<n\); clearly they will also all be distinct, and none \(=0\). Denote the function \[x^\zeta+x^{\zeta^{\prime}}+x^{\zeta^{\prime\prime}}+\text{etc.}-x^\eta-x^{\eta^{\prime}}-x^{\eta^{\prime\prime}}-\text{etc.}\] whose highest term does not exceed \(x^{n-1}\) by \(Y\). Clearly \(Y=0\) when \(x=[1]\) is set; hence \(Y\) contains the factor \(x-[1]\), which it will have in \textit{common} with the function denoted above by \(X\). But this is easily shown to be absurd. For if \(Y\) had any common factor with \(X\), the \textit{greatest} common divisor of the functions \(X,\allowbreak Y\) (which certainly cannot reach degree \(n-1\), as is already clear from the fact that \(Y\) is divisible by \(x\)) would have all its coefficients rational, as follows directly from the nature of the operations for finding the greatest common divisor of two such functions whose coefficients are all rational. But in Article 341 we showed that \(X\) cannot contain a factor of degree less than \(n-1\) whose coefficients are all rational. Therefore the assumption \(\mathfrak N=0\) cannot hold.

\textit{Example.} For \(n=19,\allowbreak \ f=6\), \(pp=6+2p+p^{\prime}+2p^{\prime\prime}\); from this and \(0=1+p+p^{\prime}+p^{\prime\prime}\) we deduce \(p^{\prime}=4-pp,\allowbreak \ p^{\prime\prime}=-5-p+pp\). Thus \[\begin{aligned}(6,2)&=4-(6,1)^2,\ &(6,4)&=-5-(6,1)+(6,1)^2\\(6,\allowbreak 4)&=4-(6,\allowbreak 2)^2,\allowbreak \ &(6.1)&=-5-(6,\allowbreak 2)+(6,\allowbreak 2)^2\\(6,\allowbreak 1)&=4-(6,\allowbreak 4)^2,\allowbreak \ &(6,\allowbreak 2)&=-5-(6,\allowbreak 4)+(6,\allowbreak 4)^2\end{aligned}\]
\SourceLeaf{431}

\clearpage
%% ---- begin sections/seventh_section_347_350.tex (inlined; the line after its last line continues the line that input it)
\Needspace{6\baselineskip}\Article{347}
\textsc{Theorem.} \textit{If \(F=\varphi(t,\allowbreak u.v\ldots)\) is a symmetric\HistoricalNote{*)}{\normalfont Functions are called symmetric, as is known, when all the indeterminates occur in them in the same way, or, more clearly, when they do not change however the indeterminates are permuted among themselves; such functions are \textit{for instance} the sum of all of them, the product of all of them, the sum of their pairwise products, etc.} algebraic} \textit{rational integral function of \(f\) indeterminates \(t,\allowbreak u,\allowbreak v\), etc., and, on substituting for these the \(f\) roots contained in the period \((f,\allowbreak \lambda)\), the value of \(F\) is reduced by the rules of Article 340 to the form} \[A+A^{\prime}[1]+A^{\prime\prime}[2]+\text{etc.}=W\] \textit{then the roots in this expression that belong to any one and the same period of \(f\) terms will have equal coefficients.}

\textit{Proof.} Let \([p],\allowbreak [q]\) be two roots belonging to one and the same period, and assume \(p,\allowbreak q\) positive and less than \(n\), so that we must show that \([p]\) and \([q]\) have the same coefficient in \(W\). Let \(q\equiv pg^{\nu e}\ (\mathrm{mod.}\ n)\); further, let the roots contained in \((f,\allowbreak \lambda)\) be \([\lambda],\allowbreak [\lambda^{\prime}],\allowbreak [\lambda^{\prime\prime}]\), etc., where we assume the numbers \(\lambda,\allowbreak \lambda^{\prime},\allowbreak \lambda^{\prime\prime}\), etc., positive and less than \(n\); finally, let the least positive residues of the numbers \(\lambda g^{\nu e},\allowbreak \lambda^{\prime} g^{\nu e},\allowbreak \lambda^{\prime\prime} g^{\nu e}\), etc., modulo \(n\), be \(\mu,\allowbreak \mu^{\prime},\allowbreak \mu^{\prime\prime}\), etc. These will clearly be identical with the numbers \(\lambda,\allowbreak \lambda^{\prime},\allowbreak \lambda^{\prime\prime}\), etc., although in a different order. Now Article 340 shows that \[\varphi([\lambda g^{\nu e}],[\lambda^{\prime} g^{\nu e}],[\lambda^{\prime\prime} g^{\nu e}]\ldots)=(\mathrm I)\] reduces to \[\begin{gathered}
A+A^{\prime}[g^{\nu e}]+A^{\prime\prime}[2g^{\nu e}]+\mathrm{etc.}\\
\text{or to}\quad A+A^{\prime}[\theta]+A^{\prime\prime}[\theta^{\prime}]+\mathrm{etc.}=(W^{\prime})
\end{gathered}\] where \(\theta,\allowbreak \theta^{\prime}\), etc., denote the least residues of the numbers \(g^{\nu e},\allowbreak 2g^{\nu e}\), etc., modulo \(n\). It is therefore clear that \([q]\) has the same coefficient in \((W^{\prime})\) as \([p]\) has in \((W)\). But it is readily seen that expanding the expression \((\mathrm I)\) gives the same result as expanding \(\varphi([\mu],\allowbreak [\mu^{\prime}].[\mu^{\prime\prime}]\ \text{etc.})\), since \(\mu\equiv\lambda g^{\nu e},\allowbreak \mu^{\prime}\equiv\lambda^{\prime} g^{\nu e}\), etc., \(\ (\mathrm{mod.}\ n)\); the latter expression in turn gives the same result as \(\varphi([\lambda],\allowbreak [\lambda^{\prime}],\allowbreak [\lambda^{\prime\prime}]\ \text{etc.})\), since the numbers \(\mu,\allowbreak \mu^{\prime},\allowbreak \mu^{\prime\prime}\), etc., differ from \(\lambda,\allowbreak \lambda^{\prime},\allowbreak \lambda^{\prime\prime}\), etc., only in their order, which makes no difference in a symmetric function. It follows that \(W^{\prime}\) will be completely identical with \(W\); hence the root \([q]\) will have the same coefficient in \(W\) as \([p]\). \textit{Q. E. D.}

It is therefore clear that \(W\) can be reduced to the form
\SourceLeaf{432}
\[A+a(f,1)+a^{\prime}(f,g)+a^{\prime\prime}(f,gg)\ldots+a^\varepsilon(f,g^{e-1})\] where the coefficients \(A,\allowbreak a\ldots a^\varepsilon\) are fixed quantities, which will also be integers if all the rational coefficients in \(F\) are integers. — Thus, \textit{for example}, if \(n=19\), \(f=6,\allowbreak \ \lambda=1\), and the function \(\varphi\) denotes the sum of the pairwise products of the indeterminates, its value reduces to \(3+(6,1)+(6,4)\).

It is further easily seen that, if we then substitute for \(t,\allowbreak u,\allowbreak v\), etc., the roots from another period \((f,k\lambda)\), the value of \(F\) becomes \[A+a(f,k)+a^{\prime}(f,kg)+a^{\prime\prime}(f,kgg)+\text{etc.}\]

\Needspace{6\baselineskip}\Article{348}
In any equation \[x^f-\alpha x^{f-1}+\beta x^{f-2}-\gamma x^{f-3}\ldots=0\] the coefficients \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., are symmetric functions of the roots, namely \(\alpha\) the sum of all of them, \(\beta\) the sum of their pairwise products, \(\gamma\) the sum of their products taken three at a time, etc. Thus, in the equation whose roots are the roots contained in the period \((f,\lambda)\), the first coefficient will be \(=(f,\lambda)\), while each of the others can be reduced to a form such as \[A+a(f,1)+a^{\prime}(f,g)\ldots+a^\varepsilon(f,g^{e-1})\] where all of \(A,\allowbreak a,\allowbreak a^{\prime}\), etc., will be integers. It is also clear that the equation whose roots are those contained in any other period \((f,k\lambda)\) is derived from it by replacing, in each coefficient, \((f,1)\) by \((f,k)\); similarly, replacing \((f,g)\) by \((f,kg)\) and, in general, \((f,p)\) by \((f,kp)\). In this way we can therefore specify \(e\) equations \(z=0,\allowbreak z^{\prime}=0,\allowbreak z^{\prime\prime}=0\), etc., whose roots are the roots contained in \((f,1)\), in \((f,g)\), \((f,gg)\), etc., as soon as the \(e\) sums \((f,1),\allowbreak (f,g),\allowbreak (f,gg)\), etc., are known, or rather as soon as any \textit{one} of them has been found, since, by Article 346, all the others can be deduced rationally from one. At the same time, this resolves the function \(X\) into \(e\) factors of degree \(f\): for the product of the functions \(z,\allowbreak z^{\prime},\allowbreak z^{\prime\prime}\), etc., will clearly be \(=X\).

\textit{Example.} For \(n=19\), the sum of all the roots in the period \((6,1)\) is \(=(6,1)=\alpha\); the sum of their pairwise products is \(=3+(6,1)+(6,4)=\beta\); similarly,
\SourceLeaf{433}
the sum of the products taken three at a time is found to be \(=2+2(6,1)+(6,2)=\gamma\); the sum of the products taken four at a time \(=3+(6,1)+(6,4)=\delta\); the sum of the products taken five at a time \(=(6,1)=\varepsilon\); the product of all of them \(=1\). Thus the equation \[z=x^6-\alpha x^5+\beta x^4-\gamma x^3+\delta xx-\varepsilon x+1=0\] includes all the roots contained in \((6,1)\). If, in the coefficients \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., we replace \((6,1),\allowbreak (6,2),\allowbreak (6,4)\) respectively by \((6,2),\allowbreak (6,4),\allowbreak (6,1)\), we obtain the equation \(z^{\prime}=0\), which includes the roots in \((6,2)\); if the same interchange is applied here again, we obtain the equation \(z^{\prime\prime}=0\), including the roots in \((6,4)\), and the product \(zz^{\prime}z^{\prime\prime}\) will be \(=X\).

\clearpage
\Needspace{6\baselineskip}\Article{349}
It is usually more convenient, especially when \(f\) is a large number, to deduce the coefficients \(\beta,\allowbreak \gamma\), etc., from the sums of the powers of the roots by Newton's theorem. For it is immediately clear that the sum of the squares of the roots contained in \((f,\lambda)\) is \(=(f,2\lambda)\), the sum of their cubes \(=(f,3\lambda)\), etc. Thus, writing \((f,\lambda),\allowbreak (f,2\lambda),\allowbreak (f,3\lambda)\), etc., as \(q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime}\), etc., for brevity, we have \[\alpha=q,\quad 2\beta=\alpha q-q^{\prime},\quad 3\gamma=\beta q-\alpha q^{\prime}+q^{\prime\prime}\quad\text{etc.}\] Here the products of two periods must immediately be converted into sums of periods by Article 345. Thus, in our example, writing \((6,1),\allowbreak (6,2),\allowbreak (6,4)\) respectively as \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), we obtain \(q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime},\allowbreak q^{\prime\prime\prime},\allowbreak q^{\prime\prime\prime\prime},\allowbreak q^{\prime\prime\prime\prime\prime}\) respectively \(=p,\allowbreak p^{\prime},\allowbreak p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\); hence \[\begin{aligned}
\alpha&=p,\quad2\beta=pp-p^{\prime}=6+2p+2p^{\prime\prime}\\
3\gamma&=(3+p+p^{\prime\prime})p-pp^{\prime}+p^{\prime}=6+6p+3p^{\prime}\\
4\delta&=(2+2p+p^{\prime})p-(3+p+p^{\prime\prime})p^{\prime}\\
&\qquad+pp^{\prime}-p^{\prime\prime}=12+4p+4p^{\prime\prime}\quad\mathrm{etc.}
\end{aligned}\] It suffices, however, to calculate only half the coefficients in this way. For it is not difficult to prove that the last ones, in reverse order, are either equal to the first ones, namely the last \(=1\), the next to last \(=\alpha\), the one before that \(=\beta\), etc., or can be deduced from them respectively by replacing \((f,1),\allowbreak (f,g)\), etc., by \((f,-1),\allowbreak (f,-g)\), etc., or \((f,n-1)\), \((f,n-g)\), etc. The first case occurs when \(f\) is even, the second when \(f\) is odd; the last coefficient, however, is always \(=1\). This rests on the theorem of Article 79; but, for brevity, we do not dwell on this subject.
\SourceLeaf{434}

\Needspace{6\baselineskip}\Article{350}
\textsc{Theorem.} \textit{Let \(n-1\) be the product of three positive integers \(\alpha,\allowbreak \beta,\allowbreak \gamma\); let} \textit{the period \((\beta\gamma,\lambda)\), which has \(\beta\gamma\) terms, consist of \(\beta\) smaller periods of \(\gamma\) terms,} \textit{namely \((\gamma,\lambda).(\gamma,\lambda^{\prime}),\allowbreak (\gamma,\lambda^{\prime\prime})\), etc. Suppose that, in a function of \(\beta\) indeterminates} \textit{of the same kind as in Article 347, namely \(F=\varphi(t,u,v\ldots)\), the indeterminates \(t,\allowbreak u,\allowbreak v\), etc.,} \textit{are replaced respectively by the sums \((\gamma,\lambda),\allowbreak (\gamma,\lambda^{\prime}),\allowbreak (\gamma,\lambda^{\prime\prime})\), etc., and its value is reduced by the rules of} \textit{Article 345, IV, to} \[\begin{aligned}
A+a(\gamma,1)+a^{\prime}(\gamma,g)&\ldots+a^\zeta(\gamma,g^{\alpha\beta-\alpha})\\
&\ldots+a^\theta(\gamma,g^{\alpha\beta-1})=W
\end{aligned}\] \textit{Then I say that, if \(F\) is a symmetric function, the periods in \(W\) that are contained in the same period} \textit{of \(\beta\gamma\) terms, \textit{that is}, generally such periods as \((\gamma,g^\mu)\) and \((\gamma,g^{\alpha\nu+\mu})\), where} \textit{\(\nu\) denotes any integer, will have the same coefficients.}

\textit{Proof.} Since the period \((\beta\gamma,\lambda g^\alpha)\) is identical with \((\beta\gamma,\lambda)\), the smaller periods \((\gamma,\lambda g^\alpha),\allowbreak (\gamma,\lambda^{\prime}g^\alpha),\allowbreak (\gamma,\lambda^{\prime\prime}g^\alpha)\), etc., of which the former clearly consists, must agree with those of which the latter consists, although in a different order. Thus, if we suppose that, on substituting these respectively for \(t,\allowbreak u,\allowbreak v\), etc., \(F\) becomes \(W^{\prime}\), \(W^{\prime}\) will coincide with \(W\). But by Article 347 we have \[\begin{aligned}
W^{\prime}&=A+a(\gamma,g^\alpha)+a^{\prime}(\gamma,g^{\alpha+1})\\
&\qquad\ldots+a^\zeta(\gamma,g^{\alpha\beta})\ldots+a^\theta(\gamma,g^{\alpha\beta+\alpha-1})\\
&=A+a(\gamma,g^\alpha)+a^{\prime}(\gamma,g^{\alpha+1})\\
&\qquad\ldots+a^\zeta(\gamma,1)\ldots+a^\theta(\gamma,g^{\alpha-1})
\end{aligned}\] Therefore, since this expression must agree with \(W\), the first, second, third, etc., coefficients in \(W\) (starting with \(a\)) must agree, respectively, with those in positions \(\alpha+1,\allowbreak \alpha+2,\allowbreak \alpha+3\), etc. It follows readily that, in general, the coefficients of the periods \((\gamma,g^\mu),\allowbreak (\gamma,g^{\alpha+\mu}),\allowbreak (\gamma,g^{2\alpha+\mu})\ldots(\gamma,g^{\nu\alpha+\mu})\), which occupy positions \(\mu+1,\allowbreak \alpha+\mu+1,\allowbreak 2\alpha+\mu+1\ldots\nu\alpha+\mu+1\), must agree with one another. \textit{Q. E. D.}

It is therefore clear that \(W\) can be reduced to the form \[A+a(\beta\gamma,1)+a^{\prime}(\beta\gamma,g)\ldots+a^\varepsilon(\beta\gamma,g^{\alpha-1})\] where all the coefficients \(A,\allowbreak a\), etc., will be integers if all the fixed coefficients in \(F\) are integers. It is further easily seen that, if we then substitute for the indeterminates in \(F\) the \(\beta\) periods of \(\gamma\) terms contained in another period of \(\beta\gamma\) terms, namely \((\beta\gamma,\lambda k)\), which are clearly \((\gamma,\lambda k),\allowbreak (\gamma,\lambda^{\prime}k),\allowbreak (\gamma,\lambda^{\prime\prime}k)\), etc., the resulting value will be \(A+a(\beta\gamma,k)+a^{\prime}(\beta\gamma,gk)\ldots+a^\varepsilon(\beta\gamma,g^{\alpha-1}k)\).
\SourceLeaf{435}

It is also clear that the theorem extends to the case where \(\alpha=1\), or \(\varbeta\gamma=n-1\): here \textit{all} the coefficients in \(W\) will be equal, so that \(W\) reduces to the form \(A+a(\varbeta\gamma,1)\).

\clearpage
%% ---- begin sections/seventh_section_351_352.tex (inlined; the line after its last line continues the line that input it)
\Needspace{6\baselineskip}\Article{351}
Keeping all the notation of the preceding article, it is clear that each coefficient of the equation whose roots are the \(\varbeta\) sums \((\gamma,\lambda),\allowbreak (\gamma,\lambda^{\prime}),\allowbreak (\gamma,\lambda^{\prime\prime})\), etc., can be reduced to a form such as \[A+a(\varbeta\gamma,1)+a^{\prime}(\varbeta\gamma,g)\ldots+a^\varepsilon(\varbeta\gamma,g^{\alpha-1})\] and that the numbers \(A,\allowbreak a\), etc., are all integers. The equation whose roots are the \(\varbeta\) periods of \(\gamma\) terms contained in another period \((\varbeta\gamma,k\lambda)\) is derived from it by replacing every period \((\varbeta\gamma,\mu)\) throughout the coefficients by \((\varbeta\gamma,k\mu)\). Thus, if \(\alpha=1\), all the \(\varbeta\) periods of \(\gamma\) terms will be determined by an equation of degree \(\varbeta\), each of whose coefficients reduces to the form \(A+a(\varbeta\gamma,1)\), \textit{and is therefore a known quantity}, since \((\varbeta\gamma,1)=(n-1,1)=-1\). If, however, \(\alpha>1\), the coefficients of the equation whose roots are all the periods of \(\gamma\) terms contained in any given period of \(\varbeta\gamma\) terms will be known quantities as soon as the numerical values of all the \(\alpha\) periods of \(\varbeta\gamma\) terms are known. — The coefficients of these equations can often be calculated more conveniently, especially when \(\varbeta\) is not very small, by first finding the sums of powers of the roots and then deducing the coefficients from them by Newton's theorem, just as above in Article 349.

\textit{Example I.} For \(n=19\), we seek the equation whose roots are the sums \((6,1),\allowbreak (6,2),\allowbreak (6,4)\). Denoting these roots respectively by \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), and the required equation by \[x^3-Axx+Bx-C=0\] we obtain \[A=p+p^{\prime}+p^{\prime\prime},\quad B=pp^{\prime}+pp^{\prime\prime}+p^{\prime}p^{\prime\prime},\quad C=pp^{\prime}p^{\prime\prime}\] Hence \[A=(18,1)=-1\] Further, we have
\SourceLeaf{436}
\[\begin{gathered}
pp^{\prime}=p+2p^{\prime}+3p^{\prime\prime},\quad pp^{\prime\prime}=2p+3p^{\prime}+p^{\prime\prime},\\
p^{\prime}p^{\prime\prime}=3p+p^{\prime}+2p^{\prime\prime}
\end{gathered}\] whence \[B=6(p+p^{\prime}+p^{\prime\prime})=6(18,1)=-6\] Finally, \[\begin{aligned}
C=(p+2p^{\prime}+3p^{\prime\prime})p^{\prime\prime}&=3(6,0)+11(p+p^{\prime}+p^{\prime\prime})\\
&=18-11=7
\end{aligned}\] so the required equation is \[x^3+xx-6x-7=0\] Using the other method, we have \[p+p^{\prime}+p^{\prime\prime}=-1\] \[\begin{gathered}
pp=6+2p+p^{\prime}+2p^{\prime\prime},\quad p^{\prime}p^{\prime}=6+2p^{\prime}+p^{\prime\prime}+2p,\\
p^{\prime\prime}p^{\prime\prime}=6+2p^{\prime\prime}+p+2p^{\prime}
\end{gathered}\] whence \[pp+p^{\prime}p^{\prime}+p^{\prime\prime}p^{\prime\prime}=18+5(p+p^{\prime}+p^{\prime\prime})=13\] and similarly \[p^3+p^{\prime3}+p^{\prime\prime3}=36+34(p+p^{\prime}+p^{\prime\prime})=2\] From these, Newton's theorem gives the same equation as before.

II. For \(n=19\), we seek the equation whose roots are the sums \((2,1),\allowbreak (2,7),\allowbreak (2,8)\). Denoting these respectively by \(q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime}\), we find \[\begin{gathered}
q+q^{\prime}+q^{\prime\prime}=(6,1),\\
qq^{\prime}+qq^{\prime\prime}+q^{\prime}q^{\prime\prime}=(6,1)+(6,4),\quad qq^{\prime}q^{\prime\prime}=2+(6,2)
\end{gathered}\] Thus, keeping the notation of the preceding example, the required equation will be \[x^3-pxx+(p+p^{\prime\prime})x-2-p^{\prime}=0\] The equation whose roots are the sums \((2,2),\allowbreak (2,3),\allowbreak (2,5)\), contained in \((6,2)\), is deduced from the preceding one by replacing \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) respectively by \(p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p\). Applying the same substitution again gives the equation whose roots are the sums \((2,4),\allowbreak (2,6)\). \((2,9)\) contained in \((6,4)\).

\Needspace{9\baselineskip}\begin{center}\textit{The solution of the equation \(X=0\) is built on the preceding investigations.}\end{center}

\Needspace{6\baselineskip}\Article{352}
The preceding theorems, together with their attached corollaries, contain the main points of the whole theory, and the method for finding the values of the roots \(\Omega\) can now be given briefly.
\SourceLeaf{437}

First choose a number \(g\) that is a primitive root modulo \(n\), and find the least residues of the powers of \(g\) up to \(g^{n-2}\) modulo \(n\). Resolve \(n-1\) into factors, and into prime factors if we wish to reduce the problem to equations of the lowest possible degree. Let these, in an entirely arbitrary order, be \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\ldots\zeta\), and put \[\frac{n-1}{\alpha}=\varbeta\gamma\ldots\zeta=a,\qquad\frac{n-1}{\alpha\varbeta}=\gamma\ldots\zeta=b,\quad\text{etc.}\] Distribute all the roots \(\Omega\) into \(\alpha\) periods of \(a\) terms; each of these in turn into \(\varbeta\) periods of \(b\) terms; each of these again into \(\gamma\) periods, etc. By the preceding article, find the equation of degree \(\alpha\), \((A)\), whose roots are those \(\alpha\) sums of \(a\) terms; their values will therefore become known by solving this equation.

But a difficulty arises here, since it seems uncertain to which root of the equation \((A)\) each sum is to be set equal, namely which root should be denoted by \((a,1)\), which by \((a,g)\), etc. This can be resolved as follows. We may use \((a,1)\) to denote any root of equation \((A)\); for each of its roots is a sum of \(a\) roots from \(\Omega\), and it is entirely arbitrary which root from \(\Omega\) is denoted by \([1]\). We may therefore clearly assume that one of the roots of which any given root of equation \((A)\) consists is expressed by \([1]\), so that this root of equation \((A)\) becomes \((a,1)\). The root \([1]\), however, is not yet fully determined by this: it remains entirely arbitrary or undetermined which of the roots constituting \((a,1)\) we wish to take for \([1]\). But as soon as \((a,1)\) is determined, all the other sums of \(a\) terms can also be deduced rationally from it (Article 346). This also shows that only a single root need be found by solving the equation. — The following, less direct method can also be used for this purpose. Take a definite root for \([1]\), \textit{that is}, put \([1]=\cos\frac{kP}{n}+i\sin\frac{kP}{n}\), choosing the integer \(k\) at will, provided it is not divisible by \(n\). Then \([2],\allowbreak [3]\), etc., will also indicate definite roots, and therefore the sums \((a,1),\allowbreak (a,g)\), etc., will denote definite quantities. Once these have been calculated with a light hand from sine tables, namely with enough accuracy to decide which are greater and which smaller, no doubt can remain about the notation by which the individual roots of equation \((A)\) are to be distinguished.

When all the \(\alpha\) sums of \(a\) terms have been found in this way, find, by the preceding article, the equation \((B)\) of degree \(\varbeta\), whose roots are the \(\varbeta\) sums of \(b\) terms contained in \((a,1)\); all the coefficients of this equation will be known
\SourceLeaf{438}
quantities. Since it is still arbitrary which of the \(a=\varbeta b\) roots contained in \((a,1)\) is denoted by \([1]\), any given root of equation \((B)\) can be expressed by \((b,1)\), for we may clearly assume that one of the \(b\) roots composing it is denoted by \([1]\). Thus find any one root of equation \((B)\) by solving it, set it \(=(b,1)\), and from it derive, by Article 346, all the other sums of \(b\) terms. This also gives us a check on the calculation, since those sums of \(b\) terms that belong to the same periods of \(a\) terms must always yield known sums. — In some cases it may be just as convenient to find \(\alpha-1\) other equations of degree \(\varbeta\), whose roots are respectively the individual \(\varbeta\) sums of \(b\) terms contained in the remaining periods of \(a\) terms, \((a,g),\allowbreak (a,gg)\), etc., and to find \textit{all} the roots both of these equations and of equation \(B\) by solving them. We must then decide, as above with the help of a sine table, to which periods of \(b\) terms the individual roots obtained in this way are to be set equal. Various other devices can also be used to make this decision, which cannot be fully explained here; one, however, for the case \(\varbeta=2\), is particularly useful and can be explained more briefly by examples than by rules, and will be found in the following examples.

After the values of all the \(\alpha\varbeta\) sums of \(b\) terms have been found in this way, equations of degree \(\gamma\) can in exactly the same way determine from them all the \(\alpha\varbeta\gamma\) sums of \(c\) terms. Namely, we must find \textit{either one} equation of degree \(\gamma\), whose roots are the \(\gamma\) sums of \(c\) terms contained in \((b,1)\), by Article 350; obtain any one root by solving it, set it \(=(c,1)\), and finally deduce from it, by Article 346, all the other similar sums; \textit{or} we must develop in the same way a total of \(\alpha\varbeta\) equations of degree \(\gamma\), whose roots are respectively the \(\gamma\) sums of \(c\) terms contained in the individual periods of \(b\) terms, extract the values of all the roots of all these equations by solving them, and finally determine their order as above with the help of a sine table, or, for \(\gamma=2\), by the device to be shown below in the examples.

Continuing in this way, we will clearly at last obtain all the \(\frac{n-1}{\zeta}\) sums of \(\zeta\) terms. Thus, if we develop by Article 348 the equation of degree \(\zeta\) whose roots are the \(\zeta\) roots from \(\Omega\) contained in \((\zeta,1)\), all its coefficients will be known quantities. If any one of its roots is obtained by solving it, we may set it \(=[1]\), and all the other roots \(\Omega\) will be obtained from its powers.
\SourceLeaf{439}
If preferred, all the roots of that equation can also be found by solving it, and, in addition, by solving \(\frac{n-1}{\zeta}-1\) other equations of degree \(\zeta\), which respectively give all the \(\zeta\) roots contained in each of the remaining periods of \(\zeta\) terms, all the other roots \(\Omega\) can be found.

It is also clear that, as soon as the first equation \((A)\) is solved, or as soon as the values of all the \(\alpha\) sums of \(a\) terms are known, Article 348 immediately gives the resolution of the function \(X\) into \(\alpha\) factors of degree \(a\). Further, after solving equation \((B)\), or after finding the values of all the \(\alpha\beta\) sums of \(b\) terms, each of those factors is again resolved into \(\beta\), or \(X\) into \(\alpha\beta\) factors of degree \(b\), etc.

\clearpage
%% ---- begin sections/seventh_section_353_354.tex (inlined; the line after its last line continues the line that input it)
\Needspace{6\baselineskip}\Article{353}
\textit{First example, for \(n=19\).} Since here \(n-1=3.3.2\), finding the roots \(\Omega\) is to be reduced to solving two cubic equations and one quadratic equation. This example will be easier to understand because most of the necessary operations are already contained in the preceding articles. Taking the number 2 for the primitive root \(g\) gives the following least residues of its powers (the exponents of the powers are written above the residues in the first row): {\small\setlength{\arraycolsep}{2pt}\[\begin{array}{rrrrrrrrrrrrrrrrrr}0.&1.&2.&3.&4.&5.&6.&7.&8.&9.&10.&11.&12.&13.&14.&15.&16.&17\\1.&2.&4.&8.&16.&13.&7.&14.&9.&18.&17.&15.&11.&3.&6.&12.&5.&10\end{array}\]}

From this, Articles 344 and 345 easily give the following distribution of all the roots \(\Omega\) into three periods of six terms, and of each of these into three periods of two terms: \[\Omega=(18,1)\left\{\begin{array}{l}(6,1)\left\{\begin{array}{ll}(2,1)\ldots&[1],[18]\\2,8)\ldots&[8],[11]\\(2,7)\ldots&[7],[12]\end{array}\right.\\[8pt](6,2)\left\{\begin{array}{ll}(2,2)\ldots&[2],[17]\\(2,16)\ldots&[3],[16]\\(2,14)\ldots&[5],[14]\end{array}\right.\\[8pt](6,4)\left\{\begin{array}{ll}(2,4)\ldots&[4],[15]\\(2,13)\ldots&[6],[13]\\(2,9)\ldots&[9],[10]\end{array}\right.\end{array}\right.\]

The equation \((A)\), whose roots are the sums \((6,1),\allowbreak (6,2),\allowbreak (6,4)\), is found to be \(x^3+xx-6x-7=0\), one of whose roots is found to be \(-1{,}2218761623\). Denoting this by \((6,1)\), we obtain
\SourceLeaf{440}
\[\begin{aligned}(6,2)&=4-(6,1)^2=2{,}5070186441\\(6,4)&=-5-(6,1)+(6,1)^2=-2.2851424818\end{aligned}\] Thus \(X\) will be resolved into three factors of degree 6 if these values are substituted in Article 348.

The equation \((B)\), whose roots are the sums \((2,1),\allowbreak (2.7),\allowbreak (2,8)\), is found to be \[x^3-(6,1)xx+((6,1)+(6,4))x-2-(6,2)=0\] or \[x^3+1{,}2218761623xx-3{,}5070186441x-4{,}5070186441=0\] One of its roots is found to be \(-1{,}3545631433\), which we will denote by \((2,1)\). The method of Article 346 gives the following equations, in which, for brevity, \(q\) is written for \((2,1)\): \[\begin{aligned}
(2,2)&=qq-2,\quad (2,3)=q^3-3q,\\
(2,4)&=q^4-4qq+2,\quad (2,5)=q^5-5q^3+5q\\
(2,6)&=q^6-6q^4+9qq-2,\\
(2,7)&=q^7-7q^5+14q^3-7q\\
(2,8)&=q^8-8q^6+20q^4-16qq+2,\\
(2,9)&=q^9-9q^7+27q^5-30q^3+9q
\end{aligned}\]

In the present case these equations can be developed more conveniently by the following considerations than by the rules of Article 346. If we suppose \[[1]=\cos\frac{kP}{19}+i\sin\frac{kP}{19}\] we have \[\begin{aligned}
\relax[18]&=\cos\frac{18kP}{19}+i\sin\frac{18kP}{19}\\
&=\cos\frac{kP}{19}-i\sin\frac{kP}{19},
\end{aligned}\] and therefore \((2,1)=2\cos\frac{kP}{19}\), and also, in general, \[[\lambda]=\cos\frac{\lambda kP}{19}+i\sin\frac{\lambda kP}{19},\] and therefore \((2,\lambda)=[\lambda]+[18\lambda]=[\lambda]+[-\lambda]=2\cos\frac{\lambda kP}{19}\) Thus, if \(\frac12q=\cos\omega\), we will have \((2,2)=2\cos2\omega,\allowbreak (2,3)=2\cos3\omega\), etc. The known equations for the cosines of multiple angles then give the same formulas as above. — These formulas now give the following numerical values: \[\begin{array}{r|r}(2,2)=-0{,}1651586909&(2,6)=0{,}4909709743\\(2,3)=1{,}5782810188&(2,7)=-1{,}7589475024\\(2,4)=-1{,}9727226068&(2,8)=1{,}8916344834\\(2,5)=1{,}0938963162&(2,9)=-0{,}8033908493\end{array}\]
\SourceLeaf{441}

The values of \((2,7),\allowbreak (2,8)\) can also be found from equation \((B)\), whose two remaining roots they are. The doubt as to which of these roots is \((2,7)\) and which is \((2,8)\) will be removed either by an approximate calculation using the preceding formulas or by sine tables. Even a cursory consultation of these shows that \((2,1)=2\cos\omega\) when we put \(\omega=\frac7{19}P\), whence we must have \[(2,7)=2\cos\frac{49}{19}P=2\cos\frac8{19}P,\] and \((2,8)=2\cos\frac{56}{19}P=2\cos\frac1{19}P\) Similarly, the sums \((2,2),\allowbreak (2,3),\allowbreak (2,5)\) can also be found by means of the equation \[x^3-(6,2)xx+((6,1)+(6,2))x-2-(6,4)=0\] whose roots they are; the uncertainty about which roots are to be set equal to the respective sums will be removed in exactly the same way as before. Likewise, the sums \((2,4),\allowbreak (2,6),\allowbreak (2,9)\) can also be found by the equation \[x^3-(6,4)xx+((6,2)+(6,4))x-2-(6,1)=0\]

Finally, \([1]\) and \([18]\) are the roots of the equation \(xx-(2,1)x+1=0\), one of which is \(=\frac12(2,1)+i\surd(1-\frac14(2,1)^2)=\frac12(2,1)+i\surd(\frac12-\frac14(2,2))\), the other \(=\frac12(2,1)-i\surd(\frac12-\frac14(2,2))\), giving the numerical values \(=-0{,}6772815716\pm0{,}7357239107i\). The sixteen remaining roots can be deduced either by developing the powers of either of these roots or by solving eight other similar equations. In the latter method, we must decide, either by sine tables or by the device to be explained in the next example, for which root the imaginary part is to take the positive sign and for which the negative sign. The following values were found in this way, with the upper sign understood to correspond to the first root and the lower to the second: \[\begin{aligned}\relax[1]\text{ and }[18]&=-0{,}6772815716\pm0{,}7357239107i\\\relax[2]\text{ and }[17]&=-0{,}0825793455\mp0{,}9965844930i\\\relax[3]\text{ and }[16]&=0{,}7891405094\pm0{,}6142127127i\\\relax[4]\text{ and }[15]&=-0{,}9863613034\pm0{,}1645945903i\\\relax[5]\text{ and }[14]&=0{,}5469481581\mp0{,}8371664783i\\\relax[6]\text{ and }[13]&=0{,}2454854871\pm0{,}9694002659i\\\relax[7]\text{ and }[12]&=-0{,}8794737512\mp0{,}4759473930i\\\relax[8]\text{ and }[11]&=0{,}9458172417\mp0{,}3246994692i\\\relax[9]\text{ and }[10]&=-0.4016954247\pm0{,}9157733267i\end{aligned}\]

\SourceLeaf{442}

\Needspace{6\baselineskip}\Article{354}
\textit{Second example, for \(n=17\).} Here we have \(n-1=2.2.2.2\), so the calculation of the roots \(\Omega\) is to be reduced to four quadratic equations. Here we will take the number 3 for the primitive root; its powers give the following least residues modulo 17: {\small\setlength{\arraycolsep}{2pt}\[\begin{array}{rrrrrrrrrrrrrrrr}0.&1.&2.&3.&4.&5.&6.&7.&8.&9.&10.&11.&12.&13.&14.&15\\1.&3.&9.&10.&13.&5.&15.&11.&16.&14.&8.&7.&4.&12.&2.&6\end{array}\]}

This gives the following distributions of the collection \(\Omega\) into two periods of eight terms, four of four terms, and eight of two terms: {\small\setlength{\arraycolsep}{2pt}\[\Omega=(16,1)\left\{\begin{array}{l}(8,1)\left\{\begin{array}{l}(4,1)\left\{\begin{array}{ll}(2,1)\ldots&[1],[16]\\(2,13)\ldots&[4],[13]\end{array}\right.\\[4pt](4,9)\left\{\begin{array}{ll}(2,9)\ldots&[8],[9]\\(2,15)\ldots&[2],[15]\end{array}\right.\end{array}\right.\\[8pt](8,3)\left\{\begin{array}{l}(4,3)\left\{\begin{array}{ll}(2,3)\ldots&[3],[14]\\(2,5)\ldots&[5],[12]\end{array}\right.\\[4pt](4.10)\left\{\begin{array}{ll}(2,10)\ldots&[7],[10]\\(2,11)\ldots&[6],[11]\end{array}\right.\end{array}\right.\end{array}\right.\]}

By the rules of Article 351, the equation \((A)\), whose roots are the sums \((8,1),\allowbreak (8,3)\), is found to be \(xx+x-4=0\). Its roots are calculated to be \(-\frac12+\frac12\surd 17=1{,}5615528128\) and \(-\frac12-\frac12\surd 17=-2{,}5615528128\). We will set the first \(=(8,1)\), so the second must necessarily be set \(=(8,3)\).

Further, the equation whose roots are the sums \((4,1)\) and \((4,9)\) is found to be \((B):xx-(8,1)x-1=0\). Its roots are \(\frac12(8,1)\pm\frac12\surd(4+(8,1)^2)=\frac12(8,1)\pm\frac12\surd(12+3(8,1)+4(8,3))\). We will set the root in which the radical quantity takes the positive sign, and whose numerical value is \(2{,}0494811777\), \(=(4,1)\); the other root, in which the radical quantity is taken negatively and whose value is \(-0{,}4879283649\), must then be denoted by \((4,9)\). The remaining sums of four terms, namely \((4,3)\) and \((4,10)\), can be found in two ways. \textit{First}, by the method of Article 346, which gives the following formulas, in which, for brevity, we write for \((4,1)\) the letter \(p\): \[\begin{aligned}(4,3)&=-\frac32+3p-\frac12p^3=0{,}3441507314\\(4,10)&=\frac32+2p-pp-\frac12p^3=-2{,}9057035442\end{aligned}\]
\SourceLeaf{443}

The same method also gives the formula \((4,9)=-1-6p+pp+p^3\), which yields the same value as we gave before. \textit{Second}, the sums \((4,3)\), \((4,10)\) can also be determined by solving the equation whose roots they are. This equation is \(xx-(8,3)x-1=0\), whence its roots are \(\frac12(8,3)\pm\frac12\surd(4+(8,3)^2)\), or \(\frac12(8,3)+\frac12\surd(12+4(8,1)+3(8,3))\) and \(\frac12(8,3)-\frac12\surd(12+4(8,1)+3(8,3))\). The doubt as to \textit{which} root should be denoted by \((4,3)\) and which by \((4,10)\) will be removed by the following device, which we mentioned in Article 352. Develop the product of \((4,1)-(4,9)\) and \((4,3)-(4,10)\); the result will be found to be \(2(8,1)-2(8,3)\)\HistoricalNote{*)}{The true nature of this device consists in the fact that it could be foreseen a priori that the developed product would contain no sums of four terms, but could be expressed through sums of eight terms alone. Those familiar with the subject will very easily see the reason for this, which must be passed over here for brevity.} Now the value of this expression is clearly positive, namely \(=+2\surd 17\), and the first factor of the product, \((4,1)-(4,9)\), is also positive, namely \(=+\surd(12+3(8,1)+4(8,3))\). Thus the other factor, \((4,3)-(4,10)\), must necessarily also be positive, and therefore \((4,3)\) must be set equal to the \textit{first} root, in which the radical is preceded by the positive sign, and \((4,10)\) to the second. This gives the same numerical values as above.

Having found all the sums of four terms, we proceed to the sums of two terms. The equation \((C)\), whose roots are \((2,1),\allowbreak (2,13)\), contained in \((4,1)\), is found to be \(xx-(4,1)x+(4,3)=0\). Its roots are \(\frac12(4,1)\pm\frac12\surd(-4(4,3)+(4,1)^2)\) or \(\frac12(4,1)\pm\frac12\surd(4+(4,9)-2(4,3))\). We set the one in which the radical quantity is taken positively, and whose value is found to be \(=1{,}8649444588\), \(=(2,1)\); thus \((2,13)\) will be equal to the other, whose value is \(=0{,}1845367189\). If we wish to find the remaining sums of two terms by the method of Article 346, for \((2,2),\allowbreak (2,3),\allowbreak (2,4),\allowbreak (2,5),\allowbreak (2,6),\allowbreak (2,7),\allowbreak (2,8)\) we can use the same formulas that we gave in the preceding example for quantities bearing the same notation, namely \((2,2)\), (or \((2,15)\)), \(=(2,1)^2-2\), etc. If, however, we prefer to calculate them in pairs by solving a quadratic equation, for \((2,9),\allowbreak (2,15)\) we find the equation \(xx-(4,9)x+(4,10)=0\), whose roots are \(\frac12(4,9)\pm\frac12\surd(4+(4,1)-2(4,10))\). How the choice of sign is to be determined here will be decided in the same way as above. Namely, developing the product of \((2,1)-(2,13)\) and \((2,9)-(2,15)\) gives \(-(4,1)+(4,9)-(4,3)+(4,10)\). Since this is clearly negative, whereas the factor \((2,1)-(2,13)\) is positive, \((2,9)-(2,15)\)
\SourceLeaf{444}
must necessarily be negative. Thus, in the expression given above, the upper, positive sign must be taken for \((2,15)\) and the lower, negative sign for \((2,9)\). From this we calculate \((2,9)=-1{,}9659461994\), \((2,15)=1{,}4780178344\). — Likewise, since developing the product of \((2,1)-(2,13)\) and \((2,3)-(2,5)\) gives \((4,9)-(4,10)\), hence a positive quantity, we conclude that the factor \((2,3)-(2,5)\) is positive. A calculation similar to the preceding one then gives \[\begin{aligned}(2,3)&=\tfrac12(4,3)+\tfrac12\surd(4+(4,10)-2(4,9))\\&=0{,}8914767116\\(2,5)&=\tfrac12(4,3)-\tfrac12\surd(4+(4,10)-2(4,9))\\&=-0{,}5473259801\end{aligned}\]

Finally, entirely similar operations give \[\begin{aligned}(2,10)&=\tfrac12(4,10)-\tfrac12\surd(4+(4,3)-2(4,1))\\&=-1{,}7004342715\\(2,11)&=\tfrac12(4,10)+\tfrac12\surd(4+(4,3)-2(4,1))\\&=-1{,}2052692728\end{aligned}\]

It remains to descend to the roots \(\Omega\) themselves. The equation \((D)\), whose roots are \([1]\) and \([16]\), is \(xx-(2,1)x+1=0\), whence the roots \(\frac12(2,1)\pm\frac12\surd((2,1)^2-4)\), or rather \(\frac12(2,1)\pm i\surd(4-(2,1)^2)\), or \(\frac12(2,1)\pm\frac12i\surd(2-(2,15))\). We take the upper sign for \([1]\), the lower for \([16]\). The fourteen remaining roots will be obtained either through the powers of \([1]\) or by solving seven quadratic equations, each of which gives a pair of roots; the uncertainty about the signs of the radical quantities can be removed by the same device as before. Thus \([4]\) and \([13]\) are the roots of the equation \(xx-(2,13)x+1=0\), and therefore \(\frac12(2,13)\pm\frac12i\surd(2-(2,9))\). Developing the product of \([1]-[16]\) and \([4]-[13]\), however, gives \((2,5)-(2,3)\), hence a negative real quantity. Since \([1]-[16]\) is \(+i\surd(2-(2,15))\), that is, the product of the imaginary quantity \(i\) and a \textit{positive} real quantity, \([4]-[13]\) must also be the product of \(i\) and a \textit{positive} real quantity, because \(ii=-1\). We conclude that the upper sign must be taken for \([4]\) and the lower for \([13]\). Similarly, for the roots \([8]\) and \([9]\) we find \(\frac12(2,9)\pm\frac12i\surd(2-(2,1))\). Since the product of \([1]-[16]\) and \([8]-[9]\) is \((2,9)-(2,10)\), hence negative, the upper sign must be taken for \([8]\) and the lower for \([9]\). Calculating the remaining roots in the same way, we obtain the following numerical values, where the upper signs are understood to correspond to the first roots and the lower to the second:
\SourceLeaf{445}
\[\begin{aligned}\relax[1],\ [16]&\quad\ldots\quad 0{,}9324722294\pm 0{,}3612416662i\\\relax [2],\ [15]&\quad\ldots\quad 0{,}7390089172\pm 0{,}6736956436i\\\relax [3],\ [14]&\quad\ldots\quad 0{,}4457383558\pm 0{,}8951632914i\\\relax [4],\ [13]&\quad\ldots\quad 0{,}0922683595\pm 0{,}9957341763i\\\relax [5],\ [12]&\quad\ldots\quad -0{,}2736629901\pm 0{,}9618256432i\\\relax [6],\ [11]&\quad\ldots\quad -0{,}6026346364\pm 0{,}7980172273i\\\relax [7],\ [10]&\quad\ldots\quad -0{,}8502171357\pm 0{,}5264321629i\\\relax [8],\ [9]&\quad\ldots\quad -0{,}9829730997\pm 0{,}1837495178i\end{aligned}\] \[\begin{matrix}*\qquad *\\{}*\end{matrix}\]

What has been given above could indeed suffice for solving the equation \mbox{\(x^n-1=0\)}, and therefore also for finding the trigonometric functions corresponding to arcs commensurable with the circumference. Yet, because of the importance of the subject, we cannot bring this investigation to an end without first adding here a few items from the wealth both of observations that shed light on it and of propositions related to it or dependent on it. We will chiefly choose those that can be completed without an extensive apparatus of other investigations, and we wish them to be regarded only as \textit{samples} of this very extensive theory, which is to be treated at length in the future.

\clearpage
%% ---- begin sections/seventh_section_355_356.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\itshape Further investigations on the periods of the roots.\\ Sums with an even number of terms are real quantities.\end{center}

\Needspace{6\baselineskip}\Article{355}
Since \(n\) is always assumed to be odd, \(2\) is among the factors of \(n-1\), and the collection \(\Omega\) is formed from \(\frac12(n-1)\) periods of two terms. A period such as \((2,\lambda)\) will consist of the roots \([\lambda]\) and \([\lambda g^{\frac12(n-1)}]\), where, as above, \(g\) denotes any primitive root modulo \(n\). But we have \(g^{\frac12(n-1)}\equiv-1\ (\mathrm{mod.}\,n)\), and therefore \(\lambda g^{\frac12(n-1)}\equiv-\lambda\) (see Article 62), whence \([\lambda g^{\frac12(n-1)}]=[-\lambda]\). Thus, if we suppose \([\lambda]=\cos\frac{kP}{n}+i\sin\frac{kP}{n}\), and therefore \([-\lambda]=\cos\frac{kP}{n}-i\sin\frac{kP}{n}\), the sum is \((2,\lambda)=2\cos\frac{kP}{n}\). From this we draw here only the conclusion that the value of any sum of two terms is a real quantity. Since any period whose number of terms is even \(=2a\) can be divided into \(a\) periods of two terms each, it is clear, more generally, that the value of any sum
\SourceLeaf{446}
with an even number of terms is always a real quantity. Thus, if in Article 352 the factor two is reserved for the last place among the factors \(\alpha,\allowbreak \beta,\allowbreak \gamma\), etc., all operations, until sums of two terms are reached, will be carried out with real quantities. Imaginary quantities will be introduced only when you pass from these sums to the roots themselves.

\Needspace{9\baselineskip}\begin{center}\itshape On the equation that determines the distribution of the roots \(\Omega\) into two periods.\end{center}

\Needspace{6\baselineskip}\Article{356}
The auxiliary equations that determine, for each value of \(n\), the sums constituting the collection \(\Omega\) deserve the closest attention: they are connected in a remarkable way with the deepest properties of the number \(n\). Here, however, we will restrict our investigation to the following two cases. \textit{First}, we will discuss the quadratic equation whose roots are the sums of \(\frac12(n-1)\) terms; \textit{second}, for the case where \(n-1\) contains the factor \(3\), the cubic equation whose roots are the sums of \(\frac13(n-1)\) terms.

Writing, for brevity, \(m\) for \(\frac12(n-1)\), and denoting by \(g\) any primitive root modulo \(n\), the collection \(\Omega\) will consist of two periods \((m,1)\) and \((m,g)\). The first will contain the roots \([1],\allowbreak [gg],\allowbreak [g^4]\ldots[g^{n-3}]\), the second \([g],\allowbreak [g^3],\allowbreak [g^5]\ldots[g^{n-2}]\). Suppose the least positive residues of the numbers \(gg,\allowbreak g^4\ldots g^{n-3}\) modulo \(n\) are, in any order, \(R,\allowbreak R^{\prime},\allowbreak R^{\prime\prime}\), etc., and likewise those of \(g,\allowbreak g^3,\allowbreak g^5\ldots g^{n-2}\) are \(N,\allowbreak N^{\prime},\allowbreak N^{\prime\prime}\), etc. Then the roots constituting \((m,1)\) will coincide with \([1],\allowbreak [R],\allowbreak [R^{\prime}],\allowbreak [R^{\prime\prime}]\), etc., and the roots of the period \((m,g)\) with \([N],\allowbreak [N^{\prime}],\allowbreak [N^{\prime\prime}]\), etc. It is now clear that all the numbers \(1,\allowbreak R,\allowbreak R^{\prime},\allowbreak R^{\prime\prime}\), etc., are \textit{quadratic residues} of the number \(n\). Since they are all distinct and smaller than \(n\), and their number is \(=\frac12(n-1)\), hence equal to the number of all the positive residues of \(n\) below \(n\), these residues will coincide exactly with those numbers. It follows at once that all the numbers \(N,\allowbreak N^{\prime},\allowbreak N^{\prime\prime}\), etc., which are distinct both from one another and from \(1,\allowbreak R,\allowbreak R^{\prime}\), etc., and together with these exhaust all the numbers \(1,\allowbreak 2,\allowbreak 3\ldots n-1\), must coincide with all the positive \textit{quadratic nonresidues} of \(n\) below \(n\). If we now suppose that the equation whose roots are the sums \((m,1),\allowbreak (m,g)\) is \[xx-Ax+B=0\] then \[A=(m,1)+(m,g)=-1,\quad B=(m,1)\times(m,g)\]
\SourceLeaf{447}

By Article 345, the product of \((m,1)\) and \((m,g)\) is \[=(m,N+1)+(m,N^{\prime}+1)+(m,N^{\prime\prime}+1)+\text{etc.}=W\] and can therefore be reduced to a form such as \(\alpha(m,0)+\beta(m,1)+\gamma(m,g)\). To determine the coefficients \(\alpha,\allowbreak \beta,\allowbreak \gamma\), we observe, \textit{first}, that \(\alpha+\beta+\gamma=m\) (since the number of sums in \(W\) is \(=m\)); \textit{second}, that \(\beta=\gamma\) (this follows from Article 350, since the product \((m,1)\times(m,g)\) is a symmetric function of the sums \((m,1),\allowbreak (m,g)\), of which the larger sum \((n-1,1)\) is composed); \textit{third}, since all the numbers \(N+1,\allowbreak N^{\prime}+1,\allowbreak N^{\prime\prime}+1\), etc., lie strictly between the limits \(2\) and \(n+1\), it is clear that either no sum in \(W\) reduces to \((m,0)\), and therefore \(\alpha=0\), when among the numbers \(N,\allowbreak N^{\prime},\allowbreak N^{\prime\prime}\), etc., \(n-1\) does not occur; or one does, namely \((m,n)\), and hence \(\alpha=1\), when \(n-1\) is found among the numbers \(N,\allowbreak N^{\prime},\allowbreak N^{\prime\prime}\), etc. We conclude that in the first case \(\alpha=0,\allowbreak \ \beta=\gamma=\frac12m\), in the second \(\alpha=1,\allowbreak \ \beta=\gamma=\frac12(m-1)\). At the same time it follows, since the numbers \(\beta\) and \(\gamma\) must necessarily be integers, that the first case occurs, that is, \(n-1\) (or, equivalently, \(-1\)) is not found among the nonresidues of \(n\), when \(m\) is even, or equivalently \(n\) is of the form \(4k+1\); the second case occurs, that is, \(n-1\) or \(-1\) is found among the nonresidues of \(n\), whenever \(m\) is odd, or equivalently \(n\) is of the form \(4k+3\)\HistoricalNote{*)}{In this way we have obtained a new proof of the theorem that \(-1\) is a residue of all prime numbers of the form \(4k+1\), and a nonresidue of all those of the form \(4k+3\), which was already proved above (Articles 108, 109 and 262) in several different ways. If we prefer to assume this theorem, there is no need, in distinguishing the two different cases, to take account of the condition that \(\beta,\allowbreak \gamma\) are already integers in themselves.}. Thus the required product, since \((m,0)=m\), \((m,1)+(m,g)=-1\), is in the first case \(=-\frac12m\), in the second \(=\frac12(m+1)\). The required equation is therefore, in the former case, \(xx+x-\frac14(n-1)=0\), whose roots are \(-\frac12\pm\frac12\surd n\); in the latter, \(xx+x+\frac14(n+1)=0\), whose roots are \(-\frac12\pm\frac12i\surd n\).

Thus, whichever root from \(\Omega\) is taken for \([1]\), the difference between the sums \(\Sigma[\mathfrak R]\) and \(\Sigma[\mathfrak N]\), where for \(\mathfrak R\) we substitute all the positive quadratic residues and for \(\mathfrak N\) all the positive quadratic nonresidues of \(n\) below \(n\), will be \(=\pm\surd n\) for \(n\equiv1\), and \(=\pm i\surd n\) for \(n\equiv3\ (\mathrm{mod.}\,4)\). It also follows easily that, if \(k\) denotes any integer not divisible by \(n\), we have \[\begin{gathered}\Sigma\cos\frac{k\mathfrak RP}{n}-\Sigma\cos\frac{k\mathfrak NP}{n}=\pm\surd n\quad\text{and}\\\Sigma\sin\frac{k\mathfrak RP}{n}-\Sigma\sin\frac{k\mathfrak NP}{n}=0\end{gathered}\] for \(n\equiv1\ (\mathrm{mod.}\,4)\); on the other hand, for \(n\equiv3\ (\mathrm{mod.}\,4)\) the former difference is \(=0\), the latter
\SourceLeaf{448}
\(=\pm\surd n\). These theorems are especially worth remembering for their elegance. We also observe that the upper signs always hold when for \(k\) we take unity or, more generally, a quadratic residue of \(n\), and the lower signs when for \(k\) we take a nonresidue; also that these theorems can be extended to any composite values of \(n\) with their elegance preserved, or rather increased. But we must refrain from discussing these matters here, since they require a deeper investigation, and reserve their consideration for another occasion

\clearpage
%% ---- begin sections/seventh_section_357_358.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\itshape \textit{Proof of the theorem mentioned in Section IV.}\end{center}

\Needspace{6\baselineskip}\Article{357}
Let the equation of degree \(m\), whose roots are the \(m\) roots contained in the period \((m,1)\), be \[x^m-ax^{m-1}+bx^{m-2}-\text{etc.}=0\] or \(z=0\). Then \(a=(m,1)\), and each of the remaining coefficients \(b\), etc., is contained in a form such as \(\mathfrak A+\mathfrak B(m,1)+\mathfrak C(m,g)\), with \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) integers (Article 348). Denoting by \(z^{\prime}\) the function into which \(z\) passes when \((m,1)\) is everywhere replaced by \((m,g)\), and \((m,g)\) by \((m,gg)\), or equivalently \((m,1)\), the roots of the equation \(z^{\prime}=0\) will be the roots contained in \((m,g)\), and the product is \[zz^{\prime}=\frac{x^n-1}{x-1}=X\]

Thus \(z\) can be reduced to a form such as \(R+S(m,1)+T(m,g)\), where \(R,\allowbreak S,\allowbreak T\) will be polynomials in \(x\), all of whose coefficients will also be integers. This gives \[z^{\prime}=R+S(m,g)+T(m,1)\]

From this, writing for brevity \(p\) and \(q\) for \((m,1)\) and \((m,g)\), respectively, we obtain \[\begin{aligned}2z&=2R+(S+T)(p+q)-(T-S)(p-q)\\&=2R-S-T-(T-S)(p-q)\end{aligned}\] and similarly \[2z^{\prime}=2R-S-T+(T-S)(p-q)\] Thus, putting \[2R-S-T=Y,\quad T-S=Z\]
\SourceLeaf{449}
we have \(4X=YY-(p-q)^2ZZ\), and therefore, since \((p-q)^2=\pm n\), \[4X=YY\mp nZZ\] The upper sign holds when \(n\) is of the form \(4k+1\), the lower when \(n\) is of the form \(4k+3\). This is the theorem whose proof we promised above (Article 124). It will easily be seen that the two highest terms of the function \(Y\) are always \(2x^m+x^{m-1}\), and the highest term of the function \(Z\) is \(x^{m-1}\). The remaining coefficients, which will clearly all be integers, vary with the different nature of the number \(n\) and cannot be given by a general analytic formula.

\textit{Example.} For \(n=17\), the rules of Article 348 give the equation whose roots are the eight roots contained in \((8,1)\) as \[\begin{aligned}x^8-px^7+(4+p+2q)x^6&-(4p+3q)x^5+(6+3p+5q)x^4\\&-(4p+3q)x^3+(4+p+2q)xx-px+1=0\end{aligned}\] whence \[\begin{aligned}R&=x^8+4x^6+6x^4+4xx+1\\S&=-x^7+x^6-4x^5+3x^4-4x^3+xx-x\\T&=2x^6-3x^5+5x^4-3x^3+2xx\end{aligned}\] and hence \[\begin{aligned}Y&=2x^8+x^7+5x^6+7x^5+4x^4\\&\qquad+7x^3+5xx+x+2\\Z&=x^7+x^6+x^5+2x^4+x^3+xx+x\end{aligned}\] Here are a few more examples: {\small\setlength{\arraycolsep}{4pt}\[\begin{array}{c|l|l}n&Y&Z\\\hline 3&2x+1&1\\5&2xx+x+2&x\\7&2x^3+xx-x-2&xx+x.\\11&2x^5+x^4-2x^3+2xx-x-2&x^4+x\\13&2x^6+x^5+4x^4-x^3+4xx+x+2&x^5+x^3+x\\19&2x^9+x^8-4x^7+3x^6+5x^5-5x^4&x^8-x^6+x^5+x^4-x^3+x\\{}&{}-3x^3+4xx-x-2&{}\\23&2x^{11}+x^{10}-5x^9-8x^8-7x^7-4x^6&x^{10}+x^9-x^7-2x^6-2x^5\\{}&{}+4x^5+7x^4+8x^3+5xx-x-2&{}-x^4+xx+x\end{array}\]}
\SourceLeaf{450}

\Needspace{9\baselineskip}\begin{center}\itshape \textit{On the equation for the distribution of the roots \(\Omega\) into three periods.}\end{center}

\Needspace{6\baselineskip}\Article{358}
We proceed to consider the cubic equations that, when \(n\) is of the form \(3k+1\), determine the three sums of \(\frac13(n-1)\) terms constituting the collection \(\Omega\). Let \(g\) be any primitive root modulo \(n\), and put \(\frac13(n-1)=m\); the value thus defined will be an even integer. Then the three sums constituting \(\Omega\) will be \((m,1),\allowbreak (m,g),\allowbreak (m,gg)\), for which we will write \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), respectively. Clearly, the first contains the roots \([1],\allowbreak [g^3],\allowbreak [g^6]\ldots[g^{n-4}]\), the second \([g],\allowbreak [g^4]\ldots[g^{n-3}]\), and the third \([gg],\allowbreak [g^5]\ldots[g^{n-2}]\). Supposing the required equation to be \[x^3-Axx+Bx-C=0\] we have \[\begin{gathered}A=p+p^{\prime}+p^{\prime\prime},\quad B=pp^{\prime}+p^{\prime}p^{\prime\prime}+pp^{\prime\prime},\\C=pp^{\prime}p^{\prime\prime}\end{gathered}\]

whence we immediately obtain \(A=-1\). Let the least positive residues of the numbers \(g^3\), \(g^6\ldots g^{n-4}\) modulo \(n\) be, in any order, \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\), etc., and let \(\mathfrak K\) be their collection with the number \(1\) added. Similarly, let \(\mathfrak A^{\prime},\allowbreak \mathfrak B^{\prime},\allowbreak \mathfrak C^{\prime}\), etc., be the least residues of the numbers \(g,\allowbreak g^4,\allowbreak g^7\ldots g^{n-3}\), and \(\mathfrak K^{\prime}\) their collection; finally, let \(\mathfrak A^{\prime\prime},\allowbreak \mathfrak B^{\prime\prime},\allowbreak \mathfrak C^{\prime\prime}\), etc., be the least residues of \(gg,\allowbreak g^5,\allowbreak g^8\ldots g^{n-2}\), and \(\mathfrak K^{\prime\prime}\) their collection. Thus all the numbers in \(\mathfrak K,\allowbreak \mathfrak K^{\prime},\allowbreak \mathfrak K^{\prime\prime}\) will be distinct and will coincide with \(1,\allowbreak 2,\allowbreak 3\ldots n-1\). Above all, we must observe here that the number \(n-1\) necessarily occurs in \(\mathfrak K\), since it is easily seen to be the residue of \(g^{\frac{3m}{2}}\). It also follows easily that two numbers such as \(h,\allowbreak n-h\) always occur in the \textit{same} one of the three collections \(\mathfrak K,\allowbreak \mathfrak K^{\prime},\allowbreak \mathfrak K^{\prime\prime}\). For if one is the residue of the power \(g^\lambda\), the other will be the residue of the power \(g^{\lambda+\frac{3m}{2}}\), or of \(g^{\lambda-\frac{3m}{2}}\) if \(\lambda>\frac{3m}{2}\). Let \((\mathfrak K\mathfrak K)\) denote the count of numbers in the sequence \(1,\allowbreak 2,\allowbreak 3\ldots n-1\) that, together with the numbers immediately following them, greater by one, are contained in \(\mathfrak K\). Similarly, let \((\mathfrak K\mathfrak K^{\prime})\) be the count of numbers in the same sequence that are themselves contained in \(\mathfrak K\), while their immediate successors are contained in \(\mathfrak K^{\prime}\). The meaning of the symbols \((\mathfrak K\mathfrak K^{\prime\prime}),\allowbreak (\mathfrak K^{\prime}\mathfrak K),\allowbreak (\mathfrak K^{\prime}\mathfrak K^{\prime}),\allowbreak (\mathfrak K^{\prime}\mathfrak K^{\prime\prime}),\allowbreak (\mathfrak K^{\prime\prime}\mathfrak K),\allowbreak (\mathfrak K^{\prime\prime}\mathfrak K^{\prime}),\allowbreak (\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})\) will then also be clear at once. I now claim, \textit{first}, that \((\mathfrak K\mathfrak K^{\prime})=(\mathfrak K^{\prime}\mathfrak K)\). Suppose \(h,\allowbreak h^{\prime},\allowbreak h^{\prime\prime}\), etc., are all the numbers of the sequence \(1,\allowbreak 2,\allowbreak 3\ldots n-1\) that are themselves in \(\mathfrak K\), while the next greater numbers \(h+1,\allowbreak h^{\prime}+1,\allowbreak h^{\prime\prime}+1\), etc., are in \(\mathfrak K^{\prime}\), and whose number is therefore \(=(\mathfrak K\mathfrak K^{\prime})\). It is clear that all the numbers \(n-h-1\), \(n-h^{\prime}-1,\allowbreak n-h^{\prime\prime}-1\), etc., are contained in \(\mathfrak K^{\prime}\), while the next greater numbers \(n-h,\allowbreak n-h^{\prime}\), etc., are
\SourceLeaf{451}
in \(\mathfrak K\). Since there are altogether \((\mathfrak K^{\prime}\mathfrak K)\) such numbers, we certainly cannot have \((\mathfrak K^{\prime}\mathfrak K)<(\mathfrak K\mathfrak K^{\prime})\). In the same way it is proved that we cannot have \((\mathfrak K\mathfrak K^{\prime})<(\mathfrak K^{\prime}\mathfrak K)\), so these numbers must necessarily be equal. Exactly the same reasoning proves \((\mathfrak K\mathfrak K^{\prime\prime})=(\mathfrak K^{\prime\prime}\mathfrak K)\), \((\mathfrak K^{\prime}\mathfrak K^{\prime\prime})=(\mathfrak K^{\prime\prime}\mathfrak K^{\prime})\). Second, since every number of \(\mathfrak K\), except the largest, \(n-1\), must have an immediate successor contained either in \(\mathfrak K\), in \(\mathfrak K^{\prime}\), or in \(\mathfrak K^{\prime\prime}\), the sum \((\mathfrak K\mathfrak K)+(\mathfrak K\mathfrak K^{\prime})+(\mathfrak K\mathfrak K^{\prime\prime})\) will equal the count of all the numbers in \(\mathfrak K\) diminished by one, namely \(=m-1\). For a similar reason we will have \[\begin{aligned}(\mathfrak K^{\prime}\mathfrak K)+(\mathfrak K^{\prime}\mathfrak K^{\prime})+(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})\\{}=(\mathfrak K^{\prime\prime}\mathfrak K)+(\mathfrak K^{\prime\prime}\mathfrak K^{\prime})+(\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})=m\end{aligned}\]

With these preparations, we expand, by the rules of Article 345, the product \(pp^{\prime}\) into \((m,\mathfrak A^{\prime}+1)+(m,\mathfrak B^{\prime}+1)+(m,\mathfrak C^{\prime}+1)+\text{etc.}\). This expression is easily seen to reduce to \((\mathfrak K^{\prime}\mathfrak K)p+(\mathfrak K^{\prime}\mathfrak K^{\prime})p^{\prime}+(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})p^{\prime\prime}\). Since, by Article 345 I, the product \(p^{\prime}p^{\prime\prime}\) arises from it by replacing \((m,1),\allowbreak (m,g),\allowbreak (m,gg)\) respectively by \((m,g),\allowbreak (m,gg)\), \((mg^3)\), that is, \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) respectively by \(p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p\), we obtain \(p^{\prime}p^{\prime\prime}=(\mathfrak K^{\prime}\mathfrak K)p^{\prime}+(\mathfrak K^{\prime}\mathfrak K^{\prime})p^{\prime\prime}+(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})p\), and in exactly the same way \(p^{\prime\prime}p=(\mathfrak K^{\prime}\mathfrak K)p^{\prime\prime}+(\mathfrak K^{\prime}\mathfrak K^{\prime})p+(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})p^{\prime}\). From this it follows immediately, \textit{first}, that \[B=m(p+p^{\prime}+p^{\prime\prime})=-m\] \textit{second}, since, in the same way as \(pp^{\prime}\) was expanded before, \(pp^{\prime\prime}\) also reduces to \((\mathfrak K^{\prime\prime}\mathfrak K)p+(\mathfrak K^{\prime\prime}\mathfrak K^{\prime})p^{\prime}+(\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})p^{\prime\prime}\), and this expression must be identical with the preceding one, we necessarily have \((\mathfrak K^{\prime\prime}\mathfrak K)=(\mathfrak K^{\prime}\mathfrak K^{\prime})\) and \((\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})=(\mathfrak K^{\prime}\mathfrak K)\). Hence, putting \[\begin{aligned}(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})&=(\mathfrak K^{\prime\prime}\mathfrak K^{\prime})=a,\\(\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})&=(\mathfrak K^{\prime}\mathfrak K)=(\mathfrak K\mathfrak K^{\prime})=b,\\(\mathfrak K^{\prime}\mathfrak K^{\prime})&=(\mathfrak K^{\prime\prime}\mathfrak K)=(\mathfrak K\mathfrak K^{\prime\prime})=c\end{aligned}\] we obtain \(m-1=(\mathfrak K\mathfrak K)+(\mathfrak K\mathfrak K^{\prime})+(\mathfrak K\mathfrak K^{\prime\prime})=(\mathfrak K\mathfrak K)+b+c\) and \(a+b+c=m\), whence \((\mathfrak K\mathfrak K)=a-1\). Thus those nine unknown quantities have been reduced to three, \(a,\allowbreak b,\allowbreak c\), or rather, because of the equation \(a+b+c=m\), to two. Finally, it is clear that the square \(pp\) expands into \((m,1+1)+(m,\mathfrak A+1)+(m,\mathfrak B+1)+(m,\mathfrak C+1)+\text{etc.}\). Among the parts of this expression there will be \((m,n)\), which reduces to \((m,0)\), or to \(m\); the remaining parts are easily seen to reduce to \((\mathfrak K\mathfrak K)p+(\mathfrak K\mathfrak K^{\prime})p^{\prime}+(\mathfrak K\mathfrak K^{\prime\prime})p^{\prime\prime}\), whence we will have \(pp=m+(a-1)p+bp^{\prime}+cp^{\prime\prime}\).

In this way the preceding investigations have given us these four reductions.
\SourceLeaf{452}\[\begin{aligned}pp&=m+(a-1)p+bp^{\prime}+cp^{\prime\prime}\\pp^{\prime}&=bp+cp^{\prime}+ap^{\prime\prime}\\pp^{\prime\prime}&=cp+ap^{\prime}+bp^{\prime\prime}\\p^{\prime}p^{\prime\prime}&=ap+bp^{\prime}+cp^{\prime\prime}\end{aligned}\] Between the three unknowns \(a,\allowbreak b,\allowbreak c\) there is the condition \[a+b+c=m\quad \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\ (\mathrm{I})\] and it is also certain that they are integers. We deduce \[\begin{aligned}C=p\times p^{\prime}p^{\prime\prime}&=app+bpp^{\prime}+cpp^{\prime\prime}\\&=am+(aa+bb+cc-a)p\\&\quad+(ab+bc+ac)p^{\prime}+(ab+bc+ac)p^{\prime\prime}\end{aligned}\]

But since \(pp^{\prime}p^{\prime\prime}\) is a symmetric function of the sums \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), the coefficients multiplying these in the preceding expression must necessarily be equal (Article 350). This gives the new equation \[aa+bb+cc-a=ab+bc+ac\quad \ldotp\,\ldotp\,\ldotp\ (\mathrm{II})\] and hence \(C=am+(ab+bc+ac)(p+p^{\prime}+p^{\prime\prime})\), or, because of I and \(p+p^{\prime}+p^{\prime\prime}=-1\), \[C=aa-bc\quad \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\ (\mathrm{III})\]

Now, although \(C\) here depends on three unknowns between which we have only two equations, these equations, together with the condition that \(a,\allowbreak b,\allowbreak c\) are integers, suffice to determine \(C\) completely. To show this, we write equation II as \[\begin{aligned}12a+12b+12c+4&=36aa+36bb+36cc\\&\quad-36ab-36ac-36bc\\&\quad-24a+12b+12c+4\end{aligned}\] By I, the left side is \(=12m+4=4n\); the right side reduces to \[(6a-3b-3c-2)^2+27(b-c)^2\] or, writing \(k\) for \(2a-b-c\), to \((3k-2)^2+27(b-c)^2\). It is thus clear that the number \(4n\) (that is, in general, four times any prime of the form \(3m+1\)) can be represented by the form \(xx+27yy\). This can indeed be deduced without difficulty from the general theory
\SourceLeaf{453}
of binary forms, yet it is quite remarkable that such a decomposition is connected with the values of \(a,\allowbreak b,\allowbreak c\). But the number \(4n\) can always be decomposed in only one way into a square and \(27\) times a square, which we prove as follows\HistoricalNote{*)}{This proposition could be proved more directly from the principles of Section V.}. If we suppose \[4n=tt+27uu=t^{\prime}t^{\prime}+27u^{\prime}u^{\prime}\] we obtain, \textit{first}, \[(tt^{\prime}-27uu^{\prime})^2+27(tu^{\prime}+t^{\prime}u)^2=16nn\] \textit{second}, \[(tt^{\prime}+27uu^{\prime})^2+27(tu^{\prime}-t^{\prime}u)^2=16nn\] \textit{third}, \[(tu^{\prime}+t^{\prime}u)(tu^{\prime}-t^{\prime}u)=4n(u^{\prime}u^{\prime}-uu)\] From the third equation it follows that \(n\), since it is a prime number, divides one of the numbers \(tu^{\prime}+t^{\prime}u,\allowbreak tu^{\prime}-t^{\prime}u\); from the first and second it is clear that each of these numbers is smaller than \(n\). Thus the one divisible by \(n\) must necessarily be \(=0\), and therefore also \(u^{\prime}u^{\prime}-uu=0\), whence \(u^{\prime}u^{\prime}=uu\) and \(t^{\prime}t^{\prime}=tt\): the two decompositions do not differ. Thus, if we suppose the decomposition of \(4n\) into a square and \(27\) times a square to be known (it can be found either by the direct method of Section V or by the indirect method given in Articles 323 and 324), namely if \(4n=MM+27NN\), the squares \((3k-2)^2,\allowbreak (b-c)^2\) will be determined, and we will now have obtained two equations in place of equation II. But it is easily seen that not only the square \((3k-2)^2\) but also the root \(3k-2\) itself is fully determined. Since it must necessarily be either \(=+M\) or \(=-M\), the ambiguity is removed by the requirement that \(k\) be an integer. We therefore set \(3k-2=+M\) or \(=-M\), according as \(M\) is of the form \(3z+1\) or \(3z+2\)\HistoricalNote{\(\dagger\))}{Clearly, \(M\) cannot be of the form \(3z\), since otherwise \(4n\) would be divisible by \(3\). — We need not consider here the ambiguity as to whether \(b-c\) should be set \(=N\) or \(=-N\). Nor can it, by the nature of the matter, be removed in any way, since it depends on the choice of the primitive root \(g\): for some primitive roots the difference \(b-c\) is positive, for others negative.}. Now, since \(k=2a-b-c=3a-m\), we have \(a=\frac13(m+k),\allowbreak \ b+c=m-a=\frac13(2m-k)\), whence \[\begin{aligned}C=aa-bc&=aa-\tfrac14(b+c)^2+\tfrac14(b-c)^2\\&=\tfrac19(m+k)^2-\tfrac1{36}(2m-k)^2+\tfrac14NN\\&=\tfrac1{12}kk+\tfrac13km+\tfrac14NN\end{aligned}\] and so all the coefficients of the required equation have been found. \(Q.E.F.\) — This formula
\SourceLeaf{454}
becomes still simpler if for \(NN\) we substitute its value from the equation \((3k-2)^2+27NN=4n=12m+4\), which gives, after calculation, \[C=\tfrac19(m+k+3km)=\tfrac19(m+kn)\] The same value can also be reduced to \((3k-2)NN+k^3-2kk+k-km+m\). Though less suitable for use, this expression immediately shows that \(C\) certainly is an integer, as it should be.

\textit{Example.} For \(n=19\), we have \(4n=49+27\), whence \(3k-2=+7,\allowbreak k=3\), \(C=\frac19(6+57)=7\), and the required equation is \(x^3+xx-6x-7=0\), as above (Article 351). — Similarly, for \(n=7,\allowbreak 13,\allowbreak 31,\allowbreak 37,\allowbreak 43,\allowbreak 61,\allowbreak 67\) the value of \(k\) is found to be, respectively, \(1,\allowbreak -1,\allowbreak 2,\allowbreak -3,\allowbreak -2,\allowbreak 1,\allowbreak -1\), whence \(C=1,\allowbreak -1,\allowbreak 8,\allowbreak -11,\allowbreak -8,\allowbreak 9,\allowbreak -5\).

\clearpage
Although the problem solved in this article is rather intricate, we did not wish to suppress it, both because of the elegance of its solution and because it gave occasion to use various devices that can also be applied with great benefit to other questions\HistoricalNote{*)}{Corollary. Let \(\varepsilon\) be a root of the equation \(x^3-1=0\), and you will have \((p+\varepsilon p^{\prime}+\varepsilon\varepsilon p^{\prime\prime})^3=\frac n2(M+N\surd -27)\). Put \(\dfrac M{\surd 4n}=\cos\varphi,\allowbreak \quad\dfrac{N\surd 27}{\surd 4n}=\sin\varphi\); then \[\begin{gathered}p=-\tfrac13+\tfrac23\cos\tfrac13\varphi\surd n;\\M\equiv+1\ (\operatorname{mod.}3);\quad1\equiv M(1.2.3\ldots m)^3\ (\operatorname{mod.}n)\end{gathered}\] Putting \(3x+1=y\), the equation becomes \(y^3-3ny-Mn=0\).}.

\clearpage
%% ---- begin sections/seventh_section_359_360.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\itshape \textit{Reducing the equations used to find the roots \(\Omega\) to pure power equations.}\end{center}

\Needspace{6\baselineskip}\Article{359}
The preceding investigations concerned the \textit{finding} of auxiliary equations; we will now explain a particularly remarkable property concerning their \textit{solution}. As is well known, all the efforts of the greatest geometers to find the general solution of equations beyond the fourth degree, or (to define more precisely what I am seeking) \textsc{the reduction of mixed equations to pure power equations}, have so far always been fruitless, and scarcely any doubt remains that this problem proposes something impossible rather than something beyond the powers of present-day analysis. (Compare our remarks on this subject in \textit{Demonstr. nova etc. art. 9}.) Nevertheless, it is certain that there are countless mixed equations of every degree that admit such a reduction to pure power equations, and we hope that geometers will welcome our showing that our auxiliary equations always belong to this class. But because of the great extent of this investigation,
\SourceLeaf{455}
we give here only the principal points needed to show the possibility, and defer to another time the fuller treatment that this subject so richly deserves. We must first make some general observations about the roots of the equation \(x^e-1=0\), including the case where \(e\) is composite.

I. These roots are represented (as is known from elementary books) by \(\cos\frac{kP}e+i\sin\frac{kP}e\), where \(k\) is to take the \(e\) numbers \(0,\allowbreak 1,\allowbreak 2,\allowbreak 3\ldots e-1\), or any others congruent to these modulo \(e\). One root, for \(k=0\), or generally for \(k\) divisible by \(e\), becomes \(=1\); every other value of \(k\) corresponds to a root different from \(1\).

II. Since \((\cos\frac{kP}e+i\sin\frac{kP}e)^\lambda=\cos\frac{\lambda kP}e+i\sin\frac{\lambda kP}e\), it is clear that if \(R\) is a root corresponding to a value of \(k\) coprime to \(e\), in the progression \(R,\allowbreak RR,\allowbreak R^3\), etc., the term in position \(e\) is indeed \(=1\), but all the preceding terms differ from \(1\). It follows at once that all \(e\) quantities \(1,\allowbreak R,\allowbreak RR,\allowbreak R^3\ldots R^{e-1}\) are unequal, and since they evidently all satisfy the equation \(x^e-1=0\), they represent all its roots.

III. Finally, under the same assumption, we have \[1+R^\lambda+R^{2\lambda}\ldots+R^{\lambda(e-1)}\ =0\] for every integer value of \(\lambda\) not divisible by \(e\); for the sum is \(=\frac{1-R^{\lambda e}}{1-R^\lambda}\), and the numerator of this fraction becomes \(=0\), whereas its denominator does not become \(=0\). When, however, \(\lambda\) is divisible by \(e\), that sum evidently becomes \(=e\).

\Needspace{6\baselineskip}\Article{360}
Let, as throughout the preceding discussion, \(n\) be a prime, \(g\) a primitive root modulo \(n\), and \(n-1\) the product of three positive integers \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\). For brevity we will immediately set up the investigation so that it also includes the cases where \(\alpha\) is one or \(\gamma=1\); when \(\gamma=1\), the sums \((\gamma,1),\allowbreak (\gamma,g)\), etc., must be replaced by the roots \([1],\allowbreak [g]\), etc. We therefore suppose that from all the \(\alpha\) known sums of \(\varbeta\gamma\) terms \((\varbeta\gamma,1),\allowbreak (\varbeta\gamma,g),\allowbreak (\varbeta\gamma,gg)\ldots(\varbeta\gamma,g^{\alpha-1})\) we are to derive the sums of \(\gamma\) terms. We previously reduced this task to a mixed equation of degree \(\varbeta\); we will now show how to accomplish it by a pure power equation of the same degree. For brevity, we will write, for the sums \[(\gamma,1),(\gamma,g^\alpha),(\gamma,g^{2\alpha})\ldots(\gamma,g^{\alpha\varbeta-\alpha})\]
\SourceLeaf{456}
contained in \((\varbeta\gamma,1)\), \(a,\allowbreak b,\allowbreak c\ldots m\) respectively; for the sums \[(\gamma,g),(\gamma,g^{\alpha+1})\ldots(\gamma,g^{\alpha\varbeta-\alpha+1})\] contained in \((\varbeta\gamma,g)\), \(a^{\prime},\allowbreak b^{\prime}\ldots m^{\prime}\) respectively; for the sums \[(\gamma,gg),(\gamma,g^{\alpha+2})\ldots(\gamma,g^{\alpha\varbeta-\alpha+2})\] we write \(a^{\prime\prime},\allowbreak b^{\prime\prime}\ldots m^{\prime\prime}\) respectively; and so on as far as those contained in \((\varbeta\gamma,g^{\alpha-1})\).

I. Now let \(R\) denote an unspecified root of the equation \(x^{\varbeta}-1=0\), and suppose that expanding the power with exponent \(\varbeta\) of the function \[t=a+Rb+RRc\ldots+R^{\varbeta-1}m\] according to the rules of Article 345 gives \[\begin{aligned}&N+Aa+Bb+Cc\ldots+Mm\\&{}+A^{\prime}a^{\prime}+B^{\prime}b^{\prime}+C^{\prime}c^{\prime}\ldots+M^{\prime}m^{\prime}\\&{}+A^{\prime\prime}a^{\prime\prime}+B^{\prime\prime}b^{\prime\prime}+C^{\prime\prime}c^{\prime\prime}\ldots+M^{\prime\prime}m^{\prime\prime}\\&{}+\text{etc.}=T\end{aligned}\] where all the coefficients \(N,\allowbreak A,\allowbreak B,\allowbreak A^{\prime}\), etc., will be polynomials in \(R\). Suppose also that the powers with exponent \(\varbeta\) of two other functions \[\begin{aligned}u&=R^{\varbeta} a+Rb+RRc\ldots+R^{\varbeta-1}m,\\u^{\prime}&=b+Rc+RRd\ldots+R^{\varbeta-2}m+R^{\varbeta-1}a\end{aligned}\] expand into \(U\) and \(U^{\prime}\) respectively. It is easy to see from Article 350 that, since \(u^{\prime}\) arises from \(t\) by interchanging the sums \(a,\allowbreak b,\allowbreak c\ldots m\) with \(b,\allowbreak c,\allowbreak d\ldots a\) respectively, we will have \[\begin{aligned}&U^{\prime}=N+Ab+Bc+Cd\ldots+Ma\\&{}+A^{\prime}b^{\prime}+B^{\prime}c^{\prime}+C^{\prime}d^{\prime}\ldots+M^{\prime}a^{\prime}\\&{}+A^{\prime\prime}b^{\prime\prime}+B^{\prime\prime}c^{\prime\prime}+C^{\prime\prime}d^{\prime\prime}\ldots+M^{\prime\prime}a^{\prime\prime}\\&{}+\text{etc.}\end{aligned}\]

Further, since \(u=Ru^{\prime}\), we clearly have \(U=R^{\varbeta} U^{\prime}\), so that, because \(R^{\varbeta}=1\), the corresponding coefficients in \(U\) and \(U^{\prime}\) are equal. Finally, since \(t\) and \(u\) differ only in that \(a\) is multiplied by unity in \(t\) and in \(u\) by \(R^{\varbeta}\), it is easy to see that all corresponding coefficients (that is, those multiplying the same sums) in \(T\) and \(U\) are equal, and therefore so are all corresponding coefficients in \(T\) and \(U^{\prime}\). Hence we finally conclude that \(A=B=C\), etc., \(=M\);
\SourceLeaf{457}
\(A^{\prime}=B^{\prime}=C^{\prime}\), etc., \(A^{\prime\prime}=B^{\prime\prime}=C^{\prime\prime}\), etc., etc. Thus \(T\) reduces to a form such as \[N+A(\varbeta\gamma,1)+A^{\prime}(\varbeta\gamma,g)+A^{\prime\prime}(\varbeta\gamma,gg)\ \text{etc.}\] where each coefficient \(N,\allowbreak A,\allowbreak A^{\prime}\), etc., may be reduced to a form such as {\postdisplaypenalty=10000 \[pR^{\varbeta-1}+p^{\prime}R^{\varbeta-2}+p^{\prime\prime}R^{\varbeta-3}+\text{etc.}\]} in which \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), etc., are given integers.

II. If for \(R\) we take a definite root of the equation \(x^{\varbeta}-1=0\) (whose solution we suppose already known), and specifically a root of which no power lower than the one with exponent \(\varbeta\) equals unity, then \(T\) too will be a definite quantity, from which \(t\) may be derived by the pure power equation \(t^{\varbeta}-T=0\). But since this equation has \(\varbeta\) roots, namely \(t,\allowbreak Rt,\allowbreak RRt\ldots R^{\varbeta-1}t\), it may seem doubtful which root we ought to adopt. That the choice is entirely arbitrary will, however, become clear as follows. We must remember that, after all the sums of \(\varbeta\gamma\) terms have been determined, the root \([1]\) is determined only to the extent that some one of the \(\varbeta\gamma\) roots contained in \((\varbeta\gamma,1)\) must be denoted by this symbol; and therefore it is entirely arbitrary which of the \(\varbeta\) sums making up \((\varbeta\gamma,1)\) we choose to denote by \(a\). Now suppose that, with some definite sum denoted by \(a\), we obtain \(t=\mathfrak{T}\). It is easy to see that if we subsequently wish the sum just denoted by \(b\) to be denoted by \(a\), those previously denoted by \(c,\allowbreak d\ldots a,\allowbreak b\) now become \(b,\allowbreak c\ldots m,\allowbreak a\), and the value of \(t\) now becomes \(=\frac{\mathfrak{T}}R=\mathfrak{T}R^{\varbeta-1}\). Similarly, if we choose to denote by \(a\) the sum originally denoted by \(c\), the value of \(t\) will become \(\mathfrak{T}R^{\varbeta-2}\), and so on: \(t\) can be regarded as equal to any of the quantities \(\mathfrak{T},\allowbreak \mathfrak{T}R^{\varbeta-1},\allowbreak \mathfrak{T}R^{\varbeta-2}\), etc., \(\text{that is}\) to any root of the equation \(x^{\varbeta}-T=0\), according as we suppose one or another of the sums contained in \((\varbeta\gamma,1)\) to be denoted by \((\gamma,1)\). \(Q.\ E.\ D.\)

III. After the quantity \(t\) has been determined in this way, we must find \(\varbeta-1\) others that arise from \(t\) when, in its expression, \(R\) is successively replaced by \(RR,\allowbreak R^3,\allowbreak R^4\ldots R^{\varbeta}\), namely \[\begin{aligned}t^{\prime}&=a+RRb+R^4c\ldots+R^{2\varbeta-2}m,\\t^{\prime\prime}&=a+R^3b+R^6c\ldots+R^{3\varbeta-3}m\ \text{etc.}\end{aligned}\] The last is already known, since it evidently becomes \(=a+b+c\ldots+m=(\varbeta\gamma,1)\); the others may be obtained as follows. If, according to the rules of Article 345 and in the same way as \(t^{\varbeta}\) earlier in I, we expand the product \(t^{\varbeta-2}t^{\prime}\), it will be proved by a method entirely analogous to the preceding one that the result can be reduced to a form such as
\SourceLeaf{458}
\[\mathfrak{N}+\mathfrak{A}(\varbeta\gamma,1)+\mathfrak{A}^{\prime}(\varbeta\gamma,g)+\mathfrak{A}^{\prime\prime}(\varbeta\gamma,gg)\ \text{etc.}=T^{\prime}\] in which \(\mathfrak{N},\allowbreak \mathfrak{A},\allowbreak \mathfrak{A}^{\prime}\), etc., are polynomials in \(R\), so that \(T^{\prime}\) is a known quantity, from which we will obtain \(t^{\prime}=\frac{T^{\prime}tt}{T}\). In exactly the same way, if we suppose that expanding the product \(t^{\varbeta-3}t^{\prime\prime}\) gives \(T^{\prime\prime}\), this expression will have a similar form, and from its known value we will therefore derive \(t^{\prime\prime}\) by the equation \(t^{\prime\prime}=\frac{T^{\prime\prime}t^3}{T}\); similarly, \(t^{\prime\prime\prime}\) will be found by an equation such as \(t^{\prime\prime\prime}=\frac{T^{\prime\prime\prime\prime}t^4}{T}\), in which \(T^{\prime\prime\prime}\) is a known quantity, and so on.

This method would not be applicable if \(t=0\) could occur, whence we would also have to have \(T=T^{\prime}=T^{\prime\prime}\), etc., \(=0\); but this can be proved impossible, although we must omit the proof here because of its length. — There are also special devices for converting the fractions \(\frac{T^{\prime}}T,\allowbreak \frac{T^{\prime\prime}}T\), etc., into \textit{polynomials} in \(R\), as well as shorter methods, in the case \(\alpha=1\), of obtaining the values of \(t^{\prime},\allowbreak t^{\prime\prime}\), etc. We must pass over all these here without discussion.

IV. Finally, as soon as \(t,\allowbreak t^{\prime},\allowbreak t^{\prime\prime}\), etc., have been found, observation III of the preceding article immediately gives \(t+t^{\prime}+t^{\prime\prime}+\text{etc.}=\varbeta a\), so that the value of \(a\) will be known, from which the values of all the remaining sums of \(\gamma\) terms may be derived by Article 346. — The values of \(b,\allowbreak c,\allowbreak d\), etc., can also be obtained from the following equations, whose reason will be readily apparent to any attentive reader: \[\begin{aligned}\varbeta b&=R^{\varbeta-1}t+R^{\varbeta-2}t^{\prime}+R^{\varbeta-3}t^{\prime\prime}+\text{etc.}\\\varbeta c&=R^{2\varbeta-2}t+R^{2\varbeta-4}t^{\prime}+R^{2\varbeta-6}t^{\prime\prime}+\text{etc.}\\\varbeta d&=R^{3\varbeta-3}t+R^{3\varbeta-6}t^{\prime}+R^{3\varbeta-9}t^{\prime\prime}+\text{etc. etc.}\end{aligned}\]

Of the many observations relating to the preceding investigation, we touch on only one here. As regards the solution of the pure power equation \(x^{\varbeta}-T=0\), it is clear that \(T\) in most cases has an imaginary value \(P+iQ\), so that this solution will, as is known, depend partly on dividing an angle (whose tangent \(=\frac QP\)) and partly on dividing a ratio (unity to \(\surd(PP+QQ)\)) into \(\varbeta\) parts. It is very remarkable here (though we do not pursue this in greater detail) that the value of \({}^{\varbeta}\!\surd(PP+QQ)\) can always be expressed \textit{rationally} in terms of quantities already known, so that, apart from extracting a square root, \textit{only} the division of an angle is required for the solution, \(\text{e.g.}\) for \(\varbeta=3\) only the trisection of an angle.

Finally, since nothing prevents our setting \(\alpha=1,\allowbreak \gamma=1\) and therefore
\SourceLeaf{459}
\(\varbeta=n-1\), it is evident that solving the equation \(x^n-1=0\) can at once be reduced to solving the pure power equation of degree \(n-1\), namely \(x^{n-1}-T=0\), where \(T\) will be determined by the roots of the equation \(x^{n-1}-1=0\). From this, with the help of the observation just made, it follows that dividing the whole circle into \(n\) parts requires \(1^{\circ}\) dividing the whole circle into \(n-1\) parts, \(2^{\circ}\) dividing another arc, which can be constructed after that division has been made, into \(n-1\) parts, \(3^{\circ}\) extracting a single square root; and it can indeed be shown that this is always \(\surd n\).

\clearpage
%% ---- begin sections/seventh_section_361_362.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\itshape \textit{Application of the preceding investigations to trigonometric functions.}\\\textit{A method of identifying the angles corresponding to the individual roots \(\Omega\).}\end{center}

\Needspace{6\baselineskip}\Article{361}
It remains for us to examine more closely the connection between the roots \(\Omega\) and the trigonometric functions of the angles \(\frac Pn,\allowbreak \frac{2P}n,\allowbreak \frac{3P}n\ldots\frac{(n-1)P}n\). The method we have given for finding the roots \(\Omega\) still leaves uncertain (unless sine tables have been consulted during the work in the way described above, which would, however, be less direct) \textit{which} roots correspond to \textit{each} of these angles, \(\text{that is}\) which root is \(=\cos\frac Pn+i\sin\frac Pn\), which is \(=\cos\frac{2P}n+i\sin\frac{2P}n\), etc. This uncertainty is easily removed by considering that the cosines of the angles \(\frac Pn,\allowbreak \frac{2P}n,\allowbreak \frac{3P}n\ldots\frac{(n-1)P}{2n}\) steadily decrease (provided their signs are also taken into account), while their sines are all positive; the angles \(\frac{(n-1)P}n,\allowbreak \frac{(n-2)P}n,\allowbreak \frac{(n-3)P}n\ldots\frac{(n+1)P}{2n}\), on the other hand, have respectively the same cosines as those angles, but negative sines whose absolute magnitudes equal the sines of those angles. Thus the two roots among \(\Omega\) with the greatest real parts (equal to one another) will correspond to the angles \(\frac Pn,\allowbreak \frac{(n-1)P}n\): to the former, the root in which the imaginary quantity \(i\) is multiplied by a positive quantity; to the latter, the root in which \(i\) is multiplied by a negative quantity. Of the \(n-3\) remaining roots, those with the greatest real parts will again correspond to the angles \(\frac{2P}n,\allowbreak \frac{(n-2)P}n\), and so on. — Once the root corresponding to the angle \(\frac Pn\) has been identified, those corresponding to the remaining angles can also be distinguished by the fact that, if the former is supposed to be \(=[\lambda]\), the angles \(\frac{2P}n,\allowbreak \frac{3P}n,\allowbreak \frac{4P}n\), etc., evidently correspond to the roots \([2\lambda],\allowbreak [3\lambda],\allowbreak [4\lambda]\), etc. Thus in the example of Article 353 one sees at once that the angle \(\frac1{19}P\) can correspond to no root other than \([11]\), and the angle \(\frac{18}{19}P\) to the root \([8]\); similarly, the angles \(\frac2{19}P,\allowbreak \frac{17}{19}P,\allowbreak \frac3{19}P,\allowbreak \frac{16}{19}P\), etc., correspond to the roots \([3],\allowbreak [16],\allowbreak [14],\allowbreak [5]\), etc. In the example of Article 354, the angle \(\frac1{17}P\) evidently corresponds to the root \([1]\), the angle \(\frac2{17}P\) to \([2]\), etc. In this way, therefore, the cosines and sines of the angles \(\frac Pn,\allowbreak \frac{2P}n\), etc., will be fully determined.
\SourceLeaf{460}

\clearpage
\begingroup\abovedisplayskip=6pt plus2pt minus1pt \belowdisplayskip=6pt plus2pt minus1pt \abovedisplayshortskip=0pt plus1pt \belowdisplayshortskip=3pt plus1pt minus1pt
\Needspace{9\baselineskip}\begin{center}\itshape \textit{Tangents, cotangents, secants and cosecants are derived from sines and cosines without division.}\end{center}

\Needspace{6\baselineskip}\Article{362}
As for the remaining trigonometric functions of these angles, they could easily be derived from the corresponding cosines and sines by the usual methods: namely, the secants and tangents by dividing unity and the sines by the cosines, and the cosecants and cotangents by dividing unity and the cosines by the sines. But the same result is usually obtained more conveniently with the help of the following formulas, without divisions, by additions alone. Let \(\omega\) be any of the angles \(\frac Pn,\allowbreak \frac{2P}n\ldots\frac{(n-1)P}n\), and let \(\cos\omega+i\sin\omega=R\), so that \(R\) will be one of the roots \(\Omega\), and \[\begin{aligned}\cos\omega&=\tfrac12(R+\tfrac1R)=\frac{1+RR}{2R},\\\sin\omega&=\tfrac1{2i}(R-\tfrac1R)=\frac{i(1-RR)}{2R}\end{aligned}\] Hence \[\begin{gathered}\sec\omega=\frac{2R}{1+RR}.\quad\operatorname{tang}\omega=\frac{i(1-RR)}{1+RR},\\\operatorname{cosec}\omega=\frac{2Ri}{RR-1},\quad\operatorname{cotang}\omega=\frac{i(RR+1)}{RR-1}\end{gathered}\] We will now show how to transform the numerators of these four fractions so that they become divisible by their denominators.

I. Since \(R=R^{n+1}=R^{2n+1}\), we have \(2R=R+R^{2n+1}\), an expression evidently divisible by \(1+RR\), since \(n\) is odd. Hence \[\sec\omega=R-R^3+R^5-R^7\ldots+R^{2n-1}\] and therefore (since \(\sin\omega=-\sin(2n-1)\omega,\allowbreak \ \sin3\omega=-\sin(2n-3)\omega\), etc., evidently imply \(\sin\omega-\sin3\omega+\sin5\omega\ldots+\sin(2n-1)\omega=0\)) \[\sec\omega=\cos\omega-\cos3\omega+\cos5\omega\ldots+\cos(2n-1)\omega\] or finally (since \(\cos\omega=\cos(2n-1)\omega,\allowbreak \ \cos3\omega=\cos(2n-3)\omega\), etc.), \[=2(\cos\omega-\cos3\omega+\cos5\omega\ldots\mp\cos(n-2)\omega)\pm\cos n\omega\] the upper or lower sign applying according as \(n\) has the form \(4k+1\) or \(4k+3\). This formula can evidently also be written as \[\sec\omega=\pm(1-2\cos2\omega+2\cos4\omega\ldots\pm2\cos(n-1)\omega)\]

II. Similarly, substituting \(1-R^{2n+2}\) for \(1-RR\) gives
\SourceLeaf{461}
\[\operatorname{tang}\omega=i(1-RR+R^4-R^6\ldots-R^{2n})\] or (since \(1-R^{2n}=0,\allowbreak \ RR-R^{2n-2}=2i\sin2\omega,\allowbreak \ R^4-R^{2n-4}=2i\sin4\omega\), etc.), \[\operatorname{tang}\omega=2(\sin2\omega-\sin4\omega+\sin6\omega\ldots\mp\sin(n-1)\omega)\]

III. Since we have \(1+RR+R^4\ldots+R^{2n-2}=0\), it follows that \[\begin{aligned}n&=n-1-RR-R^4\ldots R^{2n-2}\\&=(1-1)+(1-RR)+(1-R^4)\ldots+(1-R^{2n-2})\end{aligned}\] and each part of this sum is divisible by \(1-RR\). Hence \[\begin{aligned}\frac n{1-RR}&=1+(1+RR)+(1+RR+R^4)\ldots\\&\quad+(1+RR+R^4\ldots+R^{2n-4})\\&=(n-1)+(n-2)RR+(n-3)R^4\ldots+R^{2n-4}\end{aligned}\] so that, multiplying by \(2\), subtracting \[0=(n-1)(1+RR+R^4\ldots+R^{2n-2})\] and again multiplying by \(R\), we obtain \[\begin{aligned}\frac{2nR}{1-RR}&=(n-1)R+(n-3)R^3+(n-5)R^5\ldots\\&\quad-(n-3)R^{2n-3}-(n-1)R^{2n-1}\end{aligned}\] from which we immediately deduce \[\begin{aligned}\operatorname{cosec}\omega&=\frac1n\bigl((n-1)\sin\omega+(n-3)\sin3\omega\ldots\\&\qquad\qquad-(n-1)\sin(2n-1)\omega\bigr)\\&=\frac2n\bigl((n-1)\sin\omega+(n-3)\sin3\omega\\&\qquad\qquad+\text{etc.}+2\sin(n-2)\omega\bigr)\end{aligned}\] This formula can also be written as \[\operatorname{cosec}\omega=-\frac2n(2\sin2\omega+4\sin4\omega+6\sin6\omega\ldots+(n-1)\sin(n-1)\omega)\]

IV. Multiplying the value of \(\frac n{1-RR}\) given above by \(1+RR\) and subtracting \[0=(n-1)(1+RR+R^4\ldots+R^{2n-2})\] gives \[\frac{n(1+RR)}{1-RR}=(n-2)RR+(n-4)R^4+(n-6)R^6\ldots-(n-2)R^{2n-2}\]
\SourceLeaf{462}
from which it immediately follows that \[\begin{aligned}\operatorname{cotang}\omega&=\frac1n\bigl((n-2)\sin2\omega+(n-4)\sin4\omega\\&\qquad+(n-6)\sin6\omega\ldots-(n-2)\sin(n-2)\omega\\&=\frac2n((n-2)\sin2\omega+(n-4)\sin4\omega\ldots\\&\qquad+3\sin(n-3)\omega+\sin(n-1)\omega)\end{aligned}\] This formula may also be written in the following way: \[\operatorname{cotang}\omega=-\frac2n(\sin\omega+3\sin3\omega\ldots+(n-2)\sin(n-2)\omega)\]\endgroup

\clearpage
%% ---- begin sections/seventh_section_363_364.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{A method of successively reducing the degree of equations for trigonometric functions.}\end{center}

\Needspace{6\baselineskip}\Article{363}
Just as, on the assumption \(n-1=ef\), the function \(X\) can be resolved into \(e\) factors of degree \(f\) as soon as the values of all the \(e\) sums of \(f\) terms are known (Article 348), so too, if we suppose \(Z=0\) to be an equation of degree \(n-1\) whose roots are the sines or any other trigonometric functions of the angles \(\frac Pn,\allowbreak \frac{2P}n\ldots\frac{(n-1)P}n\), the function \(Z\) can then be resolved into \(e\) factors of degree \(f\). The principal points of this procedure are as follows.

Let \(\Omega\) consist of the \(e\) periods of \(f\) terms \((f,1)=P,\allowbreak P^{\prime}.P^{\prime\prime}\), etc.; let the period \(P\) consist of the roots \([1],\allowbreak [a],\allowbreak [b],\allowbreak [c]\), etc.; \(P^{\prime}\) of \([a^{\prime}],\allowbreak [b^{\prime}],\allowbreak [c^{\prime}]\), etc.; \(P^{\prime\prime}\) of \([a^{\prime\prime}],\allowbreak [b^{\prime\prime}],\allowbreak [c^{\prime\prime}]\), etc., etc. Let the root \([1]\) correspond to the angle \(\omega\), and therefore the roots \([a],\allowbreak [b]\), etc., to the angles \(a\omega,\allowbreak b\omega\), etc., the roots \([a^{\prime}],\allowbreak [b^{\prime}]\), etc., to the angles \(a^{\prime}\omega,\allowbreak b^{\prime}\omega\), etc., and the roots \([a^{\prime\prime}],\allowbreak [b^{\prime\prime}]\), etc., to the angles \(a^{\prime\prime}\omega,\allowbreak b^{\prime\prime}\omega\), etc., etc. It is easy to see that all these angles taken together agree with the angles \(\frac Pn,\allowbreak \frac{2P}n,\allowbreak \frac{3P}n\ldots\frac{(n-1)P}n\) as regards their trigonometric functions.\HistoricalNote{*)}{Two angles agree in this respect if their difference equals either the whole circumference or some multiple of it. We could call such angles \textit{congruent modulo the circumference}, if we wished to understand congruence in a somewhat broader sense.} If, therefore, the function in question is denoted by the symbol \(\varphi\) placed before the angle, and we set the product of the \(e\) factors \[x-\varphi\omega,\quad x-\varphi a\omega,\quad x-\varphi b\omega\quad\text{etc.}\] \(=Y\), the product of \(x-\varphi a^{\prime}\omega,\allowbreak x-\varphi b^{\prime}\omega\), etc., \(=Y^{\prime}\), and the product of \(x-\varphi a^{\prime\prime}\omega,\allowbreak x-\varphi b^{\prime\prime}\omega\), etc., \(=Y^{\prime\prime}\), and so on, we necessarily have the product \(YY^{\prime}Y^{\prime\prime}\ldots=Z\). It now remains to show that all the coefficients in the functions \(Y,\allowbreak Y^{\prime},\allowbreak Y^{\prime\prime}\), etc., can be reduced to a form such as
\SourceLeaf{463}
\[A+B(f,1)+C(f,g)+D(f,gg)\ldots+L(f,g^{e-1})\] Once this is done, they must evidently all be regarded as known as soon as the values of all the sums of \(f\) terms are known. We will accomplish this as follows.

Just as \(\cos\omega=\tfrac12[1]+\tfrac12[1]^{n-1},\allowbreak \ \sin\omega=-\tfrac12i[1]+\tfrac12i[1]^{n-1}\), so too, by the preceding article, the remaining trigonometric functions of the angle \(\omega\) can be reduced to a form such as \(\mathfrak A+\mathfrak B[1]+\mathfrak C[1]^2+\mathfrak D[1]^3+\text{etc.}\). It is readily seen that the function of the angle \(k\omega\) then becomes \(=\mathfrak A+\mathfrak B[k]+\mathfrak C[k]^2+\mathfrak D[k]^3+\text{etc.}\), where \(k\) denotes any integer. Now each coefficient in \(Y\) is a symmetric polynomial in \(\varphi\omega,\allowbreak \varphi a\omega,\allowbreak \varphi b\omega\), etc. It is therefore clear that substituting the values of these quantities makes each coefficient a symmetric polynomial in \([1],\allowbreak [a],\allowbreak [b]\), etc.; hence, by Article 347, they reduce to the form \(A+B(f,1)+C(f,g)+\text{etc.}\). By exactly the same reasoning, all the coefficients in \(Y^{\prime},\allowbreak Y^{\prime\prime}\), etc., can also be reduced to a similar form. \textit{Q. E. D.}

\Needspace{6\baselineskip}\Article{364}
We add some further observations on the problem of the preceding article.

I. Since each coefficient in \(Y^{\prime}\) is a function of the roots contained in the period \(P^{\prime}\) (which we may set \(=(f,a^{\prime})\)) identical to the function of the roots in \(P\) given by the corresponding coefficient in \(Y\), it is evident from Article 347 that \(Y^{\prime}\) can be derived from \(Y\) by substituting everywhere in \(Y\), for \((f,1),\allowbreak (f,g),\allowbreak (f,gg)\), etc., respectively, \((f,a^{\prime}),\allowbreak (f,a^{\prime}g),\allowbreak (f,a^{\prime}gg)\), etc. Similarly, \(Y^{\prime\prime}\) is derived from \(Y\) by substituting everywhere in \(Y\), for \((f,1),\allowbreak (f,g),\allowbreak (f,gg)\), etc., respectively, \((f,a^{\prime\prime}),\allowbreak (f,a^{\prime\prime}g),\allowbreak (f,a^{\prime\prime}gg)\), etc., etc. Thus, as soon as the function \(Y\) has been expanded, the remaining functions \(Y^{\prime},\allowbreak Y^{\prime\prime}\), etc., follow from it without difficulty.

II. If we suppose \[Y=x^f-\alpha x^{f-1}+\varbeta x^{f-2}-\text{etc.}\] the coefficients \(\alpha,\allowbreak \varbeta\), etc., will respectively be the sum of the roots of the equation \(Y=0\quad \text{that is}\) the quantities \(\varphi\omega,\allowbreak \varphi a\omega,\allowbreak \varphi b\omega\), etc., the sum of their products in pairs, and so on. But these coefficients will usually be obtained much more conveniently by a method similar to that given in Article 349: calculating the sum of the roots \(\varphi\omega,\allowbreak \varphi a\omega,\allowbreak \varphi b\omega\), etc., the sum of their squares,
\SourceLeaf{464}
cubes, etc., and deriving those coefficients from these by Newton's theorem. — Whenever \(\varphi\) denotes the tangent, secant, cotangent or cosecant, there are further shortcuts, which we pass over here without discussion.

III. The case where \(f\) is even deserves special consideration; each period \(P,\allowbreak P^{\prime},\allowbreak P^{\prime\prime}\), etc., is then composed of \(\tfrac12f\) periods of two terms. Let \(P\) consist of \((2,1),\allowbreak (2,\mathfrak{a}),\allowbreak (2,\mathfrak{b}),\allowbreak (2,\mathfrak{c})\), etc. The numbers \(1,\allowbreak \mathfrak{a},\allowbreak \mathfrak{b},\allowbreak \mathfrak{c}\), etc., and \(n-1,\allowbreak n-\mathfrak{a}.n-\mathfrak{b},\allowbreak n-\mathfrak{c}\), etc., taken together will then agree with \(1,\allowbreak a,\allowbreak b,\allowbreak c\), etc., or at least (which here amounts to the same thing) be congruent to them modulo \(n\). But we have \(\varphi(n-1)\omega=\pm\varphi\omega,\allowbreak \ \varphi(n-\mathfrak{a})\omega=\pm\varphi \mathfrak{a}\omega\), etc., the upper signs applying whenever \(\varphi\) denotes the cosine or secant, and the lower signs when \(\varphi\) denotes the sine, tangent, cotangent or cosecant. It follows that in the first two cases the factors making up \(Y\) always occur in equal pairs, so that \(Y\) is a square, and specifically \(Y=yy\) if \(y\) is set equal to the product of \[x-\varphi\omega,\ x-\varphi \mathfrak{a}\omega,\ x-\varphi \mathfrak{b}\omega\text{ etc.}\]

Similarly, in the same cases the remaining functions \(Y^{\prime},\allowbreak Y^{\prime\prime}\), etc., will be squares. Specifically, if we suppose that \(P^{\prime}\) consists of \((2,\mathfrak{a}^{\prime}),\allowbreak (2,\mathfrak{b}^{\prime}),\allowbreak (2,\mathfrak{c}^{\prime})\), etc., \(P^{\prime\prime}\) of \((2,\mathfrak{a}^{\prime\prime}),\allowbreak (2,\mathfrak{b}^{\prime\prime}),\allowbreak (2,\mathfrak{c}^{\prime\prime})\), etc., etc., and that the product of \(x-\varphi \mathfrak{a}^{\prime}\omega,\allowbreak x-\varphi \mathfrak{b}^{\prime}\omega,\allowbreak x-\varphi \mathfrak{c}^{\prime}\omega\), etc., is \(=y^{\prime}\), the product of \(x-\varphi \mathfrak{a}^{\prime\prime}\omega,\allowbreak x-\varphi \mathfrak{b}^{\prime\prime}\omega\), etc., \(=y^{\prime\prime}\), and so on, we will have \(Y^{\prime}=y^{\prime}y^{\prime},\allowbreak \ Y^{\prime\prime}=y^{\prime\prime}y^{\prime\prime}\), etc. The function \(Z\) will also be a square (compare Article 337 above), and its square root will equal the product of \(y,\allowbreak y^{\prime},\allowbreak y^{\prime\prime}\), etc. Further, it is easy to see that \(y^{\prime},\allowbreak y^{\prime\prime}\), etc., are derived from \(y\) in the same way as we said above in I that \(Y^{\prime},\allowbreak Y^{\prime\prime}\), etc., follow from \(Y\); and that each coefficient in \(y\) too can be reduced to the form \[A+B(f,1)+C(f,g)+\text{etc.}\] since the sums of the individual powers of the roots of the equation \(y=0\) are evidently halves of the powers of the roots of the equation \(Y=0\), and hence reducible to such a form. In the last four cases, however, \(Y\) will be the product of the factors \[xx-(\varphi\omega)^2,\ xx-(\varphi \mathfrak{a}\omega)^2,\ xx-(\varphi \mathfrak{b}\omega)^2\text{ etc.}\] and therefore of the form \[x^f-\lambda x^{f-2}+\mu x^{f-4}-\text{etc.}\] It is clear that the coefficients \(\lambda,\allowbreak \mu\), etc., can be derived from the sums of the squares, fourth powers, etc., of the ro\SourceLeaf{465}ots \(\varphi\omega,\allowbreak \varphi \mathfrak{a}\omega,\allowbreak \varphi \mathfrak{b}\omega\), etc.; and the functions \(Y^{\prime},\allowbreak Y^{\prime\prime}\), etc., will behave similarly.

\textit{Example} I. Let \(n=17,\allowbreak f=8\) and let \(\varphi\) denote the cosine. We then have \[\begin{aligned}Z=\bigl(&x^8+\tfrac12x^7-\tfrac74x^6-\tfrac34x^5+\tfrac{15}{16}x^4\\&+\tfrac5{16}x^3-\tfrac5{32}xx-\tfrac1{32}x+\tfrac1{256}\bigr)^2\end{aligned}\] and must therefore resolve \(\surd Z\) into two factors of degree four, \(y,\allowbreak y^{\prime}\). The period \(P=(8,1)\) consists of \((2,1),\allowbreak (2,9),\allowbreak (2,13),\allowbreak (2,15)\), so that \(y\) will be the product of the factors \[x-\varphi\omega,\ x-\varphi9\omega,\ x-\varphi13\omega,\ x-\varphi15\omega\] Substituting \(\tfrac12[k]+\tfrac12[n-k]\) for \(\varphi k\omega\) gives \[\begin{gathered}\varphi\omega+\varphi9\omega+\varphi13\omega+\varphi15\omega=\tfrac12(8,1),\\(\varphi\omega)^2+(\varphi9\omega)^2+(\varphi13\omega)^2+(\varphi15\omega)^2=2+\tfrac14(8,1)\end{gathered}\] Similarly, the sum of the cubes is \(=\tfrac38(8,1)+\tfrac18(8,3)\), and the sum of the fourth powers \(=1\tfrac12+\tfrac5{16}(8,1)\). Determining the coefficients in \(y\) from these by Newton's theorem gives \[\begin{aligned}y&=x^4-\tfrac12(8,1)x^3+\tfrac14((8,1)+2(8,3))xx\\&\quad-\tfrac18((8,1)+3(8,3))x+\tfrac1{16}((8,1)+(8,3))\end{aligned}\] Now \(y^{\prime}\) is derived from \(y\) by interchanging \((8,1)\) and \((8,3)\); substituting for \((8,1),\allowbreak (8,3)\) the values \(-\tfrac12+\tfrac12\surd17,\allowbreak -\tfrac12-\tfrac12\surd17\) therefore gives \[\begin{aligned}y&=x^4+(\tfrac14-\tfrac14\surd17)x^3-(\tfrac38+\tfrac18\surd17)xx\\&\quad+(\tfrac14+\tfrac18\surd17)x-\tfrac1{16}\end{aligned}\] \[\begin{aligned}y^{\prime}&=x^4+(\tfrac14+\tfrac14\surd17)x^3-(\tfrac38-\tfrac18\surd17)xx\\&\quad+(\tfrac14-\tfrac18\surd17)x-\tfrac1{16}\end{aligned}\] Similarly, \(\surd Z\) can be resolved into four factors of degree two, of which the first will be \((x-\varphi\omega)(x-\varphi13\omega)\), the second \((x-\varphi9\omega)(x-\varphi15\omega)\), the third \((x-\varphi3\omega)(x-\varphi5\omega)\), and the fourth \((x-\varphi10\omega)(x-\varphi11\omega)\). All the coefficients in these factors can be expressed in terms of the four sums \((4,1),\allowbreak (4,9),\allowbreak (4,3),\allowbreak (4,10)\). Evidently, the product of the first factor and the second will be \(y\), and the product of the third and fourth \(y^{\prime}\).

\clearpage\textit{Example} II. If, everything else remaining unchanged, \(\varphi\) is supposed to denote the sine, so that \[\begin{aligned}Z&=x^{16}-\tfrac{17}4x^{14}+\tfrac{119}{16}x^{12}-\tfrac{221}{32}x^{10}\\&\quad+\tfrac{935}{256}x^8-\tfrac{561}{512}x^6+\tfrac{357}{2048}x^4-\tfrac{51}{4096}xx+\tfrac{17}{65536}\end{aligned}\] must be resolved into two factors of degree 8, \(y,\allowbreak y^{\prime}\), then \(y\) will be the product of
\SourceLeaf{466}
four quadratic factors \[xx-(\varphi\omega)^2,\ xx-(\varphi9\omega)^2,\ xx-(\varphi13\omega)^2,\ xx-(\varphi15\omega)^2\] Now, since \(\varphi k\omega=-\tfrac12i[k]+\tfrac12i[n-k]\), we have \[\begin{aligned}(\varphi k\omega)^2&=-\tfrac14[2k]+\tfrac12[n]-\tfrac14[2n-2k]\\&=\tfrac12-\tfrac14[2k]-\tfrac14[2n-2k]\end{aligned}\] From this we derive the sum of the squares of the roots \(\varphi\omega,\allowbreak \varphi9\omega,\allowbreak \varphi13\omega.\varphi15\omega\), namely \(2-\tfrac14(8,1)\), the sum of their fourth powers \(=\tfrac32-\tfrac3{16}(8,1)\), the sum of their sixth powers \(=\tfrac54-\tfrac9{64}(8,1)-\tfrac1{64}(8,3)\), and the sum of their eighth powers \(\tfrac{35}{32}-\tfrac{27}{256}(8,1)-\tfrac1{32}(8,3)\). Hence \[\begin{aligned}y={}&x^8-(2-\tfrac14(8,1))x^6\\&+(\tfrac32-\tfrac5{16}(8,1)+\tfrac18(8,3))x^4\\&-(\tfrac12-\tfrac9{64}(8,1)+\tfrac5{64}(8,3))xx\\&+\tfrac1{16}-\tfrac5{256}(8,1)+\tfrac3{256}(8,3)\end{aligned}\] We derive \(y^{\prime}\) from \(y\) by interchanging \((8,1),\allowbreak (8,3)\), so that substituting the values of these sums gives \[\begin{aligned}y&=x^8-(\tfrac{17}8-\tfrac18\surd17)x^6+(\tfrac{51}{32}-\tfrac7{32}\surd17)x^4\\&\quad-(\tfrac{17}{32}-\tfrac7{64}\surd17)xx+\tfrac{17}{256}-\tfrac1{64}\surd17\end{aligned}\] \[\begin{aligned}y^{\prime}&=x^8-(\tfrac{17}8+\tfrac18\surd17)x^6+(\tfrac{51}{32}+\tfrac7{32}\surd17)x^4\\&\quad-(\tfrac{17}{32}+\tfrac7{64}\surd17)xx+\tfrac{17}{256}+\tfrac1{64}\surd17\end{aligned}\] Similarly, \(Z\) can be resolved into four factors whose coefficients can be expressed in terms of sums of four terms; the product of two of them will be \(y\), and the product of the remaining two \(y^{\prime}\).

\clearpage
%% ---- begin sections/seventh_section_365_366.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Divisions of the circle that can be carried out by quadratic equations or by\\geometric constructions.}\end{center}

\Needspace{6\baselineskip}\Article{365}
Through the preceding investigations we have therefore reduced the division of the circle into \(n\) parts, when \(n\) is prime, to the solution of as many equations as there are factors into which the number \(n-1\) can be resolved; the degrees of these equations are determined by the sizes of the factors. Thus, whenever \(n-1\) is a power of the number 2, as happens for \(n\) at the values 3, 5, 17, 257, 65537, etc., the division of the circle reduces to quadratic equations alone, and the trigonometric functions of the angles \(\frac Pn,\allowbreak \frac{2P}n\), etc., can be expressed by square roots of greater or lesser complexity (according to the size of \(n\)). In these cases, therefore, the division of the circle into \(n\) parts, or the drawing of a regular polygon of \(n\) sides, can evidently be accomplished by geometric con\SourceLeaf{467}structions. Thus, \(\text{e.g.}\) for \(n=17\), Articles 354 and 361 readily give the following expression for the cosine of the angle \(\tfrac1{17}P\): \[\begin{aligned}&-\tfrac1{16}+\tfrac1{16}\surd17+\tfrac1{16}\surd(34-2\surd17)\\&\quad+\tfrac18\surd(17+3\surd17-\surd(34-2\surd17)\\&\qquad\qquad-2\surd(34+2\surd17))\end{aligned}\] The cosines of multiples of this angle have a similar form, but the sines have one more radical sign. It is indeed greatly to be wondered at that, although the geometric divisibility of the circle into three and five parts was already known in Euclid's time, nothing was added to these discoveries over an interval of 2000 years, and all geometers pronounced it certain that, apart from these divisions and those that follow from them of themselves, namely divisions into \(15,\allowbreak 3.2^\mu,\allowbreak 5.2^\mu,\allowbreak 15.2^\mu\) and also into \(2^\mu\) parts, no others could be accomplished by geometric constructions. — Further, it is easy to prove that if the prime \(n\) is \(=2^m+1\), the exponent \(m\) too can contain no prime factors other than the number 2, and must therefore be either \(=1\), or \(=2\), or equal to a higher power of the number 2. For if \(m\) were divisible by any odd number \(\zeta\) (greater than unity), and \(m=\zeta\eta\), then \(2^m+1\) would be divisible by \(2^\eta+1\), and therefore necessarily composite. Thus all values of \(n\) for which we arrive at quadratic equations alone are contained in the form \(2^{2^\nu}+1\); the five numbers 3, 5, 17, 257, 65537 arise by setting \(\nu=0,\allowbreak 1,\allowbreak 2,\allowbreak 3,\allowbreak 4\), or \(m=1,\allowbreak 2,\allowbreak 4,\allowbreak 8,\allowbreak 16\). The division of the circle can by no means be carried out geometrically for \textit{all} numbers contained in that form, but only for those that are prime. Fermat, misled by induction, had indeed asserted that all numbers contained in that form must be prime; but the distinguished Euler was the first to notice that this rule is already false for \(\nu=5\), or \(m=32\), since the number \(2^{32}+1=4294967297\) contains the factor 641.

Whenever, however, \(n-1\) contains prime factors other than 2, we always arrive at higher equations: namely, at one or more cubic equations when 3 occurs once or more among the prime factors of \(n-1\), at equations of the fifth degree when \(n-1\) is divisible by 5, and so on; \textsc{and we can prove with complete rigor that these higher equations can in no way be avoided or reduced to lower ones,} although the limits of this work do not allow us to give this proof here. We nevertheless thought it necessary to mention this, so that no one should hope to achieve by geometric constructions still other divisions beyond those suggested by our theory, \(\text{e.g.}\) divisions into 7, 11, 13, 19, etc., parts, and waste time in vain.
\SourceLeaf{468}

\Needspace{6\baselineskip}\Article{366}
If the circle is to be divided into \(a^\alpha\) parts, where \(a\) denotes a prime, this can evidently be accomplished geometrically when \(a=2\), but for no other value of \(a\), provided \(\alpha>1\). For then, besides the equations required for division into \(a\) parts, it is necessary to solve \(\alpha-1\) further equations of degree \(a\); these too can in no way be avoided or reduced in degree. Thus the degrees of the necessary equations can be known in general from the prime factors of the number \((a-1)a^{\alpha-1}\) (that is, also in the case \(\alpha=1\)).

Finally, if the circle is to be divided into \(N=a^\alpha b^\beta c^\gamma\ldots\) parts, where \(a,\allowbreak b,\allowbreak c\), etc., denote unequal primes, it suffices to have carried out the divisions into \(a^\alpha,\allowbreak b^\beta,\allowbreak c^\gamma\), etc., parts (Article 336). To know the degrees of the equations needed for this purpose, we must therefore consider the prime factors of the numbers \[(a-1)a^{\alpha-1},\quad(b-1)b^{\beta-1},\quad(c-1)c^{\gamma-1}\ \text{etc.}\] or, what here amounts to the same thing, of their product. Observe that this product expresses the number of numbers coprime to \(N\) and smaller than it (Article 38). The division can therefore be accomplished geometrically only when this number is a power of two; when, however, it contains prime factors other than \(2\), say \(p,\allowbreak p^{\prime}\), etc., equations of degree \(p,\allowbreak p^{\prime}\), etc., can in no way be avoided. From this we conclude in general that, for the circle to be divisible geometrically into \(N\) parts, \(N\) must be \textit{either} \(2\) or a higher power of \(2\), \textit{or} a prime of the form \(2^m+1\), \textit{or} a product of several such primes, \textit{or} the product of one or more such primes with \(2\) or a higher power of \(2\). More briefly, it is required that \(N\) contain neither an odd prime factor that is not of the form \(2^m+1\), nor any prime factor of the form \(2^m+1\) more than once. The following values of \(N\) occur below \(300\), \(38\) in all: \(2,\allowbreak 3,\allowbreak 4,\allowbreak 5,\allowbreak 6,\allowbreak 8,\allowbreak 10,\allowbreak 12,\allowbreak 15,\allowbreak 16,\allowbreak 17,\allowbreak 20,\allowbreak 24,\allowbreak 30,\allowbreak 32,\allowbreak 34,\allowbreak 40,\allowbreak 48,\allowbreak 51,\allowbreak 60,\allowbreak 64,\allowbreak 68,\allowbreak 80,\allowbreak 85,\allowbreak 96,\allowbreak 102,\allowbreak 120,\allowbreak 128,\allowbreak 136,\allowbreak 160,\allowbreak 170,\allowbreak 192,\allowbreak 204,\allowbreak 240,\allowbreak 255,\allowbreak 256,\allowbreak 257,\allowbreak 272.\)
\SourceLeaf{469}

\clearpage
\pdfbookmark[0]{Additions}{en-addenda}\hypertarget{en-addenda}{}\zlabel{en-addenda}
%% ---- begin sections/addenda.tex (inlined; the line after its last line continues the line that input it)
\clearpage
\SourceLeaf{470}

\Needspace{9\baselineskip}\begin{center}ADDITIONS.\end{center}
\BookRule{0.15\linewidth}
\textit{On Article} 28. The indeterminate equation \(ax=by\pm1\) was first solved not by the distinguished Euler (as stated there), but already by Bachet de Meziriac, a geometer of the \(17\)th century and the celebrated editor and commentator of Diophantus, for whom the distinguished La Grange claimed this honor (\textit{Add. à l'Algèbre d'Euler p.} 525, where the nature of the method is also indicated). Bachet gave his discovery in the second edition of his book \textit{Problèmes plaisans} \textit{et délectables qui se font par les nombres}, 1624; it does not yet appear in the first edition (Lyon 1612), which alone I have been able to see, although it is already announced there.

\textit{On Articles} 151, 296, 297. The distinguished Le Gendre set out his proof again in his excellent work \textit{Essai d'une théorie des nombres}, p. 214 ff., but without any essential change; this method therefore remains subject to all the objections raised in Article 297. The theorem (on which one assumption rests) that primes occur in every arithmetic progression \(l,\allowbreak l+k,\allowbreak l+2k\), etc., if \(k\) and \(l\) have no common divisor, has indeed been considered at greater length in this work, p. 12 ff.; but the requirements of geometric rigor still seem not to have been met. Yet even when this theorem has been fully proved, the other assumption will remain (that there are primes of the form \(4n+3\) for which a given prime of the form \(4n+1\), taken positively, is a quadratic nonresidue), and I do not know whether this can be proved \textit{rigorously} unless the fundamental theorem itself is already \textit{assumed}. Further, it should be observed that the distinguished Le Gendre did not make this latter assumption tacitly, but himself also acknowledged it, p. 221.
\SourceLeaf{471}

\textit{On Articles} 288---293. On the same subject, presented here as a special application of the theory of ternary forms, and apparently so fully treated in rigor and generality that nothing further could be desired, the distinguished Le Gendre undertook a much more extensive investigation in Part III of his work, pp. 321---400.\HistoricalNote{*)}{Even without our warning, readers will take care not to confuse our ternary forms with what the distinguished Le Gendre called \textit{forme trinaire d'un nombre}. By this expression he meant the decomposition of a number into three squares.} He used principles and methods entirely different from ours, but on this path became involved in several difficulties that prevented him from supporting the principal theorems by a rigorous proof. He himself candidly indicated these difficulties; but, unless we are mistaken, these may perhaps be removed more easily than the difficulty that here too the theorem just mentioned (In every arithmetic progression, etc.) is assumed, p. 371, end of the note.

\textit{On Article} 306 VIII. In the third thousand of negative determinants, \(37\) irregular ones have been found, of which \(18\) have index of irregularity \(2\), and the remaining \(19\) have index \(3\).

\clearpage\textit{On the same article} X. The question posed here has recently been completely solved. We will present this investigation, which casts remarkable light on several parts of both higher arithmetic and analysis, in the continuation of this work as soon as possible. It has also shown that the coefficient \(m\) in Article 304 is \(=\gamma\pi=2{,}3458847616\), where \(\gamma\) denotes the same quantity as in Article 302, and \(\pi\), as there, the semicircumference of a circle whose radius is \(1\).
\BookRule{0.28\linewidth}

\clearpage
\pdfbookmark[0]{Tables I–III}{en-tables12}\hypertarget{en-tables12}{}\zlabel{en-tables12}
%% ---- begin sections/tables_I_II.tex (inlined; the line after its last line continues the line that input it)
\begin{landscape}\thispagestyle{empty}

\SourceLeaf{472}
\centerline{\large TABLES.}\smallskip
\vfill\HistoricalFoot{}{59*}\clearpage\thispagestyle{empty}
\SourceLeaf{473}\HistoricalHead{468}{L}{}
\centerline{\textsc{Table I.} (Articles 58, 91)}\smallskip
\begingroup\centering\fontsize{10}{11}\selectfont\renewcommand{\arraystretch}{0.87}\setlength{\tabcolsep}{4pt}
\begin{tabular}{r||r|*{4}{*{4}{r@{\,}}r}*{3}{r@{\,}}r}\hline
\rule{0pt}{9pt} &  & \(2\). & \(3\). & \(5\). & \(7\). & \(11\) & \(13\). & \(17\). & \(19\). & \(23\). & \(29\) & \(31\). & \(37\). & \(41\). & \(43\). & \(47\) & \(53\). & \(59\). & \(61\). & \(67\). & \(71\) & \(73\). & \(79\). & \(83\). & \(89\)\\\hline
\rule{0pt}{9pt}\(3\) & \(2\) & \(1\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(5\) & \(2\) & \(1\). & \(3\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(7\) & \(3\) & \(2\). & \(1\). & \(5\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(9\) & \(2\) & \(1\). & \(\ast\). & \(5\). & \(4\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(11\) & \(2\) & \(1\). & \(8\). & \(4\). & \(7\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(13\) & \(6\) & \(5\). & \(8\). & \(9\). & \(7\). & \(11\) &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(16\) & \(5\) & \(\ast\). & \(3\). & \(1\). & \(2\). & \(1\) & \(3\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(17\) & \(10\) & \(10\). & \(11\). & \(7\). & \(9\). & \(13\) & \(12\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(19\) & \(10\) & \(17\). & \(5\). & \(2\). & \(12\). & \(6\) & \(13\). & \(8\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(23\) & \(10\) & \(8\). & \(20\). & \(15\). & \(21\). & \(3\) & \(12\). & \(17\). & \(5\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(25\) & \(2\) & \(1\). & \(7\). & \(\ast\). & \(5\). & \(16\) & \(19\). & \(13\). & \(18\). & \(11\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(27\) & \(2\) & \(1\). & \(\ast\). & \(5\). & \(16\). & \(13\) & \(8\). & \(15\). & \(12\). & \(11\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(29\) & \(10\) & \(11\). & \(27\). & \(18\). & \(20\). & \(23\) & \(2\). & \(7\). & \(15\). & \(24\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(31\) & \(17\) & \(12\). & \(13\). & \(20\). & \(4\). & \(29\) & \(23\). & \(1\). & \(22\). & \(21\). & \(27\) &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(32\) & \(5\) & \(\ast\). & \(3\). & \(1\). & \(2\). & \(5\) & \(7\). & \(4\). & \(7\). & \(6\). & \(3\) & \(0\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(37\) & \(5\) & \(11\). & \(34\). & \(1\). & \(28\). & \(6\) & \(13\). & \(5\). & \(25\). & \(21\). & \(15\) & \(27\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(41\) & \(6\) & \(26\). & \(15\). & \(22\). & \(39\). & \(3\) & \(31\). & \(33\). & \(9\). & \(36\). & \(7\) & \(28\). & \(32\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  & \\
\(43\) & \(28\) & \(39\). & \(17\). & \(5\). & \(7\). & \(6\) & \(40\). & \(16\). & \(29\). & \(20\). & \(25\) & \(32\). & \(35\). & \(18\)\phantom{.} &  &  &  &  &  &  &  &  &  &  & \\
\(47\) & \(10\) & \(30\). & \(18\). & \(17\). & \(38\). & \(27\) & \(3\). & \(42\). & \(29\). & \(39\). & \(43\) & \(5\). & \(24\). & \(25\). & \(37\)\phantom{.} &  &  &  &  &  &  &  &  &  & \\
\(49\) & \(10\) & \(2\). & \(13\). & \(41\). & \(\ast\). & \(16\) & \(9\). & \(31\). & \(35\). & \(32\). & \(24\) & \(7\). & \(38\). & \(27\). & \(36\). & \(23\) &  &  &  &  &  &  &  &  & \\
\(53\) & \(26\) & \(25\). & \(9\). & \(31\). & \(38\). & \(46\) & \(28\). & \(42\). & \(41\). & \(39\). & \(6\) & \(45\). & \(22\). & \(33\). & \(30\). & \(8\) &  &  &  &  &  &  &  &  & \\
\(59\) & \(10\) & \(25\). & \(32\). & \(34\). & \(44\). & \(45\) & \(23\). & \(14\). & \(22\). & \(27\). & \(4\) & \(7\). & \(41\). & \(2\). & \(13\). & \(53\) & \(28\)\phantom{.} &  &  &  &  &  &  &  & \\
\(61\) & \(10\) & \(47\). & \(42\). & \(14\). & \(23\). & \(45\) & \(20\). & \(49\). & \(22\). & \(39\). & \(25\) & \(13\). & \(33\). & \(18\). & \(41\). & \(40\) & \(51\). & \(17\)\phantom{.} &  &  &  &  &  &  & \\
\(64\) & \(5\) & \(\ast\). & \(3\). & \(1\). & \(10\). & \(5\) & \(15\). & \(12\). & \(7\). & \(14\). & \(11\) & \(8\). & \(9\). & \(14\). & \(13\). & \(12\) & \(5\). & \(1\). & \(3\)\phantom{.} &  &  &  &  &  & \\
\(67\) & \(12\) & \(29\). & \(9\). & \(39\). & \(7\). & \(61\) & \(23\). & \(8\). & \(26\). & \(20\). & \(22\) & \(43\). & \(44\). & \(19\). & \(63\). & \(64\) & \(3\). & \(54\). & \(5\)\phantom{.} &  &  &  &  &  & \\
\(71\) & \(62\) & \(58\). & \(18\). & \(14\). & \(33\). & \(43\) & \(27\). & \(7\). & \(38\). & \(5\). & \(4\) & \(13\). & \(30\). & \(55\). & \(44\). & \(17\) & \(59\). & \(29\). & \(37\). & \(11\)\phantom{.} &  &  &  &  & \\
\(73\) & \(5\) & \(8\). & \(6\). & \(1\). & \(33\). & \(55\) & \(59\). & \(21\). & \(62\). & \(46\). & \(35\) & \(11\). & \(64\). & \(4\). & \(51\). & \(31\) & \(53\). & \(5\). & \(58\). & \(50\). & \(44\) &  &  &  & \\
\(79\) & \(29\) & \(50\). & \(71\). & \(34\). & \(19\). & \(70\) & \(74\). & \(9\). & \(10\). & \(52\). & \(1\) & \(76\). & \(23\). & \(21\). & \(47\). & \(55\) & \(7\). & \(17\). & \(75\). & \(54\). & \(33\) & \(4\)\phantom{.} &  &  & \\
\(81\) & \(11\) & \(25\). & \(\ast\). & \(35\). & \(22\). & \(1\) & \(38\). & \(15\). & \(12\). & \(5\). & \(7\) & \(14\). & \(24\). & \(29\). & \(10\). & \(13\) & \(45\). & \(53\). & \(4\). & \(20\). & \(33\) & \(48\). & \(52\)\phantom{.} &  & \\
\(83\) & \(50\) & \(3\). & \(52\). & \(81\). & \(24\). & \(72\) & \(67\). & \(4\). & \(59\). & \(16\). & \(36\) & \(32\). & \(60\). & \(38\). & \(49\). & \(69\) & \(13\). & \(20\). & \(34\). & \(53\). & \(17\) & \(43\). & \(47\)\phantom{.} &  & \\
\(89\) & \(30\) & \(72\). & \(87\). & \(18\). & \(7\). & \(4\) & \(65\). & \(82\). & \(53\). & \(31\). & \(29\) & \(57\). & \(77\). & \(67\). & \(59\). & \(34\) & \(10\). & \(45\). & \(19\). & \(32\). & \(26\) & \(68\). & \(46\). & \(27\)\phantom{.} & \\
\(97\) & \(10\) & \(86\). & \(2\). & \(11\). & \(53\). & \(82\) & \(83\). & \(19\). & \(27\). & \(79\). & \(47\) & \(26\). & \(41\). & \(71\). & \(44\). & \(60\) & \(14\). & \(65\). & \(32\). & \(51\). & \(25\) & \(20\). & \(42\). & \(91\). & \(18\)\\
\hline\end{tabular}\par\endgroup\end{landscape}
\begin{landscape}\thispagestyle{empty}
\SourceLeaf{474}\HistoricalHead{469}{R}{}
\centerline{\textsc{Table II.} (Article 99).}\medskip
\begingroup\centering\fontsize{10}{11}\selectfont\renewcommand{\arraystretch}{1.08}\setlength{\tabcolsep}{1.8pt}
\begin{tabular}{r||*{26}{c|}}\hline
 & \SourceUncertain{\(-1\)}{\(1\)} & +2 & +3 & +5 & +7 & +11 & +13 & +17 & +19 & +23 & +29 & +31 & +37 & +41 & +43 & +47 & +53 & +59 & +61 & +67 & +71 & +73 & +79 & +83 & +89 & +97\\\hline
3 &  &  & — &  & — &  & — &  & — &  &  & — & — &  & — &  &  &  & — & — &  & — & — &  &  & —\\
5 & — &  &  & — &  & — &  &  & — &  & — & — &  & — &  &  &  & — & — &  & — &  & — &  & — & \\
7 &  & — &  &  & — & — &  &  &  & — & — &  & — &  & — &  & — &  &  & — & — &  & — &  &  & \\
11 &  &  & — & — &  & — &  &  &  & — &  & — & — &  &  & — & — & — &  & — & — &  &  &  & — & —\\
13 & — &  & — &  &  &  & — & — &  & — & — &  &  &  & — &  & — &  & — &  &  &  & — &  &  & \\
17 & — & — &  &  &  &  & — & — & — &  &  &  &  &  & — & — & — & — &  & — &  &  &  & — & — & \\
19 &  &  &  & — & — & — &  & — & — & — &  &  &  &  & — & — &  &  & — &  &  & — &  & — &  & \\
23 &  & — & — &  &  &  & — &  &  & — & — & — &  & — &  & — &  & — &  &  & — & — &  &  &  & \\
29 & — &  &  & — & — &  & — &  &  & — & — &  &  &  &  &  & — & — &  & — & — &  &  & — &  & \\
31 &  & — &  & — & — &  &  &  & — &  &  & — &  & — &  & — &  & — &  & — & — &  &  &  &  & —\\
37 & — &  & — &  & — & — &  &  &  &  &  &  & — & — &  & — & — &  &  & — & — & — &  & — &  & \\
41 & — & — &  & — &  &  &  &  &  & — &  & — & — & — & — &  &  & — & — &  &  & — &  & — &  & \\
43 &  &  &  &  &  & — & — & — &  & — &  & — &  & — & — & — & — & — &  & — &  &  & — & — &  & —\\
47 &  & — & — &  & — &  &  & — &  &  &  &  & — &  &  & — & — & — & — &  & — &  & — & — & — & —\\
53 & — &  &  &  & — & — & — & — &  &  & — &  & — &  & — & — & — & — &  &  &  &  &  &  & — & —\\
59 &  &  & — & — & — &  &  & — & — &  & — &  &  & — &  &  & — & — &  &  & — &  & — &  &  & \\
61 & — &  & — & — &  &  & — &  & — &  &  &  &  & — &  & — &  &  & — &  &  & — &  & — &  & —\\
67 &  &  &  &  &  &  &  & — & — & — & — &  & — &  &  & — &  & — &  & — & — & — &  & — & — & \\
71 &  & — & — & — &  &  &  &  & — &  & — &  & — &  & — &  &  &  &  &  & — & — & — & — & — & \\
73 & — & — & — &  &  &  &  &  & — & — &  &  & — & — &  &  &  &  & — & — & — & — & — &  & — & —\\
79 &  & — &  & — &  & — & — &  & — & — &  & — &  &  &  &  &  &  &  & — &  & — & — & — & — & —\\
83 &  &  & — &  & — & — &  & — &  & — & — & — & — & — &  &  &  & — & — &  &  &  &  & — &  & \\
89 & — & — &  & — &  & — &  & — &  &  &  &  &  &  &  & — & — &  &  & — & — & — & — &  & — & —\\
97 & — & — & — &  &  & — &  &  &  &  &  & — &  &  & — & — & — &  & — &  &  & — & — &  & — & —\\
\hline\end{tabular}\par\endgroup\end{landscape}

\clearpage
\pdfbookmark[1]{Table III}{en-table3}
%% ---- begin sections/table_III.tex (inlined; the line after its last line continues the line that input it)

\SourceLeaf{475}\HistoricalHead{470}{L}{}

\Needspace{5\baselineskip}\begin{center}\textsc{Table III.} (Article 316).\end{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.0}\setlength{\LTpre}{0pt}
\begin{longtable}{r||>{\raggedright\arraybackslash}p{0.88\linewidth}}\hline
3 & \mbox{(0)\,.\,.\,}\mbox{3}; \mbox{(1)\,.\,.\,}\mbox{6}\\
7 & \mbox{(0)\,.\,.\,}\mbox{142857}\\
9 & \mbox{(0)\,.\,.\,}\mbox{1}; \mbox{(1)\,.\,.\,}\mbox{2}; \mbox{(2)\,.\,.\,}\mbox{4}; \mbox{(3)\,.\,.\,}\mbox{8}; \mbox{(4)\,.\,.\,}\mbox{7}; \mbox{(5)\,.\,.\,}\mbox{5}\\
11 & \mbox{(0)\,.\,.\,}\mbox{09}; \mbox{(1)\,.\,.\,}\mbox{18}; \mbox{(2)\,.\,.\,}\mbox{36}; \mbox{(3)\,.\,.\,}\mbox{72}; \mbox{(4)\,.\,.\,}\mbox{45}\\
13 & \mbox{(0)\,.\,.\,}\mbox{076923}; \mbox{(1)\,.\,.\,}\mbox{461538}\\
17 & \mbox{(0)\,.\,.\,}\mbox{0588235294} \mbox{117647}\\
19 & \mbox{(0)\,.\,.\,}\mbox{0526315789} \mbox{47368421}\\
23 & \mbox{(0)\,.\,.\,}\mbox{0434782608} \mbox{6956521739} \mbox{13}\\
27 & \mbox{(0)\,.\,.\,}\mbox{037}; \mbox{(1)\,.\,.\,}\mbox{074}; \mbox{(2)\,.\,.\,}\mbox{148}; \mbox{(3)\,.\,.\,}\mbox{296}; \mbox{(4)\,.\,.\,}\mbox{592}; \mbox{(5)\,.\,.\,}\mbox{185}\\
29 & \mbox{(0)\,.\,.\,}\mbox{0344827586} \mbox{2068965517} \mbox{24137931}\\
31 & \mbox{(0)\,.\,.\,}\mbox{0322580645} \mbox{16129}; \mbox{(1)\,.\,.\,}\mbox{5483870967} \mbox{74193}\\
37 & \mbox{(0)\,.\,.\,}\mbox{027}; \mbox{(1)\,.\,.\,}\mbox{135}; \mbox{(2)\,.\,.\,}\mbox{675}; \mbox{(3)\,.\,.\,}\mbox{378}; \mbox{(4)\,.\,.\,}\mbox{891}; \mbox{(5)\,.\,.\,}\mbox{459}\newline \mbox{(6)\,.\,.\,}\mbox{297}; \mbox{(7)\,.\,.\,}\mbox{486}; \mbox{(8)\,.\,.\,}\mbox{432}; \mbox{(9)\,.\,.\,}\mbox{162}; \mbox{(10)\,.\,.\,}\mbox{810}; \mbox{(11)\,.\,.\,}\mbox{054}\\
41 & \mbox{(0)\,.\,.\,}\mbox{02439}; \mbox{(1)\,.\,.\,}\mbox{14634}; \mbox{(2)\,.\,.\,}\mbox{87804}; \mbox{(3)\,.\,.\,}\mbox{26829}; \mbox{(4)\,.\,.\,}\mbox{60975}; \mbox{(5)\,.\,.\,}\mbox{65853}; \mbox{(6)\,.\,.\,}\mbox{95121}; \mbox{(7)\,.\,.\,}\mbox{70731}\\
43 & \mbox{(0)\,.\,.\,}\mbox{0232558139} \mbox{5348837209} \mbox{3}; \mbox{(1)\,.\,.\,}\mbox{6511627906} \mbox{9767441860} \mbox{4}\\
47 & \mbox{(0)\,.\,.\,}\mbox{0212765957} \mbox{4468085106} \mbox{3829787234} \mbox{0425531914} \mbox{893617}\\
49 & \mbox{(0)\,.\,.\,}\mbox{0204081632} \mbox{6530612244} \mbox{8979591836} \mbox{7346938775} \mbox{51}\\
53 & \mbox{(0)\,.\,.\,}\mbox{0188679245} \mbox{283}; \mbox{(1)\,.\,.\,}\mbox{4905660377} \mbox{358}; \mbox{(2)\,.\,.\,}\mbox{7547169811} \mbox{320}; \mbox{(3)\,.\,.\,}\mbox{6226415094} \mbox{339}\\
59 & \mbox{(0)\,.\,.\,}\mbox{0169491525} \mbox{4237288135} \mbox{5932203389} \mbox{8305084745} \mbox{7627118644} \mbox{06779661}\\
61 & \mbox{(0)\,.\,.\,}\mbox{0163934426} \mbox{2295081967} \mbox{2131147540} \mbox{9836065573} \mbox{7704918032} \mbox{7868852459}\\
67 & \mbox{(0)\,.\,.\,}\mbox{0149253731} \mbox{3432835820} \mbox{8955223880} \mbox{597}; \mbox{(1)\,.\,.\,}\mbox{1791044776} \mbox{1194029850} \mbox{7462686567} \mbox{164}\\
71 & \mbox{(0)\,.\,.\,}\mbox{0140845070} \mbox{4225352112} \mbox{6760563380} \mbox{28169}; \mbox{(1)\,.\,.\,}\mbox{8732394366} \mbox{1971830985} \mbox{9154929577} \mbox{46478}\\
73 & \mbox{(0)\,.\,.\,}\mbox{01369863}; \mbox{(1)\,.\,.\,}\mbox{06849315}; \mbox{(2)\,.\,.\,}\mbox{34246575}; \mbox{(3)\,.\,.\,}\mbox{71232876}; \mbox{(4)\,.\,.\,}\mbox{56164383}\newline \mbox{(5)\,.\,.\,}\mbox{80821917}; \mbox{(6)\,.\,.\,}\mbox{04109589}; \mbox{(7)\,.\,.\,}\mbox{20547945}; \mbox{(8)\,.\,.\,}\mbox{02739726}\\
79 & \mbox{(0)\,.\,.\,}\mbox{0126582278} \mbox{481}; \mbox{(1)\,.\,.\,}\mbox{3670886075} \mbox{949}; \mbox{(2)\,.\,.\,}\mbox{6455696202} \mbox{531}\newline \mbox{(3)\,.\,.\,}\mbox{7215189873} \mbox{417}; \mbox{(4)\,.\,.\,}\mbox{9240506329} \mbox{113}; \mbox{(5)\,.\,.\,}\mbox{7974683544} \mbox{303}\\
81 & \mbox{(0)\,.\,.\,}\mbox{012345679}; \mbox{(1)\,.\,.\,}\mbox{135802469}; \mbox{(2)\,.\,.\,}\mbox{493827160}; \mbox{(3)\,.\,.\,}\mbox{432098765}; \mbox{(4)\,.\,.\,}\mbox{753086419}; \mbox{(5)\,.\,.\,}\mbox{283950617}\\
83 & \mbox{(0)\,.\,.\,}\mbox{0120481927} \mbox{7108433734} \mbox{9397590361} \mbox{4457831325} \mbox{3}\newline \mbox{(1)\,.\,.\,}\mbox{6024096385} \mbox{5421686746} \mbox{9879518072} \mbox{2891566265} \mbox{0}\\
89 & \mbox{(0)\,.\,.\,}\mbox{0112359550} \mbox{5617977528} \mbox{0898876404} \mbox{4943820224} \mbox{7191}\newline \mbox{(1)\,.\,.\,}\mbox{3370786516} \mbox{8539325842} \mbox{6966292134} \mbox{8314606741} \mbox{5730}\\
97 & \mbox{(0)\,.\,.\,}\mbox{0103092783} \mbox{5051546391} \mbox{7525773195} \mbox{8762886597} \mbox{9381443298} \mbox{9690721649} \mbox{4845360824} \mbox{7422680412}\newline \mbox{3711340206} \mbox{185567}\\
\hline\end{longtable}\endgroup\clearpage

\clearpage
\pdfbookmark[0]{Historical Contents}{en-historicalcontents}\hypertarget{en-historicalcontents}{}\zlabel{en-historicalcontents}
%% ---- begin sections/historical_contents.tex (inlined; the line after its last line continues the line that input it)

\SourceLeaf{476}

\Needspace{5\baselineskip}\begin{center}CONTENTS.\end{center}
\BookRule{0.15\linewidth}

\ContentsHeading{\textsc{Dedication}}{p. 3.}

\ContentsHeading{\textsc{Preface}}{p. 5.}

\ContentsHeading{\textsc{Section I.} Congruence of numbers in general}{p. 9.}

\ContentsEntry{Congruent numbers, moduli, residues and nonresidues, Article 1 f.}

\ContentsEntry{Least residues, 4.}

\ContentsEntry{Elementary propositions on congruent numbers, 5.}

\ContentsEntry{Some applications, 12.}

\ContentsHeading{\textsc{Section II.} Congruences of the first degree}{p. 14.}

\ContentsEntry{Preliminary theorems on prime numbers, factors, etc., Article 13.}

\ContentsEntry{Solution of congruences of the first degree, 26.}

\ContentsEntry{Finding a number congruent to given residues for given moduli, 32.}

\ContentsEntry{Linear congruences involving several unknowns, 37.}

\ContentsEntry{Various theorems, 38.}

\ContentsHeading{\textsc{Section III.} Residues of powers}{p. 38.}

\ContentsEntry{The residues of the terms of a geometric progression beginning with unity form a periodic sequence, Article 45.}

\ContentsEntry{\textit{Prime moduli are considered first.}}

\ContentsEntry{Setting the modulus \(=p\), the number of terms in the period divides \(p-1\), Article 49.}

\ContentsEntry{Fermat's theorem, 50.}

\ContentsEntry{How many numbers correspond to periods whose number of terms is a given divisor of \(p-1\), Article 52.}

\ContentsEntry{Primitive roots, bases, indices, 57.}

\ContentsEntry{The algorithm of indices, 58.}

\ContentsEntry{The roots of the congruence \(x^n\equiv A\), Article 60.}

\ContentsEntry{The relation between indices in different systems, 69.}

\ContentsEntry{Bases suited to particular uses, 72.}

\ContentsEntry{A method of finding primitive roots, 73.}

\ContentsEntry{Various theorems on periods and primitive roots, 75.}

\ContentsEntry{(Wilson's theorem, 76).}

\SourceLeaf{477}

\ContentsEntry{\textit{Moduli that are powers of prime numbers}, Article 82.}

\ContentsEntry{\textit{Moduli that are powers of two}, 90.}

\ContentsEntry{\textit{Moduli composed of several primes}, 92.}

\ContentsHeading{\textsc{Section IV.} Congruences of the second degree}{p. 73.}

\ContentsEntry{Quadratic residues and nonresidues, Article 94.}

\ContentsEntry{Whenever the modulus is prime, the number of residues smaller than it equals the number of nonresidues, 96.}

\ContentsEntry{Whether a composite number is a residue or a nonresidue of a given prime depends on the nature of its factors, 98.}

\ContentsEntry{Composite moduli, 100.}

\ContentsEntry{A general criterion for whether a given number is a residue or a nonresidue of a given prime, 106.}

\ContentsEntry{\textit{Investigations of primes for which given numbers are residues or nonresidues}, 107.}

\ContentsEntry{The residue \(-1\), Article 108.}

\ContentsEntry{The residues \(+2\) and \(-2\), Article 112.}

\ContentsEntry{The residues \(+3\) and \(-3\), Article 117.}

\ContentsEntry{The residues \(+5\) and \(-5\), Article 121.}

\ContentsEntry{On \(\pm7\), Article 124.}

\ContentsEntry{Preparation for the general investigation, 125.}

\ContentsEntry{A general (\textit{fundamental}) theorem is established by induction, and conclusions are deduced from it, 130.}

\ContentsEntry{A rigorous proof of this theorem, 135.}

\ContentsEntry{An analogous method of proving the theorem of Article 114, 145.}

\ContentsEntry{Solution of the general problem, 146.}

\ContentsEntry{Linear forms containing all primes for which any given number is either a residue or a nonresidue, 147.}

\ContentsEntry{The work of others on these investigations, 151.}

\ContentsEntry{Congruences of the second degree that are not pure, 152.}

\ContentsHeading{\textsc{Section V.} Forms and indeterminate equations of the second degree}{p. 120.}

\ContentsEntry{The aim of the investigation; definition and notation of forms, Article 153.}

\ContentsEntry{Representation of numbers; the determinant, 154.}

\ContentsEntry{Values of the expression \(\BareRoot{(bb-ac)}\) (mod. \(M\)) to which the representation of the number \(M\) by the form \((a,b,c)\) belongs, 155.}

\ContentsEntry{A form containing another, or contained in another; proper and improper transformations, 157.}

\ContentsEntry{Proper and improper equivalence, 158.}

\ContentsEntry{Opposite forms, 159, adjacent forms, 160.}

\ContentsEntry{Common divisors of the coefficients of forms, 161.}

\ContentsEntry{The relation among all similar transformations of a given form into a given form, 162.}

\ContentsEntry{Ambiguous forms, 163.}

\ContentsEntry{A theorem on the case where a form is contained in another both properly and improperly, 164.}

\ContentsEntry{General results on representations of numbers by forms and their relation to transformations, 166.}

\ContentsEntry{\textit{Forms of negative determinant}, 171.}

\ContentsEntry{Special applications to decomposing numbers into two squares, into a square and twice a square, and into a square and three times a square, 182.}

\ContentsEntry{\textit{Forms of positive nonsquare determinant}, 183.}

\SourceLeaf{478}

\ContentsEntry{\textit{Forms of square determinant}, Article 206.}

\ContentsEntry{Forms contained in others to which they are nevertheless not equivalent, 213.}

\ContentsEntry{\textit{Forms of determinant \(0\)}, Article 215.}

\ContentsEntry{The general solution in integers of all indeterminate equations of the second degree involving two unknowns, 216.}

\ContentsEntry{Historical notes, 222.}

\Needspace{5\baselineskip}\begin{center}\textit{Further investigations of forms.}\end{center}

\ContentsEntry{Distribution of forms of a given determinant into classes, Article 223; of classes into orders, 226.}

\ContentsEntry{Division of orders into genera, 228.}

\ContentsEntry{\textit{Composition of forms}, 234.}

\ContentsEntry{Composition of orders, 245, genera, 246, classes, 249.}

\ContentsEntry{For a given determinant, each genus of the same order contains equally many classes, 252.}

\ContentsEntry{Comparison of the numbers of classes contained in the individual genera of different orders, 253.}

\ContentsEntry{The number of ambiguous classes, 257.}

\ContentsEntry{At least half of all characters that can be assigned for a given determinant cannot have corresponding properly primitive genera (positive for negative determinants), 261.}

\ContentsEntry{A second proof of the fundamental theorem and the other theorems concerning the residues \(-1,\allowbreak +2,\allowbreak -2\), 262.}

\ContentsEntry{A closer determination of the half of the characters to which genera cannot correspond, 263.}

\ContentsEntry{A special method of decomposing primes into two squares, 265.}

\Needspace{5\baselineskip}\begin{center}\textit{A digression containing a treatment of ternary forms}, Article 266 ff.\end{center}

\ContentsEntry{\textit{Some applications to the theory of binary forms.}}

\ContentsEntry{Finding a form whose duplication produces a given binary form of the principal genus, 286.}

\ContentsEntry{Genera do in fact correspond to all characters except those found impossible in Articles 262, 263, 287 III.}

\ContentsEntry{The theory of decomposing both numbers and binary forms into three squares, 288.}

\ContentsEntry{Proof of Fermat's theorems that every integer can be decomposed into three triangular numbers or four squares, 293.}

\ContentsEntry{Solution of the equation \(axx+byy+czz=0\), Article 294.}

\ContentsEntry{The method by which the distinguished Le Gendre treated the fundamental theorem, 296.}

\ContentsEntry{Representation of zero by arbitrary ternary forms, 299.}

\ContentsEntry{The general solution in rational quantities of indeterminate equations of the second degree involving two unknowns, 300.}

\ContentsEntry{The average number of genera. 301; of classes, 302.}

\ContentsEntry{A special algorithm of properly primitive classes; regular and irregular determinants, etc., 305.}

\ContentsHeading{\textsc{Section VI.} Various applications of the preceding investigations}{p. 380.}

\ContentsEntry{Decomposition of fractions into simpler ones, Article 309.}

\ContentsEntry{Conversion of common fractions into decimals, 312.}

\ContentsEntry{Solution of the congruence \(xx\equiv A\) by the method of exclusion, 319.}

\ContentsEntry{Solution of the indeterminate equation \(mxx+nyy=A\) by exclusions, 323.}

\SourceLeaf{479}

\ContentsEntry{Another method of solving the congruence \(xx\equiv A\) for the case where \(A\) is negative, Article 327.}

\ContentsEntry{Two methods of distinguishing composite numbers from primes and finding the factors of the former, 329.}

\ContentsHeading{\textsc{Section VII.} Equations defining divisions of the circle}{p. 412.}

\ContentsEntry{The investigation is reduced to the simplest case, where the number of parts into which the circle is to be divided is prime, Article 336.}

\ContentsEntry{Equations for trigonometric functions of arcs that are one part or several parts of the whole circumference; reduction of trigonometric functions to roots of the equation \(x^n-1=0\), Article 337.}

\ContentsEntry{\textit{Theory of the roots of this equation} (where \(n\) is assumed to be prime).}

\ContentsEntry{Omitting the root \(1\), the remaining roots \((\Omega)\) are contained in the equation \(X=x^{n-1}+x^{n-2}+\mathrm{etc.}+x+1=0\).}

\ContentsEntry{The function \(X\) cannot be resolved into factors of lower degree in which all coefficients are rational, 341.}

\ContentsEntry{The aim of the following investigations is stated, 342.}

\ContentsEntry{All roots \(\Omega\) are distributed into certain classes (periods), 343.}

\ContentsEntry{Various theorems on these periods, 344 ff.}

\ContentsEntry{The solution of the equation \(X=0\) is built on these investigations, Article 352.}

\ContentsEntry{Examples for \(n=19\), where the task is reduced to two cubic equations and one quadratic, and for \(n=17\), where it is reduced to four quadratics, Articles 353. 354.}

\Needspace{4\baselineskip}\ContentsEntry{\textit{Further investigations of this subject.}}

\ContentsEntry{Sums with an even number of terms are real quantities, 355.}

\ContentsEntry{The equation defining the distribution of the roots \(\Omega\) into two periods, 356.}

\ContentsEntry{Proof of the theorem mentioned in Section IV, 357.}

\ContentsEntry{The equation for distributing the roots \(\Omega\) into three periods, 358.}

\ContentsEntry{Reduction to pure equations of the equations by which the roots \(\Omega\) are found, 359.}

\ContentsEntry{\textit{Application of the preceding investigations to trigonometric functions.}}

\ContentsEntry{A method of identifying the angles to which the individual roots \(\Omega\) correspond, 361.}

\ContentsEntry{Tangents, cotangents, secants and cosecants are derived from sines and cosines without division, 362.}

\ContentsEntry{A method of successively lowering the degrees of equations for trigonometric functions, 363.}

\ContentsEntry{Divisions of the circle that can be carried out by quadratic equations or by geometric constructions, 365.}

\ContentsHeading{\textsc{Additions}}{p. 465.}

\ContentsHeading{\textsc{Tables}}{p. 467.}

\BookRule{0.3\linewidth}

\Needspace{5\baselineskip}\begin{center}\textsc{Printed at Goslar by E. W. G. Kircher.}\end{center}
\clearpage

\clearpage
\pdfbookmark[0]{Manuscript Appendix}{en-manuscriptappendix}\hypertarget{en-manuscriptappendix}{}\zlabel{en-manuscriptappendix}
%% ---- begin sections/manuscript_appendix.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{480}

\Needspace{5\baselineskip}\begin{center}APPENDIX.\end{center}
\BookRule{0.15\linewidth}

\Needspace{5\baselineskip}\begin{center}\small MANUSCRIPT NOTES BY GAUSS.\end{center}

On Article 40. \textit{With a third number \(C\) added, let \(\lambda^{\prime}\) be the greatest common divisor of the numbers \(\lambda,C\), and determine numbers \(k,\gamma\) such that \(k\lambda+\gamma C=\lambda^{\prime}\), whence \(k\alpha A+k\beta B+\gamma C=\lambda^{\prime}\). It is clear that \(\lambda^{\prime}\) is a common divisor of the numbers \(A,B.C\), and indeed the greatest; for if there were a greater one \(=\theta\), then \[k\alpha.\frac{A}{\theta}+k\beta.\frac{B}{\theta}+\gamma.\frac{C}{\theta}=\frac{\lambda^{\prime}}{\theta}\quad\textit{integer, Q. E. A.}\]}

\textit{Thus what was proposed has been accomplished, on setting \(k\alpha=a,\ k\beta=b,\ \gamma=c,\ \lambda^{\prime}=\mu\).}

On Article 114. \textit{The proof can be presented more elegantly as follows: \((a^{3n}-a^n)^2=2+(a^{4n}+1)(a^{2n}-2)\), \((a^{3n}+a^n)^2=-2+(a^{4n}+1)(a^{2n}+2)\), and hence \(\surd2\equiv\pm(a^{3n}-a^n),\ \surd-2\equiv\pm(a^{3n}+a^n)\ (\mathrm{mod.}\ 8n+1)\)}

In Article 256 VI the 16 positive determinants of the form \(8n+5\) for which the number of properly primitive classes is three times as large as that of improperly primitive classes, ‘37, .. 573’, are supplemented by: \textit{677, 701, 709, 757, 781, 813, 829, 877, 885, 901, 909, 925, 933, 973, 997, so that among 125 there are 31.}

On the words of Article 301: By this method the sum of the numbers of genera for determinants \(-\): up to \(-100\) is found \(=234,4\), whereas it is actually 233. — — \textit{From \(-1\) to \(-3000\), table 11166, formula 11167,9.}

On Article 336. \textit{If all numbers of the form \(2^{2^m}+1\) were prime, a sufficiently approximate expression for the number of the numbers in question \((N)\) smaller than a given number \(M\) would be \(\frac12\left(\frac{\log M}{\log2}\right)^2\).}

On the theorem in Article 42 on the divisors of a polynomial with integer coefficients — — \textit{1797 July 22.}

On the words of Article 130: After we have rigorously proved that every prime of the form \(4n+1\), taken both positively and negatively, is a nonresidue of some smaller prime, — — \textit{We discovered this proof in 1796, on April 8.}

On Article 131. \textit{The fundamental theorem was discovered by induction in March 1795. The first proof, given in this section, was found in April 1796.}

\SourceLeaf{481}

On the words of Article 133: Let us undertake the investigation (of the fundamental theorem) still more generally. Consider any two odd coprime numbers, with any signs, \(P\) and \(Q\). — — \textit{1796 April 29.}

On the words of Article 145: Moreover, the theorems concerning the residues \(+2\) and \(-2\) would then have had to be assumed; but since our proof has been completed without these theorems, we obtain from it a new method of proving them. — — \textit{1797 February 4.}

On the heading of Section V: Forms and indeterminate equations of the second degree. — — \textit{From June 22, 1796 onward.}

On the words of Article 234: .. we pass to another subject of the greatest importance, hitherto untouched by anyone, the composition of forms. — — \textit{These investigations were begun in the autumn of 1798.}

On the words of Article 262: From this principle we can derive a new method of proving not only the fundamental theorem, but also the other theorems of the preceding section concerning the residues \(-1,\allowbreak +2,\allowbreak -2\), — — \textit{The principles of this method first presented themselves in 1796, on July 27, but were developed and brought into their present form in the spring of 1800.}

On the words of Article 266: .. but since several truths concerning them, and very beautiful ones, still remain, whose proper source must be sought in the theory of ternary forms of the second degree, we insert here a short digression on this theory, — — \textit{February 14, 1799.}

On the words of Article 272: namely, by showing first how any ternary form can be reduced to a simpler form, and then that the number of the simplest forms (reached by such reductions) is finite for any given determinant. — — \textit{1800 February 13.}

On the words of Article 287 III: In an entirely similar way it is proved that in the improperly primitive order all the characters found to be the only possible ones by the rules of Article 264 II, III are possible, whether they are \(P\) or \(Q\). — These theorems, etc. — — \textit{They were first supplied with proofs in April 1798.}

On the words of Article 302: The average number of classes, however (which will need no definition), grows very regularly, — — \textit{The first idea at the beginning of 1799.}

On the words of Article 306 X: Finally, we observe that, since all the properties considered in this and the preceding article depend chiefly on the number \(n\), which is something similar to \(p-1\) in Section III, this number deserves the closest attention; it would therefore be most desirable to discover a general relation between it and the determinant to which it belongs. — — \textit{It has turned out as we wished—and so completely that nothing further remains to be desired. November 30—December 3, 1800.}

On Article 365. \textit{We discovered that the circle can be divided geometrically into 17 parts in 1796, on March 30.}

\BookRule{0.3\linewidth}

\clearpage

\clearpage
\pdfbookmark[0]{Historical Editorial Note}{en-editorialclosing}\hypertarget{en-editorialclosing}{}\zlabel{en-editorialclosing}
%% ---- begin sections/editorial_closing.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{482}
\Needspace{6\baselineskip}\begin{center}\bfseries CLOSING NOTE ON THE NEW EDITION.\end{center}

This first volume of \textsc{Gauss}'s works is a reprint of the seven sections of the Disquis. Arithm. published in octavo in 1801. The eighth section, referred to at several places and probably originally intended by \textsc{Gauss} for publication with the others, is among his manuscripts. Since he did not finish preparing it in the same way as the first seven sections, it will accompany the posthumous arithmetical papers in this edition.

Textual changes have been made in the Disqu. Ar. only at the following places:

In Article 125 the two insertions (if \(>5\)) and (\(>17\); but \(-13N3,\allowbreak\ -17N5\)) have been added.

In Article 126. \textit{Proof.} ‘in the series (I), \(a\) terms are divisible by \(p\), \(b\) terms by \(p^2\), \(c\) terms by \(p^3\), etc.’ has been substituted for ‘in the series (I), \(a\) terms are divisible by \(p\) but not by \(p^2\), \(b\) terms by \(p^2\) but not by \(p^3\), \(c\) terms by \(p^3\) but not by \(p^4\), etc.’

In Article 128 III the passage ‘For if \(+b\) or \(-b\equiv r\ (\mathrm{mod.}\ p)\), then \(bb\equiv rr\ (\mathrm{mod.}\ 2p)\), and hence the term \(\frac12(a-bb)\) is divisible by \(p\).’ was still followed, in the edition of 1801, by ‘and much more so \(2(a-bb)\).’; these latter words have been omitted.

In Article 129, \(2\surd a+1\) has everywhere been substituted for \(2\surd a\), and accordingly 9 for 4 as the number below which \(a\) certainly does not fall.

In Article 139 the end of the investigation of case (4) read ‘It is easy to see that from this equation we can deduce \(a^{\prime}pRh,\allowbreak\ \pm ahpRa^{\prime},\allowbreak\ \pm aa^{\prime}hRp\); these agree with what we found in (2). In the remaining cases the proof is the same.’ This has been changed in accordance with the note that \textsc{Gauss} added to Article 2 of the paper \textit{Theorematis arithmetici demonstratio nova}: ‘It will not be out of place to indicate and correct here a slight error that, through I know not what negligence, slipped into the exposition of that proof. On page (108), from line (14) onward, the following reasoning is to be substituted: It is easy to see that from this equation we can deduce \(a^{\prime}pRh\ldots(\alpha);\allowbreak\ \pm ahRa^{\prime}\ldots(\delta);\allowbreak\ \pm ahRp\ldots(\gamma)\). From \((\alpha)\), which agrees with \((\alpha)\) in (2), it follows, just as there, that either \(hRp,\allowbreak\ hRa^{\prime}\) hold together, or \(hNp,\allowbreak\ hNa^{\prime}\). But in the former case \((\delta)\) would give \(aRa^{\prime}\), contrary to the hypothesis; hence \(hNp\), and therefore by \((\gamma)\) also \(aNp\).

\SourceLeaf{483}
In Article 171, in accordance with a manuscript note, ‘in which \(A\) is neither greater than \(\surd{\frac43D},\allowbreak\ C\), nor less than \(2B\)’ has been substituted for ‘in which \(A\) is not \(>\surd{\frac43D}\), \(B\) not \(>\frac12A\), \(C\) not \(<A\)’.

In Article 174. \textit{Second method.} ‘Since \(a\) will not be \(>\surd{\frac43D}\), all forms obtained in this way will evidently be reduced.’ has been substituted for ‘Any forms obtained in this way in which \(a>\surd{\frac43D}\) must be rejected; all the rest will evidently be reduced.’

In Article 256 VI the earlier edition includes, among the positive determinants of the form \(8n+5\) for which the number of classes in the properly primitive order is three times as large as that in the improperly primitive order, also the determinant 397; but it has equally many classes of both kinds.

In Article 302, in accordance with a manuscript note, the number of classes for the second thousand of negative determinants is given as 28595, rather than 28603 as in the earlier edition.

\Needspace{6\baselineskip}In Article 303 the numbers of determinants for the classifications II. 4; II. 5; IV. 2 are given, from the tables found among the posthumous papers, as 31, 44, 69, rather than 32, 42, 68 as in the earlier edition.

In Article 325, ‘\(23t,\allowbreak\ 23t\pm1,\allowbreak\ 23t\pm5,\allowbreak\ 23t\pm7,\allowbreak\ 23t\pm9,\allowbreak\ 23t\pm10\). When these have been deleted, 119, 127 are found to remain, and these two alone give \(V\) a square value’ has been substituted for ‘\(23t,\allowbreak\ 23t\pm5,\allowbreak\ 23t\pm7\), \(23t\pm9,\allowbreak\ 23t\pm10\). When these have been deleted, 119, 127, 137 are found to remain, of which the first two alone give \(V\) a square value.’

In Article 360 IV the words ‘whereas for most other cubic equations whose roots are all real, trisection of both an angle and a ratio cannot be avoided.’, which followed ‘for example, for \(\beta=3\) only trisection of an angle’, and whose incorrectness \textsc{Gauss} noted in his own copy, have been omitted.

The notes on pages 80, 102, 133, 211, 263, 265, 449 are taken from the posthumous manuscripts.

To make the work easier to survey, the outward form of the new edition has been changed in several respects from the printing of 1801. This was thought all the more justified because \textsc{Gauss}, by his own account, also considered saving space in other respects. Many formulas that were contained in the line of text have been set out separately. The summaries, which preceded the work as a collection, have also been placed before the individual divisions, rather than only before the sections as in the first edition; the more general ones have been used as page headings.

\BookRule{45mm}

\begin{center}\small GÖTTINGEN,\\ PRINTED AT THE DIETERICH UNIVERSITY PRESS\\ W. FR. KAESTNER.\end{center}

\clearpage
\endgroup
\clearpage
\renewcommand{\EdPrefix}{de-}
\renewcommand{\BookRunningTitle}{Untersuchungen \"uber h\"ohere Arithmetik}
\selectlanguage{ngerman}
\pdfbookmark[-1]{Part III. Modern German translation}{de-edition}
\hypertarget{part-de}{}\zlabel{part-de}
\begingroup   % the part's own redefinitions (the Latin redefines \Article and \SourceLeaf) end with it
% Part III. Modern German translation, from german/ of the XeLaTeX package; only anchors and image paths changed

\frontmatter
%% ---- begin sections/edition_title.tex (inlined; the line after its last line continues the line that input it)
\begin{titlepage}
\centering
\vspace*{1cm}
{\Large Carl Friedrich Gauss\par}
\bigskip
{\huge Untersuchungen über höhere Arithmetik\par}
\bigskip
{\Large Deutsche Übersetzung\par}
\medskip
{\large Band I\par}
\vfill
\begin{minipage}{0.90\linewidth}
\small
Dieser Band enthält die historischen Titelblätter, die Widmung, die Vorrede, alle sieben Abschnitte, die Nachträge, Tabellen und den historischen Inhalt, Gauss’ handschriftliche Aufzeichnungen sowie die historische Schlussbemerkung des Herausgebers. Die ursprünglich deutschen Passagen des Anhangs und die Schlussbemerkung sind in modernem Deutsch wiedergegeben. Die Seitenangaben im historischen Inhaltsverzeichnis entsprechen denen der Vorlage.

Historische Quelle: Carl Friedrich Gauss, Werke, Band I, Göttingen, 1863. Die Disquisitiones Arithmeticae erschienen erstmals 1801 in Leipzig.

Mit OpenAI GPT-6.1 Sol (Reasoning-Aufwand: max) KI-übersetzt ins Deutsche.
\end{minipage}
\end{titlepage}

%% ---- begin sections/translation_sources.tex (inlined; the line after its last line continues the line that input it)
\clearpage
\newcount\SavedTranslationPage
\SavedTranslationPage=\value{page}
\hypersetup{pageanchor=false}
\begingroup
\pagestyle{empty}\thispagestyle{empty}
\pdfbookmark[0]{Quellen und Terminologie der Übersetzungen}{de-translation-sources-I}\hypertarget{de-translation-sources-I}{}\zlabel{de-translation-sources-I}
\noindent{\Large\bfseries Quellen und Terminologie der Übersetzungen\par}\medskip
\small\raggedright
Historischer Text: Carl Friedrich Gauss, \emph{Werke}, Band I, Göttingen, 1863. Historische Herausgeberbeiträge behalten ihre eigene Urheberschaft und ihre Unterschriften. Ursprünglich deutsche Passagen sind im deutschen Leseband in modernem Deutsch wiedergegeben; ihre historischen Originale werden gesondert mitgeliefert.

Diese englischen und deutschen Ausgaben sind mit OpenAI GPT-6.1 Sol (Reasoning-Aufwand: max) KI-übersetzt; auch der Satz wurde durch KI erstellt. Die folgenden menschlichen Übersetzer und Autoren sind mit ihren Schriften Quellen für die jeweils bezeichnete Terminologie und den Sprachgebrauch. Mathematische Vorlage bleibt Gauss' originalsprachlicher Text.

\par\medskip\noindent\textbf{H. Maser.}\par\nobreak\smallskip\noindent Deutscher Übersetzer und Herausgeber, \emph{Carl Friedrich Gauss' Untersuchungen über höhere Arithmetik}, Berlin: Julius Springer, 1889. Entsprechende arithmetische Passagen und deutsche mathematische Terminologie.\par
\url{https://archive.org/details/carlfriedrichga00gausgoog}
\par\medskip\noindent\textbf{James Caddall Morehead und Adam Miller Hiltebeitel.}\par\nobreak\smallskip\noindent Übersetzer von Gauss' \emph{General Investigations of Curved Surfaces of 1827 and 1825}, Princeton University Library, 1902; Project Gutenberg 36856, TeX-Ausgabe. Verwandte englische geometrische Terminologie und Ausdrucksweise.\par
\url{https://www.gutenberg.org/ebooks/36856}
\par\medskip\noindent\textbf{Paul Taylor; Bernard Leak.}\par\nobreak\smallskip\noindent Taylors englische Übersetzung von Gauss' zweitem Beweis des Fundamentalsatzes der Algebra, mit Korrekturen von Leak, 1983. Verwandte englische algebraische Terminologie. Die herangezogene Online-Ausgabe nennt Dezember 1983 als Übersetzungsdatum, August 2003 für die LaTeX-Fassung und den 8. Juni 2007 als letztes Änderungsdatum der zugrunde liegenden Quelle. Ihre Danksagung nennt Mark Wainwright für die Rückgabe von Taylors Notizen und Nikita Danilov für die Korrektur von Tippfehlern.\par
\url{https://www.paultaylor.eu/misc/gauss.html}
\par\medskip\noindent\textbf{Ulrich Görtz.}\par\nobreak\smallskip\noindent \emph{Algebra}, WS 2021/22, 3.1.1–3.1.3 und Anfang von 3.1.4; \emph{Lineare Algebra II}, SS 2021, 18.4. Zeitgenössischer deutscher arithmetischer und algebraischer Sprachgebrauch.\par
\url{https://math.ug/a-ws2122/sect0006.html}\par
\url{https://math.ug/la2-ss21/sec-quotient-ring.html}
\par\medskip\noindent\textbf{Nikolay Moshchevitin.}\par\nobreak\smallskip\noindent \emph{Eine Bemerkung über positiv definite quadratische Formen und rationale Punkte}, arXiv:1510.06214v3. Verwandte zeitgenössische deutsche Terminologie quadratischer Formen.\par
\url{https://arxiv.org/abs/1510.06214v3}

\par\medskip\noindent Die unsignierte Titelvignette stammt aus dem \href{https://commons.wikimedia.org/w/index.php?oldid=1179960952}{zweiten Abdruck der \textit{Werke} I von 1870}, digitalisiert nach dem Exemplar der University of California Libraries. Dasselbe Motiv steht auf dem \href{https://gdz.sub.uni-goettingen.de/id/PPN235993352}{Göttinger Titelblatt von 1863}. \href{https://creativecommons.org/publicdomain/mark/1.0/}{Public Domain Mark 1.0}.
\clearpage\endgroup\clearpage
\setcounter{page}{\the\SavedTranslationPage}
\hypersetup{pageanchor=true}

%% ---- begin sections/front_titles.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{2}
\thispagestyle{empty}
\vspace*{1cm}
\begin{center}
\textsc{CARL FRIEDRICH GAUSS WERKE}

\bigskip

\textsc{BAND I.}
\end{center}
\clearpage

\SourceLeaf{4}
\thispagestyle{empty}
\vspace*{1cm}
\begin{center}
\textsc{CARL FRIEDRICH GAUSS}

\bigskip

{\Large\textsc{WERKE}}

\medskip

\textsc{ERSTER BAND}

\bigskip

\includegraphics[height=0.342857\linewidth]{gauss_title_vignette_1870.jpg}

\bigskip

\textsc{HERAUSGEGEBEN}

\smallskip

{\scriptsize VON DER}

\smallskip

\textsc{KÖNIGLICHEN GESELLSCHAFT DER WISSENSCHAFTEN}

{\scriptsize ZU}

\textsc{GÖTTINGEN}

\bigskip

1863.
\end{center}
\clearpage

\SourceLeaf{5}
\thispagestyle{empty}
\vspace*{2cm}
\begin{center}
\small EX\\BIBLIOTHECA\\REGIA ACADEM.\\GEORGIAE\\AUG.

\medskip
\emph{Aus der Königlichen Bibliothek der Universität Georgia Augusta}
\end{center}
\clearpage
\SourceLeaf{6}
\thispagestyle{empty}
\vspace*{1cm}
\begin{center}
{\Large\textsc{UNTERSUCHUNGEN}}

\medskip

{\Large\textsc{ÜBER HÖHERE ARITHMETIK}}

\bigskip

\textsc{VON}

\bigskip

\textsc{D. CARL FRIEDRICH GAUSS.}

\bigskip

\BookRule{0.45\linewidth}

\bigskip

\textsc{LEIPZIG}

\medskip

\textsc{IN KOMMISSION BEI GERH. FLEISCHER JUN.}

\bigskip

1801.
\end{center}
\clearpage

\clearpage
\pdfbookmark[0]{Widmung}{de-dedication}\hypertarget{de-dedication}{}\zlabel{de-dedication}
%% ---- begin sections/dedication.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{8}
\begin{center}
\textsc{DEM DURCHLAUCHTIGSTEN}

\smallskip

\textsc{FÜRSTEN UND HERRN}

\smallskip

{\Large\textsc{KARL WILHELM FERDINAND}}

\smallskip

\textsc{HERZOG VON BRAUNSCHWEIG UND LÜNEBURG.}

\smallskip

\BookRule{0.25\linewidth}

\smallskip

\textsc{DURCHLAUCHTIGSTER FÜRST}
\end{center}

\noindent Ich schätze mich sehr glücklich, dass \textsc{Ihr} mir erlaubt, dieses Werk \textsc{Eurem} erhabenen Namen zu widmen; eine heilige Pflicht der Dankbarkeit verbindet mich, es \textsc{Euch} darzubringen. Hätte mir nicht \textsc{Eure} Gunst, durchlauchtigster Fürst, zuerst den Zugang zu den Wissenschaften eröffnet, hätten nicht \textsc{Eure} beständigen Wohltaten meine Studien immer unterstützt, so hätte ich mich nicht ganz der Mathematik widmen können, zu der mich stets eine leidenschaftliche Liebe gezogen hat. Ja, dass ich gerade die Untersuchungen beginnen, über mehrere Jahre fortsetzen und niederschreiben konnte, von denen dieser Band einen Teil enthält, hat allein \textsc{Eure} Güte ermöglicht: Sie befreite mich von anderen Sorgen, sodass ich mich vor allem dieser Arbeit widmen konnte. Als ich sie schließlich veröffentlichen wollte, beseitigte \textsc{Eure} Freigebigkeit alle Hindernisse, die den Druck verzögerten. Diese großen Verdienste, die \textsc{Ihr} Euch um mich und meine Bemühungen erworben habt, kann ich eher mit dankbarem Herzen und stiller Bewunderung \SourceLeaf{9}bedenken, als sie mit gerechtem und würdigem Lob feiern. Denn ich fühle mich nicht nur einer solchen Aufgabe nicht gewachsen, sondern glaube auch, dass jeder weiß, wie gewohnt \textsc{Ihr} seid, allen, die zur Pflege der besten Wissenschaften beizutragen scheinen, eine so außergewöhnliche Freigebigkeit zu erweisen. Auch die Wissenschaften, die man gewöhnlich für schwerer zugänglich und vom Nutzen des täglichen Lebens weiter entfernt hält, sind von \textsc{Eurem} Schutz nicht ausgeschlossen: \textsc{Ihr selbst} habt mit jenem weisen Geist, der alles so gut kennt, was zum Wohlergehen der menschlichen Gesellschaft beiträgt, den inneren und notwendigen Zusammenhang aller Wissenschaften vollständig erkannt. Wenn \textsc{Ihr}, durchlauchtigster Fürst, dieses Buch, das sowohl von meiner tiefen Dankbarkeit gegen \textsc{Euch} als auch von meiner einer höchst edlen Wissenschaft gewidmeten Arbeit zeugt, jener besonderen Gunst nicht unwürdig findet, mit der Ihr mich so lange begleitet habt, werde ich mich glücklich schätzen, meine Mühe nicht vergebens aufgewandt und die Ehre erlangt zu haben, die ich mir vor allen anderen gewünscht habe

\begin{center}
\textsc{DURCHLAUCHTIGSTER FÜRST}
\end{center}

\noindent\hspace*{1.5em}Braunschweig, im Juli 1801.

\smallskip
\begin{flushright}
Eurer Durchlaucht ergebenster Diener

\smallskip
\textsc{C. F. Gauss.}
\end{flushright}

\clearpage
\pdfbookmark[0]{Vorrede}{de-preface}\hypertarget{de-preface}{}\zlabel{de-preface}
%% ---- begin sections/preface.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{10}
\begin{center}
{\Large\textsc{VORREDE:}}

\medskip
\BookRule{0.07\linewidth}
\end{center}

Die Untersuchungen in diesem Werk gehören zu dem Teil der Mathematik, der sich mit ganzen Zahlen beschäftigt; Brüche bleiben dabei meist, irrationale Größen immer ausgeschlossen. Die sogenannte unbestimmte oder diophantische Analysis, die lehrt, aus den unendlich vielen Lösungen einer unbestimmten Aufgabe diejenigen auszuwählen, die sich durch ganze oder wenigstens rationale Zahlen ausdrücken lassen (meist mit der zusätzlichen Bedingung, dass sie positiv sind), ist nicht diese Wissenschaft selbst, sondern ein sehr besonderer Teil von ihr. Sie steht zu ihr etwa im selben Verhältnis wie die Kunst, Gleichungen umzuformen und zu lösen (Algebra), zur gesamten Analysis. Wie nämlich alle Untersuchungen über die allgemeinen Eigenschaften von Größen zur \emph{Analysis} gehören, so bilden die ganzen Zahlen (und die Brüche, soweit sie durch ganze Zahlen bestimmt werden) den eigentlichen Gegenstand der \textsc{Arithmetik}. Was man aber gewöhnlich unter dem Namen Arithmetik lehrt, geht kaum über die Kunst, Zahlen darzustellen und zu rechnen, hinaus (also Zahlen durch geeignete Zeichen, etwa im Dezimalsystem, darzustellen und die arithmetischen Operationen auszuführen). Hinzu kommen einige Dinge, die entweder gar nicht zur Arithmetik gehören (wie die Lehre von den Logarithmen), oder wenigstens nicht den ganzen Zahlen eigentümlich sind, sondern für alle Größen gelten. Daher scheint es zweckmäßig, zwei Teile der Arithmetik zu unterscheiden: jene Dinge der elementaren Arithmetik zuzuordnen und alle allgemeinen Untersuchungen über die besonderen Eigenschaften ganzer Zahlen der \emph{höheren Arithmetik} vorzubehalten, von der allein hier die Rede sein wird.

Zur höheren Arithmetik gehört, was Euklid im VII. und den folgenden Büchern der Elemente mit der bei den Alten üblichen Eleganz und Strenge dargestellt hat; allerdings beschränkt es sich auf die ersten Anfänge dieser Wissenschaft. Das berühmte Werk des Diophant, das ganz den \SourceLeaf{11}unbestimmten Aufgaben gewidmet ist, enthält viele Fragen, deren Schwierigkeit und feine Kunstgriffe große Achtung vor dem Einfallsreichtum und Scharfsinn des Verfassers wecken, besonders wenn man bedenkt, wie gering die Hilfsmittel waren, die ihm zur Verfügung standen. Diese Aufgaben verlangen aber eher Geschick und gewandte Behandlung als tiefere Grundsätze; außerdem sind sie zu speziell und führen selten zu allgemeineren Schlüssen. Daher scheint dieses Buch eher deshalb einen Wendepunkt in der Geschichte der Mathematik zu bilden, weil es die ersten Spuren einer Zeichensprache und der Algebra zeigt, als weil es die höhere Arithmetik um neue Entdeckungen bereichert hätte. Bei weitem das meiste verdanken wir den Neueren. Unter ihnen haben wenige, aber unsterblich ruhmreiche Männer---P. \textsc{de Fermat}, L. \textsc{Euler}, L. \textsc{La Grange}, A. M. \textsc{Le Gendre} (um einige andere zu übergehen)---den Zugang zum innersten Heiligtum dieser göttlichen Wissenschaft geöffnet und gezeigt, welche reichen Schätze es birgt. Welche Entdeckungen von jedem dieser Mathematiker stammen, will ich hier nicht aufzählen. Man kann dies den Vorreden zu den Zusätzen entnehmen, mit denen der ausgezeichnete La Grange Eulers Algebra bereichert hat, und zu dem kürzlich veröffentlichten Werk des ausgezeichneten Le Gendre, das gleich noch zu nennen ist. Die meisten werden außerdem an den entsprechenden Stellen dieser arithmetischen Untersuchungen angeführt.

Der Zweck dieses Werkes, dessen Veröffentlichung ich schon vor fünf Jahren öffentlich zugesagt hatte, war, Untersuchungen aus der höheren Arithmetik bekannt zu machen, die ich zum Teil vor dieser Zeit, zum Teil danach angestellt habe. Damit niemand sich wundert, dass die Wissenschaft hier beinahe von ihren ersten Anfängen an behandelt wird und viele Untersuchungen wieder aufgenommen werden, mit denen sich andere schon beschäftigt haben, hielt ich folgende Bemerkung für nötig: Als ich mich zu Beginn des Jahres 1795 erstmals dieser Art von Untersuchungen zuwandte, wusste ich nichts von dem, was die Neueren auf diesem Gebiet geleistet hatten, und hatte auch keine Hilfsmittel, durch die ich davon hätte erfahren können. Während einer anderen Arbeit stieß ich zufällig auf eine bemerkenswerte arithmetische Wahrheit (wenn ich mich nicht irre, war es der Satz des Artikels 108). Weil ich sie schon für sich genommen sehr schön fand und vermutete, dass sie mit Größerem zusammenhing, bemühte ich mich mit aller Kraft, ihre Grundlagen zu erkennen und einen strengen Beweis zu finden. Als mir das endlich wie gewünscht gelungen war, hatten mich diese Fragen so sehr gefesselt, dass ich sie nicht mehr verlassen konnte. Da eines immer zum anderen führte, war das meiste von dem, was in den ersten vier Abschnitten dieses Werkes steht, bereits ausgearbeitet, bevor ich irgendetwas von den ähnlichen Arbeiten anderer \SourceLeaf{12}Mathematiker gesehen hatte. Als ich später Gelegenheit bekam, die Schriften dieser großen Geister zu lesen, erkannte ich, dass ich den größten Teil meiner Überlegungen längst erledigten Fragen gewidmet hatte. Doch umso eifriger versuchte ich, ihren Spuren folgend die Arithmetik weiterzuentwickeln; so entstanden verschiedene Untersuchungen, von denen die Abschnitte V, VI und VII einen Teil enthalten. Als ich nach einiger Zeit beschloss, die Früchte meiner nächtlichen Arbeit zu veröffentlichen, ließ ich mich---umso lieber, weil mehrere es wünschten---dazu bewegen, auch von den früheren Untersuchungen nichts zurückzuhalten. Damals gab es kein Buch, aus dem man die Arbeiten anderer Mathematiker über diese Dinge hätte kennenlernen können, die in den Abhandlungen der Akademien verstreut waren; viele meiner Untersuchungen waren ganz neu und die meisten mit neuen Methoden behandelt; schließlich hingen alle sowohl untereinander als auch mit den späteren Untersuchungen so \emph{eng} zusammen, dass auch das Neue ohne eine Wiederaufnahme des Übrigen von Anfang an nicht hinreichend bequem hätte erklärt werden können.

Inzwischen erschien ein ausgezeichnetes Werk eines Mannes, der sich schon zuvor um die höhere Arithmetik sehr verdient gemacht hatte: \emph{Le Gendre, Essai d'une théorie des nombres, Paris, Jahr VI}. Darin hat er nicht nur alles bisher in dieser Wissenschaft Geleistete sorgfältig gesammelt und geordnet, sondern auch sehr vieles Neue aus eigener Arbeit hinzugefügt. Dieses Buch kam erst spät in meine Hände, nachdem der größte Teil meines Werkes schon gedruckt war; daher konnte ich es nicht überall dort erwähnen, wo die Ähnlichkeit der Gegenstände dazu Anlass gegeben hätte. Nur zu wenigen Stellen schien es nötig, in den Zusätzen einige Bemerkungen anzufügen, die dieser überaus höfliche und aufrichtige Mann, wie ich hoffe, freundlich aufnehmen wird.

Während des Drucks dieses Werkes, der mehrfach unterbrochen und durch verschiedene Hindernisse bis in ein viertes Jahr verzögert wurde, habe ich nicht nur schon begonnene Untersuchungen weitergeführt, deren Veröffentlichung ich auf später verschoben hatte, damit das Buch nicht zu umfangreich werde, sondern auch mehrere neue begonnen. Auch mehrere andere, die ich aus demselben Grund nur kurz berührt hatte, weil eine ausführlichere Behandlung weniger nötig schien (zum Beispiel die in den Artikeln 37, 82 und den folgenden sowie an anderen Stellen), wurden später wieder aufgenommen und führten zu allgemeineren Untersuchungen, die mir einer Veröffentlichung sehr wert erscheinen (man vergleiche auch die Bemerkungen in den Zusätzen zu Artikel 306). Da das Buch schließlich, besonders durch die Länge des Abschnitts V, weit umfangreicher wurde als erwartet, musste ich manches ursprünglich dafür Bestimmte \SourceLeaf{13}streichen, darunter den ganzen \emph{achten} Abschnitt (der an verschiedenen Stellen dieses Bandes bereits erwähnt wird und eine allgemeine Behandlung algebraischer Kongruenzen beliebigen Grades enthält). All dies wird leicht einen ebenso großen Band füllen wie den vorliegenden und veröffentlicht werden, sobald sich eine Gelegenheit bietet.

Dass ich bei mehreren schwierigen Fragen synthetische Beweise verwendet und die Analysis, durch die sie gefunden wurden, weggelassen habe, liegt vor allem am Streben nach Kürze, auf die ich so weit wie möglich Rücksicht nehmen musste.

Die in Abschnitt VII behandelte Theorie der Kreisteilung oder der regelmäßigen Vielecke gehört zwar \emph{selbst}, \emph{für sich genommen}, nicht zur Arithmetik; ihre \emph{Grundlagen} müssen aber allein aus der höheren Arithmetik gewonnen werden. Das wird den Mathematikern vielleicht ebenso unerwartet sein, wie ihnen, so hoffe ich, die neuen Wahrheiten willkommen sein werden, die sich aus dieser Quelle gewinnen ließen.

Dies wollte ich dem Leser vorweg erklären. Über die Sache selbst zu urteilen, steht mir nicht zu. Nichts wünsche ich mir mehr, als dass das, was bisherige Lücken füllt oder den Zugang zu Neuem öffnet, denen gefällt, denen der Fortschritt der Wissenschaften am Herzen liegt.

\BookRule{0.16\linewidth}

\clearpage
\mainmatter
\pdfbookmark[0]{Erster Abschnitt}{de-first_section}\hypertarget{de-first_section}{}\zlabel{de-first_section}
%% ---- begin sections/first_section.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{14}
\begin{center}
{\Large\textsc{UNTERSUCHUNGEN ÜBER HÖHERE ARITHMETIK.}}

\BookRule{\linewidth}

\textsc{ERSTER ABSCHNITT}

{\scriptsize\textsc{ÜBER}}

\textsc{DIE KONGRUENZ VON ZAHLEN IM ALLGEMEINEN.}

\BookRule{0.10\linewidth}
\end{center}

\Needspace{5\baselineskip}
\begin{center}
\emph{Kongruente Zahlen, Moduln, Reste und Nichtreste.}
\end{center}

\Article{1}

Wenn die Zahl $a$ die Differenz der Zahlen $b, c$ teilt, heißen $b$ und $c$ \emph{kongruent nach $a$}, andernfalls \emph{inkongruent}: $a$ selbst nennen wir den \emph{Modul}. Im ersten Fall heißt jede der Zahlen $b, c$ ein \emph{Rest} der anderen, im zweiten Fall ein \emph{Nichtrest}.

Diese Begriffe gelten für alle ganzen Zahlen, sowohl positive als auch negative\HistoricalNote{*)}{Der Modul ist immer \emph{absolut}, also ohne Vorzeichen, zu nehmen.}, sollen aber nicht auf Brüche ausgedehnt werden. \emph{Zum Beispiel} sind $-9$ und $+16$ nach dem Modul $5$ kongruent; $-7$ ist ein Rest von $+15$ nach dem Modul $11$, nach dem Modul $3$ dagegen ein Nichtrest. Da außerdem jede Zahl die Null teilt, ist jede Zahl nach jedem Modul als zu sich selbst kongruent anzusehen.

\Article{2}

Alle Reste einer gegebenen Zahl $a$ nach dem Modul $m$ sind in der Formel $a+km$ enthalten, wobei $k$ eine unbestimmte ganze Zahl bezeichnet. Die einfacheren Sätze, die wir später angeben werden, lassen sich daraus ohne Mühe beweisen; ihre Richtigkeit kann aber jeder ebenso leicht unmittelbar erkennen.

\SourceLeaf{15}
Von nun an werden wir die Kongruenz von Zahlen durch das Zeichen $\equiv$ bezeichnen und, wo es nötig ist, den Modul in Klammern hinzufügen, $-16\equiv 9\ (\mathrm{mod.}\ 5)$. $-7\equiv 15\ (\mathrm{mod.}\ 11)$\HistoricalNote{*)}{Wir haben dieses Zeichen wegen der engen Analogie zwischen Gleichheit und Kongruenz gewählt. Aus demselben Grund hat der ausgezeichnete Le Gendre in der Abhandlung, die wir weiter unten öfter anführen werden, für die Kongruenz das Gleichheitszeichen selbst beibehalten; wir haben gezögert, ihm darin zu folgen, um Mehrdeutigkeiten zu vermeiden.}.

\Article{3}

\textsc{Satz.} \emph{Sind $m$ aufeinanderfolgende ganze Zahlen}
\[
a,\ a+1,\ a+2\ \GaussFourDots\ a+m-1
\]
\emph{und eine weitere ganze Zahl $A$ gegeben, so ist genau eine der ersteren nach dem Modul $m$ zu dieser kongruent.}

Ist nämlich $\frac{a-A}{m}$ ganzzahlig, so ist $a\equiv A$; ist es ein Bruch, so sei die nächstgrößere ganze Zahl (oder, wenn er negativ ist, die nächst\emph{kleinere}, wenn man vom Vorzeichen absieht) $=k$. Dann liegt $A+km$ zwischen $a$ und $a+m$ und ist also die gesuchte Zahl. Alle Quotienten $\frac{a-A}{m}$, $\frac{a+1-A}{m}$, $\frac{a+2-A}{m}$ usw. liegen offensichtlich zwischen $k-1$ und $k+1$; daher kann nicht mehr als einer von ihnen ganzzahlig sein.

\Needspace{5\baselineskip}
\begin{center}\emph{Kleinste Reste.}\end{center}
\Article{4}

Jede Zahl hat also sowohl in der Reihe $0, 1, 2,\ldots m-1$ als auch in der Reihe $0, -1, -2,\ \GaussFourDots\ -(m-1)$ einen Rest; diese nennen wir \emph{kleinste Reste}. Ist nicht $0$ ein Rest, so gibt es offensichtlich immer zwei, einen \emph{positiven} und einen \emph{negativen}. Sind sie dem Betrag nach verschieden, so ist einer $<\frac{m}{2}$; andernfalls sind beide $=\frac{m}{2}$, wenn man vom Vorzeichen absieht. Daher hat jede Zahl einen Rest, der die Hälfte des Moduls nicht übersteigt; dieser heißt \emph{absolut kleinster Rest}.

\emph{Zum Beispiel} hat $-13$ nach dem Modul $5$ den kleinsten positiven Rest $2$, der zugleich der absolut kleinste ist, und den kleinsten negativen Rest $-3$; $+5$ ist nach dem Modul $7$ sein eigener kleinster positiver Rest, während $-2$ der kleinste negative und zugleich der absolut kleinste Rest ist.

\Needspace{5\baselineskip}
\begin{center}\emph{Elementare Sätze über Kongruenzen.}\end{center}
\Article{5}

Nachdem diese Begriffe feststehen, wollen wir die Eigenschaften kongruenter Zahlen zusammenstellen, die sich unmittelbar zeigen.

\SourceLeaf{16}
\emph{Zahlen, die nach einem zusammengesetzten Modul kongruent sind, sind auch nach jedem seiner Teiler kongruent.}

\emph{Sind mehrere Zahlen nach demselben Modul zu derselben Zahl kongruent, so sind sie auch untereinander kongruent} (nach demselben Modul).

Auch im Folgenden ist stillschweigend vorausgesetzt, dass der Modul derselbe ist.

\emph{Kongruente Zahlen haben dieselben kleinsten Reste, inkongruente verschiedene.}

\Article{6}

\emph{Sind beliebig viele ganze Zahlen $A, B, C$ usw. und ebenso viele andere $a, b, c$ usw. gegeben, die ihnen nach irgendeinem Modul kongruent sind,}
\[
A\equiv a,\ B\equiv b\ \text{\itshape etc.,\quad gilt}\quad A+B+C+\text{\itshape etc.}\equiv a+b+c+\text{\itshape etc.}
\]

\emph{Ist $A\equiv a, B\equiv b$, so ist $A-B\equiv a-b$.}

\Article{7}

\emph{Ist $A\equiv a$, so ist auch $kA\equiv ka$.}

Ist $k$ eine positive Zahl, so ist dies nur ein besonderer Fall des Satzes im vorigen Artikel, wenn man dort $A=B=C$ usw., $a=b=c$ usw. setzt. Ist $k$ negativ, so ist $-k$ positiv, also $-kA\equiv -ka$, und daraus folgt $kA\equiv ka$.

\emph{Ist $A\equiv a, B\equiv b$, so ist $AB\equiv ab$.} Denn $AB\equiv Ab\equiv ba$.

\Article{8}

\emph{Sind beliebig viele ganze Zahlen $A, B, C$ usw. und ebenso viele ihnen kongruente Zahlen $a, b, c$ usw. gegeben, $A\equiv a, B\equiv b$ usw., so sind die Produkte beider Gruppen kongruent, $ABC\ \text{\itshape etc.}\equiv abc\ \text{\itshape etc.}$}

Nach dem vorigen Artikel ist $AB\equiv ab$ und aus demselben Grund $ABC\equiv abc$; auf dieselbe Weise können beliebig viele weitere Faktoren hinzukommen.

Nimmt man alle Zahlen $A, B, C$ usw. als gleich an und ebenso die entsprechenden Zahlen $a, b, c$ usw., so erhält man den Satz: \emph{Ist $A\equiv a$ und $k$ eine positive ganze Zahl, so ist $A^{k}\equiv a^{k}$.}

\Article{9}

\emph{Sei $\mathrm{X}$ eine algebraische Funktion der Unbestimmten $x$ von der Form}
\[
Ax^{a}+Bx^{b}+Cx^{c}+\text{\itshape etc.}
\]
\emph{wobei $A, B, C$ usw. beliebige ganze Zahlen und $a, b, c$ usw. nichtnegative ganze Zahlen bezeichnen. Gibt man dann der Unbestimmten $x$ nach irgendeinem Modul kongruente Werte, so sind auch die daraus entstehenden Werte der Funktion $\mathrm{X}$ kongruent.}

\SourceLeaf{17}
Seien $f, g$ kongruente Werte von $x$. Dann ist nach dem vorigen Artikel $f^{a}\equiv g^{a}$ und $Af^{a}\equiv Ag^{a}$, ebenso $Bf^{b}\equiv Bg^{b}$ usw. Daher
\[
Af^{a}+Bf^{b}+Cf^{c}+\text{etc.}\equiv Ag^{a}+Bg^{b}+Cg^{c}+\text{etc.}\quad\text{\itshape Q. E. D.}
\]

Es ist außerdem leicht zu sehen, wie sich dieser Satz auf Funktionen mehrerer Unbestimmter ausdehnen lässt.

\Article{10}

Setzt man also für $x$ alle aufeinanderfolgenden ganzen Zahlen ein und führt die Werte der Funktion $\mathrm{X}$ auf ihre kleinsten Reste zurück, so bilden diese eine Reihe, in der dieselben Glieder nach einem Abstand von $m$ Gliedern wiederkehren (wobei $m$ den Modul bezeichnet); die Reihe besteht also aus einer unendlich oft wiederholten \emph{Periode} von $m$ Gliedern. Sei zum Beispiel $\mathrm{X}=x^{3}-8x+6$ und $m=5$; dann ergeben für $x=0, 1, 2, 3$ usw. die Werte von $\mathrm{X}$ die kleinsten positiven Reste $1, 4, 3, 4, 3, 1, 4$ usw., wobei sich die ersten fünf $1, 4, 3, 4, 3$ unbegrenzt wiederholen. Setzt man die Reihe rückwärts fort, gibt man also $x$ negative Werte, so erscheint dieselbe Periode in umgekehrter Reihenfolge ihrer Glieder: daher können in der ganzen Reihe keine anderen Glieder vorkommen als die dieser Periode.

\Article{11}

In diesem Beispiel kann also $\mathrm{X}$ weder $\equiv 0$ noch $\equiv 2$ (mod. 5) werden, erst recht nicht $=0$ oder $=2$. Folglich lassen sich die Gleichungen $x^{3}-8x+6=0$ und $x^{3}-8x+4=0$ nicht durch ganze Zahlen und somit, wie bekannt, auch nicht durch rationale Zahlen lösen. Allgemein ist klar, dass die Gleichung $\mathrm{X}=0$, wenn $\mathrm{X}$ eine Funktion der Unbekannten $x$ von der Form
\[
x^{n}+Ax^{n-1}+Bx^{n-2}+\text{etc.}+N
\]
mit ganzen Zahlen $A, B, C$ usw. und einer positiven ganzen Zahl $n$ ist (auf diese Form lassen sich bekanntlich alle algebraischen Gleichungen bringen), keine rationale Wurzel hat, wenn sich die Kongruenz $\mathrm{X}\equiv 0$ nach irgendeinem Modul nicht erfüllen lässt. Dieses Kriterium, das sich uns hier von selbst angeboten hat, wird in Abschnitt VIII ausführlicher behandelt. Dieses Beispiel kann gewiss zumindest eine Vorstellung vom Nutzen dieser Untersuchungen geben.

\SourceLeaf{18}
\Needspace{5\baselineskip}
\begin{center}\emph{Einige Anwendungen.}\end{center}
\Article{12}

Auf den Sätzen dieses Kapitels beruhen mehrere Regeln, die man gewöhnlich in der Arithmetik lehrt, zum Beispiel die Regeln, mit denen man prüft, ob eine gegebene Zahl durch 9, 11 oder andere Zahlen teilbar ist. \emph{Nach dem Modul} 9 sind alle Potenzen der Zahl 10 zu eins kongruent: hat also die gegebene Zahl die Form $a+10b+100c+\text{etc.}$, so liefert sie nach dem Modul 9 denselben kleinsten Rest wie $a+b+c+\text{etc.}$ Addiert man also die einzelnen Ziffern einer in Dezimalschreibweise dargestellten Zahl unabhängig von ihrer Stelle, so liefern diese Summe und die gegebene Zahl dieselben kleinsten Reste. Die gegebene Zahl ist daher genau dann durch 9 teilbar, wenn die Summe durch 9 teilbar ist. Dasselbe gilt für den Teiler 3. Da \emph{nach dem Modul} 11 $100\equiv 1$ ist, gilt allgemein $10^{2k}\equiv 1$. $10^{2k+1}\equiv 10\equiv -1$, und eine Zahl von der Form $a+10b+100c+\text{etc.}$ liefert nach dem Modul 11 denselben kleinsten Rest wie $a-b+c$ usw.; daraus folgt sofort die bekannte Regel. Alle ähnlichen Regeln lassen sich aus demselben Grundsatz leicht ableiten.

Die vorigen Ergebnisse erklären ebenso die gewöhnlich empfohlenen Regeln zur Prüfung arithmetischer Rechnungen. Sollen nämlich aus gegebenen Zahlen durch Addition, Subtraktion, Multiplikation oder Potenzieren andere Zahlen abgeleitet werden, so ersetzt man die gegebenen Zahlen durch ihre kleinsten Reste nach einem beliebigen Modul (gewöhnlich 9 oder 11, weil sich die Reste nach diesen Moduln, wie wir eben gezeigt haben, in unserem Dezimalsystem so leicht finden lassen). Die so entstehenden Zahlen müssen zu den aus den gegebenen Zahlen abgeleiteten kongruent sein; trifft dies nicht zu, so hat sich ein Fehler in die Rechnung eingeschlichen.

Da diese und ähnliche Dinge aber hinreichend bekannt sind, wäre es überflüssig, länger dabei zu bleiben.

\par\bigskip\bigskip\BookRule{0.29\linewidth}

\clearpage
\pdfbookmark[0]{Zweiter Abschnitt: Artikel 13–44}{de-second_section_13_20}\hypertarget{de-second_section_13_20}{}\zlabel{de-second_section_13_20}
%% ---- begin sections/second_section_13_20.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{19}
\begin{center}
{\large\bfseries ZWEITER ABSCHNITT}\par\bigskip
{\small\bfseries ÜBER}\par\bigskip
{\large\bfseries KONGRUENZEN ERSTEN GRADES.}
\end{center}
\begin{center}\rule{0.09\linewidth}{0.3pt}\end{center}
\begin{center}\emph{Vorbereitende Sätze über Primzahlen, Faktoren usw.}\end{center}
\Article{13}
\textsc{Satz}. \emph{Das Produkt zweier positiver Zahlen, die kleiner als eine gegebene Primzahl sind, kann nicht durch diese Primzahl geteilt werden.}

Sei $p$ eine Primzahl und $a$ positiv und $<p$: Dann gibt es keine positive Zahl $b$, die kleiner als $p$ ist, sodass $ab\equiv 0\ (\mathrm{mod.}\ p)$ ist.

\emph{Beweis.} Wenn jemand dies bestreitet, nehmen wir an, es gebe Zahlen $b, c, d$ usw., alle $<p$, für die $ab\equiv 0$, $ac\equiv 0$, $ad\equiv 0$ usw. (mod. $p$) ist. Sei $b$ die kleinste von allen, sodass keine Zahl, die kleiner als $b$ ist, diese Eigenschaft hat. Offensichtlich ist $b>1$: Wäre nämlich $b=1$, so wäre $ab=a<p$ (\emph{nach Voraussetzung}) und damit nicht durch $p$ teilbar. Da $p$ eine Primzahl ist, kann es also nicht durch $b$ geteilt werden, sondern liegt zwischen den beiden benachbarten Vielfachen von $b$, $mb$ und $(m+1)b$. Sei $p-mb=b^{\prime}$; dann ist $b^{\prime}$ eine positive Zahl und $<b$. Da wir nun $ab\equiv 0\ (\mathrm{mod.}\ p)$ vorausgesetzt haben, gilt auch $mab\equiv 0$ (Art. 7); zieht man dies von $ap\equiv 0$ ab, so erhält man $a(p-mb)=ab^{\prime}\equiv 0$. Also muss $b^{\prime}$ zu den Zahlen $b, c, d$ usw. gehören, obwohl es kleiner als ihre kleinste, $b$, ist. \emph{Q.~E.~A.}

\Article{14}
\emph{Kann weder $a$ noch $b$ durch die Primzahl $p$ geteilt werden, so kann auch das Produkt $ab$ nicht durch $p$ geteilt werden.}

\SourceLeaf{20}
Seien die kleinsten positiven Reste der Zahlen $a, b$ nach dem Modul $p$ mit $\alpha, \beta$ bezeichnet; keiner von ihnen ist $0$ (\emph{nach Voraussetzung}). Wäre nun $ab\equiv 0$ (mod. $p$), so wäre wegen $ab\equiv\alpha\beta$ auch $\alpha\beta\equiv 0$, was mit dem vorigen Satz unvereinbar ist.

Einen Beweis dieses Satzes hat bereits Euklid gegeben, \emph{El.} VII. 32. Wir wollten ihn trotzdem nicht weglassen: zum einen, weil mehrere Neuere entweder vage Überlegungen als Beweis ausgegeben oder den Satz ganz übergangen haben; zum anderen, weil sich die Art der hier verwendeten Methode, die wir später zur Klärung viel verborgenerer Dinge benutzen werden, an einem einfacheren Fall leichter verstehen lässt.

\Article{15}
\emph{Kann keine der Zahlen $a, b, c, d$ usw. durch die Primzahl $p$ geteilt werden, so kann auch das Produkt $abcd$ usw. nicht durch $p$ geteilt werden.}

Nach dem vorigen Artikel ist $ab$ nicht durch $p$ teilbar; also auch nicht $abc$ und daher auch nicht $abcd$ usw.

\Article{16}
\textsc{Satz}. \emph{Jede zusammengesetzte Zahl lässt sich nur auf eine einzige Weise in Primfaktoren zerlegen.}

\emph{Beweis.} Dass sich jede zusammengesetzte Zahl in Primfaktoren zerlegen lässt, ist aus den Anfangsgründen bekannt; dass dies aber nicht auf mehrere verschiedene Weisen geschehen kann, wird meist zu Unrecht stillschweigend vorausgesetzt. Nehmen wir an, eine zusammengesetzte Zahl $A$, die $=a^\alpha b^\beta c^\gamma$ usw. ist, wobei $a, b, c$ usw. verschiedene Primzahlen bezeichnen, ließe sich noch auf eine andere Weise in Primfaktoren zerlegen. Zunächst ist klar, dass in diesem zweiten System von Faktoren keine anderen Primzahlen als $a, b, c$ usw. vorkommen können, weil keine andere Primzahl die aus diesen zusammengesetzte Zahl $A$ teilen kann. Ebenso darf in diesem zweiten System keine der Primzahlen $a, b, c$ usw. fehlen, da sie sonst $A$ nicht teilen würde (voriger Art.). Die beiden Zerlegungen können sich also nur dadurch unterscheiden, dass irgendeine Primzahl in der einen öfter vorkommt als in der anderen. Sei $p$ eine solche Primzahl, die in der einen Zerlegung $m$-mal und in der anderen $n$-mal vorkommt, und sei $m>n$: Nun werde der Faktor $p$ aus beiden Systemen $n$-mal entfernt, sodass er in dem einen noch $m-n$-mal vorkommt, aus dem anderen aber ganz verschwunden ist. Es gibt also zwei Zerlegungen der Zahl $\frac{A}{p^n}$ in Faktoren, von denen die eine den Faktor $p$ gar nicht, die andere aber $m-n$-mal enthält, entgegen dem eben Bewiesenen.

\SourceLeaf{21}
\Article{17}
Ist also eine zusammengesetzte Zahl $A$ das Produkt von $B, C, D$ usw., so können unter den Primfaktoren der Zahlen $B, C, D$ usw. offensichtlich keine anderen vorkommen als unter den Faktoren von $A$; und jeder dieser Faktoren muss in $B, C, D$ usw. zusammengenommen ebenso oft vorkommen wie in $A$. Daraus ergibt sich ein Kriterium dafür, ob eine Zahl $B$ eine andere Zahl $A$ teilt oder nicht. Sie tut dies, wenn $B$ weder andere Primfaktoren noch einen von ihnen öfter als $A$ enthält; ist eine dieser Bedingungen nicht erfüllt, so teilt $B$ die Zahl $A$ nicht.

Ist $A=a^\alpha b^\beta c^\gamma$ usw., wobei $a, b, c$ usw. wie oben verschiedene Primzahlen bezeichnen, so lässt sich daraus durch Abzählen der Kombinationen leicht ableiten, dass~$A$
\[
(\alpha+1)(\beta+1)(\gamma+1)\ \mathrm{etc.}
\]
verschiedene Teiler besitzt, einschließlich $1$ und $A$.

\Article{18}
Ist also $A=a^\alpha b^\beta c^\gamma$ usw., $K=k^\kappa l^\lambda m^{\mu}$ usw., und sind die Primzahlen $a, b, c$ usw., $k, l, m$ usw. alle verschieden, so haben $A$ und $K$ offensichtlich außer $1$ keinen gemeinsamen Teiler, sind also teilerfremd.

Sind mehrere Zahlen $A, B, C$ usw. gegeben, so wird ihr \emph{größter gemeinsamer Teiler} folgendermaßen bestimmt. Man zerlegt sie alle in ihre Primfaktoren und wählt darunter diejenigen aus, die allen Zahlen $A, B, C$ usw. gemeinsam sind (gibt es solche nicht, so gibt es keinen allen gemeinsamen Teiler). Dann notiert man, wie oft jeder dieser Primfaktoren in jeder der Zahlen $A, B, C$ usw. enthalten ist, also \emph{welchen Exponenten} jeder in den einzelnen Zahlen $A, B, C$ usw. hat. Schließlich gibt man jedem Primfaktor den kleinsten seiner Exponenten in $A, B, C$ usw. und bildet daraus das Produkt; dies ist der gesuchte gemeinsame Teiler.

Sucht man dagegen das \emph{kleinste gemeinsame Vielfache} der Zahlen $A, B, C$ usw., so geht man folgendermaßen vor. Man sammelt alle Primzahlen, die wenigstens eine der Zahlen $A, B, C$ usw. teilen, gibt jeder den größten ihrer Exponenten in den Zahlen $A, B, C$ usw. und bildet so das Produkt aus allen; dies ist das gesuchte Vielfache.

\emph{Beispiel.} Sei $A=504=2^3 3^2 7$; $B=2880=2^6 3^2 5$; $C=864=2^5 3^3$. Für den größten gemeinsamen Teiler hat man die Primfaktoren $2, 3$, denen die Exponenten $3, 2$ zu geben sind; es ergibt sich $=2^3 3^2=72$; das kleinste gemeinsame Vielfache ist dagegen $2^6 3^3 5.7=60480$.

\SourceLeaf{22}
Wegen ihrer Einfachheit lassen wir die Beweise weg. Wie diese Aufgaben zu lösen sind, wenn die Zerlegung der Zahlen $A, B, C$ usw. in Faktoren nicht gegeben ist, ist im Übrigen aus den Anfangsgründen bekannt.

\Article{19}
\emph{Sind die Zahlen $a, b, c$ usw. zu einer anderen Zahl $k$ teilerfremd, so ist auch ihr Produkt $abc$ usw. zu $k$ teilerfremd.}

Da nämlich keine der Zahlen $a, b, c$ usw. einen Primfaktor mit $k$ gemeinsam hat und das Produkt $abc$ usw. keine anderen Primfaktoren haben kann als die Faktoren einer der Zahlen $a, b, c$ usw., hat auch das Produkt $abc$ usw. keinen Primfaktor mit $k$ gemeinsam. Nach dem vorigen Artikel ist also $k$ zu $abc$ usw. teilerfremd.

\emph{Sind die Zahlen $a, b, c$ usw. paarweise teilerfremd und teilt jede eine andere Zahl $k$, so teilt auch ihr Produkt die Zahl $k$.}

Dies folgt ebenso leicht aus den Artikeln 17, 18. Sei nämlich ein beliebiger Primteiler des Produkts $abc$ usw. mit $p$ bezeichnet, der darin $\pi$-mal vorkomme; offensichtlich muss eine der Zahlen $a, b, c$ usw. denselben Teiler $\pi$-mal enthalten. Daher enthält auch $k$, das von dieser Zahl geteilt wird, $\pi$-mal den Teiler $p$. Ebenso verhält es sich mit den übrigen Teilern des Produkts $abc$ usw.

Daher gilt: \emph{Sind zwei Zahlen $m, n$ nach mehreren paarweise teilerfremden Moduln $a, b, c$ usw. kongruent, so sind sie auch nach deren Produkt kongruent.} Da nämlich $m-n$ durch jede der Zahlen $a, b, c$ usw. teilbar ist, lässt es sich auch durch ihr Produkt teilen.

Schließlich gilt: \emph{Ist $a$ zu $b$ teilerfremd und $ak$ durch $b$ teilbar, so ist auch $ak$ durch $b$ teilbar.} Denn da $ak$ sowohl durch $a$ als auch durch $b$ teilbar ist, lässt es sich auch durch $ab$ teilen; das heißt, $\frac{ak}{ab}=\frac{k}{b}$ ist ganzzahlig.

\Article{20}
\emph{Ist $A=a^\alpha b^\beta c^\gamma$ usw., wobei $a, b, c$ usw. verschiedene Primzahlen bezeichnen, irgendeine Potenz, etwa $=k^n$, so sind alle Exponenten $\alpha, \beta, \gamma$ usw. durch $n$ teilbar.}

Die Zahl $k$ enthält nämlich keine anderen Primfaktoren als $a, b, c$ usw. Enthält sie den Faktor $a$ genau $\alpha^{\prime}$-mal, so enthält $k^n$, also $A$, diesen Faktor $n\alpha^{\prime}$-mal; daher ist $n\alpha^{\prime}=\alpha$ und $\frac{\alpha}{n}$ ganzzahlig. Ebenso zeigt man, dass $\frac{\beta}{n}$ usw. ganzzahlig sind.

\clearpage
%% ---- begin sections/second_section_21_29.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{23}
\Article{21}

\emph{Sind $a, b, c$ usw. paarweise teilerfremd und ist ihr Produkt $abc$ usw. eine Potenz, etwa $=k^n$, so sind auch die einzelnen Zahlen $a, b, c$ usw. Potenzen derselben Art.}

Sei $a = l^\lambda m^\mu p^\pi$ usw., wobei $l, m, p$ usw. verschiedene Primzahlen bezeichnen. Nach \emph{Voraussetzung} ist keine davon ein Faktor von $b, c$ usw. Das Produkt $abc$ usw. enthält also den Faktor $l$ $\lambda$-mal, den Faktor $m$ $\mu$-mal usw. Nach dem \emph{vorigen Artikel} sind daher $\lambda, \mu, \pi$ usw. durch $n$ teilbar, und somit ist
\[
{}^{n}\!\surd a = l^{\frac{\lambda}{n}} \, m^{\frac{\mu}{n}} \, p^{\frac{\pi}{n}} \text{ usw.}
\]
eine ganze Zahl. Dasselbe gilt für die übrigen Zahlen $b, c$ usw.

Diese Tatsachen über Primzahlen mussten vorausgeschickt werden; nun wenden wir uns den Dingen zu, die unmittelbarer mit unserem Ziel zusammenhängen.

\Article{22}

\emph{Sind die Zahlen $a, b$, die beide durch eine Zahl $k$ teilbar sind, nach einem Modul $m$, der zu $k$ teilerfremd ist, kongruent, so sind auch $\frac{a}{k}$ und $\frac{b}{k}$ nach demselben Modul kongruent.}

Denn $a-b$ ist offenbar durch $k$ und ebenso durch $m$ teilbar (\emph{nach Voraussetzung}). Nach \emph{Artikel 19} ist also $\frac{a-b}{k}$ durch $m$ teilbar, das heißt $\frac{a}{k} \equiv \frac{b}{k}$ (mod. $m$).

Haben dagegen $m$ und $k$ bei sonst gleichen Voraussetzungen den größten gemeinsamen Teiler $e$, so ist $\frac{a}{k} \equiv \frac{b}{k}$ (mod. $\frac{m}{e}$). Denn $\frac{k}{e}$ und $\frac{m}{e}$ sind teilerfremd. Nun ist $a-b$ sowohl durch $k$ als auch durch $m$ teilbar, also auch $\frac{a-b}{e}$ sowohl durch $\frac{k}{e}$ als auch durch $\frac{m}{e}$ und damit durch $\frac{km}{ee}$. Das heißt, $\frac{a-b}{k}$ ist durch $\frac{m}{e}$ teilbar, oder $\frac{a}{k} \equiv \frac{b}{k}$ (mod. $\frac{m}{e}$).

\Article{23}

\emph{Ist $a$ zu $m$ teilerfremd und sind $e, f$ nach dem Modul $m$ inkongruent, so sind auch $ae, af$ nach $m$ inkongruent.}

Dies ist lediglich die Umkehrung des Satzes im vorigen Artikel.

Daraus folgt: Multipliziert man $a$ mit allen ganzen Zahlen von $0$ bis $m-1$ und führt die Produkte auf ihre kleinsten Reste nach dem Modul $m$ zurück, so sind diese Reste alle verschieden. Keiner dieser Reste ist $> m$, und ihre Anzahl beträgt $m$; ebenso viele Zahlen gibt es von $0$ bis $m-1$. Daher kann keine dieser Zahlen unter den Resten fehlen.

\SourceLeaf{24}
\Article{24}

\emph{Der Ausdruck $ax+b$}, in dem $a, b$ gegebene Zahlen und $x$ eine unbestimmte oder veränderliche Zahl bezeichnen, \emph{kann nach einem Modul $m$, der zu $a$ teilerfremd ist, jeder gegebenen Zahl kongruent gemacht werden.}

Sei $c$ die Zahl, zu der der Ausdruck kongruent sein soll, und sei der kleinste positive Rest von $c-b$ nach dem Modul $m$ gleich $e$. Nach dem vorigen Artikel gibt es notwendig einen Wert von $x < m$, für den der kleinste Rest des Produkts $ax$ nach dem Modul $m$ gleich $e$ wird. Sei $v$ dieser Wert. Dann ist $av \equiv e \equiv c-b$, also $av+b \equiv c$ (mod. $m$). \emph{Q. E. F.}

\Article{25}

Einen Ausdruck, der zwei Größen als kongruent angibt, nennen wir in Anlehnung an Gleichungen eine \emph{Kongruenz}. Enthält er eine Unbekannte, so heißt die Kongruenz \emph{gelöst}, wenn ein Wert der Unbekannten gefunden ist, der die Kongruenz erfüllt (eine \emph{Wurzel}). Damit ist auch klar, was eine \emph{lösbare Kongruenz und eine unlösbare Kongruenz} ist. Schließlich sieht man leicht, dass hier ähnliche Unterscheidungen wie bei Gleichungen möglich sind. Beispiele \emph{transzendenter} Kongruenzen werden später vorkommen. \emph{Algebraische} Kongruenzen werden nach dem höchsten Exponenten der Unbekannten in solche ersten, zweiten und höheren \emph{Grades} eingeteilt. Ebenso können mehrere Kongruenzen mit mehreren Unbekannten vorliegen, deren \emph{Elimination} zu untersuchen ist.

\Needspace{6\baselineskip}
\begin{center}
\emph{Lösung der Kongruenzen ersten Grades.}
\end{center}

\Article{26}

Nach Artikel 24 ist also die Kongruenz ersten Grades $ax+b \equiv c$ stets lösbar, wenn der Modul zu $a$ teilerfremd ist. Ist $v$ ein geeigneter Wert von $x$, also eine Wurzel der Kongruenz, so sind offenbar auch alle Zahlen Wurzeln, die zu $v$ nach dem Modul der gegebenen Kongruenz kongruent sind (Artikel 9). Ebenso leicht sieht man, dass alle Wurzeln zu $v$ kongruent sein müssen: Ist $t$ eine weitere Wurzel, so ist $av+b \equiv at+b$, also $av \equiv at$ und damit $v \equiv t$ (Artikel 22). Folglich gibt die Kongruenz $x \equiv v$ (mod. $m$) die vollständige Lösung der Kongruenz $ax+b \equiv c$ an.

Da Lösungen einer Kongruenz durch kongruente Werte von $x$ unmittelbar auf der Hand liegen und kongruente Zahlen in dieser Hinsicht als gleichwertig anzusehen sind, zählen wir solche Lösungen als ein und dieselbe. Da nun
\SourceLeaf{25}
unsere Kongruenz $ax+b \equiv c$ keine anderen Lösungen zulässt, sagen wir, sie sei nur auf eine Weise lösbar oder habe nur eine Wurzel. \emph{Zum Beispiel} lässt die Kongruenz $6x+5 \equiv 13$ (mod. $11$) nur solche Wurzeln zu, die $\equiv 5$ (mod. $11$) sind. Bei Kongruenzen höheren Grades ist dies anders, ebenso bei Kongruenzen ersten Grades, wenn die Unbekannte mit einer Zahl multipliziert wird, zu der der Modul nicht teilerfremd ist.

\Needspace{25\baselineskip}
\Article{27}

Es bleibt noch etwas darüber zu sagen, wie man die Lösung einer solchen Kongruenz findet. Zunächst hängt eine Kongruenz der Form $ax+t \equiv u$, deren Modul wir als teilerfremd zu $a$ voraussetzen, von der Kongruenz $ax \equiv \pm 1$ ab: Erfüllt $x \equiv r$ die letztere, so erfüllt $x \equiv \pm(u-t)r$ die erstere. Die Kongruenz $ax \equiv \pm 1$, deren Modul wir mit $b$ bezeichnen, ist gleichwertig mit der unbestimmten Gleichung $ax = by \pm 1$. Wie man diese löst, ist inzwischen gut bekannt; daher genügt es, hier den Rechenalgorithmus anzugeben.

Hängen die Größen $A, B, C, D, E$ usw. von $\alpha, \beta, \gamma, \delta$ usw. durch die Beziehungen
\[
A = \alpha, \quad B = \beta A + 1, \quad C = \gamma B + A, \quad D = \delta C + B, \quad
E = \varepsilon D + C \text{ usw.}
\]
ab, so bezeichnen wir sie der Kürze halber folgendermaßen:
\begingroup
\renewcommand{\thefootnote}{*)}
\[
A = [\alpha], \quad B = [\alpha, \beta], \quad C = [\alpha, \beta, \gamma], \quad
D = [\alpha, \beta, \gamma, \delta] \text{ usw.}\footnotemark.
\]
\footnotetext{
Diese Beziehung lässt sich viel allgemeiner betrachten; vielleicht werden wir dies bei einer anderen Gelegenheit aufgreifen. Hier fügen wir nur zwei Sätze hinzu, die bei der vorliegenden Untersuchung nützlich sind:

\[1^{\mathrm{o}}.\quad [\alpha,\beta,\gamma\mathinner{\ldotp\ldotp\ldotp\ldotp} \lambda,\mu].[\beta,\gamma\mathinner{\ldotp\ldotp\ldotp\ldotp} \lambda] -
[\alpha,\beta,\gamma\ldots \lambda][\beta,\gamma\ldots \lambda,\mu] = \pm 1,\]
Dabei ist das obere Zeichen zu nehmen, wenn die Anzahl der Zahlen $\alpha,\beta,\gamma\ldots \lambda,\mu$ gerade ist, das untere, wenn sie ungerade ist.

$2^{\mathrm{o}}$. Die Reihenfolge der Zahlen $\alpha,\beta,\gamma$ usw. kann umgekehrt werden:
\[
[\alpha,\beta,\gamma\ldots \lambda,\mu]=[\mu,\lambda\mathinner{\ldotp\ldotp\ldotp\ldotp}\gamma,\beta,\alpha].
\]

Die Beweise, die nicht schwierig sind, lassen wir hier weg.
}
\endgroup
Gegeben sei nun die unbestimmte Gleichung $ax = by \pm 1$, in der $a, b$ positiv sind. Wir dürfen annehmen, dass $a$ nicht $< b$ ist. Nach dem bekannten Algorithmus zur Bestimmung des größten gemeinsamen Teilers zweier Zahlen bilden wir durch gewöhnliche Division die Gleichungen
\[
a = \alpha b + c, \quad b = \beta c + d, \quad c = \gamma d + e \text{ usw.}
\]
Dabei sind $\alpha, \beta, \gamma$ usw. sowie $c, d, e$ usw. positive ganze Zahlen, und $b, c, d, e$ nehmen fortlaufend ab, bis wir zu $m = \mu n + 1$ gelangen,
\SourceLeaf{26}
was bekanntlich schließlich eintreten muss. Es ist also
\[
a=[n,\mu,\mathinner{\ldotp\ldotp\ldotp\ldotp} \gamma,\beta,\alpha], \quad b=[n,\mu\mathinner{\ldotp\ldotp\ldotp\ldotp} \gamma,\beta]
\]
Setzen wir nun
\[
x=[\mu,\mathinner{\ldotp\ldotp\ldotp\ldotp} \gamma,\beta], \quad y=[\mu,\mathinner{\ldotp\ldotp\ldotp\ldotp} \gamma,\beta,\alpha]
\]
so ist $ax=by+1$, wenn die Anzahl der Zahlen $\alpha,\beta,\gamma\mathinner{\ldotp\ldotp\ldotp\ldotp} \mu,n$ gerade ist, und $ax=by-1$, wenn sie ungerade ist. \emph{Q. E. F.}

\Article{28}

Der berühmte Euler gab zuerst die allgemeine Lösung solcher unbestimmten Gleichungen an, in \emph{Comment. Petrop. T.} VII, \emph{S.} 46. Seine Methode besteht darin, andere Unbekannte an die Stelle von $x, y$ zu setzen, und ist inzwischen gut bekannt. Der berühmte La Grange ging etwas anders vor. Aus der Theorie der Kettenbrüche folgt nämlich: Verwandelt man den Bruch $\frac{b}{a}$ in den Kettenbruch
\[
\cfrac{1}{\alpha + \cfrac{1}{\beta + \cfrac{1}{\gamma + \text{usw.} + \cfrac{1}{\mu + \frac{x}{n}}}}}
\]
und wandelt diesen nach Weglassen seines letzten Teils $\frac{x}{n}$ wieder in einen gewöhnlichen Bruch $\frac{x}{y}$ um, so ist $ax=by\pm1$, sofern $a$ zu $b$ teilerfremd ist. Beide Methoden führen zum selben Algorithmus. La Granges Untersuchungen finden sich in \emph{Hist. de l'Ac. de Berlin Année} 1767, \emph{S.} 175, und zusammen mit weiteren Untersuchungen in den \emph{Zusätzen zur französischen Übersetzung von Eulers Algebra}.

\Article{29}

Die Kongruenz $ax+t \equiv u$, deren Modul nicht zu $a$ teilerfremd ist, lässt sich leicht auf den vorigen Fall zurückführen. Sei $m$ der Modul und der größte gemeinsame Teiler von $a, m$ gleich $\delta$. Zunächst erfüllt offenbar jeder Wert von $x$, der die Kongruenz nach dem Modul $m$ erfüllt, sie auch nach dem Modul $\delta$ (Artikel 5). Es ist aber stets $ax \equiv 0$ (mod. $\delta$), da $\delta$ ein Teiler von $a$ ist. Die gegebene Kongruenz ist daher unlösbar, wenn nicht $t \equiv u$ (mod. $\delta$), das heißt, wenn $t-u$ nicht durch $\delta$ teilbar ist.

\SourceLeaf{27}
Setzen wir also $a = \delta e$, $m = \delta f$, $t - u = \delta k$, so ist $e$ zu $f$ teilerfremd. Dann ist die gegebene Kongruenz $\delta e x + \delta k \equiv 0 \ (\mathrm{mod.}\ \delta f)$ gleichwertig mit $ex + k \equiv 0 \ (\mathrm{mod.}\ f)$. Das heißt, jeder Wert von $x$, der die letztere erfüllt, erfüllt auch die erstere, und umgekehrt. Denn $ex+k$ ist offenbar durch $f$ teilbar, wenn $\delta e x + \delta k$ durch $\delta f$ teilbar ist, und umgekehrt. Wie man die Kongruenz $ex+k\equiv 0\ (\mathrm{mod.}\ f)$ löst, haben wir oben gezeigt. Daraus folgt zugleich: Ist $v$ einer der Werte von $x$, so gibt $x \equiv v \ (\mathrm{mod.}\ f)$ die vollständige Lösung der gegebenen Kongruenz an.

\clearpage
%% ---- begin sections/second_section_30_37.tex (inlined; the line after its last line continues the line that input it)
\enlargethispage{2pt}
\Article{30}

Bei einem zusammengesetzten Modul ist manchmal die folgende Me\-tho\-de vor\-zu\-zie\-hen.

Der Modul sei $=mn$ und die gegebene Kongruenz $ax\equiv b$. Man löse diese zunächst nach dem Modul $m$ und nehme an, dass sie für $x\equiv v \ (\mathrm{mod.}\ \frac{m}{\delta})$ erfüllt ist, wobei $\delta$ den größten gemeinsamen Teiler von $m,a$ bezeichnet. Jeder Wert von $x$, der die Kongruenz $ax\equiv b$ nach dem Modul $mn$ erfüllt, erfüllt sie offenbar auch nach dem Modul $m$ und hat daher die Form $v+\frac{m}{\delta}x^{\prime}$, wobei $x^{\prime}$ eine unbestimmte Zahl bezeichnet. Umgekehrt erfüllen aber nicht alle Zahlen der Form $v+\frac{m}{\delta}x^{\prime}$ die Kongruenz nach dem Modul $mn$. Wie $x^{\prime}$ zu bestimmen ist, damit $v+\frac{m}{\delta}x^{\prime}$ eine Wurzel der Kongruenz $ax\equiv b \ (\mathrm{mod.}\ mn)$ wird, ergibt sich aus der Lösung der Kongruenz $\frac{am}{\delta}x^{\prime}+av\equiv b\ (\mathrm{mod.}\ mn)$, die mit $\frac{a}{\delta}x^{\prime}\equiv\frac{b-av}{m}\ (\mathrm{mod.}\ n)$ gleichwertig ist. Somit lässt sich die Lösung jeder Kongruenz ersten Grades nach dem Modul $mn$ auf die Lösung zweier Kongruenzen nach den Moduln $m$ und $n$ zurückführen. Ist $n$ wiederum ein Produkt zweier Faktoren, so hängt die Lösung der Kongruenz nach dem Modul $n$ ebenso von der Lösung zweier Kongruenzen ab, deren Moduln diese Faktoren sind. Allgemein hängt die Lösung einer Kongruenz nach einem beliebigen zusammengesetzten Modul von der Lösung anderer Kongruenzen ab, deren Moduln Faktoren dieser Zahl sind. Diese können, wenn es zweckmäßig erscheint, stets als Primzahlen gewählt werden.

\emph{Beispiel.} Gegeben sei die Kongruenz $19x\equiv 1 \ (\mathrm{mod.}\ 140)$. Man löse sie zunächst nach dem Modul $2$ und erhält $x\equiv 1\ (\mathrm{mod.}\ 2)$. Setzt man $x=1+2x^{\prime}$, so wird $38x^{\prime}\equiv -18\ (\mathrm{mod.}\ 140)$, womit $19x^{\prime}\equiv -9\ (\mathrm{mod.}\ 70)$ gleichwertig ist. Löst man diese
\SourceLeaf{28}
wiederum nach dem Modul $2$, so ergibt sich $x^{\prime}\equiv 1\ (\mathrm{mod.}\ 2)$. Mit $x^{\prime}=1+2x^{\prime\prime}$ erhält man $38x^{\prime\prime}\equiv -28\ (\mathrm{mod.}\ 70)$ oder $19x^{\prime\prime}\equiv -14\ (\mathrm{mod.}\ 35)$. Die Lösung nach $5$ ergibt $x^{\prime\prime}\equiv 4\ (\mathrm{mod.}\ 5)$, und mit $x^{\prime\prime}=4+5x^{\prime\prime\prime}$ folgt $95x^{\prime\prime\prime}\equiv -90\ (\mathrm{mod.}\ 35)$ oder $19x^{\prime\prime\prime}\equiv -18\ (\mathrm{mod.}\ 7)$. Daraus folgt schließlich $x^{\prime\prime\prime}\equiv 2\ (\mathrm{mod.}\ 7)$, und setzt man $x^{\prime\prime\prime}=2+7x^{\prime\prime\prime\prime}$, so ergibt sich $x=59+140x^{\prime\prime\prime\prime}$. Daher ist $x\equiv 59\ (\mathrm{mod.}\ 140)$ die vollständige Lösung der gegebenen Kongruenz.

\Article{31}

So wie die Wurzel der Gleichung $ax=b$ durch $\frac{b}{a}$ ausgedrückt wird, bezeichnen wir auch jede Wurzel der Kongruenz $ax\equiv b$ durch $\frac{b}{a}$ und fügen zur Unterscheidung den Modul der Kongruenz hinzu. Zum Beispiel bezeichnet $\frac{19}{17}\ (\mathrm{mod.}\ 12)$ jede Zahl, die $\equiv 11\ (\mathrm{mod.}\ 12)$ ist\begingroup\renewcommand{\thefootnote}{*)}\footnote{was entsprechend durch $\frac{11}{1}\ (\mathrm{mod.}\ 12)$ bezeichnet werden kann.}\endgroup. Aus dem Vorhergehenden folgt allgemein, dass $\frac{a}{b}\ (\mathrm{mod.}\ c)$ nichts Wirkliches bezeichnet (oder, wenn man will, etwas Imaginäres), wenn $a,c$ einen gemeinsamen Teiler haben, der $b$ nicht teilt. Außer in diesem Fall hat der Ausdruck $\frac{b}{a}\ (\mathrm{mod.}\ c)$ stets wirkliche Werte, und zwar unendlich viele. Diese sind alle nach $c$ kongruent, wenn $a$ zu $c$ teilerfremd ist, oder nach $\frac{c}{\delta}$, wenn $\delta$ der größte gemeinsame Teiler von $c,a$ ist.

Für diese Ausdrücke gelten fast dieselben Rechenregeln wie für gewöhnliche Brüche. Wir geben hier einige Eigenschaften an, die sich leicht aus dem Vorhergehenden ableiten lassen.

\hangindent=1.7em\hangafter=1
1.\quad Ist nach dem Modul $c$ sowohl $a\equiv\alpha$ als auch $b\equiv\beta$, so sind die Ausdrücke $\frac{a}{b}\ (\mathrm{mod.}\ c)$ und $\frac{\alpha}{\beta}\ (\mathrm{mod.}\ c)$ gleichwertig.

\hangindent=1.7em\hangafter=1
2.\quad $\frac{a\delta}{b\delta}\ (\mathrm{mod.}\ c\delta)$ und $\frac{a}{b}\ (\mathrm{mod.}\ c)$ sind gleichwertig.

\hangindent=1.7em\hangafter=1
3.\quad $\frac{ak}{bk}\ (\mathrm{mod.}\ c)$ und $\frac{a}{b}\ (\mathrm{mod.}\ c)$ sind gleichwertig, wenn $k$ zu $c$ teilerfremd ist.

Viele weitere ähnliche Sätze ließen sich anführen. Da sie aber keine Schwierigkeiten bereiten und für das Folgende nicht besonders nötig sind, gehen wir zu anderem über.

\Needspace{6\baselineskip}
\begin{center}\small\emph{Bestimmung einer Zahl mit gegebenen Resten nach gegebenen Moduln.}\end{center}

\Article{32}

Die Aufgabe, \emph{alle Zahlen zu finden, die nach beliebig vielen gegebenen Moduln gegebene Reste ergeben}, wird im Folgenden sehr nützlich sein und lässt sich aus dem Vorhergehenden leicht lösen. Zunächst seien zwei Moduln $A,B$ gegeben, nach denen die gesuchte Zahl
\SourceLeaf{29}
$z$ zu den Zahlen $a,b$ jeweils kongruent sein soll. Alle Werte von $z$ haben also die Form $Ax+a$, wobei $x$ unbestimmt ist, aber $Ax+a\equiv b\ (\mathrm{mod.}\ B)$ erfüllen muss. Ist nun der größte gemeinsame Teiler von $A,B$ gleich $\delta$, so hat die vollständige Lösung dieser Kongruenz die Form $x\equiv v\ (\mathrm{mod.}\ \frac{B}{\delta})$ oder, gleichbedeutend, $x=v+\frac{kB}{\delta}$, wobei $k$ eine beliebige ganze Zahl bezeichnet. Die Formel $Av+a+\frac{kAB}{\delta}$ umfasst somit alle Werte von $z$, das heißt, $z\equiv Av+a\ (\mathrm{mod.}\ \frac{AB}{\delta})$ ist die vollständige Lösung der Aufgabe. Kommt zu den Moduln $A,B$ ein dritter, $C$, hinzu, nach dem die gesuchte Zahl $z$ $\equiv c$ sein soll, so geht man offenbar genauso vor, da die ersten beiden Bedingungen bereits zu einer einzigen zusammengefasst sind. Ist nämlich der größte gemeinsame Teiler von $\frac{AB}{\delta}.$ und $C$ gleich $=\varepsilon$ und die Lösung der Kongruenz $\frac{AB}{\delta}x+Av+a\equiv c\ (\mathrm{mod.}\ C)$ durch $x\equiv w\ (\mathrm{mod.}\ \frac{C}{\varepsilon})$ gegeben, so ist die Aufgabe durch die Kongruenz $z\equiv\frac{ABw}{\delta}+Av+a\ (\mathrm{mod.}\ \frac{ABC}{\delta\varepsilon})$ vollständig gelöst. Ebenso verfährt man bei beliebig vielen Moduln. Dabei sind $\frac{AB}{\delta}$, $\frac{ABC}{\delta\varepsilon}$ die kleinsten gemeinsamen Vielfachen von $A,B$ beziehungsweise $A,B,C$. Für beliebig viele Moduln $A,B,C$ usw., deren kleinstes gemeinsames Vielfaches $M$ ist, hat daher die vollständige Lösung die Form $z\equiv r\ (\mathrm{mod.}\ M)$. Ist eine der Hilfskongruenzen unlösbar, so muss man schließen, dass die Aufgabe unmöglich ist. Das kann offenbar nicht vorkommen, wenn alle Zahlen $A,B,C$ usw. paarweise teilerfremd sind.

\emph{Beispiel.} Die Zahlen $A,B,C$ und $a,b,c$ seien $504,35,16$ beziehungsweise $17,-4,33$. Dann sind die beiden Bedingungen, dass $z$ $\equiv 17\ (\mathrm{mod.}\ 504)$ und $\equiv -4\ (\mathrm{mod.}\ 35)$ sei, mit der einzigen Bedingung gleichwertig, dass es $\equiv 521\ \mathrm{mod.}\ 2520)$ sei. Zusammen mit $z\equiv 33\ (\mathrm{mod.}\ 16)$ ergibt dies $z\equiv 3041\ (\mathrm{mod.}\ 5040)$.

\Article{33}

Sind die Zahlen $A,B,C$ usw. paarweise teilerfremd, so ist bekanntlich ihr Produkt das kleinste gemeinsame Vielfache aller dieser Zahlen. In diesem Fall sind alle Kongruenzen $z\equiv a\ (\mathrm{mod.}\ A)$, $z\equiv b\ (\mathrm{mod.}\ B)$ usw. offenbar mit der einzigen Kongruenz $z\equiv r\ (\mathrm{mod.}\ R)$ gleichwertig, wobei $R$ das Produkt von $A,B,C$ usw. bezeichnet. Umgekehrt lässt sich daher die einzige Bedingung $z\equiv r\ (\mathrm{mod.}\ R)$ in mehrere zerlegen. Wird $R$ auf irgendeine Weise in paarweise teilerfremde Faktoren $A,B,C$ usw. zerlegt, so erfüllen die Bedingungen $z\equiv r\ (\mathrm{mod.}\ A)$, $z\equiv r\ (\mathrm{mod.}\ B)$, $z\equiv r\ (\mathrm{mod.}\ C)$ usw. die Anforderung vollständig. Diese Bemerkung eröffnet uns einen Weg,
\SourceLeaf{30}
nicht nur eine etwaige Unmöglichkeit der gegebenen Bedingungen sofort zu erkennen, sondern auch die Rechnung bequemer und übersichtlicher durchzuführen.

\Article{34}

Wie oben seien die Bedingungen $z\equiv a\ (\mathrm{mod.}\ A)$, $z\equiv b\ (\mathrm{mod.}\ B)$, $z\equiv c\ (\mathrm{mod.}\ C)$ gegeben. Man zerlege jeden Modul in paarweise teilerfremde Faktoren, $A$ in $A^{\prime}A^{\prime\prime}A^{\prime\prime\prime}$ usw., $B$ in $B^{\prime}B^{\prime\prime}B^{\prime\prime\prime}$ usw., und zwar so, dass die Zahlen $A^{\prime},A^{\prime\prime}$ usw., $B^{\prime},B^{\prime\prime}$ usw. Primzahlen oder Primzahlpotenzen sind. Ist eine der Zahlen $A,B,C$ usw. bereits eine Primzahl oder Primzahlpotenz, so ist für sie keine Zerlegung nötig. Aus dem Vorhergehenden folgt, dass man die gegebenen Bedingungen durch $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$, $z\equiv a\ (\mathrm{mod.}\ A^{\prime\prime})$, $z\equiv a\ (\mathrm{mod.}\ A^{\prime\prime\prime})$ usw., $z\equiv b\ (\mathrm{mod.}\ B^{\prime})$, $z\equiv b\ (\mathrm{mod.}\ B^{\prime\prime})$ usw. ersetzen kann. Sind nun nicht alle Zahlen $A,B,C$ usw. paarweise teilerfremd, ist etwa $A$ zu $B$ nicht teilerfremd, so können offenbar die Primteiler von $A,B$ nicht alle verschieden sein. Unter den Faktoren $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ usw. muss mindestens einer unter $B^{\prime},B^{\prime\prime},B^{\prime\prime\prime}$ usw. entweder einen gleichen Faktor, ein Vielfaches oder einen Teiler haben. Ist \emph{erstens} $A^{\prime}=B^{\prime}$, so müssen die Bedingungen $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$, $z\equiv b\ (\mathrm{mod.}\ B^{\prime})$ identisch sein, das heißt, es muss $a\equiv b\ (\mathrm{mod.}\ A^{\prime}\ \text{oder}\ B^{\prime})$ gelten. Dann kann eine der beiden wegfallen. Gilt dagegen nicht $a\equiv b\ (\mathrm{mod.}\ A^{\prime})$, so ist die Aufgabe unmöglich. Ist \emph{zweitens} $B^{\prime}$ ein Vielfaches von $A^{\prime}$, so muss die Bedingung $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$ in $z\equiv b\ (\mathrm{mod.}\ B^{\prime})$ enthalten sein. Das heißt, die aus der letzteren folgende Bedingung $z\equiv b\ (\mathrm{mod.}\ A^{\prime})$ muss mit der ersteren identisch sein. Also kann die Bedingung $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$ wegfallen, sofern sie der anderen nicht widerspricht; andernfalls ist die Aufgabe unmöglich. Sind so alle überflüssigen Bedingungen entfernt, so sind offenbar alle verbleibenden Moduln unter $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ usw., $B^{\prime},B^{\prime\prime},B^{\prime\prime\prime}$ usw. paarweise teilerfremd. Dann ist die Aufgabe sicher möglich, und wir können nach den zuvor gegebenen Regeln vorgehen.

\Article{35}

\emph{Beispiel.} Soll wie oben $z\equiv 17\ (\mathrm{mod.}\ 504)$, $\equiv -4\ (\mathrm{mod.}\ 35)$ und $\equiv 33\ (\mathrm{mod.}\ 16)$ gelten, so lassen sich diese Bedingungen in $z\equiv 17\ (\mathrm{mod.}\ 8)$, $\equiv 17\ (\mathrm{mod.}\ 9)$, $\equiv 17\ (\mathrm{mod.}\ 7)$, $\equiv -4\ (\mathrm{mod.}\ 5)$, $\equiv -4\ (\mathrm{mod.}\ 7)$, $\equiv 33\ (\mathrm{mod.}\ 16)$ zerlegen. Davon können die Bedingungen $z\equiv 17\ (\mathrm{mod.}\ 8)$, $z\equiv 17\ (\mathrm{mod.}\ 7)$ wegfallen, da die erstere in $z\equiv 33\ (\mathrm{mod.}\ 16)$ enthalten und die letztere mit $z\equiv -4\ (\mathrm{mod.}\ 7)$ identisch ist. Es bleiben also

\SourceLeaf{31}\[
z\equiv\left\{\begin{array}{rl}
17 & (\mathrm{mod.}\ 9)\\
-4 & (\mathrm{mod.}\ 5)\\
-4 & (\mathrm{mod.}\ 7)\\
33 & (\mathrm{mod.}\ 16)
\end{array}\right.
\quad\text{daraus folgt}\quad z\equiv 3041\ (\mathrm{mod.}\ 5040).
\]

Meist ist es bequemer, diejenigen verbleibenden Bedingungen, die aus ein und derselben Bedingung hervorgegangen sind, jeweils wieder zusammenzufassen, da dies leicht möglich ist. Sind \emph{zum Beispiel} von den Bedingungen $z\equiv a\ (\mathrm{mod.}\ A^{\prime})$, $z\equiv a\ (\mathrm{mod.}\ A^{\prime\prime})$ usw. einige weggefallen, so erhält man aus den übrigen die Bedingung $z\equiv a$ nach dem Modul, der das Produkt aller verbleibenden Moduln unter $A^{\prime},A^{\prime\prime},A^{\prime\prime\prime}$ usw. ist. So ergibt sich in unserem Beispiel aus $z\equiv -4\ (\mathrm{mod.}\ 5)$, $z\equiv -4\ (\mathrm{mod.}\ 7)$ von selbst wieder die ursprüngliche Bedingung $z\equiv -4\ (\mathrm{mod.}\ 35)$. Daraus folgt auch, dass es für die Kürze der Rechnung nicht ganz gleichgültig ist, welche der überflüssigen Bedingungen wegfallen. Diese und andere praktische Verfahren, die man durch Übung viel leichter als durch Regeln lernt, hier darzustellen, ist aber nicht unsere Absicht.

\Article{36}

Sind alle Moduln $A,B,C,D$ usw. paarweise teilerfremd, so ist häufig die folgende Methode vorzuziehen. Man bestimme eine Zahl $\alpha$, die nach $A$ der Eins, nach dem Produkt der übrigen Moduln aber der Null kongruent ist. Oder es sei $\alpha$ ein beliebiger Wert (meist nimmt man am besten den \emph{kleinsten}) des Ausdrucks $\frac{1}{BCD\ \mathrm{usw.}}\ (\mathrm{mod.}\ A)$, multipliziert mit $BCD$ usw. (siehe Artikel 32). Ebenso sei $\beta\equiv 1\ (\mathrm{mod.}\ B)$ und $\equiv 0\ (\mathrm{mod.}\ ACD\ \mathrm{usw.})$, $\gamma\equiv 1\ (\mathrm{mod.}\ C)$ und $\equiv 0\ (\mathrm{mod.}\ ABD\ \mathrm{usw.})$ usw. Wird dann eine Zahl $z$ gesucht, die nach den Moduln $A,B,C,D$ usw. zu den Zahlen $a,b,c,d$ usw. jeweils kongruent ist, so kann man setzen:

\[
z\equiv\alpha a+\beta b+\gamma c+\delta d\ \mathrm{usw.}\ (\mathrm{mod.}\ ABCD\ \mathrm{usw.}).
\]

Denn offenbar ist $\alpha a\equiv a\ (\mathrm{mod.}\ A.)$, während die übrigen Glieder $\beta b,\gamma c$ usw. alle $\equiv 0\ (\mathrm{mod.}\ A)$ sind; also ist $z\equiv a\ (\mathrm{mod.}\ A)$. Der Beweis für die übrigen Moduln verläuft ebenso. Diese Lösung ist der früheren vorzuziehen, wenn mehrere solche Aufgaben zu lösen sind, bei denen die Moduln $A,B,C$ usw. ihre Werte behalten. Dann haben nämlich die Zahlen $\alpha,\beta,\gamma$ usw. konstante Werte. Dies ist bei der Aufgabe der Zeitrechnung der Fall, das Jahr innerhalb der Julianischen Periode zu finden, dessen Indiktion, Goldene Zahl und Sonnenzirkel gegeben sind. Hier ist $A=15$, $B=19$, $C=28$. Da
\SourceLeaf{32}
der Wert des Ausdrucks $\frac{1}{19.28}\ (\mathrm{mod.}\ 15)$ oder $\frac{1}{532}\ (\mathrm{mod.}\ 15)$ gleich $13$ ist, ist $\alpha=6916$. Ebenso findet man für $\beta$ den Wert $4200$ und für $\gamma$ den Wert $4845$. Die gesuchte Zahl ist also der kleinste Rest von $6916a+4200b+4845c$, wobei $a$ die Indiktion, $b$ die Goldene Zahl und $c$ den Sonnenzirkel bezeichnet.

\Needspace{6\baselineskip}
\begin{center}\emph{Lineare Kongruenzen mit mehreren Unbekannten.}\end{center}

\Article{37}

Dies möge über Kongruenzen ersten Grades mit einer einzigen Unbekannten genügen. Es bleiben noch die Kongruenzen zu behandeln, in denen mehrere Unbekannte vorkommen. Eine Darstellung aller Einzelheiten mit voller Strenge würde jedoch viel Raum beanspruchen. Wir wollen hier nicht alles erschöpfend behandeln, sondern nur das anführen, was besonders beachtenswert erscheint. Deshalb beschränken wir die Untersuchung auf wenige Bemerkungen und behalten uns eine ausführlichere Darstellung für eine andere Gelegenheit vor.

1) Wie bei Gleichungen erkennt man auch hier, dass es ebenso viele Kongruenzen wie zu bestimmende Unbekannte geben muss.

2) Es seien also die Kongruenzen

\[
\begin{array}{l@{\qquad}c@{\qquad}r}
ax+by+cz\ldots\equiv f\ (\mathrm{mod.}\ m)&\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp&(A)\\
a^{\prime}x+b^{\prime}y+c^{\prime}z\ldots\equiv f^{\prime}&\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp&(A^{\prime})\\
a^{\prime\prime}x+b^{\prime\prime}y+c^{\prime\prime}z\ldots\equiv f^{\prime\prime}&\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp&(A^{\prime\prime})\\
\mathrm{usw.}&&
\end{array}
\]

gegeben, ebenso viele, wie es Unbekannte $x,y,z$ usw. gibt.

Man bestimme nun Zahlen $\xi,\xi^{\prime},\xi^{\prime\prime}$ usw. so, dass

\[\begin{array}{l}
b\xi+b^{\prime}\xi^{\prime}+b^{\prime\prime}\xi^{\prime\prime}+\mathrm{usw.}=0\\
c\xi+c^{\prime}\xi^{\prime}+c^{\prime\prime}\xi^{\prime\prime}+\mathrm{usw.}=0\\
\qquad\mathrm{usw.}
\end{array}\]

gilt, und zwar so, dass sie alle ganzzahlig sind und keinen gemeinsamen Faktor haben. Dass dies möglich ist, folgt aus der Theorie der linearen Gleichungen. Ebenso bestimme man $v,v^{\prime},v^{\prime\prime}$ usw., $\zeta,\zeta^{\prime},\zeta^{\prime\prime}$ usw. so, dass

\[
\begin{array}{l}av+a^{\prime}v^{\prime}+a^{\prime\prime}v^{\prime\prime}+\mathrm{usw.}=0\\cv+c^{\prime}v^{\prime}+c^{\prime\prime}v^{\prime\prime}+\mathrm{usw.}=0\\\qquad\mathrm{usw.}\end{array}
\]

\SourceLeaf{33}\[\begin{array}{l}
a\zeta+a^{\prime}\zeta^{\prime}+a^{\prime\prime}\zeta^{\prime\prime}+\mathrm{usw.}=0\\
b\zeta+b^{\prime}\zeta^{\prime}+b^{\prime\prime}\zeta^{\prime\prime}+\mathrm{usw.}=0\\
\qquad\mathrm{usw.}\quad\mathrm{usw.}
\end{array}\]

3) Multipliziert man die Kongruenzen $A,A^{\prime},A^{\prime\prime}$ usw. mit $\xi,\xi^{\prime},\xi^{\prime\prime}$ usw., dann mit $v,v^{\prime},v^{\prime\prime},$ usw., und addiert jeweils die Ergebnisse, so erhält man offenbar die Kongruenzen

\[
\begin{array}{l}(a\xi+a^{\prime}\xi^{\prime}+a^{\prime\prime}\xi^{\prime\prime}+\mathrm{usw.})x\equiv f\xi+f^{\prime}\xi^{\prime}+f^{\prime\prime}\xi^{\prime\prime}+\mathrm{usw.}\\(bv+b^{\prime}v^{\prime}+b^{\prime\prime}v^{\prime\prime}+\mathrm{usw.})y\equiv fv+f^{\prime}v^{\prime}+f^{\prime\prime}v^{\prime\prime}+\mathrm{usw.}\\(c\zeta+c^{\prime}\zeta^{\prime}+c^{\prime\prime}\zeta^{\prime\prime}+\mathrm{usw.})z\equiv f\zeta+f^{\prime}\zeta^{\prime}+f^{\prime\prime}\zeta^{\prime\prime}+\mathrm{usw.}\\\qquad\mathrm{usw.}\end{array}
\]

die wir der Kürze halber so schreiben:

\[
\Sigma(a\xi)x\equiv\Sigma(f\xi),\quad\Sigma(bv)y\equiv\Sigma(fv),\quad\Sigma(c\zeta)z\equiv\Sigma(f\zeta)\ \mathrm{usw.}
\]

4) Nun sind mehrere Fälle zu unterscheiden.

\emph{Erstens}: Sind alle Koeffizienten der Unbekannten, $\Sigma(a\xi),\Sigma(av)$ usw., zum Modul $m$ teilerfremd, so lassen sich diese Kongruenzen nach den zuvor gegebenen Regeln lösen. Die vollständige Lösung der Aufgabe wird durch Kongruenzen der Form $x\equiv p\ (\mathrm{mod.}\ m)$, $y\equiv q\ (\mathrm{mod.}\ m)$ usw. angegeben\begingroup\renewcommand{\thefootnote}{*)}\footnote{Dieser Schluss bedarf eines Beweises, den wir hier jedoch weglassen. Streng genommen folgt aus unserer Untersuchung nur, dass die gegebenen Kongruenzen durch andere Werte der Unbekannten $x,y$ usw. nicht gelöst werden können. Dass diese Werte sie erfüllen, folgt daraus nicht. Es könnte nämlich überhaupt keine Lösung geben. Ein ähnlicher Fehlschluss wird häufig auch bei der Darstellung linearer Gleichungen gemacht.}\endgroup. \emph{Zum Beispiel} seien die Kongruenzen

\[x+3y+z\equiv1,\quad4x+y+5z\equiv7,\quad2x+2y+z\equiv3\ (\mathrm{mod.}\ 8)\]

gegeben. Man findet $\xi=9$, $\xi^{\prime}=1$, $\xi^{\prime\prime}=-14$, woraus $-15x\equiv-26$ folgt, also $x\equiv6\ (\mathrm{mod.}\ 8)$. Ebenso erhält man $15y\equiv-4$, $15z\equiv1$ und damit $y\equiv4$, $z\equiv7\ (\mathrm{mod.}\ 8)$.

5) \emph{Zweitens}: Sind nicht alle Koeffizienten $\Sigma(a\xi),\Sigma(bv)$ usw. zum Modul teilerfremd, so seien $\alpha,\beta,\gamma$ usw. die größten gemeinsamen Teiler von $m$ mit $\Sigma(a\xi),\Sigma(bv),\Sigma(c\zeta)$ usw. in der entsprechenden Reihenfolge. Die Aufgabe ist offenbar unmöglich, wenn sie nicht die Zahlen $\Sigma(f\xi),\Sigma(fv),\Sigma(f\zeta)$ usw. jeweils teilen. Gelten diese Bedingungen, so werden die Kongruenzen in (3) durch $x\equiv p\ (\mathrm{mod.}\ \frac{m}{\alpha})$, $y\equiv q\ (\mathrm{mod.}\ \frac{m}{\beta})$, $z\equiv r\ (\mathrm{mod.}\ \frac{m}{\gamma})$ usw. vollständig gelöst. Oder man hat $\alpha$ verschiedene Werte von $x$ (das heißt, nach $m$ inkongruente, nämlich $p,p+\frac{m}{\alpha}\ldots p+\frac{(\alpha-1)m}{\alpha}$),
\SourceLeaf{34}
$\beta$ verschiedene Werte von $y$ usw., die diese Kongruenzen erfüllen. Offenbar finden sich alle Lösungen der gegebenen Kongruenzen, falls es überhaupt welche gibt, unter diesen. Diesen Schluss darf man aber nicht umkehren. Im Allgemeinen erfüllen nicht alle Kombinationen sämtlicher $\alpha$ Werte von $x$ mit allen Werten von $y$ und allen Werten von $z$ usw. die Aufgabe, sondern nur einige. Ihr Zusammenhang lässt sich durch eine oder mehrere Kongruenzen als Bedingungen angeben. Da die vollständige Lösung dieser Aufgabe für das Folgende nicht nötig ist, gehen wir hier nicht näher darauf ein. Es genügt uns, durch ein Beispiel eine Vorstellung davon zu geben.

Gegeben seien die Kongruenzen

\[3x+5y+z\equiv4,\quad2x+3y+2z\equiv7,\quad5x+y+3z\equiv6\ (\mathrm{mod.}\ 12)\]

Hier werden $\xi,\xi^{\prime},\xi^{\prime\prime}$, $v,v^{\prime},v^{\prime\prime}$, $\zeta,\zeta^{\prime},\zeta^{\prime\prime}$ der Reihe nach gleich $=1,-2,1$, $1,1,-1$, $-13,22,-1$. Daraus folgen $4x\equiv-4$, $7y\equiv5$, $28z\equiv96$. Man erhält vier Werte von $x$, nämlich $\equiv2,5,8.\ 11$, einen Wert von $y$, nämlich $\equiv11$, und vier Werte von $z$, nämlich $\equiv0,3,6,9\ (\mathrm{mod.}\ 12)$. Um zu erkennen, welche Kombinationen der Werte von $x$ mit den Werten von $z$ zulässig sind, setzen wir in den gegebenen Kongruenzen für $x,y,z$ der Reihe nach $2+3t$, $11$, $3u$ ein. Sie gehen über in

\[57+9t+3u\equiv0,\quad30+6t+6u\equiv0,\quad15+15t+9u\equiv0\ (\mathrm{mod.}\ 12)\]

Damit sind offenbar die folgenden Kongruenzen gleichwertig:

\[19+3t+u\equiv0,\quad10+2t+2u\equiv0,\quad5+5t+3u\equiv0\ (\mathrm{mod.}\ 4)\]

Die erste verlangt offenbar $u\equiv t+1\ (\mathrm{mod.}\ 4)$. Setzt man diesen Wert in die übrigen Kongruenzen ein, so sind auch diese erfüllt. Folglich müssen die Werte von $x$, nämlich $2,5,8,11$ (die man durch $t\equiv0.\ 1,2,3$ erhält), mit den Werten von $z$, nämlich $z\equiv3,6,9,0$, jeweils in dieser Reihenfolge verbunden werden. Insgesamt gibt es also vier Lösungen:

\[\begin{array}{r@{\;}r@{,\quad}r@{,\quad}r@{,\quad}r@{\ }l}
x\equiv&2&5&8&11&(\mathrm{mod.}\ 12)\\
y\equiv&11&11&11&11&\\
z\equiv&3&6&9&0&
\end{array}\]

\begin{center}$\ast\quad\underset{\ast}{\phantom{\ast}}\quad\ast$\end{center}

\clearpage
%% ---- begin sections/second_section_38_44.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{35}
Mit diesen Untersuchungen ist das Ziel des Abschnitts erreicht. Wir fügen noch einige Sätze hinzu, die auf ähnlichen Grundsätzen beruhen und im Folgenden oft gebraucht werden.

\Needspace{6\baselineskip}
\begin{center}\emph{Verschiedene Sätze.}\end{center}

\Article{38}
\textsc{Aufgabe.} \emph{Man bestimme, wie viele positive Zahlen kleiner als eine gegebene positive Zahl $A$ und zugleich zu ihr teilerfremd sind.}

Der Kürze halber bezeichnen wir die Anzahl der positiven Zahlen, die zu einer gegebenen Zahl teilerfremd und kleiner als sie sind, durch das vorangestellte Zeichen $\phi$. Gesucht ist also $\phi A$.

I. Ist $A$ eine Primzahl, so sind offenbar alle Zahlen von $1$ bis $A-1$ zu $A$ teilerfremd. In diesem Fall ist daher
\[\phi A=A-1\]

II. Ist $A$ eine Primzahlpotenz, etwa $=p^m$, so sind alle durch $p$ teilbaren Zahlen nicht zu $A$ teilerfremd, die übrigen dagegen schon. Von den $p^m-1$ Zahlen müssen also die Zahlen $p,2p,3p....(p^{m-1}-1)p$ wegfallen. Es bleiben $p^m-1-(p^{m-1}-1)$ oder $p^{m-1}(p-1)$. Somit ist
\[\phi p^m=p^{m-1}(p-1)\]

III. Die übrigen Fälle lassen sich mithilfe des folgenden Satzes leicht auf diese zurückführen: \emph{Ist $A$ in paarweise teilerfremde Faktoren $M,N,P$ usw. zerlegt, so ist}
\[\phi A=\phi M.\,\phi N.\,\phi P\ \textit{usw.}\]
Der Beweis lautet so: Die zu $M$ teilerfremden und unter $M$ liegenden Zahlen seien $m,m^{\prime}.m^{\prime\prime}$ usw.; ihre Anzahl ist also $=\phi M$. Ebenso seien die zu $N,P$ usw. jeweils teilerfremden und kleineren Zahlen $n,n^{\prime},n^{\prime\prime}$ usw., $p,p^{\prime},p^{\prime\prime}$ usw.; ihre Anzahlen sind $\phi N,\phi P$ usw. Nun ist jede zum Produkt $A$ teilerfremde Zahl auch zu jedem einzelnen Faktor $M,N,P$ usw. teilerfremd, und umgekehrt (Artikel 19). Ferner ist jede Zahl, die zu einer der Zahlen $m,m^{\prime},m^{\prime\prime}$ usw. nach dem Modul $M$ kongruent ist, zu $M$ teilerfremd, und umgekehrt; ebenso gilt dies für $N,P$ usw. Die Frage ist somit darauf zurückgeführt, wie viele Zahlen unter $A$ es gibt, die nach dem Modul $M$ zu einer der Zahlen $m,m^{\prime},m^{\prime\prime}$ usw., nach $N$ zu einer der Zahlen $n,n^{\prime},n^{\prime\prime}$
\SourceLeaf{36}
usw. kongruent sind. Nach Artikel 32 sind alle Zahlen, die nach den einzelnen Moduln $M,N,P$ usw. bestimmte Reste ergeben, nach deren Produkt $A$ kongruent. Unter $A$ gibt es also nur eine Zahl, die nach den einzelnen Moduln $M,N,P$ usw. zu gegebenen Resten kongruent ist. Die gesuchte Anzahl ist daher gleich der Anzahl der Kombinationen jeder der Zahlen $m,m^{\prime},m^{\prime\prime}$ mit jeder der Zahlen $n,n^{\prime},n^{\prime\prime}$ und jeder der Zahlen $p,p^{\prime},p^{\prime\prime}$ usw. Diese Anzahl ist nach der Kombinationstheorie gleich $=\phi M.\,\phi N.\,\phi P$ usw. \mbox{\emph{Q. E. D.}}

IV. Wie dies auf den vorliegenden Fall anzuwenden ist, sieht man nun leicht. Man zerlege $A$ in seine Primfaktoren oder bringe es in die Form $a^\alpha b^\beta c^\gamma$ usw., wobei $a,b,c$ usw. verschiedene Primzahlen bezeichnen. Dann ist
\[
\begin{aligned}
\phi A&=\phi a^\alpha.\,\phi b^\beta.\,\phi c^\gamma\ \mathrm{usw.}\\
&=a^{\alpha-1}(a-1)\,b^{\beta-1}(b-1)\,c^{\gamma-1}(c-1)\ \mathrm{usw.}
\end{aligned}
\]
oder übersichtlicher
\[\phi A=A\,\frac{a-1}{a}.\,\frac{b-1}{b}.\,\frac{c-1}{c}\ \mathrm{usw.}\]

\emph{Beispiel.} Sei $A=60=2^2.\,3.\,5$, also $\phi A=\frac{1}{2}.\,\frac{2}{3}.\,\frac{4}{5}.\,60=16$. Die zu $60$ teilerfremden Zahlen sind $1,7,11,13,17,19,23,29,31,37,41,43,47,49,53.\,59.$

Die erste Lösung dieser Aufgabe findet sich in der Abhandlung des berühmten Euler \emph{theoremata arithmetica nova methodo demonstrata}, Comm. nov. Ac. Petrop. VIII, S. 74. Der Beweis wurde später in einer anderen Abhandlung wiederholt: \emph{Speculationes circa quasdam insignes proprietates numerorum}, Acta Petrop. VIII, S. 17.

\Article{39}
Bestimmt man die Bedeutung des Zeichens $\phi$ so, dass $\phi A$ die Anzahl der Zahlen angibt, die zu $A$ teilerfremd und \emph{nicht größer} als $A$ sind, so ist offenbar $\phi1$ nicht mehr $=0$, sondern $=1$. In allen übrigen Fällen ändert sich nichts. Mit dieser Definition erhalten wir den folgenden Satz.

\emph{Sind $a,a^{\prime},a^{\prime\prime}$ usw. sämtliche Teiler von $A$, einschließlich der Eins und $A$ selbst, so ist}
\[\phi a+\phi a^{\prime}+\phi a^{\prime\prime}+\textit{usw.}=A\]

\emph{Beispiel.} Sei $A=30$, dann ist $\phi1+\phi2+\phi3+\phi5+\phi6+\phi10+\phi15+\phi30=1+1+2+4+2+4+8+8=30$.

\emph{Beweis.} Man multipliziere alle Zahlen, die zu $a$ teilerfremd und nicht größer als $a$ sind, mit $\frac{A}{a}$, ebenso alle zu $a^{\prime}$ teilerfremden Zahlen mit $\frac{A}{a^{\prime}}$ usw. Man erhält $\phi a+\phi a^{\prime}
+\phi a^{\prime\prime}+$ usw. Zahlen, die alle nicht größer als $A$ sind. Nun gilt:
\SourceLeaf{37}

1) Alle diese Zahlen sind verschieden. Für die Zahlen, die aus \emph{demselben} Teiler von $A$ hervorgehen, ist dies unmittelbar klar. Wären aus verschiedenen Teilern $M,N$ und zu ihnen jeweils teilerfremden Zahlen $\mu,\nu$ gleiche Zahlen hervorgegangen, wäre also $\frac{A}{M}\mu=\frac{A}{N}\nu$, so folgte $\mu N=\nu M$. Wir dürfen $M>N$ annehmen. Da $M$ zu $\mu$ teilerfremd ist und $\mu N$ teilt, müsste es auch $N$ teilen, die größere Zahl also die kleinere. \emph{Q. E. A.}

2) Unter diesen Zahlen finden sich alle Zahlen $1,2,3....A$. Sei eine beliebige Zahl, die $A$ nicht übersteigt, gleich $t$ und der größte gemeinsame Teiler von $A,t$ gleich $\delta$. Dann ist $\frac{A}{\delta}$ ein Teiler von $A$, zu dem $\frac{t}{\delta}$ teilerfremd ist. Die Zahl $t$ findet sich daher offenbar unter denen, die aus dem Teiler $\frac{A}{\delta}$ hervorgehen.

3) Die Anzahl dieser Zahlen ist also $A$, und somit
\[\phi a+\phi a^{\prime}+\phi a^{\prime\prime}+\mathrm{usw.}=A.\quad\emph{Q. E. D.}\]

\Article{40}
\emph{Ist der größte gemeinsame Teiler von $A,B,C,D$ usw. gleich $=\mu$, so lassen sich Zahlen $a,b,c,d$ usw. so bestimmen, dass}
\[aA+bB+cC+\textit{usw.}=\mu\]

\emph{Beweis.} Betrachten wir zunächst nur zwei Zahlen $A,B$, deren größter gemeinsamer Teiler $=\lambda$ sei. Dann ist die Kongruenz $Ax\equiv\lambda\ (\mathrm{mod.}\ B)$ lösbar (Artikel 30). Eine Wurzel sei $\equiv\alpha$, und man setze $\frac{\lambda-A\alpha}{B}=\beta$. Dann ist $\alpha A+\beta B=\lambda$, wie verlangt.

Kommt eine dritte Zahl $C$ hinzu, so habe der größte gemeinsame Teiler der Zahlen $\lambda,C$ den Wert $=\lambda^{\prime}$. Dieser ist zugleich der größte gemeinsame Teiler von $A,B,C$\HistoricalNote{*)}{Denn offenbar teilt $\lambda^{\prime}$ alle Zahlen $A,B,C$. Wäre es nicht der \emph{größte} gemeinsame Teiler, so wäre dieser größer als $\lambda^{\prime}$. Da dieser größte Teiler aber $A,B,C$ teilt, müsste er auch $k\alpha A+k\beta B+\gamma C$, also $\lambda^{\prime}$ teilen, die größere Zahl also die kleinere. \emph{Q. E. A.} --- Noch leichter folgt dies aus Artikel 18.}. Man bestimme Zahlen $k,\gamma$ so, dass $k\lambda+\gamma C=\lambda^{\prime}$ gilt; dann ist $k\alpha A+k\beta B+\gamma C=\lambda^{\prime}$.

Kommt eine vierte Zahl $D$ hinzu, so setze man den größten gemeinsamen Teiler von $\lambda^{\prime},D$, der offenbar zugleich der größte gemeinsame Teiler von $A,B,C,D$ ist, gleich $=\lambda^{\prime\prime}$ und bilde $k^{\prime}\lambda^{\prime}+\delta D=\lambda^{\prime\prime}$. Dann ist $kk^{\prime}\alpha A+kk^{\prime}\beta B+k^{\prime}\gamma C+\delta D=\lambda^{\prime\prime}$.

\SourceLeaf{38}
Ebenso kann man bei beliebig vielen weiteren Zahlen vorgehen.

Haben also die Zahlen $A,B,C,D$ usw. keinen gemeinsamen Teiler, so lässt sich offenbar erreichen, dass
\[aA+bB+cC+\mathrm{usw.}=1\]

\Article{41}
\emph{Ist $p$ eine Primzahl und hat man $p$ Gegenstände, von denen beliebig viele gleich sein dürfen, nur nicht alle, so ist die Anzahl ihrer Permutationen durch $p$ teilbar.}

\emph{Beispiel.} Die fünf Gegenstände $A,A,A,B,B$ lassen sich auf zehn verschiedene Arten anordnen.

Dieser Satz lässt sich leicht aus der bekannten Theorie der Permutationen beweisen. Gibt es unter den Gegenständen zunächst $a$ gleiche, nämlich $=A$, dann $b$ gleiche, nämlich $=B$, dann $c$ gleiche, nämlich $=C$ usw., wobei die Zahlen $a,b,c$ usw. auch gleich eins sein dürfen, so ist
\[a+b+c+\mathrm{usw.}=p\]
Die Anzahl der Permutationen ist dann
\[=\frac{1.2.3......p}{1.2.3...a.1.2..b.1.2..c\ \mathrm{usw.}}\]
Offenbar ist der Zähler dieses Bruchs durch den Nenner teilbar, da die Anzahl der Permutationen eine ganze Zahl sein muss. Der Zähler ist durch $p$ teilbar; der Nenner dagegen, der aus Faktoren kleiner als $p$ zusammengesetzt ist, ist nicht durch $p$ teilbar (Artikel 15). Somit ist die Anzahl der Permutationen durch $p$ teilbar (Artikel 19).

Wir hoffen aber, dass manche Leser auch an dem folgenden Beweis Freude haben werden.

Zwei Permutationen heißen \emph{ähnlich}, wenn sich die Reihenfolge ihrer Gegenstände nur darin unterscheidet, dass der Gegenstand, der in der einen an erster Stelle steht, in der anderen einen anderen Platz einnimmt, die übrigen aber in beiden in derselben Reihenfolge aufeinanderfolgen und auf den letzten Gegenstand wieder der erste folgt\HistoricalNote{*)}{Denkt man sich ähnliche Permutationen im Kreis geschrieben, sodass der letzte Gegenstand an den ersten grenzt, so unterscheiden sie sich überhaupt nicht, da keine Stelle als erste oder letzte bezeichnet werden kann.}. So sind in unserem Beispiel die Permutationen $ABAAB$ und $ABABA$ ähnlich, weil die Gegenstände, die in der ersteren an erster, zweiter usw. Stelle stehen, in der letzteren in derselben Reihenfolge an dritter, vierter usw. Stelle stehen.

\SourceLeaf{39}

Da jede Permutation aus $p$ Gegenständen besteht, kann man zu jeder $p-1$ ähnliche finden, indem man den zuvor ersten Gegenstand an die zweite, dritte usw. Stelle verschiebt. Können keine zwei davon identisch sein, so ist offenbar die Gesamtzahl der Permutationen durch $p$ teilbar, denn sie ist $p$-mal so groß wie die Anzahl aller untereinander unähnlichen Permutationen. Nehmen wir also an, zwei Permutationen

\[PQ\ldots TV\ldots YZ;\qquad V\ldots YZPQ\ldots T\]

\noindent die durch Verschieben der Glieder auseinander hervorgehen, seien identisch, also $P=V$ usw. Das Glied $P$, das in der ersteren an erster Stelle steht, stehe in der letzteren an Stelle $n+1$. Dann ist in der letzteren Reihe das Glied an Stelle $n+1$ dem ersten, das an Stelle $n+2$ dem zweiten gleich usw. Somit ist auch das Glied an Stelle $2n+1$ wieder dem ersten gleich, ebenso das an Stelle $3n+1$ usw. Allgemein ist das Glied an Stelle $kn+m$ dem an Stelle $m$ gleich. Übersteigt dabei $kn+m$ die Zahl $p$, so ist entweder die Reihe $V\ldots YZPQ\ldots T$ immer wieder von vorn zu beginnen, oder von $kn+m$ ist das nächstkleinere Vielfache von $p$ abzuziehen. Bestimmt man nun $k$ so, dass $kn\equiv1\ (\mathrm{mod.}p)$ gilt, was möglich ist, da $p$ eine Primzahl ist, so ist allgemein das Glied an Stelle $m$ dem an Stelle $m+1$ gleich. Jedes Glied ist also dem folgenden gleich, \emph{das heißt}, alle Glieder sind gleich, entgegen der Voraussetzung.

\Article{42}

\emph{Sind die Koeffizienten $A,B,C\ldots.N$, $a,b,c\ldots.n$ zweier Funktionen der Form}

\[
\begin{array}{l@{\qquad}c}
x^m+Ax^{m-1}+Bx^{m-2}+Cx^{m-3}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}+N
\quad\mathinner{\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp}&(P)\\
x^\mu+ax^{\mu-1}+bx^{\mu-2}+cx^{\mu-3}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}+n
\quad\mathinner{\ldotp\quad\ldotp\quad\ldotp\quad\ldotp\quad\ldotp}&(Q)
\end{array}
\]

\noindent\emph{sämtlich rational, aber nicht alle ganzzahlig, und ist das Produkt von $(P)$ und $(Q)$ gleich}

\[=x^{m+\mu}+\mathfrak{A}x^{m+\mu-1}+\mathfrak{B}x^{m+\mu-2}+\emph{usw.}+\mathfrak{Z}\]

\noindent\emph{so können nicht alle seine Koeffizienten $\mathfrak{A},\mathfrak{B}\ldots.\mathfrak{Z}$ ganzzahlig sein.}

\emph{Beweis.} Man schreibe alle Brüche unter den Koeffizienten $A,B$ usw., $a,b$ usw. vollständig gekürzt und wähle eine beliebige Primzahl $p$, die einen oder mehrere ihrer Nenner teilt. Wir dürfen annehmen, dass $p$ den Nenner eines gebrochenen Koeffizienten in $(P)$ teilt. Wird $(Q)$ durch $p$ geteilt, so gibt es auch in $\frac{(Q)}{p}$ mindestens einen gebrochenen Koeffizienten, dessen Nenner den Faktor $p$ enthält, nämlich den ersten Koeffizienten $\frac{1}{p}$.

\SourceLeaf{40}

In $(P)$ gibt es offenbar einen gebrochenen Term, dessen Nenner eine \emph{höhere} Potenz von $p$ enthält als die Nenner aller vorhergehenden gebrochenen Terme und eine \emph{nicht niedrigere} als die Nenner aller folgenden. Dieser Term sei $=Gx^g$, und die Anzahl der Faktoren $p$ im Nenner von $G$ sei $=t$. Einen entsprechenden Term gibt es in $\frac{(Q)}{p}$; er sei $=\varGamma x^\gamma$ und die Anzahl der Faktoren $p$ im Nenner von $\varGamma$ sei $=\tau$. Offenbar ist $t+\tau$ mindestens $=2$. Nach diesen Vorbereitungen hat der Term $x^{g+\gamma}$ im Produkt von $(P)$ und $(Q)$ einen gebrochenen Koeffizienten, dessen Nenner $t+\tau-1$ Faktoren $p$ enthält. Dies wird folgendermaßen bewiesen.

Die Terme, die in $(P)$ dem Term $Gx^g$ vorausgehen, seien ${}^{\prime}Gx^{g+1}$, ${}^{\prime\prime}Gx^{g+2}$ usw., die folgenden dagegen $G^{\prime}x^{g-1}$, $G^{\prime\prime}x^{g-2}$ usw. Ebenso seien in $\frac{(Q)}{p}$ die dem Term $\varGamma x^\gamma$ vorausgehenden Terme ${}^{\prime}\varGamma x^{\gamma+1}$, ${}^{\prime\prime}\varGamma x^{\gamma+2}$ usw., die folgenden $\varGamma^{\prime}x^{\gamma-1}$, $\varGamma^{\prime\prime}x^{\gamma-2}$ usw. Dann ist im Produkt von $(P)$, $\frac{(Q)}{p}$ der Koeffizient von $x^{g+\gamma}$ gleich

\[
\begin{aligned}
&=G\varGamma+{}^{\prime}G\varGamma^{\prime}+{}^{\prime\prime}G\varGamma^{\prime\prime}+\text{usw.}\\
&\phantom{=G\varGamma}\mathord{+}{}^{\prime}\varGamma G^{\prime}+{}^{\prime\prime}\varGamma G^{\prime\prime}+\text{usw.}
\end{aligned}
\]

Das Glied $G\varGamma$ ist ein Bruch, dessen Nenner bei vollständiger Kürzung $t+\tau$ Faktoren $p$ enthält. Die übrigen Glieder enthalten, soweit sie gebrochen sind, weniger Faktoren $p$ im Nenner. Denn sie sind Produkte zweier Faktoren, von denen der eine nicht mehr als $t$, der andere weniger als $\tau$ Faktoren $p$ enthält, oder der eine nicht mehr als $\tau$ und der andere weniger als $t$. Somit hat $G\varGamma$ die Form $\frac{e}{fp^{t+\tau}}$, die Summe der übrigen Glieder dagegen die Form $\frac{e^{\prime}}{f^{\prime}p^{t+\tau-\delta}}$, wobei $\delta$ positiv ist und $e,f,f^{\prime}$ frei vom Faktor $p$ sind. Die Summe aller Glieder ist daher $=\frac{ef^{\prime}+e^{\prime}fp^\delta}{ff^{\prime}p^{t+\tau}}$. Ihr Zähler ist nicht durch $p$ teilbar, sodass der Nenner durch keine Kürzung weniger als $t+\tau$ solche Faktoren enthalten kann. Der Koeffizient von $x^{g+\gamma}$ im Produkt von $(P),(Q)$ ist also

\[=\frac{ef^{\prime}+e^{\prime}fp^\delta}{ff^{\prime}p^{t+\tau-1}}.\]

\noindent\emph{das heißt, ein Bruch}, dessen Nenner $t+\tau-1$ Faktoren $p$ enthält.\par
\noindent\mbox{\emph{Q. E. D.}}

\SourceLeaf{41}

\Article{43}

\emph{Eine Kongruenz vom Grad $m$}

\[Ax^m+Bx^{m-1}+Cx^{m-2}+\emph{usw.}+Mx+N\equiv0\]

\noindent\emph{deren Modul eine Primzahl $p$ ist, die $A$ nicht teilt, lässt sich nicht auf mehr als $m$ verschiedene Arten lösen; sie hat also nicht mehr als $m$ nach $p$ inkongruente Wurzeln} (siehe Artikel 25, 26).

Wer dies bestreitet, nehme an, es gebe Kongruenzen verschiedener Grade $m,n$ usw., die mehr als $m,n$ usw. Wurzeln haben. Der kleinste solche Grad sei $m$, sodass alle entsprechenden Kongruenzen niedrigeren Grades unserem Satz genügen. Da dies für den ersten Grad bereits bewiesen ist (Artikel 26), muss $m$ entweder $=2$ oder größer sein. Die Kongruenz

\[Ax^m+Bx^{m-1}+\text{usw.}+Mx+N\equiv0\]

\noindent hat also mindestens $m+1$ Wurzeln, etwa $x\equiv\alpha,x\equiv\beta,x\equiv\gamma$ usw. Wir dürfen annehmen, dass alle Zahlen $\alpha,\beta,\gamma$ usw. positiv und kleiner als $p$ sind und $\alpha$ die kleinste ist. Setzt man nun in der gegebenen Kongruenz für $x$ den Ausdruck $y+\alpha$ ein, so geht sie über in

\[A^{\prime}y^m+B^{\prime}y^{m-1}+C^{\prime}y^{m-2}....+M^{\prime}y+N^{\prime}\equiv0\]

Diese Kongruenz ist offenbar erfüllt, wenn man $y\equiv0$ oder $\equiv\beta-\alpha$ oder $\equiv\gamma-\alpha$ usw. setzt. Diese Wurzeln sind alle verschieden, und ihre Anzahl ist $=m+1$. Da $y\equiv0$ eine Wurzel ist, folgt, dass $N^{\prime}$ durch $p$ teilbar ist. Also gilt auch

\[y(A^{\prime}y^{m-1}+B^{\prime}y^{m-2}+\text{usw.}+M^{\prime})\text{ ist }\equiv0\ (\mathrm{mod.}p),\]

\noindent wenn $y$ einer der $m$ Werte $\beta-\alpha,\gamma-\alpha$ usw. gegeben wird, die alle $>0$ und $<p$ sind. In all diesen Fällen gilt daher auch

\[A^{\prime}y^{m-1}+B^{\prime}y^{m-2}+\text{usw.}+M^{\prime}\text{ ist }\equiv0\ \text{(Artikel 22)}\]

\noindent\emph{das heißt}, die Kongruenz \qquad $A^{\prime}y^{m-1}+B^{\prime}y^{m-2}+\text{usw.}+M^{\prime}\equiv0$

\noindent hat den Grad $m-1$ und $m$ Wurzeln und widerspricht somit unserem Satz. Denn offenbar ist $A^{\prime}$ gleich $=A$ und daher, wie verlangt, nicht durch $p$ teilbar. Dabei hatten wir angenommen, dass alle Kongruenzen von niedrigerem Grad als $m$ dem Satz genügen. \mbox{\emph{Q. E. A.}}

\SourceLeaf{42}

\Article{44}

Obwohl wir hier vorausgesetzt haben, dass der Modul $p$ den Koeffizienten des höchsten Terms nicht teilt, ist der Satz nicht auf diesen Fall beschränkt. Wäre nämlich der erste Koeffizient oder wären auch einige der folgenden durch $p$ teilbar, so könnten diese Terme ohne Weiteres wegfallen. Dadurch würde die Kongruenz schließlich auf einen niedrigeren Grad zurückgeführt, bei dem der erste Koeffizient nicht mehr durch $p$ teilbar wäre. Dies gilt, sofern nicht alle Koeffizienten durch $p$ teilbar sind; dann wäre die Kongruenz eine Identität und die Unbekannte völlig unbestimmt.

Dieser Satz wurde zuerst vom berühmten La Grange aufgestellt und bewiesen (\emph{M\'em. de l'Ac. de Berlin, Ann\'ee} 1768, \emph{S.} 192). Er findet sich auch in der Abhandlung des berühmten Le Gendre \emph{Recherches d'Analyse ind\'etermin\'ee, Hist. de l'Acad. de Paris} 1785, \emph{S.} 466. Der berühmte Euler bewies in \emph{Nov. Comm. Ac. Petr.} XVIII, \emph{S.} 93, dass die Kongruenz $x^n-1\equiv0$ nicht mehr als $n$ verschiedene Wurzeln haben kann. Obwohl dies ein Sonderfall ist, lässt sich die Methode, die dieser große Mann verwendet hat, leicht auf alle Kongruenzen übertragen. Einen noch eingeschränkteren Fall hatte er schon zuvor behandelt, in \emph{Comm. nov. Ac. Petr.} V, \emph{S.} 6; diese Methode lässt sich aber nicht allgemein anwenden. Weiter unten, in Abschnitt VIII, werden wir den Satz noch auf eine andere Weise beweisen. So verschieden alle diese Methoden auf den ersten Blick erscheinen mögen, werden kundige Leser bei einem Vergleich leicht erkennen, dass sie alle auf demselben Grundsatz beruhen. Da der Satz hier nur als Hilfssatz betrachtet wird und eine vollständige Darstellung nicht hierhergehört, verzichten wir auf eine gesonderte Behandlung zusammengesetzter Moduln.

\BookRule{0.28\linewidth}

\clearpage
\pdfbookmark[0]{Dritter Abschnitt: Artikel 45–93}{de-third_section_45_60}\hypertarget{de-third_section_45_60}{}\zlabel{de-third_section_45_60}
%% ---- begin sections/third_section_45_60.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{43}\begin{center}
{\Large DRITTER ABSCHNITT}\par\bigskip
{\small ÜBER}\par\bigskip
{\Large POTENZRESTE.}
\end{center}

\begin{center}\rule{0.09\linewidth}{0.3pt}\end{center}

\begin{center}\small\emph{Die Reste der Glieder einer mit der Eins beginnenden geometrischen Folge bilden eine periodische Folge.}\end{center}

\Article{45}

\textsc{Satz.} \emph{In jeder geometrischen Folge $1,a,aa,a^3$ usw. gibt es außer dem ersten Glied $1$ noch ein Glied $a^t$, das nach einem Modul $p$, der zu $a$ teilerfremd ist, der Eins kongruent ist und den Exponenten $t<p$ hat.}

\emph{Beweis.} Da der Modul $p$ zu $a$ und damit zu jeder Potenz von $a$ teilerfremd ist, ist kein Glied der Folge $\equiv0\ (\mathrm{mod.}p)$. Jedes ist vielmehr zu einer der Zahlen $1,2,3....p-1$ kongruent. Da ihre Anzahl $p-1$ ist, können offenbar nicht alle Glieder verschiedene kleinste Reste haben, wenn man mehr als $p-1$ Glieder der Folge betrachtet. Unter den Gliedern $1,a,aa,a^3....a^{p-1}$ sind also mindestens zwei kongruent. Sei $a^m\equiv a^n$ und $m>n$. Durch Division mit $a^n$ ergibt sich $a^{m-n}\equiv1$ (Artikel 22), wobei $m-n<p$ und $>0$ ist.\par
\noindent\mbox{\emph{Q. E. D.}}

\emph{Beispiel.} In der Folge $2,4,8$ usw. ist das erste Glied, das nach dem Modul $13$ der Eins kongruent ist, $2^{12}=4096$. Nach dem Modul $23$ ergibt sich dagegen in derselben Folge $2^{11}=2048\equiv1$. Ebenso ist die sechste Potenz von $5$, nämlich $15625$, nach dem Modul $7$ der Eins kongruent, die fünfte Potenz, $3125$, dagegen nach $11$. In manchen Fällen ist also schon eine Potenz mit kleinerem Exponenten als $p-1$ der Eins kongruent; in anderen muss man bis zur Potenz mit dem Exponenten $p-1$ gehen.

\SourceLeaf{44}\Article{46}

Setzt man die Folge über ein der Eins kongruentes Glied hinaus fort, so treten dieselben Reste wie am Anfang erneut auf. Ist nämlich $a^t\equiv1$, so ist $a^{t+1}\equiv a,a^{t+2}\equiv aa$ usw., bis man zum Glied $a^{2t}$ kommt, dessen kleinster Rest wieder $\equiv1$ ist und die \emph{Periode} der Reste neu beginnt. Man hat also eine Periode mit $t$ Resten, die nach ihrem Ende stets von vorn wiederholt wird. Andere Reste als die in dieser Periode enthaltenen können in der ganzen Folge nicht vorkommen. Allgemein ist $a^{mt}\equiv1$ und $a^{mt+n}\equiv a^n$, was sich in unserer Schreibweise so ausdrückt:

\[\text{\emph{Ist }}r\equiv\rho\ (mod.\,t),\quad\text{\emph{so ist}}\quad a^r\equiv a^\rho\ (mod.\,p).\]

\Article{47}

Dieser Satz ermöglicht es, Reste von Potenzen mit beliebig großen Exponenten rasch zu bestimmen, sobald eine der Eins kongruente Potenz bekannt ist. Sucht man \emph{zum Beispiel} den Rest bei Division von $3^{1000}$ durch $13$, so ist wegen $3^3\equiv1\ (\mathrm{mod.}\ 13)$ auch $t\equiv3$. Da $1000\equiv1\ (\mathrm{mod.}\ 3)$ ist, folgt $3^{1000}\equiv3\ (\mathrm{mod.}\ 13)$.

\Article{48}

Ist $a^t$ die \emph{niedrigste} der Eins kongruente Potenz, abgesehen von $a^{0}=1$, was wir hier außer Betracht lassen, so sind jene $t$ Glieder, die die Periode der Reste bilden, alle verschieden, wie man aus dem Beweis von Artikel 45 leicht erkennt. Dann lässt sich der Satz von Artikel 46 umkehren: Ist $a^m\equiv a^n\ (\mathrm{mod.}p)$, so ist $m\equiv n\ (\mathrm{mod.}t)$. Wären nämlich $m,n$ nach dem Modul $t$ inkongruent, so wären ihre kleinsten Reste $\mu,\nu$ verschieden. Es ist aber $a^\mu\equiv a^m,a^\nu\equiv a^n$, also $a^\mu\equiv a^\nu$. \emph{Das heißt}, nicht alle Potenzen unter $a^t$ wären inkongruent, entgegen der Voraussetzung.

Ist also $a^k\equiv1\ (\mathrm{mod.}p)$, so ist $k\equiv0\ (\mathrm{mod.}t)$, \emph{das heißt}, $k$ ist durch $t$ teilbar.

Bisher haben wir beliebige Moduln betrachtet, sofern sie zu $a$ teilerfremd sind. Nun betrachten wir Primzahlmoduln gesondert und bauen später auf dieser Grundlage eine allgemeinere Untersuchung auf.

\SourceLeaf{45}\begin{center}\small\emph{Zunächst werden Moduln betrachtet, die Primzahlen sind.}\end{center}

\Article{49}

\textsc{Satz.} \emph{Ist $p$ eine Primzahl, die $a$ nicht teilt, und ist $a^t$ die niedrigste Potenz von $a$, die nach dem Modul $p$ der Eins kongruent ist, so ist der Exponent $t$ entweder $=p-1$ oder ein Teiler dieser Zahl.}

Man vergleiche die Beispiele in Artikel 45.

\emph{Beweis.} Es ist bereits gezeigt, dass $t$ entweder $=p-1$ oder $<p-1$ ist. Es bleibt zu beweisen, dass im letzteren Fall $t$ stets ein Teiler von $p-1$ ist.

I. Man nehme die kleinsten positiven Reste aller Glieder $1,a,aa....a^{t-1}$ und bezeichne sie mit $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw., sodass $\alpha=1,\alpha^{\prime}\equiv a,\alpha^{\prime\prime}\equiv aa$ usw. gilt. Sie sind offenbar alle verschieden. Ergäben nämlich zwei Glieder $a^m,a^n$ denselben Rest, so wäre, wenn man $m>n$ annimmt, $a^{m-n}\equiv1$ und $m-n<t$, \mbox{\emph{Q. E. A.}}, da keine niedrigere Potenz als $a^t$ der Eins kongruent ist (\emph{nach Voraussetzung}). Ferner gehören alle Zahlen $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw. zur Reihe $1,2,3...p-1$, schöpfen sie aber nicht aus, da $t<p-1$ ist. Die Gesamtheit aller $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw. bezeichnen wir mit $(A)$. Somit enthält $(A)$ genau $t$ Glieder.

II. Man wähle eine beliebige Zahl $\beta$ aus $1,2,3...p-1$, die in $(A)$ fehlt, multipliziere $\beta$ mit allen $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw. und nenne die daraus entstehenden kleinsten Reste $\beta,\beta^{\prime},\beta^{\prime\prime}$ usw. Ihre Anzahl ist ebenfalls $t$. Diese Reste sind sowohl untereinander als auch von allen $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw. verschieden. Wäre die \emph{erste} Behauptung falsch, so wäre $\beta a^m\equiv\beta a^n$ und nach Division durch $\beta$ auch $a^m\equiv a^n$, entgegen dem eben Bewiesenen. Wäre die \emph{zweite} falsch, so wäre $\beta a^m\equiv a^n$. Für $m<n$ folgte $\beta\equiv a^{n-m}$, \emph{das heißt}, $\beta$ wäre zu einer der Zahlen $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw. kongruent, entgegen der Voraussetzung. Für $m>n$ folgt durch Multiplikation mit $a^{t-m}$ die Kongruenz $\beta a^t\equiv a^{t+n-m}$ oder wegen $a^t\equiv1$ auch $\beta\equiv a^{t+n-m}$, derselbe Widerspruch. Die Gesamtheit aller $\beta,\beta^{\prime},\beta^{\prime\prime}$ usw., deren Anzahl $=t$ ist, bezeichnen wir mit $(B)$. Damit haben wir bereits $2t$ Zahlen aus $1,2,3...p-1$. Umfassen also $(A)$ und $(B)$ alle diese Zahlen, so ist $\frac{p-1}{2}=t$ und der Satz bewiesen.

III. Fehlen noch Zahlen, so sei $\gamma$ eine davon. Man multipliziere damit alle $\alpha,\alpha^{\prime},\alpha^{\prime\prime}$ usw.; die kleinsten Reste der Produkte seien $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ usw. Ihre Gesamtheit werde mit $(C$ bezeichnet. Dann enthält $(C)$ genau $t$ Zahlen aus $1,2,3...p-1$, die sowohl untereinander als auch von den in $(A)$ und $(B)$
\SourceLeaf{46}
enthaltenen Zahlen verschieden sind. Die ersten beiden Behauptungen werden wie in II bewiesen, die dritte folgendermaßen: Wäre $\gamma a^m\equiv\beta a^n$, so folgte $\gamma\equiv\beta a^{n-m}$ oder $\equiv\beta a^{t+n-m}$, je nachdem, ob $m<n$ oder $>n$ ist. In beiden Fällen wäre $\gamma$ zu einer Zahl aus $(B)$ kongruent, entgegen der Voraussetzung. Man hat also $3t$ Zahlen aus $1,2,3...p-1$. Fehlen keine mehr, so ist $t=\frac{p-1}{3}$ und der Satz bewiesen.

IV. Fehlen immer noch Zahlen, so geht man auf dieselbe Weise zu einer vierten Gesamtheit $(D)$ über usw. Da die Anzahl der Zahlen $1,2,3....p-1$ endlich ist, müssen sie schließlich alle erfasst sein. Ihre Anzahl ist daher ein Vielfaches von $t$, also ist $t$ ein Teiler von $p-1$. \mbox{\emph{Q. E. D.}}

\Needspace{6\baselineskip}
\begin{center}\small\emph{Fermats Satz.}\end{center}

\Article{50}

Da also $\frac{p-1}{t}$ eine ganze Zahl ist, erhält man durch Erheben beider Seiten der Kongruenz $a^t\equiv1$ zur Potenz mit dem Exponenten $\frac{p-1}{t}$ die Kongruenz $a^{p-1}\equiv1$. \emph{Das heißt, $a^{p-1}-1$ ist stets durch $p$ teilbar, wenn $p$ eine Primzahl ist, die $a$ nicht teilt.}

Dieser Satz verdient wegen seiner Eleganz und seiner außerordentlichen Nützlichkeit volle Aufmerksamkeit. Nach seinem Entdecker wird er gewöhnlich \emph{Fermats Satz} genannt. Siehe \emph{Fermatii Opera Mathem. Tolosae} 1679, \emph{fol. S.} 163. Der Entdecker fügte keinen Beweis hinzu, erklärte aber, einen zu besitzen. Der berühmte Euler veröffentlichte als Erster einen Beweis in der Abhandlung \emph{Theorematum quorundam ad numeros primos spectantium demonstratio, Comm. Acad. Petrop. T.} VIII\begingroup\renewcommand{\thefootnote}{*)}\footnote{In einer früheren Abhandlung hatte dieser große Mann sein Ziel noch nicht erreicht: \emph{Comm. Petr. T.} VI, \emph{S.} 106. --- In dem berühmten Streit zwischen Maupertuis und Konig, der vom Prinzip der kleinsten Wirkung ausging, sich aber bald auf andere Gegenstände ausdehnte, erklärte K\"onig, eine eigenhändige Niederschrift von Leibniz zu besitzen, die einen mit Eulers Beweis völlig übereinstimmenden Beweis dieses Satzes enthalte: \emph{Appel au public. S.} $106$. Wir wollen diesem Zeugnis zwar nicht die Glaubwürdigkeit absprechen; gewiss ist aber, dass Leibniz seine Entdeckung nie veröffentlichte. Vergleiche \emph{Hist. de l'Ac. de Prusse, A.} 1750, \emph{S.} 530.}\endgroup. Dieser Beweis beruht auf der Entwicklung der Potenz $(a+1)^p$. Aus der Form der Koeffizienten folgt leicht, dass $(a+1)^p-a^p-1$ stets durch $p$ teilbar ist. Daher ist $(a+1)^p-(a+1)$ durch $p$ teilbar, wenn $a^p-a$ durch $p$ teilbar ist. Da nun $1^p-1$ stets durch $p$ teilbar ist, gilt dies auch für $2^p-2$, damit auch für $3^p-3$ usw. und allgemein für $a^p-a$. Teilt also $p$ die Zahl $a$ nicht, so ist auch $a^{p-1}-1$ durch $p$ teilbar. Dies genügt, um die Art der Methode zu zeigen. Der angesehene Lambert gab einen ähnlichen Beweis in \emph{Actis Erudit.} 1769,
\SourceLeaf{47}
\emph{S.} 109. Da aber die Entwicklung einer Binomialpotenz der Zahlentheorie etwas fremd zu sein schien, suchte der berühmte Euler einen anderen Beweis. Er findet sich in \emph{Comment. nov. Petr. T.} VII, \emph{S.} 70, und stimmt völlig mit dem Beweis überein, den wir im vorigen Artikel gegeben haben. Später werden sich uns noch weitere Beweise bieten. Hier dürfen wir noch einen hinzufügen, der auf ähnlichen Grundsätzen wie Eulers erster Beweis beruht. Der folgende Satz, von dem unser Satz nur ein Sonderfall ist, wird auch bei anderen Untersuchungen weiter unten verwendet werden.

\Article{51}

\emph{Das Polynom $a+b+c+\mathit{usw.}$ ist, zur Potenz mit dem Exponenten $p$ erhoben, nach dem Modul $p$}

\[\equiv a^p+b^p+c^p+\mathit{usw.}\]

\noindent\emph{sofern $p$ eine Primzahl ist.}

\emph{Beweis.} Die Potenz mit dem Exponenten $p$ des Polynoms $a+b+c+\text{usw.}$ besteht aus Gliedern der Form $\varkappa a^\alpha b^\beta c^\gamma$ usw., wobei $\alpha+\beta+\gamma\text{ usw.}=p$ ist. Dabei bezeichnet $\varkappa$ die Anzahl der Permutationen von $p$ Gegenständen, von denen $\alpha,\beta,\gamma$ usw. jeweils $=a,b,c$ usw. sind. Nach Artikel 41 ist diese Anzahl stets durch $p$ teilbar, außer wenn alle Gegenstände gleich sind, \emph{das heißt}, wenn eine der Zahlen $\alpha,\beta,\gamma$ usw. gleich $=p$ und die übrigen gleich $=0$ sind. Somit sind alle Glieder von $(a+b+c+\text{usw.})^p$ außer $a^p,b^p,c^p$ usw. durch $p$ teilbar. Bei einer Kongruenz nach dem Modul $p$ dürfen sie also wegfallen, und man erhält

\[(a+b+c+\mathrm{usw.})^p\equiv a^p+b^p+c^p+\mathrm{usw.}\quad\text{\emph{Q. E. D.}}\]

Setzt man nun alle Größen $a,b,c$ usw. $=1$ und ihre Anzahl $=k$, so ergibt sich $k^p\equiv k$, wie im vorigen Artikel.

\Needspace{6\baselineskip}
\begin{center}\emph{Wie viele Zahlen zu Perioden gehören, deren Gliederzahl ein gegebener Teiler von $p-1$ ist.}\end{center}

\Article{52}

Da nur Teiler von $p-1$ Exponenten der niedrigsten Potenzen sein können, zu denen Zahlen erhoben werden, um der Eins kongruent zu werden, stellt sich die Frage, ob alle Teiler von $p-1$ dafür geeignet sind. Ferner ist zu fragen, wie viele Zahlen zu jedem Exponenten gehören, wenn man alle nicht durch $p$ teilbaren Zahlen nach dem Exponenten ihrer niedrigsten der Eins kongruenten Potenz einteilt. Zunächst genügt es offenbar, die positiven Zahlen
\SourceLeaf{48}
von $1$ bis $p-1$ zu betrachten. Kongruente Zahlen müssen nämlich zur gleichen niedrigsten Potenz erhoben werden, um der Eins kongruent zu werden. Daher gehört jede Zahl zu demselben Exponenten wie ihr kleinster positiver Rest. Wir müssen also ermitteln, wie die Zahlen $1,2,3\GaussFourDots p-1$ in dieser Hinsicht auf die einzelnen Faktoren von $p-1$ verteilt sind. Ist $d$ einer der Teiler von $p-1$, zu denen auch $1$ und $p-1$ gehören, so bezeichnen wir der Kürze halber mit $\psi d$ die Anzahl der positiven Zahlen unter $p$, deren niedrigste der Eins kongruente Potenz den Exponenten $d$ hat.

\Article{53}

Um die Untersuchung leichter verständlich zu machen, geben wir ein Beispiel. Für $p=19$ verteilen sich die Zahlen $1,2,3\GaussFourDots18$ auf die Teiler von $18$ folgendermaßen:

\[
\begin{array}{r|l}
1 & \phantom{1}1.\\
2 & 18.\\
3 & \phantom{1}7,\ 11.\\
6 & \phantom{1}8,\ 12.\\
9 & \phantom{1}4,\ 5.\ 6,\ 9,\ 16,\ 17.\\
18 & \phantom{1}2,\ 3,\ 10,\ 13.\ 14,\ 15.
\end{array}
\]

In diesem Fall ist also $\psi1=1$, $\psi2=1$, $\psi3=2$, $\psi6=2$, $\psi9=6$, $\psi18=6$. Bei einiger Aufmerksamkeit erkennt man, dass zu jedem Exponenten ebenso viele Zahlen gehören, wie es nicht größere und zu ihm teilerfremde Zahlen gibt. Mit der Schreibweise von Artikel 39 ist also zumindest in diesem Fall $\psi d=\phi d$. Dass dies allgemein gilt, beweisen wir so.

I. Es sei eine Zahl $a$ gegeben, die zum Exponenten $d$ \emph{gehört}, \emph{das heißt}, deren Potenz mit dem Exponenten $d$ der Eins kongruent ist, während alle niedrigeren Potenzen dazu inkongruent sind. Dann haben auch alle ihre Potenzen $aa,a^3,a^4\GaussFourDots a^d$ oder deren kleinste Reste die erste Eigenschaft: Ihre Potenzen mit dem Exponenten $d$ sind der Eins kongruent. Anders ausgedrückt sind die kleinsten Reste der Zahlen $a,aa,a^3\GaussFourDots a^d$, die alle verschieden sind, Wurzeln der Kongruenz $x^d\equiv1$. Da diese nicht mehr als $d$ verschiedene Wurzeln haben kann, gibt es außer den kleinsten Resten der Zahlen $a,aa,a^3\GaussFourDots a^d$ keine weiteren Zahlen zwischen $1$ und $p-1$ einschließlich, deren Potenzen mit dem Ex\SourceLeaf{49}ponenten $d$ der Eins kongruent sind. Alle zum Exponenten $d$ gehörenden Zahlen finden sich also unter den kleinsten Resten der Zahlen $a,aa,a^3\GaussFourDots a^d$. Welche es sind und wie viele, bestimmt man folgendermaßen. Ist $k$ zu $d$ teilerfremd, so ist keine Potenz von $a^k$ mit einem Exponenten $<d$ der Eins kongruent. Sei nämlich $\frac{1}{k}\,(\operatorname{mod.}d)\equiv m$ (siehe Artikel 31); dann ist $a^{km}\equiv a$. Wäre nun die Potenz mit dem Exponenten $e$ von $a^k$ der Eins kongruent und $e<d$, so wäre auch $a^{kme}\equiv1$ und damit $a^e\equiv1$, entgegen der Voraussetzung. Also gehört der kleinste Rest von $a^k$ offenbar zum Exponenten $d$. Hat dagegen $k$ einen gemeinsamen Teiler $\delta$ mit $d$, so gehört der kleinste Rest von $a^k$ nicht zum Exponenten $d$. Denn schon die Potenz mit dem Exponenten ${\frac{d}{\delta}}$ ist der Eins kongruent, da $\frac{kd}{\delta}$ durch $d$ teilbar ist, also $\equiv0\,(\operatorname{mod.}d)$ und damit $a^{\frac{kd}{\delta}}\equiv1$ gilt. Folglich gehören zum Exponenten $d$ ebenso viele Zahlen, wie unter $1,2,3\GaussFourDots d$ zu $d$ teilerfremde Zahlen vorkommen. Dabei ist aber zu beachten, dass wir vorausgesetzt haben, bereits eine Zahl $a$ zu besitzen, die zum Exponenten $d$ gehört. Es bleibt also fraglich, ob zu einem Exponenten vielleicht überhaupt keine Zahl gehört. Der Schluss beschränkt sich daher darauf, dass $\psi d$ entweder $=0$ oder $=\phi d$ ist.

\Article{54}

II. Alle Teiler von $p-1$ seien nun $d,d^{\prime},d^{\prime\prime}$ usw. Da alle Zahlen $1,2,3\GaussFourDots p-1$ auf diese verteilt sind, ist

\[\psi d+\psi d^{\prime}+\psi d^{\prime\prime}+\text{usw.}=p-1\]

In Artikel 40 haben wir aber bewiesen, dass

\[\phi d+\phi d^{\prime}+\phi d^{\prime\prime}+\text{usw.}=p-1\]

Nach dem vorigen Artikel ist $\psi d$ entweder gleich oder kleiner als $\phi d$, kann aber nicht größer sein; ebenso gilt dies für $\psi d^{\prime}$ und $\phi d^{\prime}$ usw. Wäre nun eines der Glieder $\psi d,\psi d^{\prime},\psi d^{\prime\prime}$ usw. kleiner als das entsprechende Glied unter $\phi d,\phi d^{\prime},\phi d^{\prime\prime}$, oder wären es mehrere, so könnten die beiden Summen nicht gleich sein. Wir schließen also schließlich, dass $\psi d$ \emph{stets gleich $\phi d$ ist} und daher nicht von der Größe von $p-1$ abhängt.

\Article{55}

Besondere Aufmerksamkeit verdient der Sonderfall des vorigen\SourceLeaf{50} Satzes, dass es nämlich \emph{stets Zahlen gibt, deren Potenzen mit kleinerem Exponenten als $p-1$ der Eins nicht kongruent sind}. Und zwar gibt es zwischen $1$ und $p-1$ ebenso viele davon, wie es unter $p-1$ zu $p-1$ teilerfremde Zahlen gibt. Der Beweis dieses Satzes ist keineswegs so selbstverständlich, wie es auf den ersten Blick scheinen mag. Wegen seiner Bedeutung dürfen wir noch einen etwas anderen Beweis hinzufügen, da verschiedene Methoden oft viel dazu beitragen, schwierigere Dinge verständlich zu machen. Man zerlege $p-1$ in seine Primfaktoren, sodass $p-1=a^\alpha b^\beta c^\gamma$ usw. ist, wobei $a,b,c$ usw. verschiedene Primzahlen bezeichnen. Zum Beweis zeigen wir nun Folgendes:

I. Es lässt sich stets eine Zahl $A$, oder auch mehrere, finden, die zum Exponenten $a^\alpha$ gehört; ebenso Zahlen $B,C$ usw., die zu den Exponenten $b^\beta,c^\gamma$ usw. jeweils gehören.

II. Das Produkt aller Zahlen $A,B,C$ usw. oder dessen kleinster Rest gehört zum Exponenten $p-1$. Dies beweisen wir folgendermaßen.

I. Sei $g$ eine Zahl aus $1,2,3\ldots p-1$, welche die Kongruenz $x^{\frac{p-1}{a}}\equiv1\,(\operatorname{mod.}p)$ \emph{nicht} erfüllt. Denn nicht alle diese Zahlen können eine Kongruenz erfüllen, deren Grad $<p-1$ ist. Ich behaupte nun: Ist die Potenz mit dem Exponenten ${\frac{p-1}{a^\alpha}}$ von $g$ $\equiv h$, so gehört diese Zahl oder ihr kleinster Rest zum Exponenten $a^\alpha$.

Denn die Potenz mit dem Exponenten $a^{\alpha}$ von $h$ ist offenbar zur Potenz mit dem Exponenten $p-1$ von $g$, \emph{also} zur Eins kongruent. Die Potenz mit dem Exponenten $a^{\alpha-1}$ von $h$ ist dagegen zur Potenz mit dem Exponenten ${\frac{p-1}{a}}$ von $g$ kongruent, \emph{also} zur Eins inkongruent. Noch weniger können die Potenzen mit den Exponenten $a^{\alpha-2},\ a^{\alpha-3}$ usw. von $h$ der Eins kongruent sein. Der Exponent der niedrigsten der Eins kongruenten Potenz von $h$, also der Exponent, zu dem $h$ gehört, muss aber ein Teiler von $a^\alpha$ sein (Artikel 48). Da $a^\alpha$ nur durch sich selbst und niedrigere Potenzen von $a$ teilbar ist, muss $a^\alpha$ der Exponent sein, zu dem $h$ gehört. \mbox{\emph{Q. E. D.}} Ebenso zeigt man, dass es Zahlen gibt, die zu den Exponenten $b^\beta,c^\gamma$ usw. gehören.

II. Nehmen wir an, das Produkt aller $A,B,C$ usw. gehöre nicht zum Exponenten $p-1$, sondern zu einem kleineren $t$. Dann teilt $t$ die Zahl $p-1$ (Artikel 48), also ist $\frac{p-1}{t}$ eine ganze Zahl größer als eins. Offenbar ist dieser Quotient entweder eine der Primzahlen $a,b,c$ usw. oder zumindest durch eine davon teilbar (Artikel 17), \emph{zum Beispiel} durch $a$. Für die übrigen verläuft der Schluss ebenso.

\SourceLeaf{51}
Somit teilt $t$ die Zahl $\frac{p-1}{a}$, und das Produkt $ABC$ usw. ist auch dann der Eins kongruent, wenn es zur Potenz mit dem Exponenten ${\frac{p-1}{a}}$ erhoben wird (Artikel 46). Aber auch jede einzelne der Zahlen $B,C$ usw., ausgenommen $A$, ist zur Potenz mit dem Exponenten ${\frac{p-1}{a}}$ erhoben der Eins kongruent. Denn die Exponenten $b^\beta,c^\gamma$ usw., zu denen sie gehören, teilen $\frac{p-1}{a}$. Daher ist
\[A^{\frac{p-1}{a}}B^{\frac{p-1}{a}}C^{\frac{p-1}{a}}\text{ usw.}\equiv A^{\frac{p-1}{a}}\equiv1.\]
Der Exponent, zu dem $A$ gehört, muss also $\frac{p-1}{a}$ teilen (Artikel 48), \emph{das heißt}, $\frac{p-1}{a^{\alpha+1}}$ muss ganzzahlig sein. Aber $\frac{p-1}{a^{\alpha+1}}=\frac{b^\beta c^\gamma\text{ usw.}}{a}$ kann keine ganze Zahl sein (Artikel 15). Unsere Annahme kann daher nicht bestehen; \emph{das heißt}, das Produkt $ABC$ usw. gehört tatsächlich zum Exponenten $p-1$. \mbox{\emph{Q. E. D.}}

Der zweite Beweis scheint etwas länger als der erste, der erste dagegen weniger direkt als der zweite zu sein.

\Article{56}
Dieser Satz zeigt besonders deutlich, wie viel Vorsicht in der Zahlentheorie oft nötig ist, damit wir nicht als sicher annehmen, was nicht sicher ist. Der angesehene Lambert erwähnt diesen Satz in der bereits angeführten Abhandlung \emph{Acta Erudit.} 1769, \emph{S.} 127, geht aber nicht einmal darauf ein, dass ein Beweis nötig ist. Niemand außer dem großen Euler hat einen Beweis versucht: \emph{Comment. nov. Ac. Petrop. T.} XVIII zum Jahr 1773, \emph{Demonstrationes circa residua ex divisione potestatum per numeros primos resultantia}, S. 85 ff. Man vergleiche besonders Artikel 37, in dem er die Notwendigkeit eines Beweises ausführlicher bespricht. Der Beweis dieses scharfsinnigen Mannes hat jedoch zwei Lücken. Erstens setzt er in Artikel 31 ff. stillschweigend voraus, dass die Kongruenz $x^n\equiv1$, wenn man seine Überlegungen in unsere Zeichen überträgt, tatsächlich $n$ verschiedene Wurzeln hat, obwohl vorher nur gezeigt war, dass sie nicht \emph{mehr} haben kann. Zweitens hat er die Formel in Artikel 34 nur durch Induktion hergeleitet.

\Needspace{6\baselineskip}
\begin{center}\emph{Primitive Wurzeln, Basen, Indizes.}\end{center}

\Article{57}
Mit dem berühmten Euler nennen wir die zum Exponenten $p-1$ gehörenden Zahlen \emph{primitive Wurzeln}. Ist also $a$ eine primitive Wurzel, so sind die kleinsten Reste der Potenzen $a,aa,a^3\ldots a^{p-1}$
\SourceLeaf{52}
alle verschieden. Sie müssen daher sämtliche Zahlen $1,2,3,\ldots p-1$ enthalten, da diese ebenso zahlreich sind wie jene kleinsten Reste. Das heißt, jede nicht durch $p$ teilbare Zahl ist zu einer Potenz von $a$ kongruent. Diese bemerkenswerte Eigenschaft ist sehr nützlich und kann die Rechenoperationen mit Kongruenzen erheblich erleichtern, ähnlich wie die Einführung der Logarithmen die gewöhnliche Arithmetik erleichtert. Wir wählen eine beliebige primitive Wurzel $a$ als \emph{Basis}, auf die wir alle nicht durch $p$ teilbaren Zahlen beziehen. Ist $a^e\equiv b\,(\operatorname{mod.}p)$, so nennen wir $e$ den \emph{Index} von $b$. \emph{Zum Beispiel} entsprechen für den Modul $19$, wenn die primitive Wurzel $2$ als Basis gewählt wird, einander:

\begin{center}
\begingroup\small\setlength{\tabcolsep}{1.5pt}
\begin{tabular}{@{}l@{\quad}*{18}{r}@{}}
Zahlen & 1. & 2. & 3. & 4. & 5. & 6. & 7. & 8. & 9. & 10. & 11. & 12. & 13. & 14. & 15. & 16. & 17. & 18.\\
Indizes & 0. & 1. & 13. & 2. & 16. & 14. & 6. & 3. & 8. & 17. & 12. & 15. & 5. & 7. & 11. & 4. & 10. & 9.
\end{tabular}
\endgroup
\end{center}

Bei gleicher Basis gehören zu jeder Zahl offenbar mehrere Indizes, die aber alle nach dem Modul $p-1$ kongruent sind. Sprechen wir von Indizes, so gelten daher diejenigen als gleichwertig, die nach dem Modul $p-1$ kongruent sind, ebenso wie die Zahlen selbst als gleichwertig gelten, wenn sie nach dem Modul $p$ kongruent sind.

\Needspace{6\baselineskip}
\begin{center}\emph{Rechnen mit Indizes.}\end{center}

\Article{58}
Die Sätze über Indizes entsprechen genau denen über Logarithmen.

\emph{Der Index eines Produkts beliebig vieler Faktoren ist nach dem Modul $p-1$ der Summe der Indizes der einzelnen Faktoren kongruent.}

\emph{Der Index einer Potenz einer Zahl ist nach dem Modul $p-1$ dem Produkt aus dem Index der gegebenen Zahl und dem Exponenten der Potenz kongruent.}

Wegen ihrer Einfachheit lassen wir die Beweise weg.

Will man also eine Tabelle erstellen, aus der die Indizes aller Zahlen für verschiedene Moduln entnommen werden können, so darf man sowohl alle Zahlen über dem Modul als auch alle zusammengesetzten Zahlen weglassen. Ein Beispiel einer solchen Tabelle ist am Ende dieses Werkes als \emph{Tabelle} I beigefügt. In ihrer ersten senkrechten Spalte stehen die Primzahlen und Primzahlpotenzen von $3$ bis $97$, die als Moduln zu betrachten sind; daneben stehen die jeweils als Basis gewählten Zahlen. Es folgen die Indizes der aufeinanderfolgenden Primzahlen, die jeweils zu fünft durch einen kleinen
Zwischenraum\SourceLeaf{53} getrennt sind. Darüber stehen die Primzahlen in derselben Reihenfolge, sodass sich der Index einer gegebenen Primzahl nach einem gegebenen Modul leicht und zuverlässig finden lässt.

So ist \emph{zum Beispiel} für $p=67$ der Index von $60$, wenn $12$ als Basis gewählt wird,
\[\equiv2\operatorname{Ind.}2+\operatorname{Ind.}3+\operatorname{Ind.}5\ (\operatorname{mod.}66)\equiv58+9+39\equiv40\]

\Article{59}
\emph{Der Index eines beliebigen Wertes des Ausdrucks $\frac{a}{b}(\mathit{mod.}p.),$ (Artikel 31) ist nach dem Modul $p-1$ der Differenz der Indizes des Zählers $a$ und des Nenners $b$ kongruent, sofern die Zahlen $a,b$ nicht durch $p$ teilbar sind.}

Ein beliebiger Wert sei $c$. Dann ist $bc\equiv a\,(\operatorname{mod.}p)$, also
\[\operatorname{Ind.}b+\operatorname{Ind.}c\equiv\operatorname{Ind.}a\,(\operatorname{mod.}p-1)\]
und damit
\[\operatorname{Ind.}c\equiv\operatorname{Ind.}a-\operatorname{Ind.}b\]

Hat man eine Tabelle, die zu jeder Zahl für jeden Primzahlmodul den Index angibt, und eine weitere, die zu einem gegebenen Index die zugehörige Zahl liefert, so lassen sich alle Kongruenzen ersten Grades sehr leicht lösen. Denn alle lassen sich auf solche mit Primzahlmodul zurückführen (Artikel 30).

\emph{Zum Beispiel} ergebe sich aus der gegebenen Kongruenz
\[29x+7\equiv0\,(\operatorname{mod.}47)\quad\text{so ist}\quad x\equiv\frac{-7}{29}(\operatorname{mod.}47)\]
also
\[\operatorname{Ind.}x\equiv\operatorname{Ind.}-7-\operatorname{Ind.}29\equiv\operatorname{Ind.}40-\operatorname{Ind.}29\equiv15-43\equiv18(\operatorname{mod.}46)\]
Die Zahl mit dem Index $18$ ist $3$. Daher ist $x\equiv3\,(\operatorname{mod.}47)$. --- Die zweite Tabelle haben wir zwar nicht beigefügt; eine andere kann aber an ihre Stelle treten, wie wir in Abschnitt VI zeigen werden.

\Needspace{6\baselineskip}
\begin{center}\emph{Wurzeln der Kongruenz $x^n\equiv A$.}\end{center}

\Article{60}
Wie wir in Artikel 31 die Wurzeln der Kongruenzen ersten Grades bezeichnet haben, verwenden wir im Folgenden auch ein Zeichen für die Wurzeln reiner Kongruenzen höheren Grades. So wie ${}^{n}\!\surd A$ lediglich eine Wurzel der Gleichung $x^n=A$ bezeichnet, steht nach Hinzufügen des Moduls ${}^{n}\!\surd A\,(\operatorname{mod.}p)$ für jede beliebige Wurzel der Kongruenz $x^n\equiv A\,(\operatorname{mod.}p)$. Wir sagen, der Ausdruck ${}^{n}\!\surd A\,(\operatorname{mod.}p)$ habe so viele Werte, wie er nach $p$ inkongruente Werte hat. Denn alle nach $p$
\SourceLeaf{54}
kongruenten Werte sind als gleichwertig anzusehen (Artikel 26). Sind $A,B$ nach $p$ kongruent, so sind die Ausdrücke ${}^{n}\!\surd A,{}^{n}\!\surd B\,(\operatorname{mod.}p)$ offenbar gleichwertig.

Setzt man nun ${}^{n}\!\surd A\equiv x\,(\operatorname{mod.}p)$, so ist $n\operatorname{Ind.}x\equiv\operatorname{Ind.}A\,(\operatorname{mod.}p-1)$. Aus dieser Kongruenz erhält man nach den Regeln des vorigen Abschnitts die Werte von $\operatorname{Ind.}x$ und aus ihnen die entsprechenden Werte von $x$. Dabei hat $x$ offenbar ebenso viele Werte, wie die Kongruenz $n\operatorname{Ind.}x\equiv\operatorname{Ind.}A\,(\operatorname{mod.}p-1)$ Wurzeln hat. Somit hat ${}^{n}\!\surd A$ nur einen Wert, wenn $n$ zu $p-1$ teilerfremd ist. Haben dagegen die Zahlen $n,p-1$ den größten gemeinsamen Teiler $\delta$, so hat $\operatorname{Ind.}x$ genau $\delta$ nach $p-1$ inkongruente Werte und damit ${}^{n}\!\surd A$ ebenso viele nach $p$ inkongruente Werte, sofern $\operatorname{Ind.}A$ durch $\delta$ teilbar ist. Gilt diese Bedingung nicht, so hat ${}^{n}\!\surd A$ keinen wirklichen Wert.

\emph{Beispiel.} Gesucht sind die Werte des Ausdrucks ${}^{15}\!\surd11\,(\operatorname{mod.}19)$. Man muss also die Kongruenz $15\operatorname{Ind.}x\equiv\operatorname{Ind.}11\equiv6\,(\operatorname{mod.}18)$ lösen und findet die drei Werte $\operatorname{Ind.}x\equiv4,10,16\,(\operatorname{mod.}18)$. Ihnen entsprechen die Werte von $x$, nämlich $6,9,4$.

\clearpage
%% ---- begin sections/third_section_61_72.tex (inlined; the line after its last line continues the line that input it)
\Article{61}
So bequem diese Methode bei vorhandenen Tafeln ist, dürfen wir doch nicht vergessen, dass sie indirekt ist. Es lohnt sich also zu untersuchen, was direkte Methoden leisten können. Hier geben wir die Ergebnisse, die sich aus dem Vorhergehenden gewinnen lassen; alles Weitere, das tiefere Überlegungen verlangt, bleibt Abschnitt VIII vorbehalten. Wir beginnen mit dem einfachsten Fall $A=1$, suchen also die Wurzeln der Kongruenz $x^n\equiv1\,(\operatorname{mod.}p)$. Nimmt man eine beliebige primitive Wurzel als Basis, so muss $n\operatorname{Ind.}x\equiv0\,(\operatorname{mod.}p-1)$ sein. Ist $n$ zu $p-1$ teilerfremd, so hat diese Kongruenz nur eine Wurzel, nämlich $\operatorname{Ind.}x\equiv0\,(\operatorname{mod.}p-1)$. Also hat \emph{in diesem Fall} ${}^{n}\!\surd1\,(\operatorname{mod.}p)$ einen einzigen Wert, nämlich $\equiv1$. Haben dagegen die Zahlen $n,p-1$ den größten gemeinsamen Teiler $\delta$, so lautet die vollständige Lösung der Kongruenz $n\operatorname{Ind.}x\equiv0\,(\operatorname{mod.}p-1)$: $\operatorname{Ind.}x\equiv0\,(\operatorname{mod.}\frac{p-1}{\delta})$ (siehe Artikel 29). \emph{Das heißt,} $\operatorname{Ind.}x$ muss nach dem Modul $p-1$ einer der Zahlen
\[0,\frac{p-1}{\delta}.\ \frac{2(p-1)}{\delta},\frac{3(p-1)}{\delta},\GaussFourDots\frac{(\delta-1)(p-1)}{\delta}\]
kongruent sein oder $\delta$ nach dem Modul $p-1$ inkongruente Werte haben. Somit hat auch $x$ in diesem Fall $\delta$ verschiedene Werte (inkongruent nach dem Modul
\SourceLeaf{55}$p$). Daraus ergibt sich, dass auch der Ausdruck ${}^{\delta}\!\surd {1}$ genau $\delta$ verschiedene Werte hat, deren Indizes mit den eben angegebenen vollständig übereinstimmen. Der Ausdruck ${}^{\delta}\!\surd {1}\,(\operatorname{mod.}p)$ ist also mit ${}^{n}\!\surd {1}\,(\operatorname{mod.}p)$ gleichwertig: Die Kongruenz $x^\delta\equiv1\,(\operatorname{mod.}p)$ hat dieselben Wurzeln wie $x^n\equiv1\,(\operatorname{mod.}p)$. Die erste hat aber einen niedrigeren Grad, falls $\delta$ und $n$ ungleich sind.

\emph{Beispiel.} ${}^{15}\!\surd {1}\,(\operatorname{mod.}19)$ hat drei Werte, da $3$ der größte gemeinsame Teiler der Zahlen $15,18$ ist. Diese sind zugleich die Werte von ${}^{3}\!\surd {1}\,(\operatorname{mod.}19)$, nämlich $1,7,11$.

\Article{62}
Diese Reduktion hat also den Vorteil, dass wir nur noch diejenigen Kongruenzen der Form $x^n\equiv1$ lösen müssen, bei denen $n$ ein Teiler von $p-1$ ist. Weiter unten zeigen wir, dass sich Kongruenzen dieser Form stets noch weiter im Grad herabsetzen lassen; die bisherigen Ergebnisse reichen dazu allerdings nicht aus. Einen Fall können wir schon hier erledigen, nämlich $n=2$. Die Werte des Ausdrucks ${}^{2}\!\surd {1}$ sind offenbar $+1$ und $-1$, denn mehr als zwei kann er nicht haben. Dabei sind $+1$ und $-1$ stets inkongruent, außer wenn der Modul $=2$ ist. In diesem Fall kann ${}^{2}\!\surd {1}$ offensichtlich nur einen Wert haben. Daraus folgt, dass $+1$ und $-1$ auch die Werte von ${}^{2m}\!\surd {1}$ sind, wenn $m$ zu $\frac{p-1}{2}$ teilerfremd ist. Dies gilt immer dann, wenn der Modul so beschaffen ist, dass $\frac{p-1}{2}$ eine Primzahl ist (außer wenn $p-1=2m$ gilt; dann sind sämtliche Zahlen $1,2,3\GaussFourDots p-1$ Wurzeln), \emph{zum Beispiel} für $p=3,5,7,11,23,47,59,83,107$ usw. Als Folgerung sei hier festgehalten, dass der Index von $-1$ stets $\equiv\frac{p-1}{2}\,(\operatorname{mod.}p-1)$ ist, ganz gleich, welche primitive Wurzel als Basis gewählt wird. Denn $2\operatorname{Ind.}(-1)\equiv0\,(\operatorname{mod.}p-1)$. Also ist $\operatorname{Ind.}(-1)$ entweder $\equiv0$ oder $\equiv\frac{p-1}{2}\,(\operatorname{mod.}p-1)$. Nun ist aber $0$ immer der Index von $+1$, und $+1$ und $-1$ müssen stets verschiedene Indizes haben (abgesehen vom Fall $p=2$, den wir hier nicht weiter beachten müssen).

\Article{63}
In Artikel 60 haben wir gezeigt, dass der Ausdruck ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ genau $\delta$ verschiedene Werte oder gar keinen hat, wenn $\delta$ der größte gemeinsame Teiler der Zahlen $n,p-1$ ist. Wie wir eben die Gleichwertigkeit von ${}^{n}\!\surd {A}$ und ${}^{\delta}\!\surd {A}$ für $A\equiv1$ gezeigt haben, beweisen wir nun allgemeiner, dass sich der Ausdruck ${}^{n}\!\surd {A}$ stets auf einen anderen Ausdruck ${}^{\delta}\!\surd {B}$ zurückführen lässt, mit dem er gleichwertig ist. Bezeichnen wir einen beliebigen Wert des ersten mit $x$, so ist $x^n\equiv A$. Nun
\SourceLeaf{56}sei $t$ irgendein Wert von $\frac{\delta}{n}\,(\operatorname{mod.}p-1)$; dass dieser Ausdruck wirkliche Werte hat, ergibt sich aus Artikel 31. Dann ist $x^{tn}\equiv A^t$, aber $x^{tn}\equiv x^\delta$ wegen $tn\equiv\delta\,(\operatorname{mod.}p-1)$. Also ist $x^\delta\equiv A^t$, und jeder Wert von ${}^{n}\!\surd {A}$ ist somit auch ein Wert von ${}^{\delta}\!\surd {A^t}$. Sobald ${}^{n}\!\surd {A}$ wirkliche Werte hat, ist dieser Ausdruck daher mit ${}^{\delta}\!\surd {A^t}$ vollständig gleichwertig, da er weder andere noch weniger Werte hat. Hat dagegen ${}^{n}\!\surd {A}$ keinen wirklichen Wert, so kann ${}^{\delta}\!\surd {A^t}$ trotzdem wirkliche Werte haben.

\emph{Beispiel.} Sucht man die Werte des Ausdrucks ${}^{21}\!\surd {2}\,(\operatorname{mod.}31)$, so ist der größte gemeinsame Teiler von $21$ und $30$ gleich $3$, und ein Wert von $\frac{3}{21}\,(\operatorname{mod.}30)$ ist $3$. Hat also ${}^{21}\!\surd {2}$ wirkliche Werte, so ist dieser Ausdruck mit ${}^{3}\!\surd {2^3}$ oder ${}^{3}\!\surd {8}$ gleichwertig. Tatsächlich findet man, dass die Werte des letzteren Ausdrucks, nämlich $2,10.19$, auch dem ersten genügen.

\Article{64}
Damit wir diese Rechnung nicht womöglich vergeblich ausführen, brauchen wir eine Regel, die sofort entscheidet, ob ${}^{n}\!\surd {A}$ wirkliche Werte hat oder nicht. Mit einer Indextafel ist dies leicht: Nach Artikel 60 gibt es wirkliche Werte, wenn der Index von $A$ bei einer beliebigen primitiven Wurzel als Basis durch $\delta$ teilbar ist; andernfalls gibt es keine. Man kann das aber auch ohne eine solche Tafel feststellen. Setzen wir nämlich den Index von $A$ gleich $k$, so ist, falls dieser durch $\delta$ teilbar ist, auch $\frac{k(p-1)}{\delta}$ durch $p-1$ teilbar, und umgekehrt. Nun ist aber der Index der Zahl $A^{\frac{p-1}{\delta}}$ gleich $\frac{k(p-1)}{\delta}$. Hat also ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ wirkliche Werte, so ist $A^{\frac{p-1}{\delta}}$ der Eins kongruent, andernfalls nicht. Im Beispiel des vorigen Artikels gilt etwa $2^{10}=1024\equiv1\,(\operatorname{mod.}31)$, woraus folgt, dass ${}^{21}\!\surd {2}\,(\operatorname{mod.}31)$ wirkliche Werte hat.
Ebenso erfahren wir daraus, dass ${}^{2}\!\surd {-1}\,(\operatorname{mod.}p)$ immer zwei wirkliche Werte hat, wenn $p$ von der Form $4m+1$ ist, dagegen keinen, wenn $p$ von der Form $4m+3$ ist; denn $(-1)^{2m}=1$ und $(-1)^{2m+1}=-1$. Diesen schönen Satz, den man gewöhnlich so ausspricht: \emph{Ist $p$ eine Primzahl der Form $4m+1$, so lässt sich eine Quadratzahl $aa$ finden, sodass $aa+1$ durch $p$ teilbar ist; ist dagegen $p$ von der Form $4m-1$, so gibt es eine solche Quadratzahl nicht}, hat Euler auf diese Weise bewiesen, \emph{Comm. nov. Acad. Petrop. T.} XVIII, \emph{p.} 112, für das Jahr 1773. Einen anderen Beweis hatte er schon viel früher gegeben, \emph{Comm. nov. T.} V, \emph{p.} 5, erschienen 1760. In einer früheren Abhandlung, \emph{Comm. nov. T.} IV, \emph{p.} 25, hatte er die Sache noch nicht
\SourceLeaf{57}abgeschlossen. Später gab auch La Grange einen Beweis des Satzes, \emph{Nouveaux Mém. de l'Ac. de Berlin A.} 1775, \emph{p.} 342. Einen weiteren Beweis geben wir im nächsten Abschnitt, wo dieser Gegenstand eigens behandelt wird.

\Article{65}
Wir haben gezeigt, wie sich alle Ausdrücke ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ auf solche zurückführen lassen, bei denen $n$ ein Teiler von $p-1$ ist, und haben ein Kriterium dafür gefunden, ob wirkliche Werte existieren. Nun betrachten wir solche Ausdrücke ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$, bei denen $n$ ein Teiler von $p-1$ ist, genauer. Zuerst zeigen wir, wie die einzelnen Werte eines Ausdrucks miteinander zusammenhängen; dann geben wir einige Verfahren an, mit denen man oft einen Wert finden kann.

\emph{Erstens:} Ist $A\equiv1$ und $r$ einer der $n$ Werte von ${}^{n}\!\surd {1}\,(\operatorname{mod.}p)$, gilt also $r^n\equiv1\,(\operatorname{mod.}p)$, so sind auch alle Potenzen von $r$ Werte dieses Ausdrucks. Dabei gibt es so viele verschiedene Werte, wie der Exponent angibt, zu dem $r$ gehört (Artikel 48). Gehört also der Wert $r$ zum Exponenten $n$, so umfassen die Potenzen von $r$, nämlich $r,r^2,r^3\GaussFourDots r^n$ (wobei man die letzte durch die \emph{Eins} ersetzen kann), alle Werte des Ausdrucks ${}^{n}\!\surd {1}\,(\operatorname{mod.}p)$. Welche Hilfsmittel es gibt, um solche zum Exponenten $n$ gehörigen Werte zu finden, erläutern wir in Abschnitt VIII ausführlicher.

\emph{Zweitens.} Ist $A$ der Eins inkongruent und ein Wert von ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$, etwa $z$, bekannt, so erhält man daraus die übrigen wie folgt. Die Werte von ${}^{n}\!\surd {1}$ seien

\[1,\ r,\ r^2\ldots r^{n-1}\]

wie eben gezeigt. Dann sind sämtliche Werte von ${}^{n}\!\surd {A}$ die folgenden:

\[z,\ zr,\ zr^2\GaussFourDots zr^{n-1}\]

Sie alle genügen der Kongruenz $x^n\equiv A$. Setzt man nämlich einen beliebigen von ihnen $\equiv zr^k$, so ist seine Potenz mit dem Exponenten $n$, nämlich $z^n r^{nk}$, wegen $r^n\equiv1$ und $z^n\equiv A$ der Zahl $A$ kongruent. Dass sie alle verschieden sind, ergibt sich leicht aus Artikel 23. Mehr Werte als diese, deren Anzahl $n$ ist, kann der Ausdruck ${}^{n}\!\surd {A}$ aber nicht haben. Ist also \emph{zum Beispiel} ein Wert von ${}^{2}\!\surd {A}$ gleich $z$, so ist der andere $-z$. Schließlich
\SourceLeaf{58}müssen wir daraus folgern, dass man nicht alle Werte von ${}^{n}\!\surd {A}$ finden kann, ohne zugleich sämtliche Werte von ${}^{n}\!\surd {1}$ zu kennen.

\Article{66}
Als Zweites wollten wir zeigen, in welchem Fall sich ein Wert von ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ direkt finden lässt; dabei setzen wir voraus, dass $n$ ein Teiler von $p-1$ ist. Dies ist möglich, wenn ein Wert einer Potenz von $A$ kongruent ist. Da dieser Fall recht oft vorkommt, lohnt es sich, etwas dabei zu verweilen. Ein solcher Wert, \emph{falls es einen gibt,} sei $z$; es gelte also $z\equiv A^k$ und $A\equiv z^n\,(\operatorname{mod.}p)$. Daraus folgt $A\equiv A^{kn}$. Kennt man also eine Zahl $k$, für die $A\equiv A^{kn}$ gilt, so ist $A^k$ ein gesuchter Wert. Diese Bedingung ist aber gleichbedeutend mit $1\equiv kn\,(\operatorname{mod.}t)$, wobei $t$ den Exponenten bezeichnet, zu dem $A$ gehört (Artikel 46, 48). Damit diese Kongruenz lösbar ist, muss $n$ zu $t$ teilerfremd sein. In diesem Fall gilt $k\equiv\frac{1}{n}\,(\operatorname{mod.}t)$. Haben dagegen $t$ und $n$ einen gemeinsamen Teiler außer der Eins, so kann kein Wert $z$ einer Potenz von $A$ kongruent sein.

\Article{67}
Für diese Lösung müssen wir allerdings $t$ kennen. Sehen wir also, wie man vorgehen kann, wenn diese Zahl unbekannt ist. Zunächst ist leicht einzusehen, dass $t$ ein Teiler von $\frac{p-1}{n}$ sein muss, sofern ${}^{n}\!\surd {A}\,(\operatorname{mod.}p)$ wirkliche Werte hat, wie wir hier stets voraussetzen. Sei nämlich $y$ ein beliebiger Wert. Dann gilt sowohl $y^{p-1}\equiv1$ als auch $y^n\equiv A\,(\operatorname{mod.}p)$. Erhebt man beide Seiten der letzteren Kongruenz zur Potenz mit dem Exponenten $\frac{p-1}{n}$, so erhält man $A^{\frac{p-1}{n}}\equiv1$. Damit ist $\frac{p-1}{n}$ durch $t$ teilbar (Artikel 48). Ist nun $\frac{p-1}{n}$ zu $n$ teilerfremd, so lässt sich die Kongruenz $kn\equiv1$ des vorigen Artikels auch nach dem Modul $\frac{p-1}{n}$ lösen. Ein Wert von $k$, der die Kongruenz nach diesem Modul erfüllt, erfüllt sie offenbar auch nach dem Modul $t$, der ein Teiler von $\frac{p-1}{n}$ ist (Artikel 5). Damit ist das Gesuchte gefunden. Ist dagegen $\frac{p-1}{n}$ zu $n$ nicht teilerfremd, so entferne man sämtliche Primfaktoren von $\frac{p-1}{n}$, die zugleich $n$ teilen, aus $\frac{p-1}{n}$. So erhalten wir eine Zahl $\frac{p-1}{nq}$, die zu $n$ teilerfremd ist. Dabei bezeichnet $q$ das Produkt aller entfernten Primfaktoren. Gilt nun die Bedingung aus dem vorigen Artikel, dass $t$ zu $n$ teilerfremd ist, so ist auch $t$ zu $q$ teilerfremd und teilt somit ebenfalls $\frac{p-1}{nq}$. Löst man also die Kongruenz $kn\equiv1\,(\operatorname{mod.}\frac{p-1}{nq})$ (was möglich ist, da $n$ zu $\frac{p-1}{nq}$ teilerfremd ist), so erfüllt der Wert von $k$ die Kongruenz auch nach dem Modul
\SourceLeaf{59}$t$, wie verlangt. Das ganze Verfahren besteht darin, eine Zahl zu finden, die an die Stelle des unbekannten $t$ treten kann. Wir müssen uns aber gut merken, dass wir, wenn $\frac{p-1}{n}$ zu $n$ nicht teilerfremd ist, die Bedingung des vorigen Artikels vorausgesetzt haben. Gilt sie nicht, so sind alle Schlüsse falsch. Finden wir beim unbedachten Befolgen der angegebenen Regeln für $z$ einen Wert, dessen Potenz mit dem Exponenten $n$ der Zahl $A$ nicht kongruent ist, so zeigt das, dass die Bedingung nicht gilt und dieses Verfahren überhaupt nicht anwendbar ist.

\Article{68}
Aber auch in diesem Fall kann die bereits geleistete Arbeit oft nützlich sein. Es lohnt sich zu untersuchen, wie dieser falsche Wert mit den richtigen zusammenhängt. Nehmen wir also an, die Zahlen $k,z$ seien regelgerecht bestimmt, aber $z^n$ sei nicht $\equiv A\,(\operatorname{mod.}p)$. Können wir nun die Werte von ${}^{n}\!\surd{\frac{A}{z^n}}\,(\operatorname{mod.}p)$ bestimmen, so erhalten wir durch Multiplikation jedes einzelnen mit $z$ die Werte von ${}^{n}\!\surd{A}$. Ist nämlich $v$ ein Wert von ${}^{n}\!\surd{\frac{A}{z^n}}$, so gilt $(vz)^n\equiv A$. Der Ausdruck ${}^{n}\!\surd{\frac{A}{z^n}}$ ist aber insofern einfacher als ${}^{n}\!\surd{A}$, als $\frac{A}{z^n}\,(\operatorname{mod.}p)$ meistens zu einem kleineren Exponenten gehört als $A$. Genauer: Ist der größte gemeinsame Teiler der Zahlen $t,q$ gleich $d$, so gehört $\frac{A}{z^n}\,(\operatorname{mod.}p)$ zum Exponenten $d$. Dies beweist man so. Setzt man den Wert von $z$ ein, so erhält man $\frac{A}{z^n}\equiv\frac{1}{A^{kn-1}}\,(\operatorname{mod.}p)$. Nun ist $kn-1$ durch $\frac{p-1}{nq}$ teilbar (voriger Artikel), $\frac{p-1}{n}$ aber durch $t$ (ebenda), oder $\frac{p-1}{nd}$ durch $\frac{t}{d}$. Nach Voraussetzung ist jedoch $\frac{t}{d}$ zu $\frac{q}{d}$ teilerfremd. Also ist auch $\frac{p-1}{nd}$ durch $\frac{tq}{dd}$ teilbar, oder $\frac{p-1}{nq}$ durch $\frac{t}{d}$, und damit auch $kn-1{}^{\prime}$ durch $\frac{t}{d}$ sowie $(kn-1)d$ durch $t$. Daher ist $A^{(kn-1)d}\equiv1\,(\operatorname{mod.}p)$. Daraus ergibt sich leicht, dass $\frac{A}{z^n}$, zur Potenz mit dem Exponenten $d$ erhoben, der Eins kongruent ist. Dass $\frac{A}{z^n}$ nicht zu einem kleineren Exponenten als $d$ gehören kann, lässt sich zwar leicht beweisen; da wir es aber für unseren Zweck nicht brauchen, verweilen wir nicht dabei. Wir können also sicher sein, dass $\frac{A}{z^n}\,(\operatorname{mod.}p)$ stets zu einem kleineren Exponenten gehört als $A$, mit einer einzigen Ausnahme: wenn $t$ ein Teiler von $q$ ist, also $d=t$.

Was bringt es uns aber, dass $\frac{A}{z^n}$ zu einem kleineren Exponenten gehört als $A$? Es gibt mehr Zahlen, die als $A$ auftreten können, als solche, die als $\frac{A}{z^n}$ auftreten können. Wenn mehrere solche Ausdrücke ${}^{n}\!\surd{A}$ nach demselben Modul auszuwerten sind, gewinnen wir dadurch, dass wir mehrere aus derselben Quelle erhalten können. So können wir \emph{zum Beispiel} stets mindestens einen Wert von ${}^{2}\!\surd{A}\,(\operatorname{mod.}29)$ bestimmen,
\SourceLeaf{60}wenn nur die Werte von ${}^{2}\!\surd{-1}\,(\operatorname{mod.}29)$ (nämlich $\pm12$) bekannt sind. Aus dem vorigen Artikel ergibt sich leicht, dass sich ein Wert solcher Ausdrücke stets direkt bestimmen lässt, wenn $t$ ungerade ist, und dass $d$ dann $=2$ ist, wenn $t$ gerade ist. Außer $-1$ gehört aber keine Zahl zum Exponenten $2$.

\emph{Beispiele.} Gesucht ist ${}^{3}\!\surd{31}\,(\operatorname{mod.}37)$. Hier ist $p-1=36$, $n=3$, $\frac{p-1}{3}=12$, also $q=3$. Es muss daher $3k\equiv1\,(\operatorname{mod.}4)$ gelten, was man mit $k=3$ erreicht. Damit ist $z\equiv31^3\,(\operatorname{mod.}37)\equiv6$, und tatsächlich findet man $6^3\equiv31\,(\operatorname{mod.}37)$. Sind die Werte von ${}^{3}\!\surd{1}\,(\operatorname{mod.}37)$ bekannt, so lassen sich auch die übrigen Werte von ${}^{3}\!\surd{6}$ bestimmen. Jene sind $1,10,26$. Multipliziert man $6$ mit ihnen, so erhält man die übrigen Werte $\equiv23$ und $8$.

Sucht man dagegen einen Wert von ${}^{2}\!\surd{3}\,(\operatorname{mod.}37)$, so ist $n=2$, $\frac{p-1}{n}=18$, also $q=2$. Daher muss $2k\equiv1\,(\operatorname{mod.}9)$ gelten, woraus $k\equiv5\,(\operatorname{mod.}9)$ folgt. Somit ist $z\equiv3^5\equiv21\,(\operatorname{mod.}37)$. Doch $21^2$ ist nicht $\equiv3$, sondern $\equiv34$. Nun ist aber $\frac{3}{34}\,(\operatorname{mod.}37)\equiv-1$ und ${}^{2}\!\surd{-1}\,(\operatorname{mod.}37)\equiv\pm6$, woraus man die richtigen Werte $\pm6\,.\,21\equiv\pm15$ erhält.

Das ist etwa alles, was wir hier über das Auswerten solcher Ausdrücke mitteilen können. Direkte Methoden werden offenbar oft recht langwierig. Dieser Nachteil betrifft aber fast alle direkten Methoden in der Zahlentheorie; deshalb wollten wir es nicht versäumen zu zeigen, was sie hier leisten können. Auch ist anzumerken, dass es nicht zu unserem Vorhaben gehört, die besonderen Kunstgriffe einzeln zu erläutern, die sich Geübten häufig von selbst anbieten.

\begin{center}\emph{Zusammenhang der Indizes in verschiedenen Systemen.}\end{center}

\Article{69}
Wir kehren nun zu den Wurzeln zurück, die wir primitive genannt haben. Wir haben gezeigt, dass bei jeder primitiven Wurzel als Basis alle Zahlen, deren Indizes zu $p-1$ teilerfremd sind, ebenfalls primitive Wurzeln sind, und keine anderen. Damit ergibt sich zugleich unmittelbar die Anzahl der primitiven Wurzeln; siehe Artikel 53. Welche primitive Wurzel wir als Basis wählen, steht uns im Allgemeinen frei. Also kann es auch hier, wie beim Rechnen mit Logarithmen, gewissermaßen verschiedene Systeme geben\begingroup\renewcommand{\thefootnote}{*)}\footnote{Der Unterschied besteht allerdings darin, dass es bei den Logarithmen unendlich viele Systeme gibt, hier dagegen nur so viele wie primitive Wurzeln. Kongruente Basen erzeugen offenbar dasselbe System.}\endgroup.
\SourceLeaf{61}Sehen wir, wie diese zusammenhängen. Seien $a,b$ zwei primitive Wurzeln und $m$ eine weitere Zahl. Wählt man $a$ als Basis, so sei der Index von $b$ $\equiv\beta$ und der Index von $m$ $\equiv\mu\,(\operatorname{mod.}p-1)$. Wählt man dagegen $b$ als Basis, so sei der Index von $a$ $\equiv\alpha$ und der von $m$ $\equiv\nu\,(\operatorname{mod.}p-1)$. Dann ist $\alpha\beta\equiv1\,(\operatorname{mod.}p-1)$. Denn $a^\beta\equiv b$, also nach Voraussetzung $a^{\alpha\beta}\equiv b^\alpha\equiv a\,(\operatorname{mod.}p)$, und damit $\alpha\beta\equiv1\,(\operatorname{mod.}p-1)$. Ebenso findet man $\nu\equiv\alpha\mu$ und $\mu\equiv\beta\nu\,(\operatorname{mod.}p-1)$. Hat man also eine Indextafel für die Basis $a$, so lässt sie sich leicht in eine Tafel zur Basis $b$ umwandeln. Ist nämlich bei der Basis $a$ der Index von $b$ $\equiv\beta$, so ist bei der Basis $b$ der Index von $a$ $\equiv\frac{1}{\beta}\,(\operatorname{mod.}p-1)$. Multipliziert man sämtliche Indizes der Tafel mit dieser Zahl, so erhält man alle Indizes zur Basis $b$.

\Article{70}
Eine gegebene Zahl kann zwar verschiedene Indizes erhalten, wenn man verschiedene primitive Wurzeln als Basis nimmt; doch haben sie alle mit $p-1$ denselben größten gemeinsamen Teiler. Ist nämlich bei der Basis $a$ der Index der gegebenen Zahl gleich $m$ und bei der Basis $b$ gleich $n$, und nimmt man an, die größten gemeinsamen Teiler dieser Indizes mit $p-1$, nämlich $\mu,\nu$, seien ungleich, so ist einer größer, etwa $\mu>\nu$. Damit teilt $\mu$ die Zahl $n$ nicht. Bezeichnet man aber den Index von $a$ bei der Basis $b$ mit $\alpha$, so gilt nach dem vorigen Artikel $n\equiv\alpha m\,(\operatorname{mod.}p-1)$. Also teilt $\mu$ auch $n$, \emph{entgegen der Annahme.}

Dass dieser größte gemeinsame Teiler der Indizes einer gegebenen Zahl und von $p-1$ nicht von der Basis abhängt, ergibt sich auch daraus, dass er gleich $\frac{p-1}{t}$ ist. Dabei bezeichnet $t$ den Exponenten, zu dem die Zahl gehört, um deren Indizes es geht. Ist nämlich der Index für irgendeine Basis gleich $k$, so ist $t$ die kleinste Zahl, mit der man $k$ multiplizieren muss, um ein Vielfaches von $p-1$ zu erhalten, abgesehen von null (siehe Artikel 48, 58). Sie ist also der kleinste Wert von $\frac{0}{k}\,(\operatorname{mod.}p-1)$ außer null. Dass dieser dem größten gemeinsamen Teiler der Zahlen $k$ und $p-1$ gleich ist, ergibt sich ohne Schwierigkeit aus Artikel 29.

\Article{71}
Ferner lässt sich leicht zeigen, dass man die Basis stets so wählen kann, dass eine zum Exponenten $t$ gehörige Zahl jeden vorgegebenen Index erhält, dessen größter gemeinsamer Teiler mit $p-1$ den Wert $=\frac{p-1}{t}$ hat. Bezeichnen wir diesen Teiler kurz mit $d$. Der gewünschte Index sei $\equiv dm$, und wenn eine beliebige
\SourceLeaf{62}primitive Wurzel $a$ als Basis genommen wird, sei der Index der gegebenen Zahl $\equiv dn$. Dann sind $m,n$ zu $\frac{p-1}{d}$ oder $t$ teilerfremd. Ist nun $\varepsilon$ ein Wert von $\frac{dn}{dm}\,(\operatorname{mod.}p-1)$ und zugleich zu $p-1$ teilerfremd, so ist $a^\varepsilon$ eine primitive Wurzel. Nimmt man sie als Basis, so erhält die gegebene Zahl den Index $dm$, wie verlangt (denn $a^{\varepsilon dm}\equiv a^{dn}\equiv$ der gegebenen Zahl). Dass aber $\frac{dn}{dm}\,(\operatorname{mod.}p-1)$ zu $p-1$ teilerfremde Werte hat, beweist man wie folgt. Dieser Ausdruck ist mit $\frac{n}{m}\,(\operatorname{mod.}\frac{p-1}{d})$ oder $\frac{n}{m}\,(\operatorname{mod.}t)$ gleichwertig; siehe Artikel 31, 2. Alle seine Werte sind zu $t$ teilerfremd. Hätte nämlich ein Wert $e$ einen gemeinsamen Teiler mit $t$, so müsste dieser auch $me$ teilen und damit auch $n$, dem $me$ nach $t$ kongruent ist. Das widerspricht der Voraussetzung, dass $n$ zu $t$ teilerfremd ist. Teilen also sämtliche Primteiler von $p-1$ auch $t$, so sind \emph{alle} Werte von $\frac{n}{m}\,(\operatorname{mod.}t)$ zu $p-1$ teilerfremd, und ihre Anzahl ist $=d$. Enthält dagegen $p-1$ noch andere Primteiler $f,g,h$ usw., die $t$ nicht teilen, so wähle man irgendeinen Wert und schreibe $\frac{n}{m}\,(\operatorname{mod.}t)\equiv e$. Da nun sämtliche Zahlen $t,f,g,h$ usw. paarweise teilerfremd sind, lässt sich eine Zahl $\varepsilon$ finden, die nach $t$ der Zahl $e$, nach $f,g,h$ usw. dagegen beliebigen zu diesen jeweils teilerfremden Zahlen kongruent ist (Artikel 32). Eine solche Zahl ist durch keinen Primfaktor von $p-1$ teilbar und daher zu $p-1$ teilerfremd, wie verlangt. Schließlich ergibt sich aus der Kombinationslehre ohne Schwierigkeit die Anzahl $=\frac{p-1\,.\,f-1\,.\,g-1\,.\,h-1.\ \mathrm{usw.}}{t\,.\,f\,.\,g\,.\,h\,.\,\mathrm{usw.}}$ dieser Werte. Damit diese Abschweifung nicht zu umfangreich wird, lassen wir den Beweis weg, da er für unseren Zweck nicht besonders nötig ist.

\begin{center}\emph{Basen für besondere Zwecke.}\end{center}

\Article{72}
Welche primitive Wurzel als Basis gewählt wird, ist im Allgemeinen völlig beliebig. Manchmal bieten aber bestimmte Basen besondere Vorteile gegenüber anderen. In Tafel I haben wir stets die Zahl $10$ als Basis gewählt, wenn sie eine primitive Wurzel war. Andernfalls haben wir die Basis immer so bestimmt, dass der Index von $10$ möglichst klein wurde, \emph{das heißt} $=\frac{p-1}{t}$. Dabei bezeichnet $t$ den Exponenten, zu dem $10$ gehört. Was wir dadurch gewinnen, zeigen wir in Abschnitt VI, wo dieselbe Tafel noch für andere Zwecke verwendet wird. Da aber, wie aus dem vorigen Artikel hervorgeht, auch hier noch eine Wahl bleiben kann, haben wir eine feste Regel getroffen: Von allen primitiven Wurzeln, die das Verlangte leisten, haben wir stets die \emph{kleinste} als Basis gewählt. So hat für $p=73$, wobei $t=8$ und $d=9$ ist, $a^\varepsilon$ genau $\frac{72\,.\,2}{8\,.\,3}$, \emph{das heißt} $6$ Werte, nämlich $5,14,20,28,39,40$. Wir haben also den kleinsten, $5$, als Basis genommen.

\clearpage
%% ---- begin sections/third_section_73_93.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{63}
\begin{center}\emph{Ein Verfahren zum Finden primitiver Wurzeln.}\end{center}

\Article{73}
Die Methoden zum Finden primitiver Wurzeln beruhen größtenteils auf Probieren. Verbindet man das, was wir in Artikel 55 gezeigt haben, mit dem, was wir weiter unten zur Lösung der Kongruenz $x^n\equiv1$ angeben, so hat man fast alles, was direkte Methoden leisten können. Euler räumt in \emph{Opusc. Analyt. T.} I, \emph{p.} 152 ein, dass es äußerst schwierig scheine, diese Zahlen zu bestimmen, und dass ihre Natur zu den tiefsten Geheimnissen der Zahlen gehöre. Durch Probieren lassen sie sich aber wie folgt recht bequem bestimmen. Geübte werden die langwierige Rechnung mit verschiedenen besonderen Kunstgriffen abkürzen können; diese lernt man durch Übung viel schneller als durch Regeln.

$1^{0}$. Man wähle eine beliebige zu $p$ (so bezeichnen wir stets den Modul) teilerfremde Zahl $a$. Meist verkürzt es die Rechnung, eine möglichst kleine Zahl zu nehmen, \emph{zum Beispiel} $2$. Dann bestimme man ihre Periode (Artikel 46), \emph{das heißt} die kleinsten Reste ihrer Potenzen, bis man eine Potenz $a^t$ erreicht, deren kleinster Rest $1$ ist\HistoricalNote{*)}{Man sieht unmittelbar, dass die Potenzen selbst nicht bekannt sein müssen. Denn der kleinste Rest jeder Potenz lässt sich leicht aus dem kleinsten Rest der vorigen gewinnen.}. Ist nun $t=p-1$, so ist $a$ eine primitive Wurzel.

$2^{0}$. Ist dagegen $t<p-1$, so nehme man eine andere Zahl $b$, die in der Periode von $a$ nicht vorkommt, und bestimme ebenso ihre Periode. Bezeichnet man den Exponenten, zu dem $b$ gehört, mit $u$, so erkennt man leicht, dass $u$ weder gleich $t$ noch ein echter Teiler davon sein kann. In beiden Fällen wäre nämlich $b^t\equiv1$, was unmöglich ist, da die Periode von $a$ alle Zahlen umfasst, deren Potenz mit dem Exponenten $t$ der Eins kongruent ist (Artikel 53). Ist $u$ $=p-1$, so ist $b$ eine primitive Wurzel. Ist $u$ zwar nicht $=p-1$, aber doch ein Vielfaches von $t$, so kennen wir nun eine Zahl, die zu einem größeren Exponenten gehört, und sind unserem Ziel näher: eine Zahl zu finden, die zum \emph{größten} Exponenten gehört. Ist $u$ weder $=p-1$ noch ein Vielfaches von $t$, so können wir trotzdem eine Zahl finden, deren Exponent größer als $t,u$ ist, nämlich gleich dem kleinsten gemeinsamen Vielfachen von $t,u$. Dieses sei $=y$. Man zerlege $y$ in zwei teilerfremde Faktoren $m,n$, von denen einer $t$, der andere $u$ teilt\HistoricalNote{\ensuremath{\dagger})}{Wie dies möglich ist, ergibt sich leicht aus Artikel 18. Man zerlege $y$ in verschiedene Primzahlen oder Potenzen verschiedener Primzahlen. Jeder dieser Faktoren teilt eine der Zahlen $t,u$ oder auch beide. Man ordne jeden der Zahl $t$ oder der Zahl $u$ zu, je nachdem, welche er teilt. Teilt er beide, so ist die Zuordnung beliebig. Das Produkt der $t$ zugeordneten Faktoren sei $=m$, das Produkt der übrigen $=n$. Dann erkennt man leicht, dass $m$ die Zahl $t$, $n$ die Zahl $u$ teilt und $mn=y$ gilt.}. Man bilde nun die Potenz mit dem Exponenten $\frac{t}{m}$ von $a$, setze sie $\equiv A$, und die
\SourceLeaf{64}Potenz mit dem Exponenten $\frac{u}{n}$ von $b$, die man $\equiv B\,(\operatorname{mod.}p)$ setze. Das Produkt $AB$ gehört dann zum Exponenten $n$. Denn offenbar gehört $A$ zum Exponenten $m$ und $B$ zum Exponenten $n$. Also gehört das Produkt $AB$ zu $mn$, weil $m,n$ teilerfremd sind. Das lässt sich genauso beweisen wie in Artikel 55, II.

$3^{0}$. Ist nun $y=p-1$, so ist $AB$ eine primitive Wurzel. Andernfalls muss man wie zuvor eine andere Zahl nehmen, die in der Periode von $AB$ nicht vorkommt. Diese ist entweder eine primitive Wurzel oder gehört zu einem größeren Exponenten als $y$, oder man kann wenigstens mit ihrer Hilfe wie zuvor eine Zahl finden, die zu einem größeren Exponenten als $y$ gehört. Da die Zahlen, die man durch Wiederholen dieses Verfahrens erhält, zu stetig wachsenden Exponenten gehören, findet man schließlich eine Zahl, die zum \emph{größten} Exponenten gehört, \emph{das heißt} eine primitive Wurzel, \emph{wie verlangt.}

\Article{74}
Ein Beispiel macht diese Regeln deutlicher. Sei $p=73$, und gesucht sei eine primitive Wurzel dafür. Versuchen wir zuerst die Zahl $2$, deren Periode lautet:

\[\setlength{\arraycolsep}{2.5pt}\begin{array}{@{}rrrrrrrrrrl@{}}
1.&2.&4.&8.&16.&32.&64.&55.&37.&1&\text{usw.}\\
0.&1.&2.&3.&4.&5.&6.&7.&8.&9&\text{usw.}
\end{array}\]

Da schon die Potenz mit dem Exponenten $9$ der Eins kongruent ist, ist $2$ keine primitive Wurzel. Man versuche eine andere Zahl, die in der Periode von $2$ nicht vorkommt, \emph{zum Beispiel} $3$, mit der Periode

\[\setlength{\arraycolsep}{2.5pt}\begin{array}{@{}rrrrrrrrrrrrrl@{}}
1.&3.&9.&27.&8.&24.&72.&70.&64.&46.&65.&49.&1&\text{usw.}\\
0.&1.&2.&3.&4.&5.&6.&7.&8.&9.&10.&11.&12&\text{usw.}
\end{array}\]

Also ist auch $3$ keine primitive Wurzel. Das kleinste gemeinsame Vielfache der Exponenten, zu denen $2,3$ gehören, \emph{also} der Zahlen $9,12$, ist aber $36$. Nach den Regeln des vorigen Artikels zerlegt man es in die Faktoren $9$ und $4$. Man muss also $2$ zur Potenz mit dem Exponenten $\frac{9}{9}$ erheben, \emph{das heißt} die Zahl $2$ selbst beibehalten, dagegen $3$ zur Potenz mit dem Exponenten $3$ erheben. Ihr Produkt ist $54$ und gehört somit zum Exponenten $36$. Berechnet man schließlich die Periode von $54$ und versucht erneut eine darin nicht enthaltene Zahl, \emph{zum Beispiel} $5$, so findet man, dass diese eine primitive Wurzel ist.

\SourceLeaf{65}
\begin{center}\emph{Verschiedene Sätze über Perioden und primitive Wurzeln.}\end{center}

\Article{75}
Bevor wir diesen Gegenstand verlassen, geben wir einige Sätze an, die wegen ihrer Einfachheit Beachtung verdienen dürften.

\emph{Das Produkt aller Glieder der Periode einer beliebigen Zahl ist $\equiv1$, wenn ihre Anzahl, also der Exponent, zu dem die Zahl gehört, ungerade ist, und $\equiv-1$, wenn dieser Exponent gerade ist.}

\emph{Beispiel.} Für den Modul $13$ besteht die Periode der Zahl $5$ aus den Gliedern $1,5,12,8$, deren Produkt $480\equiv-1\,(\operatorname{mod.}13)$ ist.

Nach demselben Modul besteht die Periode der Zahl $3$ aus den Gliedern $1,3,9$, deren Produkt $27\equiv1\,(\operatorname{mod.}13)$ ist.

\emph{Beweis.} Der Exponent, zu dem die Zahl gehört, sei $t$, ihr Index $\frac{p-1}{t}$. Bei geeigneter Wahl der Basis ist dies stets möglich (Artikel 71). Dann ist der Index des Produkts aller Periodenglieder

\[\equiv(1+2+3+\text{usw.}+t-1)\frac{p-1}{t}=\frac{(t-1)(p-1)}{2}\]

\emph{also} $\equiv0\,(\operatorname{mod.}p-1)$, wenn $t$ ungerade ist, und $\equiv\frac{p-1}{2}$, wenn $t$ gerade ist. Im ersten Fall ist daher das Produkt $\equiv1\,(\operatorname{mod.}p)$, im zweiten $\equiv-1\,(\operatorname{mod.}p)$ (Artikel 62). \mbox{\emph{Q. E. D.}}

\Article{76}
Ist die Zahl im vorigen Satz eine primitive Wurzel, so umfasst ihre Periode sämtliche Zahlen $1,2,3\mathpunct{.\,.\,.\,.\,.\,.}\,p-1$, deren Produkt daher stets $\equiv-1$ ist (denn $p-1$ ist stets gerade, mit der einzigen Ausnahme $p=2$, in der $-1$ und $+1$ gleichwertig sind). Diesen schönen Satz, den man gewöhnlich so ausspricht: \emph{Das Produkt aller Zahlen unterhalb einer gegebenen Primzahl, um eins vermehrt, ist durch diese Primzahl teilbar}, hat Waring zuerst angegeben und Wilson, Esq., zugeschrieben, \emph{Meditt. algebr. Ed.} 3, \emph{p.} 380. Doch keiner von beiden konnte ihn beweisen. Waring räumt ein, dass der Beweis umso schwieriger scheine, als sich keine \emph{Bezeichnung} erfinden lasse, die eine Primzahl ausdrücke. --- Unserer Ansicht nach sollte man solche Wahrheiten aber eher aus Begriffen als aus Bezeichnungen gewinnen. Später gab La Grange einen Beweis, \emph{Nouv. M\'em. de l'Ac. de Berlin,} 1771. Er beruht auf der
\SourceLeaf{66}Betrachtung der Koeffizienten, die beim Ausmultiplizieren des Produkts

\[x+1.\,x+2.\,x+3\mathpunct{.\,.\,.\,.}\,x+p-1\]

\noindent entstehen. Setzt man nämlich dieses Produkt

\[\equiv x^{p-1}+Ax^{p-2}+Bx^{p-3}+\text{usw.}+Mx+N\]

\noindent so sind die Koeffizienten $A,B$ usw. $M$ durch $p$ teilbar; $N$ ist dagegen $=1.2.3\mathpunct{.\,.\,.\,.}\,p-1$. Für $x=1$ ist das Produkt nun durch $p$ teilbar, dann aber $\equiv1+N\,(\operatorname{mod.}p)$. Also muss $1+N$ durch $p$ teilbar sein.

Schließlich gab Euler in \emph{Opusc. analyt. T.} I, \emph{p.} 329 einen Beweis, der mit dem hier vorgetragenen übereinstimmt. Wenn solche Männer diesen Satz ihrer Überlegungen wert fanden, hoffen wir, dass man uns einen weiteren Beweis nicht verübeln wird.

\Article{77}
Ist nach dem Modul $p$ das Produkt zweier Zahlen $a,b$ der Eins kongruent, so nennen wir die Zahlen $a,b$ mit Euler \emph{Partner}. Nach dem vorigen Abschnitt hat dann jede positive Zahl unter $p$ genau einen positiven Partner unter $p$. Unter den Zahlen $1,2,3\mathpunct{.\,.\,.\,.}\,p-1$ sind, wie man leicht zeigt, nur $1$ und $p-1$ ihre eigenen Partner. Denn solche Zahlen sind Wurzeln der Kongruenz $xx\equiv1$. Da diese zweiten Grades ist, kann sie nicht mehr als zwei Wurzeln haben, \emph{also} keine anderen als $1$ und $p-1$. Lässt man diese beiden weg, so sind die übrigen Zahlen $2.3\mathpunct{.\,.\,.\,.}\,p-2$ paarweise Partner. Ihr Produkt ist daher $\equiv1$, also das Produkt aller Zahlen $1,2,3\mathpunct{.\,.\,.}\,p-1$ $\equiv p-1$ oder $\equiv-1$. \mbox{\emph{Q. E. D.}}

\emph{Zum Beispiel} bilden für $p=13$ die Zahlen $2,3,4\mathpunct{.\,.\,.\,.}\,11$ folgende Paare: $2$ mit $7$; $3$ mit $9$; $4$ mit $10$; $5$ mit $8$; $6$ mit $11$. Denn $2.7\equiv1$; $3.9\equiv1$ usw. Damit ist $2.3.4\mathpunct{.\,.\,.\,.}\,11\equiv1$, also $1.2.3\mathpunct{.\,.\,.\,.}\,12\equiv-1$.

\Needspace{9\baselineskip}
\Article{78}
Man kann den Wilsonschen Satz aber allgemeiner so formulieren: \emph{Das Produkt aller Zahlen, die kleiner als eine beliebige gegebene Zahl $A$ und zu ihr teilerfremd sind, ist nach $A$ der negativ oder positiv genommenen Eins kongruent.} Negativ nimmt man die Eins, wenn $A$ von der Form $p^m$ oder $2p^m$ ist, wobei $p$ eine
\SourceLeaf{67}von $2$ verschiedene Primzahl bezeichnet, und außerdem für $A=4$; in allen übrigen Fällen positiv. Der von Wilson angegebene Satz ist im ersten Fall enthalten. --- \emph{Zum Beispiel} ist für $A=15$ das Produkt der Zahlen $1,2,4,7,8,11,13,14$ $\equiv1\,(\operatorname{mod.}15)$. Der Kürze wegen fügen wir keinen Beweis hinzu. Wir bemerken nur, dass er wie im vorigen Artikel geführt werden kann, außer dass die Kongruenz $xx\equiv1$ mehr als zwei Wurzeln haben kann, was besondere Überlegungen erfordert. Auch aus der Betrachtung der Indizes könnte man einen Beweis gewinnen, ähnlich wie in Artikel 75, wenn man das hinzunimmt, was wir gleich über nichtprime Moduln vortragen werden.

\Article{79}
Wir kehren zur Aufzählung weiterer Sätze zurück (Artikel 75).

\emph{Die Summe aller Glieder der Periode einer beliebigen Zahl ist $\equiv0$}, wie im Beispiel aus Artikel 75: $1+5+12+8=26\equiv0\,(\operatorname{mod.}13)$.

\emph{Beweis.} Die Zahl, deren Periode wir betrachten, sei $=a$, und der Exponent, zu dem sie gehört, $=t$. Dann ist die Summe sämtlicher Periodenglieder
\[\equiv1+a+aa+a^3+\text{usw.}+a^{t-1}\equiv\frac{a^t-1}{a-1}\,(\operatorname{mod.}p)\]
Nun ist aber $a^t-1\equiv0$. Daher ist diese Summe stets $\equiv0$ (Artikel 22), außer wenn $a-1$ durch $p$ teilbar ist, also $a\equiv1$. Diesen Fall müssen wir somit ausnehmen, wenn wir auch ein einziges Glied eine \emph{Periode} nennen wollen.

\Article{80}
\emph{Das Produkt aller primitiven Wurzeln ist $\equiv1$}, mit der einzigen Ausnahme $p=3$; dann gibt es nur eine primitive Wurzel, nämlich $2$.

\emph{Beweis.} Nimmt man eine beliebige primitive Wurzel als Basis, so sind die Indizes aller primitiven Wurzeln die zu $p-1$ teilerfremden Zahlen, die kleiner als diese Zahl sind. Deren Summe, \emph{also} der Index des Produkts aller primitiven Wurzeln, ist $\equiv0\,(\operatorname{mod.}p-1)$, und somit das Produkt $\equiv1\,(\operatorname{mod.}p)$. Denn ist $k$ zu $p-1$ teilerfremd, so offenbar auch $p-1-k$ zu $p-1$. Also bilden je zwei zu $p-1$ teilerfremde Zahlen eine durch $p-1$ teilbare Summe. (Dabei kann $k$ niemals gleich $p-1-k$ sein, außer für $p-1=2$, also $p=3$, welchen Fall wir ausgenommen haben. In allen übrigen Fällen ist $\frac{p-1}{2}$ offenbar zu $p-1$ nicht teilerfremd.)

\SourceLeaf{68}
\Article{81}
\emph{Die Summe aller primitiven Wurzeln ist entweder} $\equiv0$ (wenn $p-1$ durch eine \emph{Quadratzahl} teilbar ist) \emph{oder $\equiv\pm1\,(\mathit{mod.}p)$} (wenn $p-1$ ein Produkt verschiedener Primzahlen ist; bei gerader Anzahl nimmt man das positive, bei ungerader das negative Vorzeichen).

\emph{Beispiele.} $1^{0}$ Für $p=13$ sind die primitiven Wurzeln $2,6,7,11$, deren Summe $26\equiv0\,(\operatorname{mod.}13)$ ist.

$2^{0}$ Für $p=11$ sind die primitiven Wurzeln $2,6,7,8$, deren Summe $23\equiv+1\,(\operatorname{mod.}11)$ ist.

$3^{0}$ Für $p=31$ sind die primitiven Wurzeln $3,11,12,13,17.\,21,22,24$, deren Summe $123\equiv-1\,(\operatorname{mod.}31)$ ist.

\emph{Beweis.} Oben haben wir gezeigt (Artikel 55, II): Ist $p-1$ $=a^{\alpha}b^{\beta}c^{\gamma}$ usw. (wobei $a,b,c$ usw. verschiedene Primzahlen bezeichnen), und sind $A,B,C$ usw. beliebige Zahlen, die zu den jeweiligen Exponenten $a^{\alpha},b^{\beta},c^{\gamma}$ usw. gehören, so stellen sämtliche Produkte $ABC$ usw. primitive Wurzeln dar. Leicht lässt sich auch zeigen, dass sich jede primitive Wurzel durch ein solches Produkt darstellen lässt, und zwar auf genau eine Weise\HistoricalNote{*)}{Man bestimme die Zahlen $\mathfrak{a},\mathfrak{b},\mathfrak{c}$ usw. so, dass $\mathfrak{a}\equiv1\,(\operatorname{mod.}a^{\alpha})$ und $\equiv0\,(\operatorname{mod.}b^{\beta}c^{\gamma}\text{usw.})$; $\mathfrak{b}\equiv1\,(\operatorname{mod.}b^{\beta})$ und $\equiv0\,(\operatorname{mod.}a^{\alpha}c^{\gamma}\text{usw.})$ usw. gilt (siehe Artikel 32). Dann wird $\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\text{usw.}\equiv1\,(\operatorname{mod.}p-1)$ (Artikel 19). Soll nun eine beliebige primitive Wurzel $r$ als Produkt $ABC$ usw. dargestellt werden, so nehme man $A\equiv r^{\mathfrak{a}},B\equiv r^{\mathfrak{b}},C\equiv r^{\mathfrak{c}}$ usw. Dabei gehört $A$ zum Exponenten $a^{\alpha}$, $B$ zum Exponenten $b^{\beta}$ usw. Das Produkt aller $A,B,C$ usw. ist $\equiv r\,(\operatorname{mod.}p)$. Schließlich erkennt man leicht, dass sich $A,B,C$ usw. nicht anders bestimmen lassen.}.

Diese Produkte können also an die Stelle der primitiven Wurzeln selbst treten. Da in ihnen alle Werte von $A$ mit allen Werten von $B$ usw. zu verbinden sind, ist die Summe aller Produkte gleich dem Produkt aus der Summe aller Werte von $A$, der Summe aller Werte von $B$, der Summe aller Werte von $C$ usw., wie aus der Kombinationslehre bekannt ist. Bezeichnen wir alle Werte von $A$; $B$ usw. mit $A,A^{\prime},A^{\prime\prime}$ usw.; $B,B^{\prime},B^{\prime\prime}$ usw. usw., so ist die Summe aller primitiven Wurzeln
\[\equiv(A+A^{\prime}+\text{usw.})(B+B^{\prime}+\text{usw.})\text{usw.}\]
Nun behaupte ich: Ist der Exponent $\alpha$ $=1$, so ist die Summe $A+A^{\prime}+A^{\prime\prime}+\text{usw.}$ $\equiv-1\,(\operatorname{mod.}p)$; ist dagegen $\alpha$ $>1$, so ist diese Summe $\equiv0$. Entsprechendes gilt für die übrigen Exponenten $\beta,\gamma$ usw. Sobald dies bewiesen ist, liegt die Wahrheit unseres Satzes
\SourceLeaf{69}auf der Hand. Ist nämlich $p-1$ durch eine Quadratzahl teilbar, so ist einer der Exponenten $\alpha,\beta,\gamma$ usw. größer als eins. Damit ist einer der Faktoren, deren Produkt der Summe aller primitiven Wurzeln kongruent ist, $\equiv0$, also auch das Produkt selbst. Ist dagegen $p-1$ durch keine Quadratzahl teilbar, so sind alle Exponenten $\alpha,\beta,\gamma$ usw. $=1$. Die Summe aller primitiven Wurzeln ist dann einem Produkt aus ebenso vielen Faktoren, jeder $\equiv-1$, kongruent, wie es Zahlen $a,b,c$ usw. gibt. Sie ist also $\equiv\pm1$, je nachdem, ob deren Anzahl gerade oder ungerade ist. Die Behauptungen beweist man wie folgt.

$1^{0}$. Ist $\alpha=1$ und gehört die Zahl $A$ zum Exponenten $a$, so sind die übrigen zu diesem Exponenten gehörigen Zahlen $A^2,A^3\GaussFourDots A^{a-1}$. Nun ist
\[1+A+A^2+A^3\GaussFourDots+A^{a-1}\]
die Summe einer vollständigen Periode, also $\equiv0$ (Artikel 79). Somit ist
\[A+A^2+A^3\GaussFourDots+A^{a-1}\equiv-1\]

$2^{0}$. Ist dagegen $\alpha>1$ und gehört die Zahl $A$ zum Exponenten $a^{\alpha}$, so erhält man die übrigen zu diesem Exponenten gehörigen Zahlen, indem man aus $A^2,A^3,A^4\GaussFourDots A^{a^{\alpha}-1}$ die Potenzen $A^a,A^{2a},A^{3a}$ usw. weglässt; siehe Artikel 53. Ihre Summe ist daher
\[\equiv1+A+A^2\GaussFourDots+A^{a^{\alpha}-1}-(1+A^a+A^{2a}\GaussFourDots+A^{a^{\alpha}-a})\]
\emph{also} der Differenz zweier Perioden kongruent und somit $\equiv0$. \mbox{\emph{Q. E. D.}}

\begin{center}\emph{Moduln, die Potenzen von Primzahlen sind.}\end{center}

\Article{82}
Alles bisher Vorgetragene beruht auf der Annahme, dass der Modul eine Primzahl ist. Es bleibt der Fall, dass eine zusammengesetzte Zahl als Modul genommen wird. Hier treten aber weder so schöne Eigenschaften wie im vorigen Fall hervor, noch braucht man besondere Kunstgriffe, um sie zu finden. Vielmehr lässt sich fast alles allein durch Anwenden der vorigen Grundsätze gewinnen. Jede Einzelheit auszubreiten wäre daher unnötig und ermüdend. Wir erläutern also kurz, was dieser Fall mit dem vorigen gemeinsam hat und was ihm eigen ist.

\SourceLeaf{70}
\Article{83}
Die Sätze der Artikel 45–48 sind bereits allgemein bewiesen. Den Satz aus Artikel 49 muss man jedoch wie folgt ändern:

\emph{Bezeichnet $f$ die Anzahl der zu $m$ teilerfremden und unter $m$ liegenden Zahlen, gilt also $f=\phi m$ (Artikel 38), so ist der Exponent $t$ der niedrigsten Potenz einer gegebenen zu $m$ teilerfremden Zahl $a$, die nach dem Modul $m$ der Eins kongruent ist, entweder $=f$ oder ein echter Teiler dieser Zahl.}

Der Beweis aus Artikel 49 gilt auch hier, wenn man überall $p$ durch $m$, $p-1$ durch $f$ und die Zahlen $1,2,3,\GaussFourDots p-1$ durch die zu $m$ teilerfremden, unter $m$ liegenden Zahlen ersetzt. Wir verweisen den Leser daher dorthin. Die übrigen dort erwähnten Beweise (Artikel 50, 51) lassen sich dagegen nicht ohne erhebliche Umwege auf diesen Fall anwenden. --- Bei den folgenden Sätzen, Artikel 52 und weiter, tritt aber ein großer Unterschied auf zwischen Moduln, die Potenzen von Primzahlen sind, und solchen, die sich durch mehrere Primzahlen teilen lassen. Wir betrachten daher zuerst die Moduln der ersten Art für sich.

\Article{84}
Ist der Modul $m=p^n$, wobei $p$ eine Primzahl bezeichnet, so gilt $f=p^{n-1}(p-1)$ (Artikel 38). Wendet man die Untersuchungen aus Artikel 53, 54 mit den im vorigen Artikel angegebenen Änderungen auf diesen Fall an, so zeigt sich, dass alles dort Bewiesene auch hier gilt, wenn zuvor bewiesen wäre, dass eine Kongruenz der Form $x^t-1\equiv0\,(\operatorname{mod.}p^n)$ nicht mehr als $t$ verschiedene Wurzeln haben kann. Für einen Primzahlmodul haben wir dies aus dem allgemeineren Satz von Artikel 43 abgeleitet. Dieser gilt aber in seinem ganzen Umfang nur für Primzahlmoduln und ist daher hier nicht anwendbar. Trotzdem beweisen wir den Satz für diesen besonderen Fall durch ein eigenes Verfahren. Weiter unten, in Abschnitt VIII, zeigen wir, wie man dasselbe leichter findet.

\Needspace{10\baselineskip}
\Article{85}
Wir wollen folgenden Satz beweisen:

\emph{Ist der größte gemeinsame Teiler der Zahlen $t$ und $p^{n-1}(p-1)$ gleich $e$, so hat die Kongruenz $x^t\equiv1\,(\mathit{mod.}p^n)$ genau $e$ verschiedene Wurzeln.}

Sei $e=kp^{\nu}$, sodass $k$ den Faktor $p$ nicht enthält und somit die Zahl $p-1$
\SourceLeaf{71}teilt. Dann hat die Kongruenz $x^t\equiv1$ nach dem Modul $p$ genau $k$ verschiedene Wurzeln. Bezeichnen wir sie mit $A,B,C$ usw., so muss jede Wurzel derselben Kongruenz nach dem Modul $p^n$ nach $p$ einer der Zahlen $A,B,C$ usw. kongruent sein. Nun zeigen wir, dass die Kongruenz $x^t\equiv1.\,(\operatorname{mod.}p^n)$ genau $p^{\nu}$ Wurzeln hat, die $A$, ebenso viele, die $B$ usw. nach dem Modul $p$ kongruent sind. Damit ist die Anzahl aller Wurzeln $kp^{\nu}$ oder $e$, wie behauptet. Den Beweis führen wir so: \emph{Zuerst} zeigen wir, dass mit einer Wurzel $\alpha$, die $A$ nach dem Modul $p$ kongruent ist, auch

\[\alpha+p^{n-\nu},\ \alpha+2p^{n-\nu},\ \alpha+3p^{n-\nu},\mathinner{.\,.\,.\,.}\alpha+(p^{\nu}-1)p^{n-\nu}\]

Wurzeln sind. \emph{Zweitens} können unter den Zahlen, die $A$ nach dem Modul $p$ kongruent sind, nur die von der Form $\alpha+hp^{n-\nu}$ Wurzeln sein, wobei $h$ eine beliebige ganze Zahl bezeichnet. Damit gibt es offenbar $p^{\nu}$ verschiedene Wurzeln und nicht mehr. Dasselbe gilt für die Wurzeln, die den einzelnen Zahlen $B,C$ usw. kongruent sind. \emph{Drittens} zeigen wir, wie sich stets eine Wurzel finden lässt, die $A$ nach $p$ kongruent ist.

\Article{86}
\textsc{Satz.} \emph{Ist wie im vorigen Artikel $t$ durch $p^{\nu}$, aber nicht durch $p^{\nu+1}$ teilbar, so gilt}

\[\begin{aligned}
(\alpha+hp^{\mu})^t-\alpha^t&\equiv0\,(mod.p^{\mu+\nu}),\\
&\textit{aber}\ \equiv\alpha^{t-1}hp^{\mu}t\,(mod.p^{\mu+\nu+1})
\end{aligned}\]

Der zweite Teil des Satzes gilt nicht, wenn zugleich $p=2$ und $\mu=1$ ist.

Der Satz ließe sich durch Entwickeln der Binompotenz beweisen, wenn man zeigte, dass alle Glieder nach dem zweiten durch $p^{\mu+\nu+1}$ teilbar sind. Da die Betrachtung der Nenner der Koeffizienten aber einige Umwege erfordert, ziehen wir das folgende Verfahren vor.

Nehmen wir \emph{zunächst} $\mu>1$ und $\nu=1$ an. Wegen

\[x^t-y^t=(x-y)(x^{t-1}+x^{t-2}y+x^{t-3}y^2+\text{usw.}+y^{t-1})\]

gilt dann

\[\begin{aligned}
(\alpha+hp^{\mu})^t-\alpha^t={}&hp^{\mu}((\alpha+hp^{\mu})^{t-1}\\
&+(\alpha+hp^{\mu})^{t-2}\alpha+\text{usw.}+\alpha^{t-1})
\end{aligned}\]

Nun ist $\alpha+hp^{\mu}\equiv\alpha\,(\operatorname{mod.}p^2)$.
\SourceLeaf{72}Daher ist jedes Glied $(\alpha+hp^{\mu})^{t-1}$, $(\alpha+hp^{\mu})^{t-2}\alpha$ usw. $\equiv\alpha^{t-1}(\operatorname{mod.}p^2)$, also die Summe aller Glieder $\equiv t\alpha^{t-1}(\operatorname{mod.}p^2)$ oder von der Form $t\alpha^{t-1}+Vp^2$, wobei $V$ irgendeine Zahl bezeichnet. Damit hat $(\alpha+hp^{\mu})^t-\alpha^t$ die Form

\[\begin{aligned}
&\alpha^{t-1}hp^{\mu}t+Vhp^{\mu+2},\\
&\textit{das heißt,}\ \equiv\alpha^{t-1}hp^{\mu}t(\operatorname{mod.}p^{\mu+2})\quad\text{und}\ \equiv0\,(\operatorname{mod.}p^{\mu+1}).
\end{aligned}\]

\noindent Für diesen Fall ist der Satz also bewiesen.

Wäre der Satz nun für andere Werte von $\nu$ bei weiterhin geltendem $\mu>1$ falsch, so müsste es eine Grenze geben, bis zu der er stets richtig, darüber hinaus aber falsch wäre. Der kleinste Wert von $\nu$, für den er falsch ist, sei $=\varphi$. Dann sieht man leicht: Ist $t$ durch $p^{\varphi-1}$, aber nicht durch $p^{\varphi}$ teilbar, so gilt der Satz noch; ersetzt man dagegen $t$ durch $tp$, so gilt er nicht. Wir haben also

\[\begin{aligned}
(\alpha+hp^{\mu})^t&\equiv\alpha^t+\alpha^{t-1}hp^{\mu}t(\operatorname{mod.}p^{\mu+\varphi})\\
&\text{oder}\ =\alpha^t+\alpha^{t-1}hp^{\mu}t+up^{\mu+\varphi}
\end{aligned}\]

\noindent wobei $u$ eine ganze Zahl bezeichnet. Da aber der Satz für $\nu=1$ bereits bewiesen ist, gilt

\[\begin{aligned}
(\alpha^t+\alpha^{t-1}hp^{\mu}t+up^{\mu+\varphi})^p\equiv{}&\alpha^{tp}+\alpha^{tp-1}hp^{\mu+1}t\\
&+\alpha^{tp-t}up^{\mu+\varphi+1}\,(\operatorname{mod.}p^{\mu+\varphi+1})
\end{aligned}\]

\noindent und somit auch

\[(\alpha+hp^{\mu})^{tp}\equiv\alpha^{tp}+\alpha^{tp-1}hp^{\mu}tp\,(\operatorname{mod.}p^{\mu+\varphi+1})\]

\noindent \emph{das heißt,} der Satz gilt auch, wenn $t$ durch $tp$ ersetzt wird, \emph{also} auch für $\nu=\varphi$, entgegen der Voraussetzung. Damit gilt der Satz offenbar für sämtliche Werte von $\nu$.

\Article{87}
Es bleibt der Fall $\mu=1$. Mit einem ganz ähnlichen Verfahren wie im vorigen Artikel lässt sich ohne den binomischen Satz zeigen, dass

\[\begin{aligned}
(\alpha+hp)^{t-1}&\equiv\alpha^{t-1}+\alpha^{t-2}(t-1)hp\quad(\operatorname{mod.}p^2)\\
\alpha(\alpha+hp)^{t-2}&\equiv\alpha^{t-1}+\alpha^{t-2}(t-2)hp\\
\alpha\alpha(\alpha+hp)^{t-3}&\equiv\alpha^{t-1}+\alpha^{t-2}(t-3)hp\\
\text{usw.}\quad&
\end{aligned}\]

\noindent also die Summe (da die Anzahl der Glieder $=t$)

\SourceLeaf{73}
\[\equiv t\alpha^{t-1}+\tfrac{(t-1)t}{2}\alpha^{t-2}hp(\operatorname{mod.}p^2)\]

ist. Da $t$ durch $p$ teilbar ist, ist auch $\dfrac{(t-1)t}{2}$ durch $p$ teilbar, außer wenn $p=2$ ist; darauf haben wir schon im vorigen Artikel hingewiesen. In den übrigen Fällen gilt $\tfrac{(t-1)t}{2}\alpha^{t-2}hp\equiv0\,(\operatorname{mod.}p^2)$, und somit ist auch jene Summe $\equiv t\alpha^{t-1}(\operatorname{mod.}p^2)$, wie im vorigen Artikel. Im Übrigen verläuft der Beweis hier genauso wie dort.

Wir schließen also allgemein, mit der einzigen Ausnahme $p=2$, dass

\[(\alpha+hp^{\mu})^t\equiv\alpha^t(\operatorname{mod.}p^{\mu+\nu})\]

\noindent und $(\alpha+hp^{\mu})^t\ \textit{nicht}\equiv\alpha^t$ für jeden Modul, der eine höhere Potenz von $p$ als $p^{\mu+\nu}$ ist, sofern $h$ nicht durch $p$ teilbar ist und $p^{\nu}$ die höchste Potenz von $p$ ist, die $t$ teilt.

\Needspace{8\baselineskip}
Daraus ergeben sich unmittelbar die erste und zweite Behauptung, die wir in Artikel 85 beweisen wollten:

\emph{erstens,} ist $\alpha^t\equiv1$, so auch $(\alpha+hp^{n-\nu})^t\equiv1\,(\operatorname{mod.}p^n)$;

\emph{zweitens,} würde eine Zahl $\alpha^{\prime}$, die $A$ und damit auch $\alpha$ nach dem Modul $p$ kongruent ist, nicht aber nach $p^{n-\nu}$, die Kongruenz $x^t\equiv1\,(\operatorname{mod.}p^n)$ erfüllen, so setze man $\alpha^{\prime}$ $=\alpha+lp^{\lambda}$, wobei $l$ nicht durch $p$ teilbar sei. Dann ist $\lambda<n-\nu$. Damit ist $(\alpha+lp^{\lambda})^t$ nach dem Modul $p^{\lambda+\nu}$ der Zahl $\alpha^t$ kongruent, nicht aber nach dem Modul $p^n$, der eine höhere Potenz ist. Also kann $\alpha^{\prime}$ keine Wurzel der Kongruenz $x^t\equiv1$ sein.

\Article{88}
Als \emph{Drittes} wollten wir eine Wurzel der Kongruenz $x^t\equiv1\,(\operatorname{mod.}p^n)$ finden, die $A$ kongruent ist. Wir zeigen hier nur, wie dies geht, wenn schon eine Wurzel derselben Kongruenz nach dem Modul $p^{n-1}$ bekannt ist. Das genügt offenbar, da wir vom Modul $p$, für den $A$ eine Wurzel ist, zum Modul $p^2$ und so weiter zu allen aufeinanderfolgenden Potenzen übergehen können.

Sei also $\alpha$ eine Wurzel der Kongruenz $x^t\equiv1\,(\operatorname{mod.}p^{n-1})$, und gesucht sei eine Wurzel derselben Kongruenz nach dem Modul $p^n$. Setzen wir diese $=\alpha+hp^{n-\nu-1}$, denn dass sie diese Form haben muss, folgt aus dem vorigen Artikel. (Den Fall $\nu=n-1$
\SourceLeaf{74}betrachten wir später gesondert; größer als $n-1$ kann $\nu$ aber nicht sein.) Es muss daher gelten

\[(\alpha+hp^{n-\nu-1})^t\equiv1(\operatorname{mod.}p^{n-1})\]

\noindent Aber\hfill $(\alpha+hp^{n-\nu-1})^t\equiv\alpha^t+\alpha^{t-1}htp^{n-\nu-1}\,(\operatorname{mod.}p^n)$\hfill\mbox{}

\noindent Bestimmt man also $h$ so, dass $1\equiv\alpha^t+\alpha^{t-1}htp^{n-\nu-1}\,(\operatorname{mod.}p^n)$ gilt, oder so, dass (da nach Voraussetzung $1\equiv\alpha^t(\operatorname{mod.}p^{n-1})$ und $t$ durch $p^{\nu}$ teilbar ist) $\dfrac{\alpha^t-1}{p^{n-1}}+\alpha^{t-1}h\dfrac{t}{p^{\nu}}$ durch $p$ teilbar wird, so ist das Verlangte erreicht. Dass dies immer möglich ist, folgt aus dem vorigen Abschnitt. Denn hier setzen wir voraus, dass $t$ durch keine höhere Potenz von $p$ als $p^{\nu}$ teilbar ist, also $\alpha^{t-1}\dfrac{t}{p^{\nu}}$ zu $p$ teilerfremd ist.

Ist dagegen $\nu=n-1$, \emph{das heißt} $t$ durch $p^{n-1}$ oder sogar durch eine höhere Potenz von $p$ teilbar, so erfüllt jeder Wert $A$, der der Kongruenz $x^t\equiv1$ nach dem Modul $p$ genügt, diese auch nach dem Modul $p^n$. Sei nämlich $t=p^{n-1}\tau$. Dann gilt $t\equiv\tau(\operatorname{mod.}p-1)$. Wegen $A^t\equiv1\,(\operatorname{mod.}p)$ gilt also auch $A^{\tau}\equiv1\,(\operatorname{mod.}p)$. Setzen wir daher $A^{\tau}=1+hp$, so ist $A^t=(1+hp)^{p^{n-1}}\equiv1(\operatorname{mod.}p^n)$ nach Artikel 87.

\Article{89}
Alles, was wir in Artikel 57 und den folgenden mithilfe des Satzes hergeleitet haben, dass die Kongruenz $x^t\equiv1$ nicht mehr als $t$ verschiedene Wurzeln hat, gilt auch für einen Modul, der eine Potenz einer Primzahl ist. Nennen wir die zum Exponenten $p^{n-1}(p-1)$ gehörigen Zahlen \emph{primitive Wurzeln}, also die Zahlen, deren Perioden alle nicht durch $p$ teilbaren Zahlen enthalten, so gibt es auch hier primitive Wurzeln. Alles oben über Indizes und ihre Verwendung sowie über die Lösung der Kongruenz $x^t\equiv1$ Gesagte ist auch hier anwendbar. Da dies keine Schwierigkeiten bietet, wäre es unnötig, alles von Anfang an zu wiederholen. Außerdem haben wir gezeigt, wie sich die Wurzeln der Kongruenz $x^t\equiv1$ nach dem Modul $p^n$ aus den Wurzeln derselben Kongruenz nach $p$ ableiten lassen. Zum Fall, dass eine Potenz von 2 der Modul ist, müssen wir aber noch einiges hinzufügen, da er oben ausgenommen war.

\Needspace{12\baselineskip}
\begin{center}\emph{Moduln, die Potenzen von zwei sind.}\end{center}

\Article{90}
\emph{Wird eine höhere als die zweite Potenz von 2, etwa $2^n$, als Modul genommen, so ist die Potenz mit dem Exponenten $2^{n-2}$ einer beliebigen ungeraden Zahl der Eins kongruent.}
\SourceLeaf{75}\emph{Zum Beispiel} $3^8=6561\equiv1\,(\operatorname{mod.}32)$.

Jede ungerade Zahl hat nämlich entweder die Form $1+4h$ oder $-1+4h$. Daraus folgt der Satz unmittelbar (Satz aus Artikel 86).

Da also der Exponent, zu dem eine beliebige ungerade Zahl nach dem Modul $2^n$ gehört, ein Teiler von $2^{n-2}$ sein muss, gehört sie zu einer der Zahlen $1,2,4,8\mathinner{.\,.\,.\,.}2^{2n-2}$. Zu welcher, lässt sich wie folgt leicht entscheiden. Die gegebene Zahl sei $=4h\pm1$, und der Exponent der höchsten Potenz von 2, die $h$ teilt, sei $=m$ (er kann auch $=0$ sein, nämlich wenn $h$ ungerade ist). Dann ist der Exponent, zu dem die gegebene Zahl gehört, $=2^{n-m-2}$, sofern $n>m+2$ ist. Ist dagegen $n=$ oder $<m+2$, so ist die gegebene Zahl $\equiv\pm1$ und gehört daher entweder zum Exponenten 1 oder zum Exponenten 2. Dass eine Zahl der Form $\pm1+2^{m+2}k$ (gleichbedeutend mit $4h\pm1$), zur Potenz mit dem Exponenten $2^{n-m-2}$ erhoben, der Eins nach dem Modul $2^n$ kongruent wird, bei einem Exponenten, der eine niedrigere Potenz von 2 ist, dagegen nicht, ergibt sich ohne Schwierigkeit aus Artikel 86. Jede Zahl der Form $8k+3$ oder $8k+5$ gehört also zum Exponenten $2^{n-2}$.

\Article{91}
Hier gibt es somit keine \emph{primitiven Wurzeln} in dem oben verwendeten Sinn: keine Zahlen, deren Periode sämtliche unter dem Modul liegenden und zu ihm teilerfremden Zahlen umfasst. Trotzdem sieht man leicht etwas Entsprechendes. Eine Potenz mit ungeradem Exponenten einer Zahl der Form $8k+3$ hat stets die Form $8k+3$, eine mit geradem Exponenten dagegen stets die Form $8k+1$. Keine Potenz kann also die Form $8k+5$ oder $8k+7$ haben. Nun besteht die Periode einer Zahl der Form $8k+3$ aus $2^{n-2}$ verschiedenen Gliedern, jedes von der Form $8k+3$ oder $8k+1$, und es gibt nicht mehr als $2^{n-2}$ solche unter dem Modul liegenden Zahlen. Daher ist jede Zahl der Form $8k+1$ oder $8k+3$ nach dem Modul $2^n$ irgendeiner Potenz einer beliebigen Zahl der Form $8k+3$ kongruent. Ebenso zeigt man, dass die Periode einer Zahl der Form $8k+5$ alle Zahlen der Formen $8k+1$ und $8k+5$ umfasst. Wählt man also eine Zahl der Form $8k+5$ als Basis, so erhalten alle Zahlen der Formen $8k+1$ und $8k+5$, positiv genommen, sowie alle Zahlen der Formen $8k+3$ und $8k+7$, negativ genommen, wirkliche Indizes. Dabei sind nach $2^{n-2}$ kongruente Indizes als gleichwertig anzusehen. So ist unsere Tafel I zu verstehen, in der wir für die Moduln 16, 32 und 64
\SourceLeaf{76}(für den Modul $8$ braucht man keine Tafel) stets die Zahl $5$ als Basis gewählt haben. \emph{Zum Beispiel} entspricht der Zahl $19$, die von der Form $8n+3$ und daher \emph{negativ} zu nehmen ist, beim Modul $64$ der Index $7$. Das bedeutet $5^7\equiv-19\,(\operatorname{mod.}64)$.

Den Zahlen der Formen $8n+1$, $8n+5$, negativ genommen, sowie denen der Formen $8n+3$, $8n+7$, positiv genommen, müsste man dagegen gewissermaßen imaginäre Indizes zuordnen. Führt man sie ein, so lässt sich die Rechnung mit Indizes auf einen sehr einfachen Algorithmus zurückführen. Eine völlig strenge Darstellung würde uns jedoch zu weit führen. Wir behalten uns dies daher für eine andere Gelegenheit vor, wenn wir vielleicht die Theorie der imaginären Größen ausführlicher behandeln werden. Unserer Ansicht nach hat sie bisher niemand auf klare Begriffe zurückgeführt. Kundige werden diesen Algorithmus leicht selbst finden; weniger Geübte können die Tafel trotzdem verwenden, so wie auch diejenigen Logarithmen benutzen, die die Erörterungen neuerer Autoren über imaginäre \emph{Logarithmen} nicht kennen, sofern sie nur die oben begründeten Prinzipien gut verstanden haben.

\begin{center}\small\emph{Aus mehreren Primzahlen zusammengesetzte Moduln.}\end{center}

\Article{92}
Bei einem aus mehreren Primzahlen zusammengesetzten Modul lässt sich fast alles über die Reste von Potenzen aus der allgemeinen Kongruenztheorie ableiten. Da wir aber weiter unten ausführlicher zeigen, wie man beliebige Kongruenzen nach einem solchen Modul auf Kongruenzen mit Primzahlen oder Primzahlpotenzen als Modul zurückführt, brauchen wir uns hier nicht lange damit aufzuhalten. Wir bemerken nur, dass die sehr schöne Eigenschaft der übrigen Moduln, nämlich dass es stets Zahlen gibt, deren Periode sämtliche zum Modul teilerfremden Zahlen umfasst, hier fehlt. Es gibt nur eine Ausnahme: wenn der Modul das Doppelte einer Primzahl oder einer Primzahlpotenz ist.
Bringt man nämlich den Modul $m$ auf die Form $A^aB^bC^c$ usw., wobei $A,B,C$ usw. verschiedene Primzahlen bezeichnen, und bezeichnet man außerdem $A^{a-1}(A-1)$ mit $\alpha$, $B^{b-1}(B-1)$ mit $\beta$ usw., und ist schließlich $z$ eine zu $m$ teilerfremde Zahl, so gilt $z^{\alpha}\equiv1\,(\operatorname{mod.}A^a)$. $z^{\beta}\equiv1\,(\operatorname{mod.}B^b)$ usw. Ist also $\mu$ das kleinste gemeinsame Vielfache der Zahlen $\alpha,\beta,\gamma$ usw., so gilt $z^{\mu}\equiv1$ nach sämtlichen Moduln $A^a,B^b$ usw. und damit auch nach $m$, das deren Produkt ist. Außer wenn $m$ das Doppelte einer Primzahl oder einer Primzahlpotenz ist, ist aber das kleinste gemeinsame Vielfache der Zahlen $\alpha,\beta,\gamma$ usw. kleiner als ihr Produkt. Denn die Zahlen $\alpha,\beta,\gamma$ usw. können nicht paarweise teilerfremd sein, sondern haben jedenfalls den gemeinsamen Teiler $2$. Also kann die Periode keiner Zahl
\SourceLeaf{77}so viele Glieder umfassen, wie es unter dem Modul liegende, zu ihm teilerfremde Zahlen gibt, da deren Anzahl gleich dem Produkt von $\alpha,\beta,\gamma$ usw. ist. So ist \emph{zum Beispiel} für $m=1001$ jede zu $m$ teilerfremde Zahl, zur Potenz mit dem Exponenten $60$ erhoben, der Eins kongruent, da $60$ ein gemeinsames Vielfaches der Zahlen $6,10,12$ ist. --- Der Fall, dass der Modul das Doppelte einer Primzahl oder einer Primzahlpotenz ist, entspricht aber vollständig dem Fall einer Primzahl oder einer Primzahlpotenz als Modul.

\Needspace{17\baselineskip}
\Article{93}
Die Schriften, in denen andere Mathematiker den Gegenstand dieses Abschnitts behandelt haben, wurden bereits an verschiedenen Stellen erwähnt. Wer aber manches ausführlicher erläutert sehen möchte, als es uns die Kürze erlaubte, sei besonders auf die folgenden Abhandlungen Eulers verwiesen. Sie sind wegen der Klarheit besonders zu empfehlen, durch die sich dieser große Mann stets vor allen anderen auszeichnete.

\emph{Theoremata circa residua ex divisione potestatum relicta Comm. nov. Petr. T.} VII, \emph{p.} 49 und folgende.

\emph{Demonstrationes circa residua ex divisione potestatum per numeros primos resultantia.}\par
\hspace*{\parindent}\emph{Ibid. T.} XVIII, \emph{p.} 85 und folgende.

Hinzu kommen können \emph{Opusculorum analyt. T.} I, Abhandlungen 5 und 8.

\begin{center}\rule{.28\linewidth}{.25pt}\end{center}

\clearpage
\pdfbookmark[0]{Vierter Abschnitt: Artikel 94–152}{de-fourth_section_94_111}\hypertarget{de-fourth_section_94_111}{}\zlabel{de-fourth_section_94_111}
%% ---- begin sections/fourth_section_94_111.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{78}\begin{center}
{\Large VIERTER ABSCHNITT}\par\bigskip
{\small ÜBER}\par\bigskip
{\Large KONGRUENZEN ZWEITEN GRADES.}
\end{center}

\begin{center}\rule{.09\linewidth}{.25pt}\end{center}

\Needspace{10\baselineskip}
\begin{center}\small\emph{Quadratische Reste und Nichtreste.}\end{center}

\Article{94}

\textsc{Satz.} \emph{Nimmt man eine beliebige Zahl $m$ als Modul, so können von den Zahlen $0,1,2,3....m-1$ höchstens $\tfrac12m+1$, wenn $m$ gerade ist, und höchstens $\tfrac12m+\tfrac12$, wenn $m$ ungerade ist, einem Quadrat kongruent sein.}

\emph{Beweis.} Da die Quadrate kongruenter Zahlen kongruent sind, ist jede Zahl, die einem Quadrat kongruent sein kann, auch einem Quadrat kongruent, dessen Wurzel $<m$ ist. Es genügt also, die kleinsten Reste der Quadrate $0,1,4,9....(m-1)^2$ zu betrachten. Man sieht leicht, dass $(m-1)^2\equiv1$, $(m-2)^2\equiv2^2$, $(m-3)^2\equiv3^2$ usw. gelten. Wenn $m$ gerade ist, haben daher die Quadrate $(\tfrac12m-1)^2$ und $(\tfrac12m+1)^2$, $(\tfrac12m-2)^2$ und $(\tfrac12m+2)^2$ usw. dieselben kleinsten Reste; wenn $m$ ungerade ist, sind die Quadrate $(\tfrac12m-\tfrac12)^2$ und $(\tfrac12m+\tfrac12)^2$, $(\tfrac12m-\tfrac32)^2$ und $(\tfrac12m+\tfrac32)^2$ usw. kongruent. Somit können nur Zahlen, die einem der Quadrate $0,1,4,9....(\tfrac12m)^2$ kongruent sind, einem Quadrat kongruent sein, wenn $m$ gerade ist. Ist der Modul ungerade, so muss jede Zahl, die einem Quadrat kongruent ist, einem der Quadrate $0,1,4,9....(\tfrac12m-\tfrac12)^2$ kongruent sein. Es gibt also im ersten Fall höchstens $\tfrac12m+1$, im zweiten höchstens $\tfrac12m+\tfrac12$ verschiedene kleinste Reste. \mbox{\emph{Q. E. D.}}

\emph{Beispiel.} Nach dem Modul $13$ findet man für die Quadrate der Zahlen $0,1,2,3...6$ die kleinsten Reste $0,1,4,9,3,12,10$; danach kehren dieselben \SourceLeaf{79}in umgekehrter Reihenfolge wieder, $10,12,3$ usw. Jede Zahl, die keinem dieser Reste kongruent ist, also eine Zahl, die einer der Zahlen $2,5,6,7.\ 8,11$ kongruent ist, kann daher keinem Quadrat kongruent sein.

Nach dem Modul $15$ findet man die Reste $0,1,4,9,1,10,6,4$, nach denen dieselben in umgekehrter Reihenfolge wiederkehren. Hier ist die Anzahl der Reste, die einem Quadrat kongruent sein können, sogar kleiner als $\tfrac12m+\tfrac12$, denn es sind $0,1,4,6,9,10$. Die Zahlen $2,3,5,7,8,11,12,13,14$ und die Zahlen, die einer von ihnen kongruent sind, können keinem Quadrat nach dem Modul $15$ kongruent sein.

\Article{95}
Daraus folgt, dass man für jeden Modul alle Zahlen in zwei Klassen einteilen kann: Die eine enthält die Zahlen, die einem Quadrat kongruent sein können, die andere diejenigen, bei denen dies nicht möglich ist. Die ersteren nennen wir \emph{quadratische Reste der als Modul gewählten Zahl}\HistoricalNote{*)}{Genau genommen verwenden wir hier den Genitiv in einem anderen Sinn als bisher. Wir müssten sagen, $r$ sei ein Rest des Quadrats $aa$ nach dem Modul $m$, wenn $r\equiv aa\,(\operatorname{mod.}m)$ gilt. Der Kürze wegen nennen wir in diesem Abschnitt aber stets \emph{$r$} einen quadratischen Rest \emph{von $m$ selbst}, ohne dass dadurch eine Mehrdeutigkeit zu befürchten ist. Denn das Wort \emph{Rest} verwenden wir von nun an nicht mehr im Sinn einer kongruenten Zahl, außer wenn wir von \emph{kleinsten} Resten sprechen; dabei kann kein Zweifel entstehen.}, die letzteren ihre \emph{quadratischen Nichtreste}, oder auch einfach \emph{Reste} und \emph{Nichtreste}, wenn dadurch keine Mehrdeutigkeit entsteht. Es genügt, alle Zahlen $0,1,2\ldots m-1$ einzuordnen, denn kongruente Zahlen gehören zur selben Klasse.

Auch diese Untersuchung beginnen wir mit Primzahlmoduln; das ist auch dann zu verstehen, wenn wir es nicht ausdrücklich erwähnen. Die Primzahl $2$ schließen wir jedoch aus, betrachten also nur \emph{ungerade} Primzahlen.

\Needspace{10\baselineskip}
\begin{center}\small\emph{Ist der Modul eine Primzahl, so gibt es unter den kleineren Zahlen ebenso viele Reste wie Nichtreste.}\end{center}

\Article{96}
\emph{Wählt man die Primzahl $p$ als Modul, so ist die Hälfte der Zahlen $1,2,3\GaussFourDots p-1$ quadratischer Rest, die übrigen sind Nichtreste; es gibt also $\tfrac12(p-1)$ Reste und ebenso viele Nichtreste.}

Man zeigt leicht, dass alle Quadrate $1,4,9\ldots\tfrac14(p-1)^2$ inkongruent sind. Wäre nämlich $rr\equiv r^{\prime}r^{\prime}(\operatorname{mod.}p)$ möglich und wären die Zahlen $r,r^{\prime}$ verschieden und nicht größer als $\tfrac12(p-1)$, so wäre, wenn wir $r>r^{\prime}$ annehmen, was erlaubt ist, $(r-r^{\prime})(r+r^{\prime})$ positiv und \SourceLeaf{80}durch $p$ teilbar. Aber beide Faktoren $r-r^{\prime}$ und $r+r^{\prime}$ sind kleiner als $p$, sodass diese Annahme unmöglich ist (Artikel 13). Es gibt also $\tfrac12(p-1)$ quadratische Reste unter den Zahlen $1,2,3\GaussFourDots p-1$. Mehr kann es nicht geben, denn mit dem Rest $0$ erhält man $\tfrac12(p+1)$, und die Anzahl aller Reste kann diesen Wert nicht übersteigen. Die übrigen Zahlen sind daher Nichtreste, und ihre Anzahl ist $=\tfrac12(p-1)$.

Da null stets ein Rest ist, schließen wir diese Zahl und die durch den Modul teilbaren Zahlen aus unseren Untersuchungen aus. Dieser Fall ist für sich klar und würde nur die übersichtliche Form der Sätze stören. Aus demselben Grund haben wir auch den Modul $2$ ausgeschlossen.

\Article{97}
Mehrere Ergebnisse dieses Abschnitts lassen sich auch aus den Grundsätzen des vorigen Abschnitts herleiten. Da es nützlich ist, dieselbe Wahrheit mit verschiedenen Methoden zu untersuchen, wollen wir diesen Zusammenhang zeigen. Man sieht leicht, dass alle einem Quadrat kongruenten Zahlen \emph{gerade} Indizes haben, dagegen diejenigen, die keinem Quadrat kongruent sein können, ungerade. Da $p-1$ gerade ist, gibt es ebenso viele gerade wie ungerade Indizes, nämlich $\tfrac12(p-1)$, und damit ebenso viele Reste wie Nichtreste.

\emph{Beispiele.}\quad Für die folgenden Moduln sind die Reste
\begin{center}
\begin{tabular}{@{}r@{\quad}c@{\quad}l@{}}
$3$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1.$\\
$5$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1,4.$\\
$7$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1,2,4.$\\
$11$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1,3,4,5,9.$\\
$13$ & $\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ & $1.3.4,9,10,12.$\\
$17$ & $\GaussFourDots,$ & $1,2,4,8,9,13,15,16.$\\
\multicolumn{3}{c}{usw.}
\end{tabular}
\end{center}
Die übrigen Zahlen unterhalb dieser Moduln sind Nichtreste.

\Needspace{10\baselineskip}
\begin{center}\small\emph{Ob eine zusammengesetzte Zahl Rest oder Nichtrest einer gegebenen Primzahl ist, hängt von ihren Faktoren ab.}\end{center}

\Article{98}
\textsc{Satz.}\quad \emph{Das Produkt zweier quadratischer Reste der Primzahl $p$ ist ein Rest; das Produkt eines Restes und eines Nichtrestes ist ein Nichtrest; das Produkt zweier Nichtreste ist ein Rest.}

\SourceLeaf{81}\emph{Beweis.}\quad I.\quad Seien $A,B$ Reste, die aus den Quadraten $aa,bb$ entstehen, also $A\equiv aa$, $B\equiv bb$. Dann ist das Produkt $AB$ dem Quadrat der Zahl $ab$ kongruent, also ein Rest.

II.\quad Ist $A$ ein Rest, etwa $\equiv aa$, und $B$ ein Nichtrest, so ist $AB$ ein Nichtrest. Nehmen wir nämlich, wenn möglich, $AB\equiv kk$ an und setzen $\frac{k}{a}\,(\mathrm{mod.}\,p)\equiv b$. Dann gilt $aaB\equiv aabb$, also $B\equiv bb$; somit wäre $B$ ein Rest, entgegen der Voraussetzung.

\emph{Anderer Beweis.}\quad Wir multiplizieren alle Reste unter den Zahlen $1,2,3\GaussFourDots p-1$ (ihre Anzahl ist $=\tfrac12(p-1)$) mit $A$. Alle Produkte sind quadratische Reste und untereinander inkongruent. Multiplizieren wir nun den Nichtrest $B$ mit $A$, so ist das Produkt keinem der schon erhaltenen Produkte kongruent. Wäre es ein Rest, so hätten wir $\tfrac12(p+1)$ inkongruente Reste, noch ohne den Rest $0$, entgegen Artikel 96.

III.\quad Seien $A,B$ Nichtreste. Multiplizieren wir alle Reste unter den Zahlen $1,2,3\GaussFourDots p-1$ mit $A$, so erhalten wir $\tfrac12(p-1)$ untereinander inkongruente Nichtreste (II). Das Produkt $AB$ kann keinem davon kongruent sein. Wäre es also ein Nichtrest, so hätten wir $\tfrac12(p+1)$ untereinander inkongruente Nichtreste, entgegen Artikel 96. Also ist das Produkt usw. \mbox{\emph{Q. E. D.}}

Noch leichter lassen sich diese Sätze aus den Grundsätzen des vorigen Abschnitts herleiten. Die Indizes der Reste sind stets gerade, die der Nichtreste ungerade. Der Index des Produkts zweier Reste oder zweier Nichtreste ist daher gerade, das Produkt selbst also ein Rest. Dagegen ist der Index des Produkts eines Restes und eines Nichtrestes ungerade und das Produkt selbst ein Nichtrest.

Beide Beweismethoden lassen sich auch auf die folgenden Sätze anwenden: \emph{Der Wert des Ausdrucks $\frac{a}{b}\,(\mathit{mod.}\,p)$ ist ein Rest, wenn die Zahlen $a,b$ beide Reste oder beide Nichtreste sind; dagegen ist er ein Nichtrest, wenn von den Zahlen $a,b$ eine ein Rest und die andere ein Nichtrest ist.} Diese Sätze ergeben sich auch durch Umkehrung der vorigen.

\Article{99}
Allgemein ist ein Produkt beliebig vieler Faktoren sowohl dann ein Rest, wenn alle Faktoren Reste sind, als auch dann, wenn unter ihnen eine gerade Anzahl von Nichtresten vorkommt. Ist die Anzahl der Nichtreste unter den Faktoren ungerade, so ist das Produkt ein Nichtrest. Man kann daher leicht entscheiden, \SourceLeaf{82}ob eine zusammengesetzte Zahl ein Rest ist, wenn man weiß, wie es sich mit jedem ihrer Faktoren verhält. Deshalb haben wir in Tabelle II nur Primzahlen aufgenommen. Die Tabelle ist folgendermaßen angeordnet: Am Rand stehen die Moduln\HistoricalNote{*)}{Wie wir auch auf zusammengesetzte Moduln verzichten können, werden wir bald zeigen.}, im Inneren die aufeinanderfolgenden Primzahlen. Ist eine dieser Primzahlen ein Rest eines Moduls, so steht im zugehörigen Feld ein kurzer Strich; ist sie ein Nichtrest des Moduls, so bleibt dieses Feld leer.

\Needspace{10\baselineskip}
\begin{center}\small\emph{Zusammengesetzte Moduln.}\end{center}

\Article{100}
Bevor wir zu schwierigeren Fragen übergehen, müssen wir noch einiges über nichtprime Moduln ergänzen.

Wählt man für eine Primzahl $p$ eine Potenz $p^n$ als Modul (wobei wir annehmen, dass $p$ nicht $2$ ist), so ist von allen Zahlen, die nicht durch $p$ teilbar und kleiner als der Modul sind, die eine Hälfte Rest, die andere Nichtrest. Die Anzahl beider ist also $=\tfrac12(p-1)p^{n-1}$.

Ist nämlich $r$ ein Rest, so ist er einem Quadrat kongruent, dessen Wurzel die Hälfte des Moduls nicht übersteigt; siehe Artikel 94. Man sieht leicht, dass es $\tfrac12(p-1)p^{n-1}$ Zahlen gibt, die nicht durch $p$ teilbar und kleiner als die Hälfte des Moduls sind. Es bleibt also zu zeigen, dass ihre Quadrate alle inkongruent sind, also verschiedene quadratische Reste liefern. Wären die Quadrate zweier Zahlen $a,b$, die nicht durch $p$ teilbar und kleiner als die Hälfte des Moduls sind, kongruent, so wäre $aa-bb$ oder $(a-b)(a+b)$ durch $p^n$ teilbar (wobei wir $a>b$ annehmen dürfen). Das ist nur möglich, wenn \emph{entweder} eine der Zahlen $a-b.\ a+b$ durch $p^n$ teilbar ist, was nicht sein kann, da beide $<p^n$ sind, \emph{oder} die eine durch $p^m$, die andere durch $p^{n-m}$, also beide durch $p$ teilbar sind. Aber auch das ist unmöglich. Denn dann wären ihre Summe und Differenz $2a$ und $2b$ durch $p$ teilbar, also auch $a$ und $b$, entgegen der Voraussetzung. --- Daraus folgt, dass es unter den nicht durch $p$ teilbaren Zahlen unterhalb des Moduls $\tfrac12(p-1)p^{n-1}$ Reste gibt; die übrigen, deren Anzahl ebenso groß ist, sind Nichtreste. \mbox{\emph{Q. E. D.}} --- Diesen Satz kann man auch wie in Artikel 97 durch Betrachtung der Indizes herleiten.

\Needspace{8\baselineskip}
\Article{101}
\emph{Jede nicht durch $p$ teilbare Zahl, die ein Rest von $p$ ist, ist auch ein Rest \SourceLeaf{83}von $p^n$; jeder Nichtrest von $p$ ist auch ein Nichtrest von $p^n$.}

Der zweite Teil dieser Aussage ist für sich klar. Wäre der erste falsch, so gäbe es unter den Zahlen, die kleiner als $p^n$ und nicht durch $p$ teilbar sind, mehr Reste von $p$ als von $p^n$, also mehr als $\frac{1}{2}p^{n-1}(p-1)$. Man sieht aber ohne Schwierigkeit, dass die Anzahl der Reste von $p$ unter diesen Zahlen genau $=\frac{1}{2}p^{n-1}(p-1)$ ist.

Ebenso leicht ist es, ein Quadrat zu finden, das einem gegebenen Rest nach dem Modul $p^n$ kongruent ist, wenn ein ihm nach dem Modul $p$ kongruentes Quadrat bekannt ist.

Hat man nämlich ein Quadrat $aa$, das dem gegebenen Rest $A$ nach dem Modul $p^\mu$ kongruent ist, so erhält man daraus ein Quadrat, das $A$ nach dem Modul $p^\nu$ kongruent ist (wobei wir $\nu>\mu$ und $=$ oder $<2\mu$ voraussetzen), folgendermaßen. Wir setzen die Wurzel des gesuchten Quadrats $=\pm a+xp^\mu$; diese Form muss sie offensichtlich haben. Dann muss $aa\pm2axp^\mu+xxp^{2\mu}\equiv A\,(\mathrm{mod.}\,p^\nu)$ gelten, oder wegen $2\mu\geq\nu$ auch $A-aa\equiv\pm2axp^\mu\,(\mathrm{mod.}\,p^\nu)$. Sei $A-aa=p^{\mu}d$; dann ist $x$ der Wert des Ausdrucks $\pm\frac{d}{2a}\,(\mathrm{mod.}\,p^{\nu-\mu})$, der dem Ausdruck $\pm\frac{A-aa}{2ap^\mu}\,(\mathrm{mod.}\,p^\nu)$ gleichwertig ist.

Ein Quadrat, das $A$ nach dem Modul $p$ kongruent ist, liefert also ein Quadrat, das $A$ nach dem Modul $p^2$ kongruent ist. Von hier kann man zum Modul $p^4$, dann zu $p^8$ usw. aufsteigen.

\emph{Beispiel.} Ist der Rest $6$ gegeben, der nach dem Modul $5$ dem Quadrat $1$ kongruent ist, so findet man das Quadrat $9^2$, dem er nach $25$ kongruent ist, ferner $16^2$, dem er nach $125$ kongruent ist, usw.

\Article{102}
Was die durch $p$ teilbaren Zahlen betrifft, so sind ihre Quadrate offensichtlich durch $pp$ teilbar. Daher sind alle Zahlen, die zwar durch $p$, aber nicht durch $pp$ teilbar sind, Nichtreste von $p^n$. Ist allgemein eine Zahl $p^k A$ gegeben, wobei $A$ nicht durch $p$ teilbar ist, so sind folgende Fälle zu unterscheiden:

1) Wenn $k=$ oder $>n$, so gilt $p^k A\equiv0\,(\mathrm{mod.}\,p^n)$, also handelt es sich um einen Rest.

2) Wenn $k<n$ und der Exponent ungerade ist, so ist $p^k A$ ein Nichtrest.

Wäre nämlich $p^k A=p^{2\kappa+1}A\equiv ss\,(\mathrm{mod.}\,p^n)$, so wäre $ss$ durch $p^{2\kappa+1}$ teilbar. Das ist nur möglich, wenn $s$ durch $p^{\kappa+1}$ teilbar ist. Dann wäre aber $ss$ \SourceLeaf{84}auch durch $p^{2\kappa+2}$ teilbar und somit (da $2\kappa+2$ sicher nicht größer als $n$ ist) auch $p^k A$, \emph{das heißt} $p^{2\kappa+1}A$. Also wäre $A$ durch $p$ teilbar, entgegen der Voraussetzung.

3) Wenn $k<n$ und der Exponent gerade ist. Dann ist $p^k A$ ein Rest oder Nichtrest von $p^n$, je nachdem, ob $A$ ein Rest oder Nichtrest von $p$ ist. Ist nämlich $A$ ein Rest von $p$, so ist es auch ein Rest von $p^{n-k}$. Setzen wir $A\equiv aa (\mathrm{mod.}\,p^{n-k})$, so gilt $Ap^k\equiv aap^k\,(\mathrm{mod.}\,p^n)$, und $aap^k$ ist ein Quadrat. Ist dagegen $A$ ein Nichtrest von $p$, so kann $p^k A$ kein Rest von $p^n$ sein. Denn nehmen wir $p^k A\equiv aa\,(\mathrm{mod.}\,p^n)$ an, so muss $aa$ durch $p^k$ teilbar sein. Der Quotient ist ein Quadrat, dem $A$ nach dem Modul $p^{n-k}$ und damit auch nach $p$ kongruent ist. \emph{Das heißt,} $A$ wäre ein Rest von $p$, entgegen der Voraussetzung.

\Article{103}
Da wir den Fall $p=2$ ausgeschlossen haben, müssen wir darüber noch einiges sagen. Ist $2$ der Modul, so ist jede Zahl ein Rest, und es gibt keine Nichtreste. Ist aber $4$ der Modul, so sind alle ungeraden Zahlen der Form $4k+1$ Reste, alle Zahlen der Form $4k+3$ Nichtreste. Ist schließlich $8$ oder eine höhere Potenz von $2$ der Modul, so sind alle ungeraden Zahlen der Form $8k+1$ Reste; die übrigen, also die Zahlen der Formen $8k+3,\ 8k+5,\ 8k+7$, sind Nichtreste. Der zweite Teil dieser Aussage ist klar, denn das Quadrat jeder ungeraden Zahl, ob sie die Form $4k+1$ oder $4k-1$ hat, hat die Form $8k+1$. Den ersten Teil beweisen wir so.

1) Ist die Summe oder die Differenz zweier Zahlen durch $2^{n-1}$ teilbar, so sind ihre Quadrate nach dem Modul $2^n$ kongruent. Setzt man nämlich die eine $=a$, so hat die andere die Form $2^{n-1}h\pm a$, deren Quadrat $\equiv aa\,(\mathrm{mod.}\,2^n)$ ist.

2) Jede ungerade Zahl, die ein quadratischer Rest von $2^n$ ist, ist einem Quadrat kongruent, dessen Wurzel ungerade und $<2^{n-2}$ ist. Sei $aa$ ein beliebiges Quadrat, dem jene Zahl kongruent ist, und sei $a\equiv\pm\alpha (\mathrm{mod.}\,2^{n-1})$, wobei $\alpha$ die Hälfte des Moduls nicht übersteigt (Artikel 4). Dann ist $aa\equiv\alpha\alpha$, also ist auch die gegebene Zahl $\equiv\alpha\alpha$. Offensichtlich sind sowohl $a$ als auch $\alpha$ ungerade, und es gilt $\alpha<2^{n-2}$.

\Needspace{5\baselineskip}
3) Die Quadrate aller ungeraden Zahlen unterhalb von $2^{n-2}$ sind nach $2^n$ inkongruent. Seien nämlich $r$ und $s$ zwei solche Zahlen. Wären ihre Quadrate nach $2^n$ kongruent, so wäre $(r-s)(r+s)$ durch $2^n$ teilbar (wobei $r>s$ angenommen ist). Man sieht aber leicht, dass die Zahlen $r-s,\ r+s$ nicht beide durch $4$ teilbar sein können. \SourceLeaf{85}Ist also die eine nur durch $2$ teilbar, so müsste, damit das Produkt durch $2^n$ teilbar wäre, die andere durch $2^{n-1}$ teilbar sein. \mbox{\emph{Q. E. A.}} Denn beide sind $<2^{n-2}$.

4) Reduzieren wir schließlich diese Quadrate auf ihre \emph{kleinsten positiven Reste}, so erhalten wir $2^{n-3}$ verschiedene quadratische Reste unterhalb des Moduls\HistoricalNote{*)}{Denn die Anzahl der ungeraden Zahlen unterhalb von $2^{n-2}$ ist $2^{n-3}$.}, von denen jeder die Form $8k+1$ hat. Da es aber genau $2^{n-3}$ Zahlen der Form $8k+1$ unterhalb des Moduls gibt, müssen sie alle unter diesen Resten vorkommen. \mbox{\emph{Q. E. D.}}

Um ein Quadrat zu finden, das einer gegebenen Zahl der Form $8k+1$ nach dem Modul $2^n$ kongruent ist, kann man ähnlich wie in Artikel 101 vorgehen; siehe auch Artikel 88. --- Für gerade Zahlen gilt schließlich dasselbe, was wir in Artikel 102 allgemein dargelegt haben.

\Article{104}
Über die Anzahl der verschiedenen Werte (\emph{das heißt,} der nach dem Modul inkongruenten Werte), die ein Ausdruck wie $V=\surd A\,(\mathrm{mod.}\,p^n)$ zulässt, wenn $A$ ein Rest von $p^n$ ist, ergibt sich aus dem Vorigen leicht Folgendes. (Wir nehmen wie zuvor an, dass $p$ eine Primzahl ist, und schließen der Kürze wegen den Fall $n=1$ gleich mit ein.) I. Ist $A$ nicht durch $p$ teilbar, so hat $V$ für $p=2,\ n=1$ \emph{einen} Wert, nämlich $V \equiv1$; \emph{zwei}, wenn $p$ ungerade ist, und ebenso für $p=2,\ n=2$: Setzt man einen $\equiv v$, so ist der andere $\equiv-v$; \emph{vier} für $p=2,\ n>2$: Setzt man einen $\equiv v$, so sind die übrigen $\equiv-v,\ 2^{n-1}+v,\ 2^{n-1}-v$. II. Ist $A$ durch $p$, aber nicht durch $p^n$ teilbar, so sei die höchste Potenz von $p$, die $A$ teilt, $p^{2\mu}$ (ihr Exponent muss offensichtlich gerade sein), und es sei $A=ap^{2\mu}$. Dann sind alle Werte von $V$ durch $p^\mu$ teilbar, und die entstehenden Quotienten sind Werte des Ausdrucks $V^{\prime}=\surd a\,(\mathrm{mod.}\,p^{n-2\mu})$. Alle verschiedenen Werte von $V$ erhält man daher, indem man alle Werte des Ausdrucks $V^{\prime}$ zwischen $0$ und $p^{n-\mu}$ mit $p^\mu$ multipliziert. Sie werden also dargestellt durch

\[
vp^\mu,\quad
vp^\mu+p^{n-\mu},\quad
vp^\mu+2p^{n-\mu}\ldots vp^\mu+(p^\mu-1)p^{n-\mu}
\]

wobei $v$ nacheinander alle \emph{verschiedenen} Werte des Ausdrucks $V^{\prime}$ bezeichnet. Ihre Anzahl ist somit $p^\mu,\ 2p^\mu$ oder $4p^\mu$, je nachdem, ob die Anzahl der letzteren (nach Fall I) $1,\ 2$ oder $4$ ist. III. Ist $A$ durch $p^n$ teilbar, so setze man $n=2m$ oder $=2m-1$, je nachdem, ob der Exponent gerade oder ungerade ist. Man sieht leicht, dass alle durch $p^m$ teilbaren Zahlen und keine anderen Werte von $V$ sind. Alle verschiedenen Werte sind daher $0,p^m,2p^m\ldots(p^{n-m}-1)p^m$, und ihre Anzahl ist $p^{n-m}$.

\SourceLeaf{86}\Article{105}
Es bleibt der Fall, in dem der Modul $m$ aus mehreren Primzahlen zusammengesetzt ist. Sei $m=abc\ldots$, wobei $a,b,c$ usw. verschiedene Primzahlen oder Potenzen verschiedener Primzahlen bezeichnen. Ist $n$ ein Rest von $m$, so ist $n$ offensichtlich auch ein Rest von jedem der Moduln $a,b,c$ usw.; also ist $n$ sicher ein Nichtrest von $m$, wenn es ein Nichtrest einer der Zahlen $a,b,c$ usw. ist. Umgekehrt ist $n$, wenn es ein Rest von jeder der Zahlen $a,b,c$ usw. ist, auch ein Rest ihres Produkts $m$. Nehmen wir nämlich $n\equiv A^2$, $B^2,C^2$ usw. nach den Moduln $a,b,c$ usw. an. Bestimmen wir eine Zahl $N$, die den Zahlen $A,B,C$ usw. nach den Moduln $a,b,c$ usw. jeweils kongruent ist (Artikel 32), so gilt $n\equiv NN$ nach allen diesen Moduln und damit auch nach ihrem Produkt $m$. --- Man sieht leicht, dass auf diese Weise die Verbindung \emph{jedes} Wertes von $A$, also des Ausdrucks $\surd n\,(\mathrm{mod.}\,a)$, mit \emph{jedem} Wert von $B$, mit \emph{jedem} Wert von $C$ usw. einen Wert von $N$, also des Ausdrucks $\surd n\,(\mathrm{mod.}\,m)$, liefert; dass verschiedene Verbindungen verschiedene Werte von $N$ ergeben; und dass sämtliche Verbindungen sämtliche Werte liefern. Die Anzahl aller verschiedenen Werte von $N$ ist daher gleich dem Produkt der Anzahlen der Werte von $A,B,C$ usw., deren Bestimmung wir im vorigen Artikel gezeigt haben. --- Ist ferner ein Wert des Ausdrucks $\surd n\,(\mathrm{mod.}\,m)$, also von $N$, bekannt, so ist dieser auch ein Wert von allen Zahlen $A,B,C$ usw. Da man daraus nach dem vorigen Artikel alle übrigen Werte dieser Größen herleiten kann, lassen sich aus einem Wert von $N$ leicht alle übrigen bestimmen.

\emph{Beispiel.} Sei der Modul $315$ gegeben und gefragt, ob $46$ ein Rest oder Nichtrest davon ist. Die Primteiler von $315$ sind $3,5,7$, und $46$ ist ein Rest von jedem von ihnen, also auch ein Rest von $315$. Da ferner $46\equiv1$ und $\equiv64 (\mathrm{mod.}\,9)$; $\equiv1$ und $\equiv16\,(\mathrm{mod.}\,5)$; $\equiv4$ und $\equiv25\,(\mathrm{mod.}\,7)$ gelten, findet man die Wurzeln der Quadrate, denen $46$ nach dem Modul $315$ kongruent ist: $19,26,44,89,226$, $271,289,296$.

\Needspace{10\baselineskip}
\begin{center}
\small\itshape
Allgemeines Kriterium dafür, ob eine gegebene Zahl Rest oder Nichtrest einer gegebenen Primzahl ist.
\end{center}

\Article{106}
Aus dem Vorigen folgt: Wenn wir stets entscheiden können, ob eine gegebene \emph{Primzahl} Rest oder Nichtrest einer \emph{gegebenen Primzahl} ist, lassen sich alle übrigen Fälle darauf zurückführen. Für diesen Fall müssen wir also mit aller Sorgfalt sichere Kriterien suchen. Bevor wir diese Untersuchung beginnen, geben wir ein Kriterium aus dem vorigen Abschnitt an, das zwar in der Praxis \SourceLeaf{87}fast keinen Nutzen hat, wegen seiner Einfachheit und Allgemeinheit aber eine Erwähnung verdient.

\emph{Jede Zahl $A$, die nicht durch die Primzahl $2m+1$ teilbar ist, ist ein Rest oder Nichtrest dieser Primzahl, je nachdem, ob $A^m\equiv+1$ oder $\equiv-1\,(\operatorname{mod.}2m+1)$ gilt.}

Für den Modul $2m+1$ sei der Index der Zahl $A$ in einem beliebigen System $a$. Dann ist $a$ gerade, wenn $A$ ein Rest von $2m+1$ ist, dagegen ungerade, wenn $A$ ein Nichtrest ist. Der Index der Zahl $A^m$ ist aber $ma$, \emph{das heißt} $\equiv0$ oder $\equiv m\,(\operatorname{mod.}2m)$, je nachdem, ob $a$ gerade oder ungerade ist. Also ist $A^m$ im ersten Fall $\equiv+1$, im zweiten $\equiv-1\,(\operatorname{mod.}2m+1)$. Siehe Artikel 57 und 62.

{\rightskip=0pt plus 3em
\emph{Beispiel.}\quad $3$ ist ein Rest von $13$, weil $3^6\equiv1\,(\operatorname{mod.}13)$ gilt; dagegen ist $2$ ein Nichtrest von $13$, weil $2^6\equiv-1\,(\operatorname{mod.}13)$ gilt.\par}

Sobald die zu prüfenden Zahlen aber auch nur mäßig groß sind, ist dieses Kriterium wegen des gewaltigen Rechenaufwands völlig unbrauchbar.

\Needspace{10\baselineskip}
\begin{center}\emph{Untersuchungen über die Primzahlen, für die gegebene Zahlen Reste oder Nichtreste sind.}\end{center}

\Article{107}
Für einen gegebenen Modul lassen sich alle Zahlen, die seine Reste oder Nichtreste sind, sehr leicht angeben. Setzt man jene Zahl $=m$, so muss man die Quadrate bestimmen, deren Wurzeln die Hälfte von $m$ nicht übersteigen, oder Zahlen, die diesen Quadraten nach $m$ kongruent sind (für die Praxis gibt es noch bequemere Methoden). Dann sind alle Zahlen, die einer von diesen nach $m$ kongruent sind, Reste von $m$; alle Zahlen, die keiner davon kongruent sind, sind Nichtreste. --- Die umgekehrte Frage, \emph{zu einer gegebenen Zahl alle Zahlen anzugeben, von denen sie Rest oder Nichtrest ist}, erfordert jedoch eine viel tiefere Untersuchung. Dieses Problem, von dessen Lösung das im vorigen Artikel gestellte abhängt, werden wir nun untersuchen und dabei mit den einfachsten Fällen beginnen.

\Needspace{10\baselineskip}
\begin{center}\emph{Der Rest $-1$.}\end{center}

\Article{108}
\textsc{Satz.}\quad \emph{Für alle Primzahlen der Form $4n+1$ ist $-1$ ein quadratischer Rest, für alle Primzahlen der Form $4n+3$ dagegen ein Nichtrest.}

\emph{Beispiel.}\quad $-1$ ist ein Rest der Zahlen $5,\allowbreak 13,\allowbreak 17,\allowbreak 29,\allowbreak 37,\allowbreak 41,\allowbreak 53,\allowbreak 61.73,\allowbreak 89,\allowbreak 97$ usw., der sich jeweils aus den Quadraten der Zahlen $2,\allowbreak 5,\allowbreak 4,\allowbreak 12,\allowbreak 6,\allowbreak 9,\allowbreak 23,\allowbreak 11,\allowbreak 27,\allowbreak 34,\allowbreak 22$ usw. \SourceLeaf{88}ergibt; dagegen ist es ein Nichtrest der Zahlen $3,\allowbreak 7,\allowbreak 11,\allowbreak 19,\allowbreak 23,\allowbreak 31,\allowbreak 43,\allowbreak 47,\allowbreak 59,\allowbreak 67,\allowbreak 71,\allowbreak 79,\allowbreak 83$ usw.

Diesen Satz haben wir schon in Artikel 64 erwähnt. Sein Beweis folgt leicht aus Artikel 106. Für eine Primzahl der Form $4n+1$ gilt nämlich $(-1)^{2n}\equiv1$, für eine Zahl der Form $4n+3$ dagegen $(-1)^{2n+1}\equiv-1$. Dieser Beweis stimmt mit dem dort gegebenen überein. Wegen der Eleganz und des Nutzens des Satzes wird ein weiterer Beweis auf anderem Weg aber nicht überflüssig sein.

\Article{109}
Die Gesamtheit aller Reste der Primzahl $p$, die kleiner als $p$ sind, mit Ausnahme des Restes $0$, bezeichnen wir mit dem Buchstaben $C$. Da ihre Anzahl stets $=\frac{p-1}{2}$ ist, ist sie gerade, wenn $p$ die Form $4n+1$ hat, und ungerade, wenn $p$ die Form $4n+3$ hat. Wie in Artikel 77, wo es um Zahlen im Allgemeinen ging, nennen wir solche Reste \emph{Partner}, deren Produkt $\equiv1$ (mod.~$p$) ist. Denn ist $r$ ein Rest, so ist offensichtlich auch $\frac{1}{r}$ (mod.~$p$) ein Rest. Da derselbe Rest unter den Resten $C$ nicht mehrere Partner haben kann, lassen sich alle Reste $C$ in Klassen einteilen, von denen jede zwei als Partner zusammengehörige Reste enthält. Gäbe es keinen Rest, der sein eigener Partner ist, \emph{das heißt,} enthielte jede Klasse zwei \emph{verschiedene} Reste, so wäre die Anzahl aller Reste doppelt so groß wie die Anzahl aller Klassen. Gibt es dagegen Reste, die ihre eigenen Partner sind, \emph{das heißt} Klassen, die nur einen Rest oder, wenn man lieber will, denselben Rest zweimal enthalten, und setzt man die Anzahl dieser Klassen $=a$, die der übrigen $=b$, so ist die Anzahl aller Reste $C$ dann $=a+2b$. Hat also $p$ die Form $4n+1$, so ist $a$ gerade; hat $p$ die Form $4n+3$, so ist $a$ ungerade. Zahlen kleiner als $p$ können aber nur dann ihre eigenen Partner sein, wenn sie $1$ oder $p-1$ sind (siehe Artikel 77), und die erste Zahl, $1$, kommt sicher unter den Resten vor. Daher muss im ersten Fall $p-1$ (oder, was hier dasselbe bedeutet, $-1$) ein Rest sein, im zweiten dagegen ein Nichtrest; sonst wäre im ersten Fall $a=1$, im zweiten $=2$, was unmöglich ist.

\Article{110}
Auch dieser Beweis stammt von dem bedeutenden Euler, der auch als Erster den vorigen Beweis gefunden hat. Siehe \emph{Opusc. Anal. Bd. I, S. 135.} --- Man erkennt leicht, dass er auf ähnlichen Grundsätzen beruht wie unser zweiter Beweis des Wilsonschen Satzes in Artikel 77. Wenn wir \SourceLeaf{89}aber diesen Satz voraussetzen, lässt sich der Beweis noch leichter führen. Unter den Zahlen $1,2,3\ldots p-1$ gibt es nämlich $\frac{p-1}{2}$ quadratische Reste von $p$ und ebenso viele Nichtreste. Die Anzahl der Nichtreste ist daher gerade, wenn $p$ die Form $4n+1$ hat, und ungerade, wenn $p$ die Form $4n+3$ hat. Somit ist das Produkt aller Zahlen $1,2,3\ldots p-1$ im ersten Fall ein Rest, im zweiten ein Nichtrest (Artikel 99). Dieses Produkt ist aber stets $\equiv-1$ (mod.~$p$); also ist auch $-1$ im ersten Fall ein Rest, im zweiten ein Nichtrest.

\Article{111}
Ist also $r$ ein Rest einer Primzahl der Form $4n+1$, so ist auch $-r$ ein Rest dieser Primzahl. Alle Nichtreste einer solchen Zahl bleiben dagegen auch bei umgekehrtem Vorzeichen Nichtreste\HistoricalNote{*)}{Wenn wir also über eine Zahl als Rest oder Nichtrest einer Zahl der Form $4n+1$ sprechen, können wir ihr Vorzeichen ganz außer Acht lassen oder ihr auch das doppelte Vorzeichen $\pm$ geben.}. Bei Primzahlen der Form $4n+3$ ist es umgekehrt: Beim Wechsel des Vorzeichens werden Reste zu Nichtresten und Nichtreste zu Resten. Siehe Artikel 98.

Aus dem Vorigen ergibt sich außerdem leicht die allgemeine Regel: $-1$ \emph{ist ein Rest aller Zahlen, die weder durch $4$ noch durch eine Primzahl der Form $4n+3$ teilbar sind, und ein Nichtrest aller übrigen Zahlen.} Siehe Artikel 103 und 105.

\clearpage
%% ---- begin sections/fourth_section_112_120.tex (inlined; the line after its last line continues the line that input it)
\Needspace{10\baselineskip}
\begin{center}\emph{Die Reste $+2$ und $-2$.}\end{center}

\Article{112}
Wir gehen zu den Resten $+2$ und $-2$ über.

Sammeln wir aus Tabelle II alle Primzahlen, für die $+2$ ein Rest ist, so erhalten wir $7,17,23,31,41,47,71,73,79.89,97$. Man bemerkt leicht, dass keine davon die Form $8n+3$ oder $8n+5$ hat.

Sehen wir also nach, ob sich diese Beobachtung zur Gewissheit machen lässt.

Zunächst muss jede zusammengesetzte Zahl der Form $8n+3$ oder $8n+5$ einen Primfaktor einer der Formen $8n+3$ oder $8n+5$ enthalten. Denn aus Primzahlen der Formen $8n+1$, $8n+7$ allein lassen sich nur Zahlen der Form $8n+1$ oder $8n+7$ zusammensetzen. Gilt unsere Beobachtung also allgemein, so gibt es überhaupt keine Zahl der Form \SourceLeaf{90}$8n+3$, $8n+5$, für die $+2$ ein Rest ist. Jedenfalls gibt es unterhalb von $100$ keine solche Zahl, für die $+2$ ein Rest ist. Finden sich aber jenseits dieser Grenze solche Zahlen, so sei die kleinste $=t$. Dann hat $t$ entweder die Form $8n+3$ oder $8n+5$; $+2$ ist ein Rest davon, aber ein Nichtrest aller kleineren Zahlen dieser Formen. Wir setzen $2\equiv aa$ (mod.~$t$). Dabei lässt sich $a$ stets ungerade und $<t$ wählen (denn $a$ hat mindestens zwei positive Werte unterhalb von $t$, deren Summe $=t$ ist, sodass einer gerade und der andere ungerade ist; siehe Artikel 104 und 105). Dann sei $aa=2+tu$ oder $tu=aa-2$. Somit hat $aa$ die Form $8n+1$, also $tu$ die Form $8n-1$, und folglich $u$ die Form $8n+3$ oder $8n+5$, je nachdem, ob $t$ die zweite oder die erste Form hat. Aus der Gleichung $aa=2+tu$ folgt aber auch $2\equiv aa$ (mod.~$u$), \emph{das heißt,} $2$ ist auch ein Rest von $u$. Man sieht leicht, dass $u<t$ gilt. Also ist $t$ nicht die kleinste Zahl, die unserer Beobachtung widerspricht, entgegen der Voraussetzung. Damit gilt das durch Zahlenbeispiele gefundene Muster allgemein.

Verbinden wir dies mit der Aussage von Artikel 111, so erhalten wir folgende Sätze.

I. \emph{Für alle Primzahlen der Form $8n+3$ ist $+2$ ein Nichtrest, $-2$ dagegen ein Rest.}

II. \emph{Für alle Primzahlen der Form $8n+5$ sind sowohl $+2$ als auch $-2$ Nichtreste.}

\Article{113}
Ebenso finden wir durch Betrachtung der Tabelle II die folgenden Primzahlen, für die $-2$ ein Rest ist: $3,11,17,19,41,43,59,67,73,83,89,97$\HistoricalNote{*)}{Indem wir $-2$ als Produkt von $+2$ und $-1$ betrachten; siehe Artikel 111.}. Keine davon hat die Form $8n+5$, $8n+7$. Untersuchen wir also, ob sich auch diese Beobachtung als allgemeiner Satz beweisen lässt. Wie im vorigen Artikel zeigt man, dass jede zusammengesetzte Zahl der Form $8n+5$ oder $8n+7$ einen Primfaktor der Form $8n+5$ oder $8n+7$ enthält. Gilt unsere Beobachtung allgemein, so kann $-2$ überhaupt kein Rest einer Zahl der Form $8n+5$ oder $8n+7$ sein. Gäbe es solche Zahlen, so sei die kleinste $=t$, und wir setzen $-2=aa-tu$. Wählen wir wie oben $a$ ungerade und kleiner als $t$, so hat $u$ die Form $8n+5$ oder $8n+7$, je nachdem, ob $t$ die Form $8n+7$ oder $8n+5$ hat. Aus $aa+2=tu$ und $a<t$ folgt leicht, dass auch \SourceLeaf{91}$u$ kleiner als $t$ ist. Schließlich ist $-2$ auch ein Rest von $u$, \emph{das heißt,} $t$ ist nicht die kleinste Zahl, die unserer Beobachtung widerspricht, entgegen der Voraussetzung. Also muss $-2$ ein Nichtrest aller Zahlen der Formen $8n+5$, $8n+7$ sein.

\Needspace{6\baselineskip}
Mit der Aussage von Artikel 111 ergeben sich daraus folgende Sätze:

I.\quad \emph{Für alle Primzahlen der Form $8n+5$ sind sowohl $-2$ als auch $+2$ Nichtreste,} wie wir bereits im vorigen Artikel gefunden haben.

II.\quad \emph{Für alle Primzahlen der Form $8n+7$ ist $-2$ ein Nichtrest, $+2$ dagegen ein Rest.}

In beiden Beweisen hätten wir für $a$ auch einen geraden Wert wählen können. Dann hätten wir den Fall, dass $a$ die Form $4n+2$ hat, von dem Fall unterscheiden müssen, dass $a$ die Form $4n$ hat. Der weitere Beweis verläuft wie oben und bereitet keine Schwierigkeit.

\Article{114}
Ein Fall bleibt noch übrig: Die Primzahl hat die Form $8n+1$. Dieser Fall entzieht sich der vorigen Methode und erfordert ganz andere Kunstgriffe.

Für den Primzahlmodul $8n+1$ sei $a$ eine beliebige primitive Wurzel. Dann gilt (Artikel 62) $a^{4n}\equiv-1\,(\operatorname{mod.}8n+1)$. Diese Kongruenz lässt sich auch als $(a^{2n}+1)^2\equiv2a^{2n}\,(\operatorname{mod.}8n+1)$ oder als $(a^{2n}-1)^2\equiv-2a^{2n}$ schreiben. Daher sind sowohl $2a^{2n}$ als auch $-2a^{2n}$ Reste von $8n+1$. Da aber $a^{2n}$ ein Quadrat ist, das nicht durch den Modul teilbar ist, sind auch $+2$ und $-2$ Reste (Artikel 98).

\Article{115}
Es wird nützlich sein, noch einen anderen Beweis dieses Satzes anzufügen. Er steht zum vorigen in einer ähnlichen Beziehung wie der zweite Beweis (Artikel 109) des Satzes aus Artikel 108 zum ersten (Artikel 108). Mit diesen Fragen vertraute Leser werden dann leichter erkennen, dass weder das eine noch das andere Beweispaar so verschieden ist, wie es auf den ersten Blick scheinen mag.

\Needspace{5\baselineskip}
I.\quad Für einen beliebigen Primzahlmodul der Form $4m+1$ gibt es unter den kleineren Zahlen $1,2,3\ldots4m$ genau $m$, die einer vierten Potenz kongruent sein können; die übrigen $3m$ können es nicht.

Dies folgt leicht aus den Grundsätzen des vorigen Abschnitts, lässt sich aber auch ohne diese Grundsätze leicht beweisen. Wir haben nämlich gezeigt, dass für einen solchen Modul $-1$ \SourceLeaf{92}stets ein quadratischer Rest ist. Sei also $ff\equiv-1$. Ist $z$ eine beliebige nicht durch den Modul teilbare Zahl, so sind die vierten Potenzen der vier Zahlen $+z,-z,+fz,-fz$ (die offensichtlich inkongruent sind) untereinander kongruent. Die vierte Potenz einer Zahl, die keiner dieser vier kongruent ist, kann ihren vierten Potenzen nicht kongruent sein. Sonst hätte die Kongruenz $x^4\equiv z^4$, die vom vierten Grad ist, mehr als $4$ Wurzeln, entgegen Artikel 43. Somit liefern alle Zahlen $1,2,3,\ldots4m$ nur $m$ inkongruente vierte Potenzen. Unter denselben Zahlen sind $m$ diesen kongruent; die übrigen können keiner vierten Potenz kongruent sein.

\Needspace{5\baselineskip}
II.\quad Nach einem Primzahlmodul der Form $8n+1$ kann $-1$ einer vierten Potenz kongruent sein ($-1$ ist ein \emph{biquadratischer Rest} dieser Primzahl).

Denn die Anzahl aller biquadratischen Reste unterhalb von $8n+1$ (null ausgeschlossen) ist $=2n$, \emph{das heißt,} gerade. Ferner zeigt man leicht: Ist $r$ ein biquadratischer Rest von $8n+1$, so ist auch der Wert des Ausdrucks $\frac{1}{r}\,(\operatorname{mod.}8n+1)$ ein solcher Rest. Daher lassen sich alle biquadratischen Reste so in Klassen einteilen, wie wir in Artikel 109 die quadratischen Reste eingeteilt haben. Auch der übrige Teil des Beweises verläuft genau wie dort.

\Needspace{7\baselineskip}
III.\quad Nun sei $g^4\equiv-1$, und $h$ sei der Wert des Ausdrucks $\frac{1}{g}\,(\operatorname{mod.}8n+1)$. Dann gilt
\[
(g\pm h)^2=g^2+h^2\pm2gh\equiv g^2+h^2\pm2
\]
(wegen $gh\equiv1$). Aber es gilt $g^4\equiv-1$, also $-h^2\equiv g^4h^2\equiv g^2$, und schließlich $g^2+h^2\equiv0$ sowie $(g\pm h)^2\equiv\pm2$; \emph{das heißt,} sowohl $+2$ als auch $-2$ sind quadratische Reste von $8n+1$. \mbox{\emph{Q. E. D.}}

\Article{116}
Aus dem Vorigen ergibt sich außerdem leicht die allgemeine Regel: $+2$ \emph{ist ein Rest jeder Zahl, die weder durch $4$ noch durch eine Primzahl der Form $8n+3$ oder $8n+5$ teilbar ist; dagegen ist es ein Nichtrest aller übrigen Zahlen} (\emph{zum Beispiel} aller Zahlen der Formen $8n+3$, $8n+5$, ob sie Primzahlen oder zusammengesetzt sind).

$-2$ \emph{ist ein Rest jeder Zahl, die weder durch $4$ noch durch eine Primzahl der Form $8n+5$ oder $8n+7$ teilbar ist, und ein Nichtrest aller übrigen Zahlen.}

Diese eleganten Sätze waren schon dem scharfsinnigen Fermat bekannt, \emph{Op. Mathem., S.} 168. Einen Beweis, den er nach eigener Aussage besaß, hat er aber nirgends \SourceLeaf{93}mitgeteilt. Später suchte der bedeutende Euler stets vergeblich danach; der bedeutende Lagrange fand als Erster einen strengen Beweis, \emph{Nouv. M\'em. de l'Ac. de Berlin}, 1775, \emph{S.} 349, 351. Dies scheint Euler noch nicht bekannt gewesen zu sein, als er die in \emph{Opusc. Analyt.}, Bd. I, S. 259, enthaltene Abhandlung schrieb.

\Needspace{10\baselineskip}
\begin{center}\emph{Die Reste $+3$ und $-3$.}\end{center}

\Article{117}
Wir gehen zu den Resten $+3$ und $-3$ über und beginnen mit dem letzteren.

Aus Tabelle II finden wir folgende Primzahlen, für die $-3$ ein Rest ist: 3, 7. 13, 19, 31, 37, 43, 61, 67, 73, 79, 97. Keine davon hat die Form $6n+5$. Dass es auch jenseits der Tabelle keine Primzahlen dieser Form gibt, für die $-3$ ein Rest ist, beweisen wir so: Zunächst enthält jede zusammengesetzte Zahl der Form $6n+5$ einen Primfaktor derselben Form. Solange es also keine Primzahlen der Form $6n+5$ gibt, für die $-3$ ein Rest ist, gibt es auch keine solchen zusammengesetzten Zahlen. Gäbe es aber jenseits der Tabelle solche Zahlen, so sei die kleinste $=t$, und wir setzen $-3=aa-tu$. Wählen wir $a$ gerade und kleiner als $t$, so gilt $u<t$, und $-3$ ist ein Rest von $u$. Hat $a$ die Form $6n\pm2$, so hat $tu$ die Form $6n+1$ und damit $u$ die Form $6n+5$. \mbox{\emph{Q. E. A.}} Denn wir haben angenommen, dass $t$ die kleinste unserer Beobachtung widersprechende Zahl ist. Hat dagegen $a$ die Form $6n$, so hat $tu$ die Form $36n+3$, also $\frac{1}{3}tu$ die Form $12n+1$, und daher $\frac{1}{3}u$ die Form $6n+5$. Aber $-3$ ist auch ein Rest von $\frac{1}{3}u$, und es gilt $\frac{1}{3}u<t$, \mbox{\emph{Q. E. A.}} Somit kann $-3$ kein Rest einer Zahl der Form $6n+5$ sein.

Jede Zahl der Form $6n+5$ hat entweder die Form $12n+5$ oder $12n+11$. Die erste Form ist in $4n+1$ enthalten, die zweite in $4n+3$. Daher gelten die folgenden Sätze:

I.\quad \emph{Für jede Primzahl der Form $12n+5$ sind sowohl $-3$ als auch $+3$ Nichtreste.}

II.\quad \emph{Für jede Primzahl der Form $12n+11$ ist $-3$ ein Nichtrest, $+3$ dagegen ein Rest.}

\SourceLeaf{94}\Needspace{7\baselineskip}
\Article{118}
Aus Tabelle II finden wir die folgenden Zahlen, für die $+3$ ein Rest ist: 3, 11, 13, 23, 37, 47, 59, 61, 71, 73, 83, 97. Keine davon hat die Form $12n+5$ oder $12n+7$. Dass es überhaupt keine Zahlen der Formen $12n+5$, $12n+7$ gibt, für die $+3$ ein Rest ist, lässt sich genau wie in den Artikeln 112, 113 und 117 beweisen; deshalb verzichten wir hier darauf. Mit Artikel 111 erhalten wir die Sätze:

I.\quad \emph{Für jede Primzahl der Form $12n+5$ sind sowohl $+3$ als auch $-3$ Nichtreste} (wie schon im vorigen Artikel gefunden).

II.\quad \emph{Für jede Primzahl der Form $12n+7$ ist $+3$ ein Nichtrest, $-3$ dagegen ein Rest.}

\Article{119}
Für Zahlen der Form $12n+1$ liefert diese Methode aber kein Ergebnis; sie erfordern also besondere Kunstgriffe. Zahlenbeispiele legen nahe, dass $+3$ und $-3$ Reste aller Primzahlen dieser Form sind. Man muss nur beweisen, dass $-3$ ein Rest solcher Zahlen ist, denn dann muss auch $+3$ ein Rest sein (Artikel 111). Wir zeigen aber allgemeiner, dass $-3$ ein Rest jeder Primzahl der Form $3n+1$ ist.

Sei $p$ eine solche Primzahl und $a$ eine Zahl, die für den Modul $p$ zum Exponenten $3$ gehört (solche Zahlen gibt es nach Artikel 54, da $3$ ein Teiler von $p-1$ ist). Dann gilt $a^3\equiv1\,(\operatorname{mod.}p)$, \emph{das heißt,} $a^3-1$ oder $(a^2+a+1)(a-1)$ ist durch $p$ teilbar. Aber $a$ kann nicht $\equiv1\,(\operatorname{mod.}p)$ sein, da $1$ zum Exponenten $1$ gehört. Also ist $a-1$ nicht durch $p$ teilbar, wohl aber $a^2+a+1$ und daher auch $4aa+4a+4$; \emph{das heißt,} es gilt $(2a+1)^2\equiv-3\,(\operatorname{mod.}p)$, oder $-3$ ist ein Rest von $p$. \mbox{\emph{Q. E. D.}}

Dieser Beweis, der von den vorigen unabhängig ist, umfasst auch die Primzahlen der Form $12n+7$, die wir schon im vorigen Artikel behandelt haben.

Man kann noch bemerken, dass sich dieser Gedankengang auch nach dem Vorbild der Methode in den Artikeln 109 und 115 darstellen lässt. Der Kürze wegen gehen wir darauf nicht weiter ein.

\SourceLeaf{95}\Article{120}
Aus dem Vorigen ergeben sich leicht die folgenden Sätze (siehe Artikel 102, 103 und 105).

I. $-3$ \emph{ist ein Rest aller Zahlen, die weder durch $8$ noch durch $9$ noch durch eine Primzahl der Form $6n+5$ teilbar sind, und ein Nichtrest aller übrigen Zahlen.}

II. $+3$ \emph{ist ein Rest aller Zahlen, die weder durch $4$ noch durch $9$ noch durch eine Primzahl der Form $12n+5$ oder $12n+7$ teilbar sind, und ein Nichtrest aller übrigen Zahlen.}

Besonders sollte man sich diesen Spezialfall merken:

$-3$ ist ein \emph{Rest} aller Primzahlen der Form $3n+1$, oder gleichbedeutend \emph{aller Primzahlen, die Reste von $3$ sind}; dagegen ein \emph{Nichtrest} aller Primzahlen der Form $6n+5$ oder, wenn man $2$ ausschließt, aller Primzahlen der Form $3n+2$, \emph{das heißt aller, die Nichtreste von $3$ sind.} Alle übrigen Fälle folgen daraus offensichtlich von selbst.

\Needspace{10\baselineskip}
Die Aussagen über die Reste $+3$ und $-3$ waren schon Fermat bekannt, \emph{Opera Wallisii}, Bd. II, \emph{S.} 857. Doch der bedeutende Euler gab als Erster Beweise, \emph{Comm. nov. Petr.}, Bd. VIII, \emph{S.} 105 ff. Umso überraschender ist es, dass ihm die Beweise der Aussagen über die Reste $+2$ und $-2$, die auf ganz ähnlichen Kunstgriffen beruhen, trotz seines Scharfsinns stets entgingen. Siehe auch die Abhandlung des bedeutenden Lagrange, \emph{Nouv. M\'em. de l'Ac. de Berlin}, 1775, \emph{S.} 352.

\clearpage
%% ---- begin sections/fourth_section_121_129.tex (inlined; the line after its last line continues the line that input it)
\Needspace{10\baselineskip}
\begin{center}\emph{Die Reste $+5$ und $-5$.}\end{center}

\Article{121}
Zahlenbeispiele legen nahe, dass $+5$ ein Nichtrest jeder ungeraden Zahl der Form $5n+2$ oder $5n+3$ ist, \emph{das heißt} jeder ungeraden Zahl, die ein Nichtrest von $5$ ist. Dass diese Regel keine Ausnahme zulässt, beweisen wir so. Die kleinste Ausnahme, falls es eine gibt, sei $=t$. Sie ist also ein Nichtrest von $5$, während $5$ ein Rest von $t$ ist. Sei $aa=5+tu$, wobei $a$ gerade und kleiner als $t$ ist. Dann ist $u$ ungerade und kleiner als $t$, und $+5$ ist ein Rest von $u$. Ist nun $a$ nicht durch $5$ teilbar, so ist es auch $u$ nicht. Aber $tu$ ist offensichtlich ein Rest von $5$, und da $t$ ein Nichtrest von $5$ ist, ist auch $u$ ein Nichtrest. \emph{Das heißt,} es gibt einen ungeraden Nichtrest von $5$, für den $+5$ ein Rest ist, unterhalb von $t$, entgegen der Voraussetzung. Ist dagegen $a$ durch $5$ \SourceLeaf{96}teilbar, so setze man $a=5b$ und $u=5v$. Daraus folgt $tv\equiv -1\equiv 4\,(\operatorname{mod.}5)$, \emph{das heißt,} $tv$ ist ein Rest von 5. Der übrige Beweis verläuft wie im ersten Fall.

\Article{122}
Für alle Primzahlen, die Nichtreste von 5 sind und zugleich die Form $4n+1$ haben, \emph{das heißt} für alle Primzahlen der Form $20n+13$ oder $20n+17$, sind also sowohl $+5$ als auch $-5$ Nichtreste. Für alle Primzahlen der Form $20n+3$ oder $20n+7$ ist dagegen $+5$ ein Nichtrest, $-5$ ein Rest.

Ganz ähnlich lässt sich zeigen, dass $-5$ ein Nichtrest aller Primzahlen der Formen $20n+11$, $20n+13$, $20n+17$, $20n+19$ ist. Daraus folgt, dass $+5$ ein Rest aller Primzahlen der Form $20n+11$ oder $20n+19$ und ein Nichtrest aller Primzahlen der Form $20n+13$ oder $20n+17$ ist. Da jede Primzahl außer 2 und 5 (für die $\pm 5$ ein Rest ist) eine der Formen $20n+1,3,7,9,11,13,17,19$ hat, können wir nun alle Fälle entscheiden, außer denen der Form $20n+1$ oder $20n+9$.

\Article{123}
Zahlenbeispiele legen nahe, dass $+5$ und $-5$ Reste aller Primzahlen der Form $20n+1$ oder $20n+9$ sind. Gilt dies allgemein, so haben wir das elegante Gesetz, dass \emph{$+5$ ein Rest aller Primzahlen ist, die Reste von 5 sind} (denn diese haben eine der Formen $5n+1$ oder $5n+4$, also eine der Formen $20n+1,9,11,19$; für die dritte und vierte dieser Formen ist die Aussage schon bewiesen), \emph{dagegen ein Nichtrest aller ungeraden Zahlen, die Nichtreste von 5 sind}, wie wir bereits oben gezeigt haben. Dieser Satz genügt offensichtlich, um zu entscheiden, ob $+5$ (und damit auch $-5$, als Produkt von $+5$ und $-1$ betrachtet) ein Rest oder Nichtrest einer beliebigen gegebenen Zahl ist. Schließlich beachte man die Analogie zu dem Satz über den Rest $-3$ in Artikel 120.

\Needspace{12\baselineskip}
Diese Beobachtung zu beweisen ist jedoch nicht so leicht. Für eine Primzahl der Form $20n+1$ oder allgemeiner der Form $5n+1$ lässt sich ähnlich wie in den Artikeln 114 und 119 vorgehen. Für den Modul $5n+1$ sei $a$ eine beliebige zum Exponenten 5 gehörige Zahl; solche Zahlen gibt es nach dem vorigen Abschnitt. \SourceLeaf{97}Dann gilt $a^5\equiv1$ oder $(a-1)(a^4+a^3+a^2+a+1)\equiv0\ (\mathrm{mod.}\,5n+1)$. Da aber $a\equiv1$ und damit auch $a-1\equiv0$ unmöglich ist, muss $a^4+a^3+a^2+a+1$ $\equiv0$ sein. Somit ist auch $4(a^4+a^3+a^2+a+1)=(2aa+a+2)^2-5a^2$ $\equiv0$, \textit{das heißt,} $5a^2$ ist ein Rest von $5n+1$, also auch $5$, denn $a^2$ ist ein nicht durch $5n+1$ teilbarer Rest (denn $a$ ist nicht durch $5n+1$ teilbar, da $a^5\equiv1)$. \mbox{\textit{Q. E. D.}}

Der Fall einer Primzahl der Form $5n+4$ erfordert dagegen feinere Methoden. Da wir die Sätze, mit denen er sich entscheiden lässt, später allgemeiner behandeln werden, gehen wir hier nur kurz auf sie ein.

\Needspace{8\baselineskip}
I. Ist $p$ eine Primzahl und $b$ ein gegebener quadratischer Nichtrest von $p$, so ist der Wert des Ausdrucks

\[
(A)\ldots\quad\frac{(x+\surd b)^{p+1}-(x-\surd b)^{p+1}}{\surd b}
\]

(aus dessen Entwicklung die Irrationalität offensichtlich verschwindet) stets durch $p$ teilbar, welche Zahl man auch für $x$ einsetzt. Betrachtet man die Koeffizienten in der Entwicklung von $A$, so sieht man, dass alle Glieder vom zweiten bis zum vorletzten einschließlich durch $p$ teilbar sind. Also gilt $A\equiv2(p+1)(x^p+xb^{\frac{p-1}{2}})$ $(\mathrm{mod.}\,p)$. Da aber $b$ ein Nichtrest von $p$ ist, gilt $b^{\frac{p-1}{2}}\equiv-1\ (\mathrm{mod.}\,p)$ (Artikel $106$), während $x^p$ stets $\equiv x$ ist (voriger Abschnitt). Daraus folgt $A\equiv0$. \mbox{\textit{Q. E. D.}}

\Needspace{8\baselineskip}
II. In der Kongruenz $A\equiv0\ (\mathrm{mod.}\,p)$ hat die Unbestimmte $x$ den Grad $p$, und alle Zahlen $0,1,2....p-1$ sind ihre Wurzeln. Sei nun $e$ ein Teiler von $p+1$. Dann ist der Ausdruck

\[
\frac{(x+\surd b)^e-(x-\surd b)^e}{\surd b}
\]

(den wir mit $B$ bezeichnen) nach der Entwicklung frei von Irrationalität; die Unbestimmte $x$ hat darin den Grad $e-1$. Aus den Grundlagen der Analysis ist bekannt, dass $A$ durch $B$ identisch teilbar ist. Ich behaupte nun, dass es $e-1$ Werte von $x$ gibt, die, in $B$ eingesetzt, $B$ durch $p$ teilbar machen. Setzen wir nämlich $A\equiv BC$, so hat $x$ in $C$ den Grad $p-e+1$. Die Kongruenz $C\equiv0\ (\mathrm{mod.}\,p)$ hat daher höchstens $p-e+1$ Wurzeln. Somit sind alle übrigen Zahlen unter $0,1,2,3....p-1$, deren Anzahl $=e-1$ ist, Wurzeln der Kongruenz $B\equiv0$.

\Needspace{8\baselineskip}
III. Nun habe $p$ die Form $5n+4$, es sei $e=5$, $b$ ein Nichtrest von $p$, und die Zahl $a$ sei so bestimmt, dass

\SourceLeaf{98}\[
\frac{(a+\surd b)^5-(a-\surd b)^5}{\surd b}
\]

durch $p$ teilbar ist. Dieser Ausdruck wird aber zu

\[
=10a^4+20aab+2bb=2((b+5aa)^2-20a^4)
\]

Also ist auch $(b+5aa)^2-20a^4$ durch $p$ teilbar, \textit{das heißt,} $20a^4$ ist ein Rest von $p$. Da aber $4a^4$ ein nicht durch $p$ teilbarer Rest ist (denn $a$ kann offensichtlich nicht durch $p$ teilbar sein), ist auch $5$ ein Rest von $p$. \mbox{\textit{Q. E. D.}}

Damit gilt der am Anfang dieses Artikels angegebene Satz allgemein. ---

Wir bemerken noch, dass die Beweise für beide Fälle von dem bedeutenden Lagrange stammen, \textit{M\'em. de l'Ac. de Berlin}, $1775$, \textit{S.} $352$ ff.

\Needspace{10\baselineskip}
\begin{center}\textit{Über $\pm7$.}\end{center}

\Article{124}
Durch eine ähnliche Methode beweist man, dass

$-7$ \textit{ein Nichtrest jeder Zahl ist, die ein Nichtrest von $7$ ist.}

Zahlenbeispiele legen dagegen nahe, dass

$-7$ \textit{ein Rest jeder Primzahl ist, die ein Rest von $7$ ist.}

Doch dies hat bisher niemand streng bewiesen. Für die Reste von $7$, die die Form $4n-1$ haben, ist der Beweis leicht. Mit einer aus dem Vorigen schon vertrauten Methode lässt sich zeigen, dass $+7$ stets ein Nichtrest solcher Primzahlen ist, also $-7$ ein Rest. Damit ist aber wenig gewonnen, denn die übrigen Fälle lassen sich so nicht behandeln. Einen weiteren Fall können wir ähnlich wie in den Artikeln $119$, $123$ erledigen. Ist nämlich $p$ eine Primzahl der Form $7n+1$ und $a$ für den Modul $p$ eine zum Exponenten $7$ gehörige Zahl, so ist

\[
\frac{4(a^7-1)}{a-1}=(2a^3+a^2-a-2)^2+7(a^2+a)^2
\]

offensichtlich durch $p$ teilbar, also $-7(a^2+a)^2$ ein Rest von $p$. Aber $(a^2+a)^2$ ist als Quadrat ein Rest von $p$ und zudem nicht durch $p$ teilbar. Denn da $a$ nach Voraussetzung zum Exponenten $7$ gehört, kann es weder $\equiv0$ noch $\equiv-1\ (\mathrm{mod.}\,p)$ sein. \textit{Das heißt,} weder $a$ noch $a+1$ ist durch $p$ teilbar und somit auch nicht das Quadrat $(a+1)^2a^2$. Also ist auch $7$ offensichtlich ein Rest von $p$. \SourceLeaf{99}\mbox{\textit{Q. E. D.}} --- Die Primzahlen der Form $7n+2$ oder $7n+4$ entziehen sich jedoch allen bisher angegebenen Methoden. Auch diesen Beweis hat der bedeutende Lagrange zuerst an der angegebenen Stelle gefunden. --- In Abschnitt VII werden wir allgemein zeigen, dass sich der Ausdruck $\frac{4(x^p-1)}{x-1}$ immer auf die Form $X^2\mp pY^2$ bringen lässt (wobei das obere Zeichen gilt, wenn $p$ eine Primzahl der Form $4n+1$ ist, das untere bei der Form $4n+3$); dabei bezeichnen $X,Y$ rationale Funktionen von $x$, die keine Brüche enthalten. Über den Fall $p=7$ hinaus hat Lagrange diese Zerlegung nicht ausgeführt; siehe die angegebene Stelle, S. $352$.

\Needspace{24\baselineskip}
\begin{center}\textit{Vorbereitung auf die allgemeine Untersuchung.}\end{center}

\Article{125}
Da die vorigen Methoden nicht ausreichen, um allgemeine Beweise zu führen, ist es Zeit, eine andere ohne diesen Mangel anzugeben. Wir beginnen mit einem Satz, dessen Beweis unseren Bemühungen ziemlich lange widerstanden hat, obwohl er auf den ersten Blick so offensichtlich erscheint, dass einige nicht einmal die Notwendigkeit eines Beweises erkannt haben. Er lautet: \textit{Jede Zahl außer den positiv genommenen Quadraten ist ein Nichtrest gewisser Primzahlen.} Da wir diesen Satz nur als Hilfsmittel für andere Beweise verwenden, behandeln wir hier nur die dafür nötigen Fälle. Für die übrigen Fälle wird sich dasselbe später von selbst ergeben. Wir zeigen also, dass \textit{jede Primzahl der Form $4n+1$, ob positiv oder negativ genommen}\HistoricalNote{*)}{Dass $+1$ ausgeschlossen werden muss, ist für sich klar.}, \textit{ein Nichtrest gewisser Primzahlen ist}, und zwar, falls $>5$, solcher Primzahlen, die kleiner als sie selbst sind.

\textit{Erstens:} Sei die Primzahl $p$ der Form $4n+1$ ($>17$; aber $-13\,N3$, $-17\,N5$) \textit{negativ} zu nehmen. Sei $2a$ die gerade Zahl unmittelbar oberhalb von $\surd p$. Dann ist $4aa$ offensichtlich stets $<2p$, also $4aa-p<p$. Aber $4aa-p$ hat die Form $4n+3$, und $+p$ ist ein quadratischer Rest von $4aa-p$ (denn $p\equiv4aa\ (\mathrm{mod.}\,4aa-p)$). Ist also $4aa-p$ eine Primzahl, so ist $-p$ ein Nichtrest davon. Andernfalls muss $4aa-p$ einen Faktor der Form $4n+3$ haben. Da $+p$ auch von diesem ein Rest sein muss, ist $-p$ ein Nichtrest davon. \mbox{\textit{Q. E. D.}}

Für \textit{positiv} zu nehmende Primzahlen unterscheiden wir zwei Fälle. \textit{Erstens:} Sei $p$ eine Primzahl der Form $8n+5$. Sei $a$ eine beliebige positive Zahl $<\surd\!\frac12 p$. Dann ist $8n+5-2aa$ eine positive Zahl der Form $8n+5$ oder $8n+3$, je nachdem, ob $a$ \SourceLeaf{100}gerade oder ungerade ist. Sie ist daher durch eine Primzahl der Form $8n+3$ oder $8n+5$ teilbar; denn ein Produkt beliebig vieler Zahlen der Formen $8n+1$ und $8n+7$ kann weder die Form $8n+3$ noch die Form $8n+5$ haben. Diese Primzahl sei $q$; dann gilt $8n+5\equiv2a^2\ (\mathrm{mod.}\,q)$. Aber $2$ ist ein Nichtrest von $q$ (Artikel $112$), also auch $2a^2$\HistoricalNote{*)}{Artikel $98$. Denn $a^2$ ist ein Rest von $q$, der nicht durch $q$ teilbar ist; sonst wäre auch die Primzahl $p$ durch $q$ teilbar. \mbox{\textit{Q. E. A.}}} und $8n+5$. \mbox{\textit{Q. E. D.}}

\Article{126}
Dass jede positiv genommene Primzahl der Form $8n+1$ ein Nichtrest einer kleineren Primzahl ist, lässt sich aber nicht durch so naheliegende Kunstgriffe beweisen. Diese Wahrheit ist von größter Bedeutung; deshalb können wir einen strengen Beweis nicht übergehen, auch wenn er etwas länger ist. Wir stellen folgendes Lemma voran.

\Needspace{10\baselineskip}
\textsc{Lemma.} \textit{Es seien zwei Zahlenfolgen}

\[
A,B,C\ \textit{usw.}\ ....\ (\mathrm{I}),\quad A^{\prime},B^{\prime},C^{\prime}\ \textit{usw.}\ ....\ (\mathrm{II})
\]

(ob sie dieselbe Anzahl von Gliedern haben, spielt keine Rolle) \textit{so beschaffen, dass für jede Primzahl oder Primzahlpotenz $p$, die ein Glied oder mehrere Glieder der zweiten Folge teilt, mindestens ebenso viele Glieder der ersten Folge durch $p$ teilbar sind wie Glieder der zweiten. Dann behaupte ich, dass das Produkt aller Zahlen} (I) \textit{durch das Produkt aller Zahlen} (II) \textit{teilbar ist.}

\textit{Beispiel.} (I) bestehe aus den Zahlen $12,18,45$, (II) aus $3,4,5,6,9$. Dann sind durch $2,4,3,9,5$ in (I) jeweils $2,1,3,2,1$ Glieder, in (II) jeweils $2,1,3,1,1$ Glieder teilbar. Das Produkt aller Glieder von (I), $=9720$, ist durch das Produkt aller Glieder von (II), $3240$, teilbar.

\Needspace{16\baselineskip}
\textit{Beweis.} Das Produkt aller Glieder von (I) sei $=Q$, das aller Glieder von (II) $=Q^{\prime}$. Jede Primzahl, die $Q^{\prime}$ teilt, teilt offensichtlich auch $Q$. Wir zeigen nun, dass jeder Primfaktor von $Q^{\prime}$ in $Q$ einen mindestens ebenso großen Exponenten hat wie in $Q^{\prime}$. Sei $p$ ein solcher Teiler. In der Folge (I) seien $a$ Glieder durch $p$, $b$ Glieder durch $p^2$, $c$ Glieder durch $p^3$ teilbar usw.; die Buchstaben $a^{\prime},b^{\prime},c^{\prime}$ usw. bedeuten Entsprechendes für (II). Dann hat $p$ in $Q$ offensichtlich den Exponenten \SourceLeaf{101}$a+b+c+$ usw., in $Q^{\prime}$ dagegen $a^{\prime}+b^{\prime}+c^{\prime}+$ usw. Nach Voraussetzung ist aber $a^{\prime}$ nicht größer als $a$, $b^{\prime}$ nicht größer als $b$ usw. Daher ist $a^{\prime}+b^{\prime}+c^{\prime}$ usw. sicher nicht $>a+b+c$ usw. --- Da also keine Primzahl in $Q^{\prime}$ einen größeren Exponenten haben kann als in $Q$, ist $Q$ durch $Q^{\prime}$ teilbar (Artikel $17$). \mbox{\textit{Q. E. D.}}

\Needspace{10\baselineskip}
\Article{127}
\textsc{Lemma.} \textit{In der Folge $1,2,3,4,....n$ können nicht mehr Glieder durch eine beliebige Zahl $h$ teilbar sein als in der Folge $a,a+1,a+2.....a+n-1$, die ebenso viele Glieder hat.}

Ist $n$ ein Vielfaches von $h$, so sind in beiden Folgen offensichtlich $\frac nh$ Glieder durch $h$ teilbar. Andernfalls setze man $n=eh+f$, wobei $f$ $<h$ ist. Dann sind in der ersten Folge $e$ Glieder durch $h$ teilbar, in der zweiten entweder ebenso viele oder $e+1$.

Als Folgerung ergibt sich der aus der Theorie der figurierten Zahlen bekannte, aber, wenn wir uns nicht irren, bisher von niemandem direkt bewiesene Satz, dass

\[
\frac{a.a+1.a+2....a+n-1}{1\ .\ 2\ .\ 3\ ....\ n}
\]

stets eine ganze Zahl ist.

Schließlich hätte man das Lemma allgemeiner so aussprechen können:

In der Folge $a,a+1,a+2,....a+n-1$ gibt es mindestens ebenso viele Glieder, die nach dem Modul $h$ einer beliebigen gegebenen Zahl $r$ kongruent sind, wie in der Folge $1,2,3....n$ Glieder durch $h$ teilbar sind.

\Needspace{12\baselineskip}
\Article{128}
\textsc{Satz.} \textit{Sei $a$ eine beliebige Zahl der Form $8n+1$, $p$ eine beliebige zu $a$ teilerfremde Zahl, von der $+a$ ein Rest ist, und schließlich $m$ beliebig. Dann behaupte ich, dass in der Folge}

\[
\begin{gathered}a,\ \tfrac12(a-1),\ 2(a-4),\ \tfrac12(a-9),\ 2(a-16),\\ ....\ 2(a-m^2),\quad\textit{oder}\quad\tfrac12(a-m^2)\end{gathered}
\]

\textit{je nachdem, ob $m$ gerade oder ungerade ist, mindestens ebenso viele Glieder durch $p$ teilbar sind wie in der Folge}

\[
1,\ 2,\ 3,\ ....\ 2m+1
\]

Die erste Folge bezeichnen wir mit (I), die zweite mit (II).

\SourceLeaf{102}\textit{Beweis.} I. Ist $p=2$, so sind in (I) alle Glieder außer dem ersten, \textit{das heißt} $m$ Glieder, teilbar; ebenso viele sind es in (II).

II. Sei $p$ eine ungerade Zahl oder das Doppelte oder Vierfache einer ungeraden Zahl, und es gelte $a\equiv rr\ (\mathrm{mod.}\,p)$. Dann gibt es in der Folge $-m,-(m-1),-(m-2),.....+m$ (die ebenso viele Glieder wie $(\mathrm{II})$ hat und mit (III) bezeichnet wird) mindestens ebenso viele Glieder, die nach dem Modul $p$ der Zahl $r$ kongruent sind, wie in (II) Glieder durch $p$ teilbar sind (voriger Artikel). Unter diesen können aber keine zwei vorkommen, die sich nur im Vorzeichen, nicht im Betrag unterscheiden\HistoricalNote{*)}{Wäre nämlich $r\equiv-f\equiv+f\,(\operatorname{mod.}p)$, so wäre $2f$ durch $p$ teilbar und damit auch $2a$ (wegen $ff\equiv a\,(\operatorname{mod.}p)$). Das ist nur möglich, wenn $p=2$, da $a$ nach Voraussetzung zu $p$ teilerfremd ist. Diesen Fall haben wir aber schon gesondert behandelt.}. Jedem davon entspricht schließlich ein durch $p$ teilbares Glied von (I). Ist nämlich $\pm b$ ein Glied von (III), das $r$ nach $p$ kongruent ist, so ist $a-bb$ durch $p$ teilbar. Ist also $b$ gerade, so ist das Glied $2(a-bb)$ von (I) durch $p$ teilbar. Ist dagegen $b$ ungerade, so ist das Glied $\frac12(a-bb)$ durch $p$ teilbar. Denn $\frac{a-bb}{p}$ ist offensichtlich eine \textit{gerade} ganze Zahl, da $a-bb$ durch $8$ teilbar ist, $p$ aber durch keine höhere Zweierpotenz als $4$ teilbar ist (denn $a$ hat nach Voraussetzung die Form $8n+1$, und $bb$ als Quadrat einer ungeraden Zahl dieselbe Form; die Differenz hat also die Form $8n$). Somit gibt es in (I) ebenso viele durch $p$ teilbare Glieder wie in (III) Glieder, die $r$ nach $p$ kongruent sind, \textit{das heißt} mindestens ebenso viele, wie in (II) durch $p$ teilbar sind. \mbox{\textit{Q. E. D.}}

III. Sei $p$ von der Form $8n$, und es gelte $a\equiv rr\ (\mathrm{mod.}\,2p)$. Denn $a$ ist, da es nach Voraussetzung ein Rest von $p$ ist, offensichtlich auch ein Rest von $2p$. Dann gibt es in (III) mindestens ebenso viele Glieder, die $r$ nach $p$ kongruent sind, wie in (II) durch $p$ teilbar sind; jene haben alle verschiedene Beträge. Jedem davon entspricht aber ein durch $p$ teilbares Glied von (I). Denn wenn $+b$ oder $-b\equiv r\ (\mathrm{mod.}\,p)$, so gilt $bb\equiv rr\ (\mathrm{mod.}\,2p)$\HistoricalNote{\(\dagger\))}{Denn $bb-rr=(b-r)(b+r)$ ist ein Produkt aus zwei Faktoren, von denen einer durch $p$ teilbar ist (Voraussetzung), der andere durch $2$ (da sowohl $b$ als auch $r$ ungerade sind). Also ist $bb-rr$ durch $2p$ teilbar.}, und damit ist das Glied $\frac12(a-bb)$ durch $p$ teilbar. Daher gibt es in (I) mindestens ebenso viele durch $p$ teilbare Glieder wie in (II). \mbox{\textit{Q. E. D.}}

\Needspace{10\baselineskip}
\Article{129}
\textsc{Satz.} \textit{Ist $a$ eine Primzahl der Form $8n+1$, so gibt es unterhalb von $2\surd a+1$ notwendig eine Primzahl, von der $a$ ein Nichtrest ist.}

\SourceLeaf{103}\textit{Beweis.} Nehmen wir, wenn möglich, an, dass $a$ ein Rest aller Primzahlen unterhalb von $2\surd a+1$ ist. Dann ist $a$ auch ein Rest aller zusammengesetzten Zahlen unterhalb von $2\surd a+1$ (siehe die Regeln zur Entscheidung, ob eine Zahl ein Rest einer zusammengesetzten Zahl ist, Artikel $105$). Die ganze Zahl unmittelbar unterhalb von $\surd a$ sei $=m$. Dann gibt es in der Folge

\[
\begin{gathered}(\mathrm I)......a,\tfrac12(a-1),2(a-4),\tfrac12(a-9)....2(a-mm)\\ \text{oder}\quad\tfrac12(a-mm)\end{gathered}
\]

mindestens ebenso viele Glieder, die durch eine beliebige Zahl unterhalb von $2\surd a+1$ teilbar sind, wie in der Folge

\[
(\mathrm{II}).....1,2,3,4....2m+1\quad\text{(voriger Artikel)}
\]

{\emergencystretch=3em Daraus folgt, dass das Produkt aller Glie\-der von (I) durch das Produkt aller Glieder von (II) teilbar ist (Artikel $126$). Das ers\-te Pro\-dukt ist ent\-we\-der \mbox{$=a(a-1)(a-4)....(a-mm)$} oder die Hälfte davon, je nachdem, ob $m$ gerade oder ungerade ist. Somit ist das Produkt $a(a-1)(a-4)....(a-mm)$ sicher durch das Produkt aller Glieder von $(\mathrm{II})$ teilbar. Da alle diese Glieder zu $a$ teilerfremd sind, gilt dies auch, wenn man den Faktor $a$ weglässt. Das Produkt aller Glieder von $(\mathrm{II})$ lässt sich aber auch schreiben als\par}

\[
(m+1).((m+1)^2-1).((m+1)^2-4)....((m+1)^2-m^2)
\]

\Needspace{8\baselineskip}
Also ist

\[
\frac1{m+1}.\frac{a-1}{(m+1)^2-1}.\frac{a-4}{(m+1)^2-4}....\frac{a-m^2}{(m+1)^2-m^2}
\]

eine ganze Zahl, obwohl es ein Produkt von Brüchen kleiner als eins ist. Denn $\surd a$ muss irrational sein. Daher gilt $m+1>\surd a$ und damit $(m+1)^2>a.$ Unsere Annahme ist also unmöglich. \mbox{\textit{Q. E. D.}}

Da $a$ sicher $>9$ ist, gilt $2\surd a+1<a$. Somit gibt es eine Primzahl $<a$, von der $a$ ein Nichtrest ist.

\clearpage
%% ---- begin sections/fourth_section_130_134.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}\textit{Ein allgemeiner (fundamentaler) Satz wird anhand von Zahlenbeispielen aufgestellt; daraus werden Folgerungen gezogen.}\end{center}

\Article{130}
Nachdem wir streng bewiesen haben, dass jede Primzahl der Form $4n+1$, sowohl positiv als auch negativ genommen, ein Nichtrest einer kleineren Primzahl ist, \SourceLeaf{104}gehen wir nun zu einem genaueren und allgemeineren Vergleich der Primzahlen über, je nachdem, ob eine Rest oder Nichtrest einer anderen ist.

Oben haben wir streng bewiesen, dass $-3$ und $+5$ Reste oder Nichtreste aller Primzahlen sind, die jeweils Reste oder Nichtreste von $3, 5$ sind.

Die Untersuchung der folgenden Zahlen zeigt, dass $-7$, $-11$, $+13$, $+17$, $-19$, $-23$, $+29$, $-31$, $+37$, $+41$, $-43$, $-47$, $+53$, $-59$ usw. Reste oder Nichtreste aller Primzahlen sind, die, positiv genommen, jeweils Reste oder Nichtreste jener Primzahlen sind. Diese Untersuchung lässt sich mit Tabelle II sehr leicht durchführen.

Bei etwas Aufmerksamkeit wird jeder bemerken, dass unter diesen Primzahlen diejenigen der Form $4n+1$ ein positives Vorzeichen haben, diejenigen der Form $4n+3$ dagegen ein negatives.

\Article{131}
Wir werden bald beweisen, dass das, was wir hier anhand von Beispielen gefunden haben, allgemein gilt. Bevor wir diese Aufgabe angehen, müssen wir jedoch alles herleiten, was aus dem Satz folgt, wenn man ihn als wahr voraussetzt. Den Satz selbst sprechen wir so aus.

\emph{Ist $p$ eine Primzahl der Form $4n+1$, so ist $+p$, und hat $p$ die Form $4n+3$, so ist $-p$ ein Rest oder Nichtrest jeder Primzahl, die, positiv genommen, ein Rest oder Nichtrest von $p$ ist.}

Da fast alles, was sich über quadratische Reste sagen lässt, auf diesem Satz beruht, ist die Bezeichnung \emph{Fundamentalsatz}, die wir von nun an verwenden werden, durchaus passend.

Um unsere Schlüsse möglichst kurz darzustellen, bezeichnen wir mit $a, a^{\prime}, a^{\prime\prime}$ usw. Primzahlen der Form $4n+1$, mit $b, b^{\prime}, b^{\prime\prime}$ usw. Primzahlen der Form $4n+3$; mit $A, A^{\prime}, A^{\prime\prime}$ usw. beliebige Zahlen der Form $4n+1$, mit $B, B^{\prime}, B^{\prime\prime}$ usw. dagegen beliebige Zahlen der Form $4n+3$. Schließlich soll der Buchstabe $R$ zwischen zwei Größen bedeuten, dass die erste ein Rest der zweiten ist; der Buchstabe $N$ soll die entgegengesetzte Bedeutung haben. \emph{Zum Beispiel} bedeutet $+5R11$, $\pm 2N5$, dass $+5$ ein Rest von $11$ und $+2$ oder $-2$ ein Nichtrest von $5$ ist. \SourceLeaf{105}Verbindet man nun den Fundamentalsatz mit den Sätzen aus Artikel $111$, so erhält man leicht die folgenden Aussagen.

\[
\begin{array}{rccc}&\text{Wenn}&&\text{dann}\\[5pt]
1.&\pm aRa^{\prime}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm a^{\prime} Ra\\[4pt]
2.&\pm aNa^{\prime}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm a^{\prime} Na\\[4pt]
3.&\left\{\begin{array}{l}+aRb\\-aNb\end{array}\right\}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm bRa\\[4pt]
4.&\left\{\begin{array}{l}+aNb\\-aRb\end{array}\right\}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm bNa\\[4pt]
5.&\pm bRa&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+aRb\\-aNb\end{array}\right.\\[4pt]
6.&\pm bNa&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+aNb\\-aRb\end{array}\right.\\[4pt]
7.&\left\{\begin{array}{l}+bRb^{\prime}\\-bNb^{\prime}\end{array}\right\}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+b^{\prime} Nb\\-b^{\prime} Rb\end{array}\right.\\[4pt]
8.&\left\{\begin{array}{l}+bNb^{\prime}\\-bRb^{\prime}\end{array}\right\}&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+b^{\prime} Rb\\-b^{\prime} Nb\end{array}\right.\\[4pt]
\end{array}
\]

\Article{132}
Diese enthalten alle Fälle, die beim Vergleich zweier Primzahlen auftreten können. Die folgenden Aussagen beziehen sich auf beliebige Zahlen; ihre Beweise liegen jedoch weniger auf der Hand.

\[
\begin{array}{rccc}&\text{Wenn}&&\text{dann}\\[5pt]
9.&\pm aRA&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm ARa\\[4pt]
10.&\pm bRA&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}+ARb\\-ANb\end{array}\right.\\[4pt]
11.&+aRB&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm BRa\\[4pt]
12.&-aRB&\mathinner{.\ .\ .\ .\ .\ .\ .}&\pm BNa\\[4pt]
13.&+bRB&\mathinner{.\ .\ .\ .\ .\ .\ .}&\left\{\begin{array}{l}-BRb\\+BNb\end{array}\right.\\[4pt]
14.&-bRB&\mathinner{.\ .\ .\ \phantom{.\ .\ .}\ .}&\left\{\begin{array}{l}+BRb\\-BNb\end{array}\right.\\[4pt]
\end{array}
\]

\SourceLeaf{106}Da die Beweise all dieser Aussagen aus denselben Prinzipien folgen, müssen wir sie nicht alle ausführen. Der Beweis von Aussage $9$, den wir angeben, kann als Beispiel dienen. Zunächst ist zu beachten, dass jede Zahl der Form $4n+1$ entweder keinen Faktor der Form $4n+3$ hat oder zwei oder vier usw.; \emph{das heißt,} die Anzahl solcher Faktoren (unter denen auch gleiche vorkommen können) ist stets gerade. Jede Zahl der Form $4n+3$ enthält dagegen eine ungerade Anzahl von Faktoren der Form $4n+3$ (\emph{das heißt} entweder einen oder drei oder fünf usw.). Die Anzahl der Faktoren der Form $4n+1$ bleibt unbestimmt.

\emph{Aussage} $9$ wird so bewiesen. Sei $A$ das Produkt der Primfaktoren $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ usw., $b,b^{\prime},b^{\prime\prime}$ usw. Dann ist die Anzahl der Faktoren $b,b^{\prime},b^{\prime\prime}$ usw. gerade (es können auch keine vorkommen, was auf dasselbe hinausläuft). Ist nun $a$ ein Rest von $A$, so auch von allen Faktoren $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ usw., $b,b^{\prime},b^{\prime\prime}$ usw. Nach den Aussagen $1,3$ des vorigen Artikels ist daher jeder dieser Faktoren ein Rest von $a$, also auch ihr Produkt $A$. Dasselbe muss für $-A$ gelten. --- Ist dagegen $-a$ ein Rest von $A$ und damit auch von allen Faktoren $a^{\prime},a^{\prime\prime}$ usw., $b,b^{\prime}$ usw., so sind die einzelnen $a^{\prime},a^{\prime\prime}$ usw. Reste von $a$, die einzelnen $b,b^{\prime}$ usw. dagegen Nichtreste. Da die Anzahl der letzteren gerade ist, ist das Produkt aller Faktoren, \emph{das heißt} $A$, ein Rest von $a$ und somit auch $-A$.

\Article{133}
Stellen wir die Untersuchung noch allgemeiner an. Betrachten wir zwei beliebige teilerfremde ungerade Zahlen mit beliebigen Vorzeichen, $P$ und $Q$. Man denke sich $P$ ohne Rücksicht auf sein Vorzeichen in seine Primfaktoren zerlegt und bezeichne mit $p$, wie viele davon $Q$ als Nichtrest haben. Kommt eine Primzahl, von der $Q$ ein Nichtrest ist, mehrmals unter den Faktoren von $P$ vor, so muss sie auch mehrmals gezählt werden. Entsprechend sei $q$ die Anzahl der Primfaktoren von $Q$, von denen $P$ ein Nichtrest ist. Dann stehen die Zahlen $p,q$ in einer bestimmten Beziehung zueinander, die von der Art der Zahlen $P,Q$ abhängt. Ist nämlich eine der Zahlen $p,q$ gerade oder ungerade, so zeigt die Form der Zahlen $P,Q$, ob die andere gerade oder ungerade ist. Die folgende Tabelle stellt diese Beziehung dar.

$p,q$ sind beide gerade oder beide ungerade, wenn die Zahlen $P,Q$ die Formen haben:

\[
\begin{array}{rl}1.&+A,\quad+A^{\prime}\\2.&+A,\quad-A^{\prime}\\\SourceLeaf{107}3.&+A,\quad+B\\4.&+A,\quad-B\\5.&-A,\quad-A^{\prime}\\6.&+B,\quad-B^{\prime}\end{array}
\]

Dagegen ist von den Zahlen $p,q$ eine gerade und die andere ungerade, wenn die Zahlen $P,Q$ die Formen haben:

\[
\begin{array}{rl}7.&-A,\quad+B\\8.&-A,\quad-B\\9.&+B,\quad+B^{\prime}\\10.&-B,\quad-B^{\prime}{}^{*)}\end{array}
\]

\HistoricalDisplayNote{*)}{\begin{tabular}{@{}ll@{}}Sei &$l=1$, wenn beide $P,Q\equiv3\,(\operatorname{mod.}4)$, sonst $l=0$\\&$m=1$, wenn beide $P,Q$ negativ sind, sonst $m=0$\end{tabular}\par Dann hängt die Beziehung von $l+m$ ab.}

\emph{Beispiel.} Die gegebenen Zahlen seien $-55$ und $+1197$, die zum vierten Fall gehören. Dabei ist $1197$ ein Nichtrest eines Primfaktors von $55$. Dieser Faktor ist die Zahl $5$, während $-55$ ein Nichtrest dreier Primfaktoren von $1197$ ist, nämlich der Zahlen $3,3,19$.

Bezeichnen $P$ und $Q$ Primzahlen, so gehen diese Aussagen in die aus Artikel $131$ über. Hier können $p$ und $q$ nicht größer als $1$ sein. Wird also $p$ als gerade angenommen, so muss es $=0$ sein, \emph{das heißt,} $Q$ ist ein Rest von $P$; ist dagegen $p$ ungerade, so ist $Q$ ein Nichtrest von $P$. Und umgekehrt. Schreibt man also $a,b$ anstelle von $A,B$, so folgt aus $8$: Ist $-a$ ein Rest oder Nichtrest von $b$, so ist $-b$ ein Nichtrest oder Rest von $a$. Das stimmt mit $3$ und $4$ aus Artikel $131$ überein.

Allgemein kann $Q$ aber nur dann ein Rest von $P$ sein, wenn $p=0$. Ist also $p$ ungerade, so ist $Q$ sicher ein Nichtrest von $P$.

Hieraus lassen sich auch die Aussagen des vorigen Artikels ohne Schwierigkeit herleiten.

Bald wird sich außerdem zeigen, dass diese allgemeine Darstellung mehr als eine unfruchtbare Spekulation ist, da sich ein vollständiger Beweis des Fundamentalsatzes ohne sie kaum führen lässt.

\SourceLeaf{108}\Article{134}
Wir gehen nun zur Herleitung dieser Aussagen über.

I.\quad Man denke sich wie zuvor $P$ ohne Berücksichtigung der Vorzeichen in seine Primfaktoren zerlegt. Auch $Q$ werde auf beliebige Weise in Faktoren zerlegt, wobei aber das Vorzeichen von $Q$ berücksichtigt wird. Man bilde Paare aus jedem der ersten Faktoren und jedem der zweiten. Bezeichnet $s$ die Anzahl aller Paare, in denen der Faktor von $Q$ ein Nichtrest des Faktors von $P$ ist, so sind $p$ und $s$ beide gerade oder beide ungerade. Denn die Primfaktoren von $P$ seien $f,f^{\prime},f^{\prime\prime}$ usw., und unter den Faktoren, in die $Q$ zerlegt ist, seien $m$ Nichtreste von $f$, $m^{\prime}$ Nichtreste von $f^{\prime}$, $m^{\prime\prime}$ Nichtreste von $f^{\prime\prime}$ usw. Dann sieht man leicht, dass

\[
s=m+m^{\prime}+m^{\prime\prime}+\text{usw.}
\]

gilt, während $p$ angibt, wie viele der Zahlen $m,m^{\prime},m^{\prime\prime}$ usw. ungerade sind. Daraus folgt unmittelbar, dass $s$ gerade ist, wenn $p$ gerade ist, und ungerade, wenn $p$ ungerade ist.

II.\quad Dies gilt allgemein, auf welche Weise $Q$ auch in Faktoren zerlegt wurde. Gehen wir zu besonderen Fällen über. Betrachten wir zunächst die Fälle, in denen die eine Zahl, $P$, positiv ist, die andere, $Q$, dagegen entweder die Form $+A$ oder die Form $-B$ hat. Man zerlege $P,Q$ in ihre Primfaktoren, gebe jedem Faktor von $P$ ein positives Vorzeichen und jedem Faktor von $Q$ ein positives oder negatives, je nachdem, ob er die Form $a$ oder $b$ hat. Dann hat $Q$ offensichtlich entweder die Form $+A$ oder $-B$, wie verlangt. Man bilde Paare aus jedem Faktor von $P$ und jedem Faktor von $Q$, und bezeichne wie zuvor mit $s$ die Anzahl der Paare, in denen der Faktor von $Q$ ein Nichtrest des Faktors von $P$ ist. Entsprechend sei $t$ die Anzahl der Paare, in denen der Faktor von $P$ ein Nichtrest des Faktors von $Q$ ist. Aus dem Fundamentalsatz folgt, dass diese beiden Mengen von Paaren übereinstimmen, also $s=t$. Aus dem soeben Bewiesenen folgt schließlich $p\equiv s\, (\mathrm{mod.}\ 2)$, $q\equiv t\, (\mathrm{mod.}\ 2)$ und damit $p\equiv q\, (\mathrm{mod.}\ 2)$.

Wir haben damit die Aussagen $1,3,4$ und $6$ aus Artikel $133$.

Die übrigen Aussagen lassen sich auf ähnliche Weise direkt gewinnen, erfordern aber eine neue Überlegung. Leichter lassen sie sich aus dem Vorhergehenden so herleiten.

\Needspace{12\baselineskip}
III.\quad Wieder seien $P,Q$ beliebige teilerfremde ungerade Zahlen, und $p,q$ die Anzahlen der Primfaktoren von $P,Q$, von denen $Q$ bzw. $P$ Nichtreste sind. Schließlich sei $p^{\prime}$ die Anzahl der Primfaktoren von $P$, von denen \SourceLeaf{109}$-Q$ ein Nichtrest ist (ist $Q$ selbst negativ, so bezeichnet $-Q$ offensichtlich eine positive Zahl). Man teile nun alle Primfaktoren von $P$ in vier Klassen ein:

1) Faktoren der Form $a$, von denen $Q$ ein Rest ist.

2) Faktoren der Form $b$, von denen $Q$ ein Rest ist. Ihre Anzahl sei $\chi$.

3) Faktoren der Form $a$, von denen $Q$ ein Nichtrest ist. Ihre Anzahl sei $\psi$.

4) Faktoren der Form $b$, von denen $Q$ ein Nichtrest ist. Ihre Anzahl $=\omega$.

Dann sieht man leicht, dass $p=\psi+\omega$, $p^{\prime}=\chi+\psi$ gilt.

Hat nun $P$ die Form $\pm A$, so ist $\chi+\omega$ und damit auch $\chi-\omega$ gerade. Also gilt $p^{\prime}=p+\chi-\omega\equiv p\, (\mathrm{mod.}\ 2)$. Hat dagegen $P$ die Form $\pm B$, so zeigt ein ähnlicher Schluss, dass die Zahlen $p,p^{\prime}$ nach dem Modul $2$ inkongruent sind.

IV.\quad Wenden wir dies auf die einzelnen Fälle an. Zunächst hätten sowohl $P$ als auch $Q$ die Form $+A$. Dann gilt nach Aussage $1$ $p\equiv q\, (\mathrm{mod.}\ 2)$; es gilt aber auch $p^{\prime}\equiv p\, (\mathrm{mod.}\ 2)$, also $p^{\prime}\equiv q\ (\mathrm{mod.}\ 2)$. Das stimmt mit Aussage $2$ überein. --- Entsprechend habe $P$ die Form $-A$. Hat $Q$ die Form $+A$, so gilt $p\equiv q\, (\mathrm{mod.}\ 2)$ nach der soeben bewiesenen Aussage $2$. Da $p^{\prime}\equiv p$, folgt daraus $p^{\prime}\equiv q$. Damit ist auch Aussage $5$ bewiesen.

Auf dieselbe Weise folgt Aussage $7$ aus $3$; Aussage $8$ aus $4$ oder $7$; Aussage $9$ aus $6$ und aus derselben Aussage auch $10$.

\clearpage
%% ---- begin sections/fourth_section_135_144.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}\emph{Strenger Beweis des Fundamentalsatzes.}\end{center}

\Article{135}
Im vorigen Artikel wurden die Aussagen aus Artikel $133$ zwar nicht bewiesen. Es wurde aber gezeigt, dass ihre Richtigkeit von der des Fundamentalsatzes abhängt, die wir vorläufig vorausgesetzt haben. Aus der Herleitung selbst geht jedoch hervor, dass diese Aussagen für die Zahlen $P,Q$ gelten, sobald der Fundamentalsatz beim Vergleich aller Primfaktoren dieser Zahlen miteinander gilt, selbst wenn er nicht allgemein richtig ist. Wir gehen nun zum Beweis des Fundamentalsatzes selbst über und stellen ihm die folgende Erklärung voran.

\emph{Wir sagen, der Fundamentalsatz sei bis zu einer Zahl $M$ richtig, wenn er für zwei beliebige Primzahlen gilt, von denen keine $M$ übersteigt.}

Entsprechend ist es zu verstehen, wenn wir sagen, dass die Sätze aus den Artikeln $131,132,133$ bis zu einer bestimmten Grenze richtig sind. Ist der Fundamentalsatz bis zu einer Grenze als richtig bekannt, so gelten offensichtlich auch diese Aussagen bis zu derselben Grenze.

\SourceLeaf{110}\Article{136}
Für kleine Zahlen lässt sich der Fundamentalsatz leicht durch Nachprüfen bestätigen. So erhält man eine Grenze, bis zu der er sicher gilt. Wir setzen voraus, dass diese Prüfung durchgeführt wurde; wie weit wir sie fortgesetzt haben, spielt aber keine Rolle. Es würde sogar genügen, wenn wir ihn nur bis zur Zahl $5$ bestätigt hätten. Dazu reicht die einzige Beobachtung, dass $+5N3$, $\pm3N5$ gilt.

Ist nun der Fundamentalsatz nicht allgemein richtig, so gibt es eine Grenze $T$, bis zu der er gilt, während er bis zur nächstgrößeren Zahl $T+1$ nicht mehr gilt. Das heißt: Es gibt zwei Primzahlen, deren größere $T+1$ ist und deren Vergleich dem Fundamentalsatz widerspricht; je zwei beliebige andere Primzahlen stimmen dagegen mit ihm überein, sofern beide kleiner als $T+1$ sind. Also gelten auch die Aussagen aus den Artikeln $131,132,133$ bis zu $T$. Wir zeigen nun, dass diese Annahme unmöglich ist. Dabei müssen wir die folgenden Fälle unterscheiden, je nachdem, welche Formen $T+1$ und die kleinere Primzahl haben, die kleiner als $T+1$ ist und deren Vergleich mit $T+1$ nach Voraussetzung dem Satz widerspricht. Wir bezeichnen diese Primzahl mit $p$.

Haben sowohl $T+1$ als auch $p$ die Form $4n+1$, so könnte der Fundamentalsatz auf zwei Arten falsch sein, nämlich wenn gleichzeitig \emph{entweder}

\[
\begin{array}{ll}&\pm pR(T+1)\quad\text{und}\quad\pm(T+1)Np\\\textit{oder zugleich}&\pm pN(T+1)\quad\text{und}\quad\pm(T+1)Rp\end{array}
\]

Haben sowohl $T+1$ als auch $p$ die Form $4n+3$, so wäre der Fundamentalsatz falsch, wenn gleichzeitig \emph{entweder}

\[
\begin{array}{ll}&+pR(T+1)\quad\text{und}\quad-(T+1)Np\\\text{(gleichbedeutend}&-pN(T+1)\quad\text{und}\quad+(T+1)Rp)\\\textit{oder}&+pN(T+1)\quad\text{und}\quad-(T+1)Rp\\\text{(oder}&-pR(T+1)\quad\text{und}\quad+(T+1)Np)\end{array}
\]

Hat $T+1$ die Form $4n+1$, $p$ dagegen die Form $4n+3$, so wäre der Fundamentalsatz falsch, wenn \emph{entweder}

\[
\begin{array}{ll}&\pm pR(T+1)\ \text{und}\ +(T+1)Np\ (\text{oder}\ -(T+1)Rp)\\\textit{oder}&\pm pN(T+1)\ \text{und}\ -(T+1)Np\ (\text{oder}\ +(T+1)Rp)\end{array}
\]

\SourceLeaf{111}Hat $T+1$ die Form $4n+3$, $p$ dagegen die Form $4n+1$, so wäre der Fundamentalsatz falsch, wenn \emph{entweder}

\[
\begin{array}{ll}&+pR(T+1)\ (\text{oder}\ -pN(T+1))\ \text{und}\ \pm(T+1)Np\\\textit{oder}&+pN(T+1)\ (\text{oder}\ -pR(T+1))\ \text{und}\ \pm(T+1)Rp\end{array}
\]

Können wir beweisen, dass keiner dieser acht Fälle eintritt, so steht zugleich fest, dass die Richtigkeit des Fundamentalsatzes durch keine Grenze beschränkt ist. Diese Aufgabe gehen wir nun an. Da aber einige dieser Fälle von anderen abhängen, können wir die Reihenfolge, in der wir sie hier aufgezählt haben, nicht beibehalten.

\Needspace{9\baselineskip}
\Article{137}
\emph{Erster Fall. Hat $T+1$ die Form $4n+1$ $(=a)$, und $p$ dieselbe Form, und gilt außerdem $\pm pRa$, so kann nicht $\pm aNp$ gelten.} Dies war oben der erste Fall.

Sei $+p\equiv e^2(\mathrm{mod.}\ a)$, wobei $e$ gerade und $<a$ ist (was sich immer erreichen lässt). Nun sind zwei Fälle zu unterscheiden.

I.\quad Ist $e$ nicht durch $p$ teilbar, so setze man $e^2=p+af$. Dann ist $f$ positiv, von der Form $4n+3$ (oder der Form $B$), $<a$ und nicht durch $p$ teilbar. Ferner gilt $e^2\equiv p(\mathrm{mod.}\ f)$, \emph{das heißt} $pRf$, also nach Aussage $11$ aus Artikel $132$ auch $\pm fRp$ (denn wegen $p,f<a$ gelten diese Aussagen für sie). Es gilt aber auch $afRp$, also ebenfalls $\pm aRp$.

II.\quad Ist $e$ durch $p$ teilbar, so setze man $e=gp$ und $e^2=p+aph$ oder $pg^2=1+ah$. Dann hat $h$ die Form $4n+3$ ($B$) und ist zu $p$ und $g^2$ teilerfremd. Ferner gilt $pg^2Rh$, also auch $pRh$; nach Aussage $11$ aus Artikel $132$ folgt daraus $\pm hRp$. Es gilt aber auch $-ahRp$, da $-ah\equiv1(\mathrm{mod.}\ p)$, also ebenfalls $\mp aRp$.

\Needspace{9\baselineskip}
\Article{138}
\emph{Zweiter Fall. Hat $T+1$ die Form $4n+1$ $(=a)$, $p$ die Form $4n+3$, und gilt $\pm pR(T+1)$, so kann nicht $+(T+1)Np$ oder $-(T+1)Rp$ gelten.} Dies war oben der fünfte Fall.

Wie oben sei $e^2=p+fa$, wobei $e$ gerade und $<a$ ist.

I.\quad Ist $e$ nicht durch $p$ teilbar, so ist auch $f$ nicht durch $p$ teilbar. Außerdem ist $f$ positiv, von der Form $4n+1$ (oder $A$) und $<a$. Es gilt $+pRf$, \SourceLeaf{112}also nach Aussage 10 aus Artikel 132 auch $+fRp$. Es gilt aber auch $+faRp$, also $+aRp$ oder $-aNp$.

II. Ist $e$ durch $p$ teilbar, so sei $e=pg$ und $f=ph$. Somit gilt $g^2p=1+ha$. Dann ist $h$ positiv, von der Form $4n+3$ $(B)$ und zu $p$ und $g^2$ teilerfremd. Ferner gilt $+g^2pRh$, also $+pRh$; daraus folgt nach Aussage 13 aus Artikel 132 $-hRp$. Es gilt aber $-haRp$, woraus $+aRp$ und $-aNp$ folgt.

\Needspace{10\baselineskip}
\Article{139}
\textit{Dritter Fall. Hat $T+1$ die Form $4n+1$ $(=a)$, $p$ dieselbe Form, und gilt $\pm pNa$, so kann nicht $\pm aRp$ gelten.} (Oben der zweite Fall.)

Man nehme eine Primzahl unterhalb von $a$, von der $+a$ ein Nichtrest ist. Dass es solche Primzahlen gibt, haben wir oben bewiesen (Artikel 125, 129). Hier sind aber zwei Fälle gesondert zu betrachten, je nachdem, ob diese Primzahl die Form $4n+1$ oder $4n+3$ hat. Denn es wurde nicht bewiesen, dass es solche Primzahlen \textit{beider} Formen gibt.

I. Diese Primzahl habe die Form $4n+1$ und sei $=a^{\prime}$. Dann gilt $\pm a^{\prime}Na$ (Artikel 131), also $\pm a^{\prime}pRa$. Sei daher $e^2\equiv a^{\prime}p\ (\mathrm{mod.}\ a)$, wobei $e$ gerade und $<a$ ist. Nun sind wieder vier Fälle zu unterscheiden.

1) Ist $e$ weder durch $p$ noch durch $a^{\prime}$ teilbar, so setze man $e^2=a^{\prime}p\pm af$ und wähle die Vorzeichen so, dass $f$ positiv ist. Dann gilt $f<a$, und die Zahl ist zu $a^{\prime}$ und $p$ teilerfremd; beim oberen Zeichen hat sie die Form $4n+3$, beim unteren die Form $4n+1$. Der Kürze wegen bezeichnen wir mit $[x,y]$ die Anzahl der Primfaktoren der Zahl $y$, von denen $x$ ein Nichtrest ist. Dann gilt $a^{\prime}pRf$, also $[a^{\prime}p,f]=0$. Somit ist $[f,a^{\prime}p]$ gerade (Aussagen 1, 3 aus Artikel 133), \textit{das heißt} entweder $=0$ oder $=2$. Daher ist $f$ entweder ein Rest beider Zahlen $a^{\prime},p$ oder keiner von beiden. Ersteres ist unmöglich, denn $\pm af$ ist ein Rest von $a^{\prime}$, und nach Voraussetzung gilt $\pm aNa^{\prime}$; daraus folgt $\pm fNa^{\prime}$. Also muss $f$ ein Nichtrest beider Zahlen $a^{\prime},p$ sein. Wegen $\pm afRp$ gilt dann $\pm aNp$. \mbox{\textit{Q. E. D.}}

2) Ist $e$ durch $p$, aber nicht durch $a^{\prime}$ teilbar, so sei $e=gp$ und $g^2p=a^{\prime}\pm ah$, wobei das Zeichen so gewählt wird, dass $h$ positiv ist. Dann gilt $h<a$, und die Zahl ist zu $a^{\prime},g$ und $p$ teilerfremd; beim oberen Zeichen hat sie die Form $4n+3$, beim unteren die Form $4n+1$. Aus der Gleichung $g^2p=a^{\prime}\pm ah$ erhält man durch Multiplikation mit $p$ und $a^{\prime}$ ohne Schwierigkeit $pa^{\prime}Rh\,.\,.\,.\,.\,.(\alpha)$; $\pm ahpRa^{\prime}\,.\,.\,.\,.(\beta)$; $aa^{\prime}hRp\,.\,.\,.\,.\,.(\gamma)$. Aus $(\alpha)$ folgt $[pa^{\prime},h]=0$, also ist (nach den Aussagen 1, 3 aus Artikel 133) $[h,pa^{\prime}]$ gerade, \textit{das heißt,} \SourceLeaf{113}$h$ ist entweder ein Nichtrest beider Zahlen $p,a^{\prime}$ oder keiner von beiden. \textit{Im ersten Fall} folgt aus $(\beta)$ $\pm apNa^{\prime}$. Da nach Voraussetzung $\pm aNa^{\prime}$ gilt, folgt $\pm pRa^{\prime}$. Nach dem Fundamentalsatz, der für die Zahlen $p,a^{\prime}$ unterhalb von $T+1$ gilt, ergibt sich daraus $\pm a^{\prime}Rp$. Hieraus und aus $hNp$ folgt nach $(\gamma)$ $\pm aNp$. \mbox{\textit{Q. E. D.}} \textit{Im zweiten Fall} folgt aus $(\beta)$ $\pm apRa^{\prime}$, daraus $\pm pNa^{\prime}$, $\pm a^{\prime}Np$ und schließlich zusammen mit $hRp$ nach $(\gamma)$ $\pm aNp$. \mbox{\textit{Q. E. D.}}

3) Ist $e$ durch $a^{\prime}$, aber nicht durch $p$ teilbar, so verläuft der Beweis fast genauso wie im vorigen Fall. Er wird niemanden aufhalten, der jenen gründlich verstanden hat.

{\widowpenalty=10000 4) Ist $e$ sowohl durch $a^{\prime}$ als auch durch $p$ und damit auch durch ihr Produkt $a^{\prime}p$ teilbar (wir nehmen die Zahlen $a^{\prime},p$ nämlich als \textit{verschieden} an, da sonst das zu Beweisende, nämlich $aNp$, schon in der Voraussetzung $aNa^{\prime}$ enthalten wäre), so sei $e=ga^{\prime}p$ und $g^2a^{\prime}p=1\pm ah$. Dann gilt $h<a$, und die Zahl ist zu $a^{\prime}$ und $p$ teilerfremd; beim oberen Zeichen hat sie die Form $4n+3$, beim unteren die Form $4n+1$. Aus dieser Gleichung lassen sich offensichtlich die folgenden Beziehungen herleiten: $a^{\prime}pRh\,.\,.\,.\,.(\alpha)$; $\pm ahRa^{\prime}\,.\,.\,.\,.(\beta)$; $\pm ahRp\,.\,.\,.\,.(\gamma)$. Aus $(\alpha)$, das mit $(\alpha)$ in (2) übereinstimmt, folgt wie dort, dass entweder gleichzeitig $hRp$, $hRa^{\prime}$ oder $hNp$, $hNa^{\prime}$ gilt. Im ersten Fall würde aber nach $(\beta)$ $aRa^{\prime}$ gelten, entgegen der Voraussetzung. Also gilt $hNp$, nach $(\gamma)$ somit auch $aNp$.\par}

II. Hat diese Primzahl die Form $4n+3$, so ist der Beweis dem vorigen so ähnlich, dass wir es für überflüssig hielten, ihn anzugeben. Für diejenigen, die ihn selbst ausarbeiten möchten (was wir sehr empfehlen), bemerken wir nur: Ist man zu einer Gleichung wie $e^2=bp\pm af$ gelangt (wobei $b$ jene Primzahl bezeichnet), so wird der Beweis übersichtlicher, wenn man beide Vorzeichen gesondert betrachtet.

\Needspace{8\baselineskip}
\Article{140}
\textit{Vierter Fall. Hat $T+1$ die Form $4n+1$ $(=a)$, $p$ die Form $4n+3$, und gilt $\pm pNa$, so kann nicht $+aRp$ oder $-aNp$ gelten.} (Oben der sechste Fall.)

Auch den Beweis dieses Falles lassen wir der Kürze wegen weg, da er genauso verläuft wie der Beweis des dritten Falles.

\SourceLeaf{114}\Needspace{9\baselineskip}
\Article{141}
\textit{Fünfter Fall. Hat $T+1$ die Form $4n+3$ $(=b)$, $p$ dieselbe Form, und gilt $+pRb$ oder $-pNb$, so kann nicht $+bRp$ oder $-bNp$ gelten.} (Oben der dritte Fall.)

Sei $p\equiv e^2\ (\mathrm{mod.}\ b)$, wobei $e$ gerade und $<b$ ist.

I. Ist $e$ nicht durch $p$ teilbar, so setze man $e^2=p+bf$. Dann ist $f$ positiv, von der Form $4n+3$, $<b$ und zu $p$ teilerfremd. Ferner gilt $pRf$, also nach Aussage 13 aus Artikel 132 $-fRp$. Hieraus und aus $+bfRp$ folgt $-bRp$, also $+bNp$. \mbox{\textit{Q. E. D.}}

II. Ist $e$ durch $p$ teilbar, so sei $e=pg$ und $ggp=1+bh$. Dann hat $h$ die Form $4n+1$ und ist zu $p$ teilerfremd; es gilt $p\equiv g^2p^2\ (\mathrm{mod.}\ h)$, also $pRh$. Daraus folgt $+hRp$ (Aussage 10 aus Artikel 132), und hieraus zusammen mit $-bhRp$ ergibt sich $-bRp$ oder $+bNp$. \mbox{\textit{Q. E. D.}}

\Needspace{8\baselineskip}
\Article{142}
\textit{Sechster Fall. Hat $T+1$ die Form $4n+3$ $(=b)$, $p$ die Form $4n+1$, und gilt $pRb$, so kann nicht $\pm bNp$ gelten.} (Oben der siebente Fall.)

Den Beweis, der genauso wie der vorige verläuft, lassen wir weg.

\Needspace{9\baselineskip}
\Article{143}
\textit{Siebenter Fall. Hat $T+1$ die Form $4n+3$ $(=b)$, $p$ dieselbe Form, und gilt $+pNb$ oder $-pRb$, so kann nicht $+bNp$ oder $-bRp$ gelten.} (Oben der vierte Fall.)

Sei $-p\equiv e^2\ (\mathrm{mod.}\ b)$, wobei $e$ gerade und $<b$ ist.

I. Ist $e$ nicht durch $p$ teilbar, so sei $-p=e^2-bf$. Dann ist $f$ positiv, von der Form $4n+1$, zu $p$ teilerfremd und kleiner als $b$ (denn $e$ ist sicher nicht größer als $b-1$, und $p<b-1$, also gilt $bf=e^2+p<b^2-b$, \textit{das heißt} $f<b-1$). Ferner gilt $-pRf$, nach Aussage 10 aus Artikel 132 somit $+fRp$; hieraus und aus $+bfRp$ folgt $+bRp$ oder $-bNp$.

II. Ist $e$ durch $p$ teilbar, so sei $e=pg$ und $g^2p=-1+bh$. Dann ist $h$ positiv, von der Form $4n+3$, zu $p$ teilerfremd und $<b$. Ferner gilt $-pRh$, nach Aussage 14 aus Artikel 132 also $+hRp$. Hieraus und aus $bhRp$ folgt $+bRp$ oder $-bNp$. \mbox{\textit{Q. E. D.}}

\SourceLeaf{115}\Needspace{8\baselineskip}
\Article{144}
\textit{Achter Fall. Hat $T+1$ die Form $4n+3$ $(=b)$, $p$ die Form $4n+1$, und gilt $+pNb$ oder $-pRb$, so kann nicht $\pm bRp$ gelten.} (Oben der letzte Fall.)

Der Beweis verläuft wie im vorigen Fall.

\clearpage
%% ---- begin sections/fourth_section_145_152.tex (inlined; the line after its last line continues the line that input it)
\begingroup
\interfootnotelinepenalty=10000
\Needspace{12\baselineskip}
\begin{center}\textit{Ein ähnliches Verfahren zum Beweis des Satzes aus Artikel 114.}\end{center}

\Article{145}
In den vorigen Beweisen haben wir für $e$ stets einen geraden Wert genommen (Artikel 137\,..\,144). Man hätte auch einen ungeraden Wert verwenden können, hätte dann aber weitere Unterscheidungen einführen müssen. Wer an diesen Untersuchungen Freude hat, wird seine Kräfte mit Nutzen daran erproben, diese Fälle auszuarbeiten. Außerdem hätten dann die Sätze über die Reste $+2$ und $-2$ vorausgesetzt werden müssen. Da unser Beweis aber ohne diese Sätze auskommt, gewinnen wir ein neues Verfahren, um sie zu beweisen. Das ist durchaus beachtenswert, denn die oben verwendeten Methoden zum Beweis, dass $\pm2$ ein Rest jeder Primzahl der Form $8n+1$ ist, mögen weniger direkt erscheinen. Wir setzen voraus, dass die übrigen Fälle (zu den Primzahlen der Formen $8n+3$, $8n+5$, $8n+7$) mit den oben angegebenen Methoden bewiesen sind und jener Satz nur anhand von Beispielen gefunden wurde. Diese Beobachtung werden wir durch die folgenden Überlegungen zur Gewissheit erheben.

Wäre $\pm2$ nicht ein Rest aller Primzahlen der Form $8n+1$, so sei die kleinste Primzahl dieser Form, von der $\pm2$ ein Nichtrest ist, $=a$. Für alle Primzahlen unterhalb von $a$ gilt dann der Satz. Man nehme eine Primzahl $<\frac{1}{2}a$, von der $a$ ein Nichtrest ist (dass es eine solche gibt, folgt leicht aus Artikel 129). Diese sei $=p$. Nach dem Fundamentalsatz gilt dann $pNa$, also $\pm2pRa$. --- Sei daher $e^2\equiv2p\ (\mathrm{mod.}\ a)$, wobei $e$ ungerade und $<a$ ist. Nun sind zwei Fälle zu unterscheiden.

I. Ist $e$ nicht durch $p$ teilbar, so sei $e^2=2p+aq$. Dann ist $q$ positiv, von der Form $8n+7$ oder $8n+3$ (je nachdem, ob $p$ die Form $4n+1$ oder $4n+3$ hat), $<a$ und nicht durch $p$ teilbar. Man teile alle Primfaktoren von $q$ in vier Klassen ein: Es seien $e$ von der Form $8n+1$, $f$ von der Form $8n+3$, $g$ von der Form $8n+5$ und $h$ von der Form $8n+7$. Das Produkt der Faktoren der ersten Klasse sei $E$, die Produkte der Faktoren der zweiten, dritten und vierten Klasse entsprechend $F,G.H$\HistoricalNote{*)}{Enthält eine Klasse keine Faktoren, so muss man für deren Produkt $1$ schreiben.}.

\SourceLeaf{116}Betrachten wir nun \textit{erstens} den Fall, dass $p$ die Form $4n+1$ oder $q$ die Form $8n+7$ hat. Dann gilt offensichtlich $2RE$, $2RH$, also $pRE$, $pRH$ und schließlich $ERp$, $HRp$. Ferner ist $2$ ein Nichtrest jedes Faktors der Form $8n+3$ oder $8n+5$; dasselbe gilt für $p$. Daher ist jeder solche Faktor ein Nichtrest von $p$. Es folgt leicht, dass $FG$ ein Rest von $p$ ist, wenn $f+g$ gerade ist, und ein Nichtrest, wenn $f+g$ ungerade ist. Aber $f+g$ kann nicht ungerade sein: Durch Aufzählen aller Fälle sieht man leicht, dass $EFGH$ oder $q$ dann die Form $8n+3$ oder $8n+5$ hätte, wenn $f+g$ ungerade wäre, welche Werte die einzelnen $e,f,g,h$ auch hätten. Das widerspricht der Voraussetzung. Also gilt $FGRp$, $EFGHRp$ oder $qRp$ und schließlich wegen $aqRp$ auch $aRp$, entgegen der Voraussetzung. Hat \textit{zweitens} $p$ die Form $4n+3$, so kann man ähnlich zeigen, dass $pRE$, also $ERp$, und $-pRF$, also $FRp$, gilt; schließlich ist $g+h$ gerade, also gilt $GHRp$, woraus zuletzt $qRp$, $aRp$ folgt, entgegen der Voraussetzung.

II. Ist $e$ durch $p$ teilbar, so lässt sich der Beweis auf ähnliche Weise führen und von geübten Lesern (für die allein dieser Artikel geschrieben ist) ohne Schwierigkeit ausarbeiten. Der Kürze wegen lassen wir ihn weg.

\Needspace{10\baselineskip}
\begin{center}\textit{Lösung des allgemeinen Problems.}\end{center}

\Article{146}
Mit dem Fundamentalsatz und den Aussagen über die Reste $-1$ und $\pm2$ lässt sich immer bestimmen, ob eine beliebige gegebene Zahl ein Rest oder Nichtrest einer gegebenen Primzahl ist. Es wird aber nützlich sein, auch die anderen oben angegebenen Ergebnisse hier noch einmal zusammenzustellen, damit alles zur Lösung des folgenden Problems Nötige beisammensteht.

\textsc{Aufgabe:} \textit{Sind zwei beliebige Zahlen $P$, $Q$ gegeben, so bestimme man, ob die zweite, $Q$, ein Rest oder Nichtrest der ersten, $P$, ist.}

\textit{Lösung.} I. Sei $P=a^{\alpha}b^{\beta}c^{\gamma}$ usw., wobei $a,b,c$ usw. verschiedene positive Primzahlen bezeichnen (denn $P$ ist offensichtlich im Betrag zu nehmen). Der Kürze wegen nennen wir in diesem Artikel einfach die \textit{Beziehung} zweier Zahlen $x,y$ diejenige, nach der die erste, $x$, ein Rest oder Nichtrest der zweiten, $y$, ist. Die Beziehung von $Q,P$ hängt also von den Beziehungen von $Q,a^{\alpha}$; $Q,b^{\beta}$ usw. ab (Artikel 105).

II. Um die Beziehung von $Q,a^{\alpha}$ zu bestimmen (für die übrigen $Q,b^{\beta}$ usw. gilt dasselbe), sind zwei Fälle zu unterscheiden.

\SourceLeaf{117}1. Ist $Q$ durch $a$ teilbar, so setze man $Q=Q^{\prime}a^e$, wobei $Q^{\prime}$ nicht durch $a$ teilbar ist. Ist dann $e=\alpha$ oder $e>\alpha$, so gilt $QRa^{\alpha}$; ist dagegen $e<\alpha$ und der Exponent ungerade, so gilt $QNa^{\alpha}$; ist schließlich $e<\alpha$ und der Exponent gerade, so hat $Q$ zu $a^{\alpha}$ dieselbe Beziehung wie $Q^{\prime}$ zu $a^{\alpha-e}$. Dieser Fall ist damit zurückgeführt auf

2. den Fall, dass $Q$ nicht durch $a$ teilbar ist. Hier unterscheiden wir wiederum zwei Fälle.

$(A)$ Wenn $a=2$. Dann gilt stets $QRa^{\alpha}$, sobald $\alpha=1$ ist. Ist dagegen $\alpha=2$, so muss $Q$ die Form $4n+1$ haben; ist schließlich $\alpha=3$ oder $>3$, so muss $Q$ die Form $8n+1$ haben. Ist diese Bedingung erfüllt, so gilt $QRa^{\alpha}$.

$(B)$ Wenn $a$ eine andere Primzahl ist. Dann hat $Q$ zu $a^{\alpha}$ dieselbe Beziehung wie zu $a$ (siehe Artikel 101).

III. Die Beziehung einer beliebigen Zahl $Q$ zu einer ungeraden Primzahl $a$ wird so ermittelt. Ist $Q>a$, so ersetze man $Q$ durch seinen kleinsten positiven Rest nach dem Modul $a$\HistoricalNote{*)}{\textit{Rest} im Sinne von Artikel 4. --- Meist ist es besser, den im \textit{Betrag} kleinsten Rest zu nehmen.}. Dieser hat zu $a$ dieselbe Beziehung wie $Q$.

Ferner zerlege man $Q$ oder die dafür genommene Zahl in ihre Primfaktoren $p,p^{\prime},p^{\prime\prime}$ usw.; der Faktor $-1$ ist hinzuzufügen, wenn $Q$ negativ ist. Bekanntlich hängt dann die Beziehung von $Q$ zu $a$ von den Beziehungen der einzelnen $p,p^{\prime},p^{\prime\prime}$ usw. zu $a$ ab. Sind nämlich unter jenen Faktoren $2m$ Nichtreste von $a$, so gilt $QRa$; sind es $2m+1$, so gilt $QNa$. Kommen unter den Faktoren $p,p^{\prime},p^{\prime\prime}$ usw. zwei oder vier oder sechs oder allgemein $2k$ gleiche vor, so kann man sie offensichtlich ohne Bedenken weglassen.

IV. Finden sich unter den Faktoren $p.p^{\prime},p^{\prime\prime}$ die Zahlen $-1$ und $2$, so lässt sich ihre Beziehung zu $a$ aus den Artikeln 108, 112, 113, 114 bestimmen. Die Beziehung der übrigen zu $a$ hängt von der Beziehung von $a$ zu ihnen ab (Fundamentalsatz und Aussagen aus Artikel 131). Sei $p$ einer dieser Faktoren. Behandelt man die Zahlen $a,p$ genauso wie zuvor $Q$ und $a$, die entsprechend größer sind, so findet man, dass sich die Beziehung von $a$ zu $p$ entweder nach den Artikeln 108---114 bestimmen lässt (wenn nämlich der kleinste Rest von $a$ $(\mathrm{mod.}\ p)$ keine ungeraden Primfaktoren hat) oder weiter von der Beziehung von $p$ zu gewissen Primzahlen unterhalb von $p$ abhängt. Dasselbe gilt für die übrigen Faktoren $p^{\prime},p^{\prime\prime}$ usw. Nun sieht man leicht, dass \SourceLeaf{118}die Fortsetzung dieses Verfahrens schließlich zu Zahlen führt, deren Beziehungen nach den Aussagen aus den Artikeln 108---114 bestimmt werden können. Ein Beispiel macht dies deutlicher.

\textit{Beispiel.} Gesucht ist die Beziehung von $+453$ zu $1236$. Es gilt $1236=4.3.103$; $+453R4$ nach II. 2 $(A)$; $+453R3$ nach II. 1. Es bleibt also die Beziehung von $+453$ zu $103$ zu untersuchen. Sie ist dieselbe wie die von $+41$ $(\equiv453,\ \mathrm{mod.}\ 103)$ zu $103$, dieselbe wie die von $+103$ zu $41$ (nach dem Fundamentalsatz) oder die von $-20$ zu $41$. Es gilt aber $-20R41$, denn $-20=-1.2.2.5$; $-1R41$ (Artikel 108) und $+5R41$, weil $41\equiv1$ und die Zahl somit ein Rest von $5$ ist (nach dem Fundamentalsatz). Daraus folgt $+453R103$ und schließlich $+453R1236$. Tatsächlich gilt $453\equiv297^2\ (\mathrm{mod.}\ 1236)$.

\Needspace{12\baselineskip}
\begin{center}\textit{Lineare Formen, die alle Primzahlen enthalten, von denen eine beliebige gegebene Zahl ein Rest oder Nichtrest ist.}\end{center}

\Article{147}
Ist eine beliebige Zahl $A$ gegeben, so lassen sich bestimmte \textit{Formeln} angeben, die alle zu $A$ teilerfremden Zahlen enthalten, von denen $A$ ein Rest ist, oder alle Zahlen, die \textit{Teiler} von Zahlen der Form $xx-A$ sein können (wobei $xx$ ein unbestimmtes Quadrat bezeichnet)\HistoricalNote{*)}{Solche Zahlen nennen wir einfach \textit{Teiler von $xx-A$}; daraus ist klar, was \textit{Nichtteiler} sind.}. Der Kürze wegen betrachten wir aber nur die Teiler, die ungerade und zu $A$ teilerfremd sind, da sich die übrigen Fälle leicht darauf zurückführen lassen.

Zunächst sei $A$ entweder eine positive Primzahl der Form $4n+1$ oder eine negative der Form $4n-1$. Nach dem Fundamentalsatz sind dann alle Primzahlen, die, positiv genommen, Reste von $A$ sind, Teiler von $xx-A$; alle Primzahlen dagegen (außer der Zahl $2$, die immer ein Teiler ist), die Nichtreste von $A$ sind, sind Nichtteiler von $xx-A$. Alle Reste von $A$ unterhalb von $A$ (ohne die Null) seien $r,r^{\prime},r^{\prime\prime}$ usw., alle Nichtreste dagegen $n,n^{\prime},n^{\prime\prime}$ usw. Dann ist jede Primzahl in einer der Formen $Ak+r$, $Ak+r^{\prime}$, $Ak+r^{\prime\prime}$ usw. ein Teiler von $xx-A$, jede Primzahl in einer der Formen $Ak+n$, $Ak+n^{\prime}$ usw. dagegen ein Nichtteiler, wobei $k$ eine unbestimmte ganze Zahl bezeichnet. Die ersten Formen nennen wir \textit{Teilerformen von $xx-A$}, die anderen \textit{Nichtteilerformen}. Von beiden Arten gibt es jeweils $\frac{1}{2}(A-1)$. Ist ferner $B$ eine zusammengesetzte ungerade Zahl und gilt $ARB$, so liegen alle Primfaktoren von $B$ in einer der \SourceLeaf{119}ersten Formen und damit auch $B$. Also ist \textit{jede} ungerade Zahl in einer Nichtteilerform ein Nichtteiler der Form $xx-A$. Dieser Satz lässt sich aber nicht umkehren: Ist $B$ ein zusammengesetzter ungerader Nichtteiler der Form $xx-A$, so sind einige Primfaktoren von $B$ Nichtteiler. Ist ihre Anzahl \textit{gerade}, so findet sich $B$ trotzdem in einer Teilerform. Siehe Artikel 99.

\textit{Beispiel.} So erhält man für $A=-11$ die folgenden Teilerformen von $xx+11$: $11k+\nobreak{}1,\allowbreak{}3,\allowbreak{}4,\allowbreak{}5,\allowbreak{}9$; die Nichtteilerformen sind dagegen $11k+\nobreak{}2,\allowbreak{}6,\allowbreak{}7,\allowbreak{}8,\allowbreak{}10$. Also ist $-11$ ein Nichtrest aller ungeraden Zahlen in einer der letzteren Formen, ein Rest dagegen aller Primzahlen, die zu einer der ersteren gehören.

Ähnliche Formen gibt es für die Teiler und Nichtteiler von $xx-A$, welche Zahl $A$ auch bezeichnet. Offensichtlich brauchen wir aber nur die Werte von $A$ zu betrachten, die durch kein Quadrat teilbar sind. Ist nämlich $A=a^2A^{\prime}$, so sind alle Teiler\HistoricalNote{*)}{Gemeint sind die zu $A$ teilerfremden.} von $xx-A$ auch Teiler von $xx-A^{\prime}$; dasselbe gilt für die Nichtteiler. --- Wir unterscheiden drei Fälle: 1) wenn $A$ die Form $+(4n+1)$ oder $-(4n-1)$ hat; 2) wenn $A$ die Form $-(4n+1)$ oder $+(4n-1)$ hat; 3) wenn $A$ gerade ist, also die Form $\pm(4n+2)$ hat.

\Needspace{10\baselineskip}
\Article{148}
\textit{Erster Fall:} wenn $A$ die Form $+(4n+1)$ oder $-(4n-1)$ hat. Man zerlege $A$ in seine Primfaktoren und gebe denjenigen der Form $4n+1$ ein positives, denen der Form $4n-1$ ein negatives Vorzeichen (sodass ihr Produkt $=A$ wird). Diese Faktoren seien $a,b,c,d$ usw. Man teile alle Zahlen unterhalb von $A$, die zu $A$ teilerfremd sind, in zwei Klassen ein. In die erste kommen alle Zahlen, die von keiner der Zahlen $a,b,c,d$ usw. ein Nichtrest sind oder von zweien oder vieren oder allgemein von einer geraden Anzahl; in die zweite diejenigen, die von einer der Zahlen $a,b,c$ usw. ein Nichtrest sind oder von dreien usw. oder allgemein von einer ungeraden Anzahl. Die ersten bezeichne man mit $r,r^{\prime},r^{\prime\prime}$ usw., die zweiten mit $n,n^{\prime},n^{\prime\prime}$ usw. Dann sind $Ak+r$, $Ak+r^{\prime}$, $Ak+r^{\prime\prime}$ usw. Teilerformen von $xx-A$, dagegen $Ak+n$, $Ak+n^{\prime}$ usw. Nichtteilerformen von $xx-A$ (\textit{das heißt: Jede Primzahl außer $2$ ist ein Teiler oder Nichtteiler von $xx-A$, je nachdem, ob sie in einer der ersten oder zweiten Formen liegt}). Ist nämlich $p$ eine \SourceLeaf{120}positive Primzahl und ein Rest oder Nichtrest einer der Zahlen $a,b,c$ usw., so ist diese Zahl selbst ein Rest oder Nichtrest von $p$ (nach dem Fundamentalsatz). Gibt es also unter $a,b,c$ usw. $m$ Zahlen, von denen $p$ ein Nichtrest ist, so sind ebenso viele Nichtreste von $p$. Liegt demnach $p$ in einer der ersten Formen, so ist $m$ gerade und es gilt $ARp$; liegt sie in einer der zweiten, so ist $m$ ungerade und es gilt $ANp$.

\textit{Beispiel.} Sei $A=+105=-3\times+5\times-7$. Dann sind $r,r^{\prime},r^{\prime\prime}$ usw. die folgenden Zahlen: $1,\allowbreak{}4,\allowbreak{}16,\allowbreak{}46,\allowbreak{}64,\allowbreak{}79$ (die von keiner der Zahlen $3,\allowbreak{}5,\allowbreak{}7$ Nichtreste sind); $2,\allowbreak{}8,\allowbreak{}23,\allowbreak{}32,\allowbreak{}53,\allowbreak{}92$ (Nichtreste von $3,\allowbreak{}5$); $26,\allowbreak{}41,\allowbreak{}59,\allowbreak{}89,\allowbreak{}101,\allowbreak{}104$ (Nichtreste von $3,\allowbreak{}7$); $13,\allowbreak{}52,\allowbreak{}73,\allowbreak{}82,\allowbreak{}97,\allowbreak{}103$ (Nichtreste von $5,\allowbreak{}7$). --- Die Zahlen $n,n^{\prime},n^{\prime\prime}$ usw. sind dagegen $11,\allowbreak{}29,\allowbreak{}44,\allowbreak{}71,\allowbreak{}74,\allowbreak{}86$; $22,\allowbreak{}37,\allowbreak{}43,\allowbreak{}58,\allowbreak{}67,\allowbreak{}88$; $19,\allowbreak{}31,\allowbreak{}34,\allowbreak{}61,\allowbreak{}76,\allowbreak{}94$; $17,\allowbreak{}38.47,\allowbreak{}62,\allowbreak{}68,\allowbreak{}83$. Die ersten sechs sind Nichtreste von $3$, die nächsten sechs Nichtreste von $5$, dann folgen die Nichtreste von $7$ und schließlich die Nichtreste aller drei zugleich.

Aus der Kombinationslehre und den Artikeln 32, 96 folgt leicht, dass die Anzahl der Zahlen $r,r^{\prime},r^{\prime\prime}$ usw.
\[
=t\left(1+\frac{l\, .\, l-1}{1\, .\, 2}+\frac{l\, .\, l-1\, .\, l-2\, .\, l-3}{1\, .\, 2\, .\, 3\, .\, 4}+ .\, .\, .\, .\, .\right)
\]
und die Anzahl der Zahlen $n,n^{\prime},n^{\prime\prime}$ usw.
\[
=t\left(l+\frac{l\, .\, l-1\, .\, l-2}{1\, .\, 2\, .\, 3}+\frac{l\, .\, l-1\, .\, .\, .\, .\, l-4}{1\, .\, 2\, .\, .\, .\, .\, 5}+ .\, .\, .\right)
\]
ist, wobei $l$ die Anzahl der Zahlen $a,b,c$ usw. bezeichnet;
\[
t=2^{-l}(a-1)(b-1)(c-1)\text{ usw.}
\]
und jede der beiden Reihen ist fortzusetzen, bis sie abbricht. (Es gibt nämlich $t$ Zahlen, die Reste aller $a,b,c$ usw. sind, $\frac{t\, .\, l\, .\, l-1}{1\, .\, 2}$, die Nichtreste von zweien sind, usw.; der Kürze wegen können wir diesen Beweis aber nicht ausführlicher entwickeln.) Die Summe jeder Reihe\HistoricalNote{*)}{Ohne den Faktor $t$.} ist $=2^{l-1}$. Die erste entsteht aus
\[
1+(l-1)+\frac{l-1\, .\, l-2}{1\, .\, 2}+ .\, .\, .
\]
durch Zusammennehmen des zweiten und dritten, des vierten und fünften Gliedes usw.; die zweite aus derselben Reihe durch Zusammennehmen des ersten und zweiten, des dritten und vierten Gliedes usw. Also gibt es ebenso viele Teilerformen von $xx-A$ wie Nichtteilerformen, nämlich $\frac{1}{2}(a-1)(b-1)(c-1)$ usw.

\SourceLeaf{121}\Needspace{10\baselineskip}
\Article{149}
Den \textit{zweiten und dritten Fall} können wir hier gemeinsam betrachten. Man kann hier stets $A$ $=(-1)Q$ oder $=(+2)Q$ oder $=(-2)Q$ setzen, wobei $Q$ eine Zahl der Form $+(4n+1)$ oder $-(4n-1)$ bezeichnet, wie wir sie im vorigen Artikel betrachtet haben. Allgemein sei $A=\alpha Q$, wobei $\alpha$ entweder $=-1$ oder $=\pm2$ ist. Dann ist $A$ ein Rest aller Zahlen, von denen entweder beide $\alpha$ und $Q$ Reste sind oder keine von beiden, dagegen ein Nichtrest aller Zahlen, von denen genau eine der Zahlen $\alpha,Q$ ein Nichtrest ist. Hieraus ergeben sich die Teiler- und Nichtteilerformen von $xx-A$ leicht. Ist $\alpha=-1$, so teile man alle Zahlen unterhalb von $4A$, die dazu teilerfremd sind, in zwei Klassen. In die erste kommen diejenigen, die in einer Teilerform von $xx-Q$ und zugleich in der Form $4n+1$ liegen, und diejenigen, die in einer Nichtteilerform von $xx-Q$ und zugleich in der Form $4n+3$ liegen; in die zweite die übrigen. Die ersten seien $r,r^{\prime},r^{\prime\prime}$ usw., die zweiten $n,n^{\prime},n^{\prime\prime}$ usw. Dann ist $A$ ein Rest aller Primzahlen in einer der Formen $4Ak+r$, $4Ak+r^{\prime}$, $4Ak+r^{\prime\prime}$ usw., ein Nichtrest dagegen aller Primzahlen in einer der Formen $4Ak+n$, $4Ak+n^{\prime}$ usw. --- Ist $\alpha=\pm2$, so teile man alle Zahlen unterhalb von $8Q$, die dazu teilerfremd sind, in zwei Klassen. In die erste kommen diejenigen, die in einer Teilerform von $xx-Q$ und zugleich in einer der Formen $8n+1$, $8n+7$ beim oberen Zeichen oder $8n+1$, $8n+3$ beim unteren liegen; außerdem diejenigen, die in einer Nichtteilerform von $xx-Q$ und zugleich in einer der Formen $8n+3$, $8n+5$ beim oberen Zeichen oder $8n+5$, $8n+7$ beim unteren liegen. In die zweite kommen die übrigen. Bezeichnet man die Zahlen der ersten Klasse mit $r,r^{\prime},r^{\prime\prime}$ usw. und die der zweiten mit $n,n^{\prime},n^{\prime\prime}$ usw., so ist $\pm2Q$ ein Rest aller Primzahlen in einer der Formen $8Qk+r$, $8Qk+r^{\prime}$, $8Qk+r^{\prime\prime}$ usw., ein Nichtrest dagegen aller Primzahlen in einer der Formen $8Qk+n$, $8Qk+n^{\prime}$, $8Qk+n^{\prime\prime}$ usw. Auch hier lässt sich leicht beweisen, dass es ebenso viele Teilerformen von $xx-A$ wie Nichtteilerformen gibt.

\textit{Beispiel.} So ergibt sich $+10$ als Rest aller Primzahlen in einer der Formen $40k+\nobreak{}1,\allowbreak{}3,\allowbreak{}9,\allowbreak{}13,\allowbreak{}27,\allowbreak{}31,\allowbreak{}37,\allowbreak{}39$, als Nichtrest dagegen aller Primzahlen in einer der Formen $40k+\nobreak{}7,\allowbreak{}11,\allowbreak{}17,\allowbreak{}19,\allowbreak{}21,\allowbreak{}23,\allowbreak{}29,\allowbreak{}33$.

\SourceLeaf{122}\Needspace{8\baselineskip}
\Article{150}
Diese Formen haben mehrere recht bemerkenswerte Eigenschaften; wir führen aber nur eine an. Ist $B$ eine zusammengesetzte, zu $A$ teilerfremde Zahl, unter deren Primfaktoren $2m$ in einer Nichtteilerform von $xx-A$ liegen, so liegt $B$ in einer Teilerform von $xx-A$. Ist dagegen die Anzahl der Primfaktoren von $B$, die in einer Nichtteilerform von $xx-A$ liegen, ungerade, so liegt auch $B$ in einer Nichtteilerform. Den Beweis, der nicht schwierig ist, lassen wir weg. Daraus folgt, dass nicht nur jede Primzahl, sondern auch jede zusammengesetzte ungerade, zu $A$ teilerfremde Zahl in einer Nichtteilerform ein Nichtteiler ist: Ein Primfaktor einer solchen Zahl muss notwendig ein Nichtteiler sein.

\Needspace{12\baselineskip}
\begin{center}\textit{Über die Arbeiten anderer zu diesen Untersuchungen.}\end{center}

\Article{151}
Der Fundamentalsatz, der gewiss zu den elegantesten Ergebnissen auf diesem Gebiet gehört, wurde bisher von niemandem in der einfachen Form ausgesprochen, in der wir ihn oben angegeben haben. Das ist umso erstaunlicher, als dem berühmten Euler bereits gewisse andere darauf beruhende Aussagen bekannt waren, von denen man leicht zu ihm hätte zurückkommen können. Er wusste, dass es bestimmte Formen gibt, die alle Primteiler der Zahlen der Form $xx-A$ enthalten, und andere, die alle primen Nichtteiler von Zahlen derselben Form umfassen und die ersten Formen ausschließen; auch hatte er ein Verfahren gefunden, diese Formen zu bestimmen. Alle seine Versuche, zu einem Beweis zu gelangen, blieben aber erfolglos und machten diese durch Beispiele gefundene Wahrheit nur wahrscheinlicher. In einer Abhandlung, \textit{Novae demonstrationes circa divisores numerorum formae $xx+nyy$}, die am 20. November 1775 in der Petersburger Akademie vorgetragen wurde und nach dem Tod dieses großen Mannes in \textit{Bd.} I der \textit{Nov. Act.} dieser Akademie, S. 47 ff., erhalten ist, scheint er allerdings geglaubt zu haben, sein Ziel erreicht zu haben. Doch hier schlich sich ein Fehler ein: Auf S. 65 nahm er \textit{stillschweigend} an, dass solche Teiler- und Nichtteilerformen existieren\HistoricalNote{*}{Dass es nämlich Zahlen $r,r^{\prime},r^{\prime\prime}$ usw.; $n,n^{\prime},n^{\prime\prime}$ usw. gibt, alle verschieden und $<4A$, sodass alle Primteiler von $xx-A$ in einer der Formen $4Ak+r$, $4Ak+r^{\prime}$ usw. und alle primen Nichtteiler in einer der Formen $4Ak+n$, $4Ak+n^{\prime}$ usw. liegen (wobei $k$ eine unbestimmte Zahl bezeichnet).}. Daraus war leicht herzuleiten, \textit{welche} Formen es sein müssen; das Verfahren, mit dem er diese Annahme begründete, scheint jedoch nicht \SourceLeaf{123}geeignet. In einer anderen Schrift, \textit{De criteriis aequationis $fxx+gyy=hzz$ utrumque resolutionem admittat necne}, Opusc. Anal., Bd. I (wobei $f,g,h$ gegeben und $x,y,z$ unbestimmt sind), fand er anhand von Beispielen: Ist die Gleichung für einen Wert $h=s$ lösbar, so ist sie auch für jeden anderen Wert lösbar, der $s$ nach dem Modul $4fg$ kongruent ist, sofern er eine Primzahl ist. Aus diesem Satz lässt sich die erwähnte Annahme ohne Schwierigkeit beweisen. Aber auch der Beweis dieses Satzes entzog sich allen seinen Bemühungen\HistoricalNote{*)}{Wie er selbst an der angegebenen Stelle, S. 216, zugibt: „Ein Beweis dieses höchst eleganten Satzes fehlt noch, nachdem viele ihn schon lange vergeblich gesucht haben.\,\ldots\ Wer einen Beweis dieses Satzes findet, wird also sehr viel geleistet haben.“ --- Wie sehr dieser unsterbliche Mann einen Beweis dieses Satzes und anderer wünschte, die nur besondere Fälle des Fundamentalsatzes sind, zeigen viele andere Stellen der Opusc. Anall. Vergleiche \textit{Additamentum ad diss.} VIII, Bd. I, und \textit{diss.} XIII, Bd. II, sowie mehrere bereits an verschiedenen Stellen angeführte Abhandlungen in den Comment. Petrop.}. Das ist nicht erstaunlich, da man unserer Ansicht nach vom Fundamentalsatz ausgehen musste. Im Übrigen wird sich die Richtigkeit dieses Satzes unmittelbar aus dem ergeben, was wir im nächsten Abschnitt behandeln.

Nach Euler beschäftigte sich der bekannte Le Gendre mit demselben Gegenstand in seiner ausgezeichneten Abhandlung \textit{Recherches d'analyse indéterminée}, Hist. de l'Ac. des Sc., 1785, S. 465 ff. Dort gelangte er zu einem Satz, der inhaltlich mit dem Fundamentalsatz übereinstimmt: Bezeichnen $p,q$ zwei positive Primzahlen, so sind die im Betrag kleinsten Reste der Potenzen $p^{\frac{q-1}{2}}$, $q^{\frac{p-1}{2}}$ nach den Moduln $q,p$ entweder beide $+1$ oder beide $-1$, wenn $p$ oder $q$ die Form $4n+1$ hat. Haben dagegen sowohl $p$ als auch $q$ die Form $4n+3$, so ist der eine kleinste Rest $+1$, der andere $-1$ (S. 516). Daraus folgt nach Artikel 106, dass die \textit{Beziehung} (im Sinne von Artikel 146) von $p$ zu $q$ und von $q$ zu $p$ \textit{dieselbe} ist, wenn $p$ oder $q$ die Form $4n+1$ hat, dagegen \textit{entgegengesetzt}, wenn sowohl $p$ als auch $q$ die Form $4n+3$ haben. Dieser Satz ist unter den Aussagen aus Artikel 131 enthalten; er folgt auch aus 1, 3, 9 des Artikels 133. Umgekehrt lässt sich der Fundamentalsatz aus ihm herleiten. Le Gendre versuchte auch einen Beweis, über den wir, da er äußerst einfallsreich ist, im nächsten Abschnitt ausführlicher sprechen werden. Da er aber darin einiges ohne Beweis voraussetzte (wie er selbst auf S. 520 zugibt: \textit{Wir haben nur angenommen} usw.), was teils bisher von niemandem bewiesen wurde, teils jedenfalls unserer Ansicht nach ohne den Fundamentalsatz selbst nicht bewiesen werden kann, scheint sein eingeschlagener Weg nicht zum Ziel führen zu können; unser Beweis muss daher als der erste gelten. --- Weiter unten werden wir noch \textit{zwei andere Beweise} dieses äußerst wichtigen Satzes geben, die vom vorigen und voneinander völlig verschieden sind.

\SourceLeaf{124}\Needspace{38\baselineskip}
\begin{center}\textit{Quadratische Kongruenzen mit linearem Glied.}\end{center}

\Article{152}
Bisher haben wir die reine Kongruenz $xx\equiv A\ (\mathrm{mod.}\,m)$ behandelt und gezeigt, wie sich ihre Lösbarkeit entscheiden lässt. Die Ermittlung \textit{der Wurzeln selbst} wurde in Artikel 105 auf den Fall zurückgeführt, dass $m$ eine Primzahl oder Primzahlpotenz ist; der zweite Fall in Artikel 101 auf den, dass $m$ eine Primzahl ist. Für diesen Fall umfasst das in Artikel 61 ff. Angegebene zusammen mit dem, was wir in den Abschnitten V und VIII behandeln werden, fast alles, was sich durch direkte Methoden gewinnen lässt. Diese sind aber dort, wo sie anwendbar sind, meist unendlich viel umständlicher als die indirekten Methoden, die wir in Abschnitt VI behandeln werden, und daher eher wegen ihrer Schönheit als wegen ihres praktischen Nutzens bemerkenswert. --- \textit{Quadratische Kongruenzen mit linearem Glied} lassen sich leicht auf reine zurückführen. Soll die gegebene Kongruenz
\[
axx+bx+c\equiv 0
\]
nach dem Modul $m$ gelöst werden, so ist dazu die folgende Kongruenz äquivalent:
\[
4aaxx+4abx+4ac\equiv 0\ (\mathrm{mod.}\,4am)
\]
\textit{Das heißt,} jede Zahl, die einer von beiden genügt, genügt auch der anderen. Diese lässt sich so schreiben:
\[
(2ax+b)^2\equiv bb-4ac\ (\mathrm{mod.}\,4am)
\]
Daraus lassen sich alle Werte von $2ax+b$ unterhalb von $4am$ finden, sofern es welche gibt. Bezeichnet man sie mit $r,r^{\prime},r^{\prime\prime}$ usw., so erhält man alle Lösungen der gegebenen Kongruenz aus den Lösungen der Kongruenzen
\[
2ax\equiv r-b,\quad 2ax\equiv r^{\prime}-b\text{ usw.}\ (\mathrm{mod.}\,4am)
\]
die wir in Abschnitt II finden lehrten. Außerdem lässt sich die Lösung meist durch verschiedene Kunstgriffe verkürzen. \textit{Zum Beispiel} kann man anstelle der gegebenen eine äquivalente Kongruenz
\[
a^{\prime}xx+2b^{\prime}x+c^{\prime}\equiv 0
\]
finden, in der $a^{\prime}$ die Zahl $m$ teilt. Der Kürze wegen können wir dies hier nicht erklären; dazu kann man den letzten Abschnitt heranziehen.

\par\endgroup

\clearpage
%% ---- begin sections/fifth_section_153_158.tex (inlined; the line after its last line continues the line that input it)
\pdfbookmark[0]{Fünfter Abschnitt: Quadratische Formen und unbestimmte Gleichungen}{de-section-five}\hypertarget{de-section-five}{}\zlabel{de-section-five}
\SourceLeaf{125}
\begin{center}
FÜNFTER ABSCHNITT

QUADRATISCHE FORMEN UND

UNBESTIMMTE GLEICHUNGEN ZWEITEN GRADES
\end{center}
\begin{center}\rule{.35\linewidth}{.4pt}\end{center}

\begin{center}
\textit{Ziel der Untersuchung; Definition und Bezeichnung der Formen.}
\end{center}

\Article{153}
In diesem Abschnitt werden wir vor allem Funktionen zweier Unbestimmter $x,y$ von der Gestalt
\[
axx+2bxy+cyy
\]
behandeln, wobei $a,b,c$ gegebene ganze Zahlen sind. Wir nennen sie \textit{Formen zweiten Grades} oder einfach \textit{Formen}. Auf dieser Untersuchung wird die Lösung des berühmten Problems aufbauen, alle Lösungen einer beliebigen unbestimmten Gleichung zweiten Grades mit zwei Unbekannten zu finden, ob diese nun ganzzahlige oder nur rationale Werte annehmen sollen. Der ausgezeichnete Lagrange hat dieses Problem bereits in seiner ganzen Allgemeinheit gelöst. Viele weitere Ergebnisse über die Natur der \textit{Formen} haben teils dieser große Geometer selbst, teils der ausgezeichnete Euler erstmals gefunden; andere, die schon Fermat entdeckt hatte, haben sie mit Beweisen versehen. Als wir die Formen eingehend untersuchten, boten sich uns jedoch so viele neue Ergebnisse, dass wir es der Mühe wert fanden, den ganzen Gegenstand von Anfang an neu aufzugreifen. Dazu hatten wir umso mehr Grund, als wir feststellten, dass die an vielen Stellen verstreuten Entdeckungen jener Männer nur wenigen bekannt waren; ferner, weil die Methode, nach der wir vorgehen werden, größtenteils unsere eigene ist; und schließlich,
\SourceLeaf{126}
weil unsere Ergebnisse ohne eine erneute Darstellung der ihren nicht einmal verständlich wären. Wir zweifeln nicht daran, dass auf diesem Gebiet noch viele ausgezeichnete Ergebnisse verborgen liegen, an denen andere ihre Kräfte erproben können. Die Geschichte bedeutender Ergebnisse werden wir stets an der jeweiligen Stelle darstellen.

Die Form $axx+2bxy+cyy$ werden wir, wenn es auf die Unbestimmten $x,y$ nicht ankommt, mit $(a,b,c)$ bezeichnen. Dieser Ausdruck bezeichnet also, ohne die Unbestimmten festzulegen, die Summe dreier Teile: des Produkts der gegebenen Zahl $a$ mit dem Quadrat einer beliebigen Unbestimmten; des Produkts der doppelten Zahl $b$ mit dieser und einer anderen Unbestimmten; und des Produkts der Zahl $c$ mit dem Quadrat der zweiten Unbestimmten. \textit{Zum Beispiel} bezeichnet $(1,0,2)$ die Summe eines Quadrats und eines doppelten Quadrats. Die Formen $(a,b,c)$ und $(c,b,a)$ bezeichnen zwar dasselbe, wenn wir nur auf die \textit{Teile selbst} achten; sie unterscheiden sich aber, wenn wir auch die \textit{Reihenfolge} der Teile berücksichtigen. Wir werden sie deshalb von nun an sorgfältig unterscheiden. Was wir dadurch gewinnen, wird im Folgenden deutlich genug werden.

\Needspace{8\baselineskip}
\begin{center}
\textit{Darstellung von Zahlen; Determinante.}
\end{center}

\Article{154}
Wir sagen, dass eine gegebene Zahl durch eine gegebene Form \textit{dargestellt} wird, wenn den Unbestimmten der Form solche ganzzahligen Werte zugewiesen werden, dass der Wert der Form gleich der gegebenen Zahl wird. Hier gilt folgender

\textsc{Satz.} \textit{Kann die Zahl $M$ durch die Form $(a,b,c)$ so dargestellt werden, dass die dabei verwendeten Werte der Unbestimmten teilerfremd sind, so ist $bb-ac$ ein quadratischer Rest der Zahl $M$.}

\textit{Beweis.} Die Werte der Unbestimmten seien $m,n$, also
\[
amm+2bmn+cnn=M
\]
und die Zahlen $\mu,\nu$ seien so gewählt, dass $\mu m+\nu n=1$ gilt (Artikel 40). Durch Ausmultiplizieren zeigt man leicht, dass
\[
\begin{aligned}
&amm+2bmn+cnn)(a\nu\nu-2b\mu\nu+c\mu\mu\\
&\qquad={}(\mu(mb+nc)-\nu(ma+nb))^2-(bb-ac)(m\mu+n\nu)^2
\end{aligned}
\]
oder
\[
M(a\nu\nu-2b\mu\nu+c\mu\mu)=(\mu(mb+nc)-\nu(ma+nb))^2-(bb-ac)
\]
Also gilt
\SourceLeaf{127}
\[
bb-ac\equiv(\mu(mb+nc)-\nu(ma+nb))^2\ (\mathrm{mod.}\,M)
\]
das heißt, $bb-ac$ ist ein quadratischer Rest von $M$.

Die Zahl $bb-ac$ nennen wir die \textit{Determinante} der Form $(a,b,c)$. Wie wir später zeigen werden, hängen die Eigenschaften einer Form vor allem von der Beschaffenheit dieser Zahl ab.

\begin{center}
\textit{Werte des Ausdrucks $\BareRoot{(bb-ac)}(\mathit{mod.}\,M)$, zu denen eine Darstellung der Zahl $M$ durch die Form $(a,b,c)$ gehört.}
\end{center}

\Article{155}
Damit ist
\[
\mu(mb+nc)-\nu(ma+nb)
\]
ein Wert des Ausdrucks
\[
\BareRoot{(bb-ac)}\ (\mathrm{mod.}\,M)
\]
Die Zahlen $\mu,\nu$ lassen sich aber auf unendlich viele Arten so bestimmen, dass $\mu m+\nu n=1$ gilt. Daraus ergeben sich immer neue Werte jenes Ausdrucks; untersuchen wir ihren Zusammenhang. Es gelte nicht nur $\mu m+\nu n=1$, sondern auch $\mu^{\prime}m+\nu^{\prime}n=1$, und wir setzen
\[
\mu(mb+nc)-\nu(ma+nb)=v,\quad
\mu^{\prime}(mb+nc)-\nu^{\prime}(ma+nb)=v^{\prime}
\]
Multiplizieren wir die Gleichung $\mu m+\nu n=1$ mit $\mu^{\prime}$, die andere Gleichung $\mu^{\prime}m+\nu^{\prime}n=1$ mit $\mu$ und subtrahieren, so ergibt sich $\mu^{\prime}-\mu=n(\mu^{\prime}\nu-\mu\nu^{\prime})$. Multiplizieren wir ebenso die erste mit $\nu^{\prime}$ und die zweite mit $\nu$, so ergibt die Subtraktion $\nu^{\prime}-\nu=m(\mu\nu^{\prime}-\mu^{\prime}\nu)$. Daraus folgt sofort
\[
v^{\prime}-v=(\mu^{\prime}\nu-\mu\nu^{\prime})(amm+2bmn+cnn)=(\mu^{\prime}\nu-\mu\nu^{\prime})M
\]
oder $v^{\prime}\equiv v\ (\mathrm{mod.}\,M)$. Wie auch immer $\mu,\nu$ bestimmt werden, kann die Formel $\mu(mb+nc)-\nu(ma+nb)$ also keine \textit{verschiedenen}, das heißt inkongruenten, Werte des Ausdrucks $\BareRoot{(bb-ac)}\ (\mathrm{mod.}\,M)$ liefern. Ist daher $v$ irgendein Wert dieser Formel, so sagen wir, dass die Darstellung der Zahl $M$ durch die Form $axx+2bxy+cyy$, bei der $x=m$, $y=n$ ist, \textit{zum Wert $v$ des Ausdrucks $\BareRoot{(bb-ac)}(\mathit{mod.}\,M)$ gehört}. Außerdem lässt sich leicht zeigen: Ist ein Wert jener Formel $v$ und gilt $v^{\prime}\equiv v\ (\mathrm{mod.}\,M)$, so kann man anstelle der Zahlen $\mu,\nu$, die $v$ liefern, andere Zahlen $\mu^{\prime},\nu^{\prime}$ wählen, die $v^{\prime}$ liefern. Setzen wir nämlich
\[
\mu^{\prime}=\mu+\frac{n(v^{\prime}-v)}{M},\quad
\nu^{\prime}=\nu-\frac{m(v^{\prime}-v)}{M}
\]
so gilt
\[
\mu^{\prime}m+\nu^{\prime}n=\mu m+\nu n=1
\]
\SourceLeaf{128}
und der aus $\mu^{\prime},\nu^{\prime}$ hervorgehende Wert der Formel übertrifft den aus $\mu,\nu$ hervorgehenden um die Größe $(\mu^{\prime}\nu-\mu\nu^{\prime})M$. Diese wird $=(\mu m+\nu n)(v^{\prime}-v)=v^{\prime}-v$; für den erhaltenen Wert gilt also $=v^{\prime}$.

\Article{156}
Haben wir zwei Darstellungen derselben Zahl $M$ durch dieselbe Form $(a,b,c)$, bei denen die Werte der Unbestimmten jeweils teilerfremd sind, so können sie entweder zu demselben Wert des Ausdrucks $\surd(bb-ac)\ (\mathrm{mod.}\,M)$ oder zu verschiedenen Werten gehören. Es sei
\[
M=amm+2bmn+cnn=am^{\prime}m^{\prime}+2bm^{\prime}n^{\prime}+cn^{\prime}n^{\prime}
\]
und
\[
\mu m+\nu n=1,\quad \mu^{\prime}m^{\prime}+\nu^{\prime}n^{\prime}=1
\]
Gilt
\[
\mu(mb+nc)-\nu(ma+nb)\equiv\mu^{\prime}(m^{\prime}b+n^{\prime}c)-\nu^{\prime}(m^{\prime}a+n^{\prime}b)\ (\mathrm{mod.}\,M)
\]
so bleibt die Kongruenz offenbar bestehen, welche anderen geeigneten Werte auch für $\mu,\nu$ und $\mu^{\prime},\nu^{\prime}$ gewählt werden. In diesem Fall sagen wir, dass beide Darstellungen zu \textit{demselben} Wert des Ausdrucks $\surd(bb-ac)\ (\mathrm{mod.}\,M)$ gehören. Gilt die Kongruenz dagegen bei irgendeiner Wahl von $\mu,\nu$ und $\mu^{\prime},\nu^{\prime}$ nicht, so gilt sie bei keiner, und die Darstellungen gehören zu \textit{verschiedenen} Werten. Ist hingegen
\[
\mu(mb+nc)-\nu(ma+nb)\equiv-(\mu^{\prime}(m^{\prime}b+n^{\prime}c)-\nu^{\prime}(m^{\prime}a+n^{\prime}b))
\]
so sagen wir, dass die Darstellungen zu \textit{entgegengesetzten} Werten des Ausdrucks $\surd(bb-ac)$ gehören. Alle diese Bezeichnungen verwenden wir auch dann, wenn mehrere Darstellungen derselben Zahl durch \textit{verschiedene} Formen mit derselben Determinante betrachtet werden.

\textit{Beispiel.} Gegeben sei die Form $(3,7,-8)$ mit der Determinante $=73$. Sie liefert folgende Darstellungen der Zahl $57$:
\[
3\mathbin{.}13^2+14\mathbin{.}13\mathbin{.}25-8\mathbin{.}25^2;\quad
3\mathbin{.}5^2+14\mathbin{.}5\mathbin{.}9-8\mathbin{.}9^2
\]
Für die erste können wir $\mu=2$, $\nu=-1$ setzen. Damit ergibt sich der Wert des Ausdrucks $\surd73\ (\mathrm{mod.}\,57)$, zu dem die Darstellung gehört:
\[
{}=2(13\mathbin{.}7-25\mathbin{.}8)+(13\mathbin{.}3+25\mathbin{.}7)=-4
\]
\SourceLeaf{129}
Ebenso findet man durch die Wahl $\mu=2$, $\nu=-1$, dass die zweite Darstellung zum Wert $+4$ gehört. Beide Darstellungen gehören also zu entgegengesetzten Werten.

Bevor wir weitergehen, bemerken wir, dass Formen mit der Determinante $=0$ aus den folgenden Untersuchungen vollständig ausgeschlossen sind. Sie würden nur die Geschlossenheit der Sätze stören und verlangen deshalb eine eigene Behandlung.

\begin{center}
\textit{Eine Form, die eine andere enthält oder in einer anderen enthalten ist; eigentliche und uneigentliche Transformation.}
\end{center}

\Article{157}
Lässt sich eine Form $F$ mit den Unbestimmten $x,y$ in eine andere Form $F^{\prime}$ mit den Unbestimmten $x^{\prime},y^{\prime}$ durch Substitutionen
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
überführen, bei denen $\alpha,\beta,\gamma,\delta$ ganze Zahlen sind, so sagen wir, dass die erste die zweite \textit{enthält} oder dass die zweite \textit{in der ersten enthalten ist}. Die Form $F$ sei
\[
axx+2bxy+cyy
\]
und die Form $F^{\prime}$ sei
\[
a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}
\]
Dann gelten die folgenden drei Gleichungen:
\[
\begin{aligned}
a^{\prime}&=a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma\\
b^{\prime}&=a\alpha\beta+b(\alpha\delta+\beta\gamma)+c\gamma\delta\\
c^{\prime}&=a\beta\beta+2b\beta\delta+c\delta\delta
\end{aligned}
\]
Multipliziert man die zweite Gleichung mit sich selbst und die erste mit der dritten und subtrahiert dann unter Weglassen der sich aufhebenden Glieder, so ergibt sich
\[
b^{\prime}b^{\prime}-a^{\prime}c^{\prime}=(bb-ac)(\alpha\delta-\beta\gamma)^2
\]
Daraus folgt, dass die Determinante der Form $F^{\prime}$ durch die Determinante der Form $F$ teilbar und der Quotient eine Quadratzahl ist. Diese Determinanten haben also offenbar \textit{dasselbe Vorzeichen}. Lässt sich außerdem die Form $F^{\prime}$ durch eine ähnliche Substitution in die Form $F$ überführen, ist also sowohl $F^{\prime}$ in $F$ als auch $F$ in $F^{\prime}$ enthalten, so sind
\SourceLeaf{130}
die Determinanten der Formen gleich\HistoricalNote{*)}{Aus der vorangehenden Rechnung geht klar hervor, dass diese Aussage auch für Formen mit der Determinante $=0$ gilt. Die Gleichung $(\alpha\delta-\beta\gamma)^2=1$ darf aber nicht auf diesen Fall ausgedehnt werden.} und es gilt $(\alpha\delta-\beta\gamma)^2=1$. In diesem Fall nennen wir die Formen \textit{äquivalent}. Die Gleichheit der Determinanten ist also eine notwendige Bedingung für die Äquivalenz von Formen, obwohl diese daraus allein keineswegs folgt. --- Die Substitution $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$ nennen wir eine \textit{eigentliche Transformation}, wenn $\alpha\delta-\beta\gamma$ positiv ist, und eine \textit{uneigentliche}, wenn $\alpha\delta-\beta\gamma$ negativ ist. Wir sagen, dass die Form $F^{\prime}$ \textit{eigentlich} oder \textit{uneigentlich} in der Form $F$ enthalten ist, wenn $F$ durch eine eigentliche oder uneigentliche Transformation in die Form $F^{\prime}$ überführt werden kann. Sind also die Formen $F,F^{\prime}$ äquivalent, so gilt $(\alpha\delta-\beta\gamma)^2=1$ und daher bei einer eigentlichen Transformation $\alpha\delta-\beta\gamma=+1$, bei einer uneigentlichen $=-1$. --- Sind mehrere Transformationen sämtlich eigentlich oder sämtlich uneigentlich, so nennen wir sie \textit{gleichartig}; eine eigentliche und eine uneigentliche dagegen \textit{ungleichartig}.

\begin{center}
\textit{Eigentliche und uneigentliche Äquivalenz.}
\end{center}

\Article{158}
\textit{Haben die Formen $F,F^{\prime}$ gleiche Determinanten und ist $F^{\prime}$ in $F$ enthalten, so ist auch $F$ in $F^{\prime}$ enthalten, und zwar eigentlich oder uneigentlich, je nachdem, ob $F^{\prime}$ eigentlich oder uneigentlich in $F$ enthalten ist.} Die Form $F$ gehe in $F^{\prime}$ über, indem wir setzen:
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
Dann geht $F^{\prime}$ in $F$ über, wenn man
\[
x^{\prime}=\delta x-\beta y,\quad y^{\prime}=-\gamma x+\alpha y
\]
setzt. Denn diese Substitution liefert aus $F^{\prime}$ offenbar dasselbe, was aus $F$ durch die Substitution
\[
x=\alpha(\delta x-\beta y)+\beta(-\gamma x+\alpha y),\quad
y=\gamma(\delta x-\beta y)+\delta(-\gamma x+\alpha y)
\]
oder
\[
x=(\alpha\delta-\beta\gamma)x,\quad y=(\alpha\delta-\beta\gamma)y
\]
entsteht. Dadurch wird $F$ offenbar in $(\alpha\delta-\beta\gamma)^2F$, das heißt wieder in $F$ überführt (voriger Artikel). Die zweite Transformation ist offenbar eigentlich oder uneigentlich, je nachdem, ob die erste eigentlich oder uneigentlich ist.

Sind sowohl $F^{\prime}$ in $F$ als auch $F$ in $F^{\prime}$ \textit{eigentlich} enthalten, so nennen wir die Formen \textit{eigentlich \SourceLeaf{131}äquivalent}; sind sie jeweils uneigentlich ineinander enthalten, so nennen wir sie \textit{uneigentlich äquivalent}. --- Der Nutzen dieser Unterscheidungen wird sich bald zeigen.

\Needspace{6\baselineskip}
\textit{Beispiel.} Die Form $2xx-8xy+3yy$ geht durch die Substitutionen $x=2x^{\prime}+y^{\prime}$, $y=3x^{\prime}+2y^{\prime}$ in die Form $-13x^{\prime}x^{\prime}-12x^{\prime}y^{\prime}-2y^{\prime}y^{\prime}$ über, diese wiederum in jene durch die Substitutionen $x^{\prime}=2x-y$, $y^{\prime}=-3x+2y$. Die Formen $(2,-4,3)$, $(-13,-6,-2)$ sind also \textit{eigentlich äquivalent}.

Die Probleme, denen wir uns nun zuwenden, sind folgende. I. Für zwei beliebige gegebene Formen mit derselben Determinante ist zu untersuchen, ob sie äquivalent sind oder nicht, und ob eigentlich, uneigentlich oder auf beide Arten, denn auch dies ist möglich. Haben sie verschiedene Determinanten, so ist zu untersuchen, ob wenigstens eine die andere enthält, eigentlich, uneigentlich oder auf beide Arten. Schließlich sind alle Transformationen der einen in die andere zu finden, sowohl die eigentlichen als auch die uneigentlichen. II. Für eine beliebige gegebene Form ist zu ermitteln, ob eine gegebene Zahl durch sie dargestellt werden kann, und es sind alle Darstellungen anzugeben. Da Formen mit negativer Determinante hier aber eine andere Methode verlangen als Formen mit positiver Determinante, werden wir zuerst das behandeln, was beiden gemeinsam ist, und danach die Formen jeder Art gesondert betrachten.

\clearpage
%% ---- begin sections/fifth_section_159_162.tex (inlined; the line after its last line continues the line that input it)
\begin{center}
\textit{Entgegengesetzte Formen.}
\end{center}

\Article{159}
\textit{Enthält die Form $F$ die Form $F^{\prime}$ und diese wiederum die Form $F^{\prime\prime}$, so enthält die Form $F$ auch die Form $F^{\prime\prime}$.}

Die Unbestimmten der Formen $F,F^{\prime},F^{\prime\prime}$ seien der Reihe nach $x,y$, $x^{\prime},y^{\prime}$, $x^{\prime\prime},y^{\prime\prime}$, und $F$ gehe in $F^{\prime}$ über, wenn man
\[
x=\alpha x^{\prime}+\beta y^{\prime}.\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
setzt, und $F^{\prime}$ in $F^{\prime\prime}$, wenn man
\[
x^{\prime}=\alpha^{\prime}x^{\prime\prime}+\beta^{\prime}y^{\prime\prime},\quad y^{\prime}=\gamma^{\prime}x^{\prime\prime}+\delta^{\prime}y^{\prime\prime}
\]
setzt. Dann lässt sich $F$ offenbar in $F^{\prime\prime}$ überführen durch
\[
x=\alpha(\alpha^{\prime}x^{\prime\prime}+\beta^{\prime}y^{\prime\prime})+\beta(\gamma^{\prime}x^{\prime\prime}+\delta^{\prime}y^{\prime\prime}),\quad
y=\gamma(\alpha^{\prime}x^{\prime\prime}+\beta^{\prime}y^{\prime\prime})+\delta(\gamma^{\prime}x^{\prime\prime}+\delta^{\prime}y^{\prime\prime})
\]
oder
\[
x=(\alpha\alpha^{\prime}+\beta\gamma^{\prime})x^{\prime\prime}+(\alpha\beta^{\prime}+\beta\delta^{\prime})y^{\prime\prime},\quad
y=(\gamma\alpha^{\prime}+\delta\gamma^{\prime})x^{\prime\prime}+(\gamma\beta^{\prime}+\delta\delta^{\prime})y^{\prime\prime}
\]
Also enthält $F$ die Form $F^{\prime\prime}$.

\SourceLeaf{132}
Wegen
\[
(\alpha\alpha^{\prime}+\beta\gamma^{\prime})(\gamma\beta^{\prime}+\delta\delta^{\prime})
 -(\alpha\beta^{\prime}+\beta\delta^{\prime})(\gamma\alpha^{\prime}+\delta\gamma^{\prime})
 =(\alpha\delta-\beta\gamma)(\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime})
\]
ist dieser Ausdruck positiv, wenn $\alpha\delta-\beta\gamma$ und $\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}$ beide positiv oder beide negativ sind; er ist dagegen negativ, wenn eine dieser Zahlen positiv und die andere negativ ist. Die Form $F$ enthält also die Form $F^{\prime\prime}$ \textit{eigentlich}, wenn $F$ die Form $F^{\prime}$ auf dieselbe Weise enthält wie $F^{\prime}$ die Form $F^{\prime\prime}$, und \textit{uneigentlich}, wenn dies auf verschiedene Weise geschieht.

Daraus folgt: Haben wir beliebig viele Formen $F,F^{\prime},F^{\prime\prime},F^{\prime\prime\prime}$ usw., von denen jede die folgende enthält, so enthält die erste die letzte, und zwar \textit{eigentlich}, wenn die Anzahl der Formen, die ihre folgende uneigentlich enthalten, gerade ist, und \textit{uneigentlich}, wenn diese Anzahl ungerade ist.

\textit{Ist die Form $F$ der Form $F^{\prime}$ und die Form $F^{\prime}$ der Form $F^{\prime\prime}$ äquivalent, so ist die Form $F$ der Form $F^{\prime\prime}$ äquivalent, und zwar eigentlich, wenn die Form $F$ der Form $F^{\prime}$ auf dieselbe Weise äquivalent ist wie die Form $F^{\prime}$ der Form $F^{\prime\prime}$, und uneigentlich, wenn dies auf verschiedene Weise geschieht.}

Da nämlich die Formen $F,F^{\prime}$ der Reihe nach den Formen $F^{\prime},F^{\prime\prime}$ äquivalent sind, enthalten sowohl jene jeweils diese, sodass $F$ die Form $F^{\prime\prime}$ enthält, als auch diese jene. Also sind $F,F^{\prime\prime}$ äquivalent. Aus dem Vorigen folgt aber, dass $F$ die Form $F^{\prime\prime}$ eigentlich oder uneigentlich enthält, je nachdem, ob $F$ der Form $F^{\prime}$ auf dieselbe oder auf eine andere Weise äquivalent ist wie $F^{\prime}$ der Form $F^{\prime\prime}$. Dasselbe gilt dafür, wie $F^{\prime\prime}$ die Form $F$ enthält. Im ersten Fall sind $F,F^{\prime\prime}$ also eigentlich, im zweiten uneigentlich äquivalent.

\textit{Die Formen $(a,-b,c)$, $(c,b,a)$, $(c,-b,a)$ sind der Form $(a,b,c)$ äquivalent, und zwar die ersten beiden uneigentlich, die letzte eigentlich.}

Denn $axx+2bxy+cyy$ geht in $ax^{\prime}x^{\prime}-2bx^{\prime}y^{\prime}+cy^{\prime}y^{\prime}$ über, wenn man $x=x^{\prime}+0.y^{\prime}$, $y=0.x^{\prime}-y^{\prime}$ setzt. Diese Transformation ist wegen $1\times-1-0.0=-1$ uneigentlich. In die Form $cx^{\prime}x^{\prime}+2bx^{\prime}y^{\prime}+ay^{\prime}y^{\prime}$ geht sie durch die uneigentliche Transformation $x=0.x^{\prime}+y^{\prime}$, $y=x^{\prime}+0.y^{\prime}$ über und in die Form $cx^{\prime}x^{\prime}-2bx^{\prime}y^{\prime}+ay^{\prime}y^{\prime}$ durch die eigentliche $x=0.x^{\prime}-y^{\prime}$, $y=x^{\prime}+0.y^{\prime}$.

Daraus ist klar, dass jede der Form $(a,b,c)$ äquivalente Form entweder ihr selbst oder der Form $(a,-b,c)$ \textit{eigentlich} äquivalent ist. Enthält eine Form die Form $(a,b,c)$ oder ist sie in ihr enthalten, so enthält sie ebenso entweder die Form $(a,b,c)$ oder die Form $(a,-b,c)$ \textit{eigentlich}, oder sie ist in einer von beiden \textit{eigentlich} enthalten. Die Formen $(a,b,c)$, $(a,-b,c)$ nennen wir \textit{entgegengesetzt}.

\SourceLeaf{133}
\begin{center}
\textit{Benachbarte Formen.}
\end{center}
\Article{160}
Haben die Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ dieselbe Determinante und gilt außerdem $c=a^{\prime}$ und $b\equiv-b^{\prime}\; (\mathrm{mod.}\,c)$, oder $b+b^{\prime}\equiv0\; (\mathrm{mod.}\,c)$, so nennen wir diese Formen \textit{benachbart}. Ist eine genauere Bezeichnung nötig, so nennen wir die erste der zweiten \textit{nach links}, die zweite der ersten \textit{nach rechts} benachbart.

So ist \textit{zum Beispiel} die Form $(7,3,2)$ der Form $(3,4,7)$ nach rechts benachbart, die Form $(3.1.3)$ ihrer entgegengesetzten $(3,-1,3)$ nach beiden Seiten.

\textit{Benachbarte Formen sind stets eigentlich äquivalent.} Denn die Form $axx+2bxy+cyy$ geht in die benachbarte Form $cx^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}$ durch die Substitution $x=-y^{\prime}$, $y=x^{\prime}+\frac{b+b^{\prime}}{c}y^{\prime}$ über, die wegen $0\times\frac{b+b^{\prime}}{c}-1\times-1=1$ eigentlich ist. Das lässt sich durch Ausmultiplizieren mit Hilfe der Gleichung $bb-ac=b^{\prime}b^{\prime}-cc^{\prime}$ leicht beweisen; $\frac{b+b^{\prime}}{c}$ ist nach Voraussetzung eine ganze Zahl. --- Diese Definitionen und Folgerungen gelten nicht, wenn $c=a^{\prime}=0$ ist. Dieser Fall kann aber nur bei Formen eintreten, deren Determinante eine Quadratzahl ist.

Die Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ sind eigentlich äquivalent, wenn $a=a^{\prime}.\ b\equiv b^{\prime}\; (\mathrm{mod.}\,a)$ gilt. Denn die Form $(a,b,c)$ ist der Form $(c,-b,a)$ eigentlich äquivalent (voriger Artikel), und diese ist der Form $(a^{\prime},b^{\prime},c^{\prime})$ nach links benachbart.

\begin{center}
\textit{Gemeinsame Teiler der Koeffizienten von Formen.}
\end{center}
\Article{161}
\textit{Enthält die Form $(a,b,c)$ die Form $(a^{\prime},b^{\prime},c^{\prime})$, so teilt jeder gemeinsame Teiler der Zahlen $a,b,c$ auch die Zahlen $a^{\prime},b^{\prime},c^{\prime}$, und jeder gemeinsame Teiler der Zahlen $a,2b,c$ auch die Zahlen $a^{\prime},2b^{\prime},c^{\prime}$.}

Geht nämlich die Form $axx+2bxy+cyy$ durch die Substitutionen $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$ in die Form $a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}$ über, so gelten die Gleichungen
\[
\begin{aligned}
a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma&=a^{\prime}\\
a\alpha\beta+b(\alpha\delta+\beta\gamma)+c\gamma\delta&=b^{\prime}\\
a\beta\beta+2b\beta\delta+c\delta\delta&=c^{\prime}
\end{aligned}
\]
aus denen die Aussage sofort folgt. Für ihren zweiten Teil verwendet man anstelle der zweiten Gleichung die Gleichung $2a\alpha\beta+2b(\alpha\delta+\beta\gamma)+2c\gamma\delta=2b^{\prime}$.

\SourceLeaf{134}
Daraus folgt, dass der größte gemeinsame Teiler der Zahlen $a,b(2b),c$ zugleich den größten gemeinsamen Teiler der Zahlen $a^{\prime},b^{\prime}(2b^{\prime}),c^{\prime}$ teilt. Enthält also außerdem die Form $(a^{\prime},b^{\prime},c^{\prime})$ die Form $(a,b,c)$, sind die Formen also äquivalent, so ist der größte gemeinsame Teiler der Zahlen $a,b(2b),c$ gleich dem größten gemeinsamen Teiler der Zahlen $a^{\prime},b^{\prime}(2b^{\prime}),c^{\prime}$, weil dann sowohl jener diesen als auch dieser jenen teilen muss. Haben in diesem Fall die Zahlen $a,b(2b),c$ keinen gemeinsamen Teiler, ist also ihr größter gemeinsamer Teiler $=1$, so haben auch $a^{\prime},b^{\prime}(2b^{\prime}),c^{\prime}$ keinen gemeinsamen Teiler.

\Needspace{18\baselineskip}
\begin{center}
\textit{Zusammenhang aller gleichartigen Transformationen einer gegebenen Form in eine gegebene Form.}
\end{center}
\Article{162}
\textsc{Aufgabe.} \textit{Enthält die Form}
\[
AXX+2BXY+CYY\quad\mathinner{.\,.\,.}\quad F
\]
\textit{die Form}
\[
axx+2bxy+cyy\quad\mathinner{.\,.\,.\,.\,.}\quad f
\]
\textit{und ist irgendeine Transformation der ersten in die zweite gegeben, so sind daraus alle übrigen ihr gleichartigen Transformationen abzuleiten.}

\textit{Lösung.} Die gegebene Transformation sei $X=\alpha x+\beta y$, $Y=\gamma x+\delta y$. Nehmen wir zunächst an, dass eine andere, ihr gleichartige Transformation $X=\alpha^{\prime}x+\beta^{\prime}y$, $Y=\gamma^{\prime}x+\delta^{\prime}y$ gegeben ist, um zu untersuchen, was daraus folgt. Bezeichnen wir die Formen und ihre Determinanten durch $F,f,\ =D,d$ und setzen $\alpha\delta-\beta\gamma=e$, $\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}=e^{\prime}$, so gilt (Artikel 157) $d=Dee=De^{\prime}e^{\prime}$. Da nach Voraussetzung $e,e^{\prime}$ dasselbe Vorzeichen haben, ist $e=e^{\prime}$. Es gelten die folgenden sechs Gleichungen:
\[
\begin{aligned}
A\alpha\alpha+2B\alpha\gamma+C\gamma\gamma&=a&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[1]\\
A\alpha^{\prime}\alpha^{\prime}+2B\alpha^{\prime}\gamma^{\prime}+C\gamma^{\prime}\gamma^{\prime}&=a&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[2]\\
A\alpha\beta+B(\alpha\delta+\beta\gamma)+C\gamma\delta&=b&\quad\mathinner{.\,.\,.\,.\,.\,.}\quad&[3]\\
A\alpha^{\prime}\beta^{\prime}+B(\alpha^{\prime}\delta^{\prime}+\beta^{\prime}\gamma^{\prime})+C\gamma^{\prime}\delta^{\prime}&=b&\quad\mathinner{.\,.\,.\,.\,.\,.}\quad&[4]\\
A\beta\beta+2B\beta\delta+C\delta\delta&=c&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[5]\\
A\beta^{\prime}\beta^{\prime}+2B\beta^{\prime}\delta^{\prime}+C\delta^{\prime}\delta^{\prime}&=c&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[6]
\end{aligned}
\]
Bezeichnen wir der Kürze halber die Zahlen
\[
\begin{gathered}
A\alpha\alpha^{\prime}+B(\alpha\gamma^{\prime}+\gamma\alpha^{\prime})+C\gamma\gamma^{\prime}\\
A(\alpha\beta^{\prime}+\beta\alpha^{\prime})+B(\alpha\delta^{\prime}+\beta\gamma^{\prime}+\gamma\beta^{\prime}+\delta\alpha^{\prime})+C(\gamma\delta^{\prime}+\delta\gamma^{\prime})\\
A\beta\beta^{\prime}+B(\beta\delta^{\prime}+\delta\beta^{\prime})+C\delta\delta^{\prime}
\end{gathered}
\]
\SourceLeaf{135}
mit $a^{\prime},2b^{\prime},c^{\prime}$, so leiten wir aus den vorigen Gleichungen die folgenden neuen ab\HistoricalNote{*)}{Diese Gleichungen entstehen folgendermaßen: $7$ aus $1.2$, das heißt durch Multiplikation der Gleichung (1) mit der Gleichung (2), oder genauer, indem die linke Seite jener mit der linken Seite dieser und ihre rechte Seite mit der rechten Seite dieser multipliziert und die Produkte gleichgesetzt werden; $8$ aus $1.4+2.3$; die folgende nicht nummerierte aus $1.6+2.5+3.4+3.4$; die folgende nicht nummerierte aus $3.4$; $11$ aus $3.6+4.5$; $12$ aus $5.6$. Eine ähnliche Bezeichnung werden wir auch im Folgenden stets verwenden. Das Ausmultiplizieren müssen wir den Lesern überlassen.}:
\[
\begin{aligned}
a^{\prime}a^{\prime}-D(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})^2&=aa&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad&[7]\\
2a^{\prime}b^{\prime}-D(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})&=2ab&\quad\mathinner{.\,.}\quad&[8]\\
4b^{\prime}b^{\prime}-D\bigl((\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})^2+2ee^{\prime}\bigr)&=2bb+2ac
\end{aligned}
\]
Addiert man $2Dee^{\prime}=2d=2bb-2ac$, so ergibt sich
\[
\begin{aligned}
4b^{\prime}b^{\prime}-D(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})^2&=4bb&\quad\mathinner{.\,.\,.\,.\,.}\quad&[9]\\
a^{\prime}c^{\prime}-D(\alpha\delta^{\prime}-\gamma\beta^{\prime})(\beta\gamma^{\prime}-\delta\alpha^{\prime})&=bb
\end{aligned}
\]
und durch Subtraktion von $D(\alpha\delta-\beta\gamma)(\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime})=bb-ac$ folgt
\[
\begin{aligned}
a^{\prime}c^{\prime}-D(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})(\beta\delta^{\prime}-\delta\beta^{\prime})&=ac&\quad\mathinner{.\,.\,.\,.\,.\,.}\quad&[10]\\
2b^{\prime}c^{\prime}-D(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})(\beta\delta^{\prime}-\delta\beta^{\prime})&=2bc&\quad\mathinner{.\,.}\quad&[11]\\
c^{\prime}c^{\prime}-D(\beta\delta^{\prime}-\delta\beta^{\prime})^2&=cc&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad&[12]
\end{aligned}
\]
Der größte gemeinsame Teiler der Zahlen $a,2b,c$ sei nun $m$, und die Zahlen $\mathfrak{A},\mathfrak{B},\mathfrak{C}$ seien so bestimmt, dass
\[
\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c=m
\]
gilt (Artikel 40). Man multipliziere die Gleichungen $7,8,9,10,11,12$ der Reihe nach mit $\mathfrak{A}\mathfrak{A},\allowbreak 2\mathfrak{A}\mathfrak{B},\allowbreak \mathfrak{B}\mathfrak{B},\allowbreak 2\mathfrak{A}\mathfrak{C},\allowbreak 2\mathfrak{B}\mathfrak{C},\allowbreak \mathfrak{C}\mathfrak{C}$ und addiere die Produkte. Setzen wir nun der Kürze halber
\[
\begin{aligned}
\mathfrak{A}a^{\prime}+2\mathfrak{B}b^{\prime}+\mathfrak{C}c^{\prime}&=T&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad&[13]\\
\mathfrak{A}(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})&+\mathfrak{B}(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})&&\\
{}+\mathfrak{C}(\beta\delta^{\prime}-\delta\beta^{\prime})&=U&\quad\mathinner{.\,.}\quad&[14]
\end{aligned}
\]
wobei $T,U$ offenbar ganze Zahlen sind, so ergibt sich
\[
TT-DUU=mm
\]
Wir gelangen also zu dem eleganten Schluss, dass \textit{aus je zwei beliebigen gleichartigen Transformationen der Form $F$ in $f$ eine ganzzahlige Lösung der unbestimmten Gleichung $tt-Duu=mm$ folgt}, nämlich $t=T,\ u=U$. Da wir in
\SourceLeaf{136}
unseren Überlegungen nicht vorausgesetzt haben, dass die Transformationen \textit{verschieden} sind, muss sogar \textit{eine} Transformation, zweimal betrachtet, eine Lösung liefern. Dann gilt aber wegen $\alpha^{\prime}=\alpha,\ \beta^{\prime}=\beta$ usw. auch $a^{\prime}=a,\ b^{\prime}=b,\ c^{\prime}=c$ und daher $T=m,\ U=0$, eine Lösung, die sich von selbst versteht.

Betrachten wir nun die erste Transformation und die Lösung der unbestimmten Gleichung als bekannt und untersuchen, wie daraus die zweite Transformation abgeleitet werden kann oder wie $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$ von $\alpha,\beta,\gamma,\delta,\ T,U$ abhängen. Dazu multiplizieren wir zunächst die Gleichung $[1]$ mit $\delta\alpha^{\prime}-\beta\gamma^{\prime}$, $[2]$ mit $\alpha\delta^{\prime}-\gamma\beta^{\prime}$, $[3]$ mit $\alpha\gamma^{\prime}-\gamma\alpha^{\prime}$, $[4]$ mit $\gamma\alpha^{\prime}-\alpha\gamma^{\prime}$ und addieren die Produkte. Das ergibt
\[
(e+e^{\prime})a^{\prime}=(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})a\quad\mathinner{.\,.\,.\,.\,.\,.}\quad[15]
\]
Ebenso ergibt sich aus
\[
(\delta\beta^{\prime}-\beta\delta^{\prime})([1]-[2])+(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})([3]+[4])+(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})([5]-[6])
\]
die Gleichung
\[
2(e+e^{\prime})b^{\prime}=2(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})b\quad\mathinner{.\,.\,.\,.\,.}\quad[16]
\]
Schließlich folgt aus $(\delta\beta^{\prime}-\beta\delta^{\prime})([3]-[4])+(\alpha\delta^{\prime}-\gamma\beta^{\prime})[5]+(\delta\alpha^{\prime}-\beta\gamma^{\prime})[6]$:
\[
(e+e^{\prime})c^{\prime}=(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})c\quad\mathinner{.\,.\,.\,.\,.\,.}\quad[17]
\]
Setzt man diese Werte $(15,16,17)$ in $13$ ein, so ergibt sich
\[
(e+e^{\prime})T=(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})(\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c)
\]
oder
\[
2eT=(\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime})m\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad[18]
\]
woraus sich $T$ viel leichter ableiten lässt als aus $[13]$. --- Verbindet man diese Gleichung mit $15,16,17$, so erhält man $ma^{\prime}=Ta,\ 2mb^{\prime}=2Tb,\ mc^{\prime}=Tc$. Setzt man diese Werte von $a^{\prime},2b^{\prime},c^{\prime}$ in die Gleichungen $7\text{---}12$ ein und schreibt für $TT$ den Ausdruck $mm+DUU$, so gehen sie nach den nötigen Änderungen über in
\[
\begin{aligned}
(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})^2mm&=aaUU\\
(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})mm&=2abUU
\end{aligned}
\]
\SourceLeaf{137}
\[
\begin{aligned}
(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})^2mm&=4bbUU\\
(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})(\beta\delta^{\prime}-\delta\beta^{\prime})mm&=acUU\\
(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})(\beta\delta^{\prime}-\delta\beta^{\prime})mm&=2bcUU\\
(\beta\delta^{\prime}-\delta\beta^{\prime})^2mm&=ccUU
\end{aligned}
\]
Mit Hilfe der Gleichung $[14]$ und der Gleichung $\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c=m$ leitet man daraus leicht Folgendes ab: Man multipliziert die erste, zweite und vierte; die zweite, dritte und fünfte; die vierte, fünfte und sechste Gleichung jeweils mit $\mathfrak{A},\mathfrak{B},\mathfrak{C}$ und addiert die Produkte.
\[
\begin{aligned}
(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})Umm&=maUU\\
(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})Umm&=2mbUU\\
(\beta\delta^{\prime}-\delta\beta^{\prime})Umm&=mcUU
\end{aligned}
\]
Dividiert man dann durch $mU$\HistoricalNote{*)}{Das wäre nicht erlaubt, wenn $U=0$ wäre. Dann aber würde die Richtigkeit der Gleichungen $19,20,21$ sofort aus der ersten, dritten und sechsten der vorangehenden Gleichungen folgen.}, so ergibt sich
\[
\begin{aligned}
aU&=(\alpha\gamma^{\prime}-\gamma\alpha^{\prime})m&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.}\quad&[19]\\
2bU&=(\alpha\delta^{\prime}+\beta\gamma^{\prime}-\gamma\beta^{\prime}-\delta\alpha^{\prime})m&\quad\mathinner{.\,.\,.\,.\,.}\quad&[20]\\
cU&=(\beta\delta^{\prime}-\delta\beta^{\prime})m&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.}\quad&[21]
\end{aligned}
\]
Aus jeder dieser Gleichungen lässt sich $U$ viel leichter als aus $[14]$ ableiten. --- Zugleich folgt daraus, dass bei jeder Wahl von $\mathfrak{A},\mathfrak{B},\mathfrak{C}$, die auf unendlich viele verschiedene Arten möglich ist, sowohl $T$ als auch $U$ jeweils denselben Wert behalten.

Multipliziert man nun die Gleichung $18$ mit $\alpha$, $19$ mit $2\beta$ und $20$ mit $-\alpha$, so ergibt sich durch Addition
\[
2\alpha eT+2(\beta a-\alpha b)U=2(\alpha\delta-\beta\gamma)\alpha^{\prime}m=2e\alpha^{\prime}m
\]
Ebenso folgt aus $\beta[18]+\beta[20]-2\alpha[21]$
\[
2\beta eT+2(\beta b-\alpha c)U=2(\alpha\delta-\beta\gamma)\beta^{\prime}m=2e\beta^{\prime}m
\]
Ferner folgt aus $\gamma[18]+2\delta[19]-\gamma[20]$
\[
2\gamma eT+2(\delta a-\gamma b)U=2(\alpha\delta-\beta\gamma)\gamma^{\prime}m=2e\gamma^{\prime}m
\]
Schließlich ergibt sich aus $\delta[18]+\delta[20]-2\gamma[21]$
\[
2\delta eT+2(\delta b-\gamma c)U=2(\alpha\delta-\beta\gamma)\delta^{\prime}m=2e\delta^{\prime}m
\]

\SourceLeaf{138}
Setzt man in diesen Formeln für $a,b,c$ die Werte aus $1,3,5$ ein, so folgt
\[
\begin{aligned}
\alpha^{\prime}m&=\alpha T-(\alpha B+\gamma C)U\\
\beta^{\prime}m&=\beta T-(\beta B+\delta C)U\\
\gamma^{\prime}m&=\gamma T+(\alpha A+\gamma B)U\\
\delta^{\prime}m&=\delta T+(\beta A+\delta B)U\text{\textsuperscript{*)}}
\end{aligned}
\]
\HistoricalDisplayNote{*)}{Daraus ergibt sich leicht
\[
\begin{aligned}
AeU&=(\delta\gamma^{\prime}-\gamma\delta^{\prime})m\\
2BeU&=(\alpha\delta^{\prime}-\delta\alpha^{\prime}+\gamma\beta^{\prime}-\beta\gamma^{\prime})m\\
CeU&=(\beta\alpha^{\prime}-\alpha\beta^{\prime})m
\end{aligned}
\]}

Aus der vorangehenden Untersuchung folgt, dass es keine Transformation der Form $F$ in $f$ gibt, die der gegebenen gleichartig und nicht in der Formel
\[
\begin{aligned}
X&=\tfrac{1}{m}(\alpha t-(\alpha B+\gamma C)u)x+\tfrac{1}{m}(\beta t-(\beta B+\delta C)u)y\\
Y&=\tfrac{1}{m}(\gamma t+(\alpha A+\gamma B)u)x+\tfrac{1}{m}(\delta t+(\beta A+\delta B)u)y\quad\mathinner{.\,.\,.}\quad(\mathrm{I})
\end{aligned}
\]
enthalten wäre. Dabei durchlaufen $t,u$ alle ganzen Zahlen, die der Gleichung $tt-Duu=mm$ genügen. Daraus können wir aber noch nicht schließen, dass alle Werte von $t,u$, die jene Gleichung erfüllen, in die Formel $(\mathrm{I})$ eingesetzt geeignete Transformationen liefern. Es gilt jedoch:

1. Dass die Form $F$ durch eine Substitution aus beliebigen solchen Werten von $t,u$ stets in die Form $f$ übergeht, lässt sich durch Ausmultiplizieren mit Hilfe der Gleichungen $1,3,5$ und der Gleichung $tt-Duu=mm$ leicht bestätigen. Die eher lange als schwierige Rechnung lassen wir der Kürze halber weg.

2. Jede aus der Formel abgeleitete Transformation ist der gegebenen gleichartig. Denn
\[
\begin{aligned}
&\tfrac{1}{m}(\alpha t-(\alpha B+\gamma C)u)\times\tfrac{1}{m}(\delta t+(\beta A+\delta B)u)\\
&\quad-\tfrac{1}{m}(\beta t-(\beta B+\delta C)u)\times\tfrac{1}{m}(\gamma t+(\alpha A+\gamma B)u)\\
&\qquad=\tfrac{1}{mm}(\alpha\delta-\beta\gamma)(tt-Duu)=\alpha\delta-\beta\gamma
\end{aligned}
\]
3. Haben die Formen $F,f$ verschiedene Determinanten, so kann die Formel $(\mathrm{I})$ für manche Werte von $t,u$ Substitutionen liefern, die \textit{Brüche} enthalten und deshalb verworfen werden müssen. Alle übrigen sind jedoch geeignete Transformationen, und weitere gibt es nicht.

4. Haben dagegen die Formen $F,f$ dieselbe Determinante und sind sie daher \textit{äquivalent}, so liefert die Formel $(\mathrm{I})$ keine Transformationen, die Brüche enthalten,
\SourceLeaf{139}
und stellt somit in diesem Fall die vollständige Lösung der Aufgabe dar. Das beweisen wir folgendermaßen.

Aus dem Satz des vorigen Artikels folgt in diesem Fall, dass $m$ zugleich ein gemeinsamer Teiler der Zahlen $A,2B,C$ ist. Wegen $tt-Duu=mm$ gilt $tt-BBuu=mm-ACuu$, also ist $tt-BBuu$ durch $mm$ teilbar. Damit ist erst recht $4tt-4BBuu$ dadurch teilbar, und folglich, weil $2B$ durch $m$ teilbar ist, auch $4tt$ durch $mm$ und daher $2t$ durch $m$. Somit sind $\frac{2}{m}(t+Bu),\ \frac{2}{m}(t-Bu)$ ganze Zahlen, und zwar, weil ihre Differenz $\frac{4}{m}Bu$ gerade ist, entweder beide gerade oder beide ungerade. Wären beide ungerade, so wäre auch ihr Produkt ungerade. Dieses ist aber als Vierfaches der Zahl $\frac{1}{mm}(tt-BBuu)$, die wir gerade als ganzzahlig erkannt haben, notwendig gerade. Dieser Fall ist also unmöglich; daher sind $\frac{2}{m}(t+Bu),\ \frac{2}{m}(t-Bu)$ stets gerade und somit $\frac{1}{m}(t+Bu),\ \frac{1}{m}(t-Bu)$ ganze Zahlen. Daraus folgt ohne Mühe, dass alle vier Koeffizienten in $(\mathrm{I})$ stets ganzzahlig sind. \mbox{\textit{W.z.b.w.}}

Aus dem Vorigen folgt: Kennt man alle Lösungen der Gleichung $tt-Duu=mm$, so lassen sich daraus alle der gegebenen Transformation gleichartigen Transformationen der Form $(A,B,C)$ in $(a,b,c)$ ableiten. Wie man jene Lösungen findet, werden wir im Folgenden zeigen. Hier bemerken wir nur, dass ihre Anzahl stets endlich ist, wenn $D$ negativ oder positiv und zugleich eine Quadratzahl ist, dagegen unendlich, wenn $D$ positiv und keine Quadratzahl ist. Gilt dieser letzte Fall und gilt zugleich die Gleichheit $D$$=d$ nicht (oben Punkt $3^{0}$), so müsste außerdem untersucht werden, wie sich im Voraus diejenigen Werte von $t,u$, die von Brüchen freie Substitutionen liefern, von denen unterscheiden lassen, die gebrochene ergeben. Für diesen Fall werden wir aber unten eine andere Methode angeben, die diesen Nachteil nicht hat (Artikel 214).

\Needspace{16\baselineskip}
\textit{Beispiel.} Die Form $xx+2yy$ geht durch die eigentliche Substitution $x=2x^{\prime}+7y^{\prime}$, $y=x^{\prime}+5y^{\prime}$ in die Form $(6,24,99)$ über. Gesucht sind \textit{alle} eigentlichen Transformationen jener Form in diese. Hier ist $D=-2,\ m=3$, also lautet die zu lösende Gleichung $tt+2uu=9$. Ihr wird auf sechs verschiedene Arten genügt, nämlich durch die Wahl $t=3,-3,1,-1,1,-1;\ u=0,0,2,2,-2,-2$ der Reihe nach. Die dritte und die sechste Lösung ergeben Substitutionen mit Brüchen und müssen deshalb verworfen werden. Aus den übrigen folgen vier Substitutionen:
\[
x=\left\{\begin{aligned}
&2x^{\prime}+7y^{\prime}\\
&-2x^{\prime}-7y^{\prime}\\
&-2x^{\prime}-9y^{\prime}\\
&2x^{\prime}+9y^{\prime}
\end{aligned}\right.
\qquad
y=\left\{\begin{aligned}
&x^{\prime}+5y^{\prime}\\
&-x^{\prime}-5y^{\prime}\\
&x^{\prime}+3y^{\prime}\\
&-x^{\prime}-3y^{\prime}
\end{aligned}\right.
\]
deren erste die gegebene ist.

\clearpage
%% ---- begin sections/fifth_section_163_165.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{140}
\Needspace{8\baselineskip}
\begin{center}
\textit{Ambige Formen.}
\end{center}
\Article{163}
Wir haben oben bereits nebenbei erwähnt, dass eine Form $F$ eine andere $F^{\prime}$ sowohl eigentlich als auch uneigentlich enthalten kann. Das tritt offenbar ein, wenn sich zwischen die Formen $F,F^{\prime}$ eine andere Form $G$ so einschieben lässt, dass $F$ die Form $G$ und $G$ die Form $F^{\prime}$ enthält und die Form $G$ sich selbst uneigentlich äquivalent ist. Nehmen wir nämlich an, $F$ enthalte $G$ eigentlich oder uneigentlich. Da $G$ die Form $G$ uneigentlich enthält, enthält $F$ die Form $G$ auch uneigentlich beziehungsweise eigentlich, also in beiden Fällen sowohl eigentlich als auch uneigentlich (Artikel 159). Ebenso folgt daraus: Auf welche Weise auch $G$ die Form $F^{\prime}$ enthalten mag, $F$ muss die Form $F^{\prime}$ stets sowohl eigentlich als auch uneigentlich enthalten. --- Dass es Formen gibt, die sich selbst uneigentlich äquivalent sind, zeigt der naheliegendste Fall, in dem das mittlere Glied der Form $=0$ ist. Eine solche Form ist nämlich sich selbst entgegengesetzt (Artikel 159) und daher uneigentlich äquivalent. Allgemeiner besitzt jede Form $(a,b,c)$, in der $2b$ durch $a$ teilbar ist, diese Eigenschaft. Denn ihr ist die Form $(c,b,a)$ nach links benachbart (Artikel 160) und daher eigentlich äquivalent. Nach Artikel 159 ist aber $(c,b,a)$ der Form $(a,b,c)$ uneigentlich äquivalent, also ist $(a,b,c)$ sich selbst uneigentlich äquivalent. Solche Formen $(a,b,c)$, bei denen $2b$ durch $a$ teilbar ist, nennen wir \textit{ambig}. Es gilt also folgender Satz:

\textit{Eine Form $F$ enthält eine andere Form $F^{\prime}$ sowohl eigentlich als auch uneigentlich, wenn sich eine ambige Form finden lässt, die in $F$ enthalten ist und $F^{\prime}$ enthält.} Diese Aussage lässt sich aber auch umkehren, nämlich:

\Needspace{18\baselineskip}
\begin{center}
\textit{Satz über den Fall, dass eine Form zugleich eigentlich und uneigentlich in einer anderen enthalten ist.}
\end{center}
\Article{164}
\textsc{Satz.} \textit{Enthält die Form}
\[
Axx+2Bxy+Cyy\quad\mathinner{.\,.\,.\,.\,.}\quad(F)
\]
\textit{die Form}
\[
A^{\prime}x^{\prime}x^{\prime}+2B^{\prime}x^{\prime}y^{\prime}+C^{\prime}y^{\prime}y^{\prime}\quad\mathinner{.\,.\,.\,.}\quad(F^{\prime})
\]
\textit{sowohl eigentlich als auch uneigentlich, so lässt sich eine ambige Form finden, die in $F$ enthalten ist und die Form $F^{\prime}$ enthält.}

Wir nehmen an, dass die Form $F$ in die Form $F^{\prime}$ sowohl durch die Substitution
\[
x=\alpha x^{\prime}+\beta y^{\prime},\qquad y=\gamma x^{\prime}+\delta y^{\prime}
\]
\SourceLeaf{141}
als auch durch die folgende, ihr ungleichartige Substitution übergeht:
\[
x=\alpha^{\prime}x^{\prime}+\beta^{\prime}x^{\prime},\qquad y=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime}
\]
Bezeichnen wir die Zahlen $\alpha\delta-\beta\gamma,\ \alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}$ mit $e,e^{\prime}$, so gilt $B^{\prime}B^{\prime}-A^{\prime}C^{\prime}=ee(BB-AC)=e^{\prime}e^{\prime}(BB-AC)$ und daher $ee=e^{\prime}e^{\prime}$. Da nach Voraussetzung $e,e^{\prime}$ entgegengesetzte Vorzeichen haben, gilt $e=-e^{\prime}$ oder $e+e^{\prime}=0$. Setzt man nun in $F^{\prime}$ für $x^{\prime}$ den Ausdruck $\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime}$ und entsprechend $y^{\prime},-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime}$ ein, so entsteht offenbar dieselbe Form, als wenn man in $F$ schreibt:
\[
\begin{aligned}
\text{\textit{entweder} 1) für }x\quad&\alpha(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime})+\beta(-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime})\\
\text{\textit{d.\,h.}}\quad&(\alpha\delta^{\prime}-\beta\gamma^{\prime})x^{\prime\prime}+(\beta\alpha^{\prime}-\alpha\beta^{\prime})y^{\prime\prime}\\
\text{und für }y\quad&\gamma(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime})+\delta(-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime})\\
\text{\textit{d.\,h.}}\quad&(\gamma\delta^{\prime}-\delta\gamma^{\prime})x^{\prime\prime}+(\delta\alpha^{\prime}-\gamma\beta^{\prime})y^{\prime\prime}\\
\text{\textit{oder} 2) für }x\quad&\alpha^{\prime}(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime})+\beta^{\prime}(-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime})\quad\text{\textit{d.\,h.}}\quad e^{\prime}x^{\prime\prime}\\
\text{und für }y\quad&\gamma^{\prime}(\delta^{\prime}x^{\prime\prime}-\beta^{\prime}y^{\prime\prime})+\delta^{\prime}(-\gamma^{\prime}x^{\prime\prime}+\alpha^{\prime}y^{\prime\prime})\quad\text{\textit{d.\,h.}}\quad e^{\prime}y^{\prime\prime}
\end{aligned}
\]
Bezeichnen wir also die Zahlen $\alpha\delta^{\prime}-\beta\gamma^{\prime},\ \beta\alpha^{\prime}-\alpha\beta^{\prime},\ \gamma\delta^{\prime}-\delta\gamma^{\prime},\ \delta\alpha^{\prime}-\gamma\beta^{\prime}$ mit $a,b,c,d$, so wird die Form $F$ durch die beiden Substitutionen
\[
x=ax^{\prime\prime}+by^{\prime\prime},\quad y=cx^{\prime\prime}+dy^{\prime\prime};\qquad x=e^{\prime}x^{\prime\prime},\quad y=e^{\prime}y^{\prime\prime}
\]
in dieselbe Form überführt. Daraus erhalten wir die folgenden drei Gleichungen:
\[
\begin{aligned}
Aaa+2Bac+Ccc&=Ae^{\prime}e^{\prime}&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[1]\\
Aab+B(ad+bc)+Ccd&=Be^{\prime}e^{\prime}&\quad\mathinner{.\,.\,.\,.\,.}\quad&[2]\\
Abb+2Bbd+Cdd&=Ce^{\prime}e^{\prime}&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[3]
\end{aligned}
\]
Aus den Werten von $a,b,c,d$ findet man aber
\[
ad-bc=ee^{\prime}=-ee=-e^{\prime}e^{\prime}\quad\mathinner{.\,.\,.\,.\,.\,.}\quad[4]
\]
Damit ergibt sich aus $d[1]-c[2]$
\[
(Aa+Bc)(ad-bc)=(Ad-Bc)e^{\prime}e^{\prime}
\]
und daher
\[
A(a+d)=0
\]
Ferner ergibt sich aus $(a+d)[2]-b[1]-c[3]$

\SourceLeaf{142}

\[
(Ab+B(a+d)+Cc)(ad-bc)=(-Ab+B(a+d)-Cc)e^{\prime}e^{\prime}
\]

und daher

\[
B(a+d)=0
\]

Schließlich folgt aus $a[3]-b[2]$

\[
(Bb+Cd)(ad-bc)=(-Bb+Ca)e^{\prime}e^{\prime}
\]

und daher

\[
C(a+d)=0
\]

Da nicht alle $A,B,C$ gleich $=0$ sein können, gilt notwendig $a+d=0$ oder $a=-d$.

Aus $a[2]-b[1]$ folgt

\[
(Ba+Cc)(ad-bc)=(Ba-Ab)e^{\prime}e^{\prime}
\]

und somit

\[
Ab-2Ba-Cc=0\quad\mathinner{.\ .\ .\ .\ .\ .\ .\ .}\quad[5]
\]

Aus den Gleichungen $e+e^{\prime}=0$, $a+d=0$ oder

\[
\alpha\delta-\beta\gamma+\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}=0,\quad\alpha\delta^{\prime}-\beta\gamma^{\prime}-\gamma\beta^{\prime}+\delta\alpha^{\prime}=0
\]

folgt $(\alpha+\alpha^{\prime})(\delta+\delta^{\prime})=(\beta+\beta^{\prime})(\gamma+\gamma^{\prime})$ oder

\[
(\alpha+\alpha^{\prime}):(\gamma+\gamma^{\prime})=(\beta+\beta^{\prime}):(\delta+\delta^{\prime})
\]

Dieses Verhältnis\HistoricalNote{*)}{Wären alle $\alpha+\alpha^{\prime}$, $\gamma+\gamma^{\prime}$, $\beta+\beta^{\prime}$, $\delta+\delta^{\prime}$ gleich $=0$, so wäre das Verhältnis unbestimmt und die Methode nicht anwendbar. Schon eine kurze Überlegung zeigt aber, dass dies mit unseren Voraussetzungen unvereinbar ist. Denn dann wäre $\alpha\delta-\beta\gamma=\alpha^{\prime}\delta^{\prime}-\beta^{\prime}\gamma^{\prime}$, das heißt $e=e^{\prime}$, und daher wegen $e=-e^{\prime}$ auch $e=e^{\prime}=0$. Damit würde auch $B^{\prime}B^{\prime}-A^{\prime}C^{\prime}$, also die Determinante der Form $F^{\prime}$, gleich $=0$. Solche Formen haben wir vollständig ausgeschlossen.} werde in kleinsten Zahlen als $m:n$ geschrieben, sodass $m,n$ teilerfremd sind. Man wähle $\mu,\nu$ so, dass $\mu m+\nu n=1$ gilt. Ferner sei $r$ der größte gemeinsame Teiler der Zahlen $a,b,c$. Sein Quadrat teilt daher $aa+bc$ oder $bc-ad$ oder $ee$, also teilt $r$ auch $e$. Nehmen wir bei diesen Festlegungen an, dass die Form $F$ durch die Substitution

\[
x=mt+\frac{\nu e}{r}u,\qquad y=nt-\frac{\mu e}{r}u
\]

in die Form $Mtt+2Ntu+Puu$, $(G)$ übergeht, so ist diese ambig und enthält die Form $F^{\prime}$.

\SourceLeaf{143}

\emph{Beweis.} I. Um zu zeigen, dass die Form $G$ ambig ist, beweisen wir

\[
M(b\mu\mu-2a\mu\nu-c\nu\nu)=2Nr
\]

Da $r$ die Zahlen $a,b,c$ teilt, ist $\frac{1}{r}(b\mu\mu-2a\mu\nu-c\nu\nu)$ eine ganze Zahl und daher $2N$ ein Vielfaches von $M$. Es gilt aber

\[
\begin{gathered}M=Amm+2Bmn+Cnn,\\Nr=(Am\nu-B(m\mu-n\nu)-Cn\mu)e\quad\mathinner{.\ .}\quad[6]\end{gathered}
\]

Ferner bestätigt man durch Ausmultiplizieren leicht, dass

\[
\begin{aligned}2e+2a&=e-e^{\prime}+a-d\\&=(\alpha-\alpha^{\prime})(\delta+\delta^{\prime})-(\beta-\beta^{\prime})(\gamma+\gamma^{\prime})\end{aligned}
\]

\[
2b=(\alpha+\alpha^{\prime})(\beta-\beta^{\prime})-(\alpha-\alpha^{\prime})(\beta+\beta^{\prime})
\]

gilt. Wegen $m(\gamma+\gamma^{\prime})=n(\alpha+\alpha^{\prime})$, $m(\delta+\delta^{\prime})=n(\beta+\beta^{\prime})$ ergibt sich daraus

\[
m(2e+2a)=-2nb\quad\text{oder}
\]

\[
me+ma+nb=0\quad\mathinner{.\ .\ .\ .\ .\ .\ .\ .\ .}\quad[7]
\]

Ebenso gilt

\[
\begin{aligned}2e-2a&=e-e^{\prime}-a+d\\&=(\alpha+\alpha^{\prime})(\delta-\delta^{\prime})-(\beta+\beta^{\prime})(\gamma-\gamma^{\prime})\end{aligned}
\]

\[
2c=(\gamma-\gamma^{\prime})(\delta+\delta^{\prime})-(\gamma+\gamma^{\prime})(\delta-\delta^{\prime})
\]

und daher $n(2e-2a)=-2mc$ oder

\[
ne-na+mc=0\quad\mathinner{.\ .\ .\ .\ .\ .\ .\ .\ .}\quad[8]
\]

Addiert man nun zu $mm(b\mu\mu-2a\mu\nu-c\nu\nu)$ den Ausdruck

\[
\begin{gathered}(1-m\mu-n\nu)(m\nu(e-a)+(m\mu+1)b)\\+(me+ma+nb)(m\mu\nu+\nu)+(ne-na+mc)m\nu\nu\end{gathered}
\]

der offenbar $=0$ ist, weil

\[
1-\mu m-\nu u=0,\quad me+ma+nb=0,\quad ne-na+mc=0
\]

gilt, so ergibt sich nach Ausmultiplizieren der Produkte und Weglassen der sich aufhebenden Glieder $2m\nu e+b$. Also gilt

\[
mm(b\mu\mu-2a\mu\nu-c\nu\nu)=2m\nu e+b\quad\mathinner{.\ .\ .\ .\ .}\quad[9]
\]

Addiert man ebenso zu $mn(b\mu\mu-2a\mu\nu-c\nu\nu)$ die Ausdrücke

\SourceLeaf{144}

\[
\begin{gathered}(1-m\mu-n\nu)((n\nu-m\mu)e-(1+m\mu+n\nu)a)\\-(me+ma+nb)m\mu\mu+(ne-na+mc)n\nu\nu\end{gathered}
\]

so erhält man

\[
mn(b\mu\mu-2a\mu\nu-c\nu\nu)=(n\nu-m\mu)e-a\quad .\ .\ .\ .\ [10]
\]

Addiert man schließlich zu $nn(b\mu\mu-2a\mu\nu-c\nu\nu)$ die Ausdrücke

\[
\begin{gathered}(m\mu+n\nu-1)(n\mu(e+a)+(n\nu+1)c)\\-(me+ma+nb)n\mu\mu-(ne-na+mc)(n\mu\nu+\mu)\end{gathered}
\]

so ergibt sich

\[
nn(b\mu\mu-2a\mu\nu-c\nu\nu)=-2n\mu e-c\quad .\ .\ .\ .\ [11]
\]

Aus $9$, $10$, $11$ leitet man nun ab:

\[
\begin{gathered}(Amm+2Bmn+Cnn)(b\mu\mu-2a\mu\nu-c\nu\nu)\\=2e(Am\nu+B(n\nu-m\mu)-Cn\mu)+Ab-2Ba-Cc\end{gathered}
\]

oder wegen $[6],$

\[
M(b\mu\mu-2a\mu\nu-c\nu\nu)=2Nr.\quad \text{W.\,z.\,b.\,w.}
\]

II. Um zu beweisen, dass die Form $G$ die Form $F^{\prime}$ enthält, zeigen wir \emph{erstens}, dass $G$ in $F^{\prime}$ übergeht, wenn man

\[
\begin{gathered}t=(\mu\alpha+\nu\gamma)x^{\prime}+(\mu\beta+\nu\delta)y^{\prime},\\u=\frac re(n\alpha-m\gamma)x^{\prime}+\frac re(n\beta-m\delta)y^{\prime}\ .\ .\ .\ (S)\end{gathered}
\]

setzt, und \emph{zweitens}, dass $\frac{r}{e}(n\alpha-m\gamma)$, $\frac{r}{e}(n\beta-m\delta)$ ganze Zahlen sind.

1. Da $F$ in $G$ übergeht, wenn man

\[
x=mt+\frac{\nu e}{r}u,\quad y=nt-\frac{\mu e}{r}u
\]

setzt, wird die Form $G$ durch die Substitution $(S)$ in dieselbe Form überführt, in die $F$ übergeht, wenn man

\[
\begin{aligned}x={}&m((\mu\alpha+\nu\gamma)x^{\prime}+(\mu\beta+\nu\delta)y^{\prime})\\&+\nu((n\alpha-m\gamma)x^{\prime}+(n\beta-m\delta)y^{\prime})\end{aligned}
\]

\emph{das heißt} $=\alpha(m\mu+n\nu)x^{\prime}+\beta(m\mu+n\nu)y^{\prime}$ oder $=\alpha x^{\prime}+\beta y^{\prime}$,

und

\[
\begin{aligned}y={}&n((\mu\alpha+\nu\gamma)x^{\prime}+(\mu\beta+\nu\delta)y^{\prime})\\&-\mu((n\alpha-m\gamma)x^{\prime}+(n\beta-m\delta)y^{\prime})\end{aligned}
\]

\emph{das heißt} $=\gamma(n\nu+m\mu)x^{\prime}+\delta(n\nu+m\mu)y^{\prime}$ oder $=\gamma x^{\prime}+\delta y^{\prime}$ setzt.

\SourceLeaf{145}

Durch diese Substitution geht aber $F$ in $F^{\prime}$ über. Also geht durch die Substitution $(S)$ auch $G$ in $F^{\prime}$ über.

2. Aus den Werten von $e,b,d$ findet man $\alpha^{\prime}e+\gamma b-\alpha d=0$ oder wegen $d=-a$ die Gleichung $n\alpha^{\prime}e+n\alpha a+n\gamma b=0$. Daraus folgt nach $[7]$ die Gleichung $n\alpha^{\prime}e+n\alpha a=m\gamma e+m\gamma a$ oder

\[
(n\alpha-m\gamma)a=(m\gamma-n\alpha^{\prime})e\quad .\ .\ .\ .\ .\ .\ .\ [12]
\]

Ferner gilt $\alpha nb=-\alpha m(e+a)$, $\gamma mb=-m(\alpha^{\prime}e+\alpha a)$, und daher

\[
(n\alpha-m\gamma)b=(\alpha^{\prime}-\alpha)me\quad .\ .\ .\ .\ .\ .\ .\ [13]
\]

Schließlich gilt $\gamma^{\prime}e-\gamma a+\alpha c=0$. Multipliziert man mit $n$ und setzt für $na$ seinen Wert aus $[8]$ ein, so folgt

\[
(n\alpha-m\gamma)c=(\gamma-\gamma^{\prime})ne\quad .\ .\ .\ .\ .\ .\ .\ [14]
\]

Ebenso ergibt sich $\beta^{\prime}e+\delta b-\beta d=0$ oder $n\beta^{\prime}e+n\delta b+n\beta a=0$ und damit nach $[7],$ die Gleichung $n\beta^{\prime}e+n\beta a=m\delta e+m\delta a$ oder

\[
(n\beta-m\delta)a=(m\delta-n\beta^{\prime})e\quad .\ .\ .\ .\ .\ .\ .\ [15]
\]

Ferner gilt $\beta nb=-\beta m(e+a)$, $\delta mb=-m(\beta^{\prime}e+\beta a)$, und daher

\[
(n\beta-m\delta)b=(\beta^{\prime}-\beta)me\quad .\ .\ .\ .\ .\ .\ .\ [16]
\]

Schließlich gilt $\delta e-\delta a+\beta c=0$. Multipliziert man mit $n$ und setzt für $na$ seinen Wert aus $[8]$ ein, so erhält man

\[
(n\beta-m\delta)c=(\delta-\delta^{\prime})ne\quad .\ .\ .\ .\ .\ .\ .\ [17]
\]

Da nun der größte gemeinsame Teiler der Zahlen $a,b,c$ gleich $r$ ist, lassen sich ganze Zahlen $\mathfrak{A},\mathfrak{B},\mathfrak{C}$ so wählen, dass

\[
\mathfrak{A}a+\mathfrak{B}b+\mathfrak{C}c=r
\]

gilt. Damit folgt aus $12$, $13$, $14$ und $15$, $16$, $17$

\[
\begin{aligned}&\mathfrak A(m\gamma-n\alpha^{\prime})+\mathfrak B(\alpha^{\prime}-\alpha)m+\mathfrak C(\gamma-\gamma^{\prime})n\\&\qquad=\frac re(n\alpha-m\gamma)\\&\mathfrak A(m\delta-n\beta^{\prime})+\mathfrak B(\beta^{\prime}-\beta)m+\mathfrak C(\delta-\delta^{\prime})n\\&\qquad=\frac re(n\beta-m\delta)\end{aligned}
\]

also sind $\frac{r}{e}(n\alpha-n\gamma),\quad\frac{r}{e}(n\beta-m\delta)$ ganze Zahlen. $\text{W.\,z.\,b.\,w.}$

\SourceLeaf{146}

\Article{165}

\emph{Beispiel.} Die Form $3xx+14xy-4yy$ wird in die Form $-12x^{\prime}x^{\prime}-18x^{\prime}y^{\prime}+39y^{\prime}y^{\prime}$ überführt, sowohl eigentlich durch die Substitution

\[
x=4x^{\prime}+11y^{\prime},\quad y=-x^{\prime}-2y^{\prime}
\]

als auch uneigentlich durch die Substitution

\[
x=-74x^{\prime}+89y^{\prime},\quad y=15x^{\prime}-18y^{\prime}
\]

Hier sind also $\alpha+\alpha^{\prime}$, $\beta+\beta^{\prime}$, $\gamma+\gamma^{\prime}$, $\delta+\delta^{\prime}$ der Reihe nach $-70$, $100$, $14$, $-20$, und es gilt $-70:14=100:-20=5:-1$. Wir setzen daher $m=5$, $n=-1$, $\mu=0$, $\nu=-1$. Die Zahlen $a,b,c$ ergeben sich als $-237$, $-1170$, $48$, mit dem größten gemeinsamen Teiler $=3=r$. Schließlich gilt $e=3$. Damit lautet die Transformation $(S)$: $x=5t-u$, $y=-t$. Durch sie geht die Form $(3,7,-4)$ in die ambige Form $tt-16tu+3uu$ über.

\Needspace{14\baselineskip}
Sind die Formen $F,F^{\prime}$ äquivalent, so ist die Form $G$, die in $F$ enthalten ist, auch in $F^{\prime}$ enthalten. Da sie aber dieselbe Form auch enthält, ist sie ihr und damit auch der Form $F$ äquivalent. In diesem Fall lässt sich der Satz also so aussprechen:

\emph{Sind $F,F^{\prime}$ sowohl eigentlich als auch uneigentlich äquivalent, so lässt sich eine beiden äquivalente ambige Form finden.} --- In diesem Fall ist $e=\pm1$, und daher ist auch $r.$, das $e$ teilt, gleich $=1$.

Dies möge über die Transformation der Formen im Allgemeinen genügen. Wir gehen nun zur Betrachtung der \emph{Darstellungen} über.

\clearpage
%% ---- begin sections/fifth_section_166_170.tex (inlined; the line after its last line continues the line that input it)
\begin{center}\emph{Allgemeines über Darstellungen von Zahlen durch Formen und ihren Zusammenhang mit Transformationen.}\end{center}

\Article{166}

\emph{Enthält die Form $F$ die Form $F^{\prime}$, so lässt sich jede durch $F^{\prime}$ darstellbare Zahl auch durch $F$ darstellen.}

Die Unbestimmten der Formen $F,F^{\prime}$ seien der Reihe nach $x,y;x^{\prime},y^{\prime}$. Nehmen wir an, die Zahl $M$ werde durch $F^{\prime}$ dargestellt, wenn man $x^{\prime}=m$, $y^{\prime}=n$ setzt, und die Form $F$ gehe in $F^{\prime}$ durch die Substitution

\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]

\SourceLeaf{147}

über. Dann nimmt offenbar bei der Wahl

\[
x=\alpha m+\beta n,\quad y=\gamma m+\delta n
\]

die Form $F$ den Wert $M$ an.

Lässt sich $M$ auf mehrere Arten durch die Form $F^{\prime}$ darstellen, zum Beispiel auch durch die Wahl $x^{\prime}=m^{\prime}$, $y^{\prime}=n^{\prime}$, so folgen daraus mehrere Darstellungen von $M$ durch $F$. Gälte nämlich zugleich

\[
\alpha m+\beta n=\alpha m^{\prime}+\beta n^{\prime}\quad\text{und}\quad\gamma m+\delta n=\gamma m^{\prime}+\delta n^{\prime}
\]

so wäre entweder $\alpha\delta-\beta\gamma=0$, also gegen die Voraussetzung auch die Determinante der Form $F=0$, oder es wäre $m=m^{\prime}$, $n=n^{\prime}$. Daraus folgt, dass $M$ sich durch $F$ auf mindestens ebenso viele verschiedene Arten darstellen lässt wie durch $F^{\prime}$.

Enthält also sowohl $F$ die Form $F^{\prime}$ als auch $F^{\prime}$ die Form $F$, sind also \emph{mit anderen Worten} $F,F^{\prime}$ äquivalent, und lässt sich die Zahl $M$ durch eine von beiden darstellen, so lässt sie sich auch durch die andere darstellen, und zwar durch die eine auf ebenso viele verschiedene Arten wie durch die andere.

Schließlich bemerken wir, dass in diesem Fall der größte gemeinsame Teiler der Zahlen $m,n$ gleich dem größten gemeinsamen Teiler von $\alpha m+\beta n$, $\gamma m+\delta n$ ist. Der erste sei $=\Delta$, und die Zahlen $\mu,\nu$ seien so gewählt, dass $\mu m+\nu n=\Delta$ gilt. Dann ist

\[
\begin{gathered}(\delta\mu-\gamma\nu)(\alpha m+\beta n)-(\beta\mu-\alpha\nu)(\gamma m+\delta n)\\=(\alpha\delta-\beta\gamma)(\mu m+\nu n)=\pm\Delta\end{gathered}
\]

Also teilt der größte gemeinsame Teiler von $\alpha m+\beta n$, $\gamma m+\delta n$ die Zahl $\Delta$. Umgekehrt teilt $\Delta$ auch diesen Teiler, weil es offenbar $\alpha m+\beta n$, $\gamma m+\delta n$ teilt. Der größte gemeinsame Teiler ist daher notwendig $=\Delta.$ --- Sind also $m,n$ teilerfremd, so sind auch $\alpha m+\beta n.\quad\gamma m+\delta n$ teilerfremd.

\Needspace{12\baselineskip}
\Article{167}

\textsc{Satz.} \emph{Die Formen}

\[
axx+2bxy+cyy\quad .\ .\ .\ .\ .\ .\ (F)
\]

\[
a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}\quad .\ .\ .\ .\ .\ .\ (F^{\prime})
\]

\emph{seien äquivalent, ihre Determinante $=D$, und die zweite gehe in die erste über, wenn man}

\[
x^{\prime}=\alpha x+\beta y,\quad y^{\prime}=\gamma x+\delta y
\]

\SourceLeaf{148}

\emph{setzt. Ferner werde die Zahl $M$ durch $F$ dargestellt, wenn man $x=m$, $y=n$ setzt, und daher durch $F^{\prime}$, wenn man}

\[
x^{\prime}=\alpha m+\beta n=m^{\prime},\quad y^{\prime}=\gamma m+\delta n=n^{\prime}
\]

\emph{setzt, und zwar so, dass $m$ zu $n$ und damit auch $m^{\prime}$ zu $n^{\prime}$ teilerfremd ist. Dann gehören beide Darstellungen entweder zu demselben Wert oder zu entgegengesetzten Werten des Ausdrucks $\surd D(\operatorname{mod.}M)$, je nachdem, ob die Transformation der Form $F^{\prime}$ in $F$ eigentlich oder uneigentlich ist.}

\emph{Beweis.} Man bestimme die Zahlen $\mu,\nu$ so, dass $\mu m+\nu n=1$ gilt, und setze

\[
\frac{\delta\mu-\gamma\nu}{\alpha\delta-\beta\gamma}=\mu^{\prime},\quad \frac{-\beta\mu+\alpha\nu}{\alpha\delta-\beta\gamma}=\nu^{\prime}
\]

Diese Zahlen sind wegen $\alpha\delta-\gamma\beta=\pm1$ ganzzahlig. Dann gilt

\[
\mu^{\prime}m^{\prime}+\nu^{\prime}n^{\prime}=1.\quad\text{(Siehe das Ende des vorigen Artikels.)}
\]

Ferner sei

\[
\begin{gathered}\mu(bm+cn)-\nu(am+bn)=V,\\\mu^{\prime}(b^{\prime}m^{\prime}+c^{\prime}n^{\prime})-\nu^{\prime}(a^{\prime}m^{\prime}+b^{\prime}n^{\prime})=V^{\prime}\end{gathered}
\]

Dann sind $V,V^{\prime}$ die Werte des Ausdrucks $\surd D(\operatorname{mod.}M)$, zu denen die erste und die zweite Darstellung gehören. Setzt man in $V^{\prime}$ für $\mu^{\prime},\nu^{\prime},m^{\prime},n^{\prime}$ ihre Werte und in $V$

\[
\begin{array}{lll}\text{für}&a,&a^{\prime}\alpha\alpha+2b^{\prime}\alpha\gamma+c^{\prime}\gamma\gamma\\\text{für}&b,&a^{\prime}a\beta+b^{\prime}(\alpha\delta+\beta\gamma)+c^{\prime}\gamma\delta\\\text{für}&c,&a^{\prime}\beta\beta+2b^{\prime}\beta\delta+c^{\prime}\delta\delta\end{array}
\]

ein, so erhält man nach Ausmultiplizieren $V=V^{\prime}(\alpha\delta-\beta\gamma).$

Also gilt entweder $V=V^{\prime}$ oder $V=-V^{\prime}$, je nachdem, ob $\alpha\delta-\beta\gamma=+1$ oder $=-1$ ist. \emph{Das heißt}, die Darstellungen gehören zu demselben Wert oder zu entgegengesetzten Werten des Ausdrucks $\surd D(\operatorname{mod.}M)$, je nachdem, ob die Transformation der Form $F^{\prime}$ in $F$ eigentlich oder uneigentlich ist. $\text{W.\,z.\,b.\,w.}$

Hat man also mehrere Darstellungen der Zahl $M$ durch die Form $(a,b,c)$ mit teilerfremden Werten der Unbestimmten $x,y$, die zu \emph{verschiedenen} Werten des Ausdrucks $\surd D(\operatorname{mod.}M)$ gehören, so gehören die entsprechenden Darstellungen durch die Form $(a^{\prime},b^{\prime},c^{\prime})$ jeweils zu denselben Werten. Gibt es keine Darstellung der Zahl $M$ durch eine Form, die zu einem bestimmten Wert gehört, so gibt es auch keine Darstellung zu diesem Wert durch eine dazu äquivalente Form.

\SourceLeaf{149}

\Article{168}

\textsc{Satz.} \emph{Wird die Zahl $M$ durch die Form $axx+2bxy+cyy$ dargestellt, indem man $x,y$ die teilerfremden Werte $m,n$ zuweist, und ist der Wert des Ausdrucks $\surd D(\operatorname{mod.}M)$, zu dem diese Darstellung gehört, gleich $N$, so sind die Formen $(a,b,c)$, $(M,N,\frac{NN-D}{M})$ eigentlich äquivalent.}

\emph{Beweis.} Aus Artikel $155$ folgt, dass sich ganze Zahlen $\mu,\nu$ finden lassen, sodass

\[
m\mu+n\nu=1,\quad \mu(bm+cn)-\nu(am+bn)=N
\]

gilt. Damit geht die Form $(a,b,c)$ durch die Substitution $x=mx^{\prime}-\nu y^{\prime}$, $y=nx^{\prime}+\mu y^{\prime}$, die offenbar eigentlich ist, in eine Form mit der Determinante $=$ $D(m\mu+n\nu)^2$, \emph{das heißt} $=D$, also in eine äquivalente Form über. Schreiben wir diese Form $=(M^{\prime},N^{\prime},\frac{N^{\prime}N^{\prime}-D}{M^{\prime}})$, so gilt

\[
\begin{gathered}M^{\prime}=amm+2bmn+cnn=M,\\N^{\prime}=-m\nu a+(m\mu-n\nu)b+n\mu c=N\end{gathered}
\]

\begingroup\rightskip=0pt plus 3em\relax
Die Form, in die $(a,b,c)$ durch jene Transformation übergeht, ist also $(M,N,\frac{NN-D}{M})$. $\text{W.\,z.\,b.\,w.}$
\par\endgroup

Aus den Gleichungen

\[
m\mu+n\nu=1,\quad \mu(mb+nc)-\nu(ma+nb)=N
\]

folgt außerdem

\[
\begin{gathered}\mu=\frac{nN+ma+nb}{amm+2bmn+cnn}=\frac{nN+ma+nb}{M},\\\nu=\frac{mb+nc-mN}{M}\end{gathered}
\]

Diese Zahlen sind daher ganzzahlig.

Ferner ist zu beachten, dass die Aussage nicht gilt, wenn $M=0$ ist. Dann wird nämlich der Term $\frac{NN-D}{M}$ unbestimmt\HistoricalNote{*)}{Wollen wir unsere Ausdrucksweise auch auf diesen Fall ausdehnen, so bedeutet die Aussage, $N$ sei ein Wert des Ausdrucks $\surd D(\operatorname{mod.}M)$ oder es gelte $NN\equiv D(\operatorname{mod.}M)$, dass $NN-D$ ein Vielfaches von $M$ und daher $=0$ ist.}.

\Article{169}

Gibt es mehrere Darstellungen der Zahl $M$ durch $(a,b,c)$, die zu demselben Wert des Ausdrucks $\surd D(\operatorname{mod.}M)$, $N$ gehören, wobei wir die Werte von $x,y$ stets als teilerfremd voraussetzen, so lassen sich daraus auch mehrere eigentliche Transformationen der Form $(a,b,c)..(F)$ in $(M.\ N,\frac{NN-D}{M})..(G)$ ableiten. Entsteht nämlich auch aus den Werten $x=m^{\prime}$, $y=n^{\prime}$ eine solche Darstellung, so geht $(F)$ auch durch die Substitution

\SourceLeaf{150}

\[
\begin{gathered}x=m^{\prime}x^{\prime}+\frac{m^{\prime}N-m^{\prime}b-n^{\prime}c}{M}y^{\prime},\\y=n^{\prime}x^{\prime}+\frac{n^{\prime}N+m^{\prime}a+n^{\prime}b}{M}y^{\prime}\end{gathered}
\]

in $(G)$ über. Umgekehrt ergibt jede eigentliche Transformation der Form $(F)$ in $(G)$ eine Darstellung der Zahl $M$ durch die Form $(F)$, die zum Wert $N$ gehört. Geht nämlich $(F)$ in $(G)$ über, indem man $x=mx^{\prime}-\nu y^{\prime}$, $y=nx^{\prime}+\mu y^{\prime}$ setzt, so wird $M$ durch $(F)$ dargestellt, wenn man $x=m$, $y=n$ setzt. Da hier $m\mu+n\nu=1$ gilt, ist der Wert des Ausdrucks $\surd D(\operatorname{mod.}M)$, zu dem die Darstellung gehört, gleich $\mu(bm+cn)-\nu(am+bn)$, \emph{das heißt} $N$. Aus mehreren verschiedenen eigentlichen Transformationen folgen ebenso viele verschiedene Darstellungen, die zu $N$ gehören\HistoricalNote{*)}{Nimmt man an, dass zwei verschiedene eigentliche Transformationen dieselbe Darstellung liefern, so müssen sie folgende Gestalt haben:
\[
\begin{aligned}
1)\quad &x=mx^{\prime}-\nu y^{\prime},\quad y=nx^{\prime}+\mu y^{\prime};\\
2)\quad &x=mx^{\prime}-\nu^{\prime}y^{\prime},\quad y=nx^{\prime}+\mu^{\prime}x^{\prime}.
\end{aligned}
\]
Aus den beiden Gleichungen
\[
\begin{gathered}
m\mu+n\nu=m\mu^{\prime}+n\nu^{\prime},\\
\mu(mb+nc)-\nu(ma+nb)=\mu^{\prime}(mb+nc)-\nu^{\prime}(ma+nb),
\end{gathered}
\]
folgt aber leicht, dass entweder $M=0$ oder $\mu=\mu^{\prime}$, $\nu=\nu^{\prime}$ gilt. Den Fall $M=0$ haben wir bereits ausgeschlossen.}. --- Kennt man alle eigentlichen Transformationen der Form $(F)$ in $(G)$, so ergeben sich daraus also leicht alle Darstellungen von $M$ durch $(F)$, die zum Wert $N$ gehören. Damit ist die Aufgabe, die Darstellungen einer gegebenen Zahl durch eine gegebene Form zu finden, bei denen die Unbestimmten teilerfremde Werte erhalten, auf die Aufgabe zurückgeführt, alle eigentlichen Transformationen jener Form in eine gegebene äquivalente Form zu finden.

Wenden wir nun das in Artikel $162$ Gezeigte darauf an, so folgt leicht: Ist eine Darstellung der Zahl $M$ durch die Form $(F)$, die zum Wert $N$ gehört, durch $x=\alpha$, $y=\gamma$ gegeben, so lautet die allgemeine Formel, die alle Darstellungen derselben Zahl durch die Form $(F)$, die zum Wert $N$ gehören, umfasst:

\[
x=\frac{\alpha t-(\alpha b+\gamma c)u}{m},\quad y=\frac{\gamma t+(\alpha a+\gamma b)u}{m}
\]

Dabei ist $m$ der größte gemeinsame Teiler der Zahlen $a,2b,c$, und $t,u$ durchlaufen alle Zahlen, die der Gleichung $tt-Duu=mm$ genügen.

\Needspace{14\baselineskip}
\Article{170}

\begingroup\rightskip=0pt plus 3em\relax
Ist die Form $(a,b,c)$ einer ambigen Form äquivalent und damit der Form $(M,N,\frac{NN-D}{M})$ sowohl eigentlich als auch uneigentlich oder sowohl der Form $(M,N,\frac{NN-D}{M})$ als auch der Form $(M,-N,\frac{NN-D}{M})$ eigentlich äquivalent, so gibt es Darstellungen der Zahl $M$ durch die Form \SourceLeaf{151}$(F)$, die sowohl zum Wert $N$ als auch zum Wert $-N$ gehören. Gibt es umgekehrt mehrere Darstellungen der Zahl $M$ durch dieselbe Form $(F)$, die zu \emph{entgegengesetzten} Werten des Ausdrucks $\surd D(\operatorname{mod.}M)$, $N,-N$ gehören, so ist die Form $(F)$ der Form $(G)$ sowohl eigentlich als auch uneigentlich äquivalent, und es lässt sich eine ambige Form angeben, der $(F)$ äquivalent ist.
\par\endgroup

Dies möge hier an allgemeinen Ergebnissen über Darstellungen genügen. Über Darstellungen, bei denen die Unbestimmten keine teilerfremden Werte haben, werden wir weiter unten sprechen. Hinsichtlich der anderen Eigenschaften müssen Formen mit negativer Determinante ganz anders behandelt werden als Formen mit positiver Determinante. Wir werden deshalb nun beide Arten getrennt betrachten und mit den ersten als den leichteren beginnen.

\clearpage
%% ---- begin sections/fifth_section_171_176.tex (inlined; the line after its last line continues the line that input it)
\begin{center}\emph{Formen mit negativer Determinante.}\end{center}

\Article{171}

\textsc{Aufgabe.}\quad \emph{Zu einer beliebigen Form $(a,b,a^{\prime})$ mit negativer Determinante $=-D$, wobei $D$ eine positive Zahl bezeichnet, eine eigentlich äquivalente Form $(A,B,C)$ finden, in der $A$ weder größer als $\surd\tfrac43D,$ $C$ noch kleiner als $2B$ ist.}

\emph{Lösung.}\quad Wir nehmen an, dass die gegebene Form nicht alle drei Bedingungen zugleich erfüllt; sonst müsste man keine andere Form suchen.\quad Sei $b^{\prime}$ der absolut kleinste Rest der Zahl $-b$ modulo $a^{\prime}$\HistoricalNote{*)}{Man beachte: Ist bei einer Form $(a,b,a^{\prime})$ der erste oder letzte Term $a$ oder $a^{\prime}$ $=0$, so ist ihre Determinante ein positives Quadrat. Das kann also im vorliegenden Fall nicht eintreten. --- Aus einem ähnlichen Grund können die äußeren Terme $a,a^{\prime}$ einer Form mit negativer Determinante keine entgegengesetzten Vorzeichen haben.}, und sei $a^{\prime\prime}=\frac{b^{\prime}b^{\prime}+D}{a^{\prime}}$. Dies ist eine ganze Zahl, weil $b^{\prime}b^{\prime}\equiv bb$, $b^{\prime}b^{\prime}+D\equiv bb+D\equiv aa^{\prime}\equiv$ $0(\operatorname{mod.}a^{\prime}).$\quad Ist nun $a^{\prime\prime}<a^{\prime}$, so sei wieder $b^{\prime\prime}$ der absolut kleinste Rest von $-b^{\prime}$ modulo $a^{\prime\prime}$ und $a^{\prime\prime\prime}=\frac{b^{\prime\prime}b^{\prime\prime}+D}{a^{\prime\prime}}$. Ist auch hier $a^{\prime\prime\prime}<a^{\prime\prime}$, so sei erneut $b^{\prime\prime\prime}$ der absolut kleinste Rest von $-b^{\prime\prime}$ modulo $a^{\prime\prime\prime}$ und $a^{\prime\prime\prime\prime}=\frac{b^{\prime\prime\prime}b^{\prime\prime\prime}+D}{a^{\prime\prime\prime}}$.\quad Man setzt dies fort, bis man in der Folge $a^{\prime},a^{\prime\prime}$, $a^{\prime\prime\prime},a^{\prime\prime\prime\prime}$ usw. einen Term $a^{m+1}$ erreicht, der nicht kleiner als sein Vorgänger $a^m$ ist. Das muss schließlich eintreten, da man sonst eine unendliche Folge ganzer Zahlen hätte, die immer weiter abnehmen.\quad Dann erfüllt die Form $(a^m,b^m,a^{m+1})$ alle Bedingungen.

\emph{Beweis.}\quad I.\quad In der Folge der Formen $(a,b,a^{\prime}),\ (a^{\prime},b^{\prime},a^{\prime\prime}),\ (a^{\prime\prime},b^{\prime\prime},a^{\prime\prime\prime})$ usw. ist jede ihrer Vorgängerin benachbart; die letzte ist also der ersten eigentlich äquivalent (Artikel $159$, $160).$
\SourceLeaf{152}
II. Da $b^m$ der absolut kleinste Rest von $-b^{m-1}$ modulo $a^m$ ist, ist er nicht größer als $\frac12 a^m$ (Artikel 4).

III. Da $a^m a^{m+1}=D+b^m b^m$ und $a^{m+1}$ nicht $<a^m$ ist, ist $a^m a^m$ nicht $>D+b^m b^m$. Da $b^m$ nicht $>\frac12 a^m$ ist, ist $a^m a^m$ nicht $>D+\frac14 a^m a^m$ und $\frac34 a^m a^m$ nicht $>D$; schließlich ist $a^m$ \emph{nicht} $>\BareRoot{\frac43 D}$.

\emph{Beispiel.} Die gegebene Form sei $(304,217,155)$, ihre Determinante $=-31$. Hier ergibt sich die Folge der Formen:
\[
(304,217,155),\ (155,-62,25),\ (25,12,7),\ (7,2,5),\ (5,-2,7).
\]
Die letzte ist die gesuchte. --- Ebenso findet man zur Form $(121,49,20)$ mit Determinante $=-19$ die äquivalenten Formen $(20,-9,5)$, $(5,-1,4)$, $(4,1,5)$; somit ist $(4,1,5)$ die gesuchte Form.

Solche Formen $(A,B,C)$ mit negativer Determinante, bei denen $A$ weder größer als $\BareRoot{\frac43 D},C$ noch kleiner als $2B$ ist, nennen wir \emph{reduzierte Formen}. Zu jeder Form mit negativer Determinante lässt sich also eine eigentlich äquivalente reduzierte Form finden.

\Needspace{8\baselineskip}
\Article{172}
\textsc{Aufgabe.} \emph{Die Bedingungen finden, unter denen zwei nicht identische reduzierte Formen mit derselben Determinante $-D$, $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$, eigentlich äquivalent sein können.}

\emph{Lösung.} Wir dürfen annehmen, dass $a^{\prime}$ nicht $>a$ ist und die Form $axx+2bxy+cyy$ in $a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}$ übergeht, und zwar durch die eigentliche Substitution $x=\alpha x^{\prime}+\varbeta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$. Dann gelten die Gleichungen
\[
\begin{aligned}
a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma&=a^{\prime}&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.}\quad&[1]\\
a\alpha\varbeta+b(\alpha\delta+\varbeta\gamma)+c\gamma\delta&=b^{\prime}&\quad\mathinner{.\,.\,.\,.\,.\,.\,.}\quad&[2]\\
\alpha\delta-\varbeta\gamma&=1&\quad\mathinner{.\,.\,.\,.\,.\,.\,.\,.\,.\,.\,.}\quad&[3]
\end{aligned}
\]
Aus [1] folgt $aa^{\prime}=(a\alpha+b\gamma)^2+D\gamma\gamma$; somit ist $aa^{\prime}$ positiv. Da $ac=D+bb$, $a^{\prime}c^{\prime}=D+b^{\prime}b^{\prime}$, sind auch $ac$, $a^{\prime}c^{\prime}$ positiv; also haben $a,a^{\prime},c,c^{\prime}$ alle dasselbe Vorzeichen. Aber sowohl $a$ als auch $a^{\prime}$ sind nicht $>\BareRoot{\frac43 D}$, also ist $aa^{\prime}$ nicht $>\BareRoot{\frac43 D}$. Umso weniger kann daher $D\gamma\gamma\ (=aa^{\prime}-(a\alpha+b\gamma)^2)$ größer als $\frac43 D$ sein. Somit ist $\gamma$ entweder $=0$ oder $=\pm1$.

I. Ist $\gamma=0$, so folgt aus [3] entweder $\alpha=1,\delta=1$ oder $\alpha=-1$, $\delta=-1$.
\SourceLeaf{153}
In beiden Fällen ergibt sich aus [1] $a^{\prime}=a$ und aus [2] $b^{\prime}-b=\pm\beta a$. Aber $b$ ist nicht $>\frac12 a$, und $b^{\prime}$ ist nicht $>\frac12 a^{\prime}$, also auch nicht $>\frac12 a$. Daher kann die Gleichung $b^{\prime}-b=\pm\beta a$ nur bestehen, wenn

\emph{entweder} $b=b^{\prime}$ gilt; daraus würde $c^{\prime}=\frac{b^{\prime}b^{\prime}+D}{a^{\prime}}=\frac{bb+D}{a}=c$ folgen, und die Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ wären entgegen der Voraussetzung identisch;

\emph{oder} $b=-b^{\prime}=\pm\frac12 a$ gilt. Auch in diesem Fall ist $c^{\prime}=c$, und die Form $(a^{\prime},b^{\prime},c^{\prime})$ ist $(a,-b,c)$, \emph{das heißt} die zur Form $(a,b,c)$ entgegengesetzte. Zugleich ist klar, dass diese Formen wegen $2b=\pm a$ ambig sind.

II. Ist $\gamma=\pm1$, so ergibt sich aus [1] $a\alpha\alpha+c-a^{\prime}=\pm2b\alpha$. Aber $c$ ist nicht kleiner als $a$, also auch nicht kleiner als $a^{\prime}$. Daher ist $a\alpha\alpha+c-a^{\prime}$ oder $2b\alpha$ sicher nicht kleiner als $a\alpha\alpha$. Da $2b$ nicht größer als $a$ ist, ist $\alpha$ nicht kleiner als $\alpha\alpha$; somit gilt notwendig entweder $\alpha=0$ oder $=\pm1$.

1) Ist $\alpha=0$, so folgt aus [1] $a^{\prime}=c$. Da $a$ weder größer als $c$ noch kleiner als $a^{\prime}$ ist, gilt notwendig $a^{\prime}=a=c$. Weiter ergibt sich aus [3] $\beta\gamma=-1$ und damit aus [2] $b+b^{\prime}=\pm\delta c=\pm\delta a$. Hieraus folgt wie in (I), dass

\emph{entweder} $b=b^{\prime}$ gilt; dann wären die Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ entgegen der Voraussetzung identisch;

\emph{oder} $b=-b^{\prime}$ gilt; dann sind die Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ entgegengesetzt.

2) Ist $\alpha=\pm1$, so folgt aus [1] $\pm2b=a+c-a^{\prime}$. Da nun $a$ nicht kleiner ist und auch $c<a^{\prime}$ nicht gilt, ist $2b$ nicht $<a$ und nicht $<c$. Aber $2b$ ist auch nicht $>a$ und nicht $>c$. Daher gilt notwendig $\pm2b=a=c$ und somit nach der Gleichung $\pm2b=a+c-a^{\prime}$ auch $=a^{\prime}$. Aus [2] ergibt sich also
\[
b^{\prime}=a(\alpha\beta+\gamma\delta)+b(\alpha\delta+\beta\gamma)
\]
oder wegen $\alpha\delta-\beta\gamma=1$
\[
b^{\prime}-b=a(\alpha\beta+\gamma\delta)+2b\beta\gamma=a(\alpha\beta+\gamma\delta\pm\beta\gamma)
\]
also notwendig, wie zuvor,

\emph{entweder} $b=b^{\prime}$, sodass die Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ entgegen der Voraussetzung identisch wären;

\emph{oder} $b=-b^{\prime}$, sodass jene Formen entgegengesetzt sind. Zugleich sind die Formen in diesem Fall wegen $a=\pm2b$ ambig.

Aus allem zusammen folgt, dass die Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ nur dann eigentlich äquivalent sein können, wenn sie entgegengesetzt und zugleich \emph{entweder} ambig sind \emph{oder} $a=c=a^{\prime}=c^{\prime}$ gilt.
\SourceLeaf{154}
Dass die Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ in diesen Fällen eigentlich äquivalent sind, hätte man auch leicht im Voraus sehen können. Denn entgegengesetzte Formen müssen uneigentlich und, wenn sie außerdem ambig sind, auch eigentlich äquivalent sein. Ist dagegen $a=c$, so ist die Form $(\frac{D+(a-b)^2}{a},a-b,a)$ der Form $(a,b,c)$ benachbart und damit äquivalent. Wegen $D+bb=ac=aa$ gilt aber $\frac{D+(a-b)^2}{a}=2a-2b$, und die Form $(2a-2b,a-b,a)$ ist ambig. Also ist $(a,b,c)$ auch ihrer entgegengesetzten Form eigentlich äquivalent.

Ebenso leicht lässt sich nun entscheiden, wann zwei reduzierte Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$, die nicht entgegengesetzt sind, uneigentlich äquivalent sein können. Sie sind nämlich uneigentlich äquivalent, wenn $(a,b,c)$, $(a^{\prime},-b^{\prime},c^{\prime})$, die nicht identisch sind, eigentlich äquivalent sind, und umgekehrt. Damit ist die Bedingung, unter der \emph{jene} uneigentlich äquivalent sind, dass sie identisch und außerdem entweder ambig sind oder $a=c$ gilt. --- Reduzierte Formen, die weder identisch noch entgegengesetzt sind, können weder eigentlich noch uneigentlich äquivalent sein.

\Needspace{8\baselineskip}
\Article{173}
\textsc{Aufgabe.} \emph{Für zwei gegebene Formen $F$ und $F^{\prime}$ mit derselben negativen Determinante feststellen, ob sie äquivalent sind.}

\emph{Lösung.} Man sucht zwei reduzierte Formen $f$, $f^{\prime}$, die den Formen $F$, $F^{\prime}$ jeweils eigentlich äquivalent sind. Sind die Formen $f$, $f^{\prime}$ eigentlich, uneigentlich oder auf beide Arten äquivalent, so gilt das auch für $F$, $F^{\prime}$. Sind dagegen $f$, $f^{\prime}$ auf keine Art äquivalent, so auch $F$, $F^{\prime}$ nicht.

Nach dem vorigen Artikel gibt es vier mögliche Fälle:

1) Sind $f$, $f^{\prime}$ weder identisch noch entgegengesetzt, so sind $F$, $F^{\prime}$ auf keine Art äquivalent.

2) Sind $f$, $f^{\prime}$ \emph{erstens} entweder identisch oder entgegengesetzt und \emph{zweitens} entweder ambig oder haben gleiche äußere Terme, so sind $F$, $F^{\prime}$ sowohl eigentlich als auch uneigentlich äquivalent.

3) Sind $f$, $f^{\prime}$ identisch, aber weder ambig noch mit gleichen äußeren Termen, so sind $F,F^{\prime}$ nur eigentlich äquivalent.

4) Sind $f$, $f^{\prime}$ entgegengesetzt, aber weder ambig noch mit gleichen äußeren Termen, so sind $F,F^{\prime}$ nur uneigentlich äquivalent.

\emph{Beispiel.} Zu den Formen $(41,35,30)$, $(7,18,47)$ mit Determinante $=-5$ findet man die äquivalenten reduzierten Formen $(1,0,5)$, $(2,1,3)$; also sind jene auf keine Art äquivalent. --- Zu den Formen $(23,38,63)$, $(15,20,27)$ ist dagegen dieselbe reduzierte
\SourceLeaf{155}
Form $(2,1,3)$ äquivalent. Da diese zugleich ambig ist, sind die Formen $(23,38,63)$, $(15,20,27)$ sowohl eigentlich als auch uneigentlich äquivalent. --- Zu den Formen $(37,53,78)$, $(53,73,102)$ sind die reduzierten Formen $(9,2,9)$, $(9,-2,9)$ äquivalent. Da diese entgegengesetzt sind und ihre äußeren Terme gleich sind, sind die gegebenen Formen sowohl eigentlich als auch uneigentlich äquivalent.

\Needspace{8\baselineskip}
\Article{174}
Die Anzahl aller reduzierten Formen mit einer gegebenen Determinante $-D$ ist immer endlich und im Verhältnis zur Zahl $D$ recht klein. Die Formen selbst lassen sich auf zwei Arten finden. Wir bezeichnen die reduzierten Formen der Determinante $-D$ allgemein mit $(a,b,c)$; es sind also alle Werte von $a,b,c$ zu bestimmen.

\emph{Erste Methode.} Für $a$ nimmt man alle positiven und negativen Zahlen, die nicht größer als $\surd{\frac43 D}$ sind und für die $-D$ ein quadratischer Rest ist. Für jedes $a$ setzt man $b$ der Reihe nach gleich allen Werten des Ausdrucks $\surd{-D}\ (\mathrm{mod.}\ a)$, die nicht größer als $\frac12 a$ sind, jeweils positiv und negativ genommen. Für $c$ setzt man bei jedem bestimmten Wertepaar von $a,b$ den Wert $=\frac{D+bb}{a}$. Entstehen dabei Formen, in denen $c<a$ gilt, so verwirft man sie; die übrigen sind offenbar reduziert.

\emph{Zweite Methode.} Für $b$ nimmt man alle positiven und negativen Zahlen, die nicht größer als $\frac12\surd{\frac43 D}$ oder $\surd{\frac13 D}$ sind. Für jedes $b$ zerlegt man $bb+D$ auf alle möglichen Arten in zwei Faktoren (auch unter Berücksichtigung verschiedener Vorzeichen), die beide nicht kleiner als $2b$ sind. Den einen Faktor, und zwar bei ungleichen Faktoren den kleineren, setzt man $=a$, den anderen $=c$. Da $a$ nicht $>\surd{\frac43 D}$ ist, sind alle so entstehenden Formen offenbar reduziert. --- Schließlich ist klar, dass jede reduzierte Form mit jeder der beiden Methoden gefunden wird.

\emph{Beispiel.} Sei $D=85$. Die Grenze für die Werte von $a$ ist hier $\surd{\frac{340}{3}}$, die zwischen $10$ und $11$ liegt. Die Zahlen zwischen $1$ und $10$ (einschließlich), für die $-85$ ein Rest ist, sind $1,2,5,10$. Daraus ergeben sich zwölf Formen:
\[
\begin{gathered}
(1,0,85),\ (2,1,43),\ (2,-1,43),\ (5,0,17),\\
(10,5,11),\ (10.\,-5,11);\ (-1,0,-85),\ (-2,1,-43),\\
(-2,-1,-43).\ (-5,0,-17),\ (-10,5,-11,\ (-10,-5,-11).
\end{gathered}
\]
Bei der anderen Methode ergibt sich als Grenze der Werte von $b$ die Zahl $\surd{\frac{85}{3}}$, die zwischen $5$ und $6$ liegt. Für $b=0$ entstehen die Formen
\SourceLeaf{156}
\[
(1,0,85),\ (-1,0,-85),\ (5,0,17),\ (-5,0,-17),
\]
und für $b=\pm1$ diese: $(2,\pm1,43)$, $(-2,\pm1,-43)$.

Für $b=\pm2$ gibt es keine, da sich $89$ nicht in zwei Faktoren zerlegen lässt, die beide nicht $<4$ sind. Dasselbe gilt für $\pm3$, $\pm4$. Schließlich ergeben sich für $b=\pm5$
\[
(10,\pm5,11),\ (-10,\pm5.\,-11).
\]

\Needspace{8\baselineskip}
\Article{175}
Verwirft man aus allen reduzierten Formen einer gegebenen Determinante von je zwei Formen, die zwar nicht identisch, aber eigentlich äquivalent sind, eine der beiden, so haben die verbleibenden Formen folgende bemerkenswerte Eigenschaft: Jede Form mit derselben Determinante ist einer von ihnen eigentlich äquivalent, und zwar nur einer einzigen (sonst wären einige von ihnen eigentlich äquivalent). Also \emph{lassen sich alle Formen mit derselben Determinante in ebenso viele Klassen einteilen, wie Formen übrig bleiben}, indem man die Formen, die derselben reduzierten Form eigentlich äquivalent sind, derselben Klasse zuordnet. So bleiben für $D=85$ die Formen
\[
\begin{gathered}
(1,0,85),\ (2,1,43),\ (5,0,17),\ (10,5,11),\\
(-1,0.\,-84),\ (-2,1,-43).\ (-5,0,-17),\ (-10,5,-11)
\end{gathered}
\]
übrig. Alle Formen mit Determinante $-85$ lassen sich also in acht Klassen einteilen, je nachdem, ob sie der ersten, der zweiten usw. Form eigentlich äquivalent sind. Offenbar sind Formen derselben Klasse eigentlich äquivalent, während Formen aus verschiedenen Klassen nicht eigentlich äquivalent sein können. Die Klassifikation der Formen werden wir weiter unten viel ausführlicher behandeln. Hier fügen wir nur eine Beobachtung hinzu. Wir haben oben schon gezeigt: Ist die Determinante der Form $(a,b,c)$ negativ $=-D$, so haben $a$ und $c$ dasselbe Vorzeichen (denn es gilt $ac=bb+D$, und dieser Wert ist positiv). Ebenso erkennt man leicht, dass bei äquivalenten Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ alle $a,c,a^{\prime},c^{\prime}$ dasselbe Vorzeichen haben. Geht nämlich die erste durch die Substitution $x=\alpha x^{\prime}+\varbeta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$ in die zweite über, so gilt $a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma=a^{\prime}$ und daher $aa^{\prime}=(a\alpha+b\varbeta)^2+D\gamma\gamma$, was sicher nicht negativ ist. Da aber $a$ nicht null sein kann und $a^{\prime}=0$ ausgeschlossen ist, ist $aa^{\prime}$ positiv, und damit haben $a,a^{\prime}$ dasselbe Vorzeichen.

Damit ist klar, dass die Formen mit positiven äußeren Termen von denen mit negativen äußeren Termen vollständig getrennt sind. Es reicht aus, von den reduzierten Formen nur die mit positiven äußeren Termen zu betrachten, denn
\SourceLeaf{157}
die übrigen sind gleich zahlreich und entstehen aus ihnen, indem man den äußeren Termen die entgegengesetzten Vorzeichen gibt. Dasselbe gilt für die Formen, die aus den reduzierten Formen zu verwerfen oder beizubehalten sind.

\Needspace{25\baselineskip}
\Article{176}
Hier steht nun für einige negative Determinanten eine Tabelle von Formen, nach denen sich alle übrigen Formen mit derselben Determinante in Klassen einteilen lassen. Nach der Bemerkung im vorigen Artikel geben wir nur die Hälfte an, nämlich die Formen mit positiven äußeren Termen.
\[
\begin{array}{r|l}
\multicolumn{1}{r}{D}&\\
1&(1,0,1).\\
2&(1,0,2).\\
3&(1,0,3),\ (2,1,2).\\
4&(1,0,4),\ (2,0,2).\\
5&(1,0,5),\ (2,1,3).\\
6&(1,0,6),\ (2,0,3).\\
7&(1,0,7),\ (2,1,4).\\
8&(1,0,8),\ (2,0,4),\ (3,1,3).\\
9&(1,0,9),\ (2,1,5),\ (3.\,0,3).\\
10&(1,0,10),\ (2,0,5).\\
11&(1,0,11),\ (2,1,6),\ (3,1,4),\ (3,-1,4).\\
12&(1,0,12),\ (2,0,6),\ (3,0,4),\ (4,2,4).
\end{array}
\]
Es wäre unnötig, diese Tabelle hier weiter fortzusetzen, da wir weiter unten zeigen werden, wie sie sich viel zweckmäßiger anordnen lässt.

Also ist jede Form mit Determinante $-1$ der Form $xx+yy$ eigentlich äquivalent, wenn ihre äußeren Terme positiv sind, oder der Form $-xx-yy$, wenn sie negativ sind; jede Form mit Determinante $-2$ und positiven äußeren Termen der Form $xx+2yy$ usw.; jede Form mit Determinante $-11$ und positiven äußeren Termen einer der Formen $xx+11yy$, $2xx+2xy+6yy$, $3xx+2xy+4yy$, $3xx-2xy+4yy$ usw.

\clearpage
%% ---- begin sections/fifth_section_177_181.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{177}
\textsc{Aufgabe.} \emph{Gegeben ist eine Folge von Formen, in der jede ihrer Vorgängerin nach rechts benachbart ist. Gesucht ist eine eigentliche Transformation der ersten Form in eine beliebige Form der Folge.}

\SourceLeaf{158}
\emph{Lösung.} Die Formen seien $(a,b,a^{\prime})=F$; $(a^{\prime},b^{\prime},a^{\prime\prime})=F^{\prime}$; $(a^{\prime\prime},b^{\prime\prime},a^{\prime\prime\prime})=F^{\prime\prime}$; $(a^{\prime\prime\prime},b^{\prime\prime\prime},a^{\prime\prime\prime\prime})=F^{\prime\prime\prime}$ usw. Wir bezeichnen $\frac{b+b^{\prime}}{a^{\prime}}$, $\frac{b^{\prime}+b^{\prime\prime}}{a^{\prime\prime}}$, $\frac{b^{\prime\prime}+b^{\prime\prime\prime}}{a^{\prime\prime\prime}}$ usw. jeweils mit $h^{\prime},h^{\prime\prime},h^{\prime\prime\prime}$ usw. Die Unbestimmten der Formen $F,F^{\prime},F^{\prime\prime}$ usw. seien $x,y$; $x^{\prime},y^{\prime}$; $x^{\prime\prime},y^{\prime\prime}$ usw. Wir nehmen an, dass $F$ übergeht
\[
\begin{array}{ll@{\qquad}l@{\qquad}l}
\text{in }F^{\prime}&\text{bei}&x=\alpha^{\prime}x^{\prime}+\beta^{\prime}y^{\prime},&y=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime}\\
F^{\prime\prime}&\ldots&x=\alpha^{\prime\prime}x^{\prime\prime}+\beta^{\prime\prime}y^{\prime\prime},&y=\gamma^{\prime\prime}x^{\prime\prime}+\delta^{\prime\prime}y^{\prime\prime}\\
F^{\prime\prime\prime}&\ldots&x=\alpha^{\prime\prime\prime}x^{\prime\prime\prime}+\beta^{\prime\prime\prime}y^{\prime\prime\prime},&y=\gamma^{\prime\prime\prime}x^{\prime\prime\prime}+\delta^{\prime\prime\prime}y^{\prime\prime\prime}\\
&&\text{usw.}&
\end{array}
\]
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{l@{\enspace}l@{\enspace}l}
\text{Da nun }F\text{ in }F^{\prime}\text{ übergeht bei}&x=-y^{\prime},&y=x^{\prime}+h^{\prime}y^{\prime}\\
\hfill F^{\prime}\text{ in }F^{\prime\prime}\text{ bei}&x^{\prime}=-y^{\prime\prime},&y^{\prime}=x^{\prime\prime}+h^{\prime\prime}y^{\prime\prime}\\
\hfill F^{\prime\prime}\text{ in }F^{\prime\prime\prime}\text{ bei}&x^{\prime\prime}=-y^{\prime\prime\prime},&y^{\prime\prime}=x^{\prime\prime\prime}+h^{\prime\prime\prime}y^{\prime\prime\prime}\text{ usw. (Artikel\ 160)}
\end{array}
\]
}
so ergibt sich leicht folgender Algorithmus (Artikel 159):
\[
\begin{array}{ll@{\qquad}ll}
\alpha^{\prime}=0&\beta^{\prime}=-1&\gamma^{\prime}=1&\delta^{\prime}=h^{\prime}\\
\alpha^{\prime\prime}=\beta^{\prime}&\beta^{\prime\prime}=h^{\prime\prime}\beta^{\prime}-\alpha^{\prime}&\gamma^{\prime\prime}=\delta^{\prime}&\delta^{\prime\prime}=h^{\prime\prime}\delta^{\prime}-\gamma^{\prime}\\
\alpha^{\prime\prime\prime}=\beta^{\prime\prime}&\beta^{\prime\prime\prime}=h^{\prime\prime\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}&\gamma^{\prime\prime\prime}=\delta^{\prime\prime}&\delta^{\prime\prime\prime}=h^{\prime\prime\prime}\delta^{\prime\prime}-\gamma^{\prime\prime}\\
\alpha^{\prime\prime\prime\prime}=\beta^{\prime\prime\prime}&\beta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\beta^{\prime\prime\prime}-\alpha^{\prime\prime\prime}&\gamma^{\prime\prime\prime\prime}=\delta^{\prime\prime\prime}&\delta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\delta^{\prime\prime\prime}-\gamma^{\prime\prime\prime}\\
&\text{usw.}&&
\end{array}
\]
oder
\[
\begin{array}{ll@{\qquad}ll}
\alpha^{\prime}=0&\beta^{\prime}=-1&\gamma^{\prime}=1&\delta^{\prime}=h^{\prime}\\
\alpha^{\prime\prime}=\beta^{\prime}&\beta^{\prime\prime}=h^{\prime\prime}\beta^{\prime}&\gamma^{\prime\prime}=\delta^{\prime}&\delta^{\prime\prime}=h^{\prime\prime}\delta^{\prime}-1\\
\alpha^{\prime\prime\prime}=\beta^{\prime\prime}&\beta^{\prime\prime\prime}=h^{\prime\prime\prime}\beta^{\prime\prime}-\beta^{\prime}&\gamma^{\prime\prime\prime}=\delta^{\prime\prime}&\delta^{\prime\prime\prime}=h^{\prime\prime\prime}\delta^{\prime\prime}-\delta^{\prime}\\
\alpha^{\prime\prime\prime\prime}=\beta^{\prime\prime\prime}&\beta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\beta^{\prime\prime\prime}-\beta^{\prime\prime}&\gamma^{\prime\prime\prime\prime}=\delta^{\prime\prime\prime}&\delta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\delta^{\prime\prime\prime}-\delta^{\prime\prime}\\
&\text{usw.}&&
\end{array}
\]

Dass alle diese Transformationen eigentlich sind, folgt ohne Mühe sowohl aus ihrer Konstruktion als auch aus Artikel 159.

Dieser sehr einfache und für die Rechnung praktische Algorithmus ist dem in Artikel 27 beschriebenen Algorithmus analog und lässt sich auch auf ihn zurückführen\HistoricalNote{*)}{In der Bezeichnung von Artikel 27 gilt nämlich $\beta^n=\pm[-h^{\prime\prime},h^{\prime\prime\prime},-h^{\prime\prime\prime\prime}\ldots\pm h^n]$, wobei für die jeweils zur Wahl stehenden Vorzeichen $-\,-$; $-\,+$; $+\,-$; $+\,+$ zu nehmen sind, je nachdem, ob $n$ die Form $4k+0$; $1$; $2$; $3$ hat, und
\[
\delta^n=\pm[h^{\prime},-h^{\prime\prime},h^{\prime\prime\prime}\ldotp\ldotp\ldotp\ldotp\ldotp\pm h^n]
\]
wobei die zur Wahl stehenden Vorzeichen $+\,-$; $+\,+$; $-\,-$; $-\,+$ sein müssen, je nachdem, ob $n$ die Form $4k+0$; $1$; $2$; $3$ hat. Um uns kurz zu halten, können wir dies hier nicht ausführlicher entwickeln; jeder kann es aber leicht selbst nachprüfen.}. Diese Lösung
\SourceLeaf{159}
ist nicht auf Formen mit negativer Determinante beschränkt, sondern gilt in allen Fällen, sofern keine der Zahlen $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ usw. $=0$ ist.

\Needspace{8\baselineskip}
\Article{178}
\textsc{Aufgabe.} \emph{Zu zwei gegebenen, eigentlich äquivalenten Formen $F$, $f$ mit derselben negativen Determinante eine eigentliche Transformation der einen in die andere finden.}

\emph{Lösung.} Wir nehmen an, dass die Form $F$ gleich $(A,B,A^{\prime})$ ist und man mit der Methode von Artikel 171 die Folge der Formen $(A^{\prime},B^{\prime},A^{\prime\prime})$, $(A^{\prime\prime},B^{\prime\prime},A^{\prime\prime\prime})$ usw. bis zu $(A^m,B^m,A^{m+1})$ gefunden hat, wobei die letzte Form reduziert ist. Ebenso sei $f$ gleich $(a,b,a^{\prime})$, und mit derselben Methode sei die Folge $(a^{\prime},b^{\prime},a^{\prime\prime})$, $(a^{\prime\prime},b^{\prime\prime},a^{\prime\prime\prime})$ bis zu $(a^n,b^n,a^{n+1})$ gefunden worden, wobei die letzte Form reduziert ist. Dann sind zwei Fälle möglich.

\begingroup\rightskip=0pt plus 3em\relax
I. Die Formen $(A^m,B^m,A^{m+1})$, $(a^n,b^n,a^{n+1})$ sind entweder identisch oder entgegengesetzt und zugleich ambig. Dann sind die Formen $(A^{m-1},B^{m-1},A^m)$, $(a^n,-b^{n-1},a^{n-1})$ benachbart (dabei bezeichnet $A^{m-1}$ den vorletzten Term der Folge $A,A^{\prime},A^{\prime\prime}\ldots A^m$, und $B^{m-1}$, $a^{n-1}$, $b^{n-1}$ haben entsprechende Bedeutungen). Denn $A^m=a^n$, $B^{m-1}\equiv-B^m\ (\mathrm{mod.}\ A^m)$, $b^{n-1}\equiv-b^n\ (\mathrm{mod.}\ a^n\text{ oder }A^m)$, also $B^{m-1}-b^{n-1}\equiv b^n-B^m$ und damit $\equiv0$, wenn die Formen $(A^m,B^m,A^{m+1})$, $(a^n,b^n,a^{n+1})$ identisch sind, und $\equiv2b^n$, also $\equiv0$, wenn sie entgegengesetzt und ambig sind. Somit ist in der Folge der Formen
\[
\begin{gathered}
(A,B,A^{\prime}),\ (A^{\prime},B^{\prime},A^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(A^{m-1},B^{m-1},A^m),\\
(a^n,-b^{n-1},a^{n-1}),\ (a^{n-1},-b^{n-2},a^{n-2})\ldots(a^{\prime},-b,a),\ (a,b,a^{\prime})
\end{gathered}
\]
jede Form ihrer Vorgängerin benachbart. Nach dem vorigen Artikel lässt sich also eine eigentliche Transformation der ersten Form $F$ in die letzte $f$ finden.
\par\endgroup

II. Die Formen $(A^m,B^m,A^{m+1})$, $(a^n,b^n,a^{n+1})$ sind nicht identisch, sondern entgegengesetzt, und zugleich gilt $A^m=A^{m+1}=a^n=a^{n+1}$. Dann besitzt die Folge der Formen
\[
\begin{gathered}
(A,B,A^{\prime}),\ (A^{\prime},B^{\prime},A^{\prime\prime})\ldotp\ldotp\ldotp\ldotp(A^m,B^m,A^{m+1}),\\
(a^n,-b^{n-1},a^{n-1}),\ (a^{n-1},-b^{n-2},a^{n-2})\ldotp\ldotp\ldotp\ldotp(a^{\prime},-b,a),\ (a,b,a^{\prime})
\end{gathered}
\]
dieselbe Eigenschaft. Denn $A^{m+1}=a^n$, und $B^m-b^{n-1}=-(b^n+b^{n-1})$ ist durch $a^n$ teilbar. Nach dem vorigen Artikel findet man also eine eigentliche Transformation der ersten Form $F$ in die letzte $f$.

\SourceLeaf{160}
\emph{Beispiel.} So ergibt sich für die Formen $(23.\,38,63)$, $(15,20,27)$ die Folge
\[
\begin{gathered}
(23,38,63).\ (63,25,10),\ (10,5,3),\ (3,1.\,2),\\
(2.\,-7,27),\ (27,-20,15),\ (15,20,27)
\end{gathered}
\]
und damit
\[
h^{\prime}=1,\quad h^{\prime\prime}=3,\quad h^{\prime\prime\prime}=2,\quad h^{\prime\prime\prime\prime}=-3,\quad h^{\prime\prime\prime\prime\prime}=-1,\quad h^{\prime\prime\prime\prime\prime\prime}=0.
\]
Daraus folgt diese Transformation der Form $23xx+76xy+63yy$ in $15tt+40tu+27uu$: $x=-13t-18u$, $y=8t+11u$.

\Needspace{12\baselineskip}
Aus dieser Lösung folgt ohne Mühe die Lösung der Aufgabe: \emph{Sind die Formen $F,f$ uneigentlich äquivalent, so soll eine uneigentliche Transformation der Form $F$ in $f$ gefunden werden.} Sei nämlich $f=att+2btu+a^{\prime}uu$. Dann ist die entgegengesetzte Form $app-2bpq+a^{\prime}qq$ der Form $F$ eigentlich äquivalent. Man sucht eine eigentliche Transformation der Form $F$ in jene, $x=\alpha p+\beta q$, $y=\gamma p+\delta q$. Offenbar geht dann $F$ in $f$ über, wenn man $x=\alpha t-\beta u$, $y=\gamma t-\delta u$ setzt, und diese Transformation ist uneigentlich.

Sind die Formen $F,f$ also sowohl eigentlich als auch uneigentlich äquivalent, so lässt sich sowohl eine eigentliche als auch eine uneigentliche Transformation finden.

\Needspace{8\baselineskip}
\Article{179}
\textsc{Aufgabe.} \emph{Sind die Formen $F$, $f$ äquivalent, so sollen alle Transformationen der Form $F$ in $f$ gefunden werden.}

\emph{Lösung.} Sind die Formen $F$, $f$ nur auf eine Art äquivalent, \emph{das heißt} nur eigentlich oder nur uneigentlich, so sucht man nach dem vorigen Artikel eine Transformation der Form $F$ in $f$. Offenbar kann es nur weitere Transformationen geben, die dieser gleichartig sind. Sind dagegen die Formen $F$, $f$ sowohl eigentlich als auch uneigentlich äquivalent, so sucht man zwei Transformationen, eine eigentliche und eine uneigentliche. Sei nun die Form $F=(A,B,C)$, ferner $BB-AC=-D$ und der größte gemeinsame Teiler der Zahlen $A,2B,C$ $=m$. Aus Artikel 162 folgt: Im ersten Fall lassen sich alle Transformationen der Form $F$ in $f$ aus einer Transformation herleiten; im zweiten Fall alle eigentlichen aus der eigentlichen und alle uneigentlichen aus der uneigentlichen, sofern man alle Lösungen der Gleichung $tt+Duu=mm$ kennt. Sind diese gefunden, ist die Aufgabe also gelöst.

Es gilt aber $D=AC-BB$, $4D=4AC-4BB$, also ist $\frac{4D}{mm}=4\frac{AC}{mm}-(\frac{2B}{m})^2$ eine ganze Zahl. Ist nun

1) $\frac{4D}{mm}>4$, so gilt $D>mm$. Daher muss in $tt+Duu=mm$ notwendig $u$ $=0$ sein, und $t$ kann nur die Werte $+m$ und $-m$ haben. Somit gilt:
\SourceLeaf{161}
Sind $F$, $f$ nur auf eine Art äquivalent, und ist eine Transformation
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
gegeben, so gibt es außer dieser, die aus $t=m$ entsteht (Artikel 162), und der folgenden
\[
x=-\alpha x^{\prime}-\beta y^{\prime},\quad y=-\gamma x^{\prime}-\delta y^{\prime}
\]
keine weiteren. Sind dagegen $F$, $f$ sowohl eigentlich als auch uneigentlich äquivalent, und hat man eine eigentliche Transformation
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
und eine uneigentliche
\[
x=\alpha^{\prime}x^{\prime}+\beta^{\prime}y^{\prime},\quad y=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime}
\]
so gibt es außer der ersten (aus $t=m$) und dieser
\[
x=-\alpha x^{\prime}-\beta y^{\prime},\ y=-\gamma x^{\prime}-\delta y^{\prime}\ (\text{aus }t=-m)
\]
keine weitere eigentliche; ebenso gibt es keine weitere uneigentliche außer
\[
\begin{gathered}
x=\alpha^{\prime}x^{\prime}+\beta^{\prime}y^{\prime},\quad y=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime};\\
\text{und }x=-\alpha^{\prime}x^{\prime}-\beta^{\prime}y^{\prime},\quad y^{\prime}=-\gamma^{\prime}x^{\prime}-\delta^{\prime}y^{\prime}
\end{gathered}
\]

2) Ist $\frac{4D}{mm}=4$ oder $D=mm$, so hat die Gleichung $tt+Duu=mm$ vier Lösungen $t,u;=m,0;\ -m,0;\ 0,1;\ 0,-1$. Sind also $F$, $f$ nur auf eine Art äquivalent, und ist eine Transformation
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
gegeben, so gibt es insgesamt \emph{vier} Transformationen,
\[
x=\pm\alpha x^{\prime}\pm\beta y^{\prime},\quad y=\pm\gamma x^{\prime}\pm\delta y^{\prime}
\]
\[
\begin{aligned}
x&=\mp\frac{\alpha B+\gamma C}{m}x^{\prime}\mp\frac{\beta B+\delta C}{m}y^{\prime},\\
y&=\pm\frac{\alpha A+\gamma B}{m}x^{\prime}\pm\frac{\beta A+\delta B}{m}y^{\prime}
\end{aligned}
\]

Sind dagegen $F$, $f$ auf zwei Arten äquivalent, oder gibt es neben der gegebenen Transformation eine weitere, ihr ungleichartige, so liefert auch diese vier Transformationen, die den ersten vier ungleichartig sind. Damit gibt es \emph{acht} Transformationen. --- Übrigens lässt sich leicht beweisen, dass in diesem Fall $F$, $f$ tatsächlich immer auf beide Arten äquivalent sind. Denn wegen $D=mm=AC-BB$ teilt $m$ auch $B$. Die Form $(\frac{A}{m},\frac{B}{m},\frac{C}{m})$ hat die Determinante $=-1$ und ist daher der Form $(1,0,1)$ oder dieser $(-1,0,-1)$ äquivalent.
\SourceLeaf{162}
Man sieht leicht, dass dieselbe Transformation, die $(\frac{A}{m},\frac{B}{m},\frac{C}{m})$ in $(\pm1,0,\pm1)$ überführt, die Form $(A,B,C)$ in $(\pm m,0,\pm m)$ überführt, die ambig ist. Da die Form $(A,B,C)$ einer ambigen Form äquivalent ist, ist sie also jeder Form, der sie äquivalent ist, sowohl eigentlich als auch uneigentlich äquivalent.

3) Ist $\frac{4D}{mm}=3$ oder $4D=3mm$, so ist $m$ gerade, und alle Lösungen der Gleichung $tt+Duu=mm$ sind die folgenden sechs:
\[
t,u;=m,0;\;-m,0;\;\tfrac12m,1;\;-\tfrac12m,-1;\;\tfrac12m,-1;\;-\tfrac12m,1
\]
Hat man also zwei ungleichartige Transformationen der Form $F$ in $f$,
\[
\begin{aligned}
x&=\alpha x^{\prime}+\beta y^{\prime},& y&=\gamma x^{\prime}+\delta y^{\prime}\\
x&=\alpha^{\prime}x^{\prime}+\beta^{\prime}y^{\prime},& y&=\gamma^{\prime}x^{\prime}+\delta^{\prime}y^{\prime}
\end{aligned}
\]
so erhält man zwölf Transformationen, nämlich sechs, die der ersten gleichartig sind,
\[
x=\pm\alpha x^{\prime}\pm\beta y^{\prime},\quad y=\pm\gamma x^{\prime}\pm\delta y^{\prime}
\]
\[
\begin{aligned}
x&=\pm(\tfrac12\alpha-\tfrac{\alpha B+\gamma C}{m})x^{\prime}\pm(\tfrac12\beta-\tfrac{\beta B+\delta C}{m})y^{\prime}\\
y&=\pm(\tfrac12\gamma+\tfrac{\alpha A+\gamma B}{m})x^{\prime}\pm(\tfrac12\delta+\tfrac{\beta A+\delta B}{m})y^{\prime}
\end{aligned}
\]
\[
\begin{aligned}
x&=\pm(\tfrac12\alpha+\tfrac{\alpha B+\gamma C}{m})x^{\prime}\pm(\tfrac12\beta+\tfrac{\beta B+\delta C}{m})y^{\prime}\\
y&=\pm(\tfrac12\gamma-\tfrac{\alpha A+\gamma B}{m})x^{\prime}\pm(\tfrac12\delta-\tfrac{\beta A+\delta B}{m})y^{\prime}
\end{aligned}
\]
und sechs, die der zweiten gleichartig sind. Diese entstehen aus den vorstehenden, indem man für $\alpha$, $\beta$, $\gamma$, $\delta$ die Werte $\alpha^{\prime}$, $\beta^{\prime}$, $\gamma^{\prime}$, $\delta^{\prime}$ setzt.

\Needspace{11\baselineskip}
Dass in diesem Fall $F,f$ immer auf beide Arten äquivalent sind, beweisen wir so: Die Form $(\frac{2A}{m},\frac{2B}{m},\frac{2C}{m})$ hat die Determinante $=-\frac{4D}{mm}=-3$ und ist deshalb (Artikel 176) entweder der Form $(\pm1,0,\pm3)$ oder dieser $(\pm2,\pm1,\pm2)$ äquivalent. Daraus erkennt man leicht, dass die Form $(A,B,C)$ entweder der Form $(\pm\tfrac12m,0,\pm\tfrac32m)$ oder dieser $(\pm m,\tfrac12m,\pm m)$\HistoricalNote{*)}{Man kann beweisen, dass die Form $(A,B,C)$ notwendig der zweiten äquivalent ist; das ist hier aber nicht nötig.} äquivalent ist. Beide sind ambig, also ist sie jeder äquivalenten Form auf beide Arten äquivalent.

4) Nimmt man $\frac{4D}{mm}=2$ an, so ergibt sich $(\frac{2B}{m})^2=4\frac{AC}{mm}-2$ und damit $\equiv2\ (\mathrm{mod.}\ 4)$.
\SourceLeaf{163}
Da aber kein Quadrat $\equiv2\ (\mathrm{mod.}\ 4)$ sein kann, ist dieser Fall unmöglich.

5) Nimmt man $\frac{4D}{mm}=1$ an, so ergibt sich $(\frac{2B}{m})^2=4\frac{AC}{mm}-1\equiv-1\ (\mathrm{mod.}\ 4)$. Da dies unmöglich ist, kann auch dieser Fall nicht eintreten.

Da außerdem $D$ weder $=0$ noch negativ ist, gibt es keine anderen als die aufgezählten Fälle.

\Needspace{8\baselineskip}
\Article{180}
\textsc{Aufgabe.} \textit{Alle Darstellungen einer gegebenen Zahl $M$ durch die Form $axx+2bxy+cyy\ldots F$ mit negativer Determinante $-D$ finden, in denen $x,y$ teilerfremde Werte annehmen.}

\textit{Lösung.} Aus Artikel 154 folgt, dass $M$ nur dann auf die verlangte Art dargestellt werden kann, wenn $-D$ ein quadratischer Rest von $M$ ist. Man bestimmt also zuerst alle verschiedenen (\textit{das heißt} inkongruenten) Werte des Ausdrucks $\surd-D\ (\mathrm{mod.}\ M)$. Diese seien $N,-N,N^{\prime},-N^{\prime},N^{\prime\prime},-N^{\prime\prime}$ usw. Um die Rechnung einfacher zu machen, kann man alle $N,N^{\prime}$ usw. so wählen, dass sie nicht $>\tfrac12M$ sind. Da jede Darstellung zu einem dieser Werte gehören muss, betrachten wir die Werte einzeln.

Sind die Formen $F,(M,N,\frac{D+NN}{M})$ nicht eigentlich äquivalent, so gibt es keine Darstellung von $M$, die zum Wert $N$ gehört (Artikel 168). Sind sie es dagegen, so sucht man eine eigentliche Transformation der Form $F$ in
\[
Mx^{\prime}x^{\prime}+2Nx^{\prime}y^{\prime}+\frac{D+NN}{M}y^{\prime}y^{\prime}
\]
und zwar sei diese
\[
x=\alpha x^{\prime}+\beta y^{\prime},\quad y=\gamma x^{\prime}+\delta y^{\prime}
\]
Dann ist $x=\alpha,y=\gamma$ eine Darstellung der Zahl $M$ durch $F$, die zu $N$ gehört. Sei der größte gemeinsame Teiler der Zahlen $A,2B,C,=m$; wir unterscheiden drei Fälle (voriger Artikel):

1) Ist $\frac{4D}{mm}>4$, so gibt es keine anderen Darstellungen, die zu $N$ gehören, als diese \textit{beiden}: $x=\alpha,y=\gamma$; $x=-\alpha,y=-\gamma$ (Artikel 169, 179).

2) Ist $\frac{4D}{mm}=4$, so gibt es \textit{vier} Darstellungen
\[
x=\pm\alpha,\quad y=\pm\gamma;\quad x=\mp\frac{\alpha B+\gamma C}{m},\quad y=\pm\frac{\alpha A+\gamma B}{m}
\]
3) Ist $\frac{4D}{mm}=3$, so gibt es \textit{sechs} Darstellungen
\SourceLeaf{164}
\[
\begin{aligned}
x&=\pm\alpha,&y&=\pm\gamma;\\
x&=\pm(\tfrac12\alpha-\tfrac{\alpha B+\gamma C}{m}),&y&=\pm(\tfrac12\gamma+\tfrac{\alpha A+\gamma B}{m})\\
x&=\pm(\tfrac12\alpha+\tfrac{\alpha B+\gamma C}{m}),&y&=\pm(\tfrac12\gamma-\tfrac{\alpha A+\gamma B}{m})
\end{aligned}
\]
Ebenso sind die Darstellungen zu bestimmen, die zu den Werten $-N.N^{\prime},-N^{\prime}$ usw. gehören.

\Needspace{8\baselineskip}
\Article{181}
Die Suche nach den Darstellungen der Zahl $M$ durch die Form $F$, bei denen $x,y$ keine teilerfremden Werte haben, lässt sich leicht auf den schon betrachteten Fall zurückführen. Eine solche Darstellung entstehe durch $x=\mu e,y=\mu f$, wobei $\mu$ der größte gemeinsame Teiler von $\mu e,\mu f$ ist, das heißt $e,f$ teilerfremd sind. Dann gilt $M=\mu\mu(Aee+2Bef+Cff)$, also ist die Zahl durch $\mu\mu$ teilbar. Die Substitution $x=e,y=f$ stellt dagegen die Zahl $\frac{M}{\mu\mu}$ durch die Form $F$ dar, wobei $x,y$ teilerfremde Werte haben. Ist also $M$ durch kein Quadrat außer 1 teilbar, \textit{zum Beispiel}, wenn es eine Primzahl ist, so gibt es keine solchen Darstellungen von $M$. Hat dagegen $M$ quadratische Teiler, so seien diese $\mu\mu,\nu\nu,\pi\pi$ usw. Man sucht zuerst alle Darstellungen der Zahl $\frac{M}{\mu\mu}$ durch die Form $(A,B,C)$, bei denen $x,y$ teilerfremde Werte haben. Multipliziert man diese Werte mit $\mu$, so erhält man alle Darstellungen von $M$, bei denen der größte gemeinsame Teiler der Zahlen $x,y$ gleich $\mu$ ist. Ebenso liefern alle Darstellungen von $\frac{M}{\nu\nu}$, bei denen die Werte von $x,y$ teilerfremd sind, alle Darstellungen von $M$, bei denen der größte gemeinsame Teiler der Werte von $x,y$ gleich $\nu$ ist, usw.

Damit ist klar, dass sich mit den vorigen Regeln alle Darstellungen einer gegebenen Zahl durch eine gegebene Form mit negativer Determinante finden lassen.

\clearpage
%% ---- begin sections/fifth_section_182.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}
\textit{Besondere Anwendungen auf die Zerlegung von Zahlen in zwei Quadrate, in ein Quadrat und das Doppelte eines Quadrats, in ein Quadrat und das Dreifache eines Quadrats.}
\end{center}

\Needspace{8\baselineskip}
\Article{182}
Wir wenden uns einigen besonderen Fällen zu, sowohl wegen ihrer bemerkenswerten Eleganz als auch wegen der anhaltenden Arbeit, die der berühmte Euler ihnen gewidmet hat. Dadurch haben sie gewissermaßen klassischen Rang erlangt.

I. Durch die Form $xx+yy$ lässt sich eine Zahl nur dann so darstellen, dass $x$ zu $y$ teilerfremd ist (oder in
\SourceLeaf{165}
zwei teilerfremde Quadrate zerlegen), wenn $-1$ ein quadratischer Rest dieser Zahl ist. Umgekehrt ist dies bei allen solchen Zahlen möglich, wenn man sie positiv nimmt. Sei $M$ eine solche Zahl, und seien alle Werte des Ausdrucks $\surd-1\ (\mathrm{mod.}\ M)$ die folgenden: $N,-N,N^{\prime},-N^{\prime},N^{\prime\prime},-N^{\prime\prime}$ usw. Dann ist nach Artikel 176 die Form $(M,N,\frac{NN+1}{M})$ der Form $(1,0,1)$ eigentlich äquivalent. Eine eigentliche Transformation der zweiten in die erste sei $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$. Dann sind die Darstellungen der Zahl $M$ durch die Form $xx+yy$, die zu $N$ gehören, diese vier\HistoricalNote{*)}{Dieser Fall ist nämlich offenbar unter (2) von Artikel {180} enthalten.}: $x=\pm\alpha,y=\pm\gamma$; $x=\mp\gamma,y=\pm\alpha$.

Da die Form $(1,0,1)$ ambig ist, ist offenbar auch die Form $(M,-N,\frac{NN+1}{M})$ ihr eigentlich äquivalent, und die erste geht eigentlich in die zweite über, wenn man $x=\alpha x^{\prime}-\beta y^{\prime}$, $y=-\gamma x^{\prime}+\delta y^{\prime}$ setzt. Daraus ergeben sich vier Darstellungen von $M$, die zu $-N$ gehören: $x=\pm\alpha,y=\mp\gamma$; $x=\pm\gamma,y=\pm\alpha$. Es gibt also acht Darstellungen von $M$, von denen die eine Hälfte zu $N$, die andere zu $-N$ gehört. Sie alle ergeben aber nur \textit{eine} Zerlegung der Zahl $M$ in zwei Quadrate, $M=\alpha\alpha+\gamma\gamma$, wenn wir nur die Quadrate selbst betrachten, ohne ihre Reihenfolge oder die Vorzeichen ihrer Wurzeln zu berücksichtigen.

Gibt es also keine anderen Werte des Ausdrucks $\surd-1\ (\mathrm{mod.}\ M)$ als $N$ und $-N$, was \textit{zum Beispiel} eintritt, wenn $M$ eine Primzahl ist, so lässt sich $M$ nur auf eine Art in zwei teilerfremde Quadrate zerlegen. Da nun $-1$ ein quadratischer Rest jeder Primzahl der Form $4n+1$ ist (Artikel 108) und sich eine Primzahl offenbar nicht in zwei Quadrate zerlegen lässt, die nicht teilerfremd sind, haben wir den Satz:

\textit{Jede Primzahl der Form $4n+1$ lässt sich in zwei Quadrate zerlegen, und zwar nur auf eine Art.}
\[
\begin{gathered}
1=0+1,\quad5=1+4,\quad13=4+9,\quad17=1+16,\\
29=4+25,\quad37=1+36,\quad41=16+25,\quad53=4+49,\\
61=25+36,\quad73=9+64,\quad89=25+64,\quad97=16+81\quad\text{usw.}
\end{gathered}
\]
Diesen sehr eleganten Satz kannte schon Fermat, doch bewies ihn zuerst der berühmte Euler, \textit{Comm. nov. Petr. Bd.}\ V, \textit{für die Jahre} 1754, 1755, \textit{S.}\ 3 ff. In \textit{Bd.}\ IV steht eine Abhandlung zum selben Thema, \textit{S.}\ 3 ff.; damals hatte er die Sache aber noch nicht vollständig abgeschlossen. Siehe besonders Artikel 27.

\SourceLeaf{166}
Lässt sich also eine Zahl der Form $4n+1$ entweder auf mehrere Arten oder gar nicht in zwei Quadrate zerlegen, so ist sie sicher keine Primzahl.

Hat umgekehrt der Ausdruck $\surd-1\ (\mathrm{mod.}\ M)$ außer $N$ und $-N$ noch andere Werte, so gibt es weitere Darstellungen von $M$, die zu diesen gehören. In diesem Fall lässt sich also $M$ auf mehrere Arten in zwei Quadrate zerlegen, \textit{zum Beispiel} $65=1+64=16+49$, $221=25+196=100+121$.

Die übrigen Darstellungen, bei denen $x,y$ keine teilerfremden Werte haben, lassen sich mit unserer allgemeinen Methode leicht finden. Wir bemerken nur: Enthält eine Zahl Faktoren der Form $4n+3$, die sich durch keine Division durch ein Quadrat entfernen lassen (was eintritt, wenn einer oder mehrere dieser Faktoren mit \textit{ungeradem Exponenten} vorkommen), so lässt sie sich auf keine Art in zwei Quadrate zerlegen\HistoricalNote{*)}{Ist die Zahl $M=2^{\mu}Sa^{\alpha}b^{\beta}c^{{\gamma}}\ldots$, wobei $a,b,c$ usw. verschiedene Primzahlen der Form $4n+1$ sind und $S$ das Produkt aller Primfaktoren von $M$ der Form $4n+3$ ist (jede positive Zahl lässt sich in diese Form bringen, indem man $\mu=0$ setzt, wenn $M$ ungerade ist, und $S=1$, wenn $M$ keine Faktoren der Form $4n+3$ enthält), so lässt sich $M$ auf \textit{keine Art} in zwei Quadrate zerlegen, wenn $S$ kein Quadrat ist. Ist dagegen $S$ ein Quadrat, so gibt es $\tfrac12(\alpha+1)(\beta+1)(\gamma+1)$ usw. Zerlegungen von $M$, wenn mindestens eine der Zahlen $\alpha,\beta,\gamma$ usw. ungerade ist, oder $\tfrac12(\alpha+1)(\beta+1)(\gamma+1)\text{ usw.}+\tfrac12$, wenn alle $\alpha,\beta,\gamma$ usw. gerade sind (wobei nur die Quadrate selbst betrachtet werden). Wer mit kombinatorischen Rechnungen etwas vertraut ist, kann den Beweis dieses Satzes ohne große Mühe aus unserer allgemeinen Theorie herleiten. Wir können uns hier bei ihm ebenso wenig wie bei anderen \textit{besonderen Fällen} aufhalten. Vergleiche Artikel 105.}.

II. Durch die Form $xx+2yy$ lässt sich keine Zahl, für die $-2$ ein Nichtrest ist, so darstellen, dass $x$ zu $y$ teilerfremd ist; bei allen übrigen ist dies möglich. Sei $-2$ ein Rest der Zahl $M$ und $N$ ein Wert des Ausdrucks $\surd-2\ (\mathrm{mod.}\ M)$. Dann sind nach Artikel 176 die Formen $(1,0,2)$, $(M,N,\frac{NN+2}{M})$ eigentlich äquivalent. Die erste gehe durch $x=\alpha x^{\prime}+\beta y^{\prime}$, $y=\gamma x^{\prime}+\delta y^{\prime}$ eigentlich in die zweite über. Dann ist $x=\alpha,y=\gamma$ eine Darstellung der Zahl $M$, die zu $N$ gehört. Außer dieser und $x=-\alpha,y=-\gamma$ gehören keine weiteren zu $N$ (Artikel 180).

Wie oben erkennt man, dass die Darstellungen $x=\pm\alpha,y=\mp\gamma$ zum Wert $-N$ gehören. Alle vier Darstellungen ergeben nur eine Zerlegung von $M$ in ein Quadrat und das Doppelte eines Quadrats. Gibt es außer $N$ und $-N$ keine weiteren Werte des Ausdrucks $\surd-2\ (\mathrm{mod.}\ M)$, so gibt es keine weiteren Zerlegungen. Mit den Aussagen von Artikel 116 folgt daraus leicht der Satz:

\SourceLeaf{167}
\textit{Jede Primzahl der Form $8n+1$ oder $8n+3$ lässt sich in ein Quadrat und das Doppelte eines Quadrats zerlegen, und zwar nur auf eine Art.}
\[
\begin{gathered}
1=1+0,\quad3=1+2,\quad11=9+2,\quad17=9+8,\\
19=1+18,\quad41=9+32.\quad43=25+18,\quad59=9+50,\\
67=49+18,\quad73=1+72,\quad83=81+2,\\
89=81+8,\quad97=25+72\quad\text{usw.}
\end{gathered}
\]
Auch diesen Satz kannte Fermat, wie mehrere ähnliche; den ersten Beweis gab aber der berühmte La Grange, \textit{Suite des recherches d'Arithmétique}, Nouv. Mém. de l'Ac. de Berlin 1775, S. 323 ff. Vieles zum selben Thema hatte bereits der berühmte Euler geklärt, \textit{Specimen de usu observationum in mathesi pura}, Comm. nov. Petr. Bd. VI, S. 185 ff. Ein vollständiger Beweis des Satzes entzog sich aber immer seinen Bemühungen, S. 220. Vergleiche auch die Abhandlung in Bd. VIII (für die Jahre 1760, 1761), \textit{Supplementum quorundam theorematum arithmeticorum}, gegen Ende.

III. Mit einer ähnlichen Methode beweist man, dass sich jede Zahl, für die $-3$ ein quadratischer Rest ist, entweder durch die Form $xx+3yy$ oder durch diese $2xx+2xy+2yy$ darstellen lässt, und zwar so, dass der Wert von $x$ zum Wert von $y$ teilerfremd ist. Da nun $-3$ ein Rest aller Primzahlen der Form $3n+1$ ist (Artikel 119) und die Form $2xx+2xy+2yy$ offenbar nur \textit{gerade} Zahlen darstellen kann, ergibt sich wie oben der Satz:

\textit{Jede Primzahl der Form $3n+1$ lässt sich in ein Quadrat und das Dreifache eines Quadrats zerlegen, und zwar nur auf eine Art.}
\[
\begin{gathered}
1=1+0,\quad7=4+3,\quad13=1+12,\quad19=16+3,\\
31=4+27,\quad37=25+12,\quad43=16+27,\quad61=49+12,\\
67=64+3,\quad73=25+48\quad\text{usw.}
\end{gathered}
\]
Den Beweis dieses Satzes gab zuerst der berühmte Euler in der eben angeführten Abhandlung, \textit{Comm. nov. Petr. Bd.}\ VIII, \textit{S.}\ 105 ff.

Ebenso könnten wir weitergehen und \textit{zum Beispiel} zeigen, dass sich jede Primzahl der Form $20n+1$, $20n+3$, $20n+7$ oder $20n+9$ (für die nämlich $-5$ ein Rest ist) durch eine der Formen $xx+5yy$, $2xx+2xy+3yy$ darstellen lässt: die Primzahlen der Formen $20n+1$ und $20n+9$ durch die erste, die Primzahlen der Formen $20n+3,20n+7$ durch die zweite. Ebenso lässt sich das Doppelte der Primzahlen der Formen $20n+1,20n+9$ durch die Form $2xx+2xy+3yy$ und das Doppelte der Primzahlen der Formen $20n+3,20n+7$ durch die Form $xx+5yy$ darstellen. Doch kann jeder diese Aussage und unendlich viele weitere besondere Aussagen selbst aus den vorigen Ergebnissen und dem herleiten, was wir weiter unten
\SourceLeaf{168}
behandeln werden. --- Wir gehen also zu den \textit{Formen mit positiver Determinante} über. Da ihre Art ganz verschieden ist, je nachdem, ob die Determinante ein Quadrat ist oder nicht, schließen wir die Formen mit quadratischer Determinante zunächst aus und werden sie später gesondert betrachten.

\clearpage
%% ---- begin sections/fifth_section_183_184.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}
\textit{Formen mit positiver nichtquadratischer Determinante.}
\end{center}

\Needspace{8\baselineskip}
\Article{183}
\textsc{Aufgabe.} \textit{Zu einer beliebigen Form $(a,b,a^{\prime})$ mit positiver nichtquadratischer Determinante $=D$ eine eigentlich äquivalente Form $(A,B,C)$ finden, in der $B$ positiv und $<\surd D$ ist, während $A$, falls positiv, oder $-A$, falls $A$ negativ ist, zwischen $\surd D+B$ und $\surd D-B$ liegt.}

\textit{Lösung.} Wir nehmen an, dass die gegebene Form noch nicht beide Bedingungen erfüllt; sonst müsste man keine andere Form suchen. Außerdem bemerken wir, dass bei einer Form mit \textit{nichtquadratischer} Determinante der erste oder letzte Term nicht $=0$ sein kann (Artikel 171, Anmerkung). Sei $b^{\prime}\equiv-b\ (\mathrm{mod.}\ a^{\prime})$, und zwar zwischen den Grenzen $\surd D$ und $\surd D\mp a^{\prime}$ gelegen (mit dem oberen Vorzeichen, wenn $a^{\prime}$ positiv ist, und dem unteren, wenn es negativ ist). Dass dies möglich ist, beweist man leicht wie in Artikel 3. Man setzt $\frac{b^{\prime}b^{\prime}-D}{a^{\prime}}=a^{\prime\prime}$, was eine ganze Zahl ist, weil $b^{\prime}b^{\prime}-D\equiv bb-D\equiv aa^{\prime}\equiv0\ (\mathrm{mod.}\ a^{\prime})$. Ist nun $a^{\prime\prime}<a^{\prime}$, so sei wieder $b^{\prime\prime}\equiv-b^{\prime}\ (\mathrm{mod.}\ a^{\prime\prime})$, und zwar zwischen $\surd D$ und $\surd D\mp a^{\prime\prime}$ gelegen (je nachdem, ob $a^{\prime\prime}$ positiv oder negativ ist), und $\frac{b^{\prime\prime}b^{\prime\prime}-D}{{a^{\prime\prime}}}=a^{\prime\prime\prime}$. Ist erneut $a^{\prime\prime\prime}<a^{\prime\prime}$, so sei wiederum $b^{\prime\prime\prime}\equiv-b^{\prime\prime}\ (\mathrm{mod.}\ a^{\prime\prime\prime})$, zwischen $\surd D$ und $\surd D\mp a^{\prime\prime\prime}$ gelegen, und $\frac{b^{\prime\prime\prime}b^{\prime\prime\prime}-D}{a^{\prime\prime\prime}}=a^{\prime\prime\prime\prime}$. Man setzt dies fort, bis die Folge $a^{\prime},a^{\prime\prime},a^{\prime\prime\prime},a^{\prime\prime\prime\prime}$ usw. einen Term $a^{m+1}$ erreicht, der nicht kleiner als sein Vorgänger $a^m$ ist. Das muss schließlich eintreten, da man sonst eine unendliche Folge ganzer Zahlen hätte, die immer weiter abnehmen. Setzt man dann $a^m=A$, $b^m=B$, $a^{m+1}=C$, so erfüllt die Form $(A,B,C)$ alle Bedingungen.

\textit{Beweis.} I. In der Folge der Formen $(a,b,a^{\prime})$, $(a^{\prime},b^{\prime},a^{\prime\prime})$, $(a^{\prime\prime},b^{\prime\prime},a^{\prime\prime\prime})$ usw. ist jede ihrer Vorgängerin benachbart. Die letzte $(A,B,C)$ ist also der ersten $(a,b,a^{\prime})$ eigentlich äquivalent.

II. Da $B$ zwischen $\surd D$ und $\surd D\mp A$ liegt (stets mit dem oberen Vorzeichen, wenn $A$ positiv ist, und dem unteren, wenn $A$ negativ ist), sind bei der Setzung $\surd D-B=p$, $B-(\surd D\mp A)=q$ die Zahlen $p,q$ offenbar positiv. Man bestätigt leicht $qq+2pq+2p\surd D=D+AA-BB$; also ist $D+AA-BB$ eine positive Zahl, die wir $=r$ setzen. Wegen $D=BB-AC$
\SourceLeaf{169}
ergibt sich $r=AA-AC$, also ist $AA-AC$ positiv. Da aber nach Voraussetzung $A$ nicht größer als $C$ ist, kann dies offenbar nur eintreten, wenn $AC$ negativ ist, also die Vorzeichen von $A,C$ entgegengesetzt sind. Daraus folgt $BB=D+AC<D$ und somit $B<\surd D$.

III. Da ferner $-AC=D-BB$ gilt, folgt $AC<D$ und daher (weil $A$ nicht $>C$ ist) $A<\surd D$. Also ist $\surd D\mp A$ positiv und damit auch $B$, das zwischen den Grenzen $\surd D$ und $\surd D\mp A$ liegt.

IV. Umso mehr ist dann $\surd D+B\mp A$ positiv. Da $\surd D-B\mp A=-q$ negativ ist, liegt $\pm A$ zwischen $\surd D+B$ und $\surd D-B$. \textit{W.\,z.\,b.\,w.}

\textit{Beispiel.} Die gegebene Form sei $(67,97,140)$, ihre Determinante $=29$. Hier findet man die Folge der Formen $(67,97,140)$, $(140,-97,67)$, $(67,-37,20)$, $(20,-3,-1)$, $(-1,5,4)$. Die letzte ist die gesuchte.

\Needspace{9\baselineskip}
Solche Formen $(A,B,C)$ mit positiver nichtquadratischer Determinante $D$, bei denen $A$, positiv genommen, zwischen $\surd D+B$ und $\surd D-B$ liegt, während $B$ positiv und $<\surd D$ ist, nennen wir \textit{reduzierte Formen}. Die reduzierten Formen mit positiver nichtquadratischer Determinante unterscheiden sich also etwas von den reduzierten Formen mit negativer Determinante. Wegen der großen Analogie zwischen beiden wollten wir aber keine verschiedenen Namen einführen.

\Needspace{8\baselineskip}
\Article{184}
Könnte man die Äquivalenz zweier \textit{reduzierter} Formen mit positiver Determinante ebenso leicht erkennen wie bei Formen mit negativer Determinante (Artikel 172), so ließe sich ohne Mühe entscheiden, ob zwei \textit{beliebige} Formen mit derselben positiven Determinante äquivalent sind. Hier ist die Lage aber ganz anders: Sehr viele reduzierte Formen können zueinander äquivalent sein. Bevor wir diese Aufgabe angehen, müssen wir die Natur der reduzierten Formen genauer untersuchen (mit positiver nichtquadratischer Determinante, was hier immer mitgemeint ist).

1) Ist $(a,b,c)$ eine reduzierte Form, so haben $a$ und $c$ entgegengesetzte Vorzeichen. Setzt man nämlich die Determinante der Form $=D$, so gilt $ac=bb-D$, was wegen $b<\surd D$ negativ ist.

2) Die Zahl $c$ liegt ebenso wie $a$, positiv genommen, zwischen $\surd D+b$ und $\surd D-b$. Denn $-c=\frac{D-bb}{a}$; also liegt $c$, wenn man vom Vorzeichen absieht, zwischen $\frac{D-bb}{\surd D+b}$ und $\frac{D-bb}{\surd D-b}$, \textit{das heißt} zwischen $\surd D-b$ und $\surd D+b$.

3) Damit ist klar, dass auch $(c,b,a)$ eine reduzierte Form ist.

\SourceLeaf{170}
4) Sowohl $a$ als auch $c$ sind $<2\surd D$. Beide sind nämlich $<\surd D+b$ und damit umso mehr $<2\surd D$.

5) Die Zahl $b$ liegt zwischen $\surd D$ und $\surd D\mp a$ (mit dem oberen Vorzeichen, wenn $a$ positiv ist, und dem unteren, wenn es negativ ist). Da nämlich $\pm a$ zwischen $\surd D+b$ und $\surd D-b$ liegt, ist $\pm a-(\surd D-b)$ oder $b-(\surd D\mp a)$ positiv; $b-\surd D$ dagegen ist negativ. Also liegt $b$ zwischen $\surd D$ und $\surd D\mp a$. --- Genau auf dieselbe Art beweist man, dass $b$ zwischen $\surd D$ und $\surd D\mp c$ liegt (je nachdem, ob $c$ positiv oder negativ ist).

6) \textit{Jede reduzierte Form $(a,b,c)$ hat auf jeder Seite genau eine reduzierte Nachbarform.}

Man setzt $a^{\prime}=c$, $b^{\prime}\equiv-b\ (\mathrm{mod.}\ a^{\prime})$, zwischen $\surd D$ und $\surd D\mp a^{\prime}$ gelegen\HistoricalNote{*)}{Wo Vorzeichen zur Wahl stehen, gilt stets das obere, wenn $a^{\prime}$ positiv ist, und das untere, wenn $a^{\prime}$ negativ ist.}, und $c^{\prime}=\frac{b^{\prime}b^{\prime}-D}{a^{\prime}}$. Dann ist die Form $(a^{\prime},b^{\prime},c^{\prime})$ der Form $(a,b,c)$ nach rechts benachbart. Zugleich ist klar, dass eine reduzierte Form, die der Form $(a,b,c)$ nach rechts benachbart ist, keine andere als $(a^{\prime},b^{\prime},c^{\prime})$ sein kann. Dass sie tatsächlich reduziert ist, beweisen wir so:

A) Setzt man
\[
\surd D+b\mp a^{\prime}=p,\quad\pm a^{\prime}-(\surd D-b)=q,\quad\surd D-b=r
\]
so sind diese $p,q,r$ nach (2) oben und nach der Definition einer reduzierten Form positiv. Weiter setzt man
\[
b^{\prime}-(\surd D\mp a)=q^{\prime},\quad\surd D-b^{\prime}=r^{\prime}
\]
\Needspace{10\baselineskip}
Dann sind $q^{\prime},r^{\prime}$ positiv, weil $b^{\prime}$ zwischen $\surd D$ und $\surd D\mp a^{\prime}$ liegt. Schließlich sei $b+b^{\prime}=\pm ma$; dann ist $m$ eine ganze Zahl. Offenbar gilt $p+q^{\prime}=b+b^{\prime}$, also ist $b+b^{\prime}$ oder $\pm ma^{\prime}$ positiv und damit auch $m$. Daraus folgt, dass $m-1$ sicher nicht negativ ist. Weiter ergibt sich
\[
r+q^{\prime}\pm ma^{\prime}=2b^{\prime}\pm a^{\prime},\quad\text{oder}\quad2b^{\prime}=r+q^{\prime}\pm(m-1)a^{\prime}
\]
also sind $2b^{\prime}$ und $b^{\prime}$ notwendig positiv. Da $b^{\prime}+r^{\prime}=\surd D$, gilt $b^{\prime}<\surd D$.

B) Weiter ergibt sich
\[
r\pm ma^{\prime}=\surd D+b^{\prime},\quad\text{oder}\quad r\pm(m-1)a^{\prime}=\surd D+b^{\prime}\mp a^{\prime}
\]
also ist $\surd D+b^{\prime}\mp a^{\prime}$ positiv. Daraus und aus $\pm a^{\prime}-(\surd D-b^{\prime})=q^{\prime}$,
\SourceLeaf{171}
was also positiv ist, folgt, dass $\pm a^{\prime}$ zwischen $\surd D+b^{\prime}$ und $\surd D-b^{\prime}$ liegt. --- Somit ist $(a^{\prime},b^{\prime},c^{\prime})$ eine reduzierte Form.

Ebenso beweist man: Setzt man ${}^{\prime}c=a$, ${}^{\prime}b\equiv-b\ (\mathrm{mod.}\ {}^{\prime}c)$, zwischen $\surd D$ und $\surd D\pm{}^{\prime}c$ gelegen, und ${}^{\prime}a=\frac{{}^{\prime}b{}^{\prime}b-D}{{}^{\prime}c}$, so ist die Form $({}^{\prime}a,{}^{\prime}b,{}^{\prime}c)$ reduziert. Offenbar ist diese Form der Form $(a,b,c)$ nach links benachbart, und keine andere reduzierte Form als $({}^{\prime}a,{}^{\prime}b,{}^{\prime}c)$ kann diese Eigenschaft haben.

\textit{Beispiel.} Die reduzierte Form $(5,11,-14)$ mit Determinante $=191$ hat nach rechts die reduzierte Nachbarform $(-14,3,13)$ und nach links diese $(-22,9,5)$.

7) Ist der reduzierten Form $(a,b,c)$ die reduzierte Form $(a^{\prime},b^{\prime},c^{\prime})$ nach rechts benachbart, so ist der reduzierten Form $(c,b,a)$ die Form $(c^{\prime},b^{\prime},a^{\prime})$ nach links benachbart. Ist der reduzierten Form $(a,b,c)$ die Form $({}^{\prime}a,{}^{\prime}b,{}^{\prime}c)$ nach links benachbart, so ist der reduzierten Form $(c,b,a)$ die reduzierte Form $({}^{\prime}c,{}^{\prime}b,{}^{\prime}a)$ nach rechts benachbart. Außerdem sind die Formen $(-{}^{\prime}a,{}^{\prime}b,-{}^{\prime}c)$, $(-a,b,-c)$, $(-a^{\prime},b^{\prime},-c^{\prime})$ reduziert, und die zweite ist der ersten, die dritte der zweiten nach rechts benachbart; oder die erste ist der zweiten und die zweite der dritten nach links benachbart. Ebenso verhält es sich mit den drei Formen $(-c^{\prime},b^{\prime},-a^{\prime})$, $(-c,b,-a)$, $(-{}^{\prime}c,{}^{\prime}b,-{}^{\prime}a)$. Dies ist so klar, dass es keiner weiteren Erläuterung bedarf.

\clearpage
%% ---- begin sections/fifth_section_185_187.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{185}
Die Anzahl aller reduzierten Formen mit gegebener Determinante $D$ ist stets endlich; die Formen selbst lassen sich auf zwei Arten finden. Bezeichnen wir alle reduzierten Formen mit Determinante $D$ allgemein durch $(a,b,c)$, sodass sämtliche Werte von $a,b,c$ zu bestimmen sind.

\textit{Erste Methode.} Für $a$ nehme man alle Zahlen (sowohl positiv als auch negativ), die kleiner als $2\surd D$ sind und für die $D$ ein quadratischer Rest ist. Für jedes $a$ setze man $b$ gleich allen positiven Werten des Ausdrucks $\surd D\ (\mathrm{mod.}\ a)$, die zwischen $\surd D$ und $\surd D\mp a$ liegen; $c$ setze man dagegen für jedes bestimmte Wertepaar von $a,b$ $=\frac{bb-D}{a}$. Ergeben sich dabei Formen, in denen $\pm a$ außerhalb des Intervalls zwischen $\surd D+b$ und $\surd D-b$ liegt, so sind sie zu verwerfen.

\textit{Zweite Methode.} Für $b$ nehme man alle positiven Zahlen kleiner als $\surd D$. Für jedes $b$ zerlege man $bb-D$ auf alle möglichen Arten in zwei Faktoren, die ohne Berücksichtigung ihres Vorzeichens zwischen $\surd D+b$ und $\surd D-b$ liegen, und setze den einen $=a$, den anderen $=c$. Jede Zerlegung liefert offenbar zwei Formen, da jeder Faktor sowohl $=a$ als auch $=c$ gesetzt werden muss.
\par
\SourceLeaf{172}
\textit{Beispiel.} Sei $D=79$; dann sind die zweiundzwanzig Werte von $a$: ${\mp1}$, $2$, $3$, $5$, $6$, $7$, $9$, $10$, $13$, $14$, $15$. Daraus ergeben sich neunzehn Formen:
\[
\begin{gathered}
(1,8,-15),\quad (2,7,-15),\quad {(3,8,-5)},\quad (3,7,-10),\\
(5,8,-3),\quad (5,7,-6),\quad (6,7,-5),\quad (6,5,-9),\\
(7,4,-9),\quad (7,3,-10),\quad (9,5,-6),\quad (9,4,-7),\\
(10,7,-3),\quad (10,3,-7),\quad (13,1,-6),\quad (14,3,-5),\\
(15,8,-1),\quad (15,7,-2),\quad (15,2,-5)
\end{gathered}
\]
und ebenso viele weitere, die durch Umkehrung der Vorzeichen der äußeren Glieder entstehen, nämlich $(-1,8,15)$, $(-2,7,15)$ usw., insgesamt also achtunddreißig. Davon sind aber sechs zu verwerfen: $(\pm13,1,\mp6)$, $(\pm14,3,\mp5)$, $(\pm15,2,\mp5)$; die übrigen zweiunddreißig umfassen alle reduzierten Formen. Die zweite Methode liefert dieselben Formen in folgender Reihenfolge\HistoricalNote{*)}{Für $b=1$ lässt sich ${-78}$ nicht in zwei Faktoren zerlegen, die ohne Berücksichtigung ihres Vorzeichens zwischen $\surd79+1$ und $\surd79-1$ liegen. Daher ist dieser Wert zu überspringen, aus demselben Grund auch die Werte $2$ und $6$.}:
\[
\begin{gathered}
(\pm7,3,\mp10),\quad (\pm10,3,\mp7),\quad {\pm7,4,\mp9)},\quad (\pm9,4,\mp7),\\
(\pm6,5,\mp9),\quad (\pm9,5,\mp6),\quad (\pm2,7,\mp15),\quad (\pm3,7,\mp10),\\
(\pm5,7,\mp6),\quad (\pm6,7,\mp5),\quad (\pm10,7,\mp3),\quad (\pm15,7,\mp2),\\
(\pm1,8,\mp15),\quad (\pm3,8,\mp5),\quad (\pm5,8,\mp3),\quad (\pm15,8,\mp1).
\end{gathered}
\]

\Needspace{8\baselineskip}
\Article{186}
Sei $F$ eine reduzierte Form mit Determinante $D$ und $F^{\prime}$ ihre nach rechts benachbarte reduzierte Form; dieser sei wiederum die reduzierte Form $F^{\prime\prime}$ nach rechts benachbart, die reduzierte Form $F^{\prime\prime\prime}$ der Form $F^{\prime\prime}$ usw. Dann sind alle Formen $F^{\prime},F^{\prime\prime},F^{\prime\prime\prime}$ usw. vollständig bestimmt und sowohl untereinander als auch zu $F$ eigentlich äquivalent. Da aber die Anzahl aller reduzierten Formen mit gegebener Determinante endlich ist, können nicht alle Formen der unendlichen Folge $F,F^{\prime},F^{\prime\prime}$ usw. verschieden sein. Nehmen wir an, $F^m$ und $F^{m+n}$ seien identisch. Dann sind $F^{m-1}$, $F^{m+n-1}$ reduzierte Formen, die derselben reduzierten Form nach links benachbart sind, und daher identisch; ebenso sind $F^{m-2}$ und $F^{m+n-2}$ usw. und schließlich $F$ und $F^n$ identisch. Wird also die Folge $F,F^{\prime},F^{\prime\prime}$ usw. weit genug fortgesetzt, so muss schließlich die erste Form $F$ wiederkehren. Nehmen wir an, $F^n$ sei die erste mit $F$ identische Form, seien also alle $F^{\prime},F^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$ von $F$ verschieden, so sieht man leicht, dass sämtliche Formen $F,F^{\prime},F^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$ verschieden sind. Diese Gesamtheit von \SourceLeaf{173}Formen nennen wir die \textit{Periode der Form} $F$. Setzt man die Folge über die letzte Form der Periode hinaus fort, so erscheinen dieselben Formen $F,F^{\prime},F^{\prime\prime}$ usw. erneut, und die ganze unendliche Folge $F,F^{\prime},F^{\prime\prime}$ usw. besteht aus dieser unendlich oft wiederholten Periode von $F$.

Die Folge $F,F^{\prime},F^{\prime\prime}$ usw. lässt sich auch rückwärts fortsetzen, indem man der Form $F$ die ihr nach links benachbarte reduzierte Form ${}^{\prime}F$, dieser wiederum die ihr nach links benachbarte reduzierte Form ${}^{\prime\prime}F$ usw. voranstellt. So entsteht eine nach \textit{beiden Seiten} unendliche Folge von Formen:
\[
\mathinner{\ldotp\ldotp\ldotp\ldotp} {}^{\prime\prime\prime}F,\ {}^{\prime\prime}F,\ {}^{\prime}F,\ F,\ F^{\prime},\ F^{\prime\prime},\ F^{\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp}
\]
Man sieht leicht, dass ${}^{\prime}F$ mit $F^{n-1}$, ${}^{\prime\prime}F$ mit $F^{n-2}$ usw. identisch ist; damit besteht die Folge auch nach links aus der unendlich oft wiederholten Periode von $F$.

Ordnet man den Formen $F,F^{\prime},F^{\prime\prime}$ usw., ${}^{\prime}F$, ${}^{\prime\prime}F$ usw. die Indizes $0$, $1$, $2$ usw., $-1$, $-2$ usw. zu, allgemein der Form $F^m$ den Index $m$ und der Form ${}^mF$ den Index $-m$, so sind offenbar \textit{je zwei Formen der Folge identisch oder verschieden, je nachdem ihre Indizes modulo $n$ kongruent oder inkongruent sind.}

\textit{Beispiel.} Als Periode der Form $(3,8,-5)$, deren Determinante $=79$ ist, findet man ${3,8,-5)}$, $(-5,7,6)$, $(6,5,-9)$, $(-9,4,7)$, $(7,3,-10)$, $(-10,7,3)$. Nach der letzten erscheint erneut $(3,8,-5)$. Hier ist also $n=6$.

\Needspace{8\baselineskip}
\Article{187}
Hier folgen einige allgemeine Bemerkungen über diese Perioden.

1) Schreibt man die Formen $F,F^{\prime},F^{\prime\prime}$ usw.; ${}^{\prime}F,{}^{\prime\prime}F,{}^{\prime\prime\prime}F$ usw. als
\[
\begin{gathered}
{a,b,-a^{\prime})},\quad (-a^{\prime},b^{\prime},a^{\prime\prime}),\quad (a^{\prime\prime},b^{\prime\prime},-a^{\prime\prime\prime})\text{ usw.};\\
(-{}^{\prime}a,{}^{\prime}b,a),\quad ({}^{\prime\prime}a,{}^{\prime\prime}b,-{}^{\prime}a),\quad (-{}^{\prime\prime\prime}a,{}^{\prime\prime\prime}b,{}^{\prime\prime}a)
\end{gathered}
\]
so haben alle $a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}$ usw., ${}^{\prime}a,{}^{\prime\prime}a,{}^{\prime\prime\prime}a$ usw. \textit{dasselbe Vorzeichen} (Artikel~184,~1), während alle $b,b^{\prime},b^{\prime\prime}$ usw., ${}^{\prime}b,{}^{\prime\prime}b$ usw. positiv sind.

\Needspace{7\baselineskip}
2) Daraus folgt, dass die Zahl $n$ (die Anzahl der Formen, aus denen die Periode von $F$ besteht) stets \textit{gerade} ist. Denn das erste Glied jeder Form $F^m$ dieser Periode hat offenbar dasselbe Vorzeichen wie das erste Glied $a$ von $F$, wenn $m$ gerade ist, und das entgegengesetzte, wenn $m$ ungerade ist. Da $F^n$ und $F$ identisch sind, muss $n$ gerade sein.
\SourceLeaf{174}

\Needspace{14\baselineskip}
3) Nach Artikel~184,~6 lautet der Algorithmus zur Bestimmung der Zahlen $b^{\prime},b^{\prime\prime},b^{\prime\prime\prime}$ usw., $a^{\prime\prime},a^{\prime\prime\prime}$ usw.:
\[
\begin{array}{lll}
b^{\prime}\equiv-b\ (\mathrm{mod.}\ a^{\prime})&\text{zwischen }\surd D\text{ und }\surd D\mp a^{\prime};&a^{\prime\prime}=\dfrac{D-b^{\prime}b^{\prime}}{a^{\prime}}\\[6pt]
b^{\prime\prime}\equiv-b^{\prime}\ (\mathrm{mod.}\ a^{\prime\prime})&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\quad\surd D\mp a^{\prime\prime};&a^{\prime\prime\prime}=\dfrac{D-b^{\prime\prime}b^{\prime\prime}}{a^{\prime\prime}}\\[6pt]
b^{\prime\prime\prime}\equiv-b^{\prime\prime}\ (\mathrm{mod.}\ a^{\prime\prime\prime})&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\quad\surd D\mp a^{\prime\prime\prime};&a^{\prime\prime\prime\prime}=\dfrac{D-b^{\prime\prime\prime}b^{\prime\prime\prime}}{a^{\prime\prime\prime}}
\end{array}
\]
\centerline{usw.}
In der zweiten Spalte sind die oberen oder unteren Vorzeichen zu nehmen, je nachdem $a,a^{\prime},a^{\prime\prime}$ usw. positiv oder negativ sind. Anstelle der Formeln in der dritten Spalte kann man auch die folgenden verwenden, die bequemer sind, wenn $D$ groß ist:
\[
\begin{aligned}
a^{\prime\prime}&=\frac{b+b^{\prime}}{a^{\prime}}(b-b^{\prime})+a\\
a^{\prime\prime\prime}&=\frac{b^{\prime}+b^{\prime\prime}}{a^{\prime\prime}}(b^{\prime}-b^{\prime\prime})+a^{\prime}\\
a^{\prime\prime\prime\prime}&=\frac{b^{\prime\prime}+b^{\prime\prime\prime}}{a^{\prime\prime\prime}}({b^{\prime\prime}}-b^{\prime\prime\prime})+a^{\prime\prime}
\end{aligned}
\]
\centerline{usw.}

4) Jede Form $F^m$ in der Periode von $F$ hat im Wesentlichen dieselbe Periode wie $F$. Diese lautet nämlich $F^m$, $F^{m+1}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$, $F,F^{\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{m-1}$; sie enthält dieselben Formen in derselben Reihenfolge wie die Periode von $F$ und unterscheidet sich von ihr nur durch Anfang und Ende.

\Needspace{30\baselineskip}
5) Daher lassen sich alle reduzierten Formen mit derselben Determinante $D$ in Perioden \textit{aufteilen}. Man nehme eine beliebige dieser Formen, $F$, und bestimme ihre Periode $F,F^{\prime},F^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$, die wir mit $P$ bezeichnen. Umfasst sie noch nicht alle reduzierten Formen mit Determinante $D$, so sei $G$ eine darin nicht enthaltene Form und $Q$ ihre Periode. Dann können $P$ und $Q$ offenbar keine Form gemeinsam haben; andernfalls müsste auch $G$ in $P$ enthalten sein, und die Perioden würden vollständig zusammenfallen. Sind mit $P$ und $Q$ noch nicht alle reduzierten Formen erfasst, so liefert eine der fehlenden Formen, $H$, eine dritte Periode $R$, die weder mit $P$ noch mit $Q$ eine Form gemeinsam hat. So können wir fortfahren, bis alle reduzierten Formen erfasst sind. \textit{Zum Beispiel} teilen sich alle reduzierten Formen mit Determinante $79$ in sechs Perioden auf:
\SourceLeaf{175}
\[
\begin{array}{rl}
\mathrm{I.}&(1,8,-15),\quad (-15,7,2),\quad (2,7,-15),\quad (-15,8,1).\\
\mathrm{II.}&(-1,8,15),\quad (15,7,-2),\quad (-2,7,15),\quad (15,8,-1).\\
\mathrm{III.}&(3,8,-5),\quad (-5,7,6),\quad (6,5,-9),\\
&(-9,4,7),\quad (7,3,-10),\quad (-10,7,3).\\
\mathrm{IV.}&(-3,8,5),\quad (5,7,-6),\quad (-6,5,9),\\
&(9,4,-7),\quad (-7,3,10),\quad (10,7,-3).\\
\mathrm{V.}&(5,8,-3),\quad (-3,7,10),\quad (10,3,-7),\\
&(-7,4,9),\quad (9,5,-6),\quad (-6,7,5).\\
\mathrm{VI.}&(-5,8,3),\quad (3,7,-10),\quad (-10,3,7),\\
&(7,4,-9),\quad (-9,5,6),\quad (6,7,-5).
\end{array}
\]

6) Formen, die aus denselben Gliedern in umgekehrter Reihenfolge bestehen, etwa $(a,b,-a^{\prime})$, $(-a^{\prime},b,a)$, nennen wir \textit{assoziierte Formen}. Aus Artikel~184,~7 sieht man leicht: Hat die reduzierte Form $F$ die Periode $F,F^{\prime},F^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{n-1}$, ist der Form $F$ die Form $f$ assoziiert und sind den Formen $F^{n-1},F^{n-2}\mathinner{\ldotp\ldotp\ldotp\ldotp} F^{\prime\prime},F^{\prime}$ jeweils die Formen $f^{\prime},f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} f^{n-2},f^{n-1}$ assoziiert, so ist die Periode von $f$ gleich $f,f^{\prime},f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} f^{n-2},f^{n-1}$. Sie besteht also aus ebenso vielen Formen wie die Periode von $F$. Die Perioden assoziierter Formen nennen wir \textit{assoziierte Perioden}. In unserem Beispiel sind die Perioden III und VI sowie IV und V assoziiert.

\Needspace{24\baselineskip}
7) Es kann aber auch die Form $f$ selbst in der Periode der ihr assoziierten Form $F$ vorkommen, wie in unserem Beispiel bei den Perioden I und II. Dann stimmt die Periode von $F$ mit der von $f$ überein, oder \textit{die Periode von $F$ ist sich selbst assoziiert}. In diesem Fall findet man in dieser Periode zwei ambige Formen. Nehmen wir nämlich an, die Periode von $F$ bestehe aus $2n$ Formen, seien also $F$ und $F^{2n}$ identisch; ferner sei $2m+1$ der Index von $f$ in der Periode von $F$\HistoricalNote{*)}{Dieser Index muss ungerade sein, da die ersten Glieder der Formen ${F},f$ offenbar entgegengesetzte Vorzeichen haben (\textit{siehe oben}, $2$).}, seien also $F^{2m+1}$ und $F$ assoziiert. Dann sind auch $F^{\prime}$ und $F^{2m}$, ferner $F^{\prime\prime}$ und $F^{2m-1}$ usw. und damit auch $F^m$ und $F^{m+1}$ assoziiert. Sei $F^m=(a^m,b^m,-a^{m+1})$, $F^{m+1}=(-a^{m+1},b^{m+1},a^{m+2})$. Dann gilt $b^m+b^{m+1}\equiv0\ (\mathrm{mod.}\ a^{m+1})$; nach der Definition assoziierter Formen gilt aber $b^m=b^{m+1}$ und somit $2b^{m+1}\equiv0\ (\mathrm{mod}\ a^{m+1})$, die Form $F^{m+1}$ ist also ambig. --- Ebenso sind $F^{2m+1}$ und $F^{2n}$ assoziiert; daher auch $F^{2m+2}$ und $F^{2n-1}$, $F^{2m+3}$ und $F^{2n-2}$ usw. und schließlich $F^{m+n}$ und $F^{m+n+1}$. Die letztere ist ambig, wie ein ähnlicher Schluss leicht zeigt. Da aber $m+1$ und $m+n+1$ modulo $2n$ inkongruent sind, sind die Formen $F^{m+1}$ und $F^{m+n+1}$ nicht identisch (Artikel~186, wo $n$ dasselbe bezeichnet wie hier $2n$). So sind in I die Formen $(1,8,-15)$, $(2,7,-15)$ und in II die Formen $(-1,8,15)$, $(-2,7,15)$ ambig.
\SourceLeaf{176}

8) Umgekehrt ist \textit{jede Periode, in der eine ambige Form vorkommt, sich selbst assoziiert.} Denn ist $F^m$ eine reduzierte ambige Form, so sieht man leicht, dass die ihr assoziierte Form (die ebenfalls reduziert ist) zugleich ihre nach links benachbarte Form ist, \textit{das heißt}, $F^{m-1}$ und $F^m$ sind assoziiert. Dann ist aber die ganze Periode sich selbst assoziiert. --- Daraus folgt, dass \textit{eine Periode nicht genau eine ambige Form enthalten kann.}

9) Sie kann aber auch \textit{nicht mehr als zwei enthalten.} Nehmen wir an, die Periode von $F$, die aus $2n$ Formen besteht, enthalte drei ambige Formen $F^\lambda,F^\mu,F^\nu$ mit den jeweiligen Indizes $\lambda,\mu,\nu$, sodass $\lambda,\mu,\nu$ verschiedene Zahlen zwischen $0$ und $2n-1$ einschließlich der Grenzen sind. Dann sind die Formen $F^{\lambda-1}$ und $F^\lambda$, ebenso $F^{\lambda-2}$ und $F^{\lambda+1}$ usw. und schließlich $F$ und $F^{2\lambda-1}$ assoziiert. Aus demselben Grund sind $F$ und $F^{2\mu-1}$ sowie $F$ und $F^{2\nu-1}$ assoziiert. Daher sind $F^{2\lambda-1}$, $F^{2\mu-1}$, $F^{2\nu-1}$ identisch und die Indizes $2\lambda-1$, $2\mu-1$, $2\nu-1$ modulo $2n$ kongruent, folglich auch $\lambda\equiv\mu\equiv\nu\ (\mathrm{mod.}\ n)$. \textit{Das ist widersinnig}, da zwischen $0$ und $2n-1$ offenbar keine drei verschiedenen Zahlen liegen können, die modulo $n$ kongruent sind.

\clearpage
%% ---- begin sections/fifth_section_188_190.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{188}
Da alle Formen derselben Periode eigentlich äquivalent sind, stellt sich die Frage, ob auch Formen aus verschiedenen Perioden eigentlich äquivalent sein können. Bevor wir aber zeigen, dass \textit{dies unmöglich ist}, müssen wir einige Punkte über die Transformation reduzierter Formen behandeln.

Da wir im Folgenden sehr oft mit Transformationen von Formen zu tun haben, verwenden wir von jetzt an stets die folgende abgekürzte Schreibweise, um die Schreibweise möglichst kurz zu halten. Wird eine Form $LXX+2MXY+NYY$ durch die Substitution $X=\alpha x+\beta y$, $Y=\gamma x+\delta y$ in die Form $lxx+2mxy+nyy$ transformiert, so sagen wir einfach, $(L,M,N)$ werde in $(l,m,n)$ durch die Substitution $\alpha,\beta,\gamma,\delta$ transformiert. So brauchen wir die Unbestimmten der einzelnen betrachteten Formen nicht mit eigenen Zeichen zu bezeichnen. --- Dabei muss aber die \textit{erste} Unbestimmte in jeder Form sorgfältig von der \textit{zweiten} unterschieden werden.

Gegeben sei die reduzierte Form $(a,b,-a^{\prime})\mathinner{\ldotp\ldotp\ldotp} f$ mit Determinante $D$. Wie in Artikel~186 bilde man die nach beiden Seiten unendliche Folge reduzierter Formen $\mathinner{\ldotp\ldotp\ldotp\ldotp} {}^{\prime\prime}f,{}^{\prime}f,f,f^{\prime},f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp}$, und zwar sei
\SourceLeaf{177}
\[
\begin{aligned}
f^{\prime}&=(-a^{\prime},b^{\prime},a^{\prime\prime}),& f^{\prime\prime}&=(a^{\prime\prime},b^{\prime\prime},-a^{\prime\prime\prime})\quad\text{usw.}\\
{}^{\prime}f&=(-{}^{\prime}a,{}^{\prime}b,a),& {}^{\prime\prime}f&=({}^{\prime\prime}a,{}^{\prime\prime}b,-{}^{\prime}a)\quad\text{usw.}
\end{aligned}
\]
Man setze
\[
\begin{array}{llll}
\dfrac{b+b^{\prime}}{-a^{\prime}}=h^{\prime},&\dfrac{b^{\prime}+b^{\prime\prime}}{a^{\prime\prime}}=h^{\prime\prime},&\dfrac{b^{\prime\prime}+b^{\prime\prime\prime}}{-a^{\prime\prime\prime}}=h^{\prime\prime\prime}&\text{usw.}\\[6pt]
\dfrac{{}^{\prime}b+b}{a}=h,&\dfrac{{}^{\prime\prime}b+{}^{\prime}b}{-{}^{\prime}a}={}^{\prime}h,&\dfrac{{}^{\prime\prime\prime}b+{}^{\prime\prime}b}{{}^{\prime\prime}a}={}^{\prime\prime}h&\text{usw.}
\end{array}
\]
Dann wird offenbar, wenn die Zahlen $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ usw., $\beta^{\prime},\beta^{\prime\prime},\beta^{\prime\prime\prime}$ usw. und so weiter (wie in Artikel~177) nach dem folgenden Algorithmus gebildet werden,
{\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{llll}
\alpha^{\prime}=0&\beta^{\prime}=-1&\gamma^{\prime}=1&\delta^{\prime}=h^{\prime}\\
\alpha^{\prime\prime}=\beta^{\prime}&\beta^{\prime\prime}=h^{\prime\prime}\beta^{\prime}&\gamma^{\prime\prime}=\delta&\delta^{\prime\prime}=h^{\prime\prime}\delta^{\prime}-1\\
\alpha^{\prime\prime\prime}=\beta^{\prime\prime}&\beta^{\prime\prime\prime}=h^{\prime\prime\prime}\beta^{\prime\prime}-\beta^{\prime}&\gamma^{\prime\prime\prime}=\delta^{\prime\prime}&\delta^{\prime\prime\prime}=h^{\prime\prime\prime}\delta^{\prime\prime}-\delta^{\prime}\\
\alpha^{\prime\prime\prime\prime}=\beta^{\prime\prime\prime}&\beta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\beta^{\prime\prime\prime}-\beta^{\prime\prime}&\gamma^{\prime\prime\prime\prime}=\delta^{\prime\prime\prime}&\delta^{\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\delta^{\prime\prime\prime}-\delta^{\prime\prime}
\\
\multicolumn{4}{c}{\text{usw.}}
\end{array}
\]
}
$f$ transformiert
\[
\begin{array}{@{}rlll@{}}
\text{in}&f^{\prime}&\text{durch die Substitution}&\alpha^{\prime},\ \beta^{\prime},\ \gamma^{\prime},\ \delta^{\prime}\\
&f^{\prime\prime}&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}&\alpha^{\prime\prime},\ \beta^{\prime\prime},\ \gamma^{\prime\prime},\ \delta^{\prime\prime}\\
&f^{\prime\prime\prime}&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}&\alpha^{\prime\prime\prime},\ \beta^{\prime\prime\prime},\ \gamma^{\prime\prime\prime},\ \delta^{\prime\prime\prime}
\end{array}
\]
\centerline{usw.}
und alle diese Transformationen sind eigentlich.

\Needspace{24\baselineskip}
Da ${}^{\prime}f$ in $f$ durch die eigentliche Substitution $0,-1,1,h$ übergeht (Artikel~158), geht $f$ in ${}^{\prime}f$ durch die eigentliche Substitution $h,1,-1,0$ über. Aus ähnlichem Grund geht ${}^{\prime}f$ in ${}^{\prime\prime}f$ durch die eigentliche Substitution ${}^{\prime}h,1,-1,0$ über, ${}^{\prime\prime}f$ in ${}^{\prime\prime\prime}f$ durch die eigentliche Substitution ${}^{\prime\prime}h,1,-1,0$ usw. Daraus folgt nach Artikel~159 auf dieselbe Weise wie in Artikel~177: Werden die Zahlen ${}^{\prime}\alpha,{}^{\prime\prime}\alpha,{}^{\prime\prime\prime}\alpha$ usw., ${}^{\prime}\beta,{}^{\prime\prime}\beta,{}^{\prime\prime\prime}\beta$ usw. und so weiter nach dem folgenden Algorithmus gebildet,
{\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{llll}
{}^{\prime}\alpha=h&{}^{\prime}\beta=1&{}^{\prime}\gamma=-1&{}^{\prime}\delta=0\\
{}^{\prime\prime}\alpha={}^{\prime}h\,{}^{\prime}\alpha-1&{}^{\prime\prime}\beta={}^{\prime}\alpha&{}^{\prime\prime}\gamma={}^{\prime}h\,{}^{\prime}\gamma&{}^{\prime\prime}\delta={}^{\prime}\gamma\\
{}^{\prime\prime\prime}\alpha={}^{\prime\prime}h\,{}^{\prime\prime}\alpha-{}^{\prime}\alpha&{}^{\prime\prime\prime}\beta={}^{\prime\prime}\alpha&{}^{\prime\prime\prime}\gamma={}^{\prime\prime}h\,{}^{\prime\prime}\gamma-{}^{\prime}\gamma&{}^{\prime\prime\prime}\delta={}^{\prime\prime}\gamma\\
{}^{\prime\prime\prime\prime}\alpha={}^{\prime\prime\prime}h\,{}^{\prime\prime\prime}\alpha-{}^{\prime\prime}\alpha&{}^{\prime\prime\prime\prime}\beta={}^{\prime\prime\prime}\alpha&{}^{\prime\prime\prime\prime}\gamma={}^{\prime\prime\prime}h\,{}^{\prime\prime\prime}\gamma-{}^{\prime\prime}\gamma&{}^{\prime\prime\prime\prime}\delta={}^{\prime\prime\prime}\gamma
\\
\multicolumn{4}{c}{\text{usw.}}
\end{array}
\]
}
so wird $f$ transformiert
\SourceLeaf{178}
\[
\begin{array}{@{}rlll@{}}
\text{in}&{}^{\prime}f&\text{durch die Substitution}&{}^{\prime}\alpha,\ {}^{\prime}\beta,\ {}^{\prime}\gamma,\ {}^{\prime}\delta\\
&{}^{\prime\prime}f&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}&{}^{\prime\prime}\alpha,\ {}^{\prime\prime}\beta,\ {}^{\prime\prime}\gamma,\ {}^{\prime\prime}\delta\\
&{}^{\prime\prime\prime}f&\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}&{}^{\prime\prime\prime}\alpha,\ {}^{\prime\prime\prime}\beta,\ {}^{\prime\prime\prime}\gamma,\ {}^{\prime\prime\prime}\delta
\end{array}
\]
\centerline{usw.}
und alle diese Transformationen sind eigentlich.

Setzt man $\alpha=1$, $\beta=0$, $\gamma=0$, $\delta=1$, so stehen diese Zahlen zur Form $f$ in derselben Beziehung wie $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$ zu $f^{\prime}$, $\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime},\delta^{\prime\prime}$ zu $f^{\prime\prime}$ usw., ${}^{\prime}\alpha,{}^{\prime}\beta,{}^{\prime}\gamma,{}^{\prime}\delta$ zu ${}^{\prime}f$ usw. Durch die Substitution $\alpha,\beta,\gamma,\delta$ geht nämlich die Form $f$ in $f$ über. Die unendlichen Folgen $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ usw., ${}^{\prime}\alpha,{}^{\prime\prime}\alpha,{}^{\prime\prime\prime}\alpha$ usw. lassen sich dann durch Einschieben des Gliedes $\alpha$ so verbinden, dass man sie als eine einzige zusammenhängende, nach beiden Seiten unendliche Folge auffassen kann, die überall demselben Gesetz folgt: $\mathinner{\ldotp\ldotp\ldotp} {}^{\prime\prime\prime}\alpha,{}^{\prime\prime}\alpha,{}^{\prime}\alpha,\alpha,\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp}$. Dieses Gesetz lautet
\[
\begin{gathered}
{}^{\prime\prime\prime}\alpha+{}^{\prime}\alpha={}^{\prime\prime}h\,{}^{\prime\prime}\alpha,\quad {}^{\prime\prime}\alpha+\alpha={}^{\prime}h\,{}^{\prime}\alpha,\quad {}^{\prime}\alpha+\alpha^{\prime}=h\alpha,\\
\alpha+\alpha^{\prime\prime}=h^{\prime}\alpha^{\prime},\quad \alpha^{\prime}+\alpha^{\prime\prime\prime}=h^{\prime\prime}\alpha^{\prime\prime}\text{ usw.}
\end{gathered}
\]
oder allgemein (wenn ein rechts geschriebener negativer Index dasselbe bedeuten soll wie ein links geschriebener positiver)
\[
\alpha^{m-1}+\alpha^{m+1}=h^m{\alpha^m}
\]
Ebenso ist die Folge $\mathinner{\ldotp\ldotp\ldotp} {}^{\prime\prime}\beta,{}^{\prime}\beta,\beta,\beta^{\prime},\beta^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}$ zusammenhängend; ihr Gesetz lautet
\[
\beta^{m-1}+\beta^{m+1}=h^{m+1}\beta^m
\]
und sie ist im Wesentlichen mit der vorigen identisch, wobei alle Glieder um eine Stelle verschoben sind: ${}^{\prime\prime}\beta={}^{\prime}\alpha$, ${}^{\prime}\beta=\alpha$, $\beta=\alpha^{\prime}$ usw. Das Gesetz der zusammenhängenden Folge $\mathinner{\ldotp\ldotp\ldotp\ldotp} {}^{\prime\prime}\gamma,\allowbreak {}^{\prime}\gamma,\allowbreak \gamma,\allowbreak \gamma^{\prime},\allowbreak \gamma^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}$ lautet
\[
\gamma^{m-1}+\gamma^{m+1}=h^m{\gamma^m}
\]
und das Gesetz von $\mathinner{\ldotp\ldotp\ldotp} {}^{\prime\prime}\delta,{}^{\prime}\delta,\delta,\delta^{\prime},\delta^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}$ lautet
\[
\delta^{m-1}+\delta^{m+1}=h^{m+1}\delta^m
\]
außerdem gilt allgemein $\delta^m=\gamma^{m+1}$.

\textit{Beispiel.} Die gegebene Form $f$ sei $(3,8,-5)$. Sie wird transformiert
\SourceLeaf{179}
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{@{}lll@{}}
\multicolumn{2}{l}{\text{in die Form}}&\text{durch die Substitution}\\
{}^{\prime\prime\prime\prime\prime\prime\prime}f&(-10,7,3)&-805,\ -152,\ +143,\ +27\\
{}^{\prime\prime\prime\prime\prime\prime}f&(3,8,-5)&-152,\ +45,\ +27,\ -8\\
{}^{\prime\prime\prime\prime\prime}f&(-5,7,6)&+45,\ +17,\ -8,\ -3\\
{}^{\prime\prime\prime\prime}f&(6,5,-9)&+17,\ -11,\ -3,\ +2\\
{}^{\prime\prime\prime}f&(-9,4,7)&-11,\ -6,\ +2,\ +1\\
{}^{\prime\prime}f&(7,3,-10)&-6,\ +5,\ +1,\ -1\\
{}^{\prime}f&(-10,7,3)&+5,\ +1,\ -1,\ 0\\
f&(3,8,-5)&+1,\ 0,\ 0,\ +1\\
f^{\prime}&(-5,7,6)&0,\ -1,\ +1,\ -3\\
f^{\prime\prime}&(6,5,-9)&-1,\ -2,\ -3,\ -7\\
f^{\prime\prime\prime}&(-9,4,7)&-2,\ +3,\ -7,\ +10\\
f^{\prime\prime\prime\prime}&(7,3,-10)&+3,\ +5,\ +10,\ +17\\
f^{\prime\prime\prime\prime\prime}&(-10,7,3)&+5,\ -8,\ +17,\ -27\\
f^{\prime\prime\prime\prime\prime\prime}&(3,8,-5)&-8,\ -45,\ -27,\ -152\\
f^{\prime\prime\prime\prime\prime\prime\prime}&(-5,7,6)&-45,\ +143,\ -152,\ +483
\end{array}
\]
\centerline{usw.}

\Needspace{8\baselineskip}
\Article{189}

Zu diesem Algorithmus ist Folgendes anzumerken.

1) Alle $a,a^{\prime},a^{\prime\prime}$ usw., ${}^{\prime}a,{}^{\prime\prime}a$ usw. haben dasselbe Vorzeichen; alle $b,b^{\prime},b^{\prime\prime}$ usw., ${}^{\prime}b,{}^{\prime\prime}b$ usw. sind positiv. In der Folge $\mathinner{\ldotp\ldotp\ldotp} {}^{\prime\prime}h,{}^{\prime}h,h,h^{\prime},h^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp}$ wechseln die Vorzeichen ab: Sind alle $a,a^{\prime}$ usw. positiv, so ist $h^m$ oder ${}^m h$ für gerades $m$ positiv und für ungerades $m$ negativ; sind dagegen $a,a^{\prime}$ usw. negativ, so ist $h^m$ oder ${}^m h$ für gerades $m$ negativ und für ungerades positiv.

2) Ist $a$ positiv und damit $h^{\prime}$ negativ, $h^{\prime\prime}$ positiv usw., so ist $\alpha^{\prime\prime}=-1$ negativ, $\alpha^{\prime\prime\prime}=h^{\prime\prime}\alpha^{\prime\prime}$ negativ und $>\alpha^{\prime\prime}$ (oder $=\alpha^{\prime\prime}$, wenn $h^{\prime\prime}=1$); $\alpha^{\prime\prime\prime\prime}=h^{\prime\prime\prime}\alpha^{\prime\prime\prime}-\alpha^{\prime\prime}$ positiv und $>\alpha^{\prime\prime\prime}$ (weil $h^{\prime\prime\prime}\alpha^{\prime\prime\prime}$ positiv und $\alpha^{\prime\prime}$ negativ ist); $\alpha^{\prime\prime\prime\prime\prime}=h^{\prime\prime\prime\prime}\alpha^{\prime\prime\prime\prime}-\alpha^{\prime\prime\prime}$ positiv und $>\alpha^{\prime\prime\prime\prime}$ (weil $h^{\prime\prime\prime\prime}\alpha^{\prime\prime\prime\prime}$ positiv ist) usw. Daraus folgt leicht, dass die Folge $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ usw. ins Unendliche wächst und stets zwei positive Vorzeichen auf zwei negative folgen, sodass $\alpha^m$ das Vorzeichen $+,+,-,-$ hat, je nachdem $m\equiv0,1,2,3\ (\mathrm{mod.}\ 4)$. Ist $a$ negativ, so erhält man durch einen ähnlichen Schluss $\alpha^{\prime\prime}$ negativ, $\alpha^{\prime\prime\prime}$ positiv und entweder $>$ oder $=\alpha^{\prime\prime}$; $\alpha^{\prime\prime\prime\prime}$ positiv und $>\alpha^{\prime\prime\prime}$; $\alpha^{\prime\prime\prime\prime\prime}$ negativ und $>\alpha^{\prime\prime\prime\prime}$ usw.,
\SourceLeaf{180}
sodass die Folge $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ usw. fortwährend wächst und das Glied $\alpha^m$ das Vorzeichen $+,-,-,+$ hat, je nachdem $m\equiv0,1,2,3\ (\mathrm{mod.}\ 4)$.

\Needspace{32\baselineskip}
3) Auf diese Weise findet man, dass alle vier unendlichen Folgen $\alpha^{\prime},\alpha^{\prime\prime},\alpha^{\prime\prime\prime}$ usw., $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ usw.; $\alpha^{\prime},\alpha,{}^{\prime}\alpha,{}^{\prime\prime}\alpha$ usw.; $\gamma,{}^{\prime}\gamma,{}^{\prime\prime}\gamma$ usw. fortwährend wachsen, also auch die folgenden, mit ihnen identischen Folgen: $\beta,\beta^{\prime},\beta^{\prime\prime}$ usw.; ${}^{\prime}\delta,\delta,\delta^{\prime},\delta^{\prime\prime}$ usw.; $\beta,{}^{\prime}\beta,{}^{\prime\prime}\beta$ usw.; ${}^{\prime}\delta,{}^{\prime\prime}\delta$ usw. Je nachdem $m\equiv0,1,2,3\ (\mathrm{mod.}\ 4)$, lauten die Vorzeichen
\[
\begin{array}{ll}
\text{von }\alpha^m,\quad +\ \pm\ -\ \mp;&\text{von }\beta^m,\quad \pm\ -\ \mp\ +\\[6pt]
\text{von }\gamma^m,\quad \pm\ +\ \mp\ -;&\text{von }\delta^m,\quad +\ \mp\ -\ \pm\\[6pt]
\text{von }{}^m\alpha,\quad +\ \pm\ -\ \mp;&\text{von }{}^m\beta,\quad \mp\ +\ \pm\ -\\[6pt]
\text{von }{}^m\gamma,\quad \mp\ -\ \pm\ +;&\text{von }{}^m\delta,\quad +\ \mp\ -\ \pm
\end{array}
\]
wobei die oberen Vorzeichen für positives $a$, die unteren für negatives $a$ gelten. Besonders ist folgende Eigenschaft zu beachten: Bezeichnet $m$ einen beliebigen positiven Index, so haben $\alpha^m$ und $\gamma^m$ dasselbe Vorzeichen, wenn $a$ positiv ist. Entgegengesetzte, wenn $a$ negativ ist, und ebenso $\beta^m$ und $\delta^m$; dagegen haben ${}^m\alpha$ und ${}^m\gamma$ oder ${}^m\beta$ und ${}^m\delta$ dasselbe Vorzeichen, wenn $a$ negativ ist, und entgegengesetzte, wenn $a$ positiv ist.

4) In der Bezeichnung von Artikel~27 lässt sich die Größe von $\alpha^m$ usw. bequem so ausdrücken. Man setze
\[
\begin{gathered}
\mp h^{\prime}=k^{\prime},\quad \pm h^{\prime\prime}=k^{\prime\prime},\quad \mp h^{\prime\prime\prime}=k^{\prime\prime\prime}\text{ usw.}\\
\pm h=k,\quad \mp{}^{\prime}h={}^{\prime}k,\quad \pm{}^{\prime\prime}h={}^{\prime\prime}k\text{ usw.}
\end{gathered}
\]
sodass alle $k^{\prime},k^{\prime\prime}$ usw., $k,{}^{\prime}k$ usw. positive Zahlen sind:
{\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{ll}
\alpha^m=\pm[k^{\prime\prime},k^{\prime\prime\prime},k^{\prime\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} k^{m-1}];&\beta^m=\pm[k^{\prime\prime},k^{\prime\prime\prime},k^{\prime\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp} {k^m]}\\[6pt]
\gamma^m=\pm[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp} k^{m-1}];&\delta^m=\pm[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp} k^m]\\[6pt]
{}^m\alpha=\pm[k,{}^{\prime}k,{}^{\prime\prime}k\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}{}^{m-1}k];&{}^m\beta=\pm[k,{}^{\prime}k,{}^{\prime\prime}k\mathinner{\ldotp\ldotp\ldotp\ldotp}{}^{m-2}k]\\[6pt]
{}^m\gamma=\pm[{}^{\prime}k,{}^{\prime\prime}k\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}{}^{m-1}k];&{}^m\delta=\pm[{}^{\prime}k,{}^{\prime\prime}k\mathinner{\ldotp\ldotp\ldotp\ldotp}{}^{m-2}k]
\end{array}
\]
}
Die \textit{Vorzeichen} müssen aber nach den gerade angegebenen Regeln bestimmt werden. Mit diesen Formeln, deren Beweis wir wegen seiner Einfachheit weglassen, lässt sich die Rechnung stets sehr schnell durchführen.
\SourceLeaf{181}

\Needspace{8\baselineskip}
\Article{190}

\textsc{Hilfssatz.} \textit{Bezeichnen $m,\mu,m^{\prime},n,\nu,n^{\prime}$ beliebige ganze Zahlen, von denen aber keine der letzten drei $=0$ ist, so behaupte ich: Liegt $\frac{\mu}{\nu}$ streng zwischen $\frac{m}{n}$ und $\frac{m^{\prime}}{n^{\prime}}$ und gilt $mn^{\prime}-nm^{\prime}={\mp1}$, so ist der Nenner $\nu$ größer als $n$ und $n^{\prime}$.}

\textit{Beweis.} Offenbar liegt $\mu nn^{\prime}$ zwischen $\nu mn^{\prime}$ und $\nu nm^{\prime}$ und unterscheidet sich daher von jeder Grenze um weniger als die Grenzen voneinander; \textit{das heißt}, es gilt $\nu mn^{\prime}-\nu nm^{\prime}>\mu nn^{\prime}-\nu mn^{\prime}$ und $>\mu nn^{\prime}-\nu nm^{\prime}$, oder $\nu>n^{\prime}(\mu n-\nu m)$ und $>n(\mu n^{\prime}-\nu m^{\prime})$. Da $\mu n-\nu m$ sicher nicht $=0$ ist (sonst wäre $\frac{\mu}{\nu}=\frac{m}{n}$, im Widerspruch zur Voraussetzung), auch nicht $\mu n^{\prime}-\nu m^{\prime}=0$ (aus ähnlichem Grund), sondern beide mindestens $=1$ sind, folgt $\nu>n^{\prime}$ und $>n$. \textit{W.\,z.\,b.\,w.}

Also kann $\nu$ offenbar nicht $=1$ sein; \textit{das heißt}, gilt $mn^{\prime}-nm^{\prime}=\pm1$, so kann zwischen den Brüchen $\frac{m}{n}$, $\frac{m^{\prime}}{n^{\prime}}$ keine ganze Zahl liegen. Daher kann auch die Null nicht zwischen ihnen liegen, \textit{das heißt}, diese Brüche können keine entgegengesetzten Vorzeichen haben.

\clearpage
%% ---- begin sections/fifth_section_191_192.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{191}

\textsc{Satz.} \textit{Geht eine reduzierte Form $(a,b,-a^{\prime})$ mit Determinante $D$ durch die Substitution $\alpha,\beta,\gamma,\delta$ in die reduzierte Form $(A,B,-A^{\prime})$ mit derselben Determinante über, so liegt} erstens \textit{$\frac{\pm\surd D-b}{a}$ zwischen $\frac{\alpha}{\gamma}$ und $\frac{\beta}{\delta}$ (sofern weder $\gamma$ noch $\delta=0$ ist, also beide Grenzen endlich sind), wobei das obere Vorzeichen zu nehmen ist, wenn keine der beiden Grenzen das zu $a$ entgegengesetzte Vorzeichen hat (oder deutlicher: wenn entweder beide das Vorzeichen dieses Koeffizienten haben oder eine dieses Vorzeichen hat und die andere $=0$ ist), das untere, wenn keine dasselbe Vorzeichen hat wie $a$;} zweitens \textit{$\frac{\pm\surd D+b}{a^{\prime}}$ zwischen $\frac{\gamma}{\alpha}$ und $\frac{\delta}{\beta}$ (sofern weder $\alpha$ noch $\beta=0$ ist), wobei das obere Vorzeichen zu nehmen ist, wenn keine Grenze das zu $a^{\prime}$ (oder $a$) entgegengesetzte Vorzeichen hat, das untere, wenn keine dasselbe Vorzeichen hat wie $a^{\prime}$}\HistoricalNote{*)}{Andere Fälle können offenbar nicht auftreten, da nach dem vorigen Artikel wegen $\alpha\delta-\beta\gamma=\pm1$ die beiden Grenzen weder entgegengesetzte Vorzeichen haben noch beide zugleich $=0$ sein können.}.

\textit{Beweis.} Wir haben die Gleichungen
\[
\begin{array}{rcll}
a\alpha\alpha+2b\alpha\gamma-a^{\prime}\gamma\gamma&=&A&\qquad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\qquad[1]\\[4pt]
a\beta\beta+2b\beta\delta-a^{\prime}\delta\delta&=&-A^{\prime}&\qquad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\qquad[2]
\end{array}
\]
Daraus folgt
\[
\begin{array}{rcll}
\dfrac{\alpha}{\gamma}&=&\dfrac{\pm\surd\bigl(D+\frac{aA}{\gamma\gamma}\bigr)-b}{{a}}&\qquad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\qquad[3]\\[12pt]
\dfrac{\beta}{\delta}&=&\dfrac{\pm\surd\bigl(D-\frac{aA^{\prime}}{\delta\delta}\bigr)-b}{a}&\qquad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\qquad[4]
\end{array}
\]
\SourceLeaf{182}
\begin{equation*}
\frac{\gamma}{\alpha}=\frac{\pm\surd\bigl(D-\frac{a^{\prime}A}{\alpha\alpha}\bigr)+b}{a^{\prime}}
\quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[5]}
\end{equation*}
\begin{equation*}
\frac{\delta}{\beta}=\frac{\pm\surd\bigl(D+\frac{a^{\prime}A^{\prime}}{\beta\beta}\bigr)+b}{a^{\prime}}
\quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[6]}
\end{equation*}
Die Gleichung 3, 4. 5, 6 ist jeweils wegzulassen, wenn $\gamma,\delta,\alpha,\beta$ entsprechend $=0$ ist. --- Es bleibt aber offen, welche \textit{Vorzeichen} den Wurzelgrößen zu geben sind. Dies entscheiden wir so.

In [3] und [4] müssen offenbar die oberen Vorzeichen genommen werden, wenn weder $\frac{\alpha}{\gamma}$ noch $\frac{\beta}{\delta}$ das zu $a$ entgegengesetzte Vorzeichen hat; denn beim unteren Vorzeichen würden $\frac{a\alpha}{\gamma}$ und $\frac{a\beta}{\delta}$ negative Größen. Da aber $A$ und $A^{\prime}$ dasselbe Vorzeichen haben, liegt $\surd D$ zwischen $\surd\bigl(D+\frac{aA}{\gamma\gamma}\bigr)$ und $\surd\bigl(D-\frac{aA^{\prime}}{\delta\delta}\bigr)$ und daher in diesem Fall $\frac{\surd D-b}{a}$ zwischen $\frac{\alpha}{\gamma}$ und $\frac{\beta}{\delta}$. Damit ist der erste Teil des Satzes für den ersten Fall bewiesen.

Ebenso sieht man, dass in [5] und [6] die unteren Vorzeichen genommen werden müssen, wenn weder $\frac{\gamma}{\alpha}$ noch $\frac{\delta}{\beta}$ dasselbe Vorzeichen hat wie $a^{\prime}$ oder $a$, denn beim oberen Vorzeichen würden $\frac{a^{\prime}\gamma}{\alpha}$, $\frac{a^{\prime}\delta}{\beta}$ notwendig positive Größen. Daraus folgt sofort, dass $\frac{-\surd D+b}{a^{\prime}}$ in diesem Fall zwischen $\frac{\gamma}{\alpha}$ und $\frac{\delta}{\beta}$ liegt. Damit ist auch der zweite Teil des Satzes für den zweiten Fall bewiesen. Ließe sich ebenso leicht zeigen, dass in [3] und [4] die unteren Vorzeichen zu nehmen sind, wenn keine der Größen $\frac{\alpha}{\gamma}$, $\frac{\beta}{\delta}$ dasselbe Vorzeichen hat wie $a$, und in [5] und [6] die oberen, wenn weder $\frac{\gamma}{\alpha}$ noch $\frac{\delta}{\beta}$ das entgegengesetzte Vorzeichen hat, so würde ebenso folgen, dass im ersteren Fall $\frac{-\surd D-b}{a}$ zwischen $\frac{\alpha}{\gamma}$ und $\frac{\beta}{\delta}$ liegt, im letzteren $\frac{\surd D+b}{a^{\prime}}$ zwischen $\frac{\gamma}{\alpha}$ und $\frac{\delta}{\beta}$. Dann wären der erste Teil auch für den zweiten Fall und der zweite Teil für den ersten Fall bewiesen. Obwohl das nicht schwierig ist, geht es aber nicht ohne einige Umwege. Wir ziehen die folgende Methode vor.

Ist keine der Zahlen $\alpha,\beta.\gamma,\delta=0$, so haben $\frac{\alpha}{\gamma}$ und $\frac{\beta}{\delta}$ dieselben Vorzeichen wie $\frac{\gamma}{\alpha}$, $\frac{\delta}{\beta}$. Hat also keine dieser Größen dasselbe Vorzeichen wie $a^{\prime}$ oder $a$, sodass $\frac{-\surd D+b}{a^{\prime}}$ zwischen $\frac{\gamma}{\alpha}$ und $\frac{\delta}{\beta}$ liegt, so hat keine der Größen $\frac{\alpha}{\gamma}$, $\frac{\beta}{\delta}$ dasselbe Vorzeichen wie $a$, und $\frac{a^{\prime}}{-\surd D+b}=\frac{-\surd D-b}{a}$ liegt (wegen $aa^{\prime}=D-bb$) zwischen $\frac{\alpha}{\gamma}$ und $\frac{\beta}{\delta}$. Damit ist, sofern weder $\alpha$ noch $\beta=0$ ist, der erste Teil des Satzes auch für den zweiten Fall bewiesen (denn die Bedingung, dass weder $\gamma$ noch $\delta=0$ ist, steht bereits im Satz selbst). Ebenso hat, wenn keine der Zahlen $\alpha,\beta,\gamma,\delta=0$ ist
\SourceLeaf{183}
und weder $\frac{\alpha}{\gamma}$ noch $\frac{\beta}{\delta}$ das zu $a$ oder $a^{\prime}$ entgegengesetzte Vorzeichen hat, sodass ${\frac{\surd D-b}{a^{\prime}}}$ zwischen $\frac{\alpha}{\gamma}$ und $\frac{\beta}{\delta}$ liegt, auch keine der Größen $\frac{\gamma}{\alpha}$ und $\frac{\delta}{\beta}$ das zu $a^{\prime}$ entgegengesetzte Vorzeichen, und $\frac{a}{\surd D-b}=\frac{\surd D+b}{a^{\prime}}$ liegt zwischen $\frac{\gamma}{\alpha}$ und $\frac{\delta}{\beta}$. Damit ist für den Fall, dass weder $\gamma$ noch $\delta=0$ ist, der zweite Teil des Satzes auch für den zweiten Fall bewiesen.

Es bliebe also nur zu beweisen, dass der erste Teil des Satzes auch für den zweiten Fall gilt, wenn eine der Zahlen $\alpha,\beta$ $=0$ ist, und der zweite Teil für den ersten Fall, wenn entweder $\gamma$ oder $\delta=0$ ist. Aber \textit{alle diese Fälle sind unmöglich}. Für den \textit{ersten} Teil des Satzes nehmen wir an, weder $\gamma$ noch $\delta=0$ sei, $\frac{\alpha}{\gamma}$, $\frac{\beta}{\delta}$ hätten nicht dasselbe Vorzeichen wie $a$, und es sei 1) $\alpha=0$. Dann folgt aus der Gleichung $\alpha\delta-\beta\gamma=\pm1$, dass $\beta=\pm1$, $\gamma=\pm1$ ist. Aus [1] folgt $A=-a^{\prime}$, also haben $A$ und $a^{\prime}$ und damit auch $a$ und $A^{\prime}$ entgegengesetzte Vorzeichen; daher gilt $\surd\bigl(D-\frac{aA^{\prime}}{\delta\delta}\bigr)>\surd D>b$. In [4] ist somit das untere Vorzeichen zu nehmen, denn beim oberen hätte $\frac{\beta}{\delta}$ offenbar dasselbe Vorzeichen wie $a$. Also gilt $\frac{\beta}{\delta}>\frac{-\surd D-b}{a}>1$ (weil nach der Definition einer reduzierten Form $a<\surd D+b$ ist), \textit{was widersinnig ist}, da $\beta=\pm1$ und $\delta$ nicht $=0$ ist. --- 2) Sei $\beta=0$. Dann folgt aus der Gleichung $\alpha\delta-\beta\gamma=\pm1$, dass $\alpha=\pm1$, $\delta=\pm1$ ist. Aus [2] folgt $-A^{\prime}=-a^{\prime}$, sodass $a^{\prime}$ und $a$ und $A$ dasselbe Vorzeichen haben; daher gilt ${\surd\bigl(D+\frac{aA}{\alpha\alpha}\bigr)}>\surd D>b$. In [3] ist somit das untere Vorzeichen zu nehmen, denn beim oberen hätte $\frac{\alpha}{\gamma}$ dasselbe Vorzeichen wie $a$. Also gilt $\frac{\alpha}{\gamma}>\frac{-\surd D-b}{a}>1$, \textit{was widersinnig ist}, aus demselben Grund wie zuvor. --- Für den \textit{zweiten} Teil nehmen wir an, weder $\alpha$ noch $\beta=0$ sei, $\frac{\gamma}{\alpha}$, $\frac{\delta}{\beta}$ hätten nicht das zu $a^{\prime}$ entgegengesetzte Vorzeichen, und es sei 1) $\gamma=0$. Aus der Gleichung $\alpha\delta-\beta\gamma=\pm1$ folgt $\alpha=\pm1$, $\delta=\pm1$. Aus [1] folgt $A=a$, sodass $a^{\prime}$ und $A^{\prime}$ dasselbe Vorzeichen haben; daher gilt $\surd\bigl(D+\frac{a^{\prime}A^{\prime}}{\beta\beta}\bigr)>\surd D>b$. In [6] ist also das obere Vorzeichen zu nehmen, denn beim unteren hätte $\frac{\delta}{\beta}$ das zu $a^{\prime}$ entgegengesetzte Vorzeichen. Somit gilt $\frac{\delta}{\beta}>\frac{\surd D+b}{a^{\prime}}>1$, \textit{was widersinnig ist}, da $\delta=\pm1$ und $\beta$ nicht $=0$ ist. Ist schließlich 2) $\delta=0$, so folgt aus $\alpha\delta-\beta\gamma=\pm1$, dass $\beta=\pm1$, $\gamma=\pm1$ ist, und damit aus [2], dass $-A^{\prime}=a$. Daraus folgt $\surd\bigl(D-\frac{a^{\prime}A}{\alpha\alpha}\bigr)>\surd D>b$, weshalb in [5] das obere Vorzeichen zu nehmen ist. Also gilt $\frac{\gamma}{\alpha}>\frac{\surd D+b}{a^{\prime}}>1$, \textit{was widersinnig ist}. --- \mbox{Damit ist der Satz in seinem ganzen Umfang bewiesen.}

\Needspace{9\baselineskip}
Da die Differenz zwischen $\frac{\alpha}{\gamma}$ und $\frac{\beta}{\delta}$ $=\frac{1}{\gamma\delta}$ ist, ist die Differenz zwischen $\frac{\pm\surd D-b}{a}$ und $\frac{\alpha}{\gamma}$ oder $\frac{\beta}{\delta}$ $<\frac{1}{\gamma\delta}$; und zwischen $\frac{\pm\surd D-b}{a}$ und $\frac{\alpha}{\gamma}$ oder zwischen jener Größe und $\frac{\beta}{\delta}$ kann kein Bruch liegen, dessen Nenner nicht größer als $\gamma$ oder $\delta$ ist (\textit{voriger Hilfssatz}). --- Ebenso ist die Differenz der Größe ${\frac{\pm\surd D+b}{a}}$ zum Bruch $\frac{\gamma}{\alpha}$ oder $\frac{\delta}{\beta}$
\SourceLeaf{184}
kleiner als $\frac{1}{\alpha\beta}$, und zwischen jener Größe und einem dieser Brüche kann kein Bruch liegen, dessen Nenner nicht größer als $\alpha$ und $\beta$ ist.

\Needspace{8\baselineskip}
\Article{192}
Wendet man den vorigen Satz auf den Algorithmus von Artikel~188 an, so folgt, dass die Größe $\frac{\surd D-b}{a}$, die wir mit $L$ bezeichnen, zwischen $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ und $\frac{\beta^{\prime}}{\delta^{\prime}}$, zwischen $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ und $\frac{\beta^{\prime\prime}}{\delta^{\prime\prime}}$, zwischen $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ und $\frac{\beta^{\prime\prime\prime}}{\delta^{\prime\prime\prime}}$ usw. liegt (denn aus dem Ende von Artikel~189,~3 folgt leicht, dass keine dieser Grenzen das zu $a$ entgegengesetzte Vorzeichen hat, weshalb der Wurzelgröße $\surd D$ das positive Vorzeichen zu geben ist), also zwischen $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ und $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, zwischen $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ und $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ usw. Daher liegen alle Brüche $\frac{\alpha^{\prime}}{\gamma^{\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime}}$ usw. auf derselben Seite von $L$ und alle $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime\prime}}$ usw. auf der anderen. Da aber $\gamma^{\prime}<\gamma^{\prime\prime\prime}$ gilt, liegt $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ \textit{außerhalb} des Intervalls zwischen $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ und $L$, und aus ähnlichem Grund $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ außerhalb von $L$ und $\frac{\alpha^{\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ außerhalb von $L$ und $\frac{\alpha^{\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime}}$ usw. Daher liegen diese Größen offenbar in folgender Reihenfolge:
\[
\frac{\alpha^{\prime}}{\gamma^{\prime}},\ \frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}},\ \frac{\alpha^{\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime}}\mathinner{\ldotp\ldotp\ldotp} L\mathinner{\ldotp\ldotp\ldotp}\frac{\alpha^{\prime\prime\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime\prime\prime}},\ \frac{\alpha^{\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime}},\ \frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}
\]
Die Differenz zwischen $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ und $L$ ist aber kleiner als die Differenz zwischen $\frac{\alpha^{\prime}}{\gamma^{\prime}}$ und $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, \textit{das heißt}, $<\frac{1}{\gamma^{\prime}\gamma^{\prime\prime}}$, und ebenso ist die Differenz zwischen $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$ und $L$ $<\frac{1}{\gamma^{\prime\prime}\gamma^{\prime\prime\prime}}$ usw. Daher nähern sich die Brüche $\frac{\alpha^{\prime}}{\gamma^{\prime}}$, $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ usw. der Grenze $L$ immer mehr, und da $\gamma^{\prime},\gamma^{\prime\prime},\gamma^{\prime\prime\prime}$ fortwährend ins Unendliche wachsen, kann die Differenz der Brüche zur Grenze kleiner als jede gegebene Größe werden.

Nach Artikel~189 hat keine der Größen $\frac{\gamma}{\alpha}$, $\frac{{}^{\prime}\gamma}{{}^{\prime}\alpha}$, $\frac{{}^{\prime\prime}\gamma}{{}^{\prime\prime}\alpha}$ usw. dasselbe Vorzeichen wie $a$. Durch einen ganz ähnlichen Schluss wie zuvor folgt daraus, dass jene Größen und $\frac{-\surd D+b}{a^{\prime}}$, die wir mit $L^{\prime}$ bezeichnen, in folgender Reihenfolge liegen:
\[
\frac{\gamma}{\alpha},\ \frac{{}^{\prime\prime}\gamma}{{}^{\prime\prime}\alpha},\ \frac{{}^{\prime\prime\prime\prime}\gamma}{{}^{\prime\prime\prime\prime}\alpha}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp} L^{\prime}\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp}\frac{{}^{\prime\prime\prime\prime\prime}\gamma}{{}^{\prime\prime\prime\prime\prime}\alpha},\ \frac{{}^{\prime\prime\prime}\gamma}{{}^{\prime\prime\prime}\alpha},\ \frac{{}^{\prime}\gamma}{{}^{\prime}\alpha}
\]
Die Differenz zwischen $\frac{\gamma}{\alpha}$ und $L^{\prime}$ ist kleiner als $\frac{1}{{}^{\prime}\alpha\alpha}$, die Differenz zwischen $\frac{{}^{\prime}\gamma}{{}^{\prime}\alpha}$ und $L^{\prime}$ kleiner als $\frac{1}{{}^{\prime\prime}\alpha{}^{\prime}\alpha}$ usw. Daher nähern sich die Brüche $\frac{\gamma}{\alpha}$, $\frac{{}^{\prime}\gamma}{{}^{\prime}\alpha}$ usw. immer mehr $L^{\prime}$, und die Differenz kann kleiner als jede gegebene Größe werden.

Im \textit{Beispiel} von Artikel~188 gilt $L=\frac{\surd79-{8}}{3}=0{,}2960648$, und die Näherungsbrüche sind $\frac{0}{1}$, $\frac{1}{3}$, $\frac{2}{7}$, $\frac{3}{10}$, $\frac{5}{17}$, $\frac{8}{27}$, $\frac{45}{152}$, $\frac{143}{483}$ usw. Dabei ist $\frac{143}{483}=0{,}2960662$. --- Dort gilt auch $L^{\prime}=\frac{-\surd79+{8}}{5}=-0{,}1776388$, und die Näherungsbrüche sind $\frac{0}{1}$, $-\frac{1}{5}$, $-\frac{1}{6}$, $-\frac{2}{11}$, $-\frac{3}{17}$, $-\frac{8}{45}$, $-\frac{27}{152}$, $-\frac{143}{805}$ usw. Es ist aber $\frac{143}{805}=0{,}1776397$.

\clearpage
%% ---- begin sections/fifth_section_193.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{185}
\Needspace{8\baselineskip}
\Article{193}
\textsc{Satz.} \textit{Sind die reduzierten Formen $f$, $F$ eigentlich äquivalent, so ist die eine in der Periode der anderen enthalten.}

Sei $f=(a,b,-a^{\prime})$, $F=(A,B,-A^{\prime})$, die Determinante dieser Formen sei $D$, und die erste gehe durch die eigentliche Substitution $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{D}$ in die zweite über. Dann behaupte ich: Wenn wir die Periode der Form $f$ suchen und wie in Artikel 188 die nach beiden Seiten unendliche Folge der reduzierten Formen und der Transformationen von $f$ in diese bestimmen, so ist \textit{entweder} $+\mathfrak{A}$ einem Glied der Folge $\mathinner{\ldotp\ldotp\ldotp}{}^{\prime\prime}\alpha,{}^{\prime}\alpha,\alpha,\alpha^{\prime},\alpha^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}$ gleich, und wenn wir dieses $=\alpha^m$ setzen, ist $+\mathfrak{B}$ $=\beta^m$, $+\mathfrak{C}=\gamma^m$, $+\mathfrak{D}=\delta^m$; \textit{oder} $-\mathfrak{A}$ ist einem Glied $\alpha^m$ gleich, und $-\mathfrak{B},-\mathfrak{C},-\mathfrak{D}$ sind der Reihe nach $=\beta^m,\gamma^m,\delta^m$ (wobei $m$ auch einen negativen Index bezeichnen kann). In beiden Fällen ist $F$ offenbar mit $f^m$ identisch.

\textit{Beweis.} I. Wir haben die vier Gleichungen
\begin{align*}
a\mathfrak{A}\mathfrak{A}+2b\mathfrak{A}\mathfrak{C}-a^{\prime}\mathfrak{C}\mathfrak{C}&=A \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[1]}\\
a\mathfrak{A}\mathfrak{B}+b(\mathfrak{A}\mathfrak{D}+\mathfrak{B}\mathfrak{C})-a^{\prime}\mathfrak{C}\mathfrak{D}&=B \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[2]}\\
a\mathfrak{B}\mathfrak{B}+2b\mathfrak{B}\mathfrak{D}-a^{\prime}\mathfrak{D}\mathfrak{D}&=-A^{\prime} \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[3]}\\
\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}&=1 \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[4]}
\end{align*}
Wir betrachten \textit{zuerst} den Fall, dass eine der Zahlen $\mathfrak{A}\ \mathfrak{B},\mathfrak{C},\mathfrak{D}=0$ ist.

$1^{\circ}$ Ist $\mathfrak{A}=0$, so folgt aus [4] $\mathfrak{B}\mathfrak{C}=-1$, also $\mathfrak{B}=\pm1$, $\mathfrak{C}=\mp1$. Dann ergibt [1] $-a^{\prime}=A$ und [2] $-b\pm a^{\prime}\mathfrak{D}=B$ oder $B\equiv-b\ (\mathrm{mod.}\ a^{\prime}\text{ oder }A)$. Daraus folgt, dass die Form $(A,B,-A^{\prime})$ der Form $(a,b,-a^{\prime})$ nach rechts benachbart ist. Da die erste reduziert ist, muss sie mit $f^{\prime}$ identisch sein. Also ist $B=b^{\prime}$, und aus [2] folgt $b+b^{\prime}=-a^{\prime}\mathfrak{C}\mathfrak{D}=\pm a^{\prime}\mathfrak{D}$; wegen $\frac{b+b^{\prime}}{-a^{\prime}}=h^{\prime}$ erhalten wir $\mathfrak{D}=\mp h^{\prime}$. Wir schließen, dass $\mp\mathfrak{A},\mp\mathfrak{B},\mp\mathfrak{C},\mp\mathfrak{D}$ der Reihe nach $=0,-1,+1,h^{\prime}$ oder $=\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$ sind.

$2^{\circ}$ Ist $\mathfrak{B}=0$, so ergibt [4] $\mathfrak{A}=\pm1$, $\mathfrak{D}=\pm1$; [3] ergibt $a^{\prime}=A^{\prime}$; und [2] ergibt $b\mp a^{\prime}\mathfrak{C}=B$ oder $b\equiv B\ (\mathrm{mod.}\ a^{\prime})$. Da sowohl $f$ als auch $F$ reduzierte Formen sind, liegen sowohl $b$ als auch $B$ zwischen $\surd D$ und $\surd D\mp a^{\prime}$ (je nachdem, ob $a^{\prime}$ positiv oder negativ ist, Artikel 185, 5). Daher muss $b=B$ und $\mathfrak{C}=0$ sein. Somit sind die Formen $f$, $F$ identisch, und es gilt der Reihe nach $\pm\mathfrak{A},\pm\mathfrak{B},\pm\mathfrak{C},\pm\mathfrak{D}=1,0,0,1=\alpha,\beta,\gamma\ \delta$.

$3^{\circ}$ Ist $\mathfrak{C}=0$, so ergibt [4] $\mathfrak{A}=\pm1$, $\mathfrak{D}=\pm1$; [1] ergibt $a=A$; und [2] ergibt $\pm a\mathfrak{B}+b=B$ oder $b\equiv B\ (\mathrm{mod.}\ a)$. Da aber sowohl $b$ als auch $B$ zwischen $\surd D$
\SourceLeaf{186}
und $\surd D\mp a$ liegen, muss $B=b$ und $\mathfrak{B}=0$ sein. Dieser Fall unterscheidet sich also nicht vom vorhergehenden.

$4^{\circ}$ Ist $\mathfrak{D}=0$, so ergibt [4] $\mathfrak{B}=\pm1$, $\mathfrak{C}=\mp1$; [3] ergibt $a=-A^{\prime}$; und [2] ergibt $\pm a\mathfrak{A}-b=B$ oder $B\equiv-b\ (\mathrm{mod.}\ a)$. Daher ist $F$ der Form $f$ nach links benachbart und somit mit der Form ${}^{\prime}f$ identisch. Wegen $\frac{{}^{\prime}b+b}{a}=h$ und $B={}^{\prime}b$ erhalten wir $\pm\mathfrak{A}=h$. Wir schließen, dass $\pm\mathfrak{A},\pm\mathfrak{B},\pm\mathfrak{C},\pm\mathfrak{D}$ der Reihe nach $=h,1,-1,0$, $={}^{\prime}\alpha,{}^{\prime}\beta,{}^{\prime}\gamma,{}^{\prime}\delta$ sind.

Es bleibt der Fall, dass keine der Zahlen $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{D}=0$ ist. Nach dem Hilfssatz in Artikel 190 haben dann die Größen $\frac{\mathfrak{A}}{\mathfrak{C}}$, $\frac{\mathfrak{B}}{\mathfrak{D}}$, $\frac{\mathfrak{C}}{\mathfrak{A}}$, $\frac{\mathfrak{D}}{\mathfrak{B}}$ dasselbe Vorzeichen. Daraus ergeben sich zwei Fälle, denn dieses Vorzeichen kann entweder mit dem von $a$, $a^{\prime}$ übereinstimmen oder ihm entgegengesetzt sein.

II. Haben $\frac{\mathfrak{A}}{\mathfrak{C}}$, $\frac{\mathfrak{B}}{\mathfrak{D}}$ dasselbe Vorzeichen wie $a$, so liegt die Größe $\frac{\surd D-b}{a}$ (die wir mit $L$ bezeichnen werden) zwischen diesen Brüchen (Artikel 191). Wir werden nun beweisen, dass $\frac{\mathfrak{A}}{\mathfrak{C}}$ einem der Brüche $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime\prime}}{\gamma^{\prime\prime\prime\prime}}$ usw. gleich ist und $\frac{\mathfrak{B}}{\mathfrak{D}}$ dem unmittelbar folgenden; ist also $\frac{\mathfrak{A}}{\mathfrak{C}}$ $=\frac{\alpha^m}{\gamma^m}$, so ist $\frac{\mathfrak{B}}{\mathfrak{D}}$ $=\frac{\alpha^{m+1}}{\gamma^{m+1}}$. Im vorhergehenden Artikel haben wir gezeigt, dass die Größen $\frac{\alpha^{\prime}}{\gamma^{\prime}}$, $\frac{\alpha^{\prime\prime}}{\gamma^{\prime\prime}}$, $\frac{\alpha^{\prime\prime\prime}}{\gamma^{\prime\prime\prime}}$ usw. (die wir kurz mit (1), (2), (3) usw. bezeichnen werden) zusammen mit $L$ die folgende Reihenfolge (I) einhalten: $(1),(3),(5)\mathinner{\ldotp\ldotp\ldotp} L\mathinner{\ldotp\ldotp\ldotp}(6),(4),(2)$. Die erste dieser Größen ist $=0$ (wegen $\alpha^{\prime}=0$); alle anderen haben dasselbe Vorzeichen wie $L$ oder $a$. Nach Voraussetzung haben aber $\frac{\mathfrak{A}}{\mathfrak{C}}$, $\frac{\mathfrak{B}}{\mathfrak{D}}$ (für die wir $\mathfrak{M},\mathfrak{N}$ schreiben werden) dasselbe Vorzeichen. Offenbar liegen diese Größen also rechts von (1) (oder, wenn man lieber will, auf derselben Seite wie $L$); da $L$ zwischen ihnen liegt, liegt die eine rechts von $L$, die andere links davon. Wir können leicht zeigen, dass $\mathfrak{M}$ nicht rechts von (2) liegen kann. Sonst läge nämlich $\mathfrak{N}$ zwischen (1) und $L$. Daraus würde \textit{erstens} folgen, dass (2) zwischen $\mathfrak{M}$ und $\mathfrak{N}$ liegt und daher der Nenner des Bruchs (2) größer ist als der von $\mathfrak{N}$ (Artikel 190); \textit{zweitens}, dass $\mathfrak{N}$ zwischen (1) und (2) liegt und daher der Nenner von $\mathfrak{N}$ größer ist als der von (2). \textit{Das ist ein Widerspruch.}

Nehmen wir an, $\mathfrak{M}$ sei keinem der Brüche (2), (3), (4) usw. gleich, und sehen wir, was daraus folgt. Liegt der Bruch $\mathfrak{M}$ links von $L$, so muss er offenbar entweder zwischen (1) und (3), zwischen (3) und (5), zwischen (5) und (7) usw. liegen (denn $L$ ist irrational, also sicher von $\mathfrak{M}$ verschieden, und die Brüche (1), (3), (5) usw. können $L$ näher kommen als jede gegebene Größe, die von $L$ verschieden ist). Liegt dagegen $\mathfrak{M}$ rechts von $L$, so liegt es notwendig entweder zwischen (2) und (4), zwischen (4) und (6), zwischen (6) und (8) usw. Nehmen wir also an, $\mathfrak{M}$ liege zwischen
\SourceLeaf{187}
$(m)$ und $(m+2)$. Offenbar liegen dann die Größen $\mathfrak{M},(m),(m+1),(m+2),L$ in der folgenden Reihenfolge:
\begin{center}
(II)\HistoricalNote{*)}{Es spielt hier keine Rolle, ob die Reihenfolge in (II) dieselbe wie in (I) oder die entgegengesetzte ist, \textit{d.h.}, ob $(m)$ auch in (I) links von $L$ oder rechts davon liegt.}:\qquad $(m),\ (\mathfrak{M}),\ (m+2),\ L,\ (m+1)$
\end{center}
Dann muss $\mathfrak{N}=(m+1)$ sein. Denn $\mathfrak{N}$ liegt rechts von $L$. Läge es aber auch rechts von $(m+1)$, so läge $(m+1)$ zwischen $\mathfrak{M}$ und $\mathfrak{N}$, woraus $\gamma^{m+1}>\mathfrak{C}$ folgt; dagegen läge $\mathfrak{M}$ zwischen $(m)$ und $(m+1)$, woraus $\mathfrak{C}>\gamma^{m+1}$ folgt (Artikel 190), \textit{ein Widerspruch}. Läge dagegen $\mathfrak{N}$ links von $(m+1)$, also zwischen $(m+2)$ und $(m+1)$, so wäre $\mathfrak{D}>\gamma^{m+2}$; und weil $(m+2)$ zwischen $\mathfrak{M}$ und $\mathfrak{N}$ liegt, wäre $\gamma^{m+2}>\mathfrak{D}$, \textit{ein Widerspruch}. Also gilt $\mathfrak{N}=(m+1)$ oder $\frac{\mathfrak{B}}{\mathfrak{D}}=\frac{\alpha^{m+1}}{\gamma^{m+1}}=\frac{\beta^m}{\delta^m}$.

Da $\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}=1$, ist $\mathfrak{B}$ zu $\mathfrak{D}$ teilerfremd, und aus demselben Grund ist $\beta^m$ zu $\delta^m$ teilerfremd. Daher kann die Gleichung $\frac{\mathfrak{B}}{\mathfrak{D}}=\frac{\beta^m}{\delta^m}$ offenbar nur gelten, wenn entweder $\mathfrak{B}=\beta^m$, $\mathfrak{D}=\delta^m$ oder $\mathfrak{B}=-\beta^m$, $\mathfrak{D}=-\delta^m$ ist. Da nun die Form $f$ durch die eigentliche Substitution $\alpha^m,\beta^m,\gamma^m,\delta^m$ in die Form $f^m$ übergeht, die gleich $(\pm a^m,b^m,\mp a^{m+1})$ ist, haben wir die Gleichungen
\begin{align*}
a\alpha^m\alpha^m+2b\alpha^m\gamma^m-a^{\prime}\gamma^m\gamma^m&=\pm a^m \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[5]}\\
a\alpha^m\beta^m+b(\alpha^m\delta^m+\beta^m\gamma^m)-a^{\prime}\gamma^m\delta^m&=b^m \quad \mathinner{\ldotp\ldotp\ldotp\ldotp} \tag*{[6]}\\
a\beta^m\beta^m+2b\beta^m\delta^m-a^{\prime}\delta^m\delta^m&=\mp a^{m+1} \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[7]}\\
\alpha^m\delta^m-\beta^m\gamma^m&=1 \quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{[8]}
\end{align*}
Daraus folgt (aus den Gleichungen 7 und 3) $\mp a^{m+1}=-A^{\prime}$. Multiplizieren wir ferner Gleichung [2] mit $\alpha^m\delta^m-\beta^m\gamma^m$ und Gleichung [6] mit $\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}$ und subtrahieren, so bestätigt man durch Ausmultiplizieren leicht, dass
\begin{equation*}
\begin{aligned}
B-b^m={}&(\mathfrak{C}\alpha^m-\mathfrak{A}\gamma^m)\bigl(a\mathfrak{B}\beta^m\\
&\qquad+b(\mathfrak{D}\beta^m+\mathfrak{B}\delta^m)-a^{\prime}\mathfrak{D}\delta^m\bigr)\\
&+(\mathfrak{B}\delta^m-\mathfrak{D}\beta^m)\bigl(a\mathfrak{A}\alpha^m\\
&\qquad+b(\mathfrak{C}\alpha^m+\mathfrak{A}\gamma^m)-a^{\prime}\mathfrak{C}\gamma^m\bigr)
\quad \mathinner{\ldotp\ldotp}
\end{aligned}
\tag*{[9]}
\end{equation*}
oder, da entweder $\beta^m=\mathfrak{B}$, $\delta^m=\mathfrak{D}$ oder $\beta^m=-\mathfrak{B}$, $\delta^m=-\mathfrak{D}$,
\[
\begin{aligned}
B-b^m&=\pm(\mathfrak{C}\alpha^m-\mathfrak{A}\gamma^m)(a\mathfrak{B}\mathfrak{B}+2b\mathfrak{B}\mathfrak{D}-a^{\prime}\mathfrak{D}\mathfrak{D})\\
&=\mp(\mathfrak{C}\alpha^m-\mathfrak{A}\gamma^m)A^{\prime}
\end{aligned}
\]
Also gilt $B\equiv b^m\ (\mathrm{mod.}\ A^{\prime})$. Da aber sowohl $B$ als auch $b^m$ zwischen $\surd D$ und $\surd D\mp A^{\prime}$ liegen, muss $B=b^m$ und daher $\mathfrak{C}\alpha^m-\mathfrak{A}\gamma^m=0$ oder $\frac{\mathfrak{A}}{\mathfrak{C}}=\frac{\alpha^m}{\gamma^m}$, \textit{d.h.}, $\mathfrak{M}=(m)$ sein.

So haben wir aus der Annahme, $\mathfrak{M}$ sei keiner der Größen (2), (3), (4) usw. gleich, hergeleitet, dass es tatsächlich einer von ihnen gleich ist. Nehmen wir dagegen von
\SourceLeaf{188}
Anfang an $\mathfrak{M}=(m)$ an, so gilt offenbar entweder $\mathfrak{A}=\alpha^m$, $\mathfrak{C}=\gamma^m$ oder $-\mathfrak{A}=\alpha^m$, $-\mathfrak{C}=\gamma^m$. In beiden Fällen folgt aus [1] und [5] $A=\pm a^m$ und aus [9] $B-b^m=\pm(\mathfrak{B}\delta^m-\mathfrak{D}\beta^m)A$ oder $B\equiv b^m\ (\mathrm{mod.}\ A)$. Wie oben schließen wir daraus $B=b^m$ und damit $\mathfrak{B}\delta^m=\mathfrak{D}\beta^m$. Weil $\mathfrak{B}$ zu $\mathfrak{D}$ und $\beta^m$ zu $\delta^m$ teilerfremd ist, gilt entweder $\mathfrak{B}=\beta^m$, $\mathfrak{D}=\delta^m$ oder $-\mathfrak{B}=\beta^m$, $-\mathfrak{D}=\delta^m$; also folgt aus [7] $-A^{\prime}=\mp a^{m+1}$. Daher sind die Formen $F$, $f^m$ identisch. Mithilfe der Gleichung $\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}=\alpha^m\delta^m-\beta^m\gamma^m$ lässt sich aber leicht beweisen, dass wir $+\mathfrak{B}=\beta^m$, $+\mathfrak{D}=\delta^m$ setzen müssen, wenn $+\mathfrak{A}=\alpha^m$, $+\mathfrak{C}=\gamma^m$ ist; dagegen $-\mathfrak{B}=\beta^m$, ${-\mathfrak{D}=-\delta^m}$, wenn $-\mathfrak{A}=\alpha^m$, $-\mathfrak{C}=\gamma^m$ ist. \textit{Damit ist die Behauptung bewiesen.}

III. Ist das Vorzeichen der Größen $\frac{\mathfrak{A}}{\mathfrak{C}}$ usw. dem von $a$ entgegengesetzt, so ist der Beweis dem vorhergehenden so ähnlich, dass es genügt, seine Hauptpunkte anzugeben. Es liegt $\frac{-\surd D+b}{a^{\prime}}$ zwischen $\frac{\mathfrak{C}}{\mathfrak{A}}$ und $\frac{\mathfrak{D}}{\mathfrak{B}}$. Der Bruch $\frac{\mathfrak{D}}{\mathfrak{B}}$ ist einem der Brüche
\begin{equation*}
\frac{{}^{\prime}\delta}{{}^{\prime}\beta},\ \frac{{}^{\prime\prime}\delta}{{}^{\prime\prime}\beta},\ \frac{{}^{\prime\prime\prime}\delta}{{}^{\prime\prime\prime}\beta}\text{ usw. gleich}
\quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{(I)}
\end{equation*}
\begin{equation*}
\text{setzen wir diesen }=\frac{{}^m\delta}{{}^m\beta},\qquad \frac{\mathfrak{C}}{\mathfrak{A}}\text{ ist dann }=\frac{{}^m\gamma}{{}^m\alpha}
\quad \mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp} \tag*{(II)}
\end{equation*}
Wir beweisen (I) wie folgt. Nehmen wir an, $\frac{\mathfrak{D}}{\mathfrak{B}}$ sei keinem jener Brüche gleich, so muss es zwischen zwei solchen Brüchen $\frac{{}^m\delta}{{}^m\beta}$ und $\frac{{}^{m+2}\delta}{{}^{m+2}\beta}$ liegen. Daraus folgt wie oben notwendig
\[
\frac{\mathfrak{C}}{\mathfrak{A}}=\frac{{}^{m+1}\delta}{{}^{m+1}\beta}=\frac{{}^m\gamma}{{}^m\alpha}
\]
und entweder $\mathfrak{A}={}^m\alpha$, $\mathfrak{C}={}^m\gamma$ oder $-\mathfrak{A}={}^m\alpha$, $-\mathfrak{C}={}^m\gamma$. Da aber $f$ durch die eigentliche Substitution ${}^m\alpha,{}^m\beta,{}^m\gamma,{}^m\delta$ in die Form
\[
{}^m f=(\pm{}^m a,{}^m b,\mp{}^{m-1}a)
\]
übergeht, ergeben sich drei Gleichungen. Aus diesen folgt zusammen mit den Gleichungen 1, 2, 3, 4 und mit ${}^m\alpha{}^m\delta-{}^m\beta{}^m\gamma=1$ wie oben, dass das erste Glied $A$ der Form $F$ gleich dem ersten Glied von ${}^m f$ ist und das mittlere Glied der ersten Form dem der zweiten modulo $A$ kongruent ist. Da beide Formen reduziert sind und somit das mittlere Glied beider zwischen $\surd D$ und $\surd D\mp A$ liegt, sind diese mittleren Glieder gleich. Daraus folgt $\frac{{}^m\delta}{{}^m\beta}=\frac{\mathfrak{D}}{\mathfrak{B}}$. Wir haben also hier die Richtigkeit der Behauptung (I) aus der Annahme hergeleitet, dass sie falsch sei.

Nehmen wir aber $\frac{{}^m\delta}{{}^m\beta}=\frac{\mathfrak{D}}{\mathfrak{B}}$ an, so beweisen wir auf genau dieselbe Weise und mit denselben Gleichungen,
\SourceLeaf{189}
dass auch ${\frac{{}^m\gamma}{{}^m\beta}}=\frac{\mathfrak{C}}{\mathfrak{A}}$ gilt, was (II) besagte. Mithilfe der Gleichungen $\mathfrak{A}\mathfrak{D}-\mathfrak{B}\mathfrak{C}=1$, ${}^m\alpha{}^m\delta-{}^m\beta{}^m\gamma=1$ folgt daraus, dass entweder
\[
\mathfrak{A}={}^m\alpha,\ \mathfrak{B}={}^m\beta,\ \mathfrak{C}={}^m\gamma,\ \mathfrak{D}={}^m\delta
\]
oder
\[
-\mathfrak{A}={}^m\alpha,\ -\mathfrak{B}={}^m\beta,\ -\mathfrak{C}={}^m\gamma,\ -\mathfrak{D}={}^m\delta
\]
ist und dass die Formen $F$, ${}^m f$ identisch sind. \textit{Damit ist die Behauptung bewiesen.}

\clearpage
%% ---- begin sections/fifth_section_194_196.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{194}
Da die Formen, die wir oben assoziiert genannt haben (Artikel 187, 6), stets uneigentlich äquivalent sind (Artikel 159), ist klar: Sind die reduzierten Formen $F$, $f$ uneigentlich äquivalent und ist die zu $F$ assoziierte Form $G$, so sind $f$, $G$ eigentlich äquivalent, und daher ist $G$ in der Periode von $f$ enthalten. Sind also die Formen $F$, $f$ sowohl eigentlich als auch uneigentlich äquivalent, so müssen sowohl $F$ als auch $G$ in der Periode von $f$ vorkommen. Diese Periode ist deshalb zu sich selbst assoziiert und enthält zwei ambige Formen (Artikel 187, 7). Das bestätigt auf schöne Weise den Satz in Artikel 165, aufgrund dessen wir bereits sicher sein konnten, dass es eine ambige Form gibt, die zu $F$, $f$ äquivalent ist.

\Needspace{8\baselineskip}
\Article{195}
\textsc{Aufgabe.} \textit{Für zwei beliebige gegebene Formen $\Phi$, $\varphi$ mit derselben Determinante entscheiden, ob sie äquivalent sind oder nicht.}

\textit{Lösung.} Wir suchen zwei reduzierte Formen $F$, $f$, die zu den gegebenen Formen $\Phi$, $\varphi$ der Reihe nach eigentlich äquivalent sind (Artikel 183). Je nachdem, ob diese nur eigentlich, nur uneigentlich, auf beide Arten oder auf keine Art äquivalent sind, sind auch die gegebenen Formen nur eigentlich, nur uneigentlich, auf beide Arten oder gar nicht äquivalent. Wir bestimmen die Periode einer der beiden reduzierten Formen, \textit{z.B.} die von $f$. Kommt die Form $F$ in dieser Periode vor, aber nicht zugleich die zu $F$ assoziierte Form, so liegt offenbar der \textit{erste} Fall vor; kommt dagegen diese assoziierte Form vor, aber nicht $F$ selbst, der \textit{zweite}; kommen beide vor, der \textit{dritte}; kommt keine vor, der \textit{vierte}.

\textit{Beispiel.} Gegeben seien die Formen $(129,92,65)$, $(42,59,81)$ mit der Determinante 79. Als dazu eigentlich äquivalente reduzierte Formen finden wir $(10,7,-3)$, $(5,8,-3)$. Die Periode der ersten ist $(10,7,-3)$, $(-3,8,5)$, $(5,7,-6)$, $(-6,5,9)$, $(9,4.\,-7)$, $(-7,3,10)$. Da darin die Form $(5,8,-3)$ selbst nicht vorkommt,
\SourceLeaf{190}
wohl aber ihre assoziierte Form $(-3,8,5)$, schließen wir, dass die gegebenen Formen nur uneigentlich äquivalent sind.

Teilen wir alle reduzierten Formen mit einer gegebenen Determinante wie oben (Artikel 187, 5) in Perioden $P$, $Q$, $R$ usw. ein und wählen wir aus jeder Periode eine beliebige Form, aus $P$ die Form $F$, aus $Q$ die Form $G$, aus $R$ die Form $H$ usw., so können unter diesen Formen $F,G,H$ usw. keine zwei eigentlich äquivalent sein. Jede andere Form mit derselben Determinante ist aber zu einer von ihnen eigentlich äquivalent, und zwar zu \textit{genau einer}. Offenbar lassen sich also \textit{alle Formen mit dieser Determinante in ebenso viele Klassen einteilen, wie es Perioden gibt}, indem wir die zu $F$ eigentlich äquivalenten Formen in die erste Klasse, die zu $G$ eigentlich äquivalenten in die zweite usw. aufnehmen. So sind alle Formen in derselben Klasse eigentlich äquivalent; Formen aus verschiedenen Klassen können dagegen nicht eigentlich äquivalent sein. Wir halten uns aber hier nicht bei diesem Thema auf, das wir unten ausführlicher behandeln werden.

\Needspace{8\baselineskip}
\Article{196}
\textsc{Aufgabe.} \textit{Für zwei gegebene eigentlich äquivalente Formen $\Phi$, $\varphi$ eine eigentliche Transformation der einen in die andere finden.}

\textit{Lösung.} Nach der Methode in Artikel 183 können wir zwei Folgen von Formen
\[
\Phi,\Phi^{\prime},\Phi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}\Phi^n\quad\text{und}\quad\varphi,\varphi^{\prime},\varphi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}\varphi^\nu
\]
finden, in denen jede Form zu ihrer Vorgängerin eigentlich äquivalent ist und deren letzte Formen $\Phi^n$, $\varphi^\nu$ reduziert sind. Da $\Phi$, $\varphi$ nach Voraussetzung eigentlich äquivalent sind, muss $\Phi^n$ in der Periode von $\varphi^\nu$ enthalten sein. Sei $\varphi^\nu=f$, und ihre Periode bis zur Form $\Phi^n$ sei
\[
f,\ f^{\prime},\ f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp} f^{m-1},\ \Phi^n
\]
sodass $\Phi^n$ in dieser Periode den Index $m$ hat. Wir bezeichnen die Formen, die den assoziierten Formen von
\begin{center}
$\Phi,\ \Phi^{\prime},\ \Phi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}\Phi^n$\quad entgegengesetzt sind, mit $\Psi,\ \Psi^{\prime},\ \Psi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp}\Psi^n$ der Reihe nach\HistoricalNote{*)}{Es entsteht also $\Psi$ aus $\Phi$, indem wir das erste und letzte Glied vertauschen und dem mittleren das entgegengesetzte Vorzeichen geben; ebenso bei den anderen.}.
\end{center}
Dann ist in der Folge
\SourceLeaf{191}
\[
\varphi,\ \varphi^{\prime},\ \varphi^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp} f,\ f^{\prime},\ f^{\prime\prime}\mathinner{\ldotp\ldotp\ldotp} f^{m-1},\ \Psi^{n-1},\ \Psi^{n-2}\mathinner{\ldotp\ldotp\ldotp}\Psi,\ \Phi
\]
jede Form ihrer Vorgängerin nach rechts benachbart. Daher können wir nach Artikel 177 eine eigentliche Transformation der ersten Form $\varphi$ in die letzte $\Phi$ finden. Bei den übrigen Formen der Folge ist das leicht zu sehen; für $f^{m-1}$, $\Psi^{n-1}$ beweisen wir es wie folgt. Sei
\[
\begin{gathered}f^{m-1}=(g,h,i);\quad f^m\text{ oder }\Phi^n=(g^{\prime},h^{\prime},i^{\prime});\\ \Phi^{n-1}=(g^{\prime\prime},h^{\prime\prime},i^{\prime\prime})\end{gathered}
\]
Die Form $(g^{\prime},h^{\prime},i^{\prime})$ ist sowohl der Form $(g,h,i)$ als auch der Form $(g^{\prime\prime},h^{\prime\prime},i^{\prime\prime})$ nach rechts benachbart. Daher gilt $i=g^{\prime}=i^{\prime\prime}$ und $-h\equiv h^{\prime}\equiv-h^{\prime\prime}\ (\mathrm{mod.}\ i\text{ oder }g^{\prime}\text{ oder }i^{\prime\prime})$. Somit ist die Form $(i^{\prime\prime},-h^{\prime\prime},g^{\prime\prime})$, \textit{d.h.} die Form $\Psi^{n-1}$, der Form $(g,h,i)$, \textit{d.h.} der Form $f^{m-1}$, nach rechts benachbart.

Sind die Formen $\Phi$, $\varphi$ uneigentlich äquivalent, so ist $\varphi$ zu der Form eigentlich äquivalent, die $\Phi$ entgegengesetzt ist. Wir können also eine eigentliche Transformation von $\varphi$ in die zu $\Phi$ entgegengesetzte Form finden. Erfolgt diese durch die Substitution $\alpha,\beta,\gamma,\delta$, so sehen wir leicht, dass $\varphi$ uneigentlich in $\Phi$ selbst transformiert wird, und zwar durch die Substitution $\alpha,-\beta,\gamma,-\delta$.

Damit ist auch klar, dass wir für die Formen $\Phi$, $\varphi$, wenn sie sowohl eigentlich als auch uneigentlich äquivalent sind, \textit{zwei} Transformationen finden können, eine eigentliche und eine uneigentliche.

\Needspace{12\baselineskip}
\textit{Beispiel.} Gesucht ist eine uneigentliche Transformation der Form $(129,92,65)$ in $(42,59,81)$, die wir im vorhergehenden Artikel als dazu uneigentlich äquivalent erkannt haben. Wir müssen also zuerst eine eigentliche Transformation von $(129,92,65)$ in $(42,-59,81)$ suchen. Dazu bestimmen wir die folgende Formenfolge: $(129,92,65)$, $(65,-27,10)$, $(10,7,-3)$, $(-3,8,5)$, $(5,22,81)$, $(81,59,42)$, $(42,-59,81)$. Daraus leiten wir die eigentliche Transformation $-47,56,73,-87$ her, durch die $(129,92,65)$ in $(42,-59,81)$ übergeht; durch die uneigentliche Transformation $-47,\allowbreak-56,\allowbreak73,\allowbreak87$ geht sie also in $(42,59,81)$ über.

\clearpage
%% ---- begin sections/fifth_section_197_200.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{197}
Haben wir eine Transformation einer Form $(a,b,c)\mathinner{\ldotp\ldotp\ldotp}\varphi$ in eine äquivalente Form $\Phi$, so können wir daraus \textit{alle} gleichartigen Transformationen von $\varphi$ in $\Phi$ ableiten, sofern wir alle Lösungen der unbestimmten Gleichung $tt-Duu=mm$ angeben
\SourceLeaf{192}
können. Dabei bezeichnet \(D\) die Determinante der Formen \(\Phi,\varphi\) und \(m\) den größten gemeinsamen Teiler von \(a,2b,c\) (Artikel~162). Dieses Problem haben wir oben bereits für einen negativen Wert von \(D\) gelöst; nun gehen wir es für einen positiven Wert an. Offenbar erfüllt jeder Wert von \(t\), der der Gleichung genügt, sie auch nach Umkehrung seines Vorzeichens; dasselbe gilt für jeden Wert von \(u\). Daher genügt es, alle \textit{positiven} Werte von \(t,u\) anzugeben, und jede Lösung mit positiven Werten vertritt vier Lösungen. Wir werden dazu \textit{zuerst} zeigen, wie man die \textit{kleinsten} Werte von \(t,u\) (außer den unmittelbar ersichtlichen \(t=m,\ u=0\)) findet, und \textit{dann}, wie man daraus alle übrigen ableitet.

\Needspace{8\baselineskip}
\Article{198}
\textsc{Aufgabe.} \textit{Die kleinsten Zahlen \(t,u\) finden, die der unbestimmten Gleichung \(tt-Duu=mm\) genügen, wenn eine Form \((M,N,P)\) mit der Determinante \(D\) gegeben ist und die Zahlen \(M,2N,P\) den größten gemeinsamen Teiler \(n\) haben.}

\textit{Lösung.} Wir wählen eine beliebige reduzierte Form \((a,b,-a^{\prime})\ldots f\) mit der Determinante \(D\), bei der die Zahlen \(a,2b,a^{\prime}\) den größten gemeinsamen Teiler \(m\) haben. Dass es eine solche gibt, ist schon daraus klar, dass wir eine zu \((M,N,P)\) äquivalente reduzierte Form finden können, die nach Artikel~161 diese Eigenschaft besitzt. Für unseren jetzigen Zweck können wir aber jede reduzierte Form verwenden, die diese Bedingung erfüllt. Wir bestimmen die Periode von \(f\), die aus \(n\) Formen bestehen möge. Mit allen Bezeichnungen aus Artikel~188 ist \(f^n\) gleich \((+a^n,b^n,-a^{n+1})\), weil \(n\) gerade ist; in diese Form geht \(f\) durch die eigentliche Substitution \(\alpha^n,\beta^n,\gamma^n,\delta^n\) über. Da aber \(f\) und \(f^n\) identisch sind, geht \(f\) auch in \(f^n\) über, und zwar durch die eigentliche Substitution \(1,0,0,1\). Aus diesen beiden gleichartigen Transformationen von \(f\) in \(f^n\) können wir nach Artikel~162 eine Lösung der Gleichung \(tt-Duu=mm\) \textit{in ganzen Zahlen} ableiten, nämlich \(t=\frac12(\alpha^n+\delta^n)m\) (Gleichung~18, Artikel~162), \(u=\frac{\gamma^n m}{a}\) (Gleichung~19)\HistoricalNote{*)}{\begin{tabular}[t]{@{}l@{}}\(\begin{array}{@{}rll@{}}
\text{In Artikel 162 hatten wir}&\alpha,\beta,\gamma,\delta;&\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime};\\
\text{hier haben wir}&1,0,0,1;&\alpha^n,\beta^n,\gamma^n,\delta^n;\end{array}\)
\\[0.6ex]\(\begin{array}{@{}lll@{}}A,B,C;&a,b,c;&e,\\a,b,-a^{\prime};&a,b,-a^{\prime};&1.\end{array}\)\end{tabular}}. Wir bezeichnen diese Werte, positiv genommen, falls sie es noch nicht sind, mit \(T,U\). Dann sind \(T,U\) die kleinsten Werte von \(t,u\), außer \(t=m,\ u=0\) (von diesen müssen sie verschieden sein, da \(\gamma^n\) offenbar nicht \(=0\) sein kann).

Nehmen wir nämlich an, es gebe noch kleinere Werte von \(t,u\), etwa \(\mathfrak{t},\mathfrak{u}\), die positiv sind, wobei \(\mathfrak{u}\) nicht \(=0\) ist. Dann wird nach Artikel~162 die Form \(f\) durch die eigentliche Substitution \(\frac1m(\mathfrak{t}-b\mathfrak{u}),\ \frac1m a^{\prime}\mathfrak{u},\ \frac1m a\mathfrak{u},\ \frac1m(\mathfrak{t}+b\mathfrak{u})\) in eine mit ihr
\SourceLeaf{193}
identische Form transformiert. Nach Artikel~193, II muss \textit{entweder} \(\frac1m(\mathfrak{t}-b\mathfrak{u})\) \textit{oder} \(-\frac1m(\mathfrak{t}-b\mathfrak{u})\) einer der Zahlen \(\alpha^{\prime\prime},\alpha^{\prime\prime\prime},\alpha^{\prime\prime\prime\prime}\) usw. gleich sein, etwa \(=\alpha^\mu\) (denn wegen \(\mathfrak{tt}=D\mathfrak{uu}+mm=bb\mathfrak{uu}+aa^{\prime}\mathfrak{uu}+mm\) ist \(\mathfrak{tt}>bb\mathfrak{uu}\) und daher \(\mathfrak{t}-b\mathfrak{u}\) positiv; somit hat der Bruch \(\frac{\mathfrak{t}-b\mathfrak{u}}{a\mathfrak{u}}\), der dem Bruch \(\frac{\mathfrak{A}}{\mathfrak{C}}\) in Artikel~193 entspricht, dasselbe Vorzeichen wie \(a\) oder \(a^{\prime}\)). Im ersten Fall sind \(\frac1m a^{\prime}\mathfrak{u},\ \frac1m a\mathfrak{u},\ \frac1m(\mathfrak{t}+b\mathfrak{u})\), im zweiten dieselben Größen mit umgekehrten Vorzeichen der Reihe nach \(=\beta^\mu,\gamma^\mu,\delta^\mu\). Da aber \(\mathfrak{u}<U\), \textit{d.h.}, \(\mathfrak{u}<\frac{\gamma^n m}{a}\) und \(>0\) ist, gilt \(\gamma^\mu<\gamma^n\) und \(>0\). Weil die Folge \(\gamma,\gamma^{\prime},\gamma^{\prime\prime}\) usw. ständig wächst, muss \(\mu\) strikt zwischen \(0\) und \(n\) liegen. Die entsprechende Form \(f^\mu\) ist aber mit \(f\) identisch, \textit{ein Widerspruch}, da alle Formen \(f,f^{\prime},f^{\prime\prime}\) usw. bis \(f^{n-1}\) als verschieden vorausgesetzt sind. Also sind die kleinsten Werte von \(t,u\) (außer \(m,0\)) gleich \(T,U\).

\textit{Beispiel.} Für \(D=79,\ m=1\) können wir die Form \((3,8,-5)\) verwenden, für die \(n=6\) und \(\alpha^n=-8,\ \gamma^n=-27,\ \delta^n=-152\) gilt (Artikel~188). Daraus folgt \(T=80,\ U=9\), die kleinsten Werte von \(t,u\), die der Gleichung \(tt-79uu=1\) genügen.

\Needspace{8\baselineskip}
\Article{199}
Für die praktische Rechnung lassen sich noch bequemere Formeln finden. Es gilt nämlich \(2b\gamma^n=-a(\alpha^n-\delta^n)\), was sich leicht aus Artikel~162 ergibt, indem wir Gleichung~\([19]\) mit \(2b\) und \([20]\) mit \(a\) multiplizieren und die dortigen Bezeichnungen durch die jetzigen ersetzen. Daraus folgt \(\alpha^n+\delta^n=2\delta^n-\frac{2b}{a}\gamma^n\) und damit
\[
\pm T=m\left(\delta^n-\frac{b}{a}\gamma^n\right),\quad \pm U=\frac{\gamma^n m}{a}
\]
Auf ähnliche Weise erhalten wir
\[
\pm T=m\left(\alpha^n+\frac{b}{a^{\prime}}\beta^n\right),\quad \pm U=\frac{\beta^n m}{a^{\prime}}
\]
Beide Formelpaare sind sehr bequem, weil \(\gamma^n=\delta^{n-1}\), \(\alpha^n=\beta^{n-1}\) ist. Verwenden wir das zweite, so brauchen wir nur die Folge \(\beta^{\prime},\beta^{\prime\prime},\beta^{\prime\prime\prime}\ldots\beta^n\) zu berechnen; bevorzugen wir das erste, nur die Folge \(\delta^{\prime},\delta^{\prime\prime},\delta^{\prime\prime\prime}\) usw. Außerdem folgt leicht aus Artikel~189, 3, dass, weil \(n\) notwendig gerade ist, \(\alpha^n\) und \(\frac{b}{a^{\prime}}\beta^n\) dasselbe Vorzeichen haben, ebenso \(\delta^n\) und \(\frac{b}{a}\gamma^n\). Daher müssen wir in der ersten Formel für \(T\) die absolute Differenz und in der zweiten die absolute Summe nehmen und brauchen die Vorzeichen überhaupt nicht zu beachten. Mit den Bezeichnungen aus Artikel~189, 4 ergibt die erste Formel
\[
\begin{aligned}T&=m[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^n]-\frac{mb}{a}[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^{n-1}],\\U&=\frac{m}{a}[k^{\prime},k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^{n-1}]\end{aligned}
\]
\SourceLeaf{194}
und die zweite
\[
\begin{aligned}T&=m[k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^{n-1}]+\frac{mb}{a^{\prime}}[k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^n],\\U&=\frac{m}{a^{\prime}}[k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^n]\end{aligned}
\]
wobei wir für den Wert von \(T\) auch \(m\left[k^{\prime\prime},k^{\prime\prime\prime}\ldotp\,\ldotp\,\ldotp\,\ldotp\, k^n,\frac{b}{a^{\prime}}\right]\) schreiben können.

\textit{Beispiel.} Für \(D=61,\ m=2\) können wir die Form \((2,7,-6)\) verwenden, für die wir \(n=6\) und \(k^{\prime},k^{\prime\prime},k^{\prime\prime\prime},k^{\prime\prime\prime\prime},k^{\prime\prime\prime\prime\prime},k^{\prime\prime\prime\prime\prime\prime}\) der Reihe nach \(=2,2,7,2,2,7\) finden. Daraus folgt
\[
\begin{aligned}T&=2[2,2,7,2,2,7]-7[2,2,7,2,2]\\&=2888-1365=1523\end{aligned}
\]
nach der ersten Formel; die zweite ergibt dasselbe:
\[
T=2[2,7,2,2]+\tfrac73[2,7,2,2.7]
\]
\[
U\text{ wird }=[2,2,7,2,2]=\tfrac13[2,7,2,2,7]=195.
\]
Es gibt noch weitere Möglichkeiten, die Rechnung zu verkürzen; um uns kurz zu halten, können wir sie hier aber nicht ausführlicher behandeln.

\Needspace{8\baselineskip}
\Article{200}
Um aus den kleinsten Werten von \(t,u\) \textit{alle} zu erhalten, schreiben wir die Gleichung \(TT-DUU=mm\) in der Form
\[
\left(\frac{T}{m}+\frac{U}{m}\surd D\right)\left(\frac{T}{m}-\frac{U}{m}\surd D\right)=1
\]
woraus auch folgt
\[
\left(\frac{T}{m}+\frac{U}{m}\surd D\right)^e\left(\frac{T}{m}-\frac{U}{m}\surd D\right)^e=1\quad\mathinner{\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp\ldotp}\tag*{[1]}
\]
wobei \(e\) eine beliebige Zahl bezeichnet. Wir bezeichnen nun der Kürze wegen die Werte der Größen
\begingroup\postdisplaypenalty=10000
\[
\begin{gathered}\frac{m}{2}\left(\frac{T}{m}+\frac{U}{m}\surd D\right)^e+\frac{m}{2}\left(\frac{T}{m}-\frac{U}{m}\surd D\right)^e,\\
\frac{m}{2\surd D}\left(\frac{T}{m}+\frac{U}{m}\surd D\right)^e-\frac{m}{2\surd D}\left(\frac{T}{m}-\frac{U}{m}\surd D\right)^e\text{\textsuperscript{*)}}\end{gathered}
\]
\HistoricalDisplayNote{*)}{Nur in diesen vier Ausdrücken und in Gleichung~\([1]\) bezeichnet \(e\) den \textit{Exponenten} einer Potenz; sonst bezeichnen hochgestellte Buchstaben stets einen \textit{Index}.}\endgroup
allgemein mit \(t^e,u^e\) der Reihe nach, \textit{d.h.} ihre Werte für \(e=0\) mit \(t^{0},u^{0}\) (die gleich \(m,0\) sind); für \(e=1\) mit \(t^{\prime},u^{\prime}\) (die gleich \(T,U\) sind); für \(e=2\) mit \(t^{\prime\prime},u^{\prime\prime}\); für \(t=3\) mit \(t^{\prime\prime\prime},u^{\prime\prime\prime}\) usw. --- Wir werden beweisen, dass diese Ausdrücke, wenn wir für \(e\) alle nichtnegativen ganzen Zahlen nehmen, \textit{d.h.} \(0\) und alle positiven Zahlen von \(1\) bis \(\infty\), sämtliche positiven Werte von \(t,u\) darstellen: nämlich I) dass alle Werte dieser Ausdrücke
\SourceLeaf{195}
tatsächlich Werte von \(t,u\) sind; II) dass alle diese Werte ganze Zahlen sind; III) dass es keine positiven Werte von \(t,u\) gibt, die nicht in diesen Formeln enthalten sind.

I. Setzen wir für \(t^e,u^e\) ihre Werte ein, so bestätigen wir mithilfe von Gleichung~\([1]\) leicht, dass
\[
(t^e+u^e\surd D)(t^e-u^e\surd D)=mm,\quad \textit{d.h.}\quad t^e t^e-Du^e u^e=mm
\]

II. Auf dieselbe Weise bestätigen wir leicht, dass allgemein
\[
t^{e+1}+t^{e-1}=\frac{2T}{m}t^e,\quad u^{e+1}+u^{e-1}=\frac{2T}{m}u^e
\]
Die beiden Folgen \(t^{0},t^{\prime},t^{\prime\prime},t^{\prime\prime\prime}\) usw., \(u^{0},u^{\prime},u^{\prime\prime},u^{\prime\prime\prime}\) usw. erfüllen also Rekursionen, beide mit den Koeffizienten \(\frac{2T}{m},-1\), nämlich
\[
t^{\prime\prime}=\frac{2T}{m}t^{\prime}-t^{0},\quad t^{\prime\prime\prime}=\frac{2T}{m}t^{\prime\prime}-t^{\prime}\text{ usw.,}\quad u^{\prime\prime}=\frac{2T}{m}u^{\prime}\text{ usw.}
\]
Nach Voraussetzung gibt es nun eine Form \((M,N,P)\) mit der Determinante \(D\), in der \(M,2N,P\) durch \(m\) teilbar sind. Daher gilt
\[
TT=(NN-MP)UU+mm
\]
und somit ist \(4TT\) offenbar durch \(mm\) teilbar. Also ist \(\frac{2T}{m}\) eine ganze und zwar positive Zahl. Es gilt aber \(t^{0}=m,\ t^{\prime}=T,\ u^{0}=0,\ u^{\prime}=U\); diese Werte sind also ganzzahlig. Damit sind auch alle \(t^{\prime\prime},t^{\prime\prime\prime}\) usw., \(u^{\prime\prime},u^{\prime\prime\prime}\) usw. ganzzahlig. Ferner sind wegen \(TT>mm\) offenbar alle \(t^{0},t^{\prime},t^{\prime\prime},t^{\prime\prime\prime}\) usw. positiv und wachsen ständig unbegrenzt an, ebenso alle \(u^{0},u^{\prime},u^{\prime\prime},u^{\prime\prime\prime}\) usw.

III. Nehmen wir an, es gebe noch andere positive Werte von \(t,u\), die nicht in den Folgen \(t^{0},t^{\prime},t^{\prime\prime}\) usw., \(u^{0},u^{\prime},u^{\prime\prime}\) usw. enthalten sind, etwa \(\mathfrak{T},\mathfrak{U}\). Da die Folge \(u^{0},u^{\prime}\) usw. von \(0\) aus unbegrenzt wächst, muss \(\mathfrak{U}\) offenbar zwischen zwei benachbarten Gliedern \(u^n\) und \(u^{n+1}\) liegen, sodass \(\mathfrak{U}>u^n\) und \(\mathfrak{U}<u^{n+1}\) ist. Um zu zeigen, dass diese Annahme zu einem Widerspruch führt, bemerken wir Folgendes.

\(1^{\circ}\) Die Gleichung \(tt-Duu=mm\) wird auch erfüllt, wenn wir setzen
\[
t=\frac1m(\mathfrak{T}t^n-D\mathfrak{U}u^n),\quad u=\frac1m(\mathfrak{U}t^n-\mathfrak{T}u^n).
\]
\SourceLeaf{196}
Das lässt sich leicht durch Einsetzen bestätigen. Dass diese Werte, die wir kurz mit \(=\tau,\upsilon\) bezeichnen, stets \textit{ganze Zahlen} sind, zeigen wir wie folgt. Ist \((M,N,P)\) eine Form mit der Determinante \(D\) und \(m\) ein gemeinsamer Teiler von \(M,2N,P\), so sind sowohl \(\mathfrak{T}+N\mathfrak{U}\) als auch \(t^n+Nu^n\) durch \(m\) teilbar und daher auch \(\mathfrak{U}(t^n+Nu^n)-u^n(\mathfrak{T}+N\mathfrak{U})\) oder \(\mathfrak{U}t^n-\mathfrak{T}u^n\). Somit ist \(\upsilon\) ganzzahlig und daher auch \(\tau\), weil \(\tau\tau=D\upsilon\upsilon+mm\).

\(2^{\circ}\) Offenbar kann \(\upsilon\) nicht \(=0\) sein, denn daraus würde folgen
\[
\mathfrak{UU}t^n t^n=\mathfrak{TT}u^n u^n
\]
oder
\[
\mathfrak{UU}(Du^n u^n+mm)=u^n u^n(D\mathfrak{UU}+mm)
\]
oder \(\mathfrak{UU}=u^n u^n\), im Widerspruch zur Voraussetzung \(\mathfrak{U}>u^n\). Da also außer dem Wert \(0\) der kleinste Wert von \(u\) gleich \(U\) ist, ist \(\upsilon\) sicher nicht kleiner als \(U\).

\(3^{\circ}\) Aus den Werten von \(t^n,t^{n+1},u^n,u^{n+1}\) lässt sich leicht bestätigen, dass
\[
mU=u^{n+1}t^n-t^{n+1}u^n.
\]
Daher ist \(\mathfrak{U}t^n-\mathfrak{T}u^n\) sicher nicht kleiner als \(u^{n+1}t^n-t^{n+1}u^n\).

\(4^{\circ}\) Nun ergibt die Gleichung \(\mathfrak{TT}-D\mathfrak{UU}=mm\)
\[
\frac{\mathfrak{T}}{\mathfrak{U}}=\surd\left(D+\frac{mm}{\mathfrak{UU}}\right)
\]
und entsprechend
\[
\frac{t^{n+1}}{u^{n+1}}=\surd\left(D+\frac{mm}{u^{n+1}u^{n+1}}\right)
\]
woraus leicht \(\frac{\mathfrak{T}}{\mathfrak{U}}>\frac{t^{n+1}}{u^{n+1}}\) folgt. Daraus und aus dem Schluss in \(3^{\circ}\) folgt
\[
\begin{aligned}&(\mathfrak{U}t^n-\mathfrak{T}u^n)\left(t^n+u^n\frac{\mathfrak{T}}{\mathfrak{U}}\right)\\&\qquad>(u^{n+1}t^n-t^{n+1}u^n)\left(t^n+u^n\frac{t^{n+1}}{u^{n+1}}\right)\end{aligned}
\]
oder, wenn wir ausmultiplizieren und für \(\mathfrak{TT},\ t^n t^n,\ t^{n+1}t^{n+1}\) ihre Werte \(D\mathfrak{UU}+mm,\ Du^n u^n+mm,\ Du^{n+1}u^{n+1}+mm\) einsetzen,
\[
\frac1{\mathfrak{U}}(\mathfrak{UU}-u^n u^n)>\frac1{u^{n+1}}(u^{n+1}u^{n+1}-u^n u^n)
\]
Da beide Größen offenbar positiv sind, ergibt sich durch Umstellen \(\mathfrak{U}+\frac{u^n u^n}{u^{n+1}}>u^{n+1}+\frac{u^n u^n}{\mathfrak{U}}\), \textit{ein Widerspruch}, weil der erste Teil der ersten Größe \textit{kleiner} ist
\SourceLeaf{197}
als der erste Teil der zweiten und ebenso ihr zweiter Teil kleiner als der zweite Teil der anderen. Daher kann die Annahme nicht gelten, und die Folgen \(t^{0},t^{\prime},t^{\prime\prime}\) usw., \(u^{0},u^{\prime},u^{\prime\prime}\) usw. stellen sämtliche positiven Werte von \(t,u\) dar.

\textit{Beispiel.} Für \(D=61,\ m=2\) fanden wir als kleinste positive Werte von \(t,u\) die Werte \(1523,195\). Daher stellen die folgenden Formeln \textit{alle} positiven Werte dar:
\[
\begin{aligned}
t&=\left(\frac{1523}{2}+\frac{195}{2}\surd61\right)^e+\left(\frac{1523}{2}-\frac{195}{2}\surd61\right)^e\\
u&=\frac1{\surd61}\left(\left(\frac{1523}{2}+\frac{195}{2}\surd61\right)^e-\left(\frac{1523}{2}-\frac{195}{2}\surd61\right)^e\right)
\end{aligned}
\]
Wir finden
\[
\begin{aligned}
t^{0}&=2,\quad t^{\prime}=1523,\\
t^{\prime\prime}&=1523t^{\prime}-t^{0}=2319527,\\
t^{\prime\prime\prime}&=1523t^{\prime\prime}-t^{\prime}=3532618098\text{ usw.}\\
u^{0}&=0,\quad u^{\prime}=195,\\
u^{\prime\prime}&=1523u^{\prime}-u^{0}=296985,\\
u^{\prime\prime\prime}&=1523u^{\prime\prime}-u^{\prime}=452307960\text{ usw.}
\end{aligned}
\]

\clearpage
%% ---- begin sections/fifth_section_201_202.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{201}
Zum Problem, das wir in den vorhergehenden Artikeln behandelt haben, fügen wir noch folgende Bemerkungen hinzu.

1) Wir haben gezeigt, wie man die Gleichung \(tt-Duu=mm\) in allen Fällen löst, in denen \(m\) der größte gemeinsame Teiler dreier Zahlen \(M,2N,P\) mit \(NN-MP=D\) ist. Es lohnt sich, alle Zahlen zu bestimmen, die solche Teiler sein können, also alle Werte von \(m\) für einen gegebenen Wert von \(D\). Wir setzen \(D=nnD^{\prime}\), sodass \(D^{\prime}\) völlig frei von quadratischen Faktoren ist. Das erreichen wir, indem wir für \(nn\) das größte Quadrat nehmen, das \(D\) teilt; hat \(D\) selbst schon keinen quadratischen Faktor, so müssen wir \(n=1\) setzen. Dann behaupte ich Folgendes.

\textit{Erstens}: Hat \(D^{\prime}\) die Form \(4k+1\), so ist jeder Teiler von \(2n\) ein Wert von \(m\) und umgekehrt. Teilt nämlich \(g\) die Zahl \(2n\), so haben wir die Form \(\left(g,n,\frac{nn(1-D^{\prime})}{g}\right)\) mit der Determinante \(D\), bei der die Zahlen \(g,2n,\frac{nn(D^{\prime}-1)}{g}\) offenbar den größten gemeinsamen Teiler \(g\) haben (denn \(\frac{nn(D^{\prime}-1)}{gg}=\frac{4nn}{gg}\cdot\frac{D^{\prime}-1}{4}\) ist offenbar ganzzahlig). Nehmen wir umgekehrt an, \(g\) sei ein Wert von \(m\), nämlich der größte gemeinsame Teiler von \(M,2N,P\), und es gelte \(NN-MP=D\). Dann ist offenbar \(4D\) oder \(4nnD^{\prime}\) durch \(gg\) teilbar. Daraus folgt, dass \(2n\) durch \(g\) teilbar sein muss. Würde nämlich \(g\) die Zahl \(2n\) nicht teilen, so hätten \(g\) und \(2n\) einen größten gemeinsamen Teiler kleiner als \(g\). Setzen wir diesen \(=\delta\) und
\SourceLeaf{198}
\(2n=\delta n^{\prime},\ g=\delta g^{\prime}\), so wäre \(n^{\prime}n^{\prime}D^{\prime}\) durch \(g^{\prime}g^{\prime}\) teilbar, \(n^{\prime}\) zu \(g^{\prime}\) und daher auch \(n^{\prime}n^{\prime}\) zu \(g^{\prime}g^{\prime}\) teilerfremd; somit wäre auch \(D^{\prime}\) durch \(g^{\prime}g^{\prime}\) teilbar, im Widerspruch zur Voraussetzung, dass \(D^{\prime}\) von jedem quadratischen Faktor frei ist.

\textit{Zweitens}: Hat \(D^{\prime}\) die Form \(4k+2\) oder \(4k+3\), so ist jeder Teiler von \(n\) ein Wert von \(m\), und umgekehrt teilt jeder Wert von \(m\) die Zahl \(n\). Teilt nämlich \(g\) die Zahl \(n\), so haben wir die Form \(\left(g,0,-\frac{nnD^{\prime}}{g}\right)\) mit der Determinante \(=D\), bei der die Zahlen \(g,0,\frac{nnD^{\prime}}{g}\) offenbar den größten gemeinsamen Teiler \(g\) haben. --- Nehmen wir dagegen an, \(g\) sei ein Wert von \(m\), nämlich der größte gemeinsame Teiler von \(M,2N,P\), und es gelte \(NN-MP=D\), so teilt wie oben \(g\) die Zahl \(2n\), oder \(\frac{2n}{g}\) ist ganzzahlig. Wäre dieser Quotient ungerade, so wäre das Quadrat \(\frac{4nn}{gg}\) \(\equiv1\ (\mathrm{mod.}\ 4)\) und daher \(\frac{4nnD^{\prime}}{gg}\) entweder \(\equiv2\) oder \(\equiv3\ (\mathrm{mod.}\ 4)\). Nun gilt aber \(\frac{4nnD^{\prime}}{gg}=\frac{4D}{gg}=\frac{4NN}{gg}-\frac{4MP}{gg}\equiv\frac{4NN}{gg}(\mathrm{mod.}\ 4)\), also wäre \(\frac{4NN}{gg}\) entweder \(\equiv2\) oder \(\equiv3\ (\mathrm{mod.}\ 4)\), \textit{ein Widerspruch}, da jedes Quadrat modulo \(4\) entweder zu null oder zu eins kongruent sein muss. Daher ist der Quotient \(\frac{2n}{g}\) notwendig gerade und somit \(\frac{n}{g}\) ganzzahlig, also \(g\) ein Teiler von \(n\).

Also ist \(1\) stets ein Wert von \(m\), oder die Gleichung \(tt-Duu=1\) lässt sich nach dem Vorhergehenden für jeden positiven nichtquadratischen Wert von \(D\) lösen; ferner ist \(2\) genau dann ein Wert von \(m\), wenn \(D\) entweder die Form \(4k\) oder \(4k+1\) hat.

2) Ist \(m\) größer als \(2\), aber eine zulässige Zahl, so können wir die Lösung von \(tt-Duu=mm\) auf die einer ähnlichen Gleichung zurückführen, in der \(m\) entweder \(1\) oder \(2\) ist. Setzen wir wie zuvor \(D=nnD^{\prime}\), so teilt, wenn \(m\) die Zahl \(n\) teilt, auch \(mm\) die Zahl \(D\). Sind die kleinsten Werte von \(p,q\) in \(pp-\frac{D}{mm}qq=1\) gleich \(p=P,\ q=Q\), so sind die kleinsten Werte von \(t,u\) in \(tt-Duu=mm\) gleich \(t=mP,\ u=Q\). --- Teilt aber \(m\) die Zahl \(n\) nicht, so teilt es wenigstens \(2n\) und ist sicher gerade; \(\frac{4D}{mm}\) ist dann ganzzahlig. Finden wir in diesem Fall als kleinste Werte von \(p,q\) in \(pp-\frac{4D}{mm}qq=4\) die Werte \(p=P,\ q=Q\), so sind die kleinsten Werte von \(t,u\) in \(tt-Duu=mm\) gleich \(t=\frac{m}{2}P,\ u=Q\). --- In beiden Fällen lassen sich nach dieser Methode offenbar nicht nur aus den kleinsten Werten von \(p,q\) die kleinsten Werte von \(t,u\), sondern aus \textit{allen} Werten der ersten \textit{alle} Werte der zweiten ableiten.

3) Bezeichnen \(t^{0},u^{0};\ t^{\prime},u^{\prime};\ t^{\prime\prime},u^{\prime\prime}\) usw. sämtliche positiven Werte von
\SourceLeaf{199}
\(t,u\) in \(tt-Duu=mm\) (wie im vorhergehenden Artikel), und sind gewisse Werte dieser Folge ihren ersten Werten modulo einer beliebigen gegebenen Zahl \(r\) kongruent, etwa \(t^\rho\equiv t\) (oder \(\equiv m\)), \(u^\rho\equiv u^{0}\) oder \(\equiv0\ (\mathrm{mod.}\ r)\), und zugleich die unmittelbar folgenden Werte den zweiten, etwa
\[
t^{\rho+1}\equiv t^{\prime},\quad u^{\rho+1}\equiv u^{\prime}\quad(\mathrm{mod.}\ r)
\]
so gilt auch
\[
t^{\rho+2}\equiv t^{\prime\prime},\quad u^{\rho+2}\equiv u^{\prime\prime};\quad t^{\rho+3}\equiv t^{\prime\prime\prime},\quad u^{\rho+3}\equiv u^{\prime\prime\prime}\text{ usw.}
\]
Das folgt leicht daraus, dass beide Folgen \(t^{0},t^{\prime},t^{\prime\prime}\) usw., \(u^{0},u^{\prime},u^{\prime\prime}\) usw. Rekursionen erfüllen: Denn wegen
\[
t^{\prime\prime}=\frac{2T}{m}t^{\prime}-t^{0},\quad t^{\rho+2}=\frac{2T}{m}t^{\rho+1}-t^\rho
\]
gilt
\[
t^{\prime\prime}\equiv t^{\rho+2}
\]
und ebenso bei den übrigen. --- Daraus folgt allgemein
\[
t^{h+\rho}\equiv t^h,\quad u^{h+\rho}\equiv u^h(\mathrm{mod.}\ r)
\]
wobei \(h\) eine beliebige Zahl bezeichnet, und noch allgemeiner, wenn
\[
\mu\equiv\nu\ (\mathrm{mod.}\ \rho),\quad\text{so gilt }t^\mu\equiv t^\nu,\quad u^\mu\equiv u^\nu(\mathrm{mod.}\ r).
\]

4) Die Bedingungen der vorhergehenden Bemerkung lassen sich aber immer erfüllen: Wir können stets einen Index \(\rho\) finden (für jeden gegebenen Modul \(r\)), für den gilt
\[
t^\rho\equiv t^{0},\quad t^{\rho+1}\equiv t^{\prime},\quad u^\rho\equiv u^{0},\quad u^{\rho+1}\equiv u^{\prime}
\]
Um das zu beweisen, bemerken wir Folgendes.

\textit{Erstens} lässt sich die dritte Bedingung immer erfüllen. Nach den Kriterien in (1) ist offenbar auch die Gleichung \(pp-rrDqq=mm\) lösbar. Sind die kleinsten positiven Werte von \(p,q\) (außer \(m,0\)) gleich \(P,Q\), so gehören zu den Werten von \(t,u\) offenbar auch \(t=P,\ u=rQ\). Daher kommen \(P,rQ\) in den Folgen \(t^{0},t^{\prime}\) usw., \(u^{0},u^{\prime}\) usw. vor; und wenn \(P=t^\lambda,\ rQ=u^\lambda\), so gilt \(u^\lambda\equiv0\equiv u^{0}(\mathrm{mod.}\ r)\). Außerdem sieht man leicht, dass zwischen \(u^{0}\) und \(u^\lambda\) kein Glied zu \(u^{0}\) modulo \(r\) kongruent ist.

\textit{Zweitens} ist klar: Sind außerdem die drei übrigen Bedingungen erfüllt, gilt also auch \(u^{\lambda+1}\equiv u^{\prime},\ t^\lambda\equiv t^{0},\ t^{\lambda+1}\equiv t^{\prime}\), so brauchen wir nur \(\rho=\lambda\) zu setzen. Wenn
\SourceLeaf{200}
dagegen die eine oder andere dieser Bedingungen nicht gilt, so können wir, behaupte ich, sicher \(\rho=2\lambda\) setzen. Aus Gleichung~\([1]\) und den allgemeinen Formeln für \(t^e,u^e\) im vorhergehenden Artikel folgt nämlich
\[
t^{2\lambda}=\frac1m(t^\lambda t^\lambda+Du^\lambda u^\lambda)=\frac1m(mm+2Du^\lambda u^\lambda)
\]
und daher
\[
\frac{t^{2\lambda}-t^{0}}{r}=\frac{2Du^\lambda u^\lambda}{mr}
\]
Diese Größe ist ganzzahlig, weil nach Voraussetzung \(r\) die Zahl \(u^\lambda\) teilt, ebenso \(mm\) die Zahl \(4D\) und somit erst recht \(m\) die Zahl \(2D\). --- Ferner gilt \(u^{2\lambda}=\frac2m t^\lambda u^\lambda\), und wegen
\[
4t^\lambda t^\lambda=4Du^\lambda u^\lambda+4mm
\]
und damit der Teilbarkeit durch \(mm\) ist \(2t^\lambda\) durch \(m\) teilbar und somit \(u^{2\lambda}\) durch \(r\), also
\[
u^{2\lambda}\equiv u^{0}\ (\mathrm{mod.}\ r)
\]
Drittens finden wir
\[
t^{2\lambda+1}=t^{\prime}+\frac{2Du^\lambda u^{\lambda+1}}{m}
\]
und da \(\frac{2Du^\lambda}{mr}\) aus demselben Grund ganzzahlig ist, gilt
\[
t^{2\lambda+1}\equiv t^{\prime}\ (\mathrm{mod.}\ r)
\]
Schließlich finden wir
\[
u^{2\lambda+1}=u^{\prime}+\frac{2t^{\lambda+1}u^\lambda}{m}
\]
und weil \(2t^{\lambda+1}\) durch \(m\) und \(u^\lambda\) durch \(r\) teilbar ist, gilt
\[
u^{2\lambda+1}\equiv u^{\prime}\ (\mathrm{mod.}\ r).\quad \textit{Damit ist die Behauptung bewiesen.}
\]

Wozu die letzten beiden Bemerkungen dienen, wird sich im Folgenden zeigen.

\Needspace{30\baselineskip}
\Article{202}
Der besondere Fall des Problems, nämlich die Gleichung \(tt-Duu=1\) zu lösen, wurde schon von den Mathematikern des vorhergehenden Jahrhunderts behandelt. Der sehr scharfsinnige Fermat legte dieses Problem den englischen Analysten vor. Wallis nennt Brounker als Urheber der Lösung, die er in \textit{Alg. Cap.}~98, \textit{Opp. T.}~II \textit{p.}~418 ff. angibt; Ozanam nennt Fermat; und schließlich der bedeutende Euler, der das Problem in \textit{Comm. Petr.}~VI \textit{p.}~175, \textit{Comm. nov.}~XI \textit{p.}~28\HistoricalNote{*)}{In dieser Abhandlung wird der Algorithmus, den wir in Artikel~27 dargestellt haben, durch ähnliche Zeichen ausgedrückt; wir haben versäumt, das dort zu erwähnen.}, \textit{Algebra P.}~II \textit{p.}~226, \textit{Opusc. An.}~I \textit{p.}~310 behandelt, nennt Pell. Daher
\SourceLeaf{201}
haben einige Autoren das Problem als \textit{Pellsches Problem} bezeichnet. Alle diese Lösungen stimmen im Wesentlichen mit der überein, die wir erhalten, wenn wir in Artikel~198 die reduzierte Form mit \(a=1\) wählen. Dass aber das von ihnen vorgeschriebene Verfahren notwendig einmal \textit{endet}, also das Problem immer \textit{tatsächlich lösbar} ist, hat vor dem bedeutenden La Grange niemand streng\HistoricalNote{*)}{Was Wallis dazu an der genannten Stelle auf S.~427, 428 vorbringt, hat kein Gewicht. Sein Fehlschluss besteht darin, dass er auf S.~428, Zeile~4 voraussetzt, man könne zu einer gegebenen Größe \(p\) ganze Zahlen \(a,z\) finden, sodass \(\frac{z}{a}\) kleiner als \(p\) und der Fehlbetrag kleiner als der \textit{vorgegebene} ist. Das ist durchaus richtig, wenn der \textit{vorgegebene} Fehlbetrag eine \textit{gegebene Größe} ist; nicht aber, wenn er von \(a\) und \(z\) abhängt und somit veränderlich ist, wie im vorliegenden Fall.} bewiesen: \textit{Mélanges de la Soc. de Turin T.}~IV \textit{p.}~19 und eleganter in \textit{Hist. de l'Ac. de Berlin}, 1767, \textit{p.}~237. Diese Untersuchung steht auch in den schon mehrfach angeführten \textit{Ergänzungen zu Eulers Algebra}. Unsere Methode dagegen (die von völlig anderen Grundsätzen ausgeht und nicht auf \(m=1\) beschränkt ist) bietet meist mehrere Wege zur Lösung, da wir in Artikel~198 von jeder anderen reduzierten Form \((a,b,-a^{\prime})\) ausgehen können.

\clearpage
%% ---- begin sections/fifth_section_203_205.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{203}
\textsc{Aufgabe.} \textit{Sind die Formen \(\Phi,\varphi\) äquivalent, so sind alle Transformationen der einen in die andere anzugeben.}

\textit{Lösung.} Sind diese Formen nur auf eine Art äquivalent (\textit{d.h.}, entweder nur eigentlich oder nur uneigentlich), so suchen wir nach Artikel~196 eine Transformation von \(\varphi\) in \(\Phi\), etwa \(\alpha,\beta,\gamma,\delta\). Offenbar kann es keine anderen als dazu gleichartige Transformationen geben. Sind aber \(\varphi,\Phi\) sowohl eigentlich als auch uneigentlich äquivalent, so suchen wir zwei ungleichartige Transformationen, \textit{d.h.} eine eigentliche und eine uneigentliche, etwa \(\alpha,\beta,\gamma,\delta\) und \(\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}\). Jede andere Transformation ist mit der einen oder der anderen gleichartig. Sei also die Form \(\varphi\) gleich \((a,b,c)\), ihre Determinante \(=D\) und der größte gemeinsame Teiler von \(a,2b,c\) wie stets zuvor \(m\); ferner sollen \(t,u\) alle Zahlen durchlaufen, die \(tt-Duu=mm\) erfüllen. Dann sind im ersten Fall alle Transformationen von \(\varphi\) in \(\Phi\) in der ersten der folgenden Formeln, I, enthalten, im zweiten Fall entweder in der ersten, I, oder in der zweiten, II.
\[
\begin{array}{@{}lll@{}}
\mathrm{I}\;\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&\frac1m(\alpha t-(\alpha b+\gamma c)u),&\frac1m(\beta t-(\beta b+\delta c)u)\\[1ex]
&\frac1m(\gamma t+(\alpha a+\gamma b)u),&\frac1m(\delta t+(\beta a+\delta b)u)\\[1.5ex]
\mathrm{II}\;\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp&\frac1m(\alpha^{\prime}t-(\alpha^{\prime}b+\gamma^{\prime}c)u),&\frac1m(\beta^{\prime}t-(\beta^{\prime}b+\delta^{\prime}c)u)\\[1ex]
&\frac1m(\gamma^{\prime}t+(\alpha^{\prime}a+\gamma^{\prime}b)u),&\frac1m(\delta^{\prime}t+(\beta^{\prime}a+\delta^{\prime}b)u)
\end{array}
\]
\SourceLeaf{202}
\textit{Beispiel.} - Gesucht sind alle Transformationen von $(129,92,65)$ in $(42,59,81)$. In Artikel~195 haben wir gefunden, dass diese nur uneigentlich äquivalent sind, und im nächsten Artikel die uneigentliche Transformation $-47,-56,73,87$ der ersten in die zweite ermittelt. Daher werden alle Transformationen von $(129,92,65)$ in $(42,59,81)$ durch die Formel
\[
-(47t+421u),\quad -(56t+503u).\quad 73t+653u,\quad 87t+780u
\]
dargestellt, wobei $t$, $u$ alle Zahlen durchlaufen, die $tt-79uu=1$ erfüllen. Diese werden dargestellt durch
\[
\begin{aligned}
\pm t&=\tfrac12\bigl((80+9\sqrt{79})^e+(80-9\sqrt{79})^e\bigr)\\
\pm u&=\tfrac{1}{2\sqrt{79}}\bigl((80+9\sqrt{79})^e-(80-9\sqrt{79})^e\bigr)
\end{aligned}
\]
wobei für $e$ alle nichtnegativen ganzen Zahlen zu nehmen sind.

\Needspace{8\baselineskip}
\Article{204}
Offenbar wird die allgemeine Formel, die alle Transformationen darstellt, umso \textit{einfacher}, je einfacher die Ausgangstransformation ist, aus der wir sie ableiten. Da wir frei wählen können, von welcher Transformation wir ausgehen, lässt sich die allgemeine Formel oft einfacher machen: Wir leiten aus der zuerst gefundenen Formel eine einfachere Transformation ab, indem wir $t$, $u$ bestimmte Werte geben, und bilden daraus eine andere Formel. Setzen wir \textit{z.B.} in der Formel aus dem Beispiel des vorhergehenden Artikels $t=80$, $u=-9$, so erhalten wir eine einfachere Transformation als die, von der wir ausgegangen waren, nämlich $29,47,-37,-60$. Daraus folgt die allgemeine Formel $29t-263u$, $47t-424u$, $-37t+337u$, $-60t+543u$. Haben wir also nach den vorhergehenden Regeln eine allgemeine Formel gefunden, können wir versuchen, ob sich, wenn wir $t$, $u$ die bestimmten Werte $\pm t^{\prime},\pm u^{\prime};\ \pm t^{\prime\prime},\pm u^{\prime\prime}$ usw. geben, eine einfachere Transformation ergibt als die, aus der die Formel abgeleitet wurde. In diesem Fall lässt sich aus jener Transformation eine einfachere Formel herleiten. --- Bei der Beurteilung der Einfachheit bleibt allerdings ein gewisser Spielraum. Wenn es die Mühe lohnte, könnten wir dafür eine feste Regel aufstellen und in der Folge $t^{\prime},u^{\prime};\ t^{\prime\prime},u^{\prime\prime}$ usw. auch \textit{Grenzen} angeben, jenseits derer die Transformationen ständig weniger einfach werden. Dann brauchten wir nicht weiterzugehen, sondern nur innerhalb dieser Grenzen zu suchen. Da aber nach unseren Methoden die einfachste Transformation meist entweder so\SourceLeaf{203}fort oder indem wir $t$, $u$ die Werte $\pm t^{\prime},\pm u^{\prime}$ geben, auftritt, lassen wir diese Untersuchung der Kürze wegen weg.

\Needspace{8\baselineskip}
\Article{205}
\textsc{Aufgabe.} \textit{Alle Darstellungen einer gegebenen Zahl $M$ durch eine gegebene Formel $axx+2bxy+cyy$ mit positiver nichtquadratischer Determinante $=D$ finden.}

\textit{Lösung.} Zunächst bemerken wir, dass sich die Suche nach Darstellungen durch nicht teilerfremde Werte von $x$, $y$ genauso wie oben für Formen mit negativer Determinante (Artikel~181) auf den Fall zurückführen lässt, in dem teilerfremde Werte der Unbestimmten gesucht werden. Es wäre daher überflüssig, dies hier zu wiederholen. Damit Darstellungen durch teilerfremde Werte von $x,y$ möglich sind, muss $D$ ein quadratischer Rest von $M$ sein. Sind alle Werte des Ausdrucks $\sqrt D\;(\mathrm{mod.}\,M)$ gleich $N,-N,N^{\prime},-N^{\prime},N^{\prime\prime},-N^{\prime\prime}$ usw. (die wir so wählen dürfen, dass keiner $>\tfrac12M$ ist), so gehört jede Darstellung von $M$ durch die gegebene Form zu einem dieser Werte. Wir müssen also zuerst diese Werte ermitteln und dann die zu jedem einzelnen gehörigen Darstellungen untersuchen. Darstellungen zum Wert $N$ gibt es nur, wenn die Formen $(a,b,c)$ und $(M,N,\frac{NN-D}{M})$ eigentlich äquivalent sind. Ist das der Fall, so suchen wir eine beliebige eigentliche Transformation der ersten in die zweite, etwa $\alpha,\beta,\gamma,\delta$. Dann haben wir eine Darstellung der Zahl $M$ durch $(a,b,c)$, die zum Wert $N$ gehört, nämlich $x=\alpha$, $y=\gamma$, und alle zu diesem Wert gehörigen Darstellungen werden durch die Formel
\[
x=\tfrac1m\bigl(\alpha t-(\alpha b+\gamma c)u\bigr),\qquad
y=\tfrac1m\bigl(\gamma t+(\alpha a+\gamma b)u\bigr)
\]
dargestellt. Dabei bezeichnet $m$ den größten gemeinsamen Teiler von $a,2b,c$, und $t$, $u$ durchlaufen alle Zahlen, die $tt-Duu=mm$ erfüllen. --- Offenbar wird diese allgemeine Formel umso einfacher, je einfacher die Transformation $\alpha,\beta,\gamma,\delta$ ist, aus der sie abgeleitet wurde. Deshalb ist es sinnvoll, vorher nach dem letzten Artikel die einfachste Transformation von $(a,b,c)$ in $(M,N,\frac{NN-D}{M})$ zu ermitteln und daraus die Formel abzuleiten. --- Auf genau dieselbe Weise lassen sich die zu den übrigen Werten $-N,N^{\prime},-N^{\prime}$ usw. gehörigen Darstellungen, falls es welche gibt, durch allgemeine Formeln angeben.

\textit{Beispiel.} Gesucht sind alle Darstellungen von $585$ durch die Formel
\SourceLeaf{204}
$42xx+62xy+21yy$. Bei Darstellungen durch nicht teilerfremde Werte von $x$, $y$ ist sofort klar, dass nur solche möglich sind, bei denen $x$, $y$ den größten gemeinsamen Teiler $3$ haben, denn $585$ ist nur durch das eine Quadrat $9$ teilbar. Haben wir also alle Darstellungen von $\frac{585}{9}$, \textit{d.h.} $65$, durch die Form $42x^{\prime}x^{\prime}+62x^{\prime}y^{\prime}+21y^{\prime}y^{\prime}$ gefunden, in denen $x^{\prime}$ und $y^{\prime}$ teilerfremd sind, so erhalten wir daraus alle Darstellungen von $585$ durch $42xx+62xy+21yy$, in denen $x$ und $y$ nicht teilerfremd sind, indem wir $x=3x^{\prime}$, $y=3y^{\prime}$ setzen. Die Werte von $\sqrt{79}\;(\mathrm{mod.}\,65)$ sind $\pm12,\pm27$. Als Darstellung von $65$ zum Wert $-12$ finden wir $x^{\prime}=2$, $y^{\prime}=-1$. Daher werden alle Darstellungen von $65$ zu diesem Wert durch $x^{\prime}=2t-41u$, $y^{\prime}=-t+53u$ und alle \textit{daraus} entstehenden Darstellungen von $585$ durch $x=6t-123u$, $y=-3t+159u$ gegeben. Ebenso finden wir die allgemeine Formel für alle Darstellungen von $65$ zum Wert $+12$, nämlich $x^{\prime}=22t-199u$, $y^{\prime}=-23t+211u$, und die Formel für alle daraus entstehenden Darstellungen von $585$, nämlich $x=66t-597u$, $y^{\prime}=-69t+633u$. Zu den Werten $+27$ und $-27$ gehört aber keine Darstellung von $65$. --- Um die Darstellungen von $585$ durch teilerfremde Werte von $x$, $y$ zu finden, müssen wir zuerst die Werte von $\sqrt{79}\;(\mathrm{mod.}\,585)$ ermitteln; sie sind $\pm77,\pm103,\pm157,\pm248$. Zu den Werten $\pm77,\pm103,\pm248$ finden wir keine Darstellung. Zum Wert $-157$ gehört aber die Darstellung $x=3$, $y=1$, aus der wir die allgemeine Formel für alle zu diesem Wert gehörigen Darstellungen ableiten: $x=3t-114u$, $y=t+157u$. Ebenso finden wir als Darstellung zum Wert $+157$ die Werte $x=83$, $y=-87$ und als Formel, die alle gleichartigen enthält, $x=83t-746u$, $y=-87t+789u$. Wir haben also vier allgemeine Formeln, unter denen sämtliche Darstellungen von $585$ durch $42xx+62xy+21yy$ enthalten sind:
\[
\begin{aligned}
x&=6t-123u&\qquad y&=-3t+159u\\
x&=66t-597u& y&=-69t+633u\\
x&=3t-114u& y&=t+157u\\
x&=83t-746u& y&=-87t+789u
\end{aligned}
\]
wobei $t,u$ alle ganzen Zahlen durchlaufen, die $tt-79uu=1$ erfüllen.

Bei besonderen Anwendungen der vorhergehenden Untersuchungen über Formen mit positiver nichtquadratischer Deter\SourceLeaf{205}minante halten wir uns der Kürze wegen nicht auf. Jeder kann sie ohne Schwierigkeit selbst durchführen, ähnlich wie in den Artikeln~176, 182. Wir wenden uns gleich den Formen mit positiver quadratischer Determinante zu, die allein noch übrig sind.

\clearpage
%% ---- begin sections/fifth_section_206_207.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}
\textit{Formen mit quadratischer Determinante.}
\end{center}

\Needspace{8\baselineskip}
\Article{206}
\textsc{Aufgabe.} \textit{Für eine gegebene Form $(a,b,c)$ mit quadratischer Determinante $hh$, wobei $h$ deren positive Wurzel bezeichnet, eine eigentlich äquivalente Form $(A,B,C)$ finden, in der $A$ zwischen $0$ und $2h-1$ einschließlich liegt und $B$ $=h$ sowie $C=0$ gilt.}

\textit{Lösung.} I. Wegen $hh=bb-ac$ ist $(h-b):a=c:-(h+b)$. Diesem Verhältnis sei $\beta:\delta$ gleich, wobei $\beta$ und $\delta$ teilerfremd sind. Wir bestimmen $\alpha$, $\gamma$ so, dass $\alpha\delta-\beta\gamma=1$ gilt, was möglich ist. Durch die Substitution $\alpha,\beta,\gamma,\delta$ gehe die Form $(a,b,c)$ in $(a^{\prime},b^{\prime},c^{\prime})$ über, die somit zu ihr eigentlich äquivalent ist. Wir erhalten
\[
\begin{aligned}
b^{\prime}&=a\alpha\beta+b(\alpha\delta+\beta\gamma)+c\gamma\delta\\
&=(h-b)\alpha\delta+b(\alpha\delta+\beta\gamma)-(h+b)\beta\gamma\\
&=h(\alpha\delta-\beta\gamma)=h\\
c^{\prime}&=a\beta\beta+2b\beta\delta+c\delta\delta\\
&=(h-b)\beta\delta+2b\beta\delta-(h+b)\beta\delta=0
\end{aligned}
\]
Liegt also außerdem $a^{\prime}$ bereits zwischen $0$ und $2h-1$, so erfüllt die Form $(a^{\prime},b^{\prime},c^{\prime})$ alle Bedingungen.

II. Liegt dagegen $a^{\prime}$ außerhalb der Grenzen $0$ und $2h-1$, so sei $A$ der kleinste positive Rest von $a^{\prime}$ modulo $2h$, der offenbar zwischen diesen Grenzen liegt; wir setzen $A-a^{\prime}=2hk$. Dann geht die Form $(a^{\prime},b^{\prime},c^{\prime})$, \textit{d.h.} $(a^{\prime},h,0)$, durch die Substitution $1,0,k,1$ in $(A,h,0)$ über, die zu $(a^{\prime},b^{\prime},c^{\prime})$, $(a,b,c)$ eigentlich äquivalent ist und alle Bedingungen erfüllt. --- Offenbar geht die Form $(a,b,c)$ in $(A,h,0)$ über, und zwar durch die Substitution $\alpha+\beta k,\beta,\gamma+\delta k,\delta$.

\textit{Beispiel.} Gegeben sei die Form $(27,15,8)$ mit der Determinante $=9$. Hier ist $h=3$; den Verhältnissen $-12:27=8:-18$ ist in kleinsten Zahlen das Verhältnis $4:-9$ gleich. Setzen wir also $\beta=4$, $\delta=-9$, $\alpha=-1$, $\gamma=2$, so wird die Form $(a^{\prime},b^{\prime},c^{\prime})$ zu $(-1,3,0)$, die in $(5,3,0)$ übergeht, und zwar durch die Substitution $1,0,1,1$. Das ist somit
\SourceLeaf{206}
die gesuchte Form, und die gegebene geht durch die eigentliche Substitution $3,4,-7,-9$ in sie über.

Solche Formen $(A,B,C)$, bei denen $C=0$, $B=h$ ist und $A$ zwischen $0$ und $2h-1$ liegt, nennen wir \textit{reduzierte Formen}. Sie müssen also von den reduzierten Formen mit negativer oder positiver nichtquadratischer Determinante sorgfältig unterschieden werden.

\Needspace{30\baselineskip}
\Article{207}
\textsc{Satz.} \textit{Zwei reduzierte Formen $(a,h,0)$, $(a^{\prime},h,0)$, die nicht identisch sind, können nicht eigentlich äquivalent sein.}

\textit{Beweis.} Nehmen wir an, sie seien eigentlich äquivalent, und die erste gehe durch die eigentliche Substitution $\alpha,\beta,\gamma,\delta$ in die zweite über. Dann haben wir vier Gleichungen:
\begin{align*}
a\alpha\alpha+2h\alpha\gamma&=a^{\prime}\tag*{. . . . . . . . . [1]}\\
a\alpha\beta+h(\alpha\delta+\beta\gamma)&=h\tag*{. . . . . . . [2]}\\
a\beta\beta+2h\beta\delta&=0\tag*{. . . . . . . . . . [3]}\\
\alpha\delta-\beta\gamma&=1\tag*{. . . . . . . . . . . [4]}
\end{align*}
Multiplizieren wir die zweite Gleichung mit $\beta$, die dritte mit $\alpha$ und subtrahieren, so folgt $-h(\alpha\delta-\beta\gamma)\beta=\beta h$ oder wegen [4] $-\beta h=\beta h$, also notwendig $\beta=0$. Daher ergibt [4] $\alpha\delta=1$ und $\alpha=\pm1$. Aus [1] folgt dann $a\pm2\gamma h=a^{\prime}$. Diese Gleichung kann nur gelten, wenn $\gamma=0$ ist (da sowohl $a$ als auch $a^{\prime}$ nach Voraussetzung zwischen $0$ und $2h-1$ liegen), \textit{d.h.}, wenn $a=a^{\prime}$ ist oder die Formen $(a,h,0)$, $(a^{\prime},h,0)$ identisch sind, entgegen der Voraussetzung.

Damit lassen sich die folgenden Aufgaben, die bei nichtquadratischen Determinanten viel größere Schwierigkeiten bereiteten, leicht lösen.

I. \textit{Für zwei gegebene Formen $F$, $F^{\prime}$ mit derselben quadratischen Determinante untersuchen, ob sie eigentlich äquivalent sind.} Wir suchen zwei reduzierte Formen, die zu $F$, $F^{\prime}$ der Reihe nach eigentlich äquivalent sind. Sind diese identisch, so sind die gegebenen Formen eigentlich äquivalent; andernfalls nicht.

II. \textit{Unter denselben Voraussetzungen untersuchen, ob sie uneigentlich äquivalent sind.} Die einer der gegebenen Formen, \textit{z.B.} $F$, entgegengesetzte Form sei $G$. Ist diese zu $F^{\prime}$ eigentlich äquivalent, so sind $F$ und $F^{\prime}$ uneigentlich äquivalent, und umgekehrt.

\clearpage
%% ---- begin sections/fifth_section_208_211.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{208}
\textsc{Aufgabe.} \textit{Für zwei gegebene eigentlich äquivalente Formen $F$, $F^{\prime}$ mit der Determinante $hh$ eine eigentliche Transformation der einen in die andere finden.}

\SourceLeaf{207}
\textit{Lösung.} Zur Form $F$ sei die reduzierte Form $\Phi$ eigentlich äquivalent, die somit nach Voraussetzung auch zu $F^{\prime}$ eigentlich äquivalent ist. Wir suchen nach Artikel~206 eine eigentliche Transformation von $F$ in $\Phi$, etwa $\alpha,\beta,\gamma,\delta$, und ebenso eine eigentliche Transformation von $F^{\prime}$ in $\Phi$, etwa $\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\delta^{\prime}$. Dann geht $\Phi$ in $F^{\prime}$ über, und zwar durch die eigentliche Substitution $\delta^{\prime},-\beta^{\prime},-\gamma^{\prime},\alpha^{\prime}$, und somit $F$ in $F^{\prime}$ durch die eigentliche Substitution
\[
\alpha\delta^{\prime}-\beta\gamma^{\prime},\quad\beta\alpha^{\prime}-\alpha\beta^{\prime},\quad
\gamma\delta^{\prime}-\delta\gamma^{\prime},\quad\delta\alpha^{\prime}-\gamma\beta^{\prime}
\]

Es lohnt sich, für diese Transformation von $F$ in $F^{\prime}$ eine andere Formel herzuleiten, für die wir nicht einmal die reduzierte Form $\Phi$ selbst kennen müssen. Wir nehmen an:
\[
F\text{ sei }(a,b,c),\quad F^{\prime}=(a^{\prime},b^{\prime},c^{\prime}),\quad\Phi=(A,h,0)
\]
Da den Verhältnissen $h-b:a$ oder $c:-(h+b)$ in kleinsten Zahlen das Verhältnis $\beta:\delta$ gleich ist, sehen wir leicht, dass $\frac{h-b}{\beta}=\frac a\delta$ eine \textit{ganze Zahl} ist; sie sei $f$. Ebenso ist $\frac c\beta=\frac{-h-b}{\delta}$ eine ganze Zahl; wir setzen sie $=g$. Wir haben
\[
\begin{gathered}A=a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma\quad\text{also}\\
\beta A=a\alpha\alpha\beta+2b\alpha\beta\gamma+c\beta\gamma\gamma\end{gathered}
\]
oder, wenn wir für $a\beta$ den Wert $\delta(h-b)$ und für $c$ den Wert $\beta g$ einsetzen,
\[
\beta A=\alpha\alpha\delta h+b(2\beta\gamma-\alpha\delta)\alpha+\beta\beta\gamma\gamma g
\]
oder wegen $b=-h-\delta g$
\[
\beta A=2\alpha(\alpha\delta-\beta\gamma)h+(\alpha\delta-\beta\gamma)^2g=2\alpha h+g
\]
Ebenso gilt
\[
\begin{aligned}
\delta A&=a\alpha\alpha\delta+2b\alpha\gamma\delta+c\gamma\gamma\delta\\
&=\alpha\alpha\delta\delta f+b(2\alpha\delta-\beta\gamma)\gamma-\beta\gamma\gamma h\\
&=(\alpha\delta-\beta\gamma)^2f+2\gamma(\alpha\delta-\beta\gamma)h=2\gamma h+f
\end{aligned}
\]
Also
\[
\alpha=\tfrac{\beta A-g}{2h},\qquad\gamma=\tfrac{\delta A-f}{2h}
\]
Setzen wir auf genau dieselbe Weise
\[
\frac{h-b^{\prime}}{\beta^{\prime}}=\frac{a^{\prime}}{\delta^{\prime}}=f^{\prime},\qquad
\frac{c^{\prime}}{\beta^{\prime}}=\frac{-h-b^{\prime}}{\delta^{\prime}}=g^{\prime}
\]
so ergibt sich
\[
\alpha^{\prime}=\tfrac{\beta^{\prime} A-g^{\prime}}{2h},\qquad\gamma^{\prime}=\tfrac{\delta^{\prime} A-f^{\prime}}{2h}
\]
\SourceLeaf{208}
Setzen wir diese Werte von $\alpha,\gamma,\alpha^{\prime},\gamma^{\prime}$ in die eben angegebene Formel für die Transformation von $F$ in $F^{\prime}$ ein, so geht sie über in
\[
\tfrac{\beta f^{\prime}-\delta^{\prime}g}{2h},\quad
\tfrac{\beta^{\prime}g-\beta g^{\prime}}{2h},\quad
\tfrac{\delta f^{\prime}-\delta^{\prime}f}{2h},\quad
\tfrac{\beta^{\prime}f-\delta g^{\prime}}{2h}
\]
woraus $A$ ganz verschwunden ist.

Sind zwei uneigentlich äquivalente Formen $F$, $F^{\prime}$ gegeben und suchen wir eine uneigentliche Transformation der einen in die andere, so sei $G$ die zu $F$ entgegengesetzte Form und eine eigentliche Transformation von $G$ in $F^{\prime}$ die folgende: $\alpha,\beta,\gamma.\ \delta$. Dann ist offenbar $\alpha,\beta,-\gamma,-\delta$ eine uneigentliche Transformation von $F$ in $F^{\prime}$.

Sind schließlich die gegebenen Formen sowohl eigentlich als auch uneigentlich äquivalent, so können wir auf diese Weise offenbar zwei Transformationen finden, eine eigentliche und eine uneigentliche.

\Needspace{8\baselineskip}
\Article{209}
Es bleibt also nur noch zu zeigen, wie sich aus einer Transformation alle übrigen gleichartigen ableiten lassen. Das hängt von der Lösung der unbestimmten Gleichung $tt-hhuu=mm$ ab, wobei $m$ den größten gemeinsamen Teiler von $a,2b,c$ bezeichnet, wenn $(a,b,c)$ eine der beiden äquivalenten Formen ist. Diese Gleichung lässt sich aber stets nur auf zwei Arten lösen: Wir setzen entweder $t=m$, $u=0$ oder $t=-m$, $u=0$. Nehmen wir nämlich an, es gebe noch eine andere Lösung $t=T$, $u=U$, wobei $U$ nicht $=0$ ist. Da $mm$ sicher $4hh$ teilt, ist $\frac{4TT}{mm}=\frac{4hhUU}{mm}+4$, und sowohl $\frac{4TT}{mm}$ als auch $\frac{4hhUU}{mm}$ sind ganze Quadratzahlen. Nun sehen wir leicht, dass $4$ nur dann die Differenz zweier ganzer Quadratzahlen sein kann, wenn das kleinere Quadrat $0$ ist, \textit{d.h.} $U=0$, entgegen der Voraussetzung. --- Geht also die Form $F$ in $F^{\prime}$ über, und zwar durch die Substitution $\alpha,\beta,\gamma,\delta$, so gibt es außer $-\alpha,-\beta,-\gamma,-\delta$ keine weitere dazu gleichartige Transformation. Sind daher zwei Formen entweder nur eigentlich oder nur uneigentlich äquivalent, so gibt es nur \textit{zwei} Transformationen; sind sie sowohl eigentlich als auch uneigentlich äquivalent, so gibt es \textit{vier}, nämlich zwei eigentliche und zwei uneigentliche.

\Needspace{8\baselineskip}
\Article{210}
\textsc{Satz.} \textit{Sind zwei reduzierte Formen $(a,h,0)$, $(a^{\prime},h,0)$ uneigentlich äquivalent, so gilt $aa^{\prime}\equiv mm\;(\mathit{mod.}\,2mh)$, wobei $m$ den größten gemeinsamen Teiler von $a,2h$ oder $a^{\prime},2h$ bezeichnet. Haben umgekehrt $a,2h;\ a^{\prime},2h$ denselben größten gemeinsamen}
\SourceLeaf{209}
\textit{Teiler $m$ und gilt $aa^{\prime}\equiv mm\;(\mathit{mod.}\,2mh)$, so sind die Formen $(a,h,0)$, $(a^{\prime},h,0)$ uneigentlich äquivalent.}

\textit{Beweis.} I. Die Form $(a,h,0)$ gehe in $(a^{\prime},h,0)$ über, und zwar durch die uneigentliche Substitution $\alpha,\beta,\gamma,\delta$, sodass wir vier Gleichungen haben:
\begin{align*}
a\alpha\alpha+2h\alpha\gamma&=a^{\prime}\tag*{. . . . . . . . . . . . [1]}\\
a\alpha\beta+h(\alpha\delta+\beta\gamma)&=h\tag*{. . . . . . . . . . [2]}\\
a\beta\beta+2h\beta\delta&=0\tag*{. . . . . . . . . . . . [3]}\\
\alpha\delta-\beta\gamma&=-1\tag*{. . . . . . . . . . . . . [4]}
\end{align*}
Multiplizieren wir [4] mit $h$ und ziehen es von [2] ab, was wir durch $[2]-h[4]$ ausdrücken, so ergibt sich
\begin{equation*}
(a\alpha+2h\gamma)\beta=2h\tag*{. . . . . . . . . . . . [5]}
\end{equation*}
Ebenso folgt aus $\gamma\delta[2]-\gamma\gamma[3]-(a+a\beta\gamma+h\gamma\delta)[4]$, nachdem die sich aufhebenden Glieder wegfallen,
\begin{equation*}
-a\alpha\delta=a+2h\gamma\delta,\quad\text{oder}\quad -(a\alpha+2h\gamma)\delta=a\tag*{. . [6]}
\end{equation*}
Schließlich erhalten wir $a[1]\ldots a\alpha(a\alpha+2h\gamma)=aa^{\prime}$, oder
\[
(a\alpha+2h\gamma)^2-aa^{\prime}=2h\gamma(a\alpha+2h\gamma)
\]
oder
\begin{equation*}
(a\alpha+2h\gamma)^2\equiv aa^{\prime}\;(\mathrm{mod.}\,2h(a\alpha+2h\gamma))\tag*{. . . . . [7]}
\end{equation*}
Aus [5] und [6] folgt nun, dass $a\alpha+2h\gamma$ sowohl $2h$ als auch $a$ und somit auch $m$ teilt, den größten gemeinsamen Teiler von $a,2h$. Offenbar teilt aber $m$ auch $a\alpha+2h\gamma$. Also muss $a\alpha+2h\gamma$ entweder $=+m$ oder $=-m$ sein. Daraus folgt nach [7] sofort $mm\equiv aa^{\prime}\;(\mathrm{mod.}\,2mh)$. \textit{Damit ist die Behauptung bewiesen.}

II. Haben $a,2h;\ a^{\prime},2h$ denselben größten gemeinsamen Teiler $m$ und ist außerdem $aa^{\prime}\equiv mm\;(\mathrm{mod.}\,2mh)$, so sind $\frac a m$, $\frac{2h}{m}$, $\frac{a^{\prime}}{m}$, $\frac{aa^{\prime}-mm}{2mh}$ ganze Zahlen. Wir können leicht nachprüfen, dass die Form $(a,h,0)$ in $(a^{\prime},h,0)$ übergeht, und zwar durch die Substitution $-\frac{a^{\prime}}{m},-\frac{2h}{m},\frac{aa^{\prime}-mm}{2mh},\frac a m$, und dass diese Transformation uneigentlich ist. Daher sind jene Formen uneigentlich äquivalent. \textit{Damit ist die Behauptung bewiesen.}

Damit lässt sich auch sofort entscheiden, ob eine gegebene reduzierte Form $(a,h,0)$ zu sich selbst uneigentlich äquivalent ist. Bezeichnen wir den größten gemeinsamen Teiler von $a,2h$ mit $m$, so muss $aa\equiv mm\;(\mathrm{mod.}\,2mh)$ gelten.

\SourceLeaf{210}
\Needspace{8\baselineskip}
\Article{211}
Alle reduzierten Formen mit gegebener Determinante $hh$ erhalten wir, indem wir in der unbestimmten Form $(A,h,0)$ für $A$ alle Zahlen von $0$ bis $2h-1$ einschließlich einsetzen. Ihre Anzahl ist also $2h$. Offenbar lassen sich alle Formen mit der Determinante $hh$ in ebenso viele \textit{Klassen} einteilen. Diese haben dieselben Eigenschaften, die wir oben (Artikel~175, 195) für die Klassen der Formen mit negativer und mit positiver nichtquadratischer Determinante besprochen haben. So zerfallen alle Formen mit der Determinante $25$ in zehn Klassen, die wir anhand der in jeder enthaltenen reduzierten Form unterscheiden können. Diese reduzierten Formen sind $(0,5,0)$, $(1,5,0)$, $(2,5,0)$, $(5,5,0)$, $(8,5,0)$, $(9,5,0)$, die zugleich zu sich selbst uneigentlich äquivalent sind; $(3,5,0)$, zu der $(7,5,0)$ uneigentlich äquivalent ist; und $(4,5,0)$, zu der $(6,5,0)$ uneigentlich äquivalent ist.

\clearpage
%% ---- begin sections/fifth_section_212.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{212}
\textsc{Aufgabe.} \textit{Alle Darstellungen einer gegebenen Zahl $M$ durch eine gegebene Form $axx+2bxy+cyy$ mit der Determinante $hh$ finden.}

Die Lösung dieser Aufgabe lässt sich aus den Grundsätzen von Artikel~168 genauso ableiten, wie wir es oben (Artikel~180, 181, 205) für Formen mit negativer und mit positiver nichtquadratischer Determinante gezeigt haben. Da dies keine Schwierigkeit macht, wäre es überflüssig, es hier zu wiederholen. Es ist aber sinnvoll, die Lösung aus einem anderen Grundsatz abzuleiten, der dem vorliegenden Fall eigen ist.

Setzen wir wie in den Artikeln~206, 208
\[
\begin{gathered}
h-b:a=c:-(h+b)=\beta:\delta\\
\frac{h-b}{\beta}=\frac a\delta=f;\quad
\frac c\beta=\frac{-h-b}{\delta}=g
\end{gathered}
\]
so lässt sich leicht beweisen, dass die gegebene Form das Produkt der Faktoren $\delta x-\beta y$ und $fx-gy$ ist. Daher liefert jede Darstellung von $M$ durch die gegebene Form eine Zerlegung von $M$ in zwei Faktoren. Sind also alle Teiler von $M$ gleich $d,d^{\prime},d^{\prime\prime}$ usw. (einschließlich $1$ und $M$, wobei jeder \textit{zweimal}, sowohl positiv als auch negativ, zu nehmen ist), so erhalten wir offenbar alle Darstellungen von $M$, indem wir nacheinander
\[
\begin{aligned}
\delta x-\beta y&=d,&\quad fx-gy&=\frac M d\\
\delta x-\beta y&=d^{\prime},& fx-gy&=\frac M{d^{\prime}}\quad\text{usw.}
\end{aligned}
\]
setzen, daraus die Werte von $x$, $y$ ermitteln und diejenigen Darstellungen verwerfen, bei denen $x$
\SourceLeaf{211}
oder $y$ gebrochene Werte annehmen. Aus den beiden ersten Gleichungen folgt offenbar
\[
x=\tfrac{\beta M-gdd}{(\beta f-\delta g)d}\quad\text{und}\quad
y=\tfrac{\delta M-fdd}{(\beta f-\delta g)d}
\]
Diese Werte sind immer \textit{bestimmt}, denn $\beta f-\delta g=2h$, und daher ist der Zähler sicher nicht $=0$. --- Auch die übrigen Aufgaben hätten sich aus demselben Grundsatz lösen lassen, nämlich dass jede Form mit quadratischer Determinante in zwei Faktoren zerlegt werden kann. Wir haben es aber vorgezogen, auch hier eine Methode zu verwenden, die der oben für Formen mit nichtquadratischer Determinante angegebenen entspricht.

\textit{Beispiel.} Gesucht sind alle Darstellungen von $12$ durch $3xx+4xy-7yy$. Diese Form zerfällt in die Faktoren $x-y$ und $3x+7y$. Alle Teiler von $12$ sind $\pm1,2,3,4,6,12$. Setzen wir $x-y=1$, $3x+7y=12$, so ergibt sich $x=\frac{19}{10}$, $y=\frac9{10}$; diese Werte müssen wir als gebrochene verwerfen. Ebenso ergeben die Teiler $-1,\pm3,\pm4,\pm6,\pm12$ unbrauchbare Werte. Der Teiler $+2$ liefert dagegen $x=2,y=0$, und $-2$ liefert $x=-2$, $y=0$. Außer diesen beiden gibt es also keine weiteren Darstellungen.

Diese Methode lässt sich nicht anwenden, wenn $M=0$ ist. In diesem Fall müssen offenbar alle Werte von $x,y$ entweder die Gleichung $\delta x-\beta y=0$ oder $fx-gy=0$ erfüllen. Alle Lösungen der ersten Gleichung sind in der Formel $x=\beta z$, $y=\delta z$ enthalten, wobei $z$ alle ganzen Zahlen durchläuft (denn $\beta$, $\delta$ sind wie vorausgesetzt teilerfremd). Setzen wir ebenso den größten gemeinsamen Teiler von $f,g$ $=m$, so werden alle Lösungen der zweiten Gleichung durch $x=\frac{gz}{m},y=\frac{hz}{m}$ dargestellt. Diese beiden allgemeinen Formeln umfassen daher alle Darstellungen von $M$ in diesem Fall.

\begin{center}
\(\begin{matrix} *&\qquad&*\\[-0.8ex]&*&\end{matrix}\)
\end{center}

Im Vorhergehenden haben wir alles behandelt, was zur Erkennung der Äquivalenz, zur Bestimmung aller Transformationen von Formen und zur Ermittlung aller Darstellungen gegebener Zahlen durch gegebene Formen gehört, sodass nichts mehr zu wünschen übrig zu bleiben scheint. Es bleibt daher nur noch zu zeigen, wie wir bei zwei gegebenen Formen, die wegen der \textit{Ungleichheit ihrer Determinanten} nicht äquivalent sein können, entscheiden, ob die eine unter der anderen enthalten ist, und in diesem Fall alle Transformationen der ersten in die zweite finden.

\clearpage
%% ---- begin sections/fifth_section_213_214.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{212}
\Needspace{12\baselineskip}
\begin{center}
\textit{Formen, die unter anderen enthalten sind, ohne ihnen äquivalent zu sein.}
\end{center}

\Needspace{8\baselineskip}
\Article{213}
Oben in den Artikeln~157, 158 haben wir gezeigt: Enthält eine Form $f$ mit der Determinante $D$ eine Form $F$ mit der Determinante $E$ und geht sie durch die Substitution $\alpha,\beta,\gamma,\delta$ in diese über, so ist $E=(\alpha\delta-\beta\gamma)^2D$. Ist $\alpha\delta-\beta\gamma=\pm1$, so enthält die Form $f$ nicht nur $F$, sondern ist ihr auch äquivalent. Wenn also $f$ die Form $F$ enthält, ihr aber nicht äquivalent ist, so ist der Quotient $\frac{E}{D}$ eine ganze Zahl größer als 1. Wir müssen daher jetzt \textit{entscheiden, ob eine gegebene Form $f$ mit der Determinante $D$ eine gegebene Form $F$ mit der Determinante $Dee$ enthält}, wobei $e$ als positive Zahl größer als 1 vorausgesetzt wird. Dazu zeigen wir, wie sich endlich viele unter $f$ enthaltene Formen so angeben lassen, dass $F$, falls sie unter $f$ enthalten ist, notwendig einer von ihnen äquivalent sein muss.

I. Alle positiven Teiler von $e$ (einschließlich 1 und $e$) seien $m,m^{\prime},m^{\prime\prime}$ usw., und es sei $e=mn=m^{\prime}n^{\prime}=m^{\prime\prime}n^{\prime\prime}$ usw. Der Kürze wegen bezeichnen wir die Form, in die $f$ durch die eigentliche Substitution $m.\,0,0,n$ übergeht, mit $(m;0)$, die Form, in die $f$ durch die eigentliche Substitution $m,1,0,n$ übergeht, mit $(m;1)$ usw. Allgemein bezeichnen wir die Form, in die $f$ durch die eigentliche Substitution $m,k,0,n$ übergeht, mit $(m;k)$. Ebenso gehe $f$ durch die eigentliche Substitution $m^{\prime},0,0,n^{\prime}$ in $(m^{\prime};0)$, durch $m^{\prime},1,0,n^{\prime}$ in $(m^{\prime};1)$ usw., durch $m^{\prime\prime},0,0,n^{\prime\prime}$ in $(m^{\prime\prime};0)$ usw. über. Alle diese Formen sind unter $f$ eigentlich enthalten, und jede hat die Determinante $=Dee$. Die Gesamtheit aller Formen $(m;0)$, $(m;1)$, $(m;2)\ldotp\ldotp\ldotp\ldotp(m;m-1)$, $(m^{\prime};0)$, $(m^{\prime};1)\ldots(m^{\prime};m^{\prime}-1)$; $(m^{\prime\prime};0)$ usw., deren Anzahl $m+m^{\prime}+m^{\prime\prime}+\text{usw.}$ ist und die offenbar alle verschieden sind, bezeichnen wir mit $\Omega$.

Ist \textit{z.B.} die Form $f$ gleich $(2,5,7)$ und gilt $e=5$, so enthält $\Omega$ die folgenden sechs Formen: $(1;0)$, $(5;0)$, $(5;1)$, $(5;2)$, $(5;3)$, $(5;4)$. Ausgeschrieben sind dies $(2,25,175)$, $(50,25,7)$, $(50,35,19)$, $(50,45,35)$, $(50,55,55)$, $(50,65,79)$.

II. Ich behaupte nun: Ist eine Form $F$ mit der Determinante $Dee$ unter $f$ eigentlich enthalten, so muss sie einer der Formen $\Omega$ eigentlich äquivalent sein. Nehmen wir an, die Form $f$ gehe in $F$ über, und zwar durch die eigentliche Substitution $\alpha,\beta,\gamma,\delta$. Dann ist $\alpha\delta-\beta\gamma=e$. Der größte gemeinsame Teiler der Zahlen $\gamma,\delta$ (die nicht beide 0 sein können), positiv genommen, sei $=n$, und es sei $\frac{e}{n}=m$, was offenbar eine ganze
\SourceLeaf{213}
Zahl ist. Wir wählen $g,h$ so, dass $\gamma g+\delta h=n$ ist, und schließlich sei $k$ der kleinste positive Rest von $\alpha g+\beta h$ modulo $m$. Dann ist $(m;k)$, die offenbar zu den Formen $\Omega$ gehört, der Form $F$ eigentlich äquivalent und geht durch die eigentliche Substitution
\[
\frac{\gamma}{n}\cdot\frac{\alpha g+\beta h-k}{m}+h,\quad
\frac{\delta}{n}\cdot\frac{\alpha g+\beta h-k}{m}-g,\quad
\frac{\gamma}{n},\quad\frac{\delta}{n}
\]
in sie über. Denn \textit{erstens} sind diese vier Zahlen offenbar ganze Zahlen; \textit{zweitens} lässt sich leicht nachprüfen, dass die Substitution eigentlich ist; \textit{drittens} ist die Form, in die $(m;k)$ durch diese Substitution übergeht, offenbar dieselbe wie die, in die $f$\HistoricalNote{*)}{Sie geht nämlich durch die Substitution $m,k,0,n$ in $(m;k)$ über. Siehe Artikel~159.} durch die Substitution
\[
m\left(\frac{\gamma}{n}\cdot\frac{\alpha g+\beta h-k}{m}+h\right)+\frac{k\gamma}{n},\quad
m\left(\frac{\delta}{n}\cdot\frac{\alpha g+\beta h-k}{m}-g\right)+\frac{k\delta}{n},\quad\gamma,\quad\delta
\]
übergeht, oder wegen $mn=e=\alpha\delta-\beta\gamma$ und daher $\beta\gamma+mn=\alpha\delta$, $\alpha\delta-mn=\beta\gamma$ durch
\[
\frac{1}{n}(\alpha\gamma g+\alpha\delta h),\quad
\frac{1}{n}(\beta\gamma g+\beta\delta h),\quad\gamma,\quad\delta
\]
oder schließlich wegen $\gamma g+\delta h=n$ durch $\alpha,\beta,\gamma,\delta$, \textit{d.h.} nach Voraussetzung in $F$. Also sind $(m;k)$ und $F$ eigentlich äquivalent. \textit{Damit ist die Behauptung bewiesen.}

So lässt sich immer entscheiden, ob eine gegebene Form $f$ mit der Determinante $D$ eine Form $F$ mit der Determinante $Dee$ eigentlich enthält. Wollen wir entscheiden, ob $f$ die Form $F$ uneigentlich enthält, brauchen wir nur zu untersuchen, ob die zu $F$ entgegengesetzte Form unter $f$ eigentlich enthalten ist (Artikel~159).

\Needspace{8\baselineskip}
\Article{214}
\textsc{Aufgabe.} \textit{Für zwei gegebene Formen, $f$ mit der Determinante $D$ und $F$ mit der Determinante $Dee$, von denen die erste die zweite eigentlich enthält, alle eigentlichen Transformationen von $f$ in $F$ angeben.}

\textit{Lösung.} Mit $\Omega$ bezeichnen wir dieselbe Gesamtheit von Formen wie im vorhergehenden Artikel. Daraus wählen wir alle Formen aus, denen $F$ eigentlich äquivalent ist; sie seien $\Phi,\Phi^{\prime},\Phi^{\prime\prime}$ usw. Jede dieser Formen liefert auf die folgende Weise eigentliche Transformationen von $f$ in $F$, wobei verschiedene Formen verschiedene Transformationen liefern (\textit{d.h.} jede Form liefert andere), alle zusammen aber sämtliche (\textit{d.h.} es gibt keine eigentliche Transformation von $f$ in $F$, die nicht von einer der Formen $\Phi,\Phi^{\prime}$ usw. geliefert wird). Da die Methode für alle Formen $\Phi,\Phi^{\prime}$ usw. dieselbe ist, sprechen wir nur von einer.

\SourceLeaf{214}
Es sei $\Phi$ gleich $(M;K)$ und $e=MN$, sodass $f$ in $\Phi$ übergeht, und zwar durch die eigentliche Substitution $M,K,0,N$. Ferner bezeichnen wir alle eigentlichen Transformationen von $\Phi$ in $F$ mit $\mathfrak{a},\mathfrak{b},\mathfrak{c},\mathfrak{d}$. Dann geht offenbar $f$ in $\Phi$ über, und zwar durch die eigentliche Substitution $M\mathfrak{a}+K\mathfrak{c},M\mathfrak{b}+K\mathfrak{d},N\mathfrak{c},N\mathfrak{d}$. Auf diese Weise liefert jede eigentliche Transformation von $\Phi$ in $F$ eine eigentliche Transformation von $f$ in $F$. --- Die übrigen Formen $\Phi^{\prime},\Phi^{\prime\prime}$ usw. behandeln wir genauso: Jede ihrer eigentlichen Transformationen in $F$ liefert eine eigentliche Transformation von $f$ in $F$.

Um zu sehen, dass diese Lösung in jeder Hinsicht vollständig ist, müssen wir zeigen:

I. \textit{Auf diese Weise erhalten wir alle möglichen eigentlichen Transformationen von $f$ in $F$.} Eine beliebige eigentliche Transformation von $f$ in $F$ sei $\alpha,\beta,\gamma,\delta$, und wie in II des vorhergehenden Artikels sei $n$ der größte gemeinsame Teiler von $\gamma,\delta$. Die Zahlen $m,g,h,k$ bestimmen wir wie dort. Dann ist $(m;k)$ unter den Formen $\Phi,\Phi^{\prime}$ usw. enthalten, und
\[
\frac{\gamma}{n}\cdot\frac{\alpha g+\beta h-k}{m}+h,\quad
\frac{\delta}{n}\cdot\frac{\alpha g+\beta h-k}{m}-g,\quad
\frac{\gamma}{n},\quad\frac{\delta}{n}
\]
ist eine ihrer eigentlichen Transformationen in $F$. Daraus erhalten wir nach der eben angegebenen Regel die Transformation $\alpha,\beta,\gamma,\delta$. Dies alles wurde im vorhergehenden Artikel bewiesen.

\Needspace{26\baselineskip}
II. \textit{Alle auf diese Weise entstehenden Transformationen sind verschieden; keine wird zweimal erhalten.} Wir sehen leicht, dass verschiedene Transformationen derselben Form $\Phi$ oder $\Phi^{\prime}$ usw. in $F$ nicht dieselbe Transformation von $f$ in $F$ erzeugen können. Dass aber auch verschiedene Formen, \textit{z.B.} $\Phi$ und $\Phi^{\prime}$, nicht dieselbe Transformation liefern können, beweisen wir so. Nehmen wir an, die eigentliche Transformation $\alpha,\beta,\gamma,\delta$ von $f$ in $F$ werde \textit{sowohl} aus der eigentlichen Transformation $\mathfrak{a},\mathfrak{b},\mathfrak{c},\mathfrak{d}$ von $\Phi$ in $F$ \textit{als auch} aus der eigentlichen Transformation $\mathfrak{a}^{\prime},\mathfrak{b}^{\prime},\mathfrak{c}^{\prime},\mathfrak{d}^{\prime}$ von $\Phi^{\prime}$ in $F$ erhalten. Es sei $\Phi=(M;K)$, $\Phi^{\prime}=(M^{\prime};K^{\prime})$, $e=MN=M^{\prime}N^{\prime}$. Dann haben wir die Gleichungen
\begin{align*}
\alpha&=M\mathfrak{a}+K\mathfrak{c}=M^{\prime}\mathfrak{a}^{\prime}+K^{\prime}\mathfrak{c}^{\prime} \tag*{. . . . . . . [1]}\\
\beta&=M\mathfrak{b}+K\mathfrak{d}=M^{\prime}\mathfrak{b}^{\prime}+K^{\prime}\mathfrak{d}^{\prime} \tag*{. . . . . . . [2]}\\
\gamma&=N\mathfrak{c}=N^{\prime}\mathfrak{c}^{\prime} \tag*{. . . . . . . . . . . . . [3]}
\\
\SourceLeaf{215}\delta&=N\mathfrak{d}=N^{\prime}\mathfrak{d}^{\prime} \tag*{. . . . . . . . . . . . . [4]}\\
\mathfrak{a}\mathfrak{d}-\mathfrak{b}\mathfrak{c}&=\mathfrak{a}^{\prime}\mathfrak{d}^{\prime}-\mathfrak{b}^{\prime}\mathfrak{c}^{\prime}=1 \tag*{. . . . . . . . . [5]}
\end{align*}
Aus $\mathfrak{a}[4]-\mathfrak{b}[3]$ folgt mithilfe von Gleichung [5] $N=N^{\prime}(\mathfrak{a}\mathfrak{d}^{\prime}-\mathfrak{b}\mathfrak{c}^{\prime})$, also teilt $N^{\prime}$ die Zahl $N$. Ebenso ergibt $\mathfrak{a}^{\prime}[4]-\mathfrak{b}^{\prime}[3]$ die Gleichung $N(\mathfrak{a}^{\prime}\mathfrak{d}-\mathfrak{b}^{\prime}\mathfrak{c})=N^{\prime}$, also teilt $N$ die Zahl $N^{\prime}$. Da sowohl $N$ als auch $N^{\prime}$ als positiv vorausgesetzt werden, muss $N=N^{\prime}$ und $M=M^{\prime}$ sein. Aus [3] und [4] folgt dann $\mathfrak{c}=\mathfrak{c}^{\prime}$, $\mathfrak{d}=\mathfrak{d}^{\prime}$. Ferner folgt aus $\mathfrak{a}[2]-\mathfrak{b}[1]$
\[
K=M^{\prime}(\mathfrak{a}\mathfrak{b}^{\prime}-\mathfrak{b}\mathfrak{a}^{\prime})+K^{\prime}(\mathfrak{a}\mathfrak{d}^{\prime}-\mathfrak{b}\mathfrak{c}^{\prime})=M(\mathfrak{a}\mathfrak{b}^{\prime}-\mathfrak{b}\mathfrak{a}^{\prime})+K^{\prime}
\]
also $K\equiv K^{\prime}\;(\mathrm{mod.}\,M)$. Das ist nur möglich, wenn $K=K^{\prime}$ ist, denn sowohl $K$ als auch $K^{\prime}$ liegen zwischen 0 und $M-1$. Daher sind die Formen $\Phi,\Phi^{\prime}$ nicht verschieden, entgegen der Voraussetzung.

Ist $D$ negativ oder positiv quadratisch, so lassen sich mit dieser Methode offenbar alle eigentlichen Transformationen von $f$ in $F$ tatsächlich finden. Ist dagegen $D$ positiv und nichtquadratisch, so können wir allgemeine Formeln angeben, die alle eigentlichen Transformationen enthalten, deren Anzahl unendlich ist.

Ist schließlich die Form $F$ unter der Form $f$ uneigentlich enthalten, so lassen sich nach der angegebenen Methode alle uneigentlichen Transformationen der ersten in die zweite leicht darstellen. Sollen nämlich $\alpha,\beta,\gamma,\delta$ alle eigentlichen Transformationen von $f$ in die zu $F$ entgegengesetzte Form durchlaufen, so werden alle uneigentlichen Transformationen von $f$ in $F$ durch $\alpha,-\beta,\gamma,-\delta$ dargestellt.

\textit{Beispiel.} Gesucht sind alle Transformationen von $(2,5,7)$ in $(275,0,-1)$, die sowohl eigentlich als auch uneigentlich unter der ersten enthalten ist. Die Gesamtheit $\Omega$ für diesen Fall haben wir schon im vorhergehenden Artikel angegeben. Bei der Untersuchung finden wir, dass sowohl $(5;1)$ als auch $(5;4)$ der Form $(275,0,-1)$ eigentlich äquivalent sind. Nach unserer oben entwickelten Theorie sind alle eigentlichen Transformationen von $(5;1)$, \textit{d.h.} $(50,35,19)$, in $(275,0,-1)$ in der allgemeinen Formel
\[
16t-275u,\quad -t+16u,\quad -15t+275u,\quad t-15u
\]
enthalten, wobei $t,u$ alle ganzen Zahlen durchlaufen, die $tt-275uu=1$
\SourceLeaf{216}
erfüllen. Daher sind alle daraus entstehenden eigentlichen Transformationen von $(2,5,7)$ in $(275,0,-1)$ in der allgemeinen Formel
\[
65t-1100u,\quad -4t+65u,\quad -15t+275u,\quad t-15u
\]
enthalten. Ebenso sind alle eigentlichen Transformationen von $(5,4)$, \textit{d.h.} $(50,65,79)$, in $(275,0,-1)$ in der allgemeinen Formel
\[
14t+275u,\quad t+14u,\quad -15t-275u,\quad -t-15u
\]
enthalten und somit alle daraus entstehenden eigentlichen Transformationen von $(2,5,7)$ in $(275,0,-1)$ in
\[
10t+275u,\quad t+10u,\quad -15t-275u,\quad -t-15u
\]
enthalten. Diese beiden Formeln umfassen also alle gesuchten eigentlichen Transformationen\HistoricalNote{*)}{Eleganter werden alle eigentlichen Transformationen durch die Formel
\[
10t+55u,\quad t+2u,\quad -15t-55u,\quad -t-3u
\]
dargestellt, wobei $t,u$ alle ganzen Zahlen durchlaufen, die $tt-11uu=1$ erfüllen.}. --- Auf dieselbe Weise finden wir, dass alle uneigentlichen Transformationen von $(2,5,7)$ in $(275,0,-1)$ in den folgenden beiden Formeln enthalten sind:
\[
\text{(I)}\;\ldots\quad 65t-1100u,\quad 4t-65u,\quad -15t+275u,\quad -t+15u
\]
und
\[
\text{(II)}\;\ldots\quad 10t+275u,\quad -t-10u,\quad -15t-275u,\quad t+15u
\]

\clearpage
%% ---- begin sections/fifth_section_215.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}
\textit{Formen mit der Determinante 0.}
\end{center}

\Needspace{8\baselineskip}
\Article{215}
Bisher haben wir Formen mit der Determinante 0 aus allen Untersuchungen ausgeschlossen. Damit unsere Theorie in jeder Hinsicht vollständig wird, müssen wir noch einiges über sie hinzufügen. Wir haben allgemein bewiesen: Enthält eine Form mit der Determinante $D$ eine Form mit der Determinante $D^{\prime}$, so ist $D^{\prime}$ ein Vielfaches von $D$. Daher kann eine Form mit der Determinante $=0$ offenbar nur eine Form enthalten, deren Determinante ebenfalls $=0$ ist. Es bleiben also nur zwei Aufgaben: $1^{\mathrm{o}}$ \textit{Für zwei gegebene Formen $f,F$, von denen die zweite die Determinante 0 hat, entscheiden, ob die erste die zweite enthält, und in diesem Fall alle Transformationen der ersten in die zweite angeben.} $2^{\mathrm{o}}$ \textit{Alle Darstellungen einer gegebenen Zahl durch eine gegebene Form mit der Determinante 0 finden.} Die erste Aufgabe erfordert eine andere
\SourceLeaf{217}
Methode, wenn die Determinante der ersten Form $f$ ebenfalls 0 ist, als wenn sie nicht 0 ist. Dies alles behandeln wir jetzt.

I. Zunächst bemerken wir, dass sich jede Form $axx+2bxy+cyy$ mit der Determinante $bb-ac=0$ als $m(gx+hy)^2$ schreiben lässt, wobei $g,h$ teilerfremd sind und $m$ eine ganze Zahl ist. Sei nämlich $m$ der größte gemeinsame Teiler von $a,c$, mit demselben Vorzeichen genommen wie diese Zahlen selbst (dass sie keine entgegengesetzten Vorzeichen haben können, sehen wir leicht). Dann sind $\frac{a}{m},\frac{c}{m}$ teilerfremde nichtnegative ganze Zahlen. Ihr Produkt ist $=\frac{bb}{mm}$, \textit{d.h.} eine Quadratzahl, und daher sind sie selbst Quadratzahlen (Artikel~21). Sei $\frac{a}{m}=gg$, $\frac{c}{m}=hh$. Dann sind auch $g,h$ teilerfremd; außerdem gilt $gghh=\frac{bb}{mm}$ und $gh=\pm\frac{b}{m}$. Daraus folgt offenbar
\[
m(gx\pm hy)^2=axx+2bxy+cyy
\]

Nun seien zwei Formen $f,F$ gegeben, beide mit der Determinante 0, und es sei
\[
f=m(gx+hy)^2,\quad F=M(GX+HY)^2
\]
wobei $g$ zu $h$ und $G$ zu $H$ teilerfremd ist. Ich behaupte: Enthält $f$ die Form $F$, so ist $m$ entweder gleich $M$ oder teilt zumindest $M$, und der Quotient ist eine Quadratzahl. Ist umgekehrt $\frac{M}{m}$ eine ganze Quadratzahl, so ist $F$ unter $f$ enthalten. Nehmen wir nämlich an, $f$ gehe durch die Substitution
\[
x=\alpha X+\beta Y,\quad y=\gamma X+\delta Y
\]
in $F$ über. Dann ist
\[
\frac{M}{m}(GX+HY)^2=((\alpha g+\gamma h)X+(\beta g+\delta h)Y)^2
\]
woraus leicht folgt, dass $\frac{M}{m}$ eine Quadratzahl ist. Wir setzen sie $=ee$ und erhalten
\[
e(GX+HY)=\pm((\alpha g+\gamma h)X+(\beta g+\delta h)Y),\quad\text{\textit{d.h.}}
\]
\[
\pm eG=\alpha g+\gamma h,\quad\pm eH=\beta g+\delta h
\]
Bestimmen wir also $\mathfrak{G},\mathfrak{H}$ so, dass $\mathfrak{G}G+\mathfrak{H}H=1$ ist, so gilt
\[
\pm e=\mathfrak{G}(\alpha g+\gamma h)+\mathfrak{H}(\beta g+\delta h),\quad\text{also \textit{ganzzahlig.}\quad\textit{Q.E.D.}}
\]
Nehmen wir umgekehrt an, $\frac{M}{m}$ sei eine ganze Quadratzahl $=ee$, so enthält die Form $f$ die Form $F$. Wir können nämlich ganze Zahlen $\alpha,\beta,\gamma,\delta$ so bestimmen, dass
\SourceLeaf{218}
\[
\alpha g+\gamma h=\pm eG,\quad \beta g+\delta h=\pm eH
\]
gilt. Dazu wählen wir ganze Zahlen $\mathfrak{g},\mathfrak{h}$ so, dass $\mathfrak{g}g+\mathfrak{h}h=1$ ist. Jene Gleichungen werden erfüllt, wenn wir
\[
\begin{aligned}
\alpha&=\pm eG\mathfrak{g}+hz, &\quad\gamma&=\pm eG\mathfrak{h}-gz\\
\beta&=\pm eH\mathfrak{g}+hz^{\prime}, &\quad\delta&=\pm eH\mathfrak{h}-gz^{\prime}
\end{aligned}
\]
setzen, welche ganzzahligen Werte wir auch $z,z^{\prime}$ geben. Daher ist $F$ unter $f$ enthalten. \textit{Damit ist die Behauptung bewiesen.} Zugleich sehen wir leicht, dass diese Formeln alle möglichen Werte von $\alpha,\beta,\gamma,\delta$, \textit{d.h.} alle Transformationen von $f$ in $F$, angeben, wenn $z,z^{\prime}$ alle ganzen Zahlen durchlaufen.

II. Für zwei gegebene Formen $f=axx+2bxy+cyy$ mit einer Determinante nicht $=0$ und $F=M(GX+HY)^2$ mit der Determinante $=0$ (wobei $G,H$ wie zuvor teilerfremd sind) behaupte ich \textit{erstens}: Enthält $f$ die Form $F$, so lässt sich die Zahl $M$ durch $f$ darstellen; \textit{zweitens}: Lässt sich $M$ durch $f$ darstellen, so ist $F$ unter $f$ enthalten; \textit{drittens}: Werden in diesem Fall alle Darstellungen von $M$ durch $f$ mit $x=\xi,y=\upsilon$ angegeben, so werden alle Transformationen von $f$ in $F$ durch $G\xi,H\zeta,G\upsilon,H\upsilon$ dargestellt. Dies alles beweisen wir folgendermaßen.

$1^{\mathrm{o}}$ Nehmen wir an, $f$ gehe in $F$ über, und zwar durch die Substitution $\alpha,\beta,\gamma,\delta$, und wählen wir $\mathfrak{G},\mathfrak{H}$ so, dass $\mathfrak{G}G+\mathfrak{H}H=1$ ist. Setzen wir dann $x=\alpha\mathfrak{G}+\beta\mathfrak{H}$, $y=\gamma\mathfrak{G}+\delta\mathfrak{H}$, so wird der Wert von $f$ offenbar gleich $M$, und somit ist $M$ durch $f$ darstellbar.

$2^{\mathrm{o}}$ Nehmen wir an, $a\xi\xi+2b\xi\upsilon+c\upsilon\upsilon=M$ sei erfüllt. Durch die Substitution $G\xi,H\xi,G\upsilon,H\upsilon$ geht die Form $f$ offenbar in $F$ über. Dass aber

$3^{\mathrm{o}}$ in diesem Fall die Substitution $G\xi,H\zeta,G\upsilon,H\upsilon$ \textit{alle} Transformationen von $f$ in $F$ angibt, wenn $\xi,\upsilon$ alle Werte von $x,y$ darstellen, für die $f=M$ ist, sehen wir so. Sei $\alpha,\beta,\gamma,\delta$ eine beliebige Transformation von $f$ in $F$, und wie zuvor gelte $\mathfrak{G}G+\mathfrak{H}H=1$. Unter den Werten von $x,y$ befinden sich dann auch
\[
x=\alpha\mathfrak{G}+\beta\mathfrak{H},\quad y=\gamma\mathfrak{G}+\delta\mathfrak{H}
\]
woraus sich die Substitution
\SourceLeaf{219}
\[
G(\alpha\mathfrak{G}+\beta\mathfrak{H}),\quad H(\alpha\mathfrak{G}+\beta\mathfrak{H}),\quad G(\gamma\mathfrak{G}+\delta\mathfrak{H}),\quad H(\gamma\mathfrak{G}+\delta\mathfrak{H})
\]
ergibt, oder
\[
\begin{aligned}
&\alpha+\mathfrak{H}(\beta G-\alpha H), &\quad&\beta+\mathfrak{G}(\alpha H-\beta G)\\
&\gamma+\mathfrak{H}(\delta G-\gamma H), &&\delta+\mathfrak{G}(\gamma H-\delta G)
\end{aligned}
\]
Da aber
\[
\begin{aligned}a(\alpha X+\beta Y)^2+2b(\alpha X+\beta Y)(\gamma X+\delta Y)&{}\\
{}+c(\gamma X+\delta Y)^2&=M(GX+HY)^2\end{aligned}
\]
gilt, ist
\[
\begin{aligned}
a(\alpha\delta-\beta\gamma)^2&=M(\delta G-\gamma H)^2\\
c(\beta\gamma-\alpha\delta)^2&=M(\beta G-\alpha H)^2
\end{aligned}
\]
und daher (weil die Determinante von $f$, mit $(\alpha\delta-\beta\gamma)^2$ multipliziert, gleich der Determinante von $F$, \textit{d.h.} $=0$, und somit auch $\alpha\delta-\beta\gamma=0$ ist)
\[
\delta G-\gamma H=0,\quad \beta G-\alpha H=0
\]
Jene Substitution geht damit in $\alpha,\beta,\gamma,\delta$ über. Daher liefert die angegebene Formel \textit{alle} Transformationen von $f$ in $F$.

III. Es bleibt zu zeigen, wie sich alle Darstellungen einer gegebenen Zahl durch eine gegebene Form mit der Determinante 0 angeben lassen. Sei die Form $m(gx+hy)^2$. Offenbar muss jene Zahl durch $m$ teilbar und der Quotient eine Quadratzahl sein. Setzen wir also die gegebene Zahl $=mee$, so ist für dieselben Werte von $x,y$, für die $m(gx+hy)^2=mee$ gilt, offenbar $gx+hy$ entweder $=+e$ oder $=-e$. Wir erhalten daher alle Darstellungen, indem wir alle ganzzahligen Lösungen der linearen Gleichungen $gx+hy=e$, $gx+hy=-e$ bestimmen. Dass diese lösbar sind, ist bekannt, denn $g,h$ sind wie vorausgesetzt teilerfremd. Bestimmen wir nämlich $\mathfrak{g},\mathfrak{h}$ so, dass $\mathfrak{g}g+\mathfrak{h}h=1$ ist, so erfüllen wir die erste Gleichung durch $x=\mathfrak{g}e+hz$, $y=\mathfrak{h}e-gz$, die zweite dagegen durch $x=-\mathfrak{g}e+hz$, $y=-\mathfrak{h}e-gz$, wobei $z$ eine beliebige ganze Zahl bezeichnet. Zugleich geben diese Formeln \textit{alle} ganzzahligen Werte von $x,y$ an, wenn $z$ alle ganzen Zahlen durchläuft.

\clearpage
%% ---- begin sections/fifth_section_216.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{220}
\Needspace{12\baselineskip}
\begin{center}
\textit{Allgemeine Lösung aller unbestimmten Gleichungen zweiten Grades mit zwei Unbekannten in ganzen Zahlen.}
\end{center}

Zum Abschluss dieser Untersuchungen fügen wir hinzu:

\Needspace{8\baselineskip}
\Article{216}
\textsc{Aufgabe.} \textit{Alle ganzzahligen Lösungen der allgemeinen}\HistoricalNote{*)}{Ist eine Gleichung gegeben, deren zweiter, vierter oder fünfter Koeffizient nicht gerade ist, so erhält sie durch Multiplikation mit 2 die hier vorausgesetzte Form.} \textit{unbestimmten Gleichung zweiten Grades mit zwei Unbekannten}
\[
axx+2bxy+cyy+2dx+2ey+f=0
\]
\textit{finden (wobei $a,b,c$ usw. beliebige gegebene ganze Zahlen sind).}

\textit{Lösung.} Anstelle der Unbekannten $x,y$ führen wir
\[
p=(bb-ac)x+be-cd\quad\text{und}\quad q=(bb-ac)y+bd-ae
\]
ein. Diese sind offenbar immer ganze Zahlen, wenn $x,y$ ganze Zahlen sind. Damit erhalten wir die Gleichung
\[
app+2bpq+cqq+f(bb-ac)^2+(bb-ac)(aee-2bde+cdd)=0
\]
oder, wenn wir der Kürze wegen
\[
f(bb-ac)^2+(bb-ac)(aee-2bde+cdd)=-M
\]
setzen, die Gleichung
\[
app+2bpq+cqq=M
\]
Wir haben im Vorhergehenden gezeigt, wie wir alle Lösungen dieser Gleichung, \textit{d.h.} alle Darstellungen von $M$ durch $(a,b,c)$, finden können. Bestimmen wir nun aus den einzelnen Werten von $p,q$ die entsprechenden Werte von $x,y$ mithilfe der Gleichungen
\[
x=\frac{p+cd-be}{bb-ac},\quad y=\frac{q+ae-bd}{bb-ac}
\]
so sehen wir leicht, dass alle diese Werte die gegebene Gleichung erfüllen und dass es keine ganzzahligen Werte von $x,y$ gibt, die wir auf diese Weise nicht erhalten. Verwerfen wir also unter allen so entstehenden Werten von $x,y$ die gebrochenen, so bleiben alle gesuchten Lösungen übrig.

Zu dieser Lösung ist Folgendes zu bemerken.

\SourceLeaf{221}
$1^{\mathrm{o}}$ Lässt sich entweder $M$ nicht durch $(a,b,c)$ darstellen, oder ergeben sich aus keiner Darstellung \textit{ganzzahlige} Werte von $x,y$, so hat die Gleichung keine ganzzahlige Lösung.

$2^{\mathrm{o}}$ Ist die Determinante von $(a,b,c)$, \textit{d.h.} $bb-ac$, negativ, oder ist sie positiv quadratisch und ist zugleich $M$ nicht $=0$, so ist die Anzahl der Darstellungen von $M$ durch $(a,b,c)$ endlich. Daher ist auch die Anzahl aller Lösungen der gegebenen Gleichung, wenn es überhaupt welche gibt, endlich.

$3^{\mathrm{o}}$ Ist $bb-ac$ positiv und nichtquadratisch oder quadratisch und zugleich $M=0$, so lässt sich $M$, wenn überhaupt, auf \textit{unendlich viele verschiedene Arten} durch $(a,b,c)$ darstellen. Da es aber unmöglich ist, alle diese Darstellungen \textit{selbst} zu finden und zu prüfen, ob sie ganzzahlige oder gebrochene Werte von $x,y$ liefern, brauchen wir eine Regel, mit der wir \textit{Gewissheit} erlangen können, falls überhaupt keine Darstellung ganzzahlige Werte von $x,y$ liefert (denn wie viele Darstellungen wir in diesem Fall auch \textit{prüfen}, ohne eine solche Regel würden wir nie Gewissheit erreichen). Liefern dagegen einige Darstellungen ganzzahlige Werte von $x,y$, andere gebrochene, so müssen wir zeigen, wie wir die letzteren von den ersteren im Voraus allgemein unterscheiden können.

$4^{\mathrm{o}}$ Ist $bb-ac=0$, so lassen sich die Werte von $x,y$ mit den vorhergehenden Formeln überhaupt nicht bestimmen. Daher müssen wir für diesen Fall eine \textit{besondere Methode} finden.

\clearpage
%% ---- begin sections/fifth_section_217_221.tex (inlined; the line after its last line continues the line that input it)
\Article{217}
Für den Fall, dass $bb-ac$ eine positive Nichtquadratzahl ist, haben wir oben gezeigt, dass sich alle Darstellungen der Zahl $M$ durch die Form $app+2bpq+cqq$ (falls es überhaupt welche gibt) durch eine oder mehrere Formeln der folgenden Art angeben lassen:
\[
p=\tfrac{1}{m}(\mathfrak{A}t+\mathfrak{B}u),\quad q=\tfrac{1}{m}(\mathfrak{C}t+\mathfrak{D}u)
\]
Dabei bezeichnen $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{D}$ gegebene ganze Zahlen, $m$ den größten gemeinsamen Teiler der Zahlen $a,2b,c$ und schließlich $t,u$ sämtliche ganzen Zahlen, die der Gleichung $tt-(bb-ac)uu=mm$ genügen. Da alle Werte von $t,u$ sowohl positiv als auch negativ genommen werden können, können wir jede jener Formeln durch \textit{vier} andere ersetzen:
\[
\begin{aligned}
p&=\tfrac{1}{m}(\mathfrak{A}t+\mathfrak{B}u), &\quad q&=\tfrac{1}{m}(\mathfrak{C}t+\mathfrak{D}u)\\
p&=\tfrac{1}{m}(\mathfrak{A}t-\mathfrak{B}u), &q&=\tfrac{1}{m}(\mathfrak{C}t-\mathfrak{D}u)
\end{aligned}
\]
\SourceLeaf{222}
\[
\begin{aligned}
p&=\tfrac{1}{m}(-\mathfrak{A}t+\mathfrak{B}u),&
q&=\tfrac{1}{m}(-\mathfrak{C}t+\mathfrak{D}u)\\
p&=-\tfrac{1}{m}(\mathfrak{A}t+\mathfrak{B}u),&
q&=-\tfrac{1}{m}(\mathfrak{C}t+\mathfrak{D}u)
\end{aligned}
\]
Die Gesamtzahl der Formeln ist jetzt viermal so groß wie vorher; $t$ und $u$ bezeichnen aber nicht mehr alle Zahlen, die der Gleichung $tt-(bb-ac)uu=mm$ genügen, sondern nur die positiven. Jede dieser Formen muss daher einzeln betrachtet und darauf untersucht werden, welche Werte von $t$, $u$ ganzzahlige Werte von $x$, $y$ liefern.

Aus der Formel
\[
p=\tfrac{1}{m}(\mathfrak{A}t+\mathfrak{B}u),\quad
q=\tfrac{1}{m}(\mathfrak{C}t+\mathfrak{D}u)\qquad .\ .\ .\ .\ [1]
\]
folgen diese Werte von $x$, $y$:
\[
x=\frac{\mathfrak{A}t+\mathfrak{B}u+mcd-mbe}{m(bb-ac)},\quad
y=\frac{\mathfrak{C}t+\mathfrak{D}u+mae-mbd}{m(bb-ac)}
\]
Oben haben wir aber gezeigt, dass alle (positiven) Werte von $t$ eine rekurrente Folge $t^{0},t^{\prime},t^{\prime\prime}$ usw. bilden und dass die zugehörigen Werte von $u$ ebenfalls eine rekurrente Folge $u^{0},u^{\prime},u^{\prime\prime}$ usw. bilden. Außerdem lässt sich eine Zahl $\rho$ so angeben, dass für jeden gegebenen Modul gilt:
\[
t^\rho\equiv t^{0},\quad t^{\rho+1}\equiv t^{\prime},\quad t^{\rho+2}\equiv t^{\prime\prime}\ \text{usw.},\quad
u^\rho\equiv u^{0},\quad u^{\rho+1}\equiv u^{\prime}\ \text{usw.}
\]
Als diesen Modul nehmen wir die Zahl $m(bb-ac)$. Der Kürze wegen bezeichnen wir die Werte von $x$, $y$, die sich durch Setzen von $t=t^{0}$, $u=u^{0}$ ergeben und denen wir den Index $0$ zuordnen, mit $x^{0},y^{0}$; ebenso die durch Setzen von $t=t^{\prime}$, $u=u^{\prime}$ entstehenden Werte mit $x^{\prime},y^{\prime}$, denen wir den Index $1$ zuordnen, usw. Man sieht dann ohne Mühe: Sind $x^h,y^h$ ganze Zahlen und ist $\rho$ richtig bestimmt, so sind auch $x^{h+\rho},y^{h+\rho}$, ebenso $x^{h+2\rho},y^{h+2\rho}$ und allgemein $x^{h+k\rho},y^{h+k\rho}$ ganze Zahlen. Ist dagegen $x^h$ oder $y^h$ gebrochen, so ist auch $x^{h+k\rho}$ beziehungsweise $y^{h+k\rho}$ gebrochen. Daraus folgt leicht: Berechnet man die Werte von $x$, $y$ mit den Indizes $0,1,2\,.\,.\,.\,.\,\rho-1$, und sind für keinen dieser Indizes \textit{sowohl} $x$ \textit{als auch} $y$ ganzzahlig, so gibt es überhaupt keinen Index, für den sowohl $x$ als auch $y$ ganze Werte annehmen. In diesem Fall lassen sich aus Formel [1] keine ganzzahligen Werte von $x$, $y$ ableiten. Gibt es aber unter jenen Indizes einige, etwa $\mu,\mu^{\prime},\mu^{\prime\prime}$ usw., denen ganzzahlige Werte von $x$, $y$ entsprechen, so sind sämtliche ganzzahligen Werte von $x$, $y$, die sich aus Formel [1] gewinnen lassen, diejenigen, deren Indizes in einer der Formeln $\mu+k\rho,\ \mu^{\prime}+k\rho,$
\SourceLeaf{223}
$\mu^{\prime\prime}+k\rho$ usw. enthalten sind. Dabei durchläuft $k$ alle positiven ganzen Zahlen, einschließlich der Null.

Die übrigen Formeln, in denen die Werte von $p$, $q$ enthalten sind, müssen genauso behandelt werden. Sollte keine dieser Formeln ganzzahlige Werte von $x$, $y$ liefern, so wäre die vorgelegte Gleichung überhaupt nicht in ganzen Zahlen lösbar. Ist sie aber tatsächlich lösbar, so lassen sich alle ganzzahligen Lösungen nach den oben angegebenen Regeln darstellen.

\Needspace{8\baselineskip}
\Article{218}
Ist $bb-ac$ eine Quadratzahl und $M=0$, so sind alle Werte von $p$, $q$ in zwei Formeln der Art $p=\mathfrak{A}z$, $q=\mathfrak{B}z$; $p=\mathfrak{A}^{\prime}z$, $q=\mathfrak{B}^{\prime}z$ enthalten. Dabei durchläuft $z$ alle ganzen Zahlen, während $\mathfrak{A},\mathfrak{B},\mathfrak{A}^{\prime},\mathfrak{B}^{\prime}$ gegebene ganze Zahlen sind, von denen die erste und zweite sowie die dritte und vierte jeweils teilerfremd sind (Artikel 212). Alle ganzzahligen Werte von $x$, $y$, die aus der ersten Formel entstehen, sind also in Formel [1] enthalten:
\[
x=\frac{\mathfrak{A}z+cd-be}{bb-ac},\quad
y=\frac{\mathfrak{B}z+ae-bd}{bb-ac}
\]
Alle übrigen, die aus der zweiten Formel entstehen, sind in dieser Formel [2] enthalten:
\[
x=\frac{\mathfrak{A}^{\prime}z+cd-be}{bb-ac},\quad
y=\frac{\mathfrak{B}^{\prime}z+ae-bd}{bb-ac}
\]
Da aber beide Formeln auch gebrochene Werte liefern können (außer wenn $bb-ac=1$), müssen wir in jeder Formel diejenigen Werte von $z$, die sowohl $x$ als auch $y$ ganzzahlig machen, von den übrigen trennen. Es genügt jedoch, nur die erste Formel zu betrachten, da auf die andere genau dasselbe Verfahren anzuwenden ist.

Da $\mathfrak{A}$, $\mathfrak{B}$ teilerfremd sind, können wir zwei Zahlen $\mathfrak{a}$, $\mathfrak{b}$ so bestimmen, dass $\mathfrak{a}\mathfrak{A}+\mathfrak{b}\mathfrak{B}=1$ gilt. Dann ist
\[
(\mathfrak{a}x+\mathfrak{b}y)(bb-ac)=z+\mathfrak{a}(cd-be)+\mathfrak{b}(ae-bd)
\]
Hieraus ist sofort klar, dass alle Werte von $z$, die ganzzahlige Werte von $x$, $y$ erzeugen können, notwendig zur Zahl $\mathfrak{a}(be-cd)+\mathfrak{b}(bd-ae)$ modulo $bb-ac$ kongruent sein müssen, also in der Formel $(bb-ac)z^{\prime}+\mathfrak{a}(be-cd)+\mathfrak{b}(bd-ae)$ enthalten sind, wobei $z^{\prime}$ sämtliche ganzen Zahlen durchläuft. Damit erhalten wir leicht anstelle der Formel [1] die folgende:
\SourceLeaf{224}
\[
\begin{aligned}
x&=\mathfrak{A}z^{\prime}+\mathfrak{b}\times\frac{\mathfrak{A}(bd-ae)-\mathfrak{B}(be-cd)}{bb-ac}\\
y&=\mathfrak{B}z^{\prime}-\mathfrak{a}\times\frac{\mathfrak{A}(bd-ae)-\mathfrak{B}(be-cd)}{bb-ac}
\end{aligned}
\]
Sie liefert offenbar entweder für alle Werte von $z^{\prime}$ oder für keinen ganzzahlige Werte von $x,y$. Der erste Fall tritt immer dann ein, wenn $\mathfrak{A}(bd-ae)$ und $\mathfrak{B}(be-cd)$ modulo $bb-ac$ kongruent sind, der zweite, wenn sie inkongruent sind. --- Formel [2] ist genauso zu behandeln; ihre ganzzahligen Lösungen (falls sie welche liefern kann) sind von den übrigen zu trennen.

\Needspace{8\baselineskip}
\Article{219}
Ist $bb-ac=0$, so lässt sich die Form $axx+2bxy+cyy$ als $m(\alpha x+\beta y)^2$ schreiben, wobei $m,\alpha,\beta$ ganze Zahlen sind (Artikel 215). Setzen wir $\alpha x+\beta y=z$, so geht die vorgelegte Gleichung in diese über:
\[
mzz+2dx+2ey+f=0
\]
Daraus und aus $z=\alpha x+\beta y$ folgt
\[
x=\frac{\beta mzz+2ez+\beta f}{2\alpha e-2\beta d},\quad
y=\frac{\alpha mzz+2dz+\alpha f}{2\beta d-2\alpha e}
\]
Nun ist klar: Sofern nicht $\alpha e=\beta d$ gilt (diesen Fall betrachten wir gleich gesondert), genügen die Werte von $x$, $y$, die aus diesen Formeln durch Einsetzen eines beliebigen Werts für $z$ entstehen, der vorgelegten Gleichung. Es bleibt daher nur zu zeigen, wie sich die Werte von $z$ bestimmen lassen, die ganzzahlige Werte von $x$, $y$ liefern.

Wegen $\alpha x+\beta y=z$ kommen für $z$ notwendig nur \textit{ganze} Zahlen infrage. Macht außerdem ein Wert von $z$ sowohl $x$ als auch $y$ ganzzahlig, so liefern offenbar auch alle Werte von $z$, die zu ihm modulo $2\alpha e-2\beta d$ kongruent sind, ganzzahlige Werte. Setzt man also für $z$ alle ganzen Zahlen von $0$ bis einschließlich $2\alpha e-2\beta d-1$ (wenn $\alpha e-\beta d$ positiv ist) oder bis einschließlich $2\beta d-2\alpha e-1$ (wenn $\alpha e-\beta d$ negativ ist) ein, und werden für keinen dieser Werte sowohl $x$ als auch $y$ ganzzahlig, so liefert überhaupt kein Wert von $z$ ganzzahlige Werte von $x,y$, und die vorgelegte Gleichung ist nicht in ganzen Zahlen lösbar. Liefern dagegen einige jener Werte von $z$ ganzzahlige Werte von $x,y$, etwa $\zeta,\zeta^{\prime},\zeta^{\prime\prime}$ usw. (die sich auch durch Lösen quadratischer Kongruenzen nach den Grundsätzen von Abschnitt IV finden lassen), so erhält man \textit{alle} Lösungen\SourceLeaf{225}, indem man $z=(2\alpha e-2\beta d)v+\zeta$, $z=(2\alpha e-2\beta d)v+\zeta^{\prime}$ usw. setzt, wobei $v$ alle ganzen Zahlen durchläuft.

\Needspace{8\baselineskip}
\Article{220}
Für den ausgeschlossenen Fall, dass $\alpha e=\beta d$ gilt, müssen wir ein eigenes Verfahren finden. Nehmen wir an, dass $\alpha$, $\beta$ teilerfremd sind; nach Artikel 215, I ist das zulässig. Dann ist $\frac{d}{\alpha}=\frac{e}{\beta}$ eine ganze Zahl (Artikel 19), die wir $=h$ setzen. Die vorgelegte Gleichung nimmt dann diese Form an:
\[
(m\alpha x+m\beta y+h)^2-hh+mf=0
\]
Sie ist also offenbar nur dann rational lösbar, wenn $hh-mf$ eine Quadratzahl ist. Sei $hh-mf=kk$; dann sind die folgenden beiden Gleichungen offenbar der vorgelegten Gleichung äquivalent:
\[
m\alpha x+m\beta y+h+k=0,\quad\text{und}\quad
m\alpha x+m\beta y+h-k=0
\]
\textit{d.h.}, jede Lösung der vorgelegten Gleichung genügt auch einer dieser beiden Gleichungen und umgekehrt. Die erste Gleichung ist offenbar nur dann in ganzen Zahlen lösbar, wenn $h+k$ durch $m$ teilbar ist; ebenso lässt die zweite nur dann eine ganzzahlige Lösung zu, wenn $h-k$ durch $m$ teilbar ist. Diese Bedingungen reichen aber auch für die Lösbarkeit der jeweiligen Gleichung aus (da $\alpha$, $\beta$ als teilerfremd vorausgesetzt sind), und sämtliche Lösungen lassen sich nach den bekannten Regeln angeben.

\Needspace{8\baselineskip}
\Article{221}
Den in Artikel 217 betrachteten Fall (da er von allen der schwierigste ist) erläutern wir an einem Beispiel. Gegeben sei die Gleichung $xx+8xy+yy+2x-4y+1=0$. Daraus leiten wir zunächst durch Einführung der anderen Unbekannten $p=15x-9$. $q=15y+6$ die Gleichung $pp+8pq+qq=-540$ ab. Man findet, dass sämtliche ganzzahligen Lösungen dieser Gleichung in den folgenden vier Formeln enthalten sind:
\[
\begin{aligned}
p&=6t,&q&=-24t-90u\\
p&=6t,&q&=-24t+90u\\
p&=-6t,&q&=24t-90u\\
p&=-6t,&q&=24t+90u
\end{aligned}
\]
Dabei durchlaufen $t$, $u$ alle positiven ganzen Zahlen, die der Gleichung
\SourceLeaf{226}
$tt-15uu=1$ genügen. Sie sind in der Formel
\[
\begin{aligned}
t&=\tfrac{1}{2}\bigl((4+\sqrt{15})^n+(4-\sqrt{15})^n\bigr)\\
u&=\frac{1}{2\sqrt{15}}\bigl((4+\sqrt{15})^n-(4-\sqrt{15})^n\bigr)
\end{aligned}
\]
enthalten, wenn $n$ alle positiven ganzen Zahlen (einschließlich der Null) durchläuft. Daher sind sämtliche Werte von $x,y$ in den folgenden Formeln enthalten:
\[
\begin{aligned}
x&=\tfrac{1}{5}(2t+3),&y&=-\tfrac{1}{5}(8t+30u+2)\\
x&=\tfrac{1}{5}(2t+3),&y&=-\tfrac{1}{5}(8t-30u+2)\\
x&=\tfrac{1}{5}(-2t+3),&y&=\tfrac{1}{5}(8t-30u-2)\\
x&=\tfrac{1}{5}(-2t+3),&y&=\tfrac{1}{5}(8t+30u-2)
\end{aligned}
\]
Wendet man unsere Regeln richtig an, so findet man: Damit sich \textit{ganzzahlige} Werte ergeben, muss man in der ersten und zweiten Formel diejenigen Werte von $t,u$ nehmen, die aus einem \textit{geraden} Index $n$ entstehen; in der dritten und vierten dagegen diejenigen, die man aus einem \textit{ungeraden} $n$ erhält. --- Die einfachsten Lösungen sind $x=1,-1,-1$; $y=-2,0,12$, jeweils einander entsprechend.

Übrigens lässt sich die Lösung des in den vorhergehenden Artikeln erläuterten Problems meist durch verschiedene Kunstgriffe abkürzen, besonders beim Ausschließen unbrauchbarer Lösungen, \textit{d.h.} solcher, die Brüche enthalten. Doch um nicht zu ausführlich zu werden, haben wir dies hier übergehen müssen.

\clearpage
%% ---- begin sections/fifth_section_222_225.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}
\textit{Historische Bemerkungen.}
\end{center}

\Needspace{8\baselineskip}
\Article{222}
Da mehrere der bisher behandelten Gegenstände auch von anderen Mathematikern untersucht wurden, können wir deren Verdienste nicht mit Schweigen übergehen. Der angesehene La Grange hat allgemeine Untersuchungen über die \textit{Äquivalenz der Formen} angestellt, \textit{Nouv. M\'em. de l'Ac. de Berlin,} 1773 \textit{p.} 263 und 1775 \textit{p.} 323 ff. Insbesondere zeigte er, dass es für jede gegebene Determinante eine endliche Anzahl von Formen gibt, sodass jede Form mit dieser Determinante einer davon äquivalent ist und sich somit alle Formen mit gegebener Determinante in Klassen einteilen lassen. Später entdeckte der berühmte Le Gendre mehrere elegante Eigenschaften dieser Klassifikation, größtenteils durch Induktion aus beobachteten Fällen; wir werden sie unten angeben und mit Beweisen begründen. Die Unterscheidung zwischen eigentlicher und uneigentlicher Äquivalenz, deren Nutzen besonders bei den feineren Untersuchungen sichtbar wird, hatte bisher jedoch niemand getroffen.

Das berühmte, in Artikel 216 ff. erläuterte Problem hat der angesehene La Grange zuerst vollständig\SourceLeaf{227} gelöst, \textit{Hist. de l'Ac. de Berlin,} 1767 \textit{p.} 165 und 1768 \textit{p.} 181 ff. Eine Lösung (allerdings eine weniger vollständige) steht auch in den schon öfter angeführten \textit{Suppl. ad Euleri Algebram}. Schon vorher hatte der angesehene Euler denselben Gegenstand in Angriff genommen, \textit{Comm. Petr. T.} VI \textit{p.} 175; \textit{Comm. Nov. T.} IX \textit{p.} 3; \textit{Ibid. T.} XVIII \textit{p.} 185 ff. Er beschränkte seine Untersuchung aber stets darauf, aus einer als bekannt vorausgesetzten Lösung andere abzuleiten. Außerdem können seine Methoden nur in wenigen Fällen \textit{alle} Lösungen liefern (siehe La Grange, \textit{Hist. de l'Ac. de Berlin} 1767, \textit{p.} 237). Da die letzte dieser drei Abhandlungen jüngeren Datums ist als La Granges Lösung, die das Problem in seiner ganzen Allgemeinheit erfasst und in dieser Hinsicht nichts zu wünschen übrig lässt, scheint Euler diese Lösung damals noch nicht gekannt zu haben (Band XVIII der Kommentare gehört zum Jahr 1773 und wurde 1774 veröffentlicht). Unsere Lösung beruht dagegen (wie alles andere, was wir bisher in diesem Abschnitt angegeben haben) auf ganz anderen Grundsätzen.

Was andere, etwa Diophant, Fermat usw., zu diesem Gegenstand beigetragen haben, betrifft sehr spezielle Fälle. Da wir das besonders erwähnenswert Erscheinende schon oben genannt haben, verzichten wir darauf, alles einzeln aufzuzählen.

\begin{center}
$\begin{array}{ccc}\ast&&\ast\\&\ast&\end{array}$
\end{center}

Was wir bisher über Formen zweiten Grades dargestellt haben, ist nur als erster Anfang dieser Theorie anzusehen. Als wir diese Untersuchung eingehender verfolgten, eröffnete sich uns ein sehr weites Feld, aus dem wir im Folgenden das besonders beachtenswert Erscheinende auswählen werden. Denn dieser Gegenstand ist so fruchtbar, dass wir der Kürze wegen vieles andere übergehen müssen, das uns bereits zu finden gelungen ist; weit mehr liegt ohne Zweifel noch verborgen und wartet auf neue Anstrengungen. Gleich zu Beginn dieser Untersuchungen ist zu bemerken, dass Formen mit der Determinante $0$ ausgeschlossen sind, sofern wir nichts anderes angeben.

\Needspace{12\baselineskip}
\begin{center}
\textit{WEITERE UNTERSUCHUNGEN ÜBER FORMEN.}
\end{center}

\Needspace{12\baselineskip}
\begin{center}
\textit{Einteilung der Formen mit gegebener Determinante in Klassen.}
\end{center}

\Needspace{8\baselineskip}
\Article{223}
Schon oben (Artikel 175, 195, 211) haben wir gezeigt: Für jede gegebene ganze Zahl $D$ (positiv oder negativ) lässt sich eine endliche Anzahl von Formen $F,F^{\prime},F^{\prime\prime}$ usw. mit der Determinante $D$ angeben, sodass jede Form mit der Determinante\SourceLeaf{228} $D$ einer und nur einer davon eigentlich äquivalent ist. Alle Formen mit der Determinante $D$ (deren Anzahl unendlich ist) lassen sich daher nach diesen Formen \textit{klassifizieren}: Die Gesamtheit aller Formen, die $F$ eigentlich äquivalent sind, bildet die erste Klasse; die Formen, die $F^{\prime}$ eigentlich äquivalent sind, bilden die zweite usw.

Aus jeder Klasse von Formen mit gegebener Determinante $D$ können wir eine Form wählen und als \textit{repräsentierende Form} der ganzen Klasse betrachten. An sich ist völlig beliebig, welche Form wir aus jeder Klasse nehmen. Dennoch sollten wir immer diejenige vorziehen, die die anderen an \textit{Einfachheit} zu übertreffen scheint. Die Einfachheit einer Form $(a,b,c)$ ist offenbar nach der Größe der Zahlen $a,b,c$ zu beurteilen. Mit Recht nennen wir eine Form $(a^{\prime},b^{\prime},c^{\prime})$ weniger einfach als $(a,b,c)$, wenn $a^{\prime}>a$, $b^{\prime}>b$, $c^{\prime}>c$ gelten. Damit ist die Sache aber noch nicht vollständig bestimmt: Es bleibt \textit{zum Beispiel} uns überlassen, welche der Formen $(17,0,-45)$, $(5,0,-153)$ wir für einfacher halten wollen. Meist wird es jedoch zweckmäßig sein, diese Regel einzuhalten:

I. Ist die Determinante $D$ negativ, so nehme man die in den einzelnen Klassen enthaltenen reduzierten Formen als repräsentierende Formen. Finden sich in derselben Klasse zwei reduzierte Formen (die dann entgegengesetzt sind, Artikel 172), so nehme man diejenige, deren mittleres Glied positiv ist.

II. Ist die Determinante $D$ positiv und keine Quadratzahl, so entwickle man die Periode einer reduzierten Form der vorgelegten Klasse. Darin werden entweder zwei ambige Formen vorkommen oder keine (Artikel 187).

1) Im ersten Fall seien die ambigen Formen $(A,B,C)$, $(A^{\prime},B^{\prime},C^{\prime})$; die kleinsten Reste der Zahlen $B,B^{\prime}$ nach den Moduln $A,A^{\prime}$ seien jeweils $M,M^{\prime}$ (sie können positiv genommen werden, sofern sie nicht $=0$ sind); schließlich sei $\frac{D-MM}{A}=N$, $\frac{D-M^{\prime}M^{\prime}}{A^{\prime}}=N^{\prime}$. Dann nehme man von den Formen $(A,M,-N)$, $(A^{\prime},M^{\prime},-N^{\prime})$ diejenige als repräsentierende Form, die am einfachsten erscheint. Dabei ist eine Form vorzuziehen, deren mittleres Glied $=0$ ist. Ist das mittlere Glied in beiden oder in keiner $0$, so ziehe man die Form mit dem kleineren ersten Glied vor. Sind die ersten Glieder der Größe nach gleich, aber im Vorzeichen verschieden, so ist das positive Vorzeichen dem negativen vorzuziehen.

2) Gibt es in der ganzen Periode keine ambige Form, so wähle man aus allen Formen der Periode diejenige mit dem kleinsten ersten Glied, ohne Rücksicht auf das Vorzeichen\SourceLeaf{229}. Kommen in derselben Periode zwei Formen vor, in denen dasselbe erste Glied einmal positiv und einmal negativ ist, so ist die erste der zweiten vorzuziehen. Diese Form sei $(A,B,C)$. Daraus leite man wie im vorigen Fall eine andere Form $(A,M,-N)$ ab (indem man für $M$ den absolut kleinsten Rest von $B$ modulo $A$ nimmt und $N=\frac{D-MM}{A}$ setzt). Diese nehme man schließlich als Repräsentanten.

Sollte dasselbe kleinste erste Glied $A$ mehreren Formen der Periode gemeinsam sein, so behandle man alle diese Formen auf die vorgeschriebene Weise und nehme von den entstehenden Formen diejenige als repräsentierende Form, deren mittleres Glied möglichst klein wird.

{\rightskip=0pt plus 2em So haben wir \textit{zum Beispiel} für $D=305$ unter anderem diese Periode: $(17,4,-17)$, $(-17,13,8)$, $(8,11,-23)$, $(-23,12,7)$, $(7,16,-7)$, $(-7,12,23)$, $(23,11,-8)$, $(-8,13,17)$. Daraus wählen wir zunächst die Form $(7,16,-7)$ und leiten daraus dann die repräsentierende Form $(7,2,-43)$ ab.\par}

III. Ist die Determinante eine positive Quadratzahl $=kk$, so ermittle man die in der vorgelegten Klasse enthaltene reduzierte Form $(A,k,0)$. Ist $A<k$ oder $=k$, so nehme man diese selbst als repräsentierende Form. Ist dagegen $A>k$, so nehme man an ihrer Stelle die Form $(A-2k,k,0)$, deren erstes Glied negativ, aber kleiner als $k$ ist.

\textit{Beispiel.} So werden alle Formen mit der Determinante $-235$ in sechzehn Klassen eingeteilt. Ihre Repräsentanten sind $(1,0,235)$, $(2,1,118)$, $(4,1,59)$, $(4,-1,59)$, $(5,0,47)$, $(10,5,26)$, $(13,5,20)$, $(13,-5,20)$ und acht weitere, die sich von den vorigen nur durch die Vorzeichen der äußeren Glieder unterscheiden: $(-1,0,-235)$, $(-2,1,-118)$ usw.

Alle Formen mit der Determinante $79$ zerfallen in sechs Klassen, deren Repräsentanten $(1,0,-79)$, $(3.\,1,-26)$, $(3,-1,-26)$, $(-1,0.\,79)$, $(-3,1,26)$, $-3.\,-1,26)$ sind.

\Needspace{8\baselineskip}
\Article{224}
Durch diese Klassifikation werden also die eigentlich äquivalenten Formen vollständig von den übrigen getrennt. Zwei Formen derselben Determinante $D$ sind eigentlich äquivalent, wenn sie zur selben Klasse gehören. Jede durch die eine darstellbare Zahl lässt sich auch durch die andere darstellen. Lässt sich eine Zahl $M$ durch die erste Form mit teilerfremden Werten der Unbestimmten\SourceLeaf{230} darstellen, so ist dieselbe Zahl durch die andere Form ebenso darstellbar, und zwar so, dass beide Darstellungen zum selben Wert des Ausdrucks $\sqrt{D}\ (\mathrm{mod.}\ M)$ gehören. Gehören zwei Formen dagegen zu verschiedenen Klassen, so sind sie nicht eigentlich äquivalent. Von der Darstellbarkeit einer gegebenen Zahl durch die eine kann man nicht auf ihre Darstellbarkeit durch die andere schließen. Lässt sich vielmehr die Zahl $M$ durch die eine mit teilerfremden Werten der Unbestimmten darstellen, so sind wir sofort sicher, dass es keine ähnliche Darstellung derselben Zahl durch die andere Form gibt, die zum selben Wert des Ausdrucks $\sqrt{D}(\mathrm{mod.}\ M)$ gehört (siehe Artikel 167, 168).

Andererseits können zwei Formen $F,F^{\prime}$ aus verschiedenen Klassen $K,K^{\prime}$ durchaus uneigentlich äquivalent sein. Dann ist \textit{jede} Form der einen Klasse \textit{jeder} Form der anderen uneigentlich äquivalent. Jede Form aus $K$ hat ihre entgegengesetzte Form in $K^{\prime}$, und die Klassen $K,K^{\prime}$ selbst heißen \textit{entgegengesetzt}. So ist im ersten Beispiel des vorigen Artikels die dritte Klasse der Formen mit der Determinante $-235$ der vierten entgegengesetzt und die siebte der achten; im zweiten Beispiel die zweite Klasse der dritten und die fünfte der sechsten. Für beliebige zwei Formen aus entgegengesetzten Klassen gilt also: Jede Zahl $M$, die durch die eine darstellbar ist, lässt sich auch durch die andere darstellen. Geschieht dies bei der einen mit teilerfremden Werten der Unbestimmten, so ist es bei der anderen ebenso möglich, allerdings so, dass diese beiden Darstellungen zu entgegengesetzten Werten des Ausdrucks $\sqrt{D}\ (\mathrm{mod.}\ M)$ gehören. --- Die oben angegebenen Regeln zur Wahl der repräsentierenden Formen sind so eingerichtet, dass entgegengesetzte Klassen stets entgegengesetzte repräsentierende Formen erhalten.

Schließlich gibt es auch Klassen, die \textit{sich selbst entgegengesetzt} sind. Gehören nämlich eine Form und ihre entgegengesetzte zur selben Klasse, so sieht man leicht, dass alle Formen dieser Klasse einander sowohl eigentlich als auch uneigentlich äquivalent sind und ihre entgegengesetzten Formen in derselben Klasse haben. Jede Klasse, die eine ambige Form enthält, hat diese Eigenschaft. Umgekehrt enthält jede sich selbst entgegengesetzte Klasse notwendig eine ambige Form (Artikel 163, 165); deshalb heißt sie eine \textit{ambige Klasse}. So gibt es unter den Klassen der Formen mit der Determinante $-235$ acht ambige, deren Repräsentanten $(1,0,235)$, $(2,1,118)$, $(5,0,47)$, $(10,5,26)$, $(-1,0,-235)$, $(-2,1,-118)$, $(-5,0,-47)$, $(-10,5,-26)$ sind; unter den Klassen der Formen mit der Determinante $79$ zwei, mit den Repräsentanten $(1,0,-79)$, $(-1,0,79)$. --- Sind die repräsentierenden Formen nach unseren Regeln bestimmt, so lassen sich die ambigen Klassen leicht daran erkennen. Bei einer positiven\SourceLeaf{231} Nichtquadratzahl als Determinante erhält eine ambige Klasse sicher eine ambige repräsentierende Form (Artikel 194). Bei einer negativen Determinante ist die repräsentierende Form einer ambigen Klasse entweder selbst ambig oder hat gleiche äußere Glieder (Artikel 172). Bei einer positiven Quadratzahl als Determinante lässt sich schließlich nach Artikel 210 leicht entscheiden, ob die repräsentierende Form sich selbst uneigentlich äquivalent und somit die von ihr repräsentierte Klasse ambig ist.

\Needspace{8\baselineskip}
\Article{225}
Schon oben (Artikel 175) haben wir gezeigt, dass in einer Form $(a,b,c)$ mit negativer Determinante die äußeren Glieder dasselbe Vorzeichen haben, sowohl untereinander als auch wie die äußeren Glieder jeder äquivalenten Form. Sind $a,c$ positiv, so nennen wir die Form $(a,b,c)$ \textit{positiv}. Ebenso heißt die ganze Klasse, die $(a,b,c)$ enthält und nur aus positiven Formen besteht, eine \textit{positive Klasse}. Dagegen ist $(a,b,c)$ eine \textit{negative Form}, die in einer \textit{negativen Klasse} liegt, wenn $a,c$ negativ sind. Durch eine positive Form lassen sich keine negativen, durch eine negative Form keine positiven Zahlen darstellen. Ist die Form $(a,b,c)$ Repräsentant einer positiven Klasse, so ist die Form $(-a,b,-c)$ Repräsentant einer negativen Klasse. Daher gibt es gleich viele positive und negative Klassen; sobald die ersten angegeben sind, sind auch die zweiten bekannt. Bei Untersuchungen über Formen mit negativer Determinante genügt es deshalb meist, die positiven Klassen zu betrachten, deren Eigenschaften sich leicht auf die negativen Klassen übertragen.

Diese Unterscheidung gilt allerdings nur für Formen mit negativer Determinante. Durch Formen mit positiver Determinante lassen sich ohne Unterschied positive und negative Zahlen darstellen; nicht selten gehören sogar zwei Formen wie $(a,b,c)$, $(-a,b,-c)$ in diesem Fall zur selben Klasse.

\clearpage
%% ---- begin sections/fifth_section_226_230.tex (inlined; the line after its last line continues the line that input it)
\Needspace{12\baselineskip}
\begin{center}
\textit{Einteilung der Klassen in Ordnungen.}
\end{center}

\Needspace{8\baselineskip}
\Article{226}
Wir nennen eine Form $(a,b,c)$ \textit{primitiv}, wenn die Zahlen $a,b,c$ keinen gemeinsamen nichttrivialen Teiler haben; andernfalls heißt sie \textit{abgeleitet}. Genauer: Setzen wir den größten gemeinsamen Teiler der Zahlen $a,b,c$ $=m$, so ist die Form $(a,b,c)$ \textit{aus der primitiven Form} $\left(\frac{a}{m},\frac{b}{m},\frac{c}{m}\right)$ \textit{abgeleitet}. Aus dieser Definition ist sofort klar, dass alle Formen, deren Determinante durch keine Quadratzahl (außer $1$) teilbar ist, notwendig primitiv sind. Ferner folgt aus Artikel 161: Enthält eine gegebene Klasse von Formen mit der Determinante $D$ eine primitive Form, so sind alle Formen dieser Klasse primitiv; in diesem Fall
\SourceLeaf{232}
heißt die Klasse selbst \textit{primitiv}. Ist außerdem eine Form $F$ mit der Determinante $D$ aus einer primitiven Form $f$ mit der Determinante $\frac{D}{mm}$ abgeleitet, und sind $F$, $f$ jeweils in den Klassen $K$, $k$ enthalten, so sind offenbar alle Formen der Klasse $K$ aus der primitiven Klasse $k$ abgeleitet. Daher nennen wir in diesem Fall die Klasse $K$ selbst \textit{aus der primitiven Klasse $k$ abgeleitet}.

Ist $(a,b,c)$ eine primitive Form, sind aber $a$, $c$ nicht beide gerade (\textit{d.h.}, wenn entweder beide ungerade sind oder wenigstens eine davon ungerade ist), so sieht man leicht, dass nicht nur $a$, $b$, $c$, sondern auch $a$, $2b$, $c$ keinen gemeinsamen nichttrivialen Teiler haben. Dann heißt die Form $(a,b,c)$ \textit{eigentlich primitiv} oder einfach eine \textit{eigentliche Form}. Ist dagegen $(a,b,c)$ eine primitive Form und sind die Zahlen $a$, $c$ beide gerade, so haben die Zahlen $a$, $2b$, $c$ offenbar den gemeinsamen Teiler $2$ (der zugleich der größte ist). Dann heißt $(a,b,c)$ eine \textit{uneigentlich primitive Form} oder einfach eine \textit{uneigentliche Form}\HistoricalNote{*)}{Wir haben die Ausdrücke \textit{eigentlich} und \textit{uneigentlich} hier gewählt, weil uns keine passenderen einfielen. Wir weisen darauf hin, damit niemand zwischen dieser Bedeutung und der seit Artikel 157 verwendeten einen verborgenen Zusammenhang sucht: Es gibt keinen. Eine Mehrdeutigkeit ist hier jedenfalls nicht zu befürchten.}. In diesem Fall muss $b$ ungerade sein (sonst wäre $(a,b,c)$ keine primitive Form). Daher gilt $bb\equiv1\ (\mathrm{mod.}\ 4)$, und da $ac$ durch $4$ teilbar ist, gilt für die Determinante $bb-ac\equiv1\ (\mathrm{mod.}\ 4)$. Uneigentliche Formen gibt es also nur für eine Determinante der Form $4n+1$, wenn sie positiv ist, oder der Form $-(4n+3)$, wenn sie negativ ist. --- Aus Artikel 161 ist außerdem klar: Enthält eine gegebene Klasse eine eigentlich primitive Form, so sind alle Formen dieser Klasse eigentlich primitiv. Dagegen besteht eine Klasse, die eine uneigentlich primitive Form enthält, ausschließlich aus uneigentlich primitiven Formen. Daher heißt die Klasse selbst im ersten Fall \textit{eigentlich primitiv} oder einfach \textit{eigentlich}, im zweiten \textit{uneigentlich primitiv} oder \textit{uneigentlich}. So sind \textit{zum Beispiel} unter den positiven Klassen von Formen mit der Determinante $-235$ sechs eigentlich, nämlich die mit den Repräsentanten $(1,0,235)$, $(4,1,59)$, $(4,-1,59)$, $(5,0,47)$, $(13,5,20)$, $(13,-5,20)$, und ebenso viele unter den negativen Klassen; jeweils zwei sind dagegen uneigentlich. --- Die Klassen von Formen mit der Determinante $79$ (einer Zahl der Form $4n+3$) sind sämtlich eigentlich.

Ist eine Form $(a,b,c)$ abgeleitet, und zwar aus der primitiven Form $\left(\frac{a}{m},\frac{b}{m},\frac{c}{m}\right)$, so kann diese eigentlich oder uneigentlich primitiv sein. Im ersten Fall ist $m$ auch der größte gemeinsame Teiler der Zahlen $a$, $2b$, $c$; im zweiten ist deren größter gemeinsamer Teiler $2m$. Damit wird die Unterscheidung zwischen einer \textit{aus einer eigentlich primitiven Form abgeleiteten Form} und einer \textit{aus einer uneigentlich primitiven Form abgeleiteten Form} verständlich; ebenso (da sich nach Artikel 161 alle Formen derselben Klasse in dieser Hinsicht gleich verhalten)
\SourceLeaf{233}
die Unterscheidung zwischen einer \textit{aus einer eigentlich primitiven Klasse abgeleiteten Klasse} und einer \textit{aus einer uneigentlich primitiven Klasse abgeleiteten Klasse}.

Mit diesen Unterscheidungen haben wir eine erste Grundlage, auf der wir die Einteilung aller Klassen von Formen mit gegebener Determinante in verschiedene \textit{Ordnungen} aufbauen können. Zwei Klassen mit den repräsentierenden Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ rechnen wir zur \textit{selben Ordnung}, wenn \textit{sowohl} die Zahlen $a$, $b$, $c$ denselben größten gemeinsamen Teiler haben wie $a^{\prime}$, $b^{\prime}$, $c^{\prime}$ \textit{als auch} $a$, $2b$, $c$ denselben wie $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$. Ist eine oder sind beide dieser Bedingungen nicht erfüllt, so gehören die Klassen zu \textit{verschiedenen Ordnungen}. Daraus ist sofort klar, dass alle eigentlich primitiven Klassen eine Ordnung bilden und alle uneigentlich primitiven eine andere. Ist $mm$ eine Quadratzahl, die die Determinante $D$ teilt, so bilden die aus eigentlich primitiven Klassen mit der Determinante $\frac{D}{mm}$ abgeleiteten Klassen eine eigene Ordnung, die aus uneigentlich primitiven Klassen mit der Determinante $\frac{D}{mm}$ abgeleiteten eine andere usw. Ist $D$ durch keine Quadratzahl (außer $1$) teilbar, so gibt es keine Ordnungen abgeleiteter Klassen. Es gibt dann entweder nur eine Ordnung (wenn $D\equiv2$ oder $3$ modulo $4$), nämlich die Ordnung der eigentlich primitiven Klassen, oder zwei (wenn $D\equiv1\ (\mathrm{mod.}\ 4)$), nämlich die Ordnung der eigentlich primitiven und die der uneigentlich primitiven Klassen. Nach den Grundsätzen der Kombinatorik lässt sich leicht folgende allgemeine Regel aufstellen: Es sei $D=D^{\prime}2^{2\mu}a^{2\alpha}b^{2\beta}c^{2\gamma}\ldots.$, wobei $D^{\prime}$ keinen quadratischen Faktor enthält und $a$, $b$, $c$ usw. verschiedene ungerade Primzahlen sind (auf diese Form lässt sich jede Zahl bringen, indem man $\mu=0$ setzt, wenn $D$ nicht durch $4$ teilbar ist, und $\alpha$, $\beta$, $\gamma$ usw. sämtlich $=0$ setzt oder, was dasselbe ergibt, die Faktoren $a^{2\alpha}$, $b^{2\beta}$, $c^{2\gamma}$ usw. weglässt, wenn $D$ durch keine ungerade Quadratzahl teilbar ist). Dann gibt es entweder
\[
(\mu+1)(\alpha+1)(\beta+1)(\gamma+1)\ldots
\]
Ordnungen, nämlich wenn $D^{\prime}\equiv2$ oder $3\ (\mathrm{mod.}\ 4)$, oder
\[
(\mu+2)(\alpha+1)(\beta+1)(\gamma+1)\ldots
\]
Ordnungen, wenn $D^{\prime}\equiv1\ (\mathrm{mod.}\ 4)$. Den Beweis dieser Regel lassen wir jedoch weg, da er weder schwierig noch hier besonders notwendig ist.

\textit{Beispiel} 1. Für $D=45=5.3^2$ gibt es sechs Klassen mit den Repräsentanten $(1,0,-45)$, $(-1.\,0,45)$, $(2,1,-22)$, $(-2,1,22)$, $(3.\,0,-15)$, $(6,3,-6)$. Sie werden in vier Ordnungen eingeteilt: Ordnung I umfasst die beiden eigentlichen Klassen mit den Repräsentanten $(1,0,-45)$, $(-1,0,45)$; Ordnung II enthält die beiden uneigentlichen Klassen\SourceLeaf{234} mit den Repräsentanten $(2,1,-22)$, $(-2,1,22)$; Ordnung III enthält eine aus einer eigentlichen Klasse der Determinante $5$ abgeleitete Klasse, nämlich die mit dem Repräsentanten $(3,0,-15)$; Ordnung IV besteht aus einer aus einer uneigentlichen Klasse der Determinante $5$ abgeleiteten Klasse, nämlich der mit dem Repräsentanten $(6,3,-6)$.

\textit{Beispiel} 2. Die positiven Klassen mit der Determinante $-99=-11.3^2$ werden in vier Ordnungen eingeteilt. Ordnung I umfasst die folgenden eigentlich pri\-mi\-ti\-ven Klassen\HistoricalNote{*)}{Der Kürze wegen verwenden wir die repräsentierenden Formen anstelle der Klassen, die sie vertreten.}: $(1,0,99)$, $(4,1,25)$. $(4,-1,25)$, $(5,1,20)$, $(5,-1,20)$, $(9,0,11)$; Ordnung II enthält die uneigentlichen Klassen $(2,1,50)$, $(10,1,10)$; Ordnung III die aus eigentlichen Klassen der Determinante $-11$ abgeleiteten Klassen $(3,0,33)$, $(9,3,12)$, $(9,-3,12)$; Ordnung IV die einzige aus einer uneigentlichen Klasse der Determinante $-11$ abgeleitete Klasse $(6,3,18)$. --- Die negativen Klassen dieser Determinante lassen sich genauso in Ordnungen einteilen.

Wir bemerken, dass \textit{entgegengesetzte Klassen stets zur selben Ordnung gehören}; der Grund für diesen Satz ist leicht zu erkennen.

\Needspace{8\baselineskip}
\Article{227}
Von diesen verschiedenen Ord\-nun\-gen verdient besonders die Ordnung der ei\-gent\-lich primitiven Klassen die größte Aufmerksamkeit. Denn jede abgeleitete Klasse stammt aus einer bestimmten primitiven Klasse (mit kleinerer Determinante); aus deren Betrachtung ergibt sich das auf die erste Klasse Bezügliche meist von selbst. Unten werden wir zeigen, dass jede uneigentlich primitive Klasse ähnlich gewissermaßen entweder einer einzigen eigentlich primitiven Klasse oder dreien (mit derselben Determinante) zugeordnet ist. Bei negativen Determinanten können wir außerdem die negativen Klassen übergehen, da jeder von ihnen stets eine bestimmte positive Klasse entspricht. Um das Wesen der eigentlich primitiven Klassen tiefer zu verstehen, erläutern wir zunächst einen bestimmten wesentlichen Unterschied, nach dem sich die ganze Ordnung der eigentlichen Klassen in mehrere \textit{Geschlechter} einteilen lässt. Da wir diesen sehr wichtigen Gegenstand bisher noch nicht berührt haben, müssen wir ihn von Anfang an aufnehmen.

\Needspace{12\baselineskip}
\begin{center}
\textit{Einteilung der Ordnungen in Geschlechter.}
\end{center}

\Needspace{8\baselineskip}
\Article{228}
\textsc{Satz.} \textit{Durch jede eigentlich primitive Form $F$ lassen sich unendlich viele Zahlen darstellen, die durch eine beliebige gegebene Primzahl $p$ nicht teilbar sind.}

\textit{Beweis.} Ist die Form $F=axx+2bxy+cyy$, so kann $p$ offenbar nicht alle drei Zahlen $a$, $2b$, $c$ zugleich teilen. Ist nun $a$ nicht durch $p$ teilbar\SourceLeaf{235}, so ist klar: Nimmt man für $x$ eine beliebige nicht durch $p$ teilbare Zahl und für $y$ eine durch $p$ teilbare Zahl, so ist der Wert der Form $F$ nicht durch $p$ teilbar. Ist $c$ nicht durch $p$ teilbar, so erreicht man dasselbe, indem man $x$ einen teilbaren und $y$ einen nicht teilbaren Wert gibt. Sind schließlich sowohl $a$ als auch $c$ durch $p$ teilbar, also $2b$ nicht teilbar, so nimmt die Form $F$ einen nicht durch $p$ teilbaren Wert an, wenn man sowohl $x$ als auch $y$ beliebige nicht durch $p$ teilbare Werte gibt. \textit{Q.E.D.}

Der Satz gilt offenbar auch für \textit{uneigentlich primitive} Formen, sofern nur nicht $p=2$ gilt.

Da mehrere solche Bedingungen gleichzeitig erfüllt sein können, dass dieselbe Zahl durch gewisse gegebene Primzahlen teilbar, durch andere nicht teilbar ist (siehe Artikel 32), sieht man leicht: Die Zahlen $x$, $y$ lassen sich auf unendlich viele Arten so bestimmen, dass die primitive Form $axx+2bxy+cyy$ einen Wert erhält, der durch beliebig viele gegebene Primzahlen nicht teilbar ist. Von diesen ist nur $2$ auszuschließen, wenn die Form uneigentlich primitiv ist. Daraus folgt diese allgemeinere Fassung des Satzes: \textit{Durch jede primitive Form lassen sich unendlich viele Zahlen darstellen, die zu einer beliebigen gegebenen Zahl teilerfremd sind (die gegebene Zahl muss ungerade sein, wenn die Form uneigentlich primitiv ist).}

\Needspace{8\baselineskip}
\Article{229}
\textsc{Satz.} \textit{Sei $F$ eine primitive Form der Determinante $D$ und $p$ eine Primzahl, die $D$ teilt. Dann stimmen die nicht durch $p$ teilbaren Zahlen, die durch die Form $F$ darstellbar sind, darin überein, dass sie entweder alle quadratische Reste von $p$ oder alle Nichtreste sind.}

\textit{Beweis.} Sei $F=(a,b,c)$; seien $m$, $m^{\prime}$ zwei beliebige nicht durch $p$ teilbare Zahlen, die durch die Form $F$ darstellbar sind, nämlich
\[
m=agg+2bgh+chh,\qquad m^{\prime}=ag^{\prime}g^{\prime}+2bg^{\prime}h^{\prime}+ch^{\prime}h^{\prime}
\]
Dann ist
\[
mm^{\prime}=(agg^{\prime}+b(gh^{\prime}+hg^{\prime})+chh^{\prime})^2-D(gh^{\prime}-hg^{\prime})^2
\]
Also ist $mm^{\prime}$ einem Quadrat modulo $D$ und damit auch modulo $p$ kongruent, \textit{d.h.}, $mm^{\prime}$ ist quadratischer Rest von $p$. Daraus folgt, dass entweder beide Zahlen $m$, $m^{\prime}$ quadratische Reste von $p$ oder beide Nichtreste sind. \textit{Q.E.D.}

\SourceLeaf{236}
Ebenso beweist man: Ist die Determinante $D$ durch $4$ teilbar, so sind alle durch $F$ darstellbaren ungeraden Zahlen entweder sämtlich $\equiv1$. oder sämtlich $\equiv3\ (\mathrm{mod.}\ 4)$. Denn das Produkt zweier solcher Zahlen ist in diesem Fall stets quadratischer Rest von $4$ und daher $\equiv1\ (\mathrm{mod.}\ 4)$; somit sind entweder beide $\equiv1$ oder beide $\equiv3$.

Ist schließlich $D$ durch $8$ teilbar, so ist das Produkt zweier beliebiger ungerader Zahlen, die durch $F$ darstellbar sind, quadratischer Rest von $8$ und folglich $\equiv1\ (\mathrm{mod.}\ 8)$. Daher sind in diesem Fall alle durch $F$ darstellbaren ungeraden Zahlen entweder sämtlich $\equiv1$ oder sämtlich $\equiv3$ oder sämtlich $\equiv5$ oder sämtlich $\equiv7\ (\mathrm{mod.}\ 8)$.

So sind \textit{zum Beispiel}, da die Form $(10,3,17)$ die Zahl $10$ darstellt, die ein Nichtrest von $7$ ist, alle nicht durch $7$ teilbaren Zahlen, die jene Form darstellt, Nichtreste von $7$. --- Da $-3$ durch die Form $(-3,1,49)$ darstellbar und modulo $4$ $\equiv1$ ist, verhalten sich alle durch diese Form darstellbaren ungeraden Zahlen ebenso.

Wäre es für unseren gegenwärtigen Zweck nötig, so könnten wir leicht beweisen, dass die durch die Form $F$ darstellbaren Zahlen zu keiner Primzahl, die $D$ nicht teilt, eine solche feste Beziehung haben. Vielmehr lassen sich sowohl Reste als auch Nichtreste jeder Primzahl, die $D$ nicht teilt, durch die Form $F$ darstellen. Bei den Zahlen $4$ und $8$ gilt dagegen auch in anderen Fällen etwas Ähnliches, das wir nicht übergehen können.

I. \textit{Ist die Determinante $D$ der primitiven Form $F$ $\equiv3\ (\mathit{mod.}\ 4)$, so sind alle durch die Form $F$ darstellbaren ungeraden Zahlen entweder sämtlich $\equiv1$ oder sämtlich $\equiv3\ (\mathit{mod.}\ 4)$.} Sind nämlich $m$, $m^{\prime}$ zwei durch $F$ darstellbare Zahlen, so lässt sich ihr Produkt $mm^{\prime}$ wie oben auf die Form $pp-Dqq$ bringen. Sind beide Zahlen $m$, $m^{\prime}$ ungerade, so muss von den Zahlen $p$, $q$ eine gerade und die andere ungerade sein; daher ist von den Quadraten $pp$, $qq$ eines $\equiv0$ und das andere $\equiv1\ (\mathrm{mod.}\ 4)$. Daraus folgt leicht, dass $pp-Dqq$ sicher $\equiv1\ (\mathrm{mod.}\ 4)$ ist, also entweder beide Zahlen $m$, $m^{\prime}$ $\equiv1$ sind oder beide $\equiv3\ (\mathrm{mod.}\ 4)$. So lassen sich \textit{zum Beispiel} durch die Form $(10,3,17)$ keine anderen ungeraden Zahlen als solche der Form $4n+1$ darstellen.

II. \textit{Ist die Determinante $D$ der primitiven Form $F$ $\equiv2\ (\mathit{mod.}\ 8)$, so sind alle durch die Form $F$ darstellbaren ungeraden Zahlen entweder teils $\equiv1$, teils $\equiv7$, oder teils $\equiv3$, teils $\equiv5\ (\mathit{mod.}\ 8)$.} Seien nämlich $m$, $m^{\prime}$ zwei ungerade Zahlen,
\SourceLeaf{237}
die durch $F$ darstellbar sind; ihr Produkt $mm^{\prime}$ lässt sich also auf die Form $pp-Dqq$ bringen. Sind daher beide Zahlen $m$, $m^{\prime}$ ungerade, so muss $p$ ungerade sein (weil $D$ gerade ist), also gilt $pp\equiv1\ (\mathrm{mod.}\ 8)$. Dagegen ist $qq$ entweder $\equiv0$ oder $\equiv1$ oder $\equiv4$, und daher $Dqq$ entweder $\equiv0$ oder $\equiv2$. Somit ist $mm^{\prime}=pp-Dqq$ entweder $\equiv1$ oder $\equiv7\ (\mathrm{mod.}\ 8)$. Ist also $m$ entweder $\equiv1$ oder $\equiv7$, so ist auch $m^{\prime}$ entweder $\equiv1$ oder $\equiv7$; ist dagegen $m$ entweder $\equiv3$ oder $\equiv5$, so ist auch $m^{\prime}$ entweder $\equiv3$ oder $\equiv5$. \textit{Zum Beispiel} sind alle durch die Form $(3,1,5)$ darstellbaren ungeraden Zahlen entweder $\equiv3$ oder $\equiv5\ (\mathrm{mod.}\ 8)$, und keine Zahlen der Form $8n+1$ oder $8n+7$ sind durch jene Form darstellbar.

III. \textit{Ist die Determinante $D$ der primitiven Form $F$ $\equiv6\ (\mathit{mod.}\ 8)$, so sind durch diese Form entweder nur ungerade Zahlen der beiden Arten $\equiv1$ und $\equiv3\ (\mathit{mod.}\ 8)$ oder nur solche der beiden Arten $\equiv5$ und $\equiv7\ (\mathit{mod.}\ 8)$ darstellbar.} Einen Beweis, der dem vorigen (in II) ganz ähnlich ist, kann jeder ohne Mühe ausführen. --- So sind \textit{zum Beispiel} durch die Form $(5,1,7)$ nur solche ungeraden Zahlen darstellbar, die entweder $\equiv5$ oder $\equiv7\ (\mathrm{mod.}\ 8)$ sind.

\Needspace{8\baselineskip}
\Article{230}
Alle Zahlen, die durch eine gegebene primitive Form $F$ der Determinante $D$ darstellbar sind, haben also eine feste Beziehung zu jedem Primteiler von $D$ (durch den sie selbst nicht teilbar sind). Die durch $F$ darstellbaren ungeraden Zahlen haben in gewissen Fällen auch zu den Zahlen $4$ und $8$ eine feste Beziehung: nämlich zu $4$, wenn $D$ entweder $\equiv0$ oder $\equiv3\ (\mathrm{mod.}\ 4)$ ist, und zu $8$, wenn $D$ entweder $\equiv0$ oder $\equiv2$ oder $\equiv6\ (\mathrm{mod.}\ 8)$ ist\HistoricalNote{*)}{Für durch $8$ teilbare Determinanten kann die Beziehung zur Zahl $4$ weggelassen werden, da sie in diesem Fall schon in der Beziehung zu $8$ enthalten ist.}. Eine solche Beziehung zu jeder dieser Zahlen nennen wir einen \textit{Charakter} oder \textit{Einzelcharakter} der Form $F$ und drücken sie so aus: Können nur quadratische Reste der Primzahl $p$ durch die Form $F$ dargestellt werden, so geben wir ihr den Charakter $Rp$, im entgegengesetzten Fall den Charakter $Np$. Ebenso schreiben wir $1,4$, wenn die Form $F$ keine anderen ungeraden Zahlen darstellen kann als solche, die $\equiv1\ (\mathrm{mod.}\ 4)$ sind. Daraus ist sofort klar, welche Charaktere die Zeichen $3,4$; $1,8$; $3,8$; $5,8$; $7,8$ ausdrücken. Schließlich geben wir den Formen, die nur solche ungeraden Zahlen darstellen können, die modulo
\SourceLeaf{238}
$8$ entweder $\equiv1$ oder $\equiv7$ sind, den Charakter $1\ \mathit{und}\ 7,8$. Daraus ergibt sich von selbst die Bedeutung der Charaktere $3\ \mathit{und}\ 5,8$; $1\ \mathit{und}\ 3,8$; $5\ \mathit{und}\ 7,8$.

Die einzelnen Charaktere einer gegebenen primitiven Form $(a,b,c)$ mit der Determinante $D$ lassen sich stets aus wenigstens einer der Zahlen $a$, $c$ erkennen (die offenbar beide durch jene Form darstellbar sind). Denn ist $p$ ein Primteiler von $D$, so ist sicher wenigstens eine der Zahlen $a$, $c$ nicht durch $p$ teilbar. Wären beide durch $p$ teilbar, so würde $p$ auch $bb(=D+ac)$ teilen. und damit auch $b$; \textit{d.h.}, die Form $(a,b,c)$ wäre nicht primitiv. Ebenso ist in den Fällen, in denen die Form $(a,b,c)$ zur Zahl $4$ oder $8$ eine feste Beziehung hat, sicher mindestens eine der Zahlen $a$, $c$ ungerade. Daraus lässt sich also jene Beziehung erkennen. So ergibt sich \textit{zum Beispiel} für die Form $(7,0,23)$ der Charakter bezüglich der Zahl $23$ aus der Zahl $7$ als $N23$; der Charakter derselben Form bezüglich $7$ ergibt sich aus der Zahl $23$, nämlich $R7$; schließlich lässt sich der Charakter dieser Form bezüglich $4$, nämlich $3,4$, sowohl aus $7$ als auch aus $23$ erkennen.

Da alle Zahlen, die durch eine Form $F$ der Klasse $K$ darstellbar sind, auch durch jede andere Form dieser Klasse dargestellt werden können, kommen die einzelnen Charaktere der Form $F$ offenbar auch allen übrigen Formen dieser Klasse zu. Wir können sie daher als Charaktere der ganzen Klasse betrachten. Die einzelnen Charaktere einer beliebigen gegebenen primitiven Klasse lassen sich also aus ihrer repräsentierenden Form erkennen. Entgegengesetzte Klassen haben stets sämtliche Charaktere gemeinsam.

\clearpage
%% ---- begin sections/fifth_section_231_232.tex (inlined; the line after its last line continues the line that input it)
\Article{231}
Die Gesamtheit \textit{aller} Einzelcharaktere einer gegebenen Form oder Klasse bildet den Gesamtcharakter dieser Form oder Klasse. So ist \textit{zum Beispiel} der Gesamtcharakter der Form $(10,3,17)$ oder der ganzen von ihr repräsentierten Klasse $1,4$; $N7$; $N23$. Ebenso ist der Gesamtcharakter der Form $(7,1,-17)$ $7,8$; $R3$; $N5$, denn der Einzelcharakter $3,4$ wird hier weggelassen, weil er bereits im Charakter $7,8$ enthalten ist. --- Darauf gründen wir die Einteilung der ganzen Ordnung der eigentlich primitiven Klassen (der positiven, wenn die Determinante negativ ist) mit gegebener Determinante in mehrere verschiedene \textit{Geschlechter}: Alle Klassen mit demselben Gesamtcharakter gehören zum selben Geschlecht, Klassen mit verschiedenen Gesamtcharakteren dagegen zu verschiedenen Geschlechtern. Jedem Geschlecht geben wir den Gesamtcharakter der darin enthaltenen Klassen. So gibt es \textit{zum Beispiel} für die Determinante $-161$ sechzehn
\SourceLeaf{239}
positive eigentlich primitive Klassen. Sie verteilen sich auf folgende vier Geschlechter:
\begin{center}
\begin{tabular}{c|l}
Charakter & \multicolumn{1}{c}{Repräsentierende Formen der Klassen} \\
$1,4;\ R7;\ R23$ & $(1,0,161)$, $(2,1,81)$, $(9,1,18)$, $(9,-1,18)$ \\
$1,4;\ N7;\ N23$ & $(5,2,33)$, $(5,-2,33)$, $(10,3,17)$, $(10,-3,17)$ \\
$3,4;\ R7;\ N23$ & $(7,0,23)$, $(11,2,15)$, $(11,-2,15)$, $(14,7,15)$ \\
$3,4;\ N7;\ R23$ & $(3,1,54)$, $(3,-1,54)$, $(6,1,27)$, $(6,-1,27)$
\end{tabular}
\end{center}

Für die Anzahl der verschiedenen Gesamtcharaktere, die von vornherein möglich sind, gilt Folgendes.

I. Ist die Determinante $D$ durch $8$ teilbar, so sind bezüglich $8$ vier verschiedene Einzelcharaktere möglich; die Zahl $4$ liefert keinen eigenen Charakter (Anmerkung zum vorigen Artikel). Außerdem gibt es bezüglich jedes ungeraden Primteilers von $D$ zwei Charaktere. Ist deren Anzahl $m$, so gibt es insgesamt $2^{m+2}$ verschiedene Gesamtcharaktere (wobei wir $m=0$ setzen, wenn $D$ eine Zweierpotenz ist).

II. Ist die Determinante $D$ nicht durch $8$ teilbar, wohl aber durch $4$ und außerdem durch $m$ ungerade Primzahlen, so gibt es insgesamt $2^{m+1}$ verschiedene Gesamtcharaktere.

III. Ist die Determinante $D$ gerade, aber nicht durch $4$ teilbar, so ist sie entweder $\equiv2\ (\mathrm{mod.}\ 8)$ oder $\equiv6$. Im ersten Fall gibt es bezüglich $8$ zwei Einzelcharaktere, nämlich $1\ \mathit{und}\ 7,8$ und $3\ \mathit{und}\ 5,8$; im zweiten ebenso viele. Setzen wir also die Anzahl der ungeraden Primteiler von $D$ $=m$, so gibt es insgesamt $2^{m+1}$ verschiedene Gesamtcharaktere.

IV. Ist $D$ ungerade, so ist sie entweder $\equiv1$ oder $\equiv3\ (\mathrm{mod.}\ 4)$. Im zweiten Fall gibt es bezüglich $4$ zwei verschiedene Charaktere; im ersten geht eine solche Beziehung nicht in den Gesamtcharakter ein. Bezeichnet $m$ also dasselbe wie zuvor, so gibt es im ersten Fall $2^m$, im zweiten $2^{m+1}$ verschiedene Gesamtcharaktere.

Es ist aber gut zu beachten, dass daraus keineswegs folgt, dass tatsächlich ebenso viele Geschlechter
\SourceLeaf{240}
existieren, wie verschiedene Charaktere von vornherein möglich sind. In unserem Beispiel entsprechen nur der Hälfte von ihnen tatsächlich Klassen oder Geschlechter. Es gibt keine positiven Klassen mit den Charakteren $1,4;\ R7;\ N23$ oder $1,4;\ N7;\ R23$; oder $3,4;\ R7;\ R23$ oder $3,4;\ N7;\ N23$. Auf diesen sehr wichtigen Gegenstand gehen wir unten ausführlicher ein.

Die Form $(1,0,-D)$, die zweifellos unter allen Formen mit der Determinante $D$ als die einfachste anzusehen ist, nennen wir von nun an \textit{Hauptform}. Die ganze Klasse, die sie enthält, heißt \textit{Hauptklasse}, und das ganze Geschlecht, das die Hauptklasse enthält, \textit{Hauptgeschlecht}. Wir müssen daher die Hauptform, eine Form aus der Hauptklasse und eine Form aus dem Hauptgeschlecht sorgfältig unterscheiden; ebenso die Hauptklasse und eine Klasse aus dem Hauptgeschlecht. Diese Bezeichnungen verwenden wir stets, auch wenn es für eine Determinante keine anderen Klassen als die Hauptklasse oder keine anderen Geschlechter als das Hauptgeschlecht gibt. Das geschieht \textit{zum Beispiel} häufig, wenn $D$ eine positive Primzahl der Form $4n+1$ ist.

\Needspace{8\baselineskip}
\Article{232}
Zwar haben wir die Charaktere der Formen zunächst erläutert, um darauf die Unterteilung der \textit{positiven eigentlich primitiven} Ordnung zu gründen. Doch können wir dasselbe auch auf negative Formen und Klassen oder auf uneigentlich primitive anwenden. Nach demselben Grundsatz lassen sich sowohl die positive uneigentlich primitive Ordnung als auch die negative eigentlich primitive und die negative uneigentlich primitive Ordnung in Geschlechter einteilen. So kann \textit{zum Beispiel}, nachdem die eigentlich primitive Ordnung der Formen mit der Determinante $145$ in die folgenden beiden Geschlechter eingeteilt ist,
\begin{center}
\begin{tabular}{l|l}
$R5,\ R29$ & $(1,0,-145)$, $(5,0,-29)$ \\
$N5,\ N29$ & $(3,1,-48)$, $(3,-1,-48)$
\end{tabular}
\end{center}
auch die uneigentlich primitive Ordnung ebenso in zwei Geschlechter eingeteilt werden:
\begin{center}
\begin{tabular}{l|l}
$R5,\ R29$ & $(4,1,-36)$, $(4,-1,-36)$ \\
$N5,\ N29$ & $(2,1,-72)$, $(10,5,-12)$
\end{tabular}
\end{center}
Oder, wie die positiven Klassen von Formen mit der Determinante $-129$ in vier Geschlechter zerfallen,
\SourceLeaf{241}
\begin{center}
\begin{tabular}{l|l}
$1,4;\ R3;\ R43$ & $(1,0,129)$, $(10,1,13)$, $(10,-1,13)$ \\
$1,4;\ N3;\ N43$ & $(2,1,65)$, $(5,1,26)$, $(5,-1.\,26)$ \\
$3,4;\ R3;\ N43$ & $(3,0,43)$, $(7,2,19)$, $(7,-2,19)$ \\
$3,4;\ N3;\ R43$ & $(6,3,23)$, $(11,5,14)$, $(11,-5,14)$
\end{tabular}
\end{center}
so zerfallen auch die negativen Klassen in vier Ordnungen:
\begin{center}
\begin{tabular}{l|l}
$3,4;\ N3;\ N43$ & $(-1,0,-129)$, $(-10,1,-13)$, $(-10,-1,-13)$ \\
$3,4;\ R3;\ R43$ & $(-2,1,-65)$, $(-5,1,-26)$, $(-5,-1,-26)$ \\
$1,4;\ N3;\ R43$ & $(-3,0,-43)$, $(-7,2,-19)$, $(-7,-2,-19)$ \\
$1,4;\ R3;\ N43$ & $(-6,3,-23)$, $(-11,5,-14)$, $(-11,-5,-14)$
\end{tabular}
\end{center}
Da aber das System der negativen Klassen dem der positiven stets so ähnlich ist, wird es meist überflüssig erscheinen, es gesondert aufzustellen. Wie sich die uneigentlich primitive Ordnung auf die eigentlich primitive zurückführen lässt, werden wir unten zeigen.

Für die Unterteilung der abgeleiteten Ordnungen brauchen wir schließlich keine neuen Regeln. Denn jede abgeleitete Ordnung stammt aus einer primitiven Ordnung (mit kleinerer Determinante), und ihre einzelnen Klassen entsprechen von selbst den einzelnen Klassen der primitiven Ordnung. Daher lässt sich die Unterteilung der abgeleiteten Ordnung offenbar aus der Unterteilung der primitiven Ordnung gewinnen.

\clearpage
%% ---- begin sections/fifth_section_233_234.tex (inlined; the line after its last line continues the line that input it)
\Article{233}
Wenn eine (primitive) Form $F=(a,b,c)$ so beschaffen ist, dass sich zwei Zahlen $g$, $h$ mit $gg\equiv a$, $gh\equiv b$, $hh\equiv c$ nach einem gegebenen Modul $m$ finden lassen, nennen wir diese Form einen quadratischen Rest der Zahl $m$ und $gx+hy$ einen Wert des Ausdrucks $\surd(axx+2bxy+cyy)(\mathrm{mod.}\ m)$, oder kürzer $(g,h)$ einen Wert des Ausdrucks $\surd(a,b,c)$ oder $\surd F(\mathrm{mod.}\ m)$. Allgemeiner: Wenn ein Multiplikator $M$, der zum Modul $m$ teilerfremd ist, so beschaffen ist, dass
\[
gg\equiv aM,\quad gh\equiv bM,\quad hh\equiv cM\quad (\mathrm{mod.}\ m)
\]
gelten kann, nennen wir $M\times(a,b,c)$ oder $MF$ einen quadratischen Rest von $m$ und $(g,h)$ einen Wert des Ausdrucks $\surd M(a,b,c)$ oder $\surd MF(\mathrm{mod.}\ m)$. So ist \textit{zum Beispiel} die Form $(3,1,54)$ ein quadratischer Rest von $23$ und $(7,10)$ ein Wert des Ausdrucks $\surd(3,1,54)(\mathrm{mod.}\ 23)$; ebenso ist $(2,-4)$ ein Wert des Ausdrucks $\surd5(10,3,17)(\mathrm{mod.}\ 23)$. Wozu diese Definitionen dienen, wird sich später zeigen; hier halten wir die folgenden Sätze fest:

\par
\SourceLeaf{242}
I. Ist $M(a,b,c)$ ein quadratischer Rest der Zahl $m$, so teilt diese Zahl die Determinante der Form $(a,b,c)$. Denn ist $(g,h)$ ein Wert des Ausdrucks $\surd M(a,b,c)$ (mod.\ $m$), gilt also
\[
gg\equiv aM,\quad gh\equiv bM,\quad hh\equiv cM\ (\mathrm{mod.}\ m)
\]
so ist $bbMM-acMM\equiv0$, oder $(bb-ac)MM$ ist durch $m$ teilbar. Da aber $M$ als teilerfremd zu $m$ vorausgesetzt wird, ist auch $bb-ac$ durch $m$ teilbar.

II. Ist $M(a,b,c)$ ein quadratischer Rest von $m$ und $m$ entweder eine Primzahl oder eine Primzahlpotenz, etwa $=p^\mu$, so ist der Einzelcharakter der Form $(a,b,c)$ bezüglich der Zahl $p$ entweder $Rp$ oder $Np$, je nachdem, ob $M$ Rest oder Nichtrest von $p$ ist. Das folgt sofort daraus, dass sowohl $aM$ als auch $cM$ Rest von $m$ oder von $p$ ist und mindestens eine der Zahlen $a$, $c$ nicht durch $p$ teilbar ist (Artikel 230).

Ebenso ist, wenn (unter sonst gleichen Bedingungen) $m=4$ gilt, entweder $1,4$ oder $3,4$ der Einzelcharakter der Form $(a,b,c)$, je nachdem, ob $M\equiv1$ oder $\equiv3$ ist; Entsprechendes gilt, wenn $m=8$ oder eine höhere Potenz der Zahl $2$ ist. Dann ist $1,8;\ 3,8;\ 5,8;\ 7,8$ der Einzelcharakter der Form $(a,b,c)$, je nachdem, ob $M\equiv1;\ 3;\ 5;\ 7\ (\mathrm{mod.}\ 8)$ gilt.

III. Umgekehrt: Ist $m$ eine Primzahl oder eine Potenz einer ungeraden Primzahl $=p^\mu$, die die Determinante $bb-ac$ teilt, und ist $M$ Rest oder Nichtrest von $p$, je nachdem, ob der Charakter der Form $(a,b,c)$ bezüglich $p$ gleich $Rp$ oder $Np$ ist, so ist $M(a,b,c)$ ein quadratischer Rest von $m$. Denn wenn $a$ nicht durch $p$ teilbar ist, ist $aM$ Rest von $p$ und damit auch von $m$; ist also $g$ ein Wert des Ausdrucks $\surd aM$ (mod.\ $m$) und $h$ ein Wert des Ausdrucks $\frac{bg}{a}$ (mod.\ $m$), so ist $gg\equiv aM;\ ah\equiv bg$ und damit
\[
agh\equiv bgg\equiv abM\quad\text{und}\quad gh\equiv bM
\]
und schließlich
\[
ahh\equiv bgh\equiv bbM\equiv bbM-(bb-ac)M\equiv acM
\]
und damit $hh\equiv cM$, \textit{d.h.}, $(g,h)$ ist ein Wert des Ausdrucks $\surd M(a,b,c)$. Ist aber $a$ durch $m$ teilbar, so ist $c$ sicher nicht dadurch teilbar; daraus sieht man leicht, dass dasselbe folgt, wenn man für $h$ einen Wert des Ausdrucks $\surd cM$ (mod.\ $m$) nimmt. Für $g$ nimmt man einen Wert des Ausdrucks $\frac{bh}{c}$ (mod.\ $m$).

Ebenso beweist man: Gilt $m$ $=4$ und teilt diese Zahl $bb-ac$, und wählt man die Zahl $M$ entweder $\equiv1$ oder $\equiv3$, je nachdem, ob $1,4$ oder $3,4$ der Einzelcharakter
\SourceLeaf{243}
der Form $(a,b,c)$ ist, so ist $M(a,b,c)$ ein quadratischer Rest von $m$. Ebenso gilt: Gilt $m$ $=8$ oder ist es eine höhere Potenz von $2$, durch die $bb-ac$ teilbar ist, und wählt man $M$ mit $\equiv1;\ 3;\ 5;\ 7\ (\mathrm{mod.}\ 8)$, wie es der Einzelcharakter der Form $(a,b,c)$ bezüglich der Zahl $8$ verlangt, so ist $M(a,b,c)$ ein quadratischer Rest von $m$.

IV. Ist die Determinante der Form $(a,b,c)$ durch $=D$ gegeben und $M(a,b,c)$ ein quadratischer Rest von $D$, so lassen sich alle Einzelcharaktere der Form $(a,b,c)$, sowohl bezüglich der einzelnen ungeraden Primteiler von $D$ als auch bezüglich der Zahl $4$ oder der Zahl $8$ (wenn sie $D$ teilen), sofort aus der Zahl $M$ ablesen. So sind \textit{zum Beispiel}, weil $3(20,10,27)$ ein quadratischer Rest von $440$, nämlich $(150,9)$ ein Wert des Ausdrucks $\surd3(20,10,27)$ nach dem Modul $440$ ist und $3N5$, $3R11$ gilt, die Charaktere der Form $(20,10,27)$ gleich $3,8;\ N5;\ R11$. Nur die Einzelcharaktere bezüglich der Zahlen $4$ und $8$ haben, wenn diese die Determinante nicht teilen, keinen notwendigen Zusammenhang mit der Zahl $M$

V. Umgekehrt: Enthält die Zahl $M$, die zu $D$ teilerfremd ist, alle Einzelcharaktere der Form $(a,b,c)$ (mit Ausnahme der Charaktere bezüglich der Zahlen $4,8$, wenn diese $D$ nicht teilen), so ist $M(a,b,c)$ ein quadratischer Rest von $D$. Denn aus III folgt: Bringt man $D$ auf die Form $\pm A^\alpha B^\beta D^\gamma\ldots$, wobei $A$, $B$, $C$ usw. verschiedene Primzahlen sind, so ist $M(a,b,c)$ ein quadratischer Rest jeder der Zahlen $A^\alpha$, $B^\beta$, $C^\gamma$ usw. Ist also ein Wert des Ausdrucks $\surd M(a,b,c)$ nach dem Modul $A^\alpha$ gleich $(\mathfrak{A},\mathfrak{A}^{\prime})$; nach dem Modul $B^\beta$ gleich $(\mathfrak{B},\mathfrak{B}^{\prime})$; nach dem Modul $C^\gamma$ gleich $(\mathfrak{C},\mathfrak{C}^{\prime})$ usw., und bestimmt man die Zahlen $g$, $h$ so, dass $g\equiv\mathfrak{A},\mathfrak{B},\mathfrak{C}$ usw.; $h\equiv\mathfrak{A}^{\prime},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime}$ usw. nach den Moduln $A^\alpha$, $B^\beta$, $C^\gamma$ usw. gilt (Artikel 32), so sieht man leicht, dass $gg\equiv aM$, $gh\equiv bM$, $hh\equiv cM$ nach allen Moduln $A^\alpha$, $B^\beta$, $C^\gamma$ usw. gilt und damit auch nach dem Modul $D$, der ihr Produkt ist.

VI. Aus diesen Gründen nennen wir Zahlen wie $M$ \textit{charakteristische Zahlen} der Form $(a,b,c)$. Nach V lassen sich mehrere solche Zahlen ohne Schwierigkeit finden, sobald alle Einzelcharaktere dieser Form bekannt sind; die einfachsten findet man aber meist am leichtesten durch Probieren. Offenbar sind, wenn $M$ eine charakteristische Zahl einer gegebenen primitiven Form mit der Determinante $D$ ist, alle Zahlen, die $M$ nach dem Modul $D$ kongruent sind, charakteristische Zahlen derselben Form; Formen in derselben Klasse oder auch in verschiedenen Klassen desselben Geschlechts haben dieselben charakteristischen Zahlen, weshalb jede charakteristische
\SourceLeaf{244}
Zahl einer gegebenen Form auch der ganzen Klasse und dem ganzen Geschlecht zugeordnet werden kann; schließlich ist $1$ stets eine charakteristische Zahl der Hauptform, Hauptklasse und des Hauptgeschlechts, oder jede Form des Hauptgeschlechts ist ein Rest ihrer eigenen Determinante.

VII. Ist $(g,h)$ ein Wert des Ausdrucks $\surd M(a,b,c)$ (mod.\ $m$) und gilt $g^{\prime}\equiv g$, $h^{\prime}\equiv h$ (mod.\ $m$), so ist auch $(g^{\prime},h^{\prime})$ ein Wert desselben Ausdrucks. Solche Werte können als \textit{äquivalent} gelten; sind dagegen $(g,h)$, $(g^{\prime},h^{\prime})$ Werte desselben Ausdrucks $\surd M(a,b,c)$, ohne dass zugleich $g^{\prime}\equiv g$, $h^{\prime}\equiv h$ (mod.\ $m$) gilt, so sind sie als \textit{verschieden} zu zählen. Offenbar ist, wenn $(g,h)$ ein Wert eines solchen Ausdrucks ist, auch $(-g,-h)$ ein solcher Wert, und man beweist leicht, dass diese Werte stets verschieden sind, außer wenn $m=2$ ist. Ebenso leicht beweist man, dass der Ausdruck $\surd M(a,b,c)$ (mod.\ $m$) nicht mehr verschiedene Werte als zwei solche (entgegengesetzte) haben kann, wenn $m$ entweder eine ungerade Primzahl, eine Potenz einer ungeraden Primzahl oder $=4$ ist; gilt dagegen $m$ $=8$ oder ist es eine höhere Potenz der Zahl $2$, so gibt es genau vier. Daraus folgt mit VI leicht: Ist die Determinante $D$ der Form $(a,b,c)$ durch $=\pm2^\mu A^\alpha B^\beta\ldots$ gegeben, wobei $A$, $B$ usw. verschiedene ungerade Primzahlen bezeichnen, deren Anzahl $=n$ ist, und ist $M$ eine charakteristische Zahl dieser Form, so gibt es genau $2^n$, $2^{n+1}$ oder $2^{n+2}$ verschiedene Werte des Ausdrucks $\surd M(a,b,c)$ (mod.\ $D$), je nachdem, ob $\mu$ $<2$, $=2$ oder $>2$ ist. So gibt es \textit{zum Beispiel} sechzehn Werte des Ausdrucks $\surd7(12,6,-17)$ (mod.\ $240$), nämlich $(\pm18,\mp11)$, $(\pm18,\pm29)$, $(\pm18,\mp91)$, $(\pm18,\pm109)$, $(\pm78,\pm19)$, $(\pm78,\pm59)$, $(\pm78,\mp61)$, $(\pm78,\mp101)$. Einen ausführlicheren Beweis lassen wir der Kürze wegen weg, da er für das Folgende nicht besonders nötig ist.

VIII. Schließlich bemerken wir: Haben zwei äquivalente Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ die Determinante $D$ und die charakteristische Zahl $M$, und geht die erste durch die Substitution $\alpha,\beta,\gamma,\delta$ in die zweite über, so ergibt sich aus jedem Wert des Ausdrucks $\surd M(a,b,c)$, etwa $(g,h)$, ein Wert des Ausdrucks $\surd M(a^{\prime},b^{\prime},c^{\prime})$, nämlich $(\alpha g+\gamma h,\beta g+\delta h)$. Den Beweis kann jeder ohne Schwierigkeit finden.

\Needspace{12\baselineskip}
\begin{center}
\textit{Komposition der Formen.}
\end{center}

\Needspace{8\baselineskip}
\Article{234}
Nachdem wir die Einteilung der Formen in Klassen, Geschlechter und Ordnungen besprochen und die allgemeinen Eigenschaften erklärt haben, die sich unmittelbar aus diesen Unterscheidungen ergeben, gehen wir zu einem anderen sehr wichtigen Gegenstand über, den bisher noch niemand
\SourceLeaf{245}
behandelt hat: der \textit{Komposition} der Formen. Am Anfang dieser Untersuchung schieben wir gleich das folgende Lemma ein, damit wir später die fortlaufende Folge der Beweise nicht unterbrechen müssen.

\textsc{Lemma.} \textit{Gegeben seien vier Folgen ganzer Zahlen}
\[
\begin{gathered}a,a^{\prime},a^{\prime\prime}\ldots a^n;\qquad b,b^{\prime},b^{\prime\prime}\ldots b^n;\\c,c^{\prime},c^{\prime\prime}\ldots c^n;\qquad d,d^{\prime},d^{\prime\prime}\ldots d^n\end{gathered}
\]
\textit{mit gleich vielen (etwa $n+1$) Gliedern, so beschaffen, dass}
\[
cd^{\prime}-dc^{\prime},\quad cd^{\prime\prime}-dc^{\prime\prime}\ \text{\textit{etc.}},\quad c^{\prime}d^{\prime\prime}-d^{\prime}c^{\prime\prime}\ \text{\textit{etc. etc.}}
\]
\textit{jeweils gleich}
\[
=k(ab^{\prime}-ba^{\prime}),\quad k(ab^{\prime\prime}-ba^{\prime\prime})\ \text{\textit{etc.}},\quad k(a^{\prime}b^{\prime\prime}-b^{\prime}a^{\prime\prime})\ \text{\textit{etc. etc.}}
\]
\textit{sind, oder allgemein}
\[
c^\lambda d^\mu-d^\lambda c^\mu=k(a^\lambda b^\mu-b^\lambda a^\mu)
\]
\textit{gilt; dabei bezeichnet $k$ eine gegebene ganze Zahl; $\lambda$, $\mu$ sind beliebige verschiedene ganze Zahlen zwischen $0$ und $n$ einschließlich, deren größere $\mu$ ist}\HistoricalNote{*)}{Dabei betrachten wir $a$ als $a^{0}$, $b$ als $b^{0}$ usw. --- Übrigens gilt dieselbe Gleichung offenbar auch, wenn $\lambda=\mu$ oder $\lambda>\mu$ ist.}\textit{; außerdem haben alle $a^\lambda b^\mu-b^\lambda a^\mu$ keinen gemeinsamen Teiler. Dann lassen sich vier ganze Zahlen $\alpha,\beta,\gamma,\delta$ finden, sodass}
\[
\begin{aligned}
\alpha a+\beta b&=c, &\alpha a^{\prime}+\beta b^{\prime}&=c^{\prime}, &\alpha a^{\prime\prime}+\beta b^{\prime\prime}&=c^{\prime\prime}\ \text{\textit{etc.}}\\
\gamma a+\delta b&=d, &\gamma a^{\prime}+\delta b^{\prime}&=d^{\prime}, &\gamma a^{\prime\prime}+\delta b^{\prime\prime}&=d^{\prime\prime}\ \text{\textit{etc.}}
\end{aligned}
\]
\textit{oder allgemein}
\[
\alpha a^\nu+\beta b^\nu=c^\nu,\quad\gamma a^\nu+\delta b^\nu=a^\nu
\]
\textit{gilt; dann ist}
\[
\alpha\delta-\beta\gamma=k
\]

Da nach Voraussetzung die Zahlen $ab^{\prime}-ba^{\prime}$, $ab^{\prime\prime}-ba^{\prime\prime}$ usw., $a^{\prime}b^{\prime\prime}-b^{\prime}a^{\prime\prime}$ usw. (deren Anzahl $=\frac12(n+1)n$ ist) keinen gemeinsamen Teiler haben, lassen sich ebenso viele andere ganze Zahlen finden, sodass die Summe der Produkte $=1$ ist, wenn man jene jeweils mit diesen multipliziert (Artikel 40). Bezeichnen wir diese Multiplikatoren mit $(0,1)$, $(0,2)$ usw., $(1,2)$ usw., oder allgemein den Multiplikator von $a^\lambda b^\mu-b^\lambda a^\mu$ mit $(\lambda,\mu)$, sodass
\[
\Sigma(\lambda,\mu)(a^\lambda b^\mu-b^\lambda a^\mu)=1
\]
gilt. (Mit dem Buchstaben $\Sigma$ bezeichnen wir die Summe aller Werte des Ausdrucks, der auf ihn
\SourceLeaf{246}
folgt, die entstehen, wenn man $\lambda$, $\mu$ alle verschiedenen Werte zwischen $0$ und $n$ mit $\mu>\lambda$ gibt.) Setzen wir nun
\[
\begin{aligned}
\Sigma(\lambda,\mu)(c^\lambda b^\mu-b^\lambda c^\mu)&=\alpha, &\Sigma(\lambda,\mu)(a^\lambda c^\mu-c^\lambda a^\mu)&=\beta\\
\Sigma(\lambda,\mu)(d^\lambda b^\mu-b^\lambda d^\mu)&=\gamma, &\Sigma(\lambda,\mu)(a^\lambda d^\mu-d^\lambda a^\mu)&=\delta
\end{aligned}
\]
so haben diese $\alpha,\beta,\gamma.\delta$ die verlangten Eigenschaften.

\textit{Beweis.} I. Bezeichnet $\nu$ eine beliebige ganze Zahl zwischen $0$ und $n$, so ist
\[
\begin{aligned}
\alpha a^\nu+\beta b^\nu
&=\Sigma(\lambda,\mu)(c^\lambda b^\mu a^\nu-b^\lambda c^\mu a^\nu+a^\lambda c^\mu b^\nu-c^\lambda a^\mu b^\nu)\\
&=\frac1k\Sigma(\lambda,\mu)(c^\lambda d^\mu c^\nu-d^\lambda c^\mu c^\nu)\\
&=\frac1k c^\nu\Sigma(\lambda,\mu)(c^\lambda d^\mu-d^\lambda c^\mu)\\
&=c^\nu\Sigma(\lambda,\mu)(a^\lambda b^\mu-b^\lambda a^\mu)=c^\nu
\end{aligned}
\]
Eine ähnliche Rechnung ergibt
\[
\gamma a^\nu+\delta b^\nu=d^\nu.\qquad\text{\textit{Q. E. P.}}
\]

II. Da also
\[
c^\lambda=\alpha a^\lambda+\beta b^\lambda,\quad c^\mu=\alpha a^\mu+\beta b^\mu
\]
gilt, ist
\[
c^\lambda b^\mu-b^\lambda c^\mu=\alpha(a^\lambda b^\mu-b^\lambda a^\mu)
\]
und ebenso
\[
\begin{aligned}
a^\lambda c^\mu-c^\lambda a^\mu&=\beta(a^\lambda b^\mu-b^\lambda a^\mu)\\
d^\lambda b^\mu-b^\lambda d^\mu&=\gamma(a^\lambda b^\mu-b^\lambda a^\mu)\\
a^\lambda d^\mu-d^\lambda a^\mu&=\delta(a^\lambda b^\mu-b^\lambda a^\mu)
\end{aligned}
\]
Aus diesen Formeln lassen sich die Werte von $\alpha,\beta,\gamma,\delta$ viel leichter finden, wenn man nur $\lambda$, $\mu$ so wählt, dass $a^\lambda b^\mu-b^\lambda a^\mu$ nicht $=0$ ist. Das ist sicher möglich, weil nach Voraussetzung alle $a^\lambda b^\mu-b^\lambda a^\mu$ keinen gemeinsamen Teiler haben und daher nicht \textit{alle} $=0$ sein können. --- Multipliziert man die erste dieser Gleichungen mit der vierten und die zweite mit der dritten und subtrahiert, so ergibt sich aus denselben Gleichungen
\[
(\alpha\delta-\beta\gamma)(a^\lambda b^\mu-b^\lambda a^\mu)^2
=(a^\lambda b^\mu-b^\lambda a^\mu)(c^\lambda d^\mu-d^\lambda c^\mu)
=k(a^\lambda b^\mu-b^\lambda a^\mu)^2
\]
und damit notwendig
\[
\alpha\delta-\beta\gamma=k.\qquad\text{\textit{Q. E. S.}}
\]

\clearpage
%% ---- begin sections/fifth_section_235.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{247}
\Article{235}
Wenn die Form
\[
AXX+2BXY+CYY\ldots F
\]
in das Produkt der beiden Formen
\[
axx+2bxy+cyy\ldots f,\quad\text{und}\quad a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}\ldots f^{\prime}
\]
durch eine Substitution der Art
\[
\begin{aligned}
X&=pxx^{\prime}+p^{\prime}xy^{\prime}+p^{\prime\prime}yx^{\prime}+p^{\prime\prime\prime}yy^{\prime}\\
Y&=qxx^{\prime}+q^{\prime}xy^{\prime}+q^{\prime\prime}yx^{\prime}+q^{\prime\prime\prime}yy^{\prime}
\end{aligned}
\]
übergeht (was wir im Folgenden der Kürze wegen stets so ausdrücken: Wenn $F$ in $ff^{\prime}$ durch die Substitution $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ übergeht\HistoricalNote{*)}{Bei dieser Bezeichnung muss man also sowohl die Reihenfolge der Koeffizienten $p,p^{\prime}$ usw. als auch die der Formen $f,f^{\prime}$ genau beachten. Man sieht leicht: Wird die Reihenfolge der Formen $f,f^{\prime}$ umgekehrt, sodass die erste zur zweiten wird, so müssen die Koeffizienten $p^{\prime},q^{\prime}$ mit $p^{\prime\prime},q^{\prime\prime}$ vertauscht werden, während jeder der übrigen an seinem Platz bleibt.}), nennen wir die Form $F$ einfach in $ff^{\prime}$ \textit{transformierbar}; ist diese Transformation außerdem so beschaffen, dass die sechs Zahlen
\[
\begin{gathered}pq^{\prime}-qp^{\prime},\quad pq^{\prime\prime}-qp^{\prime\prime},\quad pq^{\prime\prime\prime}-qp^{\prime\prime\prime},\\p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime},\quad p^{\prime}q^{\prime\prime\prime}-q^{\prime}p^{\prime\prime\prime},\quad p^{\prime\prime}q^{\prime\prime\prime}-q^{\prime\prime}p^{\prime\prime\prime}\end{gathered}
\]
keinen gemeinsamen Teiler haben, so nennen wir die Form $F$ aus den Formen $f,f^{\prime}$ \textit{zusammengesetzt}.

Wir beginnen diese Untersuchung mit der allgemeinsten Annahme, dass die Form $F$ in $ff^{\prime}$ durch die Substitution $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ übergeht, und entwickeln ihre Folgen. Dieser Annahme sind offenbar die folgenden neun Gleichungen genau gleichwertig (\textit{d.h.}, sobald diese Gleichungen gelten, geht $F$ durch die genannte Substitution in $ff^{\prime}$ über, und umgekehrt):
\begin{align*}
App+2Bpq+Cqq&=aa^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[1]}\\
Ap^{\prime}p^{\prime}+2Bp^{\prime}q^{\prime}+Cq^{\prime}q^{\prime}&=ac^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[2]}\\
Ap^{\prime\prime}p^{\prime\prime}+2Bp^{\prime\prime}q^{\prime\prime}+Cq^{\prime\prime}q^{\prime\prime}&=ca^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[3]}\\
Ap^{\prime\prime\prime}p^{\prime\prime\prime}+2Bp^{\prime\prime\prime}q^{\prime\prime\prime}+Cq^{\prime\prime\prime}q^{\prime\prime\prime}&=cc^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[4]}\\
App^{\prime}+B(pq^{\prime}+qp^{\prime})+Cqq^{\prime}&=ab^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[5]}\\
App^{\prime\prime}+B(pq^{\prime\prime}+qp^{\prime\prime})+Cqq^{\prime\prime}&=ba^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[6]}\\
Ap^{\prime}p^{\prime\prime\prime}+B(p^{\prime}q^{\prime\prime\prime}+q^{\prime}p^{\prime\prime\prime})+Cq^{\prime}q^{\prime\prime\prime}&=bc^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[7]}\\
Ap^{\prime\prime}p^{\prime\prime\prime}+B(p^{\prime\prime}q^{\prime\prime\prime}+q^{\prime\prime}p^{\prime\prime\prime})+Cq^{\prime\prime}q^{\prime\prime\prime}&=cb^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[8]}\\
\begin{aligned}A(pp^{\prime\prime\prime}+p^{\prime}p^{\prime\prime})&+B(pq^{\prime\prime\prime}+qp^{\prime\prime\prime}+p^{\prime}q^{\prime\prime}+q^{\prime}p^{\prime\prime})\\&+C(qq^{\prime\prime\prime}+q^{\prime}q^{\prime\prime})\end{aligned}&=2bb^{\prime}\quad\ldotp\,\ldotp\,\ldotp\tag*{[9]}
\end{align*}

\SourceLeaf{248}
Die Determinanten der Formen $F,f,f^{\prime}$ seien jeweils $D,d,d^{\prime}$; die größten gemeinsamen Teiler der Zahlen $A,2B,C;\ a,2b,c;\ a^{\prime},2b^{\prime},c^{\prime}$ seien jeweils $M,m,m^{\prime}$ (alle positiv genommen). Weiter bestimmen wir sechs ganze Zahlen $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{A}^{\prime},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime}$ so, dass
\[
\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c=m,\qquad
\mathfrak{A}^{\prime}a^{\prime}+2\mathfrak{B}^{\prime}b^{\prime}+\mathfrak{C}^{\prime}c^{\prime}=m^{\prime}
\]
gilt. Schließlich bezeichnen wir die Zahlen
\[
\begin{gathered}pq^{\prime}-qp^{\prime},\quad pq^{\prime\prime}-qp^{\prime\prime},\quad pq^{\prime\prime\prime}-qp^{\prime\prime\prime},\\p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime},\quad p^{\prime}q^{\prime\prime\prime}-q^{\prime}p^{\prime\prime\prime},\quad p^{\prime\prime}q^{\prime\prime\prime}-q^{\prime\prime}p^{\prime\prime\prime}\end{gathered}
\]
der Reihe nach mit $P,Q,R,S,T,U$, und ihr positiv genommener größter gemeinsamer Teiler sei $=k$. --- Setzen wir nun
\begin{align*}
App^{\prime\prime\prime}+B(pq^{\prime\prime\prime}+qp^{\prime\prime\prime})+Cqq^{\prime\prime\prime}&=bb^{\prime}+\Delta\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[10]}
\end{align*}
so folgt aus Gleichung 9
\begin{align*}
Ap^{\prime}p^{\prime\prime}+B(p^{\prime}q^{\prime\prime}+q^{\prime}p^{\prime\prime})+Cq^{\prime}q^{\prime\prime}&=bb^{\prime}-\Delta\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[11]}
\end{align*}

Aus diesen elf Gleichungen $1\ldots11$ leiten wir die folgenden neuen ab\HistoricalNote{*)}{Diese Gleichungen entstehen so: 12 aus $5.5-1.2$; 13 aus $5.9-1.7-2.6$; 14 aus $10.11-6.7$; 15 aus $5.8+5.8+10.10+11.11-1.4-2.3-6.7-6.7$; 16 aus $8.9-3.7-4.6$; 17 aus $8.8-3.4$. Die übrigen sechs leitet man ebenso her, wenn man die Gleichungen $2,5,7$ jeweils mit den Gleichungen $3,6,8$ vertauscht und die übrigen $1,4,9,10,11$ weiterhin an derselben Stelle lässt; so entsteht 18 aus $6.6-1.3$ usw.}:
\begin{align*}
DPP&=d^{\prime}aa\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[12]}\\
DP(R-S)&=2d^{\prime}ab\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[13]}\\
DPU&=d^{\prime}ac-(\Delta\Delta-dd^{\prime})\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[14]}\\
D(R-S)^2&=4d^{\prime}bb+2(\Delta\Delta-dd^{\prime})\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[15]}\\
D(R-S)U&=2d^{\prime}bc\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[16]}\\
DUU&=d^{\prime}cc\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[17]}\\
DQQ&=da^{\prime}a^{\prime}\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[18]}\\
DQ(R+S)&=2da^{\prime}b^{\prime}\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[19]}\\
DQT&=da^{\prime}c^{\prime}-(\Delta\Delta-dd^{\prime})\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[20]}\\
D(R+S)^2&=4db^{\prime}b^{\prime}+2(\Delta\Delta-dd^{\prime})\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[21]}\\
D(R+S)T&=2db^{\prime}c^{\prime}\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[22]}\\
DTT&=dc^{\prime}c^{\prime}\quad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\tag*{[23]}
\end{align*}

Daraus folgen wiederum diese beiden:
\SourceLeaf{249}
\[
\begin{aligned}
0&=2d^{\prime}aa(\Delta\Delta-dd^{\prime})\\
0&=(\Delta\Delta-dd^{\prime})^2-2d^{\prime}ac(\Delta\Delta-dd^{\prime})
\end{aligned}
\]
und zwar die erste aus $12.15-13.13$, die zweite aus $14.14-12.17$; daraus sieht man leicht, dass notwendig $\Delta\Delta-dd^{\prime}=0$ ist, ob nun $a=0$ oder nicht $=0$ gilt\HistoricalNote{*)}{Diese Herleitung der Gleichung $\Delta\Delta=dd^{\prime}$ genügt für unseren gegenwärtigen Zweck; sonst könnten wir eine elegantere, hier aber zu lange Analyse geben, indem wir aus den Gleichungen $1\ldots11$ unmittelbar die Gleichung $0=(\Delta\Delta-dd^{\prime})^2$ herleiten.}. Wir nehmen also an, dass in den Gleichungen $14,15,20,21$ auf der rechten Seite $\Delta\Delta-dd^{\prime}$ gestrichen wird.

Setzen wir nun
\[
\begin{aligned}
\mathfrak{A}P+\mathfrak{B}(R-S)+\mathfrak{C}U&=mn^{\prime}\\
\mathfrak{A}^{\prime}Q+\mathfrak{B}^{\prime}(R+S)+\mathfrak{C}^{\prime}T&=m^{\prime}n
\end{aligned}
\]
(wobei genau zu beachten ist, dass $n,n^{\prime}$ auch Brüche sein können, obwohl $mn^{\prime},m^{\prime}n$ notwendig ganze Zahlen sind), so folgt leicht aus den Gleichungen $12\ldots17$
\[
Dmmn^{\prime}n^{\prime}=d^{\prime}(\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c)^2=d^{\prime}mm
\]
und ebenso aus den Gleichungen $18\ldots23$
\[
Dm^{\prime}m^{\prime}nn=d(\mathfrak{A}^{\prime}a^{\prime}+2\mathfrak{B}^{\prime}b^{\prime}+\mathfrak{C}^{\prime}c^{\prime})^2=dm^{\prime}m^{\prime}
\]

Es ist also $d=Dnn,\ d^{\prime}=Dn^{\prime}n^{\prime}$, und wir erhalten den \textsc{ersten Schluss}: \textit{Die Determinanten der Formen $F,f,f^{\prime}$ stehen notwendig im Verhältnis von Quadraten zueinander;} und den \textsc{zweiten}: \textit{$D$ teilt stets die Zahlen $dm^{\prime}m^{\prime},d^{\prime}mm$.} Offenbar haben also $D,d,d^{\prime}$ dasselbe Vorzeichen, und es kann keine Form in das Produkt $ff^{\prime}$ transformierbar sein, deren Determinante größer ist als der größte gemeinsame Teiler der Zahlen $dm^{\prime}m^{\prime},d^{\prime}mm$.

Multiplizieren wir die Gleichungen $12,13,14$ jeweils mit $\mathfrak{A},\mathfrak{B},\mathfrak{C}$; ebenso die Gleichungen $13,15,16$ und $14,16,17$ mit denselben Zahlen; addieren wir je drei Produkte und teilen die Summe durch $Dmn^{\prime}$, wobei wir für $d^{\prime}$ den Wert $Dn^{\prime}n^{\prime}$ schreiben. Dann ergibt sich
\[
P=an^{\prime},\quad R-S=2bn^{\prime},\quad U=cn^{\prime}
\]

Multipliziert man ebenso die Gleichungen $18,19,20$ sowie $19,21,22$ und $20,22,23$ jeweils mit $\mathfrak{A}^{\prime},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime}$, so erhält man
\[
Q=a^{\prime}n,\quad R+S=2b^{\prime}n,\quad T=c^{\prime}n
\]

\SourceLeaf{250}
Daraus folgt der \textsc{dritte Schluss}: \textit{Die Zahlen $a,2b,c$ sind den Zahlen $P,R-S,U$ proportional; setzt man ihr Verhältnis zu diesen gleich 1 zu $n^{\prime}$, so ist $n^{\prime}$ eine Quadratwurzel aus $\frac{d^{\prime}}{D}$; ebenso haben die Zahlen $a^{\prime},2b^{\prime},c^{\prime}$ zu $Q,R+S,T$ dasselbe Verhältnis, und setzt man dieses gleich 1 zu $n$, so ist $n$ eine Quadratwurzel aus $\frac{d}{D}$.}

Die Größen $n,n^{\prime}$ können aber positive oder negative Quadratwurzeln aus $\frac{d}{D},\frac{d^{\prime}}{D}$ sein. Daraus gewinnen wir eine Unterscheidung, die auf den ersten Blick unfruchtbar erscheinen mag, deren Nutzen sich aber im Folgenden hinreichend zeigen wird. Wir sagen nämlich, dass bei der Transformation der Form $F$ in $ff^{\prime}$ die Form $f$ \textit{direkt} genommen wird, wenn $n$ positiv ist, und \textit{invers}, wenn $n$ negativ ist; ebenso wird $f^{\prime}$ direkt oder invers genommen, je nachdem, ob $n^{\prime}$ positiv oder negativ ist. Kommt die Bedingung hinzu, dass $k$ $=1$ ist, so heißt die Form $F$ \textit{entweder} aus beiden Formen $f,f^{\prime}$ direkt zusammengesetzt, \textit{oder} aus beiden invers, \textit{oder} aus $f$ direkt und aus $f^{\prime}$ invers, \textit{oder} aus $f$ invers und aus $f^{\prime}$ direkt, je nachdem, ob $n,n^{\prime}$ beide positiv, beide negativ, die erste positiv und die zweite negativ oder die erste negativ und die zweite positiv sind. Übrigens wird jeder leicht einsehen, dass diese Beziehungen nicht von der Reihenfolge der Formen $f,f^{\prime}$ abhängen (siehe die erste Anmerkung zu diesem Artikel).

Weiter bemerken wir, dass der größte gemeinsame Teiler der Zahlen $P,\allowbreak Q,\allowbreak R,\allowbreak S,\allowbreak T,\allowbreak U$, nämlich $k$, die Zahlen $mn^{\prime},m^{\prime}n$ teilt (wie aus den oben festgestellten Werten hervorgeht), also das Quadrat $kk$ die Zahlen $mmn^{\prime}n^{\prime},m^{\prime}m^{\prime}nn$ und $Dkk$ die Zahlen $d^{\prime}mm,dm^{\prime}m^{\prime}$ teilt. Umgekehrt teilt aber auch jeder gemeinsame Teiler von $mn^{\prime},m^{\prime}n$ die Zahl $k$. Sei nämlich $e$ ein solcher Teiler; er teilt offenbar auch die Zahlen $an^{\prime},2bn^{\prime},cn^{\prime},a^{\prime}n,2b^{\prime}n,c^{\prime}n$, \textit{d.h.}, die Zahlen $P,R-S,U,Q,R+S,T$ und damit auch $2R$ und $2S$. Wäre nun $\frac{2R}{e}$ ungerade, so müsste auch $\frac{2S}{e}$ ungerade sein (weil Summe und Differenz gerade sind), also auch ihr Produkt. Dieses Produkt ist aber $=\frac{4}{ee}(b^{\prime}b^{\prime}nn-bbn^{\prime}n^{\prime})=\frac{4}{ee}(d^{\prime}nn+a^{\prime}c^{\prime}nn-dn^{\prime}n^{\prime}-acn^{\prime}n^{\prime})=\frac{4}{ee}(a^{\prime}c^{\prime}nn-acn^{\prime}n^{\prime})$ und damit gerade, weil $e$ die Zahlen $a^{\prime}n,c^{\prime}n,an^{\prime},cn^{\prime}$ teilt. Also ist $\frac{2R}{e}$ notwendig gerade und damit $R$ sowie $S$ durch $e$ teilbar. Da also $e$ alle sechs Zahlen $P,Q,R,S,T,U$ teilt, teilt es auch deren größten gemeinsamen Teiler $k$. \textit{Q. E. D.} --- Daraus folgt, dass $k$ der größte gemeinsame Teiler der Zahlen $mn^{\prime},m^{\prime}n$ ist; daraus sieht man leicht, dass \textit{$Dkk$ der größte gemeinsame Teiler der Zahlen $dm^{\prime}m^{\prime},d^{\prime}mm$ ist.} Das ist der \textsc{vierte Schluss}. Offenbar ist also, wenn $F$ aus $f$ und $f^{\prime}$ zusammengesetzt ist, $D$ der größte gemeinsame Teiler der Zahlen $dm^{\prime}n^{\prime},d^{\prime}mm$, und umgekehrt; diese Eigenschaft hätte man auch als Definition der zusammengesetzten Form nehmen können. Eine aus den
\SourceLeaf{251}
Formen $f,f^{\prime}$ zusammengesetzte Form hat also die größtmögliche Determinante unter allen Formen, die in das Produkt $ff^{\prime}$ transformierbar sind.

Bevor wir weitergehen können, müssen wir zunächst den Wert von $\Delta$ genauer bestimmen. Wir haben zwar gezeigt, dass er $=\surd dd^{\prime}=\surd DDnnn^{\prime}n^{\prime}$ ist, doch sein \textit{Vorzeichen} ist dadurch noch nicht bestimmt. Dazu leiten wir aus den Fundamentalgleichungen 1---11 die Gleichung $DPQ=\Delta aa^{\prime}$ her (sie ergibt sich aus $5.6-1.11$), also $Daa^{\prime}nn^{\prime}=\Delta aa^{\prime}$, woraus, wenn nicht eine der Zahlen $a,a^{\prime}$ $=0$ ist, $\Delta=Dnn^{\prime}$ folgt. Ganz ebenso lassen sich aber aus den Fundamentalgleichungen acht weitere herleiten, in denen auf der linken Seite $Dnn^{\prime}$ und auf der rechten $\Delta$ mit $2ab^{\prime},ac^{\prime},2ba^{\prime},4bb^{\prime},2bc^{\prime},ca^{\prime},2cb^{\prime},cc^{\prime}$ multipliziert sind\HistoricalNote{*)}{Die Analyse, die die Leser leicht selbst finden können, müssen wir der Kürze wegen weglassen.}. Da weder alle $a,2b,c$ noch alle $a^{\prime},2b^{\prime},c^{\prime}$ $=0$ sein können, folgt leicht, dass in allen Fällen $\Delta=Dnn^{\prime}$ gilt und damit $\Delta$ dasselbe Vorzeichen wie $D,d,d^{\prime}$ oder das entgegengesetzte hat, je nachdem, ob $n,n^{\prime}$ gleiche oder verschiedene Vorzeichen haben.

Weiter bemerken wir, dass die Zahlen $aa^{\prime},\allowbreak 2ab^{\prime},\allowbreak ac^{\prime},\allowbreak 2ba^{\prime},\allowbreak 4bb^{\prime},\allowbreak 2bc^{\prime},\allowbreak ca^{\prime},\allowbreak 2cb^{\prime},\allowbreak cc^{\prime},\allowbreak 2bb^{\prime}+2\Delta,\allowbreak 2bb^{\prime}-2\Delta$ alle durch $mm^{\prime}$ teilbar sind. Für die ersten neun ist das unmittelbar klar; für die beiden übrigen lässt es sich ebenso beweisen, wie wir oben gezeigt haben, dass $R$ und $S$ durch $e$ teilbar sind. Offenbar sind nämlich $4bb^{\prime}+4\Delta$ und $4bb^{\prime}-4\Delta$ durch $mm^{\prime}$ teilbar (weil $4\Delta=\surd16dd^{\prime}$ und $4d$ durch $mm$, $4d^{\prime}$ durch $m^{\prime}m^{\prime}$ teilbar ist, also $16dd^{\prime}$ durch $mmm^{\prime}m^{\prime}$ und $4\Delta$ durch $mm^{\prime}$), und die Differenz der Quotienten ist gerade; ihr Produkt lässt sich leicht als gerade nachweisen, also ist jeder Quotient gerade und $2bb^{\prime}+2\Delta,2bb^{\prime}-2\Delta$ sind durch $mm^{\prime}$ teilbar.

Aus den elf Fundamentalgleichungen folgen nun leicht die sechs folgenden:
\[
\begin{aligned}
APP&=aa^{\prime}q^{\prime}q^{\prime}-2ab^{\prime}qq^{\prime}+ac^{\prime}qq\\
AQQ&=aa^{\prime}q^{\prime\prime}q^{\prime\prime}-2ba^{\prime}qq^{\prime\prime}+ca^{\prime}qq\\
ARR&=aa^{\prime}q^{\prime\prime\prime}q^{\prime\prime\prime}-2(bb^{\prime}+\Delta)qq^{\prime\prime\prime}+cc^{\prime}qq\\
ASS&=ac^{\prime}q^{\prime\prime}q^{\prime\prime}-2(bb^{\prime}-\Delta)q^{\prime}q^{\prime\prime}+ca^{\prime}q^{\prime}q^{\prime}\\
ATT&=ac^{\prime}q^{\prime\prime\prime}q^{\prime\prime\prime}-2bc^{\prime}q^{\prime}q^{\prime\prime\prime}+cc^{\prime}q^{\prime}q^{\prime}\\
AUU&=ca^{\prime}q^{\prime\prime\prime}q^{\prime\prime\prime}-2cb^{\prime}q^{\prime\prime}q^{\prime\prime\prime}+cc^{\prime}q^{\prime\prime}q^{\prime\prime}
\end{aligned}
\]

Daraus folgt, dass alle $APP,AQQ$ usw. durch $mm^{\prime}$ teilbar sind; da $kk$ der größte gemeinsame Teiler der Zahlen $PP,QQ,$
\SourceLeaf{252}
$RR$ usw. ist, folgt daraus leicht, dass auch $Akk$ durch $mm^{\prime}$ teilbar ist. Setzt man für $a,2b,c$, $a^{\prime},2b^{\prime},c^{\prime}$ ihre Werte $\frac{P}{n^{\prime}}$ usw. oder $\frac{1}{n^{\prime}}(pq^{\prime}-qp^{\prime})$ usw. ein, so gehen sie in sechs andere Gleichungen über, auf deren rechten Seiten die Produkte aus der Größe $\frac{1}{nn^{\prime}}(q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime})$ mit $PP,QQ,RR$ usw. stehen. Diese sehr leichte Rechnung überlassen wir den Lesern. Daraus folgt (weil nicht alle $PP,QQ$ usw. $=0$ sein können) $Ann^{\prime}=q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime}$.

Ebenso leitet man aus den Fundamentalgleichungen sechs weitere Gleichungen her, die sich von den vorigen nur dadurch unterscheiden, dass überall $A$ durch $C$ und $q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ jeweils durch $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$ ersetzt werden. Der Kürze wegen schreiben wir sie nicht hin. Daraus folgt ebenso, dass $Ckk$ durch $mm^{\prime}$ teilbar ist und $Cnn^{\prime}=p^{\prime}p^{\prime\prime}-pp^{\prime\prime\prime}$ gilt.

Schließlich ergeben sich aus derselben Quelle diese sechs Gleichungen:
\[
\begin{aligned}
BPP&=-aa^{\prime}p^{\prime}q^{\prime}+ab^{\prime}(pq^{\prime}+qp^{\prime})-ac^{\prime}pq\\
BQQ&=-aa^{\prime}p^{\prime\prime}q^{\prime\prime}+ba^{\prime}(pq^{\prime\prime}+qp^{\prime\prime})-ca^{\prime}pq\\
BRR&=-aa^{\prime}p^{\prime\prime\prime}q^{\prime\prime\prime}+(bb^{\prime}+\Delta)(pq^{\prime\prime\prime}+qp^{\prime\prime\prime})-cc^{\prime}pq\\
BSS&=-ac^{\prime}p^{\prime\prime}q^{\prime\prime}+(bb^{\prime}-\Delta)(p^{\prime}q^{\prime\prime}+q^{\prime}p^{\prime\prime})-ca^{\prime}p^{\prime}q^{\prime}\\
BTT&=-ac^{\prime}p^{\prime\prime\prime}q^{\prime\prime\prime}+bc^{\prime}(p^{\prime}q^{\prime\prime\prime}+q^{\prime}p^{\prime\prime\prime})-cc^{\prime}p^{\prime}q^{\prime}\\
BUU&=-ca^{\prime}p^{\prime\prime\prime}q^{\prime\prime\prime}+cb^{\prime}(p^{\prime\prime}q^{\prime\prime\prime}+q^{\prime\prime}p^{\prime\prime\prime})-cc^{\prime}p^{\prime\prime}q^{\prime\prime}
\end{aligned}
\]
woraus wir wie zuvor schließen, dass $2Bkk$ durch $mm^{\prime}$ teilbar ist und $2Bnn^{\prime}=pq^{\prime\prime\prime}+qp^{\prime\prime\prime}-p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime}$ gilt.

Da also $Akk,2Bkk,Ckk$ durch $mm^{\prime}$ teilbar sind, sieht man leicht, dass auch $Mkk$ durch $mm^{\prime}$ teilbar sein muss. Aus den Fundamentalgleichungen folgt aber, dass $M$ die Zahlen $aa^{\prime},\allowbreak 2ab^{\prime},\allowbreak ac^{\prime},\allowbreak 2ba^{\prime},\allowbreak 4bb^{\prime},\allowbreak 2bc^{\prime},\allowbreak ca^{\prime},\allowbreak 2cb^{\prime},\allowbreak cc^{\prime}$ teilt und damit auch $am^{\prime},2bm^{\prime},cm^{\prime}$ (die größten gemeinsamen Teiler jeweils der ersten, mittleren und letzten drei); schließlich auch $mm^{\prime}$, ihren größten gemeinsamen Teiler. Daraus sieht man, dass in dem Fall, in dem die Form $F$ aus den Formen $f,f^{\prime}$ zusammengesetzt ist, also $k=1$ gilt, notwendig $M=mm^{\prime}$ ist. Das ist der \textsc{fünfte Schluss}.

Ist der größte gemeinsame Teiler der Zahlen $A,B,C$ gleich $\mathfrak{M}$, so ist dieser entweder $=M$ (wenn die Form $F$ eigentlich primitiv oder aus einer eigentlich primitiven Form abgeleitet ist) oder $=\frac{1}{2}M$ (wenn $F$ uneigentlich primitiv oder aus einer uneigentlich primitiven Form abgeleitet ist); ebenso bezeichnen wir die größten gemeinsamen Teiler der Zahlen $a,b,c;\ a^{\prime},b^{\prime},c^{\prime}$ jeweils mit $\mathfrak{m},\mathfrak{m}^{\prime}$; dann ist $\mathfrak{m}$ entweder $=m$ oder $\frac{1}{2}m$ und $\mathfrak{m}^{\prime}$ entweder $=m^{\prime}$ oder $=\frac{1}{2}m^{\prime}$. Offenbar teilt nun $\mathfrak{m}\mathfrak{m}$ die Zahl $d^{\prime}$, $\mathfrak{m}^{\prime}\mathfrak{m}^{\prime}$ die Zahl $d^{\prime}$, also $\mathfrak{m}\mathfrak{m}\mathfrak{m}^{\prime}\mathfrak{m}^{\prime}$ die Zahl $dd^{\prime}$ oder $\Delta\Delta$ und $\mathfrak{m}\mathfrak{m}^{\prime}$ die Zahl $\Delta$.
\SourceLeaf{253}
Aus den letzten sechs Gleichungen für $BPP$ usw. folgt dann, dass $\mathfrak{m}\mathfrak{m}^{\prime}$ die Zahl $Bkk$ teilt und damit (weil es auch $Akk,Ckk$ teilt) auch $\mathfrak{M}kk$. Wenn also $F$ aus $f,f^{\prime}$ zusammengesetzt ist, teilt $\mathfrak{m}\mathfrak{m}^{\prime}$ die Zahl $\mathfrak{M}$. Sind daher in diesem Fall beide $f,f^{\prime}$ eigentlich primitiv oder aus eigentlich primitiven Formen abgeleitet, gilt also $\mathfrak{m}\mathfrak{m}^{\prime}=mm^{\prime}=M$, so ist $\mathfrak{M}=M$, oder $F$ ist eine ebensolche Form. Sind dagegen unter derselben Voraussetzung entweder beide $f,f^{\prime}$ oder wenigstens eine davon uneigentlich primitiv oder aus einer uneigentlich primitiven Form abgeleitet, \textit{zum Beispiel} die Form $f$, so folgt aus den Fundamentalgleichungen, dass $aa^{\prime},2ab^{\prime},ac^{\prime},ba^{\prime},2bb^{\prime},bc^{\prime},ca^{\prime},2cb^{\prime},cc^{\prime}$ durch $\mathfrak{M}$ teilbar sind, also auch $am^{\prime},bm^{\prime},cm^{\prime}$ und damit auch $\mathfrak{m}m^{\prime}=\frac{1}{2}mm^{\prime}=\frac{1}{2}M$; daraus folgt in diesem Fall notwendig $\mathfrak{M}=\frac{1}{2}M$, oder die Form $F$ ist ebenfalls uneigentlich primitiv oder aus einer uneigentlich primitiven Form abgeleitet. Das ergibt den \textsc{sechsten Schluss}.

Schließlich bemerken wir: Wenn man \textit{annimmt}, dass die neun Gleichungen
\[
\begin{gathered}
an^{\prime}=P,\quad 2bn^{\prime}=R-S,\quad cn^{\prime}=U\\
a^{\prime}n=Q,\quad 2b^{\prime}n=R+S,\quad c^{\prime}n=T\\
\begin{gathered}Ann^{\prime}=q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime},\\2Bnn^{\prime}=pq^{\prime\prime\prime}+qp^{\prime\prime\prime}-p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime},\\Cnn^{\prime}=p^{\prime}p^{\prime\prime}-pp^{\prime\prime\prime}\end{gathered}
\end{gathered}
\]
(die wir mit $\Omega$ bezeichnen werden, weil wir im Folgenden öfter darauf zurückkommen müssen) gelten, und dabei sogar $n,n^{\prime}$ als Unbekannte betrachtet, von denen jedoch keine $=0$ ist, dann bestätigt man durch Einsetzen leicht, dass auch die Fundamentalgleichungen $1\ldots9$ notwendig wahr sind, also die Form $(A,B,C)$ durch die Substitution $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ in das Produkt der Formen $(a,b,c)(a^{\prime},b^{\prime},c^{\prime})$ übergeht; außerdem gilt
\[
bb-ac=nn(BB-AC),\quad b^{\prime}b^{\prime}-a^{\prime}c^{\prime}=n^{\prime}n^{\prime}(BB-AC)
\]
Die Rechnung, die hier zu lang wäre, überlassen wir dem Fleiß der Leser.

\clearpage
%% ---- begin sections/fifth_section_236.tex (inlined; the line after its last line continues the line that input it)
\Article{236}
\textsc{Aufgabe.} \textit{Gegeben sind zwei Formen, deren Determinanten entweder gleich sind oder wenigstens im Verhältnis von Quadraten zueinander stehen. Gesucht ist eine aus ihnen zusammengesetzte Form.}

\textit{Lösung.} Die zusammenzusetzenden Formen seien $(a,b,c)\ldots f$, $(a^{\prime},b^{\prime},c^{\prime})\ldots f^{\prime}$; ihre Determinanten seien $d,d^{\prime}$; die größten gemeinsamen Teiler der Zahlen $a,\allowbreak 2b,\allowbreak c;\allowbreak \ a^{\prime},\allowbreak 2b^{\prime},\allowbreak c^{\prime}$ seien jeweils $m,m^{\prime}$; der größte gemeinsame Teiler der Zahlen $dm^{\prime}m^{\prime},d^{\prime}mm$, mit demselben Vorzeichen wie $d,d^{\prime}$
\SourceLeaf{254}
versehen, sei $D$. Dann sind $\frac{dm^{\prime}m^{\prime}}{D},\frac{d^{\prime}mm}{D}$ positive, zueinander teilerfremde Zahlen, deren Produkt ein Quadrat ist; also sind sie selbst Quadrate (Artikel 21). Damit sind $\sqrt{\frac{d}{D}},\sqrt{\frac{d^{\prime}}{D}}$ rationale Größen, die wir $=n,n^{\prime}$ setzen. Dabei nehmen wir für $n$ den positiven oder negativen Wert, je nachdem, ob die Form $f$ direkt oder invers in die Komposition eingehen soll; ebenso bestimmen wir das Vorzeichen von $n^{\prime}$ danach, wie $f^{\prime}$ in die Komposition eingehen soll. Also sind $mn^{\prime},m^{\prime}n$ zueinander teilerfremde ganze Zahlen; $n$ und $n^{\prime}$ können aber auch Brüche sein. Nun bemerken wir, dass $an^{\prime},cn^{\prime},a^{\prime}n,c^{\prime}n,bn^{\prime}+b^{\prime}n,bn^{\prime}-b^{\prime}n$ ganze Zahlen sind. Für die ersten vier ist das unmittelbar klar (weil $an^{\prime}=\frac{a}{m}mn^{\prime}$ usw.); für die übrigen beiden beweist man es ebenso, wie im vorigen Artikel gezeigt wurde, dass $R$ und $S$ durch $e$ teilbar sind.

Nun wählen wir vier beliebige ganze Zahlen $\mathfrak{Q},\mathfrak{Q}^{\prime},\mathfrak{Q}^{\prime\prime},\mathfrak{Q}^{\prime\prime\prime}$, nur unter der Bedingung, dass die vier Größen auf der linken Seite der folgenden Gleichung (I) nicht alle zugleich $=0$ werden, und setzen
\[
\begin{aligned}
\mathfrak{Q}^{\prime}an^{\prime}+\mathfrak{Q}^{\prime\prime}a^{\prime}n+\mathfrak{Q}^{\prime\prime\prime}(bn^{\prime}+b^{\prime}n)&=\mu q\qquad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\qquad\text{(I)}\\
-\mathfrak{Q}an^{\prime}+\mathfrak{Q}^{\prime\prime\prime}c^{\prime}n-\mathfrak{Q}^{\prime\prime}(bn^{\prime}-b^{\prime}n)&=\mu q^{\prime}\\
\mathfrak{Q}^{\prime\prime\prime}cn^{\prime}-\mathfrak{Q}a^{\prime}n+\mathfrak{Q}^{\prime}(bn^{\prime}-b^{\prime}n)&=\mu q^{\prime\prime}\\
-\mathfrak{Q}^{\prime\prime}cn^{\prime}-\mathfrak{Q}^{\prime}c^{\prime}n-\mathfrak{Q}(bn^{\prime}+b^{\prime}n)&=\mu q^{\prime\prime\prime}
\end{aligned}
\]
so, dass $q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ ganze Zahlen ohne gemeinsamen Teiler werden. Das erreicht man, indem man für $\mu$ den größten gemeinsamen Teiler der vier Zahlen auf den linken Seiten dieser Gleichungen nimmt. Dann lassen sich nach Artikel 40 vier ganze Zahlen $\mathfrak{P},\mathfrak{P}^{\prime},\mathfrak{P}^{\prime\prime},\mathfrak{P}^{\prime\prime\prime}$ finden, sodass
\[
\mathfrak{P}q+\mathfrak{P}^{\prime}q^{\prime}+\mathfrak{P}^{\prime\prime}q^{\prime\prime}+\mathfrak{P}^{\prime\prime\prime}q^{\prime\prime\prime}=1
\]
gilt. Danach bestimmen wir die Zahlen $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$ durch die folgenden Gleichungen:
\[
\begin{aligned}
\mathfrak{P}^{\prime}an^{\prime}+\mathfrak{P}^{\prime\prime}a^{\prime}n+\mathfrak{P}^{\prime\prime\prime}(bn^{\prime}+b^{\prime}n)&=p\qquad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\qquad\text{(II)}\\
-\mathfrak{P}an^{\prime}+\mathfrak{P}^{\prime\prime\prime}c^{\prime}n-\mathfrak{P}^{\prime\prime}(bn^{\prime}-b^{\prime}n)&=p^{\prime}\\
\mathfrak{P}^{\prime\prime\prime}cn^{\prime}-\mathfrak{P}a^{\prime}n+\mathfrak{P}^{\prime}(bn^{\prime}-b^{\prime}n)&=p^{\prime\prime}\\
-\mathfrak{P}^{\prime\prime}cn^{\prime}-\mathfrak{P}^{\prime}c^{\prime}n-\mathfrak{P}(bn^{\prime}+b^{\prime}n)&=p^{\prime\prime\prime}
\end{aligned}
\]
Schließlich setzen wir
\[
\begin{gathered}q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime}=Ann^{\prime},\\pq^{\prime\prime\prime}+qp^{\prime\prime\prime}-p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime}=2Bnn^{\prime},\\p^{\prime}p^{\prime\prime}-pp^{\prime\prime\prime}=Cnn^{\prime}\end{gathered}
\]
\SourceLeaf{255}
Dann sind $A,B,C$ ganze Zahlen, und die Form $(A,B,C)\ldots F$ ist aus den Formen $f,f^{\prime}$ zusammengesetzt.

\textit{Beweis.} I. Aus den Gleichungen I bestätigt man ohne Schwierigkeit die folgenden vier Gleichungen:
\[
\begin{aligned}
0&=q^{\prime}cn^{\prime}-q^{\prime\prime}c^{\prime}n-q^{\prime\prime\prime}(bn^{\prime}-b^{\prime}n)\qquad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\qquad\text{(III)}\\
0&=qcn^{\prime}+q^{\prime\prime\prime}a^{\prime}n-q^{\prime\prime}(bn^{\prime}+b^{\prime}n)\\
0&=q^{\prime\prime\prime}an^{\prime}+qc^{\prime}n-q^{\prime}(bn^{\prime}+b^{\prime}n)\\
0&=q^{\prime\prime}an^{\prime}-q^{\prime}a^{\prime}n-q(bn^{\prime}-b^{\prime}n)
\end{aligned}
\]

II. Nehmen wir nun an, die ganzen Zahlen $\mathfrak{A},\mathfrak{B},\mathfrak{C},\mathfrak{A}^{\prime},\mathfrak{B}^{\prime},\mathfrak{C}^{\prime},\mathfrak{N},\mathfrak{N}^{\prime}$ seien so bestimmt, dass
\[
\begin{aligned}
\mathfrak{A}a+2\mathfrak{B}b+\mathfrak{C}c&=m\\
\mathfrak{A}^{\prime}a^{\prime}+2\mathfrak{B}^{\prime}b^{\prime}+\mathfrak{C}^{\prime}c^{\prime}&=m^{\prime}\\
\mathfrak{N}m^{\prime}n+\mathfrak{N}^{\prime}mn^{\prime}&=1
\end{aligned}
\]
gilt. Dann ist
\[
\begin{aligned}\mathfrak{A}a\mathfrak{N}^{\prime}n^{\prime}&+2\mathfrak{B}b\mathfrak{N}^{\prime}n^{\prime}+\mathfrak{C}c\mathfrak{N}^{\prime}n^{\prime}\\&+\mathfrak{A}^{\prime}a^{\prime}\mathfrak{N}n+2\mathfrak{B}^{\prime}b^{\prime}\mathfrak{N}n+\mathfrak{C}^{\prime}c^{\prime}\mathfrak{N}n=1\end{aligned}
\]
Daraus und aus den Gleichungen (III) bestätigt man leicht: Setzt man
\[
\begin{aligned}
-q^{\prime}\mathfrak{A}\mathfrak{N}^{\prime}-q^{\prime\prime}\mathfrak{A}^{\prime}\mathfrak{N}-q^{\prime\prime\prime}(\mathfrak{B}\mathfrak{N}^{\prime}+\mathfrak{B}^{\prime}\mathfrak{N})&=\mathfrak{q}\\
q\mathfrak{A}\mathfrak{N}^{\prime}-q^{\prime\prime\prime}\mathfrak{C}^{\prime}\mathfrak{N}+q^{\prime\prime}(\mathfrak{B}\mathfrak{N}^{\prime}-\mathfrak{B}^{\prime}\mathfrak{N})&=\mathfrak{q}^{\prime}\\
-q^{\prime\prime\prime}\mathfrak{C}\mathfrak{N}^{\prime}+q\mathfrak{A}^{\prime}\mathfrak{N}-q^{\prime}(\mathfrak{B}\mathfrak{N}^{\prime}-\mathfrak{B}^{\prime}\mathfrak{N})&=\mathfrak{q}^{\prime\prime}\\
q^{\prime\prime}\mathfrak{C}\mathfrak{N}^{\prime}+q^{\prime}\mathfrak{C}^{\prime}\mathfrak{N}+q(\mathfrak{B}\mathfrak{N}^{\prime}+\mathfrak{B}^{\prime}\mathfrak{N})&=\mathfrak{q}^{\prime\prime\prime}
\end{aligned}
\]
so ist
\[
\begin{aligned}
\mathfrak{q}^{\prime}an^{\prime}+\mathfrak{q}^{\prime\prime}a^{\prime}n+\mathfrak{q}^{\prime\prime\prime}(bn^{\prime}+b^{\prime}n)&=q\qquad\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\qquad\text{(IV)}\\
-\mathfrak{q}an^{\prime}+\mathfrak{q}^{\prime\prime\prime}c^{\prime}n-\mathfrak{q}^{\prime\prime}(bn^{\prime}-b^{\prime}n)&=q^{\prime}\\
\mathfrak{q}^{\prime\prime\prime}cn^{\prime}-\mathfrak{q}a^{\prime}n+\mathfrak{q}^{\prime}(bn^{\prime}-b^{\prime}n)&=q^{\prime\prime}\\
-\mathfrak{q}^{\prime\prime}cn^{\prime}-\mathfrak{q}^{\prime}c^{\prime}n-\mathfrak{q}(bn^{\prime}+b^{\prime}n)&=q^{\prime\prime\prime}
\end{aligned}
\]

Wenn $\mu=1$ gilt, sind diese Gleichungen nicht nötig; an ihrer Stelle kann man die Gleichungen (I) beibehalten, denen sie völlig entsprechen. Entwickelt man nun aus den Gleichungen II, IV die Werte von $Ann^{\prime},2Bnn^{\prime},Cnn^{\prime}$ (\textit{d.h.}, der Zahlen $q^{\prime}q^{\prime\prime}-qq^{\prime\prime\prime}$ usw.) und streicht die Glieder, die einander aufheben, so findet man, dass die Glieder jeder dieser Größen
\SourceLeaf{256}
Produkte aus ganzen Zahlen mit $nn^{\prime}$, mit $dn^{\prime}n^{\prime}$ oder mit $d^{\prime}nn$ sind und außerdem alle Glieder von $2Bnn^{\prime}$ den Faktor 2 enthalten. Daraus folgt (weil $dn^{\prime}n^{\prime}=d^{\prime}nn$ und daher $\frac{dn^{\prime}n^{\prime}}{nn^{\prime}}=\frac{d^{\prime}nn}{nn^{\prime}}=\sqrt{dd^{\prime}}$ ganze Zahlen sind), dass $A,B,C$ ganze Zahlen sind. \textit{Q. E. P.}

III. Setzt man aus den Gleichungen (II) die Werte von $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime}$ ein, so bestätigt man mithilfe der Gleichungen (III) und der Gleichung
\[
\mathfrak{P}q+\mathfrak{P}^{\prime}q^{\prime}+\mathfrak{P}^{\prime\prime}q^{\prime\prime}+\mathfrak{P}^{\prime\prime\prime}q^{\prime\prime\prime}=1
\]
leicht, dass
\[
\begin{aligned}
pq^{\prime}-qp^{\prime}&=an^{\prime},\\ pq^{\prime\prime\prime}-qp^{\prime\prime\prime}-p^{\prime}q^{\prime\prime}+q^{\prime}p^{\prime\prime}&=2bn^{\prime},\\p^{\prime\prime}q^{\prime\prime\prime}-q^{\prime\prime}p^{\prime\prime\prime}&=cn^{\prime}\\
pq^{\prime\prime}-qp^{\prime\prime}&=a^{\prime}n,\\ pq^{\prime\prime\prime}-qp^{\prime\prime\prime}+p^{\prime}q^{\prime\prime}-q^{\prime}p^{\prime\prime}&=2b^{\prime}n,\\p^{\prime}q^{\prime\prime\prime}-q^{\prime}p^{\prime\prime\prime}&=c^{\prime}n
\end{aligned}
\]
gilt. Diese Gleichungen sind mit den ersten sechs ($\Omega$) des vorigen Artikels identisch; die übrigen drei gelten bereits nach Voraussetzung. Also geht (\textit{am Ende desselben Artikels}) die Form $F$ in $ff^{\prime}$ durch die Substitution $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime}\,q^{\prime\prime\prime}$ über; ihre Determinante ist $=D$, also gleich dem größten gemeinsamen Teiler der Zahlen $dm^{\prime}m^{\prime},d^{\prime}mm$, weshalb nach dem vierten Schluss des vorigen Artikels $F$ aus $f,f^{\prime}$ zusammengesetzt ist. \textit{Q. E. S.} Schließlich sieht man leicht, dass $F$ aus $f,f^{\prime}$ \textit{so} zusammengesetzt ist, wie es verlangt war, weil die Vorzeichen der Größen $n,n^{\prime}$ schon von Anfang an richtig bestimmt wurden.

\clearpage
%% ---- begin sections/fifth_section_237_239.tex (inlined; the line after its last line continues the line that input it)
\Article{237}
\textsc{Satz.} \textit{Ist eine Form $F$ in das Produkt zweier Formen $f,f^{\prime}$ transformierbar und enthält die Form $f^{\prime}$ die Form $f^{\prime\prime}$, so ist $F$ auch in das Produkt der Formen $f,f^{\prime\prime}$ transformierbar.}

\textit{Beweis.} Wir behalten für die Formen $F,f,f^{\prime}$ alle Bezeichnungen aus Artikel 235 bei; die Form $f^{\prime\prime}$ sei $=(a^{\prime\prime},b^{\prime\prime},c^{\prime\prime})$, und $f^{\prime}$ gehe in $f^{\prime\prime}$ durch die Substitution $\alpha.\ \beta,\gamma,\delta$ über. Dann sieht man ohne Schwierigkeit, dass $F$ in $ff^{\prime\prime}$ übergeht, und zwar durch die Substitution
\[
\begin{array}{llll}
\alpha p+\gamma p^{\prime},&\beta p+\delta p^{\prime},&\alpha p^{\prime\prime}+\gamma p^{\prime\prime\prime},&\beta p^{\prime\prime}+\delta p^{\prime\prime\prime}\\
\alpha q+\gamma q^{\prime},&\beta q+\delta q^{\prime},&\alpha q^{\prime\prime}+\gamma q^{\prime\prime\prime},&\beta q^{\prime\prime}+\delta q^{\prime\prime\prime}
\end{array}
\qquad\text{\textit{Q. E. D.}}
\]

Setzen wir der Kürze wegen die Koeffizienten
\[
\begin{gathered}\alpha p+\gamma p^{\prime},\quad\beta p+\delta p^{\prime}\ \text{etc.}\\=\mathfrak{P},\mathfrak{P}^{\prime},\mathfrak{P}^{\prime\prime},\mathfrak{P}^{\prime\prime\prime};\quad\mathfrak{Q},\mathfrak{Q}^{\prime},\mathfrak{Q}^{\prime\prime},\mathfrak{Q}^{\prime\prime\prime}\end{gathered}
\]
\SourceLeaf{257}
und die Zahl $\alpha\delta-\beta\gamma=e$, so bestätigt man aus den Gleichungen $\Omega$ des Artikels 235 leicht, dass
\[
\begin{aligned}
\mathfrak{P}\mathfrak{Q}^{\prime}-\mathfrak{Q}\mathfrak{P}^{\prime}&=an^{\prime}e\\
\mathfrak{P}\mathfrak{Q}^{\prime\prime\prime}-\mathfrak{Q}\mathfrak{P}^{\prime\prime\prime}-\mathfrak{P}^{\prime}\mathfrak{Q}^{\prime\prime}+\mathfrak{Q}^{\prime}\mathfrak{P}^{\prime\prime}&=2bn^{\prime}e\\
\mathfrak{P}^{\prime\prime}\mathfrak{Q}^{\prime\prime\prime}-\mathfrak{Q}^{\prime\prime}\mathfrak{P}^{\prime\prime\prime}&=cn^{\prime}e\\
\mathfrak{P}\mathfrak{Q}^{\prime\prime}-\mathfrak{Q}\mathfrak{P}^{\prime\prime}&=\alpha\alpha a^{\prime}n+2\alpha\gamma b^{\prime}n+\gamma\gamma c^{\prime}n=a^{\prime\prime}n\\
\mathfrak{P}\mathfrak{Q}^{\prime\prime\prime}-\mathfrak{Q}\mathfrak{P}^{\prime\prime\prime}+\mathfrak{P}^{\prime}\mathfrak{Q}^{\prime\prime}-\mathfrak{Q}^{\prime}\mathfrak{P}^{\prime\prime}&=2b^{\prime\prime}n\\
\mathfrak{P}^{\prime}\mathfrak{Q}^{\prime\prime\prime}-\mathfrak{Q}^{\prime}\mathfrak{P}^{\prime\prime\prime}&=c^{\prime\prime}n\\
\mathfrak{Q}^{\prime}\mathfrak{Q}^{\prime\prime}-\mathfrak{Q}\mathfrak{Q}^{\prime\prime\prime}&=Ann^{\prime}e\\
\mathfrak{P}\mathfrak{Q}^{\prime\prime\prime}+\mathfrak{Q}\mathfrak{P}^{\prime\prime\prime}-\mathfrak{P}^{\prime}\mathfrak{Q}^{\prime\prime}-\mathfrak{Q}^{\prime}\mathfrak{P}^{\prime\prime}&=2Bnn^{\prime}e\\
\mathfrak{P}^{\prime}\mathfrak{P}^{\prime\prime}-\mathfrak{P}\mathfrak{P}^{\prime\prime\prime}&=Cnn^{\prime}e
\end{aligned}
\]
gilt. Bezeichnen wir nun die Determinante der Form $f^{\prime\prime}$ mit $d^{\prime\prime}$, so ist $e$ eine Quadratwurzel aus $\frac{d^{\prime\prime}}{d^{\prime}}$, und zwar positiv oder negativ, je nachdem, ob die Form $f^{\prime}$ die Form $f^{\prime\prime}$ eigentlich oder uneigentlich enthält. Also ist $n^{\prime}e$ eine Quadratwurzel aus $\frac{d^{\prime\prime}}{D}$; daraus sieht man, dass die neun vorstehenden Gleichungen den Gleichungen $\Omega$ des Artikels 235 völlig entsprechen und die Form $f$ bei der Transformation der Form $F$ in $ff^{\prime\prime}$ ebenso genommen wird wie bei der Transformation der Form $F$ in $ff^{\prime}$; die Form $f^{\prime\prime}$ wird dagegen bei der ersten Transformation entweder ebenso wie $f^{\prime}$ bei der zweiten oder entgegengesetzt genommen, je nachdem, ob $f^{\prime}$ die Form $f^{\prime\prime}$ eigentlich oder uneigentlich enthält.

\Needspace{8\baselineskip}
\Article{238}
\textsc{Satz.} \textit{Ist eine Form $F$ in einer Form $F^{\prime}$ enthalten und in das Produkt der Formen $f,f^{\prime}$ transformierbar, so ist auch die Form $F^{\prime}$ in dasselbe Produkt transformierbar.}

\textit{Beweis.} Behalten wir für die Formen $F,f,f^{\prime}$ dieselben Bezeichnungen wie oben bei und nehmen an, die Form $F^{\prime}$ gehe in $F$ durch die Substitution $\alpha,\beta,\gamma,\delta$ über, so sieht man leicht, dass $F^{\prime}$ durch die Substitution
\[
\begin{array}{llll}
\alpha p+\beta q,&\alpha p^{\prime}+\beta q^{\prime},&\alpha p^{\prime\prime}+\beta q^{\prime\prime},&\alpha p^{\prime\prime\prime}+\beta q^{\prime\prime\prime}\\
\gamma p+\delta q,&\gamma p^{\prime}+\delta q^{\prime},&\gamma p^{\prime\prime}+\delta q^{\prime\prime},&\gamma p^{\prime\prime\prime}+\delta q^{\prime\prime\prime}
\end{array}
\]
dasselbe wird wie $F$ durch die Substitution $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$, also $F^{\prime}$ durch jene Substitution in $ff^{\prime}$ übergeht. \textit{Q. E. D.}

Weiter bestätigt man durch eine ähnliche Rechnung wie im vorigen Artikel leicht, dass $F^{\prime}$ in $ff^{\prime}$ ebenso wie $F$ transformierbar ist, wenn $F^{\prime}$ die Form $F$ eigentlich enthält; ist dagegen $F$ uneigentlich in $F^{\prime}$ enthalten, so sind die Transformationen der Form $F$ in $ff^{\prime}$ und der Form $F^{\prime}$ in $ff^{\prime}$ bezüglich jeder der beiden Formen $f,f^{\prime}$ entgegengesetzt: nämlich
\SourceLeaf{258}
wird diejenige dieser Formen, die in eine Transformation direkt eingeht, in der anderen invers genommen.

Verbinden wir diesen Satz mit dem Satz des vorigen Artikels, so erhalten wir den folgenden allgemeineren: \textit{Ist eine Form $F$ in das Produkt $ff^{\prime}$ transformierbar und enthalten die Formen $f,f^{\prime}$ jeweils die Formen $g,g^{\prime}$, während die Form $F$ in der Form $G$ enthalten ist, so ist $G$ in das Produkt $gg^{\prime}$ transformierbar.} Denn nach dem Satz dieses Artikels ist $G$ in $ff^{\prime}$ transformierbar, danach nach dem Satz des vorigen Artikels in $fg^{\prime}$ und nach demselben Satz auch in $gg^{\prime}$. Weiter ist klar: Enthalten alle drei Formen $f,f^{\prime},G$ die Formen $g,g^{\prime},F$ eigentlich, so ist $G$ in $gg^{\prime}$ bezüglich der Formen $g,g^{\prime}$ ebenso transformierbar wie $F$ in $ff^{\prime}$ bezüglich der Formen $f,f^{\prime}$; dasselbe gilt, wenn alle drei Enthaltenseinsbeziehungen uneigentlich sind. Schließlich lässt sich ebenso leicht bestimmen, \textit{wie} $G$ in $gg^{\prime}$ transformierbar ist, wenn eine dieser Beziehungen von den beiden anderen verschieden ist.

Sind die Formen $F,f,f^{\prime}$ den Formen $G,g,g^{\prime}$ jeweils äquivalent, so haben diese dieselben Determinanten wie jene; und für die Formen $f,f^{\prime}$ sind die Zahlen $m,m^{\prime}$ dieselben wie für die Formen $g,g^{\prime}$ (Artikel 161). Daraus folgt nach dem vierten Schluss des Artikels 235 ohne Schwierigkeit, dass in diesem Fall $G$ aus $g,g^{\prime}$ \textit{zusammengesetzt} ist, wenn $F$ aus $f,f^{\prime}$ zusammengesetzt ist. Dabei geht die Form $g$ in die erste Komposition ebenso ein wie $f$ in die zweite, wenn $F$ der Form $G$ ebenso äquivalent ist wie $f$ der Form $g$, und umgekehrt; ebenso wird $g^{\prime}$ bei der ersten Komposition ebenso oder entgegengesetzt genommen wie $f^{\prime}$ bei der zweiten, je nachdem, ob die Äquivalenz der Formen $f^{\prime},g^{\prime}$ der Äquivalenz der Formen $F,G$ gleichartig oder verschiedenartig ist.

\Needspace{8\baselineskip}
\Article{239}
\textsc{Satz.} \textit{Ist eine Form $F$ aus den Formen $f,f^{\prime}$ zusammengesetzt, so enthält jede andere Form, die in das Produkt $ff^{\prime}$ ebenso wie $F$ transformierbar ist, die Form $F$ eigentlich.}

\textit{Beweis.} Behalten wir für $F,f,f^{\prime}$ alle Bezeichnungen aus Artikel 235 bei, so gelten die Gleichungen $\Omega$ auch hier. Nehmen wir an, die Form $F^{\prime}=(A^{\prime},B^{\prime},C^{\prime})$, deren Determinante $=D^{\prime}$ ist, gehe in das Produkt $ff^{\prime}$ durch die Substitution $\mathfrak{p},\mathfrak{p}^{\prime},\mathfrak{p}^{\prime\prime},\mathfrak{p}^{\prime\prime\prime};\ \mathfrak{q},\mathfrak{q}^{\prime},\mathfrak{q}^{\prime\prime},\mathfrak{q}^{\prime\prime\prime}$ über, und bezeichnen wir die Zahlen
\[
\begin{gathered}\mathfrak{p}\mathfrak{q}^{\prime}-\mathfrak{q}\mathfrak{p}^{\prime},\quad
\mathfrak{p}\mathfrak{q}^{\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime},\quad
\mathfrak{p}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime\prime}.\\
\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime}-\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime},\quad
\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime\prime},\quad
\mathfrak{p}^{\prime\prime}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}^{\prime\prime}\mathfrak{p}^{\prime\prime\prime}\end{gathered}
\]
der Reihe nach mit
\[
P^{\prime},Q^{\prime},R^{\prime},S^{\prime},T^{\prime},U^{\prime}
\]
\SourceLeaf{259}
Dann haben wir neun den Gleichungen $\Omega$ völlig entsprechende Gleichungen, nämlich
\[
\begin{gathered}
P^{\prime}=a\mathfrak{n}^{\prime},\quad R^{\prime}-S^{\prime}=2b\mathfrak{n}^{\prime},\quad U^{\prime}=c\mathfrak{n}^{\prime}\\
Q^{\prime}=a^{\prime}\mathfrak{n},\quad R^{\prime}+S^{\prime}=2b^{\prime}\mathfrak{n},\quad T^{\prime}=c^{\prime}\mathfrak{n}\\
\mathfrak{q}^{\prime}\mathfrak{q}^{\prime\prime}-\mathfrak{q}\mathfrak{q}^{\prime\prime\prime}=A^{\prime}\mathfrak{n}\mathfrak{n}^{\prime},\\
\mathfrak{p}\mathfrak{q}^{\prime\prime\prime}+\mathfrak{q}\mathfrak{p}^{\prime\prime\prime}-\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime}-\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime}=2B^{\prime}\mathfrak{n}\mathfrak{n}^{\prime},\\
\mathfrak{p}^{\prime}\mathfrak{p}^{\prime\prime}-\mathfrak{p}\mathfrak{p}^{\prime\prime\prime}=C^{\prime}\mathfrak{n}\mathfrak{n}^{\prime}
\end{gathered}
\]
die wir mit $\Omega^{\prime}$ bezeichnen. Die Größen $\mathfrak{n},\mathfrak{n}^{\prime}$ sind hier Quadratwurzeln aus $\frac{d}{D^{\prime}},\frac{d^{\prime}}{D^{\prime}}$, und zwar jeweils mit denselben Vorzeichen wie $n,n^{\prime}$; setzen wir also die positiv genommene Quadratwurzel aus $\frac{D}{D^{\prime}}$ (die eine ganze Zahl ist) $=k$, so ist $\mathfrak{n}=kn$, $\mathfrak{n}^{\prime}=kn^{\prime}$. Daraus und aus den ersten sechs Gleichungen in $\Omega$ und $\Omega^{\prime}$ folgt offenbar
\[
\begin{gathered}
P^{\prime}=kP,\quad Q^{\prime}=kQ,\quad R^{\prime}=kR\\
S^{\prime}=kS,\quad T^{\prime}=kT,\quad U^{\prime}=kU
\end{gathered}
\]
Also lassen sich nach dem Lemma aus Artikel 234 vier ganze Zahlen $\alpha,\beta,\gamma,\delta$ so bestimmen, dass
\[
\begin{aligned}
\alpha p+\beta q&=\mathfrak{p}.&\gamma p+\delta q&=\mathfrak{q}\\
\alpha p^{\prime}+\beta q^{\prime}&=\mathfrak{p}^{\prime},&\gamma p^{\prime}+\delta q^{\prime}&=\mathfrak{q}^{\prime}\ \text{etc.}
\end{aligned}
\]
und
\[
\alpha\delta-\beta\gamma=k
\]
gilt. Setzen wir diese Werte von $\mathfrak{p},\mathfrak{q},\mathfrak{p}^{\prime},\mathfrak{q}^{\prime}$ usw. in die letzten drei Gleichungen $\Omega^{\prime}$ ein, so bestätigt man mithilfe der Gleichungen $\mathfrak{n}=kn,\ \mathfrak{n}^{\prime}=kn^{\prime}$ und der letzten drei Gleichungen $\Omega$ leicht, dass
\[
\begin{aligned}
A^{\prime}\alpha\alpha+2B^{\prime}\alpha\gamma+C^{\prime}\gamma\gamma&=A\\
A^{\prime}\alpha\beta+B^{\prime}(\alpha\delta+\beta\gamma)+C^{\prime}\gamma\delta&=B\\
A^{\prime}\beta\beta+2B^{\prime}\beta\delta+C^{\prime}\delta\delta&=C
\end{aligned}
\]
gilt. Daher geht die Form $F^{\prime}$ durch die Substitution $\alpha,\beta,\gamma,\delta$ (die eigentlich ist, weil $\alpha\delta-\beta\gamma=k$ positiv ist) in $F$ über, \textit{d.h.}, sie enthält die Form $F$ eigentlich. \textit{Q. E. D.}

Ist also $F^{\prime}$ ebenfalls aus den Formen $f,f^{\prime}$ zusammengesetzt (ebenso wie $F$ aus ihnen), so haben die Formen $F,F^{\prime}$ dieselbe Determinante und sind damit eigentlich äquivalent. Allgemeiner: Ist eine Form $G$ aus den Formen $g,g^{\prime}$ ebenso zusammengesetzt wie
\SourceLeaf{260}
$F$ aus $f,f^{\prime}$, und sind die Formen $g,g^{\prime}$ den Formen $f,f^{\prime}$ jeweils eigentlich äquivalent, so sind die Formen $F,G$ eigentlich äquivalent.

Da der Fall, in dem beide zusammenzusetzenden Formen direkt in die Komposition eingehen, der einfachste ist und sich die übrigen leicht darauf zurückführen lassen, betrachten wir im Folgenden nur diesen. Wenn also eine Form einfach aus zwei anderen zusammengesetzt genannt wird, ist stets darunter zu verstehen, dass sie aus jeder der beiden eigentlich zusammengesetzt ist\HistoricalNote{*)}{Ebenso versteht man bei der Zusammensetzung von Verhältnissen (die eine große Ähnlichkeit mit der Komposition von Formen hat) gewöhnlich, dass die zusammenzusetzenden Verhältnisse direkt zu nehmen sind, wenn nicht das Gegenteil gesagt wird.}. Dieselbe Einschränkung gilt, wenn eine Form in das Produkt zweier anderer transformierbar genannt wird.

\clearpage
%% ---- begin sections/fifth_section_240_241.tex (inlined; the line after its last line continues the line that input it)
\Article{240}
\textsc{Satz.} \textit{Aus den Formen $f,f^{\prime}$ sei die Form $F$ zusammengesetzt; aus $F$ und $f^{\prime\prime}$ die Form $\mathfrak{F}$; aus $f,f^{\prime\prime}$ die Form $F^{\prime}$; aus $F^{\prime}$ und $f^{\prime}$ die Form $\mathfrak{F}^{\prime}$. Dann sind die Formen $\mathfrak{F},\mathfrak{F}^{\prime}$ eigentlich äquivalent.}

\textit{Beweis.} I. Es sei
\[
\begin{aligned}
f&=axx+2bxy+cyy\\
f^{\prime}&=a^{\prime}x^{\prime}x^{\prime}+2b^{\prime}x^{\prime}y^{\prime}+c^{\prime}y^{\prime}y^{\prime}\\
f^{\prime\prime}&=a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2b^{\prime\prime}x^{\prime\prime}y^{\prime\prime}+c^{\prime\prime}y^{\prime\prime}y^{\prime\prime}\\
F&=AXX+2BXY+CYY\\
F^{\prime}&=A^{\prime}X^{\prime}X^{\prime}+2B^{\prime}X^{\prime}Y^{\prime}+C^{\prime}Y^{\prime}Y^{\prime}\\
\mathfrak{F}&=\mathfrak{A}\mathfrak{X}\mathfrak{X}+2\mathfrak{B}\mathfrak{X}\mathfrak{Y}+\mathfrak{C}\mathfrak{Y}\mathfrak{Y}\\
\mathfrak{F}^{\prime}&=\mathfrak{A}^{\prime}\mathfrak{X}^{\prime}\mathfrak{X}^{\prime}+2\mathfrak{B}^{\prime}\mathfrak{X}^{\prime}\mathfrak{Y}^{\prime}+\mathfrak{C}^{\prime}\mathfrak{Y}^{\prime}\mathfrak{Y}^{\prime}
\end{aligned}
\]
Die Determinanten dieser sieben Formen seien jeweils $d,d^{\prime},d^{\prime\prime},D,D^{\prime},\mathfrak{D},\mathfrak{D}^{\prime}$, die alle dasselbe Vorzeichen haben und im Verhältnis von Quadraten zueinander stehen. Weiter sei $m$ der größte gemeinsame Teiler der Zahlen $a,2b,c$, und $m^{\prime},m^{\prime\prime},M$ sollen für die Formen $f^{\prime},f^{\prime\prime};F$ eine entsprechende Bedeutung haben. Dann ist nach dem vierten Schluss des Artikels 235 $D$ der größte gemeinsame Teiler der Zahlen $dm^{\prime}m^{\prime},d^{\prime}mm$, also $Dm^{\prime\prime}m^{\prime\prime}$ der größte gemeinsame Teiler der Zahlen $dm^{\prime}m^{\prime}m^{\prime\prime}m^{\prime\prime},d^{\prime}mmm^{\prime\prime}m^{\prime\prime}$; $M=mm^{\prime}$; $\mathfrak{D}$ ist der größte gemeinsame Teiler der Zahlen $Dm^{\prime\prime}m^{\prime\prime}$, $d^{\prime\prime}MM$, also der Zahlen $Dm^{\prime\prime}m^{\prime\prime},d^{\prime\prime}mmm^{\prime}m^{\prime}$. Daraus folgt, dass $\mathfrak{D}$ der größte gemeinsame Teiler der drei Zahlen $dm^{\prime}m^{\prime}m^{\prime\prime}m^{\prime\prime},d^{\prime}mmm^{\prime\prime}m^{\prime\prime},d^{\prime\prime}mmm^{\prime}m^{\prime}$ ist; ebenso ist aber $\mathfrak{D}^{\prime}$ der größte gemeinsame Teiler derselben drei Zahlen. Da $\mathfrak{D},\mathfrak{D}^{\prime}$ dasselbe Vorzeichen haben, ist also $\mathfrak{D}=\mathfrak{D}^{\prime}$, oder die Formen $\mathfrak{F},\mathfrak{F}^{\prime}$ haben dieselbe Determinante.

\SourceLeaf{261}
II. Nun gehe $F$ in $ff^{\prime}$ durch die Substitution
\[
\begin{aligned}
X&=pxx^{\prime}+p^{\prime}xy^{\prime}+p^{\prime\prime}yx^{\prime}+p^{\prime\prime\prime}yy^{\prime}\\
Y&=qxx^{\prime}+q^{\prime}xy^{\prime}+q^{\prime\prime}yx^{\prime}+q^{\prime\prime\prime}yy^{\prime}
\end{aligned}
\]
und $\mathfrak{F}$ in $Ff^{\prime\prime}$ durch die Substitution
\[
\begin{aligned}
\mathfrak{X}&=\mathfrak{p}Xx^{\prime\prime}+\mathfrak{p}^{\prime}Xy^{\prime\prime}+\mathfrak{p}^{\prime\prime}Yx^{\prime\prime}+\mathfrak{p}^{\prime\prime\prime}Yy^{\prime\prime}\\
\mathfrak{Y}&=\mathfrak{q}Xx^{\prime\prime}+\mathfrak{q}^{\prime}Xy^{\prime\prime}+\mathfrak{q}^{\prime\prime}Yx^{\prime\prime}+\mathfrak{q}^{\prime\prime\prime}Yy^{\prime\prime}
\end{aligned}
\]
über, und wir bezeichnen die positiven Quadratwurzeln aus $\frac{d}{D},\frac{d^{\prime}}{D},\frac{D}{\mathfrak{D}}.\ \frac{d^{\prime\prime}}{\mathfrak{D}}$ mit $n,n^{\prime},\mathfrak{N},\mathfrak{n}^{\prime\prime}$. Dann erhalten wir nach Artikel 235 achtzehn Gleichungen, von denen die eine Hälfte zur Transformation der Form $F$ in $ff^{\prime}$ gehört, die andere zur Transformation der Form $\mathfrak{F}$ in $Ff^{\prime\prime}$. Die erste ist $pq^{\prime}-qp^{\prime}=an^{\prime}$; nach ihrem Muster lassen sich die übrigen leicht bilden, die wir hier der Kürze wegen weglassen. Die Größen $n,n^{\prime},\mathfrak{N},\mathfrak{n}^{\prime\prime}$ sind zwar rational, aber nicht notwendig ganze Zahlen.

III. Setzt man die Werte von $X,Y$ in die Werte von $\mathfrak{X},\mathfrak{Y}$ ein, so ergibt sich eine Substitution der folgenden Art:
\[
\begin{aligned}
\mathfrak{X}={}&(1)xx^{\prime}x^{\prime\prime}+(2)xx^{\prime}y^{\prime\prime}+(3)xy^{\prime}x^{\prime\prime}+(4)xy^{\prime}y^{\prime\prime}\\
&+(5)yx^{\prime}x^{\prime\prime}+(6)yx^{\prime}y^{\prime\prime}+(7)yy^{\prime}x^{\prime\prime}+(8)yy^{\prime}y^{\prime\prime}\\
\mathfrak{Y}={}&(9)xx^{\prime}x^{\prime\prime}+(10)xx^{\prime}y^{\prime\prime}+(11)xy^{\prime}x^{\prime\prime}+(12)xy^{\prime}y^{\prime\prime}\\
&+(13)yx^{\prime}x^{\prime\prime}+(14)yx^{\prime}y^{\prime\prime}+(15)yy^{\prime}x^{\prime\prime}+(16)yy^{\prime}y^{\prime\prime}
\end{aligned}
\]
durch die $\mathfrak{F}$ offenbar in das Produkt $ff^{\prime}f^{\prime\prime}$ übergeht. Der Koeffizient $(1)$ ist $=p\mathfrak{p}+q\mathfrak{p}^{\prime\prime}$; die Werte der übrigen fünfzehn geben wir nicht an, da sie jeder ohne Schwierigkeit entwickeln kann. Bezeichnen wir die Zahl $(1)(10)-(2)(9)$ mit $(1,2)$, die Zahl $(1)(11)-(3)(9)$ mit $(1,3)$ und allgemein $(g)(8+h)-(h)(8+g)$ mit $(g,h)$, wobei $g,h$ verschiedene ganze Zahlen zwischen 1 und 16 sind und die größere $h$ ist\HistoricalNote{*)}{Die jetzige Bedeutung dieser Zeichen darf nicht mit der verwechselt werden, die sie in Artikel 234 hatten; denn die durch diese Zeichen \textit{hier} ausgedrückten Zahlen entsprechen genau denen, die in Artikel 234 mit den Zahlen multipliziert wurden, die \textit{dort} durch ähnliche Zeichen bezeichnet waren.}; auf diese Weise erhalten wir insgesamt achtundzwanzig Zeichen. Bezeichnen wir nun die positiven Quadratwurzeln aus $\frac{d}{\mathfrak{D}},\frac{d^{\prime}}{\mathfrak{D}}$ mit $\mathfrak{n},\mathfrak{n}^{\prime}$ (die $=n\mathfrak{N},n^{\prime}\mathfrak{N}$ sind), so ergeben sich die folgenden 28 Gleichungen:

\SourceLeaf{262}
\[
\begin{aligned}
(1,2)&=aa^{\prime}\mathfrak{n}^{\prime\prime}\\
(1,3)&=aa^{\prime\prime}\mathfrak{n}^{\prime}\\
(1,4)&=ab^{\prime}\mathfrak{n}^{\prime\prime}+ab^{\prime\prime}\mathfrak{n}^{\prime}\\
(1,5)&=a^{\prime}a^{\prime\prime}\mathfrak{n}\\
(1,6)&=a^{\prime}b\mathfrak{n}^{\prime\prime}+a^{\prime}b^{\prime\prime}\mathfrak{n}\\
(1,7)&=a^{\prime\prime}b\mathfrak{n}^{\prime}+a^{\prime\prime}b^{\prime}\mathfrak{n}\\
(1,8)&=bb^{\prime}\mathfrak{n}^{\prime\prime}+bb^{\prime\prime}\mathfrak{n}^{\prime}+b^{\prime}b^{\prime\prime}\mathfrak{n}+\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime},\\
(2,3)&=ab^{\prime\prime}\mathfrak{n}^{\prime}-ab^{\prime}\mathfrak{n}^{\prime\prime}\\
(2,4)&=ac^{\prime\prime}\mathfrak{n}^{\prime}\\
(2,5)&=a^{\prime}b^{\prime\prime}\mathfrak{n}-a^{\prime}b\mathfrak{n}^{\prime\prime}\\
(2,6)&=a^{\prime}c^{\prime\prime}\mathfrak{n}\\
(2,7)&=bb^{\prime\prime}\mathfrak{n}^{\prime}+b^{\prime}b^{\prime\prime}\mathfrak{n}-bb^{\prime}\mathfrak{n}^{\prime\prime}-\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime},\\
(2,8)&=bc^{\prime\prime}\mathfrak{n}^{\prime}+b^{\prime}c^{\prime\prime}\mathfrak{n}\\
(3,4)&=ac^{\prime}\mathfrak{n}^{\prime\prime}
\end{aligned}
\]
\[
\begin{aligned}
(3,5)&=a^{\prime\prime}b^{\prime}\mathfrak{n}-a^{\prime\prime}b\mathfrak{n}^{\prime}\\
(3,6)&=bb^{\prime}\mathfrak{n}^{\prime\prime}+b^{\prime}b^{\prime\prime}\mathfrak{n}-bb^{\prime\prime}\mathfrak{n}^{\prime}-\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\\
(3,7)&=a^{\prime\prime}c^{\prime}\mathfrak{n}\\
(3,8)&=bc^{\prime}\mathfrak{n}^{\prime\prime}+b^{\prime\prime}c\mathfrak{n}\\
(4,5)&=b^{\prime}b^{\prime\prime}\mathfrak{n}-bb^{\prime}\mathfrak{n}^{\prime\prime}-bb^{\prime\prime}\mathfrak{n}^{\prime}+\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\\
(4,6)&=b^{\prime}c^{\prime\prime}\mathfrak{n}-bc^{\prime\prime}\mathfrak{n}^{\prime}\\
(4,7)&=b^{\prime\prime}c^{\prime}\mathfrak{n}-bc^{\prime}\mathfrak{n}^{\prime\prime}\\
(4,8)&=c^{\prime}c^{\prime\prime}\mathfrak{n}\\
(5,6)&=ca^{\prime}\mathfrak{n}^{\prime\prime}\\
(5,7)&=ca^{\prime\prime}\mathfrak{n}^{\prime}\\
(5,8)&=b^{\prime}c\mathfrak{n}^{\prime\prime}+b^{\prime\prime}c\mathfrak{n}^{\prime}\\
(6,7)&=b^{\prime\prime}c\mathfrak{n}^{\prime}-b^{\prime}c\mathfrak{n}^{\prime\prime}\\
(6,8)&=cc^{\prime\prime}\mathfrak{n}^{\prime}\\
(7,8)&=cc^{\prime}\mathfrak{n}^{\prime\prime}
\end{aligned}
\]
die wir mit $\Phi$ bezeichnen werden, und neun weitere:
\[
\begin{aligned}
(10)(11)-(9)(12)&=a\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{A}\\
(1)(12)-(2)(11)-(3)(10)+(4)(9)&=2a\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{B}\\
(2)(3)-(1)(4)&=a\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{C}\\
-(9)(16)+(10)(15)+(11)(14)-(12)(13)&=2b\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{A}\\
\begin{gathered}
(1)(16)-(2)(15)-(3)(14)+(4)(13)\{\\
+(5)(12)-(6)(11)-(7)(10)+(8)(9)\}
\end{gathered}&=4b\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{B}\\
-(1)(8)+(2)(7)+(3)(6)-(4)(5)&=2b\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{C}\\
(14)(15)-(13)(16)&=c\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{A}\\
(5)(16)-(6)(15)-(7)(14)+(8)(13)&=2c\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{B}\\
(6)(7)-(5)(8)&=c\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{C}
\end{aligned}
\]
die wir mit $\Psi$ bezeichnen\HistoricalNote{*)}{Man beachte, dass sich 18 weitere, diesen $\Psi$ ähnliche Gleichungen herleiten lassen, bei denen rechts anstelle der Faktoren $a$, $2b$, $c$ die Faktoren $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$; $a^{\prime\prime}$, $2b^{\prime\prime}$, $c^{\prime\prime}$ stehen. Da wir sie für unseren Zweck nicht brauchen, lassen wir sie weg.}.

IV. Die Entstehung aller dieser 37 Gleichungen herzuleiten, wäre zu lang. Es genügt, einige zu bestätigen, nach deren Muster sich die übrigen ohne große Schwierigkeit beweisen lassen.

\leavevmode\SourceLeaf{263}
1) Es ist
\[
\begin{aligned}
(1,2)&=(1)(10)-(2)(9)\\
&=(\mathfrak{p}\mathfrak{q}^{\prime}-\mathfrak{q}\mathfrak{p}^{\prime})pp\\&\quad+(\mathfrak{p}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime\prime}-\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime}+\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime})pq\\&\quad+(\mathfrak{p}^{\prime\prime}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}^{\prime\prime}\mathfrak{p}^{\prime\prime\prime})qq\\
&=\mathfrak{n}^{\prime\prime}(App+2Bpq+Cqq)=\mathfrak{n}^{\prime\prime}aa^{\prime}
\end{aligned}
\]
die erste Gleichung.

2) Es ergibt sich
\[
\begin{aligned}(1,3)&=(1)(11)-(3)(9)\\&=(\mathfrak{p}\mathfrak{q}^{\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime})(pq^{\prime}-qp^{\prime})\\&=a^{\prime\prime}\mathfrak{N}an^{\prime}=aa^{\prime\prime}\mathfrak{n}^{\prime}\end{aligned}
\]
die zweite Gleichung.

3) Es ist
\[
\begin{aligned}
(1,8)&=(1)(16)-(8)(9)\\
&=(\mathfrak{p}\mathfrak{q}^{\prime}-\mathfrak{q}\mathfrak{p}^{\prime})pp^{\prime\prime\prime}\\&\quad+(\mathfrak{p}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}\mathfrak{p}^{\prime\prime\prime})pq^{\prime\prime\prime}\\&\quad-(\mathfrak{p}^{\prime}\mathfrak{q}^{\prime\prime}-\mathfrak{q}^{\prime}\mathfrak{p}^{\prime\prime})qp^{\prime\prime\prime}\\&\quad+(\mathfrak{p}^{\prime\prime}\mathfrak{q}^{\prime\prime\prime}-\mathfrak{q}^{\prime\prime}\mathfrak{p}^{\prime\prime\prime})qq^{\prime\prime\prime}\\
&=\mathfrak{n}^{\prime\prime}(App^{\prime\prime\prime}+B(pq^{\prime\prime\prime}+qp^{\prime\prime\prime})+Cqq^{\prime\prime\prime})\\&\quad+b^{\prime\prime}\mathfrak{N}(pq^{\prime\prime\prime}-qp^{\prime\prime\prime})\\
&=\mathfrak{n}^{\prime\prime}(bb^{\prime}+\surd dd^{\prime})+b^{\prime\prime}\mathfrak{N}(b^{\prime}n+bn^{\prime})\text{\textsuperscript{*)}}\\
&=\mathfrak{n}^{\prime\prime}bb^{\prime}+\mathfrak{n}^{\prime}bb^{\prime\prime}+\mathfrak{n}b^{\prime}b^{\prime\prime}+\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}
\end{aligned}
\]
\HistoricalDisplayNote{*)}{Das folgt aus Gleichung 10 des Artikels 235 und dem Folgenden. Die Wurzelgröße $\surd dd^{\prime}$ wird $=Dnn^{\prime}=\mathfrak{D}nn^{\prime}\mathfrak{N}\mathfrak{N}=\mathfrak{D}\mathfrak{n}\mathfrak{n}^{\prime}$.}
die achte Gleichung in $\Phi$. Die übrigen Gleichungen überlassen wir den Lesern zur Bestätigung.

V. Aus den Gleichungen $\Phi$ folgt auf die folgende Weise, dass die achtundzwanzig Zahlen $(1,2)$, $(1,3)$ usw. keinen gemeinsamen Teiler haben. Zuerst betrachten wir die siebenundzwanzig Produkte aus je drei Faktoren, deren erster entweder $\mathfrak{n}$, deren zweiter eine der Zahlen $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$ und deren dritter eine der Zahlen $a^{\prime\prime}$, $2b^{\prime\prime}$, $c^{\prime\prime}$ ist; oder deren erster $\mathfrak{n}^{\prime}$, deren zweiter eine der Zahlen $a$, $2b$, $c$ und deren dritter eine der Zahlen $a^{\prime\prime}$, $2b^{\prime\prime}$, $c^{\prime\prime}$ ist; oder schließlich deren erster $\mathfrak{n}^{\prime\prime}$, deren zweiter eine der Zahlen $a$, $2b$, $c$ und deren dritter eine der Zahlen $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$ ist---jedes dieser siebenundzwanzig Produkte ist nach den Gleichungen $\Phi$ entweder einer der achtundzwanzig Zahlen $(1,2)$, $(1,3)$ usw. oder der Summe oder Differenz mehrerer davon gleich (\textit{zum Beispiel} $\mathfrak{n}a^{\prime}a^{\prime\prime}=(1,5)$, $2\mathfrak{n}a^{\prime}b^{\prime\prime}=(1,6)+(2,5)$, $4\mathfrak{n}b^{\prime}b^{\prime\prime}=(1,8)+(2,7)+(3,6)+(4,5)$ und ebenso bei den übrigen). Hätten diese Zahlen also einen gemeinsamen Teiler, so müsste dieser auch alle jene Produkte teilen. Daraus folgt mithilfe des Artikels 40 und nach der schon öfter benutzten Methode leicht, dass derselbe Teiler auch die Zahlen $\mathfrak{n}m^{\prime}m^{\prime\prime}$, $\mathfrak{n}^{\prime}mm^{\prime\prime}$, $\mathfrak{n}^{\prime\prime}mm^{\prime}$ teilen müsste, also deren
\SourceLeaf{264}
Quadrate, nämlich $\frac{dm^{\prime}m^{\prime}m^{\prime\prime}m^{\prime\prime}}{\mathfrak{D}}$, $\frac{d^{\prime}mmm^{\prime\prime}m^{\prime\prime}}{\mathfrak{D}}$, $\frac{d^{\prime\prime}mmm^{\prime}m^{\prime}}{\mathfrak{D}}$, durch sein Quadrat teilbar wären, \textit{was widersinnig ist}, weil nach I der größte gemeinsame Teiler der drei Zähler $\mathfrak{D}$ ist und somit die Quadrate selbst keinen gemeinsamen Teiler haben können.

VI. Das alles betrifft die Transformation der Form $\mathfrak{F}$ in $ff^{\prime}f^{\prime\prime}$ und wurde aus den Transformationen der Form $F$ in $ff^{\prime}$ und der Form $\mathfrak{F}$ in $Ff^{\prime\prime}$ hergeleitet. Ganz ebenso ergibt sich aber aus den Transformationen der Form $F^{\prime}$ in $ff^{\prime\prime}$ und der Form $\mathfrak{F}^{\prime}$ in $F^{\prime}f^{\prime}$ eine Transformation der Form $\mathfrak{F}^{\prime}$ in $ff^{\prime}f^{\prime\prime}$ der folgenden Art:
\[
\begin{aligned}
\mathfrak{X}^{\prime}&=(1)^{\prime}xx^{\prime}x^{\prime\prime}+(2)^{\prime}xx^{\prime}y^{\prime\prime}+(3)^{\prime}xy^{\prime}x^{\prime\prime}+\text{etc.}\\
\mathfrak{Y}^{\prime}&=(9)^{\prime}xx^{\prime}x^{\prime\prime}+(10)^{\prime}xx^{\prime}y^{\prime\prime}+(11)^{\prime}xy^{\prime}x^{\prime\prime}+\text{etc.}
\end{aligned}
\]
(wobei wir alle Koeffizienten wie bei der Transformation der Form $\mathfrak{F}$ in $ff^{\prime}f^{\prime\prime}$ bezeichnen und zur Unterscheidung jedem einen Strich anfügen). Daraus folgen wie zuvor 28 den Gleichungen $\Phi$ entsprechende Gleichungen, die wir mit $\Phi^{\prime}$ bezeichnen, und neun weitere, den Gleichungen $\Psi$ entsprechende, die wir mit $\Psi^{\prime}$ bezeichnen. Bezeichnen wir nämlich
\[
(1)^{\prime}(10)^{\prime}-(2)^{\prime}(9)^{\prime}\text{ mit }(1,2)^{\prime},\quad
(1)^{\prime}(11)^{\prime}-(3)^{\prime}(9)^{\prime}\text{ mit }(1,3)^{\prime}
\]
so sind die Gleichungen $\Phi^{\prime}$
\[
(1,2)^{\prime}=aa^{\prime}\mathfrak{n}^{\prime\prime},\quad (1,3)^{\prime}=aa^{\prime\prime}\mathfrak{n}^{\prime},\quad\text{etc.}
\]
und die Gleichungen $\Psi^{\prime}$
\[
(10)^{\prime}(11)^{\prime}-(9)^{\prime}(12)^{\prime}=a\mathfrak{n}^{\prime}\mathfrak{n}^{\prime\prime}\mathfrak{A}^{\prime},\quad\text{etc.}
\]
(Die ausführlichere Entwicklung überlassen wir der Kürze wegen den Lesern; Kenner werden übrigens finden, dass eine neue Rechnung nicht einmal nötig ist, sondern sich die erste Analyse durch Analogie leicht hierher übertragen lässt.) Danach folgt aus $\Phi$ und $\Phi^{\prime}$ sofort
\[
(1,2)=(1,2)^{\prime},\quad (1,3)=(1,3)^{\prime},\quad (1,4)=(1,4)^{\prime},\quad (2,3)=(2,3)^{\prime},\quad\text{etc.}
\]
Daraus und weil alle $(1,2)$, $(1,3)$, $(2,3)$ usw. nach V keinen gemeinsamen Teiler haben, folgt mithilfe des Lemmas aus Artikel 234, dass sich vier ganze Zahlen $\alpha$, $\beta$, $\gamma$, $\delta$ so bestimmen lassen, dass
\[
\begin{aligned}
\alpha(1)^{\prime}+\beta(9)^{\prime}&=(1),\\\alpha(2)^{\prime}+\beta(10)^{\prime}&=(2),\\\alpha(3)^{\prime}+\beta(11)^{\prime}&=(3),\quad\text{etc.}\\
\gamma(1)^{\prime}+\delta(9)^{\prime}&=(9),\\\gamma(2)^{\prime}+\delta(10)^{\prime}&=(10),\\\gamma(3)^{\prime}+\delta(11)^{\prime}&=(11),\quad\text{etc.}
\end{aligned}
\]
und $\alpha\delta-\beta\gamma=1$ gilt.

\SourceLeaf{265}
VII. Daraus bestätigt man leicht, indem man aus den ersten drei Gleichungen $\Psi$ die Werte von $a\mathfrak{A}$, $a\mathfrak{B}$, $a\mathfrak{C}$ und aus den ersten drei Gleichungen $\Psi^{\prime}$ die Werte von $a\mathfrak{A}^{\prime}$, $a\mathfrak{B}^{\prime}$, $a\mathfrak{C}^{\prime}$ einsetzt, dass
\[
\begin{aligned}
a(\mathfrak{A}\alpha\alpha+2\mathfrak{B}\alpha\gamma+\mathfrak{C}\gamma\gamma)&=a\mathfrak{A}^{\prime}\\
a(\mathfrak{A}\alpha\beta+\mathfrak{B}(\alpha\delta+\beta\gamma)+\mathfrak{C}\gamma\delta)&=a\mathfrak{B}^{\prime}\\
a(\mathfrak{A}\beta\beta+2\mathfrak{B}\beta\delta+\mathfrak{C}\delta\delta)&=a\mathfrak{C}^{\prime}
\end{aligned}
\]
gilt. Wenn nicht $a=0$ ist, folgt offenbar, dass die Form $\mathfrak{F}$ in $\mathfrak{F}^{\prime}$ durch die eigentliche Substitution $\alpha$, $\beta$, $\gamma$, $\delta$ übergeht. --- Nimmt man aber anstelle der ersten drei Gleichungen in $\Psi$ und $\Psi^{\prime}$ die nächsten drei, so bestätigt man leicht drei den eben angegebenen völlig entsprechende Gleichungen, in denen anstelle des Faktors $a$ überall $b$ steht. Daraus sieht man, dass derselbe Schluss weiterhin gilt, sofern nicht $b=0$ ist. Nimmt man schließlich die letzten drei Gleichungen $\Psi$, $\Psi^{\prime}$, so findet man ebenso, dass der Schluss gilt, wenn nicht $c=0$ ist. Da aber sicher nicht alle $a$, $b$, $c$ zugleich $=0$ sein können, geht notwendig die Form $\mathfrak{F}$ durch die Substitution $\alpha$, $\beta$, $\gamma$, $\delta$ in $\mathfrak{F}^{\prime}$ über und ist ihr damit eigentlich äquivalent. \textit{Q. E. D.}

\Needspace{8\baselineskip}
\Article{241}
Eine Form wie $\mathfrak{F}$ oder $\mathfrak{F}^{\prime}$, die entsteht, indem eine von drei gegebenen Formen mit der aus den beiden übrigen zusammengesetzten Form zusammengesetzt wird, nennen wir \textit{aus diesen drei Formen zusammengesetzt}. Nach dem vorigen Artikel kommt es dabei nicht darauf an, in welcher Reihenfolge die drei Formen zusammengesetzt werden. Ebenso: Sind beliebig viele Formen $f$, $f^{\prime}$, $f^{\prime\prime}$, $f^{\prime\prime\prime}$ usw. gegeben (deren Determinanten im Verhältnis von Quadraten zueinander stehen müssen), und setzt man die Form $f$ mit $f^{\prime}$, die resultierende mit $f^{\prime\prime}$, die daraus entstehende mit $f^{\prime\prime\prime}$ usw. zusammen, so heißt die am Ende dieser Operation entstehende Form \textit{aus allen Formen} $f$, $f^{\prime}$, $f^{\prime\prime}$, $f^{\prime\prime\prime}$ usw. zusammengesetzt. Man beweist leicht, dass auch hier die Reihenfolge beliebig ist; \textit{d.h.}, in welcher Reihenfolge man die Formen auch zusammensetzt, die daraus entstehenden Formen sind stets eigentlich äquivalent. --- Weiter ist offenbar: Sind den Formen $f$, $f^{\prime}$, $f^{\prime\prime}$ usw. jeweils die Formen $g$, $g^{\prime}$, $g^{\prime\prime}$ usw. eigentlich äquivalent, so ist die aus diesen zusammengesetzte Form der aus jenen zusammengesetzten Form eigentlich äquivalent.

\clearpage
%% ---- begin sections/fifth_section_242_243.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{266}
\Needspace{8\baselineskip}
\Article{242}
Die vorigen Sätze erfassen die Komposition der Formen in ihrer vollen Allgemeinheit. Wir gehen nun zu besonderen Anwendungen über, durch die wir ihre Reihenfolge nicht unterbrechen wollten. Zuerst greifen wir das Problem des Artikels 236 wieder auf und schränken es durch die folgenden Bedingungen ein: \textit{erstens}, die zusammenzusetzenden Formen haben dieselbe Determinante, also $d=d^{\prime}$; \textit{zweitens}, $m$. $m^{\prime}$ sind teilerfremd; \textit{drittens}, die gesuchte Form ist aus jeder der beiden Formen $f$, $f^{\prime}$ direkt zusammengesetzt. Dann sind auch $mm$, $m^{\prime}m^{\prime}$ teilerfremd; somit wird der größte gemeinsame Teiler von $dm^{\prime}m^{\prime}$, $d^{\prime}mm$, \textit{das heißt,}\ $D$, $=d=d^{\prime}$, und $n=n^{\prime}=1$. Die vier Größen $\mathfrak{Q}$, $\mathfrak{Q}^{\prime}$, $\mathfrak{Q}^{\prime\prime}$, $\mathfrak{Q}^{\prime\prime\prime}$, die beliebig gewählt werden können, setzen wir jeweils gleich $=-1$, $0$, $0$, $0$. Das ist stets erlaubt, außer in dem einzigen Fall, dass $a$, $a^{\prime}$, $b+b^{\prime}$ zugleich $=0$ sind, den wir deshalb hier beiseitelassen. Dieser Fall kann offenbar nur bei Formen auftreten, deren Determinante ein positives Quadrat ist. Dann wird $\mu$ offenbar zum größten gemeinsamen Teiler von $a$, $a^{\prime}$, $b+b^{\prime}$; die Zahlen $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ müssen so gewählt werden, dass
\[
\mathfrak{P}^{\prime}a+\mathfrak{P}^{\prime\prime}a^{\prime}+\mathfrak{P}^{\prime\prime\prime}(b+b^{\prime})=\mu
\]
während $\mathfrak{P}$ selbst völlig beliebig ist. Setzt man an der angeführten Stelle für $p$, $q$, $p^{\prime}$, $q^{\prime}$ usw. ihre Werte ein, so ergibt sich
\[
\begin{gathered}A=\frac{aa^{\prime}}{\mu\mu},\\ B=\frac{1}{\mu}(\mathfrak{P}aa^{\prime}+\mathfrak{P}^{\prime}ab^{\prime}+\mathfrak{P}^{\prime\prime}a^{\prime}b+\mathfrak{P}^{\prime\prime\prime}(bb^{\prime}+D))\end{gathered}
\]
und $C$ kann durch die Gleichung $AC=BB-D$ bestimmt werden, sofern nicht $a$ null ist und zugleich $a^{\prime}=0$ gilt.

Bei dieser Lösung hängt also der Wert von $A$ nicht von den Werten der Zahlen $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ ab (die auf unendlich viele verschiedene Arten bestimmt werden können). Dagegen nimmt $B$ andere Werte an, wenn man diesen Zahlen andere Werte gibt, und es lohnt sich zu untersuchen, wie alle Werte von $B$ miteinander zusammenhängen. Dazu bemerken wir:

I. Wie auch $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ bestimmt werden, die daraus entstehenden Werte von $B$ sind sämtlich modulo $A$ kongruent. Wir nehmen Folgendes an. Die Festsetzung
\[
\begin{gathered}\mathfrak{P}=\mathfrak{p},\\ \mathfrak{P}^{\prime}=\mathfrak{p}^{\prime},\\ \mathfrak{P}^{\prime\prime}=\mathfrak{p}^{\prime\prime},\\ \mathfrak{P}^{\prime\prime\prime}=\mathfrak{p}^{\prime\prime\prime},\\\text{ergibt } B=\mathfrak{B}\end{gathered}
\]
und die Festsetzung
\[
\begin{gathered}\mathfrak{P}=\mathfrak{p}+\mathfrak{d},\\ \mathfrak{P}^{\prime}=\mathfrak{p}^{\prime}+\mathfrak{d}^{\prime},\\ \mathfrak{P}^{\prime\prime}=\mathfrak{p}^{\prime\prime}+\mathfrak{d}^{\prime\prime}.\\ \mathfrak{P}^{\prime\prime\prime}=\mathfrak{p}^{\prime\prime\prime}+\mathfrak{d}^{\prime\prime\prime},\\\text{ergibt } B=\mathfrak{B}+\mathfrak{D}\end{gathered}
\]
\SourceLeaf{267}
Dann gilt also
\[
\begin{gathered}a\mathfrak{d}^{\prime}+a^{\prime}\mathfrak{d}^{\prime\prime}+(b+b^{\prime})\mathfrak{d}^{\prime\prime\prime}=0,\\
aa^{\prime}\mathfrak{d}+ab^{\prime}\mathfrak{d}^{\prime}+a^{\prime}b\mathfrak{d}^{\prime\prime}+(bb^{\prime}+D)\mathfrak{d}^{\prime\prime\prime}=\mu\mathfrak{D}\end{gathered}
\]
Multipliziert man die erste Seite der letzteren Gleichung mit $a\mathfrak{p}^{\prime}+a^{\prime}\mathfrak{p}^{\prime\prime}+(b+b^{\prime})\mathfrak{p}^{\prime\prime\prime}$, die zweite mit $\mu$, und zieht man vom ersten Produkt die Größe
\[
(ab^{\prime}\mathfrak{p}^{\prime}+a^{\prime}b\mathfrak{p}^{\prime\prime}+(bb^{\prime}+D)\mathfrak{p}^{\prime\prime\prime})(a\mathfrak{d}^{\prime}+a^{\prime}\mathfrak{d}^{\prime\prime}+(b+b^{\prime})\mathfrak{d}^{\prime\prime\prime})
\]
ab, die wegen der ersten Gleichung offenbar $=0$ ist, so erhält man nach dem Ausmultiplizieren und Wegheben der sich aufhebenden Glieder
\[
\begin{aligned}aa^{\prime}(&\mu\mathfrak{d}\\&+((b^{\prime}-b)\mathfrak{p}^{\prime\prime}+c^{\prime}\mathfrak{p}^{\prime\prime\prime})\mathfrak{d}^{\prime}\\&+((b-b^{\prime})\mathfrak{p}^{\prime}+c\mathfrak{p}^{\prime\prime\prime})\mathfrak{d}^{\prime\prime}\\&-(c^{\prime}\mathfrak{p}^{\prime}+c\mathfrak{p}^{\prime\prime})\mathfrak{d}^{\prime\prime\prime})=\mu\mu\mathfrak{D}\end{aligned}
\]
Damit ist offenbar $\mu\mu\mathfrak{D}$ durch $aa^{\prime}$, oder $\mathfrak{D}$ durch $\frac{aa^{\prime}}{\mu\mu}$, \textit{das heißt,}\ durch $A$ teilbar, und
\[
\mathfrak{B}\equiv\mathfrak{B}+\mathfrak{D}\ (\mathrm{mod.}\ A)
\]

II. Wenn die Werte $\mathfrak{p}$, $\mathfrak{p}^{\prime}$, $\mathfrak{p}^{\prime\prime}$ $\mathfrak{p}^{\prime\prime\prime}$ der Zahlen $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ den Wert $B=\mathfrak{B}$ ergeben, so lassen sich andere Werte dieser Zahlen finden, durch die $B$ jeden vorgegebenen, zu $\mathfrak{B}$ modulo $A$ kongruenten Wert erhält, etwa $\mathfrak{B}+kA$. Zuerst bemerken wir, dass die vier Zahlen $\mu$, $c$, $c^{\prime}$, $b-b^{\prime}$ keinen gemeinsamen Teiler haben können. Denn hätten sie einen, so würde er die sechs Zahlen $a$, $a^{\prime}$, $b+b^{\prime}$, $c$, $c^{\prime}$, $b-b^{\prime}$ teilen, also sowohl $a$, $2b$, $c$ als auch $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$ und deshalb auch $m$, $m^{\prime}$, die nach Voraussetzung teilerfremd sind. Somit lassen sich vier ganze Zahlen $h$, $h^{\prime}$, $h^{\prime\prime}$, $h^{\prime\prime\prime}$ so angeben, dass
\[
h\mu+h^{\prime}c+h^{\prime\prime}c^{\prime}+h^{\prime\prime\prime}(b-b^{\prime})=1
\]
Setzt man dann
\[
\begin{aligned}
kh&=\mathfrak{d},\\k(h^{\prime\prime}(b+b^{\prime})-h^{\prime\prime\prime}a^{\prime})&=\mu\mathfrak{d}^{\prime}\\
k(h^{\prime}(b+b^{\prime})+h^{\prime\prime\prime}a)&=\mu\mathfrak{d}^{\prime\prime},\\-k(h^{\prime}a^{\prime}+h^{\prime\prime}a)&=\mu\mathfrak{d}^{\prime\prime\prime}
\end{aligned}
\]
so sind $\mathfrak{d}$, $\mathfrak{d}^{\prime}$, $\mathfrak{d}^{\prime\prime}$, $\mathfrak{d}^{\prime\prime\prime}$ offenbar ganzzahlig. Ferner bestätigt man leicht, dass
\[
a\mathfrak{d}^{\prime}+a^{\prime}\mathfrak{d}^{\prime\prime}+(b+b^{\prime})\mathfrak{d}^{\prime\prime\prime}=0
\]
\[
\begin{aligned}aa^{\prime}\mathfrak{d}+ab^{\prime}\mathfrak{d}^{\prime}+a^{\prime}b\mathfrak{d}^{\prime\prime}+(bb^{\prime}+D)\mathfrak{d}^{\prime\prime\prime}\\&=\frac{aa^{\prime}k}{\mu}(\mu h+ch^{\prime}+c^{\prime}h^{\prime\prime}+(b-b^{\prime})h^{\prime\prime\prime})\\&=\mu kA\end{aligned}
\]
Aus der ersten Gleichung folgt, dass auch $\mathfrak{p}+\mathfrak{d}$, $\mathfrak{p}^{\prime}+\mathfrak{d}^{\prime}$, $\mathfrak{p}^{\prime\prime}+\mathfrak{d}^{\prime\prime}$, $\mathfrak{p}^{\prime\prime\prime}+\mathfrak{d}^{\prime\prime\prime}$ Werte der Zahlen $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ sind; aus der zweiten, dass diese Werte $B=\mathfrak{B}+kA$ ergeben. \textit{Q. E. D.} ---
\SourceLeaf{268}
Daraus ist klar, dass $B$ stets so bestimmt werden kann, dass es einschließlich der Grenzen zwischen $0$ und $A-1$ liegt, wenn $A$ positiv ist, oder zwischen $0$ und $-A-1$, wenn $A$ negativ ist.

\Needspace{8\baselineskip}
\Article{243}
Aus den Gleichungen
\[
\begin{gathered}\mathfrak{P}^{\prime}a+\mathfrak{P}^{\prime\prime}a^{\prime}+\mathfrak{P}^{\prime\prime\prime}(b+b^{\prime})=\mu,\\
B=\frac{1}{\mu}(\mathfrak{P}aa^{\prime}+\mathfrak{P}^{\prime}ab^{\prime}+\mathfrak{P}^{\prime\prime}a^{\prime}b+\mathfrak{P}^{\prime\prime\prime}(bb^{\prime}+D))\end{gathered}
\]
folgt
\[
\begin{aligned}B&=b+\frac{a}{\mu}(\mathfrak{P}a^{\prime}+\mathfrak{P}^{\prime}(b^{\prime}-b)-\mathfrak{P}^{\prime\prime\prime}c)\\&=b^{\prime}+\frac{a^{\prime}}{\mu}(\mathfrak{P}a+\mathfrak{P}^{\prime\prime}(b-b^{\prime})-\mathfrak{P}^{\prime\prime\prime}c^{\prime})\end{aligned}
\]
also
\[
B\equiv b\ (\mathrm{mod.}\ \tfrac{a}{\mu})\quad\text{und}\quad B\equiv b^{\prime}\ (\mathrm{mod.}\ \tfrac{a^{\prime}}{\mu})
\]
Sind $\frac{a}{\mu}$, $\frac{a^{\prime}}{\mu}$ teilerfremd, so liegt zwischen $0$ und $A-1$ (oder zwischen $0$ und $-A-1$, wenn $A$ negativ ist) nur eine einzige Zahl, die modulo $\frac{a}{\mu}$ $\equiv b$ und $\equiv b^{\prime}$ modulo $\frac{a^{\prime}}{\mu}$ ist. Setzt man diese Zahl $=B$ und $\frac{BB-D}{A}=C$, so ist offenbar $(A,B,C)$ aus den Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ zusammengesetzt. In diesem Fall braucht man also zur Bestimmung der zusammengesetzten Form die Zahlen $\mathfrak{P}$, $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ nicht mehr zu berücksichtigen\HistoricalNote{*)}{Das erreicht man stets mithilfe der Kongruenzen
\[
\frac{aB}{\mu}\equiv\frac{ab^{\prime}}{\mu},\quad\frac{a^{\prime}B}{\mu}\equiv\frac{a^{\prime}b}{\mu},\quad\frac{(b+b^{\prime})B}{\mu}\equiv\frac{bb^{\prime}+D}{\mu}\ (\mathrm{mod.}\ A)
\]
}. Sucht man \textit{zum Beispiel}\ eine aus den Formen $(10,3,11)$, $(15,2,7)$ zusammengesetzte Form, so sind $a$, $a^{\prime}$, $b+b^{\prime}$ jeweils $=10,15,5$; $\mu=5$; also $A=6$; $B\equiv3\ (\mathrm{mod.}\ 2)$ und $\equiv2\ (\mathrm{mod.}\ 3)$, woraus $B=5$ und $(6,5,21)$ als gesuchte Form folgen. --- Die Bedingung, dass $\frac{a}{\mu}$, $\frac{a^{\prime}}{\mu}$ teilerfremd sind, ist genau dazu gleichwertig, dass die beiden Zahlen $a$, $a^{\prime}$ keinen größeren gemeinsamen Teiler haben als die drei $a$, $a^{\prime}$, $b+b^{\prime}$; oder, was auf dasselbe hinausläuft, dass der größte gemeinsame Teiler von $a$, $a^{\prime}$ auch die Zahl $b+b^{\prime}$ teilt. Besonders seien die folgenden Fälle beachtet:

1) Es seien zwei Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ derselben Determinante $D$ gegeben, sodass der größte gemeinsame Teiler von $a$, $2b$, $c$ zum größten gemeinsamen Teiler von $a^{\prime}$, $2b^{\prime}$, $c^{\prime}$ teilerfremd ist und $a$ zu $a^{\prime}$ teilerfremd ist. Die aus ihnen zusammengesetzte Form $(A,B,C)$ findet man, indem man $A=aa^{\prime}$, $B\equiv b\ (\mathrm{mod.}\ a)$ und $\equiv b^{\prime}\ (\mathrm{mod.}\ a^{\prime})$, $C=\frac{BB-D}{A}$ setzt. Dieser Fall liegt stets vor, wenn eine der zusammenzusetzenden Formen die Hauptform ist, etwa $a=1$, $b=0$, $c=-D$. Dann gilt $A=a^{\prime}$, und $B$ kann
\SourceLeaf{269}
$=b^{\prime}$ gesetzt werden, woraus $C=c^{\prime}$ folgt; also \textit{ist die aus der Hauptform und irgendeiner anderen Form derselben Determinante zusammengesetzte Form diese andere Form selbst.}

2) Sollen zwei \textit{entgegengesetzte}, eigentlich primitive Formen, etwa $(a,b,c)$ und $(a,-b,c)$, zusammengesetzt werden, so ist $\mu=a$. Daraus erkennt man leicht, dass die Hauptform $(1,0,-D)$ aus ihnen zusammengesetzt ist.

3) Es seien beliebig viele eigentlich primitive Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$, $(a^{\prime\prime},b^{\prime\prime},c^{\prime\prime})$ usw. derselben Determinante $D$ gegeben, deren erste Koeffizienten $a$, $a^{\prime}$, $a^{\prime\prime}$ usw. paarweise teilerfremd sind. Die aus ihnen allen zusammengesetzte Form $(A,B,C)$ wird gefunden. Dazu setzt man $A$ gleich dem Produkt aller $a$, $a^{\prime}$, $a^{\prime\prime}$ usw.; $B$ kongruent zu $b$, $b^{\prime}$, $b^{\prime\prime}$ usw. jeweils modulo $a$, $a^{\prime}$, $a^{\prime\prime}$ usw.; $C=\frac{BB-D}{A}$. Denn man erkennt leicht, dass aus den beiden Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ die Form $(aa^{\prime},B,\frac{BB-D}{aa^{\prime}})$ zusammengesetzt ist; aus dieser und $(a^{\prime\prime},b^{\prime\prime},c^{\prime\prime})$ die Form $(aa^{\prime}a^{\prime\prime},B,\frac{BB-D}{aa^{\prime}a^{\prime\prime}})$ usw. --- Umgekehrt:

4) Ist eine eigentlich primitive Form $(A,B,C)$ der Determinante $D$ gegeben, zerlegt man den Koeffizienten $A$ in beliebig viele paarweise teilerfremde Faktoren $a$, $a^{\prime}$, $a^{\prime\prime}$ usw., wählt Zahlen $b$, $b^{\prime}$, $b^{\prime\prime}$ usw. gleich $B$ oder wenigstens dazu kongruent jeweils modulo $a$, $a^{\prime}$, $a^{\prime\prime}$ usw. und setzt $ac=bb-D$, $a^{\prime}c^{\prime}=b^{\prime}b^{\prime}-D$, $a^{\prime\prime}c^{\prime\prime}=b^{\prime\prime}b^{\prime\prime}-D$ usw., so ist die Form $(A,B,C)$ aus den Formen $(a,b,c)$, $(a^{\prime}\ b^{\prime}\ c^{\prime})$, $(a^{\prime\prime}\ b^{\prime\prime}\ c^{\prime\prime})$ zusammengesetzt oder \textit{in diese Formen zerlegbar}. Ohne Mühe beweist man, dass derselbe Satz weiterhin gilt, selbst wenn die Form $(A,B,C)$ uneigentlich primitiv oder abgeleitet ist. Auf diese Weise lässt sich also jede Form in andere derselben Determinante zerlegen, deren erste Koeffizienten sämtlich Primzahlen oder Primzahlpotenzen sind. Eine solche Zerlegung kann oft nützlich angewendet werden, wenn aus mehreren gegebenen Formen eine zusammengesetzt werden soll. Sucht man \textit{zum Beispiel}\ die aus den Formen $(3,1,134)$, $(10,3,41)$, $(15,2,27)$ zusammengesetzte Form, so zerlege man die zweite in $(2,1,201)$, $(5,-2,81)$, die dritte in $(3,-1,134)$, $(5,2,81)$. Offenbar ist die aus den fünf Formen $(3,1,134)$, $(2,1,201)$, $(5,-2,81)$, $(3,-1,134)$, $(5,2,81)$ zusammengesetzte Form, in welcher Reihenfolge sie auch genommen werden, auch aus den drei gegebenen Formen zusammengesetzt. Durch Komposition der ersten mit der vierten entsteht aber die Hauptform $(1,0,401)$; dieselbe entsteht durch Komposition der dritten mit der fünften; somit ergibt die Komposition aller Formen die Form $(2,1,201)$.

\SourceLeaf{270}
5) Wegen des Nutzens dieser Methode lohnt es sich, sie noch weiter zu erläutern. Aus der vorigen Bemerkung ist klar, dass sich das Problem, beliebig viele gegebene eigentlich primitive Formen derselben Determinante zusammenzusetzen, auf die Komposition von Formen zurückführen lässt, deren erste Koeffizienten Primzahlpotenzen sind (denn eine Primzahl kann als die erste Potenz ihrer selbst betrachtet werden). Deshalb ist vor allem der Fall zu betrachten, dass zwei eigentlich primitive Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ zusammengesetzt werden sollen, bei denen $a$ und $a^{\prime}$ Potenzen \textit{derselben} Primzahl sind. Es sei also $a=h^{\varkappa}$, $a^{\prime}=h^{\lambda}$, wobei $h$ eine Primzahl bezeichnet, und wir nehmen an, was erlaubt ist, dass $\varkappa$ nicht kleiner als $\lambda$ ist. Dann ist $h^{\lambda}$ der größte gemeinsame Teiler von $a$, $a^{\prime}$. Teilt dieser außerdem $b+b^{\prime}$, so liegt der zu Beginn dieses Artikels betrachtete Fall vor, und $(A,B,C)$ ist aus den gegebenen Formen zusammengesetzt, wenn man $A=h^{\varkappa-\lambda}$, $B\equiv b\ (\mathrm{mod.}\ h^{\varkappa-\lambda})$ und $\equiv b^{\prime}\ (\mathrm{mod.}\ 1)$ setzt, wobei die letztere Bedingung offenbar weggelassen werden kann; $C=\frac{BB-D}{A}$. Teilt dagegen $h^{\lambda}$ die Zahl $b+b^{\prime}$ nicht, so muss der größte gemeinsame Teiler dieser Zahlen selbst eine Potenz von $h$ sein. Er sei also $=h^{\nu}$, dann ist $\nu<\lambda$ (man muss $\nu=0$ setzen. wenn etwa $h^{\lambda}$ und $b+b^{\prime}$ teilerfremd sind). Bestimmt man also $\mathfrak{P}^{\prime}$, $\mathfrak{P}^{\prime\prime}$, $\mathfrak{P}^{\prime\prime\prime}$ so, dass
\[
\mathfrak{P}^{\prime}h^{\varkappa}+\mathfrak{P}^{\prime\prime}h^{\lambda}+\mathfrak{P}^{\prime\prime\prime}(b+b^{\prime})=h^{\nu}
\]
wählt aber $\mathfrak{P}$ beliebig, so ist die Form $(A,B,C)$ aus den gegebenen Formen zusammengesetzt, wenn man
\[
\begin{gathered}A=h^{\varkappa+\lambda-2\nu},\\
B=b+h^{\varkappa-\nu}(\mathfrak{P}h^{\lambda}-\mathfrak{P}^{\prime}(b-b^{\prime})-\mathfrak{P}^{\prime\prime\prime}c),\\
C=\frac{BB-D}{A}\end{gathered}
\]
setzt. Man erkennt aber leicht, dass in diesem Fall auch $\mathfrak{P}^{\prime}$ beliebig gewählt werden kann. Setzt man daher $\mathfrak{P}=\mathfrak{P}^{\prime}=0$, so wird
\[
B=b-\mathfrak{P}^{\prime\prime\prime}ch^{\varkappa-\nu}
\]
oder allgemein
\[
B=kA+b-\mathfrak{P}^{\prime\prime\prime}ch^{\varkappa-\nu}
\]
wobei $k$ eine beliebige Zahl bezeichnet (voriger Artikel). In diese sehr einfache Formel geht allein $\mathfrak{P}^{\prime\prime\prime}$ ein; es ist ein Wert des Ausdrucks $\frac{h^{\nu}}{b+b^{\prime}}\ (\mathrm{mod.}\ h^{\lambda})$\HistoricalNote{*)}{oder des Ausdrucks $\frac{1}{\frac{b+b^{\prime}}{h^{\nu}}}\ (\mathrm{mod.}\ h^{\lambda-\nu})$, woraus $B\equiv b-\frac{ch^{\varkappa-\nu}}{\frac{b+b^{\prime}}{h^{\nu}}}\equiv\frac{(D+bb^{\prime}):h^{\nu}}{(b+b^{\prime}):h^{\nu}}\ (\mathrm{mod.}\ A)$ folgt}. Sucht man \textit{zum Beispiel}\ die aus $(16,3,19)$ und $(8,1,37)$ zusammengesetzte Form, so ist $h=2$, $\varkappa=4$, $\lambda=3$, $\nu=2$.
\SourceLeaf{271}
Also ist $A=8$, und $\mathfrak{P}^{\prime\prime\prime}$ ein Wert des Ausdrucks $\frac{4}{4}\ (\mathrm{mod.}\ 8)$, etwa $1$, woraus $B=8k-73$ folgt. Setzt man also $k=9$, so ist $B=-1$ und $C=37$, oder $(8,-1,37)$ die gesuchte Form.

Sind also beliebig viele Formen gegeben, deren erste Koeffizienten sämtlich Primzahlpotenzen sind, so muss man nachsehen, ob die ersten Koeffizienten einiger Formen Potenzen \textit{derselben} Primzahl sind, und diese jeweils nach der eben gegebenen Regel miteinander zusammensetzen. So entstehen Formen, deren erste Koeffizienten weiterhin Primzahlpotenzen sind, aber Potenzen durchweg verschiedener Primzahlen; die aus ihnen zusammengesetzte Form kann daher nach der dritten Bemerkung bestimmt werden. \textit{Zum Beispiel:}\ Sind die Formen $(3,1,47)$, $(4,0,35)$, $(5,0,28)$, $(16,2,9)$, $(9,7,21)$, $(16,6,11)$ gegeben, so entsteht aus der ersten und fünften die Form $(27,7,7)$; aus der zweiten und vierten entsteht $(16,-6,11)$, aus dieser und der sechsten $(1,0,140)$, die weggelassen werden kann. Es bleiben also $(5,0,28)$, $(27,7,7)$, aus denen $(135,-20,4)$ entsteht; stattdessen kann man die eigentlich äquivalente Form $(4,0,35)$ nehmen. Diese ist also das Ergebnis der Komposition der sechs gegebenen Formen.

Aus dieser Quelle lassen sich noch andere in der Anwendung nützliche Verfahren schöpfen. Doch um nicht zu weit auszuholen, lassen wir eine ausführlichere Behandlung weg und eilen zu anderen, schwierigeren Dingen.

\clearpage
%% ---- begin sections/fifth_section_244_245.tex (inlined; the line after its last line continues the line that input it)
\Article{244}
Wenn durch eine Form $f$ die Zahl $a$, durch eine Form $f^{\prime}$ die Zahl $a^{\prime}$ dargestellt werden kann und die Form $F$ in $ff^{\prime}$ transformierbar ist, so erkennt man ohne Mühe, dass das Produkt $aa^{\prime}$ durch die Form $F$ darstellbar ist. Daraus folgt sofort: Sind die Determinanten dieser Formen negativ, so ist die Form $F$ positiv, wenn $f$, $f^{\prime}$ entweder beide positiv oder beide negativ sind; dagegen wird $F$ negativ, wenn eine der Formen $f$, $f^{\prime}$ positiv und die andere negativ ist. Betrachten wir besonders den Fall des vorigen Artikels, in dem $F$ aus $f$, $f^{\prime}$ zusammengesetzt ist. Außerdem haben $f$, $f^{\prime}$ und $F$ dieselbe Determinante $D$. Wir nehmen außerdem an, dass die Zahlen $a$, $a^{\prime}$ durch die Formen $f$, $f^{\prime}$ mit teilerfremden Werten der Unbestimmten dargestellt werden und die erste Darstellung zum Wert $b$ des Ausdrucks $\surd D\ (\mathrm{mod.}\ a)$, die zweite zum Wert $b^{\prime}$ des Ausdrucks $\surd D\ (\mathrm{mod.}\ a^{\prime})$ gehört, und setzen $bb-D=ac$, $b^{\prime}b^{\prime}-D=a^{\prime}c^{\prime}$. Dann sind nach Artikel 168 die Formen $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ den Formen $f$, $f^{\prime}$ eigentlich äquivalent; somit ist $F$ auch aus diesen beiden Formen zusammengesetzt. Aus denselben Formen ist aber die Form $(A,B,C)$ zusammengesetzt, wenn man den größten gemeinsamen Teiler von $a$, $a^{\prime}$, $b+b^{\prime}$ mit $=\mu$ bezeichnet und $A=\frac{aa^{\prime}}{\mu\mu}$, $B\equiv b$ und $b^{\prime}$ jeweils modulo $\frac{a}{\mu}$, $\frac{a^{\prime}}{\mu}$. setzt,
\SourceLeaf{272}
$AC=BB-D$; somit ist diese Form der Form $F$ eigentlich äquivalent. Durch die Form $Axx+2Bxy+Cyy$ wird nun die Zahl $aa^{\prime}$ dargestellt, indem man $x=\mu$, $y=0$ setzt; der größte gemeinsame Teiler dieser Werte ist $\mu$. Also kann $aa^{\prime}$ auch durch die Form $F$ so dargestellt werden, dass die Werte der Unbestimmten den größten gemeinsamen Teiler $\mu$ haben (Artikel~166). Gilt also $\mu=1$, so kann $aa^{\prime}$ durch die Form $F$ dargestellt werden, indem man den Unbestimmten teilerfremde Werte gibt, und diese Darstellung gehört zu dem Wert $B$ des Ausdrucks $\surd D$ (modulo $aa^{\prime}$), der zu $b$, $b^{\prime}$ jeweils modulo $a$, $a^{\prime}$ kongruent ist. Die Bedingung $\mu=1$ gilt stets, wenn $a$, $a^{\prime}$ teilerfremd sind; allgemeiner, wenn der größte gemeinsame Teiler von $a$, $a^{\prime}$ zu $b+b^{\prime}$ teilerfremd ist.

\Needspace{11\baselineskip}
\begin{center}
\textit{Komposition der Ordnungen.}
\end{center}

\Article{245}
\textsc{Satz.} \textit{Gehört die Form $f$ zu derselben Ordnung wie $g$ und ebenso $f^{\prime}$ zu derselben Ordnung wie $g^{\prime}$, so hat die Form $F$, die aus $f$, $f^{\prime}$ zusammengesetzt ist, dieselbe Determinante und gehört zu derselben Ordnung wie die Form $G$, die aus $g$, $g^{\prime}$ zusammengesetzt ist.}

\textit{Beweis.} Die Formen seien jeweils $f,f^{\prime},F=(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$, $(A,B,C)$ und ihre Determinanten $=d,d^{\prime},D$. Ferner sei der größte gemeinsame Teiler von $a,2b,c$ $=m$, der größte gemeinsame Teiler von $a,b,c$ $=\mathfrak{m}$; $m^{\prime}$, $\mathfrak{m}^{\prime}$ sollen eine entsprechende Bedeutung für die Form $f^{\prime}$ haben und $M$, $\mathfrak{M}$ für die Form $F$. Dann wird die Ordnung der Form $f$ durch die Zahlen $d,m,\mathfrak{m}$ bestimmt; daher gelten dieselben Zahlen auch für die Form $g$. Ebenso sind die Zahlen $d^{\prime},m^{\prime},\mathfrak{m}^{\prime}$ für die Form $g^{\prime}$ dieselben wie für die Form $f^{\prime}$. Nach Artikel~235 werden nun die Zahlen $D,M,\mathfrak{M}$ durch $d,d^{\prime},m,m^{\prime},\mathfrak{m},\mathfrak{m}^{\prime}$ bestimmt: $D$ ist nämlich der größte gemeinsame Teiler von $dm^{\prime}m^{\prime}$, $d^{\prime}mm$; $M=mm^{\prime}$; und $\mathfrak{M}=\mathfrak{m}\mathfrak{m}^{\prime}$ (wenn zugleich $m=\mathfrak{m}$, $m^{\prime}=\mathfrak{m}^{\prime}$) oder $=2\mathfrak{m}\mathfrak{m}^{\prime}$ (wenn $m=2\mathfrak{m}$ oder $m^{\prime}=2\mathfrak{m}^{\prime}$). Diese Eigenschaften von $D,M,\mathfrak{M}$ folgen daraus, dass $F$ aus $f,f^{\prime}$ zusammengesetzt ist; daher erkennt man leicht, dass $D,M$ und $\mathfrak{M}$ auch für die Form $G$ gelten und somit $G$ zu derselben Ordnung wie $F$ gehört. \textit{Q.~E.~D.}

Aus diesem Grund nennen wir die Ordnung, zu der die Form $F$ gehört, zusammengesetzt aus den Ordnungen, zu denen die Formen $f,f^{\prime}$ gehören. So entsteht \textit{zum Beispiel}\ aus zwei eigentlich primitiven Ordnungen stets eine ebensolche Ordnung; aus einer eigentlich primitiven und einer uneigentlich primitiven eine uneigentlich primitive. --- Ebenso ist es zu verstehen, wenn eine Ordnung aus mehreren anderen Ordnungen zusammengesetzt genannt wird.

\clearpage
%% ---- begin sections/fifth_section_246_248.tex (inlined; the line after its last line continues the line that input it)
\Needspace{11\baselineskip}
\SourceLeaf{273}
\begin{center}
\textit{Komposition der Geschlechter.}
\end{center}

\Article{246}
\textsc{Problem.} \textit{Es seien zwei beliebige primitive Formen $f,f^{\prime}$ gegeben, durch deren Komposition $F$ entsteht. Aus den Geschlechtern, zu denen $f,f^{\prime}$ gehören, ist das Geschlecht zu bestimmen, zu dem $F$ gehört.}

\textit{Lösung.} I. Wir betrachten zuerst den Fall, dass mindestens eine der Formen $f,f^{\prime}$, etwa die erste, eigentlich primitiv ist, und bezeichnen die Determinanten der Formen $f,f^{\prime},F$ mit $d,d^{\prime},D$. Dann ist $D$ der größte gemeinsame Teiler von $dm^{\prime}m^{\prime}$, $d^{\prime}$, wobei $m^{\prime}$ entweder $1$ oder $2$ ist, je nachdem, ob die Form $f^{\prime}$ eigentlich oder uneigentlich primitiv ist; $F$ gehört im ersten Fall zur eigentlich primitiven, im zweiten zur uneigentlich primitiven Ordnung. Das Geschlecht der Form $F$ wird durch ihre Einzelcharaktere bestimmt, und zwar sowohl bezüglich der einzelnen ungeraden Primteiler von $D$ als auch, in bestimmten Fällen, bezüglich der Zahlen $4$ oder $8$. Diese sind also einzeln zu bestimmen.

$1^{\circ}$. Ist $p$ irgendein ungerader Primteiler von $D$, so teilt diese Zahl notwendig auch $d,d^{\prime}$; daher kommen unter den Charakteren der Formen $f,f^{\prime}$ auch ihre Beziehungen zu $p$ vor. Kann nun $f$ die Zahl $a$ und $f^{\prime}$ die Zahl $a^{\prime}$ darstellen, so kann das Produkt $aa^{\prime}$ durch $F$ dargestellt werden. Können also sowohl $f$ als auch $f^{\prime}$ quadratische Reste modulo $p$ darstellen (die nicht durch $p$ teilbar sind), so kann auch $F$ quadratische Reste modulo $p$ darstellen; \textit{das heißt,}\ haben beide $f,f^{\prime}$ den Charakter $Rp$, so hat die Form $F$ denselben Charakter. Ebenso hat $F$ den Charakter $Rp$, wenn beide $f,f^{\prime}$ den Charakter $Np$ haben; dagegen hat $F$ den Charakter $Np$, wenn eine der Formen $f,f^{\prime}$ den Charakter $Rp$, die andere $Np$ hat.

$2^{\circ}$. Geht in den Gesamtcharakter der Form $F$ eine Beziehung zur Zahl $4$ ein, so muss eine solche Beziehung auch in die Charaktere der Formen $f$, $f^{\prime}$ eingehen. Denn das tritt nur ein, wenn $D$ entweder $\equiv0$ oder $\equiv3$ (modulo $4$) ist. Ist $D$ durch $4$ teilbar, so sind auch $dm^{\prime}m^{\prime}$ und $d^{\prime}$ durch $4$ teilbar; daraus folgt sofort, dass $f^{\prime}$ nicht uneigentlich primitiv sein kann, also $m^{\prime}=1$. Somit sind sowohl $d$ als auch $d^{\prime}$ durch $4$ teilbar, und in den Charakter beider geht eine Beziehung zu $4$ ein. Gilt $D\equiv3$ (modulo $4$), so teilt $D$ die Zahlen $d,d^{\prime}$; die Quotienten sind Quadrate, also sind auch $d,d^{\prime}$ notwendig entweder $\equiv0$ oder $\equiv3$ (modulo $4$), und unter den \SourceLeaf{274}Charakteren von $f,f^{\prime}$ kommt eine Beziehung zu $4$ vor. Wie in ($1^{\circ}$) folgt daraus, dass die Form $F$ den Charakter $1,4$ hat, wenn entweder beide $f,f^{\prime}$ den Charakter $1,4$ oder beide $3,4$ haben; dagegen hat die Form $F$ den Charakter $3,4$, wenn eine der Formen $f,f^{\prime}$ den Charakter $1,4$, die andere $3,4$ hat.

$3^{\circ}$. Ist $D$ durch $8$ teilbar, so auch $d^{\prime}$; daher ist $f^{\prime}$ sicher eigentlich primitiv, $m^{\prime}=1$, und auch $d$ ist durch $8$ teilbar. Somit kann unter den Charakteren der Form $F$ einer der Charaktere $1,8$; $3,8$; $5,8$; $7,8$ nur dann vorkommen, wenn sowohl im Charakter der Form $f$ als auch in dem der Form $f^{\prime}$ eine solche Beziehung zu $8$ vorhanden ist. Wie zuvor bestätigt man leicht, dass die Form $F$ den Charakter $1,8$ hat, wenn $f$ und $f^{\prime}$ bezüglich $8$ denselben Charakter haben; die Form $F$ hat den Charakter $3,8$, wenn eine der Formen $f,f^{\prime}$ den Charakter $1,8$, die andere $3,8$ hat oder eine $5,8$, die andere $7,8$; $F$ hat $5,8$, wenn $f,f^{\prime}$ die Charaktere $1,8$ und $5,8$ oder $3,8$ und $7,8$ haben; $F$ hat $.7,8$, wenn $f$ und $f^{\prime}$ entweder $1,8$ und $7,8$ oder $3,8$ und $5,8$ haben.

$4^{\circ}$. Gilt $D\equiv2$ (modulo $8$), so ist $d^{\prime}$ entweder $\equiv0$ oder $\equiv2$ (modulo $8$), also $m^{\prime}=1$ und somit auch $d$ entweder $\equiv0$ oder $\equiv2$ (modulo $8$). Allerdings können nicht beide $d,d^{\prime}$ durch $8$ teilbar sein, da $D$ ihr \textit{größter} gemeinsamer Teiler ist. Daher kann einer der Charaktere $1\text{ \textit{und} }7,8$; $3\text{ \textit{und} }5,8$ der Form $F$ nur dann zukommen, wenn entweder beide Formen $f,f^{\prime}$ einen davon haben oder eine einen davon und die andere einen der Charaktere $1,8$; $3,8$; $5,8$; $7,8$. Daraus folgt leicht, dass der Charakter der Form $F$ durch die folgende Tabelle bestimmt wird, wenn der Charakter am Rand zu einer der Formen $f,f^{\prime}$ gehört, der oben stehende Charakter zur anderen:
\[
\begin{array}{||c||c|c||}
\hline\hline
 & 1\text{ \textit{und} }7,8 & 3\text{ \textit{und} }5,8 \\
 & \text{oder }1,8 & \text{oder }3,8 \\
 & \text{oder }7,8 & \text{oder }5,8 \\
\hline\hline
1\text{ \textit{und} }7,8 & 1\text{ \textit{und} }7,8 & 3\text{ \textit{und} }5,8 \\
\hline
3\text{ \textit{und} }5,8 & 3\text{ \textit{und} }5,8 & 1\text{ \textit{und} }7.8 \\
\hline\hline
\end{array}
\]

$5^{\circ}$. Ebenso beweist man, dass der Form $F$ keiner der Charaktere $1\text{ \textit{und} }3,8$; $5\text{ \textit{und} }7,8$ zukommen kann, wenn nicht auch mindestens eine der Formen $f,f^{\prime}$ einen davon hat und die andere entweder einen davon oder einen der Charaktere $1,8$; $3,8$; $5,8$; $7,8$.
\SourceLeaf{275}
Dabei wird der Charakter der Form $F$ durch diese Tabelle bestimmt, an deren Rand und oben die Charaktere der Formen $f,f^{\prime}$ stehen:
\[
\begin{array}{||c||c|c||}
\hline\hline
 & 1\text{ \textit{und} }3,8 & 5\text{ \textit{und} }7,8 \\
 & \text{oder }1,8 & \text{oder }5,8 \\
 & \text{oder }3,8 & \text{oder }7,8 \\
\hline\hline
1\text{ \textit{und} }3,8 & 1\text{ \textit{und} }3,8 & 5\text{ \textit{und} }7,8 \\
\hline
5\text{ \textit{und} }7,8 & 5\text{ \textit{und} }7,8 & 1\text{ \textit{und} }3.8 \\
\hline\hline
\end{array}
\]

II. Sind beide Formen $f,f^{\prime}$ uneigentlich primitiv, so ist $D$ der größte gemeinsame Teiler von $4d.\ 4d^{\prime}$, oder $\frac{1}{4}D$ der größte gemeinsame Teiler von $d.\ d^{\prime}$. Daraus folgt leicht, dass sowohl $d$ als auch $d^{\prime}$ und $\frac{1}{4}D$ jeweils $\equiv1$ (modulo $4$) sind. Setzt man $F=(A,B,C)$, so ist der größte gemeinsame Teiler von $A,B,C$ $=2$. und der größte gemeinsame Teiler von $A,2B,C$ gleich $4$. Daher ist $F$ eine von der uneigentlich primitiven Form $(\frac{1}{2}A,\frac{1}{2}B,\frac{1}{2}C)$ abgeleitete Form; deren Determinante ist $\frac{1}{4}D$, und ihr Geschlecht bestimmt das Geschlecht der Form $F$. Da jene Form uneigentlich primitiv ist, enthält ihr Charakter keine Beziehungen zu $4$ oder $8$, sondern nur zu den einzelnen ungeraden Primteilern von $\frac{1}{4}D$. Alle diese Teiler teilen nun offenbar auch $d,d^{\prime}$, und die Hälfte jedes Produkts zweier Faktoren. deren einer durch $f$, der andere durch $f^{\prime}$ darstellbar ist, kann durch die Form $(\frac{1}{2}A.\ \frac{1}{2}B,\frac{1}{2}C)$ dargestellt werden. Daher erkennt man leicht, dass der Charakter dieser Form bezüglich jeder ungeraden Primzahl $p$, die $\frac{1}{4}D$ teilt, gleich $Rp$ ist, \textit{sowohl} wenn $2Rp$ gilt und die Formen $f,f^{\prime}$ bezüglich $p$ denselben Charakter haben. \textit{als auch} wenn $2Np$ gilt und die Charaktere der Formen $f,f^{\prime}$ bezüglich $p$ entgegengesetzt sind; dagegen ist der Charakter jener Form $Np$, \textit{sowohl} wenn $f,f^{\prime}$ bezüglich $p$ gleiche Charaktere haben und $2Np$ gilt, \textit{als auch} wenn $f,f^{\prime}$ entgegengesetzte Charaktere haben und $2Rp$ gilt.

\Needspace{8\baselineskip}
\Article{247}
Aus der Lösung des vorigen Problems ist klar: Ist $g$ eine primitive Form derselben Ordnung und desselben Geschlechts wie $f$ und ebenso $g^{\prime}$ eine primitive Form derselben Ordnung und desselben Geschlechts wie $f^{\prime}$, so gehört die aus $g$ und $g^{\prime}$ zusammengesetzte Form zu demselben Geschlecht wie die aus $f$ und $f^{\prime}$ zusammengesetzte. Daraus ergibt sich die Bedeutung eines \textit{Geschlechts},
\SourceLeaf{276}
das aus zwei anderen Geschlechtern (oder auch mehreren) \textit{zusammengesetzt} ist. Ferner folgt daraus: Haben $f,f^{\prime}$ dieselbe Determinante, ist $f$ eine Form aus dem Hauptgeschlecht und $F$ aus $f$ und $f^{\prime}$ zusammengesetzt, so gehört $F$ zu demselben Geschlecht wie $f^{\prime}$; daher kann das Hauptgeschlecht bei der Komposition mit anderen Geschlechtern derselben Determinante stets weggelassen werden. Gehört dagegen bei sonst gleichen Bedingungen $f$ nicht zum Hauptgeschlecht, während $f^{\prime}$ eine primitive Form ist, so gehört $F$ sicher zu einem anderen Geschlecht als $f^{\prime}$. Sind schließlich $f,f^{\prime}$ eigentlich primitive Formen desselben Geschlechts, so gehört $F$ zum Hauptgeschlecht; sind dagegen $f,f^{\prime}$ beide eigentlich primitiv und von derselben Determinante, gehören aber zu verschiedenen Geschlechtern, so kann $F$ nicht zum Hauptgeschlecht gehören. Wird also irgendeine eigentlich primitive Form \textit{mit sich selbst} zusammengesetzt, so gehört die entstehende Form, die ebenfalls eigentlich primitiv und von derselben Determinante ist, notwendig zum Hauptgeschlecht.

\Needspace{8\baselineskip}
\Article{248}
\textsc{Problem.} \textit{Es seien zwei beliebige Formen $f,f^{\prime}$ gegeben, aus denen $F$ zusammengesetzt ist. Aus den Geschlechtern der Formen $f,f^{\prime}$ ist das Geschlecht der Form $F$ zu bestimmen.}

\textit{Lösung.} Es sei $f=(a,b,c)$, $f^{\prime}=(a^{\prime},b^{\prime},c^{\prime})$, $F=(A,B,C)$, ferner $\mathfrak{m}$ der größte gemeinsame Teiler von $a,b,c$ und $\mathfrak{m}^{\prime}$ der größte gemeinsame Teiler von $a^{\prime},b^{\prime},c^{\prime}$, sodass $f,f^{\prime}$ von den primitiven Formen $(\frac{a}{\mathfrak{m}},\allowbreak \frac{b}{\mathfrak{m}},\allowbreak \frac{c}{\mathfrak{m}})$, $(\frac{a^{\prime}}{\mathfrak{m}^{\prime}},\allowbreak \frac{b^{\prime}}{\mathfrak{m}^{\prime}},\allowbreak \frac{c^{\prime}}{\mathfrak{m}^{\prime}})$ abgeleitet sind, die wir jeweils mit $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ bezeichnen. Ist nun mindestens eine der Formen $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ eigentlich primitiv, so ist der größte gemeinsame Teiler von $A,B,C$ gleich $\mathfrak{m}\mathfrak{m}^{\prime}$ und daher $F$ von der primitiven Form $(\frac{A}{\mathfrak{m}\mathfrak{m}^{\prime}},\allowbreak \frac{B}{\mathfrak{m}\mathfrak{m}^{\prime}},\allowbreak \frac{C}{\mathfrak{m}\mathfrak{m}^{\prime}})\ldots\mathfrak{F}$ abgeleitet; somit hängt das Geschlecht der Form $F$ vom Geschlecht der Form $\mathfrak{F}$ ab. Man erkennt aber leicht, dass $\mathfrak{F}$ durch dieselbe Substitution in $\mathfrak{f}\mathfrak{f}^{\prime}$ übergeht, durch die $F$ in $ff^{\prime}$ übergeht. Also ist $\mathfrak{F}$ aus $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ zusammengesetzt, und ihr Geschlecht kann durch das Problem des Artikels~246 bestimmt werden. --- Sind dagegen beide $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ uneigentlich primitiv, so ist der größte gemeinsame Teiler von $A,B,C$ gleich $2\mathfrak{m}\mathfrak{m}^{\prime}$; die Form $\mathfrak{F}$ ist weiterhin aus $\mathfrak{f}$, $\mathfrak{f}^{\prime}$ zusammengesetzt und offenbar von der eigentlich primitiven Form $(\frac{A}{2\mathfrak{m}\mathfrak{m}^{\prime}},\allowbreak \frac{B}{2\mathfrak{m}\mathfrak{m}^{\prime}},\allowbreak \frac{C}{2\mathfrak{m}\mathfrak{m}^{\prime}})$ abgeleitet. Das Geschlecht dieser Form kann daher nach Artikel~246 bestimmt werden; da $F$ von derselben Form abgeleitet ist, ergibt sich daraus sofort auch ihr Geschlecht.

Aus dieser Lösung ist klar, dass der im vorigen Artikel für primitive Formen erläuterte Satz, nämlich \textit{gehören $f^{\prime},g^{\prime}$ jeweils zu denselben Geschlechtern wie $f,g$, so gehört die aus $f^{\prime},g^{\prime}$ zusammengesetzte Form zu demselben Geschlecht wie die aus $f,g$ zusammengesetzte}, allgemein für beliebige Formen gilt.

\clearpage
%% ---- begin sections/fifth_section_249_252.tex (inlined; the line after its last line continues the line that input it)
\Needspace{11\baselineskip}
\SourceLeaf{277}
\begin{center}
\textit{Komposition der Klassen.}
\end{center}

\Article{249}
\textsc{Satz.} \textit{Gehören die Formen $f,f^{\prime}$ jeweils zu denselben Ordnungen, Geschlechtern und Klassen wie $g,g^{\prime}$, so gehört die aus $f$ und $f^{\prime}$ zusammengesetzte Form zu derselben Klasse wie die aus $g$ und $g^{\prime}$ zusammengesetzte.}

Aus diesem Satz, dessen Richtigkeit unmittelbar aus Artikel~239 folgt, ergibt sich die Bedeutung einer \textit{aus zwei gegebenen Klassen} oder auch \textit{aus mehreren zusammengesetzten Klasse}.

Wird irgendeine Klasse $K$ mit der Hauptklasse zusammengesetzt, so entsteht die Klasse $K$ selbst; die Hauptklasse kann also bei der Komposition mit anderen Klassen derselben Determinante weggelassen werden. Aus der Komposition zweier entgegengesetzter eigentlich primitiver Klassen entsteht stets die Hauptklasse derselben Determinante (siehe Artikel~243). Da jede ambige Klasse sich selbst entgegengesetzt ist, ergibt die Komposition irgendeiner eigentlich primitiven ambigen Klasse mit sich selbst die Hauptklasse derselben Determinante.

Der letzte Satz gilt auch umgekehrt: \textit{Ergibt die Komposition einer eigentlich primitiven Klasse $K$ mit sich selbst die Hauptklasse $H$ derselben Determinante, so muss $K$ eine ambige Klasse sein.} Ist nämlich $K^{\prime}$ die zu $K$ entgegengesetzte Klasse, so ist die aus den drei Klassen $K,K,K^{\prime}$ zusammengesetzte Klasse dieselbe wie die aus $H$ und $K^{\prime}$ entstehende. Aus jenen entsteht $K$ (denn $K$ und $K^{\prime}$ ergeben $H$, diese mit $K$ die Klasse $K$ selbst), aus diesen $K^{\prime}$; somit fällt $K$ mit $K^{\prime}$ zusammen und ist daher eine ambige Klasse.

Ferner ist der folgende Satz zu beachten: \textit{Sind die Klassen $K,L$ den Klassen $K^{\prime},L^{\prime}$ jeweils entgegengesetzt, so ist die aus $K$ und $L$ zusammengesetzte Klasse der aus $K^{\prime}$ und $L^{\prime}$ zusammengesetzten entgegengesetzt.} Die Formen $f,g,f^{\prime},g^{\prime}$ gehören jeweils zu den Klassen $K,L,K^{\prime},L^{\prime}$; die Form $F$ sei aus $f,g$ und $F^{\prime}$ aus $f^{\prime},g^{\prime}$ zusammengesetzt. Da $f^{\prime}$ der Form $f$ und $g^{\prime}$ der Form $g$ uneigentlich äquivalent ist, während $F$ aus beiden $f,g$ direkt zusammengesetzt ist, ist $F$ auch aus $f^{\prime},g^{\prime}$ zusammengesetzt, aber aus beiden invers. Daher ist jede Form, die $F$ uneigentlich äquivalent ist, aus $f^{\prime},g^{\prime}$ direkt zusammengesetzt und somit $F^{\prime}$ eigentlich äquivalent (Artikel~238,~239). Also sind $F,F^{\prime}$ uneigentlich äquivalent, und die Klassen, zu denen sie gehören, sind entgegengesetzt.

Daraus folgt: Wird eine ambige Klasse $K$ mit einer ambigen Klasse $L$ zusammengesetzt. so entsteht stets eine ambige Klasse. Denn sie ist der Klasse entgegengesetzt, die aus den zu $K,L$ entgegengesetzten Klassen zusammengesetzt ist, also sich selbst, da diese Klassen sich selbst entgegengesetzt sind.

\SourceLeaf{278}
Schließlich bemerken wir: Sind zwei beliebige Klassen $K,L$ derselben Determinante gegeben, deren erste eigentlich primitiv ist, so lässt sich stets eine Klasse $M$ derselben Determinante finden, aus der zusammen mit $K$ die Klasse $L$ zusammengesetzt ist. Das erreicht man offenbar, indem man für $M$ die Klasse nimmt, die aus $L$ und der zu $K$ entgegengesetzten Klasse zusammengesetzt ist. Zugleich erkennt man sehr leicht, dass diese Klasse die einzige mit dieser Eigenschaft ist; verschiedene Klassen derselben Determinante ergeben also bei Komposition mit derselben eigentlich primitiven Klasse verschiedene Klassen.

Die Komposition der Klassen kann zweckmäßig mit dem Additionszeichen $+$ bezeichnet werden, ebenso wie die Gleichheit der Klassen mit dem Gleichheitszeichen. Mit diesen Zeichen lässt sich der eben gegebene Satz so darstellen: Ist $K^{\prime}$ die zu $K$ entgegengesetzte Klasse, so ist $K+K^{\prime}$ die Hauptklasse derselben Determinante, also $K+K^{\prime}+L=L$; setzt man daher $K^{\prime}+L=M$, so gilt $K+M=L$, wie verlangt. Gäbe es aber neben $M$ noch eine andere $M$ mit derselben Eigenschaft, also $K+M^{\prime}=L$, so wäre $K+K^{\prime}+M^{\prime}=L+K^{\prime}=M$ und damit $M^{\prime}=M$. --- Werden mehrere identische Klassen zusammengesetzt, so kann man dies wie bei der Multiplikation durch Voranstellen ihrer Anzahl bezeichnen, sodass $2K$ dasselbe wie $K+K$, $3K$ dasselbe wie $K+K+K$ bedeutet usw. Dieselben Zeichen könnten auch auf Formen übertragen werden, sodass $(a,b,c)+(a^{\prime},b^{\prime},c^{\prime})$ die aus $(a,b,c)$, $(a^{\prime},b^{\prime},c^{\prime})$ zusammengesetzte Form bezeichnete. Um aber auch nur den Anschein einer Mehrdeutigkeit zu vermeiden, verzichten wir lieber auf diese Abkürzung, zumal wir einem solchen Zeichen $\surd M(a,b,c)$ bereits eine besondere Bedeutung gegeben haben. --- Wir sagen, die Klasse $2K$ entstehe durch \textit{Verdopplung} der Klasse $K$, die Klasse $3K$ durch \textit{Verdreifachung} usw.

\Needspace{8\baselineskip}
\Article{250}
Ist $D$ eine durch $mm$ teilbare Zahl, wobei wir $m$ als positiv voraussetzen, so gibt es eine Ordnung von Formen der Determinante $D$, die von der eigentlich primitiven Ordnung der Determinante $\frac{D}{mm}$ abgeleitet ist (oder \textit{zwei}, wenn $D$ negativ ist, nämlich eine positive und eine negative). Offenbar gehört die Form $(m,0,-\frac{D}{m})$ zu dieser Ordnung, und zwar zur positiven, und kann darin mit Recht als \textit{einfachste Form} betrachtet werden (ebenso ist $(-m,0,\frac{D}{m})$ die einfachste in der negativen Ordnung, wenn $D$ negativ ist). Gilt außerdem $\frac{D}{mm}\equiv1$ (modulo $4$), so gibt es auch eine Ordnung von Formen der Determinante $D$, die von der uneigentlich primitiven Ordnung der Determinante $\frac{D}{mm}$ abgeleitet ist; zu ihr gehört offenbar die Form $(2m,m,\frac{mm-D}{2m})$, die als einfachste in ihr gilt. (Ist $D$ negativ, so gibt es wiederum zwei Ordnungen, und in der negativen gilt die Form $(-2m,-m,\frac{D-mm}{2m})$ als einfachste.) So sind \textit{zum Beispiel}, wenn wir auch den Fall $m=1$ hier einbeziehen, in den vier Ordnungen
\SourceLeaf{279}
von Formen der Determinante $45$ die folgenden die einfachsten: $(1,0,-45)$, $(2,1,-22)$. $(3,0,-15)$, $(6,3,-6)$. Damit ergibt sich das folgende

\textsc{Problem.} \textit{Es sei irgendeine Form $F$ aus der Ordnung $O$ gegeben. Gesucht ist eine eigentlich primitive (positive) Form derselben Determinante, aus deren Komposition mit der einfachsten Form in $O$ die Form $F$ entsteht.}

\textit{Lösung.} Die Form $F=(ma,mb,mc)$ sei von der primitiven Form $f=(a,b,c)$ mit der Determinante $=d$ abgeleitet, und wir nehmen \textit{zuerst} an, dass $f$ eigentlich primitiv ist. Zunächst bemerken wir: Ist etwa $a$ nicht zu $2dm$ teilerfremd, so gibt es sicher andere, zu $(a,b,c)$ eigentlich äquivalente Formen, deren erste Koeffizienten diese Eigenschaft haben. Denn nach Artikel~228 gibt es zu $2dm$ teilerfremde Zahlen, die durch jene Form darstellbar sind. Es sei $a^{\prime}=a\alpha\alpha+2b\alpha\gamma+c\gamma\gamma$ eine solche Zahl, und wir nehmen an, was erlaubt ist, dass $\alpha,\gamma$ teilerfremd sind. Wählt man dann $\beta,\delta$ so, dass $\alpha\delta-\beta\gamma=1$, so gehe $f$ durch die Substitution $\alpha,\beta,\gamma,\delta$ in die Form $(a^{\prime},b^{\prime},c^{\prime})$ über; diese ist ihr eigentlich äquivalent und hat die verlangte Eigenschaft. Da auch $F$ und $(a^{\prime}m,b^{\prime}m,c^{\prime}m)$ eigentlich äquivalent sind, erkennt man leicht, dass es genügt, den Fall zu betrachten, dass $a$ zu $2dm$ teilerfremd ist. Dann ist $(a,bm,cmm)$ eine eigentlich primitive Form (denn hätten $a,2bm,cmm$ einen gemeinsamen Teiler, so würde er auch $2dm=2bbm-2acm$ teilen) derselben Determinante wie $F$. Man bestätigt leicht, dass $F$ in das Produkt der Form $(m,0,-dm)$, die außer bei negativem $F$ die einfachste der Ordnung $O$ ist, mit $(a,bm,cmm)$ durch die Substitution $1,0,-b,-cm;\ 0,m,a,bm$ übergeht; daraus folgt nach dem Kriterium in Bemerkung~4 des Artikels~235, dass $F$ aus $(m,0,-dm)$ und $(a,bm,cmm)$ zusammengesetzt ist. Ist dagegen $F$ eine negative Form, so geht sie in das Produkt der einfachsten Form derselben Ordnung $(-m,0,dm)$ mit der positiven Form $(-a,bm,-cmm)$ durch die Substitution $1,0,b,-cm;\ 0,-m,-a,bm$ über und ist somit aus ihnen zusammengesetzt.

\textit{Zweitens}: Ist $f$ eine uneigentlich primitive Form, so darf man annehmen, dass $\frac{1}{2}a$ zu $2dm$ teilerfremd ist. Denn gilt diese Eigenschaft bei der Form $f$ noch nicht, so kann eine der Form $f$ eigentlich äquivalente Form mit dieser Eigenschaft gefunden werden. Daraus folgt leicht, dass $(\frac{1}{2}a,bm,2cmm)$ eine eigentlich primitive Form derselben Determinante wie $F$ ist. Ebenso leicht bestätigt man, dass $F$ in das Produkt der Formen
\[
(\pm2m,\pm m,\pm\tfrac{1}{2}(m-dm)),\quad
(\pm\tfrac{1}{2}a,bm,\pm2cmm)
\]
durch die Substitution
\SourceLeaf{280}
\[
1,0,\tfrac{1}{2}(1\mp b),-cm;\quad 0,\pm2m,\pm\tfrac{1}{2}a,(b\pm1)m
\]
übergeht. Dabei sind die unteren Zeichen zu nehmen, wenn $F$ eine negative Form ist, in den übrigen Fällen die oberen. Sie ist also aus diesen beiden Formen zusammengesetzt, deren erste die einfachste der Ordnung $O$, deren zweite eine eigentlich primitive (positive) Form ist.

\Needspace{8\baselineskip}
\Article{251}
\textsc{Problem.} \textit{Es seien zwei Formen $F,f$ derselben Determinante $D$ gegeben, die zu derselben Ordnung $O$ gehören. Gesucht ist eine eigentlich primitive Form der Determinante $D$, die mit $f$ zusammengesetzt $F$ ergibt.}

\textit{Lösung.} Es sei $\varphi$ die einfachste Form der Ordnung $O$; $\mathfrak{F}$, $\mathfrak{f}$ seien eigentlich primitive Formen der Determinante $D$, die mit $\varphi$ zusammengesetzt jeweils $F.\ f$ ergeben; schließlich sei $f^{\prime}$ eine eigentlich primitive Form, die mit $\mathfrak{f}$ zusammengesetzt $\mathfrak{F}$ ergibt. Dann ist die Form $F$ aus den drei Formen $\varphi,\mathfrak{f},f^{\prime}$ oder aus den beiden $f,f^{\prime}$ zusammengesetzt. \textit{Q.~E.~I.}

Jede Klasse einer gegebenen Ordnung kann also als zusammengesetzt aus irgendeiner gegebenen Klasse derselben Ordnung und einer eigentlich primitiven Klasse derselben Determinante betrachtet werden.

\Needspace{11\baselineskip}
\begin{center}
\textit{Bei gegebener Determinante enthalten die einzelnen Geschlechter derselben Ordnung gleich viele Klassen.}
\end{center}

\Article{252}
\textsc{Satz.} \textit{Bei gegebener Determinante enthalten die einzelnen Geschlechter derselben Ordnung gleich viele Klassen.}

\textit{Beweis.} Die Geschlechter $G$ und $H$ sollen zu derselben Ordnung gehören; $G$ bestehe aus $n$ Klassen $K,K^{\prime},K^{\prime\prime}\ldots K^{n-1}$, und $L$ sei irgendeine Klasse des Geschlechts $H$. Nach dem vorigen Artikel suche man eine eigentlich primitive Klasse $M$ derselben Determinante, aus deren Komposition mit $K$ die Klasse $L$ entsteht, und bezeichne die Klassen, die aus der Komposition von $M$ mit $K^{\prime},K^{\prime\prime}\ldots K^{n-1}$ entstehen, jeweils mit $L^{\prime},L^{\prime\prime}\ldots L^{n-1}$. Dann folgt aus der letzten Bemerkung des Artikels~249, dass alle Klassen $L,L^{\prime},L^{\prime\prime}\ldots L^{n-1}$ verschieden sind; nach Artikel~248 gehören sie alle zu demselben Geschlecht, \textit{das heißt,}\ zum Geschlecht $H$. Schließlich erkennt man leicht, dass $H$ keine weiteren Klassen enthalten kann, da jede Klasse des Geschlechts $H$ als zusammengesetzt aus $M$ und einer anderen Klasse derselben Determinante betrachtet werden kann, die notwendig stets zum Geschlecht $G$ gehört. Somit enthält $H$ ebenso wie $G$ $n$ verschiedene Klassen. \textit{Q.~E.~D.}

\clearpage
%% ---- begin sections/fifth_section_253_255.tex (inlined; the line after its last line continues the line that input it)
\Needspace{11\baselineskip}
\SourceLeaf{281}
\begin{center}
\textit{Vergleich der Klassenzahlen in den einzelnen Geschlechtern verschiedener Ordnungen.}
\end{center}

\Article{253}
Der vorige Satz setzt dieselbe Ordnung voraus und darf nicht auf verschiedene Ordnungen ausgedehnt werden. So gibt es \textit{zum Beispiel}\ bei der Determinante $-171$ $20$ positive Klassen, die auf vier Ordnungen verteilt sind: Die eigentlich primitive Ordnung enthält zwei Geschlechter mit jeweils sechs Klassen; in der uneigentlich primitiven Ordnung besitzen zwei Geschlechter vier Klassen, jedes zwei; in der von der eigentlich primitiven Ordnung der Determinante $-19$ abgeleiteten Ordnung gibt es ein einziges Geschlecht mit drei Klassen; schließlich hat die von der uneigentlich primitiven Ordnung der Determinante $-19$ abgeleitete Ordnung ein einziges Geschlecht, das aus einer Klasse besteht. Ebenso verhält es sich mit den negativen Klassen. Es lohnt sich also, nach einem allgemeinen Prinzip zu suchen, von dem der Zusammenhang zwischen den Klassenzahlen verschiedener Ordnungen abhängt. Wir nehmen an, $K,L$ seien zwei Klassen derselben (positiven) Ordnung $O$ der Determinante $D$ und $M$ eine eigentlich primitive Klasse derselben Determinante, aus deren Komposition mit $K$ die Klasse $L$ entsteht; eine solche lässt sich nach Artikel~251 stets angeben. In manchen Fällen kann $M$ die \textit{einzige} eigentlich primitive Klasse sein, die mit $K$ zusammengesetzt $L$ ergibt; in anderen können mehrere verschiedene eigentlich primitive Klassen diese Eigenschaft haben. Wir nehmen allgemein an, es gebe $r$ solche eigentlich primitiven Klassen $M,M^{\prime},M^{\prime\prime}\ldots M^{r-1}$, die jeweils mit $K$ zusammengesetzt dieselbe Klasse $L$ ergeben, und bezeichnen ihre Menge mit $W$. Ferner sei $L^{\prime}$ eine andere Klasse der Ordnung $O$ (verschieden von der Klasse $L$) und $N^{\prime}$ eine eigentlich primitive Klasse der Determinante $D$, die mit $L$ zusammengesetzt $L^{\prime}$ ergibt. Die Menge der Klassen $N^{\prime}+M,N^{\prime}+M^{\prime},N^{\prime}+M^{\prime\prime}\ldots N^{\prime}+M^{r-1}$, die sämtlich eigentlich primitiv und voneinander verschieden sind, werde mit $W^{\prime}$ bezeichnet. Dann erkennt man leicht, dass $K$ mit irgendeiner Klasse aus $W^{\prime}$ zusammengesetzt $L^{\prime}$ ergibt; daraus folgt, dass $W$ und $W^{\prime}$ keine Klasse gemeinsam haben. Außerdem bestätigt man ohne Mühe, dass es keine eigentlich primitive Klasse außerhalb der Menge $W^{\prime}$ gibt, die mit $K$ zusammengesetzt $L^{\prime}$ ergibt. Ebenso ist klar: Ist $L^{\prime\prime}$ eine weitere Klasse der Ordnung $O$, verschieden von den Klassen $L,L^{\prime}$, so gibt es $r$ eigentlich primitive Formen, die sowohl untereinander als auch von den Formen $W,W^{\prime}$ verschieden sind und jeweils mit $K$ zusammengesetzt $L^{\prime\prime}$ ergeben; ebenso verhält es sich bei allen übrigen Klassen der Ordnung $O$. Da aber jede eigentlich primitive (positive) Klasse der Determinante $D$ mit $K$ zusammengesetzt eine Klasse der Ordnung $O$ ergibt, folgt leicht: Ist die Gesamtzahl der Klassen der Ordnung $O$ gleich $n$, so ist die Gesamtzahl aller eigentlich primitiven (positiven) Klassen derselben Determinante gleich $rn$.

\SourceLeaf{282}Wir erhalten also die allgemeine Regel: Bezeichnen \(K\), \(L\) beliebige Klassen der Ordnung \(O\) und \(r\) die Anzahl verschiedener eigentlich primitiver Klassen derselben Determinante, die jeweils mit \(K\) zusammengesetzt \(L\) ergeben, so ist die Gesamtzahl aller Klassen in der eigentlich primitiven (positiven) Ordnung \(r\)-mal so groß wie die Anzahl der Klassen der Ordnung \(O\).

Da die Klassen \(K\), \(L\) in der Ordnung \(O\) völlig beliebig gewählt werden können, dürfen wir auch identische Klassen nehmen. Dabei ist es zweckmäßig, diejenige Klasse zu verwenden. in der die einfachste Form dieser Ordnung liegt. Nehmen wir sie also für \(K\) und \(L\), so ist die Aufgabe darauf zurückgeführt, alle eigentlich primitiven Klassen anzugeben, die mit \(K\) zusammengesetzt \(K\) selbst wieder ergeben. Den Weg dazu bereitet der folgende Satz.

\Needspace{8\baselineskip}
\Article{254}
\textsc{Satz.} \textit{Ist \(F=(A,B,C)\) die einfachste Form der Ordnung \(O\) der Determinante \(D\) und \(f=(a,b,c)\) eine eigentlich primitive Form derselben Determinante, so lässt sich durch diese Form \(f\) die Zahl \(AA\) darstellen, wenn \(F\) durch Komposition der Formen \(f\), \(F\) entsteht; und umgekehrt ist \(F\) aus sich selbst und \(f\) zusammengesetzt, wenn \(AA\) durch \(f\) dargestellt werden kann.}

\textit{Beweis.} I. Geht \(F\) in das Produkt \(fF\) durch die Substitution \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime\prime\prime};\allowbreak \ q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime},\allowbreak q^{\prime\prime\prime}\) über, so ergibt Artikel 235
\[
\begin{gathered}A(aq^{\prime\prime}q^{\prime\prime}-2bqq^{\prime\prime}+cqq)=A^3,\quad\text{also}\\ AA=aq^{\prime\prime}q^{\prime\prime}-2bqq^{\prime\prime}+cqq.\quad\textit{Erster Teil bewiesen.}\end{gathered}
\]

II. Es werde \textit{angenommen}, dass \(AA\) durch \(f\) darstellbar ist. Die Werte der Unbestimmten, durch die dies geschieht, bezeichnen wir mit \(q^{\prime\prime}\). \(-q\), also sei \(AA=aq^{\prime\prime}q^{\prime\prime}-2bqq^{\prime\prime}+cqq\), und setzen
\[
\begin{aligned}
q^{\prime\prime}a-q(b+B)&=Ap,\\ -qC&=Ap^{\prime},\\ q^{\prime\prime}(b-B)-qc&=Ap^{\prime\prime}\\ -q^{\prime\prime}C&=Ap^{\prime\prime\prime},\\ q^{\prime\prime}a-q(b-B)&=Aq^{\prime},\\ q^{\prime\prime}(b+B)-qc&=Aq^{\prime\prime\prime}
\end{aligned}
\]
Dann bestätigt man leicht, dass \(F\) in das Produkt \(fF\) durch die Substitution \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime\prime\prime};\allowbreak \ q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime},\allowbreak q^{\prime\prime\prime}\) übergeht. und somit aus \(f\) und \(F\) zusammengesetzt ist, sofern alle Zahlen \(p\), \(p^{\prime}\) usw. ganzzahlig sind. Nach der Beschreibung der einfachsten Form ist nun \(B\) entweder \(0\) oder \(\frac12 A\), also \(\frac{2B}{A}\) ganzzahlig; daraus ist auch klar, dass \(\frac{C}{A}\) stets ganzzahlig ist. Somit sind \(q^{\prime}-p\), \(p^{\prime}\), \(q^{\prime\prime\prime}-p^{\prime\prime}\), \(p^{\prime\prime\prime}\) ganzzahlig, und es bleibt nur noch zu beweisen, dass \(p\) und \(p^{\prime\prime}\) ganzzahlig sind. Es gilt aber
\SourceLeaf{283}
\[
pp+\frac{2pqB}{A}=a-\frac{qqC}{A},\quad p^{\prime\prime}p^{\prime\prime}+\frac{2p^{\prime\prime}q^{\prime\prime}B}{A}=c-\frac{q^{\prime\prime}q^{\prime\prime}C}{A}
\]
also gilt im Fall \(B=0\)
\[
pp=a-\frac{qqC}{A},\quad p^{\prime\prime}p^{\prime\prime}=c-\frac{q^{\prime\prime}q^{\prime\prime}C}{A}
\]
und daher sind \(p,p^{\prime\prime}\) ganzzahlig; gilt dagegen \(B=\frac12 A\), so ist
\[
pp+pq=a-\frac{qqC}{A},\quad p^{\prime\prime}p^{\prime\prime}+p^{\prime\prime}q^{\prime\prime}=c-\frac{q^{\prime\prime}q^{\prime\prime}C}{A}
\]
woraus ebenso leicht folgt, dass \(p\) und \(p^{\prime\prime}\) auch in diesem Fall ganzzahlig sind. Daraus schließen wir, dass \(F\) aus \(f\) und \(F\) zusammengesetzt ist. \textit{Zweiter Teil bewiesen.}

\Needspace{8\baselineskip}
\Article{255}
Die Aufgabe ist also darauf zurückgeführt, alle eigentlich primitiven Klassen der Determinante \(D\) anzugeben, durch deren Formen \(AA\) darstellbar ist. Offenbar kann \(AA\) durch jede Form dargestellt werden, deren erster Koeffizient entweder \(AA\) oder das Quadrat eines Teilers von \(A\) ist. Kann umgekehrt \(AA\) durch eine Form \(f\) dargestellt werden, indem man ihren Unbestimmten die Werte \(\alpha e\), \(\gamma e\) mit dem größten gemeinsamen Teiler \(e\) gibt, so geht die Form \(f\) durch die Substitution \(\alpha,\beta,\gamma,\delta\) in eine Form über, deren erster Koeffizient \(\frac{AA}{ee}\) ist; diese Form ist der Form \(f\) eigentlich äquivalent, wenn \(\beta\), \(\delta\) so gewählt werden, dass \(\alpha\delta-\beta\gamma=1\). Daher gibt es in jeder Klasse, durch deren Formen \(AA\) darstellbar ist, Formen, deren erster Koeffizient \(AA\) oder das Quadrat eines Teilers von \(A\) ist. Es kommt also darauf an, alle eigentlich primitiven Klassen der Determinante \(D\) zu finden, in denen solche Formen vorkommen. Das geschieht folgendermaßen: Es seien \(a,a^{\prime},a^{\prime\prime}\) usw. alle (positiven) Teiler von \(A\); man suche alle Werte des Ausdrucks \(\surd D\ (\mathrm{mod.}\,aa)\), die einschließlich der Grenzen zwischen \(0\) und \(aa-1\) liegen, bezeichne sie mit \(b,b^{\prime},b^{\prime\prime}\) usw. und setze
\[
bb-D=aac,\quad b^{\prime}b^{\prime}-D=aac^{\prime},\quad b^{\prime\prime}b^{\prime\prime}-D=aac^{\prime\prime}\text{ etc.}
\]
Die Menge der Formen \((aa,b,c)\), \((aa,b^{\prime},c^{\prime})\) usw. werde mit \(V\) bezeichnet. Dann erkennt man leicht, dass jede Klasse der Determinante \(D\), in der eine Form mit dem ersten Koeffizienten \(aa\) vorkommt, auch eine Form aus \(V\) enthalten muss. Ebenso suche man alle Formen der Determinante \(D\), deren erster Koeffizient \(a^{\prime}a^{\prime}\) ist und deren mittlerer Koeffizient einschließlich der Grenzen zwischen \(0\) und \(a^{\prime}a^{\prime}-1\) liegt, und bezeichne ihre Menge mit \(V^{\prime}\); entsprechend sei \(V^{\prime\prime}\)
\SourceLeaf{284}
die Menge solcher Formen mit dem ersten Koeffizienten \(a^{\prime\prime}a^{\prime\prime}\) usw. Aus \(V,V^{\prime},V^{\prime\prime}\) usw. entferne man alle Formen, die nicht eigentlich primitiv sind, ordne die übrigen in Klassen ein und behalte, falls mehrere zu derselben Klasse gehören, in jeder Klasse nur eine. So erhält man alle gesuchten Klassen; ihre Anzahl verhält sich zur Einheit wie die Anzahl aller eigentlich primitiven (positiven) Klassen zur Anzahl der Klassen in der Ordnung \(O\).

\textit{Beispiel.} Es sei \(D=-531\) und \(O\) die positive Ordnung, die von der uneigentlich primitiven Ordnung der Determinante \(-59\) abgeleitet ist; ihre einfachste Form ist \((6,3,90)\), also \(A=6\). Hier sind \(a,a^{\prime},a^{\prime\prime},a^{\prime\prime\prime}\) gleich \(1,2,3,6\); \(V\) enthält die Form \((1,0,531)\); \(V^{\prime}\) die Formen \((4,1,133)\), \((4,3,135)\); \(V^{\prime\prime}\) die Formen \((9,0,59)\), \((9,3,60)\), \((9,6,63)\); schließlich \(V^{\prime\prime\prime}\) die Formen \((36,3,15)\), \((36,9,17)\), \((36,15,21)\), \((36,21,27)\), \((36,27,35)\), \((36,33,45)\). Von diesen zwölf Formen müssen aber sechs entfernt werden, nämlich aus \(V^{\prime\prime}\) die zweite und dritte, aus \(V^{\prime\prime\prime}\) die erste, dritte, vierte und sechste; diese sind sämtlich abgeleitete Formen. Die sechs übrigen gehören, wie man findet, alle zu verschiedenen Klassen. Tatsächlich ist die Anzahl der eigentlich primitiven (positiven) Klassen der Determinante \(-531\) gleich \(18\), und die Anzahl der uneigentlich primitiven (positiven) Klassen der Determinante \(-59\) (oder die Anzahl der Klassen der Determinante \(-531\), die von diesen abgeleitet sind) gleich \(3\); somit verhält sich die erste Anzahl zur zweiten wie \(6\) zu \(1\).

\clearpage
%% ---- begin sections/fifth_section_256.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{256}
Die folgenden allgemeinen Bemerkungen werden diese Lösung noch deutlicher machen.

I. Ist die Ordnung \(O\) von einer eigentlich primitiven Ordnung abgeleitet, so teilt \(AA\) die Zahl \(D\); ist dagegen \(O\) uneigentlich primitiv oder von einer uneigentlich primitiven Ordnung abgeleitet, so ist \(A\) gerade, \(D\) durch \(\frac14 AA\) teilbar und der Quotient \(\equiv1\ (\mathrm{mod.}\,4)\). Somit teilt das Quadrat jedes Teilers von \(A\) entweder \(D\) selbst oder wenigstens \(4D\), und im letzteren Fall ist der Quotient stets \(\equiv1\ (\mathrm{mod.}\,4)\).

II. Teilt \(aa\) die Zahl \(D\), so sind alle Werte des Ausdrucks \(\surd D\ (\mathrm{mod.}\,aa)\), die zwischen \(0\) und \(aa-1\) liegen, gleich \(0,a,2a\ldots aa-a\), und \(a\) ist daher die Anzahl der Formen in \(V\); eigentlich primitiv sind darunter aber nur so viele, wie es unter den Zahlen
\[
\frac{D}{aa},\quad\frac{D}{aa}-1,\quad\frac{D}{aa}-4\ldots\frac{D}{aa}-(a-1)^2
\]
\SourceLeaf{285}
solche gibt, die mit \(a\) keinen gemeinsamen Teiler haben. Ist \(a=1\), so besteht \(V\) aus einer einzigen Form, \((1,0,-D)\), die stets eigentlich primitiv ist. Ist \(a\) gleich \(2\) oder irgendeiner Potenz von \(2\), so ist die Hälfte jener \(a\) Zahlen gerade, die andere ungerade; daher gibt es in \(V\) \(\frac12 a\) eigentlich primitive Formen. Ist \(a\) eine andere Primzahl \(p\) oder eine Potenz der Primzahl \(p\), so sind drei Fälle zu unterscheiden: Alle jene \(a\) Zahlen sind zu \(a\) teilerfremd und somit alle Formen in \(V\) eigentlich primitiv, wenn \(\frac{D}{aa}\) nicht durch \(p\) teilbar und zugleich quadratischer Nichtrest modulo \(p\) ist; teilt dagegen \(p\) die Zahl \(\frac{D}{aa}\), so gibt es in \(V\) \(\frac{(p-1)a}{p}\) eigentlich primitive Formen; ist schließlich \(\frac{D}{aa}\) quadratischer Rest modulo \(p\) und nicht durch \(p\) teilbar, so gibt es in \(V\) \(\frac{(p-2)a}{p}\) eigentlich primitive Formen. Das alles lässt sich ohne Mühe beweisen. Setzt man allgemein \(a=2^\nu p^\pi q^\chi r^\rho\ldots\), wobei \(p,q,r\) usw. verschiedene ungerade Primzahlen bezeichnen, so ist die Anzahl der eigentlich primitiven Formen in \(V\) gleich \(NPQR\ldots\), wobei man setzen muss
\[
\begin{aligned}
N&=1\quad(\text{wenn }\nu=0)\text{ oder }N=2^{\nu-1}\ (\text{wenn }\nu>0)\\
P&=p^\pi\quad(\text{wenn }\tfrac{D}{aa}\text{ quadratischer Nichtrest modulo }p\text{ ist})\text{ oder}\\
P&=(p-1)p^{\pi-1}\quad(\text{wenn }\tfrac{D}{aa}\text{ durch }p\text{ teilbar ist})\text{ oder}\\
P&=(p-2)p^{\pi-1}\quad(\text{wenn }\tfrac{D}{aa}\text{ quadratischer Rest modulo }p\\ &\qquad\text{und nicht durch }p\text{ teilbar ist})
\end{aligned}
\]
und \(Q,R\) usw. aus \(q,r\) usw. ebenso bestimmen muss wie \(P\) aus \(p\).

III. Teilt \(aa\) die Zahl \(D\) nicht, so ist \(\frac{4D}{aa}\) ganzzahlig und \(\equiv1\ (\mathrm{mod.}\,4)\), und die Werte des Ausdrucks \(\surd D\ (\mathrm{mod.}\,aa)\) sind \(\frac12 a,\frac32 a,\frac52 a\ldots aa-\frac12 a\). Somit ist die Anzahl der Formen in \(V\) gleich \(a\); eigentlich primitiv sind darunter aber nur so viele, wie es unter den Zahlen
\[
\frac{D}{aa}-\tfrac14,\quad\frac{D}{aa}-\tfrac94,\quad\frac{D}{aa}-\tfrac{25}{4}\quad\ldots\quad\frac{D}{aa}-(a-\tfrac12)^2
\]
solche gibt, die zu \(a\) teilerfremd sind. Gilt \(\frac{4D}{aa}\equiv1\ (\mathrm{mod.}\,8)\), so sind alle diese Zahlen gerade, und es gibt daher in \(V\) keine eigentlich primitive Form; gilt dagegen \(\frac{4D}{aa}\equiv5\ (\mathrm{mod.}\,8)\). so sind alle jene Zahlen ungerade und somit alle Formen in \(V\) eigentlich primitiv, wenn \(a\) gleich \(2\) oder einer Potenz von \(2\) ist. Allgemein gibt es in diesem Fall in \(V\) so viele eigentlich primitive Formen, wie unter jenen Zahlen durch keinen ungeraden Primteiler von \(a\) teilbar sind. Diese Anzahl ist \(NPQR\ldots\), wenn \(a=2^\nu p^\pi q^\chi r^\rho\ldots\), wobei man \(N=2^\nu\) setzen und \(P,Q,R\) usw. aus \(p,q,r\) usw. ebenso ableiten muss wie im vorigen Fall.

\SourceLeaf{286}
IV. Auf diese Weise lassen sich also die Anzahlen der eigentlich primitiven Formen in \(V,V^{\prime},V^{\prime\prime}\) usw. bestimmen. Für die Summe all dieser Anzahlen findet man ohne große Mühe die folgende allgemeine Regel: Ist \(A=2^\nu\mathfrak{A}^\alpha\mathfrak{B}^\beta\mathfrak{C}^\gamma\ldots\), wobei \(\mathfrak A,\mathfrak B,\mathfrak C\) usw. verschiedene ungerade Primzahlen bezeichnen, so ist die Gesamtzahl aller eigentlich primitiven Formen in \(V,V^{\prime},V^{\prime\prime}\) usw. \(=\frac{A\mathfrak{nabc}\ldots}{2\mathfrak{ABC}\ldots}\), wobei man setzen muss
\[
\begin{aligned}
\mathfrak n&=1\ (\text{wenn }\tfrac{4D}{AA}\equiv1,\ \mathrm{mod.}\,8),\text{ oder}\\
\mathfrak n&=2\ (\text{wenn }\tfrac{D}{AA}\text{ ganzzahlig ist}),\text{ oder}\\
\mathfrak n&=3\ (\text{wenn }\tfrac{4D}{AA}\equiv5,\ \mathrm{mod.}\,8);\text{ ferner}\\
\mathfrak a&=\mathfrak A\ (\text{wenn }\mathfrak A\text{ ein Teiler von }\tfrac{4D}{AA}\text{ ist}),\text{ oder}\\
\mathfrak a&=\mathfrak A\pm1\ (\text{wenn }\mathfrak A\text{ kein Teiler von }\tfrac{4D}{AA}\text{ ist,}\\ &\qquad\text{mit dem oberen Vorzeichen}\\
&\qquad\text{oder dem unteren, je nachdem, ob }\tfrac{4D}{AA}\text{ quadratischer Nichtrest}\\ &\qquad\text{oder quadratischer Rest modulo }\mathfrak A\text{ ist})
\end{aligned}
\]
und schließlich \(\mathfrak b,\mathfrak c\) usw. aus \(\mathfrak B,\mathfrak C\) ebenso ableiten muss wie \(\mathfrak a\) aus \(\mathfrak A\). Den Beweis hier ausführlicher darzustellen. erlaubt die Kürze nicht.

V. Was nun die Anzahl der Klassen betrifft, die durch die eigentlich primitiven Formen in \(V,V^{\prime},V^{\prime\prime}\) usw. gegeben werden, so sind die folgenden drei Fälle zu unterscheiden.

\textit{Erstens}: Ist \(D\) eine negative Zahl, so bildet jede eigentlich primitive Form in \(V,V^{\prime}\) usw. eine eigene Klasse; die Anzahl der gesuchten Klassen wird also durch die Formel der vorigen Bemerkung ausgedrückt, mit zwei Ausnahmen, nämlich wenn \(\frac{4D}{AA}\) entweder \(=-4\) oder \(=-3\) ist, also wenn \(D\) entweder \(=-AA\) oder \(=-\frac34 AA\) ist. Zum Beweis dieses Satzes muss offenbar nur gezeigt werden, dass zwei verschiedene Formen aus \(V,V^{\prime},V^{\prime\prime}\) usw. nicht eigentlich äquivalent sein können. Wir nehmen also an, \((hh,i,k)\), \((h^{\prime}h^{\prime},i^{\prime},k^{\prime})\) seien zwei verschiedene eigentlich primitive Formen aus \(V,V^{\prime},V^{\prime\prime}\) usw., die derselben Klasse angehören, und die erste gehe durch die eigentliche Substitution \(\alpha,\beta,\gamma,\delta\) in die zweite über. Dann haben wir die Gleichungen
\[
\begin{gathered}\alpha\delta-\beta\gamma=1,\\ hh\alpha\alpha+2i\alpha\gamma+k\gamma\gamma=h^{\prime}h^{\prime},\\ hh\alpha\beta+i(\alpha\delta+\beta\gamma)+k\gamma\delta=i^{\prime}\end{gathered}
\]
Daraus folgt leicht, \textit{erstens}, dass \(\gamma\) gewiss nicht \(=0\) ist (woraus \(\alpha=\pm1\), \(hh=h^{\prime}h^{\prime}\), \(i^{\prime}\equiv i\ (\mathrm{mod.}\,hh)\) folgen würden und damit die Identität der vorgelegten Formen, entgegen der
\SourceLeaf{287}
Annahme); \textit{zweitens}, dass \(\gamma\) durch den größten gemeinsamen Teiler der Zahlen \(h,h^{\prime}\) teilbar ist; (setzt man nämlich diesen Teiler \(=r\), so teilt er offenbar auch \(2i,2i^{\prime}\), ist aber zu \(k\) teilerfremd; ferner teilt \(rr\) die Zahl \(hhk-h^{\prime}h^{\prime}k^{\prime}=ii-i^{\prime}i^{\prime}\), woraus leicht folgt, dass \(r\) auch \(i-i^{\prime}\) teilt. Nun gilt aber \(\alpha i^{\prime}-\beta h^{\prime}h^{\prime}=\alpha i+\gamma k\), also ist \(\gamma k\) und somit auch \(\gamma\) durch \(r\) teilbar); \textit{drittens}, dass \((\alpha hh+\gamma i)^2-D\gamma\gamma=hhh^{\prime}h^{\prime}\). Setzt man also \(\alpha hh+\gamma i=rp\), \(\gamma=rq\), so sind \(p\) und \(q\) ganze Zahlen, von denen die zweite nicht \(=0\) ist, und es gilt \(pp-Dqq=\frac{hhh^{\prime}h^{\prime}}{rr}\). Nun ist \(\frac{hhh^{\prime}h^{\prime}}{rr}\) die kleinste durch \(hh\) und \(h^{\prime}h^{\prime}\) zugleich teilbare Zahl und teilt somit \(AA\) und daher auch \(4D\). Also ist \(\frac{4Drr}{hhh^{\prime}h^{\prime}}\) eine (negative) ganze Zahl; setzt man sie \(=-e\), so gilt \(pp-Dqq=-\frac{4D}{e}\) oder \(4=(\frac{2rp}{hh^{\prime}})^2+eqq\). In dieser Gleichung muss der Term \((\frac{2rp}{hh^{\prime}})^2\), als Quadrat kleiner als \(4\), entweder \(0\) oder \(1\) sein. Im ersten Fall gilt \(eqq=4\) und \(D=-(\frac{hh^{\prime}}{rq})^2\); daraus folgt, dass \(\frac{4D}{AA}\) ein mit negativem Vorzeichen versehenes Quadrat ist und somit gewiss nicht \(\equiv1\ (\mathrm{mod.}\,4)\), also \(O\) weder eine uneigentlich primitive noch eine von einer uneigentlich primitiven Ordnung abgeleitete Ordnung ist. Daher ist \(\frac{D}{AA}\) ganzzahlig, woraus leicht folgt, dass \(e\) durch \(4\) teilbar ist, dass \(qq=1\), \(D=-(\frac{hh^{\prime}}{r})^2\) gilt und auch \(\frac{AA}{D}\) ganzzahlig ist. Somit muss \(D=-AA\) oder \(\frac{D}{AA}=-1\) gelten; dies ist die erste Ausnahme. Im zweiten Fall ist \(eqq=3\), also \(e=3\) und \(4D=-3(\frac{hh^{\prime}}{r})^2\); daher ist \(3(\frac{hh^{\prime}}{rA})^2\) eine ganze Zahl, die, da sie mit dem ganzzahligen Quadrat \((\frac{rA}{hh^{\prime}})^2\) multipliziert \(3\) ergibt, nur \(3\) sein kann. Somit gilt \(4D=-3AA\) oder \(D=-\frac34 AA\); dies ist die zweite Ausnahme. In allen übrigen Fällen gehören also sämtliche eigentlich primitiven Formen in \(V,V^{\prime},V^{\prime\prime}\) usw. zu verschiedenen Klassen. --- Für die Ausnahmefälle genügt es, die Ergebnisse einer nicht schwierigen Untersuchung anzugeben, die wir hier der Kürze wegen weglassen müssen. Im ersten Fall gehören von den eigentlich primitiven Formen in \(V,V^{\prime},V^{\prime\prime}\) usw. stets je zwei, im zweiten je drei zu derselben Klasse; somit ist die Gesamtzahl aller gesuchten Klassen im ersten Fall die Hälfte, im zweiten ein Drittel des Wertes des in der vorigen Bemerkung angegebenen Ausdrucks.

\textit{Zweitens}: Ist \(D\) eine positive Quadratzahl, so bildet jede eigentlich primitive Form in \(V,V^{\prime},V^{\prime\prime}\) usw. ausnahmslos eine eigene Klasse. Nehmen wir nämlich an, \((hh,i,k)\), \((h^{\prime}h^{\prime},i^{\prime},k^{\prime})\) seien zwei solche verschiedenen eigentlich äquivalenten Formen, und die erste gehe durch die eigentliche Substitution \(\alpha,\beta,\gamma,\delta\) in die zweite über. Dann gelten offenbar auch hier alle Überlegungen des vorigen Falls, in denen nicht vorausgesetzt wird, dass \(D\) negativ ist. Bezeichnen also \(p,q,r\)
\SourceLeaf{288}
dasselbe wie dort, so ist auch hier \(\frac{4Drr}{hhh^{\prime}h^{\prime}}\) ganzzahlig, nun aber positiv statt negativ und außerdem ein Quadrat. Setzt man es \(=gg\), so ist \((\frac{2rp}{hh^{\prime}})^2-ggqq=4\), \textit{was widersinnig ist,} da die Differenz zweier Quadrate nicht \(4\) sein kann, wenn das kleinere Quadrat nicht \(0\) ist. Die Annahme kann daher nicht bestehen.

Für den \textit{dritten} Fall dagegen, in dem \(D\) eine positive Nichtquadratzahl ist, haben wir bisher keine allgemeine Regel, um die Anzahl der eigentlich primitiven Formen in \(V,V^{\prime},V^{\prime\prime}\) usw. mit der Anzahl der daraus entstehenden verschiedenen Klassen zu vergleichen. Wir können allerdings sagen, dass die zweite Anzahl der ersten entweder gleich oder ein Teiler von ihr ist. Wir haben sogar einen besonderen Zusammenhang zwischen dem Quotienten dieser Zahlen und den kleinsten Werten von \(t,u\), die der Gleichung \(tt-Duu=AA\) genügen, entdeckt; ihn hier darzustellen würde aber zu weit führen. Ob sich jener Quotient in allen Fällen allein durch Betrachtung der Zahlen \(D,A\) erkennen lässt (wie in den vorigen Fällen), darüber können wir nichts Sicheres sagen. Hier sind einige Beispiele, deren Anzahl jeder leicht vermehren kann. Für \(D=13\), \(A=2\) ist die Anzahl der eigentlich primitiven Formen in \(V\) usw. gleich \(3\); alle sind äquivalent, bilden also nur eine Klasse. Für \(D=37\), \(A=2\) gibt es ebenfalls drei eigentlich primitive Formen in \(V\) usw., die zu drei verschiedenen Klassen gehören; für \(D=588\), \(A=7\) gibt es acht eigentlich primitive Formen in \(V\) usw., die vier Klassen bilden; für \(D=867\), \(A=17\) gibt es in \(V\) usw. \(18\) eigentlich primitive Formen, ebenso viele für \(D=1445\), \(A=17\), die aber bei der ersten Determinante in zwei, bei der zweiten in sechs Klassen zerfallen.

VI. Wendet man diese allgemeine Theorie auf den Fall an. in dem \(O\) eine uneigentlich primitive Ordnung ist, so folgt: Die Anzahl der Klassen in dieser Ordnung verhält sich zur Gesamtzahl aller Klassen in der eigentlich primitiven Ordnung wie \(1\) zur Anzahl der verschiedenen eigentlich primitiven Klassen, die durch die drei Formen \((1,0,-D)\), \((4,1,\frac{1-D}{4})\), \((4,3,\frac{9-D}{4})\) gebildet werden. Dabei entsteht eine einzige Klasse, wenn \(D\equiv1\ (\mathrm{mod.}\,8)\), weil in diesem Fall die zweite und dritte Form uneigentlich primitiv sind; gilt dagegen \(D\equiv5\ (\mathrm{mod.}\,8)\), so sind alle drei Formen eigentlich primitiv und ergeben ebenso viele verschiedene Klassen, wenn \(D\) negativ ist, mit der einzigen Ausnahme \(D=-3\), bei der sie eine einzige Klasse bilden. Schließlich gehört der Fall, dass \(D\) positiv ist (von der Form \(8n+5\)), zu denen, für die bisher eine allgemeine Regel fehlt. Wir können aber sagen, dass jene drei Formen in diesem Fall
\SourceLeaf{289}
entweder zu drei verschiedenen Klassen oder zu einer einzigen gehören, niemals zu zweien. Denn gehören die Formen \((1,0,-D)\), \((4,1,\frac{1-D}{4})\), \((4,3,\frac{9-D}{4})\) jeweils zu den Klassen \(K,K^{\prime},K^{\prime\prime}\), so gilt offenbar \(K+K^{\prime}=K^{\prime}\), \(K^{\prime}+K^{\prime}=K^{\prime\prime}\); nimmt man also an, dass \(K\) und \(K^{\prime}\) identisch sind, so sind auch \(K^{\prime}\) und \(K^{\prime\prime}\) identisch. Nimmt man ebenso \(K\) und \(K^{\prime\prime}\) als identisch an, so sind es auch \(K^{\prime}\) und \(K^{\prime\prime}\); da schließlich \(K^{\prime}+K^{\prime\prime}=K\) gilt, folgt aus der Annahme, \(K^{\prime}\) und \(K^{\prime\prime}\) seien identisch, dass auch \(K\) und \(K^{\prime\prime}\) zusammenfallen. Somit sind entweder alle drei Klassen \(K,K^{\prime},K^{\prime\prime}\) verschieden oder alle drei identisch. \textit{Zum Beispiel} gibt es unterhalb von \(600\) \(75\) Zahlen der Form \(8n+5\), darunter \(16\) Determinanten, für die der erste Fall gilt, bei denen also die Anzahl der Klassen in der eigentlich primitiven Ordnung dreimal so groß ist wie in der uneigentlich primitiven, nämlich \(37,\allowbreak 101,\allowbreak 141,\allowbreak 189,\allowbreak 197,\allowbreak 269.\ 325,\allowbreak 333,\allowbreak 349,\allowbreak 373,\allowbreak 381,\allowbreak 389,\allowbreak 405,\allowbreak 485,\allowbreak 557,\allowbreak 573\); für die übrigen \(59\) gilt der zweite Fall, die Klassenzahl ist also in beiden Ordnungen gleich.

VII. Es ist kaum nötig zu bemerken, dass man durch die vorige Untersuchung nicht nur die Klassenzahlen verschiedener Ordnungen derselben Determinante vergleichen kann, sondern dass sie auch auf beliebige verschiedene Determinanten anwendbar ist, deren Verhältnis ein Verhältnis von Quadraten ist. Bezeichnet nämlich \(O\) irgendeine Ordnung der Determinante \(dmm\) und \(O^{\prime}\) eine Ordnung der Determinante \(dm^{\prime}m^{\prime}\), so lässt sich \(O\) mit der eigentlich primitiven Ordnung der Determinante \(dmm\) vergleichen und diese mit der von der eigentlich primitiven Ordnung der Determinante \(d\) abgeleiteten Ordnung, oder, was hinsichtlich der Klassenzahl auf dasselbe hinausläuft, mit dieser Ordnung selbst; mit derselben lässt sich auf genau ähnliche Weise die Ordnung \(O^{\prime}\) vergleichen.

\clearpage
%% ---- begin sections/fifth_section_257.tex (inlined; the line after its last line continues the line that input it)
\Needspace{11\baselineskip}
\begin{center}
\textit{Die Anzahl der ambigen Klassen.}
\end{center}

\Article{257}
Unter allen Klassen in einer gegebenen Ordnung einer gegebenen Determinante verlangen besonders die ambigen Klassen eine ausführlichere Untersuchung; die Bestimmung ihrer Anzahl wird uns den Weg zu vielem anderen öffnen. Es genügt aber, diese Anzahl nur in der eigentlich primitiven Ordnung zu bestimmen, da sich die übrigen Fälle leicht auf diesen zurückführen lassen. Wir werden dazu zuerst zeigen, wie man alle eigentlich primitiven ambigen Formen \((A,B,C)\) der vorgelegten Determinante \(D\) findet, in denen entweder \(B=0\) oder \(B=\frac12 A\) gilt, und dann, wie man aus ihrer Anzahl die Anzahl aller eigentlich primitiven ambigen Klassen der Determinante \(D\) gewinnt.

\SourceLeaf{290}
I. Alle eigentlich primitiven Formen \((A,0,C)\) der Determinante \(D\) findet man offenbar, indem man für \(A\) die einzelnen Teiler von \(D\) (sowohl positiv als auch negativ) nimmt, für die \(C=-\frac{D}{A}\) zu \(A\) teilerfremd ist. Ist also \(D=1\), so gibt es zwei solche Formen, \((1,0,-1)\), \((-1,0,1)\); ebenso viele, wenn \(D=-1\), nämlich \((1,0,1)\), \((-1,0,-1)\); ist \(D\) eine Primzahl oder eine Primzahlpotenz (mit positivem oder negativem Vorzeichen), so gibt es vier: \((1,0,-D)\), \((-1,0,D)\), \((D,0,-1)\), \((-D,0,1)\). Ist allgemein \(D\) durch \(n\) verschiedene Primzahlen teilbar (zu denen hier auch \(2\) gerechnet werden muss), so gibt es insgesamt \(2^{n+1}\) solche Formen. Setzt man nämlich \(D=\pm PQR\ldots\), wobei \(P,Q,R\) usw. verschiedene Primzahlen oder Potenzen verschiedener Primzahlen bezeichnen, deren Anzahl \(=n\) ist, so sind die Werte von \(A\) gleich \(1,P,Q,R\) usw. und den Produkten aus beliebig vielen dieser Zahlen. Nach der Kombinationslehre ist die Anzahl dieser Werte \(2^n\); sie muss aber verdoppelt werden, da man jedem Wert sowohl ein positives als auch. ein negatives Vorzeichen geben muss.

II. Ebenso erhält man alle eigentlich primitiven Formen \((2B,B,C)\) der Determinante \(D\), indem man für \(B\) alle Teiler von \(D\) (positiv und negativ) nimmt, für die \(C=\frac12(B-\frac{D}{B})\) ganzzahlig und zu \(2B\) teilerfremd ist. Da \(C\) notwendig ungerade sein muss und daher \(CC\equiv1\ (\mathrm{mod.}\,8)\) gilt, folgt aus \(D=BB-2BC=(B-C)^2-CC\), dass \(D\) entweder \(\equiv3\ (\mathrm{mod.}\,4)\) ist, wenn \(B\) ungerade ist, oder \(\equiv0\ (\mathrm{mod.}\,8)\), wenn \(B\) gerade ist; ist also \(D\) einer der Zahlen \(1,2,4,5,6\) modulo \(8\) kongruent, so gibt es keine solchen Formen. Gilt \(D\equiv3\ (\mathrm{mod.}\,4)\), so ist \(C\) ganzzahlig und ungerade, welchen Teiler von \(D\) man auch für \(B\) nimmt; damit aber \(C\) mit \(2B\) keinen gemeinsamen Teiler hat, muss \(B\) so gewählt werden, dass \(\frac{D}{B}\) zu \(B\) teilerfremd ist. Daher gibt es für \(D=-1\) zwei Formen, \((2,1,1)\), \((-2.\ -1,-1)\), und allgemein erkennt man leicht: Ist die Anzahl aller Primzahlen, die \(D\) teilen, gleich \(n\), so entstehen insgesamt \(2^{n+1}\) Formen. --- Ist \(D\) durch \(8\) teilbar, so wird \(C\) ganzzahlig, wenn man für \(B\) irgendeinen geraden Teiler von \(\frac12 D\) nimmt; die andere Bedingung, dass \(C=\frac12 B-\frac{D}{2B}\) zu \(2B\) teilerfremd sein soll, erfüllt man \textit{erstens}, indem man für \(B\) alle Teiler von \(D\) nimmt, die das Doppelte einer ungeraden Zahl sind und für die \(\frac{D}{B}\) mit \(B\) keinen gemeinsamen Teiler hat. Ihre Anzahl (unter Berücksichtigung der verschiedenen Vorzeichen) ist \(2^{n+1}\), wenn \(D\) durch \(n\) verschiedene ungerade Primzahlen teilbar angenommen wird; \textit{zweitens}, indem man für \(B\) alle durch vier teilbaren Teiler von
\SourceLeaf{291}
\(\frac12 D\) nimmt, für die \(\frac{D}{2B}\) zu \(B\) teilerfremd ist. Ihre Anzahl ist ebenfalls \(2^{n+1}\), sodass es in diesem Fall insgesamt \(2^{n+2}\) solche Formen gibt. Setzt man nämlich \(D=\pm2^\mu PQR\ldots\), wobei \(\mu\) einen Exponenten größer als \(2\) bezeichnet und \(P,Q,R\) verschiedene ungerade Primzahlen oder Potenzen solcher Primzahlen bezeichnen, deren Anzahl \(n\) ist, so kann man \textit{sowohl} für \(\frac12 B\) \textit{als auch} für \(\frac{D}{2B}\) die Werte \(1,P,Q,R\) usw. und die Produkte aus beliebig vielen dieser Zahlen mit positivem und negativem Vorzeichen nehmen.

Aus allem folgt: Wird \(D\) durch \(n\) verschiedene ungerade Primzahlen teilbar angenommen (mit \(n=0\), wenn \(D=\pm1\) oder \(\pm2\) oder eine Zweierpotenz vorliegt), so ist die Anzahl aller eigentlich primitiven Formen \((A,B,C)\), in denen \(B\) entweder \(0\) oder \(\frac12 A\) ist, gleich \(2^{n+1}\), wenn \(D\) entweder \(\equiv1\) oder \(\equiv5\ (\mathrm{mod.}\,8)\) ist; gleich \(2^{n+2}\), wenn \(D\equiv2,3,4,6\text{ oder }7\ (\mathrm{mod.}\,8)\); und schließlich gleich \(2^{n+3}\), wenn \(D\equiv0\ (\mathrm{mod.}\,8)\). Vergleichen wir diese Anzahl mit dem, was wir in Artikel 231 für die Anzahl aller möglichen Charaktere primitiver Formen der Determinante \(D\) angegeben haben, so sehen wir, dass jene in allen Fällen genau doppelt so groß ist wie diese. Ist \(D\) negativ, so gibt es unter jenen Formen offenbar ebenso viele positive wie negative.

\clearpage
%% ---- begin sections/fifth_section_258_260.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{258}
Alle im vorigen Artikel gefundenen Formen gehören offenbar zu ambigen Klassen, und umgekehrt muss jede eigentlich primitive ambige Klasse der Determinante \(D\) mindestens eine jener Formen enthalten. Denn in einer solchen Klasse gibt es gewiss ambige Formen, und jeder eigentlich primitiven ambigen Form \((a,b,c)\) der Determinante \(D\) ist eine der Formen des vorigen Artikels äquivalent, nämlich entweder
\[
(a,0,-\tfrac{D}{a})\text{ oder }(a,\tfrac12 a,\tfrac14 a-\tfrac{D}{a})
\]
je nachdem, ob \(b\) entweder \(\equiv0\) oder \(\equiv\frac12 a\ (\mathrm{mod.}\,a)\) ist. Die Aufgabe ist also darauf zurückgeführt, zu untersuchen, wie viele verschiedene Klassen jene Formen bilden.

Ist die Form \((a,0,c)\) unter den Formen des vorigen Artikels, so kommt auch die Form \((c,0,a)\) darunter vor und ist stets von ihr verschieden, mit der einzigen Ausnahme \(a=c=\pm1\), also \(D=-1\), die wir vorerst beiseitelassen. Da diese Formen offenbar derselben Klasse angehören, genügt es, eine zu behalten; wir entfernen diejenige, deren erster Koeffizient größer als der dritte ist. Auch den Fall \(a=-c=\pm1\) oder \(D=1\) lassen wir beiseite. So können wir alle Formen
\SourceLeaf{292}
$(A,0,C)$ auf die Hälfte ihrer Anzahl reduzieren, indem wir von je zweien stets eine behalten; in allen übrigen gilt $A<\sqrt{\pm D}$.

Kommt ebenso unter den Formen des vorigen Artikels die Form $(2b,b,c)$ vor, so findet sich darunter auch
\[
(4c-2b,\ 2c-b,\ c)=\left(-\frac{2D}{b},\ -\frac{D}{b},\ c\right)
\]
die ihr eigentlich äquivalent und von ihr verschieden ist, mit der einzigen Ausnahme $c=b=\pm1$ oder $D=-1$, die wir beiseitelassen. Von diesen beiden Formen genügt es, diejenige zu behalten, deren erster Koeffizient kleiner als der erste Koeffizient der anderen ist (dem Betrag nach gleich und im Vorzeichen verschieden können sie in diesem Fall nicht sein). Somit lassen sich auch alle Formen $(2B,B,C)$ auf die Hälfte ihrer Anzahl reduzieren, indem man von je zweien stets eine entfernt; in den übrigen gilt $B<\frac{D}{B}$ oder $B<\sqrt{\pm D}$. So bleibt von allen Formen des vorigen Artikels nur die Hälfte übrig. Ihre Menge bezeichnen wir mit $W$, und es bleibt nur zu zeigen, wie viele verschiedene Klassen aus diesen Formen entstehen. Ist $D$ negativ, so gibt es offenbar in $W$ ebenso viele positive wie negative Formen.

I. Ist $D$ negativ, so gehören die einzelnen Formen in $W$ zu verschiedenen Klassen. Denn alle Formen $(A,0,C)$ sind reduziert; ebenso sind alle Formen $(2B,B,C)$ reduziert, außer denen, in denen $C<2B$ gilt. In einer solchen Form ist $2C<2B+C$; daher gilt (weil $B<\frac{D}{B}$, \textit{das heißt}\ $B<2C-B$, also $2B<2C$ oder $B<C$) $2C-2B<C$ und $C-B<\frac12 C$, und somit ist $(C,C-B,C)$, die jener offenbar äquivalent ist, eine reduzierte Form. So erhält man ebenso viele reduzierte Formen, wie es Formen in $W$ gibt. Da darunter offenbar weder identische noch entgegengesetzte Formen vorkommen können (mit der einzigen Ausnahme $C-B=0$, bei der $B=C=\pm1$, also $D=-1$ gilt und die wir bereits beiseitegelassen haben), gehören alle zu verschiedenen Klassen. Daraus folgt: Die Anzahl aller eigentlich primitiven ambigen Klassen der Determinante $D$ ist gleich der Anzahl der Formen in $W$ oder der Hälfte der Anzahl der Formen des vorigen Artikels. Im Ausnahmefall $D=-1$ ergibt sich durch Ausgleich dasselbe: Es gibt zwei Klassen; zur einen gehören die Formen $(1,0,1)$, $(2,1,1)$, zur anderen $(-1,0,-1)$, $(-2,-1,-1)$. Allgemein ist also bei negativer Determinante die Anzahl aller eigentlich primitiven ambigen Klassen gleich der Anzahl aller
\SourceLeaf{293}
zuweisbaren Charaktere primitiver Formen dieser Determinante; die Anzahl der positiven eigentlich primitiven ambigen Klassen ist dagegen halb so groß.

II. Ist $D$ eine positive Quadratzahl $=hh$, so lässt sich ohne große Mühe beweisen, dass die einzelnen Formen in $W$ zu verschiedenen Klassen gehören. In diesem Fall können wir aber auf folgende Weise noch kürzer zur Lösung gelangen. Nach Artikel 210 enthält jede eigentlich primitive ambige Klasse der Determinante $hh$ und keine andere Klasse genau eine reduzierte Form $(a,h,0)$, in der $a$ ein Wert des Ausdrucks $\sqrt{1}\ (\mathrm{mod.}\ 2h)$ ist, der zwischen $0$ und $2h-1$ einschließlich der Grenzen liegt. Es gibt also so viele eigentlich primitive ambige Klassen der Determinante $hh$, wie dieser Ausdruck Werte hat. Aus Artikel 105 folgt ohne Mühe, dass die Anzahl dieser Werte $2^n$ oder $2^{n+1}$ oder $2^{n+2}$ ist, je nachdem, ob $h$ ungerade, das Doppelte einer ungeraden Zahl oder durch vier teilbar ist, also je nachdem, ob $D\equiv1$ oder $\equiv4$ oder $\equiv0\ (\mathrm{mod.}\ 8)$ gilt; dabei bezeichnet $n$ die Anzahl der verschiedenen ungeraden Primteiler von $h$ oder von $D$. Somit ist die Anzahl der eigentlich primitiven ambigen Klassen stets die Hälfte der Gesamtzahl aller im vorigen Artikel gefundenen Formen oder gleich der Anzahl der Formen in $W$ oder aller möglichen Charaktere.

III. Ist $D$ eine positive Nichtquadratzahl, so leiten wir aus jeder Form $(A,B,C)$ in $W$ eine andere Form $(A,B^{\prime},C^{\prime})$ ab, indem wir $B^{\prime}\equiv B\ (\mathrm{mod.}\ A)$ zwischen den Grenzen $\sqrt{D}$ und $\sqrt{D}\mp A$ nehmen (mit dem oberen oder unteren Vorzeichen, je nachdem, ob $A$. positiv oder negativ ist) und $C^{\prime}=\frac{B^{\prime}B^{\prime}-D}{A}$ setzen; die Menge dieser Formen bezeichnen wir mit $W^{\prime}$. Offenbar sind sie eigentlich primitive ambige Formen der Determinante $D$ und sämtlich voneinander verschieden; außerdem sind sie alle reduziert. Gilt nämlich $A<\sqrt{D}$, so ist $B^{\prime}$ offenbar $<\sqrt{D}$ und positiv; ferner gilt $B^{\prime}>\sqrt{D}\mp A$, also $A>\sqrt{D}-B^{\prime}$, und somit liegt $A$, positiv genommen, gewiss zwischen $\sqrt{D}+B^{\prime}$ und $\sqrt{D}-B^{\prime}$. Gilt dagegen $A>\sqrt{D}$, so kann nicht $B=0$ sein (solche Formen haben wir ja entfernt), sondern es muss $B=\frac12 A$ gelten; daher ist $B^{\prime}$ dem Betrag nach gleich $\frac12 A$ und dem Vorzeichen nach positiv (denn wegen $A<2\sqrt{D}$ liegt $\pm\frac12 A$ zwischen den für $B^{\prime}$ festgelegten Grenzen und ist $B$ modulo $A$ kongruent, also $B^{\prime}=\pm\frac12 A$). Somit gilt $B^{\prime}<\sqrt{D}$, woraus $2B^{\prime}<\sqrt{D}+B^{\prime}$ oder $A<\sqrt{D}+B^{\prime}$ folgt; daher liegt $\pm A$ notwendig zwischen den Grenzen $\sqrt{D}+B^{\prime}$ und $\sqrt{D}-B^{\prime}$. Schließlich enthält $W^{\prime}$ alle reduzierten eigentlich primitiven ambigen Formen der Determinante $D$. Ist nämlich $(a,b,c)$ eine solche Form, so gilt entweder $b\equiv0$ oder $b\equiv\frac12 a\ (\mathrm{mod.}\ a)$. Im ersten Fall kann offenbar nicht $b<a$ und somit auch nicht $a>\sqrt{D}$ gelten, weshalb die Form $\left(a,0,-\frac{D}{a}\right)$ gewiss
\SourceLeaf{294}
in $W$ und die entsprechende Form $(a,b,c)$ in $W^{\prime}$ enthalten ist; im zweiten Fall gilt gewiss $a<2\sqrt{D}$, also liegt $\left(a,\allowbreak \frac12 a,\allowbreak \frac14 a-\frac{D}{a}\right)$ in $W$ und die entsprechende Form $(a,b,c)$ in $W^{\prime}$. Daraus folgt, dass die Anzahl der Formen in $W$ gleich der Anzahl aller reduzierten eigentlich primitiven ambigen Formen der Determinante $D$ ist. Da aber jede ambige Klasse \textit{zwei} reduzierte ambige Formen enthält (Artikel 187, 194), ist die Anzahl aller eigentlich primitiven ambigen Klassen der Determinante $D$ halb so groß wie die Anzahl der Formen in $W$ oder wie die Anzahl aller zuweisbaren Charaktere.

\Needspace{8\baselineskip}
\Article{259}
Die Anzahl der uneigentlich primitiven ambigen Klassen einer gegebenen Determinante $D$ ist stets gleich der Anzahl der eigentlich primitiven ambigen Klassen derselben Determinante. Es sei $K$ die Hauptklasse, und $K^{\prime}$, $K^{\prime\prime}$ usw. seien die übrigen eigentlich primitiven ambigen Klassen dieser Determinante; $L$ sei irgendeine uneigentlich primitive ambige Klasse derselben Determinante, \textit{zum Beispiel}\ diejenige, in der die Form $(2,1,\frac12-\frac12 D)$ liegt. Durch Komposition der Klasse $L$ mit $K$ entsteht also die Klasse $L$ selbst. Aus der Komposition der Klasse $L$ mit $K^{\prime}$, $K^{\prime\prime}$ usw. mögen jeweils die Klassen $L^{\prime}$, $L^{\prime\prime}$ usw. entstehen, die offenbar alle zur selben Determinante $D$ gehören und uneigentlich primitiv und ambig sind. Der Satz ist also bewiesen, sobald gezeigt ist, dass alle Klassen $L$, $L^{\prime}$, $L^{\prime\prime}$ usw. verschieden sind und es außer ihnen keine uneigentlich primitiven ambigen Klassen der Determinante $D$ gibt. Dazu unterscheiden wir die folgenden Fälle.

I. Ist die Anzahl der uneigentlich primitiven Klassen gleich der Anzahl der eigentlich primitiven, so entsteht jede der ersten durch Komposition der Klasse $L$ mit einer bestimmten eigentlich primitiven Klasse; daher sind notwendig alle $L$, $L^{\prime}$, $L^{\prime\prime}$ usw. verschieden. Bezeichnet nun $\mathfrak{L}$ irgendeine uneigentlich primitive ambige Klasse der Determinante $D$, so gibt es eine eigentlich primitive Klasse $\mathfrak{K}$ mit $\mathfrak{K}+L=\mathfrak{L}$. Ist der Klasse $\mathfrak{K}$ die Klasse $\mathfrak{K}^{\prime}$ entgegengesetzt, so gilt auch (weil die Klassen $L$, $\mathfrak{L}$ sich selbst entgegengesetzt sind) $\mathfrak{K}^{\prime}+L=\mathfrak{L}$; daher ist notwendig $\mathfrak{K}$ mit $\mathfrak{K}^{\prime}$ identisch und somit ambig. Also findet sich $\mathfrak{K}$ unter den Klassen $K$, $K^{\prime}$, $K^{\prime\prime}$ usw. und $\mathfrak{L}$ unter $L$, $L^{\prime}$, $L^{\prime\prime}$ usw.

II. Ist die Anzahl der uneigentlich primitiven Klassen ein Drittel der Anzahl der eigentlich primitiven, so sei $H$ die Klasse, in der die Form $\left(4,\allowbreak 1,\allowbreak \frac{1-D}{4}\right)$ liegt, und $H^{\prime}$ diejenige, in der $\left(4,\allowbreak 3,\allowbreak \frac{9-D}{4}\right)$ liegt; dann sind $H$, $H^{\prime}$ eigentlich primitiv und sowohl
\SourceLeaf{295}
voneinander als auch von der Hauptklasse $K$ verschieden, und es gilt $H+H^{\prime}=K$; $2H=H^{\prime}$, $2H^{\prime}=H$. Ist $\mathfrak{L}$ irgendeine uneigentlich primitive Klasse der Determinante $D$, die durch Komposition der Klasse $L$ mit der eigentlich primitiven Klasse $\mathfrak{K}$ entsteht, so gilt auch $\mathfrak{L}=L+\mathfrak{K}+H$ und $\mathfrak{L}=L+\mathfrak{K}+H^{\prime}$. Außer den drei (eigentlich primitiven und verschiedenen) Klassen $\mathfrak{K}$, $\mathfrak{K}+H$, $\mathfrak{K}+H^{\prime}$ gibt es keine anderen, die mit $L$ zusammengesetzt $\mathfrak{L}$ ergeben. Ist also $\mathfrak{L}$ ambig und $\mathfrak{K}^{\prime}$ der Klasse $\mathfrak{K}$ entgegengesetzt, so gilt auch $L+\mathfrak{K}^{\prime}=\mathfrak{L}$; daher muss $\mathfrak{K}^{\prime}$ mit einer jener drei Klassen identisch sein. Gilt $\mathfrak{K}^{\prime}=\mathfrak{K}$, so ist $\mathfrak{K}$ ambig; gilt $\mathfrak{K}^{\prime}=\mathfrak{K}+H$, so gilt $K=\mathfrak{K}+\mathfrak{K}^{\prime}=2\mathfrak{K}+H=2(\mathfrak{K}+H^{\prime})$, und somit ist $\mathfrak{K}+H^{\prime}$ ambig; gilt ebenso $\mathfrak{K}^{\prime}=\mathfrak{K}+H^{\prime}$, so ist $\mathfrak{K}+H$ ambig. Daher muss $\mathfrak{L}$ unter den Klassen $L$, $L^{\prime}$, $L^{\prime\prime}$ usw. vorkommen. Unter den drei Klassen $\mathfrak{K}$, $\mathfrak{K}+H$, $\mathfrak{K}+H^{\prime}$ kann aber offenbar nicht mehr als eine ambig sein. Wären nämlich sowohl $\mathfrak{K}$ als auch $\mathfrak{K}+H$ ambig, also ihren jeweiligen entgegengesetzten Klassen $\mathfrak{K}^{\prime}$, $\mathfrak{K}^{\prime}+H^{\prime}$ gleich, so wäre $\mathfrak{K}+H=\mathfrak{K}+H^{\prime}$. Dasselbe folgt aus der Annahme, $\mathfrak{K}$ und $\mathfrak{K}+H^{\prime}$ seien ambig; wären schließlich $\mathfrak{K}+H$, $\mathfrak{K}+H^{\prime}$ ambig, also ihren entgegengesetzten Klassen $\mathfrak{K}^{\prime}+H^{\prime}$, $\mathfrak{K}^{\prime}+H$ gleich, so wäre $\mathfrak{K}+H+\mathfrak{K}^{\prime}+H=\mathfrak{K}^{\prime}+H^{\prime}+\mathfrak{K}+H^{\prime}$, woraus $2H=2H^{\prime}$ oder $H^{\prime}=H$ folgt. Daher gibt es nur eine eigentlich primitive ambige Klasse, die mit $L$ zusammengesetzt $\mathfrak{L}$ ergibt; somit sind alle $L$, $L^{\prime}$, $L^{\prime\prime}$ usw. verschieden.

Die Anzahl der ambigen Klassen in einer \textit{abgeleiteten} Ordnung ist offenbar gleich der Anzahl der ambigen Klassen in der primitiven Ordnung, von der sie abgeleitet ist; sie lässt sich also nach dem Vorigen stets bestimmen.

\Needspace{8\baselineskip}
\Article{260}
\textsc{Aufgabe.} \textit{Eine eigentlich primitive Klasse $K$ der Determinante $D$ entsteht durch Verdopplung einer eigentlich primitiven Klasse $k$ derselben Determinante. Gesucht sind a\,l\,l\,e solchen Klassen, deren Verdopplung die Klasse $K$ ergibt.}

\textit{Lösung.} Es sei $H$ die Hauptklasse der Determinante $D$, und $H^{\prime}$, $H^{\prime\prime}$, $H^{\prime\prime\prime}$ usw. seien die übrigen eigentlich primitiven ambigen Klassen derselben Determinante. Die Klassen, die aus ihrer Komposition mit $k$ entstehen, nämlich $k+H^{\prime}$, $k+H^{\prime\prime}$, $k+H^{\prime\prime\prime}$, seien mit $k^{\prime}$, $k^{\prime\prime}$, $k^{\prime\prime\prime}$ usw. bezeichnet. Dann sind alle Klassen $k$, $k^{\prime}$, $k^{\prime\prime}$ usw. eigentlich primitiv von der Determinante $D$ und voneinander verschieden; ebenso leicht sieht man, dass aus der Verdopplung jeder die Klasse $K$ entsteht. Bezeichnet nun $\mathfrak{K}$ irgendeine eigentlich primitive Klasse der Determinante $D$, deren Verdopplung die Klasse $K$ ergibt, so muss sie unter den Klassen $k$, $k^{\prime}$, $k^{\prime\prime}$ usw. enthalten sein. Setzen wir nämlich $\mathfrak{K}=k+\mathfrak{H}$, wobei $\mathfrak{H}$ eine eigentlich primitive Klasse der Determinante $D$ ist (Artikel 249). so gilt
\SourceLeaf{296}
$2k+2\mathfrak{H}=2\mathfrak{K}=K=2k$; daraus folgt leicht, dass $2\mathfrak{H}$ mit der Hauptklasse zusammenfällt, $\mathfrak{H}$ ambig ist, also unter $H$, $H^{\prime}$, $H^{\prime\prime}$ usw. vorkommt, und $\mathfrak{K}$ unter $k$, $k^{\prime}$, $k^{\prime\prime}$ usw. Diese Klassen geben daher die vollständige Lösung der Aufgabe.

Ist $D$ negativ, so ist offenbar von den Klassen $k$, $k^{\prime}$, $k^{\prime\prime}$ usw. die Hälfte positiv, die andere negativ.

Jede eigentlich primitive Klasse der Determinante $D$, die durch Verdopplung irgendeiner solchen Klasse entstehen kann, entsteht also durch Verdopplung genau so vieler solcher Klassen, wie es eigentlich primitive ambige Klassen der Determinante $D$ gibt. Ist daher die Anzahl aller eigentlich primitiven Klassen der Determinante $D$ gleich $r$ und die Anzahl aller eigentlich primitiven ambigen Klassen dieser Determinante gleich $n$, so ist die Anzahl aller eigentlich primitiven Klassen derselben Determinante, die durch Verdopplung einer solchen Klasse entstehen können, gleich $\frac{r}{n}$. Dieselbe Formel ergibt sich bei negativer Determinante, wenn die Zeichen $r$, $n$ die Anzahlen \textit{positiver} Klassen bezeichnen, das erste \textit{aller} eigentlich primitiven, das zweite nur der ambigen. So ist \textit{zum Beispiel}\ für $D=-161$ die Anzahl aller positiven eigentlich primitiven Klassen gleich $16$, die Anzahl der ambigen gleich $4$; daher muss die Anzahl aller Klassen, die durch Verdopplung irgendeiner Klasse entstehen können, gleich $4$ sein. Tatsächlich haben alle im Hauptgeschlecht enthaltenen Klassen diese Eigenschaft: Die Hauptklasse $(1,0,161)$ entsteht durch Verdopplung der vier ambigen Klassen; $(2,1,81)$ durch Verdopplung der Klassen $(9,1,18)$, $(9,-1,18)$, $(11,2,15)$, $(11,-2,15)$; $(9,1,18)$ durch Verdopplung der Klassen $(3,1,54)$, $(6,1,27)$, $(5,-2,33)$, $(10,3,17)$; schließlich $(9,-1,18)$ durch Verdopplung der Klassen $(3,-1,54)$, $(6,-1,27)$, $(5,2,33)$, $(10,-3,17)$.

\clearpage
%% ---- begin sections/fifth_section_261_263.tex (inlined; the line after its last line continues the line that input it)
\Needspace{11\baselineskip}
\begin{center}
\textit{Mindestens der Hälfte aller für eine gegebene Determinante zuweisbaren Charaktere können keine eigentlich primitiven Geschlechter entsprechen (bei negativer Determinante keine positiven).}
\end{center}

\Needspace{8\baselineskip}
\Article{261}
\textsc{Satz.} \textit{Bei einer positiven Nicht\-qua\-drat\-zahl als Determinante können mindestens der Hälfte aller zuweisbaren Charaktere keine eigentlich primitiven Geschlechter entsprechen; bei negativer Determinante keine po\-si\-ti\-ven ei\-gent\-lich pri\-mi\-ti\-ven Ge\-schlech\-ter.}

\textit{Beweis.} Es sei $m$ die Anzahl aller eigentlich primitiven (positiven) Geschlechter der Determinante $D$ und $k$ die Anzahl der Klassen in jedem Geschlecht, sodass $km$ die Anzahl aller eigentlich primitiven (positiven) Klassen ist; $n$ sei die Anzahl aller verschiedenen für diese Determinante zuweisbaren Charaktere. Dann ist
\SourceLeaf{297}
nach Artikel 258 die Anzahl aller eigentlich primitiven (positiven) ambigen Klassen gleich $\frac12 n$. Somit ist nach dem vorigen Artikel die Anzahl aller eigentlich primitiven Klassen, die durch Verdopplung einer solchen Klasse entstehen können, gleich $\frac{2km}{n}$. Nach Artikel 247 gehören aber alle diese Klassen zum Hauptgeschlecht, das $k$ Klassen enthält. Können also alle Klassen des Hauptgeschlechts durch Verdopplung irgendeiner Klasse entstehen (was, wie wir im Folgenden beweisen werden, tatsächlich immer gilt), so ist $\frac{2km}{n}=k$ oder $m=\frac12 n$; gewiss kann aber weder $\frac{2km}{n}>k$ noch daher $m>\frac12 n$ sein. Da somit die Anzahl aller eigentlich primitiven (positiven) Geschlechter gewiss nicht größer als die Hälfte aller zuweisbaren Charaktere ist, können mindestens der Hälfte dieser Charaktere keine solchen Geschlechter entsprechen. \textit{Damit ist der Satz bewiesen.} --- Dabei muss man beachten, dass daraus noch nicht folgt, dass der Hälfte aller zuweisbaren Charaktere tatsächlich eigentlich primitive (positive) Geschlechter entsprechen. Die Wahrheit dieser sehr wichtigen Aussage lässt sich erst weiter unten aus den tiefsten Geheimnissen der Zahlen erschließen.

Da es bei negativer Determinante stets ebenso viele negative wie positive Geschlechter gibt, können offenbar von allen zuweisbaren Charakteren nicht mehr als die Hälfte zu negativen eigentlich primitiven Geschlechtern gehören. Darüber und über uneigentlich primitive Geschlechter werden wir weiter unten sprechen. Schließlich gilt der Satz nicht für positive Quadratzahlen als Determinanten; bei diesen sieht man ohne Mühe, dass jedem zuweisbaren Charakter tatsächlich Geschlechter entsprechen.

\Needspace{11\baselineskip}
\begin{center}
\textit{Ein zweiter Beweis des Fundamentalsatzes und der übrigen Sätze über die Reste $-1$, $+2$, $-2$.}
\end{center}

\Needspace{8\baselineskip}
\Article{262}
Lassen sich also für eine gegebene Nichtquadratzahl $D$ als Determinante nur zwei verschiedene Charaktere zuweisen, so entspricht nur einem ein eigentlich primitives (positives) Geschlecht (das nur das Hauptgeschlecht sein kann); der andere gehört zu keiner eigentlich primitiven (positiven) Form dieser Determinante. Das geschieht bei den Determinanten $-1$, $2$, $-2$, $-4$. den positiv genommenen Primzahlen der Form $4n+1$ und den negativ genommenen der Form $4n+3$, schließlich bei allen positiv genommenen Potenzen ungeraden Exponenten von Primzahlen der Form $4n+1$ und bei den Potenzen von Primzahlen der Form $4n+3$, die je nach geradem oder ungeradem Exponenten positiv oder negativ genommen werden. Aus diesem Prinzip können wir eine neue Methode gewinnen, nicht nur den Fundamentalsatz, sondern auch die übrigen Sätze des vorigen Abschnitts über die Reste $-1$, $+2$, $-2$ zu beweisen. Sie ist von den im
\SourceLeaf{298}
vorigen Abschnitt benutzten Methoden völlig verschieden und scheint ihnen an Eleganz keineswegs nachzustehen. Die Determinante $-4$ und diejenigen, die Primzahlpotenzen sind, lassen wir jedoch aus, da sie nichts Neues lehren.

Für die Determinante $-1$ gibt es also keine positive Form mit dem Charakter $3,4$; für die Determinante $+2$ überhaupt keine Form mit dem Charakter $3\ \mathit{und}\ 5,8$; bei der Determinante $-2$ hat keine positive Form den Charakter $5\ \mathit{und}\ 7,8$; bei der Determinante $+p$, wenn $p$ eine Primzahl der Form $4n+1$ ist, oder bei der Determinante $-p$, wenn $p$ eine Primzahl der Form $4n+3$ ist, hat keine eigentlich primitive Form (im zweiten Fall keine positive) den Charakter $Np$. Damit beweisen wir die Sätze des vorigen Abschnitts folgendermaßen.

I. $-1$ ist Nichtrest jeder (positiven) Zahl der Form $4n+3$. Wäre nämlich $-1$ Rest einer solchen Zahl $A$, so wäre bei $-1=BB-AC$ die Form $(A,B,C)$ eine positive Form der Determinante $-1$ mit dem Charakter $3,4$.

II. $-1$ ist Rest jeder Primzahl $p$ der Form $4n+1$. Denn der Charakter der Form $(-1,0,p)$ ist, wie bei allen eigentlich primitiven Formen der Determinante $p$. gleich $Rp$, also $-1Rp$.

III. Sowohl $+2$ als auch $-2$ ist Rest jeder Primzahl $p$ der Form $8n+1$. Denn entweder sind die Formen $\left(8,\allowbreak 1,\allowbreak \frac{1-p}{8}\right)$, $\left(-8,\allowbreak 1,\allowbreak \frac{p-1}{8}\right)$ oder die Formen $\left(8,\allowbreak 3,\allowbreak \frac{9-p}{8}\right)$, $\left(-8,\allowbreak 3,\allowbreak \frac{p-9}{8}\right)$ eigentlich primitiv (je nachdem, ob $n$ ungerade oder gerade ist); ihr Charakter ist also $Rp$. Daher gilt $+8Rp$ und $-8Rp$, woraus auch $2Rp$, $-2Rp$ folgt.

IV. $+2$ ist Nichtrest jeder Zahl der Form $8n+3$ oder $8n+5$. Wäre es nämlich Rest einer solchen Zahl $A$, so gäbe es eine Form $(A,B,C)$ der Determinante $+2$ mit dem Charakter $3\ \mathit{und}\ 5,8$.

V. Ebenso ist $-2$ Nichtrest jeder Zahl der Form $8n+5$ oder $8n+7$; sonst gäbe es eine Form $(A,B,C)$ der Determinante $-2$ mit dem Charakter $5\ \mathit{und}\ 7,8$.

VI. $-2$ ist Rest jeder Primzahl $p$ der Form $8n+3$. Diese Aussage lässt sich auf zwei Arten beweisen. \textit{Erstens}: Da nach IV $+2Np$ und nach I $-1Np$ gilt, muss $-2Rp$ gelten. Der \textit{zweite} Beweis ergibt sich aus der Betrachtung der Determinante $+2p$, für die vier Charaktere zuweisbar sind, nämlich $Rp$, $1\ \mathit{und}\ 3,8$; $Rp$, $5\ \mathit{und}\ 7,8$; $Np$, $1\ \mathit{und}\ 3,8$; $Np$, $5\ \mathit{und}\ 7,8$. Mindestens zweien davon entsprechen also keine Geschlechter. Nun hat die Form
\SourceLeaf{299}
$(1,0,-2p)$ den ersten Charakter, die Form $(-1,0,2p)$ den vierten; somit müssen der zweite und dritte ausgeschlossen werden. Da also der Charakter der Form $(p,0,-2)$ in Bezug auf die Zahl $8$ gleich $1\ \mathit{und}\ 3,8$ ist, kann ihr Charakter in Bezug auf $p$ nur $Rp$ sein, also $-2Rp$.

VII. $+2$ ist Rest jeder Primzahl $p$ der Form $8n+7$, was sich auf zwei Arten beweisen lässt. \textit{Erstens}: Da aus I und V $-1Np$, $-2Np$ folgt, gilt $+2Rp$. \textit{Zweitens}: Da entweder $\left(8,\allowbreak 1,\allowbreak \frac{1+p}{8}\right)$ oder $\left(8,\allowbreak 3,\allowbreak \frac{9+p}{8}\right)$ eine eigentlich primitive Form der Determinante $-p$ ist (je nachdem, ob $n$ gerade oder ungerade ist), ist ihr Charakter $Rp$, also $8Rp$ und $2Rp$.

VIII. Jede Primzahl $p$ der Form $4n+1$ ist Nichtrest jeder ungeraden Zahl $q$, die Nichtrest von $p$ ist. Wäre nämlich $p$ Rest von $q$, so gäbe es offenbar eine eigentlich primitive Form der Determinante $p$ mit dem Charakter $Np$.

IX. Ist ebenso irgendeine ungerade Zahl $q$ Nichtrest einer Primzahl $p$ der Form $4n+3$, so ist $-p$ Nichtrest von $q$; sonst gäbe es eine positive eigentlich primitive Form der Determinante $-p$ mit dem Charakter $Np$.

X. Jede Primzahl $p$ der Form $4n+1$ ist Rest jeder anderen Primzahl $q$, die Rest von $p$ ist. Ist auch $q$ von der Form $4n+1$, so folgt dies sofort aus VIII; ist dagegen $q$ von der Form $4n+3$, so ist auch $-q$ Rest von $p$ (nach II), also $pRq$ (nach IX).

XI. Ist irgendeine Primzahl $q$ Rest einer anderen Primzahl $p$ der Form $4n+3$, so ist $-p$ Rest von $q$. Ist nämlich $q$ von der Form $4n+1$; so folgt aus VIII $pRq$, also nach II $-pRq$; der Fall aber, dass auch $q$ von der Form $4n+3$ ist, entzieht sich dieser Methode, lässt sich jedoch durch Betrachtung der Determinante $+pq$ leicht erledigen. Von den vier für diese Determinante zuweisbaren Charakteren $Rp$. $Rq$; $Rp$, $Nq$; $Np$, $Rq$; $Np$, $Nq$ können nämlich zweien keine Geschlechter entsprechen. Da die Charaktere der Formen $(1,0,-pq)$, $(-1,0,pq)$ jeweils der erste und vierte sind, können der zweite und dritte zu keiner eigentlich primitiven Form der Determinante $pq$ gehören. Da somit der Charakter der Form $(q,0,-p)$ in Bezug auf die Zahl $p$ nach Voraussetzung $Rp$ ist, muss der Charakter derselben Form in Bezug auf die Zahl $q$ gleich $Rq$ sein, also $-pRq$. \textit{Damit ist der Satz bewiesen.}

Nimmt man in den Aussagen VIII und IX an, dass $q$ eine Primzahl bezeichnet, so ergeben diese zusammen mit X und XI den Fundamentalsatz des vorigen Abschnitts.
\Needspace{18\baselineskip}
\SourceLeaf{300}
\begin{center}
\textit{Die Hälfte der Charaktere, denen keine Geschlechter entsprechen können, wird genauer bestimmt.}
\end{center}

\Needspace{8\baselineskip}
\Article{263}
Nachdem wir den Fundamentalsatz mit einem neuen Beweis bestätigt haben, werden wir zeigen, wie man für jede gegebene Nichtquadratzahl als Determinante jene Hälfte der Charaktere erkennt, denen keine eigentlich primitiven (positiven) Formen entsprechen können. Dies lässt sich umso kürzer erledigen, als die Grundlage bereits in der Untersuchung der Artikel 147--150 enthalten ist. Es sei $ee$ das größte Quadrat, das die vorgelegte Determinante $D$ teilt, und $D=D^{\prime}ee$, sodass $D^{\prime}$ keinen quadratischen Faktor enthält. Ferner seien $a$, $b$, $c$ usw. alle ungeraden Primteiler von $D^{\prime}$; dann ist $D^{\prime}$ ohne Rücksicht auf das Vorzeichen entweder ihr Produkt oder das Doppelte dieses Produkts. Mit $\Omega$ werde die Menge der Einzelcharaktere $Na$, $Nb$, $Nc$ usw. allein bezeichnet, wenn $D^{\prime}\equiv1\ (\mathrm{mod.}\ 4)$; unter Hinzunahme des Charakters $3,4$, wenn $D^{\prime}\equiv3$ und $e$ ungerade oder das Doppelte einer ungeraden Zahl ist; unter Hinzunahme von $3,8$ und $7,8$, wenn $D^{\prime}\equiv3$ und $e$ durch vier teilbar ist; unter Hinzunahme entweder des Charakters $3\ \mathit{und}\ 5,8$ oder der beiden $3,8$ und $5,8$, wenn $D^{\prime}\equiv2\ (\mathrm{mod.}\ 8)$, je nachdem, ob $e$ ungerade oder gerade ist; schließlich unter Hinzunahme entweder des Charakters $5\ \mathit{und}\ 7,8$ oder der beiden $5,8$ und $7,8$, wenn $D^{\prime}\equiv6\ (\mathrm{mod.}\ 8)$, je nachdem, ob $e$ ungerade oder gerade ist. Dann können allen Gesamtcharakteren, die eine ungerade Anzahl von Einzelcharakteren aus $\Omega$ enthalten, keine eigentlich primitiven (positiven) Geschlechter der Determinante $D$ entsprechen. In allen Fällen tragen die Einzelcharaktere, die die Beziehung zu solchen Primteilern von $D$ ausdrücken, die $D^{\prime}$ nicht teilen, nichts zur Möglichkeit oder Unmöglichkeit von Geschlechtern bei. --- Nach der Kombinationslehre erkennt man sehr leicht, dass so tatsächlich die Hälfte aller zuweisbaren Gesamtcharaktere ausgeschlossen wird.

Diese Regeln werden folgendermaßen bewiesen. Aus den Prinzipien des vorigen Abschnitts oder den im vorigen Artikel erneut bewiesenen Sätzen folgt ohne Mühe: Ist $p$ eine Primzahl (ungerade und positiv), die $D$ nicht teilt und einen der ausgeschlossenen Charaktere hat, so enthält $D^{\prime}$ eine ungerade Anzahl von Faktoren, die Nichtreste von $p$ sind; somit ist $D^{\prime}$ und daher auch $D$ Nichtrest von $p$. Ferner kann offenbar ein Produkt aus beliebig vielen zu $D$ teilerfremden ungeraden Zahlen, von denen keine einen ausgeschlossenen Charakter hat, ebenfalls nicht mit einem solchen Charakter übereinstimmen. Umgekehrt enthält daher jede zu $D$ teilerfremde positive ungerade Zahl, die einen der \SourceLeaf{301}ausgeschlossenen Charaktere hat, gewiss einen Primfaktor derselben Art, sodass $D$ Nichtrest dieser Zahl ist. Gäbe es also eine eigentlich primitive (positive) Form der Determinante $D$, die einem ausgeschlossenen Charakter entspricht, so wäre $D$ Nichtrest jeder durch eine solche Form darstellbaren positiven ungeraden und zu ihm teilerfremden Zahl; dies ist offenbar mit dem Satz von Artikel 154 nicht vereinbar.

Als Beispiele vergleiche man die Klassifikationen in den Artikeln 231, 232, deren Anzahl jeder nach Belieben vermehren kann.

\clearpage
%% ---- begin sections/fifth_section_264_265.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{264}
Auf diese Weise werden also für jede gegebene Nichtquadratzahl als Determinante alle zuweisbaren Charaktere gleichmäßig in zwei Arten $P$, $Q$ verteilt: Keinem der Charaktere $Q$ kann eine eigentlich primitive (positive) Form entsprechen, während bei den übrigen $P$, soweit wir bisher wissen, nichts verhindert, dass sie zu solchen Formen gehören. Bei diesen beiden Arten beachte man besonders die folgende Aussage, die leicht aus ihrem Kriterium folgt: Setzt man einen Charakter aus $P$ mit einem Charakter aus $Q$ zusammen (nach der Regel von Artikel 246, so als entspräche auch diesem ein Geschlecht), so entsteht ein Charakter aus $Q$; setzt man dagegen zwei Charaktere aus $P$. oder zwei aus $Q$ zusammen, so gehört der entstehende Charakter zu $P$. Mithilfe dieses Satzes lässt sich auch bei negativen und uneigentlich primitiven Geschlechtern die Hälfte aller zuweisbaren Charaktere folgendermaßen ausschließen.

I. Bei negativer Determinante $D$ sind die negativen Geschlechter in dieser Hinsicht den positiven völlig entgegengesetzt: Keiner der Charaktere $P$ gehört zu einem negativen eigentlich primitiven Geschlecht, sondern alle diese Geschlechter haben Charaktere aus $Q$. Gilt nämlich $D^{\prime}\equiv1\ (\mathrm{mod.}\ 4)$, so ist $-D^{\prime}$ eine positive Zahl der Form $4n+3$; somit gibt es unter $a$, $b$, $c$ usw. eine ungerade Anzahl von Zahlen der Form $4n+3$, von denen jede $-1$ als Nichtrest hat. Daher enthält der Gesamtcharakter der Form $(-1,0,D)$ in diesem Fall eine ungerade Anzahl von Einzelcharakteren aus $\Omega$, gehört also zu $Q$. Gilt $D^{\prime}\equiv3\ (\mathrm{mod.}\ 4)$, so findet sich aus demselben Grund unter $a$, $b$, $c$ usw. entweder keine Zahl der Form $4n+3$ oder zwei oder vier usw. Da aber in diesem Fall entweder $3,4$ oder $3,8$ oder $7,8$ unter den Einzelcharakteren der Form $(-1,0,D)$ vorkommt, gehört der Gesamtcharakter dieser Form auch hier\textperiodcentered{}zu $Q$. Dasselbe folgt ebenso leicht in den übrigen Fällen
\SourceLeaf{302}
sodass die negative Form $(-1, 0, D)$ stets einen Charakter aus $Q$ hat. Da diese Form mit jeder anderen negativen eigentlich primitiven Form derselben Determinante zusammengesetzt eine solche positive Form ergibt, kann offenbar keine negative eigentlich primitive Form einen Charakter aus $P$ haben.

II. Für uneigentlich primitive (positive) Geschlechter beweist man ebenso, dass es sich entweder genauso verhält wie bei den eigentlich primitiven oder entgegengesetzt, je nachdem, ob $D\equiv1$ oder $\equiv5\;(\mathrm{mod.}\,8)$ gilt. Im ersten Fall gilt nämlich auch $D^{\prime}\equiv1\;(\mathrm{mod.}\,8)$; daher gibt es unter den Zahlen $a$, $b$, $c$ usw. entweder keine Zahl der Formen $8n+3$ und $8n+5$ oder zwei oder vier usw. (denn ein Produkt aus beliebig vielen ungeraden Zahlen, unter denen die Zahlen der Formen $8n+3$ und $8n+5$ zusammen in ungerader Anzahl vorkommen, wird stets entweder $\equiv3$ oder $\equiv5\;(\mathrm{mod.}\,8)$, während das Produkt aller $a$, $b$, $c$ usw. entweder $D^{\prime}$ oder $-D^{\prime}$ gleich sein muss). Daher enthält der Gesamtcharakter der Form $(2, 1, \frac{1-D}{2})$ entweder keinen Einzelcharakter aus $\Omega$ oder zwei oder vier usw., gehört also zu $P$. Da nun jede uneigentlich primitive (positive) Form der Determinante $D$ als zusammengesetzt aus $(2, 1, \frac{1-D}{2})$ und einer eigentlich primitiven (positiven) Form derselben Determinante angesehen werden kann, hat in diesem Fall offenbar keine uneigentlich primitive (positive) Form einen Charakter aus $Q$. Im anderen Fall. $D\equiv5\;(\mathrm{mod.}\,8)$ ist alles entgegengesetzt: $D^{\prime}$, das ebenfalls $\equiv5$ ist, enthält gewiss eine ungerade Anzahl von Faktoren der Formen $8n+3$ und $8n+5$. Daher gehört der Charakter der Form $(2, 1, \frac{1-D}{2})$ und somit auch der Charakter jeder uneigentlich primitiven (positiven) Form der Determinante $D$ zu $Q$; also kann keinem der Charaktere $P$ ein uneigentlich primitives positives Geschlecht entsprechen.

III. Bei negativer Determinante sind schließlich die negativen uneigentlich primitiven Geschlechter wiederum den positiven uneigentlich primitiven entgegengesetzt: Die ersten können keinen Charakter aus $P$ oder aus $Q$ haben, je nachdem, ob $D\equiv1$ oder $\equiv5\;(\mathrm{mod.}\,8)$ gilt, also je nachdem, ob $-D$ von der Form $8n+7$ oder $8n+3$ ist. Denn die Komposition der Form $(-1, 0, D)$, deren Charakter aus $Q$ ist, mit negativen uneigentlich primitiven Formen derselben Determinante ergibt positive uneigentlich primitive Formen. Sind also bei diesen die Charaktere $Q$ ausgeschlossen, so müssen bei jenen die Charaktere $P$ ausgeschlossen sein und umgekehrt.

\Needspace{11\baselineskip}
\SourceLeaf{303}
\begin{center}
\textit{Eine besondere Methode, Primzahlen in zwei Quadrate zu zerlegen.}
\end{center}

\Needspace{8\baselineskip}
\Article{265}
Aus den Untersuchungen der Artikel 257, 258 über die Anzahl der ambigen Klassen, auf denen alles Vorige beruht, lassen sich viele weitere sehr beachtenswerte Folgerungen ziehen, die wir der Kürze wegen weglassen müssen. Die folgende ist jedoch so elegant, dass wir sie nicht übergehen können. Für eine positive Determinante $p$, die eine Primzahl der Form $4n+1$ ist, haben wir gezeigt, dass es nur eine eigentlich primitive ambige Klasse gibt; daher sind alle eigentlich primitiven ambigen Formen einer solchen Determinante eigentlich äquivalent. Ist also $b$ die unmittelbar unter $\surd p$ liegende positive ganze Zahl und $p-bb
=a^{\prime}$, so sind die Formen $(1, b, -a^{\prime})$, $(-1, b, a^{\prime})$ eigentlich äquivalent; da beide offenbar reduziert sind, liegt die eine in der Periode der anderen. Geben wir der ersten Form in ihrer Periode den Index $0$, so muss der Index der zweiten ungerade sein (da die ersten Koeffizienten beider Formen entgegengesetzte Vorzeichen haben); er sei also $=2m+1$. Sind ferner die Formen mit den Indizes $1, 2, 3$ usw. jeweils
\[
(-a^{\prime}, b^{\prime}, a^{\prime\prime}),\quad (a^{\prime\prime}, b^{\prime\prime}, -a^{\prime\prime\prime}),\quad (-a^{\prime\prime\prime}, b^{\prime\prime\prime}, a^{\prime\prime\prime\prime})\text{ usw.}
\]
so entsprechen offenbar den Indizes $2m$, $2m-1$, $2m-2$, $2m-3$ usw. die Formen
\[
(a^{\prime}, b, -1),\quad (-a^{\prime\prime}, b^{\prime}, a^{\prime}),\quad (a^{\prime\prime\prime}, b^{\prime\prime}, -a^{\prime\prime}),\quad (-a^{\prime\prime\prime\prime}, b^{\prime\prime\prime}, a^{\prime\prime\prime})\text{ usw.}
\]
Ist also die Form mit dem Index $m$ gleich $(A, B, C)$, so ist sie auch $(-C, B, -A)$; daher gilt $C=-A$ und $p=BB+AA$. Somit lässt sich jede Primzahl der Form $4n+1$ in zwei Quadrate zerlegen (eine Aussage, die wir oben in Artikel 182 aus völlig anderen Prinzipien hergeleitet haben). Zu einer solchen Zerlegung gelangt man durch eine sehr einfache und ganz einheitliche Methode: Man entwickelt die Periode der reduzierten Form, deren Determinante jene Primzahl und deren erster Koeffizient $1$ ist, bis zu einer Form, deren äußere Koeffizienten dem Betrag nach gleich und im Vorzeichen entgegengesetzt sind. So erhält man \textit{zum Beispiel}\ für $p=233$ $(1, 15, -8)$, $(-8, 9, 19)$, $(19, 10, -7)$, $(-7, 11, 16)$, $(16, 5, -13)$, $(-13, 8, 13)$ und $233=64+169$. Ferner muss $A$ offenbar ungerade sein (da $(A, B, -A)$ eigentlich primitiv sein muss), also $B$ gerade. --- Da bei einer positiven Determinante $p$, die eine Primzahl der Form $4n+1$ ist, auch die uneigentlich primitive Ordnung nur eine ambige Klasse enthält, sind offenbar, wenn $g$ die
\SourceLeaf{304}
unmittelbar unter $\surd p$ liegende ungerade Zahl und $p-gg=4h$ ist, die reduzierten uneigentlich primitiven Formen $(2, g, -2h)$, $(-2, g, 2h)$ eigentlich äquivalent; somit liegt die eine in der Periode der anderen. Durch ganz ähnliche Überlegungen wie zuvor folgt, dass die Periode der Form $(2, g, -2h)$ eine Form enthält, deren äußere Koeffizienten dem Betrag nach gleich und im Vorzeichen entgegengesetzt sind, sodass sich auch daraus die Zerlegung der Zahl $p$ in zwei Quadrate gewinnen lässt. Die äußeren Koeffizienten dieser Form sind offenbar gerade, der mittlere also ungerade. Da eine Primzahl nur auf eine Weise in zwei Quadrate zerlegt werden kann, ist die nach dieser zweiten Methode gefundene Form entweder $(B, \pm A, -B)$ oder $(-B, \pm A, B)$. So erhält man in unserem Beispiel für $p=233$ $(2, 15, -4)$, $(-4, 13, 16)$, $(16, 3, -14)$, $(-14, 11, 8)$, $(8, 13, -8)$ und $233=169+64$ wie oben.

\clearpage
%% ---- begin sections/fifth_section_266_270.tex (inlined; the line after its last line continues the line that input it)
\Needspace{11\baselineskip}
\begin{center}
\textit{EXKURS MIT EINER BEHANDLUNG DER TERNÄREN FORMEN.}
\end{center}

\Needspace{8\baselineskip}
\Article{266}
Bisher haben wir unsere Untersuchung auf solche Funktionen zweiten Grades beschränkt, die \textit{zwei} Unbestimmte enthalten, und mussten ihnen keine besondere Bezeichnung geben. Doch lässt sich dieser Gegenstand offenbar als ein sehr spezieller Teil der allgemeinsten Untersuchung \textit{über ganzrationale algebraische h\,o\,m\,o\,g\,e\,n\,e Funktionen mehrerer Unbestimmter und verschiedener Grade} auffassen. Diese Funktionen können wir zweckmäßig nach ihrem Grad als \textit{Formen zweiten, dritten, vierten Grades usw.}, nach der Anzahl ihrer Unbestimmten dagegen als \textit{binäre, ternäre, quaternäre Formen} usw.\ unterscheiden. Die Formen, die wir bisher einfach so genannt haben, werden also \textit{binäre Formen zweiten Grades} heißen; Funktionen wie
\[
Axx+2Bxy+Cyy+2Dxz+2Eyz+Fzz
\]
wobei $A$, $B$, $C$, $D$, $E$, $F$ gegebene ganze Zahlen bezeichnen) werden dagegen \textit{ternäre Formen zweiten Grades} heißen, und so weiter. Dieser Abschnitt ist zunächst allein den binären Formen zweiten Grades gewidmet. Doch sind noch mehrere Wahrheiten über sie übrig, und zwar besonders schöne, deren eigentliche Quelle in der Theorie der ternären Formen zweiten Grades zu suchen ist. Deshalb schieben wir hier einen kurzen Exkurs zu dieser Theorie ein und werden aus ihren ersten Grundlagen das behandeln, was zur Vervollständigung der Theorie der binären Formen nötig ist. Wir \SourceLeaf{305}hoffen, dass dies den Mathematikern willkommener sein wird, als wenn wir jene Wahrheiten entweder unterdrückten oder durch weniger natürliche Methoden gewännen. Eine eingehendere Untersuchung dieses sehr wichtigen Gegenstands müssen wir uns für eine andere Gelegenheit vorbehalten: zum einen, weil seine Fülle schon jetzt die Grenzen dieses Werks weit überschreiten würde, zum anderen, weil wir hoffen dürfen, dass er künftig noch durch bedeutende Fortschritte bereichert wird. Sowohl die quaternären, quinären usw.\ Formen zweiten Grades als auch alle Formen höherer Grade schließen wir hier gänzlich aus unserem Vorhaben aus\HistoricalNote{*)}{Deshalb sind im Folgenden immer binäre oder ternäre Formen \textit{zweiten Grades} gemeint, wenn wir einfach von solchen Formen sprechen.}. Es mag genügen, die Mathematiker auf dieses weite Feld aufmerksam zu machen, in dem sie überreiches Material finden werden, um ihre Kräfte zu erproben und die höhere Arithmetik durch hervorragende Fortschritte zu bereichern.

\Needspace{8\baselineskip}
\Article{267}
Es wird sehr zur Klarheit beitragen, unter den drei Unbestimmten einer ternären Form ebenso wie bei den binären Formen eine feste Reihenfolge einzuführen, sodass die \textit{erste, zweite} und \textit{dritte Unbestimmte} voneinander unterschieden werden. Bei der Anordnung der einzelnen Glieder der Form werden wir stets folgende Reihenfolge einhalten: An erster Stelle steht das Glied mit dem Quadrat der ersten Unbestimmten; danach folgen nacheinander die Glieder mit dem Quadrat der zweiten, dem Quadrat der dritten, dem doppelten Produkt der zweiten und dritten, dem doppelten Produkt der ersten und dritten sowie dem doppelten Produkt der ersten und zweiten. Schließlich werden wir die bestimmten ganzen Zahlen, mit denen diese Quadrate und doppelten Produkte multipliziert sind, in derselben Reihenfolge den \textit{ersten, zweiten, dritten, vierten, fünften, sechsten Koeffizienten} nennen. So ist
\[
axx+a^{\prime}x^{\prime}x^{\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2bx^{\prime}x^{\prime\prime}+2b^{\prime}xx^{\prime\prime}+2b^{\prime\prime}xx^{\prime}
\]
eine richtig angeordnete ternäre Form, deren erste Unbestimmte $x$, zweite $x^{\prime}$, dritte $x^{\prime\prime}$, erster Koeffizient $a$ usw., vierter $b$ usw.\ ist. Es wird aber die Schreibweise sehr verkürzen, wenn wir die Unbestimmten einer ternären Form nicht immer durch besondere Buchstaben bezeichnen müssen. Deshalb werden wir dieselbe Form, wenn wir von den Unbestimmten absehen, auch so
\[
\begin{pmatrix}
a, & a^{\prime}, & a^{\prime\prime} \\
b, & b^{\prime}, & b^{\prime\prime}
\end{pmatrix}
\]
bezeichnen.
\SourceLeaf{306}

Setzt man
\[
\begin{array}{lll}
bb-a^{\prime}a^{\prime\prime}=A, & b^{\prime}b^{\prime}-aa^{\prime\prime}=A^{\prime}, & b^{\prime\prime}b^{\prime\prime}-aa^{\prime}=A^{\prime\prime} \\
ab-b^{\prime}b^{\prime\prime}=B, & a^{\prime}b^{\prime}-bb^{\prime\prime}=B^{\prime}, & a^{\prime\prime}b^{\prime\prime}-bb^{\prime}=B^{\prime\prime}
\end{array}
\]
so entsteht eine andere Form
\[
\begin{pmatrix}
A, & A^{\prime}, & A^{\prime\prime} \\
B, & B^{\prime}, & B^{\prime\prime}
\end{pmatrix}\ldots F
\]
die wir die \textit{der Form}
\[
\begin{pmatrix}
a, & a^{\prime}, & a^{\prime\prime} \\
b, & b^{\prime}, & b^{\prime\prime}
\end{pmatrix}\ldots f
\]
\textit{adjungierte} nennen werden. Bezeichnet man der Kürze halber die Zahl
\[
abb+a^{\prime}b^{\prime}b^{\prime}+a^{\prime\prime}b^{\prime\prime}b^{\prime\prime}-aa^{\prime}a^{\prime\prime}-2bb^{\prime}b^{\prime\prime}\quad\text{mit}\quad D
\]
so findet man wiederum
\[
\begin{array}{lll}
BB-A^{\prime}A^{\prime\prime}=aD, & B^{\prime}B^{\prime}-AA^{\prime\prime}=a^{\prime}D, & B^{\prime\prime}B^{\prime\prime}-AA^{\prime}=a^{\prime\prime}D \\
AB-B^{\prime}B^{\prime\prime}=bD, & A^{\prime}B^{\prime}-BB^{\prime\prime}=b^{\prime}D, & A^{\prime\prime}B^{\prime\prime}-BB^{\prime}=b^{\prime\prime}D
\end{array}
\]
Daraus folgt, dass die der Form $F$ adjungierte Form die Form
\[
\begin{pmatrix}
aD, & a^{\prime}D, & a^{\prime\prime}D \\
bD, & b^{\prime}D, & b^{\prime\prime}D
\end{pmatrix}
\]
ist. Die Zahl $D$, von deren Beschaffenheit die Eigenschaften der ternären Form $f$ vor allem abhängen, werden wir die \textit{Determinante} dieser Form nennen. Auf diese Weise wird die Determinante der Form $F$ $=DD$, also gleich dem Quadrat der Determinante der Form $f$, der sie adjungiert ist.

So ist \textit{zum Beispiel} der ternären Form $\left(\begin{smallmatrix}29,\allowbreak &13,\allowbreak &9\\7,\allowbreak &-1,\allowbreak &14\end{smallmatrix}\right)$ die Form $\left(\begin{smallmatrix}-68,\allowbreak &-260,\allowbreak &-181\\217,\allowbreak &-111,\allowbreak &133\end{smallmatrix}\right)$ adjungiert; die Determinante beider $=1$.

Ternäre Formen mit der Determinante $0$ werden aus der folgenden Untersuchung vollständig ausgeschlossen. Denn wie in der bei anderer Gelegenheit ausführlicher zu behandelnden Theorie der ternären Formen gezeigt werden wird, sind sie nur \textit{dem Anschein nach} ternär und in Wirklichkeit binären Formen gleichwertig.

\Needspace{8\baselineskip}
\Article{268}
Wird eine ternäre Form $f$ mit der Determinante $D$ und den Unbestimmten $x$, $x^{\prime}$, $x^{\prime\prime}$ (die erste $=x$ usw.) in eine ternäre Form $g$ mit der Determinante $E$ und den Unbestimmten $y$, $y^{\prime}$, $y^{\prime\prime}$ durch eine Substitution der Art
\SourceLeaf{307}
\[
\begin{aligned}
x&=\alpha y+\beta y^{\prime}+\gamma y^{\prime\prime} \\
x^{\prime}&=\alpha^{\prime}y+\beta^{\prime}y^{\prime}+\gamma^{\prime}y^{\prime\prime} \\
x^{\prime\prime}&=\alpha^{\prime\prime}y+\beta^{\prime\prime}y^{\prime}+\gamma^{\prime\prime}y^{\prime\prime}
\end{aligned}
\]
verwandelt, wobei alle neun Koeffizienten $\alpha$, $\beta$ usw.\ als ganze Zahlen vorausgesetzt werden, so werden wir der Kürze halber die Unbestimmten weglassen und einfach sagen, $f$ gehe in $g$ durch die Substitution
$(S)$
\[
\begin{array}{ccc}
\alpha, & \beta, & \gamma \\
\alpha^{\prime}, & \beta^{\prime}, & \gamma^{\prime} \\
\alpha^{\prime\prime}, & \beta^{\prime\prime}, & \gamma^{\prime\prime}
\end{array}
\]
über, und $f$ \textit{enthalte} $g$, oder $g$ \textit{sei in $f$ enthalten}. Aus dieser Voraussetzung folgen unmittelbar sechs Gleichungen für die sechs Koeffizienten in $g$, die wir nicht aufschreiben müssen. Eine leichte Rechnung liefert daraus die folgenden Schlüsse:

I. Bezeichnet man der Kürze halber die Zahl
\[
\alpha\beta^{\prime}\gamma^{\prime\prime}+\beta\gamma^{\prime}\alpha^{\prime\prime}+\gamma\alpha^{\prime}\beta^{\prime\prime}
-\gamma\beta^{\prime}\alpha^{\prime\prime}-\alpha\gamma^{\prime}\beta^{\prime\prime}-\beta\alpha^{\prime}\gamma^{\prime\prime}\quad\text{mit }k
\]
so findet man nach den nötigen Umformungen $E=kkD$. Also teilt $D$ die Zahl $E$, und der Quotient ist ein Quadrat. Die Zahl $k$ spielt somit bei den Transformationen ternärer Formen eine ähnliche Rolle wie die Zahl $\alpha\delta-\beta\gamma$ in Artikel 157 bei den Transformationen binärer Formen: Sie ist eine Quadratwurzel aus dem Quotienten der Determinanten. Daher könnten wir vermuten, dass der Unterschied im Vorzeichen von $k$ auch hier einen wesentlichen Unterschied zwischen eigentlichen und uneigentlichen Transformationen und Enthaltungen begründet. Bei näherer Betrachtung ist aber klar. $f$ geht in $g$ auch durch die Substitution
\[
\begin{array}{ccc}
-\alpha, & -\beta, & -\gamma \\
-\alpha^{\prime}, & -\beta^{\prime}, & -\gamma^{\prime} \\
-\alpha^{\prime\prime}, & -\beta^{\prime\prime}, & -\gamma^{\prime\prime}
\end{array}
\]
über; setzt man im Wert von $k$ für $\alpha$ den Wert $-\alpha$, für $\beta$ den Wert $-\beta$ usw., so erhält man $-k$. Diese Substitution wäre also der Substitution $S$ unähnlich, und jede ternäre Form, die eine andere auf die eine Art enthält, würde sie auch auf die andere Art enthalten. Eine solche \SourceLeaf{308}Unterscheidung wird deshalb hier ganz ausgeschlossen, da sie bei ternären Formen keinen Nutzen hat.

II. Bezeichnet man mit $F$, $G$ die den Formen $f$, $g$ jeweils adjungierten Formen, so werden die Koeffizienten in $F$ durch die Koeffizienten in $f$ bestimmt, und die Koeffizienten in $G$ durch die Werte der Koeffizienten der Form $g$, die aus den Gleichungen der Substitution $S$ bekannt sind. Drückt man die Koeffizienten der Form $f$ durch Buchstaben aus und vergleicht die Werte der Koeffizienten der Formen $F$, $G$, so bestätigt sich ohne Mühe, dass $F$ die Form $G$ enthält und durch die Substitution
$(S^{\prime})$
\[
\begin{array}{ccc}
\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime}, & \gamma^{\prime}\alpha^{\prime\prime}-\gamma^{\prime\prime}\alpha^{\prime}, & \alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime} \\
\beta^{\prime\prime}\gamma-\beta\gamma^{\prime\prime}, & \gamma^{\prime\prime}\alpha-\gamma\alpha^{\prime\prime}, & \alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime} \\
\beta\gamma^{\prime}-\beta^{\prime}\gamma, & \gamma\alpha^{\prime}-\gamma^{\prime}\alpha, & \alpha\beta^{\prime}-\alpha^{\prime}\beta
\end{array}
\]
in sie verwandelt wird. Die Rechnung selbst, die keinerlei Schwierigkeiten bietet, lassen wir weg.

III. Die Form $g$ wird durch die Substitution $(S^{\prime\prime})$
\[
\begin{array}{ccc}
\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime}, & \beta^{\prime\prime}\gamma-\beta\gamma^{\prime\prime}, & \beta\gamma^{\prime}-\beta^{\prime}\gamma \\
\gamma^{\prime}\alpha^{\prime\prime}-\gamma^{\prime\prime}\alpha^{\prime}, & \gamma^{\prime\prime}\alpha-\gamma\alpha^{\prime\prime}, & \gamma\alpha^{\prime}-\gamma^{\prime}\alpha \\
\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime}, & \alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime}, & \alpha\beta^{\prime}-\alpha^{\prime}\beta
\end{array}
\]
offenbar in dieselbe Form verwandelt, in die $f$ durch
\[
\begin{array}{ccc}
k, & 0, & 0 \\
0, & k, & 0 \\
0, & 0, & k
\end{array}
\]
übergeht, also in die Form, die man erhält, indem man jeden Koeffizienten der Form $f$ mit $kk$ multipliziert. Diese Form werden wir mit $f^{\prime}$ bezeichnen.

IV. Auf genau dieselbe Weise beweist man, dass die Form $G$ durch die Substitution $(S^{\prime\prime\prime})$
\[
\begin{array}{ccc}
\alpha, & \alpha^{\prime}, & \alpha^{\prime\prime} \\
\beta, & \beta^{\prime}, & \beta^{\prime\prime} \\
\gamma, & \gamma^{\prime}, & \gamma^{\prime\prime}
\end{array}
\]
\SourceLeaf{309}
in die Form übergeht, die aus $F$ entsteht, indem man jeden Koeffizienten mit $kk$ multipliziert. Diese Form werden wir mit $F^{\prime}$ bezeichnen.

Wir werden sagen, die Substitution $S^{\prime\prime\prime}$ entstehe \textit{durch Transposition} der Substitution $S$. Dann entsteht offenbar auch $S$ wieder durch Transposition der Substitution $S^{\prime\prime\prime}$, und $S^{\prime}$, $S^{\prime\prime}$ entstehen jeweils durch Transposition der anderen. --- Die Substitution $S^{\prime}$ kann zweckmäßig als die der Substitution $S$ \textit{adjungierte} bezeichnet werden; somit ist der Substitution $S^{\prime\prime\prime}$ die Substitution $S^{\prime\prime}$ adjungiert.

\Needspace{8\baselineskip}
\Article{269}
Wenn nicht nur die Form $f$ die Form $g$ enthält, sondern auch diese jene, werden die Formen $f$, $g$ \textit{äquivalent} genannt. In diesem Fall teilt also nicht nur $D$ die Zahl $E$, sondern auch $E$ die Zahl $D$, woraus sich leicht ergibt, dass $D=E$ gelten muss. Enthält umgekehrt eine Form $f$ eine Form $g$ mit derselben Determinante, so sind diese beiden Formen äquivalent. Denn mit denselben Bezeichnungen wie im vorigen Artikel und unter Ausschluss des Falls $D=0$ gilt $k=\pm1$; somit ist die Form $f^{\prime}$. in die $g$ durch die Substitution $S^{\prime\prime}$ übergeht, mit $f$ identisch, oder $f$ ist in $g$ enthalten. Ferner sind in diesem Fall offenbar auch die Formen $F$, $G$, die den Formen $f$, $g$ adjungiert sind, einander äquivalent, und die letztere geht durch die Substitution $S^{\prime\prime\prime}$ in die erstere über. Werden schließlich umgekehrt die Formen $F$, $G$ als äquivalent \textit{vorausgesetzt} und geht die erstere durch die Substitution $T$ in die letztere über, so sind auch die Formen $f$, $g$ äquivalent: $f$ geht in $g$ durch die der Substitution $T$ adjungierte Substitution über, und $g$ in $f$ durch die Substitution, die durch Transposition der Substitution $T$ entsteht. Denn durch diese beiden Substitutionen geht jeweils die der Form $F$ adjungierte Form in die der Form $G$ adjungierte Form und diese in jene über. Diese beiden Formen entstehen aber aus $f$, $g$, indem man jeden Koeffizienten mit $D$ multipliziert; daraus folgt ohne Mühe, dass durch dieselben Substitutionen jeweils $f$ in $g$. und $g$ in $f$ übergeht.

\Needspace{8\baselineskip}
\Article{270}
Wenn eine ternäre Form $f$ eine ternäre Form $f^{\prime}$ enthält und diese eine Form $f^{\prime\prime}$: dann enthält auch $f$ die Form $f^{\prime\prime}$. Denn es ist sehr leicht zu sehen, dass, wenn die folgenden Übergänge stattfinden:
\[
\begin{array}{c|c}
f\text{ in }f^{\prime}\text{ durch Substitution} & f^{\prime}\text{ in }f^{\prime\prime}\text{ durch Substitution} \\[2pt]
\begin{array}{ccc}
\alpha, & \beta, & \gamma \\
\alpha^{\prime}, & \beta^{\prime}, & \gamma^{\prime} \\
\alpha^{\prime\prime}, & \beta^{\prime\prime}, & \gamma^{\prime\prime}
\end{array}
&
\begin{array}{ccc}
\delta, & \varepsilon, & \zeta \\
\delta^{\prime}, & \varepsilon^{\prime}, & \zeta^{\prime} \\
\delta^{\prime\prime}, & \varepsilon^{\prime\prime}, & \zeta^{\prime\prime}
\end{array}
\end{array}
\]
\SourceLeaf{310}
$f$ durch die Substitution
\[
\begin{array}{ccc}
\alpha\delta+\beta\delta^{\prime}+\gamma\delta^{\prime\prime}, & \alpha\varepsilon+\beta\varepsilon^{\prime}+\gamma\varepsilon^{\prime\prime}, & \alpha\zeta+\beta\zeta^{\prime}+\gamma\zeta^{\prime\prime} \\
\alpha^{\prime}\delta+\beta^{\prime}\delta^{\prime}+\gamma^{\prime}\delta^{\prime\prime}, & \alpha^{\prime}\varepsilon+\beta^{\prime}\varepsilon^{\prime}+\gamma^{\prime}\varepsilon^{\prime\prime}, & \alpha^{\prime}\zeta+\beta^{\prime}\zeta^{\prime}+\gamma^{\prime}\zeta^{\prime\prime} \\
\alpha^{\prime\prime}\delta+\beta^{\prime\prime}\delta^{\prime}+\gamma^{\prime\prime}\delta^{\prime\prime}, & \alpha^{\prime\prime}\varepsilon+\beta^{\prime\prime}\varepsilon^{\prime}+\gamma^{\prime\prime}\varepsilon^{\prime\prime}, & \alpha^{\prime\prime}\zeta+\beta^{\prime\prime}\zeta^{\prime}+\gamma^{\prime\prime}\zeta^{\prime\prime}
\end{array}
\]
verwandelt wird.

In dem Fall also, dass $f$ zu $f^{\prime}$ und $f^{\prime}$ zu $f^{\prime\prime}$ äquivalent ist, ist auch die Form $f$ zur Form $f^{\prime\prime}$ äquivalent. --- Wie diese Sätze auf mehrere Formen anzuwenden sind, ist im Übrigen unmittelbar klar.

\clearpage
%% ---- begin sections/fifth_section_271.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{271}
Nun ist klar, dass alle ternären Formen ebenso wie die binären in \textit{Klassen} eingeteilt werden können, indem man äquivalente Formen derselben Klasse und nicht äquivalente Formen verschiedenen Klassen zuordnet. Formen mit verschiedenen Determinanten gehören also gewiss zu verschiedenen Klassen, und damit gibt es unendlich viele Klassen ternärer Formen. Ternäre Formen mit derselben Determinante bilden dagegen einmal weniger, einmal mehr Klassen. Als herausragende Eigenschaft dieser Formen ist aber anzusehen, dass \textit{alle Formen mit derselben gegebenen Determinante stets eine e\,n\,d\,l\,i\,c\,h\,e Anzahl von Klassen bilden.} Bevor wir diesen sehr wichtigen Satz ausführlicher entwickeln, müssen wir den folgenden wesentlichen Unterschied zwischen ternären Formen erläutern.

Einige ternäre Formen sind so beschaffen, dass durch sie ohne Unterschied positive und negative Zahlen dargestellt werden können, \textit{zum Beispiel} die Form $xx+yy-zz$. Sie werden daher \textit{indefinite Formen} heißen. Durch andere dagegen können keine negativen Zahlen, sondern nur positive dargestellt werden (außer der Null, die man erhält, indem man jede Unbestimmte $=0$ setzt), wie durch $xx+yy+zz$; deshalb werden sie \textit{positive Formen} heißen. Schließlich können durch andere keine positiven Zahlen dargestellt werden, wie durch $-xx-yy-zz$, weshalb sie \textit{negative Formen} genannt werden. Die positiven und negativen Formen werden zusammen \textit{definite Formen} heißen. Hier folgen nun allgemeine Kriterien, mit denen sich diese Eigenschaften der Formen unterscheiden lassen.

Multipliziert man die ternäre Form
\[
f=axx+a^{\prime}x^{\prime}x^{\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2bx^{\prime}x^{\prime\prime}+2b^{\prime}xx^{\prime\prime}+2b^{\prime\prime}xx^{\prime}
\]
\SourceLeaf{311}
mit der Determinante $D$ mit $a$ und bezeichnet die Koeffizienten der zu $f$ adjungierten Form wie in Artikel 267 mit $A$, $A^{\prime}$, $A^{\prime\prime}$, $B$, $B^{\prime}$, $B^{\prime\prime}$, so erhält man
\[
(ax+b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime})^2-A^{\prime\prime}x^{\prime}x^{\prime}+2Bx^{\prime}x^{\prime\prime}-A^{\prime}x^{\prime\prime}x^{\prime\prime}=g
\]
Multipliziert man nochmals mit $A^{\prime}$, ergibt sich
\[
A^{\prime}(ax+b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime})^2-(A^{\prime}x^{\prime\prime}-Bx^{\prime})^2+aDx^{\prime}x^{\prime}=h
\]
Daraus folgt sofort: Sind sowohl $A^{\prime}$ als auch $aD$ negative Zahlen, so sind alle Werte von $h$ negativ. Durch die Form $f$ können dann offenbar nur solche Zahlen dargestellt werden, deren Vorzeichen dem von $aA^{\prime}$ entgegengesetzt ist, \textit{also} mit dem von $a$ übereinstimmt oder dem von $D$ entgegengesetzt ist. In diesem Fall ist $f$ also eine definite Form, und zwar positiv oder negativ, je nachdem, ob $a$ positiv oder negativ ist oder ob $D$ negativ oder positiv ist.

Sind dagegen entweder beide Zahlen $aD$, $A^{\prime}$ positiv oder die eine positiv und die andere negativ (keine $=0$), so sieht man leicht, dass $h$ durch geeignete Wahl der Größen $x$, $x^{\prime}$, $x^{\prime\prime}$ sowohl positive als auch negative Werte annehmen kann. In diesem Fall kann also $f$ sowohl Werte mit demselben Vorzeichen wie $aA^{\prime}$ als auch solche mit entgegengesetztem Vorzeichen annehmen und ist daher eine indefinite Form.

Für den Fall, dass $A^{\prime}=0$, aber nicht $a=0$, gilt
\[
g=(ax+b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime})^2-x^{\prime}(A^{\prime\prime}x^{\prime}-2Bx^{\prime\prime})
\]
Gibt man $x^{\prime}$ einen beliebigen Wert (der aber nicht $=0$ ist) und wählt $x^{\prime\prime}$ so, dass $\frac{A^{\prime\prime}x^{\prime}}{2B}-x^{\prime\prime}$ dasselbe Vorzeichen wie $Bx^{\prime}$ hat (was offenbar möglich ist, da $B$ nicht $=0$ sein kann; denn daraus würde $BB-A^{\prime}A^{\prime\prime}=aD=0$ und somit auch $D=0$ folgen, welchen Fall wir ausschließen), so ist $x^{\prime}(A^{\prime\prime}x^{\prime}-2Bx^{\prime\prime})$ eine positive Größe. Daraus ist leicht zu sehen, dass $x$ so gewählt werden kann, dass $g$ einen negativen Wert erhält. Offenbar lassen sich diese Werte auch so wählen, dass sie, wenn gewünscht, alle ganzzahlig sind. Schließlich kann man bei beliebigen Werten von $x^{\prime}$, $x^{\prime\prime}$ offenbar $x$ so groß wählen, dass $g$ positiv wird. Daraus folgt, dass die Form $f$ in diesem Fall indefinit ist.
\SourceLeaf{312}
Ist schließlich \(a=0\), so gilt
\[
f=a^{\prime}x^{\prime}x^{\prime}+2bx^{\prime}x^{\prime\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2x(b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime})
\]
Wählt man also \(x^{\prime}\), \(x^{\prime\prime}\) beliebig, jedoch so, dass \(b^{\prime\prime}x^{\prime}+b^{\prime}x^{\prime\prime}\) nicht \(=0\) ist (was offenbar möglich ist, sofern nicht \(b^{\prime}\) und \(b^{\prime\prime}\) zugleich \(=0\) sind; dann wäre aber \(D=0\)), so sieht man ohne Mühe, dass \(x\) so gewählt werden kann, dass \(f\) sowohl positive als auch negative Werte annimmt. Also ist \(f\) auch in diesem Fall eine indefinite Form.

Ebenso, wie wir hier aus den Zahlen \(aD\), \(A^{\prime}\) die Beschaffenheit der Form \(f\) beurteilt haben, können wir auch \(aD\) und \(A^{\prime\prime}\) verwenden: \(f\) ist definit, wenn sowohl \(aD\) als auch \(A^{\prime\prime}\) negativ sind, und in allen übrigen Fällen indefinit. Auf genau dieselbe Weise kann man zu diesem Zweck auch die Zahlen \(a^{\prime}D\) und \(A\), oder \(a^{\prime}D\) und \(A^{\prime\prime}\), oder \(a^{\prime\prime}D\) und \(A\), oder schließlich \(a^{\prime\prime}D\) und \(A^{\prime}\) betrachten.

Aus allem folgt, dass bei einer definiten Form die sechs Zahlen \(A\), \(A^{\prime}\), \(A^{\prime\prime}\), \(aD\), \(a^{\prime}D\), \(a^{\prime\prime}D\) negativ sind. Bei einer positiven Form sind dabei \(a\), \(a^{\prime}\), \(a^{\prime\prime}\) positiv und \(D\) negativ; bei einer negativen dagegen \(a\), \(a^{\prime}\), \(a^{\prime\prime}\) negativ und \(D\) positiv. Also zerfallen alle ternären Formen mit einer gegebenen positiven Determinante in negative und indefinite, alle mit einer negativen Determinante dagegen in positive und indefinite. Positive Formen mit positiver Determinante oder negative Formen mit negativer Determinante gibt es überhaupt nicht. --- Aus denselben Überlegungen sieht man leicht, dass einer definiten Form stets eine definite, und zwar \emph{negative}, einer indefiniten dagegen eine indefinite Form adjungiert ist.

Da alle durch eine gegebene ternäre Form darstellbaren Zahlen offenbar auch durch jede zu ihr äquivalente Form dargestellt werden können, sind die ternären Formen derselben Klasse entweder alle indefinit oder alle positiv oder alle negativ. Deshalb dürfen wir diese Bezeichnungen der Formen auch auf ganze Klassen übertragen.

\clearpage
%% ---- begin sections/fifth_section_272.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{272}
Den im vorigen Artikel aufgestellten Satz, dass alle ternären Formen mit gegebener Determinante in eine \emph{endliche} Anzahl von Klassen zerfallen, werden wir mit einer ähnlichen Methode wie bei den binären Formen behandeln. Wir zeigen zunächst, wie jede ternäre Form auf eine einfachere Form reduziert werden kann, und dann, dass die Anzahl der einfachsten Formen (zu denen solche Reduktionen führen) bei jeder gegebenen Determinante endlich ist. Nehmen wir \SourceLeaf{313}allgemein an, es sei eine ternäre Form \(f=\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)\) mit der Determinante \(D\) (verschieden von Null) gegeben, die durch die Substitution \((S)\)
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
in eine äquivalente Form \(g=\left(\begin{smallmatrix}m,&m^{\prime},&m^{\prime\prime}\\n,&n^{\prime},&n^{\prime\prime}\end{smallmatrix}\right)\) übergeht. Unsere Aufgabe besteht darin, \(\alpha\), \(\beta\), \(\gamma\) usw.\ so zu bestimmen, dass die Form \(g\) einfacher als \(f\) wird. Die den Formen \(f\), \(g\) adjungierten Formen seien jeweils \(\left(\begin{smallmatrix}A,&A^{\prime},&A^{\prime\prime}\\B,&B^{\prime},&B^{\prime\prime}\end{smallmatrix}\right)\), \(\left(\begin{smallmatrix}M,&M^{\prime},&M^{\prime\prime}\\N,&N^{\prime},&N^{\prime\prime}\end{smallmatrix}\right)\). und werden mit \(F\), \(G\) bezeichnet. Nach Artikel 269 geht dann \(F\) in \(G\) durch die der Substitution \(S\) adjungierte Substitution über, \(G\) dagegen in \(F\) durch die Substitution, die durch Transposition von \(S\) entsteht. Die Zahl
\[
\alpha\beta^{\prime}\gamma^{\prime\prime}+\alpha^{\prime}\beta^{\prime\prime}\gamma+\alpha^{\prime\prime}\beta\gamma^{\prime}-\alpha^{\prime\prime}\beta^{\prime}\gamma-\alpha\beta^{\prime\prime}\gamma^{\prime}-\alpha^{\prime}\beta\gamma^{\prime\prime}
\]
die entweder \(=+1\) oder \(=-1\) sein muss, werden wir mit \(k\) bezeichnen. Unter diesen Voraussetzungen bemerken wir:

I. Setzt man \(\gamma=0\), \(\gamma^{\prime}=0\), \(\alpha^{\prime\prime}=0\), \(\beta^{\prime\prime}=0\), \(\gamma^{\prime\prime}=1\), so gilt
\[
\begin{aligned}
m&=a\alpha\alpha+2b^{\prime\prime}\alpha\alpha^{\prime}+a^{\prime}\alpha^{\prime}\alpha^{\prime},\\
m^{\prime}&=a\beta\beta+2b^{\prime\prime}\beta\beta^{\prime}+a^{\prime}\beta^{\prime}\beta^{\prime},\\
m^{\prime\prime}&=a^{\prime\prime}\\
n&=b\beta^{\prime}+b^{\prime}\beta,\\
n^{\prime}&=b\alpha^{\prime}+b^{\prime}\alpha,\\
n^{\prime\prime}&=a\alpha\beta+b^{\prime\prime}(\alpha\beta^{\prime}+\beta\alpha^{\prime})+a^{\prime}\alpha^{\prime}\beta^{\prime}
\end{aligned}
\]
Außerdem muss \(\alpha\beta^{\prime}-\beta\alpha^{\prime}\) entweder \(=+1\) oder \(=-1\) sein. Daraus ist klar, dass die binäre Form \((a,b^{\prime\prime},a^{\prime})\) mit der Determinante \(A^{\prime\prime}\) durch die Substitution \(\alpha\), \(\beta\), \(\alpha^{\prime}\), \(\beta^{\prime}\) in die binäre Form \((m,n^{\prime\prime},m^{\prime})\) mit der Determinante \(M^{\prime\prime}\) verwandelt wird und ihr daher wegen \(\alpha\beta^{\prime}-\beta\alpha^{\prime}=\pm1\) äquivalent ist. Also gilt \(M^{\prime\prime}=A^{\prime\prime}\), was sich auch unmittelbar leicht bestätigen lässt. Wenn also \((a,b^{\prime\prime},a^{\prime})\) nicht schon eine einfachste Form ihrer Klasse ist, dürfen wir \(\alpha\), \(\beta\), \(\alpha^{\prime}\), \(\beta^{\prime}\) so bestimmen, dass \((m,n^{\prime\prime},m^{\prime})\) eine einfachere Form ist. Aus der Theorie der Äquivalenz binärer Formen folgt dabei leicht, dass dies so geschehen kann, dass \(m\) nicht größer als \(\sqrt{-\frac{4}{3}A^{\prime\prime}}\) ist, wenn \(A^{\prime\prime}\) negativ ist, oder nicht größer als \(\sqrt{A^{\prime\prime}}\), wenn \(A^{\prime\prime}\) positiv ist, oder \(m=0\), wenn \(A^{\prime\prime}=0\). Somit lässt sich in allen Fällen der (absolute) Wert von \(m\) gewiss unter oder wenigstens bis auf \(\sqrt{\pm\frac{4}{3}A^{\prime\prime}}\) herabsetzen. Auf diese Weise wird also die Form \(f\) auf eine andere reduziert, deren erster Koeffizient, wenn möglich, kleiner ist und deren adjungierte Form denselben dritten Koeffizienten hat wie die Form \(F\), die \(f\) adjungiert ist. Darin besteht die \emph{erste Reduktion}.

\SourceLeaf{314}
II. Setzt man dagegen \(\alpha=1\), \(\beta=0\), \(\gamma=0\), \(\alpha^{\prime}=0\), \(\alpha^{\prime\prime}=0\), so gilt \(k=\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime}=\pm1\). Die der Substitution \(S\) adjungierte Substitution ist also
\[
\begin{array}{rrr}
\pm1,&0,&0\\
0,&\gamma^{\prime\prime},&-\beta^{\prime\prime}\\
0,&-\gamma^{\prime},&\beta^{\prime}
\end{array}
\]
durch die \(F\) in \(G\) übergeht. Somit gilt
\[
\begin{aligned}
m&=a,\quad n^{\prime}=b^{\prime}\gamma^{\prime\prime}+b^{\prime\prime}\gamma^{\prime},\quad n^{\prime\prime}=b^{\prime}\beta^{\prime\prime}+b^{\prime\prime}\beta^{\prime}\\
m^{\prime}&=a^{\prime}\beta^{\prime}\beta^{\prime}+2b\beta^{\prime}\beta^{\prime\prime}+a^{\prime\prime}\beta^{\prime\prime}\beta^{\prime\prime}\\
m^{\prime\prime}&=a^{\prime}\gamma^{\prime}\gamma^{\prime}+2b\gamma^{\prime}\gamma^{\prime\prime}+a^{\prime\prime}\gamma^{\prime\prime}\gamma^{\prime\prime}\\
n&=a^{\prime}\beta^{\prime}\gamma^{\prime}+b(\beta^{\prime}\gamma^{\prime\prime}+\gamma^{\prime}\beta^{\prime\prime})+a^{\prime\prime}\beta^{\prime\prime}\gamma^{\prime\prime}\\
M^{\prime}&=A^{\prime}\gamma^{\prime\prime}\gamma^{\prime\prime}-2B\gamma^{\prime}\gamma^{\prime\prime}+A^{\prime\prime}\gamma^{\prime}\gamma^{\prime}\\
N&=-A^{\prime}\beta^{\prime\prime}\gamma^{\prime\prime}+B(\beta^{\prime}\gamma^{\prime\prime}+\gamma^{\prime}\beta^{\prime\prime})-A^{\prime\prime}\beta^{\prime}\gamma^{\prime}\\
M^{\prime\prime}&=A^{\prime}\beta^{\prime\prime}\beta^{\prime\prime}-2B\beta^{\prime}\beta^{\prime\prime}+A^{\prime\prime}\beta^{\prime}\beta^{\prime}
\end{aligned}
\]
Daraus folgt, dass die binäre Form \((A^{\prime\prime},B,A^{\prime})\) mit der Determinante \(Da\) durch die Substitution \(\beta^{\prime}\), \(-\gamma^{\prime}\), \(-\beta^{\prime\prime}\), \(\gamma^{\prime\prime}\) in die Form \((M^{\prime\prime},N,M^{\prime})\) mit der Determinante \(Dm\) übergeht und ihr daher (wegen \(\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime}=\pm1\) oder wegen \(Da=Dm\)) äquivalent ist. Wenn also \((A^{\prime\prime},B,A^{\prime})\) nicht schon eine einfachste Form ihrer Klasse ist, lassen sich die Koeffizienten \(\beta^{\prime}\), \(\gamma^{\prime}\), \(\beta^{\prime\prime}\), \(\gamma^{\prime\prime}\) so bestimmen, dass \((M^{\prime\prime}.\,N,M^{\prime})\) einfacher ist. Dies ist stets so möglich, dass \(M^{\prime\prime}\) ohne Rücksicht auf das Vorzeichen nicht größer als \(\sqrt{\pm\frac{4}{3}Da}\) ist. Auf diese Weise wird die Form \(f\) also auf eine andere mit demselben ersten Koeffizienten reduziert, deren adjungierte Form aber, wenn möglich, einen kleineren dritten Koeffizienten hat als die Form \(F\), die \(f\) adjungiert ist. Darin besteht die \emph{zweite Reduktion}.

III. Ist also \(f\) eine ternäre Form, auf die weder die erste noch die zweite Reduktion anwendbar ist, \emph{das heißt}, die durch keine von beiden in eine einfachere Form verwandelt werden kann: so gilt notwendig sowohl \(aa<\) oder \(=\frac{4}{3}A^{\prime\prime}\) als auch \(A^{\prime\prime}A^{\prime\prime}<\) oder \(=\frac{4}{3}aD\), ohne Rücksicht auf das Vorzeichen. Also ist \(a^4\) \(<\) oder \(=\frac{16}{9}A^{\prime\prime}A^{\prime\prime}\), somit \(a^4<\) oder \(=\frac{64}{27}aD\), \(a^3<\) oder \(=\frac{64}{27}D\), und \(a<\) oder \(=\frac{4}{3}\sqrt[3]{D}\); daraus wiederum \(A^{\prime\prime}A^{\prime\prime}<\) oder \(=\frac{16}{9}\sqrt[3]{D^4}\) und \(A^{\prime\prime}<\) oder \(=\frac{4}{3}\sqrt[3]{D^2}\). Solange also \(a\) oder \(A^{\prime\prime}\) diese Grenzen noch überschreitet, muss die eine oder die andere der vorigen Reduktionen auf die Form \(f\) anwendbar sein. --- Dieser Schluss darf jedoch nicht umgekehrt werden, da es durchaus häufig
\SourceLeaf{315}
vorkommt, dass eine ternäre Form, deren erster Koeffizient sowie der dritte Koeffizient ihrer adjungierten Form schon unter jenen Grenzen liegen, dennoch durch die eine oder die andere Reduktion weiter vereinfacht werden kann.

IV. Wendet man aber auf eine beliebige gegebene ternäre Form mit der Determinante \(D\) abwechselnd die erste und die zweite Reduktion an, \emph{das heißt}, auf sie selbst die erste oder zweite, auf die daraus entstandene Form die zweite oder erste, auf die nächste daraus entstandene Form wieder die erste oder zweite usw., so muss man offenbar schließlich zu einer Form gelangen, auf die keine der beiden mehr anwendbar ist. Denn sowohl die absoluten Beträge der ersten Koeffizienten der so entstehenden Formen als auch die der dritten Koeffizienten ihrer adjungierten Formen bleiben fortwährend abwechselnd gleich und nehmen ab. Dieser Vorgang muss deshalb schließlich irgendwo enden, da man sonst zwei unendliche Folgen fortwährend abnehmender Zahlen hätte. Damit haben wir einen bemerkenswerten Satz gewonnen: \emph{Jede ternäre Form mit der Determinante \(D\) kann auf eine andere äquivalente Form reduziert werden, deren erster Koeffizient nicht größer als \(\frac{4}{3}\sqrt[3]{D}\) und der dritte Koeffizient ihrer adjungierten Form nicht größer als \(\frac{4}{3}\sqrt[3]{D^2}\) ist, ohne Rücksicht auf das Vorzeichen, sofern die gegebene Form diese Eigenschaften nicht schon selbst besitzt.} --- Statt des ersten Koeffizienten der Form \(f\) und des dritten der zu \(f\) adjungierten Form hätten wir auf genau dieselbe Weise entweder den ersten Koeffizienten der Form selbst und den zweiten ihrer adjungierten Form behandeln können; oder den zweiten der Form selbst und den ersten oder dritten ihrer adjungierten Form; oder den dritten der Form selbst und den ersten oder zweiten ihrer adjungierten Form. Auf allen diesen Wegen wären wir ebenso zum vorgesehenen Ziel gelangt. Es ist aber zweckmäßig, beständig bei einer Methode zu bleiben, damit die zugehörigen Operationen leichter in einen festen Algorithmus gefasst werden können. Schließlich bemerken wir, dass sich für die beiden Koeffizienten, die wir unter feste Grenzen herabzusetzen gelehrt haben. noch kleinere Grenzen bestimmen lassen, wenn man die definiten von den indefiniten Formen trennt; für unser gegenwärtiges Vorhaben ist dies jedoch nicht nötig.

\clearpage
%% ---- begin sections/fifth_section_273_276.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{273}
Hier folgen einige Beispiele, die die vorigen Regeln näher erläutern.

\emph{Beispiel} 1. Es sei \(f=\left(\begin{smallmatrix}19,&21,&50\\15,&28,&1\end{smallmatrix}\right)\); dann gilt \(F=\left(\begin{smallmatrix}-825,&-166,&-398\\257,&573,&-370\end{smallmatrix}\right)\), \(D=-1\). Da \((19,1,21)\) eine reduzierte binäre Form ist, zu der keine andere mit einem ersten Koeffizienten kleiner als \(19\) äquivalent ist, lässt sich die erste Reduktion hier nicht anwenden. Die Theorie der Äquivalenz binärer Formen zeigt aber, dass die binäre Form
\SourceLeaf{316}
\((A^{\prime\prime},B,A^{\prime})=(-398,257,-166)\) in die einfachere äquivalente Form \((-2,1,-10)\) verwandelt werden kann, in die sie durch die Substitution \(2,7,3,11\) übergeht. Setzt man also \(\beta^{\prime}=2\), \(\gamma^{\prime}=-7\), \(\beta^{\prime\prime}=-3\), \(\gamma^{\prime\prime}=11\), so muss auf die Form \(f\) die Substitution \(\left\{\begin{smallmatrix}1,&0,&0\\0,&2,&-7\\0,&-3,&11\end{smallmatrix}\right\}\) angewendet werden, durch die sie in \(\left(\begin{smallmatrix}19,&354,&4769\\-1299,&301,&-82\end{smallmatrix}\right)\ldots f^{\prime}\) übergeht. Der dritte Koeffizient der dieser Form adjungierten Form ist \(-2\); in dieser Hinsicht ist also \(f^{\prime}\) als einfacher als \(f\) anzusehen.

Auf die Form \(f^{\prime}\) lässt sich die erste Reduktion anwenden. Da nämlich die binäre Form \((19,-82,354)\) in \((1,0,2)\) durch die Substitution \(13,4,3,1\) verwandelt wird: muss auf die Form \(f^{\prime}\) die Substitution \(\left\{\begin{smallmatrix}13,&4,&0\\3,&1,&0\\0,&0,&1\end{smallmatrix}\right\}\) angewendet werden, durch die sie in \(\left(\begin{smallmatrix}1,&2,&4769\\-95,&16,&0\end{smallmatrix}\right)\ldots f^{\prime\prime}\) übergeht.

Auf die Form \(f^{\prime\prime}\), der die Form \(\left(\begin{smallmatrix}-513,&-4513,&-2\\-95,&32,&1520\end{smallmatrix}\right)\) adjungiert ist, lässt sich wieder die zweite Reduktion anwenden. Denn \((-2,-95,-4513)\) geht durch die Substitution \(47,1,-1,0\) in \((-1,1,-2)\) über: deshalb muss auf \(f^{\prime\prime}\) die Substitution \(\left\{\begin{smallmatrix}1,&0,&0\\0,&47,&-1\\0,&1,&0\end{smallmatrix}\right\}\) angewendet werden, durch die sie in \(\left(\begin{smallmatrix}1,&257,&2\\1,&0,&16\end{smallmatrix}\right)\ldots f^{\prime\prime\prime}\) übergeht. Deren erster Koeffizient kann durch die erste Reduktion nicht weiter verkleinert werden, ebenso wenig der dritte Koeffizient der ihr adjungierten Form durch die zweite.

\emph{Beispiel} 2. Es sei die Form \(\left(\begin{smallmatrix}10,&26,&2\\7,&0,&4\end{smallmatrix}\right)\ldots f\) gegeben, der die Form \(\left(\begin{smallmatrix}-3,&-20,&-244\\70,&-28,&8\end{smallmatrix}\right)\) adjungiert ist und deren Determinante \(=2\). Wendet man abwechselnd die zweite und die erste Reduktion an, so erhält man nacheinander
\[
\begin{array}{c|c|c}
\text{Substitutionen}&\text{überführen}&\text{in}\\[3pt]
\left\{\begin{smallmatrix}1,&0,&0\\0,&-1,&0\\0,&4,&-1\end{smallmatrix}\right\}
&f&\left(\begin{smallmatrix}10,&2,&2\\-1,&0,&-4\end{smallmatrix}\right)=f^{\prime}\\[6pt]
\left\{\begin{smallmatrix}0,&-1,&0\\1,&-2,&0\\0,&0,&1\end{smallmatrix}\right\}
&f^{\prime}&\left(\begin{smallmatrix}2,&2,&2\\2,&-1,&0\end{smallmatrix}\right)=f^{\prime\prime}\\[6pt]
\left\{\begin{smallmatrix}1,&0,&0\\0,&-1,&0\\0,&2,&-1\end{smallmatrix}\right\}
&f^{\prime\prime}&\left(\begin{smallmatrix}2,&2,&2\\-2,&1,&-2\end{smallmatrix}\right)=f^{\prime\prime\prime}\\[6pt]
\left\{\begin{smallmatrix}1,&0,&0\\1,&1,&0\\0,&0,&1\end{smallmatrix}\right\}
&f^{\prime\prime\prime}&\left(\begin{smallmatrix}0,&2,&2\\-2,&-1,&0\end{smallmatrix}\right)=f^{\prime\prime\prime\prime}
\end{array}
\]
Die Form \(f^{\prime\prime\prime\prime}\) lässt sich durch die erste oder zweite Reduktion nicht weiter herabsetzen.

\Needspace{8\baselineskip}
\Article{274}
Hat man eine ternäre Form, deren erster Koeffizient sowie der dritte Koeffizient ihrer adjungierten Form durch die vorigen Methoden so weit wie möglich herabgesetzt worden sind: so liefert die folgende Methode eine weitere Reduktion.

\SourceLeaf{317}
Verwendet man dieselben Bezeichnungen wie in Artikel 272 und setzt \(\alpha=1\), \(\alpha^{\prime}=0\), \(\beta^{\prime}=1\), \(\alpha^{\prime\prime}=0\), \(\beta^{\prime\prime}=0\), \(\gamma^{\prime\prime}=1\), \emph{das heißt}, verwendet man die Substitution
\[
\begin{array}{ccc}
1,&\beta,&\gamma\\
0,&1,&\gamma^{\prime}\\
0,&0,&1
\end{array}
\]
so gilt
\[
\begin{aligned}
m&=a,\quad m^{\prime}=a^{\prime}+2b^{\prime\prime}\beta+a\beta\beta,\\
m^{\prime\prime}&=a^{\prime\prime}+2b\gamma^{\prime}+2b^{\prime}\gamma+a\gamma\gamma+2b^{\prime\prime}\gamma\gamma^{\prime}+a^{\prime}\gamma^{\prime}\gamma^{\prime}\\
n&=b+a^{\prime}\gamma^{\prime}+b^{\prime}\beta+b^{\prime\prime}(\gamma+\beta\gamma^{\prime})+a\beta\gamma,\\
n^{\prime}&=b^{\prime}+a\gamma+b^{\prime\prime}\gamma^{\prime},\quad n^{\prime\prime}=b^{\prime\prime}+a\beta
\end{aligned}
\]
und außerdem
\[
M^{\prime\prime}=A^{\prime\prime},\quad N=B-A^{\prime\prime}\gamma^{\prime},\quad N^{\prime}=B^{\prime}-N\beta-A^{\prime\prime}\gamma
\]
Durch eine solche Substitution werden also die Koeffizienten \(a\), \(A^{\prime\prime}\), die durch die vorigen Reduktionen verkleinert worden sind, nicht verändert. Die Aufgabe besteht daher darin, durch geeignete Wahl von \(\beta\), \(\gamma\), \(\gamma^{\prime}\) die übrigen Koeffizienten zu verkleinern. Dazu bemerken wir zunächst: Ist \(A^{\prime\prime}=0\), so darf man annehmen, dass auch \(a=0\) gilt. Denn wäre \(a\) nicht \(=0\), so ließe sich die erste Reduktion noch einmal anwenden, da jede binäre Form mit der Determinante \(0\) zu einer Form der Art \((0,0,h)\) äquivalent ist, also zu einer Form, deren erster Koeffizient \(=0\) ist (siehe Artikel 215). Auf genau dieselbe Weise darf man annehmen, dass auch \(A^{\prime\prime}=0\) gilt, wenn \(a=0\), sodass entweder keine der Zahlen \(a\), \(A^{\prime\prime}\) gleich \(0\) ist oder beide.

Im ersten Fall ist klar, dass \(\beta\), \(\gamma\), \(\gamma^{\prime}\) so gewählt werden können, dass ohne Rücksicht auf das Vorzeichen \(n^{\prime\prime}\), \(N\), \(N^{\prime}\) jeweils nicht größer als \(\frac{1}{2}a\), \(\frac{1}{2}A^{\prime\prime}\), \(\frac{1}{2}A^{\prime\prime}\) sind. So geht im ersten Beispiel des vorigen Artikels die letzte Form \(\left(\begin{smallmatrix}1,&257,&2\\1,&0,&16\end{smallmatrix}\right)\), der die Form \(\left(\begin{smallmatrix}-513,&-2,&-1\\1,&-16,&32\end{smallmatrix}\right)\) adjungiert ist, durch die Substitution \(\left\{\begin{smallmatrix}1,&-16,&16\\0,&1,&-1\\0,&0,&1\end{smallmatrix}\right\}\) in \(\left(\begin{smallmatrix}1,&1,&1\\0,&0,&0\end{smallmatrix}\right)\ldots f^{\prime\prime\prime\prime}\) über, der die Form \(\left(\begin{smallmatrix}-1,&-1,&-1\\0,&0,&0\end{smallmatrix}\right)\) adjungiert ist.

Im zweiten Fall, in dem \(a=A^{\prime\prime}=0\) und damit auch \(b^{\prime\prime}=0\) gilt, erhält man
\[
\begin{aligned}
m&=0,\quad m^{\prime}=a^{\prime},\quad m^{\prime\prime}=a^{\prime\prime}+2b\gamma^{\prime}+2b^{\prime}\gamma+a^{\prime}\gamma^{\prime}\gamma^{\prime}\\
n&=b+a^{\prime}\gamma^{\prime}+b^{\prime}\beta,\quad n^{\prime}=b^{\prime},\quad n^{\prime\prime}=0
\end{aligned}
\]
Also gilt
\[
D=a^{\prime}b^{\prime}b^{\prime}=m^{\prime}n^{\prime}n^{\prime}
\]
und man sieht leicht, dass \(\beta\) und \(\gamma^{\prime}\) so bestimmt werden können, dass \(n\) gleich dem absolut kleinsten Rest von \(b\) nach dem Modul wird, der der größte gemeinsame Teiler
\SourceLeaf{318}
von \(a^{\prime}\), \(b^{\prime}\) ist; das heißt, dass \(n\) ohne Rücksicht auf das Vorzeichen nicht größer als die Hälfte dieses Teilers wird, also \(n=0\), sobald \(a^{\prime}\), \(b^{\prime}\) teilerfremd sind. Sind \(\beta\), \(\gamma^{\prime}\) auf diese Weise bestimmt, so lässt sich der Wert von \(\gamma\) so wählen, dass \(m^{\prime\prime}\) ohne Rücksicht auf das Vorzeichen nicht größer als \(b^{\prime}\) ist. Dies wäre zwar unmöglich, wenn \(b^{\prime}=0\); dann wäre aber \(D=0\), welchen Fall wir ausgeschlossen haben. So erhält man für die letzte Form in \emph{Beispiel} 2 des vorigen Artikels \(n=-2-\beta+2\gamma^{\prime}\), woraus man durch \(\beta=-2\), \(\gamma^{\prime}=0\) den Wert \(n=0\) erhält. Ferner gilt \(m^{\prime\prime}=2-2\gamma\), und mit \(\gamma=1\) erhält man \(m^{\prime\prime}=0\). Wir haben also die Substitution \(\left\{\begin{smallmatrix}1,&-2,&1\\0,&1,&0\\0,&0,&1\end{smallmatrix}\right\}\), durch die jene Form in \(\left(\begin{smallmatrix}0,&2,&0\\0,&-1,&0\end{smallmatrix}\right)\ldots f^{\prime\prime\prime\prime\prime}\) übergeht.

\Needspace{8\baselineskip}
\Article{275}
Hat man eine Folge äquivalenter ternärer Formen \(f\), \(f^{\prime}\), \(f^{\prime\prime}\), \(f^{\prime\prime\prime}\) usw.\ und Transformationen jeder dieser Formen in die folgende: so lässt sich aus den Transformationen der Form \(f\) in \(f^{\prime}\) und der Form \(f^{\prime}\) in \(f^{\prime\prime}\) nach Artikel 270 eine Transformation der Form \(f\) in \(f^{\prime\prime}\) herleiten. Aus dieser und der Transformation der Form \(f^{\prime\prime}\) in \(f^{\prime\prime\prime}\) folgt eine Transformation der Form \(f\) in \(f^{\prime\prime\prime}\) usw.\ Offenbar lässt sich so eine Transformation der Form \(f\) in jede andere Form der Folge finden. Da sich außerdem aus einer Transformation der Form \(f\) in eine beliebige andere äquivalente Form \(g\) eine Transformation der Form \(g\) in \(f\) herleiten lässt (\(S^{\prime\prime}\) aus \(S\), Artikel 268, 269), kann man auf diese Weise eine Transformation jeder Form der Folge \(f^{\prime}\), \(f^{\prime\prime}\) usw.\ in die erste, \(f\), bestimmen. --- So findet man für die Formen des ersten Beispiels im vorigen Artikel die Substitutionen
\[
\begin{array}{rrr|rrr|rrr}
13,&4,&0&13,&188,&-4&13,&-20,&16\\
6,&2,&-7&6,&87,&-2&6,&-9,&7\\
-9,&-3,&11&-9,&-130,&3&-9,&14,&-11
\end{array}
\]
durch die \(f\) jeweils in \(f^{\prime\prime}\), \(f^{\prime\prime\prime}\), \(f^{\prime\prime\prime\prime}\) übergeht, und aus der letzten Substitution diese \(\left\{\begin{smallmatrix}1,&4,&4\\3,&1,&5\\3,&-2,&3\end{smallmatrix}\right\}\), durch die \(f^{\prime\prime\prime\prime}\) in \(f\) übergeht. Ebenso erhält man für \emph{Beispiel} 2 des vorigen Artikels die Substitutionen
\[
\begin{array}{rrr|rrr}
1,&-1,&1&2,&-3,&-1\\
-3,&4,&-3&3,&1,&0\\
10,&-14,&11&2,&4,&1
\end{array}
\]
durch die jeweils die Form \(\left(\begin{smallmatrix}10,&26,&2\\7,&0,&4\end{smallmatrix}\right)\) in \(\left(\begin{smallmatrix}0,&2,&0\\0,&-1,&0\end{smallmatrix}\right)\) und diese in jene übergeht.

\Needspace{8\baselineskip}
\Article{276}
\textsc{Satz.} \emph{Die Anzahl der Klassen, in die alle ternären Formen mit gegebener Determinante zerfallen, ist stets endlich.}

\SourceLeaf{319}
\emph{Beweis.} I. Die Anzahl aller Formen \(\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)\) mit gegebener Determinante \(D\), bei denen \(a=0\), \(b^{\prime\prime}=0\) gelten, \(b\) nicht größer als die Hälfte des größten gemeinsamen Teilers der Zahlen \(a^{\prime}\), \(b^{\prime}\) ist und \(a^{\prime\prime}\) nicht größer als \(b^{\prime}\) ist, ist offenbar endlich. Da nämlich \(a^{\prime}b^{\prime}b^{\prime}=D\) gelten muss, kann \(b^{\prime}\) nur die Werte \(+1\), \(-1\) und die mit positivem und negativem Vorzeichen versehenen Wurzeln der Quadrate annehmen, die \(D\) teilen (falls es außer \(1\) noch andere gibt). Die Anzahl dieser Werte ist endlich. Für jeden Wert von \(b^{\prime}\) ist aber der Wert von \(a^{\prime}\) bestimmt, und die Werte von \(b\), \(a^{\prime\prime}\) sind offenbar auf eine endliche Anzahl beschränkt.

II. Ebenso ist die Anzahl aller Formen \(\left(\begin{smallmatrix}a,&a^{\prime},&a^{\prime\prime}\\b,&b^{\prime},&b^{\prime\prime}\end{smallmatrix}\right)\) mit der Determinante \(D\) endlich, bei denen \(a\) nicht \(=0\) und nicht größer als \(\frac{4}{3}\sqrt[3]{\pm D}\) ist; \(b^{\prime\prime}b^{\prime\prime}-aa^{\prime}=A^{\prime\prime}\) nicht \(=0\) und nicht größer als \(\frac{4}{3}\sqrt[3]{D^2}\) ist; \(b^{\prime\prime}\) nicht größer als \(\frac{1}{2}a\) ist; und \(ab-b^{\prime}b^{\prime\prime}=B\) und \(a^{\prime}b^{\prime}-bb^{\prime\prime}=B^{\prime}\) nicht größer als \(\frac{1}{2}A^{\prime\prime}\) sind. Denn die Anzahl aller Kombinationen der Werte von \(a\), \(b^{\prime\prime}\), \(A^{\prime\prime}\), \(B\), \(B^{\prime}\) ist endlich. Sind diese einzeln bestimmt, so sind auch die übrigen Koeffizienten der Form, \(a^{\prime}\), \(b\), \(b^{\prime}\), \(a^{\prime\prime}\), sowie die Koeffizienten der adjungierten Form
\[
bb-a^{\prime}a^{\prime\prime}=A,\quad b^{\prime}b^{\prime}-aa^{\prime\prime}=A^{\prime},\quad a^{\prime\prime}b^{\prime\prime}-bb^{\prime}=B^{\prime\prime}
\]
durch folgende Gleichungen bestimmt:
\[
\begin{aligned}
a^{\prime}&=\frac{b^{\prime\prime}b^{\prime\prime}-A^{\prime\prime}}{a},\quad A^{\prime}=\frac{BB-aD}{A^{\prime\prime}},\\
A&=\frac{B^{\prime}B^{\prime}-a^{\prime}D}{A^{\prime\prime}},\quad B^{\prime\prime}=\frac{BB^{\prime}+b^{\prime\prime}D}{A^{\prime\prime}}\\
b&=\frac{AB-B^{\prime}B^{\prime\prime}}{D}=-\frac{Ba^{\prime}+B^{\prime}b^{\prime\prime}}{A^{\prime\prime}},\\
b^{\prime}&=\frac{A^{\prime}B^{\prime}-BB^{\prime\prime}}{D}=-\frac{Bb^{\prime\prime}+B^{\prime}a}{A^{\prime\prime}}\\
a^{\prime\prime}&=\frac{b^{\prime}b^{\prime}-A^{\prime}}{a}=\frac{bb-A}{a^{\prime}}=\frac{bb^{\prime}+B^{\prime\prime}}{b^{\prime\prime}}
\end{aligned}
\]
Nun erhält man alle jene Formen, indem man aus sämtlichen Kombinationen der Werte von \(a\), \(b^{\prime\prime}\), \(A^{\prime\prime}\), \(B\), \(B^{\prime}\) diejenigen wählt, für die auch \(a^{\prime}\), \(a^{\prime\prime}\), \(b\), \(b^{\prime}\) ganzzahlige Werte annehmen; ihre Anzahl ist daher offenbar endlich.

III. Alle Formen in I und II bilden somit eine endliche Anzahl von Klassen. Diese kann sogar kleiner sein als die Anzahl der Formen selbst, wenn einige von ihnen einander äquivalent sind. Da nun nach den vorigen Untersuchungen jede ternäre Form mit der Determinante \(D\) einer jener Formen äquivalent sein muss, \emph{das heißt}, zu einer der von ihnen gebildeten Klassen gehören muss: umfassen diese Klassen alle Formen mit der Determinante \(D\), \emph{das heißt}, alle ternären Formen mit der Determinante \(D\) zerfallen in eine endliche Anzahl von Klassen. \emph{W.z.b.w.}

\clearpage
%% ---- begin sections/fifth_section_277_279.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\SourceLeaf{320}
\Needspace{8\baselineskip}
\Article{277}
Die Regeln, mit denen alle Formen in I und II des vorigen Artikels bestimmt werden können, folgen unmittelbar aus ihrer Beschreibung; einige Beispiele werden daher genügen. Für \(D=1\) ergeben sich durch die verschiedenen Vorzeichen diese sechs Formen I.
\[
\left(\begin{smallmatrix}0,&1,&0\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&1,&\pm1\\0,&\pm1,&0\end{smallmatrix}\right)
\]
Bei den Formen II können \(a\) und \(A^{\prime\prime}\) keine anderen Werte als \(+1\) und \(-1\) haben. Für jede der vier daraus entstehenden Kombinationen müssen \(b^{\prime\prime}\), \(B\) und \(B^{\prime}\) \(=0\) gesetzt werden; daraus entstehen vier Formen
\[
\left(\begin{smallmatrix}1,&-1,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&1,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&-1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-1,&-1\\0,&0,&0\end{smallmatrix}\right)
\]
Ebenso erhält man für \(D=-1\) sechs Formen I und vier Formen II,
\[
\begin{gathered}
\left(\begin{smallmatrix}0,&-1,&0\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&-1,&\pm1\\0,&\pm1,&0\end{smallmatrix}\right);\quad
\left(\begin{smallmatrix}1,&-1,&-1\\0,&0,&0\end{smallmatrix}\right),\\
\left(\begin{smallmatrix}-1,&1,&-1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-1,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&1\\0,&0,&0\end{smallmatrix}\right)
\end{gathered}
\]
Für \(D=2\) entstehen sechs Formen I
\[
\left(\begin{smallmatrix}0,&2,&0\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&2,&\pm1\\0,&\pm1,&0\end{smallmatrix}\right)
\]
und acht Formen II
\[
\begin{gathered}
\left(\begin{smallmatrix}1,&-1,&2\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&1,&2\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&-2\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-1,&-2\\0,&0,&0\end{smallmatrix}\right)\\
\left(\begin{smallmatrix}1,&-2,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&2,&1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&2,&-1\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-2,&-1\\0,&0,&0\end{smallmatrix}\right)
\end{gathered}
\]
Die Anzahl der Klassen, die sich in diesen drei Fällen aus diesen Formen ergeben, ist jedoch viel kleiner als die Anzahl der Formen. Es lässt sich nämlich leicht bestätigen:

I. Die Form \(\left(\begin{smallmatrix}0,&1,&0\\0,&1,&0\end{smallmatrix}\right)\) geht in
\[
\left(\begin{smallmatrix}0,&1,&0\\0,&-1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&1,&1\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&1,&-1\\0,&\pm1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&-1\\0,&0,&0\end{smallmatrix}\right)
\]
jeweils durch die Substitutionen
\[
\begin{array}{rrr|rrr|rrr|rrr}
1,&0,&0&0,&0,&1&0,&0,&1&1,&0,&-1\\
0,&1,&0&0,&1,&-1&0,&1,&1&1,&1,&-1\\
0,&0,&-1&\pm1,&1,&0&\pm1,&-1,&-1&0,&-1,&1
\end{array}
\]
über, die Form \(\left(\begin{smallmatrix}1,&1,&-1\\0,&0,&0\end{smallmatrix}\right)\) dagegen in \(\left(\begin{smallmatrix}1,&-1,&1\\0,&0,&0\end{smallmatrix}\right)\), \(\left(\begin{smallmatrix}-1,&1,&1\\0,&0,&0\end{smallmatrix}\right)\) allein durch Vertauschung der Unbestimmten. Jene zehn ternären Formen mit der Determinante \(1\) reduzieren sich also auf diese beiden
\SourceLeaf{321}
\(\left(\begin{smallmatrix}0,&1,&0\\0,&1,&0\end{smallmatrix}\right)\), \(\left(\begin{smallmatrix}-1,&-1,&-1\\0,&0,&0\end{smallmatrix}\right)\); für die erste kann man, wenn man möchte, auch \(\left(\begin{smallmatrix}1,&0,&0\\1,&0,&0\end{smallmatrix}\right)\) nehmen. Da die erstere Form indefinit und die letztere definit ist, ist klar, dass jede indefinite ternäre Form mit der Determinante \(1\) zur Form \(xx+2yz\) und jede definite zu \(-xx-yy-zz\) äquivalent ist.

II. Auf genau dieselbe Weise findet man, dass jede indefinite ternäre Form mit der Determinante \(-1\) zur Form \(-xx+2yz\) und jede definite zu \(xx+yy+zz\) äquivalent ist.

III. Für die Determinante \(2\) können von den acht Formen (II) sofort die zweite, sechste und siebte verworfen werden, da sie aus der ersten allein durch Vertauschung der Unbestimmten entstehen. Aus demselben Grund können auch die fünfte, die ebenso aus der dritten, und die achte, die aus der vierten entsteht, verworfen werden. Die drei übrigen bilden mit den sechs Formen I drei Klassen. Denn \(\left(\begin{smallmatrix}0,&2,&0\\0,&1,&0\end{smallmatrix}\right)\) geht in \(\left(\begin{smallmatrix}0,&2,&0\\0,&-1,&0\end{smallmatrix}\right)\) durch die Substitution \(\left\{\begin{smallmatrix}1,&0,&0\\0,&1,&0\\0,&0,&-1\end{smallmatrix}\right\}\) über, und die Form \(\left(\begin{smallmatrix}1,&1,&-2\\0,&0,&0\end{smallmatrix}\right)\) in
\[
\begin{gathered}
\left(\begin{smallmatrix}0,&2,&1\\0,&1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&2,&1\\0,&-1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}0,&2,&-1\\0,&1,&0\end{smallmatrix}\right),\\
\left(\begin{smallmatrix}0,&2,&-1\\0,&-1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&-1,&2\\0,&0,&0\end{smallmatrix}\right)
\end{gathered}
\]
jeweils durch die Substitutionen
\[
\begin{array}{rrr|rrr|rrr|rrr|rrr}
1,&0,&1&1,&0,&-1&1,&0,&0&1,&0,&0&1,&0,&0\\
1,&2,&0&1,&2,&0&1,&2,&-1&1,&2,&1&0,&1,&2\\
1,&1,&0&1,&1,&0&1,&1,&-1&1,&1,&1&0,&1,&1
\end{array}
\]
über. Jede ternäre Form mit der Determinante \(2\) lässt sich also auf eine dieser drei reduzieren
\[
\left(\begin{smallmatrix}0,&2,&0\\0,&-1,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}1,&1,&-2\\0,&0,&0\end{smallmatrix}\right),\quad
\left(\begin{smallmatrix}-1,&-1,&-2\\0,&0,&0\end{smallmatrix}\right)
\]
Anstelle der ersten kann man, wenn man möchte, auch \(\left(\begin{smallmatrix}2,&0,&0\\1,&0,&0\end{smallmatrix}\right)\) nehmen. Offenbar muss jede definite ternäre Form zur dritten, \(-xx-yy-2zz\), äquivalent sein, da die beiden ersten indefinit sind. Jede indefinite ist zur ersten oder zweiten äquivalent: zur ersten, \(2xx+2yz\), wenn ihr erster, zweiter und dritter Koeffizient alle gerade sind (denn man sieht leicht, dass eine solche Form durch jede Substitution wieder in eine Form derselben Art übergeht und daher nicht zur zweiten Form äquivalent sein kann); zur zweiten, \(xx+yy-2zz\), dagegen, wenn ihr erster, zweiter und dritter Koeffizient nicht alle gerade, sondern einer, zwei oder alle ungerade sind (in eine solche Form kann nämlich aus demselben Grund die erste Form \(2xx+2yz\) durch keine Substitution verwandelt werden).
\SourceLeaf{322}
Was also in den Beispielen der Artikel 273, 274 geschah, dass die definite Form
$\left(\begin{smallmatrix}19,21,50\\15,28,1\end{smallmatrix}\right)$
mit der Determinante $-1$ auf $xx+yy+zz$ und die indefinite Form
$\left(\begin{smallmatrix}10,26,2\\7,0,4\end{smallmatrix}\right)$
mit der Determinante $2$ auf $2xx-2yz$ oder, was auf dasselbe hinausläuft, auf $2xx+2yz$ reduziert wurde, hätte man aus den vorigen Untersuchungen im Voraus erkennen können.

\Needspace{8\baselineskip}
\Article{278}
Durch eine ternäre Form mit den Unbestimmten $x,x^{\prime},x^{\prime\prime}$ werden sowohl Zahlen \textit{dargestellt}, indem man $x,x^{\prime},x^{\prime\prime}$ bestimmte Werte gibt, als auch binäre Formen durch Substitutionen der Art
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u
\]
wobei $m,n,m^{\prime}$ usw.\ bestimmte Zahlen und $t,u$ die Unbestimmten der dargestellten Form bezeichnen. Eine vollständige Theorie der ternären Formen würde daher die Lösung folgender Probleme erfordern: I.\ Alle Darstellungen einer gegebenen Zahl durch eine gegebene ternäre Form finden. II.\ Alle Darstellungen einer gegebenen binären Form durch eine gegebene ternäre Form finden. III.\ Entscheiden, ob zwei gegebene ternäre Formen mit derselben Determinante äquivalent sind, und wenn ja, alle Transformationen der einen in die andere finden. IV.\ Entscheiden, ob eine gegebene ternäre Form eine andere gegebene Form mit größerer Determinante enthält, und wenn ja, alle Transformationen jener in diese angeben. Diese Probleme, die viel schwieriger sind als die entsprechenden bei den binären Formen, werden wir an anderer Stelle ausführlicher behandeln. Hier beschränken wir unsere Untersuchung darauf zu zeigen, wie sich das erste Problem auf das zweite und das zweite auf das dritte zurückführen lässt. Für einige sehr einfache Fälle, die besonders die Theorie der binären Formen erhellen, werden wir die Lösung des dritten zeigen. Das vierte schließen wir hier ganz aus.

\Needspace{8\baselineskip}
\Article{279}
\textsc{Lemma.} \textit{Zu drei beliebigen gegebenen ganzen Zahlen $a,a^{\prime},a^{\prime\prime}$ (die aber nicht alle $=0$ sind): sechs andere $B,B^{\prime},B^{\prime\prime},C,C^{\prime},C^{\prime\prime}$ finden, sodass gilt}
\[
B^{\prime}C^{\prime\prime}-B^{\prime\prime}C^{\prime}=a,\qquad B^{\prime\prime}C-BC^{\prime\prime}=a^{\prime},\qquad BC^{\prime}-B^{\prime}C=a^{\prime\prime}
\]

\textit{Lösung.} Es sei $\alpha$ der größte gemeinsame Teiler von $a,a^{\prime},a^{\prime\prime}$. und man wähle ganze Zahlen $A,A^{\prime},A^{\prime\prime}$ so, dass
\[
Aa+A^{\prime}a^{\prime}+A^{\prime\prime}a^{\prime\prime}=\alpha
\]
\SourceLeaf{323}
Ferner wähle man drei ganze Zahlen $\mathfrak{C},\allowbreak \mathfrak{C}^{\prime},\allowbreak \mathfrak{C}^{\prime\prime}$ beliebig mit der einzigen Bedingung, dass die drei Zahlen
$\mathfrak{C}^{\prime}A^{\prime\prime}-\mathfrak{C}^{\prime\prime}A^{\prime},\allowbreak \ \mathfrak{C}^{\prime\prime}A-\mathfrak{C}A^{\prime\prime},\allowbreak \
\mathfrak{C}A^{\prime}-\mathfrak{C}^{\prime}A$, die wir jeweils mit $b,b^{\prime},b^{\prime\prime}$ und deren größten gemeinsamen Teiler wir mit $\beta$ bezeichnen werden, nicht alle $=0$ sind. Dann setze man
\[
a^{\prime}b^{\prime\prime}-a^{\prime\prime}b^{\prime}=\alpha\beta C,\qquad
a^{\prime\prime}b-ab^{\prime\prime}=\alpha\beta C^{\prime},\qquad
ab^{\prime}-a^{\prime}b=\alpha\beta C^{\prime\prime}
\]
Offenbar sind $C,C^{\prime},C^{\prime\prime}$ ganze Zahlen. Wählt man schließlich ganze Zahlen
$\mathfrak{B},\allowbreak \mathfrak{B}^{\prime},\allowbreak \mathfrak{B}^{\prime\prime}$ so, dass
\[
\mathfrak{B}b+\mathfrak{B}^{\prime}b^{\prime}+\mathfrak{B}^{\prime\prime}b^{\prime\prime}=\beta
\]
setzt
\[
\mathfrak{B}a+\mathfrak{B}^{\prime}a^{\prime}+\mathfrak{B}^{\prime\prime}a^{\prime\prime}=h
\]
und bestimmt
\[
B=\alpha\mathfrak{B}-hA,\qquad
B^{\prime}=\alpha\mathfrak{B}^{\prime}-hA^{\prime},\qquad
B^{\prime\prime}=\alpha\mathfrak{B}^{\prime\prime}-hA^{\prime\prime}
\]
so erfüllen diese Werte von $B,B^{\prime},B^{\prime\prime},C,C^{\prime},C^{\prime\prime}$ die geforderten Gleichungen.

Denn man findet
\[
\begin{gathered}
aB+a^{\prime}B^{\prime}+a^{\prime\prime}B^{\prime\prime}=0\\
bA+b^{\prime}A^{\prime}+b^{\prime\prime}A^{\prime\prime}=0\quad\text{also}\quad bB+b^{\prime}B^{\prime}+b^{\prime\prime}B^{\prime\prime}=\alpha\beta
\end{gathered}
\]
Aus den Werten von $C^{\prime},C^{\prime\prime}$ ergibt sich nun
\[
\begin{aligned}
\alpha\beta(B^{\prime}C^{\prime\prime}-B^{\prime\prime}C^{\prime})
&=ab^{\prime}B^{\prime}-a^{\prime}bB^{\prime}-a^{\prime\prime}bB^{\prime\prime}+ab^{\prime\prime}B^{\prime\prime}\\
&=a(bB+b^{\prime}B^{\prime}+b^{\prime\prime}B^{\prime\prime})-b(aB+a^{\prime}B^{\prime}+a^{\prime\prime}B^{\prime\prime})=\alpha\beta a
\end{aligned}
\]
also $B^{\prime}C^{\prime\prime}-B^{\prime\prime}C^{\prime}=a$; ebenso findet man $B^{\prime\prime}C-BC^{\prime\prime}=a^{\prime}$, $BC^{\prime}-B^{\prime}C=a^{\prime\prime}$. \textit{Q.E.F.} --- Die Analyse, durch die diese Lösung gefunden wurde, sowie die Methode, aus einer Lösung alle zu finden, müssen wir hier weglassen.

\clearpage
%% ---- begin sections/fifth_section_280_281.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{280}
Nehmen wir an, die binäre Form
\[
att+2btu+cuu\ldots\varphi
\]
\SourceLeaf{324}
mit der Determinante $=D$ werde durch die ternäre Form $f$ mit den
Unbestimmten $x,x^{\prime},x^{\prime\prime}$ dargestellt, indem man
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u
\]
setzt, und der Form $f$ sei die Form $F$ mit den Unbestimmten $X,X^{\prime},X^{\prime\prime}$
adjungiert. Dann bestätigt eine Rechnung leicht (wenn man die Koeffizienten
der Formen $f,F$ durch eigene Buchstaben bezeichnet), oder es folgt auch
unmittelbar aus Art.\ 268.\ II., dass die Zahl $D$ durch $F$
dargestellt wird, indem man
\[
X=m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime},\qquad X^{\prime}=m^{\prime\prime}n-mn^{\prime\prime},\qquad X^{\prime\prime}=mn^{\prime}-m^{\prime}n
\]
setzt. Diese Darstellung der Zahl $D$ kann man zweckmäßig der Darstellung
der Form $\varphi$ durch $f$ \textit{adjungiert} nennen. Haben die Werte
von $X,X^{\prime},X^{\prime\prime}$ keinen gemeinsamen Teiler, so nennen wir diese Darstellung
von $D$ der Kürze halber \textit{eigentlich}, andernfalls \textit{uneigentlich}.
Dieselben Bezeichnungen geben wir auch der Darstellung der Form $\varphi$
durch $f$, der jene Darstellung von $D$ adjungiert ist. Das Auffinden
aller eigentlichen Darstellungen der Zahl $D$ durch die Form $F$
beruht nun auf folgenden Punkten:

I.\ Jede Darstellung von $D$ durch $F$ lässt sich aus einer
Darstellung irgendeiner Form mit der Determinante $D$ durch die Form
$f$ ableiten, \textit{d.h.}, sie ist einer solchen Darstellung adjungiert.

Sei nämlich irgendeine Darstellung von $D$ durch $F$ durch $X=L$,
$X^{\prime}=L^{\prime}$, $X^{\prime\prime}=L^{\prime\prime}$ gegeben. Nach dem Lemma des vorigen Artikels wähle man
$m,m^{\prime},m^{\prime\prime},n,n^{\prime},n^{\prime\prime}$ so, dass
\[
m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime}=L,\qquad m^{\prime\prime}n-mn^{\prime\prime}=L^{\prime},\qquad mn^{\prime}-m^{\prime}n=L^{\prime\prime}
\]
gilt, und die Form $f$ gehe durch die Substitution
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u
\]
in die binäre Form $\varphi=att+2btu+cuu$ über. Dann sieht man leicht, dass $D$ die
Determinante der Form $\varphi$ ist und dass ihrer Darstellung durch $f$
die vorgelegte Darstellung von $D$ durch $F$ adjungiert ist.

\textit{Beispiel.} Sei $f=xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}$, also $F=-XX-X^{\prime}X^{\prime}-X^{\prime\prime}X^{\prime\prime}$;
ferner $D=-209$, und ihre Darstellung durch $F$ sei durch $X=1$, $X^{\prime}=8$, $X^{\prime\prime}=12$ gegeben.
\SourceLeaf{325}
Daraus ergeben sich für $m,m^{\prime},m^{\prime\prime},n,n^{\prime},n^{\prime\prime}$ die Werte $-20,1,1,-12,0,1$, in dieser Reihenfolge,
und $\varphi=402tt+482tu+145uu$.

II.\ Sind $\varphi,\chi$ eigentlich äquivalente binäre Formen, so ist jede
Darstellung von $D$ durch $F$, die einer Darstellung der Form
$\varphi$ durch $f$ adjungiert ist, auch einer Darstellung der Form
$\chi$ durch $f$ adjungiert.

Seien $p,q$ die Unbestimmten der Form $\chi$; die Form $\varphi$ gehe
in $\chi$ durch die eigentliche Substitution $t=\alpha p+\beta q$, $u=\gamma p+\delta q$ über,
und irgendeine Darstellung der Form $\varphi$ durch $f$ sei
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u\ldots(R)
\]
Dann sieht man ohne Schwierigkeit: Setzt man
\[
\begin{aligned}
\alpha m+\gamma n&=g,&\quad \alpha m^{\prime}+\gamma n^{\prime}&=g^{\prime},&\quad \alpha m^{\prime\prime}+\gamma n^{\prime\prime}&=g^{\prime\prime}\\
\beta m+\delta n&=h,&\quad \beta m^{\prime}+\delta n^{\prime}&=h^{\prime},&\quad \beta m^{\prime\prime}+\delta n^{\prime\prime}&=h^{\prime\prime}
\end{aligned}
\]
so wird die Form $\chi$ durch $f$ dargestellt, indem man
\[
x=gp+hq,\qquad x^{\prime}=g^{\prime}p+h^{\prime}q,\qquad x^{\prime\prime}=g^{\prime\prime}p+h^{\prime\prime}q\ldots(R^{\prime})
\]
setzt. Durch Rechnung findet man (wegen $\alpha\delta-\beta\gamma=1$)
\[
g^{\prime}h^{\prime\prime}-g^{\prime\prime}h^{\prime}=m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime},\quad
g^{\prime\prime}h-gh^{\prime\prime}=m^{\prime\prime}n-mn^{\prime\prime},\quad
gh^{\prime}-g^{\prime}h=mn^{\prime}-m^{\prime}n
\]
\textit{d.h.}, den Darstellungen $R,R^{\prime}$ ist dieselbe Darstellung von
$D$ durch $F$ adjungiert.

So ist im vorigen Beispiel die Form $\varphi$ äquivalent zu
$\chi=13pp-10pq+18qq$, in die sie durch die eigentliche Substitution
$t=-3p+q$, $u=5p-2q$ übergeht. Daraus ergibt sich die Darstellung der Form
$\chi$ durch $f$ als $x=4q$, $x^{\prime}=-3p+q$, $x^{\prime\prime}=2p-q$, aus der wieder dieselbe
Darstellung der Zahl $-209$ folgt, von der wir ausgegangen waren.

III.\ Können schließlich zwei binäre Formen $\varphi,\chi$ mit der Determinante
$D$ und den Unbestimmten $t,u$; $p,q$ durch $f$ dargestellt
werden, und ist einer Darstellung der einen dieselbe eigentliche Darstellung
von $D$ durch $F$ adjungiert wie einer Darstellung der anderen,
so sind diese Formen notwendig eigentlich äquivalent. Nehmen wir an,
$\varphi$ werde durch $f$ dargestellt, indem man
\[
x=mt+nu,\qquad x^{\prime}=m^{\prime}t+n^{\prime}u,\qquad x^{\prime\prime}=m^{\prime\prime}t+n^{\prime\prime}u
\]
\SourceLeaf{326}
setzt, $\chi$ dagegen, indem man
\[
x=gp+hq.\qquad x^{\prime}=g^{\prime}p+h^{\prime}q,\qquad x^{\prime\prime}=g^{\prime\prime}p+h^{\prime\prime}q
\]
setzt, und es gelte
\[
\begin{aligned}
m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime}&=g^{\prime}h^{\prime\prime}-g^{\prime\prime}h^{\prime}=L\\
m^{\prime\prime}n-mn^{\prime\prime}&=g^{\prime\prime}h-gh^{\prime\prime}=L^{\prime}\\
mn^{\prime}-m^{\prime}n&=gh^{\prime}-g^{\prime}h=L^{\prime\prime}
\end{aligned}
\]
Man wähle ganze Zahlen $l,l^{\prime},l^{\prime\prime}$ so, dass $Ll+L^{\prime}l^{\prime}+L^{\prime\prime}l^{\prime\prime}=1$ gilt, und setze
\[
\begin{aligned}
n^{\prime}l^{\prime\prime}-n^{\prime\prime}l^{\prime}&=M,&\quad n^{\prime\prime}l-nl^{\prime\prime}&=M^{\prime},&\quad nl^{\prime}-n^{\prime}l&=M^{\prime\prime}\\
l^{\prime}m^{\prime\prime}-l^{\prime\prime}m^{\prime}&=N,&\quad l^{\prime\prime}m-lm^{\prime\prime}&=N^{\prime},&\quad lm^{\prime}-l^{\prime}m&=N^{\prime\prime}
\end{aligned}
\]
Schließlich setze man
\[
\begin{aligned}
gM+g^{\prime}M^{\prime}+g^{\prime\prime}M^{\prime\prime}&=\alpha,&\quad hM+h^{\prime}M^{\prime}+h^{\prime\prime}M^{\prime\prime}&=\beta\\
gN+g^{\prime}N^{\prime}+g^{\prime\prime}N^{\prime\prime}&=\gamma,&\quad hN+h^{\prime}N^{\prime}+h^{\prime\prime}N^{\prime\prime}&=\delta
\end{aligned}
\]
Daraus folgt leicht
\[
\begin{aligned}
\alpha m+\gamma n&=g-l(gL+g^{\prime}L^{\prime}+g^{\prime\prime}L^{\prime\prime})=g\\
\beta m+\delta n&=h-l(hL+h^{\prime}L^{\prime}+h^{\prime\prime}L^{\prime\prime})=h
\end{aligned}
\]
und ebenso
\[
\alpha m^{\prime}+\gamma n^{\prime}=g^{\prime},\quad \beta m^{\prime}+\delta n^{\prime}=h^{\prime},\quad
\alpha m^{\prime\prime}+\gamma n^{\prime\prime}=g^{\prime\prime},\quad \beta m^{\prime\prime}+\delta n^{\prime\prime}=h^{\prime\prime}
\]
Daraus folgt. $mt+nu$, $m^{\prime}t+n^{\prime}u$, $m^{\prime\prime}t+n^{\prime\prime}u$ gehen durch die Substitution
\[
t=\alpha p+\beta q,\quad u=\gamma p+\delta q\ldots(S)
\]
in $gp+hq$, $g^{\prime}p+h^{\prime}q$, $g^{\prime\prime}p+h^{\prime\prime}q$ über. Also geht $\varphi$ offenbar durch
die Substitution $S$ in dieselbe Form über wie $f$, wenn man
\[
x=gp+hq,\qquad x^{\prime}=g^{\prime}p+h^{\prime}q,\qquad x^{\prime\prime}=g^{\prime\prime}p+h^{\prime\prime}q
\]
setzt, also in die Form $\chi$, der sie somit äquivalent ist.
Schließlich erhält man durch die nötigen Einsetzungen leicht
\[
\alpha\delta-\beta\gamma=(Ll+L^{\prime}l^{\prime}+L^{\prime\prime}l^{\prime\prime})^2=1
\]
Die Substitution $S$ ist also eigentlich, und die Formen $\varphi,\chi$
sind eigentlich äquivalent.
\SourceLeaf{327}

Aus diesen Bemerkungen folgen die folgenden Regeln, um alle eigentlichen
Darstellungen von $D$ durch $F$ zu finden: Man bestimme alle
Klassen binärer Formen mit der Determinante $D$ und wähle aus jeder
eine beliebige Form. Man suche alle eigentlichen Darstellungen jeder dieser
Formen durch $f$ (wobei man diejenigen verwirft, die nicht durch
$f$ dargestellt werden können) und leite aus jeder dieser Darstellungen
die Darstellungen der Zahl $D$ durch $F$ ab. Aus I und II ist
offenbar, dass man so alle möglichen eigentlichen Darstellungen erhält,
die Lösung also vollständig ist; aus III, dass Transformationen von Formen
aus verschiedenen Klassen sicher verschiedene Darstellungen liefern.

\Needspace{8\baselineskip}
\Article{281}
Das Auffinden der \textit{uneigentlichen} Darstellungen einer gegebenen Zahl
$D$ durch die Form $F$ lässt sich leicht auf den vorigen Fall
zurückführen. Ist nämlich $D$ durch kein Quadrat (außer $1$)
teilbar, so gibt es offenbar überhaupt keine solchen Darstellungen.
Andernfalls, wenn $D$ durch die Quadrate $\lambda\lambda,\mu\mu,\nu\nu$ usw.\ teilbar ist,
findet man alle uneigentlichen Darstellungen von $D$ durch $F$,
indem man alle eigentlichen Darstellungen der Zahlen $\frac{D}{\lambda\lambda}$,
$\frac{D}{\mu\mu}$, $\frac{D}{\nu\nu}$ usw.\ durch dieselbe Form bestimmt und die Werte der
Unbestimmten jeweils mit $\lambda,\mu,\nu$ usw.\ multipliziert.

So hängt das Auffinden aller Darstellungen einer gegebenen Zahl durch eine
gegebene ternäre Form, \textit{die einer ternären Form adjungiert ist},
vom zweiten Problem ab. Auf diesen Fall, der auf den ersten Blick weniger
weit zu reichen scheint, lassen sich die übrigen folgendermaßen zurückführen.
Sei $D$ die Zahl, die durch die Form
$\left(\begin{smallmatrix}g,g^{\prime},g^{\prime\prime}\\h,h^{\prime},h^{\prime\prime}\end{smallmatrix}\right)$
mit der Determinante $\Delta$ dargestellt werden soll; dieser sei die Form
$\left(\begin{smallmatrix}G,G^{\prime},G^{\prime\prime}\\H,H^{\prime},H^{\prime\prime}\end{smallmatrix}\right)=f$
adjungiert. Dieser wiederum ist die Form
$\left(\begin{smallmatrix}\Delta g,\Delta g^{\prime},\Delta g^{\prime\prime}\\\Delta h,\Delta h^{\prime},\Delta h^{\prime\prime}\end{smallmatrix}\right)=F$
adjungiert, und offenbar sind die Darstellungen der Zahl $\Delta D$ durch
$F$ (deren Bestimmung vom Vorangegangenen abhängt) genau dieselben
wie die Darstellungen der Zahl $D$ durch die vorgelegte Form.
--- Haben ferner alle Koeffizienten der Form $f$ einen gemeinsamen
Teiler $\mu$, so sind offenbar alle Koeffizienten der Form $F$
durch $\mu\mu$ teilbar. Also muss auch $\Delta D$ durch $\mu\mu$ teilbar
sein (andernfalls gäbe es keine Darstellungen); und die Darstellungen
der Zahl $D$ durch die vorgelegte Form stimmen mit den Darstellungen
der Zahl $\frac{\Delta D}{\mu\mu}$ durch die Form überein, die aus $F$ entsteht,
indem man jeden Koeffizienten durch $\mu\mu$ teilt. Diese Form ist derjenigen
adjungiert, die aus $f$ entsteht, indem man jeden Koeffizienten
durch $\mu$ teilt.

Schließlich bemerken wir, dass diese Lösung des ersten Problems in dem
einzigen Fall, wo
\SourceLeaf{328}
$D=0$ ist, nicht anwendbar ist; denn hier verteilen sich nicht alle
binären Formen mit der Determinante $D$ auf eine endliche Anzahl von
Klassen. Diesen Fall werden wir unten nach anderen Grundsätzen lösen.

\clearpage
%% ---- begin sections/fifth_section_282.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{282}
Das Auffinden der Darstellungen einer gegebenen binären Form, deren
Determinante nicht $=0$ ist\HistoricalNote{*)}{Diesen Fall, der eine etwas andere Methode erfordert, übergehen wir hier der Kürze halber.},
durch eine gegebene ternäre Form beruht auf den folgenden Bemerkungen:

I.\ Aus jeder eigentlichen Darstellung der binären Form $(p,q,r)=\varphi$ mit der
Determinante $D$ durch die ternäre Form $f$ mit der Determinante
$\Delta$ lassen sich ganze Zahlen $B,B^{\prime}$ ableiten, für die
\[
BB\equiv\Delta p,\qquad BB^{\prime}\equiv-\Delta q,\qquad
B^{\prime}B^{\prime}\equiv\Delta r\ (\mathrm{mod.}\ D)
\]
gilt, \textit{d.h.}, ein Wert des Ausdrucks $\surd\Delta(p,\allowbreak -q,\allowbreak r)(\mathrm{mod.}\ D)$.
Eine eigentliche Darstellung der Form $\varphi$ durch $f$ sei
\[
x=\alpha t+\beta u,\qquad x^{\prime}=\alpha^{\prime}t+\beta^{\prime}u,\qquad x^{\prime\prime}=\alpha^{\prime\prime}t+\beta^{\prime\prime}u
\]
(wobei $x,x^{\prime},x^{\prime\prime}$; $t,u$ die Unbestimmten der Formen $f,\varphi$ bezeichnen).
Man wähle ganze Zahlen $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ so, dass
\[
(\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime})\gamma+
(\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime})\gamma^{\prime}+
(\alpha\beta^{\prime}-\alpha^{\prime}\beta)\gamma^{\prime\prime}
\]
$=k$ entweder $=+1$ oder $=-1$ ist, und die Form $f$ gehe
durch die Substitution
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
in die Form
$\left(\begin{smallmatrix}a,a^{\prime},a^{\prime\prime}\\b,b^{\prime},b^{\prime\prime}\end{smallmatrix}\right)=g$
über, der die Form
$\left(\begin{smallmatrix}A,A^{\prime},A^{\prime\prime}\\B,B^{\prime},B^{\prime\prime}\end{smallmatrix}\right)=G$
adjungiert sei. Dann sind offenbar $a=p$, $b^{\prime\prime}=q$, $a^{\prime}=r$, $A^{\prime\prime}=D$,
und $\Delta$ ist die Determinante der Form $g$; also gilt
\[
BB=\Delta p+A^{\prime}D,\qquad BB^{\prime}=-\Delta q+B^{\prime\prime}D,\qquad B^{\prime}B^{\prime}=\Delta r+AD
\]
So wird \textit{z.B.}\ die Form $19tt+6tu+41uu$ durch $xx+x^{\prime}x^{\prime}+x^{\prime\prime}x^{\prime\prime}$ dargestellt,
indem man $x=3t+5u$, $x^{\prime}=3t-4u$, $x^{\prime\prime}=t$ setzt. Setzt man dann $\gamma=-1$,
$\gamma^{\prime}=1$, $\gamma^{\prime\prime}=0$,
\SourceLeaf{329}
so erhält man $B=-171$, $B^{\prime}=27$, also den Wert $(-171,27)$ des Ausdrucks
$\surd-1(19,\allowbreak -3,\allowbreak 41)(\mathrm{mod.}\ 770)$.

Daraus folgt nun, dass, wenn $\Delta(p,-q,r)$ kein quadratischer Rest von $D$
ist, $\varphi$ durch keine ternäre Form mit der Determinante $\Delta$
eigentlich dargestellt werden kann. Sind also $\Delta,D$ teilerfremd,
so muss $\Delta$ eine charakteristische Zahl der Form $\varphi$ sein.

II.\ Da man $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ auf unendlich viele verschiedene Arten bestimmen
kann, ergeben sich daraus auch immer wieder andere Werte von $B,B^{\prime}$.
Sehen wir uns ihren Zusammenhang an. Nehmen wir an, auch $\delta,\delta^{\prime},\delta^{\prime\prime}$ seien
so beschaffen, dass
\[
(\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime})\delta+
(\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime})\delta^{\prime}+
(\alpha\beta^{\prime}-\alpha^{\prime}\beta)\delta^{\prime\prime}=\mathfrak{k}
\]
entweder $=+1$ oder $=-1$ ist, und die Form $f$ gehe durch
die Substitution
\[
\begin{array}{ccc}
\alpha,&\beta,&\delta\\
\alpha^{\prime},&\beta^{\prime},&\delta^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\delta^{\prime\prime}
\end{array}
\]
in
$\left(\begin{smallmatrix}\mathfrak{a},\mathfrak{a}^{\prime},\mathfrak{a}^{\prime\prime}\\\mathfrak{b},\mathfrak{b}^{\prime},\mathfrak{b}^{\prime\prime}\end{smallmatrix}\right)=\mathfrak{g}$
über, der die Form
$\left(\begin{smallmatrix}\mathfrak{A},\mathfrak{A}^{\prime},\mathfrak{A}^{\prime\prime}\\\mathfrak{B},\mathfrak{B}^{\prime},\mathfrak{B}^{\prime\prime}\end{smallmatrix}\right)=\mathfrak{G}$
adjungiert sei. Dann sind $g,\mathfrak{g}$ äquivalent, also auch $G$ und $\mathfrak{G}$.
Wendet man die Regeln aus Art.\ 269, 270 an\HistoricalNote{*)}{Man leite aus der Transformation der Form $f$ in $g$ die Transformation der Form $g$ in $f$ ab; aus dieser und der Transformation der Form $f$ in $\mathfrak{g}$ die Transformation der Form $g$ in $\mathfrak{g}$; schließlich aus dieser durch Transposition die Transformation der Form $\mathfrak{G}$ in $G$.},
so findet man, wenn man
\[
\begin{aligned}
(\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime})\delta+
(\beta^{\prime\prime}\gamma-\beta\gamma^{\prime\prime})\delta^{\prime}+
(\beta\gamma^{\prime}-\beta^{\prime}\gamma)\delta^{\prime\prime}&=\zeta\\
(\gamma^{\prime}\alpha^{\prime\prime}-\gamma^{\prime\prime}\alpha^{\prime})\delta+
(\gamma^{\prime\prime}\alpha-\gamma\alpha^{\prime\prime})\delta^{\prime}+
(\gamma\alpha^{\prime}-\gamma^{\prime}\alpha)\delta^{\prime\prime}&=\eta
\end{aligned}
\]
setzt, dass die Form $\mathfrak{G}$ in $G$ übergeht, und zwar durch die Substitution
\[
\begin{array}{ccc}
k,&0,&0\\
0,&k,&0\\
\zeta,&\eta,&\mathfrak{k}
\end{array}
\]
Daraus folgt
\[
B=\eta\mathfrak{k}D+\mathfrak{k}k\mathfrak{B},\qquad
B^{\prime}=\zeta\mathfrak{k}D+\mathfrak{k}k\mathfrak{B}^{\prime}
\]
und also wegen $\mathfrak{k}k=\pm1$ entweder $B\equiv\mathfrak{B}$, $B^{\prime}\equiv\mathfrak{B}^{\prime}$ oder $B\equiv-\mathfrak{B}$, $B^{\prime}\equiv-\mathfrak{B}^{\prime}$
$(\mathrm{mod.}\ D)$. Im ersten Fall nennen wir die Werte $(B,B^{\prime})$, $(\mathfrak{B},\mathfrak{B}^{\prime})$ äquivalent,
im zweiten entgegengesetzt. Von der Darstellung der Form $\varphi$ sagen
wir, dass sie zu jedem Wert des
\SourceLeaf{330}
Ausdrucks $\surd\Delta(p,\allowbreak -q,\allowbreak r)(\mathrm{mod.}\ D)$ \textit{gehört}, der sich aus ihr nach der Methode in I
ableiten lässt. Alle Werte, zu denen dieselbe Darstellung gehört, sind
also entweder äquivalent oder entgegengesetzt.

III.\ Wenn umgekehrt, wie oben in I, die Darstellung der Form $\varphi$
durch $f$ mittels $x=\alpha t+\beta u$ usw.\ zu dem Wert $(B,B^{\prime})$ gehört, der
aus ihr mithilfe der Transformation
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
abgeleitet wird, so gehört dieselbe auch zu jedem anderen Wert $(\mathfrak{B},\mathfrak{B}^{\prime})$,
der dem ersten äquivalent oder entgegengesetzt ist;
\textit{d.h.}, anstelle von $\gamma,\gamma^{\prime},\gamma^{\prime\prime}$ kann man andere ganze Zahlen
$\delta,\delta^{\prime},\delta^{\prime\prime}$ wählen, für die die Gleichung $(\Omega)$, nämlich
\[
(\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime})\delta+
(\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime})\delta^{\prime}+
(\alpha\beta^{\prime}-\alpha^{\prime}\beta)\delta^{\prime\prime}=\pm1
\]
gilt und die so beschaffen sind, dass die Koeffizienten mit den Nummern
$4$ und $5$ in der Form, die derjenigen adjungiert ist, in die
$f$ durch die Substitution $(S)$
\[
\begin{array}{ccc}
\alpha,&\beta,&\delta\\
\alpha^{\prime},&\beta^{\prime},&\delta^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\delta^{\prime\prime}
\end{array}
\]
übergeht, jeweils $=\mathfrak{B},\mathfrak{B}^{\prime}$ werden. Man setze nämlich
\[
\pm B=\mathfrak{B}+\eta D,\qquad \pm B^{\prime}=\mathfrak{B}^{\prime}+\zeta D
\]
(wobei hier und im Folgenden die oberen oder unteren Vorzeichen zu nehmen
sind, je nachdem die Werte $(B.\ B^{\prime})$, $(\mathfrak{B},\mathfrak{B}^{\prime})$ äquivalent oder entgegengesetzt
sind). Dann sind $\zeta,\eta$ ganze Zahlen. Die Form $g$ gehe durch
die Substitution
\[
\begin{array}{ccc}
1,&0,&\zeta\\
0,&1,&\eta\\
0,&0,&\pm1
\end{array}
\]
in die Form $\mathfrak{g}$ über. Man sieht leicht, dass ihre Determinante
$\Delta$ ist und dass in der adjungierten Form die Koeffizienten mit den
Nummern $4$ und $5$ jeweils $=\mathfrak{B},\mathfrak{B}^{\prime}$ werden. Setzt man aber
\[
\alpha\zeta+\beta\eta\pm\gamma=\delta,\quad
\alpha^{\prime}\zeta+\beta^{\prime}\eta\pm\gamma^{\prime}=\delta^{\prime},\quad
\alpha^{\prime\prime}\zeta+\beta^{\prime\prime}\eta\pm\gamma^{\prime\prime}=\delta^{\prime\prime}
\]
\SourceLeaf{331}
so sieht man ohne Schwierigkeit, dass $f$ durch die Substitution
$(S)$ in $\mathfrak{g}$ übergeht und dass die Gleichung $(\Omega)$ erfüllt
ist. \textit{Q. E. D.}

\clearpage
%% ---- begin sections/fifth_section_283_284.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{283}
Aus diesen Grundsätzen ergibt sich die folgende Methode, um alle eigentlichen
Darstellungen der binären Form
\[
\varphi=ptt+2qtu+ruu
\]
mit der Determinante $D$ durch die ternäre Form $f$ mit der
Determinante $\Delta$ zu finden.

I.\ Man bestimme alle verschiedenen (\textit{d.h.}, nicht äquivalenten)
Werte des Ausdrucks $\surd\Delta(p,\allowbreak -q,\allowbreak r)(\mathrm{mod.}\ D)$. Für den Fall, dass $\varphi$ eine primitive Form
und $\Delta$ zu $D$ teilerfremd ist, wurde dieses Problem oben (Art.\ 233)
gelöst. Die übrigen Fälle lassen sich sehr leicht darauf zurückführen;
der Kürze halber können wir dies hier aber nicht ausführlich erklären.
Wir bemerken nur, dass, wenn $\Delta$ zu $D$ teilerfremd ist, der Ausdruck
$\Delta(p,-q,r)$ nur dann ein quadratischer Rest von $D$ sein kann, wenn
$\varphi$ eine primitive Form ist. Setzt man nämlich
\[
\Delta p=BB-DA^{\prime},\qquad -\Delta q=BB^{\prime}-DB^{\prime\prime},\qquad \Delta r=B^{\prime}B^{\prime}-DA
\]
so erhält man
\[
(DB^{\prime\prime}-\Delta q)^2=(DA^{\prime}+\Delta p)(DA+\Delta r)
\]
Durch Ausmultiplizieren und Einsetzen von $qq-pr$ für $D$ folgt daraus
\[
(qq-pr)(B^{\prime\prime}B^{\prime\prime}-AA^{\prime})-\Delta(Ap+2B^{\prime\prime}q+A^{\prime}r)+\Delta\Delta=0
\]
Man schließt daraus leicht, dass, wenn $p,q,r$ einen gemeinsamen Teiler
hätten, dieser auch $\Delta\Delta$ teilen würde; dann könnte aber $\Delta$ nicht
zu $D$ teilerfremd sein. Also können $p,q,r$ keinen gemeinsamen Teiler
haben; mit anderen Worten, $\varphi$ ist eine primitive Form.

II.\ Bezeichnen wir die Anzahl dieser Werte mit $m$, und nehmen wir
an, unter ihnen seien $n$ Werte, die sich selbst entgegengesetzt sind
(wobei wir $n=0$ setzen, wenn es keine solchen gibt). Dann bilden die
übrigen $m-n$ Werte offenbar Paare entgegengesetzter Werte (da wir
voraussetzen, dass alle Werte vollständig vorliegen). Man verwerfe aus
jedem Paar entgegengesetzter Werte einen beliebigen; insgesamt bleiben
dann $\frac{1}{2}(m+n)$ Werte übrig. So sind \textit{z.B.}\ von den acht Werten des Ausdrucks
$\surd-1(19,-3,41)$
\SourceLeaf{332}
$(\mathrm{mod.}\,770)$, nämlich $(39,237)$, $(171,-27)$, $(269,-83)$, $(291,-127)$, $(-39,-237)$, $(-171,27)$, $(-269,83)$,
$(-291,127)$, die letzten vier als den ersten vier entgegengesetzt zu verwerfen.
Ist ferner $(B,B^{\prime})$ ein sich selbst entgegengesetzter Wert, so sind offenbar
$2B$, $2B^{\prime}$ und daher auch $2\Delta p$, $2\Delta q$, $2\Delta r$ durch $D$
teilbar. Sind also $\Delta$, $D$ teilerfremd, so sind auch $2p$,
$2q$, $2r$ durch $D$ teilbar. Da nach I in diesem Fall auch
$p$, $q$, $r$ keinen gemeinsamen Teiler haben können, muss
auch $2$ durch $D$ teilbar sein. Dies ist nur möglich, wenn
$D$ entweder $=\pm1$ oder $=\pm2$ ist. Für alle Werte von $D$,
die größer als $2$ sind, ist daher stets $n=0$, wenn $\Delta$ zu
$D$ teilerfremd ist.

III.\ Ist dies geschehen, so muss offenbar jede eigentliche Darstellung
der Form $\varphi$ durch $f$ zu einem der übrig gebliebenen Werte gehören,
und zwar zu genau einem. Man muss diese Werte also der Reihe nach durchgehen
und die zu jedem gehörenden Darstellungen bestimmen. Um die Darstellungen
zu finden, die zu einem \textit{gegebenen} Wert $(B,B^{\prime})$ gehören, bestimme
man zuerst die ternäre Form $g=\left(\begin{smallmatrix}a,\,a^{\prime},\,a^{\prime\prime}\\b,\,b^{\prime},\,b^{\prime\prime}\end{smallmatrix}\right)$ mit der Determinante $=\Delta$, in der
$a=p$, $b^{\prime\prime}=q$, $a^{\prime}=r$, $ab-b^{\prime}b^{\prime\prime}=B$, $a^{\prime}b^{\prime}-bb^{\prime\prime}=B^{\prime}$ gilt. Die Werte von $a^{\prime\prime}$,
$b$, $b^{\prime}$ erhält man daraus mithilfe der Gleichungen in II von
Art.\ 276. Aus diesen sieht man leicht, dass in dem Fall, wo $\Delta$,
$D$ teilerfremd sind, $b,b^{\prime}\,a^{\prime\prime}$ notwendig ganze Zahlen sind (denn diese
drei Zahlen ergeben sowohl mit $D$ als auch mit $\Delta$ multipliziert
ganze Zahlen). Ist nun entweder einer der Koeffizienten $b,b^{\prime},b^{\prime\prime}$ gebrochen,
oder sind die Formen $f$, $g$ nicht äquivalent, so kann es keine
Darstellungen der Form $\varphi$ durch $f$ geben, die zu $(B,B^{\prime})$ gehören.
Sind dagegen $b,b^{\prime},a^{\prime\prime}$ ganze Zahlen und die Formen $f$, $g$ äquivalent,
so liefert jede Transformation der ersten in die zweite, etwa
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
eine solche Darstellung, nämlich
\[
x=\alpha t+\beta u,\quad x^{\prime}=\alpha^{\prime}t+\beta^{\prime}u,\quad x^{\prime\prime}=\alpha^{\prime\prime}t+\beta^{\prime\prime}u
\]
Offenbar kann es keine Darstellung dieser Art geben, die sich nicht aus
einer Transformation ableiten ließe. So ist nun der Teil des zweiten Problems,
der die \textit{eigentlichen} Darstellungen sucht, auf das dritte Problem
zurückgeführt.
\SourceLeaf{333}

IV.\ Verschiedene Transformationen der Form $f$ in $g$ liefern
stets verschiedene Darstellungen, außer in dem einzigen Fall, wo der Wert
$(B,B^{\prime})$ sich selbst entgegengesetzt ist. In diesem Fall liefern immer
zwei Transformationen eine einzige Darstellung. Nehmen wir nämlich an,
$f$ gehe auch in $g$ über durch die Substitution
\[
\begin{array}{ccc}
\alpha,&\beta,&\delta\\
\alpha^{\prime},&\beta^{\prime},&\delta^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\delta^{\prime\prime}
\end{array}
\]
(die dieselbe Darstellung wie die vorige Transformation
liefert). Bezeichnen wir mit $k$, $\mathfrak{k}$, $\zeta$, $\eta$ dieselben
Zahlen wie in II des vorigen Artikels, so gilt
\[
B=k\mathfrak{k}B+\eta\mathfrak{k}D,\quad B^{\prime}=k\mathfrak{k}B^{\prime}+\zeta\mathfrak{k}D
\]
Nimmt man also an, dass $k$, $\mathfrak{k}$ entweder beide $=+1$ oder
beide $=-1$ sind, so ist (da wir den Fall $D=0$ ausgeschlossen haben)
$\zeta=0$, $\eta=0$. Daraus folgt leicht $\delta=\gamma$, $\delta^{\prime}=\gamma^{\prime}$, $\delta^{\prime\prime}=\gamma^{\prime\prime}$.
Die beiden Transformationen können also nur dann verschieden sein, wenn
von den Zahlen $k$, $\mathfrak{k}$ die eine $+1$, die andere $-1$
ist. Dann gilt $B\equiv-B$, $B^{\prime}\equiv-B^{\prime}$, $(\mathrm{mod.}\,D)$, oder der Wert $(B,B^{\prime})$ ist
sich selbst entgegengesetzt.

V.\ Aus den oben (Art.\ 271) angegebenen Kriterien für definite und
indefinite Formen folgt leicht: Ist $\Delta$ positiv, $D$ negativ
und $\varphi$ eine negative Form, so ist $g$ eine negative definite
Form. Ist dagegen $\Delta$ positiv und entweder $D$ positiv oder
$D$ negativ und $\varphi$ eine positive Form, so ist $g$ eine
indefinite Form. Da nun $f$, $g$ sicher nur dann äquivalent
sein können, wenn sie in dieser Eigenschaft übereinstimmen, können offenbar
binäre Formen mit positiver Determinante sowie positive binäre Formen
nicht durch eine negative ternäre Form eigentlich dargestellt werden;
ebenso wenig negative binäre Formen durch eine indefinite ternäre Form
mit positiver Determinante. Eine ternäre Form der ersten bzw.\ zweiten
Art stellt also nur binäre Formen der zweiten bzw.\ ersten Art dar.
Ebenso folgt, dass eine definite ternäre Form mit negativer Determinante
(\textit{d.h.}, eine positive Form) nur positive binäre Formen darstellt,
eine indefinite dagegen nur negative binäre Formen und Formen mit
positiver Determinante.

\Needspace{8\baselineskip}
\Article{284}
Da die \textit{uneigentlichen} Darstellungen der binären Form $\varphi$
mit der Determinante $D$ durch die ternäre Form $f$, der die
Form $F$ adjungiert ist, diejenigen sind, aus denen uneigentliche
Darstellungen
\SourceLeaf{334}
der Zahl $D$ durch die Form $F$ folgen, kann $\varphi$ offenbar
nur dann durch $f$ uneigentlich dargestellt werden, wenn $D$
Quadratfaktoren enthält. Nehmen wir an, alle Quadrate, die $D$ teilen
(außer $1$), seien $ee$, $e^{\prime}e^{\prime}$, $e^{\prime\prime}e^{\prime\prime}$ usw.\ (ihre Anzahl
ist endlich, da wir voraussetzen, dass nicht $D=0$ ist). Dann liefert
jede uneigentliche Darstellung der Form $\varphi$ durch $f$ eine
Darstellung der Zahl $D$ durch $F$, in der die Werte der
Unbestimmten eine der Zahlen $e$, $e^{\prime}$, $e^{\prime\prime}$ usw.\ als größten
gemeinsamen Teiler haben. In diesem Sinn sagen wir der Kürze halber,
dass jede uneigentliche Darstellung der Form $\varphi$ zum Quadratteiler
$ee$ oder $e^{\prime}e^{\prime}$ oder $e^{\prime\prime}e^{\prime\prime}$ usw.\ \textit{gehört}. Alle Darstellungen
der Form $\varphi$, die zu demselben \textit{gegebenen} Quadratteiler
$ee$ gehören (dessen Wurzel $e$ wir positiv nehmen), findet man
nun nach den folgenden Regeln. Aus ihrem synthetischen Beweis, den wir
hier der Kürze halber vorziehen, lässt sich leicht die Analysis wiederherstellen,
durch die sie gefunden wurden.

\textit{Erstens} bestimme man alle binären Formen mit der Determinante
$\frac{D}{ee}$, die in die Form $\varphi$ übergehen, und zwar durch eine eigentliche
Substitution der Form $T=\kappa t+\lambda u$, $U=\mu u$. Dabei bezeichnen $T$,
$U$ die Unbestimmten einer solchen Form; $t$, $u$ die
Unbestimmten der Form $\varphi$; $\kappa$, $\mu$ positive ganze Zahlen
(deren Produkt also $=e$ ist); $\lambda$ eine positive ganze Zahl
kleiner als $\mu$ (oder auch null). Diese Formen findet man mit den
zugehörigen Transformationen folgendermaßen:

Man setze $\kappa$ der Reihe nach jedem positiven Teiler von $e$
gleich (einschließlich $1$ und $e$) und $\mu=\frac{e}{\kappa}$. Für jedes
Paar bestimmter Werte von $\kappa$, $\mu$ gebe man $\lambda$ alle
ganzzahligen Werte von $0$ bis $\mu-1$. So erhält man sicher alle
Transformationen. Die Form, die durch eine beliebige Substitution
$T=\kappa t+\lambda u$, $U=\mu u$ in $\varphi$ übergeht, findet man nun, indem man die
Form bestimmt, in die $\varphi$ durch $t=\frac{1}{\kappa}T-\frac{\lambda}{e}U$, $u=\frac{1}{\mu}U$ übergeht. So
erhält man die zu den einzelnen Transformationen gehörenden Formen;
von allen diesen behalte man aber nur diejenigen, in denen alle drei
Koeffizienten ganze Zahlen sind\HistoricalNote{*)}{Dürften wir dieses Problem hier ausführlicher behandeln, so könnten wir die Lösung erheblich verkürzen. Es ist sofort klar, dass man für $\kappa$ nur solche Teiler von $e$ nehmen muss, deren Quadrat den ersten Koeffizienten der Form $\varphi$ teilt. Dieses Problem, aus dem sich auch einfachere Lösungen der Probleme in Art.\ 213, 214 ableiten lassen, behalten wir uns für eine andere geeignete Gelegenheit vor.}.

\textit{Zweitens} sei $\Phi$ eine dieser Formen, die in $\varphi$ durch
die Substitution $T=\kappa t+\lambda u$, $U=\mu u$ übergeht. Man suche alle \textit{eigentlichen}
\SourceLeaf{335}
Darstellungen der Form $\Phi$ durch $f$ (falls es solche gibt)
und bezeichne sie allgemein durch
\[
x=\mathfrak{A}T+\mathfrak{B}U,\quad x^{\prime}=\mathfrak{A}^{\prime}T+\mathfrak{B}^{\prime}U,\quad x^{\prime\prime}=\mathfrak{A}^{\prime\prime}T+\mathfrak{B}^{\prime\prime}U\quad\ldots\quad(\mathfrak{R})
\]
Schließlich leite man aus jeder $(\mathfrak{R})$ die Darstellung
\[
x=\alpha t+\beta u,\quad x^{\prime}=\alpha^{\prime}t+\beta^{\prime}u,\quad x^{\prime\prime}=\alpha^{\prime\prime}t+\beta^{\prime\prime}u\quad\ldots\quad(\rho)
\]
mithilfe der Gleichungen
\[
\begin{array}{llll}
\alpha=\kappa\mathfrak{A},&\alpha^{\prime}=\kappa\mathfrak{A}^{\prime},&\alpha^{\prime\prime}=\kappa\mathfrak{A}^{\prime\prime}&\ldots\quad(R)\\
\beta=\lambda\mathfrak{A}+\mu\mathfrak{B},&\beta^{\prime}=\lambda\mathfrak{A}^{\prime}+\mu\mathfrak{B}^{\prime},&\beta^{\prime\prime}=\lambda\mathfrak{A}^{\prime\prime}+\mu\mathfrak{B}^{\prime\prime}&
\end{array}
\]
ab. Man behandle die übrigen nach der ersten Regel gefundenen Formen
(falls es weitere gibt) genauso wie die Form $\Phi$, sodass aus jeder
ihrer eigentlichen Darstellungen weitere Darstellungen abgeleitet werden.
Ich behaupte, dass man so sämtliche Darstellungen der Form $\varphi$
erhält, die zum Teiler $ee$ gehören, und zwar jede genau einmal.

\textit{Beweis.} I.\ Dass die ternäre Form $f$ durch jede Substitution
$(\rho)$ tatsächlich in $\varphi$ übergeht, ist so offensichtlich, dass
keine weitere Erklärung nötig ist. Dass aber jede Darstellung $(\rho)$
uneigentlich ist und zum Teiler $ee$ gehört, folgt daraus, dass die
Zahlen $\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime}$, $\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime}$, $\alpha\beta^{\prime}-\alpha^{\prime}\beta$ jeweils $=e(\mathfrak{A}^{\prime}\mathfrak{B}^{\prime\prime}-\mathfrak{A}^{\prime\prime}\mathfrak{B}^{\prime})$, $e(\mathfrak{A}^{\prime\prime}\mathfrak{B}-\mathfrak{A}\mathfrak{B}^{\prime\prime})$, $e(\mathfrak{A}\mathfrak{B}^{\prime}-\mathfrak{A}^{\prime}\mathfrak{B})$
werden. Ihr größter gemeinsamer Teiler ist also offenbar $e$ (weil
$(\mathfrak{R})$ eine eigentliche Darstellung ist).

II.\ Wir werden zeigen, dass sich aus jeder gegebenen Darstellung
$(\rho)$ der Form $\varphi$ eine eigentliche Darstellung einer Form mit
der Determinante $\frac{D}{ee}$ finden lässt, die unter den nach der ersten
Regel gefundenen Formen enthalten ist. Mit anderen Worten: Aus den
gegebenen Werten von $\alpha,\allowbreak \alpha^{\prime},\allowbreak \alpha^{\prime\prime},\allowbreak \beta,\allowbreak \beta^{\prime},\allowbreak \beta^{\prime\prime}$ lassen sich ganzzahlige Werte von $\kappa$,
$\lambda$, $\mu$, die den vorgeschriebenen Bedingungen genügen, und
Werte von $\mathfrak{A}$, $\mathfrak{A}^{\prime}$, $\mathfrak{A}^{\prime\prime}$, $\mathfrak{B}$, $\mathfrak{B}^{\prime}$, $\mathfrak{B}^{\prime\prime}$,
die den Gleichungen $(R)$ genügen, ableiten, und zwar auf genau eine
Art. Zunächst folgt sofort aus den ersten drei Gleichungen in $(R)$,
dass man für $\kappa$ den positiv genommenen größten gemeinsamen Teiler
von $\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ nehmen muss (denn da $\mathfrak{A}^{\prime}\mathfrak{B}^{\prime\prime}-\mathfrak{A}^{\prime\prime}\mathfrak{B}^{\prime}$, $\mathfrak{A}^{\prime\prime}\mathfrak{B}-\mathfrak{A}\mathfrak{B}^{\prime\prime}$,
$\mathfrak{A}\mathfrak{B}^{\prime}-\mathfrak{A}^{\prime}\mathfrak{B}$ keinen gemeinsamen Teiler haben dürfen, können auch $\mathfrak{A}$,
$\mathfrak{A}^{\prime}$, $\mathfrak{A}^{\prime\prime}$ keinen haben). Damit sind auch $\mathfrak{A}$, $\mathfrak{A}^{\prime}$,
$\mathfrak{A}^{\prime\prime}$ bestimmt, ebenso $\mu=\frac{e}{\kappa}$ (das notwendig ganzzahlig ist, wie
man leicht sieht). Nehmen wir an, drei ganze Zahlen $\mathfrak{a}$, $\mathfrak{a}^{\prime}$,
$\mathfrak{a}^{\prime\prime}$ seien so gewählt, dass $\mathfrak{a}\mathfrak{A}+\mathfrak{a}^{\prime}\mathfrak{A}^{\prime}+\mathfrak{a}^{\prime\prime}\mathfrak{A}^{\prime\prime}=1$ gilt; und schreiben wir der
Kürze halber $k$ für $\mathfrak{a}\mathfrak{B}+\mathfrak{a}^{\prime}\mathfrak{B}^{\prime}+\mathfrak{a}^{\prime\prime}\mathfrak{B}^{\prime\prime}$.
\SourceLeaf{336}
Dann folgt aus den letzten drei Gleichungen $(R)$, dass $\mathfrak{a}\beta+\mathfrak{a}^{\prime}\beta^{\prime}+\mathfrak{a}^{\prime\prime}\beta^{\prime\prime}=\lambda+\mu k$
gelten muss. Daraus sieht man sofort, dass es für $\lambda$ genau einen
Wert zwischen den Grenzen $0$ und $\mu-1$ gibt. Da damit auch
$\mathfrak{B}$, $\mathfrak{B}^{\prime}$, $\mathfrak{B}^{\prime\prime}$ bestimmte Werte erhalten, bleibt nur zu
zeigen, dass diese stets ganze Zahlen sind. Es gilt aber
\[
\begin{aligned}
\mathfrak{B}=\frac{1}{\mu}(\beta-\lambda\mathfrak{A})
&=\frac{1}{\mu}(\beta(1-\mathfrak{a}\mathfrak{A})-\mathfrak{A}(\mathfrak{a}^{\prime}\beta^{\prime}+\mathfrak{a}^{\prime\prime}\beta^{\prime\prime}))+\mathfrak{A}k\\
&=\frac{1}{\mu}(\mathfrak{a}^{\prime\prime}(\mathfrak{A}^{\prime\prime}\beta-\mathfrak{A}\beta^{\prime\prime})-\mathfrak{a}^{\prime}(\mathfrak{A}\beta^{\prime}-\mathfrak{A}^{\prime}\beta))+\mathfrak{A}k\\
&=\frac{1}{e}(\mathfrak{a}^{\prime\prime}(\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime})-\mathfrak{a}^{\prime}(\alpha\beta^{\prime}-\alpha^{\prime}\beta))+\mathfrak{A}k
\end{aligned}
\]
Dieser Wert ist daher offenbar ganzzahlig. Ebenso bestätigt man leicht, dass
auch $\mathfrak{B}^{\prime}$, $\mathfrak{B}^{\prime\prime}$ ganzzahlige Werte erhalten. --- Aus diesen
Überlegungen folgt, dass keine uneigentliche Darstellung der Form
$\varphi$ durch $f$, die zum Teiler $ee$ gehört, existieren kann,
die man mit der angegebenen Methode entweder gar nicht oder mehrmals erhält.

Behandelt man nun die übrigen Quadratteiler von $D$ genauso und
bestimmt die zu jedem gehörenden Darstellungen, so erhält man sämtliche
uneigentlichen Darstellungen der Form $\varphi$ durch $f$.

Aus dieser Lösung folgt ferner leicht, dass der am Ende des vorigen
Artikels für eigentliche Darstellungen angegebene Satz auch für uneigentliche
gilt: Allgemein lässt sich keine positive binäre Form mit negativer
Determinante durch eine negative ternäre Form darstellen usw.\ Ist
nämlich $\varphi$ eine solche binäre Form, die wegen jenes Satzes nicht
durch $f$ eigentlich dargestellt werden kann, so können auch alle
Formen mit den Determinanten $\frac{D}{ee}$, $\frac{D}{e^{\prime}e^{\prime}}$ usw., die $\varphi$ enthalten,
nicht durch $f$ eigentlich dargestellt werden. Denn alle diese Formen
haben eine Determinante mit demselben Vorzeichen wie $\varphi$. Sind
diese Determinanten negativ, so sind sie alle positive oder alle negative
Formen, je nachdem $\varphi$ zur ersten oder zur zweiten Art gehört.

\clearpage
%% ---- begin sections/fifth_section_285_286.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{285}
Zu den Fragen, die unser drittes Problem bilden (auf das die beiden ersten
oben zurückgeführt wurden), können wir hier nur wenig sagen: Bei zwei
gegebenen ternären Formen derselben Determinante ist zu entscheiden,
ob sie äquivalent sind, und im ersten Fall sind alle Transformationen
der einen in die andere zu finden. Eine vollständige Lösung, wie wir sie
für die entsprechenden Probleme bei binären Formen gegeben haben, stößt
hier auf noch größere Schwierigkeiten.
\SourceLeaf{337}
Wir beschränken unsere Untersuchung daher auf einige besondere Fälle,
derentwegen dieser Exkurs hauptsächlich unternommen wurde.

I\quad Für die Determinante $+1$ haben wir oben gezeigt, dass alle
ternären Formen in zwei Klassen zerfallen, von denen die eine alle
indefiniten, die andere alle definiten (negativen) Formen enthält. Daraus
folgt sofort, dass zwei beliebige ternäre Formen mit der Determinante
$1$ äquivalent sind, wenn entweder beide definit oder beide indefinit
sind; ist dagegen die eine definit, die andere indefinit, so sind sie
nicht äquivalent (der letzte Teil gilt offenbar allgemein für Formen
jeder Determinante). --- Ebenso sind zwei beliebige Formen mit der
Determinante $-1$ sicher äquivalent, wenn entweder beide definit oder
beide indefinit sind. --- Zwei definite Formen mit der Determinante
$2$ sind stets äquivalent. Zwei indefinite sind nicht äquivalent,
wenn in der einen die ersten drei Koeffizienten alle gerade, in der
anderen aber nicht alle gerade sind; in den übrigen Fällen (wenn in
beiden die ersten drei Koeffizienten alle gerade sind oder in keiner)
sind sie äquivalent. --- Auf diese Weise könnten wir noch viel mehr
besondere Sätze angeben, wenn oben (Art.\ 277) mehr Beispiele ausgearbeitet
worden wären.

II.\ Bezeichnen $f$, $f^{\prime}$ äquivalente ternäre Formen, so lässt sich
in allen diesen Fällen auch eine Transformation der einen in die andere
finden. Denn in allen Fällen haben wir oben in jeder Klasse ternärer
Formen eine recht kleine Anzahl von Formen angegeben, auf deren eine
sich jede Form derselben Klasse nach einheitlichen Methoden zurückführen
lässt; dort haben wir auch gezeigt, wie sich alle diese auf eine einzige
zurückführen lassen. Sei $F$ diese Form in der Klasse, in der $f$,
$f^{\prime}$ liegen. Dann kann man nach den oben gegebenen Regeln Transformationen
der Formen $f$, $f^{\prime}$ in $F$ und auch der Form $F$ in
$f$, $f^{\prime}$ finden. Daraus lassen sich nach Art.\ 270 Transformationen
der Form $f$ in $f^{\prime}$ und der Form $f^{\prime}$ in $f$ ableiten.

III.\ Es bliebe also nur zu zeigen, wie man aus einer Transformation
der ternären Form $f$ in eine andere $f^{\prime}$ alle möglichen
Transformationen ableiten kann. Dieses Problem hängt von einem einfacheren
ab, nämlich alle Transformationen der ternären Form $f$ in sich selbst
zu finden. Geht nämlich $f$ durch mehrere Substitutionen $(\tau)$,
$(\tau^{\prime})$, $(\tau^{\prime\prime})$ usw.\ in sich selbst und durch die Substitution $(t)$
in $f^{\prime}$ über, so erhält man offenbar durch Verbindung der Transformation
$(t)$ mit $(\tau)$, $(\tau^{\prime})$, $(\tau^{\prime\prime})$ usw.\ nach Art.\ 270 Transformationen,
durch die $f$ jeweils in $f^{\prime}$ übergeht. Ferner beweist man durch
Rechnung leicht, dass jede Transformation der Form $f$ in $f^{\prime}$
auf diese Weise aus der Verbindung der gegebenen Transformation $(t)$
der Form $f$ in $f^{\prime}$ mit irgendeiner (und zwar
\SourceLeaf{338}
\textit{genau einer}) Transformation der Form $f$ in sich selbst
abgeleitet werden kann. Verbindet man also die gegebene Transformation
der Form $f$ in $f^{\prime}$ mit \textit{allen} Transformationen der Form
$f$ in sich selbst, so erhält man \textit{alle} Transformationen der
Form $f$ in $f^{\prime}$, und zwar jede genau einmal.

Die Untersuchung aller Transformationen der Form $f$ in sich selbst
beschränken wir hier auf den Fall, dass $f$ eine definite Form ist,
deren Koeffizienten mit den Nummern $4,5,6$ alle $=0$ sind\HistoricalNote{*)}{Die übrigen Fälle, in denen $f$ eine definite Form ist, lassen sich auf diesen zurückführen. Ist dagegen $f$ eine indefinite Form, so muss man eine ganz andere Methode anwenden, und die Anzahl der Transformationen ist unendlich.}.
Sei also $f=\left(\begin{smallmatrix}a,\,a^{\prime},\,a^{\prime\prime}\\0,\,0,\,0\end{smallmatrix}\right)$, und bezeichnen wir alle Substitutionen, durch die
$f$ in sich selbst übergeht, allgemein durch
\[
\begin{array}{ccc}
\alpha,&\beta,&\gamma\\
\alpha^{\prime},&\beta^{\prime},&\gamma^{\prime}\\
\alpha^{\prime\prime},&\beta^{\prime\prime},&\gamma^{\prime\prime}
\end{array}
\]
sodass die Gleichungen
\[
\begin{aligned}
a\alpha\alpha+a^{\prime}\alpha^{\prime}\alpha^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}\alpha^{\prime\prime}&=a&&\ldots\quad(\Omega)\\
a\beta\beta+a^{\prime}\beta^{\prime}\beta^{\prime}+a^{\prime\prime}\beta^{\prime\prime}\beta^{\prime\prime}&=a^{\prime}\\
a\gamma\gamma+a^{\prime}\gamma^{\prime}\gamma^{\prime}+a^{\prime\prime}\gamma^{\prime\prime}\gamma^{\prime\prime}&=a^{\prime\prime}\\
a\alpha\beta+a^{\prime}\alpha^{\prime}\beta^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}\beta^{\prime\prime}&=0\\
a\alpha\gamma+a^{\prime}\alpha^{\prime}\gamma^{\prime}+a^{\prime\prime}\alpha^{\prime\prime}\gamma^{\prime\prime}&=0\\
a\beta\gamma+a^{\prime}\beta^{\prime}\gamma^{\prime}+a^{\prime\prime}\beta^{\prime\prime}\gamma^{\prime\prime}&=0
\end{aligned}
\]
erfüllt sein müssen. Nun sind drei Fälle zu unterscheiden:

I.\ Sind $a$, $a^{\prime}$, $a^{\prime\prime}$ (die dasselbe Vorzeichen haben)
alle verschieden, so nehmen wir $a<a^{\prime}$, $a^{\prime}<a^{\prime\prime}$ an (bei einer anderen
Größenfolge erhält man dieselben Schlüsse auf genau dieselbe Weise).
Dann verlangt die erste Gleichung in $(\Omega)$ offenbar $\alpha^{\prime}=\alpha^{\prime\prime}=0$, also
$\alpha=\pm1$. Aus den Gleichungen $4,5$ folgt dann $\beta=0$, $\gamma=0$.
Ebenso folgt aus Gleichung $2$, dass $\beta^{\prime\prime}=0$, also $\beta^{\prime}=\pm1$ ist;
aus Gleichung $6$ folgt $\gamma^{\prime}=0$, und aus $3$, dass $\gamma^{\prime\prime}=\pm1$
ist. Da die Vorzeichen unabhängig voneinander gewählt werden können,
gibt es insgesamt $8$ verschiedene Transformationen.

II.\ Sind von den Zahlen $a$, $a^{\prime}$, $a^{\prime\prime}$ zwei gleich,
\textit{z.B.}\ $a^{\prime}=a^{\prime\prime}$, die dritte aber verschieden, so nehmen wir an,

\textit{erstens}, dass $a<a^{\prime}$ ist. Dann gilt wie im vorigen Fall
$\alpha^{\prime}=0$, $\alpha^{\prime\prime}=0$, $\alpha=\pm1$, $\beta=0$, $\gamma=0$. Aus den Gleichungen $2,3,6$
folgt aber leicht, dass
\SourceLeaf{339}
entweder $\beta^{\prime}=\pm1$, $\gamma^{\prime}=0$, $\beta^{\prime\prime}=0$, $\gamma^{\prime\prime}=\pm1$ oder $\beta^{\prime}=0$, $\gamma^{\prime}=\pm1$,
$\beta^{\prime\prime}=\pm1$, $\gamma^{\prime\prime}=0$ sein muss.

Ist dagegen \textit{zweitens} $a>a^{\prime}$, so erhält man dieselben Schlüsse
folgendermaßen: Aus den Gleichungen $2,3$ folgt notwendig $\beta=0$,
$\gamma=0$, und entweder $\beta^{\prime}=\pm1$, $\gamma^{\prime}=0$, $\beta^{\prime\prime}=0$, $\gamma^{\prime\prime}=\pm1$ oder $\beta^{\prime}=0$,
$\gamma^{\prime}=\pm1$, $\beta^{\prime\prime}=\pm1$, $\gamma^{\prime\prime}=0$. Unter beiden Voraussetzungen folgt aus
den Gleichungen $4,5$, dass $\alpha^{\prime}=0$, $\alpha^{\prime\prime}=0$ ist, und aus $1$,
dass $\alpha=\pm1$ ist. Für beide Fälle gibt es also $16$ verschiedene
Transformationen. --- Die übrigen beiden Fälle, in denen entweder
$a=a^{\prime\prime}$ oder $a=a^{\prime}$ ist, erledigt man genauso, indem man die Zeichen
$\alpha$, $\alpha^{\prime}$, $\alpha^{\prime\prime}$ im ersten Fall jeweils mit $\beta$,
$\beta^{\prime}$, $\beta^{\prime\prime}$, im zweiten mit $\gamma$, $\gamma^{\prime}$, $\gamma^{\prime\prime}$ vertauscht.

III.\ Sind alle $a$, $a^{\prime}$, $a^{\prime\prime}$ gleich, so verlangen die
Gleichungen $1,2,3$, dass von den drei Zahlen $\alpha$, $\alpha^{\prime}$,
$\alpha^{\prime\prime}$ sowie von $\beta$, $\beta^{\prime}$, $\beta^{\prime\prime}$ und auch von $\gamma$,
$\gamma^{\prime}$, $\gamma^{\prime\prime}$ jeweils zwei $=0$, die dritte $=\pm1$ sind.
Aus den Gleichungen $4,5,6$ sieht man aber leicht, dass von den drei
Zahlen $\alpha$, $\beta$, $\gamma$ nur eine $=\pm1$ sein kann;
ebenso von $\alpha^{\prime}$, $\beta^{\prime}$, $\gamma^{\prime}$ und von $\alpha^{\prime\prime}$, $\beta^{\prime\prime}$,
$\gamma^{\prime\prime}$. Es gibt daher nur sechs Kombinationen:
\[
\begin{array}{c|c|c|c|c|c|c|}
\alpha&\alpha&\alpha^{\prime}&\alpha^{\prime}&\alpha^{\prime\prime}&\alpha^{\prime\prime}&=\pm1\\
\beta^{\prime}&\beta^{\prime\prime}&\beta&\beta^{\prime\prime}&\beta&\beta^{\prime}&=\pm1\\
\gamma^{\prime\prime}&\gamma^{\prime}&\gamma^{\prime\prime}&\gamma&\gamma^{\prime}&\gamma&=\pm1
\end{array}
\quad\text{Die übrigen sechs Koeffizienten }=0
\]
Wegen der Wahl der Vorzeichen erhält man insgesamt $48$ Transformationen.
--- Dasselbe Schema umfasst auch die vorigen Fälle: Von den ersten
sechs Spalten darf man aber nur die erste nehmen, wenn $a$,
$a^{\prime}$, $a^{\prime\prime}$ alle verschieden sind; die erste und zweite, wenn
$a^{\prime}=a^{\prime\prime}$; die erste und dritte, wenn $a=a^{\prime}$; die erste und sechste,
wenn $a=a^{\prime\prime}$ ist.

Daraus folgt: Geht die Form $f=axx+a^{\prime}x^{\prime}x^{\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}$ in eine andere äquivalente Form
$f^{\prime}$ über, und zwar durch die Substitution
\[
x=\delta y+\varepsilon y^{\prime}+\zeta y^{\prime\prime},\quad x^{\prime}=\delta^{\prime}y+\varepsilon^{\prime}y^{\prime}+\zeta^{\prime}y^{\prime\prime},\quad x^{\prime\prime}=\delta^{\prime\prime}y+\varepsilon^{\prime\prime}y^{\prime}+\zeta^{\prime\prime}y^{\prime\prime}
\]
so sind alle Transformationen
der Form $f$ in $f^{\prime}$ in folgendem Schema enthalten:
\[
\begin{array}{c|c|c|c|c|c|l}
x&x&x^{\prime}&x^{\prime}&x^{\prime\prime}&x^{\prime\prime}&=\pm(\delta y+\varepsilon y^{\prime}+\zeta y^{\prime\prime})\\
x^{\prime}&x^{\prime\prime}&x&x^{\prime\prime}&x&x^{\prime}&=\pm(\delta^{\prime}y+\varepsilon^{\prime}y^{\prime}+\zeta^{\prime}y^{\prime\prime})\\
x^{\prime\prime}&x^{\prime}&x^{\prime\prime}&x&x^{\prime}&x&=\pm(\delta^{\prime\prime}y+\varepsilon^{\prime\prime}y^{\prime}+\zeta^{\prime\prime}y^{\prime\prime})
\end{array}
\]
Dabei müssen alle ersten sechs Spalten verwendet werden, wenn $a=a^{\prime}=a^{\prime\prime}$;
\SourceLeaf{340}
die Spalten $1$ und $2$, wenn $a^{\prime}$, $a^{\prime\prime}$ gleich und
$a$ verschieden sind; $1$ und $3$, wenn $a=a^{\prime}$; $1$
und $6$, wenn $a=a^{\prime\prime}$; schließlich nur die erste Spalte, wenn
$a$, $a^{\prime}$, $a^{\prime\prime}$ alle verschieden sind. Im ersten Fall ist
die Anzahl der Transformationen $48$, im zweiten, dritten und vierten
$16$, im fünften $8$.

\Needspace{16\baselineskip}
\begin{center}
$\begin{array}{ccc}*&\quad&*\\&*&\end{array}$
\end{center}

\begin{center}
\textit{EINIGE ANWENDUNGEN AUF DIE THEORIE DER BINÄREN FORMEN.}
\end{center}

\begin{center}
\textit{Eine Form finden, durch deren Verdopplung eine gegebene binäre Form des Hauptgeschlechts entsteht.}
\end{center}

Von dieser kurzen Darstellung der ersten Grundlagen der Theorie ternärer
Formen gehen wir zu einigen besonderen Anwendungen über, unter denen
die folgende den ersten Platz verdient.

\Needspace{8\baselineskip}
\Article{286}
\textsc{Aufgabe.} \textit{Gegeben ist eine binäre Form $F=(A,B,C)$ mit der
Determinante $D$ aus dem Hauptgeschlecht. Gesucht ist eine
binäre Form $f$, durch deren Verdopplung sie entsteht.}

\textit{Lösung.} I.\ Man suche eine eigentliche Darstellung der zu $F$
entgegengesetzten Form $F^{\prime}=ATT-2BTU+CUU$ durch die ternäre Form $xx-2yz$, etwa
\[
x=\alpha T+\beta U,\quad y=\alpha^{\prime}T+\beta^{\prime}U,\quad z=\alpha^{\prime\prime}T+\beta^{\prime\prime}U
\]
Dass dies möglich ist, folgt leicht aus der vorigen Theorie der ternären
Formen. Da nämlich $F$ nach Voraussetzung zum Hauptgeschlecht gehört,
gibt es einen Wert des Ausdrucks $\surd(A,\allowbreak B,\allowbreak C)(\mathrm{mod.}\,\allowbreak D)$. Daraus kann man eine ternäre
Form $\varphi$ mit der Determinante $1$ finden, die $(A,-B,C)$ als Teil
enthält. Dass alle Koeffizienten dieser Form ganze Zahlen sind, sieht
man ohne Schwierigkeit. Ebenso leicht sieht man, dass $\varphi$ eine
indefinite Form ist (denn nach Voraussetzung ist $F$ sicher keine
negative Form); sie ist daher notwendig zur Form $xx-2yz$ äquivalent.
Man kann also eine Transformation der letzten in die erste angeben,
die eine eigentliche Darstellung der Form $F^{\prime}$ durch $xx-2yz$ liefert.
--- Dann gilt also
\[
A=\alpha\alpha-2\alpha^{\prime}\alpha^{\prime\prime},\quad -B=\alpha\beta-\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime},\quad C=\beta\beta-2\beta^{\prime}\beta^{\prime\prime}
\]
\SourceLeaf{341}
Bezeichnet man ferner die Zahlen $\alpha\beta^{\prime}-\alpha^{\prime}\beta$, $\alpha^{\prime}\beta^{\prime\prime}-\alpha^{\prime\prime}\beta^{\prime}$, $\alpha^{\prime\prime}\beta-\alpha\beta^{\prime\prime}$ mit
$a,b,c$, so haben sie keinen gemeinsamen Teiler, und es gilt $D=bb-2ac$.

II.\ Mithilfe der letzten Bemerkung aus Art.\ 235 folgt daraus leicht,
dass $F$ durch die Substitution $2\beta^{\prime},\allowbreak \beta,\allowbreak \beta,\allowbreak \beta^{\prime\prime};\ 2\alpha^{\prime},\allowbreak \alpha,\allowbreak \alpha,\allowbreak \alpha^{\prime\prime}$ in das Produkt der Form
$(2a,-b,c)$ mit sich selbst und durch die Substitution $\beta^{\prime},\allowbreak \beta,\allowbreak \beta,\allowbreak 2\beta^{\prime\prime};\ \alpha^{\prime},\allowbreak \alpha,\allowbreak \alpha,\allowbreak 2\alpha^{\prime\prime}$ in das
Produkt der Form $(a,-b,2c)$ mit sich selbst übergeht. Nun ist der größte
gemeinsame Teiler der Zahlen $2a,2b,2c$ gleich $2$. Ist also $c$
ungerade, so haben $2a,2b,c$ keinen gemeinsamen Teiler; mit anderen Worten, $(2a,-b,c)$
ist eine eigentlich primitive Form. Ebenso ist, wenn $a$ ungerade
ist, $(a,-b,2c)$ eine eigentlich primitive Form. Im ersten Fall entsteht
$F$ durch Verdopplung der Form $(2a,-b,c)$, im zweiten durch Verdopplung
der Form $(a,-b,2c)$ (vgl.\ Schluss 4, Art.\ 235); einer dieser Fälle muss
aber sicher stets eintreten. Wären nämlich beide $a,c$ gerade,
so müsste $b$ ungerade sein. Nun bestätigt man leicht, dass
$\beta^{\prime\prime}a+\beta b+\beta^{\prime}c=0$, $\alpha^{\prime\prime}a+\alpha b+\alpha^{\prime}c=0$ gilt; daraus würde folgen, dass $\beta b$, $\alpha b$,
also auch $\alpha$ und $\beta$ gerade sind. Dann wären aber $A$
und $C$ gerade, entgegen der Voraussetzung, dass $F$ eine
Form des Hauptgeschlechts und daher von eigentlich primitiver Ordnung
ist. --- Es kann übrigens auch sein, dass sowohl $a$ als auch
$c$ ungerade sind. In diesem Fall hat man sofort zwei Formen,
durch deren Verdopplung $F$ entsteht.

\textit{Beispiel.} Gegeben sei die Form $F=(5.\,2,31)$ mit der Determinante
$-151$. Als Wert des Ausdrucks $\surd(5,2,31)$ findet man hier $(55,22)$;
daraus folgt die ternäre Form $\varphi=\left(\begin{smallmatrix}5,&31,&4\\11,&0,&-2\end{smallmatrix}\right)$. Nach den Regeln aus Art.\ 272
findet man dazu die äquivalente Form $\left(\begin{smallmatrix}1,&1.&-1\\0,&0,&0\end{smallmatrix}\right)$, die in $\varphi$ durch die
Substitution $\left\{\begin{smallmatrix}2,&2,&1\\1,&-6,&-2\\0,&3,&1\end{smallmatrix}\right\}$ übergeht. Mithilfe der Transformationen aus Art.\ 277 findet
man dann, dass $\left(\begin{smallmatrix}1,&0,&0\\-1,&0,&0\end{smallmatrix}\right)$ in $\varphi$ durch die Substitution $\left\{\begin{smallmatrix}3.&-7,&-2\\2,&-1,&0\\1,&-9,&-3\end{smallmatrix}\right\}$
übergeht. Es ist also $a=11$, $b=-17$, $c=20$. Da $a$ ungerade
ist, entsteht $F$ durch Verdopplung der Form $(11,17,40)$ und geht
durch die Substitution $-1,-7,-7,-18;\ 2,3,3,2$ in das Produkt dieser Form mit sich
selbst über.

\clearpage
%% ---- begin sections/fifth_section_287_288.tex (inlined; the line after its last line continues the line that input it)
\begin{center}
\textit{Allen Charakteren, außer den in Art.\ $263,264$ als unmöglich erkannten, entsprechen tatsächlich Geschlechter.}
\end{center}

\Needspace{8\baselineskip}
\Article{287}
Zum Problem des vorigen Artikels fügen wir noch die folgenden Bemerkungen hinzu.

I.\ Geht die Form $F$ durch die Substitution $p,p^{\prime},p^{\prime\prime},p^{\prime\prime\prime};\ q,q^{\prime},q^{\prime\prime},q^{\prime\prime\prime}$ in das Produkt
der beiden Formen $(h,i,k)$, $(h^{\prime},i^{\prime},k^{\prime})$ über (beide, wie wir stets
\SourceLeaf{342}
voraussetzen, im eigentlichen Sinn genommen), so erhält man die folgenden
Gleichungen, die sich leicht aus Schluss 3 in Art.\ 235 ableiten lassen:
\[
\begin{gathered}
p^{\prime\prime}hn^{\prime}-p^{\prime}h^{\prime}n-p(in^{\prime}-i^{\prime}n)=0\\
(p^{\prime\prime}-p^{\prime})(in^{\prime}+i^{\prime}n)-p(kn^{\prime}-k^{\prime}n)+p^{\prime\prime\prime}(hn^{\prime}-h^{\prime}n)=0\\
p^{\prime}kn^{\prime}-p^{\prime\prime}k^{\prime}n-p^{\prime\prime\prime}(in^{\prime}-i^{\prime}n)=0
\end{gathered}
\]
sowie drei weitere, die daraus durch Vertauschen der Zahlen $p$,
$p^{\prime}$, $p^{\prime\prime}$, $p^{\prime\prime\prime}$ mit $q$, $q^{\prime}$, $q^{\prime\prime}$, $q^{\prime\prime\prime}$ entstehen.
Dabei sind $n$, $n^{\prime}$ die positiven Quadratwurzeln der Quotienten,
die man erhält, wenn man die Determinanten der Formen $(h,i,k)$, $(h^{\prime},i^{\prime},k^{\prime})$
durch die Determinante der Form $F$ teilt. Sind also diese Formen
identisch, oder gilt $n=n^{\prime}$, $h=h^{\prime}$, $i=i^{\prime}$, $k=k^{\prime}$, so gehen jene
Gleichungen in die folgenden über:
\[
(p^{\prime\prime}-p^{\prime})hn=0,\quad (p^{\prime\prime}-p^{\prime})in=0,\quad (p^{\prime\prime}-p^{\prime})kn=0
\]
Daraus folgt \textit{notwendig} $p^{\prime}=p^{\prime\prime}$, und auf genau dieselbe Weise
$q^{\prime}=q^{\prime\prime}$. --- Gibt man also den Formen $(h,i,k)$, $(h^{\prime},i^{\prime},k^{\prime})$ \textit{dieselben}
Unbestimmten $t$, $u$ und bezeichnet die Unbestimmten der Form
$F$ mit $T$, $U$, so geht $F$ durch die folgende Substitution über:
\[
T=ptt+2p^{\prime}tu+p^{\prime\prime\prime}uu,\quad U=qtt+2q^{\prime}tu+q^{\prime\prime\prime}uu\quad\text{in}\quad (htt+2itu+kuu)^2
\]

II.\ Entsteht die Form $F$ durch Verdopplung der Form $f$, so
entsteht sie auch durch Verdopplung jeder anderen Form, die mit $f$
in derselben Klasse liegt; mit anderen Worten, die Klasse der Form $F$ entsteht
durch Verdopplung der Klasse der Form $f$ (vgl.\ Art.\ 238). So
entsteht im Beispiel des vorigen Artikels $(5,2,31)$ auch durch Verdopplung
der Form $(11,-5,16)$, die zu $(11,17,40)$ eigentlich äquivalent ist. Aus einer
Klasse, durch deren Verdopplung die Klasse der Form $F$ entsteht,
findet man mithilfe von Problem 260 \textit{alle} solchen Klassen
(falls es mehrere gibt). In unserem Beispiel gibt es keine andere
positive Klasse dieser Art, weil nur eine positive eigentlich primitive
ambige Klasse mit der Determinante $-151$ existiert (nämlich die
Hauptklasse). Aus der Komposition der einzigen negativen ambigen Klasse
$(-1,0,-151)$ mit der Klasse $(11,-5,16)$ entsteht die Klasse $(-11,-5.\ -16)$. Diese ist
also die einzige negative Klasse, durch deren Verdopplung die Klasse
$(5,2,31)$ entsteht.

III.\ Schon die Lösung des Problems im vorigen Artikel zeigt, dass
jede eigentlich primitive (positive) Klasse binärer Formen, die zum
Hauptgeschlecht gehört, durch Verdopplung einer eigentlich primitiven
Klasse derselben Determinante entstehen kann. Der Satz aus Art.\ 261,
der uns die Gewissheit gab, dass \textit{mindestens} der Hälfte aller
für eine gegebene nichtquadratische Determinante
\SourceLeaf{343}
$D$ zuweisbaren Charaktere keine eigentlich primitiven (positiven)
Geschlechter entsprechen können, lässt sich nun so erweitern: \textit{Genau}
der Hälfte aller dieser Charaktere entsprechen tatsächlich solche
Geschlechter; der anderen Hälfte können also keine entsprechen (vgl.\
den Beweis jenes Satzes). In Art.\ 264 wurden alle diese zuweisbaren
Charaktere gleichmäßig in zwei Arten $P$, $Q$ aufgeteilt.
Von den letzteren $Q$ wurde bewiesen, dass sie keinen eigentlich
primitiven (positiven) Formen entsprechen können; bei den übrigen
$P$ blieb dagegen ungewiss, ob jedem tatsächlich stets ein Geschlecht
entspricht. Dieser Zweifel ist nun ganz beseitigt, und wir sind sicher,
dass es in der gesamten Menge der Charaktere $P$ keinen gibt,
dem kein Geschlecht entspricht. --- Daraus folgt auch leicht, dass
bei negativer Determinante in der \textit{negativen} eigentlich primitiven
Ordnung, in der nach Art.\ 264, I alle $P$ unmöglich und \textit{nur}
die $Q$ möglich sind, tatsächlich \textit{alle} $Q$ möglich
sind. Bezeichne nämlich $K$ einen beliebigen Charakter aus $Q$,
$f$ eine beliebige Form aus der negativen eigentlich primitiven
Ordnung der Formen mit der Determinante $D$ und $K^{\prime}$ ihren
Charakter, so liegt dieser in $Q$. Daraus sieht man leicht, dass
der aus $K$, $K^{\prime}$ nach Art.\ 246 zusammengesetzte Charakter
zu $P$ gehört. Es gibt also positive eigentlich primitive Formen
mit der Determinante $D$, die ihm entsprechen. Aus der Komposition
einer solchen Form mit $f$ entsteht offenbar eine negative eigentlich
primitive Form mit der Determinante $D$, deren Charakter $K$
ist. --- Auf genau dieselbe Weise zeigt man, dass in der uneigentlich
primitiven Ordnung diejenigen Charaktere, die nach den Regeln aus
Art.\ 264 II, III als \textit{einzig} mögliche gefunden werden,
\textit{alle} möglich sind, ob sie nun $P$ oder $Q$ sind.
--- Diese Sätze gehören, wenn wir uns nicht sehr irren, zu den schönsten
in der Theorie der binären Formen, umso mehr, als sie bei größter
Einfachheit doch so tief verborgen liegen, dass man ohne die Hilfe so
vieler anderer Untersuchungen keinen strengen Beweis für sie geben kann.

\Needspace{8\baselineskip}
\begin{center}
\textit{Theorie der Zerlegung von Zahlen und binären Formen in drei Quadrate.}
\end{center}
Wir gehen nun zu einer anderen Anwendung des vorigen Exkurses über:
der Zerlegung von Zahlen und binären Formen in drei Quadrate. Wir
stellen ihr das folgende Problem voran.

\Needspace{8\baselineskip}
\Article{288}
\textsc{Aufgabe.} \textit{Sei $M$ eine positive Zahl. Gesucht sind
die Bedingungen, unter denen primitive negative binäre Formen mit der
Determinante $-M$ existieren können, die quadratische Reste von
$M$ sind, das heißt, für die $1$ eine charakteristische Zahl ist.}

\SourceLeaf{344}
\textit{Lösung.} Bezeichnen wir mit $\Omega$ die Gesamtheit aller
besonderen Charaktere, die sich aus den Beziehungen der Zahl $1$
sowohl zu den einzelnen (ungeraden) Primteilern von $M$ als auch
zur Zahl $8$ oder $4$ ergeben, wenn diese $M$ teilt.
Diese Charaktere sind offenbar $Rp$, $Rp^{\prime}$, $Rp^{\prime\prime}$ usw., wobei
$p$, $p^{\prime}$, $p^{\prime\prime}$ usw.\ jene Primteiler bezeichnen; ferner
$1,4$ bei Teilbarkeit durch $4$ und $1,8$, wenn $8$ die Zahl $M$
teilt. Außerdem verwenden wir die Buchstaben $P$, $Q$ im selben
Sinn wie im vorigen Artikel oder in Art.\ 264. Nun unterscheiden wir
die folgenden Fälle.

I.\ Ist $M$ durch $4$ teilbar, so ist $\Omega$ ein vollständiger
Charakter. Nach Art.\ 233 V kann $1$ nur für solche Formen eine
charakteristische Zahl sein, deren Charakter $\Omega$ ist. Nun ist
$\Omega$ offenbar der Charakter der Hauptform $(1,0,M)$, gehört also
zu $P$ und kann daher keiner eigentlich primitiven negativen
Form zukommen. Da es für eine solche Determinante keine uneigentlich
primitiven Formen gibt, gibt es in diesem Fall überhaupt keine primitiven
negativen Formen, die Reste von $M$ sind.

II.\ Ist $M\equiv3\ (\mathrm{mod.}\ 4)$, so gelten genau dieselben Überlegungen, mit der
einzigen Ausnahme, dass in diesem Fall die \textit{uneigentlich}
primitive negative Ordnung existiert. In ihr sind die Charaktere
$P$ möglich oder unmöglich, je nachdem $M\equiv3$ oder $\equiv7\ (\mathrm{mod.}\ 8)$
ist; vgl.\ Art.\ 264, III. Im ersten Fall gibt es also in dieser
Ordnung ein Geschlecht mit dem Charakter $\Omega$, sodass $1$
eine charakteristische Zahl aller darin enthaltenen Formen ist.
Im zweiten Fall kann es überhaupt keine negativen Formen mit dieser
Eigenschaft geben.

III.\ Ist $M\equiv1\ (\mathrm{mod.}\ 4)$, so ist $\Omega$ noch kein vollständiger Charakter;
die Beziehung zur Zahl $4$ muss hinzukommen. Offenbar muss aber
$\Omega$ im Charakter einer Form enthalten sein, deren charakteristische
Zahl $1$ ist; umgekehrt hat jede Form, deren Charakter entweder
$\Omega;\ 1,4$ oder $\Omega;\ 3,4$ ist, die charakteristische Zahl $1$.
Nun ist $\Omega;\ 1,4$ offenbar der Charakter des Hauptgeschlechts, der zu
$P$ gehört und somit in der negativen eigentlich primitiven
Ordnung unmöglich ist. Aus demselben Grund gehört $\Omega;\ 3,4$ zu $Q$
(Art.\ 263), sodass ihm in der negativen eigentlich primitiven Ordnung
ein Geschlecht entspricht, dessen Formen alle die charakteristische
Zahl $1$ haben. Die uneigentlich primitive Ordnung gibt es in
diesem Fall ebenso wenig wie im folgenden.

IV.\ Ist $M\equiv2\ (\mathrm{mod.}\ 4)$, so muss zu $\Omega$ die Beziehung zu $8$
hinzukommen, damit der Charakter vollständig wird, nämlich entweder
$1\mathbin{\textit{und}}3,8$ oder $5\mathbin{\textit{und}}7,8$, wenn $M\equiv2\ (\mathrm{mod.}\ 8)$, und entweder $1\mathbin{\textit{und}}7,8$ oder
$3\mathbin{\textit{und}}5,8$, wenn $M\equiv6\ (\mathrm{mod.}\ 8)$ ist. Im ersten Fall gehört der Charakter
$\Omega;\ 1\mathbin{\textit{und}}3,\allowbreak 8$ offenbar zu $P$, also $\Omega;\ 5\mathbin{\textit{und}}7,\allowbreak 8$ zu $Q$, sodass ihm
\SourceLeaf{345}
ein negatives eigentlich primitives Geschlecht entspricht. Ebenso
gibt es im zweiten Fall ein Geschlecht in der negativen eigentlich
primitiven Ordnung, dessen Formen die vorgeschriebene Eigenschaft
haben, nämlich mit dem Charakter $\Omega;\ 3\mathbin{\textit{und}}5,\allowbreak 8$.

Daraus folgt, dass primitive negative Formen mit der Determinante
$-M$, deren charakteristische Zahl $1$ ist, existieren,
wenn $M$ einer der Zahlen $1$, $2$, $3$, $5$,
$6$ modulo $8$ kongruent ist, und zwar stets in einem einzigen
Geschlecht, das uneigentlich ist, wenn $M\equiv3$. Solche Formen gibt
es überhaupt nicht, wenn $M\equiv0,\allowbreak \ 4\text{ oder }7\ (\mathrm{mod.}\ 8)$. Ist ferner $(-a,-b,-c)$ eine primitive
negative Form mit der charakteristischen Zahl $+1$, so ist
$(a,b,c)$ offenbar eine primitive positive Form mit der charakteristischen
Zahl $-1$. In den ersten fünf Fällen (wenn $M\equiv1,2,3,5,6$) gibt es also
ein primitives positives Geschlecht, dessen Formen die charakteristische
Zahl $-1$ haben, und zwar für $M\equiv3$ ein \textit{uneigentliches}.
In den übrigen drei Fällen (wenn $M\equiv0,4,7$) kann es überhaupt keine
solchen positiven Formen geben.

\clearpage
%% ---- begin sections/fifth_section_289_291.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{289}
Aus der allgemeinen Theorie in Art.\ 282 folgt für die eigentlichen
Darstellungen binärer Formen durch die ternäre Form $xx+yy+zz=f$ Folgendes.

I.\ Eine binäre Form $\varphi$ kann nur dann durch $f$ eigentlich
dargestellt werden, wenn sie eine primitive positive Form ist und
$-1$ (also die Determinante der Form $f$) ihre charakteristische
Zahl ist. Daher gibt es bei positiver Determinante und ebenso bei
negativer Determinante $-M$, wenn $M$ entweder durch $4$
teilbar oder von der Form $8n+7$ ist, keine durch $f$ eigentlich
darstellbaren binären Formen.

II.\ Ist dagegen $\varphi=(p,q,r)$ eine primitive positive Form mit der
Determinante $-M$ und $-1$ eine charakteristische Zahl der
Form $\varphi$, also auch der entgegengesetzten Form $(p,-q,r)$, so gibt
es eigentliche Darstellungen der Form $\varphi$ durch $f$, die zu
jedem gegebenen Wert des Ausdrucks $\surd{}-(p,-q,r)$ gehören. Denn alle Koeffizienten
der ternären Form $g$ mit der Determinante $-1$ (Art.\ 283)
sind notwendig ganzzahlig, und $g$ ist eine definite Form, also
sicher zu $f$ äquivalent (Art.\ 285, I).

III.\ Nach Art.\ 283, III ist die Anzahl aller Darstellungen, die
zu demselben Wert des Ausdrucks $\surd{}-(p,-q,r)$ gehören, in allen Fällen
außer $M=1$ und $M=2$ ebenso groß wie die Anzahl der Transformationen
der Form $f$ in $g$, also nach Art.\ 285 $=48$. Daraus
erkennt man auch: Hat man eine zu einem gegebenen Wert gehörende
Darstellung, so erhält man die übrigen $47$, indem man die Werte
von $x$, $y$, $z$
\SourceLeaf{346}
auf alle möglichen Arten miteinander vertauscht und ihre Vorzeichen
umkehrt. Alle $48$ Darstellungen ergeben daher \textit{eine einzige}
Zerlegung der Form $\varphi$ in drei Quadrate, wenn man nur die Quadrate
selbst betrachtet, ohne ihre Reihenfolge oder die Vorzeichen ihrer
Wurzeln zu berücksichtigen.

IV.\ Die Anzahl aller verschiedenen ungeraden Primzahlen, die $M$
teilen, sei $=\mu$. Aus Art.\ 233 folgt leicht, dass die Anzahl
aller verschiedenen Werte des Ausdrucks $\surd{}-(p,\allowbreak -q,\allowbreak r)(\mathrm{mod.}\ M)$ $=2^\mu$ ist.
Nach Art.\ 283 braucht man davon nur die Hälfte zu betrachten
(wenn $M>2$). Die Anzahl aller eigentlichen Darstellungen der
Form $\varphi$ durch $f$ ist daher $=48\,\allowbreak  .\,\allowbreak  2^{\mu-1}=3\,\allowbreak  .\,\allowbreak  2^{\mu+3}$, die Anzahl der verschiedenen
Zerlegungen in drei Quadrate aber $=2^{\mu-1}$.

\textit{Beispiel.} Sei $\varphi=19tt+6tu+41uu$, also $M=770$. Hier muss man die folgenden
vier Werte des Ausdrucks $\surd{}-(19,\allowbreak -3,\allowbreak 41)(\mathrm{mod.}\ 770)$ betrachten (Art.\ 283): $(39,237)$,
$(171,-27)$, $(269,-83)$, $(291,-127)$. Um die zum Wert $(39,237)$ gehörenden Darstellungen
zu finden, bestimmt man zuerst die ternäre Form $\left(\begin{smallmatrix}19,&41,&2\\3,&6,&3\end{smallmatrix}\right)=g$. Nach den
Regeln aus Art.\ 272, 275 geht $f$ durch die Substitution $\left\{\begin{smallmatrix}1,&-6,&-0\\-3,&-2,&-1\\-3,&-1,&-1\end{smallmatrix}\right\}$
in sie über. Daraus erhält man die folgende Darstellung der Form
$\varphi$ durch $f$:
\[
x=t-6u,\quad y=-3t-2u.\quad z=-3t-u
\]
Die übrigen $47$ zum selben Wert gehörenden Darstellungen, die
durch Vertauschen dieser Werte und Umkehren ihrer Vorzeichen entstehen,
schreiben wir der Kürze wegen nicht auf. Alle $48$ Darstellungen
ergeben dieselbe Zerlegung der Form $\varphi$ in die drei Quadrate
\[
tt-12tu+36uu,\quad 9tt+12tu+4uu,\quad 9tt+6tu+uu
\]

Auf genau dieselbe Weise liefert der Wert $(171,-27)$ die Zerlegung in
die Quadrate $(3t+5u)^2$, $(3t-4u)^2$, $tt$; der Wert $(269,-83)$ liefert $(t+6u)^2+(3t+u)^2+(3t-2u)^2$
und schließlich der Wert $(291,-127)$ die Zerlegung $(t+3u)^2+(3t+4u)^2+(3t-4u)^2$. Jede dieser
Zerlegungen entspricht $48$ Darstellungen. --- Außer diesen $192$
Darstellungen oder vier Zerlegungen gibt es keine weiteren, da $770$
durch kein Quadrat teilbar ist und somit keine uneigentlichen Darstellungen
existieren können.

\SourceLeaf{347}
\Needspace{8\baselineskip}
\Article{290}
Die Formen mit den Determinanten $-1$ und $-2$, für die gewisse
Ausnahmen galten, besprechen wir kurz gesondert. Zunächst die allgemeine
Bemerkung: Sind $\varphi$, $\varphi^{\prime}$ beliebige äquivalente binäre Formen
und $(\Theta)$ eine gegebene Transformation der ersten in die zweite,
so ergibt die Verbindung einer beliebigen Darstellung der Form
$\varphi$ durch eine ternäre Form $f$ mit der Substitution $(\Theta)$
eine Darstellung der Form $\varphi^{\prime}$ durch $f$. Dabei entstehen aus
eigentlichen Darstellungen von $\varphi$ eigentliche Darstellungen
von $\varphi^{\prime}$, aus verschiedenen verschiedene und schließlich aus
allen sämtliche. All dies lässt sich sehr leicht durch Rechnung
bestätigen. Die eine der Formen $\varphi$, $\varphi^{\prime}$ lässt sich also auf
genauso viele Arten durch $f$ darstellen wie die andere.

I.\ Sei zuerst $\varphi=tt+uu$ und $\varphi^{\prime}$ eine beliebige andere positive
binäre Form mit der Determinante $-1$, zu der $\varphi$ daher
äquivalent ist. Es gehe $\varphi$ in $\varphi^{\prime}$ durch die Substitution
$t=\alpha t^{\prime}+\beta u^{\prime}$, $u=\gamma t^{\prime}+\delta u^{\prime}$ über. Die Form $\varphi$ wird durch die ternäre Form $f=zz+yy+zz$
dargestellt, wenn man $x=t$, $y=u$, $z=0$ setzt. Durch Vertauschen
von $x,y,z$ entstehen daraus \textit{sechs} Darstellungen und aus
jeder durch Ändern der Vorzeichen von $t$, $u$ wiederum
vier. So erhält man insgesamt $24$ verschiedene Darstellungen,
denen eine einzige Zerlegung in drei Quadrate entspricht; dass es
keine weiteren Darstellungen geben kann, sieht man leicht. Daher
lässt sich auch die Form $\varphi^{\prime}$ nur auf eine einzige Weise in
drei Quadrate zerlegen, nämlich in $(\alpha t^{\prime}+\beta u^{\prime})^2$, $(\gamma t^{\prime}+\delta u^{\prime})^2$ und $0$.
Diese Zerlegung entspricht $24$ Darstellungen.

II.\ Sei $\varphi=tt+2uu$ und $\varphi^{\prime}$ eine beliebige andere positive binäre
Form mit der Determinante $-2$, in die $\varphi$ durch die
Substitution $t=\alpha t^{\prime}+\beta u^{\prime}$, $u=\gamma t^{\prime}+\delta u^{\prime}$ übergeht. Dann folgt wie im vorigen
Fall, dass sich $\varphi$ und somit auch $\varphi^{\prime}$ nur auf eine einzige
Weise in drei Quadrate zerlegen lässt: $\varphi$ in $tt+uu+uu$ und
$\varphi^{\prime}$ in $(\alpha t^{\prime}+\beta u^{\prime})^2+(\gamma t^{\prime}+\delta u^{\prime})^2+(\gamma t^{\prime}+\delta u^{\prime})^2$. Dass eine solche Zerlegung $24$ Darstellungen
entspricht, sieht man leicht.

Daraus folgt, dass die binären Formen mit den Determinanten $-1$
und $-2$ hinsichtlich der Anzahl ihrer Darstellungen durch die
ternäre Form $xx+yy+zz$ mit den anderen binären Formen völlig übereinstimmen.
Denn in beiden Fällen ist $\mu=0$, und die Formel aus IV des vorigen
Artikels ergibt tatsächlich $24$ Darstellungen. Der Grund dafür
ist, dass sich die beiden Ausnahmen, denen solche Formen unterlagen,
gegenseitig ausgleichen.

Die Anwendung der in Art.\ 284 entwickelten allgemeinen Theorie
der uneigentlichen Darstellungen auf die Form $xx+yy+zz$ lassen wir
der Kürze wegen weg.

\SourceLeaf{348}
\Needspace{8\baselineskip}
\Article{291}
Die Aufgabe, alle eigentlichen Darstellungen einer gegebenen positiven
\textit{Zahl} $M$ durch die Form $xx+yy+zz$ zu finden, wird nach
Art.\ 281 zunächst auf die Suche nach den eigentlichen Darstellungen
der Zahl $-M$ durch die Form $-xx-yy-zz=f$ zurückgeführt. Diese erhält
man nach den Regeln aus Art.\ 280 wie folgt.

I.\ Man bestimme alle Klassen binärer Formen mit der Determinante
$-M$, deren Formen sich durch $XX+YY+ZZ=F$ (die ternäre Form, deren
Adjunkte $f$ ist) eigentlich darstellen lassen. Ist $M\equiv0,\allowbreak \ 4\text{ oder }7\ (\mathrm{mod.}\ 8)$,
so gibt es nach Art.\ 288 keine solchen Klassen, und $M$ lässt
sich daher nicht in drei Quadrate ohne gemeinsamen Teiler
zerlegen\HistoricalNote{*)}{Diese Unmöglichkeit folgt auch daraus,
dass die Summe dreier ungerader Quadrate notwendig $\equiv3\ (\mathrm{mod.}\ 8)$ ist;
die Summe zweier ungerader und eines geraden Quadrats ist entweder
$\equiv2$ oder $\equiv6$; die Summe eines ungeraden und zweier gerader
Quadrate entweder $\equiv1$ oder $\equiv5$; schließlich die Summe
dreier gerader Quadrate entweder $\equiv0$ oder $\equiv4$. Im letzten
Fall ist die Darstellung aber offenbar uneigentlich.}. Ist dagegen
$M\equiv1,\ 2,\ 5\text{ oder }6$, so gibt es ein positives eigentlich primitives Geschlecht,
und bei $M\equiv3$ ein uneigentlich primitives, das alle diese Klassen
umfasst. Ihre Anzahl bezeichnen wir mit $k$.

II.\ Nun wähle man aus diesen Klassen beliebig $k$ Formen,
aus jeder eine, und bezeichne sie mit $\varphi$, $\varphi^{\prime}$, $\varphi^{\prime\prime}$ usw.
Man bestimme sämtliche eigentlichen Darstellungen aller dieser Formen
durch $F$. Ihre Anzahl ist daher $3\, .\, 2^{\mu+3}k=K$, wobei $\mu$ die
Anzahl der (ungeraden) Primfaktoren von $M$ bezeichnet. Schließlich
leite man aus jeder solchen Darstellung, etwa
\[
X=mt+nu,\quad Y=m^{\prime}t+n^{\prime}u,\quad Z=m^{\prime\prime}t+n^{\prime\prime}u
\]
die folgende Darstellung von $M$ durch $xx+yy+zz$ ab:
\[
x=m^{\prime}n^{\prime\prime}-m^{\prime\prime}n^{\prime},\quad y=m^{\prime\prime}n-mn^{\prime\prime},\quad z=mn^{\prime}-m^{\prime}n
\]
Die Gesamtheit dieser $K$ Darstellungen, die wir mit $\Omega$
bezeichnen, enthält notwendig sämtliche Darstellungen von $M$.

III.\ Es bleibt also nur zu untersuchen, ob in $\Omega$ \textit{identische}
Darstellungen auftreten können. Nach Art.\ 280, III sind die Darstellungen
in $\Omega$, die aus verschiedenen Formen, \textit{zum Beispiel}
aus $\varphi$ und $\varphi^{\prime}$, hergeleitet wurden, notwendig
\SourceLeaf{349}
verschieden. Es bleibt daher nur die Frage, ob verschiedene Darstellungen
derselben Form, \textit{zum Beispiel} von $\varphi$, durch $F$
identische Darstellungen der Zahl $M$ durch $xx+yy+zz$ ergeben
können. Nun ist sofort klar: Kommt unter den Darstellungen von $\varphi$
die folgende vor,
\[
X=mt+nu,\quad Y=m^{\prime}t+n^{\prime}u,\quad Z=m^{\prime\prime}t+n^{\prime\prime}u\quad\ldots\ (r)
\]
so auch diese:
\[
X=-mt-nu,\quad Y=-m^{\prime}t-n^{\prime}u,\quad Z=-m^{\prime\prime}t-n^{\prime\prime}u\quad\ldots\ (r^{\prime})
\]
Aus beiden folgt dieselbe Darstellung von $M$, die wir mit
$(R)$ bezeichnen. Wir untersuchen also, ob sich dieselbe $(R)$
noch aus anderen Darstellungen der Form $\varphi$ ergeben kann.
Setzt man in Art.\ 280, III $\chi=\varphi$, so folgt leicht: Werden alle
eigentlichen Transformationen der Form $\varphi$ in sich selbst durch
\[
t=\alpha t+\beta u,\quad u=\gamma t+\delta u
\]
gegeben, so werden alle Darstellungen der Form $\varphi$, aus denen
$R$ folgt, durch
\[
\begin{aligned}
x&=(\alpha m+\gamma n)t+(\beta m+\delta n)u\\
y&=(\alpha m^{\prime}+\gamma n^{\prime})t+(\beta m^{\prime}+\delta n^{\prime})u\\
z&=(\alpha m^{\prime\prime}+\gamma n^{\prime\prime})t+(\beta m^{\prime\prime}+\delta n^{\prime\prime})u
\end{aligned}
\]
ausgedrückt. Aus der in Art.\ 179 entwickelten Theorie der Transformationen
binärer Formen mit negativer Determinante folgt aber, dass es in
allen Fällen außer $M=1$ und $M=3$ nur zwei eigentliche Transformationen
der Form $\varphi$ in sich selbst gibt, nämlich $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \delta=1,\allowbreak 0,\allowbreak 0,\allowbreak 1$ und $=-1,0,0,-1$.
(Da $\varphi$ eine primitive Form ist, ist das in Art.\ 179 mit
$m$ Bezeichnete entweder $1$ oder $2$. Abgesehen von
den Ausnahmefällen gilt dort also sicher $(1)$.) Somit kann
$(R)$ nur aus $r$, $r^{\prime}$ entstehen. Jede eigentliche
Darstellung der Zahl $M$ kommt daher in $\Omega$ zweimal und
nicht öfter vor, und die Anzahl aller verschiedenen eigentlichen
Darstellungen von $M$ ist $\tfrac{1}{2}K=3\,\allowbreak  .\,\allowbreak  2^{\mu+2}k$.

Für die Ausnahmefälle ist die Anzahl der eigentlichen Transformationen
der Form $\varphi$ in sich selbst nach Art.\ 179 gleich $4$
für $M=1$ und $6$ für $M=3$. Tatsächlich bestätigt man
leicht, dass die Anzahlen der eigentlichen Darstellungen der Zahlen
$1$, $3$ gleich $\tfrac{1}{4}K$ bzw.\ $\tfrac{1}{6}K$ sind. Jede dieser
Zahlen lässt sich nämlich nur auf eine einzige Weise in drei
\SourceLeaf{350}
Quadrate zerlegen: $1$ in $1+0+0$ und $3$ in $1+1+1$.
Die Zerlegung von $1$ liefert sechs, die von $3$ acht
verschiedene Darstellungen. Dabei ist $K$ $=24$
für $M=1$ (wobei $\mu=0$, $k=1$) und $=48$ für
$M=3$ (wobei $\mu=1$, $k=1$).

Außerdem bemerken wir: Bezeichnet $h$ die Anzahl der Klassen
im Hauptgeschlecht, der nach Art.\ 252 die Anzahl der Klassen in
jedem anderen eigentlich primitiven Geschlecht gleich ist, so ist
$k=h$ für $M\equiv1,\allowbreak \ 2,\allowbreak \ 5\text{ oder }6\ (\mathrm{mod.}\ 8)$, aber $k=\tfrac{1}{3}h$ für $M\equiv3\ (\mathrm{mod.}\ 8)$, mit der einzigen
Ausnahme $M=3$, wo $k=h=1$ ist. Für Zahlen der Form $8n+3$
ist die Anzahl der Darstellungen also \textit{allgemein} $=2^{\mu+2}h$,
da sich bei der Zahl $3$ die beiden Ausnahmen gegenseitig ausgleichen.

\clearpage
%% ---- begin sections/fifth_section_292_293.tex (inlined; the line after its last line continues the line that input it)
\Needspace{8\baselineskip}
\Article{292}
Die Zerlegungen von Zahlen in drei Quadrate unterscheiden wir (wie
oben bei den binären Formen) von den Darstellungen durch die Form
$xx+yy+zz$ so, dass wir bei jenen nur die Größe der Quadrate, bei diesen
aber auch ihre Reihenfolge und die Vorzeichen ihrer Wurzeln betrachten.
Wir halten also die Darstellungen $x=a$, $y=b$, $z=c$ und $x=a^{\prime}$,
$y=b^{\prime}$, $z=c^{\prime}$ für verschieden, sofern nicht zugleich $a=a^{\prime}$, $b=b^{\prime}$,
$c=c^{\prime}$ gilt. Die Zerlegungen in $aa+bb+cc$ und in $a^{\prime}a^{\prime}+b^{\prime}b^{\prime}+c^{\prime}c^{\prime}$ gelten dagegen
als eine, wenn diese Quadrate jenen ohne Rücksicht auf die Reihenfolge
gleich sind. Daraus folgt:

I.\ Eine Zerlegung der Zahl $M$ in die Quadrate $aa+bb+cc$ entspricht
$48$ Darstellungen, wenn keines $=0$ und alle ungleich sind;
aber $24$, wenn \textit{entweder} eines $=0$ und die übrigen
ungleich sind, \textit{oder} keines $=0$ ist und zwei gleich sind.
Sind dagegen in einer Zerlegung der gegebenen Zahl in drei Quadrate
zwei davon $=0$, \textit{oder} eines $=0$ und die übrigen
gleich, \textit{oder} alle gleich, so entspricht sie $6$,
\textit{oder} $12$, \textit{oder} $8$ Darstellungen. Dies kann
aber nur in den besonderen Fällen $M=1$, $2$ bzw.\ $3$
vorkommen, sofern die Darstellungen eigentlich sein sollen. Diese
Fälle seien ausgeschlossen. Die Anzahl aller Zerlegungen der Zahl
$M$ in drei Quadrate (ohne gemeinsamen Teiler) sei $E$, und
darunter seien $e$, in denen ein Quadrat $0$ ist, sowie
$e^{\prime}$, in denen zwei Quadrate gleich sind. Jene kann man auch als
Zerlegungen in zwei Quadrate, diese als Zerlegungen in ein Quadrat
und das Doppelte eines Quadrats ansehen. Dann ist die Anzahl aller
eigentlichen Darstellungen der Zahl $M$ durch $xx+yy+zz$
\[
=24(e+e^{\prime})+48(E-e-e^{\prime})=48E-24(e+e^{\prime})
\]
\SourceLeaf{351}
Aus der Theorie der binären Formen folgt aber leicht, dass $e$
entweder $=0$ oder $=2^{\mu-1}$ ist, je nachdem $-1$ quadratischer
Nichtrest oder Rest von $M$ ist; ebenso $e^{\prime}=0$ oder $=2^{\mu-1}$,
je nachdem $-2$ Nichtrest oder Rest von $M$ ist. Dabei bezeichnet
$\mu$ die Anzahl der (ungeraden) Primfaktoren von $M$ (vgl.\
Art.\ 182; eine ausführlichere Darstellung lassen wir hier weg).
Daraus folgt leicht:
\[
\begin{aligned}
E&=2^{\mu-2}k,&&\text{wenn $-1$ und $-2$ beide $N.R.$ von $M$ sind;}\\
E&=2^{\mu-2}(k+2),&&\text{wenn beide Zahlen Reste sind; schließlich}\\
E&=2^{\mu-2}(k+1),&&\text{wenn eine Zahl Rest, die andere Nichtrest ist.}
\end{aligned}
\]
In den ausgeschlossenen Fällen $M=1$ und $M=2$ würde diese
Formel $E=\tfrac{3}{4}$ ergeben, während $E=1$ sein muss; für $M=3$ ergibt
sich dagegen richtig $E=1$, da sich die Ausnahmen gegenseitig ausgleichen.

Ist also $M$ eine Primzahl, so ist $\mu=1$, also $E=\tfrac{1}{2}(k+2)$, wenn
$M\equiv1\ (\mathrm{mod.}\ 8)$; $E=\tfrac{1}{2}(k+1)$, wenn $M\equiv3$ oder $\equiv5$. Diese besonderen Sätze
hat der berühmte Le Gendre durch Induktion gefunden und in seiner
schon öfter angeführten ausgezeichneten Abhandlung \textit{Hist.
de l'Ac. de Paris} 1785, S.\ 530 ff.\ mitgeteilt, wenn auch in etwas
anderer Form. Der Grund liegt vor allem darin, dass er die eigentliche
von der uneigentlichen Äquivalenz nicht unterschieden und daher
entgegengesetzte Klassen zusammengefasst hat.

II.\ Um alle Zerlegungen der Zahl $M$ in drei Quadrate (ohne
gemeinsamen Teiler) zu finden, braucht man nicht sämtliche eigentlichen
Darstellungen aller Formen $\varphi$, $\varphi^{\prime}$, $\varphi^{\prime\prime}$ zu bestimmen.
Zunächst bestätigt man leicht, dass alle $(48)$ Darstellungen der
Form $\varphi$, die zu demselben Wert des Ausdrucks $\surd{}-(p,-q,r)$ gehören
(wobei $\varphi=(p,q,r)$ gesetzt wird), dieselbe Zerlegung der Zahl $M$
ergeben. Daher genügt es, eine davon zu haben, oder, was auf dasselbe
hinausläuft, nur alle verschiedenen Zerlegungen\HistoricalNote{*)}{Dabei
ist stets \textit{eigentliche} mitzudenken, wenn man diesen Ausdruck
von den Darstellungen auf die Zerlegungen übertragen will.} der
Form $\varphi$ in drei Quadrate aufzuschreiben; ebenso bei den übrigen
$\varphi^{\prime}$, $\varphi^{\prime\prime}$ usw.\ Gehört ferner $\varphi$ zu einer nichtambigen
Klasse, so darf man die aus der entgegengesetzten Klasse gewählte
Form ganz übergehen; von zwei entgegengesetzten Klassen genügt es
also, eine einzige zu betrachten. Da die Wahl der Form aus jeder
Klasse ganz beliebig ist, nehmen wir an, aus der zur Klasse von
$\varphi$ entgegengesetzten Klasse werde die zu $\varphi$ entgegengesetzte
Form gewählt, und diese sei $=\varphi^{\prime}$. Dann sieht man ohne Mühe:
Werden
\SourceLeaf{352}
die eigentlichen Zerlegungen der Form \(\varphi\) allgemein durch
\[
(gt+hu)^2+(g^{\prime}t+h^{\prime}u)^2+(g^{\prime\prime}t+h^{\prime\prime}u)^2
\]
gegeben, so werden alle Zerlegungen der Form \(\varphi^{\prime}\) durch
\[
(gt-hu)^2+(g^{\prime}t-h^{\prime}u)^2+(g^{\prime\prime}t-h^{\prime\prime}u)^2
\]
ausgedrückt, und aus diesen folgen dieselben Zerlegungen der Zahl
\(M\) wie aus jenen. Ist schließlich \(\varphi\) eine Form aus einer
ambigen Klasse, die aber weder der Hauptklasse angehört noch zu
der Form \((2,0,\frac12 M)\) oder \((2,1,\frac12(M+1))\) äquivalent ist (je nachdem \(M\)
gerade oder ungerade ist), so darf man von den Werten des Ausdrucks
\(\surd-(p,-q,r)\) die Hälfte weglassen. Der Kürze wegen erklären wir diese
Abkürzung hier aber nicht näher. --- Dieselben Abkürzungen lassen
sich auch verwenden, wenn sämtliche eigentlichen Darstellungen
von \(M\) durch \(xx+yy+zz\) gesucht sind, da sich diese sehr leicht
aus den Zerlegungen ergeben.

Als Beispiel suchen wir alle Zerlegungen der Zahl \(770\) in drei
Quadrate. Hier ist \(\mu=3\), \(e=e^{\prime}=0\), also \(E=2k\). Aus der Klassifikation
der positiven binären Formen mit der Determinante \(-770\), die
wir der Kürze wegen weglassen, da sie jeder nach Art.\ 231 leicht
aufstellen kann, ergibt sich die Anzahl der positiven Klassen
\(=32\). Alle sind eigentlich primitiv und auf \(8\) Geschlechter
verteilt, sodass \(k=4\) und daher \(E=8\) ist. Das Geschlecht mit
der charakteristischen Zahl \(-1\) muss bezüglich der Zahlen
\(5,7,11\) offenbar die besonderen Charaktere \(R5;\ N7;\ N11\) haben. Daraus
folgt nach Art.\ 263 leicht, dass sein Charakter bezüglich der
Zahl \(8\) gleich \(1\text{ und }3,\ 8\) sein muss. Nun finden sich in dem
Geschlecht mit dem Charakter \(1\text{ und }3,\ 8;\ R5;\ N7;\ N11\) vier Klassen, als deren Vertreter
wir die Formen \((6,2,129)\), \((6,-2,129)\), \((19,3,41)\), \(19,-3,41)\) wählen. Die
zweite und vierte Klasse lassen wir aber als entgegengesetzte der
ersten und dritten weg. Vier Zerlegungen der Form \((19,3,41)\) haben
wir schon in Art.\ 289 angegeben; daraus folgen die Zerlegungen
der Zahl \(770\) in \(9+361+400\), \(16+25+729\), \(81+400+289\), \(576+169+25\). Ebenso
findet man vier Zerlegungen der Form \(6tt+4tu+129uu\) in
\[
\begin{gathered}
(t-8u)^2+(2t+u)^2+(t+8u)^2,\\
(t-10u)^2+(2t+5u)^2+(t+2u)^2\\
(2t-5u)^2+(t+10u)^2+(t+2u)^2,\\
(2t+7u)^2+(t-8u)^2+(t-4u)^2
\end{gathered}
\]
\SourceLeaf{353}
die der Reihe nach aus den folgenden Werten des Ausdrucks \(\surd-(6,-2,129)\)
entstehen: \((48,369)\), \((62,-149)\), \((92,-159)\), \((202,61)\). Daraus folgen
die Zerlegungen der Zahl \(770\) in \(225+256+289\), \(1+144+625\), \(64+81+625\),
\(16+225+529\). Außer diesen acht Zerlegungen gibt es keine weiteren.

Was die Zerlegungen von Zahlen in drei Quadrate mit gemeinsamen
Teilern betrifft, so folgt dies so leicht aus der allgemeinen Theorie
in Art.\ 281, dass wir uns dabei nicht aufzuhalten brauchen.

\Needspace{8\baselineskip}
\begin{center}\textit{Beweis der Sätze von Fermat, dass sich jede ganze Zahl in drei Dreieckszahlen oder vier Quadrate zerlegen lässt.}\end{center}
\Article{293}
Die vorigen Untersuchungen liefern auch einen Beweis des berühmten
Satzes, dass sich \textit{jede positive ganze Zahl in drei Dreieckszahlen
zerlegen lässt}, den Fermat schon vor langer Zeit gefunden hat,
für den aber bisher ein strenger Beweis fehlte. Offenbar ergibt
jede Zerlegung der Zahl \(M\) in Dreieckszahlen
\[
\tfrac12 x(x+1)+\tfrac12 y(y+1)+\tfrac12 z(z+1)
\]
eine Zerlegung der Zahl \(8M+3\) in drei ungerade Quadrate
\[
(2x+1)^2+(2y+1)^2+(2z+1)^2
\]
und umgekehrt. Nach der vorigen Theorie lässt sich aber jede positive
ganze Zahl \(8M+3\) in drei Quadrate zerlegen, die notwendig ungerade
sind (vgl.\ die Anmerkung zu Art.\ 291). Die Anzahl der Zerlegungen
hängt sowohl von der Anzahl der Primfaktoren von \(8M+3\) als auch
von der Anzahl der Klassen ab, in die sich die binären Formen mit
der Determinante \(-(8M+3)\) verteilen. Ebenso viele Zerlegungen der
Zahl \(M\) in drei Dreieckszahlen gibt es. Wir setzen dabei voraus,
dass \(\frac12 x(x+1)\) für jeden ganzzahligen Wert von \(x\) als Dreieckszahl
angesehen wird. Wollte man die Null lieber ausschließen, müsste
man den Satz so ändern: Jede positive ganze Zahl ist entweder selbst
eine Dreieckszahl oder lässt sich in zwei oder drei Dreieckszahlen
zerlegen. Eine ähnliche Änderung wäre beim folgenden Satz nötig,
wenn man die Null von den Quadraten ausschließen wollte.

Aus denselben Grundsätzen folgt ein anderer Satz von Fermat: \textit{Jede
positive ganze Zahl lässt sich in vier Quadrate zerlegen.} Zieht
man von einer Zahl der Form \(4n+2\) ein beliebiges Quadrat (das
kleiner als diese Zahl ist), von einer Zahl der Form
\SourceLeaf{354}
\(4n+1\) ein gerades Quadrat und von einer Zahl der Form \(4n+3\)
ein ungerades Quadrat ab, so lässt sich der Rest in allen diesen
Fällen in drei Quadrate zerlegen, die gegebene Zahl also in vier.
Schließlich kann man eine Zahl der Form \(4n\) als \(4^{\mu}N\) darstellen,
wobei \(N\) zu einer der drei vorigen Formen gehört. Mit der
Zerlegung von \(N\) in vier Quadrate ist auch \(4^{\mu}N\) zerlegt.
Von einer Zahl der Form \(8n+3\) kann man auch ein Quadrat mit
durch vier teilbarer Wurzel abziehen, von einer Zahl der Form
\(8n+7\) ein Quadrat, dessen Wurzel das Doppelte einer ungeraden
Zahl ist, und von einer Zahl der Form \(8n+4\) ein ungerades Quadrat;
der Rest lässt sich dann in drei Quadrate zerlegen. Übrigens hatte
der berühmte La Grange diesen Satz schon bewiesen, \textit{Nouv.
Mém. de l'Ac. de Berlin} 1770, S.\ 123. Diesen von unserem ganz
verschiedenen Beweis hat der berühmte Euler in \textit{Actis Ac.
Petr. Vol.}\ II, S.\ 48 ausführlicher erklärt. --- Andere Sätze
Fermats, die gewissermaßen die Fortsetzung dieser Sätze bilden,
nämlich dass sich jede ganze Zahl in fünf Fünfeckszahlen, sechs
Sechseckszahlen, sieben Siebeneckszahlen \textit{usw.}\ zerlegen
lässt, sind bisher unbewiesen und scheinen tiefer liegende Grundsätze
zu erfordern.

\clearpage
%% ---- begin sections/fifth_section_294_296.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}
\begin{center}\textit{Lösung der Gleichung \(axx+byy+czz=0\).}\end{center}
\Article{294}
\textsc{Satz.} \textit{Seien \(a,b,c\) paarweise teilerfremde Zahlen,
von denen keine \(=0\) oder durch ein Quadrat teilbar ist. Die
Gleichung}
\[
axx+byy+czz=0\ldots(\Omega)
\]
\textit{besitzt keine ganzzahlige Lösung (außer \(x=y=z=0\), die wir
nicht berücksichtigen), sofern nicht \(-bc,-ac,-ab\) quadratische Reste
von \(a,b,c\) der Reihe nach sind und diese Zahlen nicht alle dasselbe Vorzeichen
haben. Sind diese vier Bedingungen aber erfüllt, so ist \((\Omega)\)
in ganzen Zahlen lösbar.}

\textit{Beweis.} Ist \((\Omega)\) überhaupt in ganzen Zahlen lösbar,
so auch durch Werte von \(x,y,z\), die keinen gemeinsamen Teiler
haben. Denn beliebige Werte, die der Gleichung \(\Omega\) genügen,
genügen ihr auch nach Division durch ihren größten gemeinsamen
Teiler. Nehmen wir nun \(app+bqq+crr=0\) an und seien \(p,q,r\) ohne gemeinsamen
Teiler, so sind sie auch paarweise teilerfremd. Hätten nämlich
\(q,r\) einen gemeinsamen Teiler \(\mu\), so wäre dieser zu \(p\)
teilerfremd, aber \(\mu\mu\) würde \(app\) und somit auch \(a\)
teilen, entgegen der Voraussetzung. Ebenso sind \(p,r;\ p,q\) paarweise
teilerfremd. Daher wird \(-app\) durch die binäre Form \(byy+czz\)
\SourceLeaf{355}
dargestellt, indem man \(y,z\) die teilerfremden Werte \(q,r\)
gibt. Ihre Determinante \(-bc\) ist somit quadratischer Rest
von \(app\) und daher auch von \(a\) (Art.\ 154). Ebenso ist
\(-acRb,-abRc\). Dass aber \((\Omega)\) keine Lösung haben kann, wenn \(a,b,c\)
dasselbe Vorzeichen haben, ist so offensichtlich, dass es keiner
Erklärung bedarf.

Den Beweis der Umkehrung, die den zweiten Teil des Satzes bildet,
richten wir so ein: \textit{Zuerst} zeigen wir, wie man eine zu
\(\left(\begin{smallmatrix}a,b,c\\0,0,0\end{smallmatrix}\right)\ldots f\) äquivalente ternäre Form findet, deren Koeffizienten
\(2,3,4\) durch \(abc\) teilbar sind. Daraus leiten wir \textit{zweitens}
eine Lösung der Gleichung \((\Omega)\) ab.

I.\ Man bestimme drei ganze Zahlen \(A,B,C\) ohne gemeinsamen Teiler
so, dass \(A\) zu \(b\) und \(c\), \(B\) zu \(a\) und
\(c\), \(C\) zu \(a\) und \(b\) teilerfremd ist, während
\(aAA+bBB+cCC\) durch \(abc\) teilbar ist. Dies erreicht man wie folgt.
Seien \(\mathfrak A,\mathfrak B,\mathfrak C\) Werte der Ausdrücke \(\surd-bc\pmod a\), \(\surd-ac\pmod b\), \(\surd-ab\pmod c\),
die notwendig zu \(a,b,c\) der Reihe nach teilerfremd sind. Man
wähle drei ganze Zahlen \(\mathfrak a,\mathfrak b,\mathfrak c\) ganz beliebig, nur so, dass sie
der Reihe nach zu \(a,b,c\) teilerfremd sind (\textit{zum Beispiel}
alle \(=1\)), und bestimme \(A,B,C\) so, dass
\[
\begin{aligned}
A&\equiv\mathfrak b c\pmod b&&\text{und }\equiv\mathfrak c\mathfrak C\pmod c\\
B&\equiv\mathfrak c a\pmod c&&\text{und }\equiv\mathfrak a\mathfrak A\pmod a\\
C&\equiv\mathfrak a b\pmod a&&\text{und }\equiv\mathfrak b\mathfrak B\pmod b
\end{aligned}
\]
Dann ist
\[
\begin{aligned}
aAA+bBB+cCC&\equiv\mathfrak a\mathfrak a(b\mathfrak A\mathfrak A+cbb)\\
&\equiv\mathfrak a\mathfrak a(b\mathfrak A\mathfrak A-\mathfrak A\mathfrak A b)\equiv0\pmod a
\end{aligned}
\]
also durch \(a\) teilbar, ebenso durch \(b,c\) und somit auch
durch \(abc\). Außerdem ist offenbar \(A\) notwendig zu \(b\)
und \(c\), \(B\) zu \(a\) und \(c\), \(C\) zu \(a\)
und \(b\) teilerfremd. Haben diese Werte von \(A,B,C\) aber einen
(größten) gemeinsamen Teiler \(\mu\), so ist dieser offenbar
zu \(a,b,c\) und somit zu \(abc\) teilerfremd. Durch Division
jener Werte durch \(\mu\) erhalten wir daher neue ohne gemeinsamen
Teiler, die für \(aAA+bBB+cCC\) weiterhin einen durch \(abc\) teilbaren
Wert ergeben und somit alle Bedingungen erfüllen.

II.\ Sind die Zahlen \(A,B,C\) so bestimmt, so haben auch \(Aa,Bb,Cc\)
keinen gemeinsamen Teiler. Hätten sie nämlich einen gemeinsamen
Teiler \(\mu\), so wäre dieser notwendig zu \(a\) teilerfremd
(da dieses sowohl zu \(Bb\) als auch zu \(Cc\) teilerfremd ist)
und ebenso zu
\SourceLeaf{356}
\(b\) und \(c\). Daher müsste \(\mu\) auch \(A,B,C\) teilen,
entgegen der Voraussetzung. Man kann also ganze Zahlen \(\alpha,\beta,\gamma\)
finden, sodass \(\alpha Aa+\beta Bb+\gamma Cc=1\) ist. Ferner bestimme man sechs ganze
Zahlen \(\alpha^{\prime},\beta^{\prime},\gamma^{\prime},\alpha^{\prime\prime},\beta^{\prime\prime},\gamma^{\prime\prime}\) so, dass
\[
\beta^{\prime}\gamma^{\prime\prime}-\gamma^{\prime}\beta^{\prime\prime}=Aa,\quad
\gamma^{\prime}\alpha^{\prime\prime}-\alpha^{\prime}\gamma^{\prime\prime}=Bb,\quad
\alpha^{\prime}\beta^{\prime\prime}-\beta^{\prime}\alpha^{\prime\prime}=Cc
\]
Nun gehe \(f\) durch die Substitution
\[
\begin{array}{ccc}
\alpha,&\alpha^{\prime},&\alpha^{\prime\prime}\\
\beta,&\beta^{\prime},&\beta^{\prime\prime}\\
\gamma,&\gamma^{\prime},&\gamma^{\prime\prime}
\end{array}
\]
in \(\left(\begin{smallmatrix}m,m^{\prime},m^{\prime\prime}\\n,n^{\prime},n^{\prime\prime}\end{smallmatrix}\right)=g\) über (die zu \(f\) äquivalent ist). Ich behaupte,
dass \(m^{\prime},m^{\prime\prime},n\) durch \(abc\) teilbar sind. Setzt man nämlich
\[
\begin{aligned}
\beta^{\prime\prime}\gamma-\gamma^{\prime\prime}\beta&=A^{\prime},&\gamma^{\prime\prime}\alpha-\alpha^{\prime\prime}\gamma&=B^{\prime},&\alpha^{\prime\prime}\beta-\beta^{\prime\prime}\alpha&=C^{\prime}\\
\beta\gamma^{\prime}-\gamma\beta^{\prime}&=A^{\prime\prime},&\gamma\alpha^{\prime}-\alpha\gamma^{\prime}&=B^{\prime\prime},&\alpha\beta^{\prime}-\beta\alpha^{\prime}&=C^{\prime\prime}
\end{aligned}
\]
so ist
\[
\begin{aligned}
\alpha^{\prime}&=B^{\prime\prime}Cc-C^{\prime\prime}Bb,&\beta^{\prime}&=C^{\prime\prime}Aa-A^{\prime\prime}Cc,&\gamma^{\prime}&=A^{\prime\prime}Bb-B^{\prime\prime}Aa\\
\alpha^{\prime\prime}&=C^{\prime}Bb-B^{\prime}Cc,&\beta^{\prime\prime}&=A^{\prime}Cc-C^{\prime}Aa,&\gamma^{\prime\prime}&=B^{\prime}Aa-A^{\prime}Bb
\end{aligned}
\]
Durch Einsetzen dieser Werte in die Gleichungen
\[
\begin{aligned}
m^{\prime}&=a\alpha^{\prime}\alpha^{\prime}+b\beta^{\prime}\beta^{\prime}+c\gamma^{\prime}\gamma^{\prime}\\
m^{\prime\prime}&=a\alpha^{\prime\prime}\alpha^{\prime\prime}+b\beta^{\prime\prime}\beta^{\prime\prime}+c\gamma^{\prime\prime}\gamma^{\prime\prime}\\
n&=a\alpha^{\prime}\alpha^{\prime\prime}+b\beta^{\prime}\beta^{\prime\prime}+c\gamma^{\prime}\gamma^{\prime\prime}
\end{aligned}
\]
erhält man modulo \(a\)
\[
\begin{aligned}
m^{\prime}&\equiv bcA^{\prime\prime}A^{\prime\prime}(BBb+CCc)\equiv0\\
m^{\prime\prime}&\equiv bcA^{\prime}A^{\prime}(BBb+CCc)\equiv0\\
n&\equiv bcA^{\prime}A^{\prime\prime}(BBb+CCc)\equiv0
\end{aligned}
\]
also sind \(m^{\prime},m^{\prime\prime},n\) durch \(a\) teilbar. Ebenso findet man,
dass dieselben Zahlen durch \(b,c\) und somit auch durch
\(abc\) teilbar sind, wie behauptet.
\SourceLeaf{357}
\par
III.\ Für die Determinante der Formen \(f,g\) schreiben wir
der Übersicht wegen \(-abc=d\) und setzen
\[
md=M,\quad m^{\prime}=M^{\prime}d,\quad m^{\prime\prime}=M^{\prime\prime}d,\quad n=Nd,\quad n^{\prime}=N^{\prime},\quad n^{\prime\prime}=N^{\prime\prime}
\]
Offenbar geht \(f\) durch die Substitution \((S)\)
\[
\begin{array}{ccc}
\alpha d,&\alpha^{\prime},&\alpha^{\prime\prime}\\
\beta d,&\beta^{\prime},&\beta^{\prime\prime}\\
\gamma d,&\gamma^{\prime},&\gamma^{\prime\prime}
\end{array}
\]
in die ternäre Form \(\left(\begin{smallmatrix}Md,M^{\prime}d,M^{\prime\prime}d\\Nd,N^{\prime}d,N^{\prime\prime}d\end{smallmatrix}\right)=g^{\prime}\) mit der Determinante \(d^3\)
über, die daher unter \(f\) enthalten ist. Nun behaupte ich,
dass diese Form \(g^{\prime}\) notwendig zu \(\left(\begin{smallmatrix}d,0,0\\d,0,0\end{smallmatrix}\right)=g^{\prime\prime}\) äquivalent ist.
Denn \(\left(\begin{smallmatrix}M,M^{\prime},M^{\prime\prime}\\N,N^{\prime},N^{\prime\prime}\end{smallmatrix}\right)=g^{\prime\prime\prime}\) ist offenbar eine ternäre Form mit der Determinante
\(1\). Da außerdem nach Voraussetzung \(a,b,c\) nicht alle
dasselbe Vorzeichen haben, ist \(f\) eine indefinite Form.
Daraus folgt leicht, dass auch \(g^{\prime}\) und \(g^{\prime\prime\prime}\) indefinit
sein müssen. Daher ist \(g^{\prime\prime\prime}\) zur Form \(\left(\begin{smallmatrix}1,0,0\\1,0,0\end{smallmatrix}\right)\) äquivalent
(Art.\ 277), und man kann eine Transformation \((S^{\prime})\) der
ersten in die zweite finden. Offenbar geht aber durch \((S^{\prime})\)
die Form \(g^{\prime}\) in \(g^{\prime\prime}\) über. Somit ist auch \(g^{\prime\prime}\)
unter \(f\) enthalten, und aus der Verbindung der Substitutionen
\((S),(S^{\prime})\) folgt eine Transformation der Form \(f\) in \(g^{\prime\prime}\).
Ist diese
\[
\begin{array}{ccc}
\delta,&\delta^{\prime},&\delta^{\prime\prime}\\
\varepsilon,&\varepsilon^{\prime},&\varepsilon^{\prime\prime}\\
\zeta,&\zeta^{\prime},&\zeta^{\prime\prime}
\end{array}
\]
so erhält man offenbar zwei Lösungen der Gleichung \((\Omega)\),
nämlich \(x=\delta^{\prime},y=\varepsilon^{\prime},z=\zeta^{\prime}\) und \(x=\delta^{\prime\prime},y=\varepsilon^{\prime\prime},z=\zeta^{\prime\prime}\). Zugleich ist klar, dass in keiner
der beiden Wertgruppen alle Werte \(=0\) werden können, da
notwendig
\[
\delta\varepsilon^{\prime}\zeta^{\prime\prime}+\delta^{\prime}\varepsilon^{\prime\prime}\zeta+\delta^{\prime\prime}\varepsilon\zeta^{\prime}-\delta\varepsilon^{\prime\prime}\zeta^{\prime}-\delta^{\prime}\varepsilon\zeta^{\prime\prime}-\delta^{\prime\prime}\varepsilon^{\prime}\zeta=d.\quad\text{Wie verlangt.}
\]

\emph{Beispiel.} Die gegebene Gleichung sei \(7xx-15yy+23zz=0\). Sie ist
lösbar, weil \(345\,R\,7,-161\,R\,15,105\,R\,23\). Hier sind die Werte von \(\mathfrak A,\mathfrak B,\mathfrak C\) gleich
\(3,7,6\); setzt man \(\mathfrak a=\mathfrak b=\mathfrak c=1\), so findet man \(A=98,B=-39,C=-8\). Daraus
erhält man die Substitution
\[
\left\{\begin{array}{rrr}3,&5,&22\\-1,&2,&-28\\8,&25,&-7\end{array}\right\}
\]
durch die \(f\) in \(\left(\begin{smallmatrix}1520,14490,-7245\\-2415,-1246,4735\end{smallmatrix}\right)=g\) übergeht. Daher ist
\[
(S)=\left\{\begin{array}{rrr}7245,&5,&22\\-2415,&2,&-28\\19320,&25,&-7\end{array}\right\},\quad
g^{\prime\prime\prime}=\left(\begin{smallmatrix}3670800,6,-3\\-1,-1246,4735\end{smallmatrix}\right).
\]
\SourceLeaf{358}
Man findet, dass die Form \(g^{\prime\prime\prime}\) in \(\left(\begin{smallmatrix}1,0,0\\1,0,0\end{smallmatrix}\right)\) durch die Substitution
\[
\left\{\begin{array}{rrr}3,&5,&1\\-2440,&-4066,&-813\\-433,&-722,&-144\end{array}\right\}\ldots(S^{\prime})
\]
übergeht. Verbindet man diese mit \((S)\), so
ergibt sich \(\left\{\begin{smallmatrix}9,11.12\\-1,9,-9\\-9,4,3\end{smallmatrix}\right\}\), durch die \(f\) in \(g^{\prime\prime}\) übergeht.
Wir haben also zwei Lösungen der gegebenen Gleichung, \(x=11,y=9,z=4\)
und \(x=12,y=-9,z=3\). Die zweite wird einfacher, wenn man die Werte
durch den gemeinsamen Teiler \(3\) dividiert; daraus folgt
\(x=4,y=-3,z=1\).

\Article{295}
Den zweiten Teil des Satzes im vorigen Artikel kann man auch
wie folgt beweisen. Man suche eine ganze Zahl \(h\) so,
dass \(ah\equiv\mathfrak C\pmod c\) ist (die Zeichen \(\mathfrak A,\mathfrak B,\mathfrak C\) verwenden wir im selben
Sinn wie im vorigen Artikel), und setze \(ahh+b=ci\). Dann sieht
man leicht, dass \(i\) ganzzahlig und die Zahl \(-ab\) die
Determinante der binären Form \((ac,ah,i)\ldots\varphi\) ist. Diese Form ist
sicher nicht positiv (denn da nach Voraussetzung \(a,b,c\)
nicht alle dasselbe Vorzeichen haben, können \(ab\) und
\(ac\) nicht zugleich positiv sein). Ferner hat sie die
charakteristische Zahl \(-1\), was wir wie folgt synthetisch
beweisen: Man bestimme ganze Zahlen \(e,e^{\prime}\) so, dass
\[
\begin{aligned}
e&\equiv0\pmod a\text{ und }\equiv\mathfrak B\pmod b;\\
ce^{\prime}&\equiv\mathfrak A\pmod a\text{ und }\equiv h\mathfrak B\pmod b
\end{aligned}
\]
Dann ist \((e,e^{\prime})\) ein Wert des Ausdrucks \(\surd-(ac,ah,i)\pmod{-ab}\). Denn modulo
\(a\) ist
\[
\begin{aligned}
ee&\equiv0\equiv-ac,\quad ee^{\prime}\equiv0\equiv-ah\\
cce^{\prime}e^{\prime}&\equiv\mathfrak A\mathfrak A\equiv-bc\equiv-cci\quad\text{also }e^{\prime}e^{\prime}\equiv-i
\end{aligned}
\]
modulo \(b\) dagegen
\[
\begin{aligned}
ee&\equiv\mathfrak B\mathfrak B\equiv-ac,\quad cee^{\prime}\equiv h\mathfrak B\mathfrak B\equiv-ach\quad\text{also }ee^{\prime}\equiv-ah\\
cce^{\prime}e^{\prime}&\equiv hh\mathfrak B\mathfrak B\equiv-achh\equiv-cci\quad\text{also }e^{\prime}e^{\prime}\equiv-i
\end{aligned}
\]
Dieselben drei Kongruenzen, die für beide Moduln \(a,b\)
gelten, gelten aber auch modulo \(ab\). Aus der Theorie
der ternären Formen folgt leicht, dass \(\varphi\) durch die
Form \(\left(\begin{smallmatrix}-1,0,0\\1,0,0\end{smallmatrix}\right)\) darstellbar ist. Es sei also
\[
actt+2ahtu+iuu=-(\alpha t+\beta u)^2+2(\gamma t+\delta u)(\varepsilon t+\zeta u)
\]
\SourceLeaf{359}
Durch Multiplikation mit \(c\) erhält man
\[
a(ct+hu)^2+buu=-c(\alpha t+\beta u)^2+2c(\gamma t+\delta u)(\varepsilon t+\zeta u)
\]
Gibt man nun \(t,u\) bestimmte Werte, sodass entweder
\(\gamma t+\delta u\) oder \(\varepsilon t+\zeta u\) \(=0\) wird, so hat man
eine Lösung der Gleichung \(\Omega\). Dieser genügen daher
sowohl
\[
x=\delta c-\gamma h,\quad y=\gamma,\quad z=\alpha\delta-\beta\gamma
\]
als auch
\[
x=\zeta c-\varepsilon h,\quad y=\varepsilon,\quad z=\alpha\zeta-\beta\varepsilon
\]
Dabei ist klar, dass weder die ersten noch die zweiten
Werte sämtlich \(=0\) werden können. Denn wäre \(\delta c-\gamma h=0,\gamma=0\),
so wäre auch \(\delta=0\) und \(\varphi=-(\alpha t+\beta u)^2\), woraus \(ab=0\) folgte,
entgegen der Voraussetzung; ebenso bei den anderen Werten.
--- In unserem Beispiel finden wir als Form \(\varphi\) die
Form \((161,-63,24)\), als Wert des Ausdrucks \(\surd-\varphi\pmod{105}=(7,-51)\) und als
Darstellung der Form \(\varphi\) durch \(\left(\begin{smallmatrix}-1,0,0\\1,0,0\end{smallmatrix}\right)\) die folgende:
\[
\varphi=-(13t-4u)^2+2(11t-4u)(15t-5u)
\]
Daraus folgen die Lösungen \(x=7,y=11,z=-8\); \(x=20,y=15,z=-5\), oder nach
Division durch \(5\) und Vernachlässigung des Vorzeichens
von \(z\) die Lösung \(x=4,y=3,z=1\).

Von diesen beiden Methoden zur Lösung der Gleichung \(\Omega\)
hat die zweite den Vorteil, dass man meist mit kleineren
Zahlen auskommt. Die erste, die sich auch durch verschiedene
hier übergangene Kunstgriffe verkürzen lässt, erscheint aber
eleganter, besonders weil die Zahlen \(a,b,c\) ganz gleich
behandelt werden und sich die Rechnung durch keine Vertauschung
dieser Zahlen ändert. Anders bei der zweiten Methode: Hier
ergibt sich meist die bequemste Rechnung, wenn man für
\(a\) die kleinste und für \(c\) die größte der drei
gegebenen Zahlen nimmt, wie wir es in unserem Beispiel
getan haben.

\begin{center}\itshape Über die Methode, mit der der berühmte Le Gendre den Fundamentalsatz behandelte.\end{center}
\Article{296}
Den eleganten Satz der vorigen Artikel hat zuerst der
berühmte Le Gendre gefunden, \emph{Hist. de l'Ac. de Paris}
1784, S.\ 507, und mit einem schönen, von unseren beiden
ganz verschiedenen Beweis versehen. Zugleich versuchte
dieser ausgezeichnete Geometer dort, daraus einen Beweis
von Sätzen abzuleiten, die mit dem Fundamentalsatz
\SourceLeaf{360}
des vorigen Abschnitts übereinstimmen. Dass uns dieser
Beweis für diesen Zweck ungeeignet erscheint, haben wir
schon oben in Art.\ 151 erklärt. Hier ist daher der Ort,
diesen an sich sehr eleganten Beweis kurz darzustellen
und die Gründe für unser Urteil hinzuzufügen. Wir schicken
die folgende Bemerkung voraus: \emph{Sind die Zahlen
\(a,b,c\) sämtlich \(\equiv1\pmod4\), so kann die Gleichung \(axx+byy+czz=0\ldots(\Omega)\)
nicht lösbar sein.} Denn man sieht sehr leicht, dass der
Wert von \(axx+byy+czz\) in diesem Fall notwendig entweder
\(\equiv1\), \(\equiv2\) oder \(\equiv3\pmod4\) ist, sofern nicht alle
\(x,y,z\) zugleich gerade gewählt werden. Wäre also
\(\Omega\) lösbar, so nur durch gerade Werte von \(x,y,z\),
\emph{was ein Widerspruch ist}, da beliebige Werte, die der
Gleichung \(\Omega\) genügen, ihr auch nach Division durch
ihren größten gemeinsamen Teiler genügen, wobei notwendig
mindestens ein ungerader Wert herauskommen muss. Die
verschiedenen Fälle des zu beweisenden Satzes lassen
sich nun auf die folgenden Punkte zurückführen.

I.\ Seien \(p,q\) Primzahlen der Form \(4n+3\) (positiv
und ungleich). Dann kann nicht zugleich \(p\,R\,q,q\,R\,p\) sein.
Wäre dies nämlich möglich, so wären mit \(1=a,-p=b,-q=c\) offenbar
alle Bedingungen für die Lösbarkeit der Gleichung \(axx+byy+czz=0\)
erfüllt (Art.\ 294). Nach der vorigen Bemerkung hat sie
aber keine Lösung; die Annahme kann also nicht bestehen.
Daraus folgt sofort Satz 7 in Art.\ 131.

II.\ Ist \(p\) eine Primzahl der Form \(4n+1\) und
\(q\) eine Primzahl der Form \(4n+3\), so kann nicht
zugleich \(q\,R\,p,p\,N\,q\) sein. Sonst wäre nämlich \(-p\,R\,q\) und
die Gleichung \(xx+pyy-qzz=0\) lösbar, die nach der vorigen
Bemerkung keine Lösung zulässt. Daraus folgen die Fälle
4 und 5 in Art.\ 131.

III.\ Sind \(p,q\) Primzahlen der Form \(4n+1\), so
kann nicht zugleich \(p\,R\,q,q\,N\,p\) sein. Man nehme eine andere
Primzahl \(r\) der Form \(4n+3\), die Rest von \(q\)
ist und von der \(p\) Nichtrest ist. Nach den gerade
bewiesenen Fällen (II) ist dann \(q\,R\,r,r\,N\,p\). Wäre also
\(p\,R\,q,q\,N\,p\), so wäre \(qr\,R\,p,pr\,R\,q,pq\,N\,r\) und daher \(-pq\,R\,r\). Somit
wäre die Gleichung \(pxx+qyy-rzz=0\) lösbar, entgegen der vorigen
Bemerkung; die Annahme kann also nicht bestehen. Daraus
folgen die Fälle 1 und 2 in Art.\ 131.

Dieser Fall lässt sich auf folgende Weise übersichtlicher
behandeln. Sei \(r\) eine Primzahl der Form \(4n+3\),
von der \(p\) Nichtrest ist. Dann ist auch \(r\,N\,p\),
also (unter der Annahme \(p\,R\,q,q\,N\,p\)) \(qr\,R\,p\). Ferner ist
\(-p\,R\,q,-p\,R\,r\) und somit auch \(-p\,R\,qr\); daher wäre die Gleichung
\(xx+pyy-qrzz=0\) lösbar, entgegen der vorigen Bemerkung. Daraus
usw.

IV.\ Ist \(p\) eine Primzahl der Form \(4n+1\) und
\(q\) eine Primzahl der Form \(4n+3\),
\SourceLeaf{361}
so kann nicht zugleich \(p\,R\,q,q\,N\,p\) sein. Man nehme eine
Hilfsprimzahl \(r\) der Form \(4n+1\), die Nichtrest
von beiden \(p,q\) ist. Dann ist (nach II) \(q\,N\,r\)
und (nach III) \(p\,N\,r\), also \(pq\,R\,r\). Wäre daher
\(p\,R\,q,q\,N\,p\), so wäre auch \(pr\,N\,q,-pr\,R\,q,qr\,R\,p\) und die Gleichung
\(pxx-qyy+rzz=0\) lösbar, \emph{was ein Widerspruch ist}. --- Daraus
folgen die Fälle 3 und 6 in Art.\ 131.

V.\ Seien \(p,q\) Primzahlen der Form \(4n+3\). Dann
kann nicht zugleich \(p\,N\,q,q\,N\,p\) sein. Angenommen, dies wäre
möglich, und man nehme eine Hilfsprimzahl \(r\) der
Form \(4n+1\), die Nichtrest von beiden \(p,q\) ist.
Dann wäre \(qr\,R\,p,pr\,R\,q\), ferner (nach II) \(p\,N\,r,q\,N\,r\), also
\(pq\,R\,r\) und \(-pq\,R\,r\). Somit wäre die Gleichung \(-pxx-qyy+rzz=0\)
möglich, entgegen der vorigen Bemerkung. Daraus folgt
Fall 8 in Art.\ 131.

\clearpage
%% ---- begin sections/fifth_section_297.tex (inlined; the line after its last line continues the line that input it)
\Article{297}
Wer den vorigen Beweis genauer betrachtet, erkennt leicht, dass
die Fälle I und II ohne Einwand erledigt sind. Die Beweise der
übrigen Fälle stützen sich aber auf die Existenz von Hilfszahlen.
Solange diese nicht bewiesen ist, verliert die Methode offenbar
jede Beweiskraft. Diese Annahmen mögen so einleuchtend sein, dass
sie einem weniger aufmerksamen Leser gar keines Beweises zu bedürfen
scheinen, und sie heben den zu beweisenden Satz gewiss auf den
höchsten Grad der \emph{Wahrscheinlichkeit}; verlangt man aber
geometrische Strenge, so darf man sie keinesfalls ohne Beweis
zulassen. Was die Annahme in IV und V betrifft, es gebe eine Primzahl
\(r\) der Form \(4n+1\), die Nichtrest zweier anderer gegebener
Primzahlen \(p,q\) ist, so folgt aus Abschnitt IV leicht, dass
alle Zahlen unter \(4pq\), die dazu teilerfremd sind (ihre Anzahl
ist \(2(p-1)(q-1)\)), gleichmäßig auf vier Klassen verteilt sind. Eine
enthält Nichtreste von beiden \(p,q\), die übrigen drei Reste
von \(p\) und Nichtreste von \(q\), Nichtreste von \(p\)
und Reste von \(q\) sowie Reste von beiden \(p,q\). In jeder
Klasse ist die Hälfte der Zahlen von der Form \(4n+1\), die andere
von der Form \(4n+3\). Es gibt darunter also \(\frac14(p-1)(q-1)\) Nichtreste
von beiden \(p,q\) der Form \(4n+1\); diese seien \(g.g^{\prime},g^{\prime\prime}\) usw.
Die übrigen \(\frac74(p-1)(q-1)\) Zahlen seien \(h,h^{\prime},h^{\prime\prime}\) usw.\ Offenbar sind
alle in den Formen \(4pqt+g,4pqt+g^{\prime},4pqt+g^{\prime\prime}\) usw.\ \((G)\) enthaltenen Zahlen
ebenfalls Nichtreste von \(p,q\) der Form \(4n+1\). Um die Annahme
zu begründen, braucht man daher nur zu beweisen, dass unter den
Formen \((G)\) sicher \emph{Primzahlen} vorkommen. Das erscheint
schon an sich sehr plausibel, da diese Formen zusammen mit
\(4pqt+h,4pqt+h^{\prime}\) usw.
\SourceLeaf{362}
\((H)\) alle zu \(4pq\) teilerfremden Zahlen und somit auch
alle Primzahlen (außer \(2,p,q\)) umfassen. Es scheint kein Grund
vorzuliegen, weshalb die Reihe der Primzahlen nicht gleichmäßig
auf jene Formen verteilt sein sollte, sodass ein Achtel auf
\((G)\), die übrigen auf \((H)\) entfallen. Eine solche Überlegung
ist aber offenbar weit von geometrischer Strenge entfernt.
Der berühmte Le Gendre selbst räumt ein, dass der Beweis des
Satzes, unter einer solchen Form \(kt+l\) mit gegebenen teilerfremden
Zahlen \(k,l\) und veränderlichem \(t\) kämen sicher Primzahlen
vor, ziemlich schwierig erscheine. Er deutet beiläufig eine
Methode an, die vielleicht dorthin führen könnte. Uns scheinen
aber viele Voruntersuchungen nötig, bevor man wenigstens auf
diesem Weg zu einem strengen Beweis gelangen kann. — — Zur
anderen Annahme (III, zweite Methode), es gebe eine Primzahl
\(r\) der Form \(3n+3\), von der eine andere gegebene Primzahl
\(p\) der Form \(4n+1\) Nichtrest ist, hat der berühmte Le Gendre
überhaupt nichts hinzugefügt. Wir haben oben in Art.\ 129
bewiesen, dass es sicher Primzahlen gibt, von denen \(p\)
Nichtrest ist. Unsere Methode scheint aber kaum geeignet,
die Existenz solcher Primzahlen nachzuweisen, \textit{die
zugleich von der Form} \(4n+3\) sind, wie es hier, aber nicht
in unserem ersten Beweis nötig ist. Die Wahrheit dieser
Annahme können wir allerdings so leicht beweisen: Nach
Art.\ 287 gibt es ein positives Geschlecht binärer Formen
mit der Determinante \(-p\) und dem Charakter \(3,4;\ Np\). Sei
\((a,b,c)\) eine solche Form und \(a\) ungerade, was wir voraussetzen
dürfen. Dann ist \(a\) von der Form \(4n+3\) und entweder
selbst eine Primzahl oder hat wenigstens einen Primfaktor
\(r\) der Form \(4n+3\). Es ist aber \(-pRa\), also auch
\(-pRr\), woraus \(pNr\) folgt. Dabei muss man sorgfältig
beachten, dass sich die Sätze aus Art.\ 263, 287 auf den
Fundamentalsatz stützen. Es wäre also ein Zirkelschluss,
einen Teil dieses Satzes darauf zu gründen. — — Schließlich
ist die Annahme in III der ersten Methode noch viel weniger
begründet, sodass wir hier nichts weiter darüber hinzuzufügen
brauchen.

Wir fügen noch eine Bemerkung zu Fall V hinzu, der durch
die vorige Methode zwar nicht ausreichend bewiesen, durch
die folgende aber bequem erledigt wird. Wäre dort zugleich
\(pNq,qNp\), so wäre \(-pRq,-qRp\). Daraus folgt leicht, dass \(-1\)
eine charakteristische Zahl der Form \((p,0,q)\) ist, die daher
nach der Theorie der ternären Formen durch \(xx+yy+zz\) dargestellt
werden kann. Es sei
\[ptt+quu=(\alpha t+\varbeta u)^2+(\alpha^{\prime}t+\varbeta^{\prime}u)^2+(\alpha^{\prime\prime}t+\varbeta^{\prime\prime}u)^2\]
oder
\[\begin{gathered}\alpha\alpha+\alpha^{\prime}\alpha^{\prime}+\alpha^{\prime\prime}\alpha^{\prime\prime}=p,\\\varbeta\varbeta+\varbeta^{\prime}\varbeta^{\prime}+\varbeta^{\prime\prime}\varbeta^{\prime\prime}=q,\\\alpha\varbeta+\alpha^{\prime}\varbeta^{\prime}+\alpha^{\prime\prime}\varbeta^{\prime\prime}=0\end{gathered}\]

\SourceLeaf{363}
Dann sind nach den Gleichungen 1 und 2 alle \(\alpha,\alpha^{\prime},\alpha^{\prime\prime},\varbeta,\varbeta^{\prime},\varbeta^{\prime\prime}\) ungerade;
die dritte Gleichung kann aber dann offenbar nicht bestehen.
— Auf ganz ähnliche Weise lässt sich auch Fall II erledigen.

\clearpage
%% ---- begin sections/fifth_section_298_300.tex (inlined; the line after its last line continues the line that input it)
\Needspace{7\baselineskip}\Article{298}
\textsc{Aufgabe.} \textit{Es seien \(a,b,c\) beliebige Zahlen, von denen keine \(=0\) ist. Gesucht sind die Bedingungen für die Lösbarkeit der Gleichung}

\[axx+byy+czz=0\ldots(\omega).\]
\textit{Lösung.} Es seien \(\alpha\alpha,\beta\beta,\gamma\gamma\) die größten Quadrate, die der Reihe nach \(bc,ac,ab\) teilen, und es sei \(\alpha a=\beta\gamma A,\ \beta b=\alpha\gamma B,\ \gamma c=\alpha\beta C\). Dann sind \(A,B,C\) paarweise teilerfremde ganze Zahlen. Die Gleichung \((\omega)\) ist genau dann lösbar, wenn
\[AXX+BYY+CZZ=0\ldots(\Omega)\]
lösbar ist. Das lässt sich nach Art.\ 294 entscheiden.

\textit{Beweis.} Man setze \(bc=\mathfrak A\alpha\alpha,\ ac=\mathfrak B\beta\beta,\ ab=\mathfrak C\gamma\gamma\). Dann sind \(\mathfrak A,\mathfrak B,\mathfrak C\) ganze Zahlen ohne quadratische Faktoren, und es gilt \(\mathfrak A=BC,\ \mathfrak B=AC,\ \mathfrak C=AB\). Daraus folgt \(\mathfrak A\mathfrak B\mathfrak C=(ABC)^2\), also ist \(ABC=A\mathfrak A=B\mathfrak B=C\mathfrak C\) notwendig eine ganze Zahl. Der größte gemeinsame Teiler der Zahlen \(\mathfrak A,A\mathfrak A\) sei \(m\), und es sei \(\mathfrak A=gm,\ A\mathfrak A=hm\). Dann ist \(g\) teilerfremd zu \(h\) und, da \(\mathfrak A\) keine quadratischen Faktoren hat, auch zu \(m\). Nun gilt \(hhm=gAA\mathfrak A =g\mathfrak B\mathfrak C\), also teilt \(g\) die Zahl \(hhm\). Das ist offenbar nur möglich, wenn \(g=\pm1\). Somit gilt \(\mathfrak A=\pm m,\ A=\pm h\), also ist diese Zahl ganz; ebenso sind \(B,C\) ganz. \textit{Damit ist die erste Behauptung bewiesen.} — Da \(\mathfrak A=BC\) keine quadratischen Faktoren enthält, müssen \(B,C\) teilerfremd sein. Ebenso ist \(A\) teilerfremd zu \(C\) und zu \(B\). \textit{Damit ist die zweite Behauptung bewiesen.} — Wird schließlich \((\Omega)\) durch \(X=P,Y=Q\), \(Z=R\) erfüllt, so wird offenbar \((\omega)\) durch \(x=\alpha P,y=\beta Q,z=\gamma R\) gelöst. Wird umgekehrt diese durch \(x=p,y=q,z=r\) erfüllt, so wird jene durch \(X=\beta\gamma p\), \(Y=\alpha\gamma q,Z=\alpha\beta r\) erfüllt. Also sind entweder beide lösbar oder keine. \textit{Damit ist die dritte Behauptung bewiesen.}

\Needspace{9\baselineskip}\begin{center}Darstellung der Null durch beliebige ternäre Formen.\end{center}

\Needspace{7\baselineskip}\Article{299}
\textsc{Aufgabe.} \textit{Für eine gegebene ternäre Form}

\[f=axx+a^{\prime}x^{\prime}x^{\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}+2bx^{\prime}x^{\prime\prime}+2b^{\prime}xx^{\prime\prime}+2b^{\prime\prime}xx^{\prime}\]

\SourceLeaf{364}
\textit{ist zu entscheiden, ob sie die Null darstellen kann, wobei die Werte der Unbestimmten nicht alle \(=0\) sein dürfen.}

\textit{Lösung.} I.\ Ist \(a=0\), so können die Werte von \(x^{\prime},x^{\prime\prime}\) beliebig gewählt werden. Aus der Gleichung
\[a^{\prime} x^{\prime} x^{\prime}+2b x^{\prime} x^{\prime\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}=-2x(b^{\prime} x^{\prime\prime}+b^{\prime\prime}x^{\prime})\]
ergibt sich offenbar ein bestimmter rationaler Wert für \(x\). Ergibt sich auf diese Weise für \(x\) ein Bruch, so braucht man die Werte von \(x,x^{\prime},x^{\prime\prime}\) nur mit dessen Nenner zu multiplizieren, um ganze Zahlen zu erhalten. Auszuschließen sind nur die Werte von \(x^{\prime},x^{\prime\prime}\), die \(b^{\prime} x^{\prime\prime}+b^{\prime\prime}x^{\prime}=0\) ergeben, sofern sie nicht zugleich \(a^{\prime} x^{\prime} x^{\prime}+2b x^{\prime} x^{\prime\prime}+a^{\prime\prime}x^{\prime\prime}x^{\prime\prime}=0\) ergeben; in diesem Fall kann \(x\) beliebig gewählt werden. Offenbar erhält man so alle möglichen Lösungen. Der Fall, dass \(b^{\prime}\) null ist und \(b^{\prime\prime}=0\) gilt, gehört allerdings nicht hierher: Dann kommt \(x\) in \(f\) nicht vor, also ist \(f\) eine binäre Form. Ob die Null durch \(f\) darstellbar ist, muss dann nach der Theorie dieser Formen entschieden werden.

II.\ Gilt dagegen nicht \(a=0\), so ist die Gleichung \(f=0\) gleichbedeutend mit
\[(ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime})^2-A^{\prime\prime}x^{\prime} x^{\prime}+2B x^{\prime} x^{\prime\prime}-A^{\prime} x^{\prime\prime}x^{\prime\prime}=0\]
wobei man
\[\begin{gathered}b^{\prime\prime}b^{\prime\prime}-aa^{\prime}=A^{\prime\prime},\\ ab-b^{\prime} b^{\prime\prime}=B,\\ b^{\prime} b^{\prime}-aa^{\prime\prime}=A^{\prime}\end{gathered}\]
setzt. Ist hier \(A^{\prime}=0\), aber nicht \(B=0\), so ergeben sich bei beliebiger Wahl von \(ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime}\) und \(x^{\prime\prime}\) offenbar rationale Werte für \(x\) und \(x^{\prime}\). Sind sie nicht ganz, so werden sie wenigstens durch einen geeigneten Multiplikator ganz. Für den einen Wert von \(x^{\prime\prime}\), nämlich \(x^{\prime\prime}=0\), ist der Wert von \(ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime}\) nicht beliebig, sondern muss ebenfalls \(=0\) gesetzt werden. Dann kann aber \(x^{\prime}\) beliebig gewählt werden und liefert einen rationalen Wert für \(x\). — Ist dagegen zugleich \(A^{\prime\prime}\) null und gilt \(B=0\), und ist \(A^{\prime}\) ein Quadrat \(=kk\), so zerfällt \(f=0\) offenbar in die beiden linearen Gleichungen
\[\begin{gathered}ax+b^{\prime\prime}x^{\prime}+(b^{\prime}+k)x^{\prime\prime}=0,\\ ax+b^{\prime\prime}x^{\prime}+(b^{\prime}-k)x^{\prime\prime}=0\end{gathered}\]
von denen \textit{entweder} die eine \textit{oder} die andere gelten muss. Ist hingegen unter derselben Voraussetzung \(A^{\prime}\) kein Quadrat, so hängt die Lösung der vorgelegten Gleichung offenbar von \(x^{\prime\prime}=0\) und \(ax+b^{\prime\prime}x^{\prime}=0\) ab, die \textit{zugleich} gelten müssen.
\SourceLeaf{365}

Es braucht kaum erwähnt zu werden, dass die Methode in I auch anwendbar ist, wenn \(a^{\prime}\) null ist oder \(a^{\prime\prime}=0\) gilt, und die Methode in II, wenn \(A^{\prime}=0\).

III.\ Ist dagegen weder \(a\) null, noch gilt \(A^{\prime\prime}=0\), so ist \(f=0\) gleichbedeutend mit
\[A^{\prime\prime}(ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime})^2-(A^{\prime\prime}x^{\prime}-Bx^{\prime\prime})^2+Da x^{\prime\prime}x^{\prime\prime}=0\]
wobei \(D\) die Determinante der Form \(f\) bezeichnet oder \(Da\) die Zahl \(BB-A^{\prime} A^{\prime\prime}\). Ist \(D=0\), so verhält sich die Lösung ähnlich wie am Ende des vorigen Falls. Ist nämlich \(A^{\prime\prime}\) ein Quadrat \(=kk\), so zerfällt die vorgelegte Gleichung in
\[\begin{gathered}kax+(kb^{\prime\prime}-A^{\prime\prime})x^{\prime}+(kb^{\prime}+B)x^{\prime\prime}=0,\\ kax+(kb^{\prime\prime}+A^{\prime\prime})x^{\prime}+(kb^{\prime\prime}-B)x^{\prime\prime}=0\end{gathered}\]
ist dagegen \(A^{\prime\prime}\) kein Quadrat, so muss
\[\begin{gathered}ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime}=0,\\ A^{\prime\prime}x^{\prime}-Bx^{\prime\prime}=0\end{gathered}\]
gelten. Ist aber \(D\) nicht \(=0\), so sind wir auf die Gleichung
\[A^{\prime\prime}tt-uu+Davv=0\]
geführt, deren Lösbarkeit sich nach dem vorigen Artikel entscheiden lässt. Hat diese nur die Lösung \(t=0,\ u=0,\ v=0\), so hat offenbar auch die vorgelegte keine andere Lösung als \(x=0,\ x^{\prime}=0,\ x^{\prime\prime}=0\). Ist jene aber anders lösbar, so ergeben sich aus beliebigen solchen ganzzahligen Werten von \(t,u,v\) durch die Gleichungen
\[\begin{gathered}ax+b^{\prime\prime}x^{\prime}+b^{\prime} x^{\prime\prime}=t,\\ A^{\prime\prime}x^{\prime}-Bx^{\prime\prime}=u,\\ x^{\prime\prime}=v\end{gathered}\]
wenigstens rationale Werte von \(x,x^{\prime},x^{\prime\prime}\). Enthalten diese Brüche, so erhält man durch einen geeigneten Multiplikator ganze Zahlen.

Sobald aber \textit{eine} ganzzahlige Lösung von \(f=0\) gefunden ist, kann man die Aufgabe auf Fall I zurückführen und wie dort sämtliche Lösungen auf folgende Weise angeben. Die Gleichung \(f=0\) werde durch die Werte von \(x,x^{\prime},x^{\prime\prime}\) erfüllt, nämlich \(\alpha,\alpha^{\prime},\alpha^{\prime\prime}\), die wir ohne gemeinsamen Faktor voraussetzen. Nach Art.\ 40, 279 wähle man ganze Zahlen \(\beta,\beta^{\prime},\beta^{\prime\prime},\ \gamma,\gamma^{\prime},\gamma^{\prime\prime}\) so, dass
\[\alpha(\beta^{\prime}\gamma^{\prime\prime}-\beta^{\prime\prime}\gamma^{\prime})+\alpha^{\prime}(\beta^{\prime\prime}\gamma-\beta\gamma^{\prime\prime})+\alpha^{\prime\prime}(\beta\gamma^{\prime}-\beta^{\prime}\gamma)=1\]

\SourceLeaf{366}
und es gehe \(f\) durch die Substitution
\[\begin{gathered}x=\alpha y+\beta y^{\prime}+\gamma y^{\prime\prime}.\\ x^{\prime}=\alpha^{\prime} y+\beta^{\prime} y^{\prime}+\gamma^{\prime} y^{\prime\prime},\\ x^{\prime\prime}=\alpha^{\prime\prime}y+\beta^{\prime\prime}y^{\prime}+\gamma^{\prime\prime}y^{\prime\prime}\ldots(S)\end{gathered}\]
in
\[g=cyy+c^{\prime} y^{\prime} y^{\prime}+c^{\prime\prime}y^{\prime\prime}y^{\prime\prime}+2dy^{\prime} y^{\prime\prime}+2d^{\prime} yy^{\prime\prime}+2d^{\prime\prime}yy^{\prime}\]
über. Dann ist offenbar \(c=0\), und \(g\) ist zu \(f\) äquivalent. Daher ergeben sich aus allen Lösungen von \(g=0\) durch \(S\) sämtliche ganzzahligen Lösungen von \(f=0\). Nach I sind nun alle Lösungen von \(g=0\) in den Formeln
\[\begin{gathered}y=-z(c^{\prime} pp+2dpq+c^{\prime\prime}qq),\\ y^{\prime}=2z(d^{\prime\prime}pp+d^{\prime} pq),\\ y^{\prime\prime}=2z(d^{\prime\prime}pq+d^{\prime} qq)\end{gathered}\]
enthalten. Dabei bezeichnen \(p,q\) beliebige ganze Zahlen und \(z\) eine beliebige Zahl, für die auch Brüche zugelassen sind, sofern \(y,y^{\prime},y^{\prime\prime}\) ganz bleiben. Setzt man diese Werte von \(y,y^{\prime},y^{\prime\prime}\) in \((S)\) ein, so erhält man alle ganzzahligen Lösungen von \(f=0\). — Ist zum Beispiel
\[f=xx+x^{\prime} x^{\prime}+x^{\prime\prime}x^{\prime\prime}-4x^{\prime} x^{\prime\prime}+2xx^{\prime\prime}+8xx^{\prime}\]
und hat man eine Lösung von \(f=0\), nämlich \(x=1,\ x^{\prime}=-2,\ x^{\prime\prime}=1\), so ergibt sich für \(\beta,\beta^{\prime},\beta^{\prime\prime},\ \gamma,\gamma^{\prime},\gamma^{\prime\prime}=0,1,0,0,0,1\)
\[g=y^{\prime} y^{\prime}+y^{\prime\prime}y^{\prime\prime}-4y^{\prime} y^{\prime\prime}+12yy^{\prime\prime}\]
Damit sind sämtliche ganzzahligen Lösungen von \(g=0\) in der Formel
\[\begin{gathered}y=-z(pp-4pq+qq),\\ y^{\prime}=12zpq,\\ y^{\prime\prime}=12zqq\end{gathered}\]
enthalten und somit alle Lösungen von \(f=0\) in
\[\begin{gathered}x=-z(pp-4pq+qq)\\x^{\prime}=2z(pp+2pq+qq)\\x^{\prime\prime}=-z(pp-4pq-11qq)\end{gathered}\]

\Needspace{9\baselineskip}\begin{center}Allgemeine Lösung unbestimmter Gleichungen zweiten Grades mit zwei Unbekannten durch rationale Zahlen.\end{center}

\Needspace{7\baselineskip}\Article{300}
Aus der Aufgabe des vorigen Artikels ergibt sich unmittelbar die Lösung der unbestimmten Gleichung
\[axx+2bxy+cyy+2dx+2ey+f=0\]

\SourceLeaf{367}
wenn nur rationale Werte verlangt werden. Für ganzzahlige Werte haben wir sie schon oben in Art.\ 216 und den folgenden Artikeln gelöst. Denn sämtliche rationalen Werte von \(x,y\) lassen sich als \(\frac{t}{v},\frac{u}{v}\) schreiben, wobei \(t,u,v\) ganz sind. Die Lösung jener Gleichung durch rationale Zahlen ist also offenbar gleichbedeutend mit der ganzzahligen Lösung von
\[att+2btu+cuu+2dtv+2euv+fvv=0\]
und diese stimmt mit der im vorigen Artikel behandelten Gleichung überein. Auszuschließen sind nur die Lösungen mit \(v=0\); solche können aber nicht auftreten, wenn \(bb-ac\) kein Quadrat ist. So sind zum Beispiel alle rationalen Lösungen der Gleichung
\[xx+8xy+yy+2x-4y+1=0\]
die in Art.\ 221 allgemein durch ganze Zahlen gelöst wurde, in der Formel
\[\begin{gathered}x=\frac{pp-4pq+qq}{pp-4pq-11qq},\\ y=-\frac{2pp+4pq+2qq}{pp-4pq-11qq}\end{gathered}\]
enthalten, wobei \(p,q\) beliebige ganze Zahlen sind. — Wir haben diese beiden eng verbundenen Aufgaben hier nur kurz behandelt und viele zugehörige Bemerkungen weggelassen, teils um nicht zu ausführlich zu werden, teils weil wir eine andere Lösung der Aufgabe des vorigen Artikels haben, die auf allgemeineren Grundsätzen beruht. Da ihre Darstellung eine tiefere Untersuchung der ternären Formen verlangt, müssen wir sie einer anderen Gelegenheit vorbehalten.

\clearpage
%% ---- begin sections/fifth_section_301_302.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}Über die durchschnittliche Anzahl der Geschlechter.\end{center}

\Needspace{7\baselineskip}\Article{301}
Wir kehren zu den binären Formen zurück, von denen noch mehrere be\-mer\-kens\-wer\-te Eigenschaften zu besprechen sind. Zunächst fügen wir einige Bemerkungen zur Anzahl der Geschlechter und Klassen in der eigentlich primitiven Ordnung hinzu, bei negativer Determinante in der positiven. Auf diese Ordnung beschränken wir der Kürze wegen die Untersuchung.

Die \textit{Anzahl der Geschlechter}, in die sich alle eigentlich primitiven Formen, bei ne\-ga\-ti\-ver Determinante die positiven, einer gegebenen positiven oder negativen Determinante \(\pm D\) verteilen, ist immer \(1,2,4\) oder eine höhere Potenz von \(2\). Ihr Exponent hängt von den Faktoren von \(D\) ab und lässt sich aus den vorigen Untersuchungen vollständig im Voraus bestimmen. Da in der natürlichen Zahlenreihe Primzahlen mit mehr oder weniger zusammengesetzten Zahlen vermischt sind, nimmt die Anzahl der Geschlechter bei mehreren
\SourceLeaf{368}
aufeinanderfolgenden Determinanten \(\pm D,\pm(D+1),\pm(D+2)\) usw.\ bald zu, bald ab, und diese unregelmäßige Reihe scheint keine Ordnung zu haben. Addiert man aber die Anzahlen der Geschlechter für viele aufeinanderfolgende Determinanten
\[\pm D,\quad\pm(D+1)\;\ldots\;\pm(D+m)\]
und teilt die Summe durch die Anzahl der Determinanten, so erhält man die \textit{durchschnittliche Anzahl der Geschlechter}. Diese kann man etwa der mittleren Determinante \(\pm(D+\frac12m)\) zuordnen; sie bildet eine sehr regelmäßige Folge. Dabei setzen wir nicht nur voraus, dass \(m\) hinreichend groß ist, sondern auch, dass \(D\) noch viel größer ist, sodass das Verhältnis der äußersten Determinanten \(D,D+m\) nicht zu stark von der Gleichheit abweicht. Die Regelmäßigkeit dieser Folge ist so zu verstehen: Ist \(D^{\prime}\) viel größer als \(D\), so ist die durchschnittliche Anzahl der Geschlechter um die Determinante \(\pm D^{\prime}\) merklich größer als um \(D\). Unterscheiden sich dagegen \(D,D^{\prime}\) nicht zu stark, so sind auch die durchschnittlichen Anzahlen der Geschlechter um \(D\) und \(D^{\prime}\) nahezu gleich. Ferner findet man die durchschnittliche Anzahl der Geschlechter um die positive Determinante \(+D\) stets nahezu gleich der durchschnittlichen Anzahl um die negative, und zwar umso genauer, je größer \(D\) ist. Für einen kleinen Wert ist die erste etwas größer als die zweite. Das verdeutlichen die folgenden Beispiele aus einer Klassifikationstafel der binären Formen für mehr als \(4000\) Determinanten. Unter den hundert Determinanten von \(801\) bis \(900\) gibt es \(7\), denen nur ein Geschlecht entspricht, sowie \(32,52,8,1\), denen der Reihe nach \(2,4,8.\ 16\) Geschlechter entsprechen. Insgesamt ergeben sich also \(359\) Geschlechter und damit die durchschnittliche Anzahl \(=3{,}59\). Die hundert negativen Determinanten von \(-801\) bis \(900\) ergeben \(360\) Geschlechter. Alle folgenden Beispiele stammen von negativen Determinanten. Im \(16\). Hunderter, von \(-1501\) bis \(-1600\), findet man die durchschnittliche Anzahl \(3{,}89\); im \(25\). Hunderter \(4{,}03\); im \(51\). Hunderter \(4{,}24\); aus den sechshundert Determinanten \(-9401\;\ldots -10000\) ergibt sich \(4{,}59\). Diese Beispiele zeigen, dass die durchschnittliche Anzahl der Geschlechter viel langsamer wächst als die Determinanten selbst. Nach welchem Gesetz verläuft aber diese Folge? — Eine ziemlich schwierige theoretische Untersuchung, deren Darstellung hier zu ausführlich wäre, hat ergeben, dass die durchschnittliche Anzahl der Geschlechter um die Determinante \(+D\) oder \(-D\) sehr nahe durch die Formel
\[\alpha\log D+\beta\]

\SourceLeaf{369}
\begingroup\rightskip=0pt plus 3em\relax
gegeben wird. Dabei sind \(\alpha,\beta\) Konstanten, und zwar
\[\alpha=\frac{4}{\pi\pi}=0{,}4052847346\]
wobei \(\pi\) den halben Umfang eines Kreises mit dem Radius \(1\) bezeichnet, und
\[\beta=2\alpha g+3\alpha\alpha h-\frac16\alpha\log2=0{,}8830460462\]
wobei \(g\) die Summe der Reihe
\[\begin{aligned}&1-\log(1+1)+\frac12-\log(1+\frac12)\\&\quad+\frac13-\log(1+\frac13)+\text{etc.}=0{,}5772156649\end{aligned}\]
ist (siehe Euler, \textit{Inst. Calc. Diff.}, S.\ 444), während \(h\) die Summe der Reihe
\[\frac14\log2+\frac19\log3+\frac1{16}\log4+\text{etc.}\]
ist, die durch Näherung \(=0{,}9375482543\) gefunden wurde. Aus dieser Formel folgt, dass die durchschnittliche Anzahl der Geschlechter in einer arithmetischen Folge wächst, wenn die Determinanten in einer geometrischen Folge wachsen. Für \(D=850\frac12\), \(1550\frac12,2450\frac12,5050\frac12,9700\frac12\) ergeben sich die Werte \(3{,}617;3{,}86;4{,}046;4{,}339;4{,}604\), die von den oben angegebenen Durchschnittswerten wenig abweichen. Je größer die mittlere Determinante ist und je mehr Determinanten zur Berechnung des Durchschnitts dienen, desto weniger weicht er vom Wert der Formel ab. Mit dieser Formel lässt sich auch die Summe der Anzahlen der Geschlechter für aufeinanderfolgende Determinanten \(\pm D,\pm(D+1)\ldots\pm(D+m)\) sehr nahe bestimmen, wie verschieden die äußersten \(D,D+m\) auch sein mögen: Man berechnet die jeweils zugehörigen Durchschnittswerte und addiert sie. Diese Summe ist
\[=\alpha(\log D+\log(D+1)+\text{etc.}+\log(D+m))+\beta(m+1)\]
oder hinreichend genau
\[\begin{aligned}={}&\alpha((D+m)\log(D+m)-(D-1)\log(D-1))\\&+(\beta-\alpha)(m+1)\end{aligned}\]
So ergibt sich für die Summe der Geschlechterzahlen der Determinanten \(-1\) bis \(-100\) der Wert \(=234{,}4\), während sie tatsächlich \(233\) beträgt; ebenso von \(-1\) bis \(-2000\) der Wert \(=7116{,}6\), während sie \(7112\) beträgt; von \(-9001\) bis \(-10000\), wo sie \(4595\) beträgt, gibt die Formel \(4594{,}9\). Eine solche Übereinstimmung hätte man kaum erwarten können.
\par\endgroup
\SourceLeaf{370}

\Needspace{9\baselineskip}\begin{center}Über die durchschnittliche Anzahl der Klassen.\end{center}

\Needspace{7\baselineskip}\Article{302}
Hinsichtlich der \textit{Anzahl der Klassen}, wobei stets eigentlich primitive Klassen gemeint sind, bei negativer Determinante die positiven, verhalten sich positive Determinanten ganz anders als negative. Deshalb betrachten wir beide getrennt. Sie stimmen darin überein, dass bei gegebener Determinante alle Geschlechter gleich viele Klassen enthalten. Somit ist die Gesamtzahl der Klassen gleich dem Produkt aus der Anzahl der Geschlechter und der Anzahl der Klassen in jedem Geschlecht.

Zunächst zu den negativen Determinanten: Die Anzahl der Klassen für mehrere aufeinanderfolgende Determinanten \(-D,-(D+1),-(D+2)\) usw.\ bildet eine ebenso unregelmäßige Folge wie die Anzahl der Geschlechter. Die durchschnittliche Anzahl der Klassen, die keiner Definition bedarf, wächst dagegen sehr regelmäßig, wie die folgenden Beispiele zeigen. Die hundert Determinanten von \(-500\) bis \(-600\) ergeben \(1729\) Klassen, also die durchschnittliche Anzahl \(=17{,}29\). Ebenso findet man im \(15\). Hunderter die durchschnittliche Anzahl \(28{,}26\); aus den beiden Hundertern \(24\) und \(25\) ergibt sich \(36{,}28\); aus den drei \(61,62\) und \(63\) erhält man \(58{,}50\); aus den fünf \(91\ldots95\) ergibt sich \(71{,}56\); schließlich aus den fünf \(96\ldots100\) der Wert \(73{,}54\). Diese Beispiele zeigen, dass die durchschnittliche Anzahl der Klassen zwar langsamer wächst als die Determinanten, aber viel schneller als die durchschnittliche Anzahl der Geschlechter. Bei einiger Aufmerksamkeit erkennt man, dass sie ziemlich genau im Verhältnis der Quadratwurzeln der mittleren Determinanten wächst. Tatsächlich haben wir durch eine theoretische Untersuchung gefunden, dass die durchschnittliche Anzahl der Klassen um die Determinante \(-D\) näherungsweise durch
\[\gamma\surd D-\delta\]
ausgedrückt wird. Dabei ist
\[\gamma=0{,}7467183115=\frac{2\pi}{7e}\]
wobei \(e\) die Summe der Reihe
\[1+\frac18+\frac1{27}+\frac1{64}+\frac1{125}\;\text{etc.}\]
bezeichnet.

Außerdem ist
\[\delta=0{,}2026423673=\frac2{\pi\pi}\]
Die nach dieser Formel berechneten Durchschnittswerte unterscheiden sich wenig von denen, die wir oben aus der Klassifikationstafel entnommen haben. Mit dieser Formel lässt sich auch die Summe der Anzahlen sämtlicher eigentlich primitiven Klassen, bei negativer Determinante der positiven, für
\SourceLeaf{371}
aufeinanderfolgende Determinanten \(-D,-(D+1),-(D+2)\ldots-(D+m-1)\) sehr nahe angeben, wie verschieden die äußersten auch sein mögen. Man addiert die ihnen nach der Formel zugehörigen Durchschnittswerte und erhält
\[=\gamma(\surd D+\surd(D+1)+\text{etc.}+\surd(D+m-1))-\delta m\]
oder sehr nahe
\[=\frac23\gamma((D+m-\frac12)^{\frac32}-(D-\frac12)^{\frac32})-\delta m\]
So berechnet sich zum Beispiel diese Summe für die hundert Determinanten \(-1\ldots-100\) nach der Formel \(=481{,}1\), während sie tatsächlich \(477\) beträgt. Die tausend Determinanten \(-1\ldots-1000\) liefern nach der Tafel \(15533\) Klassen, die Formel gibt \(15551{,}4\). Der zweite Tausender enthält nach der Tafel \(28595\) Klassen, die Formel gibt \(28585{,}7\); ebenso liefert der dritte Tausender tatsächlich \(37092\) Klassen, die Formel \(37074{,}3\); der zehnte Tausender gibt nach der Tafel \(72549\), nach der Formel \(72572\).

\clearpage
%% ---- begin sections/fifth_section_303_305.tex (inlined; the line after its last line continues the line that input it)
\Needspace{7\baselineskip}\Article{303}
Die nach ihren verschiedenen Klassifikationen geordnete Tafel der negativen Determinanten bietet viele weitere bemerkenswerte Beobachtungen. Bei Determinanten der Form \(-(8n+3)\) ist die Anzahl der Klassen, sowohl in allen eigentlich primitiven Geschlechtern zusammen als auch in jedem einzelnen, stets durch \(3\) teilbar, mit der einzigen Ausnahme der Determinante \(-3\). Der Grund folgt unmittelbar aus Art.\ 256, VI. Bei Determinanten, deren Formen nur ein Geschlecht bilden, ist die Anzahl der Klassen stets ungerade. Für eine solche Determinante gibt es nämlich nur eine ambige Klasse, die Hauptklasse. Die übrigen Klassen treten paarweise entgegengesetzt auf; ihre Anzahl muss also gerade und damit die Gesamtzahl ungerade sein. Diese letzte Eigenschaft gilt auch für positive Determinanten. — Ferner scheint die Reihe der Determinanten, denen dieselbe gegebene Klassifikation entspricht, also eine gegebene Anzahl sowohl der Geschlechter als auch der Klassen, stets abzubrechen. Diese ziemlich überraschende Beobachtung erläutern wir an einigen Beispielen. Die erste, römische Zahl bezeichnet die Anzahl der eigentlich primitiven Geschlechter, bei negativer Determinante der positiven; die folgende die Anzahl der Klassen in jedem Geschlecht. Danach folgt die Reihe der Determinanten mit dieser Klassifikation; ihr negatives Vorzeichen ist der Kürze wegen weggelassen.

\SourceLeaf{372}

\begin{center}\begin{tabularx}{\textwidth}{@{}r@{\quad}X@{}}
I. 1\;\ldots & 1, 2, 3, 4, 7\\[2pt]
I. 3\;\ldots & 11, 19, 23, 27, 31, 43, 67, 163\\[2pt]
I. 5\;\ldots & 47, 79, 103. 127\\[2pt]
I. 7\;\ldots & 71, 151, 223, 343, 463, 487\\[2pt]
II. 1\;\ldots & 5, 6, 8, 9, 10, 12, 13, 15, 16, 18, 22, 25, 28, 37, 58\\[2pt]
II. 2\;\ldots & 14, 17, 20, 32, 34, 36, 39, 46, 49, 52, 55, 63, 64, 73, 82, 97, 100, 142, 148, 193\\[2pt]
IV. 1\;\ldots & 21, 24, 30, 33, 40, 42, 45, 48, 57, 60, 70, 72, 78, 85, 88, 93, 102, 112, 130, 133, 177, 190, 232, 253\\[2pt]
VIII. 1\;\ldots & 105, 120, 165, 168, 210, 240, 273, 280, 312, 330, 345. 357, 385, 408, 462, 520, 760\\[2pt]
XVI. 1\;\ldots & 840, 1320, 1365, 1848\\[2pt]
\end{tabularx}\end{center}
Ebenso findet man \(20\) Determinanten, die größte \(=-1423\), mit der Klassifikation I.~9; \(4\), die größte \(=-1303\), mit der Klassifikation I.~11 usw.\ Den Klassifikationen II.~3; II.~4; II.~5; IV.~2 entsprechen der Reihe nach nicht mehr als \(48,31,44,69\) Determinanten, deren größte \(-652,-862,-1318\), \(-1012\) sind. Die Tafel, der wir diese Beispiele entnommen haben, ist weit über die größten hier vorkommenden Determinanten hinaus fortgesetzt worden\HistoricalNote{\ensuremath{\ast})}{Während des Drucks ist sie \textit{ohne Unterbrechung} bis \(-3000\) fortgesetzt, außerdem durch den ganzen zehnten Tausender und mehrere andere verstreute Hunderter, dazu sehr viele sorgfältig ausgewählte einzelne Determinanten.}, ohne dass weitere zu diesen Klassifikationen gehörige Determinanten aufgetreten wären. Daher scheint kein Zweifel, dass die angegebenen Reihen wirklich abgebrochen sind, und nach Analogie darf man denselben Schluss auf jede andere Klassifikation ausdehnen. Da sich zum Beispiel im ganzen zehnten Tausender der Determinanten keine mit weniger als \(24\) Klassen gezeigt hat, ist es höchst wahrscheinlich, dass die Klassifikationen I.~23; I.~21 usw.; II.~11; II.~10 usw.; IV.~5; IV.~4; IV.~3; VIII.~2 schon vor \(-9000\) aufgehört haben oder wenigstens nur sehr wenigen Determinanten jenseits von \(-10000\) zukommen. \textit{Strenge} Beweise dieser Beobachtungen scheinen aber sehr schwierig. — Nicht weniger bemerkenswert ist, dass alle Determinanten, deren Formen sich auf \(32\) oder mehr Geschlechter verteilen, mindestens zwei Klassen in jedem Geschlecht haben. Die Klassifikationen XXXII.~1, LXIV. 1 usw.\ fallen also ganz weg; der kleinsten solchen Determinante, \(-9240\), entspricht XXXII.~2. Es erscheint ziemlich wahrscheinlich, dass mit wachsender Anzahl der Geschlechter immer mehr Klassifikationen wegfallen. In dieser Hinsicht sind die oben angegebenen \(65\) Determinanten,
\SourceLeaf{373}
denen die Klassifikationen I.~1; II.~1; IV.~1; VIII.~1; XVI.~1 entsprechen, sehr bemerkenswert. Man sieht leicht, dass sie alle und nur sie die beiden besonderen Eigenschaften haben, dass sämtliche zugehörigen Formenklassen ambig sind und beliebige Formen desselben Geschlechts notwendig sowohl eigentlich als auch uneigentlich äquivalent sind. Dieselben \(65\) Zahlen hat übrigens schon der berühmte Euler unter einem etwas anderen, unten zu erwähnenden Gesichtspunkt und mit einem leicht zu beweisenden Kriterium angegeben: \textit{Nouv. Mém. de l’Ac. de Berlin}, 1776, S.\ 338.

\Needspace{7\baselineskip}\Article{304}
Die Anzahl der eigentlich primitiven Klassen binärer Formen mit einer positiven Determinante, die eine \textit{Quadratzahl} \(kk\) ist, lässt sich vollständig im Voraus angeben. Sie ist gleich der Anzahl der zu \(2k\) teilerfremden und darunterliegenden Zahlen. Daraus folgt durch nicht schwierige, hier aber zu übergehende Überlegungen, dass sich die durchschnittliche Anzahl der Klassen für solche Determinanten um \(kk\) näherungsweise durch \(\frac{8k}{\pi\pi}\) ausdrückt. — Positive nichtquadratische Determinanten zeigen in dieser Hinsicht aber ganz besondere Erscheinungen. Eine kleine Klassenanzahl, zum Beispiel die Klassifikation I.~1 oder I.~3 oder II.~1 usw., tritt bei negativen und quadratischen Determinanten nur für kleine Werte auf und hört bald ganz auf. Dagegen liefert der weitaus größte Teil der positiven nichtquadratischen Determinanten, wenigstens der nicht sehr großen, Klassifikationen mit nur einer Klasse in jedem Geschlecht, sodass I.~3; I.~5; II.~2; II.~3; IV.~2 usw.\ sehr selten sind. So findet man zum Beispiel unter den \(90\) nichtquadratischen Determinanten unter \(100\) deren \(11,48,27\) mit den Klassifikationen I.~1, II.~1, IV.~1 der Reihe nach. Nur eine, \((37)\), hat I.~3; zwei, \((34\text{ und }82)\), haben II.~2; eine, \((79)\), hat II.~3. Mit wachsenden Determinanten werden größere Klassenanzahlen aber allmählich häufiger. Unter den \(96\) nichtquadratischen Determinanten von \(101\) bis \(200\) haben zwei, \((101,197)\), I.~3; vier, \((145,146,178,194)\), II.~2; drei, \((141,148,189)\), II.~3. Von den \(197\) Determinanten von \(801\) bis \(1000\) haben drei I.~3; vier II.~2; vierzehn II.~3; zwei II.~5; zwei II.~6; fünfzehn IV.~2; sechs IV.~3; zwei IV.~4; vier VIII.~2; die übrigen \(145\) haben eine Klasse in jedem Geschlecht. — Es wäre eine interessante, des Scharfsinns der Mathematiker würdige Frage, nach welchem Gesetz die Determinanten mit einer Klasse in jedem Geschlecht immer seltener werden. Bisher können wir weder theoretisch entscheiden noch aus Beobachtungen mit hinreichender Sicherheit vermuten, ob sie schließlich ganz abbrechen, was allerdings wenig wahrscheinlich erscheint, oder wenigstens \textit{unendlich selten} werden oder ob ihre Häufigkeit sich immer mehr
\SourceLeaf{374}
einer festen Grenze nähert. Die durchschnittliche Anzahl der Klassen wächst nur wenig schneller als die Anzahl der Geschlechter und weit langsamer als die Quadratwurzeln der Determinanten. Zwischen \(800\) und \(1000\) findet man sie \(=5,01\). Diesen Beobachtungen sei eine weitere hinzugefügt, die die Analogie zwischen positiven und negativen Determinanten gewissermaßen wiederherstellt. Wir haben nämlich gefunden, dass bei positiver Determinante \(D\) weniger die Klassenanzahl selbst als vielmehr ihr Produkt mit dem Logarithmus von \(t+u\surd D\), wobei \(t,u\) die kleinsten, von \(1,0\) verschiedenen Lösungen der Gleichung \(tt-Duu=1\) sind, der Klassenanzahl bei negativer Determinante in mehreren, hier nicht näher auszuführenden Beziehungen entspricht. Der Durchschnittswert dieses Produkts wird ebenso genau durch eine Formel der Gestalt \(m\surd D-n\) ausgedrückt. Die Werte der Konstanten \(m,n\) konnten wir bisher aber nicht theoretisch bestimmen. Soweit man aus dem Vergleich einiger Hunderter von Determinanten schließen darf, scheint \(m\) wenig von \(2\frac13\) abzuweichen. — Über die Grundsätze der vorigen Untersuchungen zu Durchschnittswerten von Größen, die keinem analytischen Gesetz folgen, sich einem solchen aber asymptotisch immer mehr nähern, behalten wir uns eine ausführlichere Behandlung bei anderer Gelegenheit vor. Wir gehen nun zu einer anderen Untersuchung über, die verschiedene eigentlich primitive Klassen derselben Determinante miteinander vergleicht und diesen langen Abschnitt abschließt.

\Needspace{10\baselineskip}\begin{center}\textit{Ein besonderer Algorithmus für eigentlich primitive Klassen: reguläre und irreguläre Determinanten usw.}\end{center}

\Needspace{7\baselineskip}\Article{305}
\textsc{Satz.} \textit{Es bezeichne \(K\) die Hauptklasse der Formen einer gegebenen Determinante \(D\) und \(C\) eine beliebige andere Klasse im Hauptgeschlecht der Formen derselben Determinante. Ferner seien \(2C,3C, 4C\) usw.\ die Klassen, die durch Verdopplung, Verdreifachung, Vervierfachung usw.\ der Klasse \(C\) entstehen, wie in Art.\ \(249\). Setzt man die Folge \(C,2C,3C\) usw.\ weit genug fort, so erreicht man schließlich eine mit \(K\) identische Klasse. Ist \(mC\) die erste mit \(K\) identische Klasse und die Gesamtzahl der Klassen im Hauptgeschlecht \(=n\), so gilt entweder \(m=n\), oder \(m\) ist ein echter Teiler von \(n\).}

\textit{Beweis.} I.\ Alle Klassen \(K,C,2C,3C\) usw.\ gehören notwendig zum Hauptgeschlecht, nach Art.\ \(247\). Daher können die ersten \(n+1\) Klassen dieser Reihe, \(K,C,2C\ldots nC\), offenbar nicht alle verschieden sein. Also ist entweder \(K\) mit einer der Klassen \(C,2C,3C\ldots nC\) identisch, oder wenigstens zwei dieser Klassen sind miteinander identisch.
\SourceLeaf{375}
Es sei \(rC=sC\) und \(r>s\). Dann gilt auch
\[\begin{gathered}(r-1)C=(s-1)C,\quad(r-2)C=(s-2)C\\\text{usw. und }(r+1-s)C=C\end{gathered}\]
also \((r-s)C=K\). \textit{Damit ist die erste Behauptung bewiesen.}

II.\ Daraus folgt auch unmittelbar entweder \(m=n\) oder \(m<n\). Es bleibt nur zu zeigen, dass im zweiten Fall \(m\) ein echter Teiler von \(n\) ist. Da die Klassen
\[K,C,2C\ldots(m-1)C,\text{ deren Gesamtheit wir mit }\mathfrak C\]
bezeichnen, in diesem Fall das Hauptgeschlecht noch nicht ausschöpfen, sei \(C^{\prime}\) eine Klasse dieses Geschlechts, die nicht in \(\mathfrak C\) enthalten ist. Wir betrachten die Gesamtheit der Klassen, die durch Zusammensetzung von \(C^{\prime}\) mit den einzelnen Klassen in \(\mathfrak C\) entstehen, nämlich
\[C^{\prime},C^{\prime}+C,C^{\prime}+2C\ldots C^{\prime}+(m-1)C\text{, mit der Bezeichnung }\mathfrak C^{\prime}\]
Offenbar sind alle Klassen in \(\mathfrak C^{\prime}\) sowohl voneinander als auch von allen in \(\mathfrak C\) verschieden und gehören zum Hauptgeschlecht. Schöpfen also \(\mathfrak C\) und \(\mathfrak C^{\prime}\) dieses Geschlecht aus, so gilt \(n=2m\), andernfalls \(2m<n\). Im zweiten Fall sei \(C^{\prime\prime}\) eine Klasse des Hauptgeschlechts, die weder in \(\mathfrak C\) noch in \(\mathfrak C^{\prime}\) enthalten ist. Man betrachte die Gesamtheit der Klassen, die durch Zusammensetzung von \(C^{\prime\prime}\) mit den einzelnen Klassen in \(\mathfrak C\) entstehen, also
\[C^{\prime\prime},C^{\prime\prime}+C,C^{\prime\prime}+2C\ldots C^{\prime\prime}+(m-1)C\text{, mit der Bezeichnung }\mathfrak C^{\prime\prime}\]
Diese sind offenbar alle voneinander und von allen in \(\mathfrak C\) und \(\mathfrak C^{\prime}\) verschieden und gehören zum Hauptgeschlecht. Wenn daher \(\mathfrak C,\mathfrak C^{\prime},\mathfrak C^{\prime\prime}\) dieses Geschlecht ausschöpfen, ist \(n=3m\), andernfalls \(n>3m\). Dann zeigt eine ebenso behandelte weitere Klasse \(C^{\prime\prime\prime}\) des Hauptgeschlechts, die weder in \(\mathfrak C,\mathfrak C^{\prime}\) noch in \(\mathfrak C^{\prime\prime}\) enthalten ist, dass entweder \(n=4m\) oder \(n>4m\) gilt, und so weiter. Da \(n\) und \(m\) endliche Zahlen sind, wird das Hauptgeschlecht schließlich notwendig ausgeschöpft. Dann ist \(n\) ein Vielfaches von \(m\), oder \(m\) ein echter Teiler von \(n\). \textit{Damit ist die zweite Behauptung bewiesen.}

\begingroup\rightskip=0pt plus 3em\relax
\textit{Beispiel.} Es sei \(D=-356,\ C=(5,2,72)\)\HistoricalNote{\ensuremath{\ast})}{Klassen werden hier stets durch die in ihnen enthaltenen einfachsten \textit{Formen} bezeichnet.}. Dann findet man \(2C=(20,8,21), 3C=(4,0,89),\ 4C=(20,-8,21),\ 5C=(5,-2,72),\ 6C=(1,0,356).\) Hier
\SourceLeaf{376}
ist also \(m=6\), während \(n\) bei dieser Determinante \(12\) ist. Wählt man für \(C^{\prime}\) die Klasse \((8,2,45)\), so sind die übrigen fünf Klassen in \(\mathfrak C^{\prime}\) gleich \((9,-2,40)\), \((9,2,40)\), \((8,-2,45)\), \((17,1,21)\), \((17,-1,21)\).
\par\endgroup

\clearpage
%% ---- begin sections/fifth_section_306_307.tex (inlined; the line after its last line continues the line that input it)
\Needspace{7\baselineskip}\Article{306}
Der Beweis des vorigen Satzes ist den Beweisen in Art.\ \(45,49\) ganz analog. Tatsächlich hat die Theorie der Multiplikation von Klassen in jeder Hinsicht große Ähnlichkeit mit dem in Abschnitt III behandelten Gegenstand. Die Grenzen dieses Werks erlauben aber nicht, diese Theorie hier so ausführlich zu verfolgen, wie sie es verdient. Deshalb fügen wir nur wenige Bemerkungen hinzu, übergehen auch die Beweise, die längere Vorbereitungen erfordern würden, und behalten uns eine umfassendere Untersuchung für eine andere Gelegenheit vor.

I.\ Setzt man die Reihe \(K,C,2C,3C\) usw.\ über \((m-1)C\) hinaus fort, so treten dieselben Klassen wieder auf:
\[mC=K,\quad(m+1)C=C,\quad(m+2)C=2C\text{ usw.}\]
Allgemein sind, wenn man der Übersicht wegen \(K\) als \(0C\) betrachtet, die Klassen \(gC,g^{\prime}C\) identisch oder verschieden, je nachdem \(g\) und \(g^{\prime}\) nach dem Modul \(m\) kongruent oder inkongruent sind. Die Klasse \(nC\) ist also stets mit der Hauptklasse \(K\) identisch.

II.\ Die Gesamtheit der Klassen \(K,C,2C\ldots(m-1)C\), die wir oben mit \(\mathfrak C\) bezeichnet haben, nennen wir die \textit{Periode} der Klasse \(C\). Diesen Ausdruck darf man nicht mit den \textit{Perioden reduzierter Formen} positiver nichtquadratischer Determinante verwechseln, die in Art.\ \(186\) und den folgenden Artikeln behandelt wurden. Offenbar entsteht durch Zusammensetzung beliebig vieler Klassen derselben Periode wieder eine Klasse dieser Periode:
\[gC+g^{\prime}C+g^{\prime\prime}C\text{ usw.}=(g+g^{\prime}+g^{\prime\prime}+\text{usw.})C\]

III.\ Da \(C+(m-1)C=K\), sind die Klassen \(C\) und \((m-1)C\) entgegengesetzt, ebenso \(2C\) und \((m-2)C\), \(3C\) und \((m-3)C\) usw.\ Ist also \(m\) gerade, so ist die Klasse \(\tfrac12mC\) sich selbst entgegengesetzt und damit \textit{ambig}. Kommt umgekehrt in \(\mathfrak C\) außer \(K\) eine weitere ambige Klasse vor, etwa \(gC\), so gilt \(gC=(m-g)C\), also \(g=m-g=\tfrac12m\). Daraus folgt: Ist \(m\) gerade, so kann es außer \(K\) und \(\tfrac12mC\) keine weitere ambige Klasse geben;
\SourceLeaf{377}
ist dagegen \(m\) ungerade, so kann außer \(K\) keine weitere in \(\mathfrak C\) enthalten sein.

IV.\ Die Periode einer Klasse \(hC\), die in \(\mathfrak C\) enthalten ist, sei
\[K,hC,2hC,3hC\ldots(m^{\prime}-1)hC\]
Dann ist offenbar \(m^{\prime}h\) das kleinste Vielfache von \(h\), das durch \(m\) teilbar ist. Sind also \(m\) und \(h\) teilerfremd, so ist \(m^{\prime}=m\), und die beiden Perioden enthalten dieselben Klassen in verschiedener Reihenfolge. Bezeichnet allgemein \(\mu\) den größten gemeinsamen Teiler von \(m,h\), so ist \(m^{\prime}=\frac m\mu\). Die Anzahl der Klassen in der Periode einer beliebigen Klasse aus \(\mathfrak C\) ist daher entweder \(m\) oder ein echter Teiler von \(m\). Und zwar haben so viele Klassen in \(\mathfrak C\) Perioden mit \(m\) Gliedern, wie unter den Zahlen \(0,1,2\ldots m-1\) zu \(m\) teilerfremd sind, also \(\varphi m\) mit dem Zeichen aus Art.\ \(39\). Allgemein haben so viele Klassen in \(\mathfrak C\) Perioden mit \(\frac m\mu\) Gliedern, wie unter den Zahlen \(0,1,2\ldots m-1\) den größten gemeinsamen Teiler \(\mu\) mit \(m\) haben. Ihre Anzahl ist offenbar \(\varphi\frac m\mu\). Gilt also \(m=n\), das heißt, ist das \textit{ganze} Hauptgeschlecht in \(\mathfrak C\) enthalten, so gibt es in diesem Geschlecht genau \(\varphi n\) Klassen, deren Perioden dasselbe ganze Geschlecht umfassen, und \(\varphi e\) Klassen, deren Perioden aus \(e\) Gliedern bestehen, wobei \(e\) einen beliebigen Teiler von \(n\) bezeichnet. Dieser Schluss gilt allgemein, wenn im Hauptgeschlecht eine Klasse vorkommt, deren Periode aus \(n\) Gliedern besteht.

V.\ Unter derselben Voraussetzung lässt sich das System der Klassen des Hauptgeschlechts am zweckmäßigsten ordnen, indem man eine Klasse mit einer Periode von \(n\) Gliedern gewissermaßen als \textit{Basis} wählt und die Klassen des Hauptgeschlechts in der Reihenfolge ihrer Periode anordnet. Gibt man dann der Hauptklasse den \textit{Index} \(0\), der als Basis gewählten Klasse den Index \(1\) usw., so lässt sich allein durch Addition der Indizes feststellen, welche Klasse aus der Zusammensetzung beliebiger Klassen des Hauptgeschlechts entsteht. Hier ein Beispiel für die Determinante \(-356\), bei dem wir die Klasse \((9,2,40)\) als Basis gewählt haben:
\begin{center}\begin{tabular}{rl|rl|rl}
\(0\) & \((1,0,356)\) & \(4\) & \((20,8,21)\) & \(8\) & \((20,-8,21)\)\\[2pt]
\(1\) & \((9,2,40)\) & \(5\) & \((17,1,21)\) & \(9\) & \((8,2,45)\)\\[2pt]
\(2\) & \((5,2,72)\) & \(6\) & \((4,0,89)\) & \(10\) & \((5,-2,72)\)\\[2pt]
\(3\) & \((8,-2,45)\) & \(7\) & \((17,-1,21)\) & \(11\) & \((9,-2,40)\)\\[2pt]
\end{tabular}\end{center}

\SourceLeaf{378}

VI.\ Sowohl die Analogie mit Abschnitt III als auch die Untersuchung von mehr als \(200\) negativen und noch weit mehr positiven nichtquadratischen Determinanten mögen es höchst wahrscheinlich erscheinen lassen, dass jene Voraussetzung für \textit{alle} Determinanten gilt. Ein solcher Schluss wäre trotzdem falsch und würde durch Fortsetzung der Klassifikationstafel widerlegt. Der Kürze wegen nennen wir die Determinanten, bei denen das ganze Hauptgeschlecht in einer einzigen Periode enthalten sein kann, \textit{regulär}, die übrigen, bei denen das nicht möglich ist, \textit{irregulär}. Dieser Gegenstand scheint zu den tiefsten Geheimnissen der höheren Arithmetik zu gehören und Raum für äußerst schwierige Untersuchungen zu lassen. Hier können wir ihn nur durch wenige Bemerkungen erläutern, denen wir die folgende allgemeine voranstellen.

VII.\ Gibt es im Hauptgeschlecht Klassen \(C,C^{\prime}\), deren Perioden aus \(m,m^{\prime}\) Klassen bestehen, und ist \(M\) die kleinste durch \(m\) und \(m^{\prime}\) teilbare Zahl, so gibt es in demselben Geschlecht auch Klassen, deren Perioden \(M\) Glieder enthalten. Man zerlege \(M\) in zwei teilerfremde Faktoren \(r,r^{\prime}\), deren erster \((r)\) die Zahl \(m\), deren zweiter \((r^{\prime})\) die Zahl \(m^{\prime}\) teilt, wie in Art.\ \(73\). Dann hat die Klasse \(\frac mrC+\frac{m^{\prime}}{r^{\prime}}C^{\prime}=C^{\prime\prime}\) die verlangte Eigenschaft. Bestehe nämlich die Periode der Klasse \(C^{\prime\prime}\) aus \(g\) Gliedern, so gilt
\[\begin{aligned}K=grC^{\prime\prime}&=gmC+\frac{grm^{\prime}}{r^{\prime}}C^{\prime}\\&=K+\frac{grm^{\prime}}{r^{\prime}}C^{\prime}=\frac{grm^{\prime}}{r^{\prime}}C^{\prime}\end{aligned}\]
also muss \(\frac{grm^{\prime}}{r^{\prime}}\) durch \(m^{\prime}\) teilbar sein oder \(gr\) durch \(r^{\prime}\) und damit auch \(g\) durch \(r^{\prime}\). Ganz ebenso findet man \(g\) durch \(r\) teilbar und daher auch durch \(rr^{\prime}=M\). Da aber offenbar \(MC^{\prime\prime}=K\), ist auch \(M\) durch \(g\) teilbar. Also gilt notwendig \(M=g\). Daraus folgt leicht, dass die \textit{größte} Anzahl von Klassen in einer Periode bei gegebener Determinante durch die Klassenanzahl jeder anderen Periode einer Klasse desselben Hauptgeschlechts teilbar ist. Zugleich lässt sich daraus eine Methode gewinnen, eine Klasse mit möglichst großer Periode zu finden, die also bei regulärer Determinante das ganze Hauptgeschlecht umfasst. Sie ist der Methode der Art.\ \(73,74\) ganz analog, obwohl sich die Arbeit in der Praxis durch verschiedene Kunstgriffe verkürzen lässt. Der Quotient aus \(n\) und der Klassenanzahl der größten Periode ist für reguläre Determinanten \(1\), für irreguläre aber stets eine ganze Zahl größer als \(1\). Bei diesen eignet er sich besonders gut, die verschiedenen Arten der Irregularität auszudrücken, und kann deshalb \textit{Irregularitätsexponent} heißen.
\SourceLeaf{379}

VIII.\ Bisher gibt es keine allgemeine Regel, mit der sich reguläre von irregulären Determinanten im Voraus unterscheiden lassen, zumal unter den letzten sowohl Primzahlen als auch zusammengesetzte Zahlen vorkommen. Einige besondere Beobachtungen müssen hier also genügen. Enthält das Hauptgeschlecht mehr als zwei ambige Klassen, so ist die Determinante sicher irregulär und der Irregularitätsexponent gerade. Gibt es in diesem Geschlecht dagegen nur eine oder zwei, so ist die Determinante entweder regulär oder wenigstens ihr Irregularitätsexponent ungerade. Alle negativen Determinanten der Form \(-(216k+27)\), mit der einzigen Ausnahme \(-27\), sind irregulär, und ihr Irregularitätsexponent ist durch \(3\) teilbar. Dasselbe gilt für negative Determinanten der Formen \(-(1000k+75)\) und \(-(1000k+675)\), mit der einzigen Ausnahme \(-75\), und für unendlich viele andere. Ist der Irregularitätsexponent eine Primzahl \(p\) oder wenigstens durch \(p\) teilbar, so ist \(n\) durch \(pp\) teilbar. Hat also \(n\) keinen quadratischen Teiler, so ist die Determinante sicher regulär. Nur bei positiven Determinanten, die \textit{Quadratzahlen} \(ee\) sind, lässt sich stets im Voraus erkennen, ob sie regulär oder irregulär sind. Regulär sind sie, wenn \(e\) gleich \(1\) oder \(2\), eine ungerade Primzahl oder eine Potenz einer ungeraden Primzahl ist; in allen übrigen Fällen sind sie irregulär. Bei negativen Determinanten werden die irregulären mit wachsender Determinante immer häufiger. \textit{Zum Beispiel} findet man im ganzen ersten Tausender dreizehn irreguläre: ohne negatives Vorzeichen \(576,580,820,884,900\) mit dem Irregularitätsexponenten \(2\) sowie \(243,307,339,459,675,755,891,974\) mit dem Irregularitätsexponenten \(3\). Im zweiten Tausender wurden \(13\) mit dem Exponenten \(2\) und \(15\) mit dem Exponenten \(3\) gefunden; im zehnten Tausender \(31\) mit dem Exponenten \(2\) und \(32\) mit dem Exponenten \(3\). Ob Determinanten mit einem Irregularitätsexponenten größer als \(3\) unter \(-10000\) vorkommen, lässt sich noch nicht entscheiden. Jenseits dieser Grenze können beliebige gegebene Exponenten vorkommen. Es ist sehr wahrscheinlich, dass mit wachsenden Determinanten das Verhältnis der Häufigkeit irregulärer negativer Determinanten zu der regulärer sich immer mehr einer festen Zahl nähert. Diese zu bestimmen wäre des Scharfsinns der Mathematiker sehr würdig. — Bei positiven nichtquadratischen Determinanten sind irreguläre viel seltener. Mit geradem Irregularitätsexponenten gibt es sicher unendlich viele, \textit{zum Beispiel} \(3026\), bei der er \(2\) ist. Es scheint auch kein Zweifel, dass solche mit ungeradem Irregularitätsexponenten vorkommen, obwohl wir zugeben müssen, dass uns bisher keine begegnet ist.

IX.\ Die zweckmäßigste Anordnung des Systems der Klassen im Hauptgeschlecht einer irregulären Determinante können wir hier der Kürze wegen nicht behandeln. Wir bemerken nur: Da eine einzige Basis hier nicht genügt, muss man zwei
\SourceLeaf{380}
oder sogar noch mehr Klassen wählen, aus deren Multiplikation und Zusammensetzung alle Klassen entstehen. Daraus ergeben sich \textit{doppelte oder mehrfache Indizes}, die ungefähr denselben Zweck erfüllen wie die einfachen bei regulären Determinanten. Dies behandeln wir ein anderes Mal ausführlicher.

X.\ Schließlich bemerken wir, dass alle in diesem und dem vorigen Artikel betrachteten Eigenschaften vor allem von der Zahl \(n\) abhängen, die eine ähnliche Rolle spielt wie \(p-1\) in Abschnitt III. Daher verdient diese Zahl die größte Aufmerksamkeit, und eine allgemeine Beziehung zwischen ihr und der zugehörigen Determinante zu entdecken wäre höchst wünschenswert. Bei dieser sehr wichtigen Frage halten wir es umso weniger für angebracht, die Hoffnung aufzugeben, als es bereits gelungen ist, den Durchschnittswert des Produkts aus \(n\) und der im Voraus bestimmbaren Geschlechteranzahl wenigstens bei negativen Determinanten durch eine analytische Formel auszudrücken, in Art.\ \(302\).

\Needspace{7\baselineskip}\Article{307}
Die Untersuchungen der vorigen Artikel umfassen nur die Klassen des Hauptgeschlechts. Sie genügen daher sowohl für positive Determinanten mit nur einem Geschlecht überhaupt als auch für negative mit nur einem positiven Geschlecht, wenn wir das negative nicht berücksichtigen wollen. Es bleibt, auch über die übrigen eigentlich primitiven Geschlechter einige Bemerkungen hinzuzufügen.

I.\ Gibt es in einem Geschlecht \(G^{\prime}\), das vom Hauptgeschlecht \(G\) derselben Determinante verschieden ist, eine ambige Klasse, so gibt es darin ebenso viele wie in \(G\). Die ambigen Klassen in \(G\) seien \(L\), \(M,N\) usw., darunter auch die Hauptklasse \(K\), in \(G^{\prime}\) dagegen \(L^{\prime},M^{\prime},N^{\prime}\) usw.\ Ihre Gesamtheiten seien der Reihe nach \(A\) und \(A^{\prime}\). Da offenbar alle Klassen \(L+L^{\prime},\ M+L^{\prime},\ N+L^{\prime}\) usw.\ ambig und verschieden sind, zu \(G^{\prime}\) gehören und somit in \(A^{\prime}\) enthalten sein müssen, kann die Klassenanzahl in \(A^{\prime}\) sicher nicht kleiner sein als in \(A\). Ebenso sind die Klassen \(L^{\prime}+L^{\prime}\), \(M^{\prime}+L^{\prime},\ N^{\prime}+L^{\prime}\) usw.\ verschieden und ambig, gehören zu \(G\) und sind also in \(A\) enthalten. Daher kann die Klassenanzahl in \(A\) nicht kleiner sein als in \(A^{\prime}\). Die Klassenanzahlen in \(A\) und \(A^{\prime}\) sind somit notwendig gleich.

II.\ Da die Gesamtzahl der ambigen Klassen gleich der Anzahl der Geschlechter ist, nach Art.\ \(261,287\) III, muss offenbar, wenn es in \(G\) nur eine ambige
\SourceLeaf{381}
Klasse gibt, \textit{jedes} Geschlecht eine ambige Klasse enthalten. Gibt es in \(G\) zwei, so enthält die Hälfte aller Geschlechter je zwei, die übrigen keine. Sind schließlich in \(G\) mehr enthalten, etwa \(a\)\HistoricalNote{\ensuremath{\ast})}{Dies kann nur bei irregulären Determinanten geschehen, und \(a\) ist dann stets eine Zweierpotenz.}, so enthält der \(a\)-te Teil aller Geschlechter je \(a\) ambige Klassen, die übrigen keine.

III.\ Für den Fall, dass \(G\) zwei ambige Klassen enthält, seien \(G,G^{\prime},G^{\prime\prime}\) usw.\ die Geschlechter mit je zwei und \(H,H^{\prime},H^{\prime\prime}\) usw.\ die ohne ambige Klassen. Die Gesamtheit der ersten sei \(\mathfrak G\), die der letzten \(\mathfrak H\). Da durch Zusammensetzung zweier ambiger Klassen stets eine ambige Klasse entsteht, nach Art.\ \(249\), ergibt sich durch Zusammensetzung zweier Geschlechter aus \(\mathfrak G\) offenbar stets ein Geschlecht aus \(\mathfrak G\). Daraus folgt weiter, dass die Zusammensetzung eines Geschlechts aus \(\mathfrak G\) mit einem aus \(\mathfrak H\) ein Geschlecht aus \(\mathfrak H\) ergibt. Denn gehörte \textit{zum Beispiel} \(G^{\prime}+H\) nicht zu \(\mathfrak H\), sondern zu \(\mathfrak G\), so müsste auch \(G^{\prime}+H+G^{\prime}\) zu \(\mathfrak G\) gehören. \textit{Das ist ein Widerspruch}, da \(G^{\prime}+G^{\prime}=G\) und somit \(G^{\prime}+H+G^{\prime}=H\). Schließlich sieht man leicht, dass die Geschlechter \(G+H\), \(G^{\prime}+H,\ G^{\prime\prime}+H\) usw.\ zusammen mit \(H+H,\ H^{\prime}+H,\ H^{\prime\prime}+H\) usw.\ alle verschieden und daher mit \(\mathfrak G\) und \(\mathfrak H\) zusammengenommen identisch sind. Nach dem gerade Bewiesenen gehören aber die Geschlechter \(G+H,\ G^{\prime}+H,\ G^{\prime\prime}+H\) usw.\ alle zu \(\mathfrak H\) und schöpfen diese Gesamtheit also aus. Daher müssen die übrigen \(H+H,\ H^{\prime}+H\), \(H^{\prime\prime}+H\) usw.\ sämtlich zu \(\mathfrak G\) gehören. \textit{Das heißt}, die Zusammensetzung zweier Geschlechter aus \(\mathfrak H\) ergibt also stets ein Geschlecht aus \(\mathfrak G\).

IV.\ Ist \(E\) eine Klasse des Geschlechts \(V\), das vom Hauptgeschlecht \(G\) verschieden ist, so gehören offenbar \(2E,4E\), \(6E\) usw.\ alle zu \(G\), dagegen \(3E,5E,7E\) usw.\ zu \(V\). Besteht die Periode der Klasse \(2E\) aus \(m\) Gliedern, so ist in der Reihe \(E,2E,3E\) usw.\ offenbar die Klasse \(2mE\) und keine frühere mit \(K\) identisch. Die Periode der Klasse \(E\) besteht also aus \(2m\) Gliedern. Daher ist die Gliederzahl der Periode einer beliebigen Klasse außerhalb des Hauptgeschlechts entweder \(2n\) oder ein echter Teiler von \(2n\), wobei \(n\) die Anzahl der Klassen in jedem Geschlecht bezeichnet.

V.\ Es sei \(C\) eine gegebene Klasse des Hauptgeschlechts \(G\) und \(E\) eine Klasse eines Geschlechts \(V\), aus deren Verdopplung \(C\) entsteht; eine solche gibt es stets nach Art.\ \(286\). Ferner seien sämtliche ambigen Klassen, eigentlich primitiv und von derselben Determinante, \(K,K^{\prime},K^{\prime\prime}\) usw.\ Dann sind \textit{alle} Klassen, aus deren
\SourceLeaf{382}
Verdopplung \(C\) entsteht, die folgenden: \(E\ (=E+K),\ E+K^{\prime},\ E+K^{\prime\prime}\) usw.\ Ihre Gesamtheit sei \(\mathfrak Q\). Die Anzahl dieser Klassen ist gleich der Anzahl der ambigen Klassen, also der Anzahl der Geschlechter. Offenbar gehören von den Klassen in \(\mathfrak Q\) so viele zum Geschlecht \(V\), wie es ambige Klassen in \(G\) gibt. Ihre Anzahl sei \(a\). Dann enthält jedes Geschlecht entweder \(a\) Klassen aus \(\mathfrak Q\) oder keine. Daraus folgt leicht: Ist \(a=1\), so enthält jedes Geschlecht eine Klasse aus \(\mathfrak Q\); ist \(a=2\), so enthält die Hälfte aller Geschlechter je zwei Klassen aus \(\mathfrak Q\), die übrigen keine. Dabei stimmt die erste Hälfte entweder ganz mit \(\mathfrak G\) überein, im selben Sinn wie oben in III, und die zweite mit \(\mathfrak H\), oder diese mit \(\mathfrak G\) und jene mit \(\mathfrak H\). — Ist \(a\) noch größer, so enthält stets der \(a\)-te Teil aller Geschlechter Klassen aus \(\mathfrak Q\), und zwar jedes dieser Geschlechter \(a\) Klassen.

VI.\ Nun sei \(C\) eine Klasse, deren Periode aus \(n\) Gliedern besteht. Für den Fall \(a=2\), in dem also \(n\) gerade ist, sieht man leicht, dass keine Klasse aus \(\mathfrak Q\) zu \(G\) gehören kann. Dann wäre nämlich eine solche Klasse in der Periode der Klasse \(C\) enthalten. Wäre sie also \(=rC\), oder \(2rC=C\), so wäre \(2r\equiv1\; (\mathrm{mod}.\ n)\), \textit{was ein Widerspruch ist}. Da \(G\) zu \(\mathfrak G\) gehört, müssen also sämtliche Klassen \(\mathfrak Q\) auf die Geschlechter \(\mathfrak H\) verteilt sein. Weil es bei regulärer Determinante in \(G\) genau \(\varphi n\) Klassen mit Perioden von \(n\) Gliedern gibt, folgt: Für den Fall \(a=2\) enthält jedes Geschlecht \(\mathfrak H\) genau \(2\varphi n\) Klassen, deren Perioden \(2n\) Glieder und somit sowohl ihr eigenes als auch das Hauptgeschlecht umfassen. Ist dagegen \(a=1\), so gibt es in jedem vom Hauptgeschlecht verschiedenen Geschlecht \(\varphi n\) solche Klassen.

VII.\ Auf diese Beobachtungen gründen wir die folgende Methode, das System \textit{aller} eigentlich primitiven Klassen für jede gegebene reguläre Determinante möglichst zweckmäßig aufzubauen; irreguläre lassen wir ganz beiseite. Man wähle beliebig eine Klasse \(E\), deren Periode \(2n\) Glieder und damit sowohl ihr eigenes Geschlecht, etwa \(V\), als auch das Hauptgeschlecht \(G\) umfasst. Die Klassen dieser beiden Geschlechter ordne man in der Reihenfolge dieser Periode. Damit ist die Aufgabe schon erledigt, wenn es überhaupt nicht mehr als diese beiden Geschlechter gibt oder wenn es nicht nötig erscheint, die übrigen hinzuzufügen, \textit{zum Beispiel} bei einer negativen Determinante mit nur zwei positiven Geschlechtern. Sollen aber vier oder mehr Geschlechter aufgebaut werden, so behandle man die übrigen auf folgende Weise. Es sei \(V^{\prime}\) eines der übrigen und \(V+V^{\prime}=V^{\prime\prime}\). Dann gibt es in \(V^{\prime}\) und \(V^{\prime\prime}\) zusammen zwei ambige Klassen, entweder in jedem eine oder in einem zwei und im anderen keine. Daraus
\SourceLeaf{383}
wähle man eine beliebige \(A\). Setzt man \(A\) mit den einzelnen Klassen in \(G\) und \(V\) zusammen, so entstehen offenbar \(2n\) verschiedene Klassen, die zu \(V^{\prime}\) und \(V^{\prime\prime}\) gehören und diese Geschlechter somit ausschöpfen. So lassen sich auch diese Geschlechter ordnen. — Sind außer diesen vier weitere Geschlechter übrig, sei \(V^{\prime\prime\prime}\) eines davon, und es seien \(V^{\prime\prime\prime\prime},V^{\prime\prime\prime\prime\prime},V^{\prime\prime\prime\prime\prime\prime}\) die Geschlechter, die durch Zusammensetzung von \(V^{\prime\prime\prime}\) mit \(V,V^{\prime}\) und \(V^{\prime\prime}\) entstehen. Diese vier Geschlechter \(V^{\prime\prime\prime}\ldots V^{\prime\prime\prime\prime\prime\prime}\) enthalten vier ambige Klassen. Wählt man daraus eine \(A^{\prime}\) und setzt sie mit den einzelnen Klassen in \(G,V,V^{\prime},V^{\prime\prime}\) zusammen, so entstehen offenbar alle Klassen in \(V^{\prime\prime\prime}\ldots V^{\prime\prime\prime\prime\prime\prime}\). — Sind noch weitere Geschlechter übrig, so fahre man ebenso fort, bis alle ausgeschöpft sind. Ist die Anzahl aller aufzubauenden Geschlechter \(2^\mu\), so braucht man offenbar insgesamt \(\mu-1\) ambige Klassen. Jede Klasse dieser Geschlechter entsteht entweder durch Multiplikation der Klasse \(E\) oder durch Zusammensetzung einer so entstandenen Klasse mit einer oder mehreren ambigen Klassen. Zwei Beispiele erläutern diese Regeln. Mehr über den Nutzen einer solchen Anordnung oder über Kunstgriffe zur Erleichterung der Arbeit können wir hier nicht hinzufügen.

\Needspace{12\baselineskip}\begin{center}I. Determinante \(-161\).\par\smallskip Vier positive Geschlechter; je vier Klassen.\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(G\)\par\smallskip
{\small \(1,4;\ R7;\ R23\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((1,0,161)=K\)\\\((9,1,18)=2E\)\\\((2,1,81)=4E\)\\\((9,-1,18)=6E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V\)\par\smallskip
{\small \(3,4;\ N7;\ R23\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((3,1,54)=E\)\\\((6,-1,27)=3E\)\\\((6,1,27)=5E\)\\\((3,-1,54)=7E\)
\end{tabular}
\end{minipage}
\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime}\)\par\smallskip
{\small \(3,4;\ R7;\ N23\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((7,0,23)=A\)\\\((11,-2,15)=A+2E\)\\\((14,7,15)=A+4E\)\\\((11,2,15)=A+6E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime}\)\par\smallskip
{\small \(1,4;\ N7;\ N23\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((10,3,17)=A+E\)\\\((5,2,33)=A+3E\)\\\((5,-2,33)=A+5E\)\\\((10,-3,17)=A+7E\)
\end{tabular}
\end{minipage}
\end{center}
\SourceLeaf{384}
\Needspace{12\baselineskip}\begin{center}II. Determinante \(-546\).\par\smallskip Acht positive Geschlechter; je drei Klassen.\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(G\)\par\smallskip
{\small \(1\text{ und }3, 8; R3; R7; R13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((1,0,546)=K\)\\\((22,-2,25)=2E\)\\\((22,2,25)=4E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V\)\par\smallskip
{\small \(5\text{ und }7, 8; N3; N7; N13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((5,2,110)=E\)\\\((21,0,26)=3E\)\\\((5,-2,110)=5E\)
\end{tabular}
\end{minipage}
\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime}\)\par\smallskip
{\small \(1\text{ und }3, 8; N3; R7; N13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((2,0,273)=A\)\\\((11,-2,50)=A+2E\)\\\((11,2,50)=A+4E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime}\)\par\smallskip
{\small \(5\text{ und }7, 8; R3; N7; R13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((10,2,55)=A+E\)\\\((13,0,42)=A+3E\)\\\((10,-2,55)=A+5E\)
\end{tabular}
\end{minipage}
\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime\prime}\)\par\smallskip
{\small \(1\text{ und }3, 8; N3; N7; R13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((3,0,182)=A^{\prime}\)\\\((17,7,35)=A^{\prime}+2E\)\\\((17,-7,35)=A^{\prime}+4E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime\prime\prime}\)\par\smallskip
{\small \(5\text{ und }7, 8; R3; R7; N13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((15,-3,37)=A^{\prime}+E\)\\\((7,0,78)=A^{\prime}+3E\)\\\((15,3,37)=A^{\prime}+5E\)
\end{tabular}
\end{minipage}
\end{center}
\Needspace{9\baselineskip}
\begin{center}
\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime\prime\prime\prime}\)\par\smallskip
{\small \(1\text{ und }3, 8; R3; N7; N13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((6,0,91)=A+A^{\prime}\)\\\((19,9,33)=A+A^{\prime}+2E\)\\\((19,-9,33)=A+A^{\prime}+4E\)
\end{tabular}
\end{minipage}\hfill\begin{minipage}[t]{0.47\linewidth}\centering
\(V^{\prime\prime\prime\prime\prime\prime}\)\par\smallskip
{\small \(5\text{ und }7, 8; N3; R7; R13\)}\par\smallskip
\begin{tabular}{@{}l@{}}
\((23,11,29)=A+A^{\prime}+E\)\\\((14,0,39)=A+A^{\prime}+3E\)\\\((23,-11,29)=A+A^{\prime}+5E\)
\end{tabular}
\end{minipage}
\end{center}\BookRule{0.2\linewidth}

%% ---- begin sections/sixth_section_308_311.tex (inlined; the line after its last line continues the line that input it)
\clearpage\SourceLeaf{385}
\pdfbookmark[0]{Sechster Abschnitt: Verschiedene Anwendungen der vorangegangenen Untersuchungen}{de-section-six}\hypertarget{de-section-six}{}\zlabel{de-section-six}
\begin{center}\Large SECHSTER ABSCHNITT.\par\medskip\normalsize VERSCHIEDENE ANWENDUNGEN DER VORANGEGANGENEN UNTERSUCHUNGEN.\end{center}\BookRule{0.16\linewidth}

\Needspace{7\baselineskip}
\Article{308}
Wie reich die höhere Arithmetik an Wahrheiten ist, die auch in anderen Teilen der Mathematik nützlich sind, haben wir bereits an mehreren Stellen angedeutet. Einige Anwendungen, die eine ausführlichere Darstellung verdienen, gesondert zu behandeln, schien uns nicht unnütz. Dabei wollen wir diesen Gegenstand, der leicht mehrere Bände füllen könnte, weniger erschöpfen als vielmehr durch einige Beispiele erläutern. In diesem Abschnitt behandeln wir zuerst die Zerlegung von Brüchen in einfachere, dann die Umwandlung gewöhnlicher Brüche in Dezimalbrüche. Danach erklären wir ein neues Ausschlussverfahren zur Lösung unbestimmter Gleichungen zweiten Grades. Schließlich geben wir neue, bequeme Methoden an, Primzahlen von zusammengesetzten Zahlen zu unterscheiden und die Faktoren der letzten zu ermitteln. Im folgenden Abschnitt begründen wir die allgemeine Theorie einer besonderen Art von Funktionen, die sich durch die ganze Analysis sehr weit erstreckt, soweit sie mit der höheren Arithmetik sehr eng zusammenhängt. Insbesondere wollen wir die Theorie der Kreisteilung, von der bisher nur die ersten Grundlagen bekannt geworden sind, durch neue Ergebnisse erweitern.

\Needspace{9\baselineskip}\begin{center}\textit{Zerlegung von Brüchen in einfachere.}\end{center}

\Needspace{7\baselineskip}
\Article{309}
\textsc{Aufgabe.} \textit{Einen Bruch \(\frac mn\), dessen Nenner \(n\) das Produkt zweier teilerfremder Zahlen \(a,b\) ist, in zwei andere mit den Nennern \(a,b\) zerlegen.}

\SourceLeaf{386}
\textit{Lösung.} Die gesuchten Brüche seien \(\frac xa,\frac yb\). Dann muss \(bx+ay=m\) gelten. Also ist \(x\) eine Wurzel der Kongruenz \(bx\equiv m\; (\mathrm{mod}.\ a)\), die sich nach Abschnitt II finden lässt, während dann \(y\)\(=\frac{m-bx}{a}\) gilt.

Bekanntlich hat die Kongruenz \(bx\equiv m\) unendlich viele Wurzeln, die aber nach \(a\) kongruent sind, und nur eine positive, die kleiner als \(a\) ist. Es kann allerdings auch vorkommen, dass \(y\) negativ wird. Wir brauchen kaum zu bemerken, dass \(y\) auch durch die Kongruenz \(ay\equiv m\; (\mathrm{mod}.\ b)\) und \(x\) durch die Gleichung \(x=\frac{m-ay}{b}\) gefunden werden kann. — \textit{Zum Beispiel} ist für den gegebenen Bruch \(\frac{58}{77}\) die Zahl \(4\) der Wert des Ausdrucks \(\frac{58}{11}\; (\mathrm{mod}.\ 7)\). Daher zerlegt sich \(\frac{58}{77}\) in \(\frac47+\frac2{11}\).

\Needspace{7\baselineskip}
\Article{310}
Ist ein Bruch \(\frac mn\) gegeben, dessen Nenner \(n\) das Produkt beliebig vieler paarweise teilerfremder Faktoren \(a,b,c,d\) usw. ist, so kann er nach dem vorigen Artikel zunächst in zwei mit den Nennern \(a\) und \(bcd\) usw. zerlegt werden; der zweite wieder in zwei mit den Nennern \(b\) und \(cd\) usw.; der letzte wiederum in zwei und so fort. Schließlich erhält der gegebene Bruch die Form \[\frac mn=\frac\alpha a+\frac\beta b+\frac\gamma c+\frac\delta d+\text{usw.}\]
Die Zähler \(\alpha,\beta,\gamma,\delta\) usw. können offenbar positiv und kleiner als ihre jeweiligen Nenner gewählt werden, außer dem letzten. Sind die übrigen bestimmt, so ist der letzte nicht mehr beliebig und kann auch negativ oder größer als sein Nenner werden, da wir \(m<n\) nicht voraussetzen. Dann ist es meist zweckmäßig, ihn in die Form \(\frac\varepsilon e\mp k\) zu bringen, wobei \(\varepsilon\) positiv und kleiner als \(e\), dagegen \(k\) eine ganze Zahl ist. Schließlich können \(a,b,c\) usw. offenbar als Primzahlen oder Primzahlpotenzen gewählt werden.

\textit{Beispiel.} Der Bruch \(\frac{391}{924}\), mit dem Nenner \(=4.3.7.11\), zerlegt sich auf diese Weise in \(\frac14+\frac{40}{231}\); \(\frac{40}{231}\) in \(\frac23-\frac{38}{77}\); \(-\frac{38}{77}\) in \(\frac17-\frac7{11}\). Schreibt man daher \(\frac4{11}-1\) für \(-\frac7{11}\), so erhält man \(\frac{391}{924}=\frac14+\frac23+\frac17+\frac4{11}-1\).

\Needspace{7\baselineskip}
\Article{311}
Ein Bruch \(\frac mn\) lässt sich \textit{nur auf eine Weise} in die Form \(\frac\alpha a+\frac\beta b+\text{usw.}\mp k\) bringen, sodass \(\alpha,\beta\) usw. positiv und kleiner als \(a,b\) usw. sind. Setzen wir nämlich \[\frac mn=\frac\alpha a+\frac\beta b+\frac\gamma c+\text{usw.}\mp k=\frac{\alpha^{\prime}}a+\frac{\beta^{\prime}}b+\frac{\gamma^{\prime}}c+\text{usw.}\mp k^{\prime}\]
\SourceLeaf{387}
und auch \(\alpha^{\prime},\beta^{\prime}\) usw. positiv und kleiner als \(a,b\) usw. voraus, so gilt notwendig \(\alpha=\alpha^{\prime},\ \beta=\beta^{\prime},\ \gamma=\gamma^{\prime}\) usw. und \(k=k^{\prime}\). Denn durch Multiplikation mit \(n=abc\) usw. ergibt sich offenbar \(m\equiv\alpha bcd\text{ usw.}\equiv\alpha^{\prime}bcd\text{ usw.}\; (\mathrm{mod}.\ a)\). Da \(bcd\) usw. zu \(a\) teilerfremd ist, gilt notwendig \(\alpha\equiv\alpha^{\prime}\), also \(\alpha=\alpha^{\prime}\), und ebenso \(\beta=\beta^{\prime}\) usw. Daraus folgt auch sofort \(k=k^{\prime}\). Da nun völlig beliebig ist, zu welchem Nenner der Zähler zuerst berechnet wird, lassen sich offenbar \textit{alle} Zähler ebenso bestimmen wie \(\alpha\) im vorigen Artikel, etwa \(\beta\) durch die Kongruenz \(\beta acd\text{ usw.}\equiv m\; (\mathrm{mod}.\ b)\), \(\gamma\) durch \(\gamma abd\text{ usw.}\equiv m\; (\mathrm{mod}.\ c)\) usw. Die Summe aller so gefundenen Brüche ist entweder gleich dem gegebenen Bruch \(\frac mn\), oder die Differenz ist eine ganze Zahl \(=k\). Auf diese Weise erhalten wir zugleich eine Kontrolle der Rechnung. So liefern im Beispiel des vorigen Artikels die Werte der Ausdrücke \(\frac{391}{231}\; (\mathrm{mod}.\ 4)\), \(\frac{391}{308}\; (\mathrm{mod}.\ 3)\), \(\frac{391}{132}\; (\mathrm{mod}.\ 7)\), \(\frac{391}{84}\; (\mathrm{mod}.\ 11)\) unmittelbar die Zähler \(1,2,1,4\) zu den Nennern \(4,3,7,11\). Die Summe dieser Brüche übersteigt, wie man findet, den gegebenen Bruch um eins.

\clearpage
%% ---- begin sections/sixth_section_312_315.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Umwandlung gewöhnlicher Brüche in Dezimalbrüche.}\end{center}

\Needspace{7\baselineskip}
\Article{312}
\textsc{Definition.} Wird ein gewöhnlicher Bruch in einen Dezimalbruch umgewandelt, so nennen wir die Folge der Dezimalziffern\HistoricalNote{*)}{Der Kürze wegen beschränken wir die folgende Untersuchung auf das gewöhnliche Dezimalsystem, da sie sich leicht auf jedes andere ausdehnen lässt.} ohne den etwa vorhandenen ganzzahligen Teil, ob sie endlich ist oder unendlich fortläuft, die \textit{Mantisse} des Bruchs. Wir gebrauchen diesen sonst nur bei Logarithmen üblichen Ausdruck in einem weiteren Sinn. So ist \textit{zum Beispiel} die Mantisse des Bruchs \(\frac18\) gleich \(125\), die von \(\frac{35}{16}\) gleich \(1875\) und die von \(\frac2{37}\) gleich \(054054\ldots\), ins Unendliche fortgesetzt.

Aus dieser Definition folgt sofort, dass die Brüche \(\frac ln,\frac mn\) mit demselben Nenner gleiche oder verschiedene Mantissen haben, je nachdem ihre Zähler \(l,m\) nach \(n\) kongruent oder inkongruent sind. Eine endliche Mantisse ändert sich nicht, wenn rechts beliebig viele Nullen angefügt werden. Die Mantisse des Bruchs \(\frac{10m}{n}\) erhält man, indem man die erste Ziffer der Mantisse von \(\frac mn\) entfernt. Allgemein findet man die Mantisse von \(\frac{10^\nu m}{n}\), indem man die ersten \(\nu\) Ziffern der Mantisse von \(\frac mn\) entfernt. Die Mantisse von \(\frac1n\) beginnt sofort mit einer signifikanten Ziffer, \textit{das heißt}, einer von null verschiedenen, wenn \(n\) nicht \(>10\) ist. Gilt dagegen \(n>10\), ist der Nenner keiner Potenz von \(10\) gleich und besteht er aus \(k\) Ziffern, so sind die ersten \(k-1\) Ziffern der Mantisse von \(\frac1n\) Nullen, und erst die folgende, die \(k\)-te, ist signifikant. Daraus folgt leicht: Haben \(\frac ln,\frac mn\) verschiedene Mantissen, \textit{das heißt},
\SourceLeaf{388}
sind \(l,m\) nach \(n\) inkongruent, so können diese Mantissen sicher nicht in den ersten \(k\) Ziffern übereinstimmen, sondern müssen sich spätestens in der \(k\)-ten Ziffer unterscheiden.

\Needspace{7\baselineskip}
\Article{313}
\textsc{Aufgabe.} \textit{Aus dem gegebenen Nenner eines Bruchs \(\frac mn\) und den ersten \(k\) Ziffern seiner Mantisse den Zähler \(m\) finden, den wir kleiner als \(n\) voraussetzen.}

\textit{Lösung.} Man betrachte diese \(k\) Ziffern als ganze Zahl, multipliziere sie mit \(n\) und dividiere das Produkt durch \(.10^k\), oder entferne die letzten \(k\) Ziffern. Ist der Quotient eine ganze Zahl, sind also die entfernten Ziffern Nullen, so ist er offenbar der gesuchte Zähler und die gegebene Mantisse vollständig. Andernfalls ist der gesuchte Zähler die nächstgrößere ganze Zahl, also jener Quotient um eins vermehrt, nachdem die folgenden Dezimalziffern weggelassen wurden. Der Grund dieser Regel ergibt sich so leicht aus den Bemerkungen am Ende des vorigen Artikels, dass eine ausführlichere Erklärung unnötig ist.

\textit{Beispiel.} Weiß man, dass die ersten beiden Ziffern der Mantisse eines Bruchs mit dem Nenner \(23\) gleich \(69\) sind, so haben wir das Produkt \(23.69=1587\). Entfernt man dessen letzte beiden Ziffern und addiert eins, so ergibt sich der gesuchte Zähler \(=16\).

\Needspace{7\baselineskip}
\Article{314}
Wir beginnen mit Brüchen, deren Nenner Primzahlen oder Primzahlpotenzen sind, und zeigen später, wie sich die übrigen darauf zurückführen lassen. Zunächst bemerken wir sofort, dass die Mantisse eines Bruchs \(\frac a{p^\mu}\), von dessen Zähler \(a\) wir stets voraussetzen, dass er durch die Primzahl \(p\) nicht teilbar ist, endlich ist und aus \(\mu\) Ziffern besteht, wenn \(p=2\) oder \(=5\). Im ersten Fall ist diese als ganze Zahl betrachtete Mantisse \(=5^\mu a\), im zweiten \(=2^\mu a\). Dies ist so offensichtlich, dass es keiner Erklärung bedarf.

Ist dagegen \(p\) eine andere Primzahl, so ist \(10^r a\) niemals durch \(p^\mu\) teilbar, wie groß auch \(r\) gewählt wird. Daher muss die Mantisse von \(F=\frac a{p^\mu}\) unendlich fortlaufen. Es sei \(10^e\) die kleinste Potenz von \(10\), die nach dem Modul \(p^\mu\) der Einheit kongruent ist. Man vergleiche Abschnitt III, wo wir gezeigt haben, dass \(e\) entweder der Zahl \((p-1)p^{\mu-1}\) gleich oder ein echter Teiler davon ist. Dann sieht man leicht, dass auch \(10^e a\) die erste Zahl in der Reihe \(10a,100a\), \(1000a\) usw. ist, die nach demselben Modul der Zahl \(a\) kongruent ist. Nun entstehen nach Art.\ \(312\) die Mantissen der Brüche \(\frac{10a}{p^\mu},\frac{100a}{p^\mu}\ldots\frac{10^e a}{p^\mu}\), indem man von der Mantisse
\SourceLeaf{389}
des Bruchs \(F\) die erste Ziffer, die ersten beiden \(\ldots e\) Ziffern der Reihe nach entfernt. Daher wiederholen sich in dieser Mantisse offenbar nach den ersten \(e\) Ziffern, und nicht früher, dieselben Ziffern. Diese ersten \(e\) Ziffern, deren unendliche Wiederholung die Mantisse bildet, können wir die \textit{Periode} dieser Mantisse oder des Bruchs \(F\) nennen. Offenbar ist die Länge der Periode, \textit{das heißt}, die Anzahl ihrer Ziffern (\(=e\)), vom Zähler \(a\) völlig unabhängig und nur durch den Nenner bestimmt. So ist \textit{zum Beispiel} die Periode von \(\frac1{11}\) gleich \(09\) und die von \(\frac37\) gleich \(428571\)\HistoricalNote{*)}{Der angesehene Robertson bezeichnet Anfang und Ende der Periode durch zwei über die erste und die letzte Ziffer gesetzte Punkte (\textit{Theory of circulating fractions, Philos. Trans.} \(1769\) \textit{S.} \(207\)), was wir hier nicht für nötig halten.}.

\Needspace{7\baselineskip}
\Article{315}
Kennt man also die Periode eines Bruchs, so kann seine Mantisse auf beliebig viele Ziffern fortgesetzt werden. Gilt ferner \(b\equiv10^\lambda a\; (\mathrm{mod}.\ p^\mu)\), so erhält man offenbar die Periode von \(\frac b{p^\mu}\), indem man die ersten \(\lambda\) Ziffern der Periode von \(F\), wobei wir \(\lambda<e\) voraussetzen dürfen, hinter die übrigen \(e-\lambda\) Ziffern stellt. Mit der Periode von \(F\) hat man somit zugleich die Perioden aller Brüche, deren Zähler den Zahlen \(10a,100a,1000a\) usw. nach dem Nenner \(p^\mu\) kongruent sind. So ergibt sich \textit{zum Beispiel}, da \(6\equiv3.10^2\; (\mathrm{mod}.\ 7)\), die Periode von \(\frac67\) sofort aus der von \(\frac37\) als \(857142\).

Ist nach dem Modul \(p^\mu\) die Zahl \(10\) eine Primitivwurzel, nach Art.\ \(57,89\), so lässt sich aus der Periode von \(\frac1{p^\mu}\) unmittelbar die Periode jedes anderen Bruchs \(\frac m{p^\mu}\) gewinnen, dessen Zähler \(m\) durch \(p\) nicht teilbar ist. Man entfernt links so viele Ziffern und fügt sie rechts wieder an, wie der Index von \(m\) Einheiten hat, wenn \(10\) als Basis gewählt wird. Daraus wird deutlich, warum in diesem Fall in Tafel I stets die Zahl \(10\) als Basis gewählt wurde; siehe Art.\ \(72\).

\begin{samepage}
Ist dagegen \(10\) keine Primitivwurzel, so lassen sich aus der Periode von \(\frac1{p^\mu}\) nur die Perioden derjenigen Brüche gewinnen, deren Zähler einer Potenz von \(10\) nach \(p^\mu\) kongruent sind. Es sei \(10^e\) die kleinste Potenz von \(10\), die nach \(p^\mu\) der Einheit kongruent ist, ferner \((p-1)p^{\mu-1}=ef\). Als Basis wähle man eine solche Primitivwurzel \(r\), dass der Index von \(10\) gleich \(f\) wird, nach Art.\ \(71\). In diesem System haben die Zähler der Brüche, deren Perioden aus der Periode von \(\frac1{p^\mu}\) gewonnen werden können, die Indizes \(f,2f,3f\ldots ef-f\). Ebenso gewinnt man aus der Periode von \(\frac r{p^\mu}\) die Perioden der Brüche, deren Zähler \(10r,100r,1000r\) usw. den Indizes \(f+1,2f+1,3f+1\) usw. entsprechen. Aus der Periode des Bruchs mit dem Zähler \(rr\), dessen Index \(2\) ist, gewinnt man die Perioden der Brüche, deren Zähler
\SourceLeaf{390}
die Indizes \(f+2,2f+2,3f+2\) usw. haben. Allgemein lassen sich aus der Periode des Bruchs mit dem Zähler \(r^i\) die Perioden der Brüche gewinnen, deren Zähler die Indizes \(f+i,2f+i,3f+i\) usw. haben. Daraus folgt leicht: Kennt man nur die Perioden der Brüche mit den Zählern \(1,r,rr,r^3\GaussFourDots r^{f-1}\), so lassen sich alle übrigen allein durch Umstellung nach folgender Regel ableiten. Der Index des Zählers \(m\) des gegebenen Bruchs \(\frac m{p^\mu}\) im System mit der Basis \(r\) sei \(=i\), wobei wir ihn kleiner als \((p-1)p^{\mu-1}\) voraussetzen. Durch Division durch \(f\) setze man \(i=\alpha f+\varbeta\), sodass \(\alpha,\varbeta\) positive ganze Zahlen oder auch \(0\) sind und \(\varbeta<f\) gilt. Dann entsteht die Periode von \(\frac m{p^\mu}\) aus der Periode des Bruchs mit dem Zähler \(r^{\varbeta}\), also \(1\), wenn \(\varbeta=0\), indem man die ersten \(\alpha\) Ziffern dieser Periode hinter die übrigen stellt. Für \(\alpha=0\) behält man also diese Periode selbst. Dies erklärt hinreichend, warum wir beim Aufstellen der Tafel I der in Art.\ \(72\) erläuterten Regel gefolgt sind.
\par\end{samepage}

\clearpage
%% ---- begin sections/sixth_section_316_318.tex (inlined; the line after its last line continues the line that input it)
\Needspace{7\baselineskip}
\Article{316}
Nach diesen Grundsätzen haben wir für alle Nenner der Form \(p^\mu\) unter \(1000\) eine Tafel der nötigen Perioden aufgestellt. Wir werden sie bei Gelegenheit vollständig oder auch noch weiter fortgesetzt veröffentlichen. Hier möge Tafel III, die nur bis \(100\) reicht, als Beispiel genügen; sie braucht kaum eine Erklärung. Für die Nenner, nach denen \(10\) eine Primitivwurzel ist, enthält sie die Perioden der Brüche mit dem Zähler \(1\), nämlich für \(7,17,19,23\SourceUncertain{,}{.}29,47,59,61,97\). Für die übrigen gibt sie \(f\) Perioden zu den Zählern \(1,r,rr,\ldots r^{f-1}\), die durch die beigefügten Zahlen \((0),(1),(2)\) usw. unterschieden sind. Als Basis \(r\) wurde stets dieselbe Primitivwurzel wie in Tafel I gewählt. Daraus lässt sich also die Periode jedes Bruchs, dessen Nenner in dieser Tafel vorkommt, nach den Regeln des vorigen Artikels ermitteln, nachdem der Index des Zählers aus Tafel I berechnet wurde. Bei so kleinen Nennern können wir die Aufgabe aber ebenso leicht ohne Tafel I lösen. Durch gewöhnliche Division berechnen wir so viele Anfangsziffern der gesuchten Mantisse, wie nach Art.\ \(313\) nötig sind, um sie von allen anderen mit demselben Nenner zu unterscheiden; für Tafel III nicht mehr als \(2\). Dann durchsuchen wir sämtliche Perioden zum gegebenen Nenner, bis wir auf jene Anfangsziffern stoßen, die den Beginn der Periode zweifellos anzeigen. Wir müssen jedoch bemerken, dass diese Ziffern auch getrennt sein können: Die erste oder mehrere können das Ende einer Periode bilden, die übrige oder die übrigen deren Anfang.

\textit{Beispiel.} Gesucht ist die Periode von \(\frac{12}{19}\). Hier hat man nach dem Modul \(19\) aus Tafel I
\SourceLeaf{391}
die Beziehung \(\operatorname{ind.}12=2\operatorname{ind.}2+\operatorname{ind.}3=39\equiv3\; (\mathrm{mod}.\ 18)\), nach Art.\ \(57\). Da es in diesem Fall nur eine Periode zum Zähler \(1\) gibt, müssen ihre ersten drei Ziffern an das Ende gestellt werden. So entsteht die gesuchte Periode \(631578947368421052\). — Der Beginn der Periode hätte sich ebenso leicht aus den ersten beiden Ziffern \(63\) finden lassen.

Sucht man die Periode von \(\frac{45}{53}\), so gilt nach dem Modul \(53\) die Beziehung \(\operatorname{ind.}45=2\operatorname{ind.}3 +\operatorname{ind.}5=49\). Die Anzahl der Perioden ist hier \(4=f\), und es gilt \(49=12f+1\). Daher müssen von der mit \((1)\) bezeichneten Periode die ersten \(12\) Ziffern hinter die letzte gestellt werden. Die gesuchte Periode ist somit \(8490566037735\). Die Anfangsziffern \(84\) sind in diesem Fall in der Tafel getrennt.

Wir bemerken noch, dass sich mit Tafel III auch die Zahl finden lässt, die nach einem gegebenen Modul, der darin unter der Überschrift des Nenners vorkommt, einem gegebenen Index entspricht, wie wir in Art.\ \(59\) versprochen haben. Denn nach dem Vorangegangenen lässt sich offenbar die Periode des Bruchs finden, dessen Zähler, obwohl unbekannt, dem gegebenen Index entspricht. Es genügt, daraus so viele Anfangsziffern zu entnehmen, wie der Nenner Ziffern hat. Aus ihnen ergibt sich nach Art.\ \(313\) der Zähler, also die gesuchte Zahl zum gegebenen Index.

\Needspace{7\baselineskip}
\Article{317}
Nach dem Vorangegangenen lässt sich die Mantisse jedes Bruchs, dessen Nenner eine Primzahl oder eine Primzahlpotenz innerhalb der Grenzen der Tafel ist, ohne Rechnung auf beliebig viele Ziffern bestimmen. Mithilfe der Untersuchungen am Anfang dieses Abschnitts reicht der Umfang der Tafel aber viel weiter: Er umfasst alle Brüche, deren Nenner Produkte von Primzahlen oder Primzahlpotenzen innerhalb ihrer Grenze sind. Denn ein solcher Bruch lässt sich in andere zerlegen, deren Nenner diese Faktoren sind. Diese können auf beliebig viele Stellen in Dezimalbrüche umgewandelt werden; dann bleibt nur, sie zu addieren. Wir brauchen kaum zu bemerken, dass die letzte Ziffer der so entstehenden Summe kleiner als die richtige sein kann. Der Fehlbetrag kann aber offenbar nicht so viele Einheiten erreichen, wie einzelne Brüche addiert werden. Daher ist es zweckmäßig, diese auf einige Ziffern mehr zu berechnen, als man für den gegebenen Bruch an richtigen Ziffern benötigt. Als Beispiel betrachten wir den Bruch \(\frac{6099380351}{1271808720}=F\)\HistoricalNote{*)}{Dieser Bruch ist einer von denen, die der Quadratwurzel aus \(23\) so nahe wie möglich kommen; sein Überschuss ist kleiner als sieben Einheiten an der zwanzigsten Dezimalstelle.}, dessen Nenner das Produkt der Zahlen
\SourceLeaf{392}
\(16,\allowbreak 9,\allowbreak 5,\allowbreak 49,\allowbreak 13,\allowbreak 47,\allowbreak 59\) ist. Nach den obigen Regeln findet man \(F=1+\frac{11}{16}+\frac49+\frac45+\frac{22}{49}+\frac5{13}+\frac7{47}+\frac{52}{59}\). Diese einzelnen Brüche werden wie folgt in Dezimalbrüche umgewandelt:
\[\renewcommand{\arraystretch}{1.25}\begin{array}{r@{\;}c@{\;}l@{\quad}l@{\quad}l}
1&{}={}&1&&\\
\frac{11}{16}&{}={}&0,6875&&\\
\frac45&{}={}&0,8&&\\
\frac49&{}={}&0,4444444444&4444444444&44\\
\frac{22}{49}&{}={}&0,4489795918&3673469387&75\\
\frac5{13}&{}={}&0,3846153846&1538461538&46\\
\frac7{47}&{}={}&0,1489361702&1276595744&68\\
\frac{52}{59}&{}={}&0,8813559322&0338983050&84\\\hline
F&{}={}&4,7958315233&1271954166&17
\end{array}\]
Der Fehlbetrag dieser Summe gegenüber dem richtigen Wert ist sicher kleiner als fünf Einheiten an der letzten, zweiundzwanzigsten Stelle. Daher können die ersten einundzwanzig Ziffern dadurch nicht geändert werden. Setzt man die Rechnung auf mehr Ziffern fort, so erhält man anstelle der letzten beiden Ziffern \(17\) die Ziffern \(1893936\ldots\) — Auch ohne unseren Hinweis wird jeder sehen, dass dieses Verfahren, gewöhnliche Brüche in Dezimalbrüche umzuwandeln, besonders für den Fall geeignet ist, dass viele Dezimalziffern verlangt werden. Genügen wenige, so können gewöhnliche Division oder Logarithmen meist ebenso bequem angewandt werden.

\Needspace{28\baselineskip}
\Article{318}
Da nun die Umwandlung der Brüche, deren Nenner aus mehreren verschiedenen Primzahlen zusammengesetzt sind, auf den Fall zurückgeführt ist, dass der Nenner eine Primzahl oder eine Primzahlpotenz ist, fügen wir über ihre Mantissen nur wenige Bemerkungen hinzu. Enthält der Nenner weder den Faktor \(2\) noch \(5\), so besteht auch hier die Mantisse aus Perioden. Denn auch in diesem Fall erreicht man in der Reihe \(10,\allowbreak 100,\allowbreak 1000\) schließlich ein Glied, das nach dem Nenner der Einheit kongruent ist. Zugleich gibt dessen Exponent, der sich nach Art.\ \(92\) leicht bestimmen lässt, die vom Zähler unabhängige Länge der Periode an, sofern dieser zum Nenner teilerfremd ist. — Hat der Nenner dagegen die Form \(2^\alpha5^\beta N\), wobei \(N\) eine zu \(10\) teilerfremde Zahl ist und \(\alpha\) und \(\beta\) Zahlen sind, von denen wenigstens eine nicht \(0\) ist, so beginnt die Mantisse nach den ersten \(\alpha\) oder \(\beta\) Ziffern aus Perioden zu bestehen, je nachdem \(\alpha\) oder \(\beta\) größer ist. Diese stimmen in ihrer Länge mit den Perioden von Brüchen mit dem Nenner \(N\) überein.
\SourceLeaf{393}
Dies folgt sehr leicht daraus, dass sich jener Bruch in zwei andere mit den Nennern \(2^\alpha5^\beta\) und \(N\) zerlegen lässt, von denen der erste nach den ersten \(\alpha\) oder \(\beta\) Ziffern abbricht. — Wir könnten über diesen Gegenstand viele weitere Bemerkungen hinzufügen, besonders über Kunstgriffe, eine Tafel wie III möglichst schnell aufzustellen. Der Kürze wegen lassen wir sie hier umso lieber weg, als schon sowohl der angesehene Robertson am angeführten Ort als auch der angesehene Bernoulli (\textit{Nouv. Mém. de l'Ac. de Berlin} \(1771\ p.\ 273\)) vieles hierzu mitgeteilt haben.

\clearpage
%% ---- begin sections/sixth_section_319_322.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Lösung der Kongruenz \(xx\equiv A\) durch das Ausschlussverfahren.}\end{center}

\Needspace{6\baselineskip}
\Article{319}
Die \textit{Lösbarkeit} der Kongruenz \(xx\equiv A\; (\mathrm{mod}.\ m)\), die mit der unbestimmten Gleichung \(xx=A+my\) übereinstimmt, haben wir in Abschnitt IV (Artikel \(146\)) so behandelt, dass nichts weiter zu wünschen übrig zu bleiben scheint. Was jedoch die Ermittlung der Unbekannten selbst betrifft, haben wir schon oben (Artikel \(152\)) bemerkt, dass indirekte Verfahren den direkten bei weitem vorzuziehen sind. Ist \(m\) eine Primzahl, auf welchen Fall sich die übrigen leicht zurückführen lassen, so könnten wir zu diesem Zweck die Indextafel I, nach der Bemerkung in Artikel \(316\) mit III verbunden, verwenden, wie wir in Artikel \(60\) allgemeiner gezeigt haben; doch wäre dieses Verfahren auf den Umfang der Tafel beschränkt. Aus diesen Gründen hoffen wir, dass das folgende allgemeine und bequeme Verfahren den Liebhabern der Arithmetik willkommen sein wird.

Zunächst bemerken wir, dass es genügt, nur diejenigen Werte von \(x\) zu ermitteln, die positiv und nicht größer als \(\frac12m\) sind, da jeder andere Wert nach dem Modul \(m\) einem von ihnen oder dessen Negativem kongruent ist. Bei einem solchen Wert von \(x\) muss der Wert von \(y\) zwischen den Grenzen \(-\frac Am\) und \(\frac14m-\frac Am\) liegen. Das Verfahren, das sich unmittelbar anbietet, bestünde also darin, für jeden innerhalb dieser Grenzen liegenden Wert von \(y\) (die Gesamtheit dieser Werte wollen wir mit \(\Omega\) bezeichnen) den Wert von \(A+my\), den wir mit \(V\) bezeichnen, zu berechnen und nur diejenigen beizubehalten, für die \(V\) ein Quadrat wird. Ist \(m\) eine kleine Zahl (\textit{z. B.} unter \(40\)), so ist dieser Versuch so kurz, dass er kaum einer Abkürzung bedarf; ist dagegen \(m\) groß, so lässt sich die Arbeit durch das folgende \textit{Ausschlussverfahren} beliebig verkürzen.

\Needspace{6\baselineskip}
\Article{320}
Es sei \(E\) eine beliebige ganze, zu \(m\) teilerfremde Zahl größer als \(2\), und alle ihre verschiedenen quadratischen Nichtreste (\textit{d. h.} nach \(E\) inkongruenten Nichtreste) seien \(a,\allowbreak b,\allowbreak c\) usw.;
\SourceLeaf{394}
schließlich seien die Wurzeln der Kongruenzen
\[A+my\equiv a,\quad A+my\equiv b,\quad A+my\equiv c\quad\text{usw. nach dem Modul }E\]
die Zahlen \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw., die alle positiv und kleiner als \(E\) gewählt werden dürfen. Gibt man also \(y\) einen Wert, der einer der Zahlen \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. nach \(E\) kongruent ist, so ist der daraus entstehende Wert von \(V=A+my\) einer der Zahlen \(a,\allowbreak b,\allowbreak c\) usw. kongruent, also ein Nichtrest von \(E\), und kann daher kein Quadrat sein. Somit können aus \(\Omega\) sofort alle Zahlen der Formen \(Et+\alpha,\allowbreak Et+\beta,\allowbreak Et+\gamma\) usw. als unbrauchbar ausgeschlossen werden, und es genügt, die übrigen, deren Gesamtheit \(\Omega^{\prime}\) sei, zu erproben. Bei dieser Operation kann man der Zahl \(E\) den Namen \textit{Ausschlusszahl} geben.

Nimmt man nun eine andere geeignete Zahl \(E^{\prime}\) als Ausschlusszahl, so findet man auf genau dieselbe Weise ebenso viele Zahlen \(\alpha^{\prime},\allowbreak \beta^{\prime},\allowbreak \gamma^{\prime}\) usw., wie sie verschiedene quadratische Nichtreste hat, denen \(y\) nach dem Modul \(E^{\prime}\) nicht kongruent sein kann. Daher darf man wiederum aus \(\Omega^{\prime}\) alle Zahlen der Formen \(E^{\prime}t+\alpha^{\prime},\allowbreak E^{\prime}t+\beta^{\prime},\allowbreak E^{\prime}t+\gamma^{\prime}\) usw. entfernen. So kann man mit immer weiteren Ausschlusszahlen fortfahren, bis die Menge der Zahlen aus \(\Omega\) so weit verkleinert ist, dass es nicht schwieriger erscheint, alle übrigen tatsächlich zu erproben, als neue Ausschlüsse vorzunehmen.

\textit{Beispiel.} Ist die Gleichung \(xx=22+97y\) gegeben, so sind die Grenzen der Werte von \(y\) gleich \(-\frac{22}{97}\) und \(24\frac14-\frac{22}{97}\). Da der Wert \(0\) offenbar unbrauchbar ist, umfasst \(\Omega\) also die Zahlen \(1,\allowbreak 2,\allowbreak 3\ldots24\). Für \(E=3\) gibt es nur den einen Nichtrest \(a=2\); daraus folgt \(\alpha=1\). Somit sind aus \(\Omega\) alle Zahlen der Form \(3t+1\) auszuschließen; die Anzahl der verbleibenden Zahlen \(\Omega^{\prime}\) ist \(16\). Ebenso hat man für \(E=4\) die Werte \(a=2,\allowbreak b=3\), also \(\alpha=0,\allowbreak \beta=1\); daher müssen die Zahlen der Formen \(4t\) und \(4t+1\) verworfen werden, und es bleiben diese acht: \(2,\allowbreak 3,\allowbreak 6,\allowbreak 11,\allowbreak 14,\allowbreak 15,\allowbreak 18,\allowbreak 23\). Ebenso findet man für \(E=5\), dass die Zahlen der Formen \(5t\) und \(5t+3\) zu verwerfen sind; es bleiben \(2,\allowbreak 6,\allowbreak 11,\allowbreak 14\). Die Ausschlusszahl \(6\) würde die Zahlen der Formen \(6t+1\) und \(6t+4\) entfernen; diese, die mit den Zahlen der Form \(3t+1\) übereinstimmen, fehlen aber bereits. Die Ausschlusszahl \(7\) entfernt die Zahlen der Formen \(7t+2,\allowbreak 7t+3,\allowbreak 7t+5\) und lässt \(6,\allowbreak 11,\allowbreak 14\) übrig. Setzt man diese für \(y\) ein, so erhält man der Reihe nach \(V=604,\allowbreak 1089,\allowbreak 1380\), wovon allein der zweite Wert ein Quadrat ist; daraus folgt \(x=\mp33\).
\SourceLeaf{395}

\Needspace{6\baselineskip}
\Article{321}
Die mit der Ausschlusszahl \(E\) ausgeführte Operation entfernt unter den Werten von \(V\), die den Werten von \(y\) in \(\Omega\) entsprechen, alle quadratischen Nichtreste von \(E\), lässt aber die Reste derselben Zahl unberührt. Daher ist leicht einzusehen, dass sich die Verwendung der Ausschlusszahlen \(E\) und \(2E\) nicht unterscheidet, wenn \(E\) ungerade ist, da in diesem Fall \(E\) und \(2E\) dieselben Reste und Nichtreste haben. Werden also die Zahlen \(3,\allowbreak 4,\allowbreak 5\) usw. nacheinander als Ausschlusszahlen verwendet, so sind die Zahlen \(6,\allowbreak 10,\allowbreak 14\) usw., die das Doppelte ungerader Zahlen sind, als überflüssig zu überspringen. Ferner ist klar, dass die beiden mit den Ausschlusszahlen \(E,\allowbreak E^{\prime}\) ausgeführten Operationen alle Werte von \(V\) entfernen, die Nichtreste beider Zahlen \(E,\allowbreak E^{\prime}\) oder einer von ihnen sind, und diejenigen übrig lassen, die Reste beider sind. Haben nun \(E\) und \(E^{\prime}\) keinen gemeinsamen Teiler, so sind alle entfernten Zahlen Nichtreste und alle übrigen Reste des Produkts \(EE^{\prime}\). Daher bewirkt die Verwendung der Ausschlusszahl \(EE^{\prime}\) in diesem Fall offenbar genau dasselbe wie die Verwendung der beiden Zahlen \(E,\allowbreak E^{\prime}\) und ist somit nach diesen überflüssig. Man darf also auch alle Ausschlusszahlen überspringen, die sich in zwei teilerfremde Faktoren zerlegen lassen, und braucht nur Primzahlen, die \(m\) nicht teilen, oder Primzahlpotenzen zu verwenden. Schließlich ist klar, dass nach Verwendung der Ausschlusszahl \(p^\mu\), einer Potenz der Primzahl \(p\), die Ausschlusszahl \(p\) oder \(p^\nu\) bei \(\nu<\mu\) überflüssig wird. Da nämlich \(p^\mu\) unter den Werten von \(V\) nur seine Reste übrig gelassen hat, sind erst recht keine Nichtreste von \(p\) oder einer beliebigen niedrigeren Potenz \(p^\nu\) mehr vorhanden. Ist aber \(p\) oder \(p^\nu\) bereits vor \(p^\mu\) verwendet worden, so kann die letztere offenbar nur solche Werte von \(V\) entfernen, die zugleich Reste von \(p\) (oder \(p^\nu\)) und Nichtreste von \(p^\mu\) sind. Daher genügt es, nur solche Nichtreste von \(p^\mu\) für \(a,\allowbreak b,\allowbreak c\) usw. zu nehmen.

\Needspace{6\baselineskip}
\Article{322}
Die Berechnung der Zahlen \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw., die einer gegebenen Ausschlusszahl \(E\) entsprechen, wird durch die folgenden Bemerkungen erheblich verkürzt. Es seien \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) usw. Wurzeln der Kongruenzen \(my\equiv a,\allowbreak my\equiv b,\allowbreak my\equiv c\) usw. \((\mathrm{mod.}\ E)\) und \(k\) eine Wurzel von \(my\equiv-A\); dann gilt offenbar \(\alpha\equiv\mathfrak A+k,\allowbreak \beta\equiv\mathfrak B+k,\allowbreak \gamma\equiv\mathfrak C+k\) usw. Müsste man nun \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) usw. tatsächlich durch Lösung dieser Kongruenzen ermitteln, so wäre dieser Weg zur Bestimmung von \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. gewiss nicht kürzer als der oben gezeigte; doch ist dies keineswegs nötig. Ist nämlich erstens \(E\) eine Primzahl und \(m\) ein quadratischer Rest von \(E\), so folgt aus Artikel \(98\), dass \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) usw.,
\SourceLeaf{396}
die die Werte der Ausdrücke \(\frac am,\allowbreak \frac bm,\allowbreak \frac cm\) usw. \((\mathrm{mod.}\ E)\) sind, verschiedene Nichtreste von \(E\) sind und daher mit \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. vollständig übereinstimmen, wenn man von ihrer Reihenfolge absieht, die hier keine Rolle spielt. Ist dagegen unter derselben Voraussetzung \(m\) ein Nichtrest von \(E\), so stimmen die Zahlen \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) usw. mit sämtlichen quadratischen Resten außer \(0\) überein. Ist \(E\) das Quadrat einer ungeraden Primzahl, \(=pp\), und \(p\) bereits als Ausschlusszahl verwendet worden, so genügt es nach dem vorigen Artikel, für \(a,\allowbreak b,\allowbreak c\) usw. diejenigen Nichtreste von \(pp\) zu nehmen, die Reste von \(p\) sind, \textit{d. h.} die Zahlen \(p,\allowbreak 2p,\allowbreak 3p\ldots pp-p\) (also sämtliche Zahlen unter \(pp\) außer \(0\), die durch \(p\) teilbar sind). Daraus ist leicht einzusehen, dass sich für \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) usw. genau dieselben Zahlen ergeben müssen, nur in anderer Reihenfolge. Setzt man ebenso nach Verwendung der Ausschlusszahlen \(p\) und \(pp\) nun \(E=p^3\), so genügt es, für \(a,\allowbreak b,\allowbreak c\) usw. die Produkte der einzelnen Nichtreste von \(p\) mit \(pp\) zu nehmen. Dann ergeben sich für \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) usw. entweder dieselben Zahlen oder die Produkte von \(pp\) mit den einzelnen Resten von \(p\) außer \(0\), je nachdem, ob \(m\) Rest oder Nichtrest von \(p\) ist. Nimmt man allgemein für \(E\) eine beliebige Primzahlpotenz, etwa \(p^\mu\), nachdem alle niedrigeren Potenzen bereits verwendet worden sind, so ergeben sich für \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) usw. die Produkte von \(p^{\mu-1}\) entweder mit sämtlichen Zahlen kleiner als \(p\), stets außer \(0\), wenn \(\mu\) gerade ist; oder mit sämtlichen Nichtresten von \(p\) kleiner als \(p\), wenn \(\mu\) ungerade ist und \(mRp\) gilt; oder mit sämtlichen Resten, wenn \(mNp\) gilt. — Ist \(E=4\), also \(a=2,\allowbreak b=3\), so hat man für \(\mathfrak A,\allowbreak \mathfrak B\) entweder \(2\) und \(3\) oder \(2\) und \(1\), je nachdem, ob \(m\equiv1\) oder \(\equiv3\; (\mathrm{mod}.\ 4)\) gilt. Setzt man nach Verwendung der Ausschlusszahl \(4\) nun \(E=8\), so hat man \(\alpha=5\), woraus sich für \(\mathfrak A\) die Werte \(5,\allowbreak 7,\allowbreak 1,\allowbreak 3\) ergeben, je nachdem, ob \(m\equiv1,\allowbreak 3,\allowbreak 5,\allowbreak 7\; (\mathrm{mod}.\ 8)\) gilt. Ist nun allgemein \(E\) eine beliebige höhere Potenz von zwei, etwa \(2^\mu\), nachdem die niedrigeren bereits verwendet worden sind, so muss man \(a=2^{\mu-1},\allowbreak b=3.2^{\mu-2}\) setzen, wenn \(\mu\) gerade ist. Daraus folgt \(\mathfrak A=2^{\mu-1},\allowbreak \mathfrak B=3.2^{\mu-2}\) oder \(=2^{\mu-2}\), je nachdem, ob \(m\equiv1\) oder \(\equiv3\) gilt. Ist dagegen \(\mu\) ungerade, so muss man \(a=5.2^{\mu-3}\) setzen; dann ist \(\mathfrak A\) gleich dem Produkt der Zahl \(2^{\mu-3}\) mit \(5,\allowbreak 7,\allowbreak 1\) oder \(3\), je nachdem, ob \(m\equiv1,\allowbreak 3,\allowbreak 5\) oder \(7\; (\mathrm{mod}.\ 8)\) gilt.

Sachkundige werden sich im Übrigen leicht einen Apparat ausdenken, mit dem die unbrauchbaren Werte von \(y\) \textit{mechanisch} aus \(\Omega\) entfernt werden können, nachdem die Zahlen \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. für so viele Ausschlusszahlen berechnet worden sind, wie nötig erscheinen; doch können wir hier weder darauf noch auf andere Hilfsmittel zur Verkürzung der Arbeit eingehen.

\clearpage
%% ---- begin sections/sixth_section_323_325.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Lösung der unbestimmten Gleichung \(mxx+nyy=A\) durch Ausschlüsse.}\end{center}

\Needspace{6\baselineskip}
\Article{323}
In Abschnitt V haben wir gezeigt, wie man sämtliche Darstellungen einer gegebenen Zahl \(A\) durch die binäre Form \(mxx+nyy\),
\SourceLeaf{397}
also die Lösungen der unbestimmten Gleichung \(mxx+nyy=A\), nach einem allgemeinen Verfahren findet, dessen Kürze ebenfalls nichts zu wünschen übrig zu lassen scheint, wenn sämtliche Werte des Ausdrucks \(\surd{-mn}\) nach dem Modul \(A\) selbst und nach der durch ihre quadratischen Faktoren geteilten Zahl bereits vorliegen. Hier wollen wir jedoch für den Fall, dass \(mn\) positiv ist, eine Lösung erläutern, die viel bequemer als die direkte ist, wenn man für diese jene Werte erst berechnen muss. Wir setzen dabei voraus, dass die Zahlen \(m\), \(n\) und \(A\) positiv und paarweise teilerfremd sind, da sich die übrigen Fälle leicht auf diesen zurückführen lassen. Offenbar genügt es auch, positive Werte von \(x,\allowbreak y\) zu ermitteln, weil die übrigen daraus allein durch Änderung der Vorzeichen folgen.

Offenbar muss \(x\) so beschaffen sein, dass \(\frac{A-mxx}{n}\), wofür wir \(V\) schreiben wollen, positiv, ganzzahlig und ein Quadrat wird. Die erste Bedingung verlangt, dass \(x\) nicht größer als \(\surd{\frac Am}\) ist; die zweite ist bei \(n=1\) von selbst erfüllt und verlangt andernfalls, dass der Wert des Ausdrucks \(\frac Am\; (\mathrm{mod}.\ n)\) ein quadratischer Rest von \(n\) ist. Bezeichnen wir sämtliche verschiedenen Werte des Ausdrucks \(\surd{\frac Am}\; (\mathrm{mod}.\ n)\) mit \(\pm r,\allowbreak \pm r^{\prime}\) usw., so muss \(x\) unter einer der Formen \(nt+r,\allowbreak nt-r,\allowbreak nt+r^{\prime}\) usw. enthalten sein. Am einfachsten wäre es daher, sämtliche Zahlen dieser Formen unterhalb der Grenze \(\surd{\frac Am}\) (die Gesamtheit dieser Zahlen wollen wir mit \(\Omega\) bezeichnen) für \(x\) einzusetzen und nur diejenigen beizubehalten, für die \(V\) ein Quadrat wird. Wie man diesen Versuch beliebig verkürzen kann, werden wir im nächsten Artikel zeigen.

\Needspace{6\baselineskip}
\Article{324}
Das Ausschlussverfahren, mit dem wir dies erreichen wollen, besteht wie in der vorigen Untersuchung darin, mehrere Zahlen nach Belieben zu wählen, die auch hier \textit{Ausschlusszahlen} heißen sollen, zu untersuchen, für welche Werte von \(x\) der Wert von \(V\) ein quadratischer Nichtrest dieser Ausschlusszahlen wird, und solche Werte von \(x\) aus \(\Omega\) zu entfernen. Durch Überlegungen, die den in Artikel \(321\) dargelegten völlig entsprechen, ergibt sich, dass man nur Primzahlen oder Primzahlpotenzen als Ausschlusszahlen verwenden muss. Bei einer Ausschlusszahl der letzteren Art sind unter den Werten von \(V\) nur diejenigen ihrer Nichtreste auszuschließen, die Reste sämtlicher niedrigerer Potenzen derselben Primzahl sind, sofern die Ausschlüsse mit diesen bereits vorgenommen worden sind.

Die Ausschlusszahl sei also \(E=p^\mu\), einschließlich des Falles \(\mu=1\), wobei \(p\) eine Primzahl ist, die \(m\) nicht teilt, und wir nehmen an\HistoricalNote{*)}{Der Kürze wegen behandeln wir die beiden Fälle, in denen \(n\) durch \(p\) teilbar beziehungsweise nicht teilbar ist, gemeinsam; im letzteren muss man \(\nu=0\) setzen.}, dass \(p^\nu\) die höchste Potenz
\SourceLeaf{398}
derselben Primzahl ist, durch die \(n\) teilbar ist. Es seien \(a,\allowbreak b,\allowbreak c\) usw. quadratische Nichtreste von \(E\): sämtliche, wenn \(\mu=1\), und die notwendigen, also diejenigen, die Reste der niedrigeren Potenzen sind, wenn \(\mu>1\). Man berechne die Wurzeln der Kongruenzen \(mz\equiv A-na,\allowbreak mz\equiv A-nb,\allowbreak mz\equiv A-nc\) usw. \((\mathrm{mod.}\ Ep^\nu=p^{\mu+\nu})\), die \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. seien. Dann ist leicht einzusehen, dass, wenn für einen Wert von \(x\) die Kongruenz \(xx\equiv\alpha\) \((\mathrm{mod.}\ Ep^\nu)\) gilt, der entsprechende Wert von \(V\) \(\equiv a\; (\mathrm{mod}.\ E)\), also ein Nichtrest von \(E\) wird; ebenso verhält es sich mit den übrigen Zahlen \(\beta,\allowbreak \gamma\) usw. Umgekehrt ist ebenso leicht einzusehen, dass, wenn ein Wert von \(x\) die Kongruenz \(V\equiv a\; (\mathrm{mod}.\ E)\) liefert, für denselben Wert \(xx\equiv\alpha\; (\mathrm{mod}.\ Ep^\nu)\) gilt. Somit liefern alle Werte von \(x\), für die \(xx\) keiner der Zahlen \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. nach dem Modul \(Ep^\nu\) kongruent ist, solche Werte von \(V\), die keiner der Zahlen \(a,\allowbreak b,\allowbreak c\) usw. nach dem Modul \(E\) kongruent sind. Man wähle nun unter den Zahlen \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. sämtliche quadratischen Reste von \(Ep^\nu\) aus, die \(g,\allowbreak g^{\prime},\allowbreak g^{\prime\prime}\) usw. seien, berechne die Werte der Ausdrücke \(\surd g,\allowbreak \surd{g^{\prime}}.\surd{g^{\prime\prime}}\) usw. \((\mathrm{mod.}\ Ep^\nu)\) und nehme an, dass sich daraus \(\pm h,\allowbreak \pm h^{\prime},\allowbreak \pm h^{\prime\prime}\) usw. ergeben. Dann ist klar, dass man sämtliche Zahlen der Formen \(Ep^\nu t\pm h,\allowbreak Ep^\nu t\pm h^{\prime},\allowbreak Ep^\nu t\pm h^{\prime\prime}\) usw. sicher aus \(\Omega\) entfernen kann und dass keinem Wert von \(x\), der nach diesem Ausschluss in \(\Omega\) verbleibt, ein Wert von \(V\) der Formen \(Eu+a,\allowbreak Eu+b,\allowbreak Eu+c\) usw. entsprechen kann. Ferner ist offenbar, dass solche Werte von \(V\) schon von selbst aus keinem Wert von \(x\) entstehen können, wenn sich unter den Zahlen \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. keine quadratischen Reste von \(Ep^\nu\) finden; in diesem Fall kann man die Zahl \(E\) daher nicht als Ausschlusszahl verwenden. — Man kann beliebig viele solche Ausschlusszahlen anwenden und so die Menge der Zahlen in \(\Omega\) beliebig verkleinern.

\enlargethispage{\baselineskip}
Sehen wir nun zu, ob man auch Primzahlen, die \(m\) teilen, oder Potenzen solcher Primzahlen als Ausschlusszahlen verwenden darf. Es sei \(B\) der Wert des Ausdrucks \(\frac An\; (\mathrm{mod}.\ m)\). Offenbar wird \(V\) stets \(B\) nach dem Modul \(m\) kongruent, welcher Wert auch für \(x\) genommen wird; zur Lösbarkeit der gegebenen Gleichung ist daher notwendig, dass \(B\) ein quadratischer Rest von \(m\) ist. Bezeichnet nun \(p\) einen beliebigen ungeraden Primteiler von \(m\), der nach Voraussetzung weder \(n\) noch \(A\) teilt und somit auch \(B\) nicht teilt, so ist für jeden Wert von \(x\) \(V\) ein Rest von \(p\) und damit auch jeder Potenz von \(p\); daher können \(p\) und seine Potenzen nicht als Ausschlusszahlen dienen. Auf genau dieselbe Weise ist, wenn \(m\) durch \(8\) teilbar ist, zur Lösbarkeit der gegebenen Gleichung notwendig, dass \(B\equiv1\; (\mathrm{mod}.\ 8)\) gilt. Dann wird auch \(V\) für jeden Wert von \(x\) \(\equiv1\) \((\mathrm{mod.}\ 8)\), und daher eignen sich die Zweierpotenzen nicht zum Ausschluss. — Wenn aber
\SourceLeaf{399}
\(m\) durch \(4\), jedoch nicht durch \(8\) teilbar ist, so muss aus demselben Grund \(B\equiv1\) \((\mathrm{mod.}\ 4)\) gelten; der Wert des Ausdrucks \(\frac An\; (\mathrm{mod}.\ 8)\) ist daher entweder \(1\) oder \(5\) und werde mit \(C\) bezeichnet. Man sieht leicht, dass für einen geraden Wert von \(x\) hier \(V\equiv C\), für einen ungeraden dagegen \(V\equiv C+4\; (\mathrm{mod}.\ 8)\) gilt. Daher sind die geraden Werte zu verwerfen, wenn \(C=5\), und die ungeraden, wenn \(C=1\). — Ist schließlich \(m\) durch \(2\), jedoch nicht durch \(4\) teilbar, so sei wie zuvor \(C\) der Wert des Ausdrucks \(\frac An\; (\mathrm{mod}.\ 8)\), der \(1,\allowbreak 3,\allowbreak 5\) oder \(7\) ist; und \(D\) sei der Wert von \(\frac{\frac12m}{n}\; (\mathrm{mod}.\ 4)\), der \(1\) oder \(3\) ist. Da nun der Wert von \(V\) offenbar stets \(\equiv C-2Dxx\; (\mathrm{mod}.\ 8)\) wird, also für gerades \(x\) \(\equiv C\) und für ungerades \(\equiv C-2D\), folgt daraus leicht, dass alle ungeraden Werte von \(x\) zu verwerfen sind, wenn \(C=1\); alle geraden, wenn \(C=3\) und \(D=1\) oder \(C=7\) und \(D=3\); und dass sämtliche übrigen Werte \(V\equiv1\; (\mathrm{mod}.\ 8)\), also einen Rest jeder Zweierpotenz liefern. In den anderen Fällen dagegen, nämlich wenn \(C=5\) oder \(C=3\) und \(D=3\) oder \(C=7\) und \(D=1\), wird \(V\equiv3,\allowbreak 5\) oder \(7\; (\mathrm{mod}.\ 8)\), ob man \(x\) gerade oder ungerade nimmt. Daraus geht hervor, dass die gegebene Gleichung in diesen Fällen überhaupt keine Lösung besitzt.

Da wir im Übrigen auf genau dieselbe Weise, wie wir hier den Wert von \(x\) durch Ausschlüsse zu finden gezeigt haben, mit den nötigen Änderungen auch den Wert von \(y\) ermitteln können, lässt sich das Ausschlussverfahren stets auf zwei Arten zur Lösung des gegebenen Problems anwenden, sofern nicht \(m=n=1\), wobei beide zusammenfallen. Meist ist diejenige vorzuziehen, für die \(\Omega\) weniger Glieder enthält, was man leicht im Voraus abschätzen kann. — Schließlich brauchen wir kaum zu bemerken, dass, wenn nach einigen Ausschlüssen \textit{sämtliche} Zahlen aus \(\Omega\) verschwunden sind, dies als sicheres Zeichen der Unlösbarkeit der gegebenen Gleichung anzusehen ist.

\Needspace{6\baselineskip}
\Article{325}
\textit{Beispiel.} Es sei die Gleichung \(3xx+455yy=10857362\) gegeben, die wir auf zwei Arten lösen wollen: \textit{erstens}, indem wir die Werte von \(x\), dann die Werte von \(y\) ermitteln. Die Grenze der ersteren ist in diesem Fall \(\surd{3619120\frac23}\), die zwischen \(1902\) und \(1903\) liegt; der Wert des Ausdrucks \(\frac A3\; (\mathrm{mod}.\ 455)\) ist \(354\), und die Werte des Ausdrucks \(\surd{354}\; (\mathrm{mod}.\ 455)\) sind \(\pm82,\allowbreak \pm152\), \(\pm173,\allowbreak \pm212\). Daher besteht \(\Omega\) aus den folgenden \(33\) Zahlen: \(82,\allowbreak 152,\allowbreak 173,\allowbreak 212,\allowbreak \) \(243,\allowbreak 282,\allowbreak 303,\allowbreak 373,\allowbreak 537,\allowbreak 607,\allowbreak 628,\allowbreak 667,\allowbreak 698,\allowbreak 737,\allowbreak 758,\allowbreak 828,\allowbreak 992,\allowbreak 1062,\allowbreak 1083,\allowbreak \) \(1122,\allowbreak 1153,\allowbreak 1192,\allowbreak 1213,\allowbreak 1283,\allowbreak 1447,\allowbreak 1517,\allowbreak 1538,\allowbreak 1577,\allowbreak 1608,\allowbreak 1647,\allowbreak 1668,\allowbreak 1738,\allowbreak \) \(1902\). Die Zahl \(3\) lässt sich in diesem Fall nicht zum Ausschluss verwenden, weil sie \(m\) teilt. Für die Ausschlusszahl \(4\) haben wir \(a=2,\allowbreak b=3\), also \(\alpha=0,\allowbreak \beta=3\);
\SourceLeaf{400}
\(g=0\), und die Werte des Ausdrucks \(\surd{g}\ (\mathrm{mod.}\ 4)\) sind \(0\) und \(2\). Somit sind alle Zahlen der Formen \(4t\) und \(4t+2\), \textit{d. h.} alle geraden Zahlen, aus \(\Omega\) zu entfernen; die sechzehn übrigen seien mit \(\Omega^{\prime}\) bezeichnet. Für \(E=5\), wobei diese Ausschlusszahl auch \(n\) teilt, haben die Kongruenzen \(mz\equiv A-2n\) und \(mz\equiv A-3n\ (\mathrm{mod.}\ 25)\) die Wurzeln \(9\) und \(24\), die beide Reste von \(25\) sind; die Werte der Ausdrücke \(\surd9\) und \(\surd{24}\ (\mathrm{mod.}\ 25)\) sind \(\pm3,\allowbreak \ \pm7\). Entfernt man aus \(\Omega^{\prime}\) sämtliche Zahlen der Formen \(25t\pm3,\allowbreak \ 25t\pm7\), so bleiben diese zehn \((\Omega^{\prime\prime})\): \(173,\allowbreak 373,\allowbreak 537,\allowbreak 667,\allowbreak 737,\allowbreak 1083,\allowbreak 1213,\allowbreak 1283,\allowbreak 1517,\allowbreak 1577\). Für \(E=7\) haben die Kongruenzen \(mz\equiv A-3n,\allowbreak \ mz\equiv A-5n,\allowbreak \ mz\equiv A-6n\) \((\mathrm{mod.}\ 49)\) die Wurzeln \(32,\allowbreak 39,\allowbreak 18\), die sämtlich Reste von \(49\) sind, und die Werte der Ausdrücke \(\surd{32},\allowbreak \surd{39},\allowbreak \surd{18}\ (\mathrm{mod.}\ 49)\) sind \(\pm9,\allowbreak \pm23,\allowbreak \pm19\). Entfernt man aus \(\Omega^{\prime\prime}\) die Zahlen der Formen \(49t\pm9,\allowbreak \ 49t\pm19,\allowbreak \ 49t\pm23\), so bleiben diese fünf \((\Omega^{\prime\prime\prime})\): \(537,\allowbreak 737\), \(1083,\allowbreak 1213,\allowbreak 1517\). Für \(E=8\) haben wir \(a=5\), also \(\alpha=5\), einen Nichtrest von \(8\); daher lässt sich die Ausschlusszahl \(8\) nicht verwenden. Die Zahl \(9\) ist aus demselben Grund zu überspringen wie \(3\). Für \(E=11\) sind die Zahlen \(a,\allowbreak b\) usw. gleich \(2,\allowbreak 6\), \(7,\allowbreak 8,\allowbreak 10\); \(\nu=0\); somit \(\alpha,\allowbreak \beta\) usw. \(=8,\allowbreak 10,\allowbreak 5,\allowbreak 0,\allowbreak 1\), von denen drei Reste von \(11\) sind, nämlich \(0,\allowbreak 1,\allowbreak 5\). Daraus folgt, dass aus \(\Omega^{\prime\prime\prime}\) die Zahlen der Formen \(11t,\allowbreak \ 11t\pm1,\allowbreak \ 11t\pm4\) zu verwerfen sind, worauf \(537,\allowbreak 1083,\allowbreak 1213\) übrig bleiben. Bei der Probe ergeben sich für \(V\) der Reihe nach die Werte \(21961,\allowbreak 16129,\allowbreak 14161\), von denen allein der zweite und dritte Quadrate sind. Die gegebene Gleichung besitzt daher zwei Lösungen mit positiven Werten von \(x,\allowbreak y\), nämlich \(x=1083,\allowbreak y=127\) und \(x=1213,\allowbreak y=119\).

\begin{samepage}
\textit{Zweitens.} Will man die andere Unbekannte derselben Gleichung durch Ausschlüsse ermitteln, so bringe man diese in die Form \(455xx+3yy=10857362\), indem man \(x\) mit \(y\) vertauscht, um sämtliche Bezeichnungen der Artikel \(323,\allowbreak 324\) beibehalten zu können. Die Grenze der Werte von \(x\) liegt hier zwischen \(154\) und \(155\); der Wert des Ausdrucks \(\frac Am\ (\mathrm{mod.}\ n)\) ist \(1\), und die Werte von \(\surd1\ (\mathrm{mod.}\ 3)\) sind \(+1\) und \(-1\). Daher enthält \(\Omega\) sämtliche Zahlen der Formen \(3t+1\) und \(3t-1\), \textit{d. h.} alle durch \(3\) nicht teilbaren Zahlen bis einschließlich \(154\), deren Anzahl \(103\) ist. Wendet man die oben gegebenen Regeln an, so findet man, dass für die Ausschlusszahlen \(3;\allowbreak \ 4;\allowbreak \ 9;\allowbreak \ 11;\allowbreak \) \(17;\allowbreak \ 19;\allowbreak \ 23\) die Zahlen der Formen \(9t\pm4;\allowbreak \ 4t,\allowbreak \ 4t\pm2\), also alle geraden Zahlen; \(27t\pm1,\allowbreak \ 27t\pm10;\allowbreak \ 11t,\allowbreak \ 11t\pm1,\allowbreak \ 11t\pm3;\allowbreak \ 17t\pm3,\allowbreak \ 17t\pm4,\allowbreak \ 17t\pm5\), \(17t\pm7;\allowbreak \ 19t\pm2,\allowbreak \ 19t\pm3,\allowbreak \ 19t\pm8,\allowbreak \ 19t\pm9;\allowbreak \ 23t,\allowbreak \ 23t\pm1,\allowbreak \ 23t\pm5,\allowbreak \ 23t\pm7\), \(23t\pm9,\allowbreak \ 23t\pm10\) zu verwerfen sind. Nach deren Entfernung bleiben \(119,\allowbreak 127\) übrig, die allein \(V\) einen quadratischen Wert geben und dieselben Lösungen liefern, zu denen wir oben gelangt sind.
\par\end{samepage}
\SourceLeaf{401}

\clearpage
%% ---- begin sections/sixth_section_326_328.tex (inlined; the line after its last line continues the line that input it)
\Needspace{6\baselineskip}
\Article{326}
Das vorangehende Verfahren ist schon für sich so bequem, dass es kaum etwas zu wünschen übrig lässt. Dennoch kann es durch verschiedene Hilfsmittel noch erheblich verkürzt werden, von denen wir hier nur wenige berühren können. Wir beschränken die Untersuchung daher auf den Fall, dass die Ausschlusszahl eine ungerade Primzahl ist, die \(A\) nicht teilt, oder eine Potenz einer solchen Primzahl, zumal sich die übrigen Fälle entweder darauf zurückführen oder durch ein ähnliches Verfahren behandeln lassen. Nehmen wir \textit{erstens} an, dass die Ausschlusszahl \(E=p\) eine Primzahl ist, die keine der Zahlen \(m,\allowbreak n\) teilt, und die Werte der Ausdrücke \(\frac Am,\allowbreak -\frac{na}m,\allowbreak -\frac{nb}m\), \(-\frac{nc}m\) usw. \((\mathrm{mod.}\ p)\) der Reihe nach \(k,\allowbreak \mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) usw. sind. Dann findet man die Zahlen \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. durch die Kongruenzen \(\alpha\equiv k+\mathfrak A,\allowbreak \ \beta\equiv k+\mathfrak B,\allowbreak \ \gamma\equiv k+\mathfrak C\) usw. \((\mathrm{mod.}\ p)\). Die Zahlen \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) usw. lassen sich jedoch durch ein Hilfsmittel, das dem in Artikel \(322\) verwendeten völlig entspricht, ohne Berechnung der Kongruenzen ermitteln. Sie stimmen entweder mit sämtlichen Nichtresten oder mit sämtlichen Resten von \(p\), außer \(0\), überein, je nachdem, ob der Wert des Ausdrucks \(-\frac mn\ (\mathrm{mod.}\ p)\) oder, was hier auf dasselbe hinausläuft, die Zahl \(-mn\) ein Rest oder ein Nichtrest von \(p\) ist. So hat man im \textit{Beispiel} II des vorigen Artikels für \(E=17\) den Wert \(k=7\); \(-mn=-1365\equiv12\) ist ein Nichtrest von \(17\). Daher sind die Zahlen \(\mathfrak A,\allowbreak \mathfrak B\) usw. gleich \(1,\allowbreak 2,\allowbreak 4,\allowbreak 8,\allowbreak 9,\allowbreak 13,\allowbreak 15,\allowbreak 16\) und die Zahlen \(\alpha,\allowbreak \beta\) usw. gleich \(8,\allowbreak 9,\allowbreak 11,\allowbreak 15,\allowbreak 16,\allowbreak 3,\allowbreak 5,\allowbreak 6\). Davon sind \(8,\allowbreak 9,\allowbreak 15,\allowbreak 16\) Reste; somit ergeben sich für \(\pm h,\allowbreak h^{\prime}\) usw. die Werte \(\pm5,\allowbreak 3,\allowbreak 7,\allowbreak 4\). — Wer öfter solche Probleme zu lösen hat, wird sich die Arbeit erheblich erleichtern, wenn er für mehrere Primzahlen \(p\) die Werte von \(h,\allowbreak h^{\prime}\) usw., die den einzelnen Werten von \(k\ (1,\allowbreak 2,\allowbreak 3\ldots p-1)\) entsprechen, unter beiden Voraussetzungen berechnet: dass \(-mn\) Rest beziehungsweise Nichtrest von \(p\) ist. Ferner bemerken wir, dass die Anzahl der Zahlen \(h,\allowbreak -h,\allowbreak h^{\prime}\) usw. stets \(\frac12(p-1)\) ist, wenn sowohl \(k\) als auch \(-mn\) Reste oder beide Nichtreste von \(p\) sind; \(\frac12(p-3)\), wenn die erste Zahl \(R.\) und die zweite \(NR.\) ist; und \(\frac12(p+1)\), wenn die erste \(NR.\) und die zweite \(R.\) ist. Den Beweis dieses Satzes müssen wir jedoch auslassen, um nicht zu ausführlich zu werden.

\textit{Zweitens} lassen sich die Fälle, in denen \(E\) eine Primzahl ist, die \(n\) teilt, oder eine Potenz einer ungeraden Primzahl, die \(n\) teilt oder nicht teilt, noch bequemer behandeln. Wir fassen sämtliche Fälle zusammen und setzen unter Beibehaltung aller Bezeichnungen des Artikels \(324\) nun \(n=n^{\prime}p^\nu\), sodass \(n^{\prime}\) durch \(p\) nicht teilbar ist. Die Zahlen \(a,\allowbreak b,\allowbreak c\) usw. sind die Produkte von \(p^{\mu-1}\) entweder mit sämtlichen Zahlen kleiner als \(p\), außer \(0\), oder mit sämtlichen Nichtresten von \(p\) unterhalb \(p\), je nachdem, ob \(\mu\) gerade oder ungerade ist; sie seien allgemein durch \(up^{\mu-1}\) bezeichnet. Es sei \(k\) der Wert des Ausdrucks \(\frac Am\ (\mathrm{mod.}\ p^{\mu+\nu})\). Dieser ist durch \(p\) nicht teilbar, weil dieselbe Eigenschaft bei \(A\) vorausgesetzt wird;
\SourceLeaf{402}
ferner ist klar, dass sämtliche Zahlen \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. der Zahl \(k\) nach dem Modul \(p\) kongruent sind und daher \(p^\mu\) nichts aus \(\Omega\) ausschließt, wenn \(kNp\) gilt. Gilt dagegen \(kRp\) und somit auch \(kRp^{\mu+\nu}\), so sei \(r\) ein Wert des Ausdrucks \(\surd k\ (\mathrm{mod.}\ p^{\mu+\nu})\), der durch \(p\) nicht teilbar ist, und \(e\) der Wert von \(-\frac{n^{\prime}}{2mr}\ (\mathrm{mod.}\ p)\). Dann gilt \(\alpha\equiv rr+2era p^\nu\ (\mathrm{mod.}\ p^{\mu+\nu})\), woraus leicht folgt, dass \(\alpha\) ein Rest von \(p^{\mu+\nu}\) ist und die Werte des Ausdrucks \(\surd\alpha\ (\mathrm{mod.}\ p^{\mu+\nu})\) gleich \(\pm(r+ea p^\nu)\) sind. Somit sind sämtliche Zahlen \(h,\allowbreak h^{\prime},\allowbreak h^{\prime\prime}\) usw. durch \(r+uep^{\mu+\nu-1}\) darstellbar. Schließlich folgt daraus leicht, dass die Zahlen \(h,\allowbreak h^{\prime},\allowbreak h^{\prime\prime}\) usw. entstehen, indem man \(r\) zu den Produkten von \(p^{\mu+\nu-1}\) entweder mit sämtlichen Zahlen unter \(p\), außer \(0\), addiert, wenn \(\mu\) gerade ist; oder mit sämtlichen Nichtresten von \(p\) unter dieser Grenze, wenn \(\mu\) ungerade ist und \(eRp\) oder, was hier dasselbe bedeutet, \(-2mrn^{\prime}Rp\) gilt; oder mit sämtlichen Resten, außer \(0\), wenn \(\mu\) ungerade ist und \(-2mrn^{\prime}Np\) gilt.

Sobald die Zahlen \(h,\allowbreak h^{\prime}\) usw. für die einzelnen Ausschlusszahlen, die man verwenden will, ermittelt sind, lässt sich im Übrigen auch der Ausschluss selbst durch mechanische Operationen ausführen, die sich jeder in diesen Dingen Erfahrene leicht selbst ausdenken kann, wenn es der Mühe wert erscheint.

Schließlich müssen wir bemerken, dass jede Gleichung \(axx+2bxy+cyy=M\), in der \(bb-ac\) eine negative Zahl \(=-D\) ist, leicht auf die oben betrachtete Form zurückgeführt werden kann. Bezeichnen wir nämlich den größten gemeinsamen Teiler der Zahlen \(a,\allowbreak b\) mit \(m\) und setzen \[ a=ma^{\prime}.\quad b=mb^{\prime},\quad \frac Dm=a^{\prime}c-mb^{\prime}b^{\prime}=n,\quad a^{\prime}x+b^{\prime}y=x^{\prime} \] so ist jene Gleichung offenbar zu \(mx^{\prime}x^{\prime}+nyy=a^{\prime}M\) äquivalent und lässt sich nach den oben angegebenen Regeln lösen. Von deren Lösungen sind aber nur diejenigen beizubehalten, in denen \(x^{\prime}-b^{\prime}y\) durch \(a^{\prime}\) teilbar ist, aus denen sich also ganzzahlige Werte von \(x\) ergeben.

\Needspace{9\baselineskip}\begin{center}\textit{Ein anderes Verfahren zur Lösung der Kongruenz \(xx\equiv A\), wenn \(A\) negativ ist.}\end{center}

\Needspace{6\baselineskip}\Article{327}
Wie die in Abschnitt V angegebene direkte Lösung der Gleichung \(axx+2bxy+cyy=M\) die Werte des Ausdrucks \(\surd{(bb-ac)}\ (\mathrm{mod.}\ M)\) als bekannt voraussetzt, so liefert umgekehrt für den Fall, dass \(bb-ac\) negativ ist, die oben erläuterte indirekte Lösung ein sehr bequemes Verfahren zur Ermittlung jener Werte. Besonders bei einem sehr großen Wert von \(M\) ist es dem Verfahren des Artikels \(322\) und der folgenden Artikel bei weitem vorzuziehen. Wir nehmen jedoch an, dass \(M\) eine Primzahl ist oder wenigstens ihre Faktoren, falls sie zusammengesetzt ist,
\SourceLeaf{403}
noch unbekannt sind. Wüsste man nämlich, dass die Primzahl \(p\) die Zahl \(M\) teilt und \(M=p^\mu M^{\prime}\) gilt, wobei \(M^{\prime}\) den Faktor \(p\) nicht mehr enthält, so wäre es viel bequemer, die Werte des Ausdrucks \(\surd{(bb-ac)}\) für die Moduln \(p^\mu\) und \(M^{\prime}\) einzeln zu ermitteln, die ersteren aus den Werten nach dem Modul \(p\), Artikel \(101\), und die Werte nach dem Modul \(M\) durch deren Verbindung abzuleiten, Artikel \(105\).

Gesucht seien also sämtliche Werte des Ausdrucks \(\surd{-D}\ (\mathrm{mod.}\ M)\), wobei \(D\) und \(M\) als positiv und \(M\) unter einer Form der Teiler von \(xx+D\) enthalten vorausgesetzt werden, Artikel \(147\) und die folgenden. Andernfalls stünde nämlich von vornherein fest, dass keine Zahlen dem gegebenen Ausdruck genügen können. Die gesuchten Werte, von denen stets je zwei entgegengesetzt sind, seien \(\pm r,\allowbreak \pm r^{\prime},\allowbreak \pm r^{\prime\prime}\) usw., und es gelte \(D+rr=Mh,\allowbreak \ D+r^{\prime}r^{\prime}=Mh^{\prime},\allowbreak \ D+r^{\prime\prime}r^{\prime\prime}=Mh^{\prime\prime}\) usw. Die Klassen, zu denen die Formen \((M,\allowbreak r,\allowbreak h),\allowbreak \ (M,\allowbreak -r,\allowbreak h),\allowbreak \ (M,\allowbreak r^{\prime},\allowbreak h^{\prime})\), \((M,\allowbreak -r^{\prime},\allowbreak h^{\prime}),\allowbreak \ (M,\allowbreak r^{\prime\prime},\allowbreak h^{\prime\prime}).\ (M,\allowbreak -r^{\prime\prime},\allowbreak h^{\prime\prime})\) usw. gehören, seien der Reihe nach mit \(\mathfrak C,\allowbreak -\mathfrak C,\allowbreak \mathfrak C^{\prime},\allowbreak -\mathfrak C^{\prime}\), \(\mathfrak C^{\prime\prime},\allowbreak -\mathfrak C^{\prime\prime}\) usw. und ihre Gesamtheit mit \(\mathfrak G\) bezeichnet. Diese Klassen sind im Allgemeinen zwar als unbekannt anzusehen. Dennoch ist klar, \textit{erstens}, dass sie sämtlich positiv und eigentlich primitiv sind, \textit{zweitens}, dass sie alle zu demselben Geschlecht gehören, dessen \textit{Charakter} sich leicht aus der Beschaffenheit der Zahl \(M\), \textit{d. h.} aus ihren Beziehungen zu den einzelnen Primteilern von \(D\) und außerdem zu \(4\) oder \(8\), wenn diese nötig sind, erkennen lässt, Artikel \(230\). Da vorausgesetzt ist, dass \(M\) unter einer Form der Teiler von \(xx+D\) enthalten ist, können wir von vornherein sicher sein, dass diesem Charakter notwendig ein Geschlecht positiver, eigentlich primitiver Formen der Determinante \(-D\) entspricht, selbst wenn der Ausdruck \(\surd{-D}\ (\mathrm{mod.}\ M)\) möglicherweise keine Lösungen besitzt. Da dieses Geschlecht somit bekannt ist, lassen sich sämtliche darin enthaltenen Klassen ermitteln; sie seien \(C,\allowbreak C^{\prime},\allowbreak C^{\prime\prime}\) usw. und ihre Gesamtheit \(G\).

Somit ist klar, dass jede Klasse \(\mathfrak C,\allowbreak -\mathfrak C\) usw. mit einer Klasse in \(G\) identisch sein muss. Es kann auch vorkommen, dass mehrere Klassen in \(\mathfrak G\) untereinander und somit mit derselben Klasse in \(G\) identisch sind. Enthält \(G\) nur eine einzige Klasse, so stimmen gewiss alle Klassen in \(\mathfrak G\) mit dieser überein. Wählt man daher aus den Klassen \(C,\allowbreak C^{\prime},\allowbreak C^{\prime\prime}\) usw. die einfachsten Formen \(f,\allowbreak f^{\prime},\allowbreak f^{\prime\prime}\) usw., je eine aus jeder, so befindet sich unter diesen eine Form aus jeder Klasse in \(\mathfrak G\). Ist nun \(axx+2bxy+cyy\) eine Form in der Klasse \(\mathfrak C\), so gibt es durch sie zwei Darstellungen der Zahl \(M\), die zum Wert \(r\) gehören; ist die eine \(x=m,\allowbreak y=n\), so ist die andere \(x=-m,\allowbreak y=-n\). Nur der Fall \(D=1\) ist auszunehmen, in dem es vier Darstellungen gibt; siehe Artikel \(180\).

Hieraus folgt, dass, wenn sämtliche Darstellungen der Zahl \(M\) durch die einzelnen Formen \(f,\allowbreak f^{\prime},\allowbreak f^{\prime\prime}\) usw. nach dem oben angegebenen indirekten Verfahren ermittelt und
\SourceLeaf{404}
daraus die Werte des Ausdrucks \(\surd{-D}\ (\mathrm{mod.}\ M)\) abgeleitet werden, zu denen die einzelnen Darstellungen gehören, Artikel 154 und die folgenden, man \textit{sämtliche} Werte dieses Ausdrucks erhält, und zwar jeden zweimal oder, wenn \(D=1\), viermal. \textit{Q. E. F.} Finden sich unter \(f,\allowbreak f^{\prime}\) usw. Formen, durch die \(M\) nicht darstellbar ist, so zeigt dies an, dass sie zu keiner Klasse in \(\mathfrak G\) gehören und deshalb unberücksichtigt bleiben müssen. Lässt sich aber \(M\) durch keine jener Formen darstellen, so muss \(-D\) ein quadratischer Nichtrest von \(M\) sein. --- Bei diesen Operationen sind noch die folgenden Bemerkungen zu beachten.

I. Unter den hier verwendeten Darstellungen der Zahl \(M\) durch die Formen \(f,\allowbreak f^{\prime}\) usw. sind solche zu verstehen, bei denen die Werte der Unbestimmten teilerfremd sind. Ergeben sich andere, bei denen diese Werte einen gemeinsamen Teiler \(\mu\) haben, was nur vorkommen kann, wenn \(\mu\mu\) die Zahl \(M\) teilt, und gewiss vorkommt, wenn \(-D\,\mathrm R\,\frac{M}{\mu\mu}\) gilt, so müssen sie für den vorliegenden Zweck ganz unberücksichtigt bleiben, obwohl sie in anderer Hinsicht nützlich sein können.

II. Unter sonst gleichen Umständen ist die Arbeit offenbar umso leichter, je kleiner die Anzahl der Klassen \(f,\allowbreak f^{\prime},\allowbreak f^{\prime\prime}\) usw. ist, und daher am kürzesten, wenn \(D\) eine der 65 in Artikel 303 angegebenen Zahlen ist, für die jedes Geschlecht nur eine einzige Klasse enthält.

III. Da je zwei solche Darstellungen \(x=m,\allowbreak y=n\) und \(x=-m,\allowbreak y=-n\) stets zu demselben Wert gehören, genügt es offenbar, nur diejenigen Darstellungen zu betrachten, in denen \(y\) positiv ist. Verschiedene Darstellungen \textit{dieser Art} entsprechen daher stets verschiedenen Werten des Ausdrucks \(\surd{-D}\ (\mathrm{mod.}\ M)\), sodass die Anzahl sämtlicher verschiedener Werte der Anzahl aller sich ergebenden Darstellungen dieser Art gleich ist, stets mit Ausnahme des Falles \(D=1\), in dem die erstere Anzahl die Hälfte der letzteren ist.

\begin{samepage}
IV. Da mit dem einen der beiden entgegengesetzten Werte \(+r,\allowbreak -r\) auch der andere unmittelbar bekannt ist, lassen sich die Operationen noch etwas verkürzen. Ergibt sich der Wert \(r\) aus einer Darstellung der Zahl \(M\) durch eine Form in der Klasse \(C\), \textit{d. h.} gilt \(\mathfrak C=C\), so entsteht der entgegengesetzte Wert \(-r\) offenbar aus einer Darstellung durch eine Form in der zu \(C\) entgegengesetzten Klasse. Diese unterscheidet sich von der Klasse \(C\), sofern letztere nicht ambig ist. Sind also nicht sämtliche Klassen in \(G\) ambig, so braucht man von den übrigen nur die Hälfte zu betrachten, nämlich je eine aus jedem entgegengesetzten Paar. Die andere kann unberücksichtigt bleiben, da man schon ohne Rechnung voraussieht, dass sich aus ihr die entgegengesetzten Werte zu denen der ersteren ergeben. Ist dagegen \(C\) ambig, so entstehen daraus die beiden Werte \(r\) und \(-r\) zugleich. Wurde nämlich aus \(C\) die ambige Form
\SourceLeaf{405}
\(axx+2bxy+cyy\) gewählt und ergab sich der Wert \(r\) aus der Darstellung \(x=m,\allowbreak y=n\), so ergibt sich der Wert \(-r\) aus \(x=-m-\frac{2bn}{a},\allowbreak \ y=n\).
\par\end{samepage}

V. Im Fall \(D=1\) gibt es insgesamt nur eine Klasse, aus der, wie wir annehmen dürfen, die Form \(xx+yy\) gewählt worden sei. Ergibt sich der Wert \(r\) aus der Darstellung \(x=m,\allowbreak y=n\), so ergibt sich derselbe aus \(x=-m,\allowbreak y=-n;\allowbreak \ x=n,\allowbreak y=-m;\allowbreak \ x=-n,\allowbreak y=m\) und der entgegengesetzte Wert \(-r\) aus \(x=m,\allowbreak y=-n;\allowbreak x=-m,\allowbreak y=n;\allowbreak \ x=n,\allowbreak y=m;\allowbreak \ x=-n,\allowbreak y=-m\). Daher genügt von diesen acht Darstellungen, die eine einzige Zerlegung bilden, eine, wenn wir nur dem daraus erhaltenen Wert seinen entgegengesetzten zuordnen.

VI. Der Wert des Ausdrucks \(\surd{-D}\ (\mathrm{mod.}\ M)\), zu dem die Darstellung \(M=amm+2bmn+cnn\) gehört, ist nach Artikel 155 gleich \(\mu(mb+nc)-\nu(ma+nb)\) oder einer beliebigen hierzu nach \(M\) kongruenten Zahl, wobei \(\mu,\allowbreak \nu\) so gewählt sind, dass \(\mu m+\nu n=1\) gilt. Bezeichnen wir einen solchen Wert mit \(v\), so gilt \[\begin{aligned}
mv&\equiv\mu m(mb+nc)-\nu(M-mnb-nnc)\\
&\equiv(\mu m+\nu n)(mb+nc)\equiv mb+nc\ (\mathrm{mod.}\ M)
\end{aligned}\] Somit ist \(v\) ein Wert des Ausdrucks \(\frac{mb+nc}{m}\ (\mathrm{mod.}\ M)\); ebenso findet man, dass \(v\) ein Wert des Ausdrucks \(-\frac{ma+nb}{n}\ (\mathrm{mod.}\ M)\) ist. Diese Formeln sind häufig derjenigen vorzuziehen, aus der sie abgeleitet wurden.

\Needspace{6\baselineskip}\Article{328}
{\rightskip=0pt plus 1fil\relax
\textit{Beispiele.} I. Gesucht sind sämtliche Werte des Ausdrucks \(\surd{-1365}\ (\mathrm{mod.}\ 5428681=M)\). Die Zahl \(M\) ist hier \(\equiv1,\allowbreak 1,\allowbreak 1,\allowbreak 6,\allowbreak 11\ (\mathrm{mod.}\ 4,\allowbreak 3,\allowbreak 5,\allowbreak 7,\allowbreak 13)\) und somit unter einer Form der Teiler von \(xx+1,\allowbreak \ xx+3,\allowbreak \ xx-5\) sowie unter einer Form der Nichtteiler von \(xx+7,\allowbreak \ xx-13\), also unter einer Form der Teiler von \(xx+1365\) enthalten. Der Charakter des Geschlechts, in dem sich die Klassen \(\mathfrak G\) befinden, ist daher \(1,\allowbreak 4;\allowbreak \ R3;\allowbreak \ R5;\allowbreak \ N7;\allowbreak \ N13\). Dieses Geschlecht enthält nur eine Klasse, aus der wir die Form \(6xx+6xy+229yy\) wählen. Um sämtliche Darstellungen der Zahl \(M\) durch diese zu finden, setzen wir \(2x+y=x^{\prime}\), woraus \(3x^{\prime}x^{\prime}+455yy=2M\) folgen muss. Diese Gleichung besitzt vier Lösungen, in denen \(y\) positiv ist, nämlich \(y=127,\allowbreak \ x^{\prime}=\pm1083,\allowbreak \ y=119,\allowbreak \ x^{\prime}=\pm1213\). Daraus ergeben sich vier Lösungen der Gleichung \(6xx+6xy+229yy=M\), in denen \(y\) positiv ist: \[\renewcommand{\arraystretch}{1.25}\begin{array}{c|r|r|r|r}x&478&-605&547&-666\\y&127&127&119&119\end{array}\] Die erste Lösung liefert für \(v\) den Wert des Ausdrucks \(\frac{30517}{478}\) oder \(-\frac{3249}{127}\ (\mathrm{mod.}\ M)\), woraus man
\SourceLeaf{406}
\(2350978\) erhält; die zweite liefert den entgegengesetzten Wert \(-2350978\), die dritte \(2600262\) und die vierte den entgegengesetzten Wert \(-2600262\).
\par}

II. Sollen die Werte des Ausdrucks \(\surd{-286}\ (\mathrm{mod.}\ 4272943=M)\) gefunden werden, so ergibt sich als Charakter des Geschlechts, in dem die Klassen \(\mathfrak G\) enthalten sind, \(1\text{ und }7,\allowbreak 8;\allowbreak \ R11;\allowbreak \ R13\). Es ist somit das Hauptgeschlecht, das drei Klassen enthält, dargestellt durch die Formen \((1,\allowbreak 0,\allowbreak 286)\), \((14,\allowbreak 6,\allowbreak 23),\allowbreak \ (14,\allowbreak -6,\allowbreak 23)\). Die dritte darf man als der zweiten entgegengesetzt unberücksichtigt lassen. Durch die Form \(xx+286yy\) findet man zwei Darstellungen der Zahl \(M\), in denen \(y\) positiv ist, nämlich \(y=103,\allowbreak \ x=\pm1113\), woraus sich die Werte \(1493445,\allowbreak \ -1493445\) des gegebenen Ausdrucks ergeben. Durch die Form \((14,\allowbreak 6,\allowbreak 23)\) ist aber \(M\) nicht darstellbar; daraus folgt, dass es außer den beiden gefundenen keine weiteren Werte gibt.

III. Ist der Ausdruck \(\surd{-70}\ (\mathrm{mod.}\ 997331)\) gegeben, so müssen die Klassen \(\mathfrak G\) in dem Geschlecht liegen, dessen Charakter \(3\text{ und }5,\allowbreak 8;\allowbreak \ R5;\allowbreak \ N7\) ist. Dieses enthält nur eine Klasse, deren darstellende Form \((5,\allowbreak 0,\allowbreak 14)\) ist. Führt man jedoch die Rechnung aus, so findet man, dass die Zahl \(997331\) durch die Form \((5,\allowbreak 0,\allowbreak 14)\) nicht darstellbar ist; daher muss \(-70\) ein quadratischer Nichtrest jener Zahl sein.

\clearpage
%% ---- begin sections/sixth_section_329_330.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Zwei Verfahren zur Unterscheidung von zusammengesetzten Zahlen und Primzahlen und zur Ermittlung der Faktoren der ersteren.}\end{center}

\Needspace{6\baselineskip}\Article{329}
Dass die Aufgabe, Primzahlen von zusammengesetzten Zahlen zu unterscheiden und die letzteren in ihre Primfaktoren zu zerlegen, zu den wichtigsten und nützlichsten der gesamten Arithmetik gehört und den Fleiß und Scharfsinn der Mathematiker sowohl der älteren als auch der neueren Zeit beschäftigt hat, ist so bekannt, dass es überflüssig wäre, ausführlich darüber zu sprechen. Dennoch müssen wir zugeben, dass sämtliche bisher vorgeschlagenen Verfahren entweder auf sehr besondere Fälle beschränkt oder so mühsam und langwierig sind, dass sie schon bei Zahlen innerhalb der Grenzen der von verdienstvollen Männern aufgestellten Tafeln, also bei Zahlen, für die aufwendige Verfahren überflüssig sind, selbst die Geduld eines geübten Rechners erschöpfen; auf größere Zahlen lassen sie sich meist kaum anwenden. Jene allgemein verfügbaren Tafeln, von denen wir hoffen dürfen, dass sie nach und nach weiter fortgesetzt werden, reichen zwar in den meisten gewöhnlichen Fällen gewiss aus. Dennoch bietet sich einem erfahrenen Rechner nicht selten Gelegenheit, aus der Zerlegung großer Zahlen in Faktoren erhebliche Vorteile zu ziehen, die einen mäßigen Zeitaufwand reichlich aufwiegen. Außerdem scheint es die Würde der Wissenschaft zu verlangen, sämtliche Hilfsmittel zur Lösung eines so eleganten und berühmten Problems sorgfältig weiterzuentwickeln. Aus diesen Gründen
\SourceLeaf{407}
zweifeln wir nicht, dass die beiden folgenden Verfahren, deren Wirksamkeit und Kürze wir aus langer Erfahrung bestätigen können, den Liebhabern der Arithmetik willkommen sein werden. Im Übrigen liegt es in der Natur der Aufgabe, dass \textit{jedes} Verfahren zunehmend aufwendiger wird, je größer die Zahlen sind, auf die es angewandt wird. Bei den folgenden Verfahren wachsen die Schwierigkeiten jedoch sehr langsam; Zahlen mit sieben, acht oder sogar noch mehr Ziffern sind besonders durch das zweite stets mit Erfolg behandelt worden, und zwar mit der ganzen Geschwindigkeit, die man bei so großen Zahlen vernünftigerweise erwarten darf. Nach sämtlichen bisher bekannten Verfahren würden sie eine Arbeit verlangen, die selbst einem unermüdlichen Rechner unerträglich wäre.

Bevor man die folgenden Verfahren verwendet, ist es stets sehr nützlich, die Division der gegebenen Zahl durch einige der kleinsten Primzahlen zu versuchen, etwa durch \(2,\allowbreak 3,\allowbreak 5,\allowbreak 7\) usw. bis \(19\) oder noch weiter. So vermeidet man nicht nur, es zu bereuen, einen solchen Teiler durch schwierige und aufwendige Verfahren gefunden zu haben, obwohl er sich durch bloße Division viel leichter hätte finden lassen\HistoricalNote{*)}{Umso mehr, als sich im Allgemeinen unter sechs Zahlen kaum eine findet, die durch keine der Zahlen \(2,\allowbreak 3,\allowbreak 5\ldots19\) teilbar ist.}; auch kann das zweite Verfahren, wenn keine dieser Divisionen gelingt, die dabei entstehenden \textit{Reste} mit großem Nutzen verwenden. Ist zum Beispiel die Zahl \(314159265\) in ihre Faktoren zu zerlegen, so gelingt die Division durch \(3\) zweimal, danach auch die Division durch \(5\) und \(7\), sodass man \(314159265=9.5.7.997331\) erhält. Daher genügt es, die Zahl \(997331\), die durch \(11,\allowbreak 13,\allowbreak 17,\allowbreak 19\) nicht teilbar ist, genauer zu untersuchen. Ebenso werden wir bei der gegebenen Zahl \(43429448\) den Faktor \(8\) abtrennen und die aufwendigeren Verfahren auf den Quotienten \(5428681\) anwenden.

\Needspace{6\baselineskip}\Article{330}
Das \textsc{erste Verfahren} beruht auf dem Satz, dass \textit{jede positive oder} \textit{negative Zahl, die quadratischer Rest einer anderen Zahl} \(M\) \textit{ist, auch ein Rest jedes} \textit{Teilers von} \(M\) \textit{ist.} Bekanntlich ist, wenn \(M\) durch keine Primzahl unterhalb \(\surd M\) teilbar ist, \(M\) gewiss eine Primzahl. Sind aber sämtliche Primzahlen unterhalb dieser Grenze, die \(M\) teilen, gleich \(p,\allowbreak q\) usw., so besteht \(M\) entweder aus diesen \textit{allein} oder ihren Potenzen oder kann nur \textit{einen} weiteren Primfaktor größer als \(\surd M\) enthalten. Diesen findet man, indem man \(M\) durch \(p,\allowbreak q\) usw. so oft wie möglich dividiert. Bezeichnen wir die Gesamtheit aller Primzahlen unterhalb \(\surd M\), mit Ausnahme derjenigen, durch die eine Division bereits erfolglos versucht worden ist, mit \(\Omega\), so genügt es offenbar,
\SourceLeaf{408}
sämtliche Primteiler von \(M\), die in \(\Omega\) enthalten sind, zu finden. Weiß man nun auf irgendeinem Weg, dass eine Zahl \(r\), die kein Quadrat ist, quadratischer Rest von \(M\) ist, so kann keine Primzahl, für die \(r\) ein \(NR.\) ist, ein Teiler von \(M\) sein. Daher darf man aus \(\Omega\) sämtliche solchen Primzahlen entfernen, die meist ungefähr die Hälfte aller ausmachen. Weiß man außerdem von einer weiteren Zahl, die kein Quadrat ist, \(r^{\prime}\), dass sie ein Rest von \(M\) ist, so kann man unter den nach dem ersten Ausschluss in \(\Omega\) verbleibenden Primzahlen wiederum diejenigen ausschließen, für die \(r^{\prime}\) ein \(NR.\) ist. Diese machen wiederum ungefähr die Hälfte aus, sofern die Reste \(r\) und \(r^{\prime}\) unabhängig sind, \textit{d. h.} sofern nicht der eine von selbst notwendig Rest sämtlicher Zahlen ist, von denen der andere Rest ist; dies wäre der Fall, wenn \(rr^{\prime}\) ein Quadrat wäre. Sind noch weitere Reste von \(M\) bekannt, \(r^{\prime\prime},\allowbreak r^{\prime\prime\prime}\) usw., die alle von den übrigen unabhängig sind\HistoricalNote{*)}{Ist das Produkt beliebig vieler der Zahlen \(r,\allowbreak r^{\prime},\allowbreak r^{\prime\prime}\) usw. ein Quadrat, so ist jede von ihnen, etwa \(r\), Rest jeder Primzahl, die keine dieser Zahlen teilt und die Rest der übrigen Zahlen \(r^{\prime},\allowbreak r^{\prime\prime}\) usw. ist. Damit also beliebig viele Reste als unabhängig betrachtet werden können, darf kein Produkt aus zweien, dreien usw. ein Quadrat sein.}, so lassen sich mit jedem ähnliche Ausschlüsse vornehmen. Dadurch nimmt die Menge der Zahlen in \(\Omega\) sehr rasch ab, sodass bald entweder alle entfernt sind, in welchem Fall \(M\) gewiss eine Primzahl ist, oder nur so wenige übrig bleiben, darunter offenbar sämtliche Primteiler von \(M\), falls es solche gibt, dass die Division durch sie ohne Mühe versucht werden kann. Bei einer Zahl, die eine Million nicht wesentlich übersteigt, genügen meist sechs oder sieben Ausschlüsse reichlich; bei einer Zahl mit acht oder neun Ziffern neun oder zehn. Über zwei Punkte müssen wir nun noch sprechen: \textit{erstens}, wie sich geeignete und genügend viele Reste von \(M\) finden lassen, und \textit{zweitens}, wie man den Ausschluss selbst am bequemsten ausführt. Wir werden jedoch die Reihenfolge dieser Fragen umkehren, zumal die zweite zeigen wird, welche Reste sich für diesen Zweck besonders eignen.

\clearpage
%% ---- begin sections/sixth_section_331_334.tex (inlined; the line after its last line continues the line that input it)
\Needspace{6\baselineskip}\Article{331}
In Abschnitt IV haben wir ausführlich gezeigt, wie man die Primzahlen, deren Rest eine gegebene Zahl \(r\) ist (die wir als durch kein Quadrat teilbar voraussetzen dürfen), von denen unterscheidet, deren Nichtrest sie ist, oder die Teiler des Ausdrucks \(xx-r\) von den Nichtteilern: Alle ersteren sind unter gewissen Formeln der Art \(rz+a,\allowbreak \ rz+b\) usw. oder der Art \(4rz+a,\allowbreak \ 4rz+b\) usw. enthalten, die letzteren unter anderen ähnlichen Formeln. Wenn \(r\) eine sehr kleine Zahl ist, lassen sich die Ausschlüsse mithilfe dieser Formeln
\SourceLeaf{409}
sehr bequem durchführen; zum Beispiel sind alle Zahlen der Form \(4z+3\) auszuschließen, wenn \(r=-1\) gilt; alle Zahlen der Formen \(8z+3\) und \(8z+5\), wenn \(z=2\) gilt, usw. Doch können wir nicht immer solche Reste der vorgelegten Zahl \(M\) finden, und für einen großen Wert von \(r\) ist die Anwendung der Formeln nicht bequem genug. Es ist daher ein gewaltiger Vorteil und erleichtert die Ausschlussarbeit außerordentlich, wenn für eine hinreichend große Menge positiver und negativer, durch kein Quadrat teilbarer Zahlen \((r)\) bereits eine \textit{Tafel} vorliegt, in der die Primzahlen, deren Reste die einzelnen \((r)\) sind, von denen unterschieden werden, deren Nichtreste sie sind. Eine solche Tafel lässt sich ebenso einrichten wie die diesem Werk am Ende beigefügte und oben schon beschriebene Probe; damit sie aber für den gegenwärtigen Zweck hinreichend großen Nutzen bietet, müssen die am Rand stehenden Primzahlen (die Moduln) viel weiter, etwa mindestens bis \(1000\) oder \(10000\), fortgesetzt werden. Außerdem wird die Anwendung erheblich bequemer, wenn unter den Überschriften auch zusammengesetzte und negative Zahlen aufgenommen werden, obwohl dies, wie Abschnitt IV zeigt, nicht unbedingt nötig ist. Am bequemsten wird der Gebrauch einer solchen Tafel, wenn man ihre einzelnen senkrechten Spalten ausschneidet und auf Streifen oder Stäbe (ähnlich den Neperschen) klebt, sodass die jeweils benötigten, nämlich diejenigen zu den Zahlen \(r,\allowbreak r^{\prime},\allowbreak r^{\prime\prime}\) usw., den Resten der vorgelegten, in Faktoren zu zerlegenden Zahl, einzeln untersucht werden können. Legt man sie \textit{richtig} neben die erste Spalte der Tafel (welche die Moduln enthält), das heißt so, dass die Stellen der einzelnen Stäbe, die derselben Primzahl der ersten Spalte entsprechen, mit ihr in gerader Richtung oder auf derselben waagerechten Linie liegen, so erkennt man offenbar auf einen Blick die Primzahlen, die nach den Ausschlüssen mit den Resten \(r,\allowbreak r^{\prime},\allowbreak r^{\prime\prime}\) in \(\Omega\) übrig bleiben: Es sind gerade diejenigen Zahlen der ersten Spalte, neben denen sich auf \textit{allen} benachbarten Stäben ein Strich befindet; alle Zahlen, neben denen auf \textit{irgendeinem} Stab eine leere Stelle liegt, sind zu verwerfen. Ein Beispiel wird dies hinreichend verdeutlichen. Weiß man auf irgendeine Weise, dass die Zahlen \(-6,\allowbreak +13,\allowbreak -14,\allowbreak +17,\allowbreak +37,\allowbreak -53\) Reste von \(997331\) sind, so sind die erste Spalte (die in diesem Fall bis \(997\), der Primzahl unmittelbar unter \(\surd{997331}\), reichen muss) und die Streifen mit den Überschriften \(-6,\allowbreak +13\) usw. zusammenzulegen. Hier ist ein Teil des so entstehenden Schemas:
\SourceLeaf{410}
\[\renewcommand{\arraystretch}{1.05}\begin{array}{|r|c|c|c|c|c|c|}&-6&+13&-14&+17&+37&-53\\\hline 3&-&-&-&&-&-\\5&-&&-&&&\\7&-&&-&&-&\\11&-&&&&-&\\13&&-&-&-&&-\\17&&-&&-&&-\\19&&&-&-&&-\\23&&-&-&&&-\\&&&\text{usw.}&&&\\113&&-&-&&&-\\127&-&-&-&-&-&-\\131&-&-&-&&&\\&&&\text{usw.}&&&\end{array}\]

Wie man hier auf einen Blick erkennt, dass von den Primzahlen, \textit{die in diesem Teil des Schemas enthalten sind}, allein \(127\) nach den Ausschlüssen mit den Resten \(-6,\allowbreak 13\) usw. in \(\Omega\) übrig bleibt, so zeigt das vollständige, bis \(997\) fortgesetzte Schema, dass \textit{überhaupt} keine andere in \(\Omega\) übrig bleibt; versucht man die Division, so findet man, dass \(997331\) tatsächlich durch \(127\) teilbar ist. Auf diese Weise ist jene Zahl also in die Primfaktoren \(127\times7853\) zerlegt\HistoricalNote{*)}{Der Autor würde den recht umfangreichen Apparat der hier beschriebenen Tafel, den er für seinen eigenen Gebrauch anfertigen ließ, gern veröffentlichen, wenn die geringe Zahl derer, denen er nützlich sein kann, zur Deckung der Kosten eines solchen Unternehmens ausreichte. Möchte sich inzwischen ein Freund der Arithmetik, nachdem er die Grundsätze gründlich verstanden hat, aus eigener Kraft eine solche Tafel anlegen, so wird es dem Autor große Freude machen, ihm alle Hilfsmittel und Kunstgriffe brieflich mitzuteilen.}.

Aus dieser Darstellung geht außerdem hinreichend hervor, dass Reste, die nicht zu groß sind oder sich wenigstens in nicht zu große Primfaktoren zerlegen lassen, besonders nützlich sind: Der unmittelbare Gebrauch der Hilfstafel reicht nicht über die Zahlen in ihren Überschriften hinaus, und der mittelbare umfasst nur solche, die sich in Faktoren zerlegen lassen, welche in der Tafel enthalten sind.

\Needspace{6\baselineskip}\Article{332}
Wir werden drei verschiedene Verfahren angeben, um Reste einer gegebenen Zahl \(M\) zu finden. Ihrer Darstellung schicken wir zwei Beobachtungen voraus, mit deren Hilfe man aus weniger geeigneten Resten einfachere ableiten kann. \textit{Erstens}: Ist eine Zahl \(akk\), die durch das Quadrat \(kk\) teilbar ist (das als zu \(M\) teilerfremd vorausgesetzt wird), ein Rest von \(M\), so ist auch \(a\) ein Rest; deshalb sind Reste, die durch große
\SourceLeaf{411}
Quadrate teilbar sind, ebenso nützlich wie kleine, und wir werden voraussetzen, dass aus allen Resten, welche die folgenden Verfahren liefern, die quadratischen Faktoren sofort entfernt worden sind. \textit{Zweitens}: Sind zwei oder mehr Zahlen Reste, so ist auch ihr Produkt ein Rest. Verbindet man diese Beobachtung mit der vorigen, so lässt sich sehr häufig aus mehreren Resten, die nicht alle einfach genug sind, ein anderer sehr einfacher ableiten, sofern jene viele gemeinsame Faktoren enthalten. Aus diesem Grund sind auch solche Reste sehr geeignet, die aus vielen nicht zu großen Faktoren bestehen, und es wird zweckmäßig sein, sie alle sofort in ihre Faktoren zu zerlegen. Die Bedeutung dieser Beobachtungen wird durch Beispiele und häufigen Gebrauch besser verständlich als durch Regeln.

I. Das einfachste und für diejenigen, die durch häufige Übung schon einige Gewandtheit erworben haben, bequemste Verfahren besteht darin, \(M\) oder allgemeiner irgendein Vielfaches von \(M\) auf beliebige Weise in zwei Teile \(kM=a+b\) zu zerlegen (seien beide positiv oder einer positiv und der andere negativ). Ihr Produkt mit umgekehrtem Vorzeichen ist dann ein Rest von \(M\); denn es ist \(-ab\equiv aa\equiv bb\ (\mathrm{mod.}\ M)\) und daher \(-ab\,R\,M\). Die Zahlen \(a,\allowbreak b\) sind so zu wählen, dass ihr Produkt durch ein großes Quadrat teilbar und der Quotient entweder klein oder wenigstens in nicht zu große Faktoren zerlegbar ist; dies lässt sich immer ohne Schwierigkeit erreichen. Besonders empfiehlt es sich, für \(a\) ein Quadrat oder das Doppelte oder Dreifache eines Quadrats usw. zu nehmen, das von der Zahl \(M\) um eine entweder kleine oder in bequeme Faktoren zerlegbare Zahl abweicht. So findet man zum Beispiel \[\begin{aligned}
997331&=999^2-2.5.67\\
&=994^2+5.11.13^2=2.706^2+3.17.3^2\\
&=3.575^2+11.31.4^2=3.577^2-7.13.4^2\\
&=3.578^2-7.19.37=11.299^2+2.3.5.29.4^2\\
&=11.301^2+5.12^2
\end{aligned}\] usw. Daraus erhält man die folgenden Reste: \(2.5.67,\allowbreak \ -5.11,\allowbreak \ -2.3.17,\allowbreak \ -3.11.31,\allowbreak \ 3.7.13,\allowbreak \ 3.7.19.37,\allowbreak -2.3.5.11.29\); die letzte Zerlegung liefert den Rest \(-5.11\), den wir schon haben. Anstelle der Reste \(-3.11.31,\allowbreak \ -2.3.5.11.29\) können wir \(3.5.31,\allowbreak \ 2.3.29\) nehmen, die aus ihrer Verbindung mit \(-5.11\) entstehen.

\begin{samepage}
II. Das zweite und dritte Verfahren beruhen darauf, dass, wenn zwei binäre Formen \((A,\allowbreak B,\allowbreak C),\allowbreak \ (A^{\prime},\allowbreak B^{\prime},\allowbreak C^{\prime})\) derselben Determinante \(M\) oder \(-M\) oder allgemeiner \(\pm kM\) zum selben Geschlecht gehören, die Zahlen \(AA^{\prime},\allowbreak \ AC^{\prime},\allowbreak \ A^{\prime}C\) Reste von \(kM\) sind. Dies erkennt man ohne Mühe daran, dass jede charakteristische Zahl der einen Form, etwa \(m\), auch eine charakteristische Zahl der anderen ist und somit \(mA,\allowbreak \ mC,\allowbreak \)
\SourceLeaf{412}
\(mA^{\prime},\allowbreak \ mC^{\prime}\) sämtlich Reste von \(kM\) sind. Ist also \((a,\allowbreak b,\allowbreak a^{\prime})\) eine reduzierte Form mit positiver Determinante \(M\) oder allgemeiner \(kM\), und sind \((a^{\prime},\allowbreak b^{\prime},\allowbreak a^{\prime\prime}),\allowbreak \ (a^{\prime\prime},\allowbreak b^{\prime\prime},\allowbreak a^{\prime\prime\prime})\) usw. Formen aus ihrer Periode, also ihr äquivalent und erst recht im selben Geschlecht enthalten, so sind die Zahlen \(aa^{\prime},\allowbreak \ aa^{\prime\prime},\allowbreak \ aa^{\prime\prime\prime}\) usw. sämtlich Reste von \(M\). Eine große Anzahl von Formen einer solchen Periode lässt sich mithilfe des Algorithmus aus Artikel 187 sehr leicht berechnen; die einfachsten Reste ergeben sich meistens, wenn man \(a=1\) setzt; diejenigen, die zu große Faktoren enthalten, sind zu verwerfen. Hier sind die Anfänge der Perioden der Formen \((1,\allowbreak 998,\allowbreak -1327)\) und \((1,\allowbreak 1412,\allowbreak -918)\), deren Determinanten \(997331,\allowbreak \ 1994662\) sind: \[\begin{array}{rrr|rrr}\bigl(1,&998,&-1327\bigr)&\bigl(1,&1412,&-918\bigr)\\ \bigl(-1327,&329,&670\bigr)&\bigl(-918,&1342,&211\bigr)\\ \bigl(670,&341,&-1315\bigr)&\bigl(211,&1401,&-151\bigr)\\ \bigl(-1315,&974,&37\bigr)&\bigl(-151,&1317,&1723\bigr)\\ \bigl(37,&987,&-626\bigr)&\bigl(1723,&406,&-1062\bigr)\\ \bigl(-626,&891,&325\bigr)&\bigl(-1062,&656,&1473\bigr)\\ \bigl(325,&734,&-1411\bigr)&\bigl(1473,&817,&-901\bigr)\\ \bigl(-1411,&677,&382\bigr)&\bigl(-901,&985,&1137\bigr)\\ \bigl(382,&851,&-715\bigr)&\multicolumn{3}{c}{\mathrm{usw.}}\end{array}\] Es sind also Reste der Zahl \(997331\) sämtliche Zahlen \(-1327,\allowbreak 670\) usw.; lässt man diejenigen mit zu großen Faktoren beiseite, so erhält man die folgenden: \(2.5.67,\allowbreak \ 37,\allowbreak \ 13,\allowbreak -17.83,\allowbreak \ -5.11.13,\allowbreak \ -2.3.17,\allowbreak \ -2.59,\allowbreak \ -17.53\). Den Rest \(2.5.67\) sowie \(-5.11\), der aus der Verbindung des dritten mit dem fünften entsteht, hatten wir schon oben gefunden.
\par\end{samepage}

III. Ist \(C\) irgendeine von der Hauptklasse verschiedene Klasse von Formen mit negativer Determinante \(-M\) oder allgemeiner \(-kM\) und ihre Periode \(2C,\allowbreak \ 3C\) usw. (Artikel 307), so gehören die Klassen \(2C,\allowbreak \ 4C\) usw. zum Hauptgeschlecht, dagegen \(3C,\allowbreak \ 5C\) usw. zum selben Geschlecht wie \(C\). Ist also \((a,\allowbreak b,\allowbreak c)\) eine (einfachste) Form aus \(C\) und \((a^{\prime},\allowbreak b^{\prime},\allowbreak c^{\prime})\) eine Form aus irgendeiner Klasse jener Periode, etwa aus \(nC\), so ist entweder \(a^{\prime}\) oder \(aa^{\prime}\) ein Rest von \(M\), je nachdem, ob \(n\) gerade oder ungerade ist (im ersten Fall offenbar auch \(c^{\prime}\), im zweiten \(ac^{\prime},\allowbreak \ ca^{\prime}\) und \(cc^{\prime}\)). Die Periode, das heißt die einfachsten Formen in ihren Klassen, lässt sich mit erstaunlicher Leichtigkeit entwickeln, wenn \(a\) sehr klein ist, insbesondere im Fall \(=3\), was sich immer erreichen lässt, wenn \(kM\equiv2\ (\mathrm{mod.}\ 3)\) gilt. Hier ist der Anfang der Periode der Klasse, welche die Form \((3,\allowbreak 1,\allowbreak 332444)\) enthält:
\SourceLeaf{413}
\[\begin{array}{crrr|crrr}C&\bigl(3,&1,&332444\bigr)&6C&\bigl(729.&-209,&1428\bigr)\\ 2C&\bigl(9,&-2,&110815\bigr)&7C&\bigl(476,&209,&2187\bigr)\\ 3C&\bigl(27,&7,&36940\bigr)&8C&\bigl(1027,&342,&1085\bigr)\\ 4C&\bigl(81,&34,&12327\bigr)&9C&\bigl(932,&-437,&1275\bigr)\\ 5C&\bigl(243,&34,&4109\bigr)&10C&\bigl(425,&12,&2347\bigr)\end{array}\] Daraus gehen die Reste (unter Verwerfung der unbrauchbaren) \(3.476,\allowbreak \ 1027,\allowbreak \ 1085,\allowbreak \ 425\) hervor, oder (nach Entfernung der quadratischen Faktoren) \(3.7.17,\allowbreak \ 13.79,\allowbreak \ 5.7.31,\allowbreak \ 17\). Verbindet man diese passend mit den acht in II gefundenen Resten, so erhält man leicht die folgenden zwölf: \(-2.3,\allowbreak \ 13,\allowbreak \ -2.7,\allowbreak 17,\allowbreak \ 37,\allowbreak \ -53,\allowbreak \ -5.11,\allowbreak \ 79,\allowbreak \ -83,\allowbreak \ -2.59,\allowbreak \ -2.5.31,\allowbreak \ 2.5.67\); die ersten sechs sind dieselben, die wir in Artikel 331 verwendet haben. Die Reste \(19\) und \(-29\) hätten hinzugefügt werden können, wenn wir auch die in I gefundenen hätten verwenden wollen; die übrigen dort erhaltenen hängen bereits von denen ab, die wir hier entwickelt haben.

\Needspace{6\baselineskip}\Article{333}
Das \textsc{zweite Verfahren}, eine gegebene Zahl \(M\) in Faktoren zu zerlegen, geht von der Betrachtung der Werte eines Ausdrucks wie \(\surd{-D}\ (\mathrm{mod.}\ M)\) aus und stützt sich auf die folgenden Beobachtungen.

I. Ist \(M\) eine Primzahl oder eine Potenz einer Primzahl (wobei die Primzahl ungerade ist und \(D\) nicht teilt), so ist \(-D\) ein Rest oder Nichtrest von \(M\), je nachdem, ob \(M\) unter einer Form der Teiler oder einer Form der Nichtteiler von \(xx+D\) enthalten ist; im ersten Fall hat der Ausdruck \(\surd{-D}\ (\mathrm{mod.}\ M)\) nur zwei verschiedene Werte, die entgegengesetzt sind.

II. Ist dagegen \(M\) zusammengesetzt, etwa \(=pp^{\prime}p^{\prime\prime}\) usw., wobei \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) usw. Primzahlen (verschiedene, ungerade, die \(D\) nicht teilen) oder Potenzen solcher Primzahlen bezeichnen, so ist \(-D\) nur dann ein Rest von \(M\), wenn es ein Rest der einzelnen \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) usw. ist, das heißt, wenn diese Zahlen alle unter Formen der Teiler von \(xx+D\) enthalten sind. Bezeichnet man die Werte des Ausdrucks \(\surd{-D}\) nach den Moduln \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) usw. jeweils mit \(\pm r,\allowbreak \ \pm r^{\prime},\allowbreak \ \pm r^{\prime\prime}\) usw., so entstehen sämtliche Werte desselben Ausdrucks nach dem Modul \(M\), indem man die Zahlen ermittelt, die nach \(p\) entweder \(\equiv r\) oder \(\equiv-r\), nach \(p^{\prime}\) entweder \(\equiv r^{\prime}\) oder \(\equiv-r^{\prime}\) usw. sind. Ihre Anzahl ist daher \(=2^\mu\), wobei \(\mu\) die Anzahl der Zahlen \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) usw. bezeichnet. Sind diese Werte also \(R,\allowbreak -R,\allowbreak R^{\prime},\allowbreak -R^{\prime},\allowbreak R^{\prime\prime}\) usw., so gilt von selbst \(R\equiv R\) nach allen \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) usw., aber nach keiner von ihnen \(R\equiv-R\). Daher ist der größte gemeinsame
\SourceLeaf{414}
Teiler von \(M\) und \(R-R\) gleich \(M\), und \(1\) ist der größte gemeinsame Teiler von \(M\) und \(R+R\). Zwei Werte aber, die weder identisch noch entgegengesetzt sind, wie \(R\) und \(R^{\prime}\), müssen nach einer oder mehreren der Zahlen \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) usw., jedoch nicht nach allen, kongruent sein, und nach den übrigen gilt \(R\equiv-R^{\prime}\); folglich ist das Produkt der ersteren der größte gemeinsame Teiler von \(M\) und \(R-R^{\prime}\) und das Produkt der letzteren der größte gemeinsame Teiler von \(M\) und \(R+R^{\prime}\). Daraus folgt leicht: Berechnet man alle größten gemeinsamen Teiler von \(M\) und den Differenzen zwischen den einzelnen Werten des Ausdrucks \(\surd{-D}\ (\mathrm{mod.}\ M)\) und einem beliebig gegebenen Wert, so enthält ihre Menge die Zahlen \(1,\allowbreak p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) usw. und alle Produkte aus je zweien, dreien usw. dieser Zahlen. \textit{Auf diese Weise lassen sich also aus} \textit{den Werten jenes Ausdrucks die Zahlen \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) usw. ermitteln.}

Da ferner das Verfahren aus Artikel 327 die einzelnen Werte auf die Werte von Ausdrücken der Form \(\frac mn\ (\mathrm{mod.}\ M)\) zurückführt, wobei der Nenner \(n\) zu \(M\) teilerfremd ist, brauchen diese Ausdrücke selbst für den gegenwärtigen Zweck nicht einmal berechnet zu werden. Denn der größte gemeinsame Teiler von \(M\) und der Differenz zwischen \(R\) und \(R^{\prime}\), die mit \(\frac mn,\allowbreak \frac{m^{\prime}}{n^{\prime}}\) übereinstimmen, ist offenbar auch der größte gemeinsame Teiler von \(M\) und \(nn^{\prime}(R-R^{\prime})\). Oder, was dasselbe ist, von \(M\) und \(mn^{\prime}-m^{\prime}n\), zu dem \(nn^{\prime}(R-R^{\prime})\) nach dem Modul \(M\) kongruent ist.

\Needspace{12\baselineskip}\Article{334}
Die vorstehenden Beobachtungen lassen sich auf unser Problem auf zwei Arten anwenden. Die erste entscheidet nicht nur, ob die vorgelegte Zahl \(M\) eine Primzahl oder zusammengesetzt ist, sondern liefert im letzteren Fall auch die Faktoren selbst; die zweite hat den Vorteil, dass sie meist eine raschere Rechnung ermöglicht, liefert aber manchmal die Faktoren der zusammengesetzten Zahlen, die auch sie vollständig von den Primzahlen unterscheidet, erst nach mehrmaliger Wiederholung.

I. Man suche eine negative Zahl \(-D\), die ein quadratischer Rest von \(M\) ist; dazu können die in Artikel 332 unter I und II angegebenen Verfahren dienen. An sich ist die Wahl des Restes beliebig, und anders als beim vorigen Verfahren braucht \(D\) hier keine kleine Zahl zu sein; doch wird die Rechnung umso kürzer, je kleiner die Anzahl der Klassen binärer Formen in den einzelnen eigentlich primitiven Geschlechtern mit der Determinante \(-D\) ist. Deshalb sind besonders solche Reste geeignet, die unter den \(65\) Zahlen aus Artikel 303 enthalten sind, falls sich solche anbieten. So wäre für \(M=997331\) von allen oben gefundenen negativen Resten \(-102\) am besten
\SourceLeaf{415}
geeignet. Man ermittle alle verschiedenen Werte des Ausdrucks \(\surd{-D}\ (\mathrm{mod.}\ M)\); ergeben sich nur zwei (entgegengesetzte), so ist \(M\) sicher eine Primzahl oder eine Potenz einer Primzahl; sind es mehr, etwa \(2^\mu\), so ist \(M\) aus \(\mu\) verschiedenen Primzahlen oder Potenzen von Primzahlen zusammengesetzt, die man als Faktoren mit dem Verfahren des vorigen Artikels ermitteln kann. Ob diese Faktoren Primzahlen oder Potenzen von Primzahlen sind, lässt sich an sich sehr leicht erkennen; außerdem zeigt schon das Verfahren, durch das man die Werte des Ausdrucks \(\surd{-D}\) findet, von selbst alle Primzahlen an, von denen irgendeine Potenz \(M\) teilt. Ist nämlich \(M\) durch das Quadrat einer Primzahl \(\pi\) teilbar, so hat jene Rechnung sicher auch eine oder mehrere Darstellungen der Zahl \(M\), \(M=amm+2bmn+cnn\), geliefert, in denen der größte gemeinsame Teiler der Zahlen \(m,\allowbreak n\) gleich \(\pi\) ist (und zwar deshalb, weil in diesem Fall \(-D\) auch ein Rest von \(\frac{M}{\pi\pi}\) ist). Ist dagegen keine Darstellung entstanden, in der \(m\) und \(n\) einen gemeinsamen Teiler haben, so ist dies ein sicheres Zeichen dafür, dass \(M\) durch kein Quadrat teilbar ist und daher alle \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) usw. Primzahlen sind.

Beispiel. Mit dem oben angegebenen Verfahren findet man vier Werte des Ausdrucks \(\surd{-408}\ (\mathrm{mod.}\ 997331)\), die mit den Werten von \(\pm\frac{1664}{113},\allowbreak \ \pm\frac{2824}{3}\) übereinstimmen; die größten gemeinsamen Teiler von \(997331\) mit \(3.1664-113.2824\) und \(3.1664+113.2824\), also mit \(314120\) und \(324104\), sind \(7853\) und \(127\), woraus wie oben \(997331=127.7853\) folgt.

II. Man nehme irgendeine negative Zahl \(-D\), sodass \(M\) unter einer Form der Teiler von \(xx+D\) enthalten ist. An sich ist die Wahl einer solchen Zahl beliebig; der Bequemlichkeit halber ist aber vor allem darauf zu achten, dass die Anzahl der Klassen in den Geschlechtern mit der Determinante \(-D\) möglichst klein ist. Eine solche Zahl zu finden, bereitet übrigens keine Schwierigkeit, wenn man durch Probieren vorgeht; denn gewöhnlich ist unter einer beträchtlichen Menge versuchter Zahlen \(M\) für ungefähr ebenso viele unter einer Form der Teiler wie unter einer Form der Nichtteiler enthalten. Es wird daher am zweckmäßigsten sein, den Versuch mit den \(65\) Zahlen aus Artikel 303 (und zwar mit den größten) zu beginnen und, falls sich keine als geeignet erweisen sollte (was jedoch im Allgemeinen nur einmal unter \(16384\) Fällen eintritt), zu anderen überzugehen, bei denen die einzelnen Geschlechter je zwei Klassen enthalten. — Dann ermittle man die Werte des Ausdrucks \(\surd{-D}\ (\mathrm{mod.}\ M)\) und leite, wenn sich welche finden, daraus die Faktoren von \(M\) auf genau dieselbe Weise wie oben ab; ergeben sich dagegen keine Werte, sodass \(-D\) ein Nichtrest von \(M\) ist, so kann \(M\) sicher weder eine Primzahl noch eine Potenz einer Primzahl sein. Wünscht man in diesem
\SourceLeaf{416}
Fall die Faktoren selbst, so muss man entweder dieselbe Operation mit anderen Werten für \(D\) wiederholen oder zu einem anderen Verfahren greifen.

So findet man zum Beispiel durch Probieren, dass \(997331\) unter einer Form der Nichtteiler von \(xx+1848,\allowbreak \ xx+1365,\allowbreak \ xx+1320\), aber unter einer Form der Teiler von \(xx+840\) enthalten ist; für die Werte des Ausdrucks \(\surd{-840}\ (\mathrm{mod.}\ 997331)\) erhält man die Ausdrücke \(\pm\frac{1272}{163},\allowbreak \pm\frac{3288}{125}\), aus denen dieselben Faktoren wie zuvor folgen. — Wer weitere Beispiele wünscht, möge Artikel 328 heranziehen: Das erste zeigt, dass \(5428681=307.17683\) gilt; das zweite, dass \(4272943\) eine Primzahl ist; das dritte, dass \(997331\) sicher aus mehreren Primzahlen zusammengesetzt ist.

\[\begin{array}{ccc}*& &*\\ &*&\end{array}\]

Der Umfang dieses Werkes hat uns hier nur erlaubt, die Hauptpunkte der beiden Verfahren zur Ermittlung der Faktoren auszuführen; eine eingehendere Untersuchung zusammen mit weiteren Hilfstafeln und anderen Hilfsmitteln behalten wir uns für eine andere Gelegenheit vor.
\BookRule{0.22\textwidth}
\clearpage

\clearpage
\pdfbookmark[0]{Siebenter Abschnitt: Artikel 335–366}{de-seventh_section}\hypertarget{de-seventh_section}{}\zlabel{de-seventh_section}
%% ---- begin sections/seventh_section_335_340.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{417}

\Needspace{9\baselineskip}\begin{center}{\Large SIEBENTER ABSCHNITT}\par\medskip ÜBER\par\medskip {\large DIE GLEICHUNGEN, WELCHE DIE KREISTEILUNGEN BESTIMMEN.}\end{center}
\BookRule{0.5\textwidth}

\Needspace{6\baselineskip}\Article{335}
Unter den glänzendsten Fortschritten, welche die Mathematik durch die Arbeiten neuerer Mathematiker erfahren hat, nimmt die Theorie der vom Kreis abhängigen Funktionen zweifellos einen besonders hervorragenden Platz ein. Die größten Mathematiker neuerer Zeit haben dieser wunderbaren Art von Größen, zu der wir bei den verschiedenartigsten Untersuchungen so häufig gelangen und deren Hilfe kein Teil der gesamten Mathematik entbehren kann, ihren Fleiß und Scharfsinn so beharrlich gewidmet und daraus ein so weitreichendes Gebiet geschaffen, dass man kaum hätte erwarten können, irgendein Teil dieser Theorie, geschweige denn ein elementarer und gewissermaßen an ihrer Schwelle liegender, könne noch wesentliche Fortschritte erfahren. Ich spreche von der Theorie der trigonometrischen Funktionen zu den mit dem Umfang kommensurablen Bögen, oder von der Theorie der regelmäßigen Vielecke; dieser Abschnitt wird zeigen, wie wenig davon bisher entwickelt worden ist. Die Leser könnten sich wundern, dass eine solche Untersuchung gerade in diesem Werk angestellt wird, das hauptsächlich einem auf den ersten Blick ganz andersartigen Gegenstand gewidmet ist; doch wird die Behandlung selbst hinreichend deutlich machen, wie eng dieser Gegenstand mit der höheren Arithmetik verbunden ist.

Die Grundsätze der Theorie, deren Darstellung wir beginnen, reichen übrigens viel weiter, als wir sie hier ausdehnen. Sie lassen sich nicht nur auf die Kreisfunktionen, sondern mit gleichem\SourceLeaf{418}
Erfolg auf viele andere transzendente Funktionen anwenden, zum Beispiel auf diejenigen, die vom Integral \(\int\frac{dx}{\surd{(1-x^4)}}\) abhängen, und außerdem auf verschiedene Arten von Kongruenzen. Da wir aber über jene transzendenten Funktionen ein umfangreiches besonderes Werk vorbereiten und die Kongruenzen in der Fortsetzung der arithmetischen Untersuchungen ausführlich behandelt werden sollen, schien es uns angebracht, hier nur die Kreisfunktionen zu betrachten. Ja, auch diese, die wir in größter Allgemeinheit behandeln könnten, werden wir mit den in den folgenden Artikeln darzulegenden Hilfsmitteln auf den einfachsten Fall zurückführen, sowohl der Kürze wegen als auch, damit die völlig neuen Grundsätze dieser Theorie leichter verstanden werden.

\Needspace{9\baselineskip}\begin{center}\textit{Die Untersuchung wird auf den einfachsten Fall zurückgeführt, in dem die Anzahl der Teile, in welche der Kreis geteilt werden soll,} \textit{eine Primzahl ist.}\end{center}

\Needspace{6\baselineskip}\Article{336}
Bezeichnet man den Umfang des Kreises oder vier rechte Winkel mit \(P\) und setzt voraus, dass \(m,\allowbreak n\) ganze Zahlen sind und \(n\) das Produkt aus den paarweise teilerfremden Faktoren \(a,\allowbreak b,\allowbreak c\) usw. ist, so lässt sich der Winkel \(A=\frac{mP}{n}\) nach Artikel 310 auf die Form \(A=(\frac\alpha a+\frac\beta b+\frac\gamma c+\mathrm{usw.})P\) bringen; die ihm entsprechenden trigonometrischen Funktionen lassen sich nach bekannten Verfahren aus den Funktionen zu den Teilen \(\frac{\alpha P}a,\allowbreak \frac{\beta P}b\) usw. ableiten. Da man für \(a,\allowbreak b,\allowbreak c\) usw. Primzahlen oder Potenzen von Primzahlen nehmen kann, genügt es offenbar, die Teilung des Kreises in Teile zu betrachten, deren Anzahl eine Primzahl oder eine Primzahlpotenz ist; das Vieleck mit \(n\) Seiten erhält man dann unmittelbar aus den Vielecken mit \(a,\allowbreak b,\allowbreak c\) usw. Seiten. Hier werden wir die Untersuchung jedoch auf den Fall beschränken, in dem die Anzahl der Teile, in welche der Kreis geteilt werden soll, eine (ungerade) Primzahl ist, und zwar vor allem aus folgendem Grund. Bekanntlich lassen sich die Kreisfunktionen zum Winkel \(\frac{mP}{pp}\) aus den Funktionen zu \(\frac{mP}p\) durch Lösung einer Gleichung vom Grad \(p\) ableiten, und ebenso aus jenen durch eine Gleichung vom selben Grad die Funktionen zu \(\frac{mP}{p^3}\) usw.; ist also das Vieleck mit \(p\) Seiten schon gegeben, so erfordert die Bestimmung des Vielecks mit \(p^\lambda\) Seiten notwendig die Lösung von \(\lambda-1\) Gleichungen vom Grad \(p\). Zwar lässt sich die folgende Theorie auch auf diesen Fall ausdehnen, doch gelangt man auf diesem Weg ebenfalls zu ebenso vielen Gleichungen vom Grad \(p\), die sich, wenn \(p\) eine Primzahl ist, in keiner Weise auf niedrigere Grade zurückführen lassen. So wird zum Beispiel unten gezeigt, dass sich das Vieleck mit \(17\) Seiten geometrisch konstruieren lässt; bei der Bestimmung des Vielecks mit \(289\) Seiten kann man dagegen eine Gleichung vom Grad \(17\) keinesfalls vermeiden.
\SourceLeaf{419}

\Needspace{9\baselineskip}\begin{center}\textit{Gleichungen für die trigonometrischen Funktionen der Bögen, die ein Teil oder mehrere Teile des ganzen Umfangs sind;} \textit{Zurückführung der trigonometrischen Funktionen auf die Wurzeln der Gleichung \(x^n-1=0\).}\end{center}

\Needspace{6\baselineskip}\Article{337}
Es ist bekannt, dass sich die trigonometrischen Funktionen aller Winkel \(\frac{kP}n\), wobei \(k\) sämtliche Zahlen \(0,\allowbreak 1,\allowbreak 2\ldots n-1\) durchläuft, durch die Wurzeln von Gleichungen vom Grad \(n\) ausdrücken lassen: nämlich die \textit{Sinus} durch die Wurzeln von (I) \[\begin{aligned}
x^n-\frac14nx^{n-2}+\frac1{16}\frac{n.n-3}{1.2}x^{n-4}
&-\frac1{64}\frac{n.n-4.n-5}{1.2.3}x^{n-6}\\
&+\mathrm{usw.}\pm\frac1{2^{n-1}}nx=0
\end{aligned}\] die \textit{Kosinus} durch die Wurzeln von (II) \[\begin{aligned}
x^n-\frac14nx^{n-2}+\frac1{16}\frac{n.n-3}{1.2}x^{n-4}
&-\frac1{64}\frac{n.n-4.n-5}{1.2.3}x^{n-6}\\
&+\mathrm{usw.}\pm\frac1{2^{n-1}}nx-\frac1{2^{n-1}}=0
\end{aligned}\] und schließlich die \textit{Tangenten} durch die Wurzeln von (III) \[\begin{aligned}
x^n-\frac{n.n-1}{1.2}x^{n-2}&+\frac{n.n-1.n-2.n-3}{1.2.3.4}x^{n-4}\\
&-\mathrm{usw.}\pm nx=0
\end{aligned}\] Diese Gleichungen (die allgemein für jeden ungeraden Wert von \(n\) gelten, II aber auch für gerade Werte) lassen sich durch Setzen von \(n=2m+1\) leicht auf den Grad \(m\) zurückführen: I und III, indem man die linke Seite durch \(x\) dividiert und \(y\) für \(xx\) einsetzt. Gleichung II hat offenbar die Wurzel \(x=1\ (=\cos0)\), und von den übrigen sind stets je zwei gleich (\(\cos\frac Pn=\cos\frac{(n-1)P}n,\allowbreak \ \cos\frac{2P}n=\cos\frac{(n-2)P}n\) usw.); daher ist ihre linke Seite durch \(x-1\) teilbar und der Quotient ein Quadrat. Zieht man daraus die Quadratwurzel, so wird Gleichung II auf \[\begin{aligned}
x^m+\frac12x^{m-1}-\frac14(m-1)x^{m-2}&-\frac18(m-2)x^{m-3}\\
&+\frac1{16}\frac{m-2.m-3}{1.2}x^{m-4}\\
&+\frac1{32}\frac{m-3.m-4}{1.2}x^{m-5}-\mathrm{usw.}=0
\end{aligned}\] zurückgeführt, deren Wurzeln die Kosinus der Winkel \(\frac Pn,\allowbreak \frac{2P}n,\allowbreak \frac{3P}n\ldots\frac{mP}n\) sind. Weitere Zurückführungen dieser Gleichungen, jedenfalls für den Fall, dass \(n\) eine Primzahl ist, standen bisher nicht zur Verfügung.

Keine dieser Gleichungen ist jedoch so leicht zu behandeln und für unseren Zweck so geeignet wie \(x^n-1=0\), deren Wurzeln bekanntlich sehr eng mit den Wurzeln jener zusammenhängen. Schreibt man nämlich der Kürze wegen \(i\) für die imaginäre Größe \(\surd{-1}\), so werden die Wurzeln der Gleichung \(x^n-1=0\) dargestellt durch \[\cos\frac{kP}n+i\sin\frac{kP}n=r,\]
\SourceLeaf{420}
wobei für \(k\) sämtliche Zahlen \(0,\allowbreak 1,\allowbreak 2\ldots n-1\) zu nehmen sind. Da \(\frac1r=\cos\frac{kP}n-i\sin\frac{kP}n\) gilt, werden also die Wurzeln der Gleichung I durch \(\frac1{2i}(r-\frac1r)\) oder durch \(i\frac{1-rr}{2r}\) dargestellt, die Wurzeln der Gleichung II durch \(\frac12(r+\frac1r)=\frac{1+rr}{2r}\) und schließlich die Wurzeln der Gleichung III durch \(\frac{i(1-rr)}{1+rr}\). Deshalb werden wir unsere Untersuchung auf die Betrachtung der Gleichung \(x^n-1=0\) gründen und dabei \(n\) als ungerade Primzahl voraussetzen. Um die Reihenfolge der Untersuchungen nicht unterbrechen zu müssen, schicken wir hier den folgenden Hilfssatz voraus.

\clearpage
\Needspace{6\baselineskip}\Article{338}
\textsc{Aufgabe.} \textit{Zur gegebenen Gleichung} \[(W)\ldots z^m+Az^{m-1}+\mathrm{usw.}=0,\] \textit{ist eine Gleichung \((W^{\prime})\) zu finden, deren Wurzeln die \(\lambda\)-ten Potenzen der Wurzeln der Gleichung \((W)\) sind,} \textit{wobei \(\lambda\) einen gegebenen positiven ganzzahligen Exponenten bezeichnet.} \textit{Lösung.} Bezeichnet man die Wurzeln der Gleichung \(W\) mit \(a,\allowbreak b,\allowbreak c\) usw., so müssen die Wurzeln der Gleichung \(W^{\prime}\) gleich \(a^\lambda,\allowbreak b^\lambda,\allowbreak c^\lambda\) usw. sein. Nach dem bekannten Newtonschen Satz kann man aus den Koeffizienten der Gleichung \(W\) die Summen beliebiger Potenzen der Wurzeln \(a,\allowbreak b,\allowbreak c\) usw. finden. Man suche also die Summen \[\begin{gathered}
a^\lambda+b^\lambda+c^\lambda+\mathrm{usw.},\quad
a^{2\lambda}+b^{2\lambda}+c^{2\lambda}\ \mathrm{usw.}\ \mathrm{usw.}\\
\text{bis zu}\quad a^{m\lambda}+b^{m\lambda}+c^{m\lambda}+\mathrm{usw.}
\end{gathered}\] aus denen man dann umgekehrt nach demselben Satz die Koeffizienten der Gleichung \(W^{\prime}\) ableiten kann. \textit{Q. E. F.} — Zugleich geht daraus hervor, dass, wenn alle Koeffizienten in \(W\) rational sind, auch alle in \(W^{\prime}\) rational werden. Auf einem anderen Weg lässt sich zwar beweisen, dass, wenn jene alle ganze Zahlen sind, auch diese alle ganze Zahlen werden; bei diesem für unseren Zweck nicht so nötigen Satz halten wir uns hier jedoch nicht auf.

\Needspace{6\baselineskip}\Article{339}
Die Gleichung \(x^n-1=0\) (unter der von nun an stets mitzuverstehenden Voraussetzung, dass \(n\) eine ungerade Primzahl ist) hat nur eine reelle Wurzel, \(x=1\); die übrigen \(n-1\) Wurzeln sind in der Gleichung \[x^{n-1}+x^{n-2}+\mathrm{usw.}+x+1=0\] enthalten und alle imaginär. Ihre Menge werden wir mit \(\Omega\) und die Funktion \[x^{n-1}+x^{n-2}+\mathrm{usw.}+x+1\quad\text{mit}\quad X\]
\SourceLeaf{421}
bezeichnen. Ist also \(r\) irgendeine Wurzel aus \(\Omega\), so gilt \(1=r^n=r^{2n}\) usw. und allgemein \(r^{en}=1\) für jeden ganzzahligen Wert von \(e\), ob positiv oder negativ; daraus ist klar, dass, wenn \(\lambda,\allowbreak \mu\) nach \(n\) kongruente ganze Zahlen sind, \(r^\lambda=r^\mu\) gilt. Sind dagegen \(\lambda,\allowbreak \mu\) nach dem Modul \(n\) inkongruent, so sind \(r^\lambda\) und \(r^\mu\) ungleich; denn in diesem Fall lässt sich eine ganze Zahl \(\nu\) so wählen, dass \((\lambda-\mu)\nu\equiv1\ (\mathrm{mod.}\ n)\) gilt, woraus \(r^{(\lambda-\mu)\nu}=r\) folgt und daher \(r^{\lambda-\mu}\) sicher nicht \(=1\) ist. Ferner ist klar, dass jede Potenz von \(r\) ebenfalls eine Wurzel der Gleichung \(x^n-1=0\) ist; da die Größen \(1\ (=r^{0}),\allowbreak r,\allowbreak rr\ldots r^{n-1}\) alle verschieden sind, stellen sie also sämtliche Wurzeln der Gleichung \(x^n-1=0\) dar, und somit stimmen \(r,\allowbreak rr,\allowbreak r^3\ldots r^{n-1}\) mit \(\Omega\) überein. Allgemeiner folgt daraus leicht, dass \(\Omega\) mit \(r^e,\allowbreak r^{2e},\allowbreak r^{3e}\ldots r^{(n-1)e}\) übereinstimmt, wenn \(e\) irgendeine durch \(n\) nicht teilbare ganze Zahl ist, ob positiv oder negativ. Es gilt daher \[X=(x-r^e)(x-r^{2e})(x-r^{3e})\ldots(x-r^{(n-1)e})\] woraus \[\begin{gathered}
r^e+r^{2e}+r^{3e}+\ldots+r^{(n-1)e}=-1,\\
\text{und}\quad1+r^e+r^{2e}+\ldots+r^{(n-1)e}=0
\end{gathered}\] folgt.

Zwei Wurzeln wie \(r\) und \(\frac1r\ (=r^{n-1})\) oder allgemein \(r^e\) und \(r^{-e}\) werden wir \textit{reziprok} nennen; offenbar ist das Produkt der beiden einfachen Faktoren \(x-r\) und \(x-\frac1r\) reell, \(=xx-2x\cos\omega+1\), wobei der Winkel \(\omega\) entweder dem Winkel \(\frac Pn\) oder einem seiner Vielfachen gleich ist.

\Needspace{6\baselineskip}\Article{340}
Bezeichnet man also eine Wurzel aus \(\Omega\) mit \(r\), so werden sämtliche Wurzeln der Gleichung \(x^n-1=0\) durch Potenzen von \(r\) ausgedrückt; ein auf beliebige Weise aus mehreren Wurzeln dieser Gleichung gebildetes Produkt lässt sich daher durch \(r^\lambda\) darstellen, wobei \(\lambda\) entweder \(0\) oder positiv und \(<n\) ist. Bezeichnet nun \(\varphi(t,\allowbreak u,\allowbreak v\ldots)\) eine ganzrationale algebraische Funktion der Unbestimmten \(t,\allowbreak u,\allowbreak v\) usw., die sich als Summe von Gliedern der Form \(ht^\alpha u^\beta v^\gamma\ldots\) ausdrücken lässt, so ist klar: Setzt man für \(t,\allowbreak u,\allowbreak v\) usw. einige der Wurzeln der Gleichung \(x^n-1=0\) ein, etwa \(t=a,\allowbreak u=b,\allowbreak v=c\) usw., so lässt sich \(\varphi(a,\allowbreak b,\allowbreak c\ldots)\) auf die Form \[A+A^{\prime} r+A^{\prime\prime} rr+A^{\prime\prime\prime} r^3+\ldots+A^\nu r^{n-1}\] bringen, wobei die Koeffizienten \(A,\allowbreak A^{\prime}\) usw. (von denen auch einige fehlen und somit \(=0\) sein können) bestimmte Größen sind. Außerdem sind alle diese Koeffizienten ganze Zahlen, wenn sämtliche bestimmten Koeffizienten in \(\varphi(t,\allowbreak u,\allowbreak v\ldots)\), das heißt alle
\SourceLeaf{422}
\(h\), ganze Zahlen sind. Setzt man danach für \(t,\allowbreak u,\allowbreak v\ldots\) jeweils \(aa,\allowbreak bb,\allowbreak cc\ldots\) ein, so wird jedes Glied wie \(ht^\alpha u^\beta v^\gamma\ldots\), das sich vorher auf \(r^\sigma\) zurückführen ließ, nun zu \(r^{2\sigma}\). Daraus folgt leicht \[\varphi(aa,bb,cc\ldots)=A+A^{\prime} rr+A^{\prime\prime} r^4+A^{\prime\prime\prime} r^6+\ldots+A^\nu r^{2n-2}\] Ebenso gilt allgemein für jeden ganzzahligen Wert von \(\lambda\) \[\varphi(a^\lambda,b^\lambda,c^\lambda\ldots)=A+A^{\prime} r^\lambda+A^{\prime\prime} r^{2\lambda}+\ldots+A^\nu r^{(n-1)\lambda}\] Dieser Satz ist von größter Bedeutung und bildet die Grundlage der folgenden Untersuchungen. — Daraus folgt außerdem \[\varphi(1,1,1\ldots)=\varphi(a^n,b^n,c^n\ldots)=A+A^{\prime}+A^{\prime\prime}+\ldots+A^\nu\] sowie \[\begin{aligned}
\varphi(a,b,c\ldots)+\varphi(aa,bb,cc\ldots)&+\varphi(a^3,b^3,c^3\ldots)\\
&+\ldots+\varphi(a^n,b^n,c^n\ldots)=nA
\end{aligned}\] Diese Summe ist also immer eine ganze, durch \(n\) teilbare Zahl, wenn alle bestimmten Koeffizienten in \(\varphi(t,\allowbreak u,\allowbreak v\ldots)\) ganze Zahlen sind.

\clearpage
%% ---- begin sections/seventh_section_341_344.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Theorie der Wurzeln der Gleichung \(x^n-1=0\) (wobei \(n\) als Primzahl vorausgesetzt wird).} \textit{Lässt man die Wurzel \(1\) weg, so sind die übrigen \((\Omega)\) in der Gleichung \(X=x^{n-1}+x^{n-2}+\mathrm{usw.}+x+1=0\) enthalten.} \textit{Die Funktion \(X\) lässt sich nicht in Faktoren niedrigeren Grades zerlegen, deren Koeffizienten alle rational sind.}\end{center}

\Needspace{6\baselineskip}\Article{341}
\textsc{Satz.} \textit{Ist die Funktion \(X\) durch die Funktion niedrigeren Grades} \[P=x^\lambda+Ax^{\lambda-1}+Bx^{\lambda-2}+\ldots+Kx+L\] \textit{teilbar, so können die Koeffizienten \(A,\allowbreak B\ldots L\) nicht sämtlich ganze Zahlen sein.}

\textit{Beweis.} Es sei \(X=PQ\) und \(\mathfrak P\) die Gesamtheit der Wurzeln der Gleichung \(P=0\), \(\mathfrak Q\) die Gesamtheit der Wurzeln der Gleichung \(Q=0\), sodass \(\Omega\) aus \(\mathfrak P\) und \(\mathfrak Q\) zusammen besteht. Ferner sei \(\mathfrak R\) die Gesamtheit der zu den Wurzeln in \(\mathfrak P\) reziproken Wurzeln, \(\mathfrak S\) die Gesamtheit der zu den Wurzeln in \(\mathfrak Q\) reziproken Wurzeln. Die in \(\mathfrak R\) enthaltenen Wurzeln seien die Wurzeln der Gleichung \(R=0\) (die, wie man leicht sieht, \(x^\lambda+\frac KLx^{\lambda-1}+\mathrm{usw.}+\frac ALx+\frac1L=0\) lautet), die in \(\mathfrak S\) enthaltenen die Wurzeln der Gleichung \(S=0\). Offenbar bilden auch die Wurzeln \(\mathfrak R\) und \(\mathfrak S\) zusammen die Gesamtheit \(\Omega\), und es gilt \(RS=X\). Wir unterscheiden nun vier Fälle.
\SourceLeaf{423}

I. Wenn \(\mathfrak P\) mit \(\mathfrak R\) übereinstimmt und daher \(P=R\) gilt. In diesem Fall sind die Wurzeln in \(\mathfrak P\) offenbar stets paarweise reziprok, und somit ist \(P\) das Produkt aus \(\frac12\lambda\) quadratischen Faktoren der Form \(xx-2x\cos\omega+1\); da ein solcher Faktor \(=(x-\cos\omega)^2+\sin\omega^2\) ist, sieht man leicht, dass \(P\) für jeden reellen Wert von \(x\) notwendig einen positiven reellen Wert annimmt. Die Gleichungen, deren Wurzeln jeweils die Quadrate, Kuben, vierten Potenzen \(\ldots\) und Potenzen mit dem Exponenten \(n-1\) der Wurzeln in \(\mathfrak P\) sind, seien \(P^{\prime}=0\), \(P^{\prime\prime}=0,\allowbreak P^{\prime\prime\prime}=0,\allowbreak \ldots P^\nu=0\), und die Werte, welche die Funktionen \(P,\allowbreak P^{\prime},\allowbreak P^{\prime\prime}\ldots P^\nu\) bei Setzen von \(x=1\) annehmen, seien jeweils \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\ldots p^\nu\). Dann ist nach dem Vorhergehenden \(p\) eine positive Größe, und aus ganz demselben Grund sind auch \(p^{\prime},\allowbreak p^{\prime\prime}\) usw. positiv. Nun ist \(p\) der Wert der Funktion \((1-t)(1-u)(1-v)\) usw., den sie annimmt, wenn man für \(t,\allowbreak u,\allowbreak v\) usw. die Wurzeln in \(\mathfrak P\) einsetzt; \(p^{\prime}\) ist der Wert derselben Funktion, wenn man für \(t,\allowbreak u,\allowbreak v\) usw. die Quadrate jener Wurzeln einsetzt, usw.; außerdem ist der Wert für \(t=1,\allowbreak u=1,\allowbreak v=1\) usw. offenbar \(=0\). Daher ist die Summe \(p+p^{\prime}+p^{\prime\prime}\ldots+p^\nu\) eine durch \(n\) teilbare ganze Zahl. Ferner sieht man leicht, dass das Produkt \(PP^{\prime} P^{\prime\prime}\ldots\) \(=X^\lambda\) ist und daher \(pp^{\prime} p^{\prime\prime}\ldots=n^\lambda\) gilt. Wären nun alle Koeffizienten in \(P\) rational, so wären nach Artikel 338 auch alle in \(P^{\prime},\allowbreak P^{\prime\prime}\) usw. rational; nach Artikel 42 müssten aber alle diese Koeffizienten ganze Zahlen sein. Daher wären auch \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) usw. sämtlich ganze Zahlen; da ihr Produkt \(n^\lambda\) ist und für ihre Anzahl \(n-1>\lambda\) gilt, müssten notwendig einige von ihnen (mindestens \(n-1-\lambda\)) gleich \(=1\), die übrigen aber gleich \(n\) oder einer Potenz von \(n\) sein. Sind also \(g\) von ihnen gleich \(=1\), so ist die Summe \(p+p^{\prime}+\mathrm{usw.}\) offenbar \(\equiv g\ (\mathrm{mod.}\ n)\) und somit sicher nicht durch \(n\) teilbar. Die Annahme kann daher nicht bestehen.

II. Wenn \(\mathfrak P\) und \(\mathfrak R\) zwar nicht übereinstimmen, aber einige gemeinsame Wurzeln enthalten, sei \(\mathfrak T\) deren Gesamtheit und \(T=0\) die Gleichung, deren Wurzeln sie sind. Dann ist \(T\) der größte gemeinsame Teiler der Funktionen \(P,\allowbreak R\) (wie aus der Theorie der Gleichungen bekannt ist). Die Wurzeln in \(\mathfrak T\) sind aber offenbar stets paarweise reziprok; daher können nach dem zuvor Bewiesenen die Koeffizienten in \(T\) nicht alle rational sein. Dies wären sie jedoch sicher, wenn alle in \(P\) und damit auch alle in \(R\) rational wären, wie unmittelbar aus der Art des Verfahrens zur Bestimmung des größten gemeinsamen Teilers folgt. Die Annahme ist daher absurd.

III. Wenn \(\mathfrak Q\) und \(\mathfrak S\) entweder übereinstimmen oder wenigstens gemeinsame Wurzeln enthalten, können auf genau dieselbe Weise die Koeffizienten in \(Q\) nicht alle rational sein; sie wären es aber, wenn alle in \(P\) rational wären. Dies ist also unmöglich.

IV. Haben dagegen weder \(\mathfrak P\) mit \(\mathfrak R\) noch \(\mathfrak Q\) mit \(\mathfrak S\) irgendeine gemeinsame\SourceLeaf{424}
Wurzel, so müssen alle Wurzeln \(\mathfrak P\) in \(\mathfrak S\) und alle \(\mathfrak Q\) in \(\mathfrak R\) enthalten sein, woraus \(P=S\) und \(Q=R\) folgt. Daher ist \(X=PQ\) das Produkt aus \(P\) und \(R\), das heißt \[\begin{gathered}
\text{aus}\quad x^\lambda+Ax^{\lambda-1}\ldots+Kx+L\\
\text{und}\quad x^\lambda+\frac KLx^{\lambda-1}\ldots+\frac ALx+\frac1L
\end{gathered}\] woraus durch Setzen von \(x=1\) \[nL=(1+A\ldots+K+L)^2\] folgt. Wären nun alle Koeffizienten in \(P\) rational und daher nach Artikel 42 auch ganze Zahlen, so müsste \(L\), das den letzten Koeffizienten in \(X\), nämlich die Einheit, teilen muss, notwendig \(=\pm1\) sein; daraus folgte, dass \(\pm n\) eine Quadratzahl wäre. Da dies der Voraussetzung widerspricht, kann die Annahme nicht bestehen.

Aus diesem Satz geht also hervor, dass, wie man auch \(X\) in Faktoren zerlegt, deren Koeffizienten wenigstens zum Teil irrational sind und sich daher nur durch eine Gleichung höheren Grades bestimmen lassen.

\Needspace{9\baselineskip}\begin{center}\textit{Das Ziel der folgenden Untersuchungen wird erläutert.}\end{center}

\Needspace{6\baselineskip}\Article{342}
Das Ziel der folgenden Untersuchungen, das kurz zu erläutern nützlich sein wird, besteht darin, \(X\) \textsc{schrittweise} in immer mehr Faktoren zu zerlegen und dabei ihre Koeffizienten durch Gleichungen möglichst niedrigen Grades zu bestimmen, bis man so zu Linearfaktoren oder zu den Wurzeln \(\Omega\) selbst gelangt. Wir werden nämlich zeigen: Zerlegt man die Zahl \(n-1\) auf beliebige Weise in ganzzahlige Faktoren \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\) usw. (für die man jeweils Primzahlen nehmen kann), so lässt sich \(X\) in \(\alpha\) Faktoren vom Grad \(\frac{n-1}{\alpha}\) zerlegen, deren Koeffizienten durch eine Gleichung vom Grad \(\alpha\) bestimmt werden; jeder dieser Faktoren wiederum in \(\varbeta\) andere vom Grad \(\frac{n-1}{\alpha\varbeta}\) mithilfe einer Gleichung vom Grad \(\varbeta\) usw. Bezeichnet also \(\nu\) die Anzahl der Faktoren \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\) usw., so führt sich die Bestimmung der Wurzeln \(\Omega\) auf die Lösung von \(\nu\) Gleichungen der Grade \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\) usw. zurück. \textit{Zum Beispiel} sind für \(n=17\), wo \(n-1=2.2.2.2\) gilt, vier quadratische Gleichungen zu lösen; für \(n=73\) drei quadratische und zwei kubische.

Da im Folgenden sehr oft Potenzen der Wurzel \(r\) zu betrachten sind, deren Exponenten wiederum Potenzen sind, und solche Ausdrücke nur mit Mühe zu setzen sind, werden wir zur Erleichterung des Drucks künftig\SourceLeaf{425}
die folgende Abkürzung verwenden. Für \(r,\allowbreak rr,\allowbreak r^3\) usw. schreiben wir \([1],\allowbreak [2],\allowbreak [3]\) usw. und allgemein für \(r^\lambda\), wobei \(\lambda\) irgendeine ganze Zahl bezeichnet, \([\lambda]\). Solche Ausdrücke sind also noch nicht vollständig bestimmt, werden es aber, sobald für \(r\) oder \([1]\) eine bestimmte Wurzel aus \(\Omega\) gewählt wird. Allgemein sind somit \([\lambda],\allowbreak [\mu]\) gleich oder ungleich, je nachdem, ob \(\lambda,\allowbreak \mu\) nach dem Modul \(n\) kongruent oder inkongruent sind; ferner gilt \([0]=1;\allowbreak \ [\lambda].[\mu]=[\lambda+\mu];\allowbreak \ [\lambda]^\nu=[\lambda\nu]\); die Summe \([0]+[\lambda]+[2\lambda]\ldots+[(n-1)\lambda]\) ist entweder \(0\) oder \(n\), je nachdem, ob \(\lambda\) durch \(n\) nicht teilbar oder teilbar ist.

\Needspace{9\baselineskip}\begin{center}\textit{Sämtliche Wurzeln \(\Omega\) werden in gewisse Klassen (Perioden) eingeteilt.}\end{center}

\Needspace{6\baselineskip}\Article{343}
Ist für den Modul \(n\) die Zahl \(g\) eine Zahl derjenigen Art, die wir in Abschnitt III primitive Wurzel genannt haben, so sind die \(n-1\) Zahlen \(1,\allowbreak g,\allowbreak gg\ldots g^{n-2}\) den Zahlen \(1,\allowbreak 2,\allowbreak 3\ldots n-1\) nach dem Modul \(n\) kongruent, wenn auch in anderer Reihenfolge: Jede Zahl der einen Folge hat in der anderen eine kongruente Zahl. Daraus folgt unmittelbar, dass die Wurzeln \([1],\allowbreak [g],\allowbreak [gg]\ldots[g^{n-2}]\) mit \(\Omega\) übereinstimmen; ganz ebenso stimmen allgemeiner \[\relax[\lambda],[\lambda g],[\lambda gg]\ldots[\lambda g^{n-2}]\quad\text{mit}\quad\Omega\] überein, wobei \(\lambda\) irgendeine durch \(n\) nicht teilbare ganze Zahl bezeichnet. Da ferner \(g^{n-1}\equiv1\ (\mathrm{mod.}\ n)\) gilt, sieht man ohne Mühe, dass die beiden Wurzeln \([\lambda g^\mu],\allowbreak [\lambda g^\nu]\) identisch oder verschieden sind, je nachdem, ob \(\mu,\allowbreak \nu\) nach \(n-1\) kongruent oder inkongruent sind. Ist also \(G\) eine andere primitive Wurzel, so stimmen die Wurzeln \([1],\allowbreak [g]\ldots[g^{n-2}]\) auch mit \([1],\allowbreak [G]\ldots[G^{n-2}]\) überein, wenn man von der Reihenfolge absieht. Außerdem beweist man aber leicht: Ist \(e\) ein Teiler von \(n-1\) und setzt man \(n-1=ef,\allowbreak \ g^e=h\), \(G^e=H\), so sind auch die \(f\) Zahlen \(1,\allowbreak h,\allowbreak hh\ldots h^{f-1}\) den Zahlen \(1,\allowbreak H,\allowbreak H^2\ldots H^{f-1}\) nach \(n\) kongruent (ohne Rücksicht auf die Reihenfolge). Nehmen wir nämlich \(G\equiv g^\omega\ (\mathrm{mod.}\ n)\) an, und sei \(\mu\) eine beliebige positive Zahl \(<f\) und \(\nu\) der kleinste Rest von \(\mu\omega\ (\mathrm{mod.}\ f)\). Dann gilt \(\nu e\equiv\mu\omega e\ (\mathrm{mod.}\ n-1)\), daher \(g^{\nu e}\equiv g^{\mu\omega e}\equiv G^{\mu e}\ (\mathrm{mod.}\ n)\) oder \(H^\mu\equiv h^\nu\); das heißt, jede Zahl der letzteren Folge \(1,\allowbreak H,\allowbreak H^2\) usw. hat in der Folge \(1,\allowbreak h,\allowbreak hh\ldots\) eine kongruente Zahl, und ebenso umgekehrt. — Daraus ist klar, dass die \(f\) Wurzeln \([1],\allowbreak [h],\allowbreak [hh]\ldots[h^{f-1}]\) mit \([1],\allowbreak [H],\allowbreak [H^2]\ldots[H^{f-1}]\) identisch sind; allgemeiner sieht man auf dieselbe Weise leicht, dass \[\begin{gathered}
\relax[\lambda],[\lambda h],[\lambda hh]\ldots[\lambda h^{f-1}]\\
\text{mit}\quad[\lambda],[\lambda H],[\lambda H^2]\ldots[\lambda H^{f-1}]
\end{gathered}\] übereinstimmen. Die \textit{Summe} von solchen \(f\) Wurzeln \([\lambda]+[\lambda h]+\mathrm{usw.}+[\lambda h^{f-1}]\), die, da sie\SourceLeaf{426}
sich bei Wahl einer anderen primitiven Wurzel für \(g\) nicht ändert, als unabhängig von \(g\) anzusehen ist, bezeichnen wir mit \((f;\allowbreak \lambda)\); die \textit{Gesamtheit} derselben Wurzeln nennen wir die \textit{Periode} \((f,\allowbreak \lambda)\), wobei die Reihenfolge der Wurzeln unbeachtet bleibt\HistoricalNote{*)}{\normalfont Im Folgenden dürfen wir die Summe auch den Zahlenwert der Periode oder einfach die Periode nennen, wenn keine Mehrdeutigkeit zu befürchten ist.}. — Bei der Darstellung einer solchen Periode ist es zweckmäßig, die einzelnen Wurzeln, aus denen sie besteht, auf den einfachsten Ausdruck zurückzuführen, nämlich für die Zahlen \(\lambda,\allowbreak \lambda h,\allowbreak \lambda hh\) usw. die kleinsten Reste nach dem Modul \(n\) einzusetzen; nach deren Größe können, wenn man will, auch die Glieder der Periode geordnet werden.

\textit{Zum Beispiel} besteht für \(n=19\), wo \(2\) eine primitive Wurzel ist, die Periode \((6,\allowbreak 1)\) aus den Wurzeln \([1],\allowbreak [8],\allowbreak [64],\allowbreak [512],\allowbreak [4096],\allowbreak [32768]\) oder \([1],\allowbreak [7],\allowbreak [8],\allowbreak [11],\allowbreak [12],\allowbreak [18]\). Ebenso besteht die Periode \((6,\allowbreak 2)\) aus \([2],\allowbreak [3],\allowbreak [5],\allowbreak [14],\allowbreak [16],\allowbreak [17]\). Die Periode \((6,\allowbreak 3)\) ist mit der vorigen identisch. Die Periode \((6,\allowbreak 4)\) enthält \([4],\allowbreak [6],\allowbreak [9],\allowbreak [10],\allowbreak [13],\allowbreak [15]\).

\Needspace{9\baselineskip}\begin{center}\textit{Verschiedene Sätze über die Perioden der Wurzeln \(\Omega\).}\end{center}

\Needspace{6\baselineskip}\Article{344}
Bei diesen Perioden ergeben sich unmittelbar die folgenden Beobachtungen:

I. Da \(\lambda h^f\equiv\lambda,\allowbreak \ \lambda h^{f+1}\equiv\lambda h\) usw. \((\mathrm{mod.}\ n)\) gilt, bestehen offenbar aus denselben Wurzeln, aus denen \((f,\allowbreak \lambda)\) besteht, auch \((f,\allowbreak \lambda h),\allowbreak (f,\allowbreak \lambda hh)\) usw.; bezeichnet also allgemein \([\lambda^{\prime}]\) irgendeine Wurzel aus \((f,\allowbreak \lambda)\), so ist diese Periode mit \((f,\allowbreak \lambda^{\prime})\) vollständig identisch. Haben also zwei Perioden mit gleich vielen Wurzeln (die wir \textit{gleichartig} nennen werden) irgendeine Wurzel gemeinsam, so sind sie offenbar identisch. Daher können nicht zwei Wurzeln gemeinsam in einer Periode enthalten sein, während in einer anderen gleichartigen nur eine von ihnen vorkommt. Ferner ist klar: Gehören zwei Wurzeln \([\lambda],\allowbreak [\lambda^{\prime}]\) zu derselben Periode mit \(f\) Gliedern, so ist der Wert des Ausdrucks \(\frac{\lambda^{\prime}}{\lambda}\ (\mathrm{mod.}\ n)\) irgendeiner Potenz von \(h\) kongruent, oder man kann \(\lambda^{\prime}\equiv\lambda g^{\nu e}\ (\mathrm{mod.}\ n)\) setzen.

II. Ist \(f=n-1,\allowbreak \ e=1\), so stimmt die Periode \((f,\allowbreak 1)\) offenbar mit \(\Omega\) überein; in den übrigen Fällen besteht \(\Omega\) aus \(e\) Perioden \((f,\allowbreak 1),\allowbreak (f,\allowbreak g),\allowbreak (f,\allowbreak gg)\ldots(f,\allowbreak g^{e-1})\). Diese Perioden sind also sämtlich voneinander verschieden, und offenbar stimmt jede andere gleichartige Periode \((f,\allowbreak \lambda)\) mit einer von ihnen überein, sofern \([\lambda]\) zu \(\Omega\) gehört, das heißt, wenn \(\lambda\) durch \(n\) nicht teilbar ist. Die Periode \((f,\allowbreak 0)\) oder \((f,\allowbreak kn)\) besteht dagegen offenbar aus \(f\) Einheiten. Ebenso leicht sieht man,\SourceLeaf{427}
dass, wenn \(\lambda\) irgendeine durch \(n\) nicht teilbare Zahl ist, auch die Gesamtheit der \(e\) Perioden \((f,\allowbreak \lambda),\allowbreak (f,\allowbreak \lambda g),\allowbreak (f,\allowbreak \lambda gg)\ldots(f,\allowbreak \lambda g^{e-1})\) mit \(\Omega\) übereinstimmt. — So besteht \textit{zum Beispiel} für \(n=19,\allowbreak \ f=6\) die Gesamtheit \(\Omega\) aus den drei Perioden \((6,\allowbreak 1),\allowbreak (6,\allowbreak 2),\allowbreak (6,\allowbreak 4)\), auf deren eine sich jede andere gleichartige außer \((6,\allowbreak 0)\) zurückführen lässt.

III. Ist \(n-1\) das Produkt aus drei positiven Zahlen \(a,\allowbreak b,\allowbreak c\), so besteht offenbar jede Periode mit \(bc\) Gliedern aus \(b\) Perioden mit \(c\) Gliedern, nämlich \((bc,\allowbreak \lambda)\) aus \((c,\allowbreak \lambda),\allowbreak (c,\allowbreak \lambda g^a),\allowbreak (c,\allowbreak \lambda g^{2a})\ldots(c,\allowbreak \lambda g^{ab-a})\); daher werden diese als in jener enthalten bezeichnet. So besteht für \(n=19\) die Periode \((6,\allowbreak 1)\) aus den drei Perioden \((2,\allowbreak 1),\allowbreak (2,\allowbreak 8),\allowbreak (2,\allowbreak 7)\), deren erste die Wurzeln \(r,\allowbreak r^{18}\), deren zweite \(r^8,\allowbreak r^{11}\) und deren dritte \(r^7,\allowbreak r^{12}\) enthält.

\clearpage
%% ---- begin sections/seventh_section_345_346.tex (inlined; the line after its last line continues the line that input it)
\Needspace{6\baselineskip}\Article{345}
\textsc{Satz.} \textit{Es seien \((f,\allowbreak \lambda),\allowbreak (f,\allowbreak \mu)\) zwei gleichartige, identische oder verschiedene Perioden,} \textit{und \((f,\allowbreak \lambda)\) bestehe aus den Wurzeln \([\lambda],\allowbreak [\lambda^{\prime}],\allowbreak [\lambda^{\prime\prime}]\) usw. Dann ist das Produkt aus \((f,\allowbreak \lambda)\) und \((f,\allowbreak \mu)\)} \textit{eine Summe von \(f\) gleichartigen Perioden, nämlich} \[=(f,\lambda+\mu)+(f,\lambda^{\prime}+\mu)+(f,\lambda^{\prime\prime}+\mu)+\mathrm{usw.}=W\]

\textit{Beweis.} Es sei wie oben \(n-1=ef\); \(g\) sei eine primitive Wurzel für den Modul \(n\) und \(h=g^e\), woraus nach dem Vorhergehenden \((f,\allowbreak \lambda)=(f,\allowbreak \lambda h)=(f,\allowbreak \lambda hh)\) usw. folgt. Das gesuchte Produkt ist daher \[=[\mu].(f,\lambda)+[\mu h].(f,\lambda h)+[\mu hh].(f,\lambda hh)+\mathrm{usw.}\] und somit \[\begin{array}{@{}l@{\;}l@{\;}l@{}}
=[\lambda+\mu]&+[\lambda h+\mu]&\ldots+[\lambda h^{f-1}+\mu]\\
+[\lambda h+\mu h]&+[\lambda hh+\mu h]&\ldots+[\lambda h^f+\mu h]\\
+[\lambda hh+\mu hh]&+[\lambda h^3+\mu hh]&\ldots+[\lambda h^{f+1}+\mu hh]\ \mathrm{usw.}
\end{array}\] Dieser Ausdruck enthält insgesamt \(ff\) Wurzeln. Summiert man hier jede senkrechte Spalte für sich, so erhält man offenbar \[(f,\lambda+\mu)+(f,\lambda h+\mu)+\ldots+(f,\lambda h^{f-1}+\mu)\] Man sieht ohne Mühe, dass dieser Ausdruck mit \(W\) übereinstimmt, da die Zahlen \(\lambda,\allowbreak \lambda^{\prime},\allowbreak \lambda^{\prime\prime}\) usw. nach Voraussetzung den Zahlen \(\lambda,\allowbreak \lambda h,\allowbreak \lambda hh\ldots\lambda h^{f-1}\) nach dem Modul \(n\) kongruent sein müssen (in welcher Reihenfolge, ist hier gleichgültig) und daher auch \[\begin{gathered}
\lambda+\mu,\ \lambda^{\prime}+\mu,\ \lambda^{\prime\prime}+\mu\quad\mathrm{usw.}\quad\text{den Zahlen}\\
\lambda+\mu,\ \lambda h+\mu,\ \lambda hh+\mu\ldots\lambda h^{f-1}+\mu.\quad\textit{Q. E. D.}
\end{gathered}\]
\SourceLeaf{428}

Wir fügen diesem Satz die folgenden Folgerungen hinzu:

I. Bezeichnet \(k\) eine beliebige ganze Zahl, so ist das Produkt aus \((f,\allowbreak k\lambda)\) und \((f,\allowbreak k\mu)\) \[=(f,k(\lambda+\mu))+(f,k(\lambda^{\prime}+\mu))+(f,k(\lambda^{\prime\prime}+\mu))+\text{usw.}\]

II. Da die einzelnen Teile, aus denen \(W\) besteht, entweder mit der Summe \((f,\allowbreak 0)\), die \(=f\) ist, oder mit einer von \((f,\allowbreak 1),\allowbreak \ (f,\allowbreak g),\allowbreak \ (f,\allowbreak gg)\ldots(f,\allowbreak g^{e-1})\) übereinstimmen, lässt sich \(W\) auf die folgende Form bringen \[\begin{aligned}
W=af+b(f,1)+b^{\prime}(f,g)&+b^{\prime\prime}(f,gg)\\
&+\ldots+b^\varepsilon(f,g^{e-1})
\end{aligned}\] Dabei sind die Koeffizienten \(a,\allowbreak b,\allowbreak b^{\prime}\) usw. positive ganze Zahlen (oder einige auch \(=0\)). Ferner ist klar: Das Produkt aus \((f,\allowbreak k\lambda)\) und \((f,\allowbreak k\mu)\) wird dann zu \[=af+b(f,k)+b^{\prime}(f,kg)+\ldots+b^\varepsilon(f,kg^{e-1})\] So wird \textit{zum Beispiel} für \(n=19\) das Produkt aus der Summe \((6.1)\) und sich selbst oder das Quadrat dieser Summe \(=(6,\allowbreak 2)+(6,\allowbreak 8)+(6,\allowbreak 9)+(6.12)+(6,\allowbreak 13)+(6,\allowbreak 19)=6+2(6,\allowbreak 1)+(6,\allowbreak 2)+2(6,\allowbreak 4).\)

III. Da sich das Produkt aus jedem einzelnen Teil von \(W\) und einer gleichartigen Periode \((f,\allowbreak \nu)\) auf eine entsprechende Form bringen lässt, ist klar, dass auch das Produkt aus den drei Perioden \((f,\allowbreak \lambda).(f,\allowbreak \mu).(f,\allowbreak \nu)\) durch \(cf+d(f,\allowbreak 1)\ldots+d^\varepsilon(f,\allowbreak g^{e-1})\) dargestellt werden kann und die Koeffizienten \(c,\allowbreak d\) usw. ganze und positive Zahlen (oder \(=0\)) sind; außerdem gilt für jeden beliebigen ganzzahligen Wert von \(k\) \[(f,k\lambda).(f,k\mu).(f,k\nu)=cf+d(f,k)+d^{\prime}(f,kg)+\text{usw.}\] Ebenso erstreckt sich dieser Satz auf Produkte aus beliebig vielen gleichartigen Perioden, und es ist gleichgültig, ob diese Perioden sämtlich verschieden oder zum Teil oder sämtlich identisch sind.

IV. Daraus folgt: Werden in irgendeiner ganzrationalen algebraischen Funktion \(F=\varphi(t,\allowbreak u,\allowbreak v\ldots)\) für die Unbestimmten \(t,\allowbreak u,\allowbreak v\) usw. jeweils die gleichartigen Perioden \((f,\allowbreak \lambda),\allowbreak (f,\allowbreak \mu),\allowbreak (f,\allowbreak \nu)\) usw. eingesetzt, so lässt sich ihr Wert auf die Form \[A+B(f,1)+B^{\prime}(f,g)+B^{\prime\prime}(f,gg)+\ldots+B^\varepsilon(f,g^{e-1})\] bringen, und die Koeffizienten \(A,\allowbreak B,\allowbreak B^{\prime}\) usw. sind sämtlich ganze Zahlen, wenn alle festen Koeffizienten in \(F\) ganze Zahlen sind. Werden danach für \(t,\allowbreak u,\allowbreak v\) usw. jeweils
\SourceLeaf{429}
\((f,\allowbreak k\lambda),\allowbreak (f,\allowbreak k\mu),\allowbreak (f,\allowbreak k\nu)\) usw. eingesetzt, so führt sich der Wert von \(F\) auf \(A+B(f,\allowbreak k)+B^{\prime}(f,\allowbreak kg)+\text{usw.}\) zurück.

\Needspace{6\baselineskip}\Article{346}
\textsc{Satz.} \textit{Nimmt man an, dass \(\lambda\) eine durch \(n\) nicht teilbare Zahl ist, und schreibt man} \textit{der Kürze wegen \(p\) für \((f,\allowbreak \lambda)\), so lässt sich jede andere gleichartige Periode \((f,\allowbreak \mu)\), wobei auch \(\mu\) als durch \(n\)} \textit{nicht teilbar vorausgesetzt wird, auf die folgende Form bringen} \[\alpha+\beta p+\gamma pp+\ldots+\theta p^{e-1}\] \textit{wobei die Koeffizienten \(\alpha,\allowbreak \beta\) usw. feste rationale Größen sind.}

\textit{Beweis.} Wir bezeichnen zur Abkürzung die Perioden \((f,\allowbreak \lambda g),\allowbreak (f,\allowbreak \lambda gg),\allowbreak (f,\allowbreak \lambda g^3)\) usw. bis \((f,\allowbreak \lambda g^{e-1})\), deren Anzahl \(e-1\) ist und mit deren einer \((f,\allowbreak \mu)\) notwendig übereinstimmt, mit \(p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime\prime\prime}\) usw. Man hat dann unmittelbar die Gleichung \[0=1+p+p^{\prime}+p^{\prime\prime}+p^{\prime\prime\prime}+\text{usw.}\quad\mathinner{\ldotp\ \ldotp\ \ldotp\ \ldotp\ \ldotp}\quad(\mathrm I)\] Entwickelt man aber nach den Regeln des vorigen Artikels die Werte der Potenzen von \(p\) bis zur Potenz mit dem Exponenten \(e-1\), so ergeben sich \(e-2\) weitere Gleichungen der folgenden Art. \[\begin{aligned}0&=pp+A+ap+a^{\prime} p^{\prime}+a^{\prime\prime} p^{\prime\prime}+a^{\prime\prime\prime} p^{\prime\prime\prime}+\text{usw.}\quad\mathinner{\ldotp\ \ldotp}\quad(\mathrm{II})\\0&=p^3+B+bp+b^{\prime} p^{\prime}+b^{\prime\prime} p^{\prime\prime}+b^{\prime\prime\prime} p^{\prime\prime\prime}+\text{usw.}\quad\mathinner{\ldotp\ \ldotp}\quad(\mathrm{III})\\0&=p^4+C+cp+c^{\prime} p^{\prime}+c^{\prime\prime} p^{\prime\prime}+c^{\prime\prime\prime} p^{\prime\prime\prime}+\text{usw.}\quad\mathinner{\ldotp\ \ldotp}\quad(\mathrm{IV})\quad\text{usw.}\end{aligned}\] Dabei sind sämtliche Koeffizienten \(A,\allowbreak a,\allowbreak a^{\prime}\) usw., \(B,\allowbreak b,\allowbreak b^{\prime}\) usw. usw. ganze Zahlen und, was sorgfältig zu beachten ist und aus dem vorigen Artikel unmittelbar folgt, von \(\lambda\) völlig unabhängig; \textit{das heißt}, dieselben Gleichungen gelten auch dann noch, welchen anderen Wert man \(\lambda\) auch gibt. Diese Bemerkung erstreckt sich offenbar auch auf Gleichung I, sofern man \(\lambda\) als durch \(n\) nicht teilbar annimmt. --- Nehmen wir \((f,\allowbreak \mu)=p^{\prime}\) an; denn man sieht sehr leicht, dass, wenn \((f,\allowbreak \mu)\) mit einer anderen der Perioden \(p^{\prime\prime},\allowbreak p^{\prime\prime\prime}\) usw. übereinstimmt, zu den folgenden völlig analoge Schlüsse angewendet werden können. Da die Anzahl der Gleichungen I, II, III usw. \(e-1\) ist, lassen sich die Größen \(p^{\prime\prime},\allowbreak p^{\prime\prime\prime}\) usw., deren Anzahl \(=e-2\) ist, nach bekannten Methoden daraus eliminieren, sodass sich eine von ihnen freie Gleichung der folgenden Art \((Z)\) ergibt \[0=\mathfrak A+\mathfrak Bp+\mathfrak Cpp+\text{usw.}+\mathfrak Mp^{e-1}+\mathfrak Np^{\prime}\] Dies kann so geschehen, dass alle Koeffizienten \(\mathfrak A,\allowbreak \mathfrak B\ldots\mathfrak N\) ganze Zahlen und sicher nicht alle \(=0\) sind. Gilt hier nun nicht \(\mathfrak N=0\), so ist unmittelbar klar, dass sich \(p^{\prime}\) daraus in der im
\SourceLeaf{430}
Satz angegebenen Weise bestimmt. Es bleibt also zu zeigen, dass \(\mathfrak N=0\) nicht eintreten kann.

Nimmt man \(\mathfrak N=0\) an, so wird Gleichung \(Z\) zu \(\mathfrak Mp^{e-1}+\text{usw.}+\mathfrak Bp+\mathfrak A=0\); da sie sicher nicht über den Grad \(e-1\) hinausgeht, können ihr nicht mehr als \(e-1\) verschiedene Werte von \(p\) genügen. Da aber die Gleichungen, aus denen \(Z\) abgeleitet wurde, von \(\lambda\) unabhängig sind, ist klar, dass auch \(Z\) nicht von \(\lambda\) abhängt, also gilt, welche durch \(n\) nicht teilbare ganze Zahl man auch für \(\lambda\) nimmt. Daher wird Gleichung \(Z\) erfüllt, welcher von den \(e\) Summen \((f,\allowbreak 1),\allowbreak (f,\allowbreak g),\allowbreak (f,\allowbreak gg)\ldots(f,\allowbreak g^{e-1})\) man \(p\) auch gleichsetzt. Daraus folgt unmittelbar, dass diese Summen nicht sämtlich ungleich sein können, sondern wenigstens zwei einander gleich sein müssen. Die eine von zwei solchen gleichen Summen enthalte die Wurzeln \([\zeta],\allowbreak [\zeta^{\prime}],\allowbreak [\zeta^{\prime\prime}]\) usw., die andere \([\eta],\allowbreak [\eta^{\prime}],\allowbreak [\eta^{\prime\prime}]\) usw.; wir nehmen an (was zulässig ist), dass alle Zahlen \(\zeta,\allowbreak \zeta^{\prime},\allowbreak \zeta^{\prime\prime}\) usw., \(\eta,\allowbreak \eta^{\prime},\allowbreak \eta^{\prime\prime}\) usw. positiv und \(<n\) sind; offenbar sind sie auch sämtlich verschieden und keine \(=0\). Die Funktion \[x^\zeta+x^{\zeta^{\prime}}+x^{\zeta^{\prime\prime}}+\text{usw.}-x^\eta-x^{\eta^{\prime}}-x^{\eta^{\prime\prime}}-\text{usw.}\] hat kein höheres Glied als \(x^{n-1}\). Bezeichnen wir sie mit \(Y\), so gilt offenbar \(Y=0\), wenn man \(x=[1]\) setzt. Daher enthält \(Y\) den Faktor \(x-[1]\), den sie mit der im Vorhergehenden durch \(X\) bezeichneten Funktion \textit{gemeinsam} hat; dass dies aber absurd ist, lässt sich leicht zeigen. Hätte nämlich \(Y\) mit \(X\) irgendeinen gemeinsamen Faktor, so hätte der \textit{größte} gemeinsame Teiler der Funktionen \(X,\allowbreak Y\) (dass dieser sicher nicht bis zum Grad \(n-1\) reichen kann, geht schon daraus hervor, dass \(Y\) durch \(x\) teilbar ist) ausschließlich rationale Koeffizienten, wie aus der Art der Rechenoperationen zur Bestimmung des größten gemeinsamen Teilers zweier solcher Funktionen, deren Koeffizienten alle rational sind, unmittelbar folgt. In Artikel 341 haben wir aber gezeigt, dass \(X\) keinen Faktor eines Grades unter \(n-1\) enthalten kann, dessen Koeffizienten sämtlich rational sind. Daher kann die Annahme, dass \(\mathfrak N=0\) gilt, nicht bestehen.

\textit{Beispiel.} Für \(n=19,\allowbreak \ f=6\) gilt \(pp=6+2p+p^{\prime}+2p^{\prime\prime}\); daraus und aus \(0=1+p+p^{\prime}+p^{\prime\prime}\) folgt \(p^{\prime}=4-pp,\allowbreak \ p^{\prime\prime}=-5-p+pp\). Daher \[\begin{aligned}(6,2)&=4-(6,1)^2,\ &(6,4)&=-5-(6,1)+(6,1)^2\\(6,\allowbreak 4)&=4-(6,\allowbreak 2)^2,\allowbreak \ &(6.1)&=-5-(6,\allowbreak 2)+(6,\allowbreak 2)^2\\(6,\allowbreak 1)&=4-(6,\allowbreak 4)^2,\allowbreak \ &(6,\allowbreak 2)&=-5-(6,\allowbreak 4)+(6,\allowbreak 4)^2\end{aligned}\]
\SourceLeaf{431}

\clearpage
%% ---- begin sections/seventh_section_347_350.tex (inlined; the line after its last line continues the line that input it)
\Needspace{6\baselineskip}\Article{347}
\textsc{Satz.} \textit{Ist \(F=\varphi(t,\allowbreak u.v\ldots)\) eine symmetrische\HistoricalNote{*)}{\normalfont Bekanntlich heißen diejenigen Funktionen symmetrisch, in denen alle Unbestimmten auf dieselbe Weise vorkommen, oder deutlicher, die sich nicht ändern, wie man auch die Unbestimmten untereinander vertauscht; solche Funktionen sind \textit{zum Beispiel} die Summe aller Unbestimmten, ihr Produkt, die Summe ihrer paarweisen Produkte usw.} algebraische} \textit{ganzrationale Funktion von \(f\) Unbestimmten \(t,\allowbreak u,\allowbreak v\) usw., und führt man nach Einsetzen der \(f\) in der Periode \((f,\allowbreak \lambda)\) enthaltenen Wurzeln für diese Unbestimmten den Wert von \(F\) nach den Regeln des Artikels 340 auf die Form} \[A+A^{\prime}[1]+A^{\prime\prime}[2]+\text{usw.}=W\] \textit{zurück, so haben die Wurzeln, die in diesem Ausdruck zu einer und derselben beliebigen Periode mit \(f\) Gliedern gehören, gleiche Koeffizienten.}

\textit{Beweis.} Es seien \([p],\allowbreak [q]\) zwei Wurzeln, die zu einer und derselben Periode gehören, und \(p,\allowbreak q\) seien positiv und kleiner als \(n\). Dann ist zu zeigen, dass \([p]\) und \([q]\) in \(W\) denselben Koeffizienten haben. Es sei \(q\equiv pg^{\nu e}\ (\mathrm{mod.}\ n)\); ferner seien die in \((f,\allowbreak \lambda)\) enthaltenen Wurzeln \([\lambda],\allowbreak [\lambda^{\prime}],\allowbreak [\lambda^{\prime\prime}]\) usw., wobei wir die Zahlen \(\lambda,\allowbreak \lambda^{\prime},\allowbreak \lambda^{\prime\prime}\) usw. als positiv und kleiner als \(n\) voraussetzen. Schließlich seien die kleinsten positiven Reste der Zahlen \(\lambda g^{\nu e},\allowbreak \lambda^{\prime} g^{\nu e},\allowbreak \lambda^{\prime\prime} g^{\nu e}\) usw. nach dem Modul \(n\) die Zahlen \(\mu,\allowbreak \mu^{\prime},\allowbreak \mu^{\prime\prime}\) usw.; diese sind offenbar mit den Zahlen \(\lambda,\allowbreak \lambda^{\prime},\allowbreak \lambda^{\prime\prime}\) usw. identisch, wenn auch in anderer Reihenfolge. Aus Artikel 340 folgt nun, dass sich \[\varphi([\lambda g^{\nu e}],[\lambda^{\prime} g^{\nu e}],[\lambda^{\prime\prime} g^{\nu e}]\ldots)=(\mathrm I)\] auf \[\begin{gathered}
A+A^{\prime}[g^{\nu e}]+A^{\prime\prime}[2g^{\nu e}]+\mathrm{usw.}\\
\text{oder auf}\quad A+A^{\prime}[\theta]+A^{\prime\prime}[\theta^{\prime}]+\mathrm{usw.}=(W^{\prime})
\end{gathered}\] zurückführen lässt, wobei \(\theta,\allowbreak \theta^{\prime}\) usw. die kleinsten Reste der Zahlen \(g^{\nu e},\allowbreak 2g^{\nu e}\) usw. nach dem Modul \(n\) bezeichnen. Daraus ist klar, dass \([q]\) in \((W^{\prime})\) denselben Koeffizienten hat wie \([p]\) in \((W)\). Man sieht aber ohne Mühe, dass die Entwicklung des Ausdrucks \((\mathrm I)\) dasselbe ergibt wie die Entwicklung von \(\varphi([\mu],\allowbreak [\mu^{\prime}].[\mu^{\prime\prime}]\ \text{usw.})\), da \(\mu\equiv\lambda g^{\nu e},\allowbreak \mu^{\prime}\equiv\lambda^{\prime} g^{\nu e}\) usw. \(\ (\mathrm{mod.}\ n)\) gilt. Dieser Ausdruck ergibt seinerseits dasselbe wie \(\varphi([\lambda],\allowbreak [\lambda^{\prime}],\allowbreak [\lambda^{\prime\prime}]\ \text{usw.})\), weil die Zahlen \(\mu,\allowbreak \mu^{\prime},\allowbreak \mu^{\prime\prime}\) usw. sich von \(\lambda,\allowbreak \lambda^{\prime},\allowbreak \lambda^{\prime\prime}\) usw. nur in der Reihenfolge unterscheiden, auf die es bei einer symmetrischen Funktion nicht ankommt. Daraus folgt, dass \(W^{\prime}\) mit \(W\) vollständig identisch ist; daher hat die Wurzel \([q]\) in \(W\) denselben Koeffizienten wie \([p]\). \textit{Q. E. D.}

Daraus ist klar, dass sich \(W\) auf die Form
\SourceLeaf{432}
\[A+a(f,1)+a^{\prime}(f,g)+a^{\prime\prime}(f,gg)\ldots+a^\varepsilon(f,g^{e-1})\] zurückführen lässt, wobei die Koeffizienten \(A,\allowbreak a\ldots a^\varepsilon\) feste Größen sind, die außerdem ganze Zahlen sind, wenn alle rationalen Koeffizienten in \(F\) ganze Zahlen sind. — So führt sich \textit{zum Beispiel}, wenn \(n=19\), \(f=6,\allowbreak \ \lambda=1\) gilt und die Funktion \(\varphi\) die Summe der paarweisen Produkte der Unbestimmten bezeichnet, ihr Wert auf \(3+(6,1)+(6,4)\) zurück.

Ferner sieht man leicht: Setzt man danach für \(t,\allowbreak u,\allowbreak v\) usw. die Wurzeln aus einer anderen Periode \((f,k\lambda)\) ein, so wird der Wert von \(F\) zu \[A+a(f,k)+a^{\prime}(f,kg)+a^{\prime\prime}(f,kgg)+\text{usw.}\]

\Needspace{6\baselineskip}\Article{348}
In jeder Gleichung \[x^f-\alpha x^{f-1}+\beta x^{f-2}-\gamma x^{f-3}\ldots=0\] sind die Koeffizienten \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. symmetrische Funktionen der Wurzeln, nämlich \(\alpha\) die Summe aller Wurzeln, \(\beta\) die Summe ihrer paarweisen Produkte, \(\gamma\) die Summe ihrer Produkte zu je dreien usw. Daher ist in der Gleichung, deren Wurzeln die in der Periode \((f,\lambda)\) enthaltenen Wurzeln sind, der erste Koeffizient \(=(f,\lambda)\), während sich jeder der übrigen auf eine Form wie \[A+a(f,1)+a^{\prime}(f,g)\ldots+a^\varepsilon(f,g^{e-1})\] bringen lässt, wobei alle \(A,\allowbreak a,\allowbreak a^{\prime}\) usw. ganze Zahlen sind. Außerdem ist klar, dass die Gleichung, deren Wurzeln die in irgendeiner anderen Periode \((f,k\lambda)\) enthaltenen Wurzeln sind, aus jener hervorgeht, wenn man in jedem Koeffizienten \((f,1)\) durch \((f,k)\) ersetzt; ebenso \((f,g)\) durch \((f,kg)\) und allgemein \((f,p)\) durch \((f,kp)\). Auf diese Weise kann man also \(e\) Gleichungen \(z=0,\allowbreak z^{\prime}=0,\allowbreak z^{\prime\prime}=0\) usw. angeben, deren Wurzeln die in \((f,1)\), in \((f,g)\), \((f,gg)\) usw. enthaltenen Wurzeln sind, sobald die \(e\) Summen \((f,1),\allowbreak (f,g),\allowbreak (f,gg)\) usw. bekannt sind oder vielmehr, sobald \textit{eine} beliebige von ihnen gefunden ist, da sich nach Artikel 346 aus einer alle übrigen rational ableiten lassen. Damit ist zugleich die Funktion \(X\) in \(e\) Faktoren vom Grad \(f\) zerlegt; denn das Produkt aus den Funktionen \(z,\allowbreak z^{\prime},\allowbreak z^{\prime\prime}\) usw. ist offenbar \(=X\).

\textit{Beispiel.} Für \(n=19\) ist die Summe aller Wurzeln in der Periode \((6,1)\) \(=(6,1)=\alpha\); die Summe ihrer paarweisen Produkte ist \(=3+(6,1)+(6,4)=\beta\); ebenso
\SourceLeaf{433}
findet man für die Summe der Produkte zu je dreien \(=2+2(6,1)+(6,2)=\gamma\), für die Summe der Produkte zu je vieren \(=3+(6,1)+(6,4)=\delta\), für die Summe der Produkte zu je fünfen \(=(6,1)=\varepsilon\) und für das Produkt aller Wurzeln \(=1\). Daher umfasst die Gleichung \[z=x^6-\alpha x^5+\beta x^4-\gamma x^3+\delta xx-\varepsilon x+1=0\] sämtliche in \((6,1)\) enthaltenen Wurzeln. Setzt man nun in den Koeffizienten \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. für \((6,1),\allowbreak (6,2),\allowbreak (6,4)\) jeweils \((6,2),\allowbreak (6,4),\allowbreak (6,1)\) ein, so erhält man die Gleichung \(z^{\prime}=0\), welche die Wurzeln in \((6,2)\) umfasst; wendet man dieselbe Vertauschung hier nochmals an, so erhält man die Gleichung \(z^{\prime\prime}=0\), welche die Wurzeln in \((6,4)\) umfasst, und das Produkt \(zz^{\prime}z^{\prime\prime}\) ist \(=X\).

\Needspace{6\baselineskip}\Article{349}
Meist ist es bequemer, besonders wenn \(f\) eine große Zahl ist, die Koeffizienten \(\beta,\allowbreak \gamma\) usw. nach dem Newtonschen Satz aus den Potenzsummen der Wurzeln abzuleiten. Es ist nämlich unmittelbar klar, dass die Summe der Quadrate der in \((f,\lambda)\) enthaltenen Wurzeln \(=(f,2\lambda)\), die Summe ihrer Kuben \(=(f,3\lambda)\) usw. ist. Schreiben wir also der Kürze wegen für \((f,\lambda),\allowbreak (f,2\lambda),\allowbreak (f,3\lambda)\) usw. \(q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime}\) usw., so gilt \[\alpha=q,\quad 2\beta=\alpha q-q^{\prime},\quad 3\gamma=\beta q-\alpha q^{\prime}+q^{\prime\prime}\quad\text{usw.}\] Dabei sind die Produkte aus zwei Perioden nach Artikel 345 sofort in Summen von Perioden umzuwandeln. So werden in unserem Beispiel, wenn wir für \((6,1),\allowbreak (6,2),\allowbreak (6,4)\) jeweils \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) schreiben, die Größen \(q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime},\allowbreak q^{\prime\prime\prime},\allowbreak q^{\prime\prime\prime\prime},\allowbreak q^{\prime\prime\prime\prime\prime}\) jeweils \(=p,\allowbreak p^{\prime},\allowbreak p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\); daher \[\begin{aligned}
\alpha&=p,\quad2\beta=pp-p^{\prime}=6+2p+2p^{\prime\prime}\\
3\gamma&=(3+p+p^{\prime\prime})p-pp^{\prime}+p^{\prime}=6+6p+3p^{\prime}\\
4\delta&=(2+2p+p^{\prime})p-(3+p+p^{\prime\prime})p^{\prime}\\
&\qquad+pp^{\prime}-p^{\prime\prime}=12+4p+4p^{\prime\prime}\quad\mathrm{usw.}
\end{aligned}\] Es genügt übrigens, nur die Hälfte der Koeffizienten auf diese Weise zu berechnen. Denn es lässt sich ohne Schwierigkeit beweisen, dass die letzten in umgekehrter Reihenfolge entweder den ersten gleich sind, nämlich der letzte \(=1\), der vorletzte \(=\alpha\), der davor \(=\beta\) usw., oder aus diesen jeweils hervorgehen, wenn man für \((f,1),\allowbreak (f,g)\) usw. \((f,-1),\allowbreak (f,-g)\) usw. oder \((f,n-1)\), \((f,n-g)\) usw. einsetzt. Der erste Fall tritt ein, wenn \(f\) gerade ist, der zweite, wenn \(f\) ungerade ist; der letzte Koeffizient ist aber stets \(=1\). Dies beruht auf dem Satz in Artikel 79; doch halten wir uns der Kürze wegen bei diesem Gegenstand nicht auf.
\SourceLeaf{434}

\clearpage
\Needspace{6\baselineskip}\Article{350}
\textsc{Satz.} \textit{Es sei \(n-1\) das Produkt aus drei positiven ganzen Zahlen \(\alpha,\allowbreak \beta,\allowbreak \gamma\); die} \textit{Periode \((\beta\gamma,\lambda)\), die \(\beta\gamma\) Glieder hat, bestehe aus \(\beta\) kleineren Perioden mit \(\gamma\) Gliedern,} \textit{nämlich \((\gamma,\lambda).(\gamma,\lambda^{\prime}),\allowbreak (\gamma,\lambda^{\prime\prime})\) usw. Wir nehmen an, dass in einer Funktion von \(\beta\) Unbestimmten} \textit{von derselben Art wie in Artikel 347, nämlich in \(F=\varphi(t,u,v\ldots)\), für die Unbestimmten \(t,\allowbreak u,\allowbreak v\) usw.} \textit{jeweils die Summen \((\gamma,\lambda),\allowbreak (\gamma,\lambda^{\prime}),\allowbreak (\gamma,\lambda^{\prime\prime})\) usw. eingesetzt werden und ihr Wert nach den Regeln des} \textit{Artikels 345, IV, auf} \[\begin{aligned}
A+a(\gamma,1)+a^{\prime}(\gamma,g)&\ldots+a^\zeta(\gamma,g^{\alpha\beta-\alpha})\\
&\ldots+a^\theta(\gamma,g^{\alpha\beta-1})=W
\end{aligned}\] \textit{zurückgeführt wird. Dann behaupte ich: Ist \(F\) eine symmetrische Funktion, so haben die Perioden in \(W\), die in derselben Periode} \textit{mit \(\beta\gamma\) Gliedern enthalten sind, \textit{das heißt} allgemein solche wie \((\gamma,g^\mu)\) und \((\gamma,g^{\alpha\nu+\mu})\), wobei} \textit{\(\nu\) eine beliebige ganze Zahl bezeichnet, dieselben Koeffizienten.}

\textit{Beweis.} Da die Periode \((\beta\gamma,\lambda g^\alpha)\) mit \((\beta\gamma,\lambda)\) identisch ist, müssen die kleineren Perioden \((\gamma,\lambda g^\alpha),\allowbreak (\gamma,\lambda^{\prime}g^\alpha),\allowbreak (\gamma,\lambda^{\prime\prime}g^\alpha)\) usw., aus denen die erstere offenbar besteht, mit denen übereinstimmen, aus denen die letztere besteht, wenn auch in anderer Reihenfolge. Nimmt man also an, dass nach ihrem jeweiligen Einsetzen für \(t,\allowbreak u,\allowbreak v\) usw. \(F\) in \(W^{\prime}\) übergeht, so stimmt \(W^{\prime}\) mit \(W\) überein. Nach Artikel 347 gilt aber \[\begin{aligned}
W^{\prime}&=A+a(\gamma,g^\alpha)+a^{\prime}(\gamma,g^{\alpha+1})\\
&\qquad\ldots+a^\zeta(\gamma,g^{\alpha\beta})\ldots+a^\theta(\gamma,g^{\alpha\beta+\alpha-1})\\
&=A+a(\gamma,g^\alpha)+a^{\prime}(\gamma,g^{\alpha+1})\\
&\qquad\ldots+a^\zeta(\gamma,1)\ldots+a^\theta(\gamma,g^{\alpha-1})
\end{aligned}\] Da dieser Ausdruck mit \(W\) übereinstimmen muss, muss der erste, zweite, dritte usw. Koeffizient in \(W\) (von \(a\) an gerechnet) jeweils mit dem Koeffizienten an der entsprechenden Stelle aus \(\alpha+1,\allowbreak \alpha+2,\allowbreak \alpha+3\) usw. übereinstimmen. Daraus folgt ohne Mühe, dass allgemein die Koeffizienten der Perioden \((\gamma,g^\mu),\allowbreak (\gamma,g^{\alpha+\mu}),\allowbreak (\gamma,g^{2\alpha+\mu})\ldots(\gamma,g^{\nu\alpha+\mu})\), die an den Stellen \(\mu+1,\allowbreak \alpha+\mu+1,\allowbreak 2\alpha+\mu+1\ldots\nu\alpha+\mu+1\) stehen, einander gleich sein müssen. \textit{Q. E. D.}

Daraus ist klar, dass sich \(W\) auf die Form \[A+a(\beta\gamma,1)+a^{\prime}(\beta\gamma,g)\ldots+a^\varepsilon(\beta\gamma,g^{\alpha-1})\] bringen lässt, wobei alle Koeffizienten \(A,\allowbreak a\) usw. ganze Zahlen sind, wenn alle festen Koeffizienten in \(F\) ganze Zahlen sind. Ferner sieht man leicht: Setzt man danach für die Unbestimmten in \(F\) die \(\beta\) Perioden mit \(\gamma\) Gliedern ein, die in einer anderen Periode mit \(\beta\gamma\) Gliedern, nämlich in \((\beta\gamma,\lambda k)\), enthalten sind und offenbar \((\gamma,\lambda k),\allowbreak (\gamma,\lambda^{\prime}k),\allowbreak (\gamma,\lambda^{\prime\prime}k)\) usw. sind, so ist der daraus hervorgehende Wert \(A+a(\beta\gamma,k)+a^{\prime}(\beta\gamma,gk)\ldots+a^\varepsilon(\beta\gamma,g^{\alpha-1}k)\).
\SourceLeaf{435}

Übrigens ist klar, dass sich der Satz auch auf den Fall erstreckt, in dem \(\alpha=1\) oder \(\varbeta\gamma=n-1\) gilt; hier sind nämlich \textit{alle} Koeffizienten in \(W\) gleich, sodass sich \(W\) auf die Form \(A+a(\varbeta\gamma,1)\) zurückführt.

\clearpage
%% ---- begin sections/seventh_section_351_352.tex (inlined; the line after its last line continues the line that input it)
\Needspace{6\baselineskip}\Article{351}
Behalten wir also sämtliche Bezeichnungen des vorigen Artikels bei, so ist klar, dass sich jeder Koeffizient der Gleichung, deren Wurzeln die \(\varbeta\) Summen \((\gamma,\lambda),\allowbreak (\gamma,\lambda^{\prime}),\allowbreak (\gamma,\lambda^{\prime\prime})\) usw. sind, auf eine Form wie \[A+a(\varbeta\gamma,1)+a^{\prime}(\varbeta\gamma,g)\ldots+a^\varepsilon(\varbeta\gamma,g^{\alpha-1})\] zurückführen lässt und alle Zahlen \(A,\allowbreak a\) usw. ganze Zahlen sind. Die Gleichung, deren Wurzeln die \(\varbeta\) Perioden mit \(\gamma\) Gliedern sind, die in einer anderen Periode \((\varbeta\gamma,k\lambda)\) enthalten sind, geht aus jener hervor, wenn man überall in den Koeffizienten jede beliebige Periode \((\varbeta\gamma,\mu)\) durch \((\varbeta\gamma,k\mu)\) ersetzt. Ist also \(\alpha=1\), so werden sämtliche \(\varbeta\) Perioden mit \(\gamma\) Gliedern durch eine Gleichung vom Grad \(\varbeta\) bestimmt, deren einzelne Koeffizienten sich auf die Form \(A+a(\varbeta\gamma,1)\) bringen lassen \textit{und daher bekannte Größen sind}, da \((\varbeta\gamma,1)=(n-1,1)=-1\) gilt. Ist dagegen \(\alpha>1\), so sind die Koeffizienten der Gleichung, deren Wurzeln sämtliche Perioden mit \(\gamma\) Gliedern sind, die in einer gegebenen Periode mit \(\varbeta\gamma\) Gliedern enthalten sind, bekannte Größen, sobald die Zahlenwerte aller \(\alpha\) Perioden mit \(\varbeta\gamma\) Gliedern bekannt sind. — Übrigens lässt sich die Berechnung der Koeffizienten dieser Gleichungen oft bequemer ausführen, besonders wenn \(\varbeta\) nicht sehr klein ist, indem man zuerst die Potenzsummen der Wurzeln ermittelt und daraus nach dem Newtonschen Satz die Koeffizienten ableitet, ebenso wie oben in Artikel 349.

\textit{Beispiel I.} Gesucht ist für \(n=19\) die Gleichung, deren Wurzeln die Summen \((6,1),\allowbreak (6,2),\allowbreak (6,4)\) sind. Bezeichnen wir diese Wurzeln jeweils mit \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) und die gesuchte Gleichung mit \[x^3-Axx+Bx-C=0\] so folgt \[A=p+p^{\prime}+p^{\prime\prime},\quad B=pp^{\prime}+pp^{\prime\prime}+p^{\prime}p^{\prime\prime},\quad C=pp^{\prime}p^{\prime\prime}\] Daher ist \[A=(18,1)=-1\] Ferner gilt
\SourceLeaf{436}
\[\begin{gathered}
pp^{\prime}=p+2p^{\prime}+3p^{\prime\prime},\quad pp^{\prime\prime}=2p+3p^{\prime}+p^{\prime\prime},\\
p^{\prime}p^{\prime\prime}=3p+p^{\prime}+2p^{\prime\prime}
\end{gathered}\] und damit \[B=6(p+p^{\prime}+p^{\prime\prime})=6(18,1)=-6\] Schließlich erhält man \[\begin{aligned}
C=(p+2p^{\prime}+3p^{\prime\prime})p^{\prime\prime}&=3(6,0)+11(p+p^{\prime}+p^{\prime\prime})\\
&=18-11=7
\end{aligned}\] Daher lautet die gesuchte Gleichung \[x^3+xx-6x-7=0\] Nach der anderen Methode haben wir \[p+p^{\prime}+p^{\prime\prime}=-1\] \[\begin{gathered}
pp=6+2p+p^{\prime}+2p^{\prime\prime},\quad p^{\prime}p^{\prime}=6+2p^{\prime}+p^{\prime\prime}+2p,\\
p^{\prime\prime}p^{\prime\prime}=6+2p^{\prime\prime}+p+2p^{\prime}
\end{gathered}\] und somit \[pp+p^{\prime}p^{\prime}+p^{\prime\prime}p^{\prime\prime}=18+5(p+p^{\prime}+p^{\prime\prime})=13\] sowie ebenso \[p^3+p^{\prime3}+p^{\prime\prime3}=36+34(p+p^{\prime}+p^{\prime\prime})=2\] Daraus wird nach dem Newtonschen Satz dieselbe Gleichung wie zuvor abgeleitet.

II. Gesucht ist für \(n=19\) die Gleichung, deren Wurzeln die Summen \((2,1),\allowbreak (2,7),\allowbreak (2,8)\) sind. Bezeichnet man diese jeweils mit \(q,\allowbreak q^{\prime},\allowbreak q^{\prime\prime}\), so findet man \[\begin{gathered}
q+q^{\prime}+q^{\prime\prime}=(6,1),\\
qq^{\prime}+qq^{\prime\prime}+q^{\prime}q^{\prime\prime}=(6,1)+(6,4),\quad qq^{\prime}q^{\prime\prime}=2+(6,2)
\end{gathered}\] Mit den Bezeichnungen des vorigen Beispiels ist daher die gesuchte Gleichung \[x^3-pxx+(p+p^{\prime\prime})x-2-p^{\prime}=0\] Die Gleichung, deren Wurzeln die Summen \((2,2),\allowbreak (2,3),\allowbreak (2,5)\) sind, die in \((6,2)\) enthalten sind, geht aus der vorhergehenden hervor, wenn man für \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) jeweils \(p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p\) einsetzt; führt man dieselbe Substitution nochmals aus, so entsteht die Gleichung, deren Wurzeln die Summen \((2,4),\allowbreak (2,6)\). \((2,9)\) sind, die in \((6,4)\) enthalten sind.

\Needspace{9\baselineskip}\begin{center}\textit{Auf den vorhergehenden Untersuchungen beruht die Lösung der Gleichung \(X=0\).}\end{center}

\Needspace{6\baselineskip}\Article{352}
Die vorstehenden Sätze mit den angefügten Folgerungen enthalten die Hauptpunkte der gesamten Theorie, und das Verfahren zur Bestimmung der Werte der Wurzeln \(\Omega\) kann nun kurz angegeben werden.
\SourceLeaf{437}

Zuerst wähle man eine Zahl \(g\), die für den Modul \(n\) eine primitive Wurzel ist, und ermittle die kleinsten Reste der Potenzen von \(g\) bis \(g^{n-2}\) nach dem Modul \(n\). Man zerlege \(n-1\) in Faktoren, und zwar in Primfaktoren, wenn man das Problem auf Gleichungen möglichst niedrigen Grades zurückführen will. Diese seien in völlig beliebiger Reihenfolge \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\ldots\zeta\), und man setze \[\frac{n-1}{\alpha}=\varbeta\gamma\ldots\zeta=a,\qquad\frac{n-1}{\alpha\varbeta}=\gamma\ldots\zeta=b,\quad\text{usw.}\] Man teile sämtliche Wurzeln \(\Omega\) in \(\alpha\) Perioden mit \(a\) Gliedern ein; jede einzelne von diesen wiederum in \(\varbeta\) Perioden mit \(b\) Gliedern, jede einzelne von diesen erneut in \(\gamma\) Perioden usw. Nach dem vorigen Artikel suche man die Gleichung vom Grad \(\alpha\), \((A)\), deren Wurzeln jene \(\alpha\) Summen mit \(a\) Gliedern sind; ihre Werte werden also durch Lösung dieser Gleichung bekannt.

Hier entsteht aber eine Schwierigkeit, da ungewiss erscheint, welcher Wurzel der Gleichung \((A)\) die einzelnen Summen gleichzusetzen sind, nämlich welche Wurzel mit \((a,1)\), welche mit \((a,g)\) usw. bezeichnet werden soll. Dies lässt sich folgendermaßen beheben. Mit \((a,1)\) kann man eine beliebige Wurzel der Gleichung \((A)\) bezeichnen. Denn jede Wurzel dieser Gleichung ist eine Summe aus \(a\) Wurzeln von \(\Omega\), und es ist völlig beliebig, welche Wurzel aus \(\Omega\) mit \([1]\) bezeichnet wird. Daher dürfen wir offenbar annehmen, dass irgendeine der Wurzeln, aus denen eine beliebige gegebene Wurzel der Gleichung \((A)\) besteht, durch \([1]\) dargestellt wird; dann wird jene Wurzel der Gleichung \((A)\) zu \((a,1)\). Die Wurzel \([1]\) ist dadurch aber noch nicht vollständig bestimmt; es bleibt weiterhin völlig beliebig oder unbestimmt, welche der Wurzeln, die \((a,1)\) bilden, wir für \([1]\) nehmen wollen. Sobald aber \((a,1)\) bestimmt ist, lassen sich daraus auch alle übrigen Summen mit \(a\) Gliedern rational ableiten (Artikel 346). Daraus geht zugleich hervor, dass man durch Lösung dieser Gleichung nur eine einzige Wurzel zu ermitteln braucht. — Für diesen Zweck kann auch das folgende, weniger direkte Verfahren verwendet werden. Man wähle für \([1]\) eine bestimmte Wurzel, \textit{das heißt}, man setze \([1]=\cos\frac{kP}{n}+i\sin\frac{kP}{n}\), wobei man die ganze Zahl \(k\) beliebig, jedoch so wählt, dass sie durch \(n\) nicht teilbar ist. Dann bezeichnen auch \([2],\allowbreak [3]\) usw. bestimmte Wurzeln und daher auch die Summen \((a,1),\allowbreak (a,g)\) usw. bestimmte Größen. Berechnet man diese mit leichter Feder aus Sinustafeln, nämlich so genau, dass sich entscheiden lässt, welche größer und welche kleiner sind, so kann kein Zweifel bleiben, durch welche Bezeichnungen die einzelnen Wurzeln der Gleichung \((A)\) zu unterscheiden sind.

Sind auf diese Weise sämtliche \(\alpha\) Summen mit \(a\) Gliedern gefunden, so suche man nach dem vorigen Artikel die Gleichung \((B)\) vom Grad \(\varbeta\), deren Wurzeln die \(\varbeta\) Summen mit \(b\) Gliedern sind, die in \((a,1)\) enthalten sind; sämtliche Koeffizienten dieser Gleichung sind bekannte
\SourceLeaf{438}
Größen. Da noch beliebig ist, welche der \(a=\varbeta b\) Wurzeln unter \((a,1)\) mit \([1]\) bezeichnet wird, kann eine beliebige gegebene Wurzel der Gleichung \((B)\) durch \((b,1)\) ausgedrückt werden, weil man offenbar annehmen darf, dass eine der \(b\) Wurzeln, aus denen sie besteht, mit \([1]\) bezeichnet wird. Man suche also durch Lösung der Gleichung \((B)\) eine beliebige Wurzel, setze sie \(=(b,1)\) und leite daraus nach Artikel 346 alle übrigen Summen mit \(b\) Gliedern ab. Dadurch erhalten wir zugleich eine Probe für die Rechnung, da diejenigen Summen mit \(b\) Gliedern, die zu denselben Perioden mit \(a\) Gliedern gehören, stets bekannte Summen ergeben müssen. — In einigen Fällen kann es ebenso einfach sein, \(\alpha-1\) weitere Gleichungen vom Grad \(\varbeta\) zu ermitteln, deren Wurzeln jeweils die einzelnen \(\varbeta\) Summen mit \(b\) Gliedern sind, die in den übrigen Perioden mit \(a\) Gliedern, \((a,g),\allowbreak (a,gg)\) usw., enthalten sind, und \textit{alle} Wurzeln sowohl dieser Gleichungen als auch der Gleichung \(B\) durch Lösung zu bestimmen. Dann muss man aber ebenso wie oben mithilfe einer Sinustafel entscheiden, welchen Perioden mit \(b\) Gliedern die einzelnen so erhaltenen Wurzeln gleichzusetzen sind. Für diese Entscheidung können auch verschiedene andere Kunstgriffe verwendet werden, die hier nicht vollständig erläutert werden können; einen für den Fall \(\varbeta=2\), der besonders nützlich ist und sich durch Beispiele kürzer als durch Regeln erläutern lässt, wird man jedoch in den folgenden Beispielen kennenlernen.

Sind auf diese Weise die Werte aller \(\alpha\varbeta\) Summen mit \(b\) Gliedern gefunden, so können daraus auf ganz ähnliche Weise durch Gleichungen vom Grad \(\gamma\) sämtliche \(\alpha\varbeta\gamma\) Summen mit \(c\) Gliedern bestimmt werden. Man muss nämlich \textit{entweder eine} Gleichung vom Grad \(\gamma\), deren Wurzeln die \(\gamma\) Summen mit \(c\) Gliedern sind, die unter \((b,1)\) enthalten sind, nach Artikel 350 ermitteln, durch ihre Lösung eine beliebige Wurzel finden und \(=(c,1)\) setzen und schließlich daraus nach Artikel 346 alle übrigen gleichartigen Summen ableiten; \textit{oder} ebenso insgesamt \(\alpha\varbeta\) Gleichungen vom Grad \(\gamma\) aufstellen, deren Wurzeln jeweils die \(\gamma\) Summen mit \(c\) Gliedern in den einzelnen Perioden mit \(b\) Gliedern sind, die Werte sämtlicher Wurzeln aller dieser Gleichungen durch Lösung bestimmen und schließlich ihre Reihenfolge ebenso wie oben mithilfe einer Sinustafel oder für \(\gamma=2\) durch den unten in den Beispielen zu zeigenden Kunstgriff festlegen.

Fährt man auf diese Weise fort, so erhält man offenbar schließlich sämtliche \(\frac{n-1}{\zeta}\) Summen mit \(\zeta\) Gliedern. Stellt man daher nach Artikel 348 die Gleichung vom Grad \(\zeta\) auf, deren Wurzeln die \(\zeta\) Wurzeln aus \(\Omega\) sind, die in \((\zeta,1)\) enthalten sind, so sind ihre Koeffizienten sämtlich bekannte Größen. Findet man durch Lösung eine beliebige Wurzel dieser Gleichung, so darf man diese \(=[1]\) setzen, und alle übrigen Wurzeln \(\Omega\) werden durch deren Potenzen
\SourceLeaf{439}
erhalten. Wenn man will, können auch alle Wurzeln jener Gleichung durch Lösung ermittelt werden und außerdem durch Lösung von \(\frac{n-1}{\zeta}-1\) weiteren Gleichungen vom Grad \(\zeta\), die jeweils alle \(\zeta\) Wurzeln in den einzelnen übrigen Perioden mit \(\zeta\) Gliedern darstellen, alle übrigen Wurzeln \(\Omega\) gefunden werden.

Übrigens ist klar, dass, sobald die erste Gleichung \((A)\) gelöst ist oder die Werte aller \(\alpha\) Summen mit \(a\) Gliedern bekannt sind, nach Artikel 348 unmittelbar auch die Zerlegung der Funktion \(X\) in \(\alpha\) Faktoren vom Grad \(a\) gegeben ist. Ferner wird nach Lösung der Gleichung \((B)\) oder nachdem die Werte aller \(\alpha\beta\) Summen mit \(b\) Gliedern gefunden sind, jeder jener Faktoren wiederum in \(\beta\) oder \(X\) in \(\alpha\beta\) Faktoren vom Grad \(b\) zerlegt usw.

\clearpage
%% ---- begin sections/seventh_section_353_354.tex (inlined; the line after its last line continues the line that input it)
\Needspace{6\baselineskip}\Article{353}
\textit{Erstes Beispiel für \(n=19\).} Da hier \(n-1=3.3.2\) gilt, ist die Bestimmung der Wurzeln \(\Omega\) auf die Lösung zweier kubischer Gleichungen und einer quadratischen Gleichung zurückzuführen. Dieses Beispiel wird umso leichter verständlich sein, als die nötigen Operationen größtenteils schon im Vorhergehenden enthalten sind. Wählt man für die primitive Wurzel \(g\) die Zahl 2, so ergeben sich die folgenden kleinsten Reste ihrer Potenzen (die Exponenten der Potenzen stehen in der ersten Zeile über den Resten): {\small\setlength{\arraycolsep}{2pt}\[\begin{array}{rrrrrrrrrrrrrrrrrr}0.&1.&2.&3.&4.&5.&6.&7.&8.&9.&10.&11.&12.&13.&14.&15.&16.&17\\1.&2.&4.&8.&16.&13.&7.&14.&9.&18.&17.&15.&11.&3.&6.&12.&5.&10\end{array}\]}

Hieraus lässt sich nach den Artikeln 344 und 345 leicht die folgende Einteilung sämtlicher Wurzeln \(\Omega\) in drei Perioden mit je sechs Gliedern und jeder einzelnen von diesen in drei Perioden mit je zwei Gliedern ableiten: \[\Omega=(18,1)\left\{\begin{array}{l}(6,1)\left\{\begin{array}{ll}(2,1)\ldots&[1],[18]\\2,8)\ldots&[8],[11]\\(2,7)\ldots&[7],[12]\end{array}\right.\\[8pt](6,2)\left\{\begin{array}{ll}(2,2)\ldots&[2],[17]\\(2,16)\ldots&[3],[16]\\(2,14)\ldots&[5],[14]\end{array}\right.\\[8pt](6,4)\left\{\begin{array}{ll}(2,4)\ldots&[4],[15]\\(2,13)\ldots&[6],[13]\\(2,9)\ldots&[9],[10]\end{array}\right.\end{array}\right.\]

Die Gleichung \((A)\), deren Wurzeln die Summen \((6,1),\allowbreak (6,2),\allowbreak (6,4)\) sind, ergibt sich als \(x^3+xx-6x-7=0\); eine ihrer Wurzeln findet man gleich \(-1{,}2218761623\). Bezeichnen wir diese mit \((6,1)\), so wird
\SourceLeaf{440}
\[\begin{aligned}(6,2)&=4-(6,1)^2=2{,}5070186441\\(6,4)&=-5-(6,1)+(6,1)^2=-2.2851424818\end{aligned}\] Damit ist \(X\) in drei Faktoren vom Grad 6 zerlegt, wenn diese Werte in Artikel 348 eingesetzt werden.

Die Gleichung \((B)\), deren Wurzeln die Summen \((2,1),\allowbreak (2.7),\allowbreak (2,8)\) sind, lautet \[x^3-(6,1)xx+((6,1)+(6,4))x-2-(6,2)=0\] oder \[x^3+1{,}2218761623xx-3{,}5070186441x-4{,}5070186441=0\] Eine ihrer Wurzeln findet man gleich \(-1{,}3545631433\), die wir mit \((2,1)\) bezeichnen werden. Nach dem Verfahren von Artikel 346 erhält man aber die folgenden Gleichungen, in denen der Kürze wegen \(q\) für \((2,1)\) geschrieben wird: \[\begin{aligned}
(2,2)&=qq-2,\quad (2,3)=q^3-3q,\\
(2,4)&=q^4-4qq+2,\quad (2,5)=q^5-5q^3+5q\\
(2,6)&=q^6-6q^4+9qq-2,\\
(2,7)&=q^7-7q^5+14q^3-7q\\
(2,8)&=q^8-8q^6+20q^4-16qq+2,\\
(2,9)&=q^9-9q^7+27q^5-30q^3+9q
\end{aligned}\]

Bequemer als nach den Regeln von Artikel 346 lassen sich diese Gleichungen im vorliegenden Fall durch die folgenden Überlegungen aufstellen. Setzt man \[[1]=\cos\frac{kP}{19}+i\sin\frac{kP}{19}\] so folgt \[\begin{aligned}
\relax[18]&=\cos\frac{18kP}{19}+i\sin\frac{18kP}{19}\\
&=\cos\frac{kP}{19}-i\sin\frac{kP}{19},
\end{aligned}\] und daher \((2,1)=2\cos\frac{kP}{19}\), sowie allgemein \[[\lambda]=\cos\frac{\lambda kP}{19}+i\sin\frac{\lambda kP}{19},\] und daher \((2,\lambda)=[\lambda]+[18\lambda]=[\lambda]+[-\lambda]=2\cos\frac{\lambda kP}{19}\) Ist also \(\frac12q=\cos\omega\), so gilt \((2,2)=2\cos2\omega,\allowbreak (2,3)=2\cos3\omega\) usw.; daraus erhält man nach den bekannten Gleichungen für die Kosinuswerte vielfacher Winkel dieselben Formeln wie oben. — Aus diesen Formeln ergeben sich nun die folgenden Zahlenwerte: \[\begin{array}{r|r}(2,2)=-0{,}1651586909&(2,6)=0{,}4909709743\\(2,3)=1{,}5782810188&(2,7)=-1{,}7589475024\\(2,4)=-1{,}9727226068&(2,8)=1{,}8916344834\\(2,5)=1{,}0938963162&(2,9)=-0{,}8033908493\end{array}\]
\SourceLeaf{441}

Die Werte von \((2,7),\allowbreak (2,8)\) können auch aus der Gleichung \((B)\) gewonnen werden, deren beide übrigen Wurzeln sie sind. Der Zweifel, welche dieser Wurzeln \((2,7)\) und welche \((2,8)\) ist, lässt sich entweder durch eine Näherungsrechnung nach den vorstehenden Formeln oder durch Sinustafeln beheben. Schon ein flüchtiger Blick in diese zeigt, dass \((2,1)=2\cos\omega\) gilt, wenn man \(\omega=\frac7{19}P\) setzt; daraus muss \[(2,7)=2\cos\frac{49}{19}P=2\cos\frac8{19}P,\] und \((2,8)=2\cos\frac{56}{19}P=2\cos\frac1{19}P\) folgen. Ebenso lassen sich die Summen \((2,2),\allowbreak (2,3),\allowbreak (2,5)\) auch durch die Gleichung \[x^3-(6,2)xx+((6,1)+(6,2))x-2-(6,4)=0\] finden, deren Wurzeln sie sind; die Ungewissheit, welche Wurzeln jeweils jenen Summen gleichzusetzen sind, wird auf genau dieselbe Weise wie zuvor beseitigt. Ebenso können auch die Summen \((2,4),\allowbreak (2,6),\allowbreak (2,9)\) durch die Gleichung \[x^3-(6,4)xx+((6,2)+(6,4))x-2-(6,1)=0\] ermittelt werden.

Schließlich sind \([1]\) und \([18]\) die Wurzeln der Gleichung \(xx-(2,1)x+1=0\), von denen die eine \(=\frac12(2,1)+i\surd(1-\frac14(2,1)^2)=\frac12(2,1)+i\surd(\frac12-\frac14(2,2))\), die andere \(=\frac12(2,1)-i\surd(\frac12-\frac14(2,2))\) ist; daraus ergeben sich die Zahlenwerte \(=-0{,}6772815716\pm0{,}7357239107i\). Die sechzehn übrigen Wurzeln können entweder durch Entwicklung der Potenzen einer beliebigen dieser beiden Wurzeln oder durch Lösung von acht anderen ähnlichen Gleichungen abgeleitet werden. Bei dem letzteren Verfahren muss man entweder durch Sinustafeln oder durch den im folgenden Beispiel zu erläuternden Kunstgriff entscheiden, bei welcher Wurzel der imaginäre Teil das positive und bei welcher das negative Vorzeichen erhalten soll. So wurden die folgenden Werte gefunden, wobei das obere Zeichen zur ersten und das untere zur zweiten Wurzel gehören soll: \[\begin{aligned}\relax[1]\text{ und }[18]&=-0{,}6772815716\pm0{,}7357239107i\\\relax[2]\text{ und }[17]&=-0{,}0825793455\mp0{,}9965844930i\\\relax[3]\text{ und }[16]&=0{,}7891405094\pm0{,}6142127127i\\\relax[4]\text{ und }[15]&=-0{,}9863613034\pm0{,}1645945903i\\\relax[5]\text{ und }[14]&=0{,}5469481581\mp0{,}8371664783i\\\relax[6]\text{ und }[13]&=0{,}2454854871\pm0{,}9694002659i\\\relax[7]\text{ und }[12]&=-0{,}8794737512\mp0{,}4759473930i\\\relax[8]\text{ und }[11]&=0{,}9458172417\mp0{,}3246994692i\\\relax[9]\text{ und }[10]&=-0.4016954247\pm0{,}9157733267i\end{aligned}\]

\SourceLeaf{442}

\Needspace{6\baselineskip}\Article{354}
\textit{Zweites Beispiel für \(n=17\).} Hier gilt \(n-1=2.2.2.2\), weshalb die Berechnung der Wurzeln \(\Omega\) auf vier quadratische Gleichungen zurückzuführen ist. Als primitive Wurzel wählen wir hier die Zahl 3, deren Potenzen die folgenden kleinsten Reste nach dem Modul 17 liefern: {\small\setlength{\arraycolsep}{2pt}\[\begin{array}{rrrrrrrrrrrrrrrr}0.&1.&2.&3.&4.&5.&6.&7.&8.&9.&10.&11.&12.&13.&14.&15\\1.&3.&9.&10.&13.&5.&15.&11.&16.&14.&8.&7.&4.&12.&2.&6\end{array}\]}

Hieraus ergeben sich die folgenden Einteilungen der Menge \(\Omega\) in zwei Perioden mit je acht, vier mit je vier und acht mit je zwei Gliedern: {\small\setlength{\arraycolsep}{2pt}\[\Omega=(16,1)\left\{\begin{array}{l}(8,1)\left\{\begin{array}{l}(4,1)\left\{\begin{array}{ll}(2,1)\ldots&[1],[16]\\(2,13)\ldots&[4],[13]\end{array}\right.\\[4pt](4,9)\left\{\begin{array}{ll}(2,9)\ldots&[8],[9]\\(2,15)\ldots&[2],[15]\end{array}\right.\end{array}\right.\\[8pt](8,3)\left\{\begin{array}{l}(4,3)\left\{\begin{array}{ll}(2,3)\ldots&[3],[14]\\(2,5)\ldots&[5],[12]\end{array}\right.\\[4pt](4.10)\left\{\begin{array}{ll}(2,10)\ldots&[7],[10]\\(2,11)\ldots&[6],[11]\end{array}\right.\end{array}\right.\end{array}\right.\]}

Die Gleichung \((A)\), deren Wurzeln die Summen \((8,1),\allowbreak (8,3)\) sind, ergibt sich nach den Regeln von Artikel 351 als \(xx+x-4=0\). Ihre Wurzeln berechnet man zu \(-\frac12+\frac12\surd 17=1{,}5615528128\) und \(-\frac12-\frac12\surd 17=-2{,}5615528128\). Die erste setzen wir \(=(8,1)\), weshalb die zweite notwendig \(=(8,3)\) zu setzen ist.

Ferner ergibt sich die Gleichung, deren Wurzeln die Summen \((4,1)\) und \((4,9)\) sind, als \((B):xx-(8,1)x-1=0\). Ihre Wurzeln sind \(\frac12(8,1)\pm\frac12\surd(4+(8,1)^2)=\frac12(8,1)\pm\frac12\surd(12+3(8,1)+4(8,3))\). Diejenige, bei der die Wurzelgröße das positive Vorzeichen erhält und deren Zahlenwert \(2{,}0494811777\) ist, setzen wir \(=(4,1)\); dann muss die andere, bei der die Wurzelgröße negativ genommen wird und deren Wert \(-0{,}4879283649\) ist, mit \((4,9)\) bezeichnet werden. Die übrigen Summen mit vier Gliedern, nämlich \((4,3)\) und \((4,10)\), können jedoch auf zwei Arten bestimmt werden. \textit{Erstens} durch das Verfahren von Artikel 346, das die folgenden Formeln liefert, in denen zur Abkürzung für \((4,1)\) der Buchstabe \(p\) geschrieben wird: \[\begin{aligned}(4,3)&=-\frac32+3p-\frac12p^3=0{,}3441507314\\(4,10)&=\frac32+2p-pp-\frac12p^3=-2{,}9057035442\end{aligned}\]
\SourceLeaf{443}

Dasselbe Verfahren liefert auch die Formel \((4,9)=-1-6p+pp+p^3\), aus der sich derselbe Wert ergibt, den wir zuvor angegeben haben. \textit{Zweitens} lassen sich die Summen \((4,3)\), \((4,10)\) auch durch Lösung der Gleichung bestimmen, deren Wurzeln sie sind. Diese Gleichung lautet \(xx-(8,3)x-1=0\), weshalb ihre Wurzeln \(\frac12(8,3)\pm\frac12\surd(4+(8,3)^2)\) oder \(\frac12(8,3)+\frac12\surd(12+4(8,1)+3(8,3))\) und \(\frac12(8,3)-\frac12\surd(12+4(8,1)+3(8,3))\) sind. Der Zweifel, \textit{welche} Wurzel mit \((4,3)\) und welche mit \((4,10)\) bezeichnet werden muss, wird durch den folgenden Kunstgriff beseitigt, den wir in Artikel 352 erwähnt haben. Man entwickle das Produkt aus \((4,1)-(4,9)\) und \((4,3)-(4,10)\); dabei ergibt sich \(2(8,1)-2(8,3)\)\HistoricalNote{*)}{Das eigentliche Wesen dieses Kunstgriffs besteht darin, dass man a priori vorhersehen konnte, dass das entwickelte Produkt keine Summen mit vier Gliedern enthalten würde, sondern sich allein durch Summen mit acht Gliedern darstellen ließe. Den Grund dafür, der hier der Kürze wegen übergangen werden muss, werden mit dem Gegenstand Vertraute sehr leicht erkennen.} Der Wert dieses Ausdrucks ist nun offenbar positiv, nämlich \(=+2\surd 17\), und auch der erste Faktor des Produkts, \((4,1)-(4,9)\), ist positiv, nämlich \(=+\surd(12+3(8,1)+4(8,3))\). Daher muss notwendig auch der andere Faktor \((4,3)-(4,10)\) positiv sein, und folglich ist \((4,3)\) der \textit{ersten} Wurzel, bei der das positive Vorzeichen vor der Wurzelgröße steht, und \((4,10)\) der zweiten gleichzusetzen. Hieraus ergeben sich dieselben Zahlenwerte wie oben.

Nachdem sämtliche Summen mit vier Gliedern gefunden sind, gehen wir zu den Summen mit zwei Gliedern über. Die Gleichung \((C)\), deren Wurzeln \((2,1),\allowbreak (2,13)\) sind, die in \((4,1)\) enthalten sind, ergibt sich als \(xx-(4,1)x+(4,3)=0\). Ihre Wurzeln sind \(\frac12(4,1)\pm\frac12\surd(-4(4,3)+(4,1)^2)\) oder \(\frac12(4,1)\pm\frac12\surd(4+(4,9)-2(4,3))\). Diejenige, bei der die Wurzelgröße positiv genommen wird und deren Wert sich als \(=1{,}8649444588\) ergibt, setzen wir \(=(2,1)\); dann wird \((2,13)\) der anderen gleich, deren Wert \(=0{,}1845367189\) ist. Will man die übrigen Summen mit zwei Gliedern nach dem Verfahren von Artikel 346 bestimmen, so können für \((2,2),\allowbreak (2,3),\allowbreak (2,4),\allowbreak (2,5),\allowbreak (2,6),\allowbreak (2,7),\allowbreak (2,8)\) dieselben Formeln verwendet werden, die wir im vorigen Beispiel für die ebenso bezeichneten Größen angegeben haben, nämlich \((2,2)\), (oder \((2,15)\)), \(=(2,1)^2-2\) usw. Will man sie dagegen lieber paarweise durch Lösung einer quadratischen Gleichung berechnen, so findet man für \((2,9),\allowbreak (2,15)\) die Gleichung \(xx-(4,9)x+(4,10)=0\), deren Wurzeln \(\frac12(4,9)\pm\frac12\surd(4+(4,1)-2(4,10))\) sind. Wie hier über das doppelte Vorzeichen zu entscheiden ist, lässt sich auf dieselbe Weise wie oben bestimmen. Entwickelt man nämlich das Produkt aus \((2,1)-(2,13)\) und \((2,9)-(2,15)\), so erhält man \(-(4,1)+(4,9)-(4,3)+(4,10)\). Da dies offenbar negativ, der Faktor \((2,1)-(2,13)\) aber positiv ist, muss notwendig \((2,9)-(2,15)\)
\SourceLeaf{444}
negativ sein; daher ist in dem zuvor angegebenen Ausdruck für \((2,15)\) das obere, positive und für \((2,9)\) das untere, negative Vorzeichen zu wählen. Daraus berechnet man \((2,9)=-1{,}9659461994\), \((2,15)=1{,}4780178344\). — Da ebenso aus der Entwicklung des Produkts aus \((2,1)-(2,13)\) und \((2,3)-(2,5)\) der Ausdruck \((4,9)-(4,10)\) und damit eine positive Größe hervorgeht, schließen wir, dass der Faktor \((2,3)-(2,5)\) positiv ist. Eine ähnliche Rechnung wie zuvor liefert dann \[\begin{aligned}(2,3)&=\tfrac12(4,3)+\tfrac12\surd(4+(4,10)-2(4,9))\\&=0{,}8914767116\\(2,5)&=\tfrac12(4,3)-\tfrac12\surd(4+(4,10)-2(4,9))\\&=-0{,}5473259801\end{aligned}\]

Schließlich erhält man durch ganz entsprechende Operationen \[\begin{aligned}(2,10)&=\tfrac12(4,10)-\tfrac12\surd(4+(4,3)-2(4,1))\\&=-1{,}7004342715\\(2,11)&=\tfrac12(4,10)+\tfrac12\surd(4+(4,3)-2(4,1))\\&=-1{,}2052692728\end{aligned}\]

Es bleibt, zu den Wurzeln \(\Omega\) selbst herabzusteigen. Die Gleichung \((D)\), deren Wurzeln \([1]\) und \([16]\) sind, lautet \(xx-(2,1)x+1=0\), woraus sich die Wurzeln \(\frac12(2,1)\pm\frac12\surd((2,1)^2-4)\) oder vielmehr \(\frac12(2,1)\pm i\surd(4-(2,1)^2)\) oder \(\frac12(2,1)\pm\frac12i\surd(2-(2,15))\) ergeben. Für \([1]\) wählen wir das obere, für \([16]\) das untere Vorzeichen. Die vierzehn übrigen Wurzeln erhält man entweder durch die Potenzen von \([1]\) oder durch Lösung von sieben quadratischen Gleichungen, von denen jede zwei Wurzeln liefert; dabei lässt sich die Ungewissheit über die Vorzeichen der Wurzelgrößen durch denselben Kunstgriff wie zuvor beseitigen. So sind \([4]\) und \([13]\) die Wurzeln der Gleichung \(xx-(2,13)x+1=0\) und daher \(\frac12(2,13)\pm\frac12i\surd(2-(2,9))\). Aus der Entwicklung des Produkts aus \([1]-[16]\) und \([4]-[13]\) ergibt sich aber \((2,5)-(2,3)\) und damit eine negative reelle Größe. Da nun \([1]-[16]\) gleich \(+i\surd(2-(2,15))\) ist, also das Produkt der imaginären Größe \(i\) mit einer \textit{positiven} reellen Größe, muss auch \([4]-[13]\) das Produkt von \(i\) mit einer \textit{positiven} reellen Größe sein, da \(ii=-1\) gilt. Daraus folgt, dass für \([4]\) das obere und für \([13]\) das untere Vorzeichen zu nehmen ist. Ebenso findet man für die Wurzeln \([8]\) und \([9]\) den Ausdruck \(\frac12(2,9)\pm\frac12i\surd(2-(2,1))\). Da das Produkt aus \([1]-[16]\) und \([8]-[9]\) gleich \((2,9)-(2,10)\) und daher negativ ist, muss für \([8]\) das obere und für \([9]\) das untere Vorzeichen gewählt werden. Berechnen wir die übrigen Wurzeln auf dieselbe Weise, so erhalten wir die folgenden Zahlenwerte, wobei die oberen Vorzeichen zu den ersten und die unteren zu den zweiten Wurzeln gehören sollen:
\SourceLeaf{445}
\[\begin{aligned}\relax[1],\ [16]&\quad\ldots\quad 0{,}9324722294\pm 0{,}3612416662i\\\relax [2],\ [15]&\quad\ldots\quad 0{,}7390089172\pm 0{,}6736956436i\\\relax [3],\ [14]&\quad\ldots\quad 0{,}4457383558\pm 0{,}8951632914i\\\relax [4],\ [13]&\quad\ldots\quad 0{,}0922683595\pm 0{,}9957341763i\\\relax [5],\ [12]&\quad\ldots\quad -0{,}2736629901\pm 0{,}9618256432i\\\relax [6],\ [11]&\quad\ldots\quad -0{,}6026346364\pm 0{,}7980172273i\\\relax [7],\ [10]&\quad\ldots\quad -0{,}8502171357\pm 0{,}5264321629i\\\relax [8],\ [9]&\quad\ldots\quad -0{,}9829730997\pm 0{,}1837495178i\end{aligned}\] \[\begin{matrix}*\qquad *\\{}*\end{matrix}\]

Das Vorstehende könnte zwar zur Lösung der Gleichung \(x^n-1=0\) und damit auch zur Bestimmung der trigonometrischen Funktionen ausreichen, die zu Bogen gehören, welche mit dem Umfang kommensurabel sind. Wegen der Bedeutung des Gegenstands können wir diese Untersuchung jedoch nicht abschließen, ohne zuvor aus der Fülle sowohl der ihn erläuternden Beobachtungen als auch der mit ihm verwandten oder von ihm abhängigen Sätze einiges hier anzufügen. Dabei werden wir vor allem solche auswählen, die sich ohne einen umfangreichen Apparat anderer Untersuchungen erledigen lassen; wir wollen sie nur als \textit{Proben} dieser sehr umfassenden, künftig ausführlich zu behandelnden Theorie betrachtet wissen.

\clearpage
%% ---- begin sections/seventh_section_355_356.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\itshape Weitere Untersuchungen über die Perioden der Wurzeln.\\ Summen mit einer geraden Anzahl von Gliedern sind reelle Größen.\end{center}

\Needspace{6\baselineskip}\Article{355}
Da \(n\) stets als ungerade vorausgesetzt wird, gehört \(2\) zu den Faktoren von \(n-1\), und die Menge \(\Omega\) besteht aus \(\frac12(n-1)\) Perioden mit zwei Gliedern. Eine solche Periode wie \((2,\lambda)\) besteht aus den Wurzeln \([\lambda]\) und \([\lambda g^{\frac12(n-1)}]\), wobei \(g\) wie oben eine beliebige primitive Wurzel für den Modul \(n\) bezeichnet. Es gilt aber \(g^{\frac12(n-1)}\equiv-1\ (\mathrm{mod.}\,n)\) und daher \(\lambda g^{\frac12(n-1)}\equiv-\lambda\) (siehe Artikel 62), woraus \([\lambda g^{\frac12(n-1)}]=[-\lambda]\) folgt. Setzt man also \([\lambda]=\cos\frac{kP}{n}+i\sin\frac{kP}{n}\) und daher \([-\lambda]=\cos\frac{kP}{n}-i\sin\frac{kP}{n}\), so ergibt sich die Summe \((2,\lambda)=2\cos\frac{kP}{n}\). Daraus ziehen wir hier nur den Schluss, dass der Wert jeder Summe mit zwei Gliedern eine reelle Größe ist. Da sich jede Periode, deren Gliederzahl gerade \(=2a\) ist, in \(a\) Perioden mit je zwei Gliedern zerlegen lässt, ist allgemeiner klar, dass der Wert jeder Summe,
\SourceLeaf{446}
deren Gliederzahl gerade ist, stets eine reelle Größe ist. Wird also in Artikel 352 unter den Faktoren \(\alpha,\allowbreak \beta,\allowbreak \gamma\) usw. der Faktor zwei für die letzte Stelle aufgespart, so werden sämtliche Operationen bis zu den Summen mit zwei Gliedern durch reelle Größen ausgeführt; imaginäre Größen werden erst dann eingeführt, wenn man von diesen Summen zu den Wurzeln selbst übergeht.

\Needspace{9\baselineskip}\begin{center}\itshape Über die Gleichung, die die Verteilung der Wurzeln \(\Omega\) in zwei Perioden bestimmt.\end{center}

\Needspace{6\baselineskip}\Article{356}
Die Hilfsgleichungen, durch die für jeden Wert von \(n\) die Summen bestimmt werden, welche die Menge \(\Omega\) bilden, verdienen höchste Aufmerksamkeit: Sie hängen auf bemerkenswerte Weise mit den verborgensten Eigenschaften der Zahl \(n\) zusammen. Hier wollen wir die Untersuchung jedoch auf die folgenden zwei Fälle beschränken: \textit{Erstens} behandeln wir die quadratische Gleichung, deren Wurzeln die Summen mit \(\frac12(n-1)\) Gliedern sind; \textit{zweitens}, für den Fall, dass \(n-1\) den Faktor \(3\) enthält, die kubische Gleichung, deren Wurzeln die Summen mit \(\frac13(n-1)\) Gliedern sind.

Schreiben wir der Kürze wegen \(m\) für \(\frac12(n-1)\) und bezeichnen wir mit \(g\) eine beliebige primitive Wurzel für den Modul \(n\), so besteht die Menge \(\Omega\) aus zwei Perioden \((m,1)\) und \((m,g)\); die erste enthält die Wurzeln \([1],\allowbreak [gg],\allowbreak [g^4]\ldots[g^{n-3}]\), die zweite \([g],\allowbreak [g^3],\allowbreak [g^5]\ldots[g^{n-2}]\). Die kleinsten positiven Reste der Zahlen \(gg,\allowbreak g^4\ldots g^{n-3}\) nach dem Modul \(n\) seien in beliebiger Reihenfolge \(R,\allowbreak R^{\prime},\allowbreak R^{\prime\prime}\) usw.; ebenso seien die Reste von \(g,\allowbreak g^3,\allowbreak g^5\ldots g^{n-2}\) gleich \(N,\allowbreak N^{\prime},\allowbreak N^{\prime\prime}\) usw. Dann stimmen die Wurzeln, aus denen \((m,1)\) besteht, mit \([1],\allowbreak [R],\allowbreak [R^{\prime}],\allowbreak [R^{\prime\prime}]\) usw. überein und die Wurzeln der Periode \((m,g)\) mit \([N],\allowbreak [N^{\prime}],\allowbreak [N^{\prime\prime}]\) usw. Nun ist klar, dass sämtliche Zahlen \(1,\allowbreak R,\allowbreak R^{\prime},\allowbreak R^{\prime\prime}\) usw. \textit{quadratische Reste} der Zahl \(n\) sind; da sie sämtlich verschieden und kleiner als \(n\) sind und ihre Anzahl \(=\frac12(n-1)\), also gleich der Anzahl aller positiven Reste von \(n\) unterhalb \(n\) ist, stimmen diese Reste genau mit jenen Zahlen überein. Daraus folgt unmittelbar, dass sämtliche Zahlen \(N,\allowbreak N^{\prime},\allowbreak N^{\prime\prime}\) usw., die sowohl untereinander als auch von \(1,\allowbreak R,\allowbreak R^{\prime}\) usw. verschieden sind und zusammen mit diesen alle Zahlen \(1,\allowbreak 2,\allowbreak 3\ldots n-1\) erschöpfen, mit sämtlichen positiven \textit{quadratischen Nichtresten} von \(n\) unterhalb \(n\) übereinstimmen müssen. Setzt man nun voraus, dass die Gleichung, deren Wurzeln die Summen \((m,1),\allowbreak (m,g)\) sind, \[xx-Ax+B=0\] lautet, so gilt \[A=(m,1)+(m,g)=-1,\quad B=(m,1)\times(m,g)\]
\SourceLeaf{447}

Das Produkt aus \((m,1)\) und \((m,g)\) ist nach Artikel 345 \[=(m,N+1)+(m,N^{\prime}+1)+(m,N^{\prime\prime}+1)+\text{usw.}=W\] und lässt sich daher auf eine Form wie \(\alpha(m,0)+\beta(m,1)+\gamma(m,g)\) bringen. Zur Bestimmung der Koeffizienten \(\alpha,\allowbreak \beta,\allowbreak \gamma\) bemerken wir \textit{erstens}, dass \(\alpha+\beta+\gamma=m\) gilt (da die Anzahl der Summen in \(W\) \(=m\) ist); \textit{zweitens}, dass \(\beta=\gamma\) gilt (dies folgt aus Artikel 350, weil das Produkt \((m,1)\times(m,g)\) eine symmetrische Funktion der Summen \((m,1),\allowbreak (m,g)\) ist, aus denen die größere Summe \((n-1,1)\) besteht); \textit{drittens}: Da sämtliche Zahlen \(N+1,\allowbreak N^{\prime}+1,\allowbreak N^{\prime\prime}+1\) usw. strikt zwischen den Grenzen \(2\) und \(n+1\) liegen, ist klar, dass entweder keine Summe in \(W\) auf \((m,0)\) zurückgeführt wird und daher \(\alpha=0\) gilt, wenn unter den Zahlen \(N,\allowbreak N^{\prime},\allowbreak N^{\prime\prime}\) usw. die Zahl \(n-1\) nicht vorkommt; oder genau eine, nämlich \((m,n)\), sodass \(\alpha=1\) gilt, wenn \(n-1\) unter den Zahlen \(N,\allowbreak N^{\prime},\allowbreak N^{\prime\prime}\) usw. vorkommt. Daraus schließen wir, dass im ersten Fall \(\alpha=0,\allowbreak \ \beta=\gamma=\frac12m\), im zweiten \(\alpha=1,\allowbreak \ \beta=\gamma=\frac12(m-1)\) gilt. Zugleich folgt daraus, da die Zahlen \(\beta\) und \(\gamma\) notwendig ganz sind, dass der erste Fall eintritt, also \(n-1\) (oder, was dasselbe ist, \(-1\)) unter den Nichtresten von \(n\) nicht vorkommt, wenn \(m\) gerade, also \(n\) von der Form \(4k+1\) ist; der zweite Fall tritt dagegen ein, also \(n-1\) oder \(-1\) kommt unter den Nichtresten von \(n\) vor, wenn \(m\) ungerade, also \(n\) von der Form \(4k+3\) ist\HistoricalNote{*)}{Auf diese Weise haben wir einen neuen Beweis des Satzes erhalten, dass \(-1\) ein Rest aller Primzahlen von der Form \(4k+1\) und ein Nichtrest aller der Form \(4k+3\) ist, der oben (Artikel 108, 109 und 262) bereits auf mehrere verschiedene Arten bewiesen wurde. Will man diesen Satz lieber voraussetzen, so braucht man zur Unterscheidung der beiden verschiedenen Fälle die Bedingung nicht zu berücksichtigen, dass \(\beta,\allowbreak \gamma\) schon an sich ganze Zahlen sind.}. Daher ist das gesuchte Produkt wegen \((m,0)=m\), \((m,1)+(m,g)=-1\) im ersten Fall \(=-\frac12m\), im zweiten \(=\frac12(m+1)\), und die gesuchte Gleichung lautet in jenem Fall \(xx+x-\frac14(n-1)=0\), deren Wurzeln \(-\frac12\pm\frac12\surd n\) sind, in diesem dagegen \(xx+x+\frac14(n+1)=0\), deren Wurzeln \(-\frac12\pm\frac12i\surd n\) sind.

Welche Wurzel aus \(\Omega\) also auch für \([1]\) gewählt wurde, die Differenz zwischen den Summen \(\Sigma[\mathfrak R]\) und \(\Sigma[\mathfrak N]\), wobei für \(\mathfrak R\) sämtliche positiven quadratischen Reste und für \(\mathfrak N\) sämtliche positiven quadratischen Nichtreste von \(n\) unterhalb \(n\) einzusetzen sind, ist \(=\pm\surd n\) für \(n\equiv1\) und \(=\pm i\surd n\) für \(n\equiv3\ (\mathrm{mod.}\,4)\). Ebenso folgt daraus leicht, wenn \(k\) eine beliebige ganze, durch \(n\) nicht teilbare Zahl bezeichnet, dass {\postdisplaypenalty=10000 \[\begin{gathered}\Sigma\cos\frac{k\mathfrak RP}{n}-\Sigma\cos\frac{k\mathfrak NP}{n}=\pm\surd n\quad\text{und}\\\Sigma\sin\frac{k\mathfrak RP}{n}-\Sigma\sin\frac{k\mathfrak NP}{n}=0\end{gathered}\]} für \(n\equiv1\ (\mathrm{mod.}\,4)\) gilt; dagegen ist für \(n\equiv3\ (\mathrm{mod.}\,4)\) jene Differenz \(=0\), diese
\SourceLeaf{448}
\(=\pm\surd n\). Diese Sätze sind wegen ihrer Eleganz sehr bemerkenswert. Übrigens bemerken wir, dass die oberen Vorzeichen immer gelten, wenn für \(k\) die Einheit oder allgemeiner ein quadratischer Rest von \(n\) genommen wird, die unteren, wenn für \(k\) ein Nichtrest gewählt wird, und dass sich diese Sätze unter Wahrung oder vielmehr Steigerung ihrer Eleganz auch auf beliebige zusammengesetzte Werte von \(n\) ausdehnen lassen. Über diese Dinge, die einer tieferen Untersuchung bedürfen, müssen wir hier jedoch schweigen und ihre Betrachtung einer anderen Gelegenheit vorbehalten

\clearpage
%% ---- begin sections/seventh_section_357_358.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\itshape \textit{Beweis des in Abschnitt IV erwähnten Satzes.}\end{center}

\Needspace{6\baselineskip}\Article{357}
Die Gleichung vom Grad \(m\), deren Wurzeln die \(m\) Wurzeln in der Periode \((m,1)\) sind, sei \[x^m-ax^{m-1}+bx^{m-2}-\text{usw.}=0\] oder \(z=0\). Dann ist \(a=(m,1)\), und jeder der übrigen Koeffizienten \(b\) usw. hat eine Form wie \(\mathfrak A+\mathfrak B(m,1)+\mathfrak C(m,g)\), wobei \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) ganze Zahlen sind (Artikel 348). Bezeichnen wir mit \(z^{\prime}\) die Funktion, in die \(z\) übergeht, wenn überall \((m,1)\) durch \((m,g)\) und \((m,g)\) durch \((m,gg)\) oder, was dasselbe ist, durch \((m,1)\) ersetzt wird, so sind die Wurzeln der Gleichung \(z^{\prime}=0\) die in \((m,g)\) enthaltenen Wurzeln, und das Produkt ist \[zz^{\prime}=\frac{x^n-1}{x-1}=X\]

Damit lässt sich \(z\) auf eine Form wie \(R+S(m,1)+T(m,g)\) bringen, wobei \(R,\allowbreak S,\allowbreak T\) Polynome in \(x\) sind, deren sämtliche Koeffizienten ebenfalls ganze Zahlen sind. Dann gilt \[z^{\prime}=R+S(m,g)+T(m,1)\]

Schreiben wir nun der Kürze wegen \(p\) und \(q\) für \((m,1)\) bzw. \((m,g)\), so folgt \[\begin{aligned}2z&=2R+(S+T)(p+q)-(T-S)(p-q)\\&=2R-S-T-(T-S)(p-q)\end{aligned}\] und ebenso \[2z^{\prime}=2R-S-T+(T-S)(p-q)\] Setzen wir daher \[2R-S-T=Y,\quad T-S=Z\]
\SourceLeaf{449}
so ergibt sich \(4X=YY-(p-q)^2ZZ\) und, da \((p-q)^2=\pm n\) gilt, \[4X=YY\mp nZZ\] Dabei gilt das obere Vorzeichen, wenn \(n\) von der Form \(4k+1\) ist, das untere, wenn \(n\) von der Form \(4k+3\) ist. Dies ist der Satz, dessen Beweis wir oben (Artikel 124) versprochen haben. Man sieht leicht, dass die beiden höchsten Glieder der Funktion \(Y\) stets \(2x^m+x^{m-1}\) sind und das höchste Glied der Funktion \(Z\) gleich \(x^{m-1}\) ist. Die übrigen Koeffizienten, die offenbar sämtlich ganze Zahlen sind, ändern sich mit der unterschiedlichen Beschaffenheit der Zahl \(n\) und lassen sich nicht durch eine allgemeine analytische Formel angeben.

\textit{Beispiel.} Für \(n=17\) ergibt sich die Gleichung, deren Wurzeln die acht in \((8,1)\) enthaltenen Wurzeln sind, nach den Regeln von Artikel 348 als \[\begin{aligned}x^8-px^7+(4+p+2q)x^6&-(4p+3q)x^5+(6+3p+5q)x^4\\&-(4p+3q)x^3+(4+p+2q)xx-px+1=0\end{aligned}\] Daraus folgt \[\begin{aligned}R&=x^8+4x^6+6x^4+4xx+1\\S&=-x^7+x^6-4x^5+3x^4-4x^3+xx-x\\T&=2x^6-3x^5+5x^4-3x^3+2xx\end{aligned}\] und hieraus \[\begin{aligned}Y&=2x^8+x^7+5x^6+7x^5+4x^4\\&\qquad+7x^3+5xx+x+2\\Z&=x^7+x^6+x^5+2x^4+x^3+xx+x\end{aligned}\] Hier sind noch einige weitere Beispiele: {\small\setlength{\arraycolsep}{4pt}\[\begin{array}{c|l|l}n&Y&Z\\\hline 3&2x+1&1\\5&2xx+x+2&x\\7&2x^3+xx-x-2&xx+x.\\11&2x^5+x^4-2x^3+2xx-x-2&x^4+x\\13&2x^6+x^5+4x^4-x^3+4xx+x+2&x^5+x^3+x\\19&2x^9+x^8-4x^7+3x^6+5x^5-5x^4&x^8-x^6+x^5+x^4-x^3+x\\{}&{}-3x^3+4xx-x-2&{}\\23&2x^{11}+x^{10}-5x^9-8x^8-7x^7-4x^6&x^{10}+x^9-x^7-2x^6-2x^5\\{}&{}+4x^5+7x^4+8x^3+5xx-x-2&{}-x^4+xx+x\end{array}\]}
\SourceLeaf{450}

\Needspace{9\baselineskip}\begin{center}\itshape \textit{Über die Gleichung für die Verteilung der Wurzeln \(\Omega\) in drei Perioden.}\end{center}

\Needspace{6\baselineskip}\Article{358}
Wir gehen zur Betrachtung der kubischen Gleichungen über, durch die für den Fall, dass \(n\) von der Form \(3k+1\) ist, die drei Summen mit \(\frac13(n-1)\) Gliedern bestimmt werden, welche die Menge \(\Omega\) bilden. Es sei \(g\) eine beliebige primitive Wurzel für den Modul \(n\) und wir setzen \(\frac13(n-1)=m\), wobei der so bestimmte Wert eine gerade ganze Zahl ist. Dann sind die drei Summen, aus denen \(\Omega\) besteht, \((m,1),\allowbreak (m,g),\allowbreak (m,gg)\), für die wir jeweils \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) schreiben werden. Offenbar enthält die erste die Wurzeln \([1],\allowbreak [g^3],\allowbreak [g^6]\ldots[g^{n-4}]\), die zweite \([g],\allowbreak [g^4]\ldots[g^{n-3}]\) und die dritte \([gg],\allowbreak [g^5]\ldots[g^{n-2}]\). Setzen wir voraus, dass die gesuchte Gleichung \[x^3-Axx+Bx-C=0\] lautet, so gilt \[\begin{gathered}A=p+p^{\prime}+p^{\prime\prime},\quad B=pp^{\prime}+p^{\prime}p^{\prime\prime}+pp^{\prime\prime},\\C=pp^{\prime}p^{\prime\prime}\end{gathered}\]

woraus sich sogleich \(A=-1\) ergibt. Die kleinsten positiven Reste der Zahlen \(g^3\), \(g^6\ldots g^{n-4}\) nach dem Modul \(n\) seien in beliebiger Reihenfolge \(\mathfrak A,\allowbreak \mathfrak B,\allowbreak \mathfrak C\) usw., und \(\mathfrak K\) sei deren Menge nach Hinzunahme der Zahl \(1\). Ebenso seien \(\mathfrak A^{\prime},\allowbreak \mathfrak B^{\prime},\allowbreak \mathfrak C^{\prime}\) usw. die kleinsten Reste der Zahlen \(g,\allowbreak g^4,\allowbreak g^7\ldots g^{n-3}\) und \(\mathfrak K^{\prime}\) deren Menge; schließlich seien \(\mathfrak A^{\prime\prime},\allowbreak \mathfrak B^{\prime\prime},\allowbreak \mathfrak C^{\prime\prime}\) usw. die kleinsten Reste von \(gg,\allowbreak g^5,\allowbreak g^8\ldots g^{n-2}\) und \(\mathfrak K^{\prime\prime}\) deren Menge. Dann sind sämtliche Zahlen in \(\mathfrak K,\allowbreak \mathfrak K^{\prime},\allowbreak \mathfrak K^{\prime\prime}\) verschieden und stimmen mit \(1,\allowbreak 2,\allowbreak 3\ldots n-1\) überein. Vor allem ist hier zu bemerken, dass die Zahl \(n-1\) notwendig in \(\mathfrak K\) vorkommt, da man leicht sieht, dass sie der Rest von \(g^{\frac{3m}{2}}\) ist. Daraus folgt auch leicht, dass zwei Zahlen wie \(h,\allowbreak n-h\) stets in \textit{derselben} der drei Mengen \(\mathfrak K,\allowbreak \mathfrak K^{\prime},\allowbreak \mathfrak K^{\prime\prime}\) vorkommen. Ist nämlich die eine der Rest der Potenz \(g^\lambda\), so ist die andere der Rest der Potenz \(g^{\lambda+\frac{3m}{2}}\) oder der Potenz \(g^{\lambda-\frac{3m}{2}}\), wenn \(\lambda>\frac{3m}{2}\) gilt. Mit dem Zeichen \((\mathfrak K\mathfrak K)\) bezeichnen wir die Anzahl der Zahlen in der Reihe \(1,\allowbreak 2,\allowbreak 3\ldots n-1\), die sowohl selbst als auch zusammen mit den unmittelbar folgenden, um eine Einheit größeren Zahlen in \(\mathfrak K\) enthalten sind. Ebenso sei \((\mathfrak K\mathfrak K^{\prime})\) die Anzahl der Zahlen in derselben Reihe, die selbst in \(\mathfrak K\), deren unmittelbare Nachfolger aber in \(\mathfrak K^{\prime}\) enthalten sind. Damit ist zugleich die Bedeutung der Zeichen \((\mathfrak K\mathfrak K^{\prime\prime}),\allowbreak (\mathfrak K^{\prime}\mathfrak K),\allowbreak (\mathfrak K^{\prime}\mathfrak K^{\prime}),\allowbreak (\mathfrak K^{\prime}\mathfrak K^{\prime\prime}),\allowbreak (\mathfrak K^{\prime\prime}\mathfrak K),\allowbreak (\mathfrak K^{\prime\prime}\mathfrak K^{\prime}),\allowbreak (\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})\) unmittelbar klar. Ich behaupte nun \textit{erstens}, dass \((\mathfrak K\mathfrak K^{\prime})=(\mathfrak K^{\prime}\mathfrak K)\) gilt. Sind nämlich \(h,\allowbreak h^{\prime},\allowbreak h^{\prime\prime}\) usw. sämtliche Zahlen der Reihe \(1,\allowbreak 2,\allowbreak 3\ldots n-1\), die selbst in \(\mathfrak K\) enthalten sind, deren nächstgrößere Zahlen \(h+1,\allowbreak h^{\prime}+1,\allowbreak h^{\prime\prime}+1\) usw. aber in \(\mathfrak K^{\prime}\) enthalten sind, und deren Anzahl daher \(=(\mathfrak K\mathfrak K^{\prime})\) ist, so sind offenbar sämtliche Zahlen \(n-h-1\), \(n-h^{\prime}-1,\allowbreak n-h^{\prime\prime}-1\) usw. in \(\mathfrak K^{\prime}\) und die nächstgrößeren \(n-h,\allowbreak n-h^{\prime}\) usw.
\SourceLeaf{451}
in \(\mathfrak K\) enthalten. Da es insgesamt \((\mathfrak K^{\prime}\mathfrak K)\) solche Zahlen gibt, kann gewiss nicht \((\mathfrak K^{\prime}\mathfrak K)<(\mathfrak K\mathfrak K^{\prime})\) gelten; ebenso beweist man, dass \((\mathfrak K\mathfrak K^{\prime})<(\mathfrak K^{\prime}\mathfrak K)\) nicht gelten kann. Daher müssen diese Zahlen notwendig gleich sein. Auf ganz dieselbe Weise beweist man \((\mathfrak K\mathfrak K^{\prime\prime})=(\mathfrak K^{\prime\prime}\mathfrak K)\), \((\mathfrak K^{\prime}\mathfrak K^{\prime\prime})=(\mathfrak K^{\prime\prime}\mathfrak K^{\prime})\). Zweitens: Da auf jede Zahl aus \(\mathfrak K\) mit Ausnahme der größten, \(n-1\), notwendig eine unmittelbar folgende Zahl kommt, die entweder in \(\mathfrak K\), in \(\mathfrak K^{\prime}\) oder in \(\mathfrak K^{\prime\prime}\) enthalten ist, ist die Summe \((\mathfrak K\mathfrak K)+(\mathfrak K\mathfrak K^{\prime})+(\mathfrak K\mathfrak K^{\prime\prime})\) gleich der um eine Einheit verminderten Anzahl sämtlicher Zahlen in \(\mathfrak K\), also \(=m-1\). Aus einem ähnlichen Grund gilt \[\begin{aligned}(\mathfrak K^{\prime}\mathfrak K)+(\mathfrak K^{\prime}\mathfrak K^{\prime})+(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})\\{}=(\mathfrak K^{\prime\prime}\mathfrak K)+(\mathfrak K^{\prime\prime}\mathfrak K^{\prime})+(\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})=m\end{aligned}\]

Nach diesen Vorbereitungen entwickeln wir nach den Regeln von Artikel 345 das Produkt \(pp^{\prime}\) in \((m,\mathfrak A^{\prime}+1)+(m,\mathfrak B^{\prime}+1)+(m,\mathfrak C^{\prime}+1)+\text{usw.}\). Dieser Ausdruck lässt sich, wie man leicht sieht, auf \((\mathfrak K^{\prime}\mathfrak K)p+(\mathfrak K^{\prime}\mathfrak K^{\prime})p^{\prime}+(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})p^{\prime\prime}\) zurückführen. Da nach Artikel 345 I das Produkt \(p^{\prime}p^{\prime\prime}\) daraus entsteht, wenn man \((m,1),\allowbreak (m,g),\allowbreak (m,gg)\) jeweils durch \((m,g),\allowbreak (m,gg)\), \((mg^3)\), das heißt \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) jeweils durch \(p^{\prime},\allowbreak p^{\prime\prime},\allowbreak p\) ersetzt, gilt \(p^{\prime}p^{\prime\prime}=(\mathfrak K^{\prime}\mathfrak K)p^{\prime}+(\mathfrak K^{\prime}\mathfrak K^{\prime})p^{\prime\prime}+(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})p\) und auf ganz ähnliche Weise \(p^{\prime\prime}p=(\mathfrak K^{\prime}\mathfrak K)p^{\prime\prime}+(\mathfrak K^{\prime}\mathfrak K^{\prime})p+(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})p^{\prime}\). Hieraus folgt unmittelbar \textit{erstens} \[B=m(p+p^{\prime}+p^{\prime\prime})=-m\] \textit{zweitens}: Da sich auf ähnliche Weise wie zuvor \(pp^{\prime}\) auch \(pp^{\prime\prime}\) auf \((\mathfrak K^{\prime\prime}\mathfrak K)p+(\mathfrak K^{\prime\prime}\mathfrak K^{\prime})p^{\prime}+(\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})p^{\prime\prime}\) zurückführen lässt und dieser Ausdruck mit dem vorigen identisch sein muss, gilt notwendig \((\mathfrak K^{\prime\prime}\mathfrak K)=(\mathfrak K^{\prime}\mathfrak K^{\prime})\) und \((\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})=(\mathfrak K^{\prime}\mathfrak K)\). Setzen wir nun \[\begin{aligned}(\mathfrak K^{\prime}\mathfrak K^{\prime\prime})&=(\mathfrak K^{\prime\prime}\mathfrak K^{\prime})=a,\\(\mathfrak K^{\prime\prime}\mathfrak K^{\prime\prime})&=(\mathfrak K^{\prime}\mathfrak K)=(\mathfrak K\mathfrak K^{\prime})=b,\\(\mathfrak K^{\prime}\mathfrak K^{\prime})&=(\mathfrak K^{\prime\prime}\mathfrak K)=(\mathfrak K\mathfrak K^{\prime\prime})=c\end{aligned}\] so ergibt sich \(m-1=(\mathfrak K\mathfrak K)+(\mathfrak K\mathfrak K^{\prime})+(\mathfrak K\mathfrak K^{\prime\prime})=(\mathfrak K\mathfrak K)+b+c\) und \(a+b+c=m\), also \((\mathfrak K\mathfrak K)=a-1\). Damit sind jene neun unbekannten Größen auf drei, \(a,\allowbreak b,\allowbreak c\), oder vielmehr wegen der Gleichung \(a+b+c=m\) auf zwei zurückgeführt. Schließlich ist klar, dass sich das Quadrat \(pp\) in \((m,1+1)+(m,\mathfrak A+1)+(m,\mathfrak B+1)+(m,\mathfrak C+1)+\text{usw.}\) entwickeln lässt. Unter den Teilen dieses Ausdrucks findet sich \((m,n)\), das auf \((m,0)\) oder auf \(m\) zurückgeführt wird; die übrigen Teile lassen sich offenbar auf \((\mathfrak K\mathfrak K)p+(\mathfrak K\mathfrak K^{\prime})p^{\prime}+(\mathfrak K\mathfrak K^{\prime\prime})p^{\prime\prime}\) zurückführen, sodass \(pp=m+(a-1)p+bp^{\prime}+cp^{\prime\prime}\) gilt.

So haben wir durch die vorstehenden Untersuchungen diese vier Umformungen erhalten.
\SourceLeaf{452}\[\begin{aligned}pp&=m+(a-1)p+bp^{\prime}+cp^{\prime\prime}\\pp^{\prime}&=bp+cp^{\prime}+ap^{\prime\prime}\\pp^{\prime\prime}&=cp+ap^{\prime}+bp^{\prime\prime}\\p^{\prime}p^{\prime\prime}&=ap+bp^{\prime}+cp^{\prime\prime}\end{aligned}\] Dabei besteht zwischen den drei Unbekannten \(a,\allowbreak b,\allowbreak c\) die Bedingungsgleichung \[a+b+c=m\quad \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\ (\mathrm{I})\] und außerdem ist sicher, dass sie ganze Zahlen sind. Daraus folgt \[\begin{aligned}C=p\times p^{\prime}p^{\prime\prime}&=app+bpp^{\prime}+cpp^{\prime\prime}\\&=am+(aa+bb+cc-a)p\\&\quad+(ab+bc+ac)p^{\prime}+(ab+bc+ac)p^{\prime\prime}\end{aligned}\]

Da aber \(pp^{\prime}p^{\prime\prime}\) eine symmetrische Funktion der Summen \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\) ist, müssen die Koeffizienten, mit denen diese im vorstehenden Ausdruck multipliziert werden, notwendig gleich sein (Artikel 350). Daher erhalten wir die neue Gleichung \[aa+bb+cc-a=ab+bc+ac\quad \ldotp\,\ldotp\,\ldotp\ (\mathrm{II})\] und daraus \(C=am+(ab+bc+ac)(p+p^{\prime}+p^{\prime\prime})\) oder, wegen I und \(p+p^{\prime}+p^{\prime\prime}=-1\), \[C=aa-bc\quad \ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\,\ldotp\ (\mathrm{III})\]

Obwohl nun \(C\) hier von drei Unbekannten abhängt, zwischen denen nur zwei Gleichungen bestehen, genügen diese dennoch zusammen mit der Bedingung, dass \(a,\allowbreak b,\allowbreak c\) ganze Zahlen sind, zur vollständigen Bestimmung von \(C\). Um dies zu zeigen, schreiben wir die Gleichung II als \[\begin{aligned}12a+12b+12c+4&=36aa+36bb+36cc\\&\quad-36ab-36ac-36bc\\&\quad-24a+12b+12c+4\end{aligned}\] Die linke Seite wird nach I zu \(=12m+4=4n\); die rechte lässt sich auf \[(6a-3b-3c-2)^2+27(b-c)^2\] oder, wenn wir \(k\) für \(2a-b-c\) schreiben, auf \((3k-2)^2+27(b-c)^2\) zurückführen. Daraus ist klar, dass sich die Zahl \(4n\) (das heißt allgemein das Vierfache einer beliebigen Primzahl von der Form \(3m+1\)) durch die Form \(xx+27yy\) darstellen lässt. Dies lässt sich zwar ohne Schwierigkeit aus der allgemeinen Theorie
\SourceLeaf{453}
der binären Formen ableiten, doch ist es recht bemerkenswert, dass eine solche Zerlegung mit den Werten von \(a,\allowbreak b,\allowbreak c\) zusammenhängt. Die Zahl \(4n\) lässt sich aber stets nur auf eine einzige Weise in ein Quadrat und das \(27\)-Fache eines Quadrats zerlegen, was wir folgendermaßen beweisen\HistoricalNote{*)}{Dieser Satz ließe sich unmittelbarer aus den Grundsätzen von Abschnitt V beweisen.}. Setzen wir \[4n=tt+27uu=t^{\prime}t^{\prime}+27u^{\prime}u^{\prime}\] voraus, so gilt \textit{erstens} \[(tt^{\prime}-27uu^{\prime})^2+27(tu^{\prime}+t^{\prime}u)^2=16nn\] \textit{zweitens} \[(tt^{\prime}+27uu^{\prime})^2+27(tu^{\prime}-t^{\prime}u)^2=16nn\] \textit{drittens} \[(tu^{\prime}+t^{\prime}u)(tu^{\prime}-t^{\prime}u)=4n(u^{\prime}u^{\prime}-uu)\] Aus der dritten Gleichung folgt, dass \(n\), da es eine Primzahl ist, eine der Zahlen \(tu^{\prime}+t^{\prime}u,\allowbreak tu^{\prime}-t^{\prime}u\) teilt; aus der ersten und zweiten ist aber klar, dass jede dieser Zahlen kleiner als \(n\) ist. Daher muss diejenige, die durch \(n\) teilbar ist, notwendig \(=0\) sein, und somit auch \(u^{\prime}u^{\prime}-uu=0\), woraus \(u^{\prime}u^{\prime}=uu\) und \(t^{\prime}t^{\prime}=tt\) folgt; jene beiden Zerlegungen unterscheiden sich also nicht. Setzen wir daher die Zerlegung von \(4n\) in ein Quadrat und das \(27\)-Fache eines Quadrats als bekannt voraus (man kann sie entweder nach dem direkten Verfahren von Abschnitt V oder nach dem in den Artikeln 323 und 324 angegebenen indirekten Verfahren ermitteln), gilt also \(4n=MM+27NN\), so sind die Quadrate \((3k-2)^2,\allowbreak (b-c)^2\) bestimmt, und wir haben nun anstelle der Gleichung II zwei Gleichungen erhalten. Man sieht aber leicht, dass nicht nur das Quadrat \((3k-2)^2\), sondern auch die Wurzel \(3k-2\) selbst vollständig bestimmt ist. Da diese notwendig entweder \(=+M\) oder \(=-M\) sein muss, wird die Zweideutigkeit dadurch beseitigt, dass \(k\) eine ganze Zahl sein muss. Daher setzt man \(3k-2=+M\) oder \(=-M\), je nachdem, ob \(M\) von der Form \(3z+1\) oder \(3z+2\) ist\HistoricalNote{\(\dagger\))}{Offenbar kann \(M\) nicht von der Form \(3z\) sein, da sonst \(4n\) durch \(3\) teilbar wäre. — Die Zweideutigkeit, ob \(b-c\) \(=N\) oder \(=-N\) zu setzen ist, braucht hier nicht berücksichtigt zu werden und lässt sich auch der Natur der Sache nach auf keine Weise beseitigen, da sie von der Wahl der primitiven Wurzel \(g\) abhängt: Für einige primitive Wurzeln ist die Differenz \(b-c\) positiv, für andere negativ.}. Da nun \(k=2a-b-c=3a-m\) gilt, ist \(a=\frac13(m+k),\allowbreak \ b+c=m-a=\frac13(2m-k)\), sodass \[\begin{aligned}C=aa-bc&=aa-\tfrac14(b+c)^2+\tfrac14(b-c)^2\\&=\tfrac19(m+k)^2-\tfrac1{36}(2m-k)^2+\tfrac14NN\\&=\tfrac1{12}kk+\tfrac13km+\tfrac14NN\end{aligned}\] gilt; damit sind sämtliche Koeffizienten der gesuchten Gleichung gefunden. \(Q.E.F.\) — Diese Formel
\SourceLeaf{454}
wird noch einfacher, wenn für \(NN\) sein Wert aus der Gleichung \((3k-2)^2+27NN=4n=12m+4\) eingesetzt wird; nach ausgeführter Rechnung ergibt sich \[C=\tfrac19(m+k+3km)=\tfrac19(m+kn)\] Derselbe Wert lässt sich auch auf \((3k-2)NN+k^3-2kk+k-km+m\) zurückführen. Dieser Ausdruck ist zwar zur Anwendung weniger geeignet, zeigt aber unmittelbar, dass \(C\), wie es sein soll, sicher eine ganze Zahl ist.

\textit{Beispiel.} Für \(n=19\) gilt \(4n=49+27\), also \(3k-2=+7,\allowbreak k=3\), \(C=\frac19(6+57)=7\), und die gesuchte Gleichung ist \(x^3+xx-6x-7=0\), wie oben (Artikel 351). — Ebenso ergibt sich für \(n=7,\allowbreak 13,\allowbreak 31,\allowbreak 37,\allowbreak 43,\allowbreak 61,\allowbreak 67\) der Wert von \(k\) jeweils als \(1,\allowbreak -1,\allowbreak 2,\allowbreak -3,\allowbreak -2,\allowbreak 1,\allowbreak -1\), woraus \(C=1,\allowbreak -1,\allowbreak 8,\allowbreak -11,\allowbreak -8,\allowbreak 9,\allowbreak -5\) folgt.

Obwohl das in diesem Artikel gelöste Problem recht verwickelt ist, wollten wir es dennoch nicht unterdrücken, sowohl wegen der Eleganz seiner Lösung als auch, weil es Gelegenheit gab, verschiedene Kunstgriffe anzuwenden, die auch bei anderen Fragen mit großem Nutzen verwendet werden können\HistoricalNote{*)}{Folgerung. Es sei \(\varepsilon\) eine Wurzel der Gleichung \(x^3-1=0\); dann gilt \((p+\varepsilon p^{\prime}+\varepsilon\varepsilon p^{\prime\prime})^3=\frac n2(M+N\surd -27)\). Man setze \(\dfrac M{\surd 4n}=\cos\varphi,\allowbreak \quad\dfrac{N\surd 27}{\surd 4n}=\sin\varphi\); dann gilt \[\begin{gathered}p=-\tfrac13+\tfrac23\cos\tfrac13\varphi\surd n;\\M\equiv+1\ (\operatorname{mod.}3);\quad1\equiv M(1.2.3\ldots m)^3\ (\operatorname{mod.}n)\end{gathered}\] Setzt man \(3x+1=y\) so wird die Gleichung \(y^3-3ny-Mn=0\).}.

\clearpage
%% ---- begin sections/seventh_section_359_360.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\itshape \textit{Zurückführung der Gleichungen, mit denen die Wurzeln \(\Omega\) gefunden werden, auf reine Potenzgleichungen.}\end{center}

\Needspace{6\baselineskip}\Article{359}
Die vorstehenden Untersuchungen betrafen das \textit{Auffinden} der Hilfsgleichungen; nun wollen wir eine besonders bemerkenswerte Eigenschaft ihrer \textit{Lösung} darlegen. Bekanntlich sind alle Bemühungen der größten Geometer, die allgemeine Lösung der Gleichungen über den vierten Grad hinaus oder (um genauer zu bestimmen, was ich suche) \textsc{die Zurückführung gemischter Gleichungen auf reine Potenzgleichungen} zu finden, bisher stets vergeblich gewesen, und es bleibt kaum ein Zweifel, dass dieses Problem eher etwas Unmögliches verlangt als etwas, das die Kräfte der heutigen Analysis übersteigt. (Man vergleiche unsere Bemerkungen zu diesem Gegenstand in \textit{Demonstr. nova etc. art. 9}.) Dennoch steht fest, dass es unzählige gemischte Gleichungen jedes Grades gibt, die eine solche Zurückführung auf reine Potenzgleichungen zulassen, und wir hoffen, dass es den Geometern willkommen sein wird, wenn wir zeigen, dass unsere Hilfsgleichungen immer hierzu gehören. Wegen des großen Umfangs dieser Untersuchung geben wir jedoch
\SourceLeaf{455}
hier nur die Hauptpunkte an, die zum Nachweis der Möglichkeit nötig sind, und verschieben die ausführlichere Behandlung, die dieser Gegenstand in hohem Maße verdient, auf ein anderes Mal. Vorauszuschicken sind einige allgemeine Beobachtungen über die Wurzeln der Gleichung \(x^e-1=0\), die auch den Fall einschließen, dass \(e\) zusammengesetzt ist.

I. Diese Wurzeln werden (wie aus den elementaren Lehrbüchern bekannt ist) durch \(\cos\frac{kP}e+i\sin\frac{kP}e\) dargestellt, wobei für \(k\) die \(e\) Zahlen \(0,\allowbreak 1,\allowbreak 2,\allowbreak 3\ldots e-1\) oder beliebige andere, ihnen modulo \(e\) kongruente Zahlen zu nehmen sind. Eine Wurzel wird für \(k=0\) oder allgemein für \(k\), wenn es durch \(e\) teilbar ist, \(=1\); jedem anderen Wert von \(k\) entspricht eine von \(1\) verschiedene Wurzel.

II. Da \((\cos\frac{kP}e+i\sin\frac{kP}e)^\lambda=\cos\frac{\lambda kP}e+i\sin\frac{\lambda kP}e\), ist klar: Entspricht die Wurzel \(R\) einem Wert von \(k\), der zu \(e\) teilerfremd ist, so ist in der Folge \(R,\allowbreak RR,\allowbreak R^3\), usw., das Glied an der Stelle \(e\) zwar \(=1\), alle vorhergehenden Glieder sind aber von \(1\) verschieden. Daraus folgt sofort, dass alle \(e\) Größen \(1,\allowbreak R,\allowbreak RR,\allowbreak R^3\ldots R^{e-1}\) ungleich sind; und da sie offenbar alle die Gleichung \(x^e-1=0\) erfüllen, stellen sie sämtliche Wurzeln dieser Gleichung dar.

III. Schließlich hat man unter derselben Voraussetzung \[1+R^\lambda+R^{2\lambda}\ldots+R^{\lambda(e-1)}\ =0\] für jeden ganzzahligen Wert von \(\lambda\), der nicht durch \(e\) teilbar ist; denn die Summe ist \(=\frac{1-R^{\lambda e}}{1-R^\lambda}\), und der Zähler dieses Bruches wird \(=0\), der Nenner dagegen nicht \(=0\). Ist jedoch \(\lambda\) durch \(e\) teilbar, so wird jene Summe offenbar \(=e\).

\Needspace{6\baselineskip}\Article{360}
Es sei, wie stets im Vorhergehenden, \(n\) eine Primzahl, \(g\) eine Primitivwurzel modulo \(n\) und \(n-1\) das Produkt dreier positiver ganzer Zahlen \(\alpha,\allowbreak \varbeta,\allowbreak \gamma\). Der Kürze wegen werden wir die Untersuchung gleich so anlegen, dass sie auch die Fälle einschließt, in denen \(\alpha\) gleich eins ist oder \(\gamma=1\) gilt; wenn \(\gamma=1\), sind anstelle der Summen \((\gamma,1),\allowbreak (\gamma,g)\), usw., die Wurzeln \([1],\allowbreak [g]\), usw., zu nehmen. Wir setzen also voraus, dass aus allen als bekannt angenommenen \(\alpha\) Summen von \(\varbeta\gamma\) Gliedern \((\varbeta\gamma,1),\allowbreak (\varbeta\gamma,g),\allowbreak (\varbeta\gamma,gg)\ldots(\varbeta\gamma,g^{\alpha-1})\) die Summen von \(\gamma\) Gliedern abzuleiten sind. Diese Aufgabe haben wir oben auf eine gemischte Gleichung vom Grad \(\varbeta\) zurückgeführt; nun wollen wir zeigen, wie man sie durch eine reine Potenzgleichung von demselben Grad löst. Zur Abkürzung bezeichnen wir die Summen \[(\gamma,1),(\gamma,g^\alpha),(\gamma,g^{2\alpha})\ldots(\gamma,g^{\alpha\varbeta-\alpha})\]
\SourceLeaf{456}
innerhalb von \((\varbeta\gamma,1)\) der Reihe nach mit \(a,\allowbreak b,\allowbreak c\ldots m\); die Summen \[(\gamma,g),(\gamma,g^{\alpha+1})\ldots(\gamma,g^{\alpha\varbeta-\alpha+1})\] innerhalb von \((\varbeta\gamma,g)\) der Reihe nach mit \(a^{\prime},\allowbreak b^{\prime}\ldots m^{\prime}\); die Summen \[(\gamma,gg),(\gamma,g^{\alpha+2})\ldots(\gamma,g^{\alpha\varbeta-\alpha+2})\] der Reihe nach mit \(a^{\prime\prime},\allowbreak b^{\prime\prime}\ldots m^{\prime\prime}\); und so weiter bis zu denjenigen, die in \((\varbeta\gamma,g^{\alpha-1})\) enthalten sind.

I. Nun bezeichne \(R\) unbestimmt eine Wurzel der Gleichung \(x^{\varbeta}-1=0\), und es werde angenommen, dass die Entwicklung der Potenz mit dem Exponenten \(\varbeta\) der Funktion \[t=a+Rb+RRc\ldots+R^{\varbeta-1}m\] nach den Regeln von Artikel 345 \[\begin{aligned}&N+Aa+Bb+Cc\ldots+Mm\\&{}+A^{\prime}a^{\prime}+B^{\prime}b^{\prime}+C^{\prime}c^{\prime}\ldots+M^{\prime}m^{\prime}\\&{}+A^{\prime\prime}a^{\prime\prime}+B^{\prime\prime}b^{\prime\prime}+C^{\prime\prime}c^{\prime\prime}\ldots+M^{\prime\prime}m^{\prime\prime}\\&{}+\text{usw.}=T\end{aligned}\] ergibt, wobei alle Koeffizienten \(N,\allowbreak A,\allowbreak B,\allowbreak A^{\prime}\), usw., Polynome in \(R\) sein werden. Ferner werde angenommen, dass sich die Potenzen mit dem Exponenten \(\varbeta\) zweier anderer Funktionen \[\begin{aligned}u&=R^{\varbeta} a+Rb+RRc\ldots+R^{\varbeta-1}m,\\u^{\prime}&=b+Rc+RRd\ldots+R^{\varbeta-2}m+R^{\varbeta-1}a\end{aligned}\] der Reihe nach in \(U\) und \(U^{\prime}\) entwickeln. Aus Artikel 350 erkennt man leicht, dass, da \(u^{\prime}\) aus \(t\) hervorgeht, indem man die Summen \(a,\allowbreak b,\allowbreak c\ldots m\) der Reihe nach mit \(b,\allowbreak c,\allowbreak d\ldots a\) vertauscht, \[\begin{aligned}&U^{\prime}=N+Ab+Bc+Cd\ldots+Ma\\&{}+A^{\prime}b^{\prime}+B^{\prime}c^{\prime}+C^{\prime}d^{\prime}\ldots+M^{\prime}a^{\prime}\\&{}+A^{\prime\prime}b^{\prime\prime}+B^{\prime\prime}c^{\prime\prime}+C^{\prime\prime}d^{\prime\prime}\ldots+M^{\prime\prime}a^{\prime\prime}\\&{}+\text{usw.}\end{aligned}\] sein wird.

Weiter ist klar: Da \(u=Ru^{\prime}\), wird \(U=R^{\varbeta} U^{\prime}\) sein, sodass wegen \(R^{\varbeta}=1\) die entsprechenden Koeffizienten in \(U\) und \(U^{\prime}\) gleich sind. Schließlich unterscheiden sich \(t\) und \(u\) nur dadurch, dass \(a\) in \(t\) mit der Einheit und in \(u\) mit \(R^{\varbeta}\) multipliziert wird. Daher erkennt man leicht, dass alle entsprechenden Koeffizienten (also diejenigen, mit denen dieselben Summen multipliziert werden) in \(T\) und \(U\) gleich sind und somit auch alle entsprechenden Koeffizienten in \(T\) und \(U^{\prime}\). Daraus folgt endlich \(A=B=C\), usw., \(=M\);
\SourceLeaf{457}
\(A^{\prime}=B^{\prime}=C^{\prime}\), usw., \(A^{\prime\prime}=B^{\prime\prime}=C^{\prime\prime}\), usw., usw. Dadurch lässt sich \(T\) auf eine Form wie \[N+A(\varbeta\gamma,1)+A^{\prime}(\varbeta\gamma,g)+A^{\prime\prime}(\varbeta\gamma,gg)\ \text{usw.}\] zurückführen, wobei jeder einzelne Koeffizient \(N,\allowbreak A,\allowbreak A^{\prime}\), usw., auf eine Form wie \[pR^{\varbeta-1}+p^{\prime}R^{\varbeta-2}+p^{\prime\prime}R^{\varbeta-3}+\text{usw.}\] gebracht werden kann, in der \(p,\allowbreak p^{\prime},\allowbreak p^{\prime\prime}\), usw., gegebene ganze Zahlen sind.

II. Nimmt man für \(R\) eine bestimmte Wurzel der Gleichung \(x^{\varbeta}-1=0\) (deren Lösung wir bereits als bekannt voraussetzen), und zwar eine solche, von der keine niedrigere Potenz als diejenige mit dem Exponenten \(\varbeta\) der Einheit gleich ist, so wird auch \(T\) eine bestimmte Größe sein, aus der sich \(t\) durch die reine Potenzgleichung \(t^{\varbeta}-T=0\) ableiten lässt. Da diese Gleichung aber \(\varbeta\) Wurzeln hat, nämlich \(t,\allowbreak Rt,\allowbreak RRt\ldots R^{\varbeta-1}t\), kann es zweifelhaft erscheinen, welche Wurzel man wählen muss. Dass diese Wahl völlig beliebig ist, wird jedoch auf folgende Weise leicht klar. Man muss sich erinnern, dass nach der Bestimmung aller Summen von \(\varbeta\gamma\) Gliedern die Wurzel \([1]\) nur insoweit bestimmt ist, als irgendeine der \(\varbeta\gamma\) in \((\varbeta\gamma,1)\) enthaltenen Wurzeln mit diesem Zeichen bezeichnet werden muss; und dass es daher völlig beliebig ist, welche der \(\varbeta\) Summen, aus denen \((\varbeta\gamma,1)\) besteht, wir mit \(a\) bezeichnen wollen. Nehmen wir nun an, dass bei Bezeichnung einer bestimmten Summe mit \(a\) \(t=\mathfrak{T}\) wird. Dann erkennt man leicht: Will man nachher die eben mit \(b\) bezeichnete Summe mit \(a\) bezeichnen, so werden diejenigen, die vorher \(c,\allowbreak d\ldots a,\allowbreak b\) waren, nun \(b,\allowbreak c\ldots m,\allowbreak a\), und der Wert von \(t\) wird jetzt \(=\frac{\mathfrak{T}}R=\mathfrak{T}R^{\varbeta-1}\). Ebenso wird, wenn man mit \(a\) die ursprünglich mit \(c\) bezeichnete Summe bezeichnen will, der Wert von \(t\) \(\mathfrak{T}R^{\varbeta-2}\), und so weiter: \(t\) kann als gleich jeder der Größen \(\mathfrak{T},\allowbreak \mathfrak{T}R^{\varbeta-1},\allowbreak \mathfrak{T}R^{\varbeta-2}\), usw., \(\text{d.\,h.}\) jeder Wurzel der Gleichung \(x^{\varbeta}-T=0\) angesehen werden, je nachdem man annimmt, dass diese oder jene in \((\varbeta\gamma,1)\) enthaltene Summe mit \((\gamma,1)\) bezeichnet wird. \(Q.\ E.\ D.\)

III. Nachdem die Größe \(t\) auf diese Weise bestimmt ist, muss man \(\varbeta-1\) andere suchen, die aus \(t\) hervorgehen, wenn man in seinem Ausdruck für \(R\) nacheinander \(RR,\allowbreak R^3,\allowbreak R^4\ldots R^{\varbeta}\) einsetzt, nämlich \[\begin{aligned}t^{\prime}&=a+RRb+R^4c\ldots+R^{2\varbeta-2}m,\\t^{\prime\prime}&=a+R^3b+R^6c\ldots+R^{3\varbeta-3}m\ \text{usw.}\end{aligned}\] Die letzte ist bereits bekannt, da sie offenbar \(=a+b+c\ldots+m=(\varbeta\gamma,1)\) wird; die übrigen lassen sich folgendermaßen finden. Entwickelt man nach den Regeln von Artikel 345, ebenso wie vorher in I \(t^{\varbeta}\), das Produkt \(t^{\varbeta-2}t^{\prime}\), so wird man mit einer dem vorigen Verfahren völlig entsprechenden Methode beweisen, dass sich das Ergebnis auf eine Form wie
\SourceLeaf{458}
{\postdisplaypenalty=10000 \[\mathfrak{N}+\mathfrak{A}(\varbeta\gamma,1)+\mathfrak{A}^{\prime}(\varbeta\gamma,g)+\mathfrak{A}^{\prime\prime}(\varbeta\gamma,gg)\ \text{usw.}=T^{\prime}\]} zurückführen lässt, in der \(\mathfrak{N},\allowbreak \mathfrak{A},\allowbreak \mathfrak{A}^{\prime}\), usw., Polynome in \(R\) sind, sodass \(T^{\prime}\) eine bekannte Größe ist, aus der man \(t^{\prime}=\frac{T^{\prime}tt}{T}\) erhält. Nimmt man in genau derselben Weise an, dass die Entwicklung des Produkts \(t^{\varbeta-3}t^{\prime\prime}\) \(T^{\prime\prime}\) ergibt, so wird dieser Ausdruck eine ähnliche Form haben, und aus seinem bekannten Wert wird man daher \(t^{\prime\prime}\) durch die Gleichung \(t^{\prime\prime}=\frac{T^{\prime\prime}t^3}{T}\) ableiten; ebenso wird \(t^{\prime\prime\prime}\) durch eine Gleichung wie \(t^{\prime\prime\prime}=\frac{T^{\prime\prime\prime\prime}t^4}{T}\) gefunden, in der \(T^{\prime\prime\prime}\) eine bekannte Größe ist, und so weiter.

Diese Methode wäre nicht anwendbar, wenn \(t=0\) eintreten könnte, woraus auch \(T=T^{\prime}=T^{\prime\prime}\), usw., \(=0\) sein müsste; doch lässt sich beweisen, dass dies unmöglich ist, auch wenn wir den Beweis wegen seiner Länge hier weglassen müssen. — Es gibt auch besondere Kunstgriffe, mit denen sich die Brüche \(\frac{T^{\prime}}T,\allowbreak \frac{T^{\prime\prime}}T\), usw., in \textit{Polynome} in \(R\) verwandeln lassen, sowie kürzere Methoden, im Fall \(\alpha=1\) die Werte von \(t^{\prime},\allowbreak t^{\prime\prime}\), usw., zu finden. Dies alles müssen wir hier ohne weitere Erörterung übergehen.

IV. Sobald schließlich \(t,\allowbreak t^{\prime},\allowbreak t^{\prime\prime}\), usw., gefunden sind, hat man nach Beobachtung III des vorigen Artikels sofort \(t+t^{\prime}+t^{\prime\prime}+\text{usw.}=\varbeta a\), womit der Wert von \(a\) bekannt ist; daraus lassen sich nach Artikel 346 die Werte aller übrigen Summen von \(\gamma\) Gliedern ableiten. — Die Werte von \(b,\allowbreak c,\allowbreak d\), usw., können auch aus den folgenden Gleichungen gewonnen werden, deren Grund jedem aufmerksamen Leser leicht ersichtlich sein wird: \[\begin{aligned}\varbeta b&=R^{\varbeta-1}t+R^{\varbeta-2}t^{\prime}+R^{\varbeta-3}t^{\prime\prime}+\text{usw.}\\\varbeta c&=R^{2\varbeta-2}t+R^{2\varbeta-4}t^{\prime}+R^{2\varbeta-6}t^{\prime\prime}+\text{usw.}\\\varbeta d&=R^{3\varbeta-3}t+R^{3\varbeta-6}t^{\prime}+R^{3\varbeta-9}t^{\prime\prime}+\text{usw. usw.}\end{aligned}\]

Von der großen Zahl der Beobachtungen zur vorstehenden Untersuchung berühren wir hier nur eine. Was die Lösung der reinen Potenzgleichung \(x^{\varbeta}-T=0\) angeht, so hat \(T\) offenbar in den meisten Fällen einen imaginären Wert \(P+iQ\), sodass jene Lösung bekanntlich teils von der Teilung eines Winkels (dessen Tangens \(=\frac QP\) ist), teils von der Teilung eines Verhältnisses (der Einheit zu \(\surd(PP+QQ)\)) in \(\varbeta\) Teile abhängt. Dabei ist sehr bemerkenswert (was wir hier jedoch nicht weiter ausführen), dass sich der Wert von \({}^{\varbeta}\!\surd(PP+QQ)\) stets \textit{rational} durch schon bekannte Größen ausdrücken lässt, sodass außer der Ausziehung einer Quadratwurzel zur Lösung \textit{nur} die Teilung eines Winkels erforderlich ist, \(\text{z.\,B.}\) für \(\varbeta=3\) nur die Dreiteilung eines Winkels.

Da schließlich nichts hindert, \(\alpha=1,\allowbreak \gamma=1\) und somit
\SourceLeaf{459}
\(\varbeta=n-1\) zu setzen, ist klar, dass sich die Lösung der Gleichung \(x^n-1=0\) sogleich auf die Lösung der reinen Potenzgleichung vom Grad \(n-1\), nämlich \(x^{n-1}-T=0\), zurückführen lässt, wobei \(T\) durch die Wurzeln der Gleichung \(x^{n-1}-1=0\) bestimmt wird. Daraus folgt mithilfe der eben gemachten Beobachtung, dass die Teilung des ganzen Kreises in \(n\) Teile \(1^{\circ}\) die Teilung des ganzen Kreises in \(n-1\) Teile, \(2^{\circ}\) die Teilung eines anderen Bogens, der nach Ausführung jener Teilung konstruiert werden kann, in \(n-1\) Teile und \(3^{\circ}\) die Ausziehung einer einzigen Quadratwurzel erfordert; und es lässt sich tatsächlich zeigen, dass diese stets \(\surd n\) ist.

\clearpage
%% ---- begin sections/seventh_section_361_362.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\itshape \textit{Anwendung der vorstehenden Untersuchungen auf die trigonometrischen Funktionen.}\\\textit{Eine Methode, die Winkel zu bestimmen, denen die einzelnen Wurzeln \(\Omega\) entsprechen.}\end{center}

\Needspace{6\baselineskip}\Article{361}
Es bleibt uns noch, den Zusammenhang zwischen den Wurzeln \(\Omega\) und den trigonometrischen Funktionen der Winkel \(\frac Pn,\allowbreak \frac{2P}n,\allowbreak \frac{3P}n\ldots\frac{(n-1)P}n\) näher zu betrachten. Die Methode, die wir zum Auffinden der Wurzeln \(\Omega\) angegeben haben, lässt noch ungewiss (sofern nicht während der Arbeit die Sinustafeln in der oben beschriebenen Weise benutzt wurden, was jedoch weniger unmittelbar wäre), \textit{welche} Wurzeln den \textit{einzelnen} Winkeln entsprechen, \(\text{d.\,h.}\) welche Wurzel \(=\cos\frac Pn+i\sin\frac Pn\), welche \(=\cos\frac{2P}n+i\sin\frac{2P}n\) ist, usw. Diese Ungewissheit lässt sich leicht beheben, wenn man bedenkt, dass die Kosinus der Winkel \(\frac Pn,\allowbreak \frac{2P}n,\allowbreak \frac{3P}n\ldots\frac{(n-1)P}{2n}\) fortwährend abnehmen (sofern man auch die Vorzeichen berücksichtigt) und ihre Sinus alle positiv sind; die Winkel \(\frac{(n-1)P}n,\allowbreak \frac{(n-2)P}n,\allowbreak \frac{(n-3)P}n\ldots\frac{(n+1)P}{2n}\) dagegen haben der Reihe nach dieselben Kosinus wie jene, aber negative Sinus, deren absolute Beträge den Sinus jener Winkel gleich sind. Daher entsprechen von den Wurzeln \(\Omega\) diejenigen beiden mit den größten reellen Teilen (die einander gleich sind) den Winkeln \(\frac Pn,\allowbreak \frac{(n-1)P}n\): dem ersten die Wurzel, in der die imaginäre Größe \(i\) mit einer positiven Größe multipliziert ist, dem zweiten diejenige, in der \(i\) mit einer negativen Größe multipliziert ist. Von den \(n-3\) übrigen Wurzeln entsprechen wiederum diejenigen mit den größten reellen Teilen den Winkeln \(\frac{2P}n,\allowbreak \frac{(n-2)P}n\), und so weiter. — Sobald die Wurzel, der der Winkel \(\frac Pn\) entspricht, erkannt ist, lassen sich diejenigen, die den übrigen Winkeln entsprechen, auch dadurch unterscheiden, dass, wenn jene \(=[\lambda]\) gesetzt wird, den Winkeln \(\frac{2P}n,\allowbreak \frac{3P}n,\allowbreak \frac{4P}n\), usw., offenbar die Wurzeln \([2\lambda],\allowbreak [3\lambda],\allowbreak [4\lambda]\), usw., entsprechen. So sieht man im Beispiel von Artikel 353 sofort, dass dem Winkel \(\frac1{19}P\) keine andere Wurzel als \([11]\) und dem Winkel \(\frac{18}{19}P\) die Wurzel \([8]\) entsprechen kann; ebenso entsprechen den Winkeln \(\frac2{19}P,\allowbreak \frac{17}{19}P,\allowbreak \frac3{19}P,\allowbreak \frac{16}{19}P\), usw., die Wurzeln \([3],\allowbreak [16],\allowbreak [14],\allowbreak [5]\), usw. Im Beispiel von Artikel 354 entspricht dem Winkel \(\frac1{17}P\) offenbar die Wurzel \([1]\), dem Winkel \(\frac2{17}P\) die Wurzel \([2]\), usw. Auf diese Weise sind also die Kosinus und Sinus der Winkel \(\frac Pn,\allowbreak \frac{2P}n\), usw., vollständig bestimmt.
\SourceLeaf{460}

\clearpage
\begingroup\abovedisplayskip=6pt plus2pt minus1pt \belowdisplayskip=6pt plus2pt minus1pt \abovedisplayshortskip=0pt plus1pt \belowdisplayshortskip=3pt plus1pt minus1pt
\Needspace{9\baselineskip}\begin{center}\itshape \textit{Tangens, Kotangens, Sekans und Kosekans werden aus Sinus und Kosinus ohne Division abgeleitet.}\end{center}

\Needspace{6\baselineskip}\Article{362}
Was die übrigen trigonometrischen Funktionen dieser Winkel angeht, so ließen sie sich aus den entsprechenden Kosinus und Sinus mit den allgemein bekannten Methoden leicht ableiten: nämlich die Sekans- und Tangenswerte, indem man die Einheit und die Sinus durch die Kosinus dividiert, sowie die Kosekans- und Kotangenswerte, indem man die Einheit und die Kosinus durch die Sinus dividiert. Bequemer erhält man jedoch dasselbe meist mit den folgenden Formeln, ohne Divisionen, allein durch Additionen. Es sei \(\omega\) irgendeiner der Winkel \(\frac Pn,\allowbreak \frac{2P}n\ldots\frac{(n-1)P}n\), und es sei \(\cos\omega+i\sin\omega=R\), sodass \(R\) eine der Wurzeln \(\Omega\) ist; dabei gilt \[\begin{aligned}\cos\omega&=\tfrac12(R+\tfrac1R)=\frac{1+RR}{2R},\\\sin\omega&=\tfrac1{2i}(R-\tfrac1R)=\frac{i(1-RR)}{2R}\end{aligned}\] Daraus folgt \[\begin{gathered}\sec\omega=\frac{2R}{1+RR}.\quad\operatorname{tang}\omega=\frac{i(1-RR)}{1+RR},\\\operatorname{cosec}\omega=\frac{2Ri}{RR-1},\quad\operatorname{cotang}\omega=\frac{i(RR+1)}{RR-1}\end{gathered}\] Nun wollen wir zeigen, wie man die Zähler dieser vier Brüche so umformen kann, dass sie durch ihre Nenner teilbar werden.

I. Wegen \(R=R^{n+1}=R^{2n+1}\) wird \(2R=R+R^{2n+1}\), welcher Ausdruck offenbar durch \(1+RR\) teilbar ist, da \(n\) ungerade ist. Daraus folgt \[\sec\omega=R-R^3+R^5-R^7\ldots+R^{2n-1}\] und daher (da wegen \(\sin\omega=-\sin(2n-1)\omega,\allowbreak \ \sin3\omega=-\sin(2n-3)\omega\), usw., offenbar \(\sin\omega-\sin3\omega+\sin5\omega\ldots+\sin(2n-1)\omega=0\) gilt) \[\sec\omega=\cos\omega-\cos3\omega+\cos5\omega\ldots+\cos(2n-1)\omega\] oder schließlich (da \(\cos\omega=\cos(2n-1)\omega,\allowbreak \ \cos3\omega=\cos(2n-3)\omega\), usw.), \[=2(\cos\omega-\cos3\omega+\cos5\omega\ldots\mp\cos(n-2)\omega)\pm\cos n\omega\] wobei das obere oder untere Vorzeichen gilt, je nachdem \(n\) die Form \(4k+1\) oder \(4k+3\) hat. Offenbar lässt sich diese Formel auch so darstellen: \[\sec\omega=\pm(1-2\cos2\omega+2\cos4\omega\ldots\pm2\cos(n-1)\omega)\]

II. Setzt man ebenso \(1-R^{2n+2}\) für \(1-RR\) ein, so ergibt sich
\SourceLeaf{461}
\[\operatorname{tang}\omega=i(1-RR+R^4-R^6\ldots-R^{2n})\] oder (da \(1-R^{2n}=0,\allowbreak \ RR-R^{2n-2}=2i\sin2\omega,\allowbreak \ R^4-R^{2n-4}=2i\sin4\omega\), usw.), \[\operatorname{tang}\omega=2(\sin2\omega-\sin4\omega+\sin6\omega\ldots\mp\sin(n-1)\omega)\]

III. Da \(1+RR+R^4\ldots+R^{2n-2}=0\) gilt, wird \[\begin{aligned}n&=n-1-RR-R^4\ldots R^{2n-2}\\&=(1-1)+(1-RR)+(1-R^4)\ldots+(1-R^{2n-2})\end{aligned}\] und jeder einzelne Teil dieser Summe ist durch \(1-RR\) teilbar. Daraus folgt \[\begin{aligned}\frac n{1-RR}&=1+(1+RR)+(1+RR+R^4)\ldots\\&\quad+(1+RR+R^4\ldots+R^{2n-4})\\&=(n-1)+(n-2)RR+(n-3)R^4\ldots+R^{2n-4}\end{aligned}\] sodass man durch Multiplikation mit \(2\), Subtraktion von \[0=(n-1)(1+RR+R^4\ldots+R^{2n-2})\] und erneute Multiplikation mit \(R\) \[\begin{aligned}\frac{2nR}{1-RR}&=(n-1)R+(n-3)R^3+(n-5)R^5\ldots\\&\quad-(n-3)R^{2n-3}-(n-1)R^{2n-1}\end{aligned}\] erhält, woraus sich sofort ergibt: \[\begin{aligned}\operatorname{cosec}\omega&=\frac1n\bigl((n-1)\sin\omega+(n-3)\sin3\omega\ldots\\&\qquad\qquad-(n-1)\sin(2n-1)\omega\bigr)\\&=\frac2n\bigl((n-1)\sin\omega+(n-3)\sin3\omega\\&\qquad\qquad+\text{usw.}+2\sin(n-2)\omega\bigr)\end{aligned}\] Diese Formel lässt sich auch so darstellen: \[\operatorname{cosec}\omega=-\frac2n(2\sin2\omega+4\sin4\omega+6\sin6\omega\ldots+(n-1)\sin(n-1)\omega)\]

IV. Durch Multiplikation des oben angegebenen Wertes von \(\frac n{1-RR}\) mit \(1+RR\) und Subtraktion von \[0=(n-1)(1+RR+R^4\ldots+R^{2n-2})\] ergibt sich \[\frac{n(1+RR)}{1-RR}=(n-2)RR+(n-4)R^4+(n-6)R^6\ldots-(n-2)R^{2n-2}\]
\SourceLeaf{462}
woraus sofort folgt: \[\begin{aligned}\operatorname{cotang}\omega&=\frac1n\bigl((n-2)\sin2\omega+(n-4)\sin4\omega\\&\qquad+(n-6)\sin6\omega\ldots-(n-2)\sin(n-2)\omega\\&=\frac2n((n-2)\sin2\omega+(n-4)\sin4\omega\ldots\\&\qquad+3\sin(n-3)\omega+\sin(n-1)\omega)\end{aligned}\] Diese Formel lässt sich auch folgendermaßen darstellen: \[\operatorname{cotang}\omega=-\frac2n(\sin\omega+3\sin3\omega\ldots+(n-2)\sin(n-2)\omega)\]\endgroup

\clearpage
%% ---- begin sections/seventh_section_363_364.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Eine Methode, den Grad der Gleichungen für trigonometrische Funktionen schrittweise zu senken.}\end{center}

\Needspace{6\baselineskip}\Article{363}
Wie sich unter der Voraussetzung \(n-1=ef\) die Funktion \(X\) in \(e\) Faktoren vom Grad \(f\) zerlegen lässt, sobald die Werte aller \(e\) Summen von \(f\) Gliedern bekannt sind (Artikel 348), so lässt sich dann auch, wenn man voraussetzt, dass \(Z=0\) eine Gleichung vom Grad \(n-1\) ist, deren Wurzeln die Sinus oder beliebige andere trigonometrische Funktionen der Winkel \(\frac Pn,\allowbreak \frac{2P}n\ldots\frac{(n-1)P}n\) sind, die Funktion \(Z\) in \(e\) Faktoren vom Grad \(f\) zerlegen. Die Hauptpunkte dieses Verfahrens sind die folgenden.

Es bestehe \(\Omega\) aus den \(e\) Perioden von \(f\) Gliedern \((f,1)=P,\allowbreak P^{\prime}.P^{\prime\prime}\), usw.; die Periode \(P\) aus den Wurzeln \([1],\allowbreak [a],\allowbreak [b],\allowbreak [c]\), usw.; \(P^{\prime}\) aus \([a^{\prime}],\allowbreak [b^{\prime}],\allowbreak [c^{\prime}]\), usw.; \(P^{\prime\prime}\) aus \([a^{\prime\prime}],\allowbreak [b^{\prime\prime}],\allowbreak [c^{\prime\prime}]\), usw., usw. Der Wurzel \([1]\) entspreche der Winkel \(\omega\), also den Wurzeln \([a],\allowbreak [b]\), usw., die Winkel \(a\omega,\allowbreak b\omega\), usw., den Wurzeln \([a^{\prime}],\allowbreak [b^{\prime}]\), usw., die Winkel \(a^{\prime}\omega,\allowbreak b^{\prime}\omega\), usw., und den Wurzeln \([a^{\prime\prime}],\allowbreak [b^{\prime\prime}]\), usw., die Winkel \(a^{\prime\prime}\omega,\allowbreak b^{\prime\prime}\omega\), usw., usw. Dann erkennt man leicht, dass alle diese Winkel zusammengenommen mit den Winkeln \(\frac Pn,\allowbreak \frac{2P}n,\allowbreak \frac{3P}n\ldots\frac{(n-1)P}n\) hinsichtlich der trigonometrischen Funktionen\HistoricalNote{*)}{In dieser Hinsicht stimmen zwei Winkel überein, deren Differenz dem ganzen Kreisumfang oder irgendeinem Vielfachen davon gleich ist. Solche Winkel könnten wir \textit{nach dem Kreisumfang kongruent} nennen, wenn man die Kongruenz in einem etwas weiteren Sinne verstehen wollte.} übereinstimmen. Bezeichnet man daher die betreffende Funktion durch das dem Winkel vorangestellte Zeichen \(\varphi\) und setzt das Produkt aus den \(e\) Faktoren \[x-\varphi\omega,\quad x-\varphi a\omega,\quad x-\varphi b\omega\quad\text{usw.}\] \(=Y\), das Produkt aus \(x-\varphi a^{\prime}\omega,\allowbreak x-\varphi b^{\prime}\omega\), usw., \(=Y^{\prime}\), das Produkt aus \(x-\varphi a^{\prime\prime}\omega,\allowbreak x-\varphi b^{\prime\prime}\omega\), usw., \(=Y^{\prime\prime}\), und so weiter, so ist notwendig das Produkt \(YY^{\prime}Y^{\prime\prime}\ldots=Z\). Nun bleibt zu zeigen, dass sich alle Koeffizienten in den Funktionen \(Y,\allowbreak Y^{\prime},\allowbreak Y^{\prime\prime}\), usw., auf eine Form wie
\SourceLeaf{463}
\[A+B(f,1)+C(f,g)+D(f,gg)\ldots+L(f,g^{e-1})\] zurückführen lassen. Danach sind offenbar alle als bekannt anzusehen, sobald die Werte aller Summen von \(f\) Gliedern bekannt sind. Dies werden wir folgendermaßen erreichen.

Wie \(\cos\omega=\tfrac12[1]+\tfrac12[1]^{n-1},\allowbreak \ \sin\omega=-\tfrac12i[1]+\tfrac12i[1]^{n-1}\), so lassen sich nach dem vorigen Artikel auch die übrigen trigonometrischen Funktionen des Winkels \(\omega\) auf eine Form wie \(\mathfrak A+\mathfrak B[1]+\mathfrak C[1]^2+\mathfrak D[1]^3+\text{usw.}\) zurückführen. Man erkennt ohne Schwierigkeit, dass die Funktion des Winkels \(k\omega\) dann \(=\mathfrak A+\mathfrak B[k]+\mathfrak C[k]^2+\mathfrak D[k]^3+\text{usw.}\) wird, wobei \(k\) eine beliebige ganze Zahl bezeichnet. Da nun jeder Koeffizient in \(Y\) ein symmetrisches Polynom in \(\varphi\omega,\allowbreak \varphi a\omega,\allowbreak \varphi b\omega\), usw., ist, ist klar: Setzt man für diese Größen ihre Werte ein, so wird jeder Koeffizient ein symmetrisches Polynom in \([1],\allowbreak [a],\allowbreak [b]\), usw.; daher lassen sie sich nach Artikel 347 auf die Form \(A+B(f,1)+C(f,g)+\text{usw.}\) zurückführen. Mit genau derselben Begründung kann man auch alle Koeffizienten in \(Y^{\prime},\allowbreak Y^{\prime\prime}\), usw., auf eine ähnliche Form zurückführen. \textit{Q. E. D.}

\Needspace{6\baselineskip}\Article{364}
Zum Problem des vorigen Artikels fügen wir noch einige Beobachtungen hinzu.

I. Da die einzelnen Koeffizienten in \(Y^{\prime}\) Funktionen der in der Periode \(P^{\prime}\) (die man \(=(f,a^{\prime})\) setzen darf) enthaltenen Wurzeln sind, die mit den durch die entsprechenden Koeffizienten gegebenen Funktionen der Wurzeln in \(P\) in \(Y\) übereinstimmen, ist aus Artikel 347 klar, dass sich \(Y^{\prime}\) aus \(Y\) ableiten lässt, wenn man überall in \(Y\) für \((f,1),\allowbreak (f,g),\allowbreak (f,gg)\), usw., der Reihe nach \((f,a^{\prime}),\allowbreak (f,a^{\prime}g),\allowbreak (f,a^{\prime}gg)\), usw., einsetzt. Ebenso wird \(Y^{\prime\prime}\) aus \(Y\) abgeleitet, indem man überall in \(Y\) für \((f,1),\allowbreak (f,g),\allowbreak (f,gg)\), usw., der Reihe nach \((f,a^{\prime\prime}),\allowbreak (f,a^{\prime\prime}g),\allowbreak (f,a^{\prime\prime}gg)\), usw., usw., einsetzt. Sobald also die Funktion \(Y\) entwickelt ist, folgen die übrigen Funktionen \(Y^{\prime},\allowbreak Y^{\prime\prime}\), usw., daraus ohne Schwierigkeit.

II. Setzt man \[Y=x^f-\alpha x^{f-1}+\varbeta x^{f-2}-\text{usw.}\] voraus, so sind die Koeffizienten \(\alpha,\allowbreak \varbeta\), usw., der Reihe nach die Summe der Wurzeln der Gleichung \(Y=0\quad \text{d.\,h.}\) der Größen \(\varphi\omega,\allowbreak \varphi a\omega,\allowbreak \varphi b\omega\), usw., die Summe der Produkte aus je zweien und so weiter. Meist erhält man diese Koeffizienten aber viel bequemer mit einer der in Artikel 349 angegebenen ähnlichen Methode, indem man die Summe der Wurzeln \(\varphi\omega,\allowbreak \varphi a\omega,\allowbreak \varphi b\omega\), usw., die Summe ihrer Quadrate,
\SourceLeaf{464}
Kuben, usw., berechnet und daraus nach dem Newtonschen Satz jene Koeffizienten ableitet. — Bezeichnet \(\varphi\) den Tangens, Sekans, Kotangens oder Kosekans, so gibt es noch weitere Abkürzungen, die wir hier jedoch ohne Erörterung übergehen.

III. Besondere Betrachtung verdient der Fall, dass \(f\) gerade ist und daher jede Periode \(P,\allowbreak P^{\prime},\allowbreak P^{\prime\prime}\), usw., aus \(\tfrac12f\) Perioden von je zwei Gliedern besteht. Es bestehe \(P\) aus \((2,1),\allowbreak (2,\mathfrak{a}),\allowbreak (2,\mathfrak{b}),\allowbreak (2,\mathfrak{c})\), usw. Dann stimmen die Zahlen \(1,\allowbreak \mathfrak{a},\allowbreak \mathfrak{b},\allowbreak \mathfrak{c}\), usw., und \(n-1,\allowbreak n-\mathfrak{a}.n-\mathfrak{b},\allowbreak n-\mathfrak{c}\), usw., zusammengenommen mit \(1,\allowbreak a,\allowbreak b,\allowbreak c\), usw., überein oder sind ihnen wenigstens (was hier auf dasselbe hinausläuft) modulo \(n\) kongruent. Es gilt aber \(\varphi(n-1)\omega=\pm\varphi\omega,\allowbreak \ \varphi(n-\mathfrak{a})\omega=\pm\varphi \mathfrak{a}\omega\), usw., wobei die oberen Vorzeichen gelten, wenn \(\varphi\) den Kosinus oder Sekans bezeichnet, die unteren, wenn \(\varphi\) den Sinus, Tangens, Kotangens oder Kosekans bezeichnet. Daraus folgt, dass in den ersten beiden Fällen unter den Faktoren, aus denen \(Y\) besteht, stets je zwei gleich sind und daher \(Y\) ein Quadrat ist, und zwar \(Y=yy\), wenn \(y\) gleich dem folgenden Produkt gesetzt wird: \[x-\varphi\omega,\ x-\varphi \mathfrak{a}\omega,\ x-\varphi \mathfrak{b}\omega\text{ usw.}\]

Ebenso sind in denselben Fällen die übrigen Funktionen \(Y^{\prime},\allowbreak Y^{\prime\prime}\), usw., Quadrate. Setzt man nämlich voraus, dass \(P^{\prime}\) aus \((2,\mathfrak{a}^{\prime}),\allowbreak (2,\mathfrak{b}^{\prime}),\allowbreak (2,\mathfrak{c}^{\prime})\), usw., \(P^{\prime\prime}\) aus \((2,\mathfrak{a}^{\prime\prime}),\allowbreak (2,\mathfrak{b}^{\prime\prime}),\allowbreak (2,\mathfrak{c}^{\prime\prime})\), usw., usw., besteht und dass das Produkt aus \(x-\varphi \mathfrak{a}^{\prime}\omega,\allowbreak x-\varphi \mathfrak{b}^{\prime}\omega,\allowbreak x-\varphi \mathfrak{c}^{\prime}\omega\), usw., \(=y^{\prime}\), das Produkt aus \(x-\varphi \mathfrak{a}^{\prime\prime}\omega,\allowbreak x-\varphi \mathfrak{b}^{\prime\prime}\omega\), usw., \(=y^{\prime\prime}\) ist, und so weiter, so wird \(Y^{\prime}=y^{\prime}y^{\prime},\allowbreak \ Y^{\prime\prime}=y^{\prime\prime}y^{\prime\prime}\), usw. Auch die Funktion \(Z\) ist dann ein Quadrat (vgl. oben Artikel 337), dessen Quadratwurzel gleich dem Produkt aus \(y,\allowbreak y^{\prime},\allowbreak y^{\prime\prime}\), usw., ist. Ferner erkennt man leicht, dass \(y^{\prime},\allowbreak y^{\prime\prime}\), usw., ebenso aus \(y\) abgeleitet werden, wie wir oben in I gesagt haben, dass \(Y^{\prime},\allowbreak Y^{\prime\prime}\), usw., aus \(Y\) folgen. Auch jeder Koeffizient in \(y\) lässt sich auf die Form \[A+B(f,1)+C(f,g)+\text{usw.}\] zurückführen, da die Summen der einzelnen Potenzen der Wurzeln der Gleichung \(y=0\) offenbar die Hälften der Potenzen der Wurzeln der Gleichung \(Y=0\) sind und sich somit auf eine solche Form zurückführen lassen. In den letzten vier Fällen dagegen ist \(Y\) das Produkt aus den Faktoren \[xx-(\varphi\omega)^2,\ xx-(\varphi \mathfrak{a}\omega)^2,\ xx-(\varphi \mathfrak{b}\omega)^2\text{ usw.}\] und hat daher die Form \[x^f-\lambda x^{f-2}+\mu x^{f-4}-\text{usw.}\] Offenbar lassen sich die Koeffizienten \(\lambda,\allowbreak \mu\), usw., aus den Summen der Quadrate, vierten Potenzen, usw., der Wur\SourceLeaf{465}zeln \(\varphi\omega,\allowbreak \varphi \mathfrak{a}\omega,\allowbreak \varphi \mathfrak{b}\omega\), usw., ableiten; und ebenso verhalten sich die Funktionen \(Y^{\prime},\allowbreak Y^{\prime\prime}\), usw.

\textit{Beispiel} I. Es sei \(n=17,\allowbreak f=8\), und \(\varphi\) bezeichne den Kosinus. Daraus folgt \[\begin{aligned}Z=\bigl(&x^8+\tfrac12x^7-\tfrac74x^6-\tfrac34x^5+\tfrac{15}{16}x^4\\&+\tfrac5{16}x^3-\tfrac5{32}xx-\tfrac1{32}x+\tfrac1{256}\bigr)^2\end{aligned}\] und man muss daher \(\surd Z\) in zwei Faktoren vierten Grades \(y,\allowbreak y^{\prime}\) zerlegen. Die Periode \(P=(8,1)\) besteht aus \((2,1),\allowbreak (2,9),\allowbreak (2,13),\allowbreak (2,15)\), weshalb \(y\) das Produkt aus den Faktoren \[x-\varphi\omega,\ x-\varphi9\omega,\ x-\varphi13\omega,\ x-\varphi15\omega\] ist. Setzt man \(\tfrac12[k]+\tfrac12[n-k]\) für \(\varphi k\omega\) ein, so findet man \[\begin{gathered}\varphi\omega+\varphi9\omega+\varphi13\omega+\varphi15\omega=\tfrac12(8,1),\\(\varphi\omega)^2+(\varphi9\omega)^2+(\varphi13\omega)^2+(\varphi15\omega)^2=2+\tfrac14(8,1)\end{gathered}\] Ebenso ist die Summe der Kuben \(=\tfrac38(8,1)+\tfrac18(8,3)\), die Summe der vierten Potenzen \(=1\tfrac12+\tfrac5{16}(8,1)\). Bestimmt man hieraus nach dem Newtonschen Satz die Koeffizienten in \(y\), so ergibt sich \[\begin{aligned}y&=x^4-\tfrac12(8,1)x^3+\tfrac14((8,1)+2(8,3))xx\\&\quad-\tfrac18((8,1)+3(8,3))x+\tfrac1{16}((8,1)+(8,3))\end{aligned}\] Dagegen wird \(y^{\prime}\) aus \(y\) abgeleitet, indem man \((8,1)\) mit \((8,3)\) vertauscht. Setzt man also für \((8,1),\allowbreak (8,3)\) die Werte \(-\tfrac12+\tfrac12\surd17,\allowbreak -\tfrac12-\tfrac12\surd17\) ein, so ergibt sich \[\begin{aligned}y&=x^4+(\tfrac14-\tfrac14\surd17)x^3-(\tfrac38+\tfrac18\surd17)xx\\&\quad+(\tfrac14+\tfrac18\surd17)x-\tfrac1{16}\end{aligned}\] \[\begin{aligned}y^{\prime}&=x^4+(\tfrac14+\tfrac14\surd17)x^3-(\tfrac38-\tfrac18\surd17)xx\\&\quad+(\tfrac14-\tfrac18\surd17)x-\tfrac1{16}\end{aligned}\] Ebenso lässt sich \(\surd Z\) in vier Faktoren zweiten Grades zerlegen, deren erster \((x-\varphi\omega)(x-\varphi13\omega)\), zweiter \((x-\varphi9\omega)(x-\varphi15\omega)\), dritter \((x-\varphi3\omega)(x-\varphi5\omega)\) und vierter \((x-\varphi10\omega)(x-\varphi11\omega)\) ist. Alle Koeffizienten dieser Faktoren können durch die vier Summen \((4,1),\allowbreak (4,9),\allowbreak (4,3),\allowbreak (4,10)\) ausgedrückt werden. Offenbar ist aber das Produkt aus dem ersten und zweiten Faktor \(y\), das Produkt aus dem dritten und vierten \(y^{\prime}\).

\textit{Beispiel} II. Soll bei unveränderten übrigen Voraussetzungen \(\varphi\) den Sinus bezeichnen, sodass \[\begin{aligned}Z&=x^{16}-\tfrac{17}4x^{14}+\tfrac{119}{16}x^{12}-\tfrac{221}{32}x^{10}\\&\quad+\tfrac{935}{256}x^8-\tfrac{561}{512}x^6+\tfrac{357}{2048}x^4-\tfrac{51}{4096}xx+\tfrac{17}{65536}\end{aligned}\] in zwei Faktoren achten Grades \(y,\allowbreak y^{\prime}\) zu zerlegen ist, so ist \(y\) das Produkt aus
\SourceLeaf{466}
vier quadratischen Faktoren \[xx-(\varphi\omega)^2,\ xx-(\varphi9\omega)^2,\ xx-(\varphi13\omega)^2,\ xx-(\varphi15\omega)^2\] Da nun \(\varphi k\omega=-\tfrac12i[k]+\tfrac12i[n-k]\), wird \[\begin{aligned}(\varphi k\omega)^2&=-\tfrac14[2k]+\tfrac12[n]-\tfrac14[2n-2k]\\&=\tfrac12-\tfrac14[2k]-\tfrac14[2n-2k]\end{aligned}\] Hieraus ergibt sich für die Summe der Quadrate der Wurzeln \(\varphi\omega,\allowbreak \varphi9\omega,\allowbreak \varphi13\omega.\varphi15\omega\) der Wert \(2-\tfrac14(8,1)\), für die Summe ihrer vierten Potenzen \(=\tfrac32-\tfrac3{16}(8,1)\), für die Summe ihrer sechsten Potenzen \(=\tfrac54-\tfrac9{64}(8,1)-\tfrac1{64}(8,3)\) und für die Summe ihrer achten Potenzen \(\tfrac{35}{32}-\tfrac{27}{256}(8,1)-\tfrac1{32}(8,3)\). Daraus folgt \[\begin{aligned}y={}&x^8-(2-\tfrac14(8,1))x^6\\&+(\tfrac32-\tfrac5{16}(8,1)+\tfrac18(8,3))x^4\\&-(\tfrac12-\tfrac9{64}(8,1)+\tfrac5{64}(8,3))xx\\&+\tfrac1{16}-\tfrac5{256}(8,1)+\tfrac3{256}(8,3)\end{aligned}\] Man leitet \(y^{\prime}\) aus \(y\) durch Vertauschung von \((8,1),\allowbreak (8,3)\) ab, sodass man durch Einsetzen der Werte dieser Summen \[\begin{aligned}y&=x^8-(\tfrac{17}8-\tfrac18\surd17)x^6+(\tfrac{51}{32}-\tfrac7{32}\surd17)x^4\\&\quad-(\tfrac{17}{32}-\tfrac7{64}\surd17)xx+\tfrac{17}{256}-\tfrac1{64}\surd17\end{aligned}\] \[\begin{aligned}y^{\prime}&=x^8-(\tfrac{17}8+\tfrac18\surd17)x^6+(\tfrac{51}{32}+\tfrac7{32}\surd17)x^4\\&\quad-(\tfrac{17}{32}+\tfrac7{64}\surd17)xx+\tfrac{17}{256}+\tfrac1{64}\surd17\end{aligned}\] erhält. Ebenso lässt sich \(Z\) in vier Faktoren zerlegen, deren Koeffizienten durch Summen von vier Gliedern ausgedrückt werden können; dabei ist das Produkt aus zweien \(y\) und das Produkt aus den beiden übrigen \(y^{\prime}\).

\clearpage
%% ---- begin sections/seventh_section_365_366.tex (inlined; the line after its last line continues the line that input it)
\Needspace{9\baselineskip}\begin{center}\textit{Teilungen des Kreises, die sich durch quadratische Gleichungen oder durch\\geometrische Konstruktionen ausführen lassen.}\end{center}

\Needspace{6\baselineskip}\Article{365}
Durch die vorstehenden Untersuchungen haben wir also die Teilung des Kreises in \(n\) Teile, wenn \(n\) eine Primzahl ist, auf die Lösung so vieler Gleichungen zurückgeführt, wie es Faktoren gibt, in die sich die Zahl \(n-1\) zerlegen lässt; die Grade dieser Gleichungen werden durch die Größe der Faktoren bestimmt. Ist daher \(n-1\) eine Potenz der Zahl 2, was für die Werte 3, 5, 17, 257, 65537, usw., von \(n\) eintritt, so führt die Teilung des Kreises auf lauter quadratische Gleichungen, und die trigonometrischen Funktionen der Winkel \(\frac Pn,\allowbreak \frac{2P}n\), usw., lassen sich durch mehr oder weniger komplizierte Quadratwurzeln (je nach der Größe von \(n\)) ausdrücken. In diesen Fällen lässt sich also die Teilung des Kreises in \(n\) Teile oder die Zeichnung eines regelmäßigen Vielecks mit \(n\) Seiten offenbar durch geometrische Kon\SourceLeaf{467}struktionen ausführen. So erhält man \(\text{z.\,B.}\) für \(n=17\) aus den Artikeln 354 und 361 leicht den folgenden Ausdruck für den Kosinus des Winkels \(\tfrac1{17}P\): \[\begin{aligned}&-\tfrac1{16}+\tfrac1{16}\surd17+\tfrac1{16}\surd(34-2\surd17)\\&\quad+\tfrac18\surd(17+3\surd17-\surd(34-2\surd17)\\&\qquad\qquad-2\surd(34+2\surd17))\end{aligned}\] Die Kosinus der Vielfachen dieses Winkels haben eine ähnliche Form, die Sinus aber ein Wurzelzeichen mehr. Es ist wahrlich sehr verwunderlich, dass, obwohl schon zu Euklids Zeiten die geometrische Teilbarkeit des Kreises in drei und fünf Teile bekannt war, diesen Entdeckungen während eines Zeitraums von 2000 Jahren nichts hinzugefügt wurde und alle Geometer es als gewiss verkündeten, dass sich außer diesen Teilungen und denjenigen, die sich von selbst daraus ergeben, nämlich den Teilungen in \(15,\allowbreak 3.2^\mu,\allowbreak 5.2^\mu,\allowbreak 15.2^\mu\) sowie in \(2^\mu\) Teile, keine weiteren durch geometrische Konstruktionen ausführen ließen. — Ferner lässt sich leicht beweisen, dass, wenn die Primzahl \(n\) \(=2^m+1\) ist, auch der Exponent \(m\) keine anderen Primfaktoren als die Zahl 2 enthalten kann und daher entweder \(=1\) oder \(=2\) oder einer höheren Potenz der Zahl 2 gleich sein muss. Wäre nämlich \(m\) durch irgendeine ungerade Zahl \(\zeta\) (größer als die Einheit) teilbar und \(m=\zeta\eta\), so wäre \(2^m+1\) durch \(2^\eta+1\) teilbar und daher notwendig zusammengesetzt. Alle Werte von \(n\), bei denen wir auf bloß quadratische Gleichungen geführt werden, sind also in der Form \(2^{2^\nu}+1\) enthalten; so erhält man die fünf Zahlen 3, 5, 17, 257, 65537, wenn man \(\nu=0,\allowbreak 1,\allowbreak 2,\allowbreak 3,\allowbreak 4\) oder \(m=1,\allowbreak 2,\allowbreak 4,\allowbreak 8,\allowbreak 16\) setzt. Keineswegs lässt sich aber die Teilung des Kreises für \textit{alle} in dieser Form enthaltenen Zahlen geometrisch ausführen, sondern nur für diejenigen, die Primzahlen sind. Zwar hatte Fermat, durch Induktion irregeführt, behauptet, alle in dieser Form enthaltenen Zahlen müssten Primzahlen sein; doch bemerkte der berühmte Euler als Erster, dass diese Regel schon für \(\nu=5\) oder \(m=32\) falsch ist, da die Zahl \(2^{32}+1=4294967297\) den Faktor 641 enthält.

Enthält dagegen \(n-1\) andere Primfaktoren als 2, so gelangen wir immer zu höheren Gleichungen: nämlich zu einer oder mehreren kubischen Gleichungen, wenn 3 einmal oder mehrmals unter den Primfaktoren von \(n-1\) vorkommt, zu Gleichungen fünften Grades, wenn \(n-1\) durch 5 teilbar ist, und so weiter; \textsc{und wir können mit voller Strenge beweisen, dass sich diese höheren Gleichungen in keiner Weise vermeiden oder auf niedrigere zurückführen lassen,} auch wenn uns die Grenzen dieses Werkes nicht erlauben, diesen Beweis hier zu geben. Wir glaubten dennoch, darauf hinweisen zu müssen, damit niemand hoffe, noch andere Teilungen als die von unserer Theorie nahegelegten, \(\text{z.\,B.}\) Teilungen in 7, 11, 13, 19, usw., Teile, auf geometrische Konstruktionen zurückzuführen und seine Zeit unnütz vergeude.
\SourceLeaf{468}

\Needspace{6\baselineskip}\Article{366}
Soll der Kreis in \(a^\alpha\) Teile geteilt werden, wobei \(a\) eine Primzahl bezeichnet, so lässt sich dies offenbar geometrisch ausführen, wenn \(a=2\), aber für keinen anderen Wert von \(a\), sofern \(\alpha>1\). Denn dann muss man außer den Gleichungen, die zur Teilung in \(a\) Teile erforderlich sind, notwendig noch \(\alpha-1\) weitere Gleichungen vom Grad \(a\) lösen; auch diese lassen sich in keiner Weise vermeiden oder im Grad senken. Die Grade der notwendigen Gleichungen lassen sich also allgemein aus den Primfaktoren der Zahl \((a-1)a^{\alpha-1}\) erkennen (also auch im Fall \(\alpha=1\)).

Soll schließlich der Kreis in \(N=a^\alpha b^\beta c^\gamma\ldots\) Teile geteilt werden, wobei \(a,\allowbreak b,\allowbreak c\), usw., verschiedene Primzahlen bezeichnen, so genügt es, die Teilungen in \(a^\alpha,\allowbreak b^\beta,\allowbreak c^\gamma\), usw., Teile ausgeführt zu haben (Artikel 336). Um daher die Grade der hierzu nötigen Gleichungen zu erkennen, muss man die Primfaktoren der Zahlen \[(a-1)a^{\alpha-1},\quad(b-1)b^{\beta-1},\quad(c-1)c^{\gamma-1}\ \text{usw.}\] oder, was hier auf dasselbe hinausläuft, ihres Produkts betrachten. Man beachte, dass dieses Produkt die Anzahl der Zahlen ausdrückt, die zu \(N\) teilerfremd und kleiner als diese Zahl sind (Artikel 38). Geometrisch lässt sich die Teilung also nur dann ausführen, wenn diese Anzahl eine Zweierpotenz ist; enthält sie dagegen andere Primfaktoren als \(2\), etwa \(p,\allowbreak p^{\prime}\), usw., so lassen sich Gleichungen vom Grad \(p,\allowbreak p^{\prime}\), usw., in keiner Weise vermeiden. Daraus folgt allgemein: Damit sich der Kreis geometrisch in \(N\) Teile teilen lässt, muss \(N\) \textit{entweder} \(2\) oder eine höhere Potenz von \(2\), \textit{oder} eine Primzahl der Form \(2^m+1\), \textit{oder} ein Produkt mehrerer solcher Primzahlen, \textit{oder} das Produkt aus einer oder mehreren solchen Primzahlen mit \(2\) oder einer höheren Potenz von \(2\) sein. Kürzer gesagt darf \(N\) weder einen ungeraden Primfaktor enthalten, der nicht die Form \(2^m+1\) hat, noch irgendeinen Primfaktor der Form \(2^m+1\) mehr als einmal. Solche Werte von \(N\) unterhalb von \(300\) sind die folgenden \(38\): \(2,\allowbreak 3,\allowbreak 4,\allowbreak 5,\allowbreak 6,\allowbreak 8,\allowbreak 10,\allowbreak 12,\allowbreak 15,\allowbreak 16,\allowbreak 17,\allowbreak 20,\allowbreak 24,\allowbreak 30,\allowbreak 32,\allowbreak 34,\allowbreak 40,\allowbreak 48,\allowbreak 51,\allowbreak 60,\allowbreak 64,\allowbreak 68,\allowbreak 80,\allowbreak 85,\allowbreak 96,\allowbreak 102,\allowbreak 120,\allowbreak 128,\allowbreak 136,\allowbreak 160,\allowbreak 170,\allowbreak 192,\allowbreak 204,\allowbreak 240,\allowbreak 255,\allowbreak 256,\allowbreak 257,\allowbreak 272.\)
\SourceLeaf{469}

\clearpage
\pdfbookmark[0]{Nachträge}{de-addenda}\hypertarget{de-addenda}{}\zlabel{de-addenda}
%% ---- begin sections/addenda.tex (inlined; the line after its last line continues the line that input it)
\clearpage
\SourceLeaf{470}

\Needspace{9\baselineskip}\begin{center}NACHTRÄGE.\end{center}
\BookRule{0.15\linewidth}
\textit{Zu Artikel} 28. Die unbestimmte Gleichung \(ax=by\pm1\) wurde nicht zuerst vom berühmten Euler gelöst (wie dort gesagt wird), sondern schon von Bachet de Meziriac, einem Geometer des \(17\). Jahrhunderts und dem berühmten Herausgeber und Kommentator Diophants, dem der berühmte La Grange diese Ehre zugesprochen hat (\textit{Add. à l'Algèbre d'Euler p.} 525, wo zugleich die Art der Methode angegeben ist). Bachet teilte seine Entdeckung in der zweiten Auflage seines Buches \textit{Problèmes plaisans} \textit{et délectables qui se font par les nombres}, 1624, mit; in der ersten Auflage (Lyon 1612), die ich allein einsehen konnte, findet sie sich noch nicht, wird aber bereits angekündigt.

\textit{Zu den Artikeln} 151, 296, 297. Der berühmte Le Gendre hat seinen Beweis in seinem ausgezeichneten Werk \textit{Essai d'une théorie des nombres}, S. 214 ff., erneut dargelegt, jedoch ohne wesentliche Änderung; daher bleibt diese Methode auch weiterhin allen in Artikel 297 vorgebrachten Einwänden ausgesetzt. Der Satz (auf dem eine der Annahmen beruht), dass sich in jeder arithmetischen Folge \(l,\allowbreak l+k,\allowbreak l+2k\), usw., Primzahlen finden, wenn \(k\) und \(l\) keinen gemeinsamen Teiler haben, ist in diesem Werk zwar auf S. 12 ff. ausführlicher betrachtet worden; doch scheint den Anforderungen geometrischer Strenge noch nicht genügt zu sein. Aber auch dann, wenn dieser Satz vollständig bewiesen ist, bleibt die andere Annahme bestehen (dass es Primzahlen der Form \(4n+3\) gibt, für die eine gegebene, positiv genommene Primzahl der Form \(4n+1\) ein quadratischer Nichtrest ist), und ich weiß nicht, ob sie sich \textit{streng} beweisen lässt, ohne das Fundamentaltheorem selbst schon \textit{vorauszusetzen}. Ferner ist zu beachten, dass der berühmte Le Gendre diese letztere Annahme nicht stillschweigend gemacht, sondern sie auch selbst nicht verschwiegen hat, S. 221.
\SourceLeaf{471}

\textit{Zu den Artikeln} 288---293. Über denselben Gegenstand, der hier als besondere Anwendung der Theorie der ternären Formen dargestellt und hinsichtlich Strenge und Allgemeinheit so vollständig behandelt zu sein scheint, dass nichts mehr zu wünschen bleibt, hat der berühmte Le Gendre im dritten Teil seines Werkes auf S. 321---400 eine viel umfangreichere Untersuchung angestellt.\HistoricalNote{*)}{Auch ohne unseren Hinweis werden sich die Leser hüten, unsere ternären Formen mit dem zu verwechseln, was der berühmte Le Gendre \textit{forme trinaire d'un nombre} genannt hat. Mit diesem Ausdruck bezeichnete er nämlich die Zerlegung einer Zahl in drei Quadrate.} Er benutzte ganz andere Prinzipien und Methoden als wir, geriet auf diesem Wege jedoch in mehrere Schwierigkeiten, die es ihm unmöglich machten, die Hauptsätze durch einen strengen Beweis zu stützen. Diese Schwierigkeiten hat er selbst offen angegeben; doch lassen sie sich, wenn wir nicht irren, vielleicht leichter beheben als die Schwierigkeit, dass auch in dieser Untersuchung der eben erwähnte Satz (In jeder arithmetischen Folge, usw.) vorausgesetzt wird, S. 371, am Ende der Anmerkung.

\textit{Zu Artikel} 306 VIII. Im dritten Tausend negativer Determinanten wurden \(37\) irreguläre gefunden, von denen \(18\) den Irregularitätsindex \(2\) und die \(19\) übrigen den Index \(3\) haben.

\clearpage\textit{Zum selben Artikel} X. Die hier gestellte Frage konnte vor Kurzem vollständig gelöst werden. Diese Untersuchung, die mehrere Teile sowohl der höheren Arithmetik als auch der Analysis auf bemerkenswerte Weise erhellt, werden wir so bald wie möglich in der Fortsetzung dieses Werkes mitteilen. Sie hat auch gezeigt, dass der Koeffizient \(m\) in Artikel 304 \(=\gamma\pi=2{,}3458847616\) ist, wobei \(\gamma\) dieselbe Größe wie in Artikel 302 und \(\pi\), wie dort, den halben Umfang eines Kreises vom Radius \(1\) bezeichnet.
\BookRule{0.28\linewidth}

\clearpage
\pdfbookmark[0]{Tabellen I–III}{de-tables12}\hypertarget{de-tables12}{}\zlabel{de-tables12}
%% ---- begin sections/tables_I_II.tex (inlined; the line after its last line continues the line that input it)
\begin{landscape}\thispagestyle{empty}

\SourceLeaf{472}
\centerline{\large TABELLEN.}\smallskip
\vfill\HistoricalFoot{}{59*}\clearpage\thispagestyle{empty}
\SourceLeaf{473}\HistoricalHead{468}{L}{}
\centerline{\textsc{Tabelle I.} (Artikel 58, 91)}\smallskip
\begingroup\centering\fontsize{10}{11}\selectfont\renewcommand{\arraystretch}{0.87}\setlength{\tabcolsep}{4pt}
\begin{tabular}{r||r|*{4}{*{4}{r@{\,}}r}*{3}{r@{\,}}r}\hline
\rule{0pt}{9pt} &  & \(2\). & \(3\). & \(5\). & \(7\). & \(11\) & \(13\). & \(17\). & \(19\). & \(23\). & \(29\) & \(31\). & \(37\). & \(41\). & \(43\). & \(47\) & \(53\). & \(59\). & \(61\). & \(67\). & \(71\) & \(73\). & \(79\). & \(83\). & \(89\)\\\hline
\rule{0pt}{9pt}\(3\) & \(2\) & \(1\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(5\) & \(2\) & \(1\). & \(3\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(7\) & \(3\) & \(2\). & \(1\). & \(5\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(9\) & \(2\) & \(1\). & \(\ast\). & \(5\). & \(4\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(11\) & \(2\) & \(1\). & \(8\). & \(4\). & \(7\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(13\) & \(6\) & \(5\). & \(8\). & \(9\). & \(7\). & \(11\) &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(16\) & \(5\) & \(\ast\). & \(3\). & \(1\). & \(2\). & \(1\) & \(3\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(17\) & \(10\) & \(10\). & \(11\). & \(7\). & \(9\). & \(13\) & \(12\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(19\) & \(10\) & \(17\). & \(5\). & \(2\). & \(12\). & \(6\) & \(13\). & \(8\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(23\) & \(10\) & \(8\). & \(20\). & \(15\). & \(21\). & \(3\) & \(12\). & \(17\). & \(5\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(25\) & \(2\) & \(1\). & \(7\). & \(\ast\). & \(5\). & \(16\) & \(19\). & \(13\). & \(18\). & \(11\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(27\) & \(2\) & \(1\). & \(\ast\). & \(5\). & \(16\). & \(13\) & \(8\). & \(15\). & \(12\). & \(11\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(29\) & \(10\) & \(11\). & \(27\). & \(18\). & \(20\). & \(23\) & \(2\). & \(7\). & \(15\). & \(24\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(31\) & \(17\) & \(12\). & \(13\). & \(20\). & \(4\). & \(29\) & \(23\). & \(1\). & \(22\). & \(21\). & \(27\) &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(32\) & \(5\) & \(\ast\). & \(3\). & \(1\). & \(2\). & \(5\) & \(7\). & \(4\). & \(7\). & \(6\). & \(3\) & \(0\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(37\) & \(5\) & \(11\). & \(34\). & \(1\). & \(28\). & \(6\) & \(13\). & \(5\). & \(25\). & \(21\). & \(15\) & \(27\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  &  & \\
\(41\) & \(6\) & \(26\). & \(15\). & \(22\). & \(39\). & \(3\) & \(31\). & \(33\). & \(9\). & \(36\). & \(7\) & \(28\). & \(32\)\phantom{.} &  &  &  &  &  &  &  &  &  &  &  & \\
\(43\) & \(28\) & \(39\). & \(17\). & \(5\). & \(7\). & \(6\) & \(40\). & \(16\). & \(29\). & \(20\). & \(25\) & \(32\). & \(35\). & \(18\)\phantom{.} &  &  &  &  &  &  &  &  &  &  & \\
\(47\) & \(10\) & \(30\). & \(18\). & \(17\). & \(38\). & \(27\) & \(3\). & \(42\). & \(29\). & \(39\). & \(43\) & \(5\). & \(24\). & \(25\). & \(37\)\phantom{.} &  &  &  &  &  &  &  &  &  & \\
\(49\) & \(10\) & \(2\). & \(13\). & \(41\). & \(\ast\). & \(16\) & \(9\). & \(31\). & \(35\). & \(32\). & \(24\) & \(7\). & \(38\). & \(27\). & \(36\). & \(23\) &  &  &  &  &  &  &  &  & \\
\(53\) & \(26\) & \(25\). & \(9\). & \(31\). & \(38\). & \(46\) & \(28\). & \(42\). & \(41\). & \(39\). & \(6\) & \(45\). & \(22\). & \(33\). & \(30\). & \(8\) &  &  &  &  &  &  &  &  & \\
\(59\) & \(10\) & \(25\). & \(32\). & \(34\). & \(44\). & \(45\) & \(23\). & \(14\). & \(22\). & \(27\). & \(4\) & \(7\). & \(41\). & \(2\). & \(13\). & \(53\) & \(28\)\phantom{.} &  &  &  &  &  &  &  & \\
\(61\) & \(10\) & \(47\). & \(42\). & \(14\). & \(23\). & \(45\) & \(20\). & \(49\). & \(22\). & \(39\). & \(25\) & \(13\). & \(33\). & \(18\). & \(41\). & \(40\) & \(51\). & \(17\)\phantom{.} &  &  &  &  &  &  & \\
\(64\) & \(5\) & \(\ast\). & \(3\). & \(1\). & \(10\). & \(5\) & \(15\). & \(12\). & \(7\). & \(14\). & \(11\) & \(8\). & \(9\). & \(14\). & \(13\). & \(12\) & \(5\). & \(1\). & \(3\)\phantom{.} &  &  &  &  &  & \\
\(67\) & \(12\) & \(29\). & \(9\). & \(39\). & \(7\). & \(61\) & \(23\). & \(8\). & \(26\). & \(20\). & \(22\) & \(43\). & \(44\). & \(19\). & \(63\). & \(64\) & \(3\). & \(54\). & \(5\)\phantom{.} &  &  &  &  &  & \\
\(71\) & \(62\) & \(58\). & \(18\). & \(14\). & \(33\). & \(43\) & \(27\). & \(7\). & \(38\). & \(5\). & \(4\) & \(13\). & \(30\). & \(55\). & \(44\). & \(17\) & \(59\). & \(29\). & \(37\). & \(11\)\phantom{.} &  &  &  &  & \\
\(73\) & \(5\) & \(8\). & \(6\). & \(1\). & \(33\). & \(55\) & \(59\). & \(21\). & \(62\). & \(46\). & \(35\) & \(11\). & \(64\). & \(4\). & \(51\). & \(31\) & \(53\). & \(5\). & \(58\). & \(50\). & \(44\) &  &  &  & \\
\(79\) & \(29\) & \(50\). & \(71\). & \(34\). & \(19\). & \(70\) & \(74\). & \(9\). & \(10\). & \(52\). & \(1\) & \(76\). & \(23\). & \(21\). & \(47\). & \(55\) & \(7\). & \(17\). & \(75\). & \(54\). & \(33\) & \(4\)\phantom{.} &  &  & \\
\(81\) & \(11\) & \(25\). & \(\ast\). & \(35\). & \(22\). & \(1\) & \(38\). & \(15\). & \(12\). & \(5\). & \(7\) & \(14\). & \(24\). & \(29\). & \(10\). & \(13\) & \(45\). & \(53\). & \(4\). & \(20\). & \(33\) & \(48\). & \(52\)\phantom{.} &  & \\
\(83\) & \(50\) & \(3\). & \(52\). & \(81\). & \(24\). & \(72\) & \(67\). & \(4\). & \(59\). & \(16\). & \(36\) & \(32\). & \(60\). & \(38\). & \(49\). & \(69\) & \(13\). & \(20\). & \(34\). & \(53\). & \(17\) & \(43\). & \(47\)\phantom{.} &  & \\
\(89\) & \(30\) & \(72\). & \(87\). & \(18\). & \(7\). & \(4\) & \(65\). & \(82\). & \(53\). & \(31\). & \(29\) & \(57\). & \(77\). & \(67\). & \(59\). & \(34\) & \(10\). & \(45\). & \(19\). & \(32\). & \(26\) & \(68\). & \(46\). & \(27\)\phantom{.} & \\
\(97\) & \(10\) & \(86\). & \(2\). & \(11\). & \(53\). & \(82\) & \(83\). & \(19\). & \(27\). & \(79\). & \(47\) & \(26\). & \(41\). & \(71\). & \(44\). & \(60\) & \(14\). & \(65\). & \(32\). & \(51\). & \(25\) & \(20\). & \(42\). & \(91\). & \(18\)\\
\hline\end{tabular}\par\endgroup\end{landscape}
\begin{landscape}\thispagestyle{empty}
\SourceLeaf{474}\HistoricalHead{469}{R}{}
\centerline{\textsc{Tabelle II.} (Artikel 99).}\medskip
\begingroup\centering\fontsize{10}{11}\selectfont\renewcommand{\arraystretch}{1.08}\setlength{\tabcolsep}{1.8pt}
\begin{tabular}{r||*{26}{c|}}\hline
 & \SourceUncertain{\(-1\)}{\(1\)} & +2 & +3 & +5 & +7 & +11 & +13 & +17 & +19 & +23 & +29 & +31 & +37 & +41 & +43 & +47 & +53 & +59 & +61 & +67 & +71 & +73 & +79 & +83 & +89 & +97\\\hline
3 &  &  & — &  & — &  & — &  & — &  &  & — & — &  & — &  &  &  & — & — &  & — & — &  &  & —\\
5 & — &  &  & — &  & — &  &  & — &  & — & — &  & — &  &  &  & — & — &  & — &  & — &  & — & \\
7 &  & — &  &  & — & — &  &  &  & — & — &  & — &  & — &  & — &  &  & — & — &  & — &  &  & \\
11 &  &  & — & — &  & — &  &  &  & — &  & — & — &  &  & — & — & — &  & — & — &  &  &  & — & —\\
13 & — &  & — &  &  &  & — & — &  & — & — &  &  &  & — &  & — &  & — &  &  &  & — &  &  & \\
17 & — & — &  &  &  &  & — & — & — &  &  &  &  &  & — & — & — & — &  & — &  &  &  & — & — & \\
19 &  &  &  & — & — & — &  & — & — & — &  &  &  &  & — & — &  &  & — &  &  & — &  & — &  & \\
23 &  & — & — &  &  &  & — &  &  & — & — & — &  & — &  & — &  & — &  &  & — & — &  &  &  & \\
29 & — &  &  & — & — &  & — &  &  & — & — &  &  &  &  &  & — & — &  & — & — &  &  & — &  & \\
31 &  & — &  & — & — &  &  &  & — &  &  & — &  & — &  & — &  & — &  & — & — &  &  &  &  & —\\
37 & — &  & — &  & — & — &  &  &  &  &  &  & — & — &  & — & — &  &  & — & — & — &  & — &  & \\
41 & — & — &  & — &  &  &  &  &  & — &  & — & — & — & — &  &  & — & — &  &  & — &  & — &  & \\
43 &  &  &  &  &  & — & — & — &  & — &  & — &  & — & — & — & — & — &  & — &  &  & — & — &  & —\\
47 &  & — & — &  & — &  &  & — &  &  &  &  & — &  &  & — & — & — & — &  & — &  & — & — & — & —\\
53 & — &  &  &  & — & — & — & — &  &  & — &  & — &  & — & — & — & — &  &  &  &  &  &  & — & —\\
59 &  &  & — & — & — &  &  & — & — &  & — &  &  & — &  &  & — & — &  &  & — &  & — &  &  & \\
61 & — &  & — & — &  &  & — &  & — &  &  &  &  & — &  & — &  &  & — &  &  & — &  & — &  & —\\
67 &  &  &  &  &  &  &  & — & — & — & — &  & — &  &  & — &  & — &  & — & — & — &  & — & — & \\
71 &  & — & — & — &  &  &  &  & — &  & — &  & — &  & — &  &  &  &  &  & — & — & — & — & — & \\
73 & — & — & — &  &  &  &  &  & — & — &  &  & — & — &  &  &  &  & — & — & — & — & — &  & — & —\\
79 &  & — &  & — &  & — & — &  & — & — &  & — &  &  &  &  &  &  &  & — &  & — & — & — & — & —\\
83 &  &  & — &  & — & — &  & — &  & — & — & — & — & — &  &  &  & — & — &  &  &  &  & — &  & \\
89 & — & — &  & — &  & — &  & — &  &  &  &  &  &  &  & — & — &  &  & — & — & — & — &  & — & —\\
97 & — & — & — &  &  & — &  &  &  &  &  & — &  &  & — & — & — &  & — &  &  & — & — &  & — & —\\
\hline\end{tabular}\par\endgroup\end{landscape}

\clearpage
\pdfbookmark[1]{Tabelle III}{de-table3}
%% ---- begin sections/table_III.tex (inlined; the line after its last line continues the line that input it)

\SourceLeaf{475}\HistoricalHead{470}{L}{}

\Needspace{5\baselineskip}\begin{center}\textsc{Tabelle III.} (Artikel 316).\end{center}
\begingroup\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.0}\setlength{\LTpre}{0pt}
\begin{longtable}{r||>{\raggedright\arraybackslash}p{0.88\linewidth}}\hline
3 & \mbox{(0)\,.\,.\,}\mbox{3}; \mbox{(1)\,.\,.\,}\mbox{6}\\
7 & \mbox{(0)\,.\,.\,}\mbox{142857}\\
9 & \mbox{(0)\,.\,.\,}\mbox{1}; \mbox{(1)\,.\,.\,}\mbox{2}; \mbox{(2)\,.\,.\,}\mbox{4}; \mbox{(3)\,.\,.\,}\mbox{8}; \mbox{(4)\,.\,.\,}\mbox{7}; \mbox{(5)\,.\,.\,}\mbox{5}\\
11 & \mbox{(0)\,.\,.\,}\mbox{09}; \mbox{(1)\,.\,.\,}\mbox{18}; \mbox{(2)\,.\,.\,}\mbox{36}; \mbox{(3)\,.\,.\,}\mbox{72}; \mbox{(4)\,.\,.\,}\mbox{45}\\
13 & \mbox{(0)\,.\,.\,}\mbox{076923}; \mbox{(1)\,.\,.\,}\mbox{461538}\\
17 & \mbox{(0)\,.\,.\,}\mbox{0588235294} \mbox{117647}\\
19 & \mbox{(0)\,.\,.\,}\mbox{0526315789} \mbox{47368421}\\
23 & \mbox{(0)\,.\,.\,}\mbox{0434782608} \mbox{6956521739} \mbox{13}\\
27 & \mbox{(0)\,.\,.\,}\mbox{037}; \mbox{(1)\,.\,.\,}\mbox{074}; \mbox{(2)\,.\,.\,}\mbox{148}; \mbox{(3)\,.\,.\,}\mbox{296}; \mbox{(4)\,.\,.\,}\mbox{592}; \mbox{(5)\,.\,.\,}\mbox{185}\\
29 & \mbox{(0)\,.\,.\,}\mbox{0344827586} \mbox{2068965517} \mbox{24137931}\\
31 & \mbox{(0)\,.\,.\,}\mbox{0322580645} \mbox{16129}; \mbox{(1)\,.\,.\,}\mbox{5483870967} \mbox{74193}\\
37 & \mbox{(0)\,.\,.\,}\mbox{027}; \mbox{(1)\,.\,.\,}\mbox{135}; \mbox{(2)\,.\,.\,}\mbox{675}; \mbox{(3)\,.\,.\,}\mbox{378}; \mbox{(4)\,.\,.\,}\mbox{891}; \mbox{(5)\,.\,.\,}\mbox{459}\newline \mbox{(6)\,.\,.\,}\mbox{297}; \mbox{(7)\,.\,.\,}\mbox{486}; \mbox{(8)\,.\,.\,}\mbox{432}; \mbox{(9)\,.\,.\,}\mbox{162}; \mbox{(10)\,.\,.\,}\mbox{810}; \mbox{(11)\,.\,.\,}\mbox{054}\\
41 & \mbox{(0)\,.\,.\,}\mbox{02439}; \mbox{(1)\,.\,.\,}\mbox{14634}; \mbox{(2)\,.\,.\,}\mbox{87804}; \mbox{(3)\,.\,.\,}\mbox{26829}; \mbox{(4)\,.\,.\,}\mbox{60975}; \mbox{(5)\,.\,.\,}\mbox{65853}; \mbox{(6)\,.\,.\,}\mbox{95121}; \mbox{(7)\,.\,.\,}\mbox{70731}\\
43 & \mbox{(0)\,.\,.\,}\mbox{0232558139} \mbox{5348837209} \mbox{3}; \mbox{(1)\,.\,.\,}\mbox{6511627906} \mbox{9767441860} \mbox{4}\\
47 & \mbox{(0)\,.\,.\,}\mbox{0212765957} \mbox{4468085106} \mbox{3829787234} \mbox{0425531914} \mbox{893617}\\
49 & \mbox{(0)\,.\,.\,}\mbox{0204081632} \mbox{6530612244} \mbox{8979591836} \mbox{7346938775} \mbox{51}\\
53 & \mbox{(0)\,.\,.\,}\mbox{0188679245} \mbox{283}; \mbox{(1)\,.\,.\,}\mbox{4905660377} \mbox{358}; \mbox{(2)\,.\,.\,}\mbox{7547169811} \mbox{320}; \mbox{(3)\,.\,.\,}\mbox{6226415094} \mbox{339}\\
59 & \mbox{(0)\,.\,.\,}\mbox{0169491525} \mbox{4237288135} \mbox{5932203389} \mbox{8305084745} \mbox{7627118644} \mbox{06779661}\\
61 & \mbox{(0)\,.\,.\,}\mbox{0163934426} \mbox{2295081967} \mbox{2131147540} \mbox{9836065573} \mbox{7704918032} \mbox{7868852459}\\
67 & \mbox{(0)\,.\,.\,}\mbox{0149253731} \mbox{3432835820} \mbox{8955223880} \mbox{597}; \mbox{(1)\,.\,.\,}\mbox{1791044776} \mbox{1194029850} \mbox{7462686567} \mbox{164}\\
71 & \mbox{(0)\,.\,.\,}\mbox{0140845070} \mbox{4225352112} \mbox{6760563380} \mbox{28169}; \mbox{(1)\,.\,.\,}\mbox{8732394366} \mbox{1971830985} \mbox{9154929577} \mbox{46478}\\
73 & \mbox{(0)\,.\,.\,}\mbox{01369863}; \mbox{(1)\,.\,.\,}\mbox{06849315}; \mbox{(2)\,.\,.\,}\mbox{34246575}; \mbox{(3)\,.\,.\,}\mbox{71232876}; \mbox{(4)\,.\,.\,}\mbox{56164383}\newline \mbox{(5)\,.\,.\,}\mbox{80821917}; \mbox{(6)\,.\,.\,}\mbox{04109589}; \mbox{(7)\,.\,.\,}\mbox{20547945}; \mbox{(8)\,.\,.\,}\mbox{02739726}\\
79 & \mbox{(0)\,.\,.\,}\mbox{0126582278} \mbox{481}; \mbox{(1)\,.\,.\,}\mbox{3670886075} \mbox{949}; \mbox{(2)\,.\,.\,}\mbox{6455696202} \mbox{531}\newline \mbox{(3)\,.\,.\,}\mbox{7215189873} \mbox{417}; \mbox{(4)\,.\,.\,}\mbox{9240506329} \mbox{113}; \mbox{(5)\,.\,.\,}\mbox{7974683544} \mbox{303}\\
81 & \mbox{(0)\,.\,.\,}\mbox{012345679}; \mbox{(1)\,.\,.\,}\mbox{135802469}; \mbox{(2)\,.\,.\,}\mbox{493827160}; \mbox{(3)\,.\,.\,}\mbox{432098765}; \mbox{(4)\,.\,.\,}\mbox{753086419}; \mbox{(5)\,.\,.\,}\mbox{283950617}\\
83 & \mbox{(0)\,.\,.\,}\mbox{0120481927} \mbox{7108433734} \mbox{9397590361} \mbox{4457831325} \mbox{3}\newline \mbox{(1)\,.\,.\,}\mbox{6024096385} \mbox{5421686746} \mbox{9879518072} \mbox{2891566265} \mbox{0}\\
89 & \mbox{(0)\,.\,.\,}\mbox{0112359550} \mbox{5617977528} \mbox{0898876404} \mbox{4943820224} \mbox{7191}\newline \mbox{(1)\,.\,.\,}\mbox{3370786516} \mbox{8539325842} \mbox{6966292134} \mbox{8314606741} \mbox{5730}\\
97 & \mbox{(0)\,.\,.\,}\mbox{0103092783} \mbox{5051546391} \mbox{7525773195} \mbox{8762886597} \mbox{9381443298} \mbox{9690721649} \mbox{4845360824} \mbox{7422680412}\newline \mbox{3711340206} \mbox{185567}\\
\hline\end{longtable}\endgroup\clearpage

\clearpage
\pdfbookmark[0]{Historischer Inhalt}{de-historicalcontents}\hypertarget{de-historicalcontents}{}\zlabel{de-historicalcontents}
%% ---- begin sections/historical_contents.tex (inlined; the line after its last line continues the line that input it)

\SourceLeaf{476}

\Needspace{5\baselineskip}\begin{center}INHALT.\end{center}
\BookRule{0.15\linewidth}

\ContentsHeading{\textsc{Widmung}}{S. 3.}

\ContentsHeading{\textsc{Vorrede}}{S. 5.}

\ContentsHeading{\textsc{Erster Abschnitt.} Die Kongruenz von Zahlen im Allgemeinen}{S. 9.}

\ContentsEntry{Kongruente Zahlen, Moduln, Reste und Nichtreste, Artikel 1 f.}

\ContentsEntry{Kleinste Reste, 4.}

\ContentsEntry{Elementare Sätze über kongruente Zahlen, 5.}

\ContentsEntry{Einige Anwendungen, 12.}

\ContentsHeading{\textsc{Zweiter Abschnitt.} Kongruenzen ersten Grades}{S. 14.}

\ContentsEntry{Vorbereitende Sätze über Primzahlen, Faktoren usw., Artikel 13.}

\ContentsEntry{Lösung der Kongruenzen ersten Grades, 26.}

\ContentsEntry{Bestimmung einer Zahl, die nach gegebenen Moduln gegebenen Resten kongruent ist, 32.}

\ContentsEntry{Lineare Kongruenzen mit mehreren Unbekannten, 37.}

\ContentsEntry{Verschiedene Sätze, 38.}

\ContentsHeading{\textsc{Dritter Abschnitt.} Reste von Potenzen}{S. 38.}

\ContentsEntry{Die Reste der Glieder einer mit der Einheit beginnenden geometrischen Folge bilden eine periodische Folge, Artikel 45.}

\ContentsEntry{\textit{Zuerst werden Primzahlmoduln betrachtet.}}

\ContentsEntry{Setzt man den Modul \(=p\), so teilt die Anzahl der Glieder der Periode die Zahl \(p-1\), Artikel 49.}

\ContentsEntry{Der Fermatsche Satz, 50.}

\ContentsEntry{Wie vielen Zahlen Perioden entsprechen, deren Gliederzahl ein gegebener Teiler von \(p-1\) ist, Artikel 52.}

\ContentsEntry{Primitive Wurzeln, Basen, Indizes, 57.}

\ContentsEntry{Der Algorithmus der Indizes, 58.}

\ContentsEntry{Die Wurzeln der Kongruenz \(x^n\equiv A\), Artikel 60.}

\ContentsEntry{Der Zusammenhang der Indizes in verschiedenen Systemen, 69.}

\ContentsEntry{Für besondere Zwecke geeignete Basen, 72.}

\ContentsEntry{Eine Methode zur Bestimmung primitiver Wurzeln, 73.}

\ContentsEntry{Verschiedene Sätze über Perioden und primitive Wurzeln, 75.}

\ContentsEntry{(Der Wilsonsche Satz, 76).}

\SourceLeaf{477}

\ContentsEntry{\textit{Moduln, die Potenzen von Primzahlen sind}, Artikel 82.}

\ContentsEntry{\textit{Moduln, die Zweierpotenzen sind}, 90.}

\ContentsEntry{\textit{Aus mehreren Primzahlen zusammengesetzte Moduln}, 92.}

\ContentsHeading{\textsc{Vierter Abschnitt.} Kongruenzen zweiten Grades}{S. 73.}

\ContentsEntry{Quadratische Reste und Nichtreste, Artikel 94.}

\ContentsEntry{Ist der Modul eine Primzahl, so ist die Anzahl der Reste, die kleiner als er sind, gleich der Anzahl der Nichtreste, 96.}

\ContentsEntry{Ob eine zusammengesetzte Zahl Rest oder Nichtrest einer gegebenen Primzahl ist, hängt von der Beschaffenheit ihrer Faktoren ab, 98.}

\ContentsEntry{Zusammengesetzte Moduln, 100.}

\ContentsEntry{Ein allgemeines Kriterium dafür, ob eine gegebene Zahl Rest oder Nichtrest einer gegebenen Primzahl ist, 106.}

\ContentsEntry{\textit{Untersuchungen über Primzahlen, für die gegebene Zahlen Reste oder Nichtreste sind}, 107.}

\ContentsEntry{Der Rest \(-1\), Artikel 108.}

\ContentsEntry{Die Reste \(+2\) und \(-2\), Artikel 112.}

\ContentsEntry{Die Reste \(+3\) und \(-3\), Artikel 117.}

\ContentsEntry{Die Reste \(+5\) und \(-5\), Artikel 121.}

\ContentsEntry{Über \(\pm7\), Artikel 124.}

\ContentsEntry{Vorbereitung der allgemeinen Untersuchung, 125.}

\ContentsEntry{Durch Induktion wird ein allgemeiner (\textit{fundamentaler}) Satz aufgestellt, und Folgerungen werden daraus gezogen, 130.}

\ContentsEntry{Ein strenger Beweis dieses Satzes, 135.}

\ContentsEntry{Eine entsprechende Methode zum Beweis des Satzes aus Artikel 114, 145.}

\ContentsEntry{Lösung des allgemeinen Problems, 146.}

\ContentsEntry{Lineare Formen, die alle Primzahlen enthalten, für die eine beliebige gegebene Zahl Rest oder Nichtrest ist, 147.}

\ContentsEntry{Die Arbeiten anderer über diese Untersuchungen, 151.}

\ContentsEntry{Nicht reine Kongruenzen zweiten Grades, 152.}

\ContentsHeading{\textsc{Fünfter Abschnitt.} Formen und unbestimmte Gleichungen zweiten Grades}{S. 120.}

\ContentsEntry{Das Ziel der Untersuchung; Definition und Bezeichnung der Formen, Artikel 153.}

\ContentsEntry{Darstellung von Zahlen; die Determinante, 154.}

\ContentsEntry{Werte des Ausdrucks \(\BareRoot{(bb-ac)}\) (mod. \(M\)), zu denen die Darstellung der Zahl \(M\) durch die Form \((a,b,c)\) gehört, 155.}

\ContentsEntry{Eine Form, die eine andere enthält oder unter einer anderen enthalten ist; eigentliche und uneigentliche Transformationen, 157.}

\ContentsEntry{Eigentliche und uneigentliche Äquivalenz, 158.}

\ContentsEntry{Entgegengesetzte Formen, 159, benachbarte Formen, 160.}

\ContentsEntry{Gemeinsame Teiler der Koeffizienten von Formen, 161.}

\ContentsEntry{Der Zusammenhang aller gleichartigen Transformationen einer gegebenen Form in eine gegebene Form, 162.}

\ContentsEntry{Ambige Formen, 163.}

\ContentsEntry{Ein Satz über den Fall, dass eine Form unter einer anderen zugleich eigentlich und uneigentlich enthalten ist, 164.}

\ContentsEntry{Allgemeines über Darstellungen von Zahlen durch Formen und ihren Zusammenhang mit Transformationen, 166.}

\ContentsEntry{\textit{Formen negativer Determinante}, 171.}

\ContentsEntry{Besondere Anwendungen auf die Zerlegung von Zahlen in zwei Quadrate, in ein Quadrat und das Doppelte eines Quadrats sowie in ein Quadrat und das Dreifache eines Quadrats, 182.}

\ContentsEntry{\textit{Formen positiver, nichtquadratischer Determinante}, 183.}

\SourceLeaf{478}

\ContentsEntry{\textit{Formen mit quadratischer Determinante}, Artikel 206.}

\ContentsEntry{Formen, die unter anderen enthalten, ihnen aber nicht äquivalent sind, 213.}

\ContentsEntry{\textit{Formen der Determinante \(0\)}, Artikel 215.}

\ContentsEntry{Die allgemeine Lösung sämtlicher unbestimmter Gleichungen zweiten Grades mit zwei Unbekannten durch ganze Zahlen, 216.}

\ContentsEntry{Historische Anmerkungen, 222.}

\Needspace{5\baselineskip}\begin{center}\textit{Weitere Untersuchungen über Formen.}\end{center}

\ContentsEntry{Einteilung der Formen gegebener Determinante in Klassen, Artikel 223; der Klassen in Ordnungen, 226.}

\ContentsEntry{Einteilung der Ordnungen in Geschlechter, 228.}

\ContentsEntry{\textit{Komposition der Formen}, 234.}

\ContentsEntry{Komposition der Ordnungen, 245, der Geschlechter, 246, der Klassen, 249.}

\ContentsEntry{Bei gegebener Determinante enthalten die einzelnen Geschlechter derselben Ordnung gleich viele Klassen, 252.}

\ContentsEntry{Vergleich der Anzahlen von Klassen in den einzelnen Geschlechtern verschiedener Ordnungen, 253.}

\ContentsEntry{Die Anzahl der ambigen Klassen, 257.}

\ContentsEntry{Mindestens der Hälfte aller für eine gegebene Determinante angebbaren Charaktere können keine eigentlich primitiven Geschlechter entsprechen (bei negativer Determinante positive), 261.}

\ContentsEntry{Ein zweiter Beweis des Fundamentaltheorems und der übrigen Sätze über die Reste \(-1,\allowbreak +2,\allowbreak -2\), 262.}

\ContentsEntry{Die Hälfte der Charaktere, denen keine Geschlechter entsprechen können, wird näher bestimmt, 263.}

\ContentsEntry{Eine besondere Methode zur Zerlegung von Primzahlen in zwei Quadrate, 265.}

\Needspace{5\baselineskip}\begin{center}\textit{Ein Exkurs mit einer Abhandlung über ternäre Formen}, Artikel 266 ff.\end{center}

\ContentsEntry{\textit{Einige Anwendungen auf die Theorie der binären Formen.}}

\ContentsEntry{Bestimmung einer Form, aus deren Verdopplung eine gegebene binäre Form des Hauptgeschlechts entsteht, 286.}

\ContentsEntry{Allen Charakteren außer den in den Artikeln 262, 263 als unmöglich erkannten entsprechen tatsächlich Geschlechter, 287 III.}

\ContentsEntry{Die Theorie der Zerlegung sowohl von Zahlen als auch von binären Formen in drei Quadrate, 288.}

\ContentsEntry{Beweis der Fermatschen Sätze, dass jede ganze Zahl in drei Dreieckszahlen oder vier Quadrate zerlegt werden kann, 293.}

\ContentsEntry{Lösung der Gleichung \(axx+byy+czz=0\), Artikel 294.}

\ContentsEntry{Die Methode, mit der der berühmte Le Gendre das Fundamentaltheorem behandelte, 296.}

\ContentsEntry{Darstellung der Null durch beliebige ternäre Formen, 299.}

\ContentsEntry{Die allgemeine Lösung unbestimmter Gleichungen zweiten Grades mit zwei Unbekannten durch rationale Größen, 300.}

\ContentsEntry{Die durchschnittliche Anzahl der Geschlechter. 301; der Klassen, 302.}

\ContentsEntry{Ein besonderer Algorithmus der eigentlich primitiven Klassen; reguläre und irreguläre Determinanten usw., 305.}

\ContentsHeading{\textsc{Sechster Abschnitt.} Verschiedene Anwendungen der vorangegangenen Untersuchungen}{S. 380.}

\ContentsEntry{Zerlegung von Brüchen in einfachere, Artikel 309.}

\ContentsEntry{Umwandlung gewöhnlicher Brüche in Dezimalbrüche, 312.}

\ContentsEntry{Lösung der Kongruenz \(xx\equiv A\) durch die Ausschlussmethode, 319.}

\ContentsEntry{Lösung der unbestimmten Gleichung \(mxx+nyy=A\) durch Ausschlüsse, 323.}

\SourceLeaf{479}

\ContentsEntry{Eine andere Methode zur Lösung der Kongruenz \(xx\equiv A\) für den Fall, dass \(A\) negativ ist, Artikel 327.}

\ContentsEntry{Zwei Methoden, zusammengesetzte Zahlen von Primzahlen zu unterscheiden und die Faktoren der Ersteren zu bestimmen, 329.}

\ContentsHeading{\textsc{Siebter Abschnitt.} Gleichungen, welche die Kreisteilung bestimmen}{S. 412.}

\ContentsEntry{Die Untersuchung wird auf den einfachsten Fall zurückgeführt, in dem die Anzahl der Teile, in die der Kreis geteilt werden soll, eine Primzahl ist, Artikel 336.}

\ContentsEntry{Gleichungen für trigonometrische Funktionen von Bögen, die ein Teil oder mehrere Teile des ganzen Umfangs sind; Zurückführung der trigonometrischen Funktionen auf Wurzeln der Gleichung \(x^n-1=0\), Artikel 337.}

\ContentsEntry{\textit{Theorie der Wurzeln dieser Gleichung} (wobei vorausgesetzt wird, dass \(n\) eine Primzahl ist).}

\ContentsEntry{Lässt man die Wurzel \(1\) weg, so sind die übrigen Wurzeln \((\Omega)\) in der Gleichung \(X=x^{n-1}+x^{n-2}+\mathrm{usw.}+x+1=0\) enthalten.}

\ContentsEntry{Die Funktion \(X\) lässt sich nicht in Faktoren niedrigeren Grades zerlegen, deren Koeffizienten sämtlich rational sind, 341.}

\ContentsEntry{Das Ziel der folgenden Untersuchungen wird dargelegt, 342.}

\ContentsEntry{Alle Wurzeln \(\Omega\) werden in bestimmte Klassen (Perioden) eingeteilt, 343.}

\ContentsEntry{Verschiedene Sätze über diese Perioden, 344 ff.}

\ContentsEntry{Auf diese Untersuchungen wird die Lösung der Gleichung \(X=0\) gegründet, Artikel 352.}

\ContentsEntry{Beispiele für \(n=19\), wobei die Aufgabe auf zwei kubische Gleichungen und eine quadratische zurückgeführt wird, und für \(n=17\), wobei sie auf vier quadratische zurückgeführt wird, Artikel 353. 354.}

\Needspace{4\baselineskip}\ContentsEntry{\textit{Weitere Untersuchungen über diesen Gegenstand.}}

\ContentsEntry{Summen mit einer geraden Anzahl von Gliedern sind reelle Größen, 355.}

\ContentsEntry{Die Gleichung, welche die Einteilung der Wurzeln \(\Omega\) in zwei Perioden bestimmt, 356.}

\ContentsEntry{Beweis des im vierten Abschnitt erwähnten Satzes, 357.}

\ContentsEntry{Die Gleichung zur Einteilung der Wurzeln \(\Omega\) in drei Perioden, 358.}

\ContentsEntry{Zurückführung der Gleichungen, durch die die Wurzeln \(\Omega\) gefunden werden, auf reine Gleichungen, 359.}

\ContentsEntry{\textit{Anwendung der vorangegangenen Untersuchungen auf trigonometrische Funktionen.}}

\ContentsEntry{Eine Methode zur Bestimmung der Winkel, denen die einzelnen Wurzeln \(\Omega\) entsprechen, 361.}

\ContentsEntry{Tangens, Kotangens, Sekans und Kosekans werden ohne Division aus Sinus und Kosinus abgeleitet, 362.}

\ContentsEntry{Eine Methode zur schrittweisen Senkung des Grades der Gleichungen für tri\-go\-no\-me\-tri\-sche Funktionen, 363.}

\ContentsEntry{Kreisteilungen, die sich durch quadratische Gleichungen oder durch geometrische Konstruktionen ausführen lassen, 365.}

\ContentsHeading{\textsc{Nachträge}}{S. 465.}

\ContentsHeading{\textsc{Tabellen}}{S. 467.}

\BookRule{0.3\linewidth}

\Needspace{5\baselineskip}\begin{center}\textsc{Gedruckt in Goslar bei E. W. G. Kircher.}\end{center}
\clearpage

\clearpage
\pdfbookmark[0]{Handschriftlicher Anhang}{de-manuscriptappendix}\hypertarget{de-manuscriptappendix}{}\zlabel{de-manuscriptappendix}
%% ---- begin sections/manuscript_appendix.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{480}

\Needspace{5\baselineskip}\begin{center}ANHANG.\end{center}
\BookRule{0.15\linewidth}

\Needspace{5\baselineskip}\begin{center}\small HANDSCHRIFTLICHE AUFZEICHNUNGEN VON GAUSS.\end{center}

Zu Artikel 40. \textit{Kommt eine dritte Zahl \(C\) hinzu, so sei \(\lambda^{\prime}\) der größte gemeinsame Teiler der Zahlen \(\lambda,C\), und man bestimme Zahlen \(k,\gamma\) so, dass \(k\lambda+\gamma C=\lambda^{\prime}\) ist; daraus folgt \(k\alpha A+k\beta B+\gamma C=\lambda^{\prime}\). Offenbar ist aber \(\lambda^{\prime}\) ein gemeinsamer Teiler der Zahlen \(A,B.C\), und zwar der größte; denn gäbe es einen größeren \(=\theta\), so wäre \[k\alpha.\frac{A}{\theta}+k\beta.\frac{B}{\theta}+\gamma.\frac{C}{\theta}=\frac{\lambda^{\prime}}{\theta}\quad\textit{ganze Zahl, Q. E. A.}\]}

\textit{Damit ist das Gesuchte erreicht, wenn man \(k\alpha=a,\ k\beta=b,\ \gamma=c,\ \lambda^{\prime}=\mu\) setzt.}

Zu Artikel 114. \textit{Der Beweis lässt sich eleganter so führen: \((a^{3n}-a^n)^2=2+(a^{4n}+1)(a^{2n}-2)\), \((a^{3n}+a^n)^2=-2+(a^{4n}+1)(a^{2n}+2)\), und daher \(\surd2\equiv\pm(a^{3n}-a^n),\ \surd-2\equiv\pm(a^{3n}+a^n)\ (\mathrm{mod.}\ 8n+1)\)}

Zu den in Artikel 256 VI angegebenen 16 positiven Determinanten der Form \(8n+5\), für die die Anzahl der eigentlich primitiven Klassen dreimal so groß ist wie die der uneigentlich primitiven, ‘37, .. 573’, sind hinzugefügt: \textit{677, 701, 709, 757, 781, 813, 829, 877, 885, 901, 909, 925, 933, 973, 997; somit sind es unter 125 insgesamt 31.}

Zu den Worten des Artikels 301: Auf diese Weise findet man für die Summe der Anzahlen der Geschlechter für Determinanten \(-\): bis \(-100\) das Ergebnis \(=234,4\), während sie tatsächlich 233 beträgt. — — \textit{Von \(-1\) bis \(-3000\), Tabelle 11166, Formel 11167,9.}

Zu Artikel 336. \textit{Wären alle Zahlen der Form \(2^{2^m}+1\) Primzahlen, so wäre ein hinreichend angenäherter Ausdruck für die Anzahl der hier betrachteten Zahlen \((N)\), die kleiner als die gegebene Zahl \(M\) sind, der folgende: \(\frac12\left(\frac{\log M}{\log2}\right)^2\).}

Zu dem Satz in Artikel 42 über die Teiler eines Polynoms mit ganzzahligen Koeffizienten — — \textit{1797, 22. Juli.}

Zu den Worten des Artikels 130: Nachdem wir streng bewiesen haben, dass jede Primzahl der Form \(4n+1\), sowohl positiv als auch negativ genommen, Nichtrest einer kleineren Primzahl ist, — — \textit{Diesen Beweis entdeckten wir 1796, am 8. April.}

Zu Artikel 131. \textit{Das Fundamentaltheorem wurde im März 1795 durch Induktion entdeckt. Der erste Beweis, der in diesem Abschnitt mitgeteilt wird, wurde im April 1796 gefunden.}

\SourceLeaf{481}

Zu den Worten des Artikels 133: Gehen wir bei der Untersuchung (des Fundamentaltheorems) noch allgemeiner vor. Betrachten wir zwei beliebige ungerade, zueinander teilerfremde Zahlen mit beliebigen Vorzeichen, \(P\) und \(Q\). — — \textit{1796, 29. April.}

Zu den Worten des Artikels 145: Außerdem hätten damals die Sätze über die Reste \(+2\) und \(-2\) vorausgesetzt werden müssen; da unser Beweis jedoch ohne diese Sätze vollständig geführt ist, gewinnen wir daraus eine neue Methode, sie zu beweisen. — — \textit{1797, 4. Februar.}

Zur Überschrift des fünften Abschnitts: Formen und unbestimmte Gleichungen zweiten Grades. — — \textit{Seit dem 22. Juni 1796.}

Zu den Worten des Artikels 234: .. wir gehen zu einem anderen höchst wichtigen, bisher von niemandem berührten Gegenstand über, der Komposition der Formen. — — \textit{Diese Untersuchungen wurden im Herbst 1798 begonnen.}

Zu den Worten des Artikels 262: Aus diesem Prinzip können wir eine neue Methode gewinnen, nicht nur das Fundamentaltheorem, sondern auch die übrigen Sätze des vorigen Abschnitts über die Reste \(-1,\allowbreak +2,\allowbreak -2\) zu beweisen, — — \textit{Die Grundlagen dieser Methode zeigten sich zuerst 1796, am 27. Juli; ausgearbeitet und in ihre gegenwärtige Form gebracht wurden sie aber im Frühjahr 1800.}

Zu den Worten des Artikels 266: .. da aber noch mehrere hierher gehörige, und zwar besonders schöne Wahrheiten übrig bleiben, deren eigentliche Quelle in der Theorie der ternären Formen zweiten Grades zu suchen ist, schalten wir hier einen kurzen Exkurs über diese Theorie ein, — — \textit{14. Februar 1799.}

Zu den Worten des Artikels 272: nämlich indem wir zuerst zeigen, wie sich jede ternäre Form auf eine einfachere Form zurückführen lässt, und dann, dass die Anzahl der einfachsten Formen (zu denen man durch solche Reduktionen gelangt) für jede gegebene Determinante endlich ist. — — \textit{1800, 13. Februar.}

Zu den Worten des Artikels 287 III: Auf ganz ähnliche Weise wird bewiesen, dass in der uneigentlich primitiven Ordnung alle Charaktere, die nach den Vorschriften des Artikels 264 II, III allein als möglich erkannt werden, möglich sind, seien sie \(P\) oder \(Q\). — Diese Sätze usw. — — \textit{Sie wurden erstmals im April 1798 mit Beweisen versehen.}

Zu den Worten des Artikels 302: Die durchschnittliche Anzahl der Klassen aber (die keiner Definition bedürfen wird) wächst sehr regelmäßig, — — \textit{Die erste Idee zu Beginn des Jahres 1799.}

Zu den Worten des Artikels 306 X: Schließlich bemerken wir: Da alle in diesem und im vorigen Artikel betrachteten Eigenschaften vor allem von der Zahl \(n\) abhängen, die etwas Ähnliches ist wie \(p-1\) im dritten Abschnitt, verdient diese Zahl die größte Aufmerksamkeit; daher wäre es höchst wünschenswert, einen allgemeinen Zusammenhang zwischen ihr und der zugehörigen Determinante zu entdecken. — — \textit{Es ist uns wunschgemäß—und so vollständig—gelungen, dass nichts mehr zu wünschen übrig bleibt. 30. November—3. Dezember 1800.}

Zu Artikel 365. \textit{Dass sich der Kreis geometrisch in 17 Teile teilen lässt, entdeckten wir 1796, am 30. März.}

\BookRule{0.3\linewidth}

\clearpage

\clearpage
\pdfbookmark[0]{Historische Schlussbemerkung}{de-editorialclosing}\hypertarget{de-editorialclosing}{}\zlabel{de-editorialclosing}
%% ---- begin sections/editorial_closing.tex (inlined; the line after its last line continues the line that input it)
\SourceLeaf{482}
\Needspace{6\baselineskip}\begin{center}\bfseries SCHLUSSBEMERKUNG ZUR NEUEN AUSGABE.\end{center}

Dieser erste Band von \textsc{Gauss}' Werken ist ein Wiederabdruck der sieben Abschnitte der Disquis. Arithm., die 1801 im Oktavformat erschienen. Der achte Abschnitt, auf den an mehreren Stellen verwiesen wird und den \textsc{Gauss} wohl anfangs mit den übrigen veröffentlichen wollte, findet sich unter seinen Handschriften. Da er dessen Ausarbeitung aber nicht in gleicher Weise abgeschlossen hat wie die der ersten sieben Abschnitte, wird er sich in dieser Ausgabe den arithmetischen Abhandlungen des Nachlasses anschließen.

Textänderungen wurden in den Disqu. Ar. nur an den folgenden Stellen vorgenommen:

In Artikel 125 wurden die beiden Einschübe (wenn \(>5\)) und (\(>17\); aber \(-13N3,\allowbreak\ -17N5\)) eingefügt.

In Artikel 126. \textit{Beweis.} wurde ‘in der Reihe (I) sind \(a\) Glieder durch \(p\) teilbar, \(b\) Glieder durch \(p^2\), \(c\) Glieder durch \(p^3\) usw.’ an die Stelle von ‘in der Reihe (I) sind \(a\) Glieder durch \(p\), aber nicht durch \(p^2\) teilbar, \(b\) Glieder durch \(p^2\), aber nicht durch \(p^3\), \(c\) Glieder durch \(p^3\), aber nicht durch \(p^4\) usw.’ gesetzt.

In Artikel 128 III folgten auf ‘Denn wenn \(+b\) oder \(-b\equiv r\ (\mathrm{mod.}\ p)\) ist, so ist \(bb\equiv rr\ (\mathrm{mod.}\ 2p)\), und daher ist das Glied \(\frac12(a-bb)\) durch \(p\) teilbar.’ in der Ausgabe von 1801 noch die Worte ‘und noch viel mehr \(2(a-bb)\).’; diese wurden weggelassen.

In Artikel 129 wurde überall \(2\surd a+1\) an die Stelle von \(2\surd a\) und demnach 9 an die Stelle von 4 als diejenige Zahl gesetzt, unter die \(a\) jedenfalls nicht sinkt.

In Artikel 139 lautete der Schluss der Untersuchung über den Fall (4): ‘Man erkennt leicht, dass sich aus dieser Gleichung \(a^{\prime}pRh,\allowbreak\ \pm ahpRa^{\prime},\allowbreak\ \pm aa^{\prime}hRp\) herleiten lässt; dies stimmt mit dem in (2) Gefundenen überein. In den übrigen Fällen ist der Beweis derselbe.’ Dies wurde entsprechend der Anmerkung geändert, die \textsc{Gauss} dem Artikel 2 der Abhandlung \textit{Theorematis arithmetici demonstratio nova} beigefügt hat: ‘Es wird nicht unangebracht sein, hier einen kleinen Fehler anzugeben und zu berichtigen, der sich durch eine mir unbekannte Nachlässigkeit in die Darstellung jenes Beweises eingeschlichen hat. Auf Seite (108) sind von Zeile (14) an die folgenden Überlegungen einzusetzen: Man erkennt leicht, dass sich aus dieser Gleichung \(a^{\prime}pRh\ldots(\alpha);\allowbreak\ \pm ahRa^{\prime}\ldots(\delta);\allowbreak\ \pm ahRp\ldots(\gamma)\) herleiten lässt. Aus \((\alpha)\), das mit \((\alpha)\) in (2) übereinstimmt, folgt ebenso wie dort, dass entweder zugleich \(hRp,\allowbreak\ hRa^{\prime}\) oder \(hNp,\allowbreak\ hNa^{\prime}\) gilt. Im ersten Fall würde aber aus \((\delta)\) folgen, dass \(aRa^{\prime}\) gilt, entgegen der Voraussetzung; daher ist \(hNp\) und somit nach \((\gamma)\) auch \(aNp\).

\SourceLeaf{483}
In Artikel 171 wurde nach einer handschriftlichen Bemerkung ‘in der \(A\) weder größer als \(\surd{\frac43D},\allowbreak\ C\), noch kleiner als \(2B\) ist’ an die Stelle von ‘in der \(A\) nicht \(>\surd{\frac43D}\), \(B\) nicht \(>\frac12A\), \(C\) nicht \(<A\) ist’ gesetzt.

In Artikel 174. \textit{Zweite Methode.} wurde ‘Da \(a\) nicht \(>\surd{\frac43D}\) sein wird, werden offenbar alle auf diese Weise entstehenden Formen reduziert sein.’ an die Stelle von ‘Entstehen auf diese Weise Formen, in denen \(a>\surd{\frac43D}\) ist, so sind sie zu verwerfen; alle übrigen werden dagegen offenbar reduziert sein.’ gesetzt.

\Needspace{6\baselineskip}In Artikel 256 VI enthält die frühere Ausgabe unter den positiven Determinanten der Form \(8n+5\), für die die Anzahl der Klassen in der eigentlich primitiven Ordnung dreimal so groß ist wie die in der uneigentlich primitiven, auch die Determinante 397; zu ihr gehören jedoch gleich viele Klassen beider Arten.

In Artikel 302 wird nach einer handschriftlichen Bemerkung die Anzahl der Klassen für das zweite Tausend negativer Determinanten mit 28595 angegeben und nicht mit 28603 wie in der früheren Ausgabe.

In Artikel 303 werden die Anzahlen der Determinanten für die Klassifikationen II. 4; II. 5; IV. 2 nach den im Nachlass gefundenen Tafeln mit 31, 44, 69 angegeben und nicht mit 32, 42, 68 wie in der früheren Ausgabe.

In Artikel 325 wurde ‘\(23t,\allowbreak\ 23t\pm1,\allowbreak\ 23t\pm5,\allowbreak\ 23t\pm7,\allowbreak\ 23t\pm9,\allowbreak\ 23t\pm10\). Nach deren Streichung bleiben 119, 127 übrig, die allein \(V\) einen quadratischen Wert geben’ an die Stelle von ‘\(23t,\allowbreak\ 23t\pm5,\allowbreak\ 23t\pm7\), \(23t\pm9,\allowbreak\ 23t\pm10\). Nach deren Streichung bleiben 119, 127, 137 übrig, von denen nur die ersten beiden \(V\) einen quadratischen Wert geben.’ gesetzt.

In Artikel 360 IV wurden die Worte ‘während bei den meisten anderen kubischen Gleichungen, deren Wurzeln sämtlich reell sind, die Dreiteilung sowohl eines Winkels als auch eines Verhältnisses nicht vermieden werden kann.’ weggelassen, die auf ‘zum Beispiel für \(\beta=3\) allein die Dreiteilung eines Winkels’ folgten und deren Unrichtigkeit \textsc{Gauss} in seinem Handexemplar vermerkt hat.

Die Anmerkungen auf den Seiten 80, 102, 133, 211, 263, 265, 449 sind dem handschriftlichen Nachlass entnommen.

Um die Übersicht zu erleichtern, wurde die äußere Form der neuen Ausgabe gegenüber dem Druck dieses Werkes von 1801 in einigen Punkten verändert. Dazu glaubte man sich umso mehr berechtigt, als \textsc{Gauss} nach eigener Aussage auch in anderen Punkten auf Platzersparnis Rücksicht nahm. Viele Formeln, die in der Textzeile standen, wurden gesondert herausgesetzt. Die Inhaltsangaben, die gesammelt vor dem Werk standen, wurden auch den einzelnen Abteilungen vorangestellt und nicht nur den Abschnitten wie in der ersten Ausgabe; die allgemeineren darunter wurden als Seitenüberschriften verwendet.

\BookRule{45mm}

\begin{center}\small GÖTTINGEN,\\ GEDRUCKT IN DER DIETERICHSCHEN UNIVERSITÄTS-DRUCKEREI\\ W. FR. KAESTNER.\end{center}

\clearpage
\endgroup
\end{document}